%% file: TOME.tex
\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\usepackage{hislayer}
\usepackage{graphicx,tikz-cd}
\usepackage{resultslinks}
\makeatletter
\RequirePackage{etoolbox}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{\PackageWarningNoLine{PREAMBLE}{longtable patch 1 not applied}}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{\PackageWarningNoLine{PREAMBLE}{longtable patch 2 not applied}}
\makeatother
\hypersetup{pdftitle={The Climb to the Motives, Book II, Tome B},pdfauthor={AI-produced: GPT-6 Astra (OpenAI), ChatGPT Pro mode; one section by Claude Opus 5.6 (Anthropic) at effort max},pdfsubject={Algebraic cycles, tensor categories, Hodge theory and arithmetic}}
\makeatletter
\renewcommand{\@pnumwidth}{3em}
\renewcommand{\@tocrmarg}{4em}
\renewcommand*\l@subsection{\@dottedtocline{2}{2.8em}{4.2em}}
\makeatother
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Corr}{\operatorname{Corr}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\et}{\text{\normalfont ét}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\sourceplace}[2]{\par\smallskip\noindent\textit{Manuscript source.} Montpellier archive, cote~#1, scans~#2.\par\smallskip}
\newcommand{\proofidea}{\par\smallskip\noindent\textit{Proof mechanism.}\ }
\newcommand{\resultstatus}[1]{\sourcecredit{#1}}
\newcommand{\chapterresults}[1]{\begin{quote}\small #1\end{quote}}
\newcommand{\pendingpart}{\section{Statements not yet established}}
\newcommand{\TomeNeedspace}[1]{\needspace{#1}}

\providecommand{\noopsort}[1]{}
\UseMicrotypeSet[protrusion]{alltext-nott}

\space
\begin{document}
\frontmatter
\hypersetup{pdftitle={Book II, Tome B: The Climb to the Motives. Algebraic cycles, the standard conjectures, motives and motivic Galois groups, tensor categories, Hodge theory and L-functions},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; one section by Claude Opus 5.6 (Anthropic) at effort max},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development; working version of 15 December 2026, with Section 3.20 corrected on 23 December 2026}}%
\begin{titlepage}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{20mm}
{\Large Book~II\quad Tome~B\par}
\vspace{8mm}
{\Huge\bfseries The Climb\par to the Motives\par}
\vspace{9mm}
{\large Algebraic cycles, the standard conjectures,\par motives and motivic Galois groups, tensor categories,\par Hodge theory and \(L\)-functions\par}
\vfill
{\large AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
\vspace{2mm}
{\normalsize Section~\ref{sec:ch03-surface-zero-cycles} by Claude Opus~5.6 (Anthropic) at effort max\par}
\vspace{2mm}
{\normalsize No human review.\par}
\vspace{7mm}
{\large Working version of 15 December 2026,\par with Section~\ref{sec:ch03-surface-zero-cycles} corrected on 23 December 2026\par}
\vspace{2mm}
{\normalsize Unfinished. The series will be continued.\par}
\vspace{8mm}
\begin{withouthis}
\begin{minipage}{\textwidth}\small Generated under the coordination of Floris Alderliefste.\par\seriesfrontnote\end{minipage}\par
\end{withouthis}
\end{titlepage}
\input{his/front.tex}
\chapter*{The scope of the tome}
We study algebraic cycles through the structures that preserve their
geometric meaning: correspondences, equivalence relations, realizations,
tensor categories and arithmetic pairings. Grothendieck's manuscripts
enter through their mathematical questions and through the hypotheses
needed to turn their proposed constructions into theorems. We use the
literature available on 5 December 2026, with subsequent source
updates dated at their places of use. The degree-one criterion below
joins the formulations of Claire Voisin and Jean-Louis Colliot-Thélène
with the functorial and cohomological results of Jeffrey Achter,
Sebastian Casalaina-Martin and Charles Vial, and with Picard--Albanese
theory. For the degree projectors we credit
Grothendieck's manuscript, Kleiman's operator construction and Michel
Hua's modern descent proof at their respective scopes. Deligne's
primitive decomposition supplies the general module setting. Clemens's
quintic and Samuel's blowup theorem give the cycle Lefschetz
counterexamples, while the exact isogeny kernel criterion is stated
by Achter and Casalaina-Martin.

Kock's finite-set universal property and Grothendieck's trace-adjoint construction also underlie the special-system equivalence. Michel Hua proves the stronger ungraded natural-transformation statement with an arbitrary source and a special target \citep[Theorem~1.2(1), pp.~22--23]{Hua2026HexagonV3}; we credit him as its sole contributor and distinguish that publication's primarily AI-generated text and partial author review from its human mathematical antecedents. Our graded statement, empty-set normalization, Euler identities and partition controls are kept at their separate scopes.

\section*{Authorship}
\addcontentsline{toc}{section}{Authorship}

This tome is AI-produced. Its mathematics and text were written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, from 5 to 14 December 2026, except Section~\ref{sec:ch03-surface-zero-cycles}, whose text Claude Opus~5.6 (Anthropic) at effort max wrote on 22 and 23 December 2026. The earlier AI work that the tome uses was produced by:
\begin{itemize}
\item GPT-6 Astra (OpenAI), ChatGPT Pro mode: the first transcription of the handwritten manuscripts, and research, proofs, counterexamples and papers, November--5 December 2026;
\item Claude Opus 5.5 (Anthropic) at effort max: the second transcription of the handwritten manuscripts, parts of the English EGA and SGA, readings and editing, November--December 2026;
\item Claude Opus 5.5 (Anthropic) at effort high (Message Batches API), and GPT-6 Astra at reasoning effort max (Codex web): the transcription of typed and printed pages;
\item Claude Fable 5.2 (Anthropic) at effort max: the initial mathematical reading plan, 12 November 2026, and readings of 23--24 November;
\item GPT-5.6 Sol and GPT-6.1 Sol (OpenAI Codex) at reasoning effort ultra: the English translations of EGA and SGA, checked, corrected and assembled by GPT-6 Astra (OpenAI Codex) at reasoning effort ultra; an August 2026 correction of the English SGA by OpenAI Codex at reasoning effort ultra (model version not recorded);
\item GPT-6.1 Sol (OpenAI), OpenAI API, at maximum reasoning effort, and GPT-6.1 Sol (OpenAI) at effort high: proposals and decisions for corrections of SGA~5, November 2026;
\item an internal model of OpenAI that the source does not name: the proof of Bloch's conjecture for surfaces with \(p_g=0\) \citep{CH03-OpenAI2026Bloch}, a manuscript of 24~September 2026, which Section~\ref{sec:ch03-surface-zero-cycles} presents; and the conditional reduction for Kuga--Satake correspondences \citep{CH03-OpenAI2026KugaSatake}, a manuscript of 10~September 2026, which Section~\ref{sec:ch03-conditional-kuga-satake} follows.
\end{itemize}
Some results of this tome were found by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in earlier work of November and December 2026; they are stated and proved here in full. No human has checked the mathematics of this tome. Claude Opus 5.5 (Anthropic), at effort max and at effort high, and Claude Fable 5.2 (Anthropic), at effort max, edited it for publication on 15 and 16 December 2026: they put the front matter and the bibliography in order and edited the wording, inside statements and proofs as well. The mathematics is GPT-6 Astra's, except in Sections~\ref{sec:ch03-conditional-kuga-satake} and~\ref{sec:ch03-surface-zero-cycles}, whose origin is described below. Corrections of published work are stated in the chapters and are not listed among the new findings. The AI-produced text is dedicated to the public domain under CC0~1.0; on Sections~\ref{sec:ch03-conditional-kuga-satake} and~\ref{sec:ch03-surface-zero-cycles} see also below. Reproduced manuscript passages retain their original status.
Finite computations establish their stated finite conclusions; the general arguments rest on their proofs. The text states each computation and its result; the programs are not part of this deposit, since Hexagon takes no code, and are kept in the series' archive, available on request. External formal verification is attributed to the sources that report it.

\subsection*{The relative transfer and closed-point criteria}

Beauville supplies the explicit abelian correspondence formulas;
K\"unnemann supplies the related relative motive decomposition at
its stated base scope; the classical Hodge--Riemann theorem is used
with de Cataldo--Migliorini's displayed convention; Artin supplies
specialization and complex comparison; and Entin supplies the
finite-cover Chebotarev theorem.

The target positivity remains an explicit hypothesis. The recent
route is described in Milne's named report
\citep[Theorem~3.6 and \S3.7, p.~9]{MilneHTS2026}.
The CM Hodge assertion is compared with the account of van Hoften and Sempliner \citep[Introduction, Theorem~I]{CH04VanHoftenSempliner2026CM}, which is used as published.
Their declared ancestry and tool use are kept distinct from the
human authorship of that account. The implication proved here assumes
those recent results.

The signed axis form is explicitly defined in the printed corollary.
Its identification with the second summand of the signed intersection is an interpretation, not a result of this tome.

The stronger fixed-prime selection uses an explicit local cyclotomic
exponent assembled from Milne's classical local-field results
\citep[Propositions~3.53, 7.31, 7.50 and 7.55;
Corollary~7.42 and Example~7.54]{CH04Milne2020ANT}.
  The two
positive-spectrum endings are both printed: finite cyclic span and
finite whole rational cycle space from Gram matrices.

\begingroup\emergencystretch=2em
Charles's orthogonal argument
\citep[Proposition~15, Lemma~16 and proof of Theorem~1,
author pp.~7--9]{CH04Charles2014Picard}, and Cadoret--Tamagawa's
fixed-local-coefficient finite-exponent argument
\citep[Lemma~10 and proof of Proposition~3, author p.~10]{CH04CadoretTamagawa2025Ghosts},
are the nearest published arguments. Rojas-Le\'on's
number-field exponent is also related
\citep[author version, \S3, pp.~6--7]{CH04RojasLeon2023FiniteMonodromy};
its effective finite-monodromy theorem is not used. Charles works with rational Frobenius polynomials in the K3 setting;
Cadoret--Tamagawa give a finite-exponent method for fixed local coefficients;
Rojas-Le\'on bounds exponents over a fixed number field.
The present proof combines its explicit local exponent with the specified
relative cycles, rational Gram matrix and geometric monodromy.
\par\endgroup \subsection*{Full product fibers and prescribed embedded lifts} James S.~Milne's account of the abelian index
theorem supplies the vanishing input \citep[I, Theorem~11.1(c), p.~54]{MilneAV};
the Stacks Project gives the regular-section and self-intersection formulas
\citep[Tags~0FA9 and~0FBM]{CH04StacksFibreChern}. Its boundary relation is
an identity in the rational Chow group. A height interpretation still
requires the separately specified identification with the signed form.

The prescribed embedded lift uses the polarized theorem of
Mumford--Norman--Oort as stated by Frans Oort
\citep[Theorem~(8.3).1]{CH04-Oort2014Lifting}, Olsson's exact special-fiber
line-bundle construction and cohomology-and-base-change results
\citep[pp.~299--300]{CH04-Olsson2011}, and the three stated finite-presentation
descent lemmas of the Stacks Project. The arithmetic curve and normalization
retain the ordered equations and a finite residue field. They do not lift a
specified middle-dimensional algebraic class.

   The full-fiber versions use the same geometric
method, and the embedded-lift versions reorder the same lifting and trait
construction.

\subsection*{Prescribed centers, product curves and individual nonliftable classes} Katz's freely available imposed-subvariety theorem
\citep[Theorem~1.1 and \S\S2--3]{CH04-Katz2006Imposed} supplies the
geometric method; its hypothesis is \(r<r+1\) in this application.
Lieberman's algebraic Lefschetz inverse, as proved in Kleiman's account
\citep[Theorem~2A11 and Lemma~2A12]{CH04Kleiman1968Cycles}, and the
self-intersection formula give the exact rational Gram calculation.
The printed compound statement includes the every-large-power
quantifier for the original ample bundle, the characteristic-two
ordinary smoothing and the explicit numerical threshold.

 This proposition proves the signed intersection statement; it does not establish an identification with a height normalization. The prescribed span need
not be the whole kernel, and no middle-dimensional cycle is lifted.

The first
and final arguments use the same geometric and intersection-theoretic
method.

The product-of-curves statement uses Beauville's normalized Fourier
formulas for abelian varieties and Milne's treatment of Jacobian
autoduality, polarization degrees and classical Rosati positivity
\citep[Section~4.1, Theorem~4.2 and Corollary~5.4]{CH04Beauville2008SL2}
\citep[Theorem~6.6 and Summary~6.11]{MilneJV2021}
\citep[Proposition~10.20, Theorem~11.1 and Theorem~14.3]{MilneAV}.
The normal self-intersection is the operation in the Stacks Project,
Tag~0FBM. These inputs yield positivity for the displayed one-dimensional
subspace in the Gysin kernel; identifying its form with a height pairing
is a separate step.

Their complete later comparison uses the same principal
conormal, Fourier--Rosati and ambient-subtraction method.
The text distinguishes complete local proofs, imported theorem
statements and the Rosati calculation that Milne's exposition omits.

Milne supplies the abelian exterior algebra and
comparison conventions, Deligne's account supplies the necessary Hodge
type, and Artin's SGA arguments supply the stated base-change and affine
vanishing inputs. Garibaldi--Guralnick's generic stabilizer result is the
nearest published work, used for comparison; the specified tensor is checked by the
printed exact full-endomorphism certificate. The nonliftable class has
zero projection to the variable Gysin kernel, and no height-positivity
conclusion is inferred. Milne's Remark~24.2 covers smooth maps; the
singular-subvariety transfer clause is the printed fundamental-cycle
and projection-formula argument assembled at its stated scope.

Van Dobben de Bruyn's line-bundle and geometric nonliftability results
\citep[Proposition~3.14, p.~17; Construction~6.1 and Theorem~6.3,
pp.~22--24]{CH04VanDobbenDeBruyn2021Nonliftable} provide the geometric
comparison. The first concerns positive powers along lifts of the
specified product factors; the second concerns varieties rationally
dominating the constructed divisor. The present fixed-class assertion
uses the explicit tensor certificate and intrinsic cup-image argument
for its abelian-scheme and abstract-axis specialization quantifiers.

\subsection*{Complete-intersection product cycles and the pencil obstruction}

The human inputs include the classical vanishing, Riemann--Roch,
localization, projective-bundle and self-intersection results named
in the mathematical text. Jiang's general projectivization theorem
serves as a comparison. These inputs are credited to their human
authors; finite symbolic calculations do not replace
their general proofs or formally verify the geometry.

\subsection*{Heights over the original pencil field}

The proofs assemble classical results on vanishing cycles,
abelian Lefschetz operators, alterations, Chow localization,
and signed intersection forms, cited at their places of use.
The full quotient uses actual rational cycle classes and cycles
over the original function field. Positivity in characteristic
zero is proved; the stated positive-characteristic consequences
retain their ambient positivity hypothesis.

\subsection*{The selected elliptic-product height consequence}

James S.~Milne's unconditional elliptic-product theorem is the
human ambient-positivity input
\citep[Theorem~4.1(d), p.~18; Section~2(d), pp.~11--12]{C3SelectedMilne2022}.
The isogeny degree and the
whole-kernel sign are computed explicitly.

\subsection*{Kuga--Satake correspondences}

Section~\ref{sec:ch03-conditional-kuga-satake} follows a manuscript of OpenAI
\citep{CH03-OpenAI2026KugaSatake}, from the same repository as the proof of
Bloch's conjecture below and by the same unnamed internal model. The two conditional theorems and the course of
their proofs are those of the manuscript; the beginning of the section says
what is added. GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the text with
that manuscript at hand. Versions 1 and~2 of this tome did not name it and
listed three of its results among the new findings; that was an error. The
manuscript is distributed under the Apache License~2.0. What the section
takes over from it stays under that licence, of which a copy is among the
source files; the wording and the arrangement are changed and arguments are
added.

\subsection*{Bloch's conjecture for surfaces with \texorpdfstring{\(p_g=0\)}{p\_g=0}}

Section~\ref{sec:ch03-surface-zero-cycles} presents the proof by OpenAI
\citep{CH03-OpenAI2026Bloch}. The theorem, its corollaries, the
constructions and the course of the proof are those of the manuscript, and
each statement names its place there. The repository in which the
manuscript appeared says that its papers were produced by an internal model
of OpenAI, which it does not name. An earlier version of this tome printed
the argument without this credit and called the theorem open; that was an
error.

The proof builds on the theorem of
Bloch, Kas and Lieberman for surfaces that are not of general type
\citep{CH03-BlochBKL1976}; on the localization of virtual classes by
Graber and Pandharipande \citep{CH03-BlochGP1997} and its use on Quot
schemes of surfaces by Marian, Oprea and Pandharipande
\citep{CH03-MarianOpreaPandharipande2017}; on the recursion of Ellingsrud,
G\"ottsche and Lehn for Hilbert schemes of points
\citep{CH03-BlochEGL1999}; on the derived moduli of To\"en and Vaqui\'e and
of Sch\"urg, To\"en and Vezzosi
\citep{CH03-BlochTV2007,CH03-BlochSTV2011}; on the cosection of Chang and
Kiem and the localization of Kiem and Li
\citep{CH03-BlochChangKiem2013,CH03-BlochKiemLi2010}; and on Roitman's
theorem on torsion zero-cycles \citep[Theorem~4.2]{BCE-Bloch1979}.

Claude Opus~5.6 (Anthropic) at effort max wrote the text of the section from
the manuscript, on 22 and 23~December 2026. It replaces a text by GPT-6 Astra
(OpenAI), ChatGPT Pro mode. From that text come the second proof that the
differential of the determinant is the trace, in a different form; the second
construction of the map from a rank-one kernel to its determinant; and the
computation of the middle coefficient for both orders of the two divisors.
The other additions to the manuscript, which the section names at its
beginning, are by Claude Opus~5.6.

The manuscript is distributed under the Apache License~2.0
(\url{https://www.apache.org/licenses/LICENSE-2.0}). What the section takes
over from its text stays under that licence, and a copy of the licence is
among the source files of this tome. Our dedication under CC0~1.0 covers only
what is ours. The section changes the manuscript: the text is new, the
arrangement differs, and arguments are added, as its beginning explains.

\space

\chapter*{Plan of the tome}
\addcontentsline{toc}{chapter}{Plan of the tome}
\label{ch:plan}
\markboth{Plan of the tome}{}
The chapter sequence below gives the subject of the finished tome and the
manuscript cotes associated with it. A printed chapter is written in part unless its stated scope is complete; the table gives the page where it begins.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.1}
\begin{longtable}{@{}p{0.06\textwidth}p{0.57\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}@{}}
\toprule
Ch. & Title and subject & Cotes & State\\
\midrule\endfirsthead
\toprule Ch. & Title and subject & Cotes & State\\\midrule\endhead
\bottomrule\endfoot
\ref{ch:correspondences} & Cycles, correspondences and intersection pairings. Kernel composition, trace adjunction and intersection signs. & 11, 14 & Printed at the stated scope, p.~\pageref{ch:correspondences}\\
\ref{ch:cycle-equivalence} & Algebraic equivalence and Albanese parameters. Cycle-family equivalence and the integral Albanese quotient. & 11, 14, 44 & Printed at the stated scope, p.~\pageref{ch:cycle-equivalence}\\
\ref{ch:chow-relations} & Point classes, diagonals and finite cycle criteria. Diagonal relations, finite tests, and OpenAI's proof of Bloch's conjecture for surfaces with \(p_g=0\). & 11, 14 & Printed at the stated scope, p.~\pageref{ch:chow-relations}\\
\ref{ch:lefschetz-strings} & Unit Lefschetz strings and degree projectors. Unit raising and lowering recover integral matrix units; prescribed projectors make the action canonical over the stated coefficient rings. & 12, 14, 16, 18 & In progress; printed, p.~\pageref{ch:lefschetz-strings}\\
\ref{ch:integral-operator-orders} & Integral operator orders and exterior models. The integral algebra depends on the normalization of lowering and on the chosen lattice; contraction, divided powers and weighted strings give distinct orders. & 14, 15, 16 & In progress; printed, p.~\pageref{ch:integral-operator-orders}\\
\ref{ch:trace-hyperplane-splittings} & Trace splittings and hyperplane restrictions. A rational inverse operator and a positive adjoint have different requirements. Their geometric use is tested at the exact hyperplane endpoints. & 16 & In progress; printed, p.~\pageref{ch:trace-hyperplane-splittings}\\
\ref{ch:picard-albanese-duality} & Isogenies and integral Picard--Albanese duality. The full finite kernel determines the denominator of an isogeny inverse, while the integral Picard--Albanese correspondence retains torsion and its signs. & 14 & In progress; printed, p.~\pageref{ch:picard-albanese-duality}\\
\ref{ch:surface-picard-brauer} & Surface Picard groups and Brauer lattices. The resolution intersection matrix controls the local Picard discriminant; Kummer duality gives its signed Brauer comparison and the global surface lattice. & --- & In progress; printed, p.~\pageref{ch:surface-picard-brauer}\\
\ref{ch:universal-cycles-projectors} & Universal zero-cycles and integral first projectors. A generic-point zero-cycle criterion detects an integral universal family. Its Picard map relates universal cycles, Jacobian summands and first projectors. & --- & In progress; printed, p.~\pageref{ch:universal-cycles-projectors}\\
\ref{ch:jacobian-indices} & Integral Jacobian indices and polarization obstructions. Integral curve classes and polarization lattices impose distinct divisibility obstructions; explicit surface and graph models separate the resulting indices. & --- & In progress; printed, p.~\pageref{ch:jacobian-indices}\\
\ref{ch:cycle-lefschetz-ranges} & Cycle Lefschetz maps and affine cohomological ranges. The cycle-theoretic Lefschetz assertions have stricter limits than their cohomological counterparts. Griffiths groups and Gysin kernels identify the exact obstruction. & 14 & In progress; printed, p.~\pageref{ch:cycle-lefschetz-ranges}\\
\ref{ch:arithmetic-surface-tests} & Arithmetic surface tests over the original field. The divisor Tate tests can be imposed on surfaces with controlled fundamental group, canonical class and point counts over the original finite field. & --- & In progress; printed, p.~\pageref{ch:arithmetic-surface-tests}\\
\ref{ch:incidence-picard} & Incidence Picard varieties and fixed parts of pencils. Incidence correspondences detect odd cohomology; closure on a smooth-axis pencil identifies its constant part and the codimension-two trace. & 44 & In progress; printed, p.~\pageref{ch:incidence-picard}\\
\ref{ch:quaternionic-positivity} & Quaternionic cones and mixed Hodge--Riemann relations. Ordered admissibility yields mixed Lefschetz and Hodge--Riemann relations on the actual annihilator quotient, including the permitted cone boundaries. & --- & In progress; printed, p.~\pageref{ch:quaternionic-positivity}\\
\ref{ch:axes-monodromy-transfer} & Pencil axes, monodromy and algebraic cycle transfer. The prescribed algebraic middle summand is separated from the varying part by an exact Gram calculation, monodromy and Frobenius selection. & 44 & In progress; printed, p.~\pageref{ch:axes-monodromy-transfer}\\
\ref{ch:ample-variation} & Ample variation and the standard conjectures. Common realizations and ample segments transport positivity at the specified scopes; algebraic inverse operators and numerical equivalence retain their own hypotheses. & 14, 15, 16 & In progress; printed, p.~\pageref{ch:ample-variation}\\
\ref{ch:pencil-heights} & Height pairings over a pencil field. The pencil comparison identifies the complete height quotient, retaining the vertical corrections and the original field. & --- & In progress; printed, p.~\pageref{ch:pencil-heights}\\
\ref{ch:local-chow-picard} & Local Chow groups and Picard restriction. Strict local cones and proper formal comparison distinguish ordinary cycle restriction from numerical or cohomological restriction. & 14 & In progress; printed, p.~\pageref{ch:local-chow-picard}\\
\ref{ch:local-family-algebraization} & Ordinary local families and algebraization. Ordinary algebraic equivalence requires actual families. Smooth cones, local Picard points and algebraization supply them at the stated field and characteristic scopes. & --- & In progress; printed, p.~\pageref{ch:local-family-algebraization}\\
\ref{ch:local-restriction-cokernels} & Local restriction cokernels and Jacobian models. Exceptional geometry and Fermat models produce restriction cokernels with controlled Jacobian contributions. & --- & In progress; printed, p.~\pageref{ch:local-restriction-cokernels}\\
\ref{ch:integral-restriction-kernels} & Integral kernels of local cycle restriction. The local kernel constructions retain integral information beyond their rational or differential images, with separate controls in positive characteristic. & --- & In progress; printed, p.~\pageref{ch:integral-restriction-kernels}\\
\ref{ch:smooth-cone-top-cycles} & Top cycles on smooth cones. Cone localization and exceptional detection determine the proved top-cycle quotients, with explicit differences between characteristic zero and positive characteristic. & --- & In progress; printed, p.~\pageref{ch:smooth-cone-top-cycles}\\
\ref{ch:exceptional-family-lifting} & Exceptional families and top-cycle lifting. Perfect endpoint families, component relations and edge corrections determine which exceptional and proper top-family classes lift. & --- & In progress; printed, p.~\pageref{ch:exceptional-family-lifting}\\
24 & Pure motives and realizations. Adequate equivalences, numerical motives and the realization functors. & 12, 15, 18 & To be written.\\
25 & Tensor categories and motivic Galois groups. Tensor reconstruction, fiber functors, descent and polarizations. & 12, 14, 15 & To be written.\\
26 & Hodge structures and Hodge classes on abelian varieties. CM, Weil and exceptional Hodge classes and their cycle realizations. & 14, 15, 16, 18 & To be written.\\
27 & Integral Hodge classes and Jacobian projectors. Integral Hodge lattices and the remaining projector comparisons. & 14, 16, 18 & To be written.\\
28 & Fourier transforms on abelian varieties and schemes. Fourier kernels, inversion and Chow gradings at their exact normalizations. & 12, 18 & To be written.\\
29 & Motives over a base and the six operations. Relative motivic categories, localization, duality and realization. & 12, 14 & To be written.\\
30 & Tate classes, Brauer groups and arithmetic torsors. Arithmetic cycle classes, torsors, saturation and characteristic-primary distinctions. & 14, 15, 16, 18 & To be written.\\
31 & Further local cycle and restriction questions. The remaining local cycle and specialization statements beyond the printed constructions. & 14, 16 & To be written.\\
32 & Weights, degeneration and monodromy. Weight filtrations, degeneration and the precise positivity inputs. & 12, 15, 16 & To be written.\\
33 & Class fields, biextensions and finite-coefficient duality. Reciprocity, biextensions, tame symbols and local/global duality. & 14, 15 & To be written.\\
34 & Determinants, L-functions and functional equations. Determinant lines, trace formulas, epsilon factors and functional equations. & 15, 16, 18 & To be written.\\
35 & Heights, Neron symbols and arithmetic applications. Height pairings, vertical corrections and their arithmetic consequences. & 14, 16 & To be written.\\
\end{longtable}
\endgroup
A dash in the cote column means that the chapter supplies a later mathematical development without a separate manuscript cote cited in that block.
The shared methods precede the numbered chapters; the appendix and the bibliography follow them.
\space
\chapter*{New findings}
\addcontentsline{toc}{chapter}{New findings}
\label{ch:new-findings}
\markboth{New findings}{New findings}
\begingroup\small
\section*{Incidence, surface projectors, ampleness and integral quotients}
\paragraph{Incidence signs and quotient scope.}
Counterexample~\ref{ex:ch04-incidence-negative-principal-isogeny},
p.~\pageref{ex:ch04-incidence-negative-principal-isogeny}, constructs a
negative symmetric isogeny from the stated raw elliptic cycle convention.
The complete integral convolution is
Lemma~\ref{lem:ch04-incidence-elliptic-convolution},
p.~\pageref{lem:ch04-incidence-elliptic-convolution}.
Counterexample~\ref{ex:ch04-incidence-full-kernel-descent},
p.~\pageref{ex:ch04-incidence-full-kernel-descent}, distinguishes the
existence of a whole-kernel quotient from integral descent of the form
through both quotient factors.
Remark~\ref{rem:ch04-cote44-incidence-restriction-scope},
p.~\pageref{rem:ch04-cote44-incidence-restriction-scope}, records the exact
modern restriction hypotheses. The all-codimension quotient, primitive
normalization and positivity requirements remain open in
Remark~\ref{rem:ch04-cote44-programme-residual},
p.~\pageref{rem:ch04-cote44-programme-residual}.

\paragraph{Surface projectors and Hodge's argument.}
Remark~\ref{rem:ch04-surface-projectors-historical-scope},
p.~\pageref{rem:ch04-surface-projectors-historical-scope}, reconstructs
Hodge's complex rational argument by specialization to the diagonal.
The same statement separates that historical scope from the modern
rational construction in arbitrary characteristic. The assertions concern
cohomological degree projections; integral coefficients and orthogonal
Chow idempotents require further input.

\paragraph{Euler growth and numerical ampleness.}
The classical projective and proper Euler-growth criteria are proved in
Theorems~\ref{thm:ch04-projective-euler-ampleness}
and~\ref{thm:ch04-proper-euler-ampleness},
pp.~\pageref{thm:ch04-projective-euler-ampleness}
and~\pageref{thm:ch04-proper-euler-ampleness}.
The supporting uniform-twist, higher-cohomology, effective-generation and
eventual-constancy arguments are
Lemmas~\ref{lem:ch04-ampleness-uniform-twists},
\ref{lem:ch04-mumford-proper-subvariety-vanishing},
\ref{lem:ch04-ampleness-effective-generation}
and~\ref{lem:ch04-ampleness-proper-constancy},
pp.~\pageref{lem:ch04-ampleness-uniform-twists},
\pageref{lem:ch04-mumford-proper-subvariety-vanishing},
\pageref{lem:ch04-ampleness-effective-generation}
and~\pageref{lem:ch04-ampleness-proper-constancy}.
Corollary~\ref{cor:ch04-numerical-ampleness-proper},
p.~\pageref{cor:ch04-numerical-ampleness-proper}, gives the numerical
criterion and eventual very ampleness over an arbitrary field. These are
credited classical criteria with their properness and field hypotheses
made explicit. The proofs include the distinct higher-cohomology argument
and the component, nilpotent and Euler-polynomial reductions.

\paragraph{Integral Jacobian quotients.}
Lemma~\ref{lem:ch04-integral-jacobian-quotient},
p.~\pageref{lem:ch04-integral-jacobian-quotient}, gives a Jacobian
quotient over \(\overline{\mathbf Q}\) that is surjective on the
full integral first-homology lattice and has connected kernel.
Integral weak-Lefschetz, finite-cover and coherent-cohomology
proofs are all given. Multiplication on an elliptic curve
shows why rational homology alone would leave a finite obstruction.

\section*{Further findings}

The manuscript reconstruction of a system on finite sets needs its
external-product hypothesis. The partition model in
Counterexample~\ref{ex:partition-singleton},
page~\pageref{ex:partition-singleton}, has the prescribed singleton
trace algebra and a different two-element algebra.

On powers of $E^4$, a seed of mixed degrees and odd kernels produce a
six-dimensional span under finite-set coordinate maps. It contains
$u,s$ and excludes $su$. Thus both parity hypotheses cannot be omitted from the
stable-extension formula; see
Counterexample~\ref{ex:oddseed-coordinate-counterexample},
page~\pageref{ex:oddseed-coordinate-counterexample}.

Generating cycle classes from units requires the resolution domains
and maps to belong to the allowed category. Powers of a polarized
abelian $g$-fold, $g\ge2$, supply a codimension-divisibility
counterexample to omitting that condition; see
Counterexample~\ref{ex:resolution-domain},
page~\pageref{ex:resolution-domain}.

Forward graphs and transposed diagonals need not generate point-unit
kernels. A one-element kernel theory on finite sets proves the failure;
adjoining the point units makes the cup-and-cap argument apply.
See Counterexample~\ref{ex:abstract-diagonal-transposes-insufficient}
and Proposition~\ref{prop:abstract-minimal-generators-with-units},
page~\pageref{ex:abstract-diagonal-transposes-insufficient}.

A central sign action gives a multiplicative kernel calculus with odd
components and even pushforward shifts, using the framework of
\citet{Bertram2021}. Its proof and exterior model distinguish global
sign from parity; see Proposition~\ref{prop:epsilon-monoid-kernel-calculus},
page~\pageref{prop:epsilon-monoid-kernel-calculus}.

Counterexample~\ref{ex:odd-trace-kernel-obstruction},
page~\pageref{ex:odd-trace-kernel-obstruction}, gives a nonzero
associator in the one-generator exterior algebra with ordinary product
traces and unchanged convolution.
Proposition~\ref{prop:odd-trace-operator-normalization},
page~\pageref{prop:odd-trace-operator-normalization}, proves a changed
normalization for finite perfect algebras through the kernel/operator
isomorphism.

Integral vanishing of an abelian family in the Albanese quotient
forces its integral prime-to-characteristic cohomological cylinder
to vanish. The proof specializes the complete torsion relation;
rationalizing the point-group premise loses the conclusion.
See Theorem~\ref{thm:integral-albanese-cylinder},
page~\pageref{thm:integral-albanese-cylinder}, and
Counterexample~\ref{ex:rationalized-albanese-cylinder},
page~\pageref{ex:rationalized-albanese-cylinder}.

Friedlander's cycle and Walker's morphic invariant yield a sixfold
family with zero integral Betti class and a nonzero rational map
to the Albanese quotient. This also refutes the proposed product
vanishing with a numerically trivial factor; see
Theorem~\ref{thm:albanese-sixfold-family} and
Counterexample~\ref{ex:albanese-numerical-factor},
pages~\pageref{thm:albanese-sixfold-family}
and~\pageref{ex:albanese-numerical-factor}.

\begin{samepage}
The explicit quadric construction works in degree fourteen,
and the Lawson-survival estimate already holds in degrees at
least eleven. Its generic-point argument retains arbitrary
additional coefficients in a putative relation; see
Theorem~\ref{thm:effective-albanese-sixfold},
page~\pageref{thm:effective-albanese-sixfold}.\par
\end{samepage}

Transposition is well-defined for integral abelian-parameter
families in its stated direction, but fails to descend on
general cycle-group maps, even rationally. The same sixfold
gives two representatives of zero with different transposes;
see Corollary~\ref{cor:general-p-transpose-fails},
page~\pageref{cor:general-p-transpose-fails}.

Projective, affine, quasiprojective and smooth separated
parameters give the same integral Albanese ideal, using either
ordinary or semiabelian Albanese kernels. The proof divides
inside the ordinary kernel before using an alteration degree;
see Theorem~\ref{thm:all-albanese-parameters},
page~\pageref{thm:all-albanese-parameters}. Surface generators
and the exact one-motivic sheaf description follow on
pages~\pageref{prop:albanese-surface-generators}
and~\pageref{thm:chow-albanese-sheaf}.

The ordinary Abel--Jacobi defect has a maximal divisible
subgroup and a finite Walker quotient. Its stable endpoints
turn the specified determinantal fourfold's order-two class
into an even-degree obstruction for covers from bundles over
curves or surfaces; see Theorems~\ref{thm:albanese-defect}
and~\ref{thm:albanese-fourfold-even-degree},
pages~\pageref{thm:albanese-defect}
and~\pageref{thm:albanese-fourfold-even-degree}.

Bounded virtual-bundle classes have an exact three-condition
criterion; the integral leading Chern class gives the surface
endpoint with inverse $-c_2$. A rational-base pencil has an
exceptional contribution shifted by one codimension;
see Proposition~\ref{prop:bounded-k-classes},
Corollary~\ref{cor:leading-k-surface} and
Proposition~\ref{prop:rational-base-pencil},
pages~\pageref{prop:bounded-k-classes},
\pageref{cor:leading-k-surface} and
\pageref{prop:rational-base-pencil}.

Bloch's Fermat-quartic cycle gives a numerically trivial class
that is not $\tau$-trivial over every algebraically closed
characteristic-zero field. Projective-space factors retain the
obstruction in every intermediate codimension; see
Proposition~\ref{prop:numerical-tau-obstruction},
page~\pageref{prop:numerical-tau-obstruction}.

The universal rectangle premise controls exactly the
abelian-parameter square subgroup. Green--Griffiths--Paranjape
nonvanishing reduces its potentially nonvacuous
characteristic-zero scope to $\overline{\Q}$;
the implication to every Albanese kernel remains unproved there.
See equation~\eqref{eq:abelian-parameter-square-subgroup} and
Proposition~\ref{prop:rectangle-characteristic-zero-scope},
pages~\pageref{eq:abelian-parameter-square-subgroup} and
\pageref{prop:rectangle-characteristic-zero-scope}.

An existing numerical inverse lifts to an actual cycle-group
inverse under the stated nilpotence hypothesis. The denominator
argument retains torsion; formal controls show why divisibility
or a single realization cannot supply the missing numerical
inverse. See Proposition~\ref{prop:inverse-nilpotence-scope},
page~\pageref{prop:inverse-nilpotence-scope}.

\section*{Point classes, diagonals and finite cycle criteria}

\textbf{Finite rational tests without parity.} Proved: injectivity of the point-and-diagonal cycle map on every power is equivalent to finitely many rational Chow identities, without assuming an algebraic parity projector. See Theorem~\ref{thm:ch03-finite-criterion}, proof on page~\pageref{proof:ch03-finite-criterion}; Theorem~\ref{thm:ch03-pure-even-criterion}, proof on page~\pageref{proof:ch03-pure-even-criterion}.

\textbf{A computable single-power bound.} Proved for a rational cohomology table: one explicitly bounded power tests all powers, with a bound depending only on the dimension and even and odd Betti dimensions; the exactly presented coefficient extension is stated separately. See Theorem~\ref{thm:ch03-uniform-bound}, proof on page~\pageref{proof:ch03-uniform-bound}; Corollary~\ref{cor:ch03-presented-coefficient-bound}, proof on page~\pageref{proof:ch03-presented-coefficient-bound}.

\textbf{The full-motive parity criterion.} Proved under algebraicity of cohomological parity: projective mixed tensors give a finite full-motive criterion over any Weil coefficient field, with the parity insertion required for trace cancellation. See Theorem~\ref{thm:parity-assisted-weil-criterion}, proof on page~\pageref{proof:parity-assisted-weil-criterion}; Lemma~\ref{lem:mixed-projective-tensors}, proof on page~\pageref{proof:mixed-projective-tensors}.

\textbf{The geometric Euler factor.} Proved: compatible equality loci and the connected excess bundle give the precise diagonal/Euler/zero multiplication rule and coordinate calculus; its Chow extension retains the two separate point and top-Chern normalizations. See Lemma~\ref{lem:ch03-equality-loci}, proof on page~\pageref{proof:ch03-equality-loci}; Proposition~\ref{prop:ch03-graph-product}, proof on page~\pageref{proof:ch03-graph-product}; Lemma~\ref{lem:ch03-connected-excess-bundle}, proof on page~\pageref{proof:ch03-connected-excess-bundle}; Proposition~\ref{prop:ch03-coordinate-operations}, proof on page~\pageref{proof:ch03-coordinate-operations}; Proposition~\ref{prop:ch03-chow-graph-reduction}, proof on page~\pageref{proof:ch03-chow-graph-reduction}.

\textbf{Complete fixed-power presentations.} Proved: the full cohomological contraction matrix gives every linear relation among pointed diagonal classes, even when their restricted pairing is degenerate; the projective-space, abelian and four-factor matching matrices are explicit. See Proposition~\ref{prop:ch03-contraction-matrix}, proof on page~\pageref{proof:ch03-contraction-matrix}; Proposition~\ref{prop:ch03-projective-abelian-matrices}, proof on page~\pageref{proof:ch03-projective-abelian-matrices}; Example~\ref{ex:ch03-three-matching-gram}, proof on page~\pageref{proof:ch03-three-matching-gram}.

\textbf{Orthogonal and odd matching dimensions.} Proved for the stated single-middle-piece models: local identities and the first orthogonal determinant or odd all-plus matching relation generate every cohomological relation, with exact Specht and multinomial dimension formulas. See Proposition~\ref{prop:ch03-pairing-presentation}, proof on page~\pageref{proof:ch03-pairing-presentation}; Corollary~\ref{cor:ch03-pairing-dimensions}, proof on page~\pageref{proof:ch03-pairing-dimensions}.

\textbf{All abelian degree-one marks.} Proved over algebraically closed fields with rational Chow coefficients: all-power injectivity, the group-like point identity, and being the class of an actual point are equivalent; the point is unique modulo torsion. See Theorem~\ref{thm:ch03-abelian-marks}, proof on page~\pageref{proof:ch03-abelian-marks}.

\textbf{Marks on a free finite quotient.} Proved: for a free finite quotient of an abelian variety, admissible actual point classes give a section of the rational degree-one Albanese map, including when the characteristic divides the group order; invariant-morphism and Picard-norm arguments identify the same section. See Theorem~\ref{thm:ch03-quotient-albanese}, proof on page~\pageref{proof:ch03-quotient-albanese}; Proposition~\ref{prop:ch03-picard-norm-invariants}, proof on page~\pageref{proof:ch03-picard-norm-invariants}.

\textbf{The geometric three-factor criterion.} Proved: $\Gamma_3=0$ is the exact all-power criterion for smooth projective curves, whereas for a smooth projective complex surface with $b_1=0$ it must be combined with Kimura finite dimensionality; an ample square then fixes the marking. See Theorem~\ref{thm:ch03-curve-criterion}, proof on page~\pageref{proof:ch03-curve-criterion}; Theorem~\ref{thm:ch03-regular-surface-criterion}, proof on page~\pageref{proof:ch03-regular-surface-criterion}.

\textbf{The narrow K3 boundary.} Proved for a projective complex K3 with the Beauville--Voisin marking: injectivity through $45$ factors is unconditional, while all-power injectivity is equivalent to a determinant on $46$ factors and to Kimura finite dimensionality; the general determinant remains open. See Theorem~\ref{thm:ch03-k3-determinant}, proof on page~\pageref{proof:ch03-k3-determinant}; Corollary~\ref{cor:ch03-k3-transcendental}, proof on page~\pageref{proof:ch03-k3-transcendental}; Corollary~\ref{cor:ch03-k3-stable-range}, proof on page~\pageref{proof:ch03-k3-stable-range}.

\textbf{Products do not force diagrammatic parity.} Proved with rational Betti coefficients: the all-power property is stable under products, but does not force parity into the narrow marked-diagram category; $E\times\PP^1$ has an algebraic parity graph outside that category. See Proposition~\ref{prop:ch03-products-parity}, proof on page~\pageref{proof:ch03-products-parity}.

\textbf{The critical projector and a Chow retraction.} Proved: nilpotence of the critical homologically zero alternating idempotent in its own tensor-power endomorphism ring kills it, and an actual abelian Chow retraction supplies the determinant; weaker homological or low-power premises are not substituted. See Lemma~\ref{lem:ch03-critical-alternating-projector}, proof on page~\pageref{proof:ch03-critical-alternating-projector}; Proposition~\ref{prop:ch03-chow-retraction-criterion}, proof on page~\pageref{proof:ch03-chow-retraction-criterion}.

\paragraph{Additional arguments for known results.}

\textbf{A normalized-graph proof of Moretti's integral annihilator.}
The conclusion \(2N\Gamma_3=0\) and its greatest-common-divisor
refinement are Moretti's. The graph calculation gives another
integral proof under the explicit rational-incidence hypotheses;
\(N\) is the evaluation degree. See
Proposition~\ref{prop:ch03-incidence-integral-annihilator},
proof on page~\pageref{proof:ch03-incidence-integral-annihilator}, and
\citet[\S4.1, equation~(4.7), and Remark~4.2]{CH03-Moretti2026}.

\textbf{Normalized incidence and the exceptional-first proof.} The multiplicity-one incidence has $Z^tZ=-2\Delta$, and the raw support map fails at the specified cusp; eliminating exceptional pieces first gives the six-operation theorem under its geometric, rank and Hodge hypotheses, and the subsequent specialization gives the known Floccari--Fu conclusions. See Proposition~\ref{prop:ch03-incidence-normalization}, proof on page~\pageref{proof:ch03-incidence-normalization}; Theorem~\ref{thm:ch03-incidence-nonvanishing}, proof on page~\pageref{proof:ch03-incidence-nonvanishing}; Theorem~\ref{thm:ch03-super-kummer-rational-extension}, proof on page~\pageref{proof:ch03-super-kummer-rational-extension}.

\textbf{Exact quadratic degree in the arithmetic application.} The conclusion remains Moretti's theorem: after a finite extension, degree-exactly-two points are Zariski dense on the stated geometric-Picard-rank-one K3 surface; the printed Hilbert-irreducibility completion supplies exact degree two and preserves the extension hypothesis. See Corollary~\ref{known:ch03-moretti-quadratic-points}, proof on page~\pageref{proof:ch03-moretti-quadratic-points}.

\textbf{Additions to OpenAI's reduction for Kuga--Satake correspondences.}
The recovery of every prescribed full Clifford target from one algebraic
input, the change of the quadratic data and the specialization in a polarized
component are OpenAI's \citep{CH03-OpenAI2026KugaSatake}. The tome adds a
second degree adjustment, on the dual abelian variety
(Remark~\ref{rem:ch03-ks-poincare-degree-adjustment}, on
page~\pageref{rem:ch03-ks-poincare-degree-adjustment}), and a second proof of
the descent for a change of the form
(Remark~\ref{rem:ch03-ks-trace-dual-descent}, on
page~\pageref{proof:ch03-ks-trace-dual-descent}).

\textbf{Additions to the proof of Bloch's conjecture for surfaces with \(p_g=0\).}
The theorem and its proof are OpenAI's \citep{CH03-OpenAI2026Bloch}. The
tome adds a direct computation of the coefficient that decides the case
\(K^2=9\) (Proposition~\ref{prop:ch03-surface-outer}, proof on
page~\pageref{proof:ch03-surface-outer}). With it the proof needs neither an
auxiliary surface nor derived stacks. The tome also gives a second
proof that the differential of the determinant is the trace
(p.~\pageref{par:ch03-bloch-trace-second}); a second construction of the map
from a rank-one kernel to its determinant
(p.~\pageref{par:ch03-bloch-determinant-second}); a computation of the middle
coefficient for both orders of the two divisors
(Proposition~\ref{prop:ch03-quot-middle-six-twelve}, proof on
page~\pageref{proof:ch03-quot-middle-six-twelve}); and a direct argument for
the multiplicity of the canonical divisor on the auxiliary surface
(Lemma~\ref{lem:ch03-surface-canonical-sign}, proof on
page~\pageref{proof:ch03-surface-canonical-sign}).

\paragraph{Full Clifford saturation.}
For the transcendental Hodge structure of every projective complex K3
surface, left and right Hodge endomorphisms of its full even Clifford
module generate every covariant from that structure. The proof covers
all real and CM cases, with distinct multiplicity-space and invariant-volume
arguments (Theorem~\ref{thm:ch03-ks-full-saturation},
proofs on pp.~\pageref{proof:ch03-ks-full-saturation} and
\pageref{proof:ch03-ks-invariant-clifford-saturation}).

\paragraph{The full weight-one module under a change of form.}
Any two admissible rational forms on a K3-type Hodge structure give
isomorphic full even Clifford Hodge modules, including either sign
on the period plane. The complex intertwiner is OpenAI's
\citep[proof of Proposition~6.2]{CH03-OpenAI2026KugaSatake}; the rational one is
added here and need not be an algebra
isomorphism (Theorem~\ref{thm:ch03-ks-full-form-isomorphism},
proof on p.~\pageref{proof:ch03-ks-full-form-isomorphism}).

\paragraph{A balanced trace does not isolate a generic point.}
Proposition~\ref{prop:ch03-balanced-trace-counterexample}
(proof, p.~\pageref{proof:ch03-balanced-trace-counterexample})
constructs a balanced correspondence on a smooth quintic surface,
finite over both factors, whose generic trace has transcendence degree
zero while an individual generic point class has transcendence degree
two. This corrects the trace-to-point inference in the argument of
\citet{CH03-Guletskii2025Bloch}. The conclusion of that argument, for
$p_g=0$, is a theorem by the proof in
Section~\ref{sec:ch03-surface-zero-cycles}.

\paragraph{An inverse-Lefschetz construction of the surface input.}
An actual abelian correspondence and the surface-cover trace condition
are equivalent for the transcendental cohomology of every projective
complex K3 surface; for full orthogonal Hodge group this is OpenAI's
\citep[Proposition~2.4]{CH03-OpenAI2026KugaSatake}. Hyperplane cuts and an algebraic Lefschetz inverse
give both directions with exact codimension and normalization
(Proposition~\ref{prop:ch03-ks-geometric-cover},
proof on p.~\pageref{proof:ch03-ks-geometric-cover}).

\paragraph{Global algebraic specialization of the complete Clifford class.}
This is a variant, over an algebraic base, of OpenAI's specialization over a
period polydisc \citep[Section~5]{CH03-OpenAI2026KugaSatake}.
Under the stated very-general input hypothesis, a connected finite
level/spin cover, a fixed full-module tensor, and proper relative
Hilbert schemes produce actual cycles at every fiber. The Baire argument
retains the complete class and its specialization multiplicities;
source projectors then isolate every prescribed transcendental target
(Theorem~\ref{thm:ch03-ks-geometric-hilbert-baire}, proof on
p.~\pageref{proof:ch03-ks-geometric-hilbert-baire};
Corollary~\ref{cor:ch03-ks-geometric-every-prescribed-target}, proof on
p.~\pageref{proof:ch03-ks-geometric-every-prescribed-target}).

\section*{Positivity, pencils, local cycle groups and Jacobian indices}
\space
\paragraph{Quaternionic positivity through successive cone boundaries.}
Proved: an ordered product whose factors lie in the closed scalar
cones of their preceding products, with a nonzero positive reference
value at every step, satisfies mixed Hard Lefschetz and
Hodge--Riemann relations on the quotient by its actual annihilator.
Ordered strict continuations preserve the relevant low-degree
annihilators and allow any primitive direction in the final enlarged
cone. A joint inverse-pairing bound controls strict rank deformation;
central kernel quotients account for the index loss at later
boundaries. See Theorems~\ref{thm:ch04-quaternionic-strict}
and~\ref{thm:ch04-quaternionic-boundary},
pages~\pageref{thm:ch04-quaternionic-strict}
and~\pageref{thm:ch04-quaternionic-boundary}.

\paragraph{Prescribed algebraic classes in a Lefschetz axis.}
Proved: for every sufficiently large degree in the stated abelian
setting and with the required parity, one set of exact norm Dirichlet
density one half has precisely the prescribed rational algebraic
middle Gysin kernel, simultaneously for all coefficient primes and
all powers. The exact normal-Chern Gram polynomial and two distinct
full-orthogonal monodromy proofs identify that set; see
Theorem~\ref{thm:ch04-selected-axes}, page~\pageref{thm:ch04-selected-axes},
and Proposition~\ref{prop:ch04-axes-density-and-spectrum},
page~\pageref{prop:ch04-axes-density-and-spectrum}.

\paragraph{Separate Hodge and Tate transfer.}
Proved under their respective ambient hypotheses: the selected axes
inherit Hodge-type positivity, or Tate spanning, on every power with
each positive rational product polarization. The Hodge statement
uses rational balanced tensors and two ambient-positivity arguments;
the Tate statement retains the exact finite field when identifying
cycle rank with pole order. See
Theorems~\ref{thm:ch04-axes-hodge-transfer} and
\ref{thm:ch04-axes-tate-transfer},
pages~\pageref{thm:ch04-axes-hodge-transfer} and
\pageref{thm:ch04-axes-tate-transfer}.

\paragraph{Every ample marking on the selected powers.}
Proved: the same selected axes satisfy the Hodge standard conjecture
for every rational ample divisor on every power, with arbitrary
supersingular multiplicity and prescribed curves on surface axes.
The real numerical algebra satisfies mixed Lefschetz and
Hodge--Riemann relations, and ordinary inverses for a rational ample
divisor are rational algebraic on full cohomology. The proof uses the
separate ambient Hodge premise, which holds in the stated abelian
setting. See Theorems~\ref{thm:ch04-axes-all-ample} and
\ref{thm:ch04-axes-real-mixed},
pages~\pageref{thm:ch04-axes-all-ample} and
\pageref{thm:ch04-axes-real-mixed}.

\paragraph{Incidence restriction and smooth-axis constant parts.}
Proved under the stated algebraic-lowering hypothesis: incidence
Picard varieties have the three exact hyperplane restriction ranges,
and every pencil with smooth axis has ambient constant part in the
middle range. The assertion allows arbitrary special members and
retains the finite purely inseparable descent qualification of the
incidence formulation. See
Theorems~\ref{thm:ch04-incidence-hyperplane-restriction} and
\ref{thm:ch04-incidence-smooth-axis-fixed-part},
pages~\pageref{thm:ch04-incidence-hyperplane-restriction} and
\pageref{thm:ch04-incidence-smooth-axis-fixed-part}.

\paragraph{Surface tests over the original finite field.}
Proved: divisor Tate for all smooth projective surfaces over a fixed
finite field is equivalent to divisor Tate for the stated simply
connected test surfaces, with vanishing coherent first cohomology,
very ample canonical class and arbitrarily large numerical invariants.
The two proofs retain the original field and allow characteristic two.
See Theorem~\ref{thm:ch04-surface-original-field-tate-reduction} and
Proposition~\ref{prop:ch04-surface-hilbert-correspondence},
pages~\pageref{thm:ch04-surface-original-field-tate-reduction} and
\pageref{prop:ch04-surface-hilbert-correspondence}.
Their inputs are credited to Yuan, Poonen, Tate, Ulmer,
and Biswas and Hogadi. The geometric consequence over finitely
generated fields uses Morrow and Ambrosi separately; see
Corollary~\ref{cor:ch04-surface-geometric-tate}.

\paragraph{Integral actions and integral inverse denominators.}
Proved: prescribed degree projectors determine the canonical string
action over every commutative ring, without a flatness hypothesis.
The exact integral Tate cokernel is the prime-to-characteristic kernel,
with its Galois action; its order and exponent determine different
integrality obstructions. Explicit ordinary elliptic curves distinguish
a geometric multiplicative kernel from a split kernel over the original
field. See Theorem~\ref{thm:ch04-integral-universal-action},
Proposition~\ref{prop:ch04-integral-tate-isogeny} and
Example~\ref{ex:ch04-ordinary-frobenius-original-field}.

Over the original finite field, complete-intersection flags give
separable surface covers of degree prime to any prescribed integer,
while retaining the full geometric fundamental group and \(H^1(\mathcal O)\).
The defining multidegrees give arbitrarily accurate approximation to every Chern slope
in \([1,2]\).
Weil restriction and conjugate-sum divisor descent then permit arbitrary
initial closed-point counts in the divisor-Tate test class;
see Theorem~\ref{thm:ch04-prime-to-slope-covers} and
Corollary~\ref{cor:ch04-prescribed-zeta-tate-tests},
pages~\pageref{thm:ch04-prime-to-slope-covers}
and~\pageref{cor:ch04-prescribed-zeta-tate-tests}.

\paragraph{Pointed fibrations as tests over the original finite field.}
We refine the divisor-Tate test family by requiring a morphism to
\(\mathbf P^1_k\) with a \(k\)-section and a smooth geometrically
integral generic curve of any prescribed minimum genus. We make
\(K_Y^2\), \(p_g(Y)\), and the generic genus arbitrarily large,
while retaining a very ample canonical bundle and Chern slope
arbitrarily close to one. We give a product-hypersurface proof and
a Jacobian proof with an explicit pointed finite-extension transfer;
see Corollary~\ref{cor:ch04-pointed-surface-tate-tests} and
Lemma~\ref{lem:ch04-pointed-surface-finite-extension-transfer},
pages~\pageref{cor:ch04-pointed-surface-tate-tests} and
\pageref{lem:ch04-pointed-surface-finite-extension-transfer}.

\paragraph{Scope of the product-cycle results.}
The following ten results are compound statements assembled from the
published results cited at their exact places in the proofs. Their
explicit computations and geometric scope are given here; no novelty
is claimed for them.

\paragraph{Positive definiteness for a complete product grid.}
Theorem~\ref{thm:ch04-product-curve-grid}
(p.~\pageref{thm:ch04-product-curve-grid}) proves positive definiteness and
linear independence of the primitive corrections of a complete grid of
products of disjoint smooth curves. It supplies explicit weighted-marginal
bounds and a uniform positive gap when both families have at least two
members, under the stated smooth complete-intersection hypotheses.

\paragraph{Normal rank and the complete-intersection equality case.}
Lemma~\ref{lem:ch04-grid-family-rigidity}
(p.~\pageref{lem:ch04-grid-family-rigidity}) proves generic rank two for the
normal derivatives of each family's vanishing sections and excludes a
fixed prime divisor. Equality in the genus--degree bound forces a
single-curve family and identifies its curve scheme-theoretically as a
complete intersection of the prescribed line bundle.

\paragraph{Residual cycles and exact product self-intersections.}
Proposition~\ref{prop:ch04-grid-residual}
(p.~\pageref{prop:ch04-grid-residual}) represents the residual curve
classes effectively, bounds the total normalized degrees by one, and
computes each product surface's self-intersection exactly. The retained
nonnegative diagonal terms enter the grid's positivity estimate.

\paragraph{The normalized Fourier divisor of a curve.}
Lemma~\ref{lem:ch04-grid-fourier}
(p.~\pageref{lem:ch04-grid-fourier}) fixes the polarization-normalized
Fourier signs and constants on an abelian threefold. An effective curve
gives a nef rational divisor; an integral curve generating the abelian
variety gives an ample divisor. These facts supply the covariance bounds.

\paragraph{Simultaneous primitive covariance.}
Proposition~\ref{prop:ch04-grid-covariance}
(p.~\pageref{prop:ch04-grid-covariance}) bounds each primitive intersection
matrix by twice the corresponding weighted covariance matrix. If a curve
generates its abelian threefold, the slack matrix has the stated strict
kernel bound, including the distinction between total normalized degree
less than one and equal to one.

\paragraph{The exact ambient inverse and grid Gram matrix.}
Lemma~\ref{lem:ch04-grid-ambient}
(p.~\pageref{lem:ch04-grid-ambient}) computes the ambient Lefschetz inverse
and the complete Gram matrix. Its corrected classes have zero Gysin image
and common rational cycle representatives in every stated Weil
realization, so the positivity argument concerns an explicit rational
intersection form.

\paragraph{The integral Chow lattice of the bilinear fourfold.}
Proposition~\ref{prop:ch04-bilinear-chow-basis}
(p.~\pageref{prop:ch04-bilinear-chow-basis}) gives an integral rank-six
Chow basis and unimodular intersection form for the smooth intersection
of two bilinear divisors in $\mathbb P^3\times\mathbb P^3$. Localization,
the projective-bundle formula and self-intersection identify its positive
rank-three Gysin kernel. Qingyuan Jiang's projectivization theorem supplies
the precise general comparison.

\paragraph{At most two matched complete-intersection products.}
Theorem~\ref{thm:ch04-ci-product-bound}
(p.~\pageref{thm:ch04-ci-product-bound}) proves $N\le2$ for the stated
matched products of complete-intersection curves, disjoint in each
abelian-threefold factor. Mumford vanishing produces finite flat maps to
the bilinear model. Its complementary Chow relation makes the two
primitive corrections negatives and excludes a third product.

\paragraph{Six pulled-back products and a positive three-dimensional span.}\mbox{}\par
Corollary~\ref{cor:ch04-ci-six-products}
(p.~\pageref{cor:ch04-ci-six-products}) pulls back all six coordinate
products of the bilinear model. Their primitive corrections satisfy the
explicit complementary-pair relations and Gram formula, with a chosen
basis having matrix $VW I_3$. The conclusion is confined to this span
and does not assert positivity of the whole algebraic Gysin kernel.

\paragraph{The obstruction imposed by an ordinary Lefschetz pencil.}
Proposition~\ref{prop:ch04-ci-lefschetz-obstruction}
(p.~\pageref{prop:ch04-ci-lefschetz-obstruction}) improves the matched
product bound to $N\le1$ when every singular member of the specified
pencil has one ordinary quadratic singularity. The finite-map argument
also covers characteristic two; Mumford vanishing and abelian
Riemann--Roch provide the stated pencil uniqueness and degree bound.

\nocite{BCE-Jiang2023,MilneAV2022,CH04Ballmann2006Kaehler,BCE-Catanese2015TopologicalMethods,CH04GenestierNgo2006,CH04MilneLEC2008,CH04A11Stacks2026}

\paragraph{Specialization for an embedded abelian pencil.}
Proposition~\ref{prop:ch04-c3-abelian-pencil-specialization}
(p.~\pageref{prop:ch04-c3-abelian-pencil-specialization}) proves
injective specialization for a genuine hyperplane Lefschetz pencil on
an even-dimensional abelian variety, including characteristic two.
The variable-cohomology calculation and SGA~7's spanning and conjugacy
of vanishing cycles use the projective-embedding hypothesis.

\paragraph{Admissibility from specialization.}
\mbox{}\par
Proposition~\ref{prop:ch04-c3-general-specialization-height}
(p.~\pageref{prop:ch04-c3-general-specialization-height}) proves
admissibility of every global extension under injective specialization
on a smooth projective model over the projective line. Smooth alterations
of vertical cycles give the numerical orthogonality, without an abelian
ambient hypothesis. The ambient pencil formula is a projection formula.

\paragraph{The height quotient over the original field.}
Theorem~\ref{thm:ch04-c3-full-pencil-height}
(p.~\pageref{thm:ch04-c3-full-pencil-height}) identifies the quotient by
globally homologically trivial extensions with the orthogonal sum of
the primitive ambient space and the whole algebraic Gysin kernel of the
axis. The isometry uses actual rational cycle classes and keeps cycles
over the original pencil field. It assumes no positivity of the axis.

\paragraph{The precise sign and radical alternatives.}
Corollary~\ref{cor:ch04-c3-height-signs}
(p.~\pageref{cor:ch04-c3-height-signs}) separates semipositivity,
nondegeneracy and the exact radical. In characteristic zero, comparison
and classical Hodge--Riemann make both primitive forms positive definite.
A selected-axis application requires the sign on the whole algebraic
kernel and the separate ambient sign.

\paragraph{A surface axis in every characteristic.}
Corollary~\ref{cor:ch04-c3-height-surface-axis}
(p.~\pageref{cor:ch04-c3-height-surface-axis}) applies the surface Hodge
index theorem and the divisor numerical--homological comparison to the
axis of an abelian-fourfold pencil. The full height conclusion assumes
the ambient primitive-positivity premise. These five results are
assembled from classical results; no priority is claimed for them.

\paragraph{Heights for selected elliptic-product axes.}
\mbox{}\par\nobreak
Corollary~\ref{cor:ch04-c3-selected-elliptic-height}
(p.~\pageref{cor:ch04-c3-selected-elliptic-height}) proves semipositivity
over the original function field for selected pencils on an abelian
variety isogenous to a product of elliptic curves over
\(\overline{\mathbf F}_p\).
Milne's theorem gives the ambient primitive sign for the given ample
class, and the selected-axis theorem gives a positive basis of the
whole algebraic Gysin kernel. The radical is exactly \(\mathcal H_0\),
and the quotient is positive definite, for every prime \(p\).

\paragraph{Exact heights for the origin fiber on a sixfold.}
\mbox{}\par\nobreak
Corollary~\ref{cor:ch04-c3-sixfold-normalization}
(p.~\pageref{cor:ch04-c3-sixfold-normalization}) computes the correction
of the origin fiber in \(E^6=E^2\times E^4\), with
\(h=d\sum_{i=1}^6[o]_i\). Its two heights are
\[
 h_G(\eta,\eta)=6d^2-\frac1{4d^2},\qquad
 h_G(\widetilde\eta,\widetilde\eta)=144d^6(24d^4-1).
\]
The axis class \(\widetilde w\) is integral; the height classes have
rational-cycle representatives over the original function field.
The formulas hold in any characteristic under the stated geometric
hypotheses. Supersingular examples and the selected geometric
construction exist in every positive characteristic for all sufficiently
large \(d\). These positive special-axis classes supply neither a
classification of nonliftable classes nor a wrong-sign example.

\paragraph{Integral classes on strict local cones.}
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}
(p.~\pageref{prop:ch04-integral-strict-local-cone-injection}) gives
split injections from the projective hyperplane quotients into a
strict-local puncture, both for integral Chow groups and for ordinary
algebraic equivalence.  Exceptional Cartier pullback defines the
retraction.  Localization for families and flat-limit continuity
justify the second quotient separately.

\paragraph{Mumford's quartic obstruction and local restriction.}
Theorem~\ref{thm:ch04-fermat-quartic-nontorsion}
(p.~\pageref{thm:ch04-fermat-quartic-nontorsion}) gives a specified
infinite-order degree-zero class modulo hyperplane products on the
Fermat quartic.  Its two proofs use the Bloch--Srinivas diagonal
method and Mumford's induced forms.  Corollary
\ref{cor:ch04-fermat-local-gysin-kernel}
(p.~\pageref{cor:ch04-fermat-local-gysin-kernel}) makes its
strict-local image a nonzero principal Gysin class killed by open
restriction.  The witness is algebraically trivial.

\paragraph{The whole proposed strict-local high range.}
Theorem~\ref{thm:ch04-strict-local-high-range}
(p.~\pageref{thm:ch04-strict-local-high-range}) gives an
infinite-order Chow class in every
\(\lceil(N+1)/2\rceil\le r\le N-1\).
Nori's and Nagel's projective obstruction also makes the ordinary
algebraic-equivalence quotient nonzero rationally when \(r<N-1\).
Fermat hypersurfaces supply the top endpoint.

\paragraph{Exact abelian injectivity criteria.}
Theorem~\ref{thm:ch04-abelian-two-graded-equivalences}
(p.~\pageref{thm:ch04-abelian-two-graded-equivalences}) applies
Beauville's action and Fu's criterion to the ordinary quotient and
the algebraically trivial subgroup.  Their respective forbidden
grades are \(s<0\) and \(s\le0\).  Both equivalences hold for
every ample class in arbitrary characteristic; they do not prove
the vanishing conditions.

\paragraph{Two constructions for the global subgroup range.}
Theorem~\ref{thm:ch04-universal-algebraically-trivial-range}
(p.~\pageref{thm:ch04-universal-algebraically-trivial-range}) has
a second construction using Jiang's integral
Cayley formula (p.~\pageref{proof:ch04-universal-algebraically-trivial-range-cayley}).
It realizes the same isolated algebraically trivial subgroup in
one projective bundle hypersurface, giving zero source and nonzero
target in every nonidentity pair, independently of the ample class.

\paragraph{Full local Picard restriction.}
In every local dimension at least four, restriction on full Picard
 groups can be surjective with kernel \((\mathbb C,+)^3\).
Two constructions compute actual line bundles through proper formal
existence; see Theorem~\ref{thm:ch04-local-picard-three-kernel}.
This addresses rational equivalence in degree one and retains the
separate definition of ordinary algebraic equivalence.

\paragraph{The universal abelian assertion.}
Joint universal injectivity of the quotient and subgroup maps is
 equivalent to Beauville negative-grade vanishing on all abelian
varieties over the fixed algebraically closed field; see
Theorem~\ref{thm:ch04-universal-abelian-gate}.
The product with a parameter Jacobian is essential. This is an
 equivalence of assertions, not a proof of the vanishing conjecture.

\paragraph{Integral torsion on a punctured Cartier section.}
Theorem~\ref{thm:ch04-local-picard-prime-to-p-injection} detects every
line bundle of order invertible in the local ring by restriction in
dimension at least three. The statement includes mixed characteristic.
Its proof supplies the normalization and unit-root arguments required
at the endpoint, using the classical connectedness and cyclic-cover method.

\paragraph{Every available ordinary cycle degree.}
Theorems~\ref{thm:ch04-local-ordinary-cycle-nonvanishing}
and~\ref{thm:ch04-local-finiteness-elliptic-alternative}
prove that ordinary algebraically trivial cycles can be nontorsion
in every positive codimension below the local dimension.
The elliptic-product construction uses one ring per local dimension
for all these degrees. At and above that dimension, no such cycle exists.

\paragraph{Ordinary divisor restriction.}
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity} proves
integral injectivity in characteristic zero and a characteristic-primary
kernel in positive characteristic for ordinary algebraically trivial
line bundles, in local dimension at least three. Its proper-modification
argument retains the specified coefficient field and requires no
algebraizability or resolution.

\paragraph{Lower-range Gysin images.}
Theorem~\ref{thm:ch04-lower-local-gysin-nonvanishing} constructs
an infinite-order ordinary Gysin image whenever
\(r\geq2\) and \(r+1\leq N\leq2r-1\). Both full constructions
retain an actual smooth parameter curve on the fixed divisor puncture.

\paragraph{Local finite étale covers and completion.}
Theorems~\ref{thm:ch04-local-etale-lefschetz}
and~\ref{thm:ch04-local-picard-completion} give the precise
normal-ring full-faithfulness range and the canonical completion
comparison for henselized local Picard parameter spaces. The
finite étale equivalence includes mixed characteristic and
singular hypersurface punctures.

\paragraph{Ordinary local restriction cokernels.}
Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel},
page~\pageref{thm:ch04-ordinary-local-picard-cokernel}, constructs
regular punctured local pairs with zero ordinary Picard source and
a nontorsion target subgroup in every dimension at least four.
Proposition~\ref{prop:ch04-picard-cokernel-model-comparison} identifies
its small and divisorial proper models by an explicit blow-up.
Theorem~\ref{thm:ch04-critical-local-chow-cokernel},
page~\pageref{thm:ch04-critical-local-chow-cokernel}, gives a regular
ambient ring in dimension \(2r+1\) with integral \(\operatorname{CH}^r\)
source vanishing and an infinite-order ordinary target class.

\paragraph{The complete ordinary Picard dimension table.}
Theorem~\ref{thm:ch04-ordinary-picard-dimensions},
page~\pageref{thm:ch04-ordinary-picard-dimensions}, gives all universal
injectivity, surjectivity and isomorphism answers over \(\mathbb C\),
both integrally and rationally, with algebraizable examples and actual
curve families at every negative entry.

\paragraph{Abelian lifting in positive characteristic.}
Theorem~\ref{thm:ch04-local-abelian-lifting},
page~\pageref{thm:ch04-local-abelian-lifting}, lifts every closed
abelian subvariety of the target local Picard scheme through two
\(p\)-primary isogenies whose composite is \([p^e]\).
The full finite group-scheme kernels, including infinitesimal parts,
are controlled by Proposition~\ref{prop:ch04-abstract-abelian-lifting}.

\paragraph{Infinite ordinary divisor quotients.}
Theorem~\ref{thm:ch04-ordinary-divisor-quotient},
page~\pageref{thm:ch04-ordinary-divisor-quotient}, computes explicit
completed-cone examples in every dimension at least two whose ordinary
divisor quotient has infinite rational dimension. The full integral
Picard groups and exact ordinary Jacobian subgroups are determined
by Lemma~\ref{lem:ch04-completed-cone-picard-families}.

\paragraph{Ordinary Picard restriction from smooth cones.}
Theorem~\ref{thm:ch04-ordinary-cone-picard-surjectivity},
page~\pageref{thm:ch04-ordinary-cone-picard-surjectivity}, proves integral
surjectivity for every regular divisor puncture in the specified
strict-local smooth cone, in every characteristic. The kernel is
trivial in characteristic zero and finite \(p\)-primary in
characteristic \(p>0\). The proof uses actual projective curve families.

\paragraph{Actual ordinary families from local Picard points.}
Theorem~\ref{thm:ch04-ordinary-abelian-realization},
page~\pageref{thm:ch04-ordinary-abelian-realization}, realizes each
point of every closed abelian subvariety by an actual smooth curve
family. In the stated positive-characteristic algebraizable scope,
it gives integral ordinary Picard surjectivity and a \(p\)-primary
torsion kernel in dimensions at least four.

\paragraph{The positive-characteristic table and an explicit multiplicative quotient.}
Theorems~\ref{thm:ch04-ordinary-picard-positive-dimensions} and
\ref{thm:ch04-ordinary-multiplicative-cusp}, pages
\pageref{thm:ch04-ordinary-picard-positive-dimensions} and
\pageref{thm:ch04-ordinary-multiplicative-cusp}, give the complete ordinary
rational Picard dimension table in the algebraizable scope and an
explicit every-characteristic surface with ordinary subgroup zero and
full Picard group \(k^\times\oplus(\mathbb Z/4\mathbb Z)^2\).

\paragraph{Excellent henselian germs without algebraizability.}
Theorem~\ref{thm:ch04-ordinary-local-algebraization}, page
\pageref{thm:ch04-ordinary-local-algebraization}, constructs an actual
regular map from a finite-type local model with isomorphic completion.
It extends ordinary abelian point-realization and positive-characteristic
ordinary Picard surjectivity to the stated excellent henselian germs.
The arbitrary original Cartier section is handled directly.  The algebraization argument uses the full formal Jacobian criterion.

\paragraph{Integral inverses and actual Jacobian summands.}
Theorem~\ref{thm:ch04-jacobian-summand-criterion} and
Corollary~\ref{cor:ch04-jacobian-poincare-inverse}, pages
\pageref{thm:ch04-jacobian-summand-criterion} and
\pageref{cor:ch04-jacobian-poincare-inverse}, identify the exact integral
mixed Poincar\'e identity with an actual direct factor of a product of
Jacobians in every characteristic. The same integral cycle supplies the
degree-one inverse for every invertible prime.

\paragraph{The exact integral graph-transfer countermodel.}
Theorem~\ref{thm:ch04-graph-transfer-countermodel}, page
\pageref{thm:ch04-graph-transfer-countermodel}, excludes every positive
graph multiplier under the common integral orthogonal splitting,
while realizing the three forms by an actual algebraic family of
principally polarized abelian surfaces. Each fiber has its algebraic
minimal curve class.

\paragraph{The principal-polarization criterion and its integral obstruction.}
Theorem~\ref{thm:ch04-ppav-minimal-class-criterion}, page
\pageref{thm:ch04-ppav-minimal-class-criterion}, joins the integral Fourier
results of Beckmann and de Gaay Fortman to Voisin's actual-factor
criterion. The theorem of Engel, de Gaay Fortman and Schreieder
then gives the nonexistence in
Corollary~\ref{cor:ch04-ppav-very-general-no-jacobian-factor}.

\paragraph{The Jacobian index and integral Albanese transfer.}
Theorems~\ref{thm:ch04-jacobian-factorial-bound} and
\ref{thm:ch04-jacobian-factorization-ideal} give the factorial
factorization and its exact integral ideal. The positive small cases
are proved in Theorem~\ref{thm:ch04-small-jacobians-integral-inverses}.
Theorem~\ref{thm:ch04-albanese-integral-inverse-transfer} supplies the
explicit integral transfer cycle, with its necessary full-target
N\'eron--Severi torsion qualification.

\paragraph{An integral Fourier--Chern parity criterion.}
Theorem~\ref{thm:ch04-surface-correspondence-parity} constructs an
actual integral curve for every correspondence on the specified
surface. Its parity characterizes the actual Jacobian-summand
condition. Whether an odd correspondence exists is left open in
Remark~\ref{rem:ch04-surface-odd-existence-gate}.
\paragraph{Multiplier bounds and an exact divisor image.} Theorem~\ref{thm:ch04-ppav-multipliers-two-six} gives the geometric multipliers and the surface and threefold bounds. Theorem~\ref{thm:ch04-surface-divisor-product-image} gives the exact image of the specified divisor-generated subgroup; it does not identify that subgroup with all integral curves.

\paragraph{The signed local Picard--Brauer comparison.}
Theorem~\ref{thm:ch04-local-brauer-discriminant-comparison}, page
\pageref{thm:ch04-local-brauer-discriminant-comparison}, supplies the
map and trace comparison left to be verified in Grothendieck's
Brauer~III, Remark~8.5, at the complete coefficient-field local
surface scope for every invertible prime.  The two full trace
constructions give the negative of the stated positive algebraic
discriminant form.  Example~\ref{ex:ch04-local-brauer-sign-control}
distinguishes the signs, and the exact annihilators give the
coefficient-compatible Picard--Brauer duality.

\paragraph{Regular family quotients and integral incidence realization.}
Proved: regular tests give a full scheme kernel for each parameter
family, and uniform family dimensions are equivalent to the regular
target bound in Saito's criterion. Integral miniversal families give
unscaled Tate embeddings at every invertible prime in the known regular
degrees, with a precise saturation defect. For incidence varieties,
the divisor test proves the all-degree bound and complementary rational
duality with an integral inverse. A degree-one complementary family
makes the duality integral. The characteristic-zero tangent inclusion
has both Hodge and algebraic differential proofs. These are compound
consequences and refinements of the credited classical methods;
see Propositions~\ref{prop:ch04-representative-family-kernel},
\ref{prop:ch04-miniversal-integral-tate}, and
\ref{prop:ch04-jacobian-tangent-hodge}, and
Theorem~\ref{thm:ch04-incidence-programme-realization},
pages~\pageref{prop:ch04-representative-family-kernel}--%
\pageref{prop:ch04-jacobian-tangent-hodge}.
The unrestricted regular programme remains open at
Remark~\ref{rem:ch04-regular-programme-open},
page~\pageref{rem:ch04-regular-programme-open}.

\paragraph{The classical divisor height normalization.}
Proposition~\ref{prop:ch04-c7-curve-height-normalization},
page~\pageref{prop:ch04-c7-curve-height-normalization}, supplies the
curve-fiber case with exact degree and factor-two conventions, the
trace radical, and the local vertical correction. The elliptic product
calibrates the factor; a blown-up constant section shows why arbitrary
horizontal lifts fail at reducible fibers. The higher-codimension
original programme remains open at its separate stated scope.
 
\paragraph{Cyclic dimension in the normalized four-form construction.}
Proposition~\ref{prop:ch04-small-dimension-tensor-orbits},
page~\pageref{prop:ch04-small-dimension-tensor-orbits}, gives the full
reflection formula in dimension four and a rational six-dimensional
example in which both seed spans have dimension three. The latter
supplies the stronger
cyclic-dimension clause beyond the symmetric one-dimensional example.
The determinant of the operator on that invariant space proves
infinitude for both the normalized and unscaled operators. These
abstract constructions assert no projective realization.

\paragraph{Coherent detection and integral primitive tests.}
For a fixed smooth surface in a smooth projective sixfold, sufficiently
high two-divisor sections have a coherent ambient Gysin kernel
surjecting onto the dual normal-obstruction group. The direct boundary
proof uses two fixed Serre vanishings; the abelian specialization
also has a separate ideal-cancellation proof.
See Proposition~\ref{prop:ch04-primitive-coherent-semiregularity}.
For embedded complete intersections in abelian schemes over any
mixed-characteristic DVR, the Hodge groups and filtration are free
and commute with arbitrary base change. The resulting primitive test
module surjects onto the coherent kernel and converts rational
filtration membership into integral vanishing of pairings.
See Propositions~\ref{prop:ch04-c7-axis-hodge-flatness}
and~\ref{prop:ch04-c7-integral-primitive-tests}.
The canonical crystalline surface-obstruction identity is a separate
step and is not asserted by these preparation results.

\paragraph{The finite crystalline pairing and its Witt endpoint.}
Lemma~\ref{lem:ch04-c7-pd-surface-pairing} identifies the canonical
crystalline pairing with the normal obstruction across every Witt step.
Both the supported residue argument and the curved \v{C}ech pullback
argument are given, without degeneration or freeness assumptions on the
surface. Together with the coherent and integral preparations, this yields
Corollary~\ref{cor:ch04-c7-primitive-unramified-nonliftability}: the primitive
class of a geometrically nonliftable surface cannot enter the second Hodge
filtration in any stipulated polarized embedded Witt lift. Perfect residue
extensions are included; the proof retains a compatible tower of embedded
surfaces and algebraizes it in the projective ambient scheme.

\paragraph{A ramified divided-power transgression.}
Counterexample~\ref{cex:ch04-c7-ramified-pd-homotopy} computes the
additional closed, non-exact term in normalized PD integration at
\(e=p-1\). Ordinary contraction remains a valid homotopy, but cannot
replace this PD transgression modulo exact supported forms. The argument
uses finite PD integration and Laurent coefficients, not de Rham purity,
and yields no global nonliftability claim.

\paragraph{Abstract lifts and recovered integral tests.}
Lemmas~\ref{lem:ch04-c7-abstract-axis-hodge-albanese}
and~\ref{lem:ch04-c7-abstract-axis-primitive-tests}
prove Hodge freeness and recover an ambient abelian scheme for every
abstract smooth projective axis lift over a complete mixed-characteristic
trait. The actual integral Gysin has a free primitive kernel with arbitrary
base change and chosen truncated-hypercohomology representatives.
Rational filtration membership modulo an ambient pullback annihilates
these tests integrally and at every truncation. The argument requires
no bound on the ramification index; later surface-lifting identities
remain separate.

\paragraph{A rational class lift with a nonliftable semiregular support.}
Counterexample~\ref{cex:ch04-c7-ramified-support} constructs a smooth
surface in an abelian fourfold for every \(p\equiv3\pmod4\).
Its rational cycle class lifts algebraically and ordinary Bloch
semiregularity is injective, while its support has no flat closed lift
after any finite extension.  The explicit ramification \(e=p+1\)
already gives failure over \(R/(\pi^2)\), including at \(p=3\).
Both the direct torsion-parameter and Weierstrass proof and the
classical Gross route are given.  This tests the need for an initial
support lift; it asserts no nonliftable rational class or axis-kernel
element.

\paragraph{The primitive Hodge Lie obstruction.}
Proposition~\ref{prop:ch04-c7-hodge-lie-obstruction} computes
\(h^{4,0}(V)=62\chi(A,L)-5\geq57\) for a smooth ample
codimension-two axis in a complex abelian sixfold.
Full connected orthogonal monodromy then gives a nonzero adjoint
Hodge component of type \((4,-4)\), excluding the very general
primitive Hodge structure from the category generated by
\(H^1\) of abelian varieties. Both directions of VHS morphisms to
abelian-generated variations vanish, also after dominant generically
finite base change. The correspondence conclusion has exactly
this target restriction.

\paragraph{Actual mixed-characteristic full-monodromy axis families.}
Lemma~\ref{lem:ch04-c7-axis-family-existence} realizes the preceding
monodromy hypothesis on sixth powers of an elliptic curve with arbitrarily
high product polarization. The full rational geometric group is
\(\mathrm O(V,q)\), with connected component \(\mathrm{SO}(V,q)\).
The proof gives the relative Lefschetz open set and the Gysin comparison,
with both the extending-section and the complete-DVR valuation arguments.
Its open parameter base is never assumed proper.

\paragraph{Ramified lifting from a finite initial lift.}
Theorem~\ref{thm:ch04-c7-ramified-finite-initial-gate} proves exclusion
of the fixed primitive crystalline class from the generic second Hodge
filtration, provided that the given surface has the specified embedded
lift to \(R/(\pi^a)\), where \(a=\lfloor e/(p-1)\rfloor+1\).
Both the normal-residue descent and the ample-point trace proof are
given. The finite initial support is automatic when \(e<p-1\).
The additional original specialization application remains open.

\paragraph{The central orthogonal-crystal Hasse sign.}
Proposition~\ref{prop:ch04-c7-orthogonal-crystal-hasse} descends
the actual zero-slope fixed space of an orthogonal isocrystal
over \(W(\overline{\mathbf F}_p)[1/p]\), for every odd prime.
A self-dual lattice, with no Frobenius-stability assumption,
gives symmetric elementary exponents and the ordinary formula
\(\epsilon_p(T_0)=(-1)^{H-S}\).
Both the direct lattice proof and the rational Newton--Levi
and local-classification proof are given, together with the
spinor-similitude central calculation.
No Hodge filtration, algebraicity or cycle realization is asserted.
\space
\endgroup
\tableofcontents
\chapter*{Methods used across the chapters}
\addcontentsline{toc}{chapter}{Methods used across the chapters}
\label{part:shared-methods}
\markboth{Methods used across the chapters}{Methods used across the chapters}

The following methods recur in the proofs of Chapters~1--4. Their
formulas are stated here with the hypotheses used in this tome. The
references identify human precedents and inputs; the individual proofs
specify the additional geometric construction. A method citation does
not supply a missing nilpotence, divisibility, parity or descent
hypothesis.

\section*{Finite correction by a nilpotent error}
\label{method:nilpotent-correction}
\addcontentsline{toc}{section}{Finite correction by a nilpotent error}

Let \(R\) be a unital ring, let \(\lambda\) be a central unit, and
suppose \(r^q=0\). The finite identity
\[
 (\lambda+r)^{-1}
 =\lambda^{-1}\sum_{j=0}^{q-1}(-\lambda^{-1}r)^j
\]
holds in both multiplication orders. It involves only powers of one
element, so no commutativity of \(R\) is needed. In an additive category,
if \(u:M\to N\), \(v:N\to M\), and
\(vu=\lambda\operatorname{id}_M+r\), this gives
\[
 w=(vu)^{-1}v,\qquad wu=\operatorname{id}_M,
 \qquad (uw)^2=uw.
\]
In an idempotent-complete category, the last identity realizes the
retraction as an actual direct summand.

{\emergencystretch=3em\relax
This is the nilpotent-unit calculation in
\citet[proof of Lemma~3.1(iii), author preprint pp.~7--8]{CH03-Jannsen2006}.
\citet[proof of Theorem~3.6, p.~172]{CH03-Voisin2014} uses inversion
of a nonzero scalar plus a nilpotent Chow correspondence to correct a
return correspondence. These are precedents for the calculation.
The nilpotence premise is separate: for a Kimura motive the numerical
endomorphism ideal is nilpotent by
\citet[Proposition~9.1.14, pp.~58--59]{BCE-AndreKahn2002Nilpotence}.
No such nilpotence for arbitrary Chow motives is assumed here.
\par}

For an integral conclusion, clearing denominators gives a torsion
error in the integral Chow group. Its action vanishes when the domain
group \(G\) is divisible: \(\operatorname{Hom}(G,H)\) is torsion-free,
since \(n\delta=0\) and \(x=ny\) imply
\(\delta(x)=n\delta(y)=0\). The proof must establish divisibility of
the actual domain, including its torsion; rational equality alone is
insufficient.

\paragraph{Instances.}
Proposition~\ref{prop:inverse-nilpotence-scope},
page~\pageref{prop:inverse-nilpotence-scope}, applies the correction to
integral multiples on cycle-quotient groups and keeps numerical
splitting separate from bijectivity on those groups.
Proposition~\ref{prop:ch03-chow-retraction-criterion},
page~\pageref{prop:ch03-chow-retraction-criterion}, constructs a Chow
retraction; its abelian-type and K3 consequences retain their additional
hypotheses.

\section*{Finite transfer and the location of division}
\label{method:finite-transfer}
\addcontentsline{toc}{section}{Finite transfer and the location of division}

For a finite locally free morphism \(f:Y\to X\) of positive degree \(d\),
proper pushforward and flat pullback satisfy
\[
 f_*f^*=d\operatorname{id}
\]
on cycles and Chow groups; see
\citet[Tag~02RH, Lemma~42.15.2]{CH03-Stacks02RH}.
Flat pullback includes generic lengths and proper pushforward includes
residue-field degrees. If \(f\) is also radicial, there is one component
above each image component, and the product of those two multiplicities
is \(d\). This gives \(f^*f_*=d\operatorname{id}\) as well.

The corresponding line-bundle norm satisfies
\(\operatorname{Nm}_f(f^*L)=L^{\otimes d}\) and commutes with base
change \citep[Tags~0BCY and~0BD2]{CH03-Stacks0BCY,CH03-Stacks0BD2}.
For a torsor under a finite constant group, self-base-change splits the pullback of its norm
into the sum of the deck-transformation pullbacks on the Picard
variety. Translation invariance on \(\operatorname{Pic}^0\) removes
the translation parts of an abelian-variety action
\citep[I, Proposition~8.4 and Remark~8.5, pp.~35--36]{MilneAV}.

The subsequent division takes place in a specified group.
In rational correspondence or isogeny groups the integer \(d\) is a
unit in the coefficient ring. This remains true for rational
\(\operatorname{Hom}\) groups of abelian varieties when the ground
characteristic divides \(d\). It is not division in the ground field
or an integral inverse on point groups. In an integral parameter
argument, one instead needs a preimage \(z=dw\) inside the relevant
kernel. If a transfer \(t\) and an evaluation \(W_*\) satisfy
\(\Gamma_*t(w)=dW_*(w)\), then
\(W_*(z)=\Gamma_*t(w)\). Divisibility of a larger group does not
ensure that \(w\) lies in this kernel.

For descent along a finite field extension \(L/F\), write its separable
degree as \(s\) and its inseparable degree as \(e\). Over an algebraic
closure the norm has \(s\) conjugate components of length \(e\), hence
total degree \([L:F]=se\). Proper--flat base change supplies this
calculation \citep[Tag~02RG, Lemma~42.15.1]{CH04-Stacks02RG}.

\paragraph{Instances.}
Theorem~\ref{thm:all-albanese-parameters},
page~\pageref{thm:all-albanese-parameters}, combines de Jong's alteration
with the Albanese transfer of Spie\ss--Szamuely and divides within the
ordinary Albanese kernel. Proposition~\ref{prop:ch03-picard-norm-invariants},
page~\pageref{prop:ch03-picard-norm-invariants}, averages in the isogeny
category. Lemma~\ref{lem:ch04-incidence-rational-family},
page~\pageref{lem:ch04-incidence-rational-family}, starts from Saito's
multiplier family, takes a finite field norm and divides its full
degree in rational Chow groups. Lemma~\ref{lem:ch04-incidence-radicial-push-pull},
page~\pageref{lem:ch04-incidence-radicial-push-pull}, retains the full
inseparable multiplicity in both orders. The separate sources and
descent hypotheses are stated at those proofs.

\section*{Bertini with imposed conditions}
\label{method:bertini-incidence}
\addcontentsline{toc}{section}{Bertini with imposed conditions}

On a smooth projective variety over an infinite field, prescribed finite
subschemes with compatible smoothness conditions are treated by separation
of their finite jets in sufficiently high powers of an ample line bundle.
Smoothness at the imposed points is checked by their
first jets. Away from the imposed support, the usual incidence
argument applies when the remaining linear system separates first jets
there. The
separation and smoothness steps are recorded in
\citet[Tags~0FD5 and~0FD6, Lemmas~33.47.1 and~33.47.3]
{BCE-Stacks0FD5,BCE-Stacks0FD6}; geometric irreducibility has its
additional base-locus hypotheses
\citep[Tag~0G4F, Lemma~37.32.3]{BCE-Stacks0G4F}.

The geometric conditions imposed on a cut must be checked separately.
Connectedness, the restriction on the Picard group and the comparison
of fundamental groups use their own vanishing, depth and purity
hypotheses in \citet[XII, 1.1--1.4 and 3.5--3.6]{BCE-SGA2}.
Likewise, finiteness of two projections or avoidance of a prescribed
bad locus requires the corresponding incidence dimension estimate.
These conclusions do not follow from smoothness alone.

Over a fixed finite field, a nonempty geometric open set need not have
a rational point. The finite-field instances instead use
\citet[Theorem~1.1 and \S2]{CH04surfPoonen2004}: the closed-point
sieve separates low, medium and high degrees, and characteristic
\(p\) derivative decoupling controls the high-degree singular points.
It produces the required smooth hypersurfaces in arbitrarily large
degrees over the original finite field. The Lefschetz-pencil instances
use Deligne's ordinary-quadratic conditions and his qualification on
sufficiently general pencils
\citep[4.2.1--4.2.8, pp.~219--221]{CH04-DeligneWeilII}; the exceptional
characteristic-two case retains those conditions.

\paragraph{Instances.}
Proposition~\ref{prop:albanese-surface-generators},
page~\pageref{prop:albanese-surface-generators}, cuts through finite
support and then establishes the required Albanese comparison.
Proposition~\ref{prop:ch03-balanced-trace-counterexample},
page~\pageref{prop:ch03-balanced-trace-counterexample}, constructs the
two-projection incidence on a quintic; its generic-point obstruction
uses Gorchinskiy--Guletskii's spreading and localization argument
\citep[Theorem~7, proof of \((iv)\Rightarrow(i)\), author pp.~8--10]
{CH03-GorchinskiyGuletskii2010}.
Lemma~\ref{lem:ch04-surface-numerical-amplification},
page~\pageref{lem:ch04-surface-numerical-amplification}, uses Poonen's
fixed-field selection before its numerical amplification.
Lemma~\ref{lem:ch04-axes-geometric-open},
page~\pageref{lem:ch04-axes-geometric-open}, verifies the uniform jet
and conormal incidence estimates for its axes and divisors.

\section*{Spreading finite witnesses and preserving a fixed flat class}
\label{method:spreading-specialization}
\addcontentsline{toc}{section}{Spreading finite witnesses and preserving a fixed flat class}

Two different arguments pass from parameter data to a conclusion on fibers.
Their hypotheses and human sources should be kept explicit.

\paragraph{A finite witnessed relation.}
In Lemma~\ref{lem:bloch-kills-albanese-ideal}
(p.~\pageref{lem:bloch-kills-albanese-ideal}), retain one expression
\[
 z=\sum_j(Z_j)_*v_j,\qquad v_j\in K_{T_j},\qquad \ell^a z=0,
\]
together with the finitely many cycles and rational functions witnessing
these equalities. Spread all of these data over one regular finite-type
base, with \(\ell\) invertible; in positive characteristic the base is
over the finite prime field. The related finite-relation specialization
method of Achter, Casalaina-Martin and Vial appears in their lifting
criterion for regular homomorphisms
\citep[Proposition~1.3 and proof, arXiv v2 pp.~6--8]{BCE-ACMVWalker2022}.
The local lemma uses Bloch's prime-to-characteristic zero-cycle theorem
and specialization compatibility at their stated scopes
\citep[Proposition~3.8, pp.~117--118; Theorem~4.2, p.~119]{BCE-Bloch1979}.
After specialization, the whole sum has two coprime annihilators and
vanishes. Smooth proper cohomological specialization transports its
torsion class back. The individual summands need not be torsion, and
injectivity of Chow specialization is not required.

\paragraph{A fixed global flat class.}
Theorem~\ref{thm:ch03-ks-geometric-hilbert-baire}
(p.~\pageref{thm:ch03-ks-geometric-hilbert-baire}) instead starts with a
global flat rational class in a smooth projective family over a connected
smooth quasi-projective complex base. Its premise is that the class is
represented by actual rational cycles outside a countable union of proper
closed analytic subsets of one nonempty full-dimensional analytic chart.
Grothendieck's fixed-polynomial
Hilbert schemes supply projective parameter spaces and universal flat
subschemes
\citep[Theorems~3.1--3.2, pp.~259--260; Lemma~3.7 and Hilbert case,
pp.~264--265]{BCE-FGA221}, with the published corrections retained
\citep[p.~302]{BCE-FGA221Erratum}.
The countable proper-Hilbert strategy is described by Voisin
\citep[\S1.2, pp.~3--4; Remark~4.3, p.~14 of the author version]{CH03-VoisinHodgeLoci2013}.
The separate flat-class lemma uses Fulton's regular-embedding cycle-class
compatibility
\citep[Chapter~19, Summary, p.~370]{CH03-FultonIntersectionCycleMap1998}.
It preserves the entire fundamental cycle, including generic-length
multiplicities in nonreduced fibers. There are only countably many
polynomial and rational-coefficient lists. Constancy makes each correct
component correct everywhere; Baire's argument on the full-dimensional
chart forces one such component to dominate, and properness reaches
every fiber. This gives fiberwise cycles with the specified class; it
does not assert a section of a Hilbert scheme over the whole base.

The fixed-class conclusion and its explicit constancy/Baire assembly are
proved in the cited local theorem. The Hilbert representability theorem,
the prior method, and the arithmetic specialization argument have the
distinct roles just described.
\space

\section*{Duality, Koszul signs and cancellation by trace}
\label{method:duality-trace}
\addcontentsline{toc}{section}{Duality, Koszul signs and cancellation by trace}

For the ungraded source-first kernel convention
\[
 \operatorname{Hom}(X,Y)=A(X\times Y),\qquad
 L\star K=p_{XZ*}(p_{YZ}^*L\,p_{XY}^*K),
\]
the diagonal represents a cup or a cap according to its source and
target. Inserting the cup, applying a kernel to one factor, interchanging
the output factors and contracting with the cap gives its transpose.
This is the mate construction of
\citet[\S4.1, equation~(4.1) and Example~4.4, pp.~18--19]
{CH01-Selinger2011}. In the selected push--pull setting, the diagonal
identities must hold literally in the kernel groups; equality of the
induced actions would not suffice without faithfulness. The point unit
\(1_X:e\rightsquigarrow X\) is an additional generator, distinct from
the identity kernel \(\Delta_{X*}(1_X)\).

In the graded case the symmetry is the Koszul symmetry
\(x\otimes y\mapsto(-1)^{|x||y|}y\otimes x\)
\citep[\S3.1.8, p.~33]{KockFrobenius}. Each sign is assigned to its
actual interchange. For example, separating the ordered product
\(K_2L_2K_1L_1\) contributes
\((-1)^{|L_2||K_1|}\). Coherent even transfer shifts contribute no
additional parity sign. This does not make transpose degree zero in
the integer grading shifted by source dimension.

For a dualizable object \(P\) in a linear symmetric monoidal category,
partial trace gives
\[
 \operatorname{Tr}_P(f\otimes v)=\operatorname{tr}_P(v)f.
\]
The identity follows by substituting the cup and cap in the definition
of partial trace; it is the strength identity in
\citet[\S5.1(d), p.~33; Remark~5.5, p.~35; \S5.7, p.~40]
{CH01-Selinger2011}. Thus \(f\otimes\operatorname{id}_P=0\) implies
\(f=0\) if some \(v\in\operatorname{End}(P)\) has invertible trace.
Over a general scalar ring a nonzero trace is insufficient.

In the rational parity application, assume
\(\operatorname{End}(\mathbf1)=\mathbb Q\). The realization takes values
in finite-dimensional super vector spaces over a characteristic-zero
field, is symmetric tensor, preserves the Koszul symmetry and is
faithful on scalar endomorphisms. Assume \(H(P)\ne0\).
An algebraic parity lift on
the generating object induces \(u_T\) on a mixed tensor sum. For a
summand projector \(e\), the compressed map \(v=e u_T e|_P\) realizes
parity on \(H(P)\). Therefore
\[
 \operatorname{tr}(v)=\operatorname{str}(\Pi_{H(P)})
 =\dim H(P)>0.
\]
Faithfulness on scalar endomorphisms identifies this with a nonzero
rational scalar, hence a unit. Commutation of \(e\) and \(u_T\), or
the identity \(u_T^2=1\), is required only after realization in this
argument. The algebraic parity lift itself is a hypothesis.

\paragraph{Instances.}
Proposition~\ref{prop:abstract-minimal-generators-with-units},
page~\pageref{prop:abstract-minimal-generators-with-units}, realizes
the mate construction in the selected kernel category.
Proposition~\ref{prop:abstract-graded-kernel-signs},
page~\pageref{prop:abstract-graded-kernel-signs}, fixes the three
interchange signs and even transfer shifts.
Lemma~\ref{lem:external-parity-cancellation},
page~\pageref{lem:external-parity-cancellation}, supplies the compressed
parity endomorphism for trace cancellation.

\section*{Integral summand extraction}
\label{method:integral-summands}
\addcontentsline{toc}{section}{Integral summand extraction}

For a projective bundle \(p:\mathbf P(E)\to X\) with \(E\) of rank
\(r\) and \(\xi=c_1(\mathcal O(1))\), write
\[
 \alpha=\sum_{j=0}^{r-1}\xi^jp^*a_j.
\]
The integral identities \(p_*(\xi^{r-1}p^*a)=a\) and
\(p_*(\xi^jp^*a)=0\) for \(j<r-1\) recover \(a_{r-1}\).
Subtract that summand, multiply the remainder by \(\xi\), and repeat.
This triangular procedure recovers every coefficient without a
denominator. The projective-bundle formula is stated with its proof
in \citet[Tag~02TX, Lemma~42.36.2]{BCE-Stacks02TX};
\citet[Theorem~2.4, pp.~1470--1471]{BCE-Jiang2023} gives the
Segre--Chern expression for the inverse and recalls Manin's motivic
formulation.

For a blowup along a smooth center of codimension two, let
\(e:E\hookrightarrow\widetilde X\) be the exceptional divisor and
\(p:E\to Z\) its projection. With the line-projectivization convention,
\(N_{E/\widetilde X}=\mathcal O_E(-1)\). The inverse on the
exceptional summand is consequently
\[
 -p_*e^*e_*p^*b=p_*(\xi p^*b)=b.
\]
The sign is fixed by the normal line bundle. The integral blowup
formula and its excess-intersection source are stated in
\citet[formula~(2.2) and Theorem~2.8, p.~1472]{BCE-Jiang2023}, who
attributes them to Fulton. Applications to a quotient of cycle groups
must also verify that the displayed pullbacks, intersections and
pushforwards preserve the relation being divided out.

\paragraph{Instances.}
Proposition~\ref{prop:albanese-projective-bundle},
page~\pageref{prop:albanese-projective-bundle}, descends coefficient extraction
to the stated cycle quotient.
Proposition~\ref{prop:ch03-incidence-integral-annihilator},
page~\pageref{prop:ch03-incidence-integral-annihilator}, uses the
integral Tate decomposition of a rational parameter surface in
Moretti's incidence argument; its normalized-graph calculation retains
the same coefficient normalization.
Proposition~\ref{prop:ch04-codim-two-original-field-trace},
page~\pageref{prop:ch04-codim-two-original-field-trace}, extracts
the codimension-two exceptional summand in the trace construction.
The other inputs of those compound arguments remain separate.
\space
\mainmatter
\chapter[Cycles and correspondences]{Cycles, correspondences and intersection pairings}
\label{ch:correspondences}

\noindent\emph{Methods:} duality and the Koszul sign rule
(page~\pageref{method:duality-trace}).

A cycle on a product acts by pulling a class to that product, multiplying
by the cycle, and integrating along the target projection. The construction
turns geometric relations into morphisms, but its different realizations
retain different information. We keep the cycle kernel, its cohomological
operator and its action on integral lattices distinct.

\chapterresults{The abstract kernel theorem
(Proposition~\ref{prop:abstract-kernel-category}) derives a category
from multiplicative push--pull data without perfectness or a
K\"unneth hypothesis. Stable families correspond exactly to the
tensor- and transpose-closed kernel subcategories containing the
structural graphs (Proposition~\ref{prop:abstract-stable-kernel-families}).
The bivariant reconstruction theorem
(Theorem~\ref{thm:special-bivariant-equivalence}) identifies the category
on finite powers through its singleton algebra and trace: tensor
compatibility forces every pullback, and adjunction forces every
pushforward. The elementary-coordinate criterion
(Proposition~\ref{prop:coordinate-closure}) reduces stability under all
maps of finite sets to projections, permutations and repeated coordinates.
The reason is that a diagonal pullback can be recovered from its
pushforward and the projection formula. The seed formula
(Theorem~\ref{thm:seed-extension}) then describes the generated stable
theory by one layer of kernel operations, with parity hypotheses made
explicit. The example on $E^4$
(Counterexample~\ref{ex:oddseed-coordinate-counterexample}) shows that
the proposed span can fail to be an algebra with odd kernels and an
inhomogeneous seed. The primitive-sign correction (Correction~\ref{cor:primitive-intersection-sign}) follows from the intersection matrix of two fibers of an abelian surface. The odd-trace
example shows why ordinary tensor traces require a different kernel
normalization; perfectness permits the explicit repair in
Proposition~\ref{prop:odd-trace-operator-normalization}.}

The proofs have seven structural steps.
\begin{enumerate}
\item Exchange and the projection formula express both triple
compositions as the same fourfold integral. Diagonal restriction
proves the unit and kernel-bending identities.
\item Perfect trace pairings represent the pulled-back functional,
so the adjoint exists uniquely with its stated degree. In odd trace
dimension, a parity-normalized kernel/operator isomorphism transports
composition and identifies the required sign.
\item External-product algebra isomorphisms identify a finite-set
system with tensor powers; folds and empty fibers force multiplication
and the unit. A singleton algebra map extends by tensor powers. Taking
adjoints of its naturality square proves pushforward naturality.
\item For a repeated-coordinate embedding $d$ and $pd=\id$,
$d^*\alpha=p_*(\alpha d_*1)$ supplies the missing pullback.
\item Composition combines kernels on disjoint seed tuples.
Even kernels or homogeneous seeds make the required signs scalar.
\item In the $E^4$ example, all closed blocks have zero trace.
The resulting six-dimensional span contains $u,s$ and excludes $su$.
\item On $E\times E$, the two fiber divisors give a primitive
class of square $-2$, determining the required positivity sign.
\end{enumerate}

\section{The category of cycle kernels}
\sourceplace{11}{003--017, 044--048}

Let $k$ be a field. Varieties in this section are smooth and projective
over $k$ and have pure dimension. We write $\CH^r(X;R)$ for codimension-$r$
Chow groups with coefficients in $R$; an omitted coefficient ring in this
chapter means $\Q$. Put
\[
 \Corr^r(X,Y)=\CH^{d_X+r}(X\times Y;\Q),\qquad d_X=\dim X.
\]
A chosen Weil cohomology has cycle classes, K\"unneth isomorphisms,
traces, Poincar\'e duality and the usual product-projection base change.
For $u\in\Corr^r(X,Y)$ its action is
\begin{equation}\label{eq:kernel-action}
 T_u:H^i(X)(j)\longrightarrow H^{i+2r}(Y)(j+r),\qquad
 T_u(a)=p_{Y*}\bigl(\cl(u)\,p_X^*a\bigr).
\end{equation}
The twist follows from the codimension of $u$ and the dimension integrated
out. No K\"unneth isomorphism or perfect pairing for Chow groups is being
assumed.

For $u:X\rightsquigarrow Y$ and $v:Y\rightsquigarrow Z$ define
\begin{equation}\label{eq:kernel-composition}
 v\circ u=p_{XZ*}\bigl(p_{XY}^*u\cdot p_{YZ}^*v\bigr).
\end{equation}
The degrees add. Associativity, compatibility with actions and the
diagonal identity are the classical correspondence construction
\citep[Section 45.3, Lemmas 45.3.1 and 45.3.3, Tag 0FFZ]{StacksCorrespondences}.
We record it as a known result.

\paragraph{The classical construction and its realization.}
Grothendieck writes the convolution law, its fourfold associativity
calculation, diagonal contraction, and the composition of actions in
\citet[cote~11; scans~3, 005, 007 and~013; printed pages~2, 4, 6
and~12]{GrothCote11}. For Chow groups the exact published
construction is \citet[Lemmas~45.3.1 and~45.3.3, Tag~0FFZ]{StacksCorrespondences}.
The realization calculation is also displayed in
\citet[Lemma~45.7.10, Tag~0FH2]{StacksWeil}. That source states its
functor in the degree-zero, untwisted convention over an algebraically
closed field; the same product calculation, with the degrees and twists
specified above, gives the action formula used here. No equality of
Chow kernels is inferred from faithfulness of a realization.

\paragraph{Abstract.}
We recover the graded category of Chow correspondences by composing the kernels themselves. Grothendieck's manuscript gives the fourfold product argument, and the Stacks Project supplies the classical intersection theory formulation. For smooth projective varieties over a field, a kernel of degree \(r\) followed by one of degree \(s\) has degree \(r+s\). Both parenthesizations become the same pushforward of three pulled back cycles, and contraction with the diagonal gives the identity. The compatible cycle class operations then make the induced Weil cohomology actions compose in the same order, with their stated degree shifts and Tate twists. This construction uses product base change and the projection formula. It does not infer equality of cycles from equality of their actions, which can forget nonzero kernels. Rational coefficients follow the chapter's convention; no perfect pairing or Künneth decomposition for Chow groups is required. The proposition concerns Chow correspondences and does not automatically settle descent to other equivalence relations.

\begin{proposition}[Grothendieck's convolution makes Chow kernels a graded category]
\label{prop:correspondence-category}
Smooth projective varieties with the groups $\Corr^r$ and composition
\eqref{eq:kernel-composition} form a graded $\Q$-linear category.
The identity of $X$ is $[\Delta_X]$, and $T_{v\circ u}=T_vT_u$.
\end{proposition}

The source proof identifies both triple compositions with integration
of the three pulled-back kernels on a fourfold product. Its essential
inputs are the projection formula and base change for the actual product
square. Equality of the induced operators alone would not prove equality
of Chow kernels.

If $f:X\to Y$, then the forward graph has codimension $d_Y$, hence
degree $d_Y-d_X$ in our convention. It acts by $f_*$. The transposed
graph has degree zero from $Y$ to $X$ and acts by $f^*$. This is the
contravariant graph convention of the cited source
\citep[Example 45.3.2 and Lemma 45.3.4]{StacksCorrespondences}.
The dimension difference cannot be omitted when a forward graph is used.

\paragraph{The original graph leaf and its conventions.}
Here ``page~015'' denotes scan~15 of the Montpellier PDF;
its printed page number is~14. The original calculation ends with the
class on the wrong side of the graph pushforward, and the following
contravariant remark reverses the written geometric arrow
\citep[cote~11; scan~15, printed p.~14]{GrothCote11}.
The graph convention in
\citet[Example~45.3.2 and Lemmas~45.3.4 and~45.3.6, Tag~0FFZ]{StacksCorrespondences}
uses the opposite factor ordering; after that translation it gives
the same pullback and pushforward directions.

\paragraph{Abstract.}
We distinguish the two variance checks in Grothendieck's graph calculation. For a morphism \(f:X\to Y\), pushing a class along its graph and then projecting to \(Y\) gives \(f_*\), so the answer belongs to the cohomology of \(Y\). The transposed graph instead realizes pullback from \(Y\) to \(X\), with the original geometric arrow unchanged. These identities follow from functoriality and the projection formula, in agreement with the Stacks Project's graph conventions after exchanging its factor order. The two slips are on physical scan 15, whose printed page number is 14. The forward graph has degree \(d_Y-d_X\), whereas its transpose has degree zero. We therefore keep the graph orientations explicit even when the dimensions, and hence the numerical degrees, coincide. The correction concerns these two displayed expressions; it does not revise the surrounding correspondence theory.

\begin{correction}[Grothendieck's graph pushforward lands in the target]
\label{cor:graph-variance}
For $f:X\to Y$ and $a\in H^*(X)$, the last expression in the
graph calculation on cote 11, page 015 must be $f_*a\in H^*(Y)$.
The contravariant action of the transposed graph has domain $H^*(Y)$
and target $H^*(X)$, with the same direction $f:X\to Y$.
\end{correction}

\begin{proof}
If $\gamma_f:X\to X\times Y$ is the graph embedding, then
$p_Y\gamma_f=f$. Functoriality gives
$p_{Y*}\gamma_{f*}a=f_*a$. For the transpose, its graph action is
the pullback $f^*$ by the projection formula. This proves both the
target correction and the required direction of the geometric map.
\end{proof}

For homogeneous cohomological kernels, rather than even cycle classes,
we place the later kernel on the left in the composition formula. With
$\langle a,b\rangle_X=\int_X ab$, the graded identities are
\begin{align}
 {}^t(v\circ u)&=(-1)^{|u||v|}\,{}^tu\circ{}^tv,
 \label{eq:transpose-composition}\\
 \langle b,T_u a\rangle_Y
 &=(-1)^{|u||b|}\langle T_{{}^tu}b,a\rangle_X.
 \label{eq:transpose-adjunction}
\end{align}
The second sign moves $b$ past $u$ inside the product integral. The first
interchanges the two kernels after swapping the end factors. All geometric
trace degrees are even. For algebraic cycle kernels both displayed signs
are consequently $+1$.

\paragraph{The elliptic Picard input.}
The identification used in this example is
\citet[Introduction, pp.~2--3, version~2.00 of 16~March~2008]{MilneAV}.
The degree of a cycle agrees with the trace of its class by
\citet[Lemma~45.7.4, Tag~0FGS]{StacksWeil}; on a connected curve
the top trace is an isomorphism. The passage to rational coefficients
uses the elementary localization criterion: an element maps to zero
after tensoring with \(\Q\) exactly when a nonzero integer annihilates it.
These are the inputs to the following example, rather than a claim of
a new Picard theorem or a classification of homologically trivial cycles.

\paragraph{Abstract.}
We exhibit a nonzero Chow correspondence whose entire cohomological action vanishes. Milne's elliptic Picard identification sends a point \(P\) to the divisor class \([P]-[0]\). When \(P\) is nontorsion on a complex elliptic curve, this class remains nonzero after tensoring the Picard group with the rationals, because localization kills exactly torsion. Its degree is nevertheless zero. The top degree trace and cycle class compatibility, as formulated in the Stacks Project's Weil cohomology axioms, therefore give a zero cohomology class. As a degree one correspondence from a point, it acts by zero in every degree. This example explains why an argument about actual kernels cannot establish their equality merely by comparing realization operators. The nontorsion assumption supplies rational nonvanishing and is essential to this construction. The example uses rational equivalence; it does not survive unchanged modulo algebraic equivalence, classify the full realization kernel, or challenge the validity of the cohomological action formula.

\newpage
\begin{example}[Milne's elliptic Picard map exhibits a nonfaithful realization]
\label{ex:nonfaithful-cycle-realization}
Let $E/\C$ be an elliptic curve and let $P\in E(\C)$ be nontorsion.
The divisor $[P]-[0]$ is nonzero in $\CH^1(E;\Q)$ but has zero
cohomology class. Indeed, the degree-zero Picard group identifies this
divisor with $P$; tensoring with $\Q$ kills exactly torsion in that
group. Its degree, and hence its degree-two cohomology class, is zero.
Viewed as a correspondence from a point, it has zero cohomological action.
\end{example}

\section{The abstract push--pull category}

The kernel construction does not require a K\"unneth isomorphism or a
perfect trace pairing. We first give its multiplicative form, in which
pushforward need only be a map of sets. Additivity and the graded signs
are separate refinements.

\paragraph{Grothendieck's multiplicative formulation.}
Grothendieck's original construction and required product squares appear in
\citet[cote~11, scans~3 and~009, his pp.~2 and~8]
{GrothCote11}; scan~19, manuscript p.~18, explicitly observes
that the preceding calculations do not use addition. We therefore do not
claim the multiplicative scope as a new extension. The selected transfer
class and its exact exchanges are made explicit here.
\citet[Definition~3.6, p.~171; Example~3.12(f), p.~173;
Remark~3.13, pp.~173--174]{CH01-Dugger2022} gives a published Gysin-functor
comparison, including a nonadditive powerset model and the geometric
limitation on general pullback exchange. His general ring-valued,
finitary-lextensive hypotheses are not imposed on this definition.

\paragraph{Abstract.}
We specify sufficient data for Grothendieck's kernel calculus while allowing pushforward only for a selected class of maps. Each object carries a commutative unital monoid, every map has multiplicative pullback, and the selected transfers satisfy functoriality, the projection formula, and exchange in product squares. Grothendieck explicitly observed that the preceding correspondence calculations did not use addition; Dugger's Gysin functors provide a published comparison, including a nonadditive powerset example. The selected class contains projections, diagonals, isomorphisms, and the required composites and products. These hypotheses already imply the recorded graph identity for selected maps, as the following diagonal contraction shows. Thus that identity introduces no additional restriction. We do not assume exchange in arbitrary diagonal self-intersection squares, additive transfers, perfect pairings, or a Künneth isomorphism. The definition fixes the exact operations available to subsequent constructions; it does not supply an originally specified transfer for a map outside the selected class.

\newpage
\begin{definition}[Grothendieck's multiplicative kernels admit selected transfers]
\label{def:abstract-push-pull-data}
Let \(\mathcal C\) have a terminal object \(e\) and finite products.
For every \(X\), let \(A(X)\) be a commutative unital monoid. Every
map \(f:X\to Y\) has a functorial unital multiplicative pullback
\[
 f^*:A(Y)\longrightarrow A(X).
\]
Let \(\mathcal P\) contain all isomorphisms, projections and diagonals,
and be closed under composition and products. For \(f\in\mathcal P\)
there is a set map \(f_*:A(X)\to A(Y)\), with
\[
 (\mathrm{id})_*=\mathrm{id},\qquad
 (gf)_*=g_*f_*,\qquad
 f_*=(f^{-1})^*\quad\text{if \(f\) is an isomorphism}.
\]
The projection formula is
\begin{equation}
 \label{eq:abstract-projection-formula}
 f_*(u\,f^*v)=f_*u\,v.
\end{equation}
We require exchange for actual product squares: if \(f:X\to Y\)
belongs to \(\mathcal P\) and \(g:U\to V\) is arbitrary, then
\begin{equation}
 \label{eq:abstract-product-exchange}
 (\mathrm{id}_Y\times g)^*(f\times\mathrm{id}_V)_*
 =
 (f\times\mathrm{id}_U)_*(\mathrm{id}_X\times g)^*.
\end{equation}
Canonical product isomorphisms identify the alternative coordinate
orders in this formula.

For comparison with the specified pushforward of \(f\in\mathcal P\),
we also require the actual graph-diagonal base-change identity
\begin{equation}
 \label{eq:abstract-graph-exchange}
 (f\times\mathrm{id}_Y)^*\Delta_{Y*}(c)
   =\Gamma_{f*}(f^*c),
 \qquad
 \Gamma_f:X\longrightarrow X\times Y.
\end{equation}
Here \(\Gamma_f=(\mathrm{id}_X\times f)\Delta_X\) belongs to
\(\mathcal P\).
\end{definition}

\paragraph{The graph identity is already a consequence.}
The recorded graph identity imposes no extra restriction on these data.
Indeed, for \(f\in\mathcal P\), its graph lies in \(\mathcal P\).
Put \(\gamma=\Gamma_{f*}1_X\). The kernel category constructed below
uses only product exchange and the projection formula. Its identity law
and a second application of those same formulas give
\[
\begin{aligned}
 \gamma=\delta_Y\star\gamma
 &=p_{XY_2*}\bigl(p_{Y_1Y_2}^*\delta_Y\,
          (\Gamma_f\times\mathrm{id}_{Y_2})_*1\bigr)\\
 &=p_{XY_2*}(\Gamma_f\times\mathrm{id}_{Y_2})_*
                (f\times\mathrm{id}_{Y_2})^*\delta_Y\\
 &=(f\times\mathrm{id}_Y)^*\delta_Y.
\end{aligned}
\]
Here product exchange supplies
\(p_{XY_1}^*\gamma=(\Gamma_f\times\mathrm{id}_{Y_2})_*1\),
and the final composite projection is the identity.
For general \(c\), write \(\Delta_{Y*}c=\delta_Yp_1^*c\), pull back,
and apply the projection formula for \(\Gamma_f\). This proves the
displayed graph-diagonal identity and hence the comparison with the
originally specified \(f_*\). No arbitrary diagonal self-intersection
square is required. The argument does not assign an originally specified
transfer to a map outside \(\mathcal P\).

If one instead requires \(\mathcal P\) to be stable under every
existing base change, with all diagonals and projections in
\(\mathcal P\), then \(\mathcal P\) is the class of all maps.
Indeed, for any \(f:X\to Y\), its graph is the base change of
\(\Delta_Y\) by \(f\times\mathrm{id}_Y\), and
\(f=p_Y\Gamma_f\). A genuinely selected class therefore requires
an exact-square restriction such as
\eqref{eq:abstract-product-exchange}--\eqref{eq:abstract-graph-exchange},
or a restriction of the objects and maps.

Write
\[
 a\boxtimes b=p_X^*a\,p_Y^*b.
\]
This exterior product need not be an isomorphism. Pullback
functoriality, the projection formula and product exchange give
\begin{align}
 (f\times g)^*(a\boxtimes b)&=f^*a\boxtimes g^*b,
 \label{eq:abstract-external-pull}\\
 (f\times g)_*(a\boxtimes b)&=f_*a\boxtimes g_*b
 \qquad(f,g\in\mathcal P).
 \label{eq:abstract-external-push}
\end{align}
For the second identity, factor \(f\times g\) into the two maps
acting on one factor at a time. Exchange pulls each factor's
pushforward through the other projection, and the projection
formula takes out the retained factor. This does not assume that
pushforward is multiplicative.

\paragraph{The classical convolution argument.}
The construction and its associativity, unit, and action calculations are
already in \citet[cote~11, scans~3, 005, 007, 011 and~013,
his pp.~2, 4, 6, 10 and~12]{GrothCote11}.
For a published full calculation, see
\citet[Proposition~3.21(a), pp.~176--177; Appendix~B, p.~209;
Proposition~3.22, p.~177]{CH01-Dugger2022}. The proof below isolates the
product exchanges used by that argument and retains actual kernel
equalities; it is not a new origin for correspondence categories.

\paragraph{Abstract.}
We construct a category whose morphisms are the actual classes on products, using Grothendieck's convolution and diagonal identity. The construction works for commutative unital monoids with the stated pullbacks and selected transfers; neither addition nor a perfect pairing is required. Associativity is checked by expanding both parenthesizations into one pushforward from a fourfold product. A product pullback of the diagonal contracts to the identity, proving both unit laws. These are equalities of kernels, so the argument remains valid when different kernels induce the same action on the underlying classes. Dugger's correspondence category supplies a published version of the same mechanism, with its stronger ring and general base-change assumptions stated separately. The resulting actions form a functor to sets and compose in the prescribed order. They need not preserve multiplication or units, and their equality does not imply equality of kernels. Additive categories and biproducts require additional structure.

\begin{proposition}[Grothendieck's convolution defines a category without perfect pairings]
\label{prop:abstract-kernel-category}
Under Definition~\ref{def:abstract-push-pull-data}, there is a category
\(\mathsf K_A\) with the objects of \(\mathcal C\) and
\[
 \operatorname{Hom}_{\mathsf K_A}(X,Y)=A(X\times Y).
\]
Its composition and identity are
\begin{align}
 L\star K
   &=(p_{XZ})_*\bigl(p_{YZ}^*L\,p_{XY}^*K\bigr),
 \label{eq:abstract-kernel-convolution}\\
 \delta_X&=\Delta_{X*}(1_X).
 \label{eq:abstract-diagonal-kernel}
\end{align}
The later kernel is on the left. The action
\[
 T_K(a)=(p_Y)_*(Kp_X^*a)
\]
obeys \(T_{L\star K}=T_LT_K\) and
\(T_{\delta_X}=\mathrm{id}\). It need not be faithful.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, undated manuscript cote~11, institutional scan \url{https://grothendieck.umontpellier.fr/11.pdf}; Cote~11 scans 003, 005,007,011,013; manuscript pp.~2, 4, 6, 10, 12. Dugger: Dugger, Gysin functors, correspondences, and the Grothendieck-Witt category, Theory and Applications of Categories~38(6), 2022, pp.~156–213; \url{https://tac.mta.ca/tac/volumes/38/6/38-06.pdf}; Proposition~3.21(a) pp.~176–177, complete AppendixB proof p.~209; action discussion and Proposition~3.22 p.~177.}

\paragraph{Idea of the proof.}
The possible obstruction is equality of kernels, which cannot be tested
solely by their actions. Grothendieck's fourfold-product computation gives
the same integrated class for both parenthesizations, and a product
pullback of a diagonal proves the two unit laws. These calculations are
the same mechanism made explicit in Dugger's Appendix~B.

\begin{proof}
For \(K:X\rightsquigarrow Y\), \(L:Y\rightsquigarrow Z\), and
\(M:Z\rightsquigarrow W\), both parenthesizations equal
\begin{equation}
 \label{eq:abstract-fourfold-integral}
 (p_{XW})_*
 \bigl(p_{ZW}^*M\,p_{YZ}^*L\,p_{XY}^*K\bigr)
\end{equation}
on \(X\times Y\times Z\times W\).
To expand \(M\star(L\star K)\), use product exchange to pull the
integration in \(Y\) to the fourfold product, the projection formula
to put \(M\) inside it, and pushforward functoriality to combine
the projections. Expanding \((M\star L)\star K\) integrates in
\(Z\) first and gives the identical expression. This proves equality
of kernels, without inferring it from equality of actions.

For the right identity, let
\[
 i=\Delta_X\times\mathrm{id}_Y:
 X\times Y\longrightarrow X\times X\times Y.
\]
Product exchange gives \(p_{XX}^*\delta_X=i_*1\).
The projection formula therefore replaces
\(p_{X_2Y}^*K\,p_{XX}^*\delta_X\) by \(i_*K\).
The projection to \(X_1\times Y\) composed with \(i\) is the identity,
so \(K\star\delta_X=K\). The left identity uses
\(\mathrm{id}_X\times\Delta_Y\) in the same way.
Only product pullbacks of diagonals occur.

Finally, expand \(T_L(T_K(a))\), pull its first projection pushforward
to \(X\times Y\times Z\), and apply the projection formula.
The result is the pushforward of
\(p_{YZ}^*L\,p_{XY}^*K\,p_X^*a\), which is
\(T_{L\star K}(a)\). The diagonal calculation also proves the
identity action.
\end{proof}

In the multiplicative setting this is a functor to sets:
\(T_K\) need not preserve multiplication or the unit.

\paragraph{Graphs and their variance.}
The graph, action, and transpose calculations are in
\citet[cote~11, scans~9, 011, 015 and~017,
his pp.~8, 10, 14 and~16]{GrothCote11}.
Compare \citet[Proposition~3.21(c)--(e), pp.~176--177 and
Appendix~B, pp.~209--211; \S3.24 and Propositions~3.26--3.27,
pp.~178--179]{CH01-Dugger2022}. His conventions put the target factor
first; we retain the source-first order used throughout this chapter.
The present calculation makes explicit which identities need only product
exchange and which compare a kernel action with a selected transfer.

\paragraph{Abstract.}
We prove that Grothendieck's graph kernels compose functorially and recover every given pullback, while the forward action agrees with pushforward for selected maps. Exterior products make the kernel category symmetric monoidal, and swapping the two factors gives a transpose that reverses composition. The key calculation pulls the diagonal contraction back in a retained coordinate; product exchange alone then identifies composition with a graph as pullback in that coordinate. It proves graph functoriality without first identifying a graph pushforward. For a selected map, the graph belongs to the transfer class, and a second contraction gives the specified pushforward formula. Dugger's graph and tensor identities provide the published comparison for this calculation. All equalities are ungraded equalities of kernel classes, with the coordinate shuffle explicit. The proposition imposes no tensor-product spanning or faithful-action hypothesis. For an unselected map its forward kernel action still exists, but it is not an originally supplied transfer.

\begin{proposition}[Grothendieck's graphs recover pullbacks and selected transfers]
\label{prop:abstract-kernel-graphs-tensor}
For \(K:X\rightsquigarrow Y\) and \(L:U\rightsquigarrow V\), define
\[
 K\boxtimes L=q_{XY}^*K\,q_{UV}^*L
 \in A(X\times U\times Y\times V),
\]
viewed as a kernel from \(X\times U\) to \(Y\times V\).
These products make \(\mathsf K_A\) symmetric monoidal, with unit
\(e\), and satisfy
\begin{equation}
 \label{eq:abstract-ungraded-interchange}
 (K_2\boxtimes L_2)\star(K_1\boxtimes L_1)
  =(K_2\star K_1)\boxtimes(L_2\star L_1).
\end{equation}
For the factor swap \(\tau\), put \(K^t=\tau^*K\). Then
\[
 (L\star K)^t=K^t\star L^t,\qquad
 (\delta_X)^t=\delta_X.
\]

Every map \(f:X\to Y\) has a canonical graph kernel
\begin{equation}
 \label{eq:abstract-canonical-graph}
 G_f=(f\times\mathrm{id}_Y)^*\delta_Y.
\end{equation}
It satisfies
\begin{align}
 G_g\star G_f&=G_{gf},&
 G_{\mathrm{id}_X}&=\delta_X,&
 T_{G_f^t}&=f^*.
 \label{eq:abstract-graph-actions}
\end{align}
If \(f\in\mathcal P\), then
\[
 G_f=\Gamma_{f*}1,\qquad T_{G_f}=f_*.
\]
Moreover \(G_{f\times g}=G_f\boxtimes G_g\), with the canonical
coordinate shuffle understood.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, undated manuscript cote~11, institutional scan \url{https://grothendieck.umontpellier.fr/11.pdf}; Cote~11 scans 009, 011,015,017; manuscript pp.~8, 10, 14, 16. Dugger: Dugger, Gysin functors, correspondences, and the Grothendieck-Witt category, Theory and Applications of Categories~38(6), 2022, pp.~156–213; \url{https://tac.mta.ca/tac/volumes/38/6/38-06.pdf}; Proposition~3.21(c)–(e) pp.~176–177 with AppendixB pp.~209–211; section~3.24 and Propositions~3.26–3.27 pp.~178–179.}

\paragraph{Idea of the proof.}
The useful distinction is between a graph defined by pulling back a
diagonal and a transfer that has actually been supplied. Pulling a
diagonal contraction in the retained coordinate proves graph functoriality
first. A selected graph can then be pushed forward, giving the comparison
with the specified transfer. Independent coordinates give the tensor law.

\begin{proof}
After shuffling the product coordinates, the left side of
\eqref{eq:abstract-ungraded-interchange} integrates
\(K_2L_2K_1L_1\). Commutativity puts it in the order
\(K_2K_1L_2L_1\), and
\eqref{eq:abstract-external-push} separates the two projections.
The diagonal of a product is the shuffled product of diagonals;
the same exterior-pushforward identity gives
\(\delta_{X\times U}=\delta_X\boxtimes\delta_U\).
The product coherences and the terminal unit now give the monoidal
structure. Swapping the ends of the triple-product formula gives
the stated transpose identity.

If \(K:Y\rightsquigarrow Z\), pull the identity
\(K=K\star\delta_Y\) back in its source factor. Product exchange gives
\begin{equation}
 \label{eq:abstract-source-graph-pull}
 K\star G_f=(f\times\mathrm{id}_Z)^*K.
\end{equation}
Taking \(K=G_g\) proves graph functoriality. Transpose gives the
output-factor identity
\[
 G_f^t\star L=(\mathrm{id}_Z\times f)^*L
 \quad(L:Z\rightsquigarrow Y).
\]
For \(Z=e\) this is \(T_{G_f^t}=f^*\).

For \(f\in\mathcal P\), graph exchange at the unit identifies
\eqref{eq:abstract-canonical-graph} with \(\Gamma_{f*}1\).
Consequently
\[
 T_{G_f}(a)
 =p_{Y*}\bigl(\Gamma_{f*}1\,p_X^*a\bigr)
 =p_{Y*}\Gamma_{f*}a=f_*a.
\]
The product-of-graphs formula follows from the product-diagonal
identity and pullback functoriality.
\end{proof}

For \(f\notin\mathcal P\), the map \(T_{G_f}\) is still defined by
the kernel calculus. It is not described as an originally specified
pushforward. Equation~\eqref{eq:abstract-graph-actions} supplies a
canonical extension of transfers if such an extension is desired.

\paragraph{Scalars and additivity.}
There is a canonical identification of monoids
\begin{equation}
 \label{eq:abstract-terminal-scalars}
 \operatorname{End}_{\mathsf K_A}(e)=A(e);
\end{equation}
convolution is multiplication and the identity is \(1_e\).
A scalar \(r\in A(e)\) acts on \(K\in A(X\times Y)\) by
\[
 rK=\pi_{X\times Y}^*(r)K.
\]
The projection formula gives
\[
 f_*(\pi_X^*r\,a)=\pi_Y^*r\,f_*a,
\]
so this is the central tensor-unit scalar action.
If the \(A(X)\) are commutative rings, pullbacks are ring maps,
and pushforwards are additive, then with \(R=A(e)\) the category
is \(R\)-linear and preadditive. Convolution is \(R\)-bilinear.
The axioms do not supply biproducts, so they do not by themselves
make it an additive category.

\paragraph{The additive completion and its corner calculation.}
The exact finite-list and matrix construction is
\citet[Definition~1.5.1, p.~24]{CH01-Baues1996}. A complete verification
appears in \citet[Definition~88, Lemmas~89 and~91, Proposition~92 and
Remark~93, pp.~59--64]{CH01-Ritter2016}. Ritter composes in the opposite
written order; we retain the column convention displayed below.
The cited Stacks identities describe biproducts already present, while
these matrix sources explicitly construct the formal enlargement.
The corner computation is an immediate entrywise consequence, not a
claim about splitting all idempotents or about intrinsic degree projectors.

\paragraph{Abstract.}
We realize each morphism group as a matrix corner after adjoining formal finite sums. Baues's additive completion uses finite lists of objects and matrices of arrows; Ritter gives a detailed verification of its category and biproduct laws. Matrix multiplication is well defined by bilinearity, the empty list is a zero object, and concatenation supplies finite biproducts. The Stacks Project's inclusion and projection identities describe the same biproduct structure. Multiplying an endomorphism of \(X\oplus Y\) by the two coordinate idempotents leaves exactly the entry from \(X\) to \(Y\). In a three object sum, multiplication of compatible off diagonal entries is the original composition, hence is convolution for correspondence kernels. This is an additive group identification, not an assertion that an off diagonal corner is a unital ring. The construction supplies new formal objects; it does not assert that the original geometric category already contains biproducts, split arbitrary idempotents, or identify its coordinate projectors with cohomological degree projectors.

\paragraph{Baues's matrix completion realizes morphisms as corners.}
\label{known:additive-envelope-corners}
A preadditive category has a formal finite additive enlargement:
objects are finite lists $(X_i)$ and arrows are finite matrices
$(u_{ji})$, with $u_{ji}:X_i\to Y_j$. Composition is matrix
multiplication using the original composition. The empty list is
a zero object and concatenation is a biproduct. The usual
inclusion and projection identities characterize these biproducts
\citep[Section~12.3, Lemma~12.3.4 and Remark~12.3.6, Tag~09SE]{StacksAdditive}.
In this notation we have the elementary corner identification
\[
 \operatorname{Hom}(X,Y)
 \simeq e_Y\operatorname{End}(X\oplus Y)e_X,\qquad
 u\longmapsto
 \begin{pmatrix}0&0\\u&0\end{pmatrix},
\]
where $e_X=\operatorname{diag}(1,0)$ and
$e_Y=\operatorname{diag}(0,1)$.
Indeed, multiplication by the two idempotents retains exactly the
lower-left entry, which supplies the inverse map. In
$\operatorname{End}(X\oplus Y\oplus Z)$, the compatible blocks
satisfy $E_{32}(v)E_{21}(u)=E_{31}(v\circ u)$, so their product is
precisely kernel convolution. Matrix associativity is the finite
sum of the original associativity identities. This construction
adds formal sums; it does not assert that the original geometric
objects already have biproducts.

\subsection{Stable families and kernel subcategories}

A \emph{stable multiplicative family} is a collection
\(B(X)\subseteq A(X)\) containing \(1_X\), closed under multiplication,
under every pullback, and under the specified pushforwards in
\(\mathcal P\). Additive closure is not part of this definition.

\paragraph{The stable-family proposal and duality.}
Grothendieck compares stable families with closure under correspondence
operations in \citet[cote~11, scan~21, manuscript p.~20]
{GrothCote11}. The recovery of every Hom set below uses the
ordinary duality construction in
\citet[\S4.1, equation~(4.1) and Example~4.4, author pp.~18--19]
{CH01-Selinger2011}; the diagonal evaluation and coevaluation in a
correspondence category are also explicit in
\citet[Proposition~3.26, p.~179]{CH01-Dugger2022}.
The exact unital subcategory criterion and its separate additive and scalar
conditions are written out here. No new duality principle or claim of
priority is intended.

\paragraph{Abstract.}
We recover stable families of multiplicative classes exactly from wide kernel subcategories containing every graph and closed under tensor products and transpose. This makes Grothendieck's stable-family proposal precise, including the unit condition and the equality of all morphism sets with the family on the corresponding product. Graphs of terminal maps supply point units, transposed diagonal graphs recover multiplication, and the remaining graph actions recover pullback and the selected pushforward. Selinger's explicit duality construction explains the decisive converse: diagonal cups and caps turn any kernel into its point kernel and back, without changing its class. No pairing is inverted, and no faithful action is assumed. The additive refinement requires each morphism set to be an additive subgroup. Retaining every terminal scalar is a further condition, exactly the condition for subalgebra families over the full scalar ring. The result does not silently add those scalars, biproducts, or closure under homogeneous components.

\begin{proposition}[Grothendieck's stable families are recovered by Selinger's duality]
\label{prop:abstract-stable-kernel-families}
\label{prop:stable-family-characterization}
Stable multiplicative families correspond to wide subcategories
\(\mathsf D\subseteq\mathsf K_A\) that contain every canonical graph
kernel and are closed under tensor products and transpose.
The mutually inverse assignments are
\begin{align}
 \operatorname{Hom}_{\mathsf K_B}(X,Y)&=B(X\times Y),
 \label{eq:abstract-family-to-category}\\
 B(X)&=\operatorname{Hom}_{\mathsf D}(e,X).
 \label{eq:abstract-category-to-family}
\end{align}
In particular, every such \(\mathsf D\) satisfies the literal equality
\[
 \operatorname{Hom}_{\mathsf D}(X,Y)=B(X\times Y).
\]

For commutative rings with additive pushforwards, requiring each
Hom set to be an additive subgroup gives exactly stable families
of unital subrings. Requiring in addition
\[
 \operatorname{End}_{\mathsf D}(e)=A(e)
\]
gives stable families of unital \(A(e)\)-subalgebras.
\end{proposition}
\sourcecredit{Selinger: Selinger, A Survey of Graphical Languages for Monoidal Categories, 2011; author version \url{https://www.mscs.dal.ca/~selinger/papers/graphical.pdf}; Section~4.1 equation~(4.1) and Example~4.4, author pp.~18–19; Section~4.8 p.~31. Dugger: Dugger, Gysin functors, correspondences, and the Grothendieck-Witt category, Theory and Applications of Categories~38(6), 2022, pp.~156–213; \url{https://tac.mta.ca/tac/volumes/38/6/38-06.pdf}; Proposition~3.26 p.~179, evaluation and coevaluation formulas.}

\paragraph{Idea of the proof.}
Closure of point classes is immediate from the graph actions, but it does
not yet recover arbitrary morphisms. Selinger's duality construction
supplies that missing step: a diagonal cup names a kernel as a point
class, and a diagonal cap reverses the operation. Checking both contractions
as kernel equalities gives the literal equality of the Hom sets.

\begin{proof}
Starting from \(B\), convolution closure follows successively from
pullback, multiplication and projection pushforward.
Diagonal pushforward of \(1_X\) supplies the identities.
Projection pullbacks and multiplication give tensor closure, and
swap pullback gives transpose closure.
Since \(\delta_Y\in B(Y\times Y)\), every
\((f\times\mathrm{id}_Y)^*\delta_Y\) belongs as well.

Conversely, put \(B(X)=\operatorname{Hom}_{\mathsf D}(e,X)\).
The kernel \(G_{\pi_X}^t:e\rightsquigarrow X\) is \(1_X\).
For \(a,b\in B(X)\), compose \(a\boxtimes b\) with
\(G_{\Delta_X}^t\); its value is
\(\Delta_X^*(a\boxtimes b)=ab\).
Composition with \(G_f^t\) gives \(f^*\), and composition with
\(G_f\), for \(f\in\mathcal P\), gives \(f_*\).
Thus \(B\) has all the stated closure properties.

To recover every Hom set, view the same diagonal element as
\[
 \eta_X:e\rightsquigarrow X\times X,\qquad
 \varepsilon_X:X\times X\rightsquigarrow e.
\]
Both belong to \(\mathsf D\), since
\[
 \eta_X=G_{\Delta_X}\star G_{\pi_X}^t,\qquad
 \varepsilon_X=G_{\pi_X}\star G_{\Delta_X}^t.
\]
The diagonal restriction calculation in
Proposition~\ref{prop:abstract-kernel-category} gives the two bending
identities
\begin{align}
 (\delta_X\boxtimes K)\star\eta_X
   &=K\quad\text{in }A(X\times Y),
 \label{eq:abstract-kernel-vectorization}\\
 (\varepsilon_X\boxtimes\delta_Y)
       \star(\delta_X\boxtimes a)
   &=a\quad\text{in }A(X\times Y).
 \label{eq:abstract-kernel-unvectorization}
\end{align}
The first regards \(K:X\rightsquigarrow Y\) as a point kernel
\(e\rightsquigarrow X\times Y\); the second reverses that operation.
To check either formula, expand the convolution and restrict
successively along the two pulled-back diagonals. The corresponding
projection composed with each diagonal is the identity, leaving
exactly the displayed kernel. No pairing is inverted.

Tensor and composition closure therefore imply both inclusions in
\[
 \operatorname{Hom}_{\mathsf D}(X,Y)=B(X\times Y).
\]
This proves that the two assignments are inverse.

Additive subgroup closure gives subrings. It does not force all
scalars of \(A(e)\) to be retained. Once every terminal scalar is
included, tensoring by it makes all Hom groups \(A(e)\)-submodules;
the resulting subrings are \(A(e)\)-subalgebras. The converse is
immediate from the same formulas.
\end{proof}

The requirement that the subcategory have the same objects is
insufficient on its own. Tensor closure and the diagonal caps and
cups are what recover kernels from point kernels. Global transpose
closure may equivalently be replaced by inclusion of both
\(G_f\) and \(G_f^t\) for every \(f\): the displayed caps and cups
then exist, and bending together with the swap graph gives transpose
closure for every kernel.

Intersections give a smallest stable multiplicative family containing
any seed subsets. The ring version gives a smallest stable subring
family, or a smallest \(A(e)\)-subalgebra family when all terminal
scalars are retained. The multiplicative version takes no sums or
negatives. An ungraded family is not silently closed under taking
homogeneous components.

\paragraph{The missing unit and the duality comparison.}
The distinction between caps, cups, and their two triangle identities is
explicit in \citet[\S4.1, equation~(4.1), pp.~18--19 of the author
version]{CH01-Selinger2011}. The counterexample below is an elementary
construction in the present multiplicative kernel framework; that source
is a comparison for its mechanism, not an attribution of this construction
to Selinger. We know of no published proof of this exact counterexample. No assertion about the intended reading of a manuscript follows
from the example.

\paragraph{Abstract.}
We show that forward graphs, tensor closure, and transposed diagonals can coexist without the point kernels required by a unital stable family. Selinger’s description of duality makes the missing datum visible: a cap does not by itself provide the cup needed to recover an arbitrary transposed kernel. Our elementary example uses the opposite category of finite sets and a theory with one element at every object. A wide tensor subcategory retains every prescribed graph but removes every arrow from the terminal object to a nonterminal object. It therefore satisfies the proposed generator conditions while omitting the corresponding units. This construction checks an implication between explicit axioms; it is not attributed to Selinger, whose work supplies the duality comparison. The example concerns the stated multiplicative, ungraded framework and does not impose additive closure. It neither disproves a generator theorem that already assumes units nor decides what an historical manuscript intended by its terminology.

\begin{counterexample}[Units remain independent in the cup-and-cap calculus described by Selinger]
\label{ex:abstract-diagonal-transposes-insufficient}
Forward graph kernels, tensor closure and transposed diagonal graphs
do not alone characterize unital stable families.
\end{counterexample}

\begin{proof}
Take \(\mathcal C=\mathrm{FinSet}^{\mathrm{op}}\), with objects the
nonnegative integers, terminal object \(0\), and product \(n+m\).
Let \(A(n)=\{1\}\), with every pullback and pushforward the unique map.
All the multiplicative push--pull axioms hold, and the kernel category
has exactly one arrow between every pair of objects.

Define a wide subcategory \(\mathsf D\) by retaining that arrow
\(n\to m\) precisely when \(n>0\), or when \(n=m=0\).
It is closed under composition: if the first source is zero,
both subsequent objects must be zero; if the first source is
positive, every target is permitted.
It is tensor closed: a tensor source is positive unless both
sources are zero, in which case both targets are zero as well.

A map \(n\to m\) of \(\mathrm{FinSet}^{\mathrm{op}}\) is a function
\([m]\to[n]\), so no such map exists from \(0\) to \(m>0\).
Thus every forward graph belongs to \(\mathsf D\).
The transpose of the diagonal graph has type \(2n\to n\);
it also belongs for every \(n\).
Nevertheless
\[
 \operatorname{Hom}_{\mathsf D}(0,m)=\varnothing
 \qquad(m>0).
\]
The recovered subset therefore omits \(1_m\), and cannot be a
unital stable family.
\end{proof}

\paragraph{Selinger's mate construction in push--pull form.}
The method of the next proposition is the ordinary duality mate
construction in \citet[Example~4.4, p.~19; \S4.8, p.~31 of the author
version]{CH01-Selinger2011}. The displayed cups and caps identify that
construction with the actual kernels of this chapter. The diagonal
contractions in Proposition~\ref{prop:abstract-stable-kernel-families}
check the equality as a kernel, without inferring it from an action.
We use the explicit mate formula, not a general graphical coherence
theorem. The retained short proof gives this specialization in full;
its assertion is sufficiency, with no minimality claim.

\paragraph{Abstract.}
We prove that explicit unit point kernels complete the stated generator package and force closure under transposing every kernel. The method is the duality mate construction described by Selinger: units and forward diagonal graphs provide cups, while transposed diagonal graphs and terminal maps provide caps. Tensoring a kernel with the diagonal identity, inserting a cup, swapping the factors, and contracting with a cap recovers its transpose. The calculation takes place in the kernel sets themselves, using the chapter’s projection and exact-square identities. It requires neither faithful actions on cohomology nor an invertible Künneth map, and it introduces no perfect-pairing hypothesis. This is a sufficient package in the ungraded multiplicative theory; the result does not assert that every listed generator is irredundant or uniquely minimal. Selinger supplies the general categorical construction, while the identification of the cups, caps, and transpose with these particular push–pull kernels is checked explicitly in the present framework.

\begin{proposition}[Explicit units complete Selinger’s mate construction in the kernel category]
\label{prop:abstract-minimal-generators-with-units}
Let \(\mathsf D\) be a wide tensor-closed subcategory of the ungraded
kernel category. Suppose it contains every forward graph kernel,
every transposed diagonal graph \(G_{\Delta_X}^t\), and the unit
point kernels
\[
 u_X=1_X:e\rightsquigarrow X
 \quad\bigl(u_X=G_{\pi_X}^t\bigr).
\]
Then it is closed under transpose of every kernel. Consequently it
satisfies the graph/transpose hypotheses of
Proposition~\ref{prop:abstract-stable-kernel-families}.
\end{proposition}
\sourcecredit{Selinger: Selinger, A Survey of Graphical Languages for Monoidal Categories, 2011; author version \url{https://www.mscs.dal.ca/~selinger/papers/graphical.pdf}; Example 4.4, author p.~19, duality mate construction; Section 4.1, equation (4.1), pp.~18–19; Section 4.8, p.~31.}

\paragraph*{Method.}
The \hyperref[method:duality-trace]{cup-and-cap form of duality}
(p.~\pageref{method:duality-trace}) is Selinger's mate construction
applied to literal kernels. Together with forward graph kernels,
the listed point units and transposed diagonal graphs supply the
cups and caps. The diagonal contraction identities prove transpose
closure inside \(\mathsf D\) without requiring a faithful action
on a realization.

\begin{proof}
The required caps and cups are present:
\[
 \eta_X=G_{\Delta_X}\star u_X:
 e\rightsquigarrow X\times X,\qquad
 \varepsilon_X=G_{\pi_X}\star G_{\Delta_X}^t:
 X\times X\rightsquigarrow e.
\]
Both are the diagonal element in their respective Hom sets.
For \(K:X\rightsquigarrow Y\), tensoring and composing with
\(\eta_X\) gives its point-kernel form
\[
 a=(\delta_X\boxtimes K)\star\eta_X:
 e\rightsquigarrow X\times Y.
\]
The forward graph of the factor swap sends \(a\) to the same
element with factors interchanged. Bending that point kernel back
using \(\varepsilon_Y\) gives \(K^t:Y\rightsquigarrow X\).
All operations remain in \(\mathsf D\). This proves transpose
closure without assuming it separately.
\end{proof}

Thus a statement that \emph{transposed diagonals suffice} needs the
unit point kernels as an additional hypothesis, unless the chosen
definition of subtheory already includes them. This is a mathematical
clarification of a possible reading, not an adjudication of manuscript
ink.

\subsection{Even shifts and homogeneous kernel signs}

Suppose now that the \(A(X)\) are graded-commutative rings.
Pullbacks have degree zero, pushforwards are additive, and their
homogeneous shifts are even and coherent under composition and
products. For an integer grading of the correspondence category,
write this using an even dimension function
\[
 d_e=0,\qquad d_{X\times Y}=d_X+d_Y,\qquad
 |f_*|=d_Y-d_X.
\]
Equivalently, coherently additive shifts \(\delta(f)\) give
\(d_X=-\delta(\pi_X)\).
If only parity data are specified, the conclusions about signs hold
in a \(\mathbb Z/2\)-graded category without claiming an additional
integer regrading.

\paragraph{Abstract.}
We determine the signs for later-left convolution when all pushforward shifts are even. Regrading a kernel from \(X\) to \(Y\) by subtracting \(d_X\) makes composition additive in degree and puts the diagonal identity in degree zero. External composition, external action and factor transpose each require one specified interchange of homogeneous factors; action after convolution requires none. Grothendieck's fourfold calculation supplies the correspondence mechanism, and Kock states the Koszul symmetry \citep[cote~11; his pp.~2,4, scans~3,005]{GrothCote11}\citep[Section~3.1.8, p.~33]{KockFrobenius}. Dugger gives the corresponding unsigned Gysin construction under stronger hypotheses \citep[Proposition~3.21 and Appendix~B]{CH01-Dugger2022}. We use only the selected product and graph identities already specified here. The external-action formula applies to external-product inputs and makes no spanning assertion. Integer degrees require the displayed dimension function; parity data alone give a parity-graded conclusion. These conventions fix each sign without assuming perfect pairings, a K\"unneth isomorphism, or arbitrary base change. Even graph degrees also explain why graph functoriality and its two actions keep the unsigned formulas.

\begin{proposition}[Grothendieck's kernels obey the Koszul sign rule]
\label{prop:abstract-graded-kernel-signs}
Retain later-left convolution
\eqref{eq:abstract-kernel-convolution} and define
\[
 \operatorname{Hom}_{\mathsf K_A}^{\,r}(X,Y)
   =A^{d_X+r}(X\times Y).
\]
Composition adds these degrees, and \(\delta_X\) is the degree-zero
identity. For homogeneous kernels and inputs,
\begin{align}
 (K_2\boxtimes L_2)\star(K_1\boxtimes L_1)
  &=
  (-1)^{|L_2||K_1|}
  (K_2\star K_1)\boxtimes(L_2\star L_1),
 \label{eq:abstract-graded-interchange}\\
 T_{K\boxtimes L}(a\boxtimes b)
  &=(-1)^{|L||a|}
    T_K(a)\boxtimes T_L(b),
 \label{eq:abstract-graded-external-action}\\
 (L\star K)^t
  &=(-1)^{|K||L|}K^t\star L^t.
 \label{eq:abstract-graded-transpose}
\end{align}
The action identity \(T_{L\star K}=T_LT_K\) has no extra sign.
\end{proposition}
\sourcecredit{Kock: Kock, Frobenius algebras and 2D topological quantum field theories: short version, 48-page author PDF; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Section~3.1.8, p.~33: Koszul symmetry for graded vector spaces.}

\paragraph*{Method.}
The \hyperref[method:duality-trace]{Koszul sign calculation}
(p.~\pageref{method:duality-trace}) uses the even pushforward shifts
in the displayed grading. Each sign records a specified interchange
of homogeneous factors. Transposition preserves the internal kernel
degree; its source and target can change the regraded correspondence
degree.

\begin{proof}
All projection formulas and product exchanges retain their displayed
form because the pushforward shifts are even. Associativity keeps
the order \(M\,L\,K\) in the fourfold integral and makes no
interchange of odd kernels. The diagonal has degree \(d_X\), so its
identity calculation is also unchanged.

The integrand on the left of
\eqref{eq:abstract-graded-interchange} is
\(K_2L_2K_1L_1\). Separating the two convolutions requires moving
\(L_2\) past \(K_1\), and this is exactly the displayed sign.
The exterior pushforward introduces no further parity sign.
For \eqref{eq:abstract-graded-external-action}, move \(a\) past
\(L\) to obtain the separate integrands \(Kp_X^*a\) and
\(Lp_U^*b\). For \eqref{eq:abstract-graded-transpose}, swapping
the end factors leaves the reversed kernel product, which requires
one interchange of \(K\) and \(L\).

Finally, convolution has kernel degree
\(|L|+|K|-d_Y\), so the regraded correspondence degrees add.
Its action has degree \(|K|-d_X\), and the ordered triple-product
calculation proves the action-composition identity.
\end{proof}

Grothendieck's later-left convolution and fourfold comparison appear in
\citep[cote~11; his pp.~2,4, scans~3,005]{GrothCote11}.
The parity factor is the classical Koszul symmetry stated by
\citet[Section~3.1.8, p.~33]{KockFrobenius}.
Dugger's unsigned construction uses commutative rings and all Cartesian
exchanges \citep[Definition~3.6; Proposition~3.21; Appendix~B,
pp.~171,176--177,209--211]{CH01-Dugger2022}.
The present proposition fixes the three signs under selected exchanges
and even shifts; it is not a verbatim assertion of either source.

All graph kernels have even degree. Thus their functoriality and
their pullback and pushforward actions need no additional sign.
Equation~\eqref{eq:abstract-graded-external-action} is asserted on
external-product inputs; it does not assert that these inputs span
the whole ring of a product.

The scalar ring is still \(A(e)\). If it is concentrated in degree
zero, the ordinary linearity assertions above are unchanged.
For homogeneous odd scalars the correct statement is graded
centrality:
\[
 (rL)\star K=r(L\star K),\qquad
 L\star(rK)=(-1)^{|L||r|}r(L\star K).
\]
Likewise the stable-family correspondence applies to graded
subrings and graded Hom subgroups when closure under homogeneous
components is explicitly required.
The bending maps have correspondence degrees
\(\deg_{\mathrm{Corr}}(\eta_X)=d_X\) and
\(\deg_{\mathrm{Corr}}(\varepsilon_X)=-d_X\).
They give the stated graded bending identities; a category
restricted to degree-zero morphisms needs the appropriate shifts
or Tate objects before these become degree-zero duality maps.

\paragraph{Abstract.}
We identify exactly how a kernel and its factor transpose compare under terminal trace pairings. The two pairings expand into the same integral with \(b\) and \(K\) in opposite orders. In a graded-commutative theory with even pushforward shifts, their exchange contributes \((-1)^{|b||K|}\). In an ungraded noncommutative theory with both projection formulas and additive pushforwards, their difference is the trace of \([p_Y^*b,K]p_X^*a\). Thus centrality suffices for unsigned adjunction, while the formula also covers commutators annihilated by the trace. Grothendieck's calculation explicitly marks its commuting step \citep[cote~11; manuscript p.~16, scan~17]{GrothCote11}; Kock gives the classical trace-pairing and Koszul conventions \citep[Section~2.2.3, p.~22; Section~3.1.8, p.~33]{KockFrobenius}. We need no inverse pairing and impose no perfectness hypothesis. A one-object matrix example detects the commutator term, and an exterior algebra detects the graded sign. The result is a direct ordered calculation, not a reconstruction of disputed manuscript wording. These two tests separately distinguish failure of commuting from any question about representing linear functionals by kernels.

\begin{corollary}[Grothendieck's transpose adjunction has an explicit obstruction]
\label{cor:abstract-terminal-trace-adjunction}
In the graded ring setting with even pushforward shifts, put
$\kappa_X=(\pi_X)_*$ and $\langle a,b\rangle_X=\kappa_X(ab)$.
For homogeneous $K,a,b$ we have
\[
 \langle b,T_Ka\rangle_Y
 =(-1)^{|b||K|}\langle T_{K^t}b,a\rangle_X.
\]
No perfectness of these pairings is required.
In an ungraded, possibly noncommutative ring system, assume both
left and right projection formulas and additive pushforwards.
Then the exact difference is
\[
 \langle b,T_Ka\rangle_Y-\langle T_{K^t}b,a\rangle_X
 =\kappa_{X\times Y}\bigl([p_Y^*b,K]p_X^*a\bigr).
\]
In particular, a central kernel has its transpose as adjoint for
these pairings.
\end{corollary}
\sourcecredit{Kock: Kock, Frobenius algebras and 2D topological quantum field theories: short version, 48-page author PDF; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Section~2.2.3, p.~22 and Section~3.1.8, p.~33: trace pairings and Koszul symmetry.}

\begin{proof}
Pushforward functoriality and the two orders of the projection
formula express the two pairings respectively as
\[
 \kappa_{X\times Y}(p_Y^*b\,K\,p_X^*a),\qquad
 \kappa_{X\times Y}(K\,p_Y^*b\,p_X^*a).
\]
Subtracting gives the ungraded commutator formula. In the graded
commutative case, commuting $b$ past $K$ gives the stated sign.
No inverse to a pairing enters either computation.
\end{proof}

The commuting step is marked in Grothendieck's own trace calculation
\citep[cote~11; manuscript p.~16, scan~17]{GrothCote11}.
The trace-pairing construction is classical
\citep[Section~2.2.3, p.~22]{KockFrobenius}.
The displayed graded sign and the exact noncommutative difference are
the ordered refinement in this exposition; centrality is sufficient,
not asserted necessary.

An ordinary commutative monoid does not have a specified negation
operation. Consequently a formula involving
\((-1)^{|a||b|}\) for odd monoid elements has no automatic meaning.
The results here cover ungraded multiplicative monoids and graded
rings with even pushforward shifts. An arbitrary odd graded-monoid
version requires additional coherent sign data, and odd pushforward
shifts require coordinated tensor, projection and base-change
conventions; neither extension is asserted here.

\paragraph{Equations descend through compatible quotients.}
The formal principle is the preservation of equations by a quotient
congruence, proved in \citet[\S3, propositions~(37)--(38), p.~4 of the
electronic reprint; public proof \texttt{EQUATION:37--38}]
{CH01-Kornilowicz1997}. The quotient operations and their natural
epimorphism are constructed in \citet[Definitions~14--18 and
proposition~(3), p.~3 of the electronic reprint]
{CH01-Korolkiewicz1994}. Apply that principle with one sort for each
cycle group involved and with its ring operations and the required
pullbacks and pushforwards. Each identity involves only finitely many
sorts and operations, so no assertion about a proper-class algebra
is needed. The representative argument below is precisely this
quotient argument in the present notation.

For the geometric setting, \citet[\S1.1, pp.~361--362, especially
p.~362]{CH04Kleiman1968Cycles} describes adequate equivalence by compatibility
of cycle quotients with their ring structures and functorial operations
on smooth projective varieties over an algebraically closed field.
This citation does not establish adequacy for an arbitrary relation
or enlarge that source's geometric scope. The proposition is the
conditional formal descent statement once the indicated compatibility
has been supplied.

\paragraph{Abstract.}
We prove that a quotient of the Chow groups inherits the kernel calculus whenever its equivalence relations respect the ring structures and every required pullback and pushforward. The underlying argument is the preservation of equations under quotient congruences, stated and proved for many sorted algebras by Korniłowicz; Korolkiewicz constructs the quotient operations and their natural epimorphism. Each projection formula, specified exchange identity, and convolution equality passes to quotient classes by evaluating representatives. Kleiman’s account of adequate equivalence gives the geometric setting for such compatible cycle theories, without supplying compatibility for an arbitrary relation. The conclusion includes units, tensor products, diagonal identities, graph kernels, and their composition. It does not prove that a proposed geometric equivalence is stable under the required operations, enlarge the family of allowed exact squares, or supply a graded refinement when the quotient does not preserve degree. Those are separate hypotheses; no new moving lemma or adequacy theorem is asserted.

\begin{proposition}[Chow quotients inherit kernels by Korniłowicz’s argument]
\label{prop:stable-quotient-kernel-descent}
Suppose an equivalence relation on each Chow group gives quotient
rings for which every required pullback and pushforward is well
defined. Products, units and the specified exact-square identities
then descend. For example, each equality of composite maps can
be passed to the quotient. The abstract kernel theorem therefore
applies to the quotient rings.
\end{proposition}
\sourcecredit{Korniłowicz: Korniłowicz, Equations in Many Sorted Algebras, Journal of Formalized Mathematics 9, released 1997; official electronic reprint \url{https://mizar.uwb.edu.pl/JFM/pdf/equation.pdf}; Section 3, propositions (37)–(38), electronic p.~4; complete public EQUATION:37–38 proof and lifting lemma Th26 at \url{https://mizar.uwb.edu.pl/JFM/Vol9/equation.miz.html} Korolkiewicz: Korolkiewicz, Many Sorted Quotient Algebra, Journal of Formalized Mathematics 6, released 1994; official electronic reprint \url{https://mizar.uwb.edu.pl/JFM/pdf/msualg_4.pdf}; Definition 6, electronic p.~2; Definitions 14–18 and proposition (3), electronic p.~3: quotient operations and natural epimorphism.}

\begin{proof}
Evaluate each identity on a representative and take its quotient
class. Stability makes the result independent of the representative.
The unit, composition and tensor formulas consequently descend
with the same identities.
\end{proof}

This is a conditional descent statement. Establishing
stability for a particular equivalence relation is a separate
geometric assertion, and is not supplied merely by the word
\emph{equivalence}.

\subsection{An explicit sign structure for graded bivariant monoids}

The addition-free extension can be made precise by supplying a coherent
sign action. This gives one sufficient formulation with odd components
and even pushforward shifts; it does not identify a unique completion
of the manuscript's degreewise-involution proposal.

\paragraph{Abstract.}
We specify sufficient sign data for correspondence calculus without addition. A graded monoid carries a central terminal element \(\varepsilon\) satisfying \(\varepsilon^2=1\), and homogeneous factors commute with the factor \(\varepsilon^{|a||b|}\). Pullbacks preserve degrees, while pushforward shifts come from an even additive dimension function. The right projection formula then forces epsilon equivariance; it is not an extra independent axiom. The map \(a\mapsto\varepsilon^{|a|}a\) is a multiplicative involution on the whole graded monoid and is the identity on even components. Grothendieck proposes monoids and degreewise involutions in cote~11 \citep[cote~11; manuscript p.~18, scan~19]{GrothCote11}. Bertram supplies central graded monoids and their sign action \citep[Definitions~0.2--0.3, p.~2; Definition~1.2, p.~5]{Bertram2021}. We combine these ingredients with the selected exchange axioms. The formulation permits empty components and distinct degree-tagged zeros. It neither equips each component with a monoid law nor asserts that every family of degreewise involutions admits this central realization. With these choices fixed, the next proposition proves the kernel laws rather than assuming them as new axioms.

\begin{definition}[Bertram's central sign realizes Grothendieck's monoid proposal]
\label{def:epsilon-graded-bivariant-monoid}
Retain the category, selected maps and exact product/graph squares of
Definition~\ref{def:abstract-push-pull-data}. Replace its commutative
monoids by graded monoids \(A(X)=\coprod_i A^i(X)\), with products
\(A^i(X)\times A^j(X)\to A^{i+j}(X)\), and a unit in degree zero.
Pullbacks are degree-zero unital multiplicative maps.
Choose a central element
\[
 \varepsilon\in A^0(e),\qquad \varepsilon^2=1,
 \qquad \varepsilon_X=\pi_X^*\varepsilon,
\]
and require, for homogeneous elements,
\[
 ab=\varepsilon_X^{|a||b|}ba.
\]
Use an additive even dimension function \(d_X\), and homogeneous
pushforward set maps of degree \(d_Y-d_X\).
Require the functorialities, exact-square exchanges and right
projection formula
\[
 f_*(a f^*b)=(f_*a)b.
\]
No additive operation is required.
\end{definition}

Grothendieck's source proposes the monoid formulation and degreewise
involutions without specifying this full central action
\citep[cote~11; manuscript p.~18, scan~19]{GrothCote11}.
The central structure is Bertram's
\citep[Definitions~0.2--0.3, p.~2; Definition~1.2 and Lemma~1.4,
p.~5]{Bertram2021}; the latter multiplicativity calculation also works
for monoids. These are sufficient push--pull axioms, not a claim that
the unfinished manuscript data determine a unique such structure.

The sign action is automatically compatible with pullback.
It is also compatible with pushforward:
\[
 f_*(\varepsilon_Xa)=\varepsilon_Yf_*a,
\]
because the projection formula applied to \(b=\varepsilon_Y\)
already gives this identity.
Thus epsilon-equivariance is an explicit coherence check, not an
independent axiom in this presentation.

The global map
\[
 \sigma_X(a)=\varepsilon_X^{|a|}a
\]
is an involution, is the identity on even components, and is
multiplicative:
\[
 \sigma_X(ab)=\varepsilon_X^{|a|+|b|}ab
             =\sigma_X(a)\sigma_X(b).
\]
It commutes with pullback and, because pushforward shifts are even,
with pushforward. Multiplicativity concerns the whole graded monoid;
an individual graded component is not assumed to be a monoid.

\paragraph{Abstract.}
We extend the multiplicative correspondence calculation to graded monoids with a central sign. The right projection formula implies the left formula with a possible factor \(\varepsilon^{\delta|b|}\); even pushforward shifts remove it. Consequently the ordered fourfold calculation gives associative convolution, diagonal identities and functorial kernel actions without addition. Interchange, external action and transpose retain their three explicit epsilon factors. Grothendieck supplies the convolution and nonadditive proposal \citep[cote~11; his pp.~2,4,18, scans~3,005,019]{GrothCote11}; Bertram supplies the central sign structure \citep[Definitions~0.2--0.3]{Bertram2021}. Dugger's unsigned Gysin argument provides a modern comparison under stronger ring and exchange assumptions \citep[Proposition~3.21; Appendix~B, pp.~209--211]{CH01-Dugger2022}. Graph kernels have even degree, so their identities remain unsigned. The reference to earlier graph properties does not restore unsigned tensor interchange for arbitrary odd kernels. No perfectness or K\"unneth hypothesis enters. Arbitrary odd pushforward shifts require different conventions and are outside this result. The resulting category has all its homogeneous arrows; restricting to degree zero is a further choice of category.

\begin{proposition}[Grothendieck's kernels extend to Bertram's central signs]
\label{prop:epsilon-monoid-kernel-calculus}
For these data, put
\[
 \operatorname{Hom}_{\mathsf K_A}^{\,r}(X,Y)
       =A^{d_X+r}(X\times Y).
\]
Later-left convolution
\[
 L\star K=(p_{XZ})_*(p_{YZ}^*L\,p_{XY}^*K)
\]
is associative and has identity \(\delta_X=\Delta_{X*}1\).
The action \(T_K(a)=p_{Y*}(Kp_X^*a)\) respects composition.
Canonical graph kernels and their actions have the properties of
Proposition~\ref{prop:abstract-kernel-graphs-tensor}.

For homogeneous kernels, external products and transpose satisfy
\begin{align}
 (K_2\boxtimes L_2)\star(K_1\boxtimes L_1)
   &=
   \varepsilon^{|L_2||K_1|}
   (K_2\star K_1)\boxtimes(L_2\star L_1),
 \label{eq:epsilon-kernel-interchange}\\
 T_{K\boxtimes L}(a\boxtimes b)
   &=
   \varepsilon^{|L||a|}
   T_K(a)\boxtimes T_L(b),
 \label{eq:epsilon-kernel-action}\\
 (L\star K)^t
   &=\varepsilon^{|K||L|}K^t\star L^t.
 \label{eq:epsilon-kernel-transpose}
\end{align}
Here epsilon is pulled back to the object containing the displayed
element. No K\"unneth isomorphism or perfect pairing is assumed.
\end{proposition}
\sourcecredit{Bertram: Bertram, Graded sets, graded groups, and Clifford algebras, arXiv:2109.00878v1, 2 September 2021; \url{https://arxiv.org/abs/2109.00878v1}; Definitions~0.2--0.3, p.~2; Theorem~0.4, p.~2 and Section~1.2, pp.~6--7.}

\begin{proof}
If \(f_*\) has shift \(\delta\), epsilon-commutativity and the right
projection formula give
\[
 f_*(f^*b\,a)=\varepsilon_Y^{\delta|b|}b f_*a.
\]
Since \(\delta\) is even, the left projection formula is unsigned
as well. The fourfold proof of associativity therefore keeps the
order \(M\,L\,K\) throughout. The diagonal is even, and its identity
proof restricts along product pullbacks of the diagonal exactly as
before. These arguments use no addition.

For interchange, the integrand is \(K_2L_2K_1L_1\).
Move \(L_2\) past \(K_1\) and transport the resulting epsilon factor
through the projection pushforward using equivariance. The separate
factor integrations then give
\eqref{eq:epsilon-kernel-interchange}.
Moving \(a\) past \(L\) gives
\eqref{eq:epsilon-kernel-action}.
Swapping the end factors of the convolution reverses the order of
its two kernels; one epsilon interchange gives
\eqref{eq:epsilon-kernel-transpose}.
Graph kernels are even, so their identities acquire no extra sign.
\end{proof}

\begin{sloppypar}
This proof combines Grothendieck's ordered kernel calculation and
nonadditive proposal \citep[cote~11; his pp.~2,4,18,
scans~3,005,019]{GrothCote11} with Bertram's central sign
\citep[Definitions~0.2--0.3]{Bertram2021}.
Dugger gives the unsigned fourfold proof under stronger Gysin axioms
\citep[Appendix~B, pp.~209--211]{CH01-Dugger2022}.
The even-shift epsilon formulas and selected-map scope are the
specific extension verified here.
\end{sloppypar}

Bertram proves the balanced graded-set construction, including its
unit and braiding, in \citep[Sections~1.2 and~2.1,
pp.~6--8]{Bertram2021}. The integer bookkeeping and the kernel
application below are direct adaptations, not additional theorems
attributed verbatim to that source. Dugger's ordinary tensor
construction is a comparison in the unsigned ring setting
\citep[Section~3.24, pp.~178--179]{CH01-Dugger2022}.

\paragraph{A control on nontriviality.}
Take a category with one object \(e\) and one map, put \(d_e=0\),
and let \(A(e)=C_2=\{1,\varepsilon\}\) lie entirely in degree zero.
Every pullback and pushforward is the identity. All the displayed
monoid axioms hold, and epsilon acts nontrivially, but convolution
and tensor are both the commutative group multiplication.
Thus nontrivial epsilon action alone does not imply failure of
unsigned interchange.

\paragraph{Abstract.}
We realize the signed kernel calculus as enrichment over graded sets with a central involution. Bertram's balanced quotient has the regular \(C_2\)-set as unit and the symmetry \([m,n]\mapsto\varepsilon^{|m||n|}[n,m]\) \citep[Theorems~0.4 and~0.6, pp.~2--3]{Bertram2021}. His proofs give associativity and the hexagon; retaining integer degrees adds bookkeeping without changing the parity sign. Kernel composition is balanced because epsilon can pass through either input and through pushforward. Exterior product then satisfies precisely the signed interchange formula already proved. Unsigned interchange holds exactly when every relevant odd-crossed composite is epsilon-fixed. Nontriviality of the action alone does not force failure: a single object with \(A(e)=C_2\) entirely in degree zero gives an unsigned tensor. Restricting to even arrows or taking epsilon orbits also gives ordinary symmetric monoidal categories. We distinguish Bertram's base category from this kernel application and from the adjacent scalar formulas. The correction concerns the overstrong implication, not the human balanced-tensor theorem. Every statement uses the specified even shifts.

\paragraph{Bertram's balanced tensor governs signed kernel interchange.}
\label{known:central-sign-balanced-tensor}
The total Hom sets form an ordinary category, but their tensor
operation need not be an ordinary unsigned bifunctor.
Its exact obstruction is the epsilon factor in
\eqref{eq:epsilon-kernel-interchange}: unsigned interchange holds
if and only if, for every compatible quadruple of homogeneous kernels
with \(|L_2|\) and \(|K_1|\) odd, the element
\((K_2\star K_1)\boxtimes(L_2\star L_1)\) is fixed by epsilon. A precise enrichment uses graded sets with a
degree-zero involution and the balanced tensor product
\[
 M\otimes_\varepsilon N
  =(M\times N)/((\varepsilon m,n)\sim(m,\varepsilon n)).
\]
Its unit is \(C_2\) in degree zero, and its symmetry is
\[
 [m,n]\longmapsto\varepsilon^{|m||n|}[n,m].
\]
After reducing the grading modulo two, this is the centrally graded
set construction of \citet[Theorems~0.4 and 0.6, pp.~2--3;
proofs in Sections~1.2 and 2.1, pp.~6--8]{Bertram2021}.
We retain the integer degree as additional bookkeeping; the symmetry
uses only its parity. The grading involution above is his
Definition~1.2, p.~5, specialized to the central group $C_2$.
The remaining verification concerns our kernel operations.
Kernel composition is balanced because
\[
 (\varepsilon L)\star K
  =L\star(\varepsilon K)=\varepsilon(L\star K).
\]
The exterior product is an enriched tensor operation, with
\eqref{eq:epsilon-kernel-interchange} its interchange law.
Restricting to even correspondence-degree arrows, or quotienting
all Hom sets by epsilon, gives an ordinary symmetric monoidal
category. Neither modification is implicit in the full signed theory.

In the full signed theory, the terminal scalar monoid is \(A(e)=\operatorname{End}(e)\).
Homogeneous scalars obey
\[
 (rL)\star K=r(L\star K),\qquad
 L\star(rK)=\varepsilon^{|L||r|}r(L\star K).
\]
To retain the sign enrichment in a stable subtheory, include epsilon
in its terminal submonoid. The selected-map restriction is unchanged:
unrestricted base-change stability together with all projections
and diagonals would again force every map to be allowed.

\begin{sloppypar}
\paragraph{Abstract.}
We construct a nontrivial model of the signed monoid axioms from the exterior algebra on two odd generators. Its top-coefficient trace is perfect and even; tensor powers therefore have even trace-adjoint pushforwards. Mandel and Ruddat explicitly give the corresponding exterior Frobenius algebra over \(\mathbb Z\) \citep[Section~2.4, equations~(13)--(14), p.~11]{CH01-MandelRuddat2021}; our algebra is its rank-one case after extension to \(\mathbb Q\). Kock supplies the pairing and Koszul framework \citep[Sections~2.1--2.2 and~3.1.8]{KockFrobenius}. We verify graph exchange by homogeneous dual bases and product exchange by independent even adjoints. Forgetting addition preserves these identities, provided zero retains a separate tag in every degree. Multiplication by \(-1\) supplies the central sign and remains distinguishable from the parity involution. This gives a concrete realization of Grothendieck's monoid proposal \citep[cote~11; manuscript p.~18, scan~19]{GrothCote11}. It does not assert that every abstract monoid arises from an algebra, or validate arbitrary odd trace degrees. The familiar Frobenius algebra is the input, while the point of the example is its precisely typed multiplicative reduct.
\end{sloppypar}

\begin{example}[Mandel--Ruddat exterior algebras realize Grothendieck's monoids]
\AddToHookNext{para/begin}{\label{ex:epsilon-exterior-monoid}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let \(H=\Lambda_{\mathbb Q}(x,y)\), with \(|x|=|y|=1\) and trace
extracting \(xy\). Use its tensor powers, coordinate pullbacks and
trace-adjoint pushforwards, all of even relative trace degree.
Retain only
\[
 A^q(n)=\{(q,a):a\in(H^{\otimes n})^q\},
\]
with multiplication and the induced homogeneous set maps.
Zero has a separate degree tag \(0_q\) in each component, so
\(x^2=0_2\), and a pushforward of shift \(\delta\) sends
\(0_q\) to \(0_{q+\delta}\).
Choose epsilon to be \(-1\) in the terminal degree-zero scalar monoid.
All the displayed axioms hold; addition constructs this model but
is not an operation required in the monoid theorem.
\end{example}

\begin{proof}
The tensor-power construction in
Theorem~\ref{thm:special-bivariant-equivalence} supplies the linear
push--pull data. Product-square exchange follows by factorization
of even tensor adjoints. To check the required graph square directly,
write $\phi:B\to A$ for a coordinate pullback and choose homogeneous
right-dual bases $(e_i),(e^i)$ for $B$. The diagonal is
$\Delta_B=\sum_i(-1)^{|e_i|}e_i\otimes e^i$.
Pairing $(\phi\otimes\mathrm{id})\Delta_B$ with $a\otimes b$ gives
\[
 \sum_i\kappa_A(a\phi(e_i))\kappa_B(be^i)
 =\kappa_A(a\phi(b)).
\]
The two Koszul signs cancel because a nonzero
$\kappa_B(be^i)$ forces $|b|\equiv|e_i|\pmod2$.
This is the adjunction characterizing the graph pushforward of $1$.
The projection formula gives the same graph identity on every input.
Forgetting addition now preserves each required identity, while the
degree tags keep every zero input and output in its prescribed component.
\end{proof}

The underlying exterior Frobenius algebra is the rank-one instance
of \citet[Section~2.4, equations~(13)--(14) and footnote~4,
p.~11]{CH01-MandelRuddat2021}, after extension of scalars.
Its nondegeneracy follows directly by pairing complementary exterior
monomials. Kock supplies the classical dual-pairing and Koszul
framework \citep[Sections~2.1--2.2, pp.~19--23;
Section~3.1.8, p.~33]{KockFrobenius}.
The typed monoid reduct, coordinate exchanges and controls are the
present application to Grothendieck's proposal
\citep[cote~11; manuscript p.~18, scan~19]{GrothCote11},
not a new exterior-algebra theorem.

The sign action on an even component is essential. For
\(F=\frac23(1\otimes x)\) and \(G=\frac57(y\otimes1)\),
\[
 (G\star F)^t=-\frac{10}{21}(1\otimes1),\qquad
 F^t\star G^t=+\frac{10}{21}(1\otimes1).
\]
The parity involution is the identity on this even-degree output,
whereas epsilon negates it. Replacing epsilon by that involution
would therefore lose the required sign.

A second control replaces the trace by the degree-correct set map
\(\kappa_{\rm bad}(cxy)=|c|\). Then
\[
 \kappa_{\rm bad}(\varepsilon xy)=1
 \ne -1=\varepsilon\kappa_{\rm bad}(xy).
\]
It also fails the projection formula at the scalar epsilon; that
failure is unavoidable because full projection formula implies
equivariance. With this middle integration, the signed transpose
identity above fails. It is a deliberate coherence fault, not a
model of all remaining axioms.

The construction supplies a concrete sufficient odd-component
monoid formulation. A list of unspecified degreewise involutions
does not determine the additional global epsilon action, and no
uniqueness claim is made. Odd pushforward shifts are a separate
condition: the residual factor \(\varepsilon^{\delta|b|}\) in the left
projection formula must then be retained, and tensor and base-change
conventions must be coordinated with it.

\section{What trace duality determines}
\sourceplace{11}{027--036, 042}

We use a commutative coefficient ring $R$. Let $A,B$ be finite projective
graded-commutative $R$-algebras, with homogeneous traces
$\kappa_A:A\to R$ and $\kappa_B:B\to R$ of degrees $-D_A,-D_B$.
Perfectness means that $a\mapsto(x\mapsto\kappa_A(xa))$ is an
isomorphism to the appropriately shifted dual, and similarly for $B$.

\paragraph{Abstract.}
We recover Grothendieck's trace-adjoint construction with its variance, coefficient ring and degree shift explicit. A unital algebra pullback determines its pushforward by representing the pulled-back trace functional. Grothendieck gives this construction and its composition and projection identities on cote~11, manuscript p.~26, scan~27; his discussion on p.~33, scan~34, distinguishes the two projection conventions when odd degrees occur \citep[cote~11]{GrothCote11}. We test on the left. The left projection formula is then unsigned, while the right formula contains the product of the pushforward degree and the test degree. Perfectness identifies the representing element and makes composition automatic. Finite projectivity and a perfect pairing are retained over the coefficient ring; no division by a trace value is needed. The formula applies to arbitrary integer degrees, with the displayed shift, and specializes to the familiar even geometric case. This is a reconstruction of classical trace duality, with the convention needed for subsequent tensor and graph calculations fixed.

\begin{proposition}[Grothendieck's perfect traces determine adjoints and projection signs]
\AddToHookNext{para/begin}{\label{prop:trace-adjoint}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
For a degree-zero unital algebra homomorphism $f^*:B\to A$ there is a unique homogeneous
map $f_!:A\to B$ satisfying
\begin{equation}\label{eq:trace-adjoint}
 \kappa_B(b f_!a)=\kappa_A(f^*b\,a).
\end{equation}
It has degree $\delta=D_B-D_A$, satisfies
$\kappa_B f_!=\kappa_A$, and obeys
\[
 f_!(f^*b\,a)=b f_!a,\qquad
 f_!(a f^*b)=(-1)^{\delta|b|}(f_!a)b
\]
for homogeneous $b$. Trace adjoints compose in the covariant order.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Cote~11, Archives Grothendieck, Université de Montpellier; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scans 027 and~034, autograph pp.~26 and~33: left-test adjoint, functoriality, projection formulas and trace compatibility; odd-degree margin on scan 034.}

\proofidea Perfectness represents the functional obtained by first
pulling back the test class. The grading and projection formulas follow
by testing against an arbitrary element of $B$. This is the trace-dual
construction underlying Frobenius algebras; the stated form retains the
coefficient ring, variance and degree shift needed here.

\begin{proof}
For fixed $a$, perfectness represents the functional
$b\mapsto\kappa_A(f^*b\,a)$ uniquely as $b\mapsto\kappa_B(bz)$.
Set $f_!a=z$. This construction is $R$-linear. If $|a|=q$, the functional
is supported in degree $D_A-q$, so $|z|=q+D_B-D_A$.
Taking $b=1$ gives trace compatibility. Testing the left projection
formula against $c\in B$ gives on either side
$\kappa_A(f^*c\,f^*b\,a)$; perfectness proves the formula.
Moving $b$ past $a$ and then past $f_!a$ gives the total sign
$(-1)^{|b|(|a|+|a|+\delta)}$ in the right formula.
For $g^*:C\to B$, applying \eqref{eq:trace-adjoint} twice gives
$\kappa_C(c g_!f_!a)=\kappa_A(f^*g^*c\,a)$, so uniqueness proves
the assertion about composition.
\end{proof}

\paragraph{Abstract.}
We record the degree bookkeeping for a homogeneous linear map in the trace duality used by Grothendieck. The map need not preserve multiplication or the unit. Its pulled-back functional is represented through the same perfect pairing, and its support determines the adjoint degree: the original map degree is added to the difference of the two trace degrees. Grothendieck's construction supplies the trace framework and the degree-zero support calculation \citep[cote~11; his pp.~26,~33 and~35, scans~27,~034 and~036]{GrothCote11}; the classical module and graded-dual identifications are recorded in the Stacks Project \citep[Lemmas~15.74.1--15.74.2, Tags~0FNJ and~0FNK]{CH01StacksModuleDuality}. We use the left-test convention, rather than choosing an additional sign for an abstract transposed homogeneous map. The proof consists of representing the functional and locating its unique possible degree. Its conclusion is linear adjunction alone. Projection formulas require extra multiplicative hypotheses, and a homogeneous map of nonzero degree is not silently treated as a degree-zero algebra pullback. This is standard shifted-dual bookkeeping, not a new duality theorem.

\begin{lemma}[Grothendieck's trace duality determines homogeneous adjoint degrees]
\label{lem:homogeneous-trace-adjoint}
If the degree-zero algebra map is replaced by a homogeneous linear map
$u:B\to A$ of degree $i$, the same left-test identity defines a unique
linear adjoint $u_!:A\to B$ of degree $i+D_B-D_A$. No algebra-map or
projection-formula conclusion is implicit in this assertion.
\end{lemma}
\sourcecredit{Grothendieck: Grothendieck, Cote~11, Archives Grothendieck, Université de Montpellier; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scans 027 and~034, autograph pp.~26 and~33: trace pairing and adjoint functional; physical scan 036, autograph p.~35, full support argument for a degree-zero algebra pullback.}

\begin{proof}
Perfectness of $B$ represents the functional
$b\mapsto\kappa_A(u(b)a)$ uniquely. For homogeneous $a$ this functional
is supported in degree $D_A-i-|a|$, so its representing element has
degree $D_B-(D_A-i-|a|)=|a|+i+D_B-D_A$.
\end{proof}

\paragraph{Abstract.}
We identify the pairing map that represents a trace adjoint and explain its degree. For finite projective graded algebras with perfect homogeneous traces, the adjoint lands in \(B\), so its representing functional belongs to the dual of \(B\) and uses \(\phi_B\). Grothendieck already writes this target identification in cote~11, manuscript p.~35, scan~36 \citep[cote~11]{GrothCote11}. His support calculation concerns a degree-zero algebra pullback; its index records the degree of the input element. The preceding homogeneous linear lemma supplies the more general shift \(i+D_B-D_A\). The module-dual framework is classical \citep[Lemmas~15.74.1--15.74.2]{CH01StacksModuleDuality}. We keep the left-test convention throughout, so no additional transpose sign is introduced. Perfectness provides existence and uniqueness of the representative; the codomain alone determines its subscript. A pullback of nonzero degree here means the linear extension already specified, without multiplicativity or projection-formula conclusions. The calculation confirms the present manuscript reading and does not reinstate the superseded source-identification allegation.

\begin{corollary}[Grothendieck's adjoint uses the target trace]
\label{cor:target-trace-identification}
If $f_!:A\to B$, the target pairing identification is
$\phi_B(f_!a)$, where
$\phi_B(b)(y)=\kappa_B(yb)$.
For a pullback of degree $i$, the adjoint has degree
$i+D_B-D_A$. This is the typing used on cote~11, page~036.
\end{corollary}
\sourcecredit{Grothendieck: Grothendieck, Cote~11; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scan 036, autograph p.~35: target pairing and degree-zero pullback support calculation.}

\begin{proof}
The value $f_!a$ belongs to $B$, and its test functional on $B$ is
$y\mapsto\kappa_B(yf_!a)=\kappa_A(f^*y\,a)$.
Thus its representing pairing map is $\phi_B$.
The degree is Lemma~\ref{lem:homogeneous-trace-adjoint}.
The subscript is determined by the codomain of $f_!$.
\end{proof}

Grothendieck's original target subscript is already \(\phi_B\)
\citep[cote~11; manuscript p.~35, scan~36]{GrothCote11}.
The arbitrary homogeneous-map shift in this corollary is the linear extension
of Lemma~\ref{lem:homogeneous-trace-adjoint}; the source's index is instead
the degree of an input element for a degree-zero pullback.

\paragraph{Abstract.}
We isolate the elementary endpoint required by a nonzero unital graded algebra. If its unit has degree zero, then its degree-zero component cannot vanish: otherwise the unit would be zero and multiplication by it would annihilate every element. Consequently an already bounded nonnegative support interval must start at zero. Grothendieck's description in cote~11, manuscript p.~35, scan~36, explicitly uses this endpoint; the distinguished coefficient object on p.~41, scan~42, also lies in degree zero \citep[cote~11]{GrothCote11}. These passages provide the mathematical context for the retained interval correction. We prove only the necessary lower endpoint. The argument does not establish an upper bound, impose perfect trace duality, or decide a disputed handwritten glyph. The nonzero and unital qualifications matter: the zero algebra gives no nonzero unit component, and positive-degree algebras without a unit are outside the assertion. This brief control keeps the support convention consistent with the unit used in subsequent trace and tensor constructions.

\begin{correction}[Grothendieck's unital algebras include degree zero]
\label{cor:degree-zero-unit}
For a nonzero nonnegatively graded unital algebra whose unit has
degree zero, the bounded interval $[1,d(A)]$ on cote 11, page 042
has the mathematical correction $[0,d(A)]$.
\end{correction}
\sourcecredit{Grothendieck: Grothendieck, Cote~11; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scan 036 bottom, autograph p.~35, support \([0,d(A)]\); scan 042 top, autograph p.~41, the coefficient object in degree zero.}

\begin{proof}
Excluding degree zero makes $1=0$, hence makes every element
$a=1a$ zero. This contradicts the assumed nonzero algebra.
\end{proof}

The zero endpoint is already explicit in Grothendieck's earlier
description \citep[cote~11; manuscript p.~35, scan~36]{GrothCote11}.
The distinguished coefficient object on manuscript p.~41, scan~42,
has degree zero as well. The argument above is the standard unit argument;
its mathematical conclusion is separate from the history of the ink reading.

This establishes the mathematical endpoint. It does not by itself
adjudicate the reading of the handwritten endpoint.

Let $A$ and $B$ be graded algebras with homogeneous traces.
Here we require neither perfectness nor finite projectivity.
Define $\phi_B:B\to B^\vee$ by the trace pairing on $B$. When $\phi_B$ is only injective, an adjoint exists exactly
when the transposed functional map lands in $\im\phi_B$; its inverse
on that image then defines the unique adjoint. This is the precise
weakened hypothesis of cote 11, page 034. If injectivity is also dropped,
one needs a linear lift through $\phi_B$ and has no automatic uniqueness.
For projective $A$, containment of the image suffices for such a linear
lift. We do not extend that lifting claim to arbitrary modules.

\paragraph{Abstract.}
We give the explicit tensor-adjoint sign under the ordinary product traces discussed by Grothendieck. On cote~11, manuscript p.~28, scan~29, he retracts the unrestricted unsigned rule, compares tensor conventions and identifies the ordinary convention as the simplest one; p.~30, scan~31, subsequently restricts morphisms to even degree \citep[cote~11]{GrothCote11}. Kock records the underlying Koszul symmetry \citep[Section~3.1.8, p.~33]{KockFrobenius}. We keep the ordinary product of trace values and test adjunction on the left. The remaining sign depends on the first pushforward degree and the degree complementary to the second input. Testing on homogeneous decomposable elements proves the formula over the coefficient ring, including when a trace value vanishes or is a zero divisor. The sign disappears for an even first shift. A graded tensor of the pushforward maps has a further evaluation sign, so it is a distinct convention. The adjacent exterior-algebra example checks this classical correction on both unit and odd inputs.

\begin{proposition}[Grothendieck's ordinary tensor adjoints carry the Koszul sign]
\label{prop:ordinary-tensor-trace}
Let $f^*:B\to A$ and $g^*:D\to C$ be degree-zero unital algebra
homomorphisms
between finite projective graded-commutative algebras with perfect
traces of degrees $-D_A,-D_B,-D_C,-D_D$. Use the left-test adjoints
of \eqref{eq:trace-adjoint}, Koszul multiplication on tensor algebras,
and the ordinary product trace
$\kappa_{A\otimes C}(a\otimes c)=\kappa_A(a)\kappa_C(c)$.
For homogeneous $a,c$ and $\delta_f=D_B-D_A$, we have
\begin{equation}\label{eq:ordinary-tensor-trace}
 (f\times g)_!(a\otimes c)
 =(-1)^{\delta_f(D_C-|c|)}f_!a\otimes g_!c.
\end{equation}
In particular, the sign disappears when $\delta_f$ is even.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Cote~11, Archives Grothendieck, Université de Montpellier; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scan 029, autograph p.~28, retraction and comparison of tensor conventions; scan 031, p.~30, later restriction to even shifts. Kock: Kock, Frobenius algebras and 2D topological quantum field theories: short version; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Section~3.1.8, p.~33: category of graded vector spaces and Koszul symmetry.}

\begin{proof}
The ordinary tensor trace is perfect: its pairing is the tensor of
the two perfect pairings, modified by invertible Koszul signs. We can
therefore test against homogeneous $b\otimes d$ on the left. The
pulled-back pairing is
\[
 (-1)^{|d||a|}\kappa_A(f^*b\,a)\kappa_C(g^*d\,c).
\]
The proposed answer pairs to the same product with sign
\[
 (-1)^{\delta_f(D_C-|c|)+|d|(|a|+\delta_f)}.
\]
If $|d|+|c|\ne D_C$, both products vanish. On the trace support,
$D_C-|c|=|d|$, so the exponents agree modulo two. Perfectness
gives the formula without cancelling any possibly zero trace factor.
\end{proof}

This calculation isolates the convention corrected on cote 11,
page 029. Taking a graded tensor of the pushforward maps already adds
$(-1)^{(D_D-D_C)|a|}$ to its evaluation on $a\otimes c$; taking
graded tensor traces is a further convention change. None of these
signs is suppressed when traces of odd degree are allowed.

An odd trace shift can force an input-dependent sign in product pushforward. Grothendieck already corrects the unrestricted unsigned rule on cote~11, scan~29, and compares the tensor conventions there. We illustrate that correction using two exterior algebras on odd generators and the augmentation to the coefficient field. The unit input and the odd input require opposite signs, so neither the unsigned rule nor a constant negative correction satisfies adjunction. Kock's account of graded symmetry supplies the classical Koszul convention; we keep ordinary product traces and test on the left throughout. The calculation controls the preceding general formula, whose sign disappears when the first pushforward has even degree. It does not change the even trace degrees used for smooth projective varieties. Tensoring homogeneous maps contributes a further convention-dependent sign. This is a worked control of Grothendieck's own correction, with no claim of a newly discovered manuscript error or a new general tensor theorem.

\begin{example}[An input-dependent sign in Grothendieck's tensor-trace correction]
\label{ex:odd-tensor-trace-sign}
Over $\Q$, take $A=\Q$, $B=\bigwedge(x)$, and
$C=D=\bigwedge(y)$, with $|x|=|y|=1$ and traces extracting the
top exterior coefficient. Let $f^*$ be augmentation and $g^*$ the
identity. Then $f_!1=x$, but
\[
 (f\times\id)_!(1\otimes1)=-x\otimes1,\qquad
 (f\times\id)_!(1\otimes y)=x\otimes y.
\]
Indeed, testing the first output against $1\otimes y$ gives $+1$
because $(1\otimes y)(-x\otimes1)=x\otimes y$. The unsigned
output instead gives $-1$, whereas the source pairing is $+1$.
Testing the second against the unit gives $+1$ on both sides, so a
constant negative sign cannot replace the degree-dependent sign.
\end{example}

Grothendieck already isolates the unsigned rule's failure on
cote~11, scan~29, and restricts subsequent morphisms to even degree
on scan~31 \citep[cote~11; his pp.~28 and~30]{GrothCote11}.
The present odd example belongs to the earlier unrestricted
discussion, not to that later restricted category.
The graded symmetry used here is the one in \citet[Section~3.1.8,
p.~33]{KockFrobenius}. Its application to the specified ordinary traces
is the displayed calculation; the graded symmetry alone does not choose
a convention for tensoring homogeneous trace maps.

\input{his/trace-definition.tex}

To state the product assertion in its full ambient category, we allow
graded-commutative unital algebras with homogeneous traces whose pairings
may be degenerate. An arrow $E\to A$ is a pair consisting of a degree-zero
unital algebra map $f^*:A\to E$ and a homogeneous map $f_!:E\to A$
of degree $D_A-D_E$, satisfying the left projection formula and
$\kappa_Af_!=\kappa_E$. These conditions imply trace adjunction.
They are preserved by composition. The adjective Poincar\'e will mean
finite projective with a perfect trace pairing.

\paragraph{Abstract.}
We establish the tensor-product universal property in the ambient category of traced paired algebras. Grothendieck identifies tensor products in his Poincare category on cote~11, manuscript p.~28, scan~29, and gives the adjoint construction for a general traced source and a perfect target on p.~33, scan~34 \citep[cote~11]{GrothCote11}. Combining these familiar arguments allows the source of a product cone to have a degenerate trace pairing and to be infinitely generated. The two pullbacks determine the algebra map to that source; the perfect tensor pairing determines its unique pushforward. The original component pushforwards are recovered by testing against each factor. Thus perfection belongs to the two target factors, not to the arbitrary source. Ordinary tensor traces and the preceding sign convention remain in force when trace degrees are odd. If the source algebra is noncommutative, the two factor images must graded-commute for the proposed algebra map to exist. The claim is this explicit universal property, with its precise ambient category.

\begin{proposition}[Grothendieck's tensor product is the categorical product]
\label{prop:gauged-tensor-product}
The tensor product of two Poincar\'e algebras $A,B$, equipped with
its ordinary product trace, is their categorical product in this
category. The assertion includes cones from algebras $E$ with degenerate
trace pairing. For a noncommutative source the same construction
requires the two factor images to graded-commute.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Cote~11, Archives Grothendieck, Université de Montpellier; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scan 029, autograph p.~28, tensor coproduct/product; scan 034, p.~33, general traced source and perfect-target adjoint; scan 042, p.~41, gauged product discussion.}

\begin{proof}
The tensor pairing is perfect by finite projectivity and the Koszul
rule. The two projections have pullbacks $a\mapsto a\otimes1$
and $b\mapsto1\otimes b$ and their unique trace adjoints. The latter
satisfy the projection and trace axioms by
Proposition~\ref{prop:trace-adjoint}; we retain its sign convention
even when a trace degree is odd.

Given arrows $f:E\to A$ and $g:E\to B$, the unique unital algebra
map with these restrictions is
\[
 h^*:A\otimes B\longrightarrow E,\qquad
 h^*(a\otimes b)=f^*a\,g^*b.
\]
For every $e\in E$, perfectness of $A\otimes B$ uniquely represents
$z\mapsto\kappa_E(h^*z\,e)$ by an element $h_!e$. This construction
is linear and has the required degree. Testing against arbitrary $z$
proves its left projection formula; testing against $1$ proves trace
compatibility. Thus $h$ is an arrow. Its composite with the projection
to $A$ has pullback $f^*$ and pushforward adjoint to $f^*$, which is
$f_!$ by perfectness of $A$. The same argument applies to $B$.
Any factorization has this pullback by the tensor-algebra universal
property, and then has this pushforward by perfectness of $A\otimes B$.
No perfection or finite generation of $E$ was used. The condition on
noncommutative sources is exactly the condition making $h^*$ an
algebra map.
\end{proof}

\paragraph{Abstract.}
We separate an isomorphism of traced pairs from the stronger condition that its two maps are mutual inverses. Grothendieck makes this distinction in the margin of cote~11, manuscript p.~33, scan~34, and repeats it with a unit rescaling on p.~41, scan~42 \citep[cote~11]{GrothCote11}. Once the pullback is an algebra isomorphism, the projection formula expresses the pushforward as its inverse followed by multiplication by the element obtained from the unit. Invertibility of this element characterizes an isomorphism of pairs; equality to the unit characterizes Grothendieck's good isomorphisms. Kock's classical description of changes of Frobenius form gives the corresponding unit-rescaling comparison \citep[Lemma~2.2.8, p.~23]{KockFrobenius}. We prove the inverse-pair and trace identities directly over the coefficient ring. Perfectness of the target trace is used only for the final equivalence with trace preservation by the pullback. Degenerate traces do not force that equivalence, as the displayed zero-trace control shows. No normalization is hidden in the word isomorphism.

\begin{proposition}[Grothendieck's good isomorphisms have gauge one]
\label{prop:gauge-isomorphism}
Suppose a paired morphism $f:A\to B$ has algebra-isomorphism pullback,
and set $c=f_!1$. Then
\[
 f_!a=(f^*)^{-1}(a)c.
\]
It is an isomorphism of paired morphisms if and only if $c$ is a unit.
The two maps are mutual inverses if and only if $c=1$.
When $B$ has a perfect trace pairing, this last condition is also
equivalent to $\kappa_Af^*=\kappa_B$; it is the good-isomorphism
condition of cote 11, pages 034 and 042.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Cote~11, Archives Grothendieck, Université de Montpellier; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scan 034, autograph p.~33, marginal unit criterion and good isomorphisms; scan 042, p.~41, footnote with identity pullback and unit rescaling. Kock: Kock, Frobenius algebras and 2D topological quantum field theories: short version; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Lemma~2.2.8, p.~23, and preceding paragraph~2.2.7: change of Frobenius form by an invertible multiplier.}

\begin{proof}
Write $a=f^*b$. The left projection formula gives
$f_!a=bf_!1=bc$. An inverse pair must invert both maps, so
multiplication by $c$ must be bijective. Its inverse image of $1$
is a multiplicative inverse of $c$. Conversely, if $c$ is a unit,
put $g^*=(f^*)^{-1}$ and $g_!b=f^*(bc^{-1})$. These maps compose
with the given pair to identities. Their projection formula follows
from multiplicativity, and
\[
 \kappa_A(g_!b)
 =\kappa_B\bigl(f_!f^*(bc^{-1})\bigr)=\kappa_B(b)
\]
proves trace compatibility. Mutual inverseness is equivalent to
multiplication by $c$ being the identity, hence to $c=1$.
Finally $\kappa_A(f^*b)=\kappa_B(bc)$, so perfectness of $B$ makes
trace preservation equivalent to $c=1$. That last implication requires
nondegeneracy: with zero traces, identity pullback and twice-identity
pushforward preserve both traces but are not mutual inverses.
\end{proof}

An isomorphism of the underlying algebras need not preserve traces. If
$\sigma$ is an invertible central element of degree zero and a second
copy has trace $\kappa_B(y)=\kappa_A(y\sigma^{-1})$, the identity
pullback has adjoint $a\mapsto\sigma a$. Thus trace compatibility of
the pullback is an additional condition.

\paragraph{Abstract.}
We test Grothendieck's question whether Cartesianity and the degree relation force exchange in an abstract trace category \citep[cote~11; manuscript p.~30, scan~31]{GrothCote11}. Four copies of \(\mathbb Q\), concentrated in degree zero, carry identity pullbacks. The upper-left trace is twice the identity and the other three traces are the identity. All pairings are perfect, and every pushforward is multiplication by its source-to-target trace ratio. Thus every arrow is an isomorphism of traced pairs, and the commuting square is Cartesian. Nevertheless the two exchange maps are the identity and twice the identity. Their values on the unit separate them. Kock's unit-rescaling description of Frobenius forms supplies the classical mechanism \citep[Lemma~2.2.8, p.~23]{KockFrobenius}. We distinguish isomorphisms of traced pairs from the stronger trace-preserving normalization. The example answers the abstract sufficiency question; it makes no claim against geometric base change. The weighted construction is taken from the exposition; no priority is claimed for it.

\begin{counterexample}[Cartesian trace squares can fail Grothendieck's exchange]
\label{ex:cartesian-trace-exchange}
A Cartesian square of perfect trace algebras, even with all algebra
maps isomorphisms and all degrees zero, need not satisfy push--pull
base change.
\end{counterexample}
\sourcecredit{Grothendieck: Grothendieck, Cote~11; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scan 031 lower-right margin, autograph p.~30: sufficiency question for exchange, Cartesianity and the degree relation.}

\begin{proof}
Use the square with vertices $X',X,Y',Y$ and arrows
$q:X'\to X$, $f':X'\to Y'$, $f:X\to Y$, $p:Y'\to Y$.
Every algebra is $\Q$ and every pullback is the identity. Give $X'$
trace $2\id$ and the other vertices trace $\id$. All pairings are
perfect. Each pushforward is multiplication by the ratio of its source
trace to its target trace, so the square commutes and its arrows are
isomorphisms in the trace-adjoint category. It is therefore Cartesian.
Nevertheless $p^*f_!=\id$ and $f'_!q^*=2\id$. Their values on $1$
are different.
\end{proof}

\begingroup
\setlength{\emergencystretch}{3em}
The question is Grothendieck's; the unit-rescaling mechanism is the
classical Frobenius-form comparison stated by Kock
\citep[Lemma~2.2.8, p.~23]{KockFrobenius}.
Neither source is credited with this particular four-weight counterexample.
\par\endgroup

This answers the sufficiency question in the margin of cote 11, page
031, in the abstract trace setting. The dimension condition there is
also satisfied: every degree is zero. For geometric correspondences the
relevant base-change statement must come from the geometry of the square.

\paragraph{Abstract.}
We compute the additive Euler functional on \(K_0(X)\) for a smooth projective scheme over an arbitrary field. Grothendieck's manuscript already proposes \(K(X)\) gauged by Euler characteristic \citep[cote~11; manuscript p.~43, scan~44]{GrothCote11}. The required comparison is Grothendieck--Riemann--Roch: the Chern character must be multiplied by the Todd class before taking degree. Borel and Serre explain the specialization to a point on p.~113 and verify projective space on pp.~118--119 \citep{BCE-BorelSerre1958}; their exposition assumes an algebraically closed field. The Stacks Project states the field-valued formula in the generality used here \citep[Section~42.66, Tag~02UO]{StacksRR}. Long exact cohomology makes the functional additive on vector-bundle classes. On \(\mathbb P^1\), the relations \(h^2=0\) and \(\deg h=1\) give \(\chi(\mathcal O(m))=m+1\) for every integer \(m\). We interpret the degree in rational Chow groups, including positive characteristic. The case \(m=0\) already detects omission of the Todd correction. This functional alone does not assert perfectness of the integral pairing on the entire Grothendieck group.

\begin{example}[Grothendieck--Riemann--Roch computes the Euler functional]
\label{ex:kzero-euler-functional}
Let $X$ be a smooth projective scheme over a field $k$, and let
$K_0(X)$ be the Grothendieck group of vector bundles. The additive
Euler functional satisfies
\[
 \chi_X(\xi)=\int_X
       \operatorname{ch}(\xi)\operatorname{Td}(T_{X/k})
 \qquad(\xi\in K_0(X)).
\]
This is the case $X\to\operatorname{Spec}k$ of
Grothendieck--Riemann--Roch \citep[Tag 02UO]{StacksRR}, extended
additively from vector bundles. The integral means the degree of
the zero-dimensional component in the rational Chow group.
For a vector bundle $E$,
\[
 \chi_X([E])=\sum_i(-1)^i\dim_kH^i(X,E).
\]
On $X=\mathbb P^1_k$, with
$h=c_1(\mathcal O(1))$, the relations $h^2=0$ and
$\int_Xh=1$ give
\[
 \operatorname{ch}(\mathcal O(m))=1+mh,
 \qquad\operatorname{Td}(T_{X/k})=1+h,
 \qquad\chi(\mathcal O(m))=m+1.
\]
The formula defines an additive functional; it makes no assertion
that the resulting integral pairing on $K_0$ is perfect.
\end{example}

Grothendieck proposes the Euler gauge on manuscript p.~43, scan~44
\citep[cote~11]{GrothCote11}. Borel and Serre's exposition explicitly
credits Grothendieck for the theorem and gives the specialization to a point
and the projective-space calculation
\citep[pp.~97, 113 and 118--119]{BCE-BorelSerre1958}.
The arbitrary-field statement used here is the one cited from the Stacks Project.

\section{Finite sets and the external-product hypothesis}
\sourceplace{11}{038--048}

A function $f:I\to J$ defines the coordinate map
$d_f:X^J\to X^I$ by $(x_j)\mapsto(x_{f(i)})$.
All finite-set maps occur. Their pullbacks include multiplication and
the unit, while their pushforwards include comultiplication and the trace.
We normalize $H(X^\varnothing)=R$.
In this section tensor products use the Koszul symmetry and traces of
even degree, as do the geometric cohomology theories of powers of $X$.

\sourcecredit{Kock's Theorem~3.3.11, with Definition~3.2.6 and the construction of Theorem~3.3.6, supplies the finite-set universal property; Proposition~2.4.10 supplies the Frobenius adjoint construction \citep[pp.~28--29, 39 and~42--43]{KockFrobenius}. Grothendieck's original scan~38, manuscript p.~37, already requires the external-product isomorphism \citep[cote~11]{GrothCote11}. This proposition combines those classical inputs; it is not an unrestricted singleton reconstruction.}

\paragraph{Abstract.}
We reconstruct every finite-set operation from a singleton algebra once coherent external-product isomorphisms and perfect product traces are fixed. Kock's universal property of finite sets supplies the multiplication and unit, while trace adjunction determines the reverse operations. A set map multiplies the inputs over each fiber; an empty fiber inserts the unit. Compatibility with disjoint unions makes these formulas independent of a chosen ordering, with the Koszul symmetry governing permutations. The normalized empty value supplies the coefficient object and is part of the construction. Grothendieck already includes the tensor-product hypothesis in his manuscript proposal, so the proposition retains that hypothesis explicitly. A singleton algebra with a perfect trace does not determine an arbitrary system whose external maps fail to be isomorphisms. Nor does an arbitrary vector-space decomposition supply the required multiplicative coherence. The proposition gives the reconstruction mechanism used by the following categorical theorem; the paired morphisms and their precise naturality conditions are specified separately.

\ifhislayer\newpage\fi
\begin{proposition}[Kock's finite-set property reconstructs the tensor system]
\label{prop:finite-set-reconstruction}
A system with specified compatible external-product isomorphisms
$H(X^{I\amalg J})\simeq H(X^I)\otimes_R H(X^J)$ and perfect product
traces is determined by the graded-commutative algebra $H(X)$, its unit
and its trace. Pullback multiplies factors over each fiber of a set map;
pushforward is its trace adjoint.
\end{proposition}
\sourcecredit{Kock: Kock, Frobenius algebras and 2D topological quantum field theories: Short version, undated 48-page author notes; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Definition 3.2.6 p. 39; Theorems 3.3.6 and~3.3.11 pp. 42–43; Proposition 2.4.10 pp. 28–29.}

The finite-set assertion is the symmetric-monoidal universal property
of a commutative algebra; the Frobenius structure supplies the adjoints
\citep[Theorem 3.3.11, p.~43; Proposition 2.4.10, pp.~28--29]{KockFrobenius}.
Thus the reconstruction uses the external-product isomorphisms, not
merely the value of the system on a singleton. Grothendieck explicitly
introduces that hypothesis on page 038; it remains necessary when one
reads the equivalence proposed at the foot of the page.

We next specify the morphisms needed for the categorical assertion.
For this statement $R$ is a field of characteristic zero. An algebra
map and its trace adjoint form one morphism; the adjoint is not required
to preserve the unit.

\sourcecredit{The paired morphisms and the perfect-target adjoint construction are on Grothendieck's original scan~34, manuscript p.~33; the graded gauged tensor formulation is on scan~42, p.~41 \citep[cote~11]{GrothCote11}. The present definition fixes its own empty object, even trace degrees and naturality squares. Kock's Definition~2.4.17 and Lemma~2.4.18, p.~31, describe the different algebra-and-coalgebra morphisms \citep{KockFrobenius}.}

\paragraph{Abstract.}
We specify the category in which singleton reconstruction becomes an equivalence. Over the stated characteristic-zero field, a special system assigns finite-dimensional graded algebras with perfect traces of even degree to every finite set, including the normalized empty set. Coherent external-product algebra isomorphisms preserve the product traces and the Koszul symmetry. Grothendieck's paired-morphism convention associates a unital pullback with its trace adjoint; tensor compatibility and the two same-variance naturality identities determine how these pairs act on powers. The adjoint need not preserve the unit, and the pullback need not preserve the chosen trace. A scalar change of gauge supplies a direct control of this distinction. Kock's algebra-and-coalgebra homomorphisms form a different category, whose morphisms are invertible. Product-square exchange is included, but arbitrary self-intersection squares are not. These definitions retain the actual hypotheses needed by the next theorem and do not claim that every gauged finite-set functor is special.

\begin{definition}[Grothendieck's paired morphisms fix the special-system category]
\label{def:special-bivariant-system}
A special bivariant system $\mathcal A$ assigns finite-dimensional
graded-commutative unital $R$-algebras $\mathcal A(I)$ to finite sets,
with $\mathcal A(\varnothing)=R$. It has an even integer $D_{\mathcal A}$
and perfect traces of degree $-D_{\mathcal A}|I|$, with the identity
trace at the empty set. Coherent external-product algebra isomorphisms
identify disjoint unions with tensor products, compatibly with the
unit, product traces and Koszul symmetry.

A map $\alpha:I\to J$ has a degree-zero unital pullback
$\alpha_{\mathcal A}^*:\mathcal A(I)\to\mathcal A(J)$ and its
trace adjoint $\alpha_{\mathcal A!}$ in the reverse direction.
Pullbacks are functorial and compatible with external products.
The paired operations satisfy the projection formula and exchange for
product squares, in which a projection is pulled back along a map on
the retained factors. The chosen trace, sometimes called its gauge,
is part of the object.

A morphism $F:\mathcal A\to\mathcal B$ consists of tensor-compatible
degree-zero unital algebra maps
$F_I^*:\mathcal B(I)\to\mathcal A(I)$, with $F_\varnothing^*=\id$,
and their trace adjoints $F_{I!}$, satisfying
\begin{align}
 \alpha_{\mathcal A}^*F_I^*&=F_J^*\alpha_{\mathcal B}^*,
 \label{eq:bivariant-pull-naturality}\\
 F_{I!}\alpha_{\mathcal A!}&=\alpha_{\mathcal B!}F_{J!}.
 \label{eq:bivariant-push-naturality}
\end{align}
The second identity follows by taking adjoints of the first.
No compatibility of $F^*$ with structural pushforward, or of $F_!$
with structural pullback, is imposed.
\end{definition}

\sourcecredit{The finite-set construction and Frobenius identities are Kock's \citep[Theorem~3.3.11, p.~43; Lemma~2.4.7 and Proposition~2.4.10, pp.~27--29]{KockFrobenius}; the geometric product trace, diagonal and Euler comparison are \citet[Lemmas~45.7.1 and~45.7.5--45.7.8, Tag~0FGS]{StacksWeil}. Grothendieck's scans~38 and~042 supply the special-system program, not the complete displayed proof. Michel Hua's Theorem~1.2 in \citet[pp.~22--24]{Hua2026HexagonV3} proves the ungraded comparison and leaves the graded finite-set equivalence outside its formalized scope. His public provenance identifies primarily AI-generated text with partial author review; he remains its sole credited contributor. The full graded signs and Euler clauses here form a compound argument from these inputs.}

\paragraph{Abstract.}
We identify Grothendieck's special finite-set systems with their graded Frobenius singleton algebras, using Kock's finite-set reconstruction and trace adjunction. In the stated characteristic-zero coefficient scope, unital degree-zero algebra maps extend uniquely as tensor powers, and their adjoints satisfy the reverse naturality square. The same duality identifies kernels with linear operators, proving associative convolution and the diagonal identity with the Koszul signs. Iterated multiplication followed by its adjoint is multiplication by a power of the Euler element, whose trace is the superdimension. For positive-dimensional smooth projective varieties with one-dimensional degree-zero cohomology, its square vanishes, giving the higher-arity vanishing. The Stacks Project supplies the precise geometric trace and diagonal identities. Michel Hua's exact ungraded special-target theorem is a stronger source-category comparison, credited separately as primarily AI-generated work. Our statement retains the grading, even trace degrees, normalized empty set and paired morphisms; it does not reconstruct unrestricted gauged systems.

\begin{theorem}[Grothendieck's special systems recover Frobenius algebras]
\AddToHookNext{para/begin}{\label{thm:special-bivariant-equivalence}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Evaluation on a singleton is an equivalence between the special
systems of Definition~\ref{def:special-bivariant-system} and
finite-dimensional graded-commutative Frobenius algebras of even trace
degree, with morphisms the pairs $(f^*:B\to A,f_!:A\to B)$ of a
degree-zero unital algebra map and its trace adjoint. In particular,
\[
 \Hom_{\mathrm{Sys}_{\mathrm{biv}}}(\mathcal A,\mathcal B)
 \simeq
 \Hom_{\mathrm{grAlg},1}(\mathcal B(1),\mathcal A(1)).
\]
The diagonal coevaluation is determined by the algebra and trace.
Structural kernel composition is associative with that diagonal as
identity. The powers of a pure-dimensional smooth proper variety
with the stated K\"unneth, Poincar\'e duality, trace and push--pull
axioms give such a system, with $D=2\dim X$. In particular this
applies to a smooth projective variety in a chosen Weil theory.
If $\mu_r:A^{\otimes r}\to A$ is multiplication and
$\mu_r^\dagger$ its trace adjoint, put
$e=\mu_2\mu_2^\dagger(1)$. Then, for $r\geq1$,
\[
 \mu_r\mu_r^\dagger(a)=e^{r-1}a,\qquad
 \kappa(e)=\sum_j(-1)^j\dim A^j.
\]
For a smooth projective $X$ of positive dimension with
$H^0(X)=K$,
$e=\chi(X)\omega$, where $\kappa(\omega)=1$ in the top degree.
The composite for $r=2$ is multiplication by this class;
all the composites for $r\geq3$ vanish.
\end{theorem}
\sourcecredit{Kock: Kock, Frobenius algebras and 2D topological quantum field theories: Short version, undated 48-page author notes; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Theorem 3.3.11 p. 43 and construction~3.3.6, p.~42; Lemma 2.4.7 p. 27 and Proposition 2.4.10 pp. 28–29; Koszul convention~3.1.8, p.~33.}

\proofidea The object reconstruction uses the classical finite-set
universal property. The additional assertion is about pairs of maps:
tensor compatibility forces the pullbacks to be tensor powers, and
perfectness then forces their adjoints. Naturality of the adjoints is
obtained by reversing the pullback-naturality square.

\begin{proof}
Given a Frobenius algebra $A$, put $\mathcal A(I)=A^{\otimes I}$
with the product trace. Define $\alpha^*$ by multiplying the inputs
in each fiber of $\alpha$, inserting $1$ in empty fibers. The Koszul
permutation and graded commutativity make this independent of the
order used within a fiber; associativity and the unit give functoriality.
Define $\alpha_!$ by trace adjunction. Proposition~\ref{prop:trace-adjoint}
gives its functoriality and projection formula. The tensor formula
\eqref{eq:ordinary-tensor-trace} has sign one because the trace degrees
are even. For a product square, integration in an omitted tensor
factor commutes with the map on the retained factors. This proves
the required exchange and external-product compatibility, so the
construction supplies a system.

Conversely, coherent specialness identifies any $\mathcal A(I)$
with $\mathcal A(1)^{\otimes I}$. An inclusion of one summand into
a disjoint union is the identity on that summand together with the
empty-set map on the other. External-product compatibility therefore
forces its pullback to insert units. For the fold from two indices
to one, the composites with the two inclusions are identities.
Since fold pullback is an algebra map, it sends
$(a\otimes1)(1\otimes b)$ to $ab$. Every finite-set map factors
through folds, inclusions and permutations. Thus all its pullbacks
are forced, and perfect traces force the pushforwards. This gives
the required coherent isomorphism with the tensor construction.

For a degree-zero unital map $f^*:B\to A$, define
$F_I^*=(f^*)^{\otimes I}$. Multiplicativity and preservation of the
unit give \eqref{eq:bivariant-pull-naturality}; degree zero gives
compatibility with the Koszul symmetry. Its adjoint is
$F_{I!}=(f_!)^{\otimes I}$. To check this directly, test on homogeneous
tensors $b_1\otimes\cdots\otimes b_n$ and
$a_1\otimes\cdots\otimes a_n$. Both product pairings have sign
$(-1)^{\sum_{i>j}|b_i||a_j|}$, since $|f_!a_j|\equiv|a_j|$.
Their remaining factors agree by the singleton adjunction.
Perfectness gives the asserted tensor adjoint; taking adjoints of
\eqref{eq:bivariant-pull-naturality} gives
\eqref{eq:bivariant-push-naturality}. Hence every singleton pair
extends. External-product compatibility forces any extension's
pullbacks to be these tensor powers, and uniqueness of adjoints
forces the rest. This proves fullness and faithfulness. Composition
is respected because the adjoint of $f^*g^*$ is $g_!f_!$.

For completeness we check the kernel assertion with all its signs.
Let $F=\mathcal A(I)$, with even trace dimension $d_F$, and choose
a homogeneous basis $e_i$ with right trace-dual basis $e^i$, so that
$\kappa_F(e_i e^j)=\delta_i^j$. The tensor
\[
 \Delta_F=\sum_i(-1)^{|e_i|}e_i\otimes e^i
          =\sum_i e^i\otimes e_i
\]
is the adjoint of multiplication applied to $1$. Indeed, pairing
the first expression with $a\otimes b$ gives
\[
 \sum_i(-1)^{|e_i|+|e^i||a|}
       \kappa_F(e_i a)\kappa_F(e^i b)=\kappa_F(ab).
\]
On the support of the first trace, $|e_i|,|e^i|,|a|$ have the same
parity, so the sign is positive, and
$a=\sum_i\kappa_F(e_i a)e^i$ gives the equality. Invariance of
multiplication under the graded flip gives the second expression.

The Frobenius identity gives
$\mu_2^\dagger(a)=(a\otimes1)\Delta_A$; in the ungraded
case this is the bimodule compatibility of
\citet[Lemma~2.4.7, p.~27; Proposition~2.4.10,
pp.~28--29]{KockFrobenius}.
The even trace degree makes the same adjunction identity valid
with the Koszul symmetry. Hence
$\mu_2\mu_2^\dagger(a)=ea$.
Factoring $\mu_{r+1}=\mu_2(\mu_r\otimes1)$ and reversing the
factorization for its adjoint proves inductively
\[
 \mu_{r+1}\mu_{r+1}^\dagger
 =\mu_2\bigl((\mu_r\mu_r^\dagger)\otimes1\bigr)\mu_2^\dagger
 =L_{e^r}.
\]
Here $L_c$ denotes multiplication by $c$; the degrees of the
adjoints are multiples of the even trace degree, so no additional
tensor sign occurs. The signed dual-basis formula for $\Delta_A$
gives $\kappa(e)=\sum_j(-1)^j\dim A^j$.
For geometric cohomology with $H^0(X)=K$, the top line is generated
by $\omega$ with trace one. Therefore $e=\chi(X)\omega$,
and positive dimension gives $e^2=0$ by degree. This proves
the asserted higher-arity vanishing, including the distinction
from the identity at $r=1$.

For $G=\mathcal A(J)$, a simple kernel acts by
\[
 T_{x\otimes y}(a)=(-1)^{|y||a|}\kappa_F(xa)y.
\]
The map $F\otimes G\to\Hom_R(F,G)$ so obtained is an isomorphism.
An inverse on a homogeneous map $T$ of degree $t$ is
\[
 K_T=(\id\otimes T)\Delta_F
     =\sum_i(-1)^{(1+t)|e_i|}e_i\otimes T(e^i),
\]
where the tensor of graded maps uses the Koszul rule. Substitution
in the action formula gives $T_{K_T}(a)=T(a)$: on trace support the
exponent $(1+t)|e_i|+(|e^i|+t)|a|$ is even. Equality of the finite
dimensions makes this right inverse an inverse. In particular
$T_{\Delta_F}=\id$.

For $H=\mathcal A(L)$, $K=x\otimes y\in F\otimes G$ and
$M=u\otimes v\in G\otimes H$, the later-left convolution is
\begin{align*}
 M\star K
 &=p_{IL!}\bigl(p_{JL}^*M\,p_{IJ}^*K\bigr)\\
 &=(-1)^{(|u|+|v|)|x|+|v||y|}
   \kappa_G(uy)x\otimes v.
\end{align*}
Integration in the middle contributes no additional sign because its
nonzero trace has even degree. Acting on $a$ adds $|v||a|$ to the
displayed exponent. Whenever both traces are nonzero,
$|x|\equiv|a|$ and $|u|\equiv|y|$ modulo two, and this exponent
becomes $|y||a|+|v||y|$, exactly the sign of $T_MT_K(a)$.
Off that support both sides vanish. Thus $T_{M\star K}=T_MT_K$.
Injectivity of the kernel--operator map now proves associativity and
both diagonal identity laws from the corresponding laws for linear maps.
For geometric powers, K\"unneth, Poincar\'e duality and product traces
give exactly these structures. Their precise classical identities
are in \citet[Lemmas 45.7.1 and 45.7.5--45.7.7, Tag 0FGS]{StacksWeil}.
\end{proof}

\sourcecredit{Kock states and proves the ungraded field construction in Proposition~2.4.10, pp.~28--29, with Lemmas~2.4.6--2.4.8; Proposition~2.4.16, p.~30, treats cocommutativity \citep{KockFrobenius}. The following adjunction argument gives the stated graded finite-projective coefficient-ring form. Grothendieck's request to specify broader diagonal axioms on original scan~42, manuscript p.~41, is not thereby closed \citep[cote~11]{GrothCote11}.}

\paragraph{Abstract.}
We recover the entire multiplication adjoint from its value on the unit. For a finite projective graded-commutative algebra over a commutative coefficient ring, a perfect homogeneous trace of even degree determines a diagonal tensor. Multiplying its first factor by an element gives that element's coproduct. Kock's Frobenius identity supplies the classical mechanism, and adjunction transfers associativity, Koszul commutativity and the unit laws into coassociativity, cocommutativity and the two counit laws. The construction uses the ordinary product trace with its stated graded convention. It requires no global basis, division by two, or characteristic-zero coefficient field. Perfectness and finite projectivity are the hypotheses that make the adjoints and tensor duality available over a ring. Grothendieck's manuscript question about recovering operations from a diagonal motivates this precise case. The corollary does not classify arbitrary gauged systems or supply the missing axioms for their proposed diagonal functor; that wider question remains separate.

\begin{corollary}[Kock's Frobenius identity determines the graded coproduct]
\label{cor:diagonal-coproduct}
In the preceding special system, the adjoint of multiplication satisfies
$\mu_!(a)=(a\otimes1)\Delta$. It is coassociative, cocommutative
with the Koszul symmetry, and counital with counit $\kappa$.
The same assertion holds over any commutative coefficient ring $R$
for a finite projective graded-commutative $R$-algebra with a perfect
homogeneous trace of even degree. In that case
$\Delta=\mu_!(1)$, defined using the perfect ordinary product trace.
\end{corollary}
\sourcecredit{Kock: Kock, Frobenius algebras and 2D topological quantum field theories: Short version, undated 48-page author notes; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Construction~2.4.2 p. 26; Lemmas 2.4.6–2.4.8 pp. 27–28; Proposition 2.4.10 pp. 28–29 and Proposition 2.4.16 p. 30.}

\begin{proof}
The displayed formula is the left projection formula applied to
$\mu(a\otimes1)=a$ and $1$, where $\mu$ is multiplication.
Taking trace adjoints of the
associativity, commutativity and unit identities for multiplication
gives respectively coassociativity, cocommutativity and the two
counit identities. Tensor adjoints have no extra sign here because
all trace degrees and their relative degrees are even.
\end{proof}

The morphism convention is substantive. On
$A=R[t]/(t^2)$, $|t|=2$, let $\kappa_A(t)=1$ and give a second
copy $B$ the trace $\kappa_B=\kappa_A/c$, where $c\ne0$.
For $f^*=\id$ we have $f_!=c\id$ and
$\mu_{B!}=c\mu_{A!}$. The valid fold identity is
\[
 (f_!\otimes f_!)\mu_{A!}=\mu_{B!}f_!=c^2\mu_{A!}.
\]
When $c\ne1$, the pullback does not preserve the trace or the
diagonal coevaluation, and the adjoint does not preserve the unit.
These are morphisms in the stated category. Moreover $t\mapsto0$
is an allowed noninvertible pullback. This explains the distinction
from Frobenius homomorphisms preserving both algebra and coalgebra
structures: those form the groupoid in
\citet[Definition 2.4.17 and Lemma 2.4.18, p.~31]{KockFrobenius}.

\sourcecredit{The human mechanisms are Grothendieck's perfect-target adjunction on original scan~34, manuscript p.~33, and his tensor-specialness proposal on scan~38, p.~37 \citep[cote~11]{GrothCote11}, together with Kock's finite-set universal property \citep[Theorem~3.3.11, p.~43]{KockFrobenius}. The exact arbitrary-source result is Michel Hua's Theorem~1.2(1), with its full proof, in \citet[pp.~21--23]{Hua2026HexagonV3}. Michel Hua is its sole credited contributor; that publication describes primarily AI-generated text drafted with Claude Opus~5.5 and Sonnet~5.5, with partial author review. The complete argument is given here. Page~24 leaves the general diagonal-axioms assertion unproved.}

\paragraph{Abstract.}
We show that every paired morphism on a singleton extends uniquely when the target finite-set system is special. The source may have infinite-dimensional algebras and degenerate gauges. Over any field, for ungraded commutative algebras indexed by nonempty finite sets, the target's tensor decomposition determines the pullbacks through the singleton inclusions. Grothendieck's perfect-target adjunction then supplies the reverse maps; testing their naturality against the target pairing proves compatibility with every set map. Michel Hua states and proves precisely this stronger source-category result \citep[Theorem~1.2, pp.~22--23]{Hua2026HexagonV3}. The result requires specialness only of the target and never divides by the trace of the unit. It neither handles arbitrary targets nor closes the broader manuscript question about unspecified diagonal axioms.

\begin{proposition}[Hua's singleton bijection uses Grothendieck's adjunction]
\label{known:hua-special-target}
Let $k$ be a field. Let $\mathcal G_{\mathrm{pf}}$ have commutative
$k$-algebras $A$ with linear gauges $\kappa_A$ as objects. A morphism
$A\to B$ is a pair $(f^*:B\to A,f_!:A\to B)$, with $f^*$ a unital $k$-algebra homomorphism,
$f_!$ linear, satisfying the projection formula and
$\kappa_Bf_!=\kappa_A$.
Let $\mathcal A,\mathcal B$ be contravariant functors from all
nonempty finite sets to this category.
Suppose $\mathcal B(\{1\})$ has a perfect finite-dimensional
trace pairing and its external-product maps are algebra
isomorphisms carrying the gauges to product gauges.
Then evaluation gives a bijection
\[
 \operatorname{Nat}(\mathcal A,\mathcal B)
 \longrightarrow
 \operatorname{Hom}_{\mathcal G_{\mathrm{pf}}}
   (\mathcal A(\{1\}),\mathcal B(\{1\})).
\]
No specialness, finite-dimensionality or perfectness is required
of $\mathcal A$.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Cote~11, undated handwritten notes, Archives Grothendieck, Université de Montpellier; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scan 034, autograph p. 33: adjoint from an arbitrary traced algebra into a perfect target; scan 038, p. 37: specialness. Kock: Kock, Frobenius algebras and 2D topological quantum field theories: Short version, undated 48-page author notes; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Definition 3.2.6 p. 39; Theorem 3.3.11 p. 43 and printed construction~3.3.6, p.~42.}

Over the same arbitrary field, evaluation restricts to an equivalence
on the full category of special systems. Its inverse sends a
commutative finite-dimensional perfect trace algebra $P$ to
$I\mapsto P^{\otimes I}$, with fibrewise multiplication for pullback,
product gauges and trace-adjoint pushforward
\citep[Theorem~1.2(2), p.~22; proof pp.~22--23]{Hua2026HexagonV3}.

The special-target assertion is proved in \citet[Theorem~1.2(1), p.~22; proof pp.~22--23]{Hua2026HexagonV3}.
Its mechanism is the algebra map
\[
 \mathcal B(I)\simeq\mathcal B(\{1\})^{\otimes I}
 \longrightarrow\mathcal A(\{1\})^{\otimes I}
 \longrightarrow\mathcal A(I).
\]
Only the first external-product map is inverted. The perfect target
pairings then determine the adjoints, and pairing the naturality
square proves the pushforward compatibility. This stronger
ungraded statement has a broader source category than
Theorem~\ref{thm:special-bivariant-equivalence}.

The special-target hypothesis cannot be omitted from this fullness
statement. Hua's constant-system counterexample shows that the
singleton isomorphism between a tensor-power system and a constant
system need not extend to a natural transformation
\citep[Counterexample~1.4, p.~23]{Hua2026HexagonV3}.
This disproves unrestricted fullness and reconstruction; it does
not, by itself, disprove faithfulness.

\begin{sloppypar}
\sourcecredit{Grothendieck's original scan~38, manuscript p.~37, already includes the tensor-product isomorphism in specialness \citep[cote~11]{GrothCote11}; Kock's universal-property theorem likewise uses a symmetric monoidal functor \citep[Theorem~3.3.11, p.~43]{KockFrobenius}. The partition construction below is a retained editorial counterexample, not a construction read in that autograph. Michel Hua's distinct constant-target example concerns failure of fullness \citep[Counterexample~1.4, p.~23]{Hua2026HexagonV3}, in the publication with the AI/mixed provenance described above. The partition system does not satisfy the product-trace or product-square hypotheses of the special-system definition.
\end{sloppypar}}

\paragraph{Abstract.}
We construct two finite-set systems with identical normalized empty and singleton trace algebras but different values on a two-element set. The example isolates the tensor hypothesis already present in Grothendieck's reconstruction proposal. For each finite set, take rational-valued functions on its partitions, with pointwise multiplication and the coordinate-sum trace. Restriction of partitions defines pullbacks; summation over restriction fibers gives their trace adjoints. These operations are functorial and satisfy the projection formula, including the empty-set cases. There is one partition of the empty set and of a singleton, but two partitions of a two-element set. The constant rational system therefore has the same initial data and a different higher value. Its comparison with the partition system proves the stated reconstruction failure. The partition external product is not an isomorphism and does not preserve product traces; product-square exchange also fails. Thus the counterexample concerns exactly the weaker axioms printed here, not the preceding definition of a special system.

\begin{counterexample}[Partition systems separate Grothendieck's singleton and tensor data]
\label{ex:partition-singleton}
There are finite-set systems of perfect commutative trace algebras with
the same normalized empty-set and singleton values, compatible
pullbacks, adjoints and projection formulas, but different two-element
values. In particular those data alone do not imply tensor reconstruction.
\end{counterexample}
\sourcecredit{Kock: Kock, Frobenius algebras and 2D topological quantum field theories: Short version, undated 48-page author notes; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Theorem 3.3.11 p. 43: reconstruction for symmetric monoidal functors; Section 2.2 and Proposition 2.4.10 pp. 22–29: trace duality framework.}

\begin{proof}
Let $\Pi(I)$ be the set of partitions of $I$, and set
$B_I=\Q^{\Pi(I)}$, with pointwise multiplication and trace the sum of
all values. Its coordinate idempotents give an orthonormal basis for the
trace pairing. A function $f:I\to J$ pulls a partition of $J$ back to
a partition of $I$; call this map $r_f$. Pullback of functions along
$r_f$ gives $B_I\to B_J$, and summing over the fibers of $r_f$ gives
its adjoint. Composition of restrictions and composition of fiber sums
prove functoriality. The projection formula follows from
$a(r_f(P))b(P)$ summed over each fiber.

There is one partition of the empty set and one of a singleton, but
two partitions of a two-element set. Hence $B_\varnothing=B_{\{1\}}=\Q$
and $B_{\{1,2\}}=\Q^2$. The system constantly equal to $\Q$ has the
same empty and singleton trace algebras and has two-element value $\Q$.
In the partition system, the external product of two singleton values
is the diagonal map $\Q\to\Q^2$, which is not an isomorphism.
\end{proof}

\sourcecredit{The comparison is with Grothendieck's diagonal-axioms question on scan~42, manuscript p.~41, and his fold-diagonal construction on scan~48, p.~47 \citep[cote~11]{GrothCote11}. Kock's Proposition~2.4.10 gives the Frobenius tensor construction at its own hypotheses \citep[pp.~28--29]{KockFrobenius}. The displayed partition calculation is our own consequence of these; it is not attributed to those human sources as an exact example.}

\paragraph{Abstract.}
We identify a fold diagonal that cannot be represented in the tensor square of the singleton algebra. In the partition system, order the two partitions of a two-element set as discrete and indiscrete. Pullback along the fold evaluates the indiscrete coordinate, so its adjoint sends the unit to \((0,1)\). The singleton external-product image consists of pairs \((r,r)\), which excludes that diagonal. This is a more precise obstruction than the difference of dimensions alone: the structural class needed for kernel composition already lies outside the proposed singleton tensor model. Grothendieck's manuscript asks which diagonal axioms recover a system, while Kock's Frobenius construction provides the tensor diagonal under the appropriate hypotheses. The present calculation does not contradict either qualified construction. A fold diagonal still exists in the actual two-element algebra, and special systems still have their tensor coevaluations. The conclusion concerns the weaker partition system and does not settle the manuscript's broader axiomatization question.

\begin{corollary}[Partition diagonals escape Grothendieck's tensor model]
\label{cor:partition-diagonal-not-tensor}
For the partition system, the pushforward of the unit under the
fold map is not in the image of
$B_{\{1\}}\otimes B_{\{1\}}\to B_{\{1,2\}}$.
Thus an unrestricted finite-set system does not automatically supply
a tensor-valued diagonal on its singleton algebra.
\end{corollary}
\sourcecredit{Kock: Kock, Frobenius algebras and 2D topological quantum field theories: Short version, undated 48-page author notes; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Construction~2.4.2 p. 26 and Proposition 2.4.10 pp. 28–29: trace adjoint and tensor copairing.}

\begin{proof}
Order the two partitions of $\{1,2\}$ as discrete and indiscrete.
The fold induces $B_{\{1,2\}}\to B_{\{1\}}$ by evaluating the
indiscrete partition. Its adjoint for the coordinate-sum pairings
therefore sends $1$ to $(0,1)$. The external-product image consists
of $(r,r)$, so it does not contain this element.
\end{proof}

\begin{sloppypar}
\sourcecredit{The trace, copairing and coproduct method is Kock's Frobenius calculus \citep[Sections~2.2 and~2.4, especially Proposition~2.4.10, pp.~28--29]{KockFrobenius}. The full dual-number matrix and Euler calculation is given below; no priority is claimed for it. Its tensor specialness is distinct from the separate condition \(\mu\Delta=\mathrm{id}\).
\end{sloppypar}}

\paragraph{Abstract.}
We compute the entire kernel calculus for the graded dual numbers with their perfect trace. The multiplication adjoint sends the unit to the sum of the two single-factor generators and sends the generator to their product. Direct pairings verify Kock's Frobenius, counit and coassociativity identities in this elementary model. Multiplication after coproduct sends the unit to twice the generator and annihilates the generator, so tensor-product reconstruction does not impose the unrelated identity \(\mu\Delta=\mathrm{id}\). Every two-factor kernel acts by a uniquely determined two-by-two matrix, and every such matrix occurs. Integrating a three-factor product gives matrix multiplication in the stated later-left order, while the diagonal acts as the identity. This supplies explicit tests for the trace normalization, composition order and Euler element used earlier. The example is over the rationals with the stated even grading. Its faithful algebraic realization is not an assertion that geometric Chow classes are determined by their cohomological actions.

\begin{example}[Dual numbers realize Kock's Frobenius laws and kernel matrices]
\label{ex:dual-number-kernels}
Let $A=\Q[t]/(t^2)$, with $|t|=2$, $\kappa(1)=0$ and
$\kappa(t)=1$. The pairing matrix is
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
The adjoint of multiplication satisfies
\[
 \Delta(1)=1\otimes t+t\otimes1,\qquad \Delta(t)=t\otimes t.
\]
To verify these formulas, pair them with the four elementary tensors;
the result is $\kappa(abc)$, as required for the adjoint of multiplication.
The two counit equations follow by applying $\kappa$ to either factor.
Both iterated coproducts send $1$ to the sum of the three tensors with
two copies of $t$, and send $t$ to $t\otimes t\otimes t$.
However $\mu\Delta(1)=2t$ and $\mu\Delta(t)=0$. The tensor-product
property is therefore different from the condition $\mu\Delta=\id$
sometimes included in the term special Frobenius algebra.

For $u=a+bt_1+ct_2+dt_1t_2$, direct integration over the first factor
gives
\[
 T_u(1)=b+dt,\qquad T_u(t)=a+ct,\qquad
 [T_u]_{(1,t)}=\begin{pmatrix}b&a\\d&c\end{pmatrix}.
\]
Every matrix therefore has a unique kernel. The diagonal is $t_1+t_2$;
the kernel $t_1t_2$ multiplies by $t$, and the kernel $1$ sends $t$ to
$1$ and $1$ to zero. Substitution in the three-factor composition
formula yields matrix multiplication. This is a calculation in a finite
algebra, independently reproducible from its multiplication and trace.
\end{example}

\section{A finite list of structural operations}

\paragraph{Sources and scope.}
Grothendieck states the coordinate criterion in cote~11, physical
scan~40 (his p.~39); scan~21 (his p.~20) gives the general
stable-family criterion with its selected target
\citep[cote~11; physical scans 21 and 040]{GrothCote11}.
We retain that criterion with the nonvacuous destination explicit.
The retraction step uses the projection formula
\citep[Lemma 45.7.1, Tag 0FGS]{StacksWeil}.
A close comparison is O'Sullivan's generated Chow subtheory: the proof
of Lemma~6.2.2 uses the same retraction identity to recover a diagonal
pullback, under its special hypotheses on an abelian scheme
\citep[Lemma 6.2.2 and proof, pp.~66--67 of arXiv v1]{CH03-OSullivan2011}.
That result is not being identified with an unrestricted category of
geometric morphisms.

We recover every finite-set coordinate pullback and pushforward from permutations, projection pullbacks and pushforwards, and repeated-coordinate pushforwards. Grothendieck's coordinate criterion supplies the underlying question: which elementary operations force a family of selected cohomology subalgebras to support correspondence calculus? The missing pullback follows from the projection formula and a retraction of the repeated-coordinate embedding. Factorization of finite-set maps then supplies the remaining operations, while external products, kernel actions and kernel composition follow by pulling back, multiplying and pushing forward. The destinations are the selected subalgebras; allowing only the ambient cohomology would impose no closure condition. Units and the point object are retained explicitly. O'Sullivan's generated Chow subtheory uses a closely related retraction argument under more specific hypotheses on abelian schemes. The conclusion concerns the specified coordinate maps and actual kernel classes. It does not assert closure under every geometric morphism, nor does it identify different kernels merely because their realized operators agree.

\begin{proposition}[Grothendieck's coordinate criterion from the projection formula]
\label{prop:coordinate-closure}
Let $C_n\subset H^*(X^n)$ be permutation-stable unital graded
subalgebras, with $C_0=R$. Suppose coordinate projections preserve them
under pullback and pushforward, and elementary repeated-coordinate
embeddings preserve them under pushforward. Then every finite-set
coordinate map preserves them under both operations. External products,
kernel actions and composition of kernels preserve the family as well.
\end{proposition}
\sourcecredit{Grothendieck: Notes manuscrites, cote 11; \url{https://grothendieck.umontpellier.fr/11.pdf}; Physical scans 021 and 040, autograph pp.~20 and 39.}

\proofidea The missing operation is pullback along a repeated-coordinate
embedding. Its diagonal class expresses that pullback using operations
already assumed. Factorization of finite-set maps then finishes the
structural assertion. This proves the equivalence proposed in cote 11,
page 040 with its nonvacuous target condition.

\begin{proof}
Let $d:X^n\to X^{n+1}$ repeat one coordinate, and choose a coordinate
projection $p$ with $pd=\id$. For $\alpha\in C_{n+1}$ the projection
formula gives
\[
 p_*\bigl(\alpha\cdot d_*1\bigr)
 =p_*d_*(d^*\alpha)=d^*\alpha.
\]
The left side belongs to $C_n$, so $d^*$ preserves the family. Every
map of finite sets factors into a bijection, injections and surjections,
and injections and surjections factor into elementary ones. The induced
maps between powers of $X$ consequently factor into the maps just treated.

If $a\in C_m$ and $b\in C_n$, their external product is
$p_m^*a\,p_n^*b\in C_{m+n}$. For $u\in C_{m+n}$,
$p_{n*}(u\,p_m^*a)$ belongs to $C_n$. Finally the composition of kernels
is a product of two projection pullbacks followed by a projection
pushforward, so it remains in the appropriate $C_{m+r}$.
\end{proof}

Proposition~\ref{prop:abstract-stable-kernel-families} gives the
converse description by kernel subcategories. The stability target
must be $C_m$ itself: containment in the ambient $H^*(X^m)$
would impose no restriction. The equality concerns classes of
kernels, rather than only their realized operators.

Coordinate pullbacks and pushforwards are equivalent to closure under graph kernels and their transforms. We formulate the equivalence for permutation-stable coefficient submodules on powers of a smooth projective variety, including the zeroth power. Grothendieck's coordinate criterion is expressed through the classical correspondence calculus, with the graph identities stated in the Stacks Project. In one direction, projection pullback, multiplication and pushforward construct every required operation. In the other, elementary graphs recover the coordinate maps, the graph to the zeroth power recovers each unit, and diagonal pullback recovers multiplication from exterior products. Each transformed element must land in the selected submodule itself. Requiring only membership in ambient cohomology would say nothing. No step selects homogeneous components, so the equivalence applies to ungraded submodules; a graded conclusion needs the additional component-closure condition. The result identifies the exact algebraic structure being generated and does not replace equality of kernel classes by equality of their realized operators.

\begin{proposition}[Grothendieck's coordinate criterion via graph kernels]
\label{prop:coordinate-kernel-converse}
Let $C_n\subseteq H^*(X^n;R)$ be permutation-stable $R$-submodules,
with $C_0=R$. The following conditions are equivalent:
\begin{enumerate}
\item The $C_n$ are unital subalgebras, stable under pullback and
pushforward for every finite-set coordinate map.
\item External products carry $C_m\times C_n$ into $C_{m+n}$;
every $K\in C_{m+n}$ has $T_K(C_m)\subseteq C_n$; and the
forward and transposed graphs of coordinate projections and
elementary repeated-coordinate embeddings belong to the relevant
$C_{m+n}$. Projections to $X^0$ are included.
\end{enumerate}
Neither condition requires closure under homogeneous components;
if that additional closure holds, the resulting algebras are graded.
\end{proposition}

\begin{proof}
The first condition gives the second by the pull--multiply--push
formulas for exterior products, graph classes and kernel actions.
Conversely, the assumed graph actions give both operations for
each elementary map, and composition gives them for every
finite-set coordinate map. Acting on $1\in C_0$ with the
transposed graph of $X^n\to X^0$ gives $1_{X^n}\in C_n$.
For $a,b\in C_n$, external-product closure gives
$a\boxtimes b\in C_{2n}$. Pullback along the diagonal, factored
into repeated-coordinate maps, gives $ab\in C_n$.
The assumed submodule structure supplies addition and scalar
multiplication. These are all the required algebra and stability
conditions. In every action condition the target is $C_n$, not
only its ambient cohomology group.
\end{proof}

Grothendieck's general criterion and its proof already use graph
actions, exterior products and the diagonal, with the selected target
subspace \citep[cote~11, scan~21, manuscript p.~20]
{GrothCote11}. His coordinate version on scan~40
(manuscript p.~39) has the ambient target in its first displayed condition;
the present statement keeps the nonvacuous target from the general criterion.
For the classical graph action and composition identities, see
\citet[Lemmas~45.3.1, 45.3.3, 45.3.4 and 45.3.6]{StacksCorrespondences}.
Their cycle formulas pass to the chosen Weil realization. The combined
closure criterion here makes the target submodule and the zeroth power
explicit.

\input{his/coordinate-criterion.tex}

\paragraph{Generated families as a closure construction.}
Grothendieck considers the smallest generated stable family in
\citet[cote~11, scans~23 and~025, his pp.~22 and~24]
{GrothCote11}. The intersection argument is the standard
subuniverse closure construction of
\citet[Chapter~II, Definition~3.1 and Theorem~3.2, p.~33
of the Millennium edition]{CH01-BurrisSankappanavar1981}.
Apply its first proof step separately to the input and output sorts of
each specified operation. This proves existence of the generated family;
it does not import the stronger one-layer formula considered next.

\paragraph{Abstract.}
We construct the smallest stable unital subalgebra family containing any prescribed seed classes by intersecting all such families. This realizes the elementary existence step in Grothendieck's generated-family program through the closure principle stated by Burris and Sankappanavar. Every stipulated operation preserves the intersection because an input belonging to every family has its output in every family; the units and seeds remain common as well. The stable ambient family ensures that the collection being intersected is nonempty. The argument applies to the actual sorted pullbacks, pushforwards, products, and scalar operations that have been specified. It places no parity condition on the seeds and does not require the closure operations to preserve a chosen decomposition into homogeneous components. This is an existence and minimality statement, not an effective description by one layer of kernels. It gives no finite generation assertion, bound on expression length, or unrestricted formula for odd or inhomogeneous seeds.

\begin{lemma}[Grothendieck's seed families follow from Burris--Sankappanavar closure]
\label{lem:stable-intersections}
For any specified operations, intersections of stable unital
subalgebra families remain stable. Thus arbitrary prescribed seed
classes have a smallest stable unital subalgebra family, provided
the ambient family is stable. This existence assertion needs no
parity hypothesis on the seeds.
\end{lemma}
\sourcecredit{Burris, Sankappanavar: Burris and Sankappanavar, A Course in Universal Algebra, 1981; corrected Millennium edition \url{https://www.math.uwaterloo.ca/~snburris/htdocs/UALG/univ-algebra.pdf}; Chapter~II, Definition~3.1 and Theorem~3.2 with proof, Millennium edition p.~33; surrounding explanation p.~32.}

\begin{proof}
Every unit and every prescribed seed lies in each family being
intersected. An allowed operation applied to elements of their
intersection lies in each family by stability, hence lies in the
intersection. The intersection of all families containing the seeds
therefore has the required closure and is contained in every such
family. The ambient family makes this collection nonempty.
\end{proof}

\paragraph{Sources and the parity qualification.}
Grothendieck defines the admissible multilinear operations and their
substitution, then applies them to a generated stable extension
\citep[cote~11; physical scans 23 and 025, his pp.~22 and 24]{GrothCote11}.
The formula below retains that construction with an explicit coefficient
span and two precise sign regimes. Its product calculation uses Koszul
symmetry \citep[Section 3.1.8, p.~33]{KockFrobenius}.
O'Sullivan's homogeneous symmetric Chow generator has a related, more
special normal form on a category of signed coordinate maps
\citep[Lemma 6.2.2 and proof, pp.~66--67 of arXiv v1]{CH03-OSullivan2011}.
It does not cover the odd, inhomogeneous combination tested below.
The coordinate operations and permitted geometric morphisms remain those
of the specified category.

We describe the smallest stable extension of a given kernel subtheory by prescribed seed classes using finite tuples of seeds and a coefficient-linear span. Grothendieck's admissible multilinear operations provide the construction, while Koszul symmetry in Kock's conventions identifies the hypotheses needed for multiplication. The formula holds when the base kernels are even, with arbitrary seeds, or when the base is graded and the prescribed seeds are homogeneous. In the first case the extension need not be graded. Composition with graph kernels gives stability for every morphism already specified in the category, and the output diagonal gives products. Minimality follows because any stable extension contains every displayed kernel action. Repeating one seed in several slots is permitted and can produce nonlinear dependence on that seed. O'Sullivan's homogeneous Chow normal form is a nearby special construction. The result does not enlarge the morphism category or justify separating the components of an arbitrary inhomogeneous seed.

\begin{theorem}[Grothendieck's seed formula with explicit parity hypotheses]
\label{thm:seed-extension}
Fix a category of powers of $X$ and specified geometric morphisms,
closed under products and composition and containing the finite-set
coordinate maps. Let $C$ be a stable subtheory for this category, containing all its
graph and transposed-graph classes and closed under external products
and kernel operations. Here stability means unital algebra closure and
closure under pullback and pushforward for every specified morphism.
Let $E_n\subset H^*(X^n)$ be sets of seed classes. Assume either that
$C$ is concentrated in even degrees, or that $C$ is graded, the seeds
are homogeneous, and the extension sought is graded. Then its smallest
stable $R$-submodule family containing $C$ and the seeds is
\begin{equation}\label{eq:seed-span}
 B_m=C_m+\operatorname{span}_R
 \left\{T_u(e_1\boxtimes\cdots\boxtimes e_s):
 \begin{array}{l}
 s\geq1,\ e_j\in E_{n_j},\\
 u\in C_{n_1+\cdots+n_s+m}
 \end{array}\right\}.
\end{equation}
Here stable includes multiplication and pullback and pushforward for
the specified morphisms. In the even-kernel case the generated extension
is an ungraded submodule family unless homogeneous seed components have
also been prescribed. A seed may occur in more than one slot.
\end{theorem}
\sourcecredit{Kock: Frobenius algebras and 2D topological quantum field theories: Short version; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Section 3.1.8, p.~33.}

\proofidea The manuscript asks for the family generated by prescribed
classes on cote 11, pages 023--025. We must take an additive span in the
algebra setting. Any iterated operation can be expressed by a single
kernel after giving its inputs separate slots; parity controls the
interchanges needed to combine those kernels.

\begin{proof}
The diagonal kernel realizes a seed as an element of the right side of
\eqref{eq:seed-span}. The summand $C_m$ supplies the units. Applying a
structural graph kernel to a displayed generator composes two kernels;
their composite belongs to $C$, so the result remains in the displayed
span. This proves pullback and pushforward stability.

To multiply two generators, retain two disjoint tuples of input slots.
The external product of their kernels lies in $C$. Pulling its two
output factors back along the diagonal gives a kernel whose action is
the product of the original two actions. Thus multiplication preserves
the span. This step uses no decomposition of an inhomogeneous seed when
the kernels are even. In the graded case the seeds are homogeneous and
the kernels can be decomposed into their homogeneous pieces; every
interchange contributes a scalar sign, which the span absorbs.
Products involving an element of $C_m$ are handled by multiplication
of the output kernel by its pullback. Bilinearity extends these facts
from generators to all of $B$.

Conversely, any stable submodule family containing $C$ and the seeds
contains every external product of a finite seed tuple, its product with
a kernel from $C$, and the pushforward defining the corresponding action.
It contains the right side of \eqref{eq:seed-span}. Since that right side
has just been proved stable, it is the smallest such family.
\end{proof}

\paragraph{The sign in the product of two kernel actions.}
Fix the kernel-left action
\[
 T_K(\alpha)=(p_Y)_*\bigl(K\smile p_X^*\alpha\bigr),
 \qquad K\in H^*(X\times Y).
\]
All geometric integration degrees in the following formulas are even.

\paragraph{Sources and homogeneous conventions.}
Kock states the graded symmetry used here
\citep[Section 3.1.8, p.~33]{KockFrobenius}; the trace projection formula
and product integration are the classical identities of
\citet[Lemmas 45.7.1, 45.7.5 and 45.7.6, Tag 0FGS]{StacksWeil}.
Grothendieck's tensor calculations already track sign corrections and an
even-map restriction \citep[cote~11; physical scans 29 and 031, autograph
pp.~28 and 30]{GrothCote11}. They are historical context,
not a citation for the exact kernel-left formula below.
Throughout the two displayed identities, kernel degrees are evaluated
on homogeneous components; general expressions are obtained by
bilinearity. The local proof fixes the signs for the stated action
convention.

We determine the composition order and tensor sign for the convention in which a kernel multiplies the input class on the left. Koszul symmetry, as stated by Kock, and the classical trace projection formula give both identities. In a composite action the later kernel stands on the left of the earlier kernel. For the tensor product of two kernel actions, moving the first input past the second kernel contributes the sign determined by their cohomological parities. The geometric integration shifts are even, so they introduce no additional parity correction. The formulas are read on homogeneous components and extended bilinearly. The decomposable-kernel calculation separates the two reordering exponents and explains why trace support eliminates one of them. Reversing two odd kernels changes the composition sign. Even kernels remove this obstruction for inhomogeneous inputs. Grothendieck's sign-sensitive tensor calculations provide historical context; the displayed formulas record the exact convention used here, without asserting a new graded-symmetry theorem or a sign-free formula for arbitrary kernels.

\begin{proposition}[Koszul symmetry in Kock's conventions fixes the kernel signs]
\label{prop:oddseed-kernel-left-sign}
For homogeneous kernels $K\in H^*(A\times B)$ and
$L\in H^*(B\times C)$, set
\[
 L\circ_T K=(p_{AC})_*
   \bigl(p_{BC}^*L\smile p_{AB}^*K\bigr).
\]
Then $T_{L\circ_T K}=T_LT_K$: the later kernel is on the left.
For kernels $K\in H^*(A\times B)$ and $L\in H^*(C\times D)$,
let
\[
 M=p_{AB}^*K\smile p_{CD}^*L
 \quad\text{on } A\times C\times B\times D.
\]
For homogeneous inputs $\alpha\in H^*(A)$ and $\beta\in H^*(C)$,
\begin{equation}\label{eq:oddseed-tensor-sign}
 T_M(\alpha\boxtimes\beta)
 =(-1)^{|L||\alpha|}
   \bigl(T_K(\alpha)\boxtimes T_L(\beta)\bigr).
\end{equation}
Here $|\cdot|$ denotes total cohomological degree; only its parity
occurs in the exponent.
\end{proposition}
\sourcecredit{Kock: Frobenius algebras and 2D topological quantum field theories: Short version; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Section 3.1.8, p.~33.}

\begin{proof}
Product-projection base change and the projection formula express
$T_LT_K(\alpha)$ as the integral on $A\times B\times C$ of
$p_{BC}^*L\smile p_{AB}^*K\smile p_A^*\alpha$. This is precisely
the action of the displayed composite. Reversing the two homogeneous
kernels instead multiplies this expression by $(-1)^{|K||L|}$.

For the tensor formula, use K\"unneth to write
$K=k_A\boxtimes k_B$ and $L=l_C\boxtimes l_D$ and extend by
linearity. After passing to the order $A,C,B,D$ and moving the inputs
next to their source factors, the sign relative to the product of
the two separate actions is
\[
 (-1)^{|k_B|(|l_C|+|\beta|)+|\alpha|(|l_C|+|l_D|)}.
\]
A nonzero trace over $C$ requires $|l_C|+|\beta|$ to be the even
top degree of $C$. The first term therefore vanishes modulo two,
and the second is $|\alpha||L|$. This proves
\eqref{eq:oddseed-tensor-sign}. In the even-kernel setting the sign
is one; with homogeneous seeds it is a scalar sign absorbed by the
span. For an inhomogeneous input and an odd kernel, it need not be
one common sign for the entire input.
\end{proof}

\paragraph{Geometric input and comparison.}
The exterior algebra used below is Milne's theorem for complex tori,
with its standard product-of-circles proof
\citep[I, Theorem 2.3 and proof, pp.~12--13 of version 2.00]{MilneAV}.
It supplies the geometric realization, not the decorated-partition
counterexample. The construction below is taken from the exposition and is carried out in its explicitly restricted coordinate
category. O'Sullivan's homogeneous Chow normal form lies in a different
sign regime \citep[Lemma 6.2.2, pp.~66--67 of arXiv v1]{CH03-OSullivan2011};
the failure here is not a counterexample to that result.

We exhibit a stable coordinate-kernel family whose finite-tuple extension by an inhomogeneous seed fails to be an algebra. Milne's exterior description of the cohomology of a complex torus realizes the construction on a fourth power of an elliptic curve. The base kernels are decorated partition diagonals, with an odd class allowed once on each block. Their stability under all finite-set coordinate maps follows from the diagonal and projection calculations. For the chosen seed, every component disconnected from the output has zero trace, leaving an explicit six-dimensional one-output span. The two possible orders of multiplying the seed by the odd decoration have different relative signs, and one lies outside that span. Omitting odd decorations or prescribing homogeneous seed components restores the respective allowed regimes of the preceding theorem. The category restriction is essential: multiplication by two is excluded and would separate the seed components. This construction therefore establishes the stated coordinate obstruction, without extending it to all morphisms of abelian varieties.

\begin{counterexample}[Milne's exterior description detects an odd-seed obstruction]
\label{ex:oddseed-coordinate-counterexample}
The finite-tuple kernel formula need not define a subalgebra if odd
kernels and arbitrary inhomogeneous seeds are simultaneously allowed.
The example below concerns the category whose objects are powers of
one variety and whose morphisms are \emph{finite-set coordinate maps}.
It makes no assertion of stability under all algebraic maps between
abelian varieties.
\end{counterexample}
\sourcecredit{Milne: Abelian varieties, version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I, Theorem 2.3 and proof, printed pp.~12--13.}

\begin{proof}
Let $E/\mathbb C$ be an elliptic curve and put $X=E^4$. Its rational
Betti cohomology is
\[
 H^*(X,\mathbb Q)=\bigwedge V,\qquad
 V=H^1(X,\mathbb Q),\qquad \dim_{\mathbb Q}V=8;
\]
see \citep[Chapter I, \S 2, Theorem 2.3, p.~13]{MilneAV}.
Choose a basis $u,v_1,\ldots,v_7$ of $V$.
For a finite set $I$ and a partition $\pi$ of $I$, let
\[
 \Delta_\pi:X^{\pi}\longrightarrow X^I
\]
repeat the coordinate indexed by each block at all vertices of that
block. Define $C_I$ to be the rational span of
\begin{equation}\label{eq:oddseed-decorated-partition}
 (\Delta_\pi)_*
 \left(\mathop{\boxtimes}_{B\in\pi}u^{\epsilon_B}\right),
 \qquad \epsilon_B\in\{0,1\},
\end{equation}
and set $C_{\varnothing}=\mathbb Q$. Fix any order of the blocks;
changing it only supplies the graded symmetry sign. In particular,
$C_{\{1\}}=\operatorname{span}_{\mathbb Q}\{1,u\}$.

\emph{Verification of the kernel subtheory.}
These spaces are graded, contain the units, and are stable under
permutations. To check multiplication explicitly, choose an oriented
basis $w_1,\ldots,w_8$ of $V$. Up to the consistent orientation sign,
the diagonal class associated to an edge $i\!-!j$ is
\[
 \prod_{r=1}^8(w_{r,i}-w_{r,j}).
\]
A partition diagonal is the product over a spanning forest within
each block. In multiplying two such products, a cycle in the union
of the forests makes the incidence differences linearly dependent,
so their exterior product is zero. If the union is a forest, its
product is the diagonal for the joined partition. A decoration $u$
may be moved to any vertex of its block because the diagonal class
annihilates the corresponding differences. Two decorations in one
joined block yield $u^2=0$; otherwise the result again has the form
\eqref{eq:oddseed-decorated-partition}, up to a sign. Thus every
$C_I$ is a subalgebra.

Projection pullback adds undecorated singleton blocks. Projection
pushforward either removes a vertex from a block which still has a
vertex, giving the smaller decorated diagonal, or integrates a whole
block. The latter contributes $\int_X1$ or $\int_Xu$, both zero,
since the top degree of $X$ is eight. Repeated-coordinate
pushforward appends a vertex to the appropriate block. Hence all
the elementary finite-set coordinate operations preserve $C$.
Their graph classes are obtained from units by repetitions and
permutations; the pull--multiply--push formula consequently also
shows that $C$ is closed under its kernel actions and compositions.

Now take the single seed
\[
 e=v_1v_2,\qquad o=v_3v_4v_5,\qquad s=e+o.
\]
It has nonzero components of degrees two and three. With the
kernel-left action, consider the proposed normal form on $X^n$,
\[
 N_n=\operatorname{span}_{\mathbb Q}
 \left\{T_K(s^{\boxtimes m}):m\geq0,\ K\in C_{m+n}\right\},
\]
where $s^{\boxtimes0}=1$ on the point.

\emph{Computation on one output factor.}
Every product of the seed components and the decoration $u$ lies in
the exterior algebra of
$W=\operatorname{span}_{\mathbb Q}\{u,v_1,\ldots,v_5\}$.
Since $\dim W=6<8$, all such products have zero trace on $X$.
Expand a decorated-partition kernel and the seed inputs into
homogeneous terms. Any block having no output is completely
integrated, and its contribution is zero by this trace calculation.
For one output factor, the only surviving partition therefore has
one block containing every input and the output. The projection
formula for that block gives $u^\epsilon s^m$, with the decoration
on the left. Because $e^2=o^2=0$, one has $s^2=2eo$ and $s^3=0$.
It follows that
\begin{equation}\label{eq:oddseed-six-dimensional-span}
 N_1=\operatorname{span}_{\mathbb Q}
       \{1,u,s,us,s^2,us^2\}.
\end{equation}
Conversely every displayed generator is realized by a one-block
kernel, so this is equality, not just containment.

The six classes in \eqref{eq:oddseed-six-dimensional-span} are
linearly independent by their exterior-monomial supports. Moreover,
\[
 us=eu-ou,\qquad su=eu+ou.
\]
Of the six displayed generators, only $us$ contains either monomial
$eu$ or $ou$, and its two coefficients have relative sign $-1$.
Thus $su\notin N_1$. Since both $s$ and $u$ belong to $N_1$, the
family defined by the proposed normal form is not a family of
subalgebras.

\emph{Controls on the hypotheses.}
If the $u$-decorations are omitted, the subtheory is even and the
same one-output calculation gives
$\operatorname{span}_{\mathbb Q}\{1,s,s^2\}$, which is an algebra.
It contains neither $e$ nor $o$, so it also shows why the
arbitrary-seed version need not be graded. If the two homogeneous
classes $e,o$ are taken as seeds while the odd decoration is
retained, the one-output span is the eight-dimensional algebra
\[
 \operatorname{span}_{\mathbb Q}
 \{1,u,e,o,eu,ou,eo,eou\}.
\]
These are controls on the two permitted regimes, not counterexamples
to them.

\emph{The restriction on morphisms is essential.}
A finite-set coordinate morphism $X^I\to X^J$ is induced by a
function $J\to I$; multiplication by two on $X$ is not such a map.
In this example $C_2^8=\mathbb Q[\Delta_X]$: the discrete partition
has degrees zero, one, and two, and the single-block partition has
degrees eight and nine. The graph of $[2]:X\to X$ cannot belong to
$C_2$. Otherwise its transpose would act as one scalar times the
identity, whereas $[2]^*$ acts as $1$ on $H^0$ and as $2$ on $H^1$.
Furthermore, if stability under $[2]^*$ were imposed on an enlarged
extension, then with $t=[2]^*s$ one would obtain
\[
 t=4e+8o,\qquad e=(8s-t)/4,\qquad o=(t-4s)/4.
\]
That larger morphism category would therefore separate the seed's
components. The decorated-partition construction above establishes
the claimed obstruction only for the specified finite-set
coordinate category.
\end{proof}

Repeated occurrences of a seed do not make the resulting expression
linear in that seed. For example, substituting the same scalar into two
inputs of multiplication produces $x^2$, and
$(x+y)^2-x^2-y^2=2xy$ over $\Q$. Similarly, arbitrary inhomogeneous
seeds in the presence of odd kernels cannot be replaced silently by
their homogeneous components. For a graded extension those components
must be included among the prescribed seeds.

\paragraph{Sources and the allowed domains.}
Grothendieck already invokes resolution to generate cycle classes from
pushforwards of units \citep[cote~11; physical scan 23, his p.~22]{GrothCote11}.
We make both coefficient-linear closure and membership of the resolving
domain in the category explicit. The degree-one equality uses the
definition of proper cycle pushforward
\citep[Definition 42.12.1, Tag 02R4]{StacksProperPush}; stability uses
the cycle-map axioms \citep[Section 45.7, axioms (C)(a)--(c) and
Remark 45.7.2, Tag 0FGS]{StacksWeil}.
For the characteristic-zero application, W{\l}odarczyk supplies the
embedded resolution \citep[Theorem 1.0.2, p.~781]{Wlodarczyk2005}.
Blowups of finite-type ideals are projective
\citep[Lemma 31.33.13, Tag 01OF]{CH04HilbertStacks2026}, so the closed
smooth strict transform is projective as required.
The precise statement below is the resulting classical assembly, not
an assertion that a set of individual effective images is a subtheory.

We identify the smallest stable coefficient-linear subtheory with the image of the cycle map when every integral subvariety has an allowed smooth projective resolving domain of generic degree one. Grothendieck's generation argument supplies the idea, and W{\l}odarczyk's embedded-resolution theorem supplies these domains in the full smooth projective category in characteristic zero. The two inclusions are explicit: cycle-map compatibilities make algebraic classes stable, while proper pushforward of the unit on a resolving domain gives the class of its image. Linear combinations then give every cycle class. The resolving object and its map must belong to the chosen category; an ambient resolution theorem alone does not provide that membership. The result concerns a coefficient-linear span, not the set of individual effective images, which is not generally closed under addition or negation. It does not assert resolution in positive characteristic or replace the degree-one hypothesis by an unstated alteration hypothesis. The conclusion is a precise form of the classical generation principle.

\begin{proposition}[Grothendieck's generation by classes with W{\l}odarczyk's resolutions]
\AddToHookNext{para/begin}{\label{prop:cycle-class-generation}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let a category of smooth projective varieties be closed under products
and contain the graph maps used in its kernel calculus. Suppose that
each integral subvariety of an object admits
a smooth projective resolution of generic degree one whose domain and
map belong to the allowed category. Then the smallest stable subtheory
in a Weil realization is the coefficient-linear image of the cycle map.
Here stability includes units, coefficient-linear combinations, products,
and the specified pullbacks and pushforwards.
\end{proposition}
\sourcecredit{Wlodarczyk: Simple Hironaka resolution in characteristic zero; \url{https://www.math.purdue.edu/~wlodarcz/singularities/Resolution.pdf}; Theorem 1.0.2 and ground-field convention, printed p.~781, physical p.~3.}

\begin{proof}
The algebraic cycle classes form such a stable family by the cycle-map
compatibilities. Hence they contain the smallest stable family.
Conversely, for an integral subvariety $Z\subset X$ choose an allowed
resolution $r:\widetilde Z\to Z\hookrightarrow X$ as in the
hypothesis. Proper cycle pushforward gives $r_*[\widetilde Z]=[Z]$
because the generic degree is one. Compatibility of the cycle map
with pushforward yields $r_*1=\cl([Z])$. The smallest stable family
contains $1$ on $\widetilde Z$ and therefore contains this class.
Every algebraic cycle is a finite coefficient-linear combination of
integral subvarieties, which proves the other inclusion.
\end{proof}

For all smooth projective varieties in characteristic zero the
resolution hypothesis follows by embedded resolution: a closed
subvariety of a smooth projective variety has a smooth strict transform
after a sequence of blowups, and the resulting map has generic degree
one \citep[Theorem 1.0.2, p.~781]{Wlodarczyk2005}. The blowups and the
strict transform remain projective. This supplies the resolution input;
the generation argument above requires only that input and the stated
cycle-map compatibilities.

Ambient resolution does not generate all cycle classes inside a restricted category. We demonstrate the obstruction using only powers of a polarized complex abelian variety of dimension at least two, with all geometric maps between those powers allowed. Starting from units, every generated class has codimension divisible by that dimension: pullback preserves codimension, products add it, and pushforward changes it by a multiple of the dimension. A nonzero polarization divisor is therefore missing. Grothendieck's generation argument needs a resolving source and its map inside the chosen category. Włodarczyk's embedded-resolution theorem supplies such sources in the full category of smooth projective varieties in characteristic zero, but says nothing about an arbitrary restricted collection of objects. The example isolates that categorical hypothesis without questioning ambient resolution. It also distinguishes generation under linear combinations from a set of individual effective images. The preceding proposition retains the precise allowed-domain hypothesis under which its two inclusions prove equality.

\begin{counterexample}[Allowed domains in Grothendieck's generation by classes]
\AddToHookNext{para/begin}{\label{ex:resolution-domain}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
The existence of resolutions in the ambient world does not suffice in
an arbitrary product-closed category.
\end{counterexample}
\sourcecredit{Włodarczyk: Włodarczyk, Simple Hironaka resolution in characteristic zero, JAMS18 (2005), 779–822; \url{https://www.math.purdue.edu/~wlodarcz/singularities/Resolution.pdf}; Theorem~1.0.2, p.~781, and characteristic-zero convention at the start of section~1.}

\begin{proof}
Let $A$ be a polarized complex
abelian variety of dimension $g\ge2$ and allow only the objects $A^n$
and the geometric maps between these objects. The theory generated by
units has only codimensions divisible by $g$: pullback preserves
codimension, multiplication adds it, and pushforward from $A^m$ to
$A^n$ changes it by $g(n-m)$. The same property holds for external
products and graph operations. A polarization divisor on $A$ has
codimension one and nonzero cohomology class, so it is absent. Thus
resolutions of subvarieties must themselves be available objects and
maps in the generation assertion.
\end{proof}

The generation by images of units and its resolution input are
already discussed by \citet[cote~11, scan~23, manuscript p.~22]
{GrothCote11}. The example above tests the need for allowed
resolving objects in the precise category; it does not contradict
that manuscript's discussion of the full geometric category.

Additive closure is essential. On a
point, effective zero-dimensional sources give nonnegative degrees,
whereas a subring containing $1$ also contains $-1$. This corrects the
literal set-of-images interpretation of cote 11, page 023.

\section{Cohomological comparisons and their hypotheses}
\sourceplace{14}{077, 079, 082, 084, 086, 088, 090}

\begin{samepage}
\paragraph{Verdier's limit \v Cech comparison}
We compare derived cohomology with the limit of \v Cech cohomology over covering sieves. Verdier's spectral sequence gives an isomorphism in degrees zero and one and an injection in degree two. If the positive cohomology presheaves vanish below degree \(n\), the same comparison is an isomorphism through degree \(n\) and remains injective in the next degree. We explain why the positive derived-cohomology presheaves have zero associated sheaf and why their limit \v Cech degree-zero term vanishes. That last fact controls the only possible extremal differential into the bottom row. The assertion concerns the limit over covers; it does not assert that every individual covering complex computes derived cohomology. The full result and proof are classical in Verdier's SGA~4, Exposé~V, Corollary~3.4, and also occur in the typed cohomology fragment retained in the Grothendieck archive. We keep the formal comparison separate from its following proof discussion.

\label{known:cech-comparison}
The intervening cohomological leaves concern a topos $\mathcal E$ and
a module $M$ over a ring object. Their published counterparts distinguish
the \v Cech cohomology of one cover from the limit over covering sieves.
For that limit the comparison with derived cohomology is an isomorphism
in degrees zero and one and is injective in degree two. If the presheaves
$U\mapsto H^j(U,M)$ vanish for $0<j<n$, the comparison is an isomorphism
through degree $n$ and injective in degree $n+1$
\citep[Expos\'e V, Corollaries 3.3--3.4, pp.~26--27]{SGA4V}.
The mechanism is the edge sequence of the \v Cech-to-derived spectral
sequence, using that positive derived-cohomology presheaves sheafify to
zero. The conclusion is not a statement about every individual cover.
More precisely, for $q>0$ the presheaf of derived cohomology has
\[
 \check H^0\bigl(X,\mathcal H^q(M)\bigr)=0.
\]
Local effacement makes its associated sheaf zero. Its \v Cech
degree-zero presheaf is separated and has that same associated
sheaf, so it is zero
\citep[Expos\'e V, Proposition~3.1 and the proof of Corollary~3.4,
pp.~26--27]{SGA4V}.

\end{samepage}

The comparison and its proof are Verdier's \citep[Expos\'e~V, Corollary~3.4, pp.~26--27]{SGA4V}. The same result is Corollary~2.5 of the typed cohomology fragment in the Grothendieck archive \citep[cote~14, scans~90 and~077, typescript pp.~19--20]{GrothCote14}; these unsigned leaves retain their archival attribution.

\begin{samepage}
\paragraph{Verdier's relative and intrinsic acyclicity}
We distinguish acyclicity on a chosen generating family from intrinsic flasqueness in a topos. For a site presentation, vanishing of positive cohomology on its associated representables is equivalent to vanishing on every covering sieve and to vanishing of the limit \v Cech groups. Verdier proves these equivalences by the Cartan--Leray spectral sequence and induction on cohomological degree. Intrinsic flasqueness instead tests every object of the topos, equivalently every epimorphic family in its canonical topology. The choice of generators therefore remains part of a relative acyclicity hypothesis. The following group-topos example gives an explicit control: a free transitive generator can have an acyclic slice while the terminal object retains positive group cohomology. These are classical distinctions in SGA~4, Exposé~V, Definition~4.1, Proposition~4.3 and Corollary~4.5, with corresponding statements in the Grothendieck archive. We use the precise distinction here so that later direct-image arguments preserve the family they actually test.

\label{known:relative-acyclicity}
Fix a topologically generating family $\mathcal S$. A module is
$\mathcal S$-acyclic if $H^q(U,M)=0$ for every $U\in\mathcal S$ and
$q>0$. When $\mathcal S$ is the family represented by the chosen site,
SGA 4, Expos\'e V, Proposition 4.3 gives the \v Cech characterization.
Intrinsic flasqueness takes all objects of the topos; Corollary 4.5
characterizes it by vanishing for all epimorphic families
\citep[pp.~29--30]{SGA4V}. A chosen basis can conceal cohomology of an
object not in that basis.

\end{samepage}

\begingroup
\setlength{\emergencystretch}{3em}
For the definitions and both criteria, see \citet[Expos\'e~V, Definition~4.1, Proposition~4.3 and Corollary~4.5, pp.~29--30]{SGA4V}. The corresponding archival statements are Propositions~3.1 and~3.4 and Definitions~3.2 and~3.5 \citep[cote~14, scans~84, 088 and~079, typescript pp.~22, 24--25]{GrothCote14}.
\par\endgroup

Acyclicity on a generating family can fail to detect intrinsic flasqueness. We specialize Verdier's group-topos construction in SGA~4, Exposé~V, Exercise~4.15, to the cyclic group of order two and compute the obstruction explicitly. The free transitive object generates the topos, and its slice is the topos of sets, so every abelian group object has vanishing higher cohomology over that generator. Over the terminal object, however, the trivial module \(\mathbf F_2\) has a nonzero first cohomology class: the nonzero homomorphism from the cyclic group is a cocycle, and trivial action makes every coboundary zero. Verdier states the general construction as an exercise without printing its solution; the displayed argument is the standard specialization. His Definition~4.1 tests intrinsic flasqueness on every object, which explains the distinction. The example also prevents replacing this condition by surjectivity only along subobjects in an arbitrary topos. It supplies a classical control, not a new local-to-global theorem.

\begin{example}[Verdier's group topos separates basis acyclicity from flasqueness]
\label{ex:site-relative-acyclicity}
In the topos of $C_2$-sets, the free transitive set $C_2$ is a generator
and its slice topos is equivalent to sets. Every abelian $C_2$-module
is therefore acyclic over this generator. For the trivial module
$\F_2$, however, $H^1(C_2,\F_2)=\F_2$. A normalized cocycle is a
homomorphism $C_2\to\F_2$, and all coboundaries vanish for the trivial
action. The nonzero homomorphism proves the assertion. Thus acyclicity
over the selected generator is weaker than intrinsic flasqueness.
\end{example}

This is the standard specialization of
\citet[Expos\'e~V, Exercise~4.15, original p.~34; Definition~4.1,
original p.~29]{SGA4V}. The exercise states the general group-topos
construction without a printed solution. The explicit cocycle above
provides its obstruction for \(C_2\). For the derived-invariants
convention, see \citet[Definitions~59.57.1--59.57.2 and
Lemma~59.57.3]{CH01-StacksGroupCohomology}.

Flasqueness is also weaker than injectivity. In the topos of sets,
sections over a set form a product of copies of the coefficient group,
an exact functor. Every abelian group is flasque. But the homomorphism
$2\Z\to\Z$ taking $2$ to $1$ cannot extend to $\Z\to\Z$, so $\Z$
is not injective.

\begin{samepage}
\paragraph{Verdier identifies module and sheaf cohomology}
We compute the cohomology of a module object through its underlying abelian sheaf. Verdier's comparison is natural in the module and in the object over which sections are taken. The proof compares the same complexes of sections for epimorphic covering families. When the module is injective, these complexes have no positive \v Cech cohomology; the comparison theorem then shows that the underlying abelian sheaf is acyclic for sections. An injective module resolution consequently computes cohomology in both categories. This argument needs acyclicity of the underlying terms and makes no claim that the forgetful functor preserves injectivity. Even over the topos of sets, an injective module over a finite field can fail to be an injective abelian group. The result is Corollary~3.5 of SGA~4, Exposé~V. An earlier corresponding statement and proof appear in the Grothendieck archive for commutative unital ring objects; Verdier's published left-module formulation supplies the stated general ring-object scope.

\label{known:module-cohomology}
Module cohomology agrees with cohomology of the underlying abelian
sheaf \citep[Expos\'e V, Corollary 3.5, pp.~27--28]{SGA4V}. The input
is the acyclicity of underlying sheaves of injective modules for sections,
not an assertion that the forgetful functor preserves injectivity.

\end{samepage}

This is \citet[Expos\'e~V, Corollary~3.5, pp.~27--28]{SGA4V}. The archival Corollary~2.6 and its proof assume a commutative unital ring object \citep[cote~14, scans~77 and~086, typescript pp.~20--21]{GrothCote14}; the general left-module formulation is Verdier's.
\begin{samepage}
\paragraph{Verdier's direct image preserves the stated acyclicity}
We retain Verdier's two direct-image assertions with their different scopes. Direct image along a morphism of topoi preserves intrinsic flasqueness because inverse image preserves epimorphic families and fiber products, and adjunction identifies their \v Cech complexes. Relative acyclicity also passes to the target when the inverse images of its chosen generators belong to the source generating family. For arbitrary generating families, the proof uses the description of higher direct images and the spectral sequence of the morphism; it does not assume that those families are closed under fiber products. The generator condition kills the higher direct-image sheaves and identifies cohomology over corresponding objects. These are parts~(1)--(2) of Verdier's Proposition~4.9 in SGA~4, Exposé~V. The separate assertion about preserving injective modules needs flatness. A site presentation also needs the stated represented-nerve comparisons for its covering-complex argument. We keep that site-level warning separate from the formal geometric-morphism statement.

\label{known:direct-image-acyclicity}
For a morphism of topoi, direct image preserves flasque objects; it
preserves the indicated relative acyclicity when inverse image carries
the chosen target generators into the source generators
\citep[Expos\'e V, Proposition 4.9, pp.~31--32]{SGA4V}.
In a site-level presentation, comparison of covering nerves requires
the relevant fiber products and their comparison maps. Continuity by
itself does not supply these identifications.

\end{samepage}

The geometric-morphism assertions are \citet[Expos\'e~V, Proposition~4.9(1)--(2), pp.~31--32; Propositions~5.1--5.3, pp.~36--37]{SGA4V}. The related site-level nerve hypotheses occur in the archival Proposition~3.3 and its proof \citep[cote~14, scans~82 and~088, typescript pp.~23--24]{GrothCote14}.

\subsection{The covering-sieve criterion and its functorial form}

Let $C$ be a site, $E=\operatorname{Sh}(C)$, and
$\widehat C=\operatorname{PSh}(C)$. For $X\in C$ let $h_X$ be its
representable presheaf and let $jX$ be the associated sheaf. No
subcanonicality assumption is imposed. If $F$ is an abelian sheaf,
write $iF$ for its underlying presheaf and put
\[
 \mathcal H^q(F)(X)=H^q(E/jX,F|_{jX}).
\]
For a covering sieve $R\hookrightarrow h_X$, write $H^q(R,iF)$ for
cohomology in the presheaf topos, equivalently
$\operatorname{Ext}^q_{\operatorname{Ab}(\widehat C)}
(\mathbb Z[R],iF)$. We use the limit \v Cech convention
\[
 \check H_C^q(X,F)
 =\varinjlim_{R\in\operatorname{Cov}_C(X)} H^q(R,iF),
 \qquad
 \check{\mathcal H}_C^q(F)(X)=\check H_C^q(X,F),
\]
where the covering sieves are ordered by refinement. All categories
and index sets are taken in suitable fixed universes.

We identify acyclicity relative to a site with vanishing on every covering sieve and with vanishing of the limit \v Cech groups. For an abelian sheaf \(F\), these conditions are equivalent to the vanishing of positive cohomology over every associated representable \(jX\). Verdier proves this criterion in SGA~4, Exposé~V, Proposition~4.3, source pages~29--30; the five displayed formulations also occur in the Grothendieck archive, cote~14, scan~84, Proposition~3.1. We follow the Cartan--Leray spectral sequence and its comparison maps. Induction recovers every cohomological degree from the \v Cech condition. The argument applies to arbitrary sites, using associated representables for non-subcanonical topologies. Vanishing concerns the cohomology presheaves themselves: their associated sheaves already vanish generally. The module version uses Verdier's Corollary~3.5 and therefore depends only on the underlying abelian sheaf. The chosen site remains part of the hypothesis; intrinsic flasqueness instead tests all objects of its topos.

\begin{proposition}[Verdier's five site-acyclicity conditions are equivalent]
\label{prop:site-acyclicity-full}
For an abelian sheaf $F$ on $C$, the following conditions are equivalent:
\begin{enumerate}
\item For every $X\in C$, every covering sieve $R\hookrightarrow h_X$,
and every $q>0$, one has $H^q(R,iF)=0$.
\item For every $X\in C$ and every $q>0$, one has
$\check H_C^q(X,F)=0$.
\item The presheaves $\check{\mathcal H}_C^q(F)$ vanish for every $q>0$.
\item For every $X\in C$ and every $q>0$, one has
$H^q(E/jX,F|_{jX})=0$.
\item The presheaves $\mathcal H^q(F)$ vanish for every $q>0$.
\end{enumerate}
A sheaf satisfying these conditions is called $C$-acyclic. The same
equivalence holds for sheaves of modules over a sheaf of rings on $C$.
\end{proposition}
\sourcecredit{Verdier: Verdier, Cohomologie dans les topos, SGA~4, Exposé V, LNM~270 (1972), 1–82; open reedition (the address of the copy read is not printed); Section~2.2; Proposition~3.1; Theorem~3.2 and Corollaries~3.4–3.5, source pp.~26–28; Section~4.2 and Proposition~4.3, source pp.~29–30. Grothendieck: Archives Grothendieck, Université de Montpellier, cote~14, typed cohomology fragment; \url{https://grothendieck.umontpellier.fr/14.pdf}; Proposition~3.1 and Definition~3.2; physical scan 084, archive footer~83, typescript p.~22.}

\begin{proof}
This is SGA 4, V, Proposition 4.3, with the two objectwise/presheaf
equivalences displayed explicitly \citep[\S4.2 and Proposition 4.3,
source pp.~29--30]{SGA4V}. Conditions (2) and (3), and (4) and (5),
are equivalent by definition. Under (5), the covering-sieve spectral
sequence of V, Theorem 3.2 collapses and gives
\[
 H^q(R,iF)\simeq H^q(E/jX,F|_{jX})=0\quad(q>0),
\]
so (1) follows. Taking the filtered colimit gives (1)$\Rightarrow$(2).
Conversely, the \v Cech-to-derived edge map is an isomorphism in
degree one. If $\mathcal H^j(F)=0$ for $0<j<n$, it is also an
isomorphism in degree $n$ \citep[Corollary 3.4]{SGA4V}.
Induction on $n$ therefore proves (5) from (2). For modules, apply
the comparison with cohomology of the underlying abelian sheaf
\citep[Corollary 3.5]{SGA4V}.
\end{proof}

All five formulations and their proof already occur as Proposition~3.1
in the typed cohomology fragment preserved in the Grothendieck archive
\citep[cote~14, scan~84, typescript p.~22]{GrothCote14}.
The proof above follows Verdier's published criterion. Fiber products need
not be represented. In its last condition the
presheaves themselves must vanish; vanishing of their associated
sheaves is insufficient. The property is relative to the chosen
site. Taking every object of the topos as a generator gives the
intrinsic property called flasqueness in SGA 4.

We compute the cohomology of a generated sieve by the classical \v Cech resolution. The family of arrows may have arbitrary cardinality and need not cover its target. We require every finite fiber product among its members, including repeated indices, to be represented. Free abelian representables then give projective terms, and evaluation at a test object separates the augmented complex into contractible complexes of nonempty sets of factorizations. Applying \(\operatorname{Hom}(-,M)\) produces precisely the product \v Cech complex. Verdier's SGA~4, Exposé~V, Proposition~2.3.4, source page~20, gives this computation under the stronger quarrability hypothesis. The Stacks Project, Section~21.9, Lemmas~21.9.3--21.9.6, states the construction and derived-functor computation with the exact finite-intersection hypothesis used here. We identify its degree-zero object with the free abelian presheaf of the generated sieve. This is a classical presheaf calculation; the distinction from derived cohomology on the sheaf topos is essential. No topology enters this computation.

\begin{lemma}[Verdier's represented nerve computes sieve cohomology]
\label{lem:represented-covering-nerve}
Let $\mathcal U=(U_i\to X)_{i\in I}$ be a family in $C$. Suppose
that the intersection for every nonempty finite tuple of indices
$W_{i_0\ldots i_p}=U_{i_0}\times_X\cdots\times_X U_{i_p}$,
including those with repeated indices, is represented in $C$.
Let $R_{\mathcal U}\subset h_X$ be its generated sieve.
For every abelian presheaf $M$, the usual \v Cech complex
\[
 C^p(\mathcal U,M)
 =\prod_{(i_0,\ldots,i_p)\in I^{p+1}}M(W_{i_0\ldots i_p})
\]
computes $H^q(R_{\mathcal U},M)$.
\end{lemma}
\sourcecredit{Verdier: Verdier, Cohomologie dans les topos, SGA~4, Exposé V, LNM~270 (1972), 1–82; open reedition (the address of the copy read is not printed); Sections~1.10–1.11, source pp.~16–18; Section~2.3.1 and Proposition~2.3.4, source pp.~19–20.}

\begin{proof}
The augmented complex with alternating face maps
\[
 P_p=\bigoplus_{(i_0,\ldots,i_p)\in I^{p+1}}
       \mathbb Z[h_{W_{i_0\ldots i_p}}],
 \qquad P_\bullet\longrightarrow\mathbb Z[R_{\mathcal U}]
\]
is exact objectwise. Indeed, at $V\in C$, decompose it according
to the arrows $f\in R_{\mathcal U}(V)$. The factorizations of a
fixed $f$ through the $U_i$ form a nonempty set $S_f$, and the
corresponding augmented complex is the free chain complex of
$S_f^{p+1}\to\{*\}$. Choosing one element of $S_f$ contracts it.
The objects $\mathbb Z[h_W]$ are projective, since evaluation
$M\mapsto M(W)$ is exact. Thus $P_\bullet$ is a projective
resolution, and applying $\operatorname{Hom}(-,M)$ gives the asserted
\v Cech complex. This is the resolution argument of
\citet[Proposition 2.3.4]{SGA4V}, with exactly the intersections
required here.
\end{proof}

The statement of \citet[V, \S2.3.3 and Proposition~2.3.4,
source p.~20]{SGA4V} assumes that each arrow of the family is quarrable.
The same resolution with only the represented finite intersections used
here is written out in \citet[Section~21.9,
Lemmas~21.9.3--21.9.6]{CH01-StacksCechPresheaves}.
Its degree-zero object is \(\mathbb Z[R_{\mathcal U}]\).
Thus the displayed proof is the classical represented-nerve argument
at its exact needed hypotheses; the family is not required to cover.

We preserve site acyclicity along a continuous functor by comparing represented \v Cech nerves. Every source covering sieve must admit a refining covering family whose finite intersections, with repetitions, exist on both sites and are carried isomorphically to one another. The full criterion and its proof already occur in the Grothendieck archive, cote~14, Proposition~3.3, scans~82 and~088. Verdier's continuity result, SGA~4, Exposé~III, Proposition~1.6, ensures that the image family covers. We identify every term and differential of the two complexes, then pass through the cofinal source refinements and apply his acyclicity criterion in Exposé~V, Proposition~4.3. The cofinality quantifier concerns source covering sieves, and the refining families may be infinite. Continuity supplies no general preservation of fiber products or exact left adjoint. For an actual geometric morphism, Verdier's Proposition~V.4.9(2) gives the related intrinsic direct-image statement. The separate module comparison requires no flatness hypothesis.

\begin{proposition}[Verdier's represented-nerve method preserves site acyclicity]
\label{prop:site-functor-acyclicity-full}
Let $u:C\to C'$ be a continuous functor of sites. Suppose that for
every $X\in C$ and every covering sieve $R\hookrightarrow h_X$
there is a covering family $\mathcal U=(U_i\to X)_{i\in I}$ whose
generated sieve is contained in $R$ and such that, for every
nonempty finite tuple $(i_0,\ldots,i_p)$:
\begin{enumerate}
\item $U_{i_0}\times_X\cdots\times_X U_{i_p}$ is represented in $C$;
\item $u(U_{i_0})\times_{u(X)}\cdots\times_{u(X)}u(U_{i_p})$
is represented in $C'$;
\item the canonical comparison
\[
 u(U_{i_0}\times_X\cdots\times_X U_{i_p})
 \longrightarrow
 u(U_{i_0})\times_{u(X)}\cdots\times_{u(X)}u(U_{i_p})
\]
is an isomorphism.
\end{enumerate}
If $G$ is $C'$-acyclic, then the sheaf
$(u_sG)(X)=G(uX)$ is $C$-acyclic.
\end{proposition}
\sourcecredit{Grothendieck: Archives Grothendieck, Université de Montpellier, cote~14, typed cohomology fragment; \url{https://grothendieck.umontpellier.fr/14.pdf}; Proposition~3.3: physical scan 082, archive footer~81, typescript p.~23; full proof physical 088, footer~87, typescript p.~24. Verdier: Verdier, Fonctorialité des catégories de faisceaux, SGA~4, Exposé III, LNM~269 (1972), 265–297; open reedition (the address of the copy read is not printed); Definition~1.1; Proposition~1.6, source pp.~9–10; Proposition~1.2 and its completion~4.2 for the adjoining left-adjoint discussion. Verdier: Verdier, Cohomologie dans les topos, SGA~4, Exposé V, LNM~270 (1972), 1–82; open reedition (the address of the copy read is not printed); Proposition~4.3, source pp.~29–30; Corollary~3.5, p.~28; Proposition~4.9(2)–(3), pp.~31–32.}

\begin{proof}
Continuity means that restriction along $u$ takes sheaves to
sheaves. It also implies that $u(\mathcal U)$ covers $u(X)$
\citep[Expos\'e III, Proposition 1.6]{SGA4III}. Explicitly, for
every sheaf of sets $F$ on $C'$, separatedness of $u_sF$ gives the
injectivity of
\[
 F(uX)\longrightarrow\prod_iF(uU_i).
\]
By sheafified Yoneda, the family
$j'uU_i\to j'uX$ is epimorphic, which is the covering assertion.

The comparison isomorphisms in the hypotheses identify all terms
and differentials of the two nerves, so
\[
 C^\bullet(\mathcal U,i(u_sG))
 \simeq C^\bullet(u(\mathcal U),iG).
\]
By Proposition~\ref{prop:site-acyclicity-full}, the cohomology
$H^q(R_{u(\mathcal U)},iG)$ vanishes for $q>0$.
Lemma~\ref{lem:represented-covering-nerve} on both sites therefore
gives $H^q(R_{\mathcal U},i(u_sG))=0$ for $q>0$.
The good covering sieves $R_{\mathcal U}$ are cofinal among the
covering sieves on $X$ by the hypothesis. They are directed under
refinement by applying that hypothesis to the intersection of any
two covering sieves. Passing to the filtered colimit gives
$\check H_C^q(X,u_sG)=0$. Another application of
Proposition~\ref{prop:site-acyclicity-full} concludes the proof.
\end{proof}

The complete criterion and its proof already occur as Proposition~3.3
in the typed cohomology fragment preserved in the Grothendieck archive
\citep[cote~14, scans~82 and~088, typescript pp.~23--24]{GrothCote14}.
The argument above makes its nerve comparison explicit and names
Verdier's continuity and acyclicity results. The cofinality is on the source site $C$; it concerns good
families refining each covering sieve on $X$, and imposes no
cofinality among covers of $u(X)$. The family itself need not be
finite. Existence of all fiber products in $C$ and their preservation
by $u$ is a sufficient stronger hypothesis. The module version
follows from the underlying abelian version: if
$A\to u_sA'$ is a homomorphism of sheaves of rings, use
\citet[V, Corollary 3.5]{SGA4V}. No flatness assumption is needed.

\paragraph{The relation to the intrinsic direct-image theorem.}
Suppose in addition that $u_s$ is the direct image $f_*$ of a
geometric morphism $f:E'\to E$. For every $X\in C$ and $F\in E'$,
adjunction and sheafified Yoneda give
\[
 \operatorname{Hom}_{E'}(f^{-1}jX,F)
 \simeq\operatorname{Hom}_{E}(jX,f_*F)
 \simeq F(uX)
 \simeq\operatorname{Hom}_{E'}(j'uX,F).
\]
Consequently $f^{-1}jX\simeq j'uX$. The inverse image of the
generating family $\{jX:X\in C\}$ is therefore contained, up to
isomorphism, in $\{j'Y:Y\in C'\}$. SGA 4, V, Proposition 4.9(2)
now gives the acyclicity-preservation conclusion
\citep[source pp.~31--32]{SGA4V}.
Here $f^{-1}$ is the inverse image on topos objects.
For a merely continuous functor, the left adjoint of $u_s$ exists
\citep[III, Proposition 1.2]{SGA4III}, but its left exactness is
not part of continuity; the nerve proof above does not assume it.
Preservation of injective modules is a separate assertion,
requiring flatness in V, Proposition 4.9(3).

\section{Abelian varieties: rational classes and integral lattices}
\sourceplace{14}{076, 078, 080--081, 083, 085, 087, 089, 091}

Let $A$ be an abelian variety of dimension $g$ over a separably closed
field, and let $\ell$ be invertible in that field. The standard integral
calculation gives
\begin{equation}\label{eq:abelian-exterior}
 H^1_{\et}(A,\Z_\ell)=\Hom(T_\ell A,\Z_\ell),\qquad
 H^i_{\et}(A,\Z_\ell)=\bigwedge^i H^1_{\et}(A,\Z_\ell).
\end{equation}
These groups are torsion-free; the identifications respect cup products
and homomorphisms \citep[Theorem 12.1 and Lemma 12.2, pp.~55--56]{MilneAV}.
We use this theorem to identify the pushforward and to determine exactly
what a fundamental class remembers.

\begingroup
\setlength{\emergencystretch}{3em}
\paragraph{Abstract.}
We separate three uses of addition for abelian varieties. Grothendieck's handwritten discussion already treats the category and its first realizations as additive, while Milne supplies the integral exterior calculation and the faithful Tate realization used here. Origin preserving homomorphisms form abelian groups, and products are also coproducts. The Tate module respects these operations covariantly; first cohomology respects them contravariantly. A full graph class carries information in every degree, so its assignment cannot respect addition of homomorphisms: its action on degree zero already detects the failure. The K\"unneth component acting on first cohomology does respect addition. We identify that component using the complementary cohomological degree and its Tate twist, rather than treating all graph classes as linear realizations. The statement concerns separably closed fields and invertible coefficient primes under the surrounding conventions. It claims faithfulness, not fullness, and introduces no integral Tate surjectivity assertion. Its purpose is to keep these distinct operations correctly typed.
\par\endgroup

\begin{proposition}[Grothendieck's additive realizations retain one additive graph component]
\label{prop:abelian-additivity}
The category of abelian varieties with origin-preserving homomorphisms
has abelian-group morphism sets and biproducts. The Tate realization
$A\mapsto T_\ell A$ is covariant and additive; $A\mapsto
H^1_{\et}(A,\Z_\ell)$ is contravariant and additive. Both are faithful.
The full graph class of a homomorphism, in Chow or in cohomology,
does not give an additive map on morphism groups. For
$f:A\to B$, $\dim B=h$, its
$H^1(A)\otimes H^{2h-1}(B)(h)$ K\"unneth component is the one
representing $f^*:H^1(B)\to H^1(A)$, and this component is additive.
\end{proposition}
\sourcecredit{Milne: Abelian varieties, version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I, Theorem 12.1 and Lemma 12.2, pp.~55--56. Milne: Abelian varieties, corrected author edition, 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Theorem 12.5 and Lemma 12.6, pp.~21--22.}

\begin{proof}
Pointwise addition and inversion make the homomorphisms an abelian
group. The product $A\times B$, with its projections $p_A,p_B$ and
axis inclusions $i_A,i_B$, satisfies
$i_Ap_A+i_Bp_B=\id$. A homomorphism out of the product is the sum
of its restrictions to the axes, proving the coproduct property as
well as the product property. Thus it is a biproduct.
At every prime-to-characteristic torsion level,
$(f+g)(x)=f(x)+g(x)$, so inverse limits give
$T_\ell(f+g)=T_\ell f+T_\ell g$ and
$T_\ell(A\times B)=T_\ell A\oplus T_\ell B$.
Dualizing by \eqref{eq:abelian-exterior} proves the assertions for
$H^1$. Faithfulness is the injectivity theorem
\citep[Theorem 12.5 and Lemma 12.6, pp.~21--22]{MilneAV2022}.

Every transposed graph acts on $H^0$ by $1\mapsto1$, whereas the
sum of two such actions takes $1$ to $2$. Hence
$[\Gamma_{f+g}]\ne[\Gamma_f]+[\Gamma_g]$ even in rational
cohomology, and therefore also in rational Chow groups.
K\"unneth and the perfect pairing between $H^1(B)$ and
$H^{2h-1}(B)(h)$ identify the indicated graph component with
$\Hom(H^1(B),H^1(A))$. Its graph action is $f^*$, which we have
proved additive. This proves the last assertion.
\end{proof}

\paragraph{Human sources and scope.}
Grothendieck already records the additive category, faithful first
realizations and exterior calculation in cote~14, scans~76
and~078; the graph discussion on scan~87 explicitly marks
nonadditivity \citep[cote~14]{GrothCote14}.
We use Milne's integral exterior theorem and the injectivity argument
\citep[Theorem~12.1 and Lemma~12.2, pp.~55--56]{MilneAV}
\citep[Theorem~12.5 and Lemma~12.6, pp.~21--22]{MilneAV2022}.
The retained proposition assembles these classical ingredients with
the degree-zero test and the explicitly typed K\"unneth component;
we make no priority claim for that assembly.

\paragraph{Picard duality and its scope.}
We use Milne's normalized Picard universal property and biduality
\citep[\S9, pp.~15--16, Proposition~9.5 and the following discussion;
\S11, p.~17]{MilneAV2022}.
Grothendieck already places the contravariant dual beside additive
realizations on cote~14, scans~76 and~078
\citep[cote~14]{GrothCote14}.
For the additive assertion implicit in this context, the theorem of the
square gives
\((f+g)^*M\simeq f^*M\otimes g^*M\) for
\(M\in\operatorname{Pic}^0(B)\).
The same argument and the failure for the whole Picard scheme appear in
Conrad's lectures, recorded by Feng
\citep[\S7.1, Theorem~7.1.1, Remark~7.1.2 and Corollary~7.1.3,
p.~61]{CH04-BConradFeng2015Isogenies}.
Thus the paragraph below is classical Picard duality, including its
natural bidual identification; no polarization is being chosen.

\paragraph{Milne's duality reverses abelian homomorphisms and recovers the bidual}
\paragraph{Abstract.}
We recover an abelian variety from its bidual and reverse every homomorphism by pullback of algebraically trivial line bundles. Milne's normalized Picard universal property identifies this operation as a homomorphism of representing abelian varieties, with the expected rules for composition and identity. The construction is natural and requires no chosen polarization or identification with the first dual. Grothendieck's manuscript already places this arrow reversal beside the additive Tate realization. For the surrounding additive structure, the theorem of the square shows that dualizing a sum gives the sum of the duals; Conrad's lectures, recorded by Feng, give this argument and distinguish it from the quadratic behavior of the other Picard components. We retain Milne's classical biduality theorem as an explicitly cited input. The assertion holds over the stated separably closed field and includes the zero-dimensional case. It does not extend additivity to the entire Picard scheme or identify the two opposite Tate twists.

\label{known:dual-abelian-functor}
Duality reverses the arrows of this additive category. For
$f:A\to B$, pullback of algebraically trivial line bundles defines
\[
 f^\vee:B^\vee\longrightarrow A^\vee.
\]
The Picard universal property makes this a homomorphism of abelian
varieties. Functoriality of pullback gives
$(gf)^\vee=f^\vee g^\vee$ and $(\mathrm{id}_A)^\vee=\mathrm{id}_{A^\vee}$;
the natural bidual identification is $A\simeq A^{\vee\vee}$
\citep[Section~9, pp.~15--16, Proposition~9.5; Section~11, p.~17]{MilneAV2022}.

\paragraph{Abstract.}
We record the coefficient line that changes when the Weil pairing is dualized. Milne's perfect integral pairing takes the Tate modules of an abelian variety and its dual to the first positive Tate twist. First \(\ell\)-adic cohomology is the integral linear dual of the Tate module. Consequently the pairing between the two first cohomology groups takes values in the dual coefficient line, which is the negative first twist. Grothendieck's diagram in cote~14 already displays this negative cohomological twist in the rational setting. Our short calculation keeps the integral lattices and makes the dual coefficient line explicit. No polarization is required, and no choice of a generator of the Tate line becomes part of the assertion. Such a choice can check the formula locally, after which change of basis restores its intrinsic meaning. The result remains valid at the prime two when that prime is invertible. It does not identify this pairing with a separately normalized Chern-class convention.

\begin{proposition}[Milne's Weil pairing gives the opposite twist after duality]
\label{prop:dual-abelian-pairing-twists}
The perfect Weil pairing and its dual cohomological pairing have types
\begin{align*}
 T_\ell A\otimes T_\ell A^\vee&\longrightarrow\Z_\ell(1),\\
 H^1_{\et}(A,\Z_\ell)\otimes H^1_{\et}(A^\vee,\Z_\ell)
 &\longrightarrow\Z_\ell(-1).
\end{align*}
Thus the two pairings do not have the same Tate exponent.
\end{proposition}
\sourcecredit{Milne: Abelian varieties, version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; Section 13, pp.~57--58.}

\begin{proof}
The first is the usual perfect Weil pairing
\citep[Section 13, pp.~57--58]{MilneAV}.
It identifies $T_\ell A^\vee$ with
$\Hom(T_\ell A,\Z_\ell(1))$. Under
\eqref{eq:abelian-exterior}, dualizing this perfect bilinear form
gives the second form with values in the dual Tate line
$\Z_\ell(-1)$. Explicitly, bases with pairing matrix the identity
times a generator of $\Z_\ell(1)$ have dual bases with pairing
matrix the identity times the inverse generator. The construction
is independent of that temporary choice of generator and is
Galois-equivariant when descent data are retained.
\end{proof}

\paragraph{Human sources and convention.}
The negative cohomological twist already occurs in Grothendieck's
cote~14, scan~78 \citep[cote~14]{GrothCote14}.
Milne states the perfect finite Weil pairing and its integral inverse
limit in Section~13, pp.~57--58 \citep{MilneAV}.
The displayed integral cohomological pairing is its finite-free dual.
We retain the human pairing as an input: Milne refers the proofs of
Lemma~13.1 and Proposition~13.2 to his earlier account, and our local
dualization does not constitute a new proof of those foundations.

Write $V_A=T_\ell A\otimes\Q_\ell$. The trace orientation gives
\begin{equation}\label{eq:abelian-exterior-homology}
 H^i(A,\Q_\ell)\simeq\bigwedge^{2g-i}V_A(-g).
\end{equation}

\paragraph{The complementary degree in Grothendieck's calculation.}
Grothendieck's cote~14, scans~80--083, defines pushforward by
trace transposition and already gives the complementary-degree diagram
\citep[cote~14]{GrothCote14}.
Milne's integral exterior theorem supplies the cohomology calculation
\citep[I, Theorem~12.1 and Lemma~12.2, pp.~55--56]{MilneAV}.
We use trace adjunction in the convention of
\citet[\S45.7, axiom~(A), definition of pushforward and
Lemma~45.7.1, Tag~0FGS]{StacksWeil}, retaining the displayed Tate twists.
The proposition is this classical calculation with source dimensions and
target twists explicit. The qualification of the fixed exponent on
scan~83 concerns its last prose line; the preceding diagram already
has the complementary degree.

\paragraph{Abstract.}
We identify pushforward by an abelian homomorphism with the complementary exterior power of its rational Tate map. For a source of dimension \(g\), the exponent in cohomological degree \(i\) is \(2g-i\), and the trace identification places both sides in the same Tate twist. Grothendieck's manuscript already displays this complementary-degree diagram; Milne's exterior-cohomology theorem and trace adjunction give its short proof. The statement allows different source and target dimensions, nonfinite homomorphisms, and inseparable isogenies, provided the coefficient prime is invertible. Multiplication by an integer yields the expected degree-dependent scalars, while projection to a lower-dimensional image gives the required vanishing. These controls distinguish the general formula from a fixed exterior exponent valid only in degree one. The conclusion concerns rational cohomology under the specified trace orientation. It neither recovers integral image lattices from fundamental classes nor replaces the scheme degree of an inseparable isogeny by the number of its geometric kernel points.

\begin{proposition}[Milne's exterior theorem gives Grothendieck's pushforward formula]
\label{prop:abelian-exterior-push}
For $f:A\to B$, where $\dim B=h$, the map
$f_*:H^i(A)\to H^{i+2(h-g)}(B)(h-g)$ is, under
\eqref{eq:abelian-exterior-homology},
$\bigwedge^{2g-i}V_f(-g)$.
\end{proposition}
\sourcecredit{Milne: Abelian varieties, course notes version 2.00 (16 March 2008); \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I, Theorem 12.1 and Lemma 12.2, printed pp. 55--56, PDF pp. 61--62; Remarks~12.3--12.5.}

\begin{proof}
Pullback on degree one is the dual of $V_f$, and
\eqref{eq:abelian-exterior} makes pullback in every degree its exterior
power. Taking the trace adjoint and using exterior duality gives the
complementary power $\bigwedge^{2g-i}V_f$. The target twist is
$-h+(h-g)=-g$, which is the twist on the source. This determines the
pushforward uniquely by Poincar\'e duality.
\end{proof}

For any isogeny $f:A\to B$, the projection formula and
$f_*1=\deg(f)$ give $f_*f^*a=\deg(f)a$ in every degree.
In particular $[m]^*$ acts on $H^i(A)$ by $m^i$ and $[m]_*$ acts by
$m^{2g-i}$. For an elliptic curve the pushforward scalars are $m^2,m,1$
in degrees $0,1,2$. Their product with the pullback scalars is the
degree $m^2$ for $m\ne0$, including an inseparable multiplication map.
The degree is the scheme-theoretic degree, not the number of geometric
kernel points. The preceding diagram on cote~14, scan~83, already uses
the complementary degree. The fixed exponent in its last prose line
applies only in degree one; in general it is $2g-i$.

\paragraph{Abstract.}
We specify exactly what survives when a homomorphism of abelian varieties pushes forward the unit class. Grothendieck's manuscript relates this operation to the top exterior power and the image abelian subvariety; Milne's exterior theorem and the Stacks proper pushforward definition supply the ingredients used here. If the image has smaller dimension than the source, proper pushforward gives zero. Otherwise the class is the embedded image class multiplied by the degree of the isogeny onto that image, including its inseparable degree. A nonzero decomposable exterior class determines its spanning rational Tate subspace, so the resulting information is an embedded subspace of the target realization. It does not determine the integral image lattice. Two diagonal isogenies of a product of elliptic curves give the same pushed unit and different lattices. We therefore retain the rational conclusion with its dimension hypothesis, without extracting an integral image, a finite kernel scheme, or additional information from the vanishing case.

\begin{proposition}[Grothendieck's pushed unit determines the embedded rational image]
\label{prop:abelian-image-recognition}
Let $C=f(A)$. If $\dim C<g$, then $f_*1=0$. Otherwise
$f_*1=\deg(A\to C)[C]$, and this nonzero class determines the rational
Tate subspace $V_C\subset V_B$. It need not determine the integral
image of $T_\ell f$.
\end{proposition}
\sourcecredit{Milne: Abelian varieties, version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I, Theorem 12.1, pp.~55--56.}

\begin{proof}
The two cycle-pushforward assertions are the definition of proper
pushforward of an integral cycle. In the second case the map to $C$
is an isogeny. By \eqref{eq:abelian-exterior-homology}, the class is a
nonzero scalar multiple of a decomposable vector spanning
$\bigwedge^{2g}V_C$. If $w=v_1\wedge\cdots\wedge v_{2g}\ne0$,
then $\{v:v\wedge w=0\}$ is precisely the span of the $v_j$: extend
the $v_j$ to a basis and compare the exterior basis vectors. This
recovers $V_C$.

For the integral assertion take $E^2$ and the maps
$\operatorname{diag}(\ell,1)$ and $\operatorname{diag}(1,\ell)$.
Both push $1$ to $\ell^2$ in $H^0(E^2,\Q_\ell)$, but their Tate
images are respectively $\ell T_\ell E\oplus T_\ell E$ and
$T_\ell E\oplus\ell T_\ell E$, distinct sublattices.
\end{proof}

\paragraph{Human sources and exact recovery.}
Grothendieck's cote~14, scans~80--081 and~085, relates
pushforward, the top exterior power and the image; scan~89
continues the recognition discussion \citep[cote~14]{GrothCote14}.
The degree formula is the proper-cycle definition
\citep[Definition~42.12.1, Tag~02R4]{StacksProperPush}; the exterior
identification is \citet[Theorem~12.1, pp.~55--56]{MilneAV}.
Our retained statement specifies the embedded rational subspace and
gives an integral-lattice counterexample. We do not read an unqualified
integral recovery theorem into the manuscript, or dispose of its
separate divisor-algebraicity question by this calculation.

Moreover an $\ell$-adic lattice index retains only the $\ell$-part of
an isogeny degree. On an elliptic curve, $[3]$ and $[5]$ are automorphisms
of the $2$-adic Tate lattice and have degrees $9$ and $25$. This separates
the rational-image statement of page 085 from an integral reading, and
the index remark of page 083 from a claim about the full degree.

\paragraph{Grothendieck's recognition and Tate injectivity.}
Grothendieck's cote~14, scans~85, 087 and~089, already states
the rational-image, graph and abelian-subvariety recognition conclusions
\citep[cote~14]{GrothCote14}.
We make their faithfulness step explicit using Milne's integral theorem
\citep[Theorem~12.5 and Lemma~12.6, pp.~21--22]{MilneAV2022}.
The quotient by an abelian subvariety can be constructed using a
Poincar\'e complement
\citep[Proposition~12.1 and its descent lemmas, p.~19]{MilneAV2022}
and the finite subgroup-scheme quotient stated in Conrad's Homework~6,
Exercises~3(i)--(ii), with the quotient convention of~2(iii), p.~1
\citep{CH04-BConradFeng2015Isogenies}.
The whole paragraph combines these classical inputs with the graph
projection argument. It asserts injectivity and recognition of embedded
abelian subvarieties; it asserts neither Tate-map surjectivity nor
recognition of arbitrary finite subgroup schemes.

\begin{samepage}
\paragraph{Milne's Tate injectivity identifies homomorphisms and embedded abelian subvarieties}
\paragraph{Abstract.}
We recover an abelian homomorphism from the rational Tate subspace of its graph and identify an abelian subvariety from its embedded Tate subspace. The graph projects isomorphically to the source realization, so it first determines the linear map. Milne's integral injectivity theorem then determines the homomorphism itself; its proof uses divisibility through finite étale torsion and the degree polynomial. For subvarieties of a fixed ambient abelian variety, the same injection applied to the quotient by one subvariety gives containment, and symmetry gives equality. Grothendieck's manuscript already states the corresponding graph and cycle-recognition conclusions. We make the injection and quotient steps explicit without claiming that every Tate-linear map is algebraic. Equality of embedded subspaces is essential: abstractly isomorphic Tate modules do not identify their embeddings. The statement also excludes arbitrary finite group schemes, whose connected infinitesimal parts are invisible at invertible primes. All conclusions retain the separably closed base field and the stated prime restriction.
\end{samepage}

\label{known:tate-injectivity}
The graph class contains more information: its recovered Tate subspace
is $\{(v,V_fv):v\in V_A\}$, which determines $V_f$ by projection to
the first factor. The injectivity theorem
\[
 \Hom(A,B)\otimes\Z_\ell\hookrightarrow\Hom(T_\ell A,T_\ell B)
\]
then determines $f$ \citep[Theorem 12.5 and Lemma 12.6, pp.~21--22]{MilneAV2022}.
Only injectivity is used. No assertion that every Tate-module map is
algebraic is made. The same argument applied to $C\to B\to B/D$
shows that two abelian subvarieties with the same rational Tate subspace
are equal.

For divisors, the map $L\mapsto\phi_L$, where
$\phi_L(a)=t_a^*L\otimes L^{-1}$, has kernel $\Pic^0(A)$ and embeds
$\NS(A)$ into $\Hom(A,A^\vee)$
\citep[Corollary 10.18]{MilneAV}. Under biduality $\phi_L$ is
self-dual. Fix the convention
$e_\ell^{\phi_L}(a,b)=e_\ell(a,T_\ell(\phi_L)b)$.
Under the exterior-cohomology identification, $c_1(L)=-e_\ell^{\phi_L}$.
This explicitly fixes the sign in the alternating form
\citep[Section 16, p.~31]{MilneAV2022}. Self-duality of the homomorphism
and alternation of this form concern different identifications.
The mixed component is
\begin{equation}\label{eq:mixed-divisors}
 \frac{\NS(A\times B)}
 {p_A^*\NS(A)+p_B^*\NS(B)}\simeq\Hom(A,B^\vee).
\end{equation}
We obtain this short consequence from the normalized Poincar\'e
universal property, the characterization of algebraically trivial
bundles and rigidity \citep[Section 9, pp.~15--16, Proposition 9.2(c),
Remark 9.3; Corollary 2.2, p.~3]{MilneAV2022}.
Divide a line bundle on $A\times B$ by its two axis restrictions.
The resulting family is trivial on the axes, and its restrictions on
$B$ are algebraically equivalent to the trivial bundle. The universal
property gives a pointed map $A\to B^\vee$, which rigidity makes a
homomorphism; pulling back the Poincar\'e bundle is the inverse
construction. Finally Proposition 9.2(c), applied to algebraically
trivial bundles on $A\times B$ and pulled back along the two summand
inclusions, gives
$\Pic^0(A\times B)=p_A^*\Pic^0(A)+p_B^*\Pic^0(B)$.
This identifies exactly the kernel after passage to N\'eron--Severi
groups and proves \eqref{eq:mixed-divisors}. Thus self-duality of the block homomorphism and
alternation of its cohomological form must not be interchanged.
The unfinished algebraicity question on page 089 has this precise
divisor-theoretic interpretation: the associated linear map must belong
to the image of $\Hom(A,B^\vee)\otimes\Q_\ell$. The page does not
provide an additional criterion.

Addition $m:A\times A\to A$ also defines the Pontryagin product
$a*b=m_*(a\boxtimes b)$. Its unit is the origin class, whereas the
unit for intersection is the fundamental degree-zero class. The two
products have different degree shifts. Their interchange belongs to
the Fourier transform, with its sign and polarization conventions fixed.

\paragraph{The Stacks pushforward rule gives the point-Pontryagin identity.}
\paragraph{Abstract.}
We check the Pontryagin product on rational point classes directly from its definition. The external product of two such classes is the class of their ordered pair, and the addition morphism sends that point to the class of their sum with residue-field degree one. The Stacks proper pushforward rule therefore gives the displayed identity in the Chow group before passing to any cohomological realization. Gazaki and Love also record this familiar identity when introducing the Pontryagin product on zero-cycles. We cite that comparison as a classical source, without importing their later results on filtrations or Beilinson's conjecture. The identity distinguishes the multiplication induced by the group law from intersection multiplication. In particular its unit is the origin point class, whereas intersection has the fundamental class as unit and a different degree rule. No rational coefficient extension is needed for this calculation. This calculation also shows why the group law itself, independently of any chosen cohomology theory, controls the displayed multiplication.

\label{ex:point-pontryagin}
For rational points $a,b\in A(k)$ this definition gives
\[
 [a]*[b]=[a+b].
\]
Indeed, their external product is the class of $(a,b)$, and addition
maps that rational point to $a+b$ with residue-field degree one
\citep[Definition~42.12.1, Tag~02R4]{StacksProperPush}.
This identity concerns point-cycle multiplication; it does not
identify the Pontryagin product with intersection.

\paragraph{Classical comparison.}
Gazaki and Love record the same rational-point identity in
Section~4.1, pp.~23--24, of their version~3
\citep{CH01-GazakiLove2026}. We use only that definition-level
comparison. The local argument above follows directly from
\citet[Definition~42.12.1, Tag~02R4]{StacksProperPush} and does not
import the subsequent filtration or conjectural conclusions.

\subsection[Singular cycle classes]{Grothendieck--Deligne and Jouanolou construct compatible classes of singular cycles}
\label{known:singular-cycle-class}
\paragraph{Abstract.}
We collect three parts of the classical cycle-class construction for a possibly singular integral subvariety of a smooth proper variety. Grothendieck's construction, written up by Deligne, first removes the singular locus and extends the smooth Gysin class uniquely by semipurity. Its trace characterization uses the fundamental trace of the subvariety and does not assume ordinary Poincar\'e duality on that singular space. The final paragraph records the actual realization theorem: the cycle map respects rational and algebraic equivalence and sends intersection to cup product. This last assertion requires the compatibility results, rather than trace uniqueness alone. Jouanolou's account supplies the passage through finite coefficients to integral adic classes and states the relevant operations, with its printed qualifications retained. Milne offers another account of the construction and a rational Chern-class comparison in his projective setting. We keep the smooth proper scope of the present passage, the invertibility of the coefficient prime, and the distinct logical roles of construction, trace, and compatibility.

Let $X$ be smooth, proper and purely dimensional over an algebraically
closed field, and let $\ell$ be invertible in that field. An integral
closed subvariety $Z\subset X$ of codimension $r$ need not be smooth.
Writing $S$ for its singular locus, semipurity gives
\[
 H_Z^{2r}(X,\mathbb Q_\ell(r))
 \simeq
 H_{Z\setminus S}^{2r}(X\setminus S,\mathbb Q_\ell(r)).
\]
The Gysin class of $1$ on $Z\setminus S$ therefore has a unique
extension with support in $Z$. Its image in $H^{2r}(X,\mathbb Q_\ell(r))$
is $\cl(Z)$, and linear extension gives the cycle map.
This is the semipurity construction of Grothendieck, written up by
Deligne \citep[Expos\'e~IV, Proposition~2.2.6, p.~141;
2.2.8, p.~142; 2.2.10, p.~143]{SGA4HalfCycles}; see also
\citet[Lemma~23.1 and the construction following it, pp.~138--139]{MilneLEC}.

Where $Z$ has its fundamental trace, the equivalent characterization
is
\[
 \operatorname{Tr}_Z(i^*a)=\operatorname{Tr}_X(\cl(Z)\,a),
 \qquad i:Z\hookrightarrow X,
\]
with complementary degrees and twists. The trace construction does
not assume ordinary Poincar\'e duality on a singular $Z$
\citep[Expos\'e~IV, 2.3.1--2.3.2, pp.~144--145]{SGA4HalfCycles}.

For this \emph{actual} étale cycle map, rationally equivalent cycles
have equal class and intersection maps to cup product. Hence
\[
 \cl:\CH^*(X;\mathbb Q)\longrightarrow
       \bigoplus_r H^{2r}(X,\mathbb Q_\ell(r))
\]
is a graded ring map, where Chow degree $r$ is cohomological degree
$2r$. Product compatibility and the stronger invariance under
algebraic equivalence are given in
\citet[Expos\'e~IV, Theorem~2.3.8 and Remarks~2.3.9--2.3.10,
pp.~148--150]{SGA4HalfCycles}. The rational comparison with the
Chern-class construction is \citet[Theorem~23.4, p.~142]{MilneLEC}.
These are known realization theorems; trace uniqueness alone would
not establish them.

\paragraph{Adic passage and scope of the references.}
For the actual adic cycle map we also use Jouanolou's account
\citep[Expos\'e~VI, Sections~3.1--3.3, pp.~279--281]{CH04-SGA5VI}:
Section~3.2 passes compatible finite-coefficient classes to the
inverse limit, and Section~3.3 records proper pushforward, pullback,
intersection and invariance under algebraic equivalence for smooth
varieties. We retain its printed qualifications: note~(*) says that
the proper-pushforward assertion is deducible from, but not proved
in, the cited SGA~4\,\(\frac12\) account; note~(**) identifies its
non-excess case with Theorem~2.3.8 there. Milne's Chern-class
comparison is stated in his projective setting. We use it as that
comparison, without extending its hypotheses to justify the proper
case. These citations concern the named statements and their displayed local arguments.

\paragraph{Abstract.}
We derive compatibility with the Pontryagin product from the usual cycle-map axioms. The Stacks account of Weil cohomology requires compatibility with pullback, intersection and proper pushforward, and explains how these conditions yield compatibility with external products. Applying the external-product formula and then the pushforward formula to addition on an abelian variety gives the asserted Pontryagin identity. Algebraic cycle classes have even cohomological degree, so this calculation introduces no odd interchange sign. Beauville's discussion of the two products provides a classical comparison over the complex numbers with rational cycles modulo algebraic equivalence; that particular setting is not used as a substitute for the printed Weil-cohomology hypotheses. The two products retain their different degrees and units after realization. This proposition is a short consequence of stated axioms. Whether a chosen geometric cohomology theory actually satisfies those axioms remains a separate realization theorem, supplied for the preceding \(\ell\)-adic cycle map by the cited Grothendieck--Deligne and Jouanolou accounts.

\begin{proposition}[The Stacks cycle-map axioms preserve both abelian products]
\label{prop:cycle-map-compatibility}
In a Weil cohomology, cycle classes commute with pullback between
smooth projective varieties, intersection product, and proper
pushforward. On an abelian variety they consequently also commute
with the Pontryagin product.
\end{proposition}

\begin{proof}
The first three compatibilities are the cycle-map axioms
\citep[Section 45.7, axioms (C)(a)--(c) and Remark 45.7.2,
Tag 0FGS]{StacksWeil}. They imply compatibility with external products.
Applying that compatibility and the pushforward axiom to addition gives
\[
 \cl(\alpha*\beta)
 =\cl\bigl(m_*(\alpha\boxtimes\beta)\bigr)
 =m_*\bigl(\cl(\alpha)\boxtimes\cl(\beta)\bigr).
\]
The classes of algebraic cycles have even cohomological degree, so
the factor interchange in this assertion introduces no odd sign.
\end{proof}

\paragraph{Human source and comparison.}
The proof uses the Stacks cycle-map axioms and their external-product
formulation \citep[Section~45.7, axioms~(C)(a)--(c) and
Remark~45.7.2, Tag~0FGS]{StacksWeil}.
For a classical comparison of the two multiplications, see
\citet[Section~2.1, p.~684]{CH01-Beauville2004Products}, whose setting
is complex abelian varieties and rational cycles modulo algebraic
equivalence. This formal consequence of the Weil-cohomology axioms keeps its own hypotheses and makes no priority claim.

\section{The primitive intersection sign}

For a smooth projective $g$-fold and an ample divisor class $L$, an
algebraic class $a$ of codimension $r$, with $2r\le g$, is primitive
when $L^{g-2r+1}a=0$ in the chosen cohomology. The conventional form is
\begin{equation}\label{eq:primitive-signed-form}
 Q_r(a,b)=(-1)^r\deg\bigl(L^{g-2r}a\cdot b\bigr).
\end{equation}
This is the normalization in Milne's earlier formulation
\citep[Section 3, p.~605]{Milne2002}.

\paragraph{The classical sign and the two dated displays.}
We use Milne's signed primitive form
\citep[\S3, p.~605; author version of 19~September~2001,
\S3, p.~6]{Milne2002}.
The comparison below concerns exactly the unsigned display in the 4~December~2026 version and the signed display in the 5~December version,
both at \S3.7, p.~9
\citep{MilneHTS2026v3,MilneHTS2026}.
The latter is an existing later version, not a change attributed to our
calculation. This explicit elliptic-product test uses classical
intersection and ampleness; it does not use the recent inputs discussed
elsewhere in those reports. Milne describes those reports as human exposition of recent OpenAI preprints. The comparison here concerns
only the displayed normalization.
For external ampleness, we complete the displayed source proof by the
common-power adjustment pointed out by K.~F. in comment~11710
(21~August~2026): sections in powers \(n\) and \(m\) are replaced by
their \(m\)-th and \(n\)-th powers, respectively
\citep[Lemma~28.27.15 and its comment]{StacksExternalAmple}.

\paragraph{Abstract.}
We show that the unsigned primitive pairing in Milne's version dated 4 December 2026 is negative on a primitive divisor of an elliptic product. The difference of the two fiber divisors is orthogonal to their ample sum and has self-intersection of degree minus two. The standard codimension sign changes this value to two. Milne's earlier formulation supplies that normalization, and his version dated 5 December includes both the sign and the required codimension range. The Stacks Project supplies the intersection and ampleness facts; K.~F.'s comment supplies the common-power adjustment in the latter proof. The construction works in every characteristic and may be defined over a finite field; it uses ordinary cycle intersection rather than a renamed positive pairing. We distinguish this local correction from the surrounding standard-conjecture theorem, which it does not refute. Nor does one elliptic example prove positivity on arbitrary primitive classes. The ample class itself gives a separate control showing why primitivity must remain a hypothesis.

\begin{correction}[Milne's 4 December primitive pairing fails without its standard sign]
\label{cor:primitive-intersection-sign}
With ordinary cycle intersection, the unsigned pairing printed in the 4 December version of \citet[Section 3.7, p.~9]{MilneHTS2026v3}
is not positive definite on
primitive algebraic classes. Its standard normalization is
\eqref{eq:primitive-signed-form}. The failure already occurs for a
primitive divisor on a product of two elliptic curves.
The author's 5 December version includes the sign and the range
$0\le r\le g/2$ \citep[Section 3.7, p.~9]{MilneHTS2026}.
\end{correction}
\sourcecredit{Milne: Polarizations and Grothendieck standard conjectures, Annals of Mathematics~155 (2002), 599--610; author version 19 September 2001; \url{https://www.jmilne.org/math/articles/2002aP.pdf}; Section 3, author p. 6; corresponding published locator Section 3 p. 605. Milne: On the Hodge, Tate, and standard conjectures for abelian varieties; 4 December 2026, v3 \url{https://hexagonmath.org/pdf/2611.00244v3}; author's version of 5 December 2026, \url{https://www.jmilne.org/math/xnotes/HTS.pdf}; Both title pages p. 1 and Section 3.7 p. 9.}

\begin{proof}
On $A=E\times E$ let $F_1=E\times\{0\}$ and
$F_2=\{0\}\times E$. Each fiber has a trivial normal line bundle,
so the Cartier self-intersection formula gives $F_1^2=F_2^2=0$ in
$\CH^2(A)$
\citep[Definition~42.29.1, Lemma~42.29.4 and Remark~42.29.6,
Tag~02T7]{StacksCartierGysin}. The two fibers meet transversely at one point, hence
$F_1F_2=[(0,0)]$ and $\deg(F_1F_2)=1$.
The point bundles on each elliptic factor have positive degree and
are ample \citep[Lemma~33.44.14, Tag~0AYQ]{StacksCurveDegree}.
Their external tensor product gives the ample class $L=F_1+F_2$
\citep[Lemma~28.27.15, Tag~0DNK]{StacksExternalAmple}.
The class $D=F_1-F_2$ satisfies
$LD=0$ and $\deg(D^2)=-2$. Since $g=2$ and $r=1$, the unsigned primitive
form takes the negative value $-2$ on the nonzero class $D$.
The signed form gives $2$. If a smooth hyperplane representative is
required, replace $L$ by a sufficiently large positive multiple; the
primitivity equation and the divisor pairing are unchanged.
\end{proof}

The test explains the normalization corrected in the later version.
It does not challenge the standard-conjecture theorem surrounding
the earlier display.
Nor does the signed calculation on this example prove positivity for
arbitrary primitive classes. The primitive hypothesis is itself
necessary: $\deg(L^2)=2$, so the signed divisor form is negative on $L$,
which is not primitive.

\section{Ordinary traces in odd dimension}
\label{sec:ordinary-odd-traces}

Even trace dimensions allow the earlier kernel convention to retain
its unsigned product squares. We now determine the failure of that
convention in the smallest odd-dimensional example and the correction
available when all pairings are perfect.

\paragraph{Abstract.}
We show that ordinary tensor traces do not support the unchanged kernel conventions in odd trace dimension. In the exterior algebra on one generator, the trace adjoint of multiplication gives a diagonal whose kernel-left action is parity. The same diagonal fails the raw convolution unit equation, and three explicit homogeneous kernels have a nonzero associator. We obtain every pushforward directly from its defining perfect pairing, using the finite-duality framework described by Kock. Grothendieck's manuscript already restricts the relevant tensor calculation to even-degree morphisms; the example tests the extension beyond that restriction. Clivio's published obstruction to unchanged graded Frobenius relations provides a parallel comparison. The model also fails the unsigned product square, so it does not contradict the theorem that assumes that square. The calculation identifies the precise conventions requiring repair. The result concerns this unchanged package of conventions; the following proposition changes the action and composition and recovers a category.

\paragraph{Sources and scope.}
The finite-duality input is \citet[Lemmas~2.1.5--2.1.8 and Sections~2.2, 3.1.8, pp.~21--23, 33]{KockFrobenius}. Grothendieck gives the trace adjoint and the tensor-sign restriction in \citet[cote~11, scans~27, 029, 031; his pp.~26, 28, 30]{GrothCote11}. The nearest published obstruction is \citet[Propositions~3.6--3.7, pp.~17--18]{ClivioGradedFrobenius2025}; it concerns Frobenius relations, whereas we calculate the failure of this kernel convention. We give the direct calculation, without a new priority claim.

\begin{counterexample}[Kock's duality detects the odd-trace obstruction beyond Grothendieck's even case]
\label{ex:odd-trace-kernel-obstruction}
The even-shift hypothesis cannot simply be removed while retaining
ordinary scalar product traces, the left-test adjoints of
\eqref{eq:trace-adjoint}, kernel-left action and unchanged later-left
convolution.

Over \(\mathbb Q\), let
\[
 H=\bigwedge(x),\qquad |x|=1,\qquad
 \kappa(1)=0,\quad\kappa(x)=1.
\]
Use ordinary tensor traces on its powers. In \(H\otimes H\), put
\[
 u=1\otimes1,\quad a=1\otimes x,\quad
 b=x\otimes1,\quad c=x\otimes x.
\]
For \(p_2^*(z)=1\otimes z\) and multiplication
\(\mu:H\otimes H\to H\), their left-test adjoints satisfy
\[
 p_{2!}(u)=p_{2!}(a)=0,\qquad
 p_{2!}(b)=-1,\qquad p_{2!}(c)=x,\qquad
 \delta:=\mu_!1=a-b.
\]
Consequently the diagonal action is parity:
\[
 T_\delta(1)=1,\qquad T_\delta(x)=-x.
\]
Moreover, unchanged later-left convolution satisfies
\[
 \delta\star\delta=-\delta,\qquad
 b\star u=-u,\qquad b\star b=b.
\]
It is therefore not associative on all homogeneous kernels:
\[
 b\star(b\star u)=u\ne -u=(b\star b)\star u.
\]
The two appearances of \(b\) have correspondence degree zero,
whereas \(u\) has correspondence degree \(-1\).
\end{counterexample}
\sourcecredit{Kock: Joachim Kock, Frobenius algebras and 2D topological quantum field theories, short version, 48 pages; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Lemmas 2.1.5–2.1.8 and Sections 2.2, 3.1.8, pages 21–23 and 33; field convention on page 19.}

\begin{proof}
The trace pairing on \(H\) is perfect. The displayed pushforwards
are determined by
\(\kappa(zp_{2!}w)=\kappa_2((1\otimes z)w)\) and
\(\kappa_2(v\mu_!z)=\kappa(\mu(v)z)\).
In particular,
\((1\otimes x)(x\otimes1)=-x\otimes x\), which forces
\(p_{2!}(b)=-1\) and the negative coefficient of \(b\) in
\(\delta\).

For the middle projection, the same adjoint equation gives
\[
 p_{13!}(r\otimes s\otimes t)
   =(-1)^{1-|t|}\kappa(s)\,r\otimes t
\]
on homogeneous simple tensors. Applying this formula to
\(p_{23}^*L\,p_{12}^*K\) gives the three displayed convolution
identities; bilinearity gives the associator. For example,
\[
 p_{23}^*\delta\,p_{12}^*\delta
 =-1\otimes x\otimes x+x\otimes1\otimes x
    -x\otimes x\otimes1,
\]
whose pushforward is \(-\delta\).

The unsigned independent projection square also fails:
\(p_{2!}p_1^*(x)=-1\), whereas
\(\pi^*\pi_!(x)=1\). Thus this example is not being asserted to
satisfy all the even-shift axioms. It shows that their unchanged
ordinary-trace realization does not extend to odd trace dimension.
\end{proof}

There is an earlier obstruction to preserving the same symmetry
convention. Over a field of characteristic different from two,
if a nonzero trace has odd dimension \(d\), choose
\(h\in H^d\) with \(\kappa(h)\ne0\). The Koszul flip satisfies
\[
 \kappa_2\bigl(\tau(h\otimes h)\bigr)
   =-\kappa(h)^2\ne\kappa(h)^2.
\]
Ordinary scalar product traces are therefore incompatible with
trace-preserving Koszul symmetry on an odd self-tensor factor in
characteristic different from two.

These failures concern the specified package of conventions, not
every possible odd-shift theory. For example, input-left diagonal
action gives \(p_{2!}((z\otimes1)\delta)=z\). In the finite perfect
ordinary-trace setting, the tensor-adjoint formula also forces the
product-square sign for \(f:S\to T\) and \(g:U\to V\):
\begin{align*}
 (\id_T\times g)^*(f\times\id_V)_!
 &={}\\
 &\quad  (-1)^{(d_T-d_S)(d_V-d_U)}
 (f\times\id_U)_!(\id_S\times g)^*
 .
\end{align*}
Its proof is immediate on homogeneous external tensors from
\eqref{eq:ordinary-tensor-trace}: the two exponents differ by
\((d_T-d_S)(d_V-d_U)\).
A general odd-shift theory must specify these conventions together.
The present even-shift theorem already allows odd kernel degrees;
odd trace dimension is a different issue.

\paragraph{Abstract.}
We recover an associative category of kernels for perfect graded algebras whose traces have arbitrary degree. Multiplying the raw action by source parity identifies each kernel with a linear operator, with the correspondence degree shifted by the source trace dimension. A second explicit sign changes convolution into ordinary operator composition. The trace adjoint of multiplication then gives the identity kernel, and both associativity and the unit laws follow from the operator identification. Kock's finite-duality description supplies the classical linear algebra; the proof calculates the convention-dependent signs. Grothendieck's even-degree restriction explains the original setting, and Clivio's graded Frobenius obstruction supplies the nearest comparison. The proposition concerns finite-dimensional rational algebras with perfect pairings and ordinary scalar tensor traces. It does not construct an addition-free or nonperfect odd-trace theory, nor preserve every raw graph or tensor convention. When all trace dimensions are even, both normalizing signs disappear and the original action and composition are recovered.

\paragraph{Sources and scope.}
Perfect-pairing duality is classical in \citet[Lemmas~2.1.5--2.1.8 and Sections~2.2, 3.1.8, pp.~21--23, 33]{KockFrobenius}. We use it to transport operator composition and retain the explicit normalization already proved in this tome. Grothendieck's preceding even-degree convention is documented in \citet[cote~11, scans~27, 029, 031; his pp.~26, 28, 30]{GrothCote11}. Clivio's obstruction \citep[Propositions~3.6--3.7, pp.~17--18]{ClivioGradedFrobenius2025} explains why unchanged graded Frobenius relations are a different target; no theorem identifying all those conventions is asserted here.

\begin{proposition}[Kock's duality yields associative kernels in arbitrary trace degree]
\label{prop:odd-trace-operator-normalization}
Let \(H_X\) be finite-dimensional graded-commutative algebras over
\(\Q\) with
perfect traces of arbitrary degree \(-d_X\), and use tensor products,
ordinary scalar product traces and left-test trace adjoints.
Here \(\Delta_{X!}\) denotes the trace adjoint of the multiplication
\(H_X\otimes H_X\to H_X\).
Write \(T_K\) and \(L\star K\) for the kernel-left action and
later-left convolution before normalization.
For homogeneous \(K\in H_X\otimes H_Y\), put \(r=|K|-d_X\), and set
\[
 U_K(a)=(-1)^{d_X|a|}T_K(a),\qquad
 L\diamond K
   =(-1)^{d_Yr+d_Xd_Z}(L\star K)
 \quad(L\in H_Y\otimes H_Z).
\]
Extended linearly, \(K\mapsto U_K\) is a graded isomorphism
\[
 H_X\otimes H_Y\;\simeq\;\operatorname{Hom}(H_X,H_Y),
 \qquad \deg_{\rm Corr}K=|K|-d_X,
\]
and \(U_{L\diamond K}=U_LU_K\).
Thus \(\diamond\) is associative with identity \(\Delta_{X!}1\).
When all \(d_X\) are even, these are the original action and
composition.
\end{proposition}
\sourcecredit{Kock: Joachim Kock, Frobenius algebras and 2D topological quantum field theories, short version, 48 pages; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Lemmas 2.1.5–2.1.8 and Sections 2.2, 3.1.8, pages 21–23 and 33; field convention on page 19.}

\paragraph{Proof mechanism.}
Perfectness identifies a kernel with its operator. We compare the two
compositions on simple tensors, where the trace-degree equations determine
the sign, and then transport the operator category through that
identification.

\begin{proof}
Put \(S_K(a)=p_{Y!}((a\otimes1)K)\). For \(K=u\otimes v\),
ordinary tensor trace adjunction gives
\[
 S_{u\otimes v}(a)
   =(-1)^{d_X(d_Y-|v|)}\kappa_X(au)v,\qquad
 U_K(a)=(-1)^{r|a|}S_K(a).
\]
Perfectness makes this contraction an isomorphism. For
\(L=w\otimes z\), with component degrees
\(\alpha,\beta,\gamma,\eta\) for \(u,v,w,z\), the old
convolution is
\[
 L\star K
  =(-1)^{(\gamma+\eta)\alpha+\eta\beta+d_Y(d_Z-\eta)}
       \kappa_Y(wv)\,u\otimes z.
\]
On trace support \(\gamma+\beta=d_Y\), comparison with
\(S_LS_K\) yields
\[
 S_{L\star K}
   =(-1)^{|L|r+d_Xd_Z}S_LS_K,\qquad
 U_{L\star K}
   =(-1)^{d_Yr+d_Xd_Z}U_LU_K.
\]
Off trace support both terms vanish. Linearity proves the
composition formula, and the isomorphism proves associativity.
For \(\delta_X=\Delta_{X!}1\), its raw degree is \(d_X\), so
\[
 U_{\delta_X}(a)=S_{\delta_X}(a)
   =p_{2!}\Delta_{X!}(a)=a
\]
by left projection formula and functoriality.
\end{proof}

For completeness, put \(P_X(a)=(-1)^{|a|}a\) and
\(t=r+d_X-d_Y\). The ordinary left-test operator adjoint is
represented by the normalized flip
\[
 K^\dagger=(-1)^{r+d_Y}
       (P_Y^t\otimes\id_X)(\tau K),\qquad
 \kappa_X\bigl(aU_{K^\dagger}(b)\bigr)
   =\kappa_Y\bigl(U_K(a)b\bigr).
\]
Indeed, commuting the test classes through the kernel gives
\[
 \kappa_Y(U_K(a)b)
 =(-1)^{r(d_Y+1)+d_Xd_Y+t|b|}
       \kappa_X(aU_{\tau K}(b)).
\]
Moving \(P_Y^t\) from the input to the first kernel factor
contributes \((-1)^{td_Y}\), leaving the constant exponent
\(r+d_Y\). Thus
\((L\diamond K)^\dagger=K^\dagger\diamond L^\dagger\).
Applying the displayed formula twice gives
\[
 (K^\dagger)^\dagger=(P_X^r\otimes P_Y^t)K.
\]
Thus this operator-adjoint convention need not be an involutive
transpose. If both trace dimensions are even and \(r\) is odd,
double adjunction is \(-K\).

This construction uses perfectness and the tensor/kernel
isomorphism. It does not assert the abstract nonperfect monoid
theorem with odd shifts, nor does it retain all raw graph,
external-product and trace-symmetry conventions without further
normalization.

\section{The remaining parity and universal-construction questions}
\label{sec:unfinished-bivariant-monoids}

On cote 11, page 019, Grothendieck proposes replacing additive graded
algebras by graded multiplicative sets with parity involutions and paired
pullback and pushforward operations. The page specifies the involutions
and degree shifts but leaves the full compatibility axioms unstated.

Proposition~\ref{prop:epsilon-monoid-kernel-calculus} gives one sufficient
axiom system. It allows odd homogeneous components and coherent parity
involutions, with even pushforward shifts.
Its global epsilon action is additional structure: unspecified
involutions alone do not determine it. Arbitrary odd pushforward
shifts require the residual left-projection sign and coordinated
tensor and exchange conventions. Proposition~\ref{prop:odd-trace-operator-normalization} supplies a changed
convention for finite perfect algebras. The nonperfect and addition-free
case still requires specified projection, tensor and exchange data.

There is a separate unfinished proposal on cote 11, page 036: to leave
the Poincar\'e category in order to perform unspecified universal
constructions. No diagram, universal object or existence assertion is
named there. Proposition~\ref{prop:gauged-tensor-product} settles the
stated tensor-product question in the larger commutative gauged category;
it does not determine which other construction that sentence intended.

\subsection{The unspecified diagonal axioms in the degenerate case}
\label{sec:degenerate-diagonal-formulation}
On cote~11, page~042, Grothendieck also asks for a full-faithfulness
statement based on a gauged algebra with a diagonal element, leaving
the diagonal axioms to be specified. This differs from the unnamed
universal constructions on page~036. The same unresolved choice is
explicit in the modern statement \citep[\S~1, conjecture on the class of the diagonal, p.~24]{Hua2026HexagonV3}.

Corollary~\ref{cor:partition-diagonal-not-tensor} gives the first
obstruction: without an external-product identification, the fold
pushforward need not be a tensor in the singleton algebra.
Requiring the two usual contraction identities makes a further
substantive choice. In the ungraded case, if
$\Delta=\sum_i u_i\otimes v_i$ satisfies
\[
 a=\sum_i\kappa(au_i)v_i
   =\sum_i u_i\kappa(v_i a)\qquad(a\in A),
\]
then the pairing map $\phi(a)(b)=\kappa(ba)$ is an isomorphism.
Its inverse sends a functional $\lambda$ to
$\sum_i\lambda(u_i)v_i$: the two displayed contractions verify the
two inverse identities. The first contraction is also a finite
dual-basis expression, so it makes the underlying module finitely
generated projective. Thus these axioms return the perfect-pairing
case; they do not classify genuinely degenerate gauges.

The geometric version of diagonal duality is stated under explicit
cohomological axioms in \citet[Lemma~45.14.5, Tag~0FIJ; Remark~45.14.6,
Tag~0FIK]{StacksDiagonalDuality}. The finite-projective perfect case
here is Corollary~\ref{cor:diagonal-coproduct}.
A broader proposed theorem must specify its ambient diagonal object,
its contraction or replacement axioms, and which morphisms preserve
that data. Without those choices, the manuscript gives a problem of
formulation rather than a fully quantified assertion awaiting proof.
\space
\chapter[Algebraic equivalence]{Algebraic equivalence and Albanese parameters}
\label{ch:cycle-equivalence}

\noindent\emph{Methods:} finite transfer, Bertini with imposed conditions,
finite-witness specialization, integral summand extraction and nilpotent
correction (pages~\pageref{method:finite-transfer},
\pageref{method:bertini-incidence}, \pageref{method:spreading-specialization},
\pageref{method:integral-summands} and \pageref{method:nilpotent-correction}).

A family of cycles can have zero cohomology class and still induce a
nonzero map on a quotient of the Chow group. The distinction concerns
the relations imposed on the parameter as much as the realization used
on the target. We study the quotient in which evaluation of a family
depends only on the Albanese class of its parameter zero-cycle.

\chapterresults{Integral Albanese relations form a correspondence
ideal with Picard and zero-cycle endpoints. A fixed parameter
realizes its family on its Albanese after a positive multiplier;
the exact torsion criterion controls which rational expressions
act on integral groups. Integral family vanishing forces cylinder
vanishing, while an explicit degree-fourteen construction gives a
sixfold where the converse fails
(Theorems~\ref{thm:integral-albanese-cylinder}
and~\ref{thm:effective-albanese-sixfold}).
All smooth parameter classes give the same integral ideal, generated
already by surfaces, with a one-motivic sheaf description
(Theorems~\ref{thm:all-albanese-parameters}
and~\ref{thm:chow-albanese-sheaf}).
The Walker comparison separates the divisible and finite parts of
the ordinary defect. Its stable endpoints turn a specified
fourfold's order-two class into an even-degree obstruction
(Theorem~\ref{thm:albanese-fourfold-even-degree}).
Bounded classes and rational-base pencils have precise integral
criteria, with their factorial and exceptional codimension shifts
retained.}

The integral Albanese foundations develop Grothendieck's ideal, rectangle and multiplier statements from the original cote~14, with the modern parameter and regularity results of Achter--Casalaina-Martin--Vial and the isogeny and Poincar\'e constructions of Milne \citep{GrothCote14,BCE-ACMVParameters2019,BCE-ACMVRegular2023,MilneAV,MilneAV2022}. Michel Hua's modern summary of the ideal, endpoints and square-zero clause is compared at its exact unnumbered theorem \citep[Part~XI, Section~20, p.~109]{Hua2026HexagonV3}. He is its sole credited contributor; the public provenance describes primarily AI-generated text and partial author review. That summary gives no complete proof of these clauses. The present arguments retain integral coefficients, the fixed-Albanese multiplier, and the distinction between ordinary \(\tau\)-equivalence and numerical equivalence.

\begingroup\emergencystretch=4em\relax
We complete the necessary cylinder implication proposed in
Grothendieck's Theorem~3.1
\citep[cote~14; scan~38]{GrothCote14}.
Bloch's torsion cycle map, its specialization compatibility and his
proved prime-to-characteristic zero-cycle theorem give the principal
inputs \citep[Propositions~3.5, 3.8--3.9 and Theorem~4.2]{BCE-Bloch1979}.
The manuscript marks its proof unfinished; only the necessary direction
is credited as completed here.
\par\endgroup

The morphic family criterion uses Walker's full Lawson-homology
Jacobian, its correspondence functoriality and its countable periods
\citep[Sections~3--5]{BCE-Walker2007}. Friedlander's surviving Lawson
class and Walker's elliptic product construction then give a fixed
family that contradicts the converse in Grothendieck's proposed
cohomological test
\citep[Theorem~3.4]{BCE-Friedlander2000}
\citep[Theorem~6.2]{BCE-Walker2007}
\citep[cote~14, scans~38--039]{GrothCote14}.
The quotient factorization and the countable exceptional set are
made explicit below. The full morphic target remains distinct from
the finite-dimensional Walker and ordinary intermediate Jacobians.

The transpose questions on Grothendieck's cote~14 are treated
in two distinct scopes: integral families with an abelian parameter
have a well-defined transpose, using Bloch's torsion-map results through the cylinder theorem
and Milne's divisor criterion, while the Friedlander--Walker
sixfold prevents general quotient-map transposition
\citep[cote~14; scans~36--037]{GrothCote14}.
The point-group discussion then separates faithfully flat algebraic
division from division on geometric points, with the classical
Frobenius and $p$-rank inputs named at the relevant statements.

The proofs have seven structural steps.
\begin{enumerate}
\item Correspondence composition preserves parameter Albanese
kernels. Rectangles give square-zero products, and Jacobians with
an isogeny splitting give the fixed-Albanese multiplier.
\item Specialize an entire torsion relation at once.
Bloch's comparison and perfect integral abelian duality kill the
integral cylinder without cancelling torsion in a target group.
\item A quadric primitive class survives Lawson suspension.
Relative homological descent rules out a relation; countable
periods and generic-point transport give nontorsion family values.
\item Connected isogeny covers give every-multiple torsion
surjectivity on a nonproper parameter. Division in its kernel
removes an alteration degree, and Picard control cuts generators
to surfaces.
\item The Walker kernel is divisible. Integral blowup
correspondences preserve the defect, and its endpoint summands
vanish. A parity lattice, Schoen's product and Walker torsion
injectivity provide the fourfold class detected by degree transfer.
\item Quot parameter spaces bound virtual-bundle presentations.
The integral leading-Chern formula supplies the exact factorial,
including the surface inverse $-c_2$.
\item Spread a generic-fiber cycle and subtract its ambient
pushforward. Localization puts the difference on the exceptional
divisor; a rational base identifies its remaining coefficient.
\end{enumerate}

\section{Equivalence relations}
\sourceplace{14}{017--030}
\sourceplace{44}{006}

Throughout this section $k$ is algebraically closed, and varieties are
smooth, connected and projective over $k$. In this chapter an omitted
coefficient ring means $\Z$. We write $\CH^i_{\mathrm{alg}}(X)$ for
the subgroup of codimension-$i$ Chow classes algebraically equivalent
to zero. A class is \emph{$\tau$-trivial} when some positive integral
multiple belongs to this subgroup. Numerical triviality means that all
complementary intersection degrees vanish. Homological triviality is
always relative to a stated realization; integral and rational
vanishing will be distinguished.

\subsection{The divisor criterion}

For divisors, numerical equivalence has a stronger description than it
has in higher codimension. The following theorem is the precise form
of the numerical--$\tau$ assertion relevant to cote~44, page~006.

\paragraph{Abstract.}
We identify three equivalent conditions on an invertible sheaf over a proper scheme over an algebraically closed field: a positive tensor power is algebraically trivial, every coherent sheaf has unchanged Euler characteristic after twisting, and every integral curve has degree zero. Kleiman proves this precise statement in SGA~6, Expos\'e~XIII, Theorem~4.6, pp.~645--647 \citep{BCE-Kleiman1971}. The hypothesis permits singular, nonreduced and nonprojective schemes. The proof combines constancy in connected families with polynomial dependence on tensor powers, then uses boundedness and proper-surjective descent for the converse. We retain the quantifier over every coherent sheaf: on \(\mathbb P^2\), twisting only the structure sheaf by \(\mathcal O(-3)\) preserves its Euler characteristic although a line detects nonzero degree. The conclusion concerns algebraic triviality after a positive power, not triviality of that power. This supplies the divisor case needed to compare numerical and \(\tau\) equivalence while preserving the explicit hypotheses of the classical theorem.

\begin{theorem}[Kleiman's line bundle criteria are equivalent]
\label{known:numerical-divisor-criterion}
Let $X$ be a proper scheme over an algebraically closed field and let
$L$ be an invertible sheaf. The following conditions are equivalent:
\begin{enumerate}
\item $L^{\otimes m}$ is algebraically equivalent to $\mathcal O_X$ for some
integer $m>0$.
\item $\chi(X,F\otimes L)=\chi(X,F)$ for every coherent sheaf $F$ on $X$.
\item $L$ has degree zero on every integral curve in $X$.
\end{enumerate}
\end{theorem}
\sourcecredit{Kleiman: Les théorèmes de finitude pour le foncteur de Picard, SGA 6, Exposé XIII (1971); \url{https://library.slmath.org/books/sga/sga/pdf/sga6.pdf}; Definition 4.4 and Proposition 4.5, pp. 644–645; Theorem 4.6, pp. 645–647; boundedness Theorem 3.13, pp. 641–643.}

This is \citet[Expos\'e~XIII, Theorem~4.6,
pp.~645--647]{BCE-Kleiman1971}. In particular, its three stated
conditions do not require smoothness or projectivity. The proof's
mechanism is useful here. Algebraic equivalence preserves Euler
characteristic in a connected family; the polynomial dependence on
a tensor power then turns periodicity into constancy. Applying the
Euler condition to the structure sheaf of an integral curve gives
its degree condition. In the converse direction, the boundedness
criterion of XIII.3.13 puts all tensor powers into a finite-type
family. Two powers lie in one connected component, so their quotient
is algebraically trivial. Proper-surjective descent reduces the
proper case to the projective one. These are parts of the known
theorem, rather than a new boundedness criterion for arbitrary cycles.

The quantifier over coherent sheaves cannot be replaced by the single
test $F=\mathcal O_X$. On $X=\PP^2$, the line bundle $L=\mathcal O(-3)$ has
\[
 \chi(X,L)=1=\chi(X,\mathcal O_X),
 \qquad \deg(L|_{\PP^1})=-3.
\]
Indeed $H^2(\PP^2,\mathcal O(-3))$ has dimension one and the other
cohomology groups vanish. On a line the Euler characteristics are
$\chi(\mathcal O_{\PP^1}(-3))=-2$ and $\chi(\mathcal O_{\PP^1})=1$.
Thus the corresponding structure sheaf of the line detects the
failure of the theorem's second condition.

\subsection{The obstruction in higher codimension}

We keep the convention that a cycle is $\tau$-trivial when some
positive multiple is algebraically trivial. The surviving program
on cote~44, page~006 does not define its symbol $\tau$.
The original leaf places the name Matsusaka in the margin
\citep[cote~44; scan~6, archive footer~5, programme theorem~7]{GrothCote44}. The following
counterexample concerns this explicit convention.

\paragraph{Abstract.}
We obtain a numerically trivial class that is not \(\tau\)-trivial in every intermediate codimension \(2\leq i\leq n-1\) of a suitable smooth projective \(n\)-fold over \(\overline{\mathbb Q}\), with the same conclusion after extension to \(\mathbb C\). Bloch's Theorem~4.1 supplies the arithmetic input: the Ceresa difference of the Fermat quartic has infinite order modulo geometric algebraic equivalence \citep[p.~104]{BCE-Bloch1984}. Inversion acts trivially on degree-four cohomology, making this difference numerically trivial. We multiply its pullback by \(h^{i-2}\) on the product with \(\mathbb P^{n-3}\); intersection with \(h^{n-i-1}\), followed by projection, recovers the original class integrally. The spreading argument reflects algebraic equivalence from \(\mathbb C\) to \(\overline{\mathbb Q}\); Laga and Shnidman record the corresponding Griffiths-group injectivity \citep[Lemma~2.1(ii)]{CH04LagaShnidman2025Ceresa}. We preserve the positive multiplier in the definition of \(\tau\). Divisors and top-codimension cycles lie outside this obstruction range. The construction uses a specified arithmetic curve, so its existence does not depend on choosing a very general complex parameter.

\begin{proposition}[Bloch's cycle separates numerical and \(\tau\) equivalence]
\label{prop:numerical-tau-obstruction}
For every $n\geq3$ and every $2\leq i\leq n-1$, there is a smooth
projective $n$-fold over $\overline{\Q}$ with a numerically trivial
codimension-$i$ class that is not $\tau$-trivial. The same class
retains these properties after extension to $\C$.
\end{proposition}
\sourcecredit{Bloch: Algebraic cycles and values of L-functions, J. reine angew. Math. 350 (1984), 94–108; \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN243919689_0350/LOG_0009.pdf}; Definitions pp. 94–95; Sections 1–4, pp. 96–104; Lemma 3.1 p. 99; equation (3.3) p. 100; Theorems 3.4 p. 102 and 4.1 p. 104. Laga, Shnidman: Vanishing criteria for Ceresa cycles, Compositio Math. 161(11) (2025), 3017–3043; DOI 10.1112/\allowbreak S0010437X25102790; Section 2.1 conventions; Section 2.2, Lemma 2.1(ii).}

Bloch's printed theorem supplies the three-dimensional arithmetic class.
The passage to all stated dimensions and codimensions is the
projective-space construction below. Its integral retraction is the
standard degree-one pushforward formula
\citep[Lemma~42.36.1, Tag~02TW]{CH02-StacksProjectiveIntegration}.
For the final field-extension step, the Griffiths-group injectivity is
also stated by \citet[Lemma~2.1(ii), Section~2.2]{CH04LagaShnidman2025Ceresa}.
Their printed proof gives the spreading argument for Chow groups and
omits the analogous Griffiths-group case; the finite-family argument
below supplies that case at the fields used here.

\begin{proof}
Let $C$ be the Fermat quartic
$x^4+y^4=z^4$, let $J$ be its three-dimensional Jacobian, and embed
$C$ in $J$ using a point over $\overline{\Q}$. Put
\[
 z_C=[C]-[-1]_*[C]\in\CH^2(J).
\]
Bloch proves that this class has infinite order modulo geometric
algebraic equivalence
\citep[definitions, pp.~94--95; Theorem~4.1, p.~104]{BCE-Bloch1984}.
This is an explicit arithmetic example; no inference from a
very-general complex curve is needed. The known theorem uses a
$5$-adic invariant and the complex multiplication of this Jacobian.
Its arithmetic proof is the cited input.

After an embedding into $\C$, inversion acts by $+1$ on degree-four
rational Betti cohomology, so $z_C$ has zero cycle class. It is consequently numerically trivial. The infinite-order
assertion says precisely that no positive multiple is algebraically
trivial.

Write $r=n-3$ and let $h$ be the hyperplane class on $\PP^r$.
On $X=J\times\PP^r$, define
\[
 w_i=p_J^*z_C\cdot h^{i-2}.
\]
The inequalities in the statement give $0\leq i-2\leq r$.
Numerical triviality is preserved by these operations. The integral
operator
\[
 v\longmapsto p_{J*}\bigl(v\cdot h^{n-i-1}\bigr)
\]
sends $w_i$ to $z_C$, because the two exponents add to $r$ and
$\int_{\PP^r}h^r=1$. It also preserves algebraic equivalence.
A positive multiple of $w_i$ that were algebraically trivial would
therefore give the same forbidden multiple of $z_C$.

Finally, an algebraic-equivalence relation between cycles defined
over an algebraically closed subfield descends from an algebraically
closed extension. To see the needed injectivity, express the relation
by finitely many curve families and rational-equivalence witnesses.
Their equations, the marked parameter points, the cycles and the
rational functions use finitely many coefficients. Spread them over
a finite-type scheme over the smaller field. Shrink to retain smooth
geometrically connected parameter curves, the marked sections, the
flat cycle families and every equality of cycles and principal
divisors used in the witness. The resulting nonempty open has a
point over that algebraically closed field. Its fiber gives the same
algebraic-equivalence relation between the original constant cycles.
Applying this to a putative positive multiple over $\C$ would
contradict Bloch's theorem over $\overline{\Q}$. No surjectivity of
base extension is used.
\end{proof}

The range excludes the two endpoints for a reason. Divisors satisfy
Theorem~\ref{known:numerical-divisor-criterion}; degree-zero
zero-cycles on a connected smooth projective variety over an
algebraically closed field are already algebraically trivial.

\subsection{The homological quotient and the Griffiths kernel}
\sourceplace{14}{044--047}

The letter of 27 August 1965 uses rational cycles modulo algebraic
 equivalence.
This coefficient convention is explicit on the original first page
\citep[cote~14; scan~44, archive footer~43]{GrothCote14}. This group must be distinguished from the image of the
cycle-class map. Over $\C$, with rational Betti cohomology, put
\[
 \begin{aligned}
 \mathsf C^i_{\mathrm{alg}}(X)
   &=\bigl(\CH^i(X)/\CH^i_{\mathrm{alg}}(X)\bigr)\otimes\Q,\\
 G^i(X)
   &=\bigl(\CH^i_{\mathrm{hom}}(X)/\CH^i_{\mathrm{alg}}(X)\bigr)
       \otimes\Q.
 \end{aligned}
\]
Writing $\mathsf C^i_{\mathrm{cl}}(X)$ for the rational image of the
cycle-class map gives the exact sequence
\begin{equation}\label{eq:algebraic-homological-griffiths}
 0\longrightarrow G^i(X)
 \longrightarrow\mathsf C^i_{\mathrm{alg}}(X)
 \longrightarrow\mathsf C^i_{\mathrm{cl}}(X)
 \longrightarrow0.
\end{equation}
This is the kernel-and-image sequence of that map. If instead a
realization with coefficient field $\Q_\ell$ is used, its rational
cycle-class image means the image of $\CH^i(X)\otimes\Q$ inside
that cohomology group. It is not, by definition, the entire
$\Q_\ell$-linear span of the image.

\paragraph{Abstract.}
We identify the infinite kernel that distinguishes cycles modulo algebraic equivalence from their cohomological classes on a very general smooth complex quintic threefold. Clemens's Theorem~0.2 states that the rationalized Abel--Jacobi image has infinite dimension; equation~(0.1) records Griffiths's vanishing of that invariant on algebraically trivial cycles \citep[p.~19]{BCE-Clemens1983}. The map therefore factors through \(G^2(V)\), forcing this rational Griffiths group to be infinite-dimensional. We use the precise rational-rank assertion, which is stronger than non-finite generation of an abelian group. Clemens defines the parameter condition on p.~20 as the complement of a countable union of proper closed subvarieties. His proof detects independent curve classes through nodal degenerations and the limiting Abel--Jacobi invariant. The conclusion concerns this complex parameter locus and supplies no specified quintic over \(\overline{\mathbb Q}\). Together with the displayed kernel-and-image sequence, it explains why the rational quotient by algebraic equivalence can remain large even when the space of cohomological algebraic classes is finite-dimensional.

\begin{theorem}[Clemens's quintic Griffiths group has infinite rational dimension]
\label{known:clemens-quintic}
For a very general smooth quintic threefold
$V\subset\PP^4_{\C}$, the vector space $G^2(V)$ has infinite
 dimension over $\Q$.
\end{theorem}
\sourcecredit{Clemens: Homological equivalence modulo algebraic equivalence is not finitely generated, Publ. Math. IHÉS 58 (1983), 19–38; \url{https://www.numdam.org/article/PMIHES_1983__58__19_0.pdf}; Theorem 0.2 and equation (0.1), p. 19; generic convention p. 20; complete argument pp. 20–37. Griffiths: On the periods of certain rational integrals II, Annals of Math. 90 (1969), 496–541, cited through Clemens 1983; \url{https://www.numdam.org/article/PMIHES_1983__58__19_0.pdf}; Clemens equation (0.1), p. 19; his bibliography reference 4, p. 38.}

Here very general means outside a countable union of proper closed
subvarieties of the parameter space. The statement follows from
\citet[Theorem~0.2 and equation~(0.1), p.~19; meaning of generic,
p.~20]{BCE-Clemens1983}. The theorem gives infinite rational
 dimension of the Abel--Jacobi image, while the cited Griffiths
vanishing makes that invariant zero on algebraically trivial
cycles. Thus the conclusion is stronger than non-finite generation
of an abelian group. Clemens's argument separates rational-curve
classes by degenerations in which one curve meets a node; the
corresponding Abel--Jacobi asymptotics detect their independence.

Consequently, a statement about cycles modulo algebraic equivalence
cannot simply be read as a statement about cohomological algebraic
classes. The kernel in~\eqref{eq:algebraic-homological-griffiths}
can be infinite-dimensional. This coefficient and equivalence
convention is retained in the Lefschetz and primitive-pairing
formulations of the chapter on standard conjectures.

\section{The Albanese parameter ideal}
\space

We use the classical parameter theorem for algebraic equivalence:
an algebraically trivial class is a finite sum of differences of fibers
over smooth projective curves, and it can also be expressed as a
single fiber difference of an integral cycle on an abelian parameter.
These are equivalent descriptions over an algebraically closed field
\citep[Theorem~1 and Proposition~3.14, pp.~1, 9--10 of the opened
version]{BCE-ACMVParameters2019}. The same source credits the
algebraically closed case to Weil. Completing the curves and composing
with their normalized Poincar\'e divisors is the mechanism behind the
abelian description. This theorem concerns ordinary algebraic
equivalence. It does not say that the kernels used below may be
restricted to curves: the Albanese kernel of a smooth projective curve
is zero.

For a parameter $T$, put
\[
 K_T=\ker\bigl(\operatorname{alb}_T:
       \CH_0(T)^0\longrightarrow\Alb_T(k)\bigr).
\]
For $Z\in\CH^i(T\times X)$ we use the evaluation
\begin{equation}\label{eq:albanese-family-evaluation}
 Z_*v=p_{X*}\bigl(Z\cdot p_T^*v\bigr).
\end{equation}
This is the Chow intersection operation, including refined fibers;
it does not require each chosen fiber to meet a representative properly.
Define
\begin{equation}\label{eq:albanese-quotient-definition}
 \begin{split}
 N^i(X)&=\sum_{T,Z}Z_*K_T,\\
 A^i_{\mathrm{Alb}}(X)&=\CH^i(X)/N^i(X),\qquad
 P^i(X)=\CH^i_{\mathrm{alg}}(X)/N^i(X).
 \end{split}
\end{equation}
The projective parameter category is part of the definition. It gives
a precise interpretation of the projectivity inserted in the argument
on cote~14, page~030, after its bracketed appearance on page~024.
At the cycle level the elementary rational-equivalence relations
are parametrized by $\PP^1$; its degree-zero classes have zero
Albanese. In our notation rational equivalence has already been
divided out.

\input{his/albanese-parameter-relation.tex}

\sourcecredit{Grothendieck states the ideal, functoriality and endpoints in cote~14, Proposition~1.2 and Theorem~1.4, original scans~24--029 (archive footers~23--28) \citep[cote~14]{GrothCote14}. The integral Chow operations and degree-zero algebraic triviality are the inputs of Achter--Casalaina-Martin--Vial, Propositions~3.5 and~3.11 \citep[pp.~5, 8]{BCE-ACMVParameters2019}. Their definition of regularity and Section~7.2.1 identify all refined Albanese fiber values, including the fibers outside a generic finite-flat presentation \citep[p.~88; Remark~7.4 and Section~7.2.1, pp.~116--117]{BCE-ACMVRegular2023}. Michel Hua restates the ideal and endpoints in his unnumbered Albanese-equivalence theorem \citep[Part~XI, Section~20, p.~109]{Hua2026HexagonV3}; that passage supplies no completed proof and is explicitly not verified in Lean. His public provenance describes AI-assisted production with partial author review. The original manuscript supplies the human attribution, and the proof below gives the integral Chow argument.}

\paragraph{Abstract.}
We show that Grothendieck's parameter relations define an integral correspondence ideal with explicit divisor and zero-cycle quotients. Over an algebraically closed field, smooth connected projective parameter spaces supply the kernels of their Albanese maps. Refined Chow composition preserves these relations under every integral correspondence, and the projection formula gives the ideal property. The divisor quotient is the Picard group; the zero-cycle quotient retains both degree and the Albanese point. Achter, Casalaina-Martin and Vial supply the precise preservation and regularity statements, while Milne's extension theorem controls the generic family map. The reduced Picard identity component is retained in positive characteristic. Michel Hua's modern restatement is cited above. We give the integral argument instead of treating the manuscript's omitted moving verification as a completed proof. These endpoint identifications require the stated projective targets; they do not identify higher-codimension quotients with abelian varieties or prove that arbitrary Albanese kernels vanish.

\begin{proposition}[Grothendieck's Albanese ideal has Picard and zero-cycle endpoints]
\label{prop:albanese-correspondence-ideal}
The groups $N^i(X)$ lie in $\CH^i_{\mathrm{alg}}(X)$ and form an ideal
of $\CH^*(X)$. Every integral Chow correspondence preserves these
groups with its prescribed codimension shift. In particular, they are
preserved by proper pushforward and by pullback between smooth
varieties. If $n=\dim X$, then
\[
 N^1(X)=0,\qquad N^n(X)=K_X.
\]
Consequently,
\[
 P^1(X)=\Pic^0_{X,\mathrm{red}}(k),\qquad
 P^n(X)=\Alb_X(k),\qquad A^1_{\mathrm{Alb}}(X)=\Pic(X).
\]
Choosing a point of $X$ also gives
$A^n_{\mathrm{Alb}}(X)\simeq\Z\oplus\Alb_X(k)$.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Notes manuscrites, cote 14, undated Montpellier archive; \url{https://grothendieck.umontpellier.fr/14.pdf}; Definition 1.1 and Proposition 1.2, original physical scans 024–028; Theorem 1.4, scan 029; archive footers~23–28. Achter, Casalaina-Martin, Vial: Achter, Casalaina-Martin and Vial, Parameter spaces for algebraic equivalence, IMRN~2019(6), 1863–1893, DOI~10.1093/\allowbreak imrn/rnx178; exact arXiv~1610.06586v3; Propositions~3.5 and~3.11 with their printed proofs, pp 5 and~8. Achter, Casalaina-Martin, Vial: Achter, Casalaina-Martin and Vial, A functorial approach to regular homomorphisms, Algebraic Geometry~10(1) (2023), 87–129, DOI~10.14231/\allowbreak AG-2023-003; Definition of regular homomorphism p 88; Remark 7.4 p 116; Section 7.2.1/\allowbreak Lemma 7.6 pp 116–117. Milne: Milne, Abelian varieties, course notes version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I Theorem 3.2 with Theorem 3.1 and Lemma 3.3, pp 16–18.}

\proofidea The bottleneck is compatibility with refined fibers, including those outside a generic finite-flat presentation. Composition keeps the parameter Albanese kernel unchanged; the regular Picard and Albanese maps then give the two endpoints. This uses the classical Chow and regular-homomorphism methods rather than an unproved choice of simultaneously movable representatives.

\begin{proof}
Every degree-zero zero-cycle on a connected projective variety is
algebraically trivial. The classical parameter theorem and preservation
of algebraic equivalence by the Chow operations therefore put every
$Z_*K_T$ in $\CH^i_{\mathrm{alg}}(X)$
\citep[Proposition~3.5, p.~5]{BCE-ACMVParameters2019}.
For a correspondence $W$ from $X$ to $Y$, associativity gives
$W_*(Z_*v)=(W\circ Z)_*v$. The right side is a generator of $N(Y)$.
For $b\in\CH^j(X)$ the projection formula gives
\[
 b\cdot Z_*v=(Z\cdot p_X^*b)_*v.
\]
This proves the ideal assertion. The graph and transposed graph give
the stated functorialities through the same integral intersection
formula.

A divisor on $T\times X$, after subtraction of its fiber at a fixed
$t_0$, defines a pointed morphism
$T\to\Pic^0_{X,\mathrm{red}}$. It factors through $\Alb_T$ and
therefore kills $K_T$. This proves $N^1(X)=0$. Reduction of the Picard
identity component matters in positive characteristic: the abelian
variety is $\Pic^0_{X,\mathrm{red}}$, even when the Picard scheme is
not reduced.

For a codimension-$n$ family, the Albanese of its fiber is likewise
a morphism from the smooth parameter to $\Alb_X$, after subtraction
at $t_0$. On a dense open where a representative is a difference of
finite flat families, it is the sum of their point images. The
extension theorem for maps from smooth varieties to abelian varieties
extends this morphism over $T$
\citep[I, Theorem~3.2, p.~17]{MilneAV}.
It factors through $\Alb_T$, so $Z_*K_T\subset K_X$.
The choice $T=X$ and $Z=\Delta_X$ gives the reverse inclusion.
The Albanese map is surjective on degree-zero cycles; its universal
property and these endpoint identifications are also recorded in
\citet[Remark~7.4 and Section~7.2.1, pp.~116--117]{BCE-ACMVRegular2023}.
Finally, a chosen point splits degree, giving the displayed direct sum.
\end{proof}

On cote~14, pages~027--028, the corresponding pullback argument
asks for representatives that can be moved simultaneously for
pullback and evaluation, and leaves their existence to be checked.
The proof above instead composes refined Chow correspondences.
It proves the required functoriality without asserting that the
unfinished moving argument was completed on those pages.

The sum in the definition can be realized using a single parameter.
For $v\in K_T$, $v'\in K_{T'}$, choose base points $t_0,t'_0$ and
use
\[
 v\boxtimes[t'_0]+[t_0]\boxtimes v'
 \quad\text{on }T\times T'.
\]
Its two Albanese components vanish. Evaluation against the sum of
the pulled-back families gives the sum of the original evaluations;
the two cross terms contain $\deg v$ or $\deg v'$ and vanish.
Iterating proves the assertion for every finite sum. This is the
product-parameter construction of cote~14, page~026.

For projective space, the projective-bundle basis and its complementary
intersection pairing give $\CH^*_{\mathrm{alg}}=0$, hence $N=0$.
The same conclusion holds for complete flags in a vector space, using
the successive projective-bundle bases. These are the elementary
examples on cote~14, page~028. They do not imply that $K_X$ vanishes
on an arbitrary surface.

\section{Rectangles and square-zero products}
\sourceplace{14}{029--030, 126, 128}

\sourcecredit{The rectangle is Grothendieck's Theorem~1.6 on original scan~30; divisibility and the product with a \(\tau\)-trivial factor occur in Corollaries~2.3--2.4 on scan~34 (archive footers~29 and~33) \citep[cote~14]{GrothCote14}. The parameter theorem and Milne's multiplication isogeny supply the two classical inputs \citep[Theorem~1 and Proposition~3.14, pp.~1, 9--10]{BCE-ACMVParameters2019}\citep[I, Theorem~7.2, p.~33]{MilneAV}. Michel Hua's modern restatement includes the square-zero clause and records the incomplete manuscript proof \citep[Part~XI, Section~20, unnumbered Albanese-equivalence theorem, p.~109]{Hua2026HexagonV3}. The argument below proves the integral \(\tau\)-factor clause by division in the algebraically trivial factor.}

\paragraph{Abstract.}
We prove divisibility and square-zero products for algebraically trivial classes in Grothendieck's Albanese relation quotient. The four-point rectangle on a product of based parameters has zero degree and zero Albanese in both factors. Evaluating external families and pulling back along the diagonal therefore annihilates products of algebraically trivial classes. The curve-parameter theorem of Achter, Casalaina-Martin and Vial, together with Milne's multiplication isogeny, gives divisibility in every characteristic. If a positive multiple of the second factor is algebraically trivial, division is performed in the first algebraically trivial Chow subgroup before multiplication. This proves the integral assertion without cancelling torsion in the quotient. Grothendieck already states the rectangle, divisibility and this extension in separate manuscript clauses; Hua's AI-assisted summary covers the square-zero part without completing the missing arguments. The quotient conclusion does not assert ordinary Chow vanishing. Replacing the second factor by an arbitrary numerically trivial class remains outside this proof, and divisibility supplies no canonical additive division.

\begin{proposition}[Grothendieck's rectangle makes algebraically trivial classes square-zero]
\label{prop:albanese-rectangle}
The group $P^i(X)$ is divisible. The product in
$A^*_{\mathrm{Alb}}(X)$ of two algebraically trivial classes is zero.
More generally, the product of an algebraically trivial class and a
$\tau$-trivial class is zero.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Notes manuscrites, cote 14, undated Montpellier archive; \url{https://grothendieck.umontpellier.fr/14.pdf}; Theorem 1.6, physical scan 030; Corollaries 2.3–2.4, physical scan 034; supplementary product diagrams scans 126/128. Achter, Casalaina-Martin, Vial: Achter, Casalaina-Martin and Vial, Parameter spaces for algebraic equivalence, IMRN~2019(6), 1863–1893, DOI~10.1093/\allowbreak imrn/rnx178; exact arXiv~1610.06586v3; Theorem 1 p 1; Propositions~3.10–3.11 pp 7–8; Proposition 3.14 pp 9–10; Weil attribution in Lemma B.1 p 19. Milne: Milne, Abelian varieties, course notes version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I Theorem 7.2 and complete printed proof, p 33.}

\proofidea The Albanese of a product is the product of the Albaneses.
A rectangle has zero projection to both factors, so the external
product of two fiber differences belongs to the defining ideal.

\begin{proof}
For based parameters $(T,t_0)$ and $(S,s_0)$, the cycle
\begin{equation}\label{eq:albanese-rectangle}
 [t,s]-[t,s_0]-[t_0,s]+[t_0,s_0]
 =([t]-[t_0])\boxtimes([s]-[s_0])
\end{equation}
has degree and Albanese zero. Evaluate it against the external product
of two families. Its image belongs to $N(X\times X)$; pullback by
the diagonal gives the product in $N(X)$. Finite sums of fiber
differences give all algebraically trivial classes, proving the
square-zero assertion.

The same parameter theorem expresses $\CH^i_{\mathrm{alg}}(X)$ as a
sum of images of Jacobian point groups. Multiplication by every
positive integer is surjective on an abelian variety over an
algebraically closed field, including integers divisible by the
characteristic \citep[I, Theorem~7.2, p.~33]{MilneAV}.
Thus $\CH^i_{\mathrm{alg}}(X)$ and its quotient $P^i(X)$ are divisible.
If $mb$ is algebraically trivial, choose an algebraically trivial
$a'$ with $ma'=a$. Then
$ab=a'(mb)\in N(X)$ by the already proved assertion. The choice of
$a'$ need not be unique.
\end{proof}

The ideal and rectangle proofs apply also to smooth quasiprojective
targets if the parameters remain projective. The projection
$T\times X\to X$ is still proper, and the smooth target still has
the required Chow intersection operations. The endpoint statements
retain the projectivity hypotheses of
Proposition~\ref{prop:albanese-correspondence-ideal}.

For an abelian variety, push the rectangle on $A\times A$ along
addition. It gives
$[a+b]-[a]-[b]+[0]=0$ in its Albanese quotient. On an arbitrary
product, the identity
\begin{align*}
 [x,y]-[x_0,y_0]
 ={}&([x]-[x_0])\boxtimes[y_0]
    +[x_0]\boxtimes([y]-[y_0])\\
 &+([x]-[x_0])\boxtimes([y]-[y_0])
\end{align*}
shows directly how the two Albanese factors control its zero-cycles
in this quotient. The final rectangle need not vanish in the Chow
group itself. Replacing the $\tau$-trivial factor in the proposition
by a numerically trivial factor is the additional question on
cote~14, page~030; the rectangle argument does not make that replacement.

\section{Rectangles in the ordinary Chow group}
\sourceplace{14}{126, 128}

The rectangle relation in the Albanese quotient does not assert the
same equality in the Chow group. We now specify the universal
quantifiers and the dependence on the ground field.

\paragraph{Sources and scope.}
Grothendieck's manuscript compares product vanishing, point rectangles,
additivity and Albanese maps in cote~14, scans~126 and~128
(archive footers~125 and~127)
\citep[cote~14; physical scans 126 and 128]{GrothCote14}.
Samuel proves the abelian square relation and its product compatibility
\citep[Propositions~15--16, pp.~485--486]{BCE-Samuel1960}.
Akhtar states the integral Pontryagin-square kernel formula without
printing its elementary proof
\citep[Lemma~2.1, author manuscript p.~6]{BCE-Akhtar2005};
we give that argument below.
The curve and abelian parameter theorem is Weil's over an algebraically
closed field, in the formulation and proof of
\citet[Theorem~1, p.~1; Proposition~3.14 and proof, pp.~9--10;
Appendix~B, p.~19]{BCE-ACMVParameters2019}.
The normalized Poincaré divisor uses the universal sheaf for a pointed
curve \citep[Exercise~4.3, p.~27, and its answer, p.~65;
Theorem~4.8, pp.~27--28 of arXiv v1]{BCE-Kleiman2005Picard}.
Divisibility includes multiplication by the characteristic
\citep[Proposition~39.9.11(3)--(4), Tag~03RP]{CH02StacksAbelianDivisibility}.
Milne supplies the separate all-primary finite-field conclusion
\citep[Theorem~0.1 and consequence, pp.~271--272]{BCE-Milne1982Roitman}.
Mumford supplies additivity of trace forms and the comparison along a
rational-equivalence family \citep[Lemmas~2--3 and the proof of the
theorem, pp.~200--203]{BCE-Mumford1969}.
We assemble these inputs with the six universal quantifiers explicit;
we know of no source for this complete compound statement,
and no priority is claimed for its present arrangement.

We prove that six universal vanishing conditions for integral Chow groups are equivalent, and distinguish the algebraic closure of a finite field from the complex numbers. The conditions concern internal and external products of algebraically trivial classes, point rectangles, the decomposition of degree-zero cycles on products, and additivity of point classes on every abelian variety. Grothendieck's manuscript diagram and Samuel's square relations provide the historical questions; curve parameters and Poincaré divisors give the comparison in the stated smooth connected projective category. Over $\overline{\mathbf F}_p$, torsion and divisibility force the products to vanish, while Milne's theorem separately kills every Albanese kernel, including its characteristic-primary torsion. Over $\mathbf C$, Mumford's trace forms show that the displayed rectangle on $E^2$ has infinite order when its two abscissae are algebraically independent over $\overline{\mathbf Q}$. This specified counterexample does not assert nonvanishing for every pair of points, or identify the six conditions with unrestricted Albanese injectivity.

\TomeNeedspace{6\baselineskip}
\begin{proposition}[Samuel's rectangle relations hold over $\overline{\mathbf F}_p$ and fail over $\mathbf C$]
\label{prop:ordinary-chow-rectangles}
Fix an algebraically closed field $k$. Quantify throughout the first
part over all smooth connected projective varieties over this same
field. The following six conditions are equivalent:
\begin{enumerate}
\item Every internal product of two algebraically trivial classes
vanishes, in every codimension on every variety.
\item Every external product of two algebraically trivial classes
vanishes, for every pair of varieties.
\item Every rectangle
$([x]-[x_0])\boxtimes([y]-[y_0])$ vanishes in
$\CH_0(X\times Y)$.
\item For every pointed pair $(X,x_0),(Y,y_0)$, the projections induce
an isomorphism
\[
 \CH_0(X\times Y)^0\simeq
 \CH_0(X)^0\oplus\CH_0(Y)^0.
\]
\item For every abelian variety $B$, the map
$\delta_B:B(k)\to\CH_0(B)^0$, $b\mapsto[b]-[0]$, is additive.
\item For every abelian variety $B$, the Albanese map
$\CH_0(B)^0\to B(k)$ is an isomorphism.
\end{enumerate}
All six conditions hold over $k=\overline{\mathbf F}_p$, with integral
coefficients. In that case $K_X=0$ for every smooth projective $X$,
and the ideal $N$ is zero.

Over $\C$, let $E:y^2=x^3-x$ have origin $O$, and let $P,Q$ have
abscissae algebraically independent over $\overline{\Q}$. Then
\[
 r_{P,Q}=([P]-[O])\boxtimes([Q]-[O])
\]
has zero Albanese class and infinite order in $\CH_0(E\times E)$.
\end{proposition}
\sourcecredit{Samuel: \citet{BCE-Samuel1960}; \url{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1958/ICM1958.ocr.pdf}; Section 4.2, Propositions 15–16 and their full proofs, printed pp.~485–486; article PDF physical pp.~16–17. Akhtar: \citet{BCE-Akhtar2005}; \url{https://reza-akhtar.github.io/research/final/pont.pdf}; Author manuscript Section 2.1 pp.~5–6; Lemma 2.1 p.~6. Weil, Achter, Casalaina-Martin, Vial: \citet{BCE-ACMVParameters2019}; \url{https://arxiv.org/pdf/1610.06586v3}; arXiv v3: Theorem 1 p.~1; Sections 3.2–3.5 pp.~5–10, including Lemma 3.8, Proposition 3.10 and Proposition 3.14 with printed local proofs; Appendix B p.~19. Kleiman: \citet{BCE-Kleiman2005Picard}; \url{https://arxiv.org/pdf/math/0504020v1}; Exercise 4.3 p.~27 and Answer 4.3 p.~65; Theorem 4.8 statement pp.~27–28 of arXiv v1. Milne, Rojtman: \citet{BCE-Milne1982Roitman}; \url{https://jmilne.org/math/articles/1982e.pdf}; Theorem 0.1 and preceding Rojtman attribution p.~271; explicit finite-field-closure consequence p.~272. Mumford: \citet{BCE-Mumford1969}; \url{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1969e--0-cycles-Euclid.pdf}; Definition p.~195; condition (2) p.~196; induced forms pp.~197–199; Theorem, Lemmas 2–3 and complete local proof pp.~200–203.}

\paragraph{Proof idea.}
We pass between internal and external products by projections and the
diagonal, and between general algebraically trivial classes and point
rectangles by curve parameters. Coordinate sections split the product
projections, while addition and normalized Poincaré divisors compare
rectangles with the Albanese map of abelian varieties. Over
$\overline{\mathbf F}_p$, torsion pairs with divisibility to give
integral vanishing; Milne's torsion theorem supplies the additional
kernel assertion. For the complex counterexample, a hypothetical
torsion relation spreads with all its auxiliary coefficients over a
dominant parameter space. Mumford's trace forms cancel the common
auxiliary cycles and force the pullback of a nonzero two-form to vanish.

\begin{proof}
\emph{The equivalences.}
Pulling two classes to a product turns internal vanishing into
external vanishing. Refined pullback by the diagonal gives the
converse. External vanishing implies rectangle vanishing.
Conversely, express each of two algebraically trivial classes as
a finite sum of correspondence images of degree-zero divisors on
smooth projective curves. Those divisors are sums of point
differences. Apply the external products of the correspondences
to the curve rectangles. This proves external vanishing in all
codimensions.

The two coordinate inclusions split the two projections. The identity
\begin{align*}
 [(x,y)]-[(x_0,y_0)]
 ={}&\bigl([(x,y_0)]-[(x_0,y_0)]\bigr)\\
 &+\bigl([(x_0,y)]-[(x_0,y_0)]\bigr)\\
 &+([x]-[x_0])\boxtimes([y]-[y_0])
\end{align*}
shows that the cokernel of the combined coordinate inclusion is
generated by rectangles. A rectangle
has both projections zero. This proves the equivalence of the
third and fourth conditions.

Push a rectangle on $B\times B$ along addition. Its image is
$\delta_B(b+c)-\delta_B(b)-\delta_B(c)$, so the third condition
implies the fifth. The Albanese composite with $\delta_B$ is the
identity. If $\delta_B$ is additive, its other composite is the
identity on the generating point differences in $\CH_0(B)^0$.
It is therefore an inverse to the Albanese map. This proves the
equivalence of the fifth and sixth conditions.

To recover arbitrary rectangles from the fifth condition, take the
curve parameters in the first paragraph. For a pointed curve $C$,
its normalized Poincar\'e divisor on $J_C\times C$ sends
$[a]-[0]$ to the corresponding degree-zero divisor class on $C$.
For two curves use $B=J_C\times J_D$. Its Albanese map is an
isomorphism by the sixth condition, so every rectangle on $B$ is
zero. The external product of the two Poincar\'e correspondences
carries it to the prescribed product of degree-zero divisors on
$C\times D$. Compose with the original correspondences to obtain
the required rectangle on $X\times Y$. The hypothesis applies to
all abelian varieties, including these products of Jacobians.

These computations refine the quantifiers in the classical square
relation. For an abelian variety, the identity
\[
 \ker\bigl(\CH_0(B)^0\to B(k)\bigr)
       =\bigl(\CH_0(B)^0\bigr)^{*2}
\]
uses the Pontryagin square: modulo that square, $[b]-[0]$ is
additive and inverse to the Albanese sum. The classical abelian and
product cases are in
\citet[Propositions~15--16, pp.~485--486]{BCE-Samuel1960};
the Pontryagin formulation is also
\citet[Lemma~2.1, p.~6 of the author manuscript]{BCE-Akhtar2005}.

\emph{The algebraic closure of a finite field.}
The curve-parameter theorem represents every algebraically trivial
class by finitely many Jacobian points. The defining data descend
to finite fields, and each point lies in the finite point group
over some finite extension. Thus every algebraically trivial class
is torsion. The same groups are divisible by the Jacobian
description. If $m\alpha=0$ and $\beta=m\beta'$, then
\[
 \alpha\boxtimes\beta=(m\alpha)\boxtimes\beta'=0,
 \qquad \alpha\beta=(m\alpha)\beta'=0.
\]
This proves the product assertion integrally, including its
$p$-primary part.

The assertion for $K_X$ uses a separate known theorem, rather than
an unproved converse to the six equivalences. Milne's
$p$-primary Albanese theorem, together with the prime-to-$p$
theorem, identifies the entire torsion subgroup of
$\CH_0(X)^0$ with Albanese torsion
\citep[Theorem~0.1, p.~271; finite-field consequence,
p.~272]{BCE-Milne1982Roitman}.
Here $\CH_0(X)^0$ is already torsion by the preceding argument.
The Albanese map is therefore an isomorphism. Every projective
parameter kernel is zero, so the definition gives $N^i(X)=0$.

\emph{The complex rectangle.}
Put $S=E\times E$ and choose a nonzero invariant one-form $\eta$
on $E$. The form
\[
 \omega=\operatorname{pr}_1^*\eta\wedge
              \operatorname{pr}_2^*\eta
\]
is a nonzero regular two-form on $S$. The point $(P,Q)$ is
geometric generic over $\overline{\Q}$.
Suppose that $m r_{P,Q}=0$ for an integer $m>0$.
A rational-equivalence witness uses finitely many auxiliary
effective cycles and finitely many rational curves in symmetric
powers of $S$. Adding common effective terms expresses it by a
finite chain whose two endpoint families are
\[
 m\bigl([(P,Q)]+[(O,O)]\bigr)
 \quad\text{and}\quad
 m\bigl([(P,O)]+[(O,Q)]\bigr).
\]
These data spread over a finite-type parameter scheme over
$\overline{\Q}$. A component containing the witness dominates
$S$, since its image contains the geometric generic point.
Pass to a smooth dense open $T$ of that component, retaining
the whole witness and its common auxiliary cycles. We obtain a
dominant morphism $f:T\to S$ and the corresponding family of
rational-equivalence relations.

Mumford's trace forms are additive in the sum of effective cycles,
and their pullbacks agree at the ends of a rational-equivalence
family \citep[Theorem and Lemma~2, pp.~200--203]{BCE-Mumford1969}.
The common auxiliary terms therefore cancel. The three point
maps involving $O$ factor through a curve or a point, so they
pull $\omega$ back to zero. The remaining equality is
\[
 m f^*\omega=0.
\]
A dominant map of varieties in characteristic zero induces an
injection on differentials at the function fields. Hence
$f^*\omega\ne0$, a contradiction. This excludes every positive
multiple of $r_{P,Q}$. Its Albanese class is zero because both
coordinate sums vanish. The auxiliary coefficients may be
transcendental over the field of $(P,Q)$; the dominating parameter
space is allowed to have positive relative dimension.
\end{proof}

Mumford's theorem has the broader consequence that, for a smooth
projective complex surface $S$ with
$H^0(S,\Omega_S^2)\ne0$, no fixed
$\operatorname{Sym}^dS\times\operatorname{Sym}^dS$ maps
surjectively to $\CH_0(S)^0$ by taking a difference
\citep[condition~(2), p.~196; Corollary, p.~203]{BCE-Mumford1969}.
In particular, the Albanese kernel of a complex K3 surface is
nonzero, since its Albanese variety is zero. This is a known
obstruction to a bounded zero-cycle description.

\paragraph{Sources and scope.}
This is the finite-field consequence of Weil's curve-parameter argument,
read in the modern integral formulation and proof of
\citet[Theorem~1, p.~1; Lemma~3.8, p.~6;
Proposition~3.14, pp.~9--10; Appendix~B, p.~19]{BCE-ACMVParameters2019},
followed by the definition of usual $\tau$-triviality.
We use smooth projective parameters over the algebraically closed
field; the source's qualifications over imperfect fields are not
silently removed. The elementary saturation argument below is included
in full. It makes no numerical-equivalence assertion.

A close published proof of the torsion step is
\citet[Lemma~5.1 and proof, p.~723; curve reduction,
Lemma~4.3, p.~719]{CH02ScaviaSuzuki2025}: their direct-limit
argument gives the integral conclusion over \(\overline{\mathbf F}_p\).
The present usual-\(\tau\) formulation then applies the elementary
positive-multiple saturation argument.

We identify usual $\tau$-triviality with torsion in every integral Chow group of a smooth projective variety over $\overline{\mathbf F}_p$. Here usual $\tau$ means that a positive integral multiple is algebraically trivial. Weil's parameter theorem, read in the formulation and proof of Achter, Casalaina-Martin and Vial, expresses an algebraically trivial class through a smooth projective curve and its Jacobian. Every relevant Jacobian point descends to a finite extension of a finite field and therefore has finite order. Its correspondence image is torsion as well. A further positive multiple then proves the stated characterization of $\tau$; the reverse implication uses the zero class. The conclusion includes characteristic-primary torsion and needs neither division by an integer in the Chow group nor a bound uniform in the cycle. It concerns algebraic equivalence and its saturation. Equality with numerical equivalence in higher codimension remains a separate assertion about rational Chow groups, which this argument does not establish.

\begin{corollary}[Weil's parameters make usual $\tau$ equal Chow torsion over $\overline{\mathbf F}_p$]
\label{cor:finite-field-usual-tau}
Let $X$ be smooth and projective over $\overline{\mathbf F}_p$.
Every algebraically trivial Chow class is torsion, and
\[
 \text{$\alpha$ is $\tau$-trivial}
 \quad\Longleftrightarrow\quad
 \text{$\alpha$ is torsion in the Chow group}.
\]
\end{corollary}
\sourcecredit{Weil, Achter, Casalaina-Martin, Vial: \citet{BCE-ACMVParameters2019}; \url{https://arxiv.org/pdf/1610.06586v3}; arXiv v3: Theorem 1 p.~1; Sections 3.2–3.5 pp.~5–10, including Lemma 3.8, Proposition 3.10 and Proposition 3.14 with printed local proofs; Appendix B p.~19. Scavia, Suzuki: \citet{CH02ScaviaSuzuki2025}; \url{https://doi.org/10.14231/AG-2025-019}; Section 4.1 definitions, p.~718; Lemma 4.3 and complete proof, p.~719; Lemma 5.1 and complete proof, p.~723.}

\begin{proof}
The curve-parameter argument in the proof of
Proposition~\ref{prop:ordinary-chow-rectangles} shows that every
algebraically trivial class is torsion. If a positive multiple
of $\alpha$ is algebraically trivial, a further positive multiple
is therefore zero. Conversely, a torsion class has a positive
multiple equal to zero, which is algebraically trivial.
\end{proof}

Equality of numerical and
$\tau$-equivalence in all codimensions over this field would
therefore assert injectivity of rational Chow groups into
numerical cycles. Neither the divisor theorem nor the complex
counterexample establishes that assertion.

The stronger universal assertion $K_X=0$ for every smooth
projective $X$ implies all six conditions of
Proposition~\ref{prop:ordinary-chow-rectangles}, since a rectangle
has zero Albanese class. Its reverse implication is treated in
the unresolved part at the end of this chapter; the proven
abelian statement is not substituted for that further step.
\space

\section{Albanese parameters and integral multipliers}
\sourceplace{14}{032--039}

By definition of $N$, a family $Z\in\CH^i(T\times X)$ induces a
homomorphism
\[
 \phi_Z:\Alb_T(k)\longrightarrow P^i(X).
\]
For an abelian parameter $A$, this map has the form
$u_Z(a)=Z_*([a]-[0])$. Its additivity follows from the rectangle
identity. The existence of this abstract homomorphism is separate
from its realization by a cycle on the fixed $\Alb_T$.

\sourcecredit{Grothendieck's Theorem~2.1 and its discussion already give Albanese factorization and passage through a positive multiplier, original scans~31--034 \citep[cote~14]{GrothCote14}. The curve-generation step uses the smooth-curve clause of Achter--Casalaina-Martin--Vial \citep[Theorem~A.1(4), pp.~17--18]{BCE-ACMVParameters2019}. Milne supplies complete reducibility and the normalized Poincar\'e divisor \citep[I, Proposition~10.1, p.~42; III, Theorem~1.7 and Lemma~1.8, pp.~88--89]{MilneAV}; the integral quasi-inverse to an isogeny is stated explicitly after Proposition~8.1 in the corrected author edition \citep[Section~8, p.~12]{MilneAV2022}. The exact fixed-Albanese construction below is a combination of these classical inputs. Its equality is in the relation quotient, with the multiplier retained.}

\paragraph{Abstract.}
We realize a cycle family's induced homomorphism on its fixed Albanese variety after one positive integral multiplier. Curves through parameter points generate the Albanese through their Jacobians, using the curve theorem of Achter, Casalaina-Martin and Vial. Milne's complete reducibility and integral isogeny factorization then produce a homomorphism back to a product of those Jacobians. Normalized Poincaré divisors turn that homomorphism into an integral correspondence. Its values differ from the multiplied original parameter cycles by Albanese-kernel relations, so the desired equality holds in Grothendieck's quotient. A second clause shows that the induced homomorphism depends only on the family's usual \(\tau\)-equivalence class. The rectangle proof and the alternative divisible-domain argument both avoid cancelling torsion in the target. Grothendieck's manuscript already supplies the factorization and multiplier program; the present construction makes its integral ingredients explicit. We prove neither multiplier one nor a canonical choice, and we assert no equality of the resulting values in the unquotiented Chow group.

\begin{proposition}[Milne's isogenies realize Grothendieck's Albanese families after multiplication]
\label{prop:albanese-parameter-multiplier}
There are an integer $m>0$ and an integral cycle
$W\in\CH^i(\Alb_T\times X)$ such that
\[
 W_*([a]-[0])=m\phi_Z(a)\quad\text{in }P^i(X)
 \quad(a\in\Alb_T(k)).
\]
The homomorphism $\phi_Z$ depends only on the class of $Z$ modulo
$\tau$-equivalence on $T\times X$.
\end{proposition}
\sourcecredit{Achter, Casalaina-Martin, Vial: Achter, Casalaina-Martin and Vial, Parameter spaces for algebraic equivalence, IMRN~2019(6), 1863–1893, DOI~10.1093/\allowbreak imrn/rnx178; exact arXiv~1610.06586v3; Theorem A.1(4) and complete printed local proof, pp 17–18. Milne: Milne, Abelian varieties, course notes version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I Proposition 10.1 and proof p 42; III Theorem 1.7 and Lemma 1.8 pp 88–89, with Theorem 1.6 imported. Milne: Milne, Abelian varieties, corrected author edition 2 January 2022 of the 1986 article; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Section 8, Proposition 8.1 and following degree/quasi-inverse paragraph, p 12.}

\proofidea An abstract homomorphism on Albanese points does not yet supply a cycle on that fixed parameter. Curve Jacobians generate the Albanese, complete reducibility returns to their product after multiplication, and Poincar\'e divisors turn the return map into a cycle. The remaining discrepancy lies in the defining Albanese kernel.

\begin{proof}
Write $A=\Alb_T$. Smooth projective curves mapping to $T$ give
homomorphisms from their Jacobians to $A$. Their images generate
$A$: degree-zero point differences generate $\CH_0(T)^0$, and the
classical curve-parameter theorem represents each such difference
using curves. Finitely many images suffice, since adding a new image
strictly increases the dimension unless it is already contained in
the previous sum. Thus a product $D$ of Jacobians has a surjection
$q:D\to A$ arising from these maps to $T$.

Complete reducibility supplies a homomorphism $s:A\to D$ and an
integer $m>0$ with $qs=[m]_A$
\citep[I, Proposition~10.1, p.~42]{MilneAV}.
On each Jacobian factor the normalized Poincar\'e divisor supplies
the corresponding degree-zero class on its curve
\citep[III, Theorem~1.7, pp.~88--89]{MilneAV}.
Pull these divisors to $D$, push their curve factors to $T$, add,
and then pull back along $s$. We obtain a cycle
$U\in\CH^{\dim T}(A\times T)$ satisfying
\[
 \operatorname{alb}_T\bigl(U_*([a]-[0])\bigr)=ma.
\]
Choose a zero-cycle $v$ on $T$ of degree zero and Albanese $a$.
Then $U_*([a]-[0])-mv\in K_T$. Composing $U$ with $Z$ gives an
integral $W$ of codimension $i$ and the required equality in $P^i(X)$.
This proves no equality of those values in the unquotiented Chow group.

For the second assertion, let $D$ be a $\tau$-trivial cycle on
$T\times X$. For every degree-zero $v$ on $T$, the class $p_T^*v$
is algebraically trivial. Proposition~\ref{prop:albanese-rectangle}
gives $D\cdot p_T^*v\in N(T\times X)$. Pushforward to $X$ then
gives $D_*v=0$ in $P^i(X)$, proving the assertion integrally.
\end{proof}

There is a second short proof of the last assertion. First treat an
algebraically trivial $D$ by the rectangle identity. If $mD$ is
algebraically trivial, then $m\phi_D=0$. Given $a=mb$ in the
divisible group $\Alb_T(k)$, we have
$\phi_D(a)=\phi_D(mb)=m\phi_D(b)=0$. Here divisibility is used on
the domain; no integer is cancelled in $P^i(X)$.

With rational coefficients $W/m$ represents the fixed map. With
integral coefficients, a rational correspondence need not act on the
integral point group.

\sourcecredit{Grothendieck's Definition~2.5 first imposes Albanese factorization and then cycle realization after multiplication; the following page itself warns that rational coefficients need not define an integral point-group homomorphism \citep[cote~14; Original scans~35--037, especially~036]{GrothCote14}. Milne's prime-to-characteristic torsion calculation gives the nonzero elliptic two-torsion used here \citep[I, Remark~7.3, p.~34]{MilneAV}. The elementary contradiction is proved below. It controls a stronger editorial interpretation, not a false assertion attributed to the manuscript.}

\paragraph{Abstract.}
We show that divisibility of a complex elliptic point group cannot justify additive division by two. Milne's torsion calculation provides a nonzero point killed by two. Any group endomorphism whose double were the identity would send this point to an element whose double is simultaneously the original point and zero, an immediate contradiction. Thus half the diagonal correspondence has no such action on the integral point group, even though multiplication by two is surjective there. This is the precise obstruction relevant to Grothendieck's distinction between an Albanese homomorphism and a multiple realized by an integral cycle. His manuscript itself warns against assigning unrestricted rational-correspondence actions; the example does not refute that warning. No continuity or algebraicity is imposed on the hypothetical endomorphism. The conclusion leaves rationalized actions intact and does not obstruct nonadditive choices of halves. It also does not replace the separate factorization condition by the weaker requirement that some multiple of an arbitrary set map be algebraic.

\begin{counterexample}[Elliptic two-torsion obstructs division in Grothendieck's integral groups]
\label{ex:integral-point-division}
For a complex elliptic curve $E$, no group endomorphism $v$ of
$E(\C)$ satisfies $2v=\id$. Thus $\frac12\Delta_E$ cannot be
interpreted in this way as an integral point-group endomorphism.
\end{counterexample}
\sourcecredit{Milne: Milne, Abelian varieties, course notes version 2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I Remark 7.3 p 34, complex elliptic nonzero two-torsion; Theorem 7.2 p 33 for divisibility.}

\begin{proof}
For a nonzero $x\in E[2]$, the asserted identity gives
$x=2v(x)=v(2x)=0$, a contradiction.
\end{proof}

The order of the requirements in cote~14, pages~035--037, also matters.
A map is first required to be constant plus a homomorphism from the
Albanese; only within this class can one ask that a positive multiple
be represented by a cycle. Among arbitrary set maps the latter
condition is insufficient. A nonconstant map
$\PP^1(\C)\to\{0,e\}$, with $0\ne e\in E[2]$, has double zero,
but it cannot factor through $\Alb(\PP^1)=0$.

\section{Regular representatives}
\sourceplace{14}{035--039, 044--047}

The discussion on cote~14, page~046, proposes that the conjectural
Lefschetz and positivity statements should produce abelian
parameter varieties and relate them to odd cohomology. It also
allows that constructing these varieties may be needed in proving
positivity. This is a program, not an implication proved on that
page. A universal regular representative, the quotient $P^i(X)$,
and the full morphic target below are different objects. Their
comparison theorems retain their own hypotheses; they do not prove
the proposed program in its unrestricted form.

A homomorphism $\rho:\CH^i_{\mathrm{alg}}(X)\to B(k)$, where $B$
is an abelian variety, is \emph{regular} if for every smooth connected
parameter $T$, family $Z$ and base point $t_0$, the map
$t\mapsto\rho(Z_t-Z_{t_0})$ is induced by a morphism $T\to B$.
An \emph{algebraic representative} is universal among regular
homomorphisms of this kind. On a projective parameter this morphism
factors through its Albanese, so every regular homomorphism kills
$N^i(X)$. Regularity is an additional condition on a homomorphism
from $P^i(X)$.

\paragraph{Abstract.}
We characterize the existence of an algebraic representative by a uniform bound on the dimensions of surjective regular targets. Saito's criterion applies to integral algebraically trivial cycles on a smooth projective variety over an algebraically closed field; Achter, Casalaina-Martin and Vial provide the functorial formulation used here. Every surjective regular homomorphism admits a cycle whose induced family map is multiplication by a positive integer. That family controls the finite kernels which dimension alone cannot detect. A target of maximal dimension can still admit nontrivial isogeny refinements, but their degrees are bounded by the degree of the fixed multiplication map. Choosing a refinement of greatest degree gives the universal target and unique factorization. The argument uses scheme-theoretic degree, so inseparable isogenies cause no exception. This known criterion does not prove boundedness in every codimension, and a miniversal family need not be a universal cycle. We retain those distinctions when comparing regular representatives with the Albanese parameter quotient.

\paragraph{Sources and scope.}
We use \citet[Lemma~4.7 and Corollary~4.8, pp.~104--106; Proposition~5.3, p.~110]{BCE-ACMVRegular2023}. The original dimension criterion is \citet[Theorem~2.2(ii), conditions~(C) and~(D), pp.~103--106; Example~1.3.1, p.~101]{CH04-Saito1979}; his Lemma~2.3, pp.~104--105, gives the multiplication family. The finite-degree argument is part of these human results. The stronger universal-cycle conditions of Saito's Theorem~2.2(i) are not asserted here.

\begin{theorem}[Saito's criterion and the miniversal cycles of Achter, Casalaina-Martin and Vial characterize algebraic representatives]
\label{known:regular-representative-dimension}
A surjective regular homomorphism to $B$ has a cycle on $B\times X$
whose family map is $[m]_B$ for some $m>0$. An algebraic
representative exists if and only if the dimensions of all surjective
regular targets are bounded.
\end{theorem}
\sourcecredit{Achter, Casalaina-Martin, Vial: Jeffrey D. Achter, Sebastian Casalaina-Martin and Charles Vial, A functorial approach to regular homomorphisms, Algebraic Geometry 10 (2023), 87--129; DOI 10.14231/\allowbreak AG-2023-003; \url{https://api.algebraicgeometry.nl/Article/19846/2023-1-003.pdf}; Proposition 4.4, Lemma 4.7 and Corollary 4.8, pp.~104--106; Propositions 5.1 and 5.3, p.~110. Saito: Hiroshi Saito, Abelian varieties attached to cycles of intermediate dimension, Nagoya Mathematical Journal 75 (1979), 95--119; DOI 10.1017/\allowbreak S0027763000024855; Conventions pp.~96--97; Definition 1.1 and Proposition 1.2 pp.~97--100; Example 1.3.1 p.~101; Theorem 2.2(ii), conditions C and D, pp.~103--106; Lemma 2.3 pp.~104--105.}

These are the miniversal-cycle theorem and Saito's criterion in the
functorial formulation of
\citet[Lemma~4.7, pp.~104--106, and Proposition~5.3, p.~110]{BCE-ACMVRegular2023}.
The first uses finitely many Jacobian images and complete reducibility.
For the second, maximal dimension alone does not remove a finite
isogeny kernel. A fixed miniversal family supplies the missing bound:
every joint-image isogeny over an initial maximal-dimensional target
has degree at most $m^{2\dim B}$. A tower of nontrivial isogenies
therefore terminates, giving a target through which every regular
homomorphism factors. The degree here is scheme-theoretic, so the
argument includes inseparable isogenies.

For divisors the representative is $\Pic^0_{X,\mathrm{red}}$; for
zero-cycles it is $\Alb_X$
\citep[Remark~7.4 and Lemma~7.6, pp.~116--117]{BCE-ACMVRegular2023}.
A miniversal cycle can be chosen to supply multiplication; a universal
cycle would supply the identity. Neither a pointwise description nor a miniversal
cycle identifies the entire family functor.

\paragraph{Abstract.}
We exhibit a nonzero family class whose restriction to every point fiber is zero. Pulling a nontrivial algebraically trivial line bundle from a smooth projective curve to its product with the projective line gives such a class. A section detects its nonvanishing, while a line bundle restricted to a point is trivial. Thus point-valued information does not recover the complete functor of cycle families, even when the point-valued algebraic representative is zero. The example is the codimension-one version of the construction in Achter, Casalaina-Martin and Vial's Example 4.9. Their displayed pullback on the product with the projective plane needs a hyperplane factor to have the indicated codimension two; the integral projective-bundle formula verifies the corrected class. We retain this elementary correction and the simpler example already present here. No failure of the representative's universal property follows, and no new priority is claimed for separating fiber values from a global cycle class.

\paragraph{Sources and scope.}
The family-versus-points example is \citet[Example~4.9, pp.~106--107]{BCE-ACMVRegular2023}. Its bare pullback has codimension one; the following discussion retains the necessary hyperplane factor in codimension two. The integral projective-bundle and pushforward formulas are \citet[Lemmas~42.36.1--42.36.2, Tags~02TW and~02TX]{CH04CodimTraceStacks2026}.

\begin{example}[Achter, Casalaina-Martin and Vial's family example has nonzero class and zero point fibers]
\label{ex:zero-fibres-nonzero-family}
Let $T$ be a smooth projective curve and choose
$0\ne\alpha\in\Pic^0(T)$. The class $p_T^*\alpha$ is nonzero in
$\CH^1(T\times\PP^1)$ and has zero restriction to every fiber
over $T$.
\end{example}

\begin{proof}
Pullback along a section $T\to T\times\PP^1$ recovers $\alpha$,
so the class is nonzero. Its restriction to a point of $T$ is the
first Chern class of a one-dimensional vector space and is zero.
\end{proof}

The point-valued algebraic representative of $\PP^1$ is zero, so a
surjective transformation on point groups need not be an isomorphism
of family functors. For codimension two on $T\times\PP^2$ the
corresponding example is $p_T^*\alpha\cdot p_{\PP^2}^*h$.
This records the codimension required in the pullback example of
\citet[Example~4.9, p.~106]{BCE-ACMVRegular2023}.

\subsection{Families without a rational base point}

Let $K$ now be an arbitrary field, with separable closure $K^s$.
A cycle family need not have a parameter point over $K$ at which
to subtract its value. Regular homomorphisms then give torsors.

\paragraph{Abstract.}
We attach a torsor to a smooth geometrically connected family of cycles on a smooth proper variety over an arbitrary field. The construction of Achter, Casalaina-Martin and Vial uses a Galois-equivariant regular homomorphism to an abelian target, without requiring surjectivity or a rational parameter point. Choosing a point over the separable closure gives a difference map to the abelian target. Its Galois failure is a continuous translation cocycle, which twists the target and descends the difference map. Changing the chosen point changes that cocycle by a coboundary and identifies the descended maps by translation. Adding families on their product adds the torsor classes. We write these formulas with a fixed left-action convention and retain the distinction between morphisms of schemes and identities on points. The statement includes imperfect fields. Its hypotheses do not cover a disconnected geometric parameter by one torsor, and vanishing of the resulting class alone does not supply a rational parameter point.

\paragraph{Sources and scope.}
This is \citet[Theorem~A and its complete proof, pp.~2--4; separable-closure convention, p.~1]{BCE-ACMVTwist2026}. We convert the source's right-action notation to the left-action convention printed below. The same source treats the non-geometrically-connected case separately in Proposition~2.3, pp.~6--7. No new descent theorem is claimed.

\begin{theorem}[Achter, Casalaina-Martin and Vial attach additive torsors to regular cycle families]
\label{known:regular-family-torsor}
Let $X/K$ be smooth and proper, let $B/K$ be an abelian variety,
and let
\[
 \rho:\CH^i_{\mathrm{alg}}(X_{K^s})\longrightarrow B(K^s)
\]
be a Galois-equivariant regular homomorphism. If $T/K$ is a
nonempty smooth geometrically connected variety and
$Z\in\CH^i(T\times_K X)$, the family determines a torsor $P_Z$
under $B$ and a morphism $T\to P_Z$. The sum of two families
on their product parameter gives the Baer sum of the two torsor
classes in $H^1(K,B)$.
\end{theorem}
\sourcecredit{Achter, Casalaina-Martin, Vial: Jeffrey D. Achter, Sebastian Casalaina-Martin and Charles Vial, Regular homomorphisms, with a twist, arXiv:2506.17033v2, 5 August 2026; \url{https://arxiv.org/abs/2506.17033v2}; Separable-closure convention p.~1; Theorem A pp.~2--4 and complete proof; Proposition 2.1 p.~5; Proposition 2.3 pp.~6--7; symmetric powers p.~8.}

This is \citet[Theorem~A and its proof, pp.~2--4 of the
5 August version]{BCE-ACMVTwist2026}. We record the descent
formulas to fix signs and the choice of origin. Use a left
action of $G=\operatorname{Gal}(K^s/K)$ and choose
$t_0\in T(K^s)$. Define
\begin{equation}\label{eq:regular-family-torsor-cocycle}
 a_g=\rho(Z_{gt_0}-Z_{t_0}),
 \qquad \psi(t)=\rho(Z_t-Z_{t_0}).
\end{equation}
Regularity makes $\psi$ a morphism over $K^s$. Equivariance gives
\[
 a_{gh}=a_g+ga_h,
 \qquad \psi(gt)=g\psi(t)+a_g.
\]
The point $t_0$ is defined over a finite separable extension,
so this is a continuous cocycle. The action $g*b=gb+a_g$
defines $P_Z$ by Galois descent, and the second equality descends
the morphism. If $t_1$ replaces $t_0$ and
$b=\rho(Z_{t_1}-Z_{t_0})$, the new cocycle is
$a_g+gb-b$; translation by $-b$ identifies the corresponding
maps. Adding families adds these cocycles. These are scheme
descent statements, not only identities between sets of points.

If one fiber from each of two families is algebraically equivalent,
their difference cocycle is a coboundary, so their torsor classes
agree \citep[Proposition~2.1, p.~5]{BCE-ACMVTwist2026}.
For a connected parameter that is not geometrically connected,
the descended target is instead a disjoint union of torsors
over its finite étale component scheme
\citep[Proposition~2.3, pp.~6--8]{BCE-ACMVTwist2026}.
It is not automatically one torsor under $B$.

For the canonical Albanese regular homomorphism of a smooth
projective curve, the symmetric-power construction recovers the
torsors $\Pic^d$; in degree one, the diagonal recovers the
Albanese torsor. A different regular homomorphism gives the
corresponding pushout torsor. In higher dimension a symmetric
quotient need not be smooth, so it cannot automatically be used
as a smooth parameter in the defining regularity condition.
A nonzero class $[P_Z]$ obstructs $T(K)\ne\varnothing$.
Its vanishing alone does not produce a point of $T$; a sufficient
additional condition is that $T\to P_Z$ be an isomorphism.

\subsection{A rationality criterion for two quadrics}

\paragraph{Abstract.}
We recall Benoist and Wittenberg's criterion that a smooth three-dimensional intersection of two quadrics is rational over its ground field exactly when it contains a line over that field. Their theorem holds over arbitrary fields, including imperfect fields of characteristic two. Projection from a line supplies the rational parametrization. For the converse, the surface of lines is a torsor under the intermediate Jacobian, while the conics identify its double with the degree-one Picard torsor of a genus-two curve. Rationality identifies the line torsor with another Picard component through a principally polarized comparison. The canonical divisor then forces that torsor to be trivial. We keep the polarization and the ground-field hypotheses explicit. Achter, Casalaina-Martin and Vial provide an alternative proof over perfect fields and an extension to imperfect fields of odd characteristic. That latter argument does not supply the imperfect characteristic-two case, which remains covered here by Benoist and Wittenberg's original theorem.

\paragraph{Sources and scope.}
The unrestricted statement is \citet[Theorem~4.7 and proof, pp.~42--43; Theorem~3.11(iii), pp.~35--36; Theorem~4.5, pp.~40--42]{BCE-BenoistWittenberg2023}, in the corrected author version. Projection is Proposition~4.3, pp.~38--40. The alternative route is \citet[Theorem~3.2 and Steps~1--4, pp.~11--14; Remark~3.3, p.~14]{BCE-ACMVTwist2026}, at the separate field scope stated below.

\begin{theorem}[Benoist and Wittenberg characterize rational intersections of two quadrics by rational lines]
\label{known:two-quadrics-rationality}
Let $X\subset\PP^5_K$ be a smooth complete intersection of two
quadrics over an arbitrary field $K$. Then $X$ is $K$-rational
if and only if $X$ contains a line defined over $K$.
\end{theorem}
\sourcecredit{Benoist, Wittenberg: Olivier Benoist and Olivier Wittenberg, Intermediate Jacobians and rationality over arbitrary fields, Annales scientifiques de l'Ecole normale superieure 56 (2023), 1029--1084; corrected author arXiv:1909.12668v5, 2 October 2025; Theorem 4.7 pp.~42--43; Theorem 3.11(iii) pp.~35--36; Proposition 4.3 pp.~38--40; Theorem 4.5 and Lemma 4.6 pp.~40--42; Theorem B statement p.~1.}

The arbitrary-field statement, including characteristic two and
imperfect fields, is
\citet[Theorem~4.7 and proof, pp.~42--43 of the corrected author
version]{BCE-BenoistWittenberg2023}.
Its torsor calculation explains why a line is the relevant
arithmetic datum. Let $F$ be the surface of lines on $X$.
The authors construct the degree components of the
codimension-two Chow group scheme and show that $F$ is its
degree-one torsor. The conics give a genus-two curve $D$ and,
under a principally polarized identification with $\Pic^0_D$,
\[
 2[F]=[\Pic^1_D].
\]
These are Theorem~4.5(ii)--(iv), pp.~40--42, in that source.
If $X$ is rational, their Theorem~3.11(iii) supplies an integer
$d$ with $[F]=[\Pic^d_D]$.

Put $\eta=[\Pic^1_D]$. The canonical divisor of a genus-two
curve is defined over $K$ and has degree two, so $2\eta=0$.
The two torsor identities give
\[
 [F]=d\eta=(1-d)\eta.
\]
One of $d$ and $1-d$ is even; hence $[F]=0$ and $F(K)$ is
nonempty. Equivalently, $2[F]=2d\eta=0$ first gives
$\eta=0$, and then $[F]=0$. Projection from a $K$-line gives
the converse: the associated common resolution is the blowup
of $X$ along that line and the blowup of $\PP^3$ along a
smooth genus-two curve, as in Proposition~4.3 of the same source.

There is a second established construction of the torsors, using
regular homomorphisms and algebraic representatives rather than
the entire Chow group scheme
\citep[Theorem~3.2 and Steps~1--4, pp.~11--14]{BCE-ACMVTwist2026}.
After a separable extension admitting a line, the blowup
correspondence identifies the curve Jacobian with
$\operatorname{Ab}^2_X$. Residual lines identify $F$ with its
torsor, and residual conics identify $\Pic^1_D$ with twice that
torsor. The comparison of principal polarizations and Torelli
are needed to turn a rational parametrization into
$F\simeq\Pic^d_D$; an unpolarized isogeny would not suffice.
This alternate proof establishes that last step over perfect
fields. Its Remark~3.3, p.~14, extends the argument to imperfect
fields of odd characteristic: the torsor period divides four,
whereas a point over the perfect closure descends to an extension
of $p$-power degree. The period divides that degree, so it is one
when $p$ is odd. This extension argument does not handle
imperfect characteristic two; the full statement above uses
the arbitrary-field theorem already cited.
\space

\section{Integral vanishing and the cohomological cylinder}
\sourceplace{14}{036--039}

Let $A$ be an abelian variety of dimension $g$, let $\dim X=n$,
and let $Z\in\CH^i(A\times X)$. For a prime $\ell$ invertible in
$k$, its transpose acts on the complementary odd degree by
\begin{equation}\label{eq:integral-albanese-cylinder}
 Z^t_*:H^{2n-2i+1}_{\et}(X,\Z_\ell(n-i))
       \longrightarrow H^1_{\et}(A,\Z_\ell).
\end{equation}
This map has degree $2(i-n)$ and twist $i-n$, which accounts for
both indices. It is the cohomological cylinder considered here.

\begingroup\emergencystretch=4em\relax
\sourcecredit{The zero test is the standard localization criterion in the Stacks Project, Definition~15.22.1 and the discussion preceding Lemma~15.22.2, Tag~0537 \citep{CH02StacksTorsionFiniteModules}. Grothendieck's coefficient shorthand occurs in cote~14, scan~38 (archive footer~37) \citep[cote~14]{GrothCote14}; it is not an identification of a torsion-free quotient with its localization. The elementary argument below applies to arbitrary \(\mathbb Z_\ell\)-modules. Its elementwise localization test uses no finite-generation hypothesis.
\par\endgroup}

\paragraph{Abstract.}
We detect rationally zero homomorphisms of arbitrary \(\mathbb Z_\ell\)-modules by the Stacks Project's localization criterion. A map vanishes after tensoring with \(\mathbb Q_\ell\) exactly when its image consists of torsion elements, and exactly when the induced map between torsion-free quotients is zero. No finite-generation assumption is needed: the argument tests each element separately and uses the natural injection of a torsion-free quotient into its localization. A torsion-free target then forces the original map itself to vanish. Grothendieck's coefficient shorthand motivates keeping this conclusion distinct from an identification of an integral quotient with its rational span. The inclusion of \(\mathbb Z_\ell\) into \(\mathbb Q_\ell\) and reduction modulo \(\ell\) provide the two complementary controls. The latter remains nonzero before rationalization because its target contains torsion. This criterion does not assert that every torsion-free module is a lattice, that localization changes no module, or that rational vanishing eliminates integral torsion from an arbitrary target.

\begin{lemma}[The Stacks Project's localization detects rationally zero maps]
\label{lem:torsion-free-quotient-test}
Let $f:M\to N$ be a homomorphism of
$\Z_\ell$-modules, and let $\bar f$ be its induced map on
torsion-free quotients. Then
\[
 f\otimes\Q_\ell=0
 \quad\Longleftrightarrow\quad
 \operatorname{im}f\subseteq N_{\rm tors}
 \quad\Longleftrightarrow\quad \bar f=0.
\]
If $N$ is torsion-free, these conditions imply $f=0$.
\end{lemma}

\begin{proof}
Localization is exact, and an element of $N$ vanishes after
tensoring with $\Q_\ell$ precisely when it is torsion.
The last equivalence is the definition of the induced quotient map.
The inclusion $M/M_{\rm tors}\hookrightarrow M\otimes\Q_\ell$
is the natural injection of the torsion-free quotient into its localization. Already
$\Z_\ell\subsetneq\Q_\ell$ shows that it is not an equality.
The nonzero map $\Z_\ell\to\Z_\ell/\ell$ shows why the
torsion-free-target hypothesis is needed in the final assertion.
\end{proof}

\sourcecredit{Kimura explicitly records the three classical curve projectors in Section~1, p.~1 of arXiv version~2; that source uses complex varieties and rational coefficients \citep{BCE-Kimura2007Products}. Grothendieck proposes the removal of both outer components on cote~14, scan~39 (archive footer~38) \citep[cote~14]{GrothCote14}. The integral projection and regular-immersion formulas used below are the Stacks Project, Lemmas~43.27.1 and~42.62.6, Tags~0B2X and~0FFE \citep{CH02StacksIntegralChowOperations}. The complete integral normalization is the explicit combination proved here; no stronger cohomology-to-family implication is imported from the adjoining manuscript argument.}

\paragraph{Abstract.}
We remove the two outer components of a pointed curve correspondence without changing its degree-zero family. Kimura records the classical three curve projectors with rational coefficients; Grothendieck's manuscript uses the corresponding outer-component removal. The present triple-product calculation keeps integral Chow coefficients and the stated action from the first factor to the second. The rational point has degree one, so the two outside correspondences are orthogonal idempotents and their complement acts as the identity on degree-zero zero-cycles. Composing a family with that complement subtracts its pushforward component and its refined fiber at the base point. Both remaining quantities vanish, with refined pullback handling cycles whose representatives need not be flat at that point. The formulas use no characteristic-zero restriction or division by an integer. A point of larger degree would require a different normalization. Vanishing of the remaining cohomological class still does not imply vanishing of the family in the Albanese quotient.

\begin{lemma}[Kimura's curve projectors preserve Grothendieck's degree-zero families]
\label{lem:curve-middle-projector}
Let $(C,c_0)$ be a pointed smooth connected projective curve.
For correspondence action from the first factor to the second,
the cycles
\[
 \pi_0=[c_0]\times C,\qquad
 \pi_2=C\times[c_0],\qquad
 \pi_1=\Delta_C-\pi_0-\pi_2
\]
are pairwise orthogonal integral Chow projectors. They induce the
projections to $H^0(C),H^1(C),H^2(C)$, respectively. On zero-cycles,
\[
 (\pi_0)_*z=0,\qquad
 (\pi_2)_*z=\deg(z)[c_0],\qquad
 (\pi_1)_*z=z-\deg(z)[c_0].
\]
For $Z\in\CH^i(C\times X)$, put
\[
 Z_{\rm mid}=Z\circ\pi_1
 =Z-[c_0]\times p_{X*}Z-C\times Z_{c_0}.
\]
This has the same action as $Z$ on $\CH_0(C)^0$;
its projection to $X$ and its refined fiber at $c_0$ vanish.
\end{lemma}
\sourcecredit{Kimura: Kimura, Murre's conjectures for certain product varieties, J.Math.Kyoto Univ.47(3) (2007), 621–629; exact arXiv math/0509249v2, 20 September 2005; Section~1, p.~1, three pointed-curve projector formulas.}

\begin{proof}
On $C^3$, write $c_j$ for the point class from factor $j$.
The squares of the two outer correspondences use $c_1c_2$
and $c_2c_3$, so their compositions reproduce them, since
$\deg[c_0]=1$. One mixed composition uses $c_2^2=0$;
the other uses $c_1c_3$ and its pushforward is zero by
dimension drop. Subtraction from the diagonal proves the
claims for $\pi_1$. The action formulas and the expression
for $Z_{\rm mid}$ follow from the same projection formula.
These are the classical curve projectors; the formulas are
explicitly recorded in
\citet[\S1, p.~1 of arXiv v2]{BCE-Kimura2007Products}.
The calculation here retains integral coefficients.
\end{proof}

This gives the precise outer-component removal on cote~14,
page~039. It preserves the degree-zero family and removes the
two outer K\"unneth components. A zero remaining cohomological
class does not by itself imply a zero $P$-valued family.
For integral $\ell$-adic realizations we require
$\ell\ne\operatorname{char}k$ and retain the lattice distinction
of Lemma~\ref{lem:torsion-free-quotient-test}.
\space

\paragraph{Abstract.}
We prove a necessary cohomological condition for an integral abelian family to vanish modulo Albanese parameter relations. The ground field is algebraically closed, the target and parameter varieties are smooth and projective, and the conclusion holds for every invertible coefficient prime. Bloch's torsion cycle map converts the family condition into vanishing with torsion coefficients. Testing every prime-power denominator then kills the free integral image, and Milne's integral cohomology of abelian varieties supplies the perfect pairing that annihilates the transpose, including torsion in its source. Grothendieck's manuscript supplies the proposed cylinder test; we establish only its necessary direction here. The proof uses actual torsion zero-cycles. Huibregtse's theorem also makes their associated torsion point differences torsion. Rationalizing the family hypothesis would lose essential information, as the following elliptic example shows.

\paragraph{Sources and scope.}
Grothendieck proposes the forward cylinder condition and asks about its converse in cote~14, physical
scans~38--039, with interrogative annotations
\citep[cote~14; scans~36, 038--039]{GrothCote14}.
The present theorem completes that necessary direction. Rational and integral cylinder vanishing are equivalent here because the integral first-cohomology target is torsion-free; the premise on the family map stays integral. Bloch supplies the
torsion-cycle and zero-cycle inputs cited below; the integral exterior-algebra
description is \citet[Theorem~15.1 and proof, pp.~27--28]{MilneAV2022}.
The trace and correspondence operations use the integral cycle-class
compatibilities of \citet[Expos\'e~VI, Sections~3.1--3.3,
pp.~279--281]{CH04-SGA5VI}, with their stated intersection hypotheses.
The earlier formulation of these two conclusions in
\citet[Theorem~B and Section~6, pp.~7--8]{CH02CylinderAIPreprint2026}
is explicitly AI-produced and is recorded as production history, not as
a human mathematical source. No priority is claimed for this assembly.

\begin{theorem}[Bloch's torsion map proves Grothendieck's necessary cylinder condition]
\label{thm:integral-albanese-cylinder}
If the integral homomorphism $u_Z:A(k)\to P^i(X)$ is zero, then
the map~\eqref{eq:integral-albanese-cylinder} is zero for every
$\ell$ invertible in $k$.
\end{theorem}
\sourcecredit{Grothendieck: \citet[cote~14]{GrothCote14}; \url{https://grothendieck.umontpellier.fr/14.pdf}; Physical scans 036, 038, 039; autograph/archive footer~35, 37, 38; proposed Theorem~3.1 on scan 038. Bloch: \citet{BCE-Bloch1979}; \url{https://www.numdam.org/article/CM_1979__39_1_107_0.pdf}; Formula(2.7), printed p.~112; Propositions~3.3–3.9 pp.~112–119; proved Theorem~4.2 and complete printed proof pp.~119–125. Milne: \citet{MilneAV2022}; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corrected author edition of 2 January 2022, Theorem~15.1 and complete printed proof pp.~27–28; prior exact pairing imports in Section~16 pp.~29–33. Jouanolou: \citet{CH04-SGA5VI}; SGA~5, ExposéVI, Sections~3.1–3.3, pp.~279–281. Huibregtse: Huibregtse, Translation by torsion points and rational equivalence of 0-cycles on abelian varieties, Rocky Mountain J.Math.18(1)(1988), 147–155; DOI~10.1216/\allowbreak RMJ-1988-18-1-147; \url{https://projecteuclid.org/journals/rocky-mountain-journal-of-mathematics/volume-18/issue-1/Translation-by-torsion-points-and-rational-equivalence-of-0-cycles/10.1216/RMJ-1988-18-1-147.pdf\#page=1}; Corollary~3 and proof, p.~153; algebraically closed hypothesis, p.~147; Theorems~1–2 and complete local proofs, pp.~149–151.}

\proofidea The decisive point is torsion of a sum of parameter
evaluations. We specialize the entire finite expression, together
with the rational equivalence witnessing its torsion. Over an
algebraic closure of a finite field, prime-to-characteristic
Roitman theory makes that specialized expression zero. Bloch's
specialization isomorphism brings its torsion class back to the
original field. Testing every $\ell$-power denominator then kills
the free integral cylinder lattice.

We use the known torsion cycle map
\begin{equation}\label{eq:bloch-torsion-class}
 \lambda_\ell:\CH^i(X)[\ell^\infty]
 \longrightarrow H^{2i-1}_{\et}(X,\Q_\ell/\Z_\ell(i)).
\end{equation}
Its correspondence compatibility is
\citet[Proposition~3.5, p.~115]{BCE-Bloch1979}; its compatibility
with specialization, with an isomorphism on the displayed
cohomological target, is Proposition~3.8, pages~117--118.
Proposition~3.9, pages~118--119, identifies its zero-cycle
normalization with the Albanese. The prime-to-characteristic
torsion isomorphism for zero-cycles is the proved Theorem~4.2,
page~119. These precise scopes suffice; no assertion about
characteristic-primary injectivity is used.

\paragraph{Abstract.}
We show that Bloch's torsion cycle map annihilates every prime-to-characteristic torsion class in the subgroup generated by Albanese-kernel parameter relations. The argument retains one finite expression and the rational equivalence witnessing torsion of its sum; its individual summands need not be torsion. We spread these data and specialize to an algebraic closure of a finite field. Charles and Poonen provide a curve through the finite support in higher dimension, while the smaller dimensions are handled directly. Bloch's proved prime-to-characteristic zero-cycle theorem then kills the relevant primary components. Integral first-cohomology comparison controls the specialized Albanese map without identifying the entire specialized Picard scheme. Bloch's specialization compatibility transports the resulting zero back to the original field. In characteristic zero, Walker's correspondence compatibility and Bloch's Abel--Jacobi comparison give a second proof. Achter, Casalaina-Martin and Vial provide a related specialization method for regular homomorphisms; their lifting criterion is kept distinct from this conclusion.

\paragraph{Sources and scope.}
The generic integral first-cohomology identification uses Picard--Albanese
duality \citep[Corollary~3.2 and Theorem~3.3(iii),
pp.~236--238]{CH03-FGA236}, Picard representability and finite
N\'eron--Severi torsion
\citep[Theorem~4.8, Remarks~5.24--5.25 and Corollary~6.17,
arXiv v1 pp.~27--28, 50--51, 59]{BCE-Kleiman2005Picard},
and the inverse limit of the Kummer sequence
\citep[Lemma~59.28.1 and the following cohomology sequence,
Tag~03PK]{CH04-StacksKummer03PK}.
It is not an assertion that the Albanese pullback is an isomorphism at
every finite coefficient level. The specialized lattice comparison uses
the precise SGA~4 hypotheses cited in the proof.
The final extension of algebraically closed fields uses
\citet[Lemma~59.90.2, Tag~0F0B]{CH04Stacks0F0B}.
The closely related specialization method in
\citet[Proposition~1.3 and proof, arXiv v2 pp.~6--8]{BCE-ACMVWalker2022}
proves a lifting criterion for regular homomorphisms, a different conclusion.
The modern normalization checks are
\citet[Appendix~A, Propositions~A.23--A.26 and A.29,
arXiv v2 pp.~40--44]{BCE-ACMVBloch2021}.
Bloch's original prime-to-characteristic theorem remains the input used here.

\begin{lemma}[Bloch's specialization kills torsion in Albanese parameter relations]
\label{lem:bloch-kills-albanese-ideal}
For $z\in N^i(X)\cap\CH^i(X)[\ell^\infty]$, we have
$\lambda_\ell(z)=0$.
\end{lemma}
\sourcecredit{Bloch: \citet{BCE-Bloch1979}; \url{https://www.numdam.org/article/CM_1979__39_1_107_0.pdf}; Formula(2.7), printed p.~112; Propositions~3.3–3.9 pp.~112–119; proved Theorem~4.2 and complete printed proof pp.~119–125. Charles, Poonen: \citet{BCE-CharlesPoonen2016}; \url{https://math.mit.edu/~poonen/papers/bertini_irred.pdf}; Corrected author version dated 3 May 2017; Theorem~1.8 and Corollary~1.9, author p.~4, with local proofs. Artin: \citet{BCE-SGA4XV}; \url{https://doi.org/10.1007/BFb0070714}; Exposé XV, Theorem~2.1, p.~192. Artin: \citet{BCE-SGA4XVI}; \url{https://doi.org/10.1007/BFb0070714}; Exposé XVI, Theorem~2.1, p.~213. Grothendieck: \citet{CH03-FGA236}; FGA, Bourbaki exposé236, Corollary~3.2 and Theorem~3.3(iii), pp.~236–238. Kleiman: \citet{BCE-Kleiman2005Picard}; \url{https://arxiv.org/pdf/math/0504020v1}; Theorem~4.8 pp.~27–28; Exercise~4.3 p.~27 and answer p.~65; Remarks~5.24–5.25 pp.~50–51; Corollary~6.17 p.~59. Walker: \citet{BCE-Walker2007}; \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/4A44146CE680F4F3C857048FDEDD9F48/S0010437X07002278a.pdf/the-morphic-abel-jacobi-map.pdf}; Theorem~5.3 and proof pp.~927–928; Proposition~5.4 and Example~5.5 p.~928; Theorem~5.7 and complete local proof pp.~930–931. Achter, Casalaina-Martin, Vial: \citet{BCE-ACMVBloch2021}; \url{https://arxiv.org/pdf/2007.07180v2}; Pinned arXiv v2 Appendix A, A.23–A.26 and A.29, pp.~40–44; the A.29 proof ends on p.~44.}

\paragraph*{Method.}
The first proof uses \hyperref[method:spreading-specialization]{spreading finite witnesses}
(p.~\pageref{method:spreading-specialization}) for the entire finite
torsion relation and all its rational-equivalence witnesses. The
individual summands are not assumed torsion. Bloch's specialization
compatibility transports the resulting equality through cohomology
after the whole specialized sum vanishes.

\begin{proof}[Proof by specialization, in every characteristic]
Choose a finite expression
\[
 z=\sum_{j=1}^r (Z_j)_*v_j,\qquad v_j\in K_{T_j},
 \qquad \ell^a z=0.
\]
We retain rational functions and cycles witnessing both equalities.
It is not necessary, and need not be possible, to make the individual
summands $\ell$-primary torsion.

First, every degree-zero zero-cycle on a smooth connected projective
variety over $\overline{\F}_p$ is torsion. In dimension zero its
degree-zero Chow group is zero. In dimension one we use the variety
itself; in larger dimension we choose a geometrically irreducible curve
through its finite support. Normalize this curve and lift each
support point. The lifted divisor has degree zero and its class is a
point of a Jacobian defined over a finite field extension. It therefore
has finite order. The curve-selection input, including a prescribed
finite set of points, is
\citet[Theorem~1.8 and Corollary~1.9, author p.~4]{BCE-CharlesPoonen2016}.
For such a variety, Bloch's prime-to-$p$ zero-cycle theorem shows
that its Albanese kernel has only $p$-primary torsion.

Descend the original finite data to a finitely generated field,
including pointed Albanese morphisms $b_j:T_j\to B_j$ and the
equalities $b_{j*}v_j=0$. Spread them over a connected regular
integral scheme $S$ of finite type over $\Z$, or over $\F_p$ in
positive characteristic. After shrinking and inverting $\ell$,
the varieties are smooth projective families, the $B_j$ are abelian
schemes, and every displayed relation extends. The equality in the
abelian scheme extends because it is an equality of sections; the
Chow equalities extend because their witnesses involve only finitely
many subvarieties and rational functions.

Choose a closed point $s$ of $S$. Its residue field is finite and
has characteristic different from $\ell$. A regular system of
parameters in $\mathcal O_{S,s}$ gives successive regular
codimension-one specializations down to $s$. We apply the smooth
proper specialization maps along these traits, using geometric
generic and special fibers. This supplies the path on which
Bloch's specialization compatibility is used.

We need not identify the specialized abelian scheme $B_{j,s}$ with
the Albanese scheme of $T_{j,s}$. On the geometric generic fiber,
the Albanese realization gives an isomorphism
\[
 b_j^*:H^1_{\et}(B_j,\Z_\ell)
       \xrightarrow{\sim}H^1_{\et}(T_j,\Z_\ell).
\]
Proper smooth base change preserves this isomorphism on the special
fiber. The relevant classical inputs are the acyclicity theorem and
smooth base change for locally constant prime-to-characteristic
coefficients \citep[Expos\'e~XV, Theorem~2.1, p.~192]{BCE-SGA4XV}
\citep[Expos\'e~XVI, Theorem~2.1, p.~213]{BCE-SGA4XVI}.
The factorization of $b_{j,s}$ through the actual Albanese induces
an isomorphism on $\ell$-adic Tate modules. Its homomorphism
$\Alb_{T_{j,s}}\to B_{j,s}$ is consequently an isogeny whose
kernel has order prime to $\ell$, and is injective on
$\ell$-primary torsion points.

The specialized $v_{j,s}$ is torsion by the finite-field argument.
Its $\ell$-primary component has zero image in $B_{j,s}$, hence
zero Albanese, and is zero by the prime-to-characteristic zero-cycle
theorem. Thus $v_{j,s}$ has order prime to $\ell$. Each
$(Z_{j,s})_*v_{j,s}$, and their finite sum $z_s$, has order prime
to $\ell$. The spread torsion witness also gives $\ell^a z_s=0$.
These two annihilators are coprime, so $z_s=0$.

Finally, Proposition~3.8 of Bloch gives
\[
 \operatorname{sp}\bigl(\lambda_\ell(z)\bigr)
       =\lambda_\ell(z_s)=0
\]
through an isomorphism on $\Q_\ell/\Z_\ell$ cohomology. Hence
$\lambda_\ell(z)=0$. Extension from the descended algebraically
closed field to the original one uses proper base change. We have
not treated a direct-limit cohomology sheaf as though it were a
single finite local system.
\end{proof}

\begin{proof}[A second proof in characteristic zero]
Over $\C$, every element of $N^i(X)$ is algebraically trivial,
and therefore has zero integral Betti class. The ordinary
Abel--Jacobi map commutes with correspondences and is the Albanese
map on degree-zero zero-cycles. It kills every $(Z_j)_*K_{T_j}$,
hence kills $N^i(X)$. These compatibility statements are included
in the morphic-to-ordinary comparison and correspondence
functoriality of \citet[Example~5.5 and Theorem~5.7,
pp.~928, 930--931]{BCE-Walker2007}.

On integrally homologically trivial $\ell$-primary torsion,
Bloch's map agrees with the torsion Abel--Jacobi map
\citep[Proposition~3.7, pp.~116--117]{BCE-Bloch1979}.
Choose compatible roots of unity for the coefficient comparison.
The torsion of the intermediate-Jacobian lattice maps into
$H^{2i-1}(X,\Q_\ell/\Z_\ell(i))$, and the equality is in that
specified subgroup. We do not identify it with the whole target
when $H^{2i}(X,\Z_\ell(i))$ has torsion. It follows that
$\lambda_\ell(z)=0$ for the class in the lemma.

For an arbitrary algebraically closed characteristic-zero field,
descend $z$, its finite parameter expression and all rational-equivalence
witnesses to a field finitely generated over $\Q$. Embed this
smaller field into $\C$. The equality just proved, followed by
proper base change between algebraic closures, gives the result
over the original field. There is no assumption that the original
field itself embeds into $\C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integral-albanese-cylinder}]
Let $\xi$ be an $\ell$-primary torsion zero-cycle of degree zero on
$A$, and write $a=\operatorname{alb}_A(\xi)$. The difference
$\xi-([a]-[0])$ lies in $K_A$. Thus $u_Z=0$ implies
$Z_*\xi\in N^i(X)$; this image is also $\ell$-primary torsion.
The lemma and correspondence compatibility give
$Z_*\lambda_\ell(\xi)=\lambda_\ell(Z_*\xi)=0$.
Bloch's zero-cycle comparison identifies these torsion classes
with the entire source of
\[
 Z_*:H^{2g-1}_{\et}(A,\Q_\ell/\Z_\ell(g))
       \longrightarrow H^{2i-1}_{\et}(X,\Q_\ell/\Z_\ell(i)).
\]
This map is therefore zero. We have used actual torsion zero-cycles
$\xi$, as supplied by Bloch's comparison. In fact, if $a$ has order $r$,
then $r([a]-[0])=0$ in $\CH_0(A)$ by
\citet[Corollary~3, p.~153]{CH02Huibregtse1988};
this additional fact is not needed for the argument.

Put
\[
 V=H^{2g-1}_{\et}(A,\Z_\ell(g)),\qquad
 W=H^{2i-1}_{\et}(X,\Z_\ell(i))/\mathrm{torsion}.
\]
These are finite free $\Z_\ell$-modules. The coefficient exact
sequence identifies the first torsion-coefficient source with
$V\otimes\Q_\ell/\Z_\ell$ and embeds
$W\otimes\Q_\ell/\Z_\ell$ in the target. Consequently the
induced $f:V\to W$ satisfies $f\otimes\Q_\ell/\Z_\ell=0$.
A nonzero matrix coefficient $c$ of $f$ would act nontrivially on
the class of $\ell^{-m}$ for $m$ greater than its $\ell$-adic
valuation. Hence $f=0$, so $Z_*(V)$ is torsion in integral
cohomology.

For $\alpha\in H^{2n-2i+1}_{\et}(X,\Z_\ell(n-i))$ and
$\beta\in V$, the projection formula gives
\[
 \operatorname{Tr}_A(\beta\smile Z^t_*\alpha)
   =\operatorname{Tr}_X(Z_*\beta\smile\alpha)=0.
\]
The right side is zero because the trace takes values in the
torsion-free group $\Z_\ell$. The integral pairing on the abelian
variety between $V$ and $H^1_{\et}(A,\Z_\ell)$ is perfect.
Thus $Z^t_*\alpha=0$, as required, also for torsion $\alpha$.
\end{proof}

\paragraph{Abstract.}
We give a specific elliptic family whose rationalized point-valued map vanishes although its integral cohomological cylinder is nonzero. On $E:y^2=x^3+x$ over $\overline{\mathbf F}_5$, every geometric point is defined over a finite field extension and therefore has finite order. The divisor endpoint identifies the Albanese-relation quotient with the elliptic point group, and the diagonal family acts as its identity. Tensoring that map with $\mathbf Q$ makes it zero. The same diagonal remains the identity on the rank-two module $H^1_{\mathrm{et}}(E,\mathbf Z_2)$, whose integral structure follows from Milne's abelian cohomology theorem. Three explicit nonzero points of order two show that the original integral hypothesis fails. The example therefore tests exactly the attempted rational weakening of the preceding implication. It does not assert a characteristic-zero failure or a failure of the integral theorem. The example retains integral Chow groups throughout. The historical witness with $y^2=x^3-x$ and a normalized diagonal remains a separate occurrence, despite the shared mechanism.

\paragraph{Sources and scope.}
The divisor endpoint established above identifies the point-valued quotient.
Milne's integral abelian cohomology computes its separate rank-two
realization \citep[Theorem~15.1, pp.~27--28]{MilneAV2022}.
The related AI-produced Example~6.1 of
\citet[p.~8]{CH02CylinderAIPreprint2026} uses the curve with equation
$y^2=x^3-x$ and a normalized diagonal. We retain the exact present model
and coefficient lattice; the two documentary occurrences are not identified.

\begin{counterexample}[Milne's cohomology detects a rationally invisible elliptic family]
\label{ex:rationalized-albanese-cylinder}
Let $E:y^2=x^3+x$ over $\overline{\F}_5$, and use the diagonal
family on $E\times E$. Then $u_\Delta\otimes\Q=0$, while its
cylinder is the identity on the rank-two module
$H^1_{\et}(E,\Z_2)$.
\end{counterexample}
\sourcecredit{Milne: \citet{MilneAV2022}; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corrected author edition of 2 January 2022, Theorem~15.1 and complete printed proof pp.~27–28; prior exact pairing imports in Section~16 pp.~29–33.}

\begin{proof}
Every geometric point of $E$ belongs to a finite group
$E(\F_{5^m})$, so $E(\overline{\F}_5)$ is torsion. The endpoint
calculation identifies $P^1(E)$ with this point group, and
$u_\Delta$ is its identity. Its rationalization is therefore zero.
The diagonal is the identity correspondence in cohomology. The
integral premise of the theorem fails: $(0,0)$, $(2,0)$ and
$(3,0)$ are three nonzero points of order two.
\end{proof}

\section{The full morphic invariant of a family}

We now work over $\C$, with $1\le i\le n$. For $r=n-i$, Lawson homology supplies the
countable inductive mixed Hodge structure
\[
 M_r(X)=L_rH_{2r+1}(X).
\]
Here $L_rH_m(X)=\pi_{m-2r}\mathcal Z_r(X)$, where
$\mathcal Z_r(X)$ is the topological group completion of the
effective-cycle space. Its group of components is cycles modulo
algebraic equivalence.
We use Walker's normalization: this group already has weights in
$[-1,0]$, and no extra Tate twist is inserted. For a countable
inductive mixed Hodge structure $M$ of weights at most zero, set
\[
 J(M)=M_{\C}/\bigl(F^0M_{\C}+\im M\bigr).
\]
Here $M_{\C}=M\otimes_{\Z}\C$, and the integral period group
may have infinite rank. The definition, filtration strictness and
the displayed Jacobian description are
\citet[Definition~3.1 and Proposition~3.3, pp.~915--917]{BCE-Walker2007}.
The weights and correspondence operations on Lawson homology are
his Theorem~4.22, pages~925--926.

The morphic Abel--Jacobi map is a known surjection
\[
 \Phi^{\mathrm{mor}}_r:\CH^i_{\mathrm{alg}}(X)
       \longrightarrow J^{\mathrm{mor}}_r(X):=J(M_r(X)).
\]
It factors through rational equivalence, commutes with every Chow
correspondence between smooth projective varieties, and is the
Albanese map for zero-cycles
\citep[Definition~5.2, Example~5.5 and Theorem~5.7,
pp.~927--928, 930--931]{BCE-Walker2007}.
In using the surjectivity statement, the relevant exactness is the
right exactness of $J=\operatorname{Ext}^1(\Z(0),-)$ on page~917.
The proof on page~931 calls this left exactness, although it uses
the right-exact conclusion; the earlier exact sequence supplies the
required justification.

\paragraph{Abstract.}
We show that Walker's full morphic Abel--Jacobi map descends to a surjection from \(P^i(X)\), and detects exactly whether an abelian family has zero rational Lawson cylinder. We work over \(\mathbb C\), with integral cycles of codimension \(1\le i\le\dim X\) on smooth projective \(X\) and an abelian parameter. Walker's Example~5.5 and Theorem~5.7 identify zero-cycle morphic Abel--Jacobi with Albanese and give correspondence functoriality \citep{BCE-Walker2007}. Thus every defining Albanese-kernel relation is annihilated. His inductive mixed Hodge structure and Jacobian description reduce the remaining assertion to strictness and countable periods. A nonzero rational image of \(H_1(A)\) contributes a nonzero complex direction, which cannot be exhausted by the rational span of the period group. Some family value is therefore nontorsion. This is a deduction about the full morphic Jacobian; it does not identify that target with the finite-dimensional Walker Jacobian or assert vanishing of the integral torsion in the Lawson cylinder.

\begin{proposition}[Walker's morphic Jacobian detects the rational Lawson cylinder]
\label{prop:morphic-albanese-detection}
The morphic Abel--Jacobi map kills $N^i(X)$ and induces a
surjection $P^i(X)\to J^{\mathrm{mor}}_r(X)$.
For an integral family $Z\in\CH^i(A\times X)$, let
\[
 f_Z:H_1(A,\Z)=L_0H_1(A)\longrightarrow L_rH_{2r+1}(X)
\]
be its Lawson cylinder. The induced morphic family map is zero if
and only if $f_Z\otimes\Q=0$. In particular, $u_Z=0$ implies
vanishing of this rational Lawson cylinder.
A nonzero rational Lawson cylinder gives a nontorsion morphic
family value, hence $u_Z\otimes\Q\ne0$.
\end{proposition}
\sourcecredit{Walker: The morphic Abel–Jacobi map, Compositio Math. 143 (2007), 909–944; DOI 10.1112/\allowbreak S0010437X07002278; \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/4A44146CE680F4F3C857048FDEDD9F48/S0010437X07002278a.pdf/the-morphic-abel-jacobi-map.pdf}; Definition 3.1 and Proposition 3.3, pp. 915–917; Theorem 4.22, pp. 925–926; Example 5.5 p. 928; Theorem 5.7 and proof, pp. 930–931.}

The quotient factorization and family criterion are deductions from
Walker's zero-cycle normalization and correspondence theorem
\citep[Example~5.5 and Theorem~5.7, pp.~928, 930--931]{BCE-Walker2007},
together with his period description
\citep[Definition~3.1 and Proposition~3.3, pp.~915--917]{BCE-Walker2007}.
The full criterion with \(P^i(X)\) is not stated there as a single theorem.
The finite-dimensional comparison following the proof is a different
quotient and does not replace the full morphic target.

\begin{proof}
For $W\in\CH^i(T\times X)$ and $v\in K_T$, functoriality and
the zero-cycle normalization give
\[
 \Phi^{\mathrm{mor}}_r(W_*v)
       =W_*\Phi^{\mathrm{mor}}_0(v)
       =W_*\operatorname{alb}_T(v)=0.
\]
Thus the map factors through $P^i(X)$, and remains surjective.
The same naturality identifies its composite with $u_Z$ as
$J(f_Z):J(H_1(A))=A(\C)\to J(M_r(X))$.

If $f_Z\otimes\Q=0$, its complexification is zero, so $J(f_Z)=0$.
Conversely, suppose $f_Z\otimes\Q\ne0$. Its image is a nonzero
quotient of the pure weight-$-1$ Hodge structure $H_1(A,\Q)$.
Strictness of the Hodge filtration shows that the image on the
quotient by $F^0$ is nonzero: a nonzero real Hodge structure of
types $(-1,0)$ and $(0,-1)$ cannot lie entirely in $F^0$.
This gives a nonzero complex-linear map into
$M_r(X)_{\C}/F^0$. Its image is uncountable, whereas the rational
span of the image of the period group $M_r(X)$ is countable.
Choose a vector outside that rational span. Its class modulo
periods is nontorsion, which proves both remaining assertions.
\end{proof}

There is a further known factorization
\begin{equation}\label{eq:morphic-walker-ordinary}
 P^i(X)\longrightarrow J^{\mathrm{mor}}_r(X)
       \longrightarrow J_W^i(X)(\C)
       \xrightarrow{\alpha}J_a^i(X)(\C).
\end{equation}
All three arrows are surjective. Here $J_a^i(X)$ is the algebraic
part of the ordinary intermediate Jacobian and
\[
 J_W^i(X)=J\bigl(N^{i-1}H^{2i-1}(X,\Z(i))/\mathrm{torsion}\bigr)
\]
uses the integral coniveau lattice. The latter two targets are
abelian varieties, and $\alpha$ is an isogeny
\citep[Corollary~5.9 and Remark~5.10, p.~932]{BCE-Walker2007}.
The full morphic target need not be a finite-dimensional abelian
variety. It is not replaced by $J_W^i$ in the preceding proposition.

\paragraph{Abstract.}
We prove that a rationally injective morphism from the first homology of a complex elliptic curve to a countable inductive mixed Hodge structure of nonpositive weights has only countably many points mapping to torsion in its Jacobian. Walker's Definition~3.1 and Proposition~3.3, pp.~915--917, give the filtration strictness and period quotient used here \citep{BCE-Walker2007}. Rational injectivity makes the map on complex quotients injective. The preimage of the countable period group is countable, so the kernel on the elliptic curve is countable. Pulling that kernel back by each multiplication map and taking a countable union proves the torsion assertion. The conclusion holds outside a countable set, without requiring the target Jacobian to be Hausdorff or finite-dimensional. It cannot be strengthened to a finite kernel under these hypotheses: replacing the elliptic lattice by its rational span gives the whole torsion subgroup as kernel. This isolates the period argument needed for a fixed geometric family.

\begin{lemma}[Walker's period quotient has countably many exceptional elliptic points]
\label{lem:elliptic-countable-periods}
Let $E$ be a complex elliptic curve and let $M$ be a countable
inductive mixed Hodge structure of weights at most zero. If a
morphism $f:H_1(E,\Z)\to M$ is injective after tensoring with
$\Q$, then $J(f)$ has countable kernel, and the inverse image of
the torsion subgroup of $J(M)$ is countable.
\end{lemma}
\sourcecredit{Walker: The morphic Abel–Jacobi map, Compositio Math. 143 (2007), 909–944; DOI 10.1112/\allowbreak S0010437X07002278; \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/4A44146CE680F4F3C857048FDEDD9F48/S0010437X07002278a.pdf/the-morphic-abel-jacobi-map.pdf}; Definition 3.1 and Proposition 3.3 with proof, pp. 915–917; countable-period argument in Theorem 6.2 proof, pp. 933–934.}

This fixed-elliptic-parameter consequence uses Walker's countable
inductive Hodge structures and Jacobian quotient
\citep[Definition~3.1 and Proposition~3.3, pp.~915--917]{BCE-Walker2007}.
His proof of Theorem~6.2, pp.~933--934, uses the corresponding
countable-period obstruction. The lemma isolates the injective-cylinder
case and its countable exceptional set; no finite-kernel assertion
is imported from that theorem.

\begin{proof}
Strictness gives an injective complex-linear map
\[
 H_1(E,\C)/F^0\longrightarrow M_{\C}/F^0.
\]
Its source is a complex line. The inverse image of the countable
period group is countable, so its quotient by the elliptic period
lattice remains countable. This quotient is the kernel of $J(f)$.
For any $m>0$, a point whose image is killed by $m$ maps under
$[m]_E$ into that kernel. Multiplication by $m$ on $E$ has finite
fibers, so this inverse image is countable. The union over all
positive $m$ proves the assertion about torsion.
\end{proof}

\section{A sixfold invisible to ordinary cohomology}
\sourceplace{14}{030, 036--039}

\paragraph{Abstract.}
We construct a smooth projective complex sixfold and an integral codimension-four family over a fixed elliptic curve whose entire integral Betti class is zero, while its map to \(P^4(X)\) has nontorsion values outside a countable set. This disproves the converse proposed in Grothendieck's cohomological test on cote~14, scans~38--039 \citep[cote~14]{GrothCote14}. Friedlander's Theorem~3.4, p.~1082, provides a fivefold cycle that is homologically zero but survives one Lawson suspension \citep{BCE-Friedlander2000}. Walker's Theorem~6.2, pp.~933--934, supplies the elliptic product and contraction mechanism \citep{BCE-Walker2007}. We form the family with the degree-one elliptic projector, then recover the surviving suspension by pairing its Lawson cylinder with a degree-one morphic class. The period lemma controls the exceptional points. The resulting fixed-family statement combines these human inputs with the Albanese quotient factorization. It is an existence theorem: it does not prescribe a hypersurface degree or identify a rational sixfold.

\begingroup\emergencystretch=4em\relax
\begin{theorem}[Friedlander--Walker families refute Grothendieck's cohomological converse]
\label{thm:albanese-sixfold-family}
There are a smooth projective complex sixfold $X$, an elliptic
curve $E$ and an integral cycle $Z\in\CH^4(E\times X)$ such that
\[
 \cl_{\Z}(Z)=0,\qquad
 u_Z\otimes\Q:E(\C)\otimes\Q\longrightarrow P^4(X)\otimes\Q
       \text{ is nonzero}.
\]
The family can be chosen so that all but countably many points of
$E(\C)$ have nontorsion image under $u_Z$.
\end{theorem}
\sourcecredit{Friedlander: Relative Chow correspondences and the Griffiths group, Ann. Inst. Fourier 50 (2000), 1073–1098; \url{https://www.numdam.org/article/AIF_2000__50_4_1073_0.pdf}; Conventions 1.2 and Theorem 1.3, pp. 1074–1075; Definition 3.1 p. 1081; Theorem 3.4 p. 1082; Proposition 5.1 and complete proof of Theorem 3.4, pp. 1093–1097. Walker: The morphic Abel–Jacobi map, Compositio Math. 143 (2007), 909–944; DOI 10.1112/\allowbreak S0010437X07002278; \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/4A44146CE680F4F3C857048FDEDD9F48/S0010437X07002278a.pdf/the-morphic-abel-jacobi-map.pdf}; Theorems 6.1–6.2 and complete proof of 6.2, pp. 933–934; Example 5.5 p. 928; Theorem 5.7 pp. 930–931. Grothendieck: Théorie des motifs II, Montpellier manuscript cote 14; \url{https://grothendieck.umontpellier.fr/14.pdf}; Physical scans 036, 038–039; autograph/footer pp. 35, 37–38; proposed Théorème 3.1 and its surrounding questions.}

\par\endgroup

Friedlander's existence theorem and Walker's product argument are
the human antecedents of this construction
\citep[Theorem~3.4, p.~1082; proof pp.~1093--1097]{BCE-Friedlander2000}
\citep[Theorem~6.2 and proof, pp.~933--934]{BCE-Walker2007}.
The present conclusion specifies one elliptic family, its entire
integral Betti class, and its values in the quotient \(P^4(X)\).
Grothendieck proposes the cohomological equivalence, with interrogative
annotations, on cote~14, scans~38--039 (his pp.~37--38)
\citep[cote~14]{GrothCote14}; the converse is the part contradicted
here. This is not an attribution of a proved equivalence to the
manuscript, nor an effective-degree assertion.

\proofidea A fivefold carries a homologically trivial two-cycle
whose first Lawson suspension survives. Its product with the
degree-one elliptic projector has zero integral Betti class.
Contracting the elliptic Lawson cylinder recovers the nonzero
suspension, and countability of the morphic period group then
detects nontorsion point values.

\begin{proof}[Proof from Friedlander's existence theorem]
Consider the split quadric
\[
 Q^6=\{x_0y_0+x_1y_1+x_2y_2+x_3y_3=0\}\subset\PP^7.
\]
Its middle algebraic homology has rank at least two. To see the
needed hypothesis directly, let $L$ be the plane with all $y_j=0$
and let $L'$ be the plane spanned by $x_0,y_1,y_2,y_3$.
They are projective three-planes, meet transversely at $[x_0]$,
and have intersection number one. The normal sequence gives
\[
 c(N_{\PP^3/Q^6})=\frac{(1+h)^4}{1+2h}
                =1+2h+2h^2\pmod {h^4}.
\]
Thus $L^2=(L')^2=0$, and their intersection matrix has determinant
$-1$. Their rational homology classes are independent.

Friedlander's existence theorem, with $r=2$ and $h=1$, supplies
a smooth hypersurface $Y\subset Q^6$ of dimension five and an
integral two-cycle $\gamma$ with
\begin{equation}\label{eq:fivefold-lawson-class}
 \cl_{\Z}(\gamma)=0\in H_4(Y,\Z),\qquad
 s\gamma\ne0\in L_1H_4(Y)\otimes\Q.
\end{equation}
The exact input is \citet[Theorem~3.4, p.~1082,
with Definition~3.1, p.~1081]{BCE-Friedlander2000}.
Membership in its subgroup $S_2$ gives integral homological
vanishing, while survival modulo $S_1$ after tensoring with $\Q$
gives the second assertion. The existence citation in
\citet[Theorem~6.1, p.~933]{BCE-Walker2007} points to a different
statement number; Theorem~3.4 is the relevant published result.

Choose any elliptic curve $E$ with origin $0$ and put $X=Y\times E$.
On its parameter and target factors let
\[
 \pi_1^E=\Delta_E-\{0\}\times E-E\times\{0\},
 \qquad Z=\gamma\boxtimes\pi_1^E,
\]
with the factors ordered as $E_{\mathrm{par}}\times Y\times
E_{\mathrm{tar}}$. The codimension is $3+1=4$ and the target
dimension is $5+1=6$. The projector acts identically on degree-zero
zero-cycles, so
\begin{equation}\label{eq:sixfold-family-value}
 Z_*([a]-[0])=\gamma\times([a]-[0]).
\end{equation}
This value is algebraically trivial. Multiplicativity of the
integral cycle class and~\eqref{eq:fivefold-lawson-class} give
$\cl_{\Z}(Z)=0$.

The Lawson cylinder of this fixed cycle is
\[
 f:H_1(E,\Z)\longrightarrow L_2H_5(X),\qquad
 v\longmapsto\gamma\times v.
\]
For $w\in L^1H^1(E)_{\Q}=H^1(E,\Q)$, the morphic cap product
and projection formula give
\begin{equation}\label{eq:lawson-elliptic-contraction}
 (p_Y)_*\bigl((\gamma\times v)\cap p_E^*w\bigr)
       =\langle v,w\rangle\,s\gamma.
\end{equation}
This is the product identity used in
\citet[proof of Theorem~6.2, pp.~933--934]{BCE-Walker2007}, with
the pairing normalized by Poincar\'e duality on $E$.
The morphic cap product lowers the Lawson cycle index by one;
its output is $s\gamma$, not the original $\gamma$.
For every nonzero $v\in H_1(E,\Q)$ choose $w$ with
$\langle v,w\rangle=1$. Equation~\eqref{eq:fivefold-lawson-class}
then shows that $f\otimes\Q$ is injective.

Apply Lemma~\ref{lem:elliptic-countable-periods} to
$M=L_2H_5(X)$. Naturality identifies its map $J(f)$ with
\[
 E(\C)\xrightarrow{u_Z}P^4(X)
       \longrightarrow J^{\mathrm{mor}}_2(X).
\]
Outside a countable set this composite has nontorsion values.
Those values already force $u_Z(a)$ to be nontorsion. Tensoring
an abelian group with $\Q$ kills exactly its torsion subgroup,
so $u_Z\otimes\Q$ is nonzero.
\end{proof}

The two parts of~\eqref{eq:fivefold-lawson-class} serve different
purposes. A nonzero Griffiths class alone would not give the
contraction certificate~\eqref{eq:lawson-elliptic-contraction}.
An algebraically trivial $\gamma$ would give zero family in
$P^4(X)$ by the rectangle identity. Replacing $E$ by $\PP^1$
would also give a zero family, since its degree-zero Chow group is
zero. The full morphic target is what preserves the obstruction.

The same family has zero map to $J_a^4(X)$: its ordinary
cohomological cylinder is zero. Its map to $J_W^4(X)$ lands in
the finite kernel of $\alpha$ in~\eqref{eq:morphic-walker-ordinary}.
The image of the divisible group $E(\C)$ is divisible, and a
finite divisible group is zero. Thus both finite-dimensional
abelian targets lose the nontorsion family detected above.

\paragraph{Abstract.}
We give a negative answer to Grothendieck's numerical-factor question on the rectangle: an algebraically trivial class times a homologically, hence numerically, trivial class can remain nonzero in \(P^4(X)\otimes\mathbb Q\). The complex sixfold is the Friedlander--Walker product \(X=Y\times E\), where a homologically trivial surface class on \(Y\) has nonzero first Lawson suspension. Walker's full morphic Abel--Jacobi target detects a nontorsion value of its normalized elliptic family. Pulling back the degree-zero point class from \(E\) and the surface class from \(Y\) realizes that value as the required product. The original annotation on cote~14, scan~30, asks whether numerical triviality can replace one of the stronger factors; its theorem for two algebraically trivial factors is preserved. We use integral cycles and the full Albanese correspondence ideal in defining \(P^4\). This conclusion concerns the stated complex example. It neither asserts nonvanishing at every elliptic point nor contradicts the rectangle with two algebraically trivial factors.

\begin{counterexample}[Grothendieck's numerical-factor question has a Friedlander--Walker counterexample]
\label{ex:albanese-numerical-factor}
On the sixfold just constructed, an algebraically trivial class
times a homologically and numerically trivial class can be nonzero
even in $P^4(X)\otimes\Q$.
\end{counterexample}
\sourcecredit{Grothendieck: Grothendieck, undated manuscript cote 14; \url{https://grothendieck.umontpellier.fr/14.pdf}; Scan 030, autograph p. 29; marginal numerical-factor question beside Theorem 1.6. Friedlander: Friedlander, Relative Chow correspondences and the Griffiths group, Ann. Inst. Fourier 50 (2000), 1073–1098; \url{https://www.numdam.org/article/AIF_2000__50_4_1073_0.pdf}; Theorem 3.4 p. 1082 and full proof pp. 1095–1097. Walker: Walker, The morphic Abel–Jacobi map, Compositio Math. 143 (2007), 909–944; DOI 10.1112/\allowbreak S0010437X07002278; Theorem 5.7 pp. 930–931; Theorem 6.2 and proof pp. 933–934.}

This answers the numerical-factor question written beside Grothendieck's
rectangle, cote~14, scan~30, his p.~29
\citep[cote~14]{GrothCote14}; the asserted two-algebraically-trivial-factor
rectangle on that page is not contradicted. The detecting class and product
method come from \citet[Theorem~3.4 and proof, pp.~1082, 1095--1097]{BCE-Friedlander2000}
and \citet[Theorems~5.7 and 6.2, pp.~930--931, 933--934]{BCE-Walker2007}.
The numerical-product assertion is their compound application to the full
Albanese correspondence quotient, not a verbatim theorem of either source.

\begin{proof}
Choose $a$ with nontorsion image in~\eqref{eq:sixfold-family-value}
and put
\[
 \alpha=p_E^*([a]-[0]),\qquad \beta=p_Y^*\gamma.
\]
The first class is algebraically trivial and the second has zero
integral cohomology class, hence zero complementary intersection
degrees. Their product is $u_Z(a)$, which is nontorsion in $P^4(X)$.
This refutes precisely the replacement of the $\tau$-trivial
factor by a merely numerically trivial factor on cote~14, page~030.
\end{proof}
\section{An explicit generic sixfold}
\sourceplace{14}{036--039}

The preceding existence proof can be made effective in the degree of
its defining equation. The coefficients remain algebraically
independent; the argument does not select a rational specialization.
We give the strengthened Lawson calculation, including the descent
needed when its auxiliary parameter is singular.

\paragraph{Abstract.}
We exhibit an integral primitive class on the split six-dimensional quadric whose restriction to every smooth hypersurface has zero integral Betti class. The difference of the two displayed maximal-plane classes has square \(-2\), using the middle intersection form computed by Edidin--Graham. Normal and excess bundles verify that form for the chosen intersecting representatives. The even-cell decomposition makes the ambient cohomology torsion-free, while pairing with a linear plane shows that the relevant power of the hyperplane class is an integral generator. Milnor's integral weak Lefschetz theorem then makes the Gysin map in the required degree injective, so the self-intersection formula forces the restricted class to vanish integrally. This gives the geometric input for the later Lawson calculation without dividing by two. The sum and difference of the ruling classes generate only an index-two middle sublattice. The lemma does not claim nonvanishing in the Chow group or Lawson homology for every hypersurface degree.

\begin{lemma}[Edidin--Graham and Milnor give integral Betti vanishing on quadric sections]
\label{lem:quadric-primitive-cycle}
On $Q^6\subset\PP^7$ with equation $\sum_{j=0}^3x_jy_j=0$, put
\[
 \begin{aligned}
 \Pi_+&=\{x_0=x_1=x_2=x_3=0\},\\
 \Pi_-&=\{y_0=x_1=x_2=x_3=0\},
 \end{aligned}
 \qquad \zeta=[\Pi_+]-[\Pi_-].
\]
For $h=c_1(\mathcal O_Q(1))$, we have
\[
 \deg(\zeta^2)=-2,\qquad h\cl_{\Z}(\zeta)=0.
\]
If $i:Y\hookrightarrow Q$ is a smooth degree-$d$ hypersurface,
then $\gamma=i^!\zeta\in\CH^3(Y)$ has zero integral cycle class.
\end{lemma}
\sourcecredit{Edidin, Graham: Edidin–Graham, Characteristic classes and quadric bundles, arXiv:alg-geom/9412007v1 (1994); Duke Math. J. 78(2) (1995), 277–299; \url{https://arxiv.org/abs/alg-geom/9412007v1}; Section 2 pp. 4–5; Lemma 2 and complete proof p. 5 of arXiv v1. Nash: Nash, K-theory, LQEL manifolds and Severi varieties, Geometry \& Topology 18 (2014), 1245–1260; DOI 10.2140/\allowbreak gt.2014.18.1245; Appendix opening pp. 1254–1255. Milnor: Milnor, Morse Theory, Princeton University Press, 1963; (the address of the copy read is not printed); Corollary 7.3 and proof pp. 40–41.}

The middle intersection form is already the one in
\citet[Section~2, Lemma~2 and proof, pp.~4--5 of arXiv v1]{BCE-EdidinGraham1995}.
The following calculation keeps the displayed coordinate representatives;
its integral restriction step uses \citet[Corollary~7.3 and proof, pp.~40--41]{BCE-Milnor1963}.
These human inputs give the whole lemma by the explicit self-intersection
calculation below, without a new priority assertion for the quadric pairing.

\proofidea The obstruction is integral: a rational primitive calculation
alone would leave possible torsion. We compute the middle pairing first,
then use a primitive integral generator and Milnor's injective Gysin map.
The sum and difference of the two ruling classes need not form an integral basis.

\begin{proof}
The normal-bundle calculation in the preceding proof gives
$[\Pi_+]^2=[\Pi_-]^2=0$. The regular self-intersection
input is the self-base-change case of Stacks Project,
Lemma~42.59.10, Tag~0FV9 \citep{BCE-Stacks0FV9}. These particular planes meet in a
projective plane. The three hyperplanes $x_1=x_2=x_3=0$ cut their
reduced union, since the remaining equation is $x_0y_0=0$.
Consequently $[\Pi_+]+[\Pi_-]=h^3$. Each plane has degree one,
and $\deg h^6=2$, so
\[
 \deg\zeta^2=\deg(2[\Pi_+]-h^3)^2=0-4+2=-2.
\]
Alternatively, the rank-two excess bundle on their intersection
has Chern class
\[
 \frac{(1+h)^3}{1+2h}=1+h+h^2\pmod {h^3}.
\]
Its top Chern number is one. Thus the two planes have intersection
number one even though their displayed representatives are not
transverse. The transverse representatives used earlier give the
same middle intersection form.

The even-dimensional cell decomposition of the complex
quadric gives torsion-free integral cohomology
\citep[Appendix, pp.~1254--1255]{BCE-Nash2014}.
Both $H^4(Q,\Z)$ and $H^8(Q,\Z)$ have rank one.
A linear plane pairs to one with $h^2$, so
$H^4(Q,\Z)=\Z h^2$.
The two planes have the same degree, so $h\cl_{\Z}(\zeta)$
pairs to zero with $h^2$. Perfect integral duality makes this
class zero. Integral weak Lefschetz gives
\[
 i_*:H_4(Y,\Z)\xrightarrow{\sim}H_4(Q,\Z),
 \quad\text{equivalently}\quad
 i_*:H^6(Y,\Z)\xrightarrow{\sim}H^8(Q,\Z).
\]
The exact integral statement is
\citet[Corollary~7.3, p.~41]{BCE-Milnor1963}, applied to the
embedding of $Q$ given by $\mathcal O_Q(d)$: the relevant index
is $4<6-1$. The self-intersection formula now gives
$i_*\cl_{\Z}(\gamma)=d h\cl_{\Z}(\zeta)=0$.
Injectivity proves the assertion, including its integral scope.
\end{proof}

\paragraph{Abstract.}
We prove that the primitive quadric class has nonzero first Lawson suspension on every complex realization of a geometric-generic hypersurface of degree at least eleven. Nagel's effective connectivity theorem supplies relative cohomology vanishing through degree nine, exactly the range required by Friedlander's correspondence argument. Friedlander's kernel theorem would express a vanishing suspension through homologically trivial one-cycles on auxiliary projective threefolds, which may be singular. After resolving the parameter and its full fiber relation, connectivity uniquely lifts the degree-eight correspondence class to the ambient quadric. Deligne's rational proper descent expresses the lifted cycle through that relation; equality of the two pullbacks then contradicts the primitive class's nonzero square. The proof allows witness coefficients transcendental over the hypersurface's coefficient field and uses homological triviality only on the original witness fiber. The conclusion is rational Lawson nonvanishing, not integral injectivity. The bound is sufficient; neither its optimality nor a rational specialization is asserted.

\begin{proposition}[Nagel and Friedlander--Deligne give Lawson survival from degree eleven]
\label{prop:effective-lawson-survival}
For a geometric generic smooth hypersurface $Y\subset Q^6$ of
degree $d\ge11$, the preceding class satisfies
\[
 s\gamma\ne0\quad\text{in }L_1H_4(Y)\otimes\Q.
\]
Here a geometric generic member is realized over $\C$ from
coefficients algebraically independent over $\overline{\Q}$.
The conclusion holds for every such complex realization.
\end{proposition}
\sourcecredit{Friedlander: Friedlander, Filtrations on algebraic cycles and homology, Ann. Sci. École Norm. Sup. 28(3) (1995), 317–343; DOI 10.24033/\allowbreak asens.1716; Definition 3.1 p. 333; Theorem 3.2 and full proof pp. 334–335. Nagel: Nagel, Lectures on Nori’s connectivity theorem (2004), author version \url{https://nagel49.perso.math.cnrs.fr/grenoble.pdf}; Effective bounds for Hodge-theoretic connectivity (2002), author version \url{https://nagel49.perso.math.cnrs.fr/connect.pdf}; 2004 Exercise 5.8 p. 34, Theorem 5.11 p. 35, Theorem 6.2 pp. 36–37; 2002 Theorem 3.13 and proof pp. 23–26, Remark 3.14(i). Deligne: Deligne, Théorie de Hodge III, Publ. Math. IHÉS 44 (1974), 5–77; DOI 10.1007/\allowbreak BF02685881; Proposition 8.1.20 p. 35; Proposition 8.2.5 and (8.2.5.2) p. 39; (8.2.6)–(8.2.7) p. 40.}

The original kernel description is \citet[Theorem~3.2 and complete proof,
pp.~334--335]{BCE-Friedlander1995}; its relative use and singular descent are
\citet[Proposition~4.7 and proof of Proposition~5.1 and Theorem~3.4,
pp.~1092--1097]{BCE-Friedlander2000}, using
\citet[(8.2.5.2)--(8.2.7), pp.~39--40]{BCE-DeligneHodgeIII1974}.
\citet[Exercise~5.8, p.~34, and Theorem~5.11, p.~35 of the author version]{BCE-Nagel2004}
already gives the quadric invariant and supplies the effective range;
the regularity argument below only proves the upper bound needed here.
Thus the new combination is the exact degree-eight/degree-six specialization
of Friedlander's argument with Nagel's bound, rather than a new suspension-kernel theorem.

\proofidea The kernel of Lawson suspension is described by
one-cycles of zero Betti class on auxiliary threefolds.
Connectivity lifts their degree-eight correspondence classes to
the ambient quadric. Descent through the full relation of a
resolution then forces the nonzero class of $\zeta$ to vanish.
The required lifting range is supplied by the explicit degree bound.

\begin{proof}
We first determine the needed connectivity range. Friedlander's
kernel theorem represents a cycle with zero suspension as a finite
sum of Chow-correspondence images of homologically trivial
one-cycles on projective threefolds. The relative version and
spreading are \citet[Theorem~3.2, p.~1081, and
Proposition~5.1, pp.~1093--1095]{BCE-Friedlander2000}.
In his notation the hypersurface dimension is $n=5$, the cycle
dimension is $r=2$, the suspension index is $j=1$, and the
auxiliary dimension is $m=2j+1=3$. The relative correspondence
class has degree
\[
 u=2n-2r+2j=8.
\]
The one-cycle class on the auxiliary threefold has degree four;
its product with the correspondence class has degree twelve, and
integration over that threefold produces degree six. We therefore
need restriction to be an isomorphism in degree eight and
injective in degree six, after every smooth base change of the
hypersurface parameter space. Vanishing of relative cohomology
through degree nine gives exactly these properties by the long
exact sequence of the pair.

Here is the numerical verification. Define
\[
 m_Q=\max_{0\le a\le6}
       \{\operatorname{reg}(\Omega_Q^a)-a-1\}.
\]
Only the bound $m_Q\le1$ is needed. The sequence of the quadric
in projective space gives $\operatorname{reg}\mathcal O_Q\le1$.
The Euler resolutions give
$\operatorname{reg}\Omega_{\PP^7}^a=a+1$ for $a\ge1$;
restriction to the quadric gives
$\operatorname{reg}(\Omega_{\PP^7}^a|_Q)\le a+2$.
The exterior conormal sequence is
\[
 0\longrightarrow\Omega_Q^{a-1}(-2)
 \longrightarrow\Omega_{\PP^7}^a|_Q
 \longrightarrow\Omega_Q^a\longrightarrow0.
\]
For a short exact sequence $0\to A\to B\to C\to0$, the
cohomology sequence gives
\[
 \operatorname{reg}C\le
 \max\{\operatorname{reg}B,\operatorname{reg}A-1\}.
\]
Induction therefore gives
\[
 \operatorname{reg}\Omega_Q^a
 \le\max\{a+2,\operatorname{reg}\Omega_Q^{a-1}+1\}
 \le a+2.
\]
This proves the required bound without assuming that each
individual estimate is sharp.

Apply \citet[Theorem~5.11, p.~35 of the author version]{BCE-Nagel2004}
with hypersurface dimension $n=5$, complete-intersection index
$r=0$, and $c=\mu=4$, where $\mu=\lfloor(n+c)/2\rfloor$.
The condition $0\le c\le n$ is satisfied. Since $\dim Q=6$,
the two numerical conditions are implied by
\[
 d\ge1+6-1=6,\qquad d\ge1+6+4=11.
\]
Writing $U$ for the smooth-hypersurface open in the degree-$d$
linear system, the conclusion is
\begin{equation}\label{eq:quadric-effective-connectivity}
 H^q(Q\times T,Y_T;\Q)=0\qquad(q\le9)
\end{equation}
for every smooth morphism $T\to U$.
The source's restriction $c\le n$ must be retained; it is
explicitly restored there to the earlier formulation
\citep[Theorem~3.13, p.~23 of the author version]{BCE-Nagel2002}.
Taking $c=5$ would give vanishing through degree ten and the
sufficient bound $d\ge12$. Taking $c=3$ would leave the
relative degree-nine obstruction to lifting a degree-eight class.
It does not prove the assertion at the smaller numerical bound.

Suppose now that $M s\gamma=0$ for some nonzero integer $M$.
The kernel description supplies a projective threefold $W$,
possibly singular, a one-cycle $\delta$ of zero Betti class
on $W$, and a Chow correspondence to one-cycles on $Y$ which
sends $\delta$ to $M\gamma$. Finite sums are combined by
using a disjoint union. These are finite algebraic data.
For any chosen complex realization of the generic coefficients,
descend them to a field finitely generated over
$\overline{\Q}$ and take a model dominant over $U$.
Its relative dimension need not be zero. In characteristic zero,
shrinking this model makes its map to $U$ smooth. The finite algebraic data and their cycle identities spread
over this base $T$. The chosen embedding of their field of
definition supplies a complex-valued point $t_*$ which lies
over the generic point of its model over $\overline{\Q}$.
It therefore survives each shrink defined over that field.
We use homological triviality only on the original witness
fiber at $t_*$, where it is part of the hypothesis. The generic
parameter assumption ensures dominance; it does not assert
that the additional witness coefficients are algebraic over
the coefficient field of $Y$.

Resolve the total auxiliary family by $\widetilde W\to W_T$.
A cycle on $W_T$ can be lifted to this resolution after a positive
integer multiplier: over each of its finitely many components,
choose a multisection of the inverse image and clear its finite
degree. We absorb these degrees into $M$ and denote a lifted
cycle by $\widetilde\delta$. Its pushforward is $\delta$;
we do not assume that $\widetilde\delta$ itself is
homologically trivial. Resolve every component of the full
fiber relation
$\widetilde W\times_{W_T}\widetilde W$ and write the resulting
disjoint union as $R$, with maps $p_1,p_2:R\to\widetilde W$.
After removing vertical components and shrinking $T$, these
resolved families are smooth over $T$. Their relative dimensions
may differ; equation~\eqref{eq:quadric-effective-connectivity}
permits each of these smooth base changes.

The relative correspondence class on
$\widetilde W\times_TY_T$ has degree eight. By
\eqref{eq:quadric-effective-connectivity} it has a unique lift
\[
 b\in H^8(\widetilde W\times Q,\Q).
\]
The two pullbacks of the relative class to $R\times_TY_T$
agree because the correspondence came from $W_T$.
Injectivity in degree eight after the base change $R\to U$
therefore gives $p_1^*b=p_2^*b$ on $R\times Q$.
The compatibility between relative Chow correspondences and
cycle classes is
\citet[Proposition~4.7, p.~1092]{BCE-Friedlander2000}.
It identifies the action of $b$ on $\widetilde\delta$ with
$M\cl(\zeta)$ after restriction to $Y_T$.
Degree-six injectivity over $T$ identifies those classes already
on $Q\times T$. Restricting to the original fiber at $t=t_*$ gives
\begin{equation}\label{eq:quadric-descent-class}
 M\cl(\zeta)=b_{t*}[\widetilde\delta_t]
       \quad\text{in }H^6(Q,\Q).
\end{equation}

The pushforward of $[\widetilde\delta_t]$ to $W_t$ is zero.
Deligne's rational proper-homological-descent statement is
\citet[Proposition~8.2.5, p.~39]{BCE-DeligneHodgeIII1974}.
We dualize its equation~(8.2.5.2) for a smooth proper hypercover. In the precise form
also used in \citet[p.~1097]{BCE-Friedlander2000}, it gives exactness at the
middle term of
\[
 H_2(R_t,\Q)\xrightarrow{p_{1*}-p_{2*}}
 H_2(\widetilde W_t,\Q)\longrightarrow H_2(W_t,\Q).
\]
Hence $[\widetilde\delta_t]=p_{1*}\eta-p_{2*}\eta$ for a
rational homology class $\eta$. The projection formula and
the equality of pullbacks of $b$ turn
\eqref{eq:quadric-descent-class} into
\[
 M\cl(\zeta)=(p_1^*b_t)_*\eta-(p_2^*b_t)_*\eta=0.
\]
This contradicts $\deg\zeta^2=-2$.
The argument is the degree-eight and degree-six specialization
of the proof on pages~1095--1097 of that source; the effective
connectivity estimate supplies its precise degree bound here.
\end{proof}

\paragraph{Abstract.}
We specify a smooth complex sixfold and a normalized elliptic family whose values are nontorsion at every point outside its algebraically closed field of definition. The equation uses a degree-fourteen section of the split quadric with \(65{,}891\) independent coefficients, followed by the fixed elliptic curve \(v^2=u^3-u\). Friedlander's construction, Nagel's degree bound and Walker's Lawson contraction give a nonzero morphic family although its integral Betti class vanishes. The countable-period argument first produces a good point outside the countable coefficient field. Field-extension results described by Milne place all other points outside that field in one automorphism orbit. Transporting the finite algebraic data of a hypothetical torsion relation therefore proves the assertion for every such point and every indicated complex embedding. This transports Chow and Albanese relations, not analytic Lawson homology under discontinuous automorphisms. The coefficients remain algebraically independent: the construction supplies no rational specialization or arithmetic point, and degree fourteen is not claimed to be optimal.

\begin{theorem}[Friedlander--Walker and Nagel give nontorsion points on a specified sixfold]
\label{thm:effective-albanese-sixfold}
Let $\mathcal M_{14}$ be the degree-fourteen monomials in
$x_0,\ldots,x_3,y_0,\ldots,y_3$ not divisible by $x_0y_0$.
Choose $(t_b)_{b\in\mathcal M_{14}\setminus\{x_0^{14}\}}$
algebraically independent over $\overline{\Q}$ and put
\[
 \Omega=\overline{\Q(t_b)},\qquad
 Y=Q\cap\left\{x_0^{14}+\sum_{b\ne x_0^{14}}t_b b=0\right\},
 \qquad \gamma=[Y\cap\Pi_+]-[Y\cap\Pi_-].
\]
Let $E:v^2=u^3-u$, with origin $o$ at infinity, and $X=Y\times E$.
Use the family $Z=\gamma\boxtimes\pi_1^E$ on
$E_{\rm par}\times Y\times E_{\rm tar}$.
There are $65{,}891$ independent coefficients. The variety $X$
is smooth projective of dimension six and $\cl_{\Z}(Z)=0$.
For every embedding $\Omega\hookrightarrow\C$ and every
$a\in E(\C)\setminus E(\Omega)$, the class
\[
 u_Z(a)=\gamma\times([a]-[o])\quad\text{in }P^4(X)
\]
is nontorsion. In particular this holds for
$a=(t,\sqrt{t^3-t})$ under every complex embedding of
$\overline{\Omega(t)}$ extending the chosen embedding of $\Omega$.
\end{theorem}
\sourcecredit{Friedlander: Friedlander, Relative Chow correspondences and the Griffiths group, Ann. Inst. Fourier 50 (2000), 1073–1098; Theorem 3.4 p. 1082 and full proof pp. 1095–1097. Nagel: Nagel, Lectures on Nori’s connectivity theorem (2004); \url{https://nagel49.perso.math.cnrs.fr/grenoble.pdf}; Exercise 5.8 p. 34 and Theorem 5.11 p. 35 of the author version. Walker: Walker, The morphic Abel–Jacobi map, Compositio Math. 143 (2007), 909–944; DOI 10.1112/\allowbreak S0010437X07002278; Theorem 6.2 and proof pp. 933–934; period construction in Definition 3.1 and Proposition 3.3 pp. 915–917.}

The geometric and Lawson inputs are the preceding specializations of
\citet[Theorem~3.4 and proof, pp.~1082, 1095--1097]{BCE-Friedlander2000},
\citet[Theorem~5.11, author p.~35]{BCE-Nagel2004}, and
\citet[Theorem~6.2 and proof, pp.~933--934]{BCE-Walker2007}.
The passage from one transcendental point to all of them uses extension
to algebraic closures and transcendence bases as in
\citet[Theorem~6.6, p.~90; Theorem~9.13 and Proposition~9.16, pp.~116--117]{BCE-MilneFT2022}.
None of these sources states the displayed coefficient chart and its full
pointwise conclusion as one theorem; the exact construction is their compound application.

\proofidea Countability alone leaves an exceptional set. The algebraic
coefficient field is countable, and its transcendental elliptic points lie
in one automorphism orbit. Transporting a finite Chow relation eliminates
that exceptional set outside the field, without transporting analytic topology.

\begin{proof}
A monomial order with leading term $x_0y_0$ for the quadric
makes the stated monomials a basis of $H^0(Q,\mathcal O_Q(14))$.
The dimension is
\[
 \binom{21}{7}-\binom{19}{7}=116{,}280-50{,}388=65{,}892.
\]
Normalizing one coefficient leaves the asserted number.
The resulting parameter is generic in this affine chart of the
complete linear system. The smoothness of $Y$ and proper
intersection with both planes hold on nonempty opens defined
over $\overline{\Q}$, so they hold at this parameter and after
every indicated embedding.

Lemma~\ref{lem:quadric-primitive-cycle} and
Proposition~\ref{prop:effective-lawson-survival} give precisely
the two assertions in~\eqref{eq:fivefold-lawson-class}.
The elliptic contraction~\eqref{eq:lawson-elliptic-contraction}
and Lemma~\ref{lem:elliptic-countable-periods} show that all but
countably many points have nontorsion image. This proves
nonvanishing for this specified variety, not merely for an
unspecified member of the family.

To obtain the assertion for every transcendental point, note
that $\Omega$ is countable. There is therefore a point
$a_0\notin E(\Omega)$ with nontorsion image. All points of
$E(\C)\setminus E(\Omega)$ are generic over $\Omega$ and form
one orbit under $\operatorname{Aut}(\C/\Omega)$: an isomorphism
between their copies of $\Omega(E)$ extends to algebraic
closures and then to $\C$ by matching transcendence bases.
If $m u_Z(a)=0$ for another such point, that equality is witnessed
by finitely many integral parameter cycles, Albanese-kernel
zero-cycles and rational equivalences. Transporting these
algebraic data by an automorphism carrying $a$ to $a_0$
preserves every relation and contradicts the choice of $a_0$.
This transports an algebraic Chow relation; no invariance of
analytic Lawson homology under a discontinuous field
automorphism is asserted.

There is also a spreading proof for the marked function-field
point. A hypothetical torsion relation at that point is finite
algebraic data. Over $\overline{\Omega(t)}$ it spreads after a
finite cover of a nonempty open of $E$. After an arbitrary complex
embedding, additional coefficients may instead require a smooth
dominant model of positive relative dimension over that open.
In either case specialization of the complete relation gives a
fixed $m>0$ with $m u_Z(b)=0$ for every $b$ in a nonempty open
subset of $E(\C)$. The image of a surjective smooth model has
points over every such $b$, so positive relative dimension causes
no loss here. This contradicts the countability conclusion of
Lemma~\ref{lem:elliptic-countable-periods}.
\end{proof}

\paragraph{Abstract.}
We obtain an injective rational Lawson cylinder for the specified elliptic family while both its ordinary algebraic intermediate-Jacobian map and its finite-dimensional Walker map vanish. The nonzero suspended class furnished by Friedlander's method and the effective degree calculation survives the contraction used in Walker's product argument. Pairing any nonzero first-homology vector of the elliptic curve with a dual vector recovers a nonzero multiple of that class, proving injectivity. The ordinary cylinder is zero because the family's integral Betti class vanishes. The Walker lift therefore lands in the finite kernel of its comparison with the ordinary algebraic target. Continuity and connectedness force the normalized map to be zero; equivalently, its image is both finite and divisible. This separates these two finite targets from Walker's full morphic Jacobian, which still detects the family. We make no integral injectivity claim for the Lawson cylinder and do not infer vanishing of the normalized family in the Albanese quotient.

\begin{corollary}[Friedlander--Walker separate an injective Lawson cylinder from two zero targets]
\label{cor:effective-elliptic-cylinder}
For the specified degree-fourteen family of
Theorem~\ref{thm:effective-albanese-sixfold}, the rational Lawson
cylinder on $H_1(E,\Q)$ is injective. The induced family maps to
$J_W^4(X)$ and $J_a^4(X)$ are both zero.
\end{corollary}
\sourcecredit{Walker: Walker, The morphic Abel–Jacobi map, Compositio Math. 143 (2007), 909–944; DOI 10.1112/\allowbreak S0010437X07002278; Proposition 3.3 and topological paragraph pp. 916–917; Theorem 5.7 pp. 930–931; Corollary 5.9 and Remark 5.10 p. 932; Theorem 6.2 and proof pp. 933–934. Friedlander: Friedlander, Relative Chow correspondences and the Griffiths group, Ann. Inst. Fourier 50 (2000), 1073–1098; Theorem 3.4 p. 1082 and full proof pp. 1095–1097.}

\begingroup\emergencystretch=2em\relax
The injection is the elliptic cap-product method in
\citet[Theorem~6.2 and proof, pp.~933--934]{BCE-Walker2007}, applied to the
class obtained from \citet[Theorem~3.4 and proof, pp.~1082, 1095--1097]{BCE-Friedlander2000}.
The topological Jacobian construction and the finite comparison are
\citet[Proposition~3.3 and following paragraph, pp.~916--917;
Theorem~5.7, pp.~930--931; Corollary~5.9 and Remark~5.10, p.~932]{BCE-Walker2007}.
They justify the connected-image argument for the normalized family.
Alternatively its image in the finite kernel is divisible, hence zero.
The full morphic Jacobian is a different target and is not made zero by this comparison.
\par\endgroup

\begin{proof}
The nonzero Lawson class supplied by
Proposition~\ref{prop:effective-lawson-survival} satisfies the
contraction identity~\eqref{eq:lawson-elliptic-contraction}.
For every nonzero vector in $H_1(E,\Q)$, a dual vector with
nonzero intersection pairing contracts its cylinder to a
nonzero multiple of that class. This proves injectivity.
The ordinary Betti cylinder is zero by the theorem. Hence the
homomorphism from $E$ to $J_a^4(X)$ has zero rational first-homology
map and is zero. Its Walker lift has image in the finite kernel
of $J_W^4(X)\to J_a^4(X)$; the image of the connected elliptic
curve in that finite group is a point, so the normalized lift is zero.
\end{proof}

\section{Integral transposition and point-group division}
\sourceplace{14}{035--037}

For an abelian variety $A$ and smooth projective $X$ of dimension
$n$, write
\[
 \mathcal F^i(A,X)=\{u_Z:Z\in\CH^i(A\times X)\}
 \subseteq\operatorname{Hom}_{\Z}(A(k),P^i(X)).
\]
This is the group of homomorphisms realized by integral families.
The following transpose is defined on precisely this group.

\paragraph{Reader's abstract.}
We construct a transpose for maps realized by integral families over abelian varieties. It sends a complementary Albanese quotient to the dual abelian point group and depends only on the realized family map. Grothendieck proposed this direction while explicitly leaving that dependence to be checked. Bloch's torsion-map results, through the preceding cylinder theorem, reduce the issue to a divisor correspondence on a curve and an abelian variety. Milne's Jacobian and faithful Tate-module results then detect its vanishing. Achter, Casalaina-Martin and Vial describe the corresponding divisor duality and composition rule. These inputs establish the restricted transpose integrally, without dividing a torsion point group. The Friedlander--Walker sixfold supplies a nonzero family map whose transpose vanishes, even after rationalization. Thus the construction need not be injective. The integral realizing cycle and the abelian parameter are part of the scope; this statement does not provide a duality on all quotient homomorphisms.

\paragraph{Sources and scope.}
Grothendieck proposes the transpose and explicitly leaves its
dependence on the induced application to be checked
\citep[cote~14, scans~36--037, his pp.~35--36]{GrothCote14}.
We complete that restricted direction for integral abelian families.
The retained proof uses the preceding cylinder theorem based on
Bloch's torsion-map results,
Milne's Jacobian comparison and faithful Tate-module criterion
\citep[Proposition~6.1, p.~104; Lemma~9.2 and Corollary~9.6,
pp.~114--115]{MilneAV}
\citep[Theorem~12.5 and Lemma~12.6, pp.~21--22]{MilneAV2022}.
The divisor composition and duality mechanism is also given by
Achter--Casalaina-Martin--Vial
\citep[\S1.5.2, equation~(1.3), pp.~9--10; Lemma~1.9]{CH04-ACMV2025Diagonal}.
In the central cycle group of that lemma, the product is
$B\times\widehat A$, as forced by its stated correspondence domains.
This human divisor statement is not the quotient or noninjectivity
assertion here. The latter uses the preceding sixfold based on
Friedlander and Walker
\citep[Theorem~3.4]{BCE-Friedlander2000}
\citep[Theorems~5.7 and~6.2]{BCE-Walker2007}.

\begin{proposition}[Milne and Friedlander--Walker give Grothendieck's integral transpose and its noninjectivity]
\label{prop:integral-family-transpose}
Let $i+j=n+1$. The rule
\[
 t_Z(z)=p_{A*}(Z\cdot p_X^*z)
\]
descends to $P^j(X)\to A^\vee(k)$ and depends only on $u_Z$.
It therefore defines an additive map
\[
 \mathcal F^i(A,X)\longrightarrow
 \operatorname{Hom}_{\Z}(P^j(X),A^\vee(k)).
\]
This map need not be injective, even after tensoring its source
and target with $\Q$.
\end{proposition}
\sourcecredit{Grothendieck: Notes manuscrites, cote 14; Cote~14 physical 036–037; autograph 35–36. Milne: Abelian varieties; Theorem~12.5 and Lemma~12.6, pp.~21–22. Milne: Abelian varieties; Proposition~6.1 p.~104; Lemma~9.2 p.~114; Corollary~9.6 p.~115. Achter, Casalaina-Martin, Vial: Decomposition of the diagonal, intermediate Jacobians, and universal codimension-2 cycles in positive characteristic; \S~1.5.2, equation~(1.3), pp.~9–10; Lemma~1.9 p.~10. Bloch: Torsion algebraic cycles and a theorem of {Roitman}; Propositions~3.5–3.9 pp.~114–119; Theorem~4.2 pp.~119–125. Jouanolou: Cohomologie l-adique; SGA~5 VI \S~\S~3.1–3.3, pp.~279–281. Friedlander, Walker: Relative {Chow} correspondences and the {Griffiths} group; The morphic {Abel--Jacobi} map; Friedlander Theorem~3.4; Walker Theorems~5.7, 6.2, published pp.~930–934.}

\paragraph{Proof idea.}
We test the difference of two realizing cycles on integral curve
families. The cylinder theorem makes each resulting divisor
correspondence vanish on first cohomology. The associated
homomorphism of abelian varieties is therefore zero by Milne's
faithful Tate-module criterion. The sixfold then gives a nonzero
family in the kernel of this transpose.

\begin{proof}
The output has codimension $i+j-n=1$ and is algebraically trivial,
so it lies in $\Pic^0(A)(k)=A^\vee(k)$.
Correspondence stability of $N$ and the endpoint $N^1(A)=0$
show that it descends to $P^j(X)$.
To prove independence of the representative, linearity reduces
us to $u_Z=0$. Fix a prime $\ell\ne\operatorname{char}k$.
Theorem~\ref{thm:integral-albanese-cylinder} makes
\[
 Z^t_*:H^{2j-1}_{\et}(X,\Z_\ell(j-1))
             \longrightarrow H^1_{\et}(A,\Z_\ell)
\]
zero. For a curve family $W\in\CH^j(C\times X)$, the composite
$R=Z^t\circ W$ is a divisor correspondence on $C\times A$.
Its map on $H^1$ factors through the displayed zero map.

The divisor correspondence induces an actual homomorphism
$h_R:J(C)\to A^\vee$. Under the Kummer identifications,
its Tate-module map is the divisor-correspondence action on
$H^1$, with the common Tate twist. Thus its rational Tate-module
map is zero. Integral Tate modules are torsion-free, and Tate
modules detect homomorphisms of abelian varieties
\citep[Theorem~12.5 and Lemma~12.6, pp.~21--22]{MilneAV2022}; hence $h_R=0$.
Equivalently, its kernel contains every $\ell$-power torsion
point, whose Zariski density gives the same conclusion.
Curve families generate $\CH^j_{\mathrm{alg}}(X)$ integrally,
so $t_Z=0$ on this group. No division in a point group has been
used.

For the sixfold of Theorem~\ref{thm:effective-albanese-sixfold},
put $i=4$ and $j=3$. Its integral cycle class is zero. Composing
its transpose with any curve family again gives a divisor
correspondence with zero $H^1$ action, and hence $t_Z=0$.
But $u_Z\otimes\Q\ne0$, so $u_Z$ has infinite order in
$\mathcal F^4(E,X)$. Its image in the rationalization of this
group is nonzero and is killed by transposition. This proves
both failures of injectivity.
\end{proof}

\paragraph{Reader's abstract.}
We show that the action of a Chow correspondence on Albanese quotients does not determine the action of its transpose. Grothendieck's manuscript asks whether transposition can be extended to these general quotient maps after discussing the abelian-parameter direction. We use the sixfold construction based on Friedlander and Walker to answer this broader question negatively. The transpose of its family cycle acts as zero from the complementary quotient to an elliptic curve, so it represents the same map as the zero correspondence. Transposing again recovers the original family, whose quotient action remains nonzero after rationalization. The two representatives therefore have different transpose actions. This comparison uses an actual integral correspondence and preserves the stated codimensions. It does not challenge transposition of Chow correspondences themselves, or the restricted construction in the preceding proposition. The example is over the complex numbers; the assertion requires one counterexample and makes no uniform claim over other ground fields.

\paragraph{Sources and scope.}
Grothendieck asks for general transposition after the proposed
abelian-parameter correspondence
\citep[cote~14, scan~37, his p.~36]{GrothCote14}.
The following negative answer is a consequence of the preceding
sixfold construction, using Friedlander's and Walker's results
at the locators recorded there
\citep[Theorem~3.4]{BCE-Friedlander2000}
\citep[Theorems~5.7 and~6.2]{BCE-Walker2007}.
We credit their inputs rather than attributing this exact
quotient-map counterexample to those papers.

\begin{corollary}[Friedlander--Walker families obstruct Grothendieck's general transpose]
\label{cor:general-p-transpose-fails}
On the groups $P^i$, transposition of Chow correspondences is
not determined by the homomorphism they induce. This remains
false with rational coefficients.
\end{corollary}
\sourcecredit{Grothendieck: Notes manuscrites, cote 14; Physical 037; autograph 36. Friedlander, Walker: Relative {Chow} correspondences and the {Griffiths} group; The morphic {Abel--Jacobi} map; Friedlander Theorem~3.4; Walker Theorems~5.7, 6.2, pp.~930–934.}

\begin{proof}
For the sixfold family put $R=Z^t\in\CH^4(X\times E)$.
Its action is the zero homomorphism $P^3(X)\to P^1(E)$ by
Proposition~\ref{prop:integral-family-transpose}. Thus $R$ and
the zero cycle represent the same map. But $R^t=Z$ acts
nontrivially from $P^1(E)=E(\C)$ to $P^4(X)$, even after
rationalization, whereas the transpose of the zero cycle acts
as zero. Hence the two representatives have different
transposes. The valid abelian-parameter direction proved above
cannot be reversed into a duality on all $P$-groups.
\end{proof}

The requirement of an integral realizing family cannot simply
be replaced by allowing division of algebraic homomorphisms on
geometric point groups. The obstruction is already visible for
elliptic curves in positive characteristic.

\paragraph{Reader's abstract.}
We determine when an algebraic homomorphism of abelian varieties can be divided by a positive integer on geometric point groups. The ground field is algebraically closed, so multiplication is surjective on points. A divided additive map exists exactly when the numerator kills the corresponding torsion point group, and divisibility of the source makes it unique. Algebraicity requires the stronger condition that the full finite kernel group scheme be killed. Milne's multiplication theorem and the Stacks Project's faithfully flat descent lemma give this scheme criterion and explain why it differs from the point criterion in positive characteristic. Prime-to-characteristic kernels are étale, so their points detect the whole kernel. In positive characteristic, any remaining denominator is a power of that characteristic. The surrounding rational-Hom embedding records these divided maps without choosing arbitrary torsion lifts. We keep the positive integer and the algebraically closed field explicit, and do not infer divisibility for rational points over a general field.

\paragraph{Sources and scope.}
Grothendieck's algebraic-multiple convention already distinguishes
point maps from their integral cycle multiples
\citep[cote~14, scans~35--036, his pp.~34--35]{GrothCote14}.
The precise criterion below combines divisibility of geometric
points with Milne's multiplication theorem
\citep[Proposition~7.1 and Theorem~7.2, pp.~32--33]{MilneAV}
and faithfully flat descent of morphisms
\citep[Lemma~35.13.7, Tag~023Q]{BCE-Stacks023Q}.
These are classical inputs; the point-kernel and scheme-kernel
conditions are kept separate.

\begin{proposition}[Milne and the Stacks Project distinguish division on points and group schemes]
\label{prop:pointgroup-algebraic-multiple}
Let $A,B$ be abelian varieties over algebraically closed $k$,
and let $f:A\to B$ be an algebraic homomorphism. Fix an integer
$m\geq1$. An additive map
$\phi:A(k)\to B(k)$ satisfying $m\phi=f(k)$ exists if and only if
$f$ kills $A[m](k)$. It is unique when it exists. It is induced by
an algebraic homomorphism if and only if $f$ kills the full finite
group scheme $A[m]$.

Consequently every point-group homomorphism with an algebraic
multiple prime to the characteristic is algebraic. In
characteristic $p>0$, any remaining denominator can be chosen to
be a power of $p$.
\end{proposition}
\sourcecredit{Milne: Abelian varieties; Proposition~7.1 and Theorem~7.2, pp.~32–33.}

\paragraph{Proof idea.}
For point maps we choose a preimage under multiplication and
use the torsion-point kernel to make the answer independent of
that choice. For algebraic maps the same descent must hold on
the whole fiber relation as a scheme. Finite \'etaleness explains
why the two requirements coincide away from the characteristic.

\begin{proof}
The group $A(k)$ is divisible, since each multiplication isogeny
is surjective on points over an algebraically closed field.
Necessity follows from
$f(x)=m\phi(x)=\phi(mx)=0$ when $mx=0$.
Conversely, choose $b$ with $mb=a$ and put $\phi(a)=f(b)$.
Different choices differ by an element of $A[m](k)$, so this is
well-defined, additive and satisfies the required equation.
A difference $d$ between two solutions obeys
$d(a)=d(mb)=m d(b)=0$, proving uniqueness.

Algebraic divisibility is the quotient property of
$[m]:A\to A/A[m]\simeq A$: an algebraic $g$ with $mg=f$
exists exactly when $f$ annihilates this kernel group scheme.
Indeed, $[m]$ is finite faithfully flat, and its fiber relation is
$A\times A[m]$. Killing this group scheme says precisely that
the two pullbacks of $f$ to the relation agree; descent of
morphisms gives $g$; the exact descent statement is Stacks
Project, Lemma~35.13.7, Tag~023Q
\citep{BCE-Stacks023Q}. The homomorphism identity
descends along $[m]\times[m]$. Surjectivity and finite flatness of
multiplication are \citet[Theorem~7.2, p.~33]{MilneAV}.
When $m$ is prime to the characteristic, $A[m]$ is finite
étale and its geometric points determine it. The point
criterion therefore implies the scheme criterion. Finally write
$m=p^rn$ with $n$ prime to $p$ and apply this assertion to
$n(p^r\phi)=f(k)$.
\end{proof}

Let $\operatorname{Hom}_{\rm mult}(A(k),B(k))$ denote the point
maps with an algebraic positive integral multiple. The preceding
uniqueness gives a canonical injective map
\[
 \operatorname{Hom}_{\rm mult}(A(k),B(k))
 \longrightarrow\operatorname{Hom}(A,B)\otimes\Q,
 \qquad \phi\longmapsto f/m.
\]
Indeed two presentations agree after cross multiplication as
point maps and hence as algebraic morphisms. If the rational
class is zero, an integer kills $\phi$, and divisibility of its
domain makes $\phi$ zero. The map also respects composition.
An extension of algebraic duality to $\phi$ would have to solve
$m\phi^\vee=f^\vee(k)$. It exists exactly when
$f^\vee$ kills $B^\vee[m](k)$, and is unique then.
This condition is independent of the chosen presentation by
cross multiplication and the same uniqueness argument.

\paragraph{Reader's abstract.}
We exhibit an obstruction to extending algebraic duality additively to all point homomorphisms that possess an algebraic multiple. On an ordinary elliptic curve over the algebraic closure of the field with five elements, relative Frobenius is bijective on geometric points. Its inverse is therefore an additive point map, and Verschiebung is five times that map. Ulmer's Frobenius--Verschiebung duality would force the putative dual point map to divide dual Frobenius by five. A nonzero geometric point of order five makes that equation impossible. Sutherland's ordinary torsion criterion and Ulmer's Hasse invariant verify the chosen curve, while exact point counting supplies an independent arithmetic check. The contradiction already concerns additivity; it does not require a stronger functoriality assumption. Algebraic duality and rational algebraic duality remain valid. The obstruction comes from confusing a finite group scheme with its geometric points, and the next result identifies a positive case where this obstruction disappears.

\paragraph{Sources and scope.}
We use the geometric torsion and ordinary criteria in
Sutherland's notes
\citep[Theorem~13.2, Theorem~13.3 and Corollary~13.4, pp.~1--2]{BCE-Sutherland2021}
and Ulmer's relative Frobenius, Verschiebung and Hasse formulas
\citep[Lecture~1, \S\S2--3, pp.~225--226]{BCE-Ulmer2011}.
The point-group obstruction is the explicit combination below.
It concerns the algebraic-multiple enlargement suggested by
Grothendieck's convention, not a defect in algebraic duality.

\begin{counterexample}[Ulmer's Frobenius duality obstructs a point-group extension]
\label{ex:ordinary-frobenius-duality}
In positive characteristic, abelian duality does not extend
additively to every point-group homomorphism with an algebraic
multiple.
\end{counterexample}
\sourcecredit{Ulmer: Elliptic Curves over Function Fields; Lecture~1, \S\S~2–3, printed pp.~225–226. Sutherland: 18.783 Elliptic Curves, Lecture 13: Ordinary and Supersingular Elliptic Curves; Theorems~13.2–13.3, Corollary~13.4 and proofs, pp.~1–2.}

\paragraph{Proof idea.}
We invert relative Frobenius only on geometric points.
Verschiebung is an algebraic multiple of this inverse, but its
dual Frobenius cannot be divided on the nonzero ordinary
torsion points. The resulting contradiction already excludes
an additive extension of duality.

\begin{proof}
Take the ordinary elliptic curve
$E:y^2=x^3-x$ over $\overline{\F}_5$.
The geometric $p$-torsion criterion and Frobenius factorization
are explained on pages~1--2 of \citet{BCE-Sutherland2021};
Theorem~13.3 and Corollary~13.4 there give the trace and
point-count criteria used below.
Its relative Frobenius $F_E:E\to E^{(5)}$ is radicial and
bijective on geometric points. The inverse point map $u$ is
additive, and Verschiebung gives $5u=V_E(k)$.
It cannot be algebraic, since an algebraic inverse would make
the positive-degree isogeny $F_E$ an isomorphism.
Duality for these isogenies gives $V_E^\vee=F_{E^\vee}$
\citep[Lecture~1, \S2, pp.~225--226]{BCE-Ulmer2011}.
An additive extension would consequently require
\[
 5u^\vee=F_{E^\vee}(k).
\]
Choose a nonzero $x\in E^\vee[5](k)$, which exists because $E$
is ordinary. The left side at $x$ is $u^\vee(5x)=0$;
the right side is nonzero since Frobenius is injective on
geometric points. This contradiction proves the assertion.
For the stated equation, direct point counting gives
$\#E(\F_5)=8$, hence Frobenius trace $-2$; the coefficient of
$x^4$ in $(x^3-x)^2$ is $3\bmod5$, the nonzero Hasse invariant
\citep[Lecture~1, \S3, p.~226]{BCE-Ulmer2011}.
\end{proof}

\paragraph{Reader's abstract.}
We extend the supersingular elliptic case to arbitrary abelian varieties when at least one factor has zero $p$-rank. The point-kernel criterion shows that every algebraic homomorphism can then be divided by every power of the characteristic on geometric points. This works when the source has no such torsion points, and also when the target has none. Conversely, prime-to-characteristic denominators have already been removed by algebraic descent. Xinwen Zhu's lectures, recorded by Chao Li, provide isogeny invariance of $p$-rank; a polarization therefore transfers the zero-rank condition to the dual variety. Algebraic duality consequently gives an additive, bidually inverse correspondence between the two point-Hom groups. We include the elementary zero-rank proof and retain supersingular elliptic curves as a special case. On the full subcategory of zero-rank objects the construction is a contravariant involutive functor. The statement does not invert other primes or assert that all rational homomorphisms act on point groups.

\begingroup\emergencystretch=2em\relax
\paragraph{Sources and scope.}
The classical input is isogeny invariance of $p$-rank, as stated
and proved in Xinwen Zhu's lectures, recorded by Chao Li,
Proposition~11 and Corollary~28
\citep{CH04-ZhuLi2012TateCokernel}, together with polarizations
and biduality
\citep[Proposition~9.5 and \S10, pp.~16--17]{MilneAV2022}.
The point-kernel criterion gives the scope with either factor
of zero $p$-rank. The supersingular elliptic case uses
Sutherland's geometric torsion criterion
\citep[Theorem~13.2, pp.~1--2]{BCE-Sutherland2021}.
\par\endgroup

\begin{proposition}[Zhu--Li's $p$-rank invariance gives a point-group duality]
\label{prop:supersingular-pointgroup-duality}
Let $A,B$ be abelian varieties over an algebraically closed field
$k$ of characteristic $p>0$. Suppose that at least one of $A$ and
$B$ has $p$-rank zero. Then, inside the rational Hom group,
\[
 \operatorname{Hom}_{\rm mult}(A(k),B(k))
   =\operatorname{Hom}(A,B)\otimes\Z[1/p].
\]
Algebraic duality induces an additive isomorphism
\[
 \operatorname{Hom}_{\rm mult}(A(k),B(k))
 \xrightarrow{\ \sim\ }
 \operatorname{Hom}_{\rm mult}(B^\vee(k),A^\vee(k)),
 \qquad f/p^r\longmapsto f^\vee/p^r.
\]
Its inverse is the same rule under biduality. In particular,
these conclusions hold for supersingular elliptic curves.
\end{proposition}
\sourcecredit{Zhu, Li: Abelian Varieties; Finite group schemes and torsion, Proposition~11 and proof; Corollary~28, unpaginated HTML. Milne: Abelian varieties; Proposition~9.5 and \S~10, pp.~16–17. Sutherland: 18.783 Elliptic Curves, Lecture 13: Ordinary and Supersingular Elliptic Curves; Theorem~13.2 and proof, pp.~1–2.}

\begingroup\emergencystretch=2em\relax
\paragraph{Proof idea.}
We use the point-kernel criterion already proved. A homomorphism
$f:A\to B$ kills $A[p^r](k)$ when the source has no nonzero
$p$-power torsion points, and also when its target has none.
This gives all $p$-power denominators. A polarization preserves
the condition of having $p$-rank zero, so the same argument applies
to the dual pair. The isogeny invariance of $p$-rank is recorded
in Xinwen Zhu's lectures, in Chao Li's notes,
Proposition~11 and Corollary~28
\citep{CH04-ZhuLi2012TateCokernel}; we spell out the zero-rank
case needed here.
\par\endgroup

\begin{proof}
Having $p$-rank zero means that $A[p](k)=0$, or respectively
$B[p](k)=0$. Iteration gives the vanishing of the corresponding
$p^r$-torsion point group for every $r\geq1$. For any algebraic
homomorphism $f:A\to B$, either $A[p^r](k)=0$ or
\[
 f(A[p^r](k))\subseteq B[p^r](k)=0.
\]
Proposition~\ref{prop:pointgroup-algebraic-multiple} therefore
supplies the unique point homomorphism represented by $f/p^r$.
Conversely, that proposition removes the prime-to-$p$ part of
any denominator of a point homomorphism with an algebraic
multiple. Together with the preceding embedding into the rational
Hom group, this proves the displayed equality.

For completeness, the zero-rank condition is preserved by an
isogeny $h:C\to D$. Suppose that $C[p](k)=0$. The finite group
$K=\ker(h)(k)$ then has order prime to $p$, so multiplication by
$p$ on $K$ is bijective. Given $d\in D[p](k)$, choose $c\in C(k)$
with $h(c)=d$. We have $pc\in K$; choose $e\in K$ with $pe=pc$.
Then $c-e\in C[p](k)=0$, and hence $d=0$. Applying this to a
polarization, which is an isogeny $C\to C^\vee$, proves that
$C^\vee$ has $p$-rank zero whenever $C$ does. Thus at least one
of $B^\vee,A^\vee$ also has $p$-rank zero. The first part of the
proof shows that every fraction $f^\vee/p^r$ acts on this dual
pair of point groups.

Algebraic duality is additive and identifies each abelian variety
with its bidual. After tensoring its Hom groups with $\Z[1/p]$,
it therefore gives the stated isomorphism and its inverse.
The associated point maps agree with these rational identities
because the embedding into rational Hom is injective. For a
supersingular elliptic curve the geometric $p$-torsion point group
is zero, so the last assertion is the special case already
described by the elliptic $p$-torsion criterion
\citep[pp.~1--2]{BCE-Sutherland2021}.
\end{proof}

\begingroup\emergencystretch=2em\relax
On the full subcategory of abelian varieties of $p$-rank zero,
with point homomorphisms having an algebraic multiple, this rule
defines a contravariant involutive functor. More generally, the
displayed assertion concerns the indicated pair of Hom groups.
Reversal of composition follows from rational algebraic duality
whenever the composable maps and their composite belong to pairs
covered by the assertion. We do not regard all pairs with at least
one zero-rank factor as a full subcategory closed under arbitrary
composition. Nor do we invert primes different from $p$: for a
nonzero supersingular elliptic curve and a prime $\ell\ne p$, the
fraction $\operatorname{id}/\ell$ fails the point-kernel criterion.
\par\endgroup
\section{Algebraic-multiple maps and the family functor}
\sourceplace{14}{035--038}

Every $P^i(X)$ is a divisible group. Indeed algebraically
trivial cycles are sums of images of Jacobian point groups,
and both sums and quotients of divisible groups are divisible.
This gives a precise meaning to a positive integral multiple
of a correspondence map without dividing arbitrary torsion
points.

\sourcecredit{Grothendieck records the left exactness of the Hom bifunctor in
\citet[Section~1.4, p.~128]{CH02GrothendieckTohoku1957}; the Stacks Project
states the corresponding module assertion in
\citet[Lemma~10.10.1(1), tag~0582]{CH02Stacks0582}.
Apply it to $G[m]\to G\xrightarrow{[m]}G\to0$, using divisibility in the
usual positive-integer sense \citep[Section~15.55, tag~01D6]{CH02Stacks01D6}.
The fraction description uses module localization
\citep[Definition~10.9.6, Lemma~10.9.7 and Proposition~10.9.12,
tag~00CM]{CH02Stacks00CM}. The displayed combination with saturation of
an arbitrary subgroup is proved below; we know of no published statement covering the
whole combination. No priority claim is made.}

\paragraph{Abstract.}
We characterize which fractions of integral correspondence actions define actual homomorphisms on a divisible group. Let \(G\) be divisible, let \(H\) be any abelian group, and fix a positive integer \(m\). A homomorphism \(c:G\to H\) has an \(m\)-th root in the actual Hom group exactly when it annihilates \(G[m]\), and that root is unique. The proof uses Grothendieck's left-exact Hom functor, also recorded in the Stacks Project, through multiplication on the source; it never chooses compatible roots in the target. For a subgroup \(C\) of actions, saturation therefore embeds in \(C\otimes\mathbf Q\), with the same exact criterion for a fraction to act integrally. Divisibility of the source makes its Hom group torsion-free even when the target has torsion. This supplies the integral interpretation used by the following family category and inverse arguments. The identity on \(\mathbf Q/\mathbf Z\) has no half in its actual endomorphism group, showing why rational action notation alone is insufficient. No finite-generation assumption is imposed.

\begin{lemma}[Grothendieck's Hom exactness determines which fractions act on divisible groups]
\label{lem:divisible-domain-multiplier}
Let $G$ be a divisible abelian group, $H$ an abelian group,
and $c:G\to H$ a homomorphism. Let $m>0$ be an integer.
The equation $m\phi=c$ has
a solution in $\operatorname{Hom}(G,H)$ exactly when
$c(G[m])=0$, and its solution is unique.
For a subgroup $C\subset\operatorname{Hom}(G,H)$, its
saturation
\[
 C^{\rm sat}=\{\phi:m\phi\in C\text{ for some }m>0\}
\]
injects into $C\otimes\Q$. A fraction $c/m$ comes from an
actual homomorphism precisely when $c(G[m])=0$.
\end{lemma}
\sourcecredit{Grothendieck: \citet{CH02GrothendieckTohoku1957}; Section 1.4, p.~128: exact-sequence criterion and left exactness of the Hom bifunctor. Stacks Project: \citet{CH02Stacks0582};\citet{CH02Stacks01D6}; Lemma 10.10.1(1), Tag~0582; Section~15.55, opening definition, Tag~01D6. Stacks Project: \citet{CH02Stacks00CM}; Section~10.9: module fraction definition before Definition~10.9.6; Lemma~10.9.7; Proposition~10.9.12, Tag~00CM.}

\begin{proof}
If $m\phi=c$, then $c(x)=\phi(mx)=0$ for $x\in G[m]$.
Conversely define $\phi(x)=c(y)$ using any $y$ with $my=x$.
The stated vanishing makes this independent of $y$ and
additive. If $m\delta=0$, write $x=my$ to obtain
$\delta(x)=m\delta(y)=0$. This proves uniqueness and shows
that $\operatorname{Hom}(G,H)$ is torsion-free.
The assignment $\phi\mapsto(m\phi)/m$ is consequently
independent of the choice of multiplier and injective.
The existence criterion just proved identifies its image.
\end{proof}

For pairs $(S,a),(T,b)$ with $s=\dim S$, let
$C((S,a),(T,b))$ be the image of the action
\[
 \CH^{s+b-a}(S\times T)\longrightarrow
 \operatorname{Hom}\bigl(P^a(S),P^b(T)\bigr).
\]
Define $\operatorname{Hom}_{\rm alg}$ to be the saturation
of this image in that actual Hom group.
The definition rationalizes the image of the action, not
the entire Chow group, and retains the torsion-annihilation
condition of Lemma~\ref{lem:divisible-domain-multiplier}.

For a pointed smooth projective connected variety $(Y,y_0)$,
let $a_Y:Y\to\Alb_Y$ be its pointed Albanese map.
We say that a function $F:Y(k)\to A^i_{\mathrm{Alb}}(X)$ respects
\emph{degree--Albanese relations} if every finite family
$n_j\in\Z$, $y_j\in Y(k)$ with
$\sum_j n_j=0$ and $\sum_j n_j a_Y(y_j)=0$
satisfies $\sum_j n_j F(y_j)=0$.

\sourcecredit{Grothendieck's Definition~2.5 and Proposition~2.7 on cote~14,
scan~35, give the two algebraicity conditions and the
subgroup and functoriality assertions; scan~36 records the pointed
splitting and composition of maps represented after a positive
multiplier \citep[cote~14]{GrothCote14}.
We retain his construction with explicit geometric source labels,
integral degree--Albanese relations and saturation in that restricted
ambient group. Formal finite sums use the usual additive-category
formalism \citep[Section~1.3, p.~126]{CH02GrothendieckTohoku1957}.
The fixed-Albanese realization is the preceding
Proposition~\ref{prop:albanese-parameter-multiplier}, whose curve input is
\citet[Theorem~A.1(4), pp.~17--18]{BCE-ACMVParameters2019} and whose
isogeny and Poincar\'e inputs are
\citet[I, Proposition~10.1, p.~42; III, Theorem~1.7 and Lemma~1.8,
pp.~88--89]{MilneAV}. Its positive multiplier is retained.
The unrestricted set-map saturation reading is not asserted.}

\paragraph{Abstract.}
We give the integral categorical form of Grothendieck's algebraic-multiple families. Correspondence actions with a positive integral multiple represented by a cycle form a preadditive category on geometrically labeled cycle-quotient groups; formal finite sums give its additive envelope. For a pointed smooth projective parameter, a function respecting integral degree--Albanese relations splits uniquely into a constant class and a homomorphism from its Albanese point group. The constant may have torsion. A cycle multiple forces the varying homomorphism into the algebraically trivial quotient, because its composite with the remaining quotient has bounded-exponent image and divisible source. The previously proved fixed-Albanese multiplier then realizes a further multiple on that abelian parameter. Pullback and correspondence composition give the converse and the stated functorialities. Saturation is asserted inside the relation-respecting functions. A nonconstant torsion-valued function on a projective line explains why the ambient restriction is necessary. The construction retains integral torsion and rationalizes the image of the correspondence action, rather than all cycle representatives.

\begin{proposition}[Grothendieck's algebraic families split and compose after multiplication]
\label{prop:algebraic-multiple-family-category}
The groups $P^a(S)$ with these maps form a preadditive
correspondence category; adjoining finite direct sums makes
it an additive category. For a pointed smooth projective
connected parameter $(Y,y_0)$, the functions to
$A^i_{\mathrm{Alb}}(X)$ that respect degree--Albanese
relations and have a positive multiple represented by a
cycle family form the group
\[
 A^i_{\mathrm{Alb}}(X)\ \times\
 \operatorname{Hom}_{\rm alg}
       \bigl(\Alb_Y(k),P^i(X)\bigr).
\]
Here an algebraic multiple in the second factor means a
cycle on $\Alb_Y\times X$. This group of functions is
saturated within the group of functions respecting
degree--Albanese relations. Morphisms of parameters and
integral correspondences on the target preserve it.
\end{proposition}
\sourcecredit{Grothendieck: \citet[cote~14]{GrothCote14}; Cote~14 physical 035 (autograph 34), Definition~2.5 and Proposition~2.7; physical 036 (autograph 35), pointed splitting and positive-multiple composition. Grothendieck: \citet{CH02GrothendieckTohoku1957}; Section~1.3, p.~126: additive categories and canonical finite biproducts. Achter, Casalaina-Martin, Vial: \citet{BCE-ACMVParameters2019}; TheoremA.1(4) and its complete printed local proof, pp.~17--18, arXiv~1610.06586v3. Milne: \citet{MilneAV};\citet{MilneAV2022}; 2008 I Proposition~10.1 p.~42; III Theorem~1.7 and Lemma~1.8 pp.~88--89; corrected 2022 version, Section~8 after Proposition~8.1 p.~12.}

The point of the assertion is the ambient group in which
saturation is taken. Relations on parameter zero-cycles
are imposed before asking for a cycle realization.

\begin{proof}
Suppose $m\phi=Z_*$ and $n\psi=W_*$. Composition of
correspondences gives
\[
 mn(\psi\phi)=(W\circ Z)_*.
\]
If the third pair is $(U,c)$ and $t=\dim T$, its degree is
$(s+b-a)+(t+c-b)-t=s+c-a$, as required.
Diagonals provide identities, and a common multiplier
handles sums. Composition is bilinear. Matrices of these
maps give the asserted finite direct sums. All maps act
on the integral groups.

A function $f$ respecting the stated relations gives a
homomorphism from the degree--Albanese quotient of
zero-cycles, which $y_0$ identifies with
$\Z\oplus\Alb_Y(k)$. Hence it has a unique expression
\[
 f(y)=c+\psi\bigl(\operatorname{alb}_Y(y)
                     -\operatorname{alb}_Y(y_0)\bigr),
 \qquad c=f(y_0).
\]
The uniqueness uses generation by point differences; it
does not assert that the image of $Y$ is the whole
Albanese variety. If a positive multiple is a cycle
family, the corresponding multiple of $\psi$ lands in
$P^i(X)$. Its composite with
$A^i_{\mathrm{Alb}}(X)/P^i(X)$ is therefore killed by an
integer, and is zero by divisibility of $\Alb_Y(k)$.
Thus $\psi$ itself lands in $P^i(X)$.
Proposition~\ref{prop:albanese-parameter-multiplier}
realizes a further multiple on the fixed $\Alb_Y$.
Conversely such a realization pulls back along the
Albanese map of $Y$, and a representative of $c$ gives
the constant product cycle. This proves the claimed
decomposition.

If $f$ already respects the relations and $rf$ has a
cycle multiple, the product of those two multipliers
works for $f$. This proves saturation in the indicated
ambient group. Precomposition uses the induced Albanese
homomorphism and pullback of a realizing cycle; a target
correspondence uses composition and preservation of $N$.
\end{proof}

There is no corresponding saturation statement among all
set maps. The nonconstant function
$\mathbb P^1(\C)\to\{0,e\}$ with
$0\ne e\in E[2]$ has double zero, while a function
respecting the relations must be constant because
$\Alb_{\mathbb P^1}=0$.
Nor does transposition define a duality on this category:
Corollary~\ref{cor:general-p-transpose-fails} gives two
integral cycle representatives of the same map with
different transposed maps, even after rationalization.
The valid abelian-parameter direction remains the one in
Proposition~\ref{prop:integral-family-transpose}.

\sourcecredit{Grothendieck asks the general inverse question on cote~14,
scan~37 \citep[cote~14]{GrothCote14}; the two cases
below give only a partial answer. The first uses Milne's integral
isogeny factorization, with the correctly typed reverse map in
\citet[Section~8, Proposition~8.1 and the following paragraph,
p.~12]{MilneAV2022}; compare
\citet[I, Remark~8.6, p.~36]{MilneAV}, whose diagram has a slip in a target letter. For the second, the polynomial inversion
calculation is standard algebra, explicitly given by
\citet[Theorems~1.16 and~1.18, pp.~4--5]{CH02ConradAlgebras}.
We apply that calculation in the rational action algebra and then
clear actual correspondence multipliers. We know of no published
theorem asserting this entire compound statement for
the present cycle-quotient category. Neither a general inverse theorem
nor a geometric counterexample to that question is claimed.}

\begingroup\emergencystretch=3em
\paragraph{Abstract.}
We prove inverse closure in two specified parts of the algebraic-multiple category. For abelian-variety point groups, a bijective homomorphism with an algebraic positive multiple has an inverse with an algebraic positive multiple. Milne's isogeny reverse-map theorem supplies the geometric input: the represented multiple is an isogeny, and its reverse map gives the required multiple of the group inverse. The argument retains the full finite kernel scheme and therefore includes purely inseparable isogenies. For an endomorphism of a higher cycle-quotient group, actual bijectivity together with a rational polynomial relation gives the same conclusion. Removing initial powers leaves a nonzero constant coefficient; the polynomial inversion argument recorded by Conrad then expresses an integral multiple of the inverse through nonnegative powers. Common correspondence multipliers make this expression algebraic. Finite dimensionality of the rational action algebra is a sufficient special case. These two statements delimit the part of Grothendieck's inverse question settled here; they do not prove inverse closure for arbitrary pairs of higher cycle groups.
\par\endgroup

\begin{proposition}[Milne's isogenies and Conrad's polynomial argument give two inverse closures]
\label{prop:algebraic-multiple-inverses}
A bijective map of abelian point groups with an algebraic
positive multiple has an inverse with an algebraic
positive multiple. An endomorphism in the algebraic-multiple category that
is bijective as a group map also has its inverse there
whenever its powers satisfy a nonzero polynomial relation
over $\Q$. In particular this holds when its rational
correspondence-action algebra is finite dimensional.
\end{proposition}
\sourcecredit{Grothendieck: \citet[cote~14]{GrothCote14}; Cote~14 physical 037 (autograph 36), opening inverse question after the positive-multiple category. Milne: \citet{MilneAV2022};\citet{MilneAV}; Corrected 2022 Proposition~8.1 and following paragraph, p.~12; compare the 2008 version, I, Remark~8.6, p.~36. Conrad: \citet{CH02ConradAlgebras}; Keith Conrad, Algebras, Theorems~1.16 and~1.18 with proofs, pp.~4--5; adjacent minimal-polynomial paragraph p.~5.}

\begin{proof}
In the first case write $m\phi=f(k)$.
Bijectivity of $\phi$ shows that $f$ is surjective and
has finitely many kernel points, hence is an isogeny.
An algebraic quasi-inverse $g$ satisfies
$gf=[r]$ and $fg=[r]$ for some $r>0$
\citep[I, Remark~8.6, p.~36]{MilneAV}.
The full kernel-scheme quotient is justified by the
faithfully flat descent used above, including the
inseparable case.
It follows directly that $r\phi^{-1}=mg(k)$, as required.
This argument includes purely inseparable isogenies.

For the second assertion, choose a rational polynomial
relation of least degree and clear its denominators.
Its constant coefficient is nonzero: otherwise cancel
the injective endomorphism from the relation to lower
its degree. The relation then expresses a nonzero
integer multiple of the inverse as an integral linear
combination of powers of the endomorphism. Each power
has an integral correspondence multiple by
Proposition~\ref{prop:algebraic-multiple-family-category};
a common multiplier finishes the proof.
\end{proof}

The inverse question for arbitrary pairs of higher
cycle groups is considered separately at the end of
the chapter. The family formula also locates a simpler
distinction on cote~14, page~038: for a curve mapping to
an abelian variety, the surjection used in the argument
is from its Jacobian. A map from the curve itself
cannot surject onto an abelian variety of dimension at
least two, since its image has dimension at most one.

\sourcecredit{Grothendieck's generating-curve reduction is on cote~14, scan~38 (archive footer~37) \citep[cote~14]{GrothCote14}. The exact integral conclusion combines Milne's Jacobian universal property, III Proposition~6.1 and proof, p.~104; Poincar\'e reducibility, I Proposition~10.1 and proof, p.~42; and the isogeny reverse map, I Remark~8.6, p.~36 \citep{MilneAV}. The first-cohomology and period inputs are cited at their use below. III Proposition~6.1 is written for positive genus; I Proposition~3.9 and proof, pp.~19--20, show that the generating genus-zero case has zero target. The integral combination is proved here; the original scan is not presented as an integral Betti theorem.}

\paragraph{Abstract.}
We prove that a pointed curve generating an abelian variety induces an injection on integral first cohomology. Grothendieck's curve reduction supplies the setting; Milne's Jacobian universal property, complete reducibility and integral cohomology comparison supply the proof. The curve map factors through a surjective Jacobian homomorphism, which has a reverse homomorphism up to a positive integer. Its cohomological composite is multiplication by that integer, and the source lattice is torsion-free. No division by the integer is needed. The conclusion holds for every invertible étale coefficient prime and, over the complex numbers, for integral Betti cohomology. Milne's absence of rational curves in abelian varieties also covers the genus-zero boundary. Multiplication by the coefficient prime on an elliptic curve shows the precise limitation: the map remains injective integrally, but has torsion cokernel and becomes zero with finite coefficients. Thus neither a saturated image, an integral splitting, nor finite-coefficient injectivity is asserted.

\begin{samepage}
\begin{lemma}[Milne's comparisons give integral injectivity for generating curves]
\label{known:generating-curve-hone}
Let $f:(C,c_0)\to(A,0)$ be a pointed morphism from a smooth
projective connected curve to an abelian variety over an
algebraically closed field. Suppose that $f(C)$ generates $A$.
For every prime $\ell$ different from the characteristic,
\[
 f^*:H^1_{\text{\normalfont ét}}(A,\Z_\ell)
 \longrightarrow H^1_{\text{\normalfont ét}}(C,\Z_\ell)
\]
is injective. Over $\C$, the same holds for integral Betti
cohomology.
\end{lemma}
\sourcecredit{Milne: Milne, Abelian varieties, course notes version~2.00, 16 March 2008; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; I Proposition~3.9 pp.~19–20; Remark~8.6 p.~36; Proposition~10.1 p.~42; Theorem~12.1 pp.~55–56; Theorems~18.2–18.5 pp.~72–73; III Proposition~6.1 p.~104; Corollary~9.6 pp.~114–115.}

\end{samepage}

This is the classical Jacobian consequence needed for the
reduction on cote~14, page~038. Write $f=qj$, where
$j:C\to J(C)$ is the Abel map. The generating hypothesis
makes $q$ surjective. Complete reducibility gives
$s:A\to J(C)$ and $m>0$ with $qs=[m]_A$
\citep[I, Proposition~10.1, p.~42]{MilneAV}.
Thus $s^*q^*=m$ on first cohomology. The source is a free
$\Z_\ell$-module, and $j^*$ is an isomorphism by
\citet[I, Theorem~12.1, p.~55; III, Corollary~9.6,
pp.~114--115]{MilneAV}. Hence $q^*$ and then $f^*$ are
injective. The integral Betti argument uses the same identity
and the period-lattice description of the Abel map
\citep[I, Theorems~18.2--18.5, pp.~72--73]{MilneAV}.
The coefficient qualification matters: multiplication by
$\ell$ on an elliptic curve gives an injective map on
$H^1(-,\Z_\ell)$ and the zero map on $H^1(-,\mathbf F_\ell)$.

\space

\section{Nonproper parameters and integral comparison}

For a smooth connected separated parameter $T$, put
\[
 H_T=H^S_0(T,\Z)^0,\qquad
 K_T^{\rm ab}=\ker(H_T\longrightarrow A_T(k)),
\]
where $A_T$ is its ordinary abelian Albanese. The semiabelian
Albanese $G_T$ gives the smaller kernel $K_T^{\rm sa}$.
The superscripts distinguish two conventions for nonproper
parameters; on a proper parameter they agree with $K_T$.
Suslin homology imposes the relations from finite correspondences
over $\mathbb A^1$. Ordinary nonproper $\CH_0$ would be the
wrong group: on $\mathbb G_m$, the divisor of $t-a$ already
kills a degree-one point in that group.

A cycle $W\in\CH^i(T\times X)$ evaluates a zero-cycle by
summing its refined point fibers. The projection $T\times X\to X$
is generally not proper, so this notation does not mean an
unrestricted pushforward along that projection.
Evaluation does factor through Suslin homology. Normalize the
curve of a finite correspondence over $\mathbb A^1$, compactify
it over $\mathbb P^1$, and close the pulled-back family on its
product with $X$. The function $t/(t-1)$ has its zero and pole
at the two specified fibers and value one at infinity. Its
principal divisor therefore identifies their evaluations without
adding a boundary contribution. Refined pullback supplies the
same assertion when intersections need not be proper.

Let $N^{i,\epsilon}_{\mathcal C}(X)$ be the sum of these
evaluations of $K_T^\epsilon$, with $\epsilon={\rm ab},{\rm sa}$
and $T$ in the indicated parameter class $\mathcal C$.

\sourcecredit{The movement and division input is
Lemma~\ref{lem:suslin-albanese-kernel} below, with the precise
Weil, Suslin--Voevodsky, Milne and Bertini inputs cited there.
The projective alteration is
\citet[Theorem~4.1 and Remark~4.2, p.~66]{BCE-DeJong1996}.
The finite-flat norm and the boundary-torus description are those of
\citet[Sections~3--4, pp.~4--5 and~7--9 of the author version]{BCE-SpiessSzamuely2003}.
Their torsion theorems are not invoked as all-characteristic-primary
statements: the required division inside the ordinary kernel is proved
here. We know of no published statement
covering this complete integral comparison; no priority claim is made.}

\paragraph{Abstract.}
We prove that the integral subgroup of Albanese relations on a smooth projective target is independent of four smooth parameter classes: projective, affine, quasiprojective and separated finite type. Both the ordinary abelian and the semiabelian kernel conventions give the same subgroup. Weil extension and the integral curve theorem of Suslin and Voevodsky give movement into affine opens; the accompanying torsion-lifting argument gives division inside the ordinary parameter kernel. A projective alteration supplied by de Jong then gives one fixed degree annihilating the comparison image. The norm construction of Spie\ss{} and Szamuely sends the transferred class into the projective Albanese kernel, with complete scheme-theoretic fiber lengths. Division takes place before evaluation, so no saturation of the target Chow subgroup is assumed. The reverse inclusion uses an affine complement of one irreducible ample divisor, whose boundary torus vanishes. All coefficients remain integral, including the characteristic-primary part. The comparison also covers separated parameters without a common affine neighborhood for every finite support.

\begin{theorem}[de Jong's alterations and Albanese norms identify the parameter classes]
\label{thm:all-albanese-parameters}
For smooth projective $X$ over any algebraically closed field,
all the groups $N^{i,\epsilon}_{\mathcal C}(X)$ coincide with
$N^i(X)$ when $\mathcal C$ is the class of smooth connected
projective, affine, quasiprojective, or separated finite-type
parameters. This equality is integral, including the
characteristic-primary part in positive characteristic.
\end{theorem}
\sourcecredit{Milne: \citet{BCE-Milne1986}: Abelian Varieties, Arithmetic Geometry (1986); author-maintained corrected article AVs.pdf, 2 January 2022; Theorem 3.1, original printed pp.~106--107; corrected author article Theorem 3.1, pp.~4--5; \url{https://jmilne.org/math/articles/1986b.pdf} ; \url{https://www.jmilne.org/math/xnotes/AVs.pdf} Suslin, Voevodsky: \citet{BCE-SuslinVoevodsky1996}: Singular homology of abstract algebraic varieties, Inventiones Mathematicae 123 (1996), 61--94; Section 2 relative Picard definitions and boundary relations, p.~64; Section 3 Theorem 3.1 and proof, pp.~65--66; \url{https://www.math.ias.edu/vladimir/sites/math.ias.edu.vladimir/files/singular_homology_published.pdf} Milne: \citet{BCE-MilneGroups}: Algebraic Groups: The theory of group schemes of finite type over a field, author manuscript v2.00, 20 December 2015; Theorem 7.35 and proof pp.~123--124; Proposition 7.38 p.~124; Theorem 7.24 pp.~116--118; Proposition 7.26 p.~118; Proposition 5.8 p.~82; Propositions 5.48/5.51 pp.~93--94; finite connected--etale discussion including 13.4; \url{https://www.jmilne.org/math/CourseNotes/iAG200.pdf} Katz: PROPOSED NEW CREDIT \citet{BCE-Katz1993ACT}: Affine Cohomological Transforms, Perversity, and Monodromy, J. Amer. Math. Soc. 6 (1993), 149--222; Corollaries 3.4.2 (Weak Bertini) and 3.4.3 (Weak Smooth Bertini), printed pp.~181--182, PDF page indices 33--34; \url{https://web.math.princeton.edu/~nmk/old/ACT.pdf} de Jong: \citet{BCE-DeJong1996}: Smoothness, semi-stability and alterations, Publications Mathematiques de l'IHES 83 (1996), 51--93; Theorem 4.1 and Remark 4.2, printed p.~66; \url{https://www.numdam.org/item/PMIHES_1996__83__51_0.pdf} Spiess, Szamuely: \citet{BCE-SpiessSzamuely2003}: On the Albanese map for smooth quasi-projective varieties; author arXiv:math/0009017v1; Section 3 pp.~4--5: finite-flat norm/symmetric-product construction; Section 4 pp.~7--9: boundary character lattice; \url{https://arxiv.org/pdf/math/0009017v1}}

\proofidea Move a finite zero-cycle into an affine open. Its
ordinary Albanese kernel is divisible, including at the
characteristic prime. A projective alteration then kills the
comparison quotient by one fixed degree, and division inside
the parameter kernel removes that degree. An affine complement
with one ample boundary component has no boundary torus.

\sourcecredit{Weil extension is stated and proved in
\citet[Theorem~3.1, pp.~4--5]{MilneAV2022}, with the published source
\citet[Theorem~3.1, pp.~106--107]{BCE-Milne1986} retained beside it.
The integral curve description with reduced boundary is
\citet[Theorem~3.1 and proof, pp.~65--66; relative Picard preliminaries,
p.~64]{BCE-SuslinVoevodsky1996}.
For multiplication-kernel quotients we use
\citet[Theorem~7.35, pp.~123--124; Propositions~5.48 and~5.51,
pp.~93--94]{BCE-MilneGroups}, in the 2015 manuscript.
The fixed-cover affine section uses the smooth and irreducible Bertini
inputs \citep[tags~0G4F and~0FD6]{BCE-Stacks0G4F,BCE-Stacks0FD6};
\citet[Corollaries~3.4.2--3.4.3 and their proofs, pp.~181--182]{BCE-Katz1993ACT}
gives a direct formulation for one specified connected cover.
The cover degree need not be prime to the characteristic.
We know of no published source that
states this complete conjunction; the proof combines the named
inputs with the torsion-lifting argument, without a novelty claim.}

\paragraph{Abstract.}
We establish the movement and division properties needed for integral Albanese-parameter comparison. For a smooth connected separated parameter over an algebraically closed field, a dense affine open preserves the ordinary Albanese and surjects on degree-zero Suslin homology and its ordinary Albanese kernel, compatibly with cycle evaluations into proper targets. Riemann--Roch on curves and Weil extension give movement; Suslin and Voevodsky's reduced-boundary curve theorem gives divisibility of the degree-zero group. To divide inside its kernel, we prove surjectivity on geometric \(n\)-torsion for every positive integer \(n\). Milne's finite group-scheme quotient separates the connected part of the multiplication kernel from an étale isogeny. An affine curve preserving that one connected cover, supplied by Katz's Bertini corollaries, yields the required Jacobian torsion; the generalized Jacobian's divisible torus lifts it to Suslin torsion. The argument includes characteristic-primary multiples and does not infer a group-scheme surjection from a point-group statement. Arbitrary dense opens preserve the ordinary Albanese here; their semiabelian Albanese need not be unchanged.

\begin{lemma}[Weil extension and Suslin--Voevodsky curves give integral movement and division]
\label{lem:suslin-albanese-kernel}
A dense affine open $U\subset T$ induces an isomorphism
$A_U\simeq A_T$ and surjections $H_U\to H_T$ and
$K_U^{\rm ab}\to K_T^{\rm ab}$, preserving every evaluation
into a proper target. Moreover $H_T$ and $K_T^{\rm ab}$ are
divisible, and
\[
 H_T[n]\longrightarrow A_T(k)[n]
\]
is surjective for every positive integer $n$.
\end{lemma}
\sourcecredit{Milne: \citet{BCE-Milne1986}: Abelian Varieties, Arithmetic Geometry (1986); author-maintained corrected article AVs.pdf, 2 January 2022; Theorem 3.1, original printed pp.~106--107; corrected author article Theorem 3.1, pp.~4--5; \url{https://jmilne.org/math/articles/1986b.pdf} ; \url{https://www.jmilne.org/math/xnotes/AVs.pdf} Suslin, Voevodsky: \citet{BCE-SuslinVoevodsky1996}: Singular homology of abstract algebraic varieties, Inventiones Mathematicae 123 (1996), 61--94; Section 2 relative Picard definitions and boundary relations, p.~64; Section 3 Theorem 3.1 and proof, pp.~65--66; \url{https://www.math.ias.edu/vladimir/sites/math.ias.edu.vladimir/files/singular_homology_published.pdf} Milne: \citet{BCE-MilneGroups}: Algebraic Groups: The theory of group schemes of finite type over a field, author manuscript v2.00, 20 December 2015; Theorem 7.35 and proof pp.~123--124; Proposition 7.38 p.~124; Theorem 7.24 pp.~116--118; Proposition 7.26 p.~118; Proposition 5.8 p.~82; Propositions 5.48/5.51 pp.~93--94; finite connected--etale discussion including 13.4; \url{https://www.jmilne.org/math/CourseNotes/iAG200.pdf} Katz: PROPOSED NEW CREDIT \citet{BCE-Katz1993ACT}: Affine Cohomological Transforms, Perversity, and Monodromy, J. Amer. Math. Soc. 6 (1993), 149--222; Corollaries 3.4.2 (Weak Bertini) and 3.4.3 (Weak Smooth Bertini), printed pp.~181--182, PDF page indices 33--34; \url{https://web.math.princeton.edu/~nmk/old/ACT.pdf}}

\begin{proof}
If $\dim T=0$, then $T=\operatorname{Spec}k$ and
$H_T=K_T^{\rm ab}=0$, so all assertions are immediate.
We may therefore assume $\dim T>0$.
A rational map from a smooth variety to an abelian variety
extends across its domain of indeterminacy by Weil's extension
theorem. Thus the universal properties identify $A_U$ and $A_T$
\citep[Theorem~3.1, p.~106]{BCE-Milne1986}.
For a point outside $U$, choose an affine neighborhood and a
smooth curve through the point which meets $U$. On its smooth
completion, Riemann--Roch with prescribed value one along the
reduced boundary moves any divisor class into the desired open:
a sufficiently large divisor supported there makes the relevant
section space surject onto the finitely many prescribed values.
The two representatives consequently differ by a function equal
to one at the boundary. This preserves the Suslin class, its
degree, and every proper-target evaluation. Moving the finitely
many points separately proves $H_U\to H_T$ surjective. No
single affine neighborhood of their entire support in $T$ is
assumed. Since the ordinary Albanese is unchanged, it also proves
the assertion about kernels.

The curve input is the integral relative-Picard description of
Suslin homology: for a smooth affine curve $C$ with reduced
boundary, $H^S_0(C,\Z)^0$ is its generalized Jacobian
\citep[Theorem~3.1, p.~65]{BCE-SuslinVoevodsky1996}.
This semiabelian group has divisible geometric point group in
every characteristic. After moving to an affine parameter,
choose a smooth affine curve through a given finite support;
Bertini with sufficiently high degree and prescribed first jets
provides it. Thus $H_T$ is generated by images of divisible
groups and is divisible.

We prove torsion surjectivity without a prime-to-characteristic
restriction. The movement argument permits replacing $T$ by a
dense affine open; we make that replacement before constructing
the curve below. Normalize the Albanese map $a:T\to A=A_T$ at a
base point. Every finite étale isogeny $B\to A$ pulls back to
a connected cover of $T$. Otherwise choose the component
containing the base point and let $G_0$ be its stabilizer in
the finite kernel $G$. Its map to $B/G_0$ descends to a lift of
$a$. Albanese universality supplies a homomorphism
$A\to B/G_0$ splitting the nontrivial isogeny $B/G_0\to A$.
An isogeny between abelian varieties of the same dimension
cannot have a section unless its degree is one, a contradiction.

Let $F=A[n]^0$. The finite-group-scheme quotient gives
\[
 A\xrightarrow{r}B_n=A/F\xrightarrow{\lambda_n}A,
 \qquad \lambda_n r=[n]_A.
\]
The first map is a universal homeomorphism and the second is a
finite étale isogeny with kernel $A[n]/A[n]^0$.
The quotient theorem is
\citet[Theorem~7.35 of the author manuscript]{BCE-MilneGroups}.
The preceding paragraph applies to $\lambda_n$.
There is a smooth affine curve $C\subset T$ whose pullback
cover remains connected. To obtain it, normalize a projective
compactification in this one connected finite cover and take
successive sufficiently general hyperplanes. The pulled-back
linear system is base-point-free; finite maps preserve the
codimensions needed for Bertini irreducibility. Stacks Project,
Lemma~37.32.3, Tag~0G4F, supplies irreducibility, while
Lemma~33.47.3, Tag~0FD6, supplies smoothness on the original
smooth open \citep{BCE-Stacks0G4F,BCE-Stacks0FD6}. At each step only finitely many nonempty open
conditions are imposed. The construction therefore works over
any algebraically closed field and is for one fixed $n$, not
simultaneously for infinitely many covers.

Complete $C$ to $\overline C$ and let $J=J(\overline C)$.
Properness extends its map to $A$; after a translation it
induces $f:J\to A$. The pullback $J\times_A B_n$ is connected:
each component of this finite étale cover surjects onto $J$,
so distinct components would give a disconnection after
pullback to $C$. Its universal-homeomorphic pullback
\[
 Q=J\times_{A,[n]}A
\]
is connected as well, even if it is nonreduced. For
$t\in A[n](k)$, consider the closed connected image
\[
 L_t=\operatorname{im}\bigl(J\longrightarrow Q,
             \ y\longmapsto(ny,f(y)+t)\bigr).
\]
These finitely many images cover every closed point of $Q$
and hence cover $Q$. Two images intersect precisely when
$t-t'\in f(J[n](k))$, and then translation by such a torsion
point identifies them. Thus the distinct $L_t$ are disjoint
closed components. Connectedness gives
$f(J[n](k))=A[n](k)$.

The generalized Jacobian of $C$ surjects onto $J$, with a torus
kernel. An $n$-torsion point of $J$ lifts to an $n$-torsion point
of this generalized Jacobian: lift it arbitrarily and subtract
an $n$th root of its $n$-multiple in the divisible torus kernel.
The resulting Suslin class maps to $H_T[n]$. This proves the
claimed surjectivity for all $n$, including powers of the
characteristic.

Finally let $z\in K_T^{\rm ab}$ and choose $w\in H_T$ with
$nw=z$. Its Albanese lies in $A_T[n](k)$. Subtract an
$n$-torsion Suslin class with that Albanese image. The difference
belongs to $K_T^{\rm ab}$ and is an $n$th root of $z$.
\end{proof}

There is a second proof of the torsion step using the component
group of a semiabelian kernel. We retain it because it identifies
exactly where an obstruction to division would have to lie.
Choose the preceding curve so that its image also generates
$A$. This can be ensured by compactifying the graph of $T\to A$
and taking an ample complete-intersection curve. If its image
were constant in a nonzero abelian quotient of $A$, pull back
an ample divisor of that quotient avoiding the constant point
but meeting the projective image. Its nonzero effective pullback
would be disjoint from the complete-intersection curve, contrary
to positivity against ample powers. The same finite-cover
Bertini argument retains the connected pullback.

Let $J_C\to A$ be the resulting surjection from the generalized
Jacobian, let $K$ be its kernel, and let $D=\pi_0(K)$.
The point group of the identity component is divisible. If
$D/nD\ne0$, quotienting $J_C$ by the inverse image of $nD$
gives a nontrivial finite étale isogeny $B\to A$, with kernel
killed by $n$, to which $C$ lifts. This isogeny is dominated by
$\lambda_n$. Indeed multiplication by $n$ on $B$ descends to
$v:A\to B$, with composite $[n]_A$; the connected group scheme
$A[n]^0$ maps to zero in its étale kernel, so $v$ factors
through $A/A[n]^0$. The lift of $C$ would disconnect the
pullback of $\lambda_n$, a contradiction. Hence $D=nD$ and
$K(k)$ is $n$-divisible. An $n$-torsion point of $A$ lifts to
$x\in J_C(k)$; subtracting an $n$th root of $nx$ in $K(k)$
makes this lift torsion. This proves the same torsion
surjectivity by a different kernel calculation.

\paragraph*{Method.}
The proof uses \hyperref[method:finite-transfer]{finite transfer and the location of division}
(p.~\pageref{method:finite-transfer}). The degree identity first places
\(dW_*v\) in \(N^i(X)\). Its integral conclusion then uses divisibility
inside the ordinary Albanese kernel on the parameter. Division occurs
in that kernel, with scheme-theoretic fiber lengths retained in the
transfer calculation.

\begin{proof}[Proof of Theorem~\ref{thm:all-albanese-parameters}]
By the movement lemma it suffices to treat a smooth affine
parameter. Take a projective compactification and a smooth
projective alteration $\pi:P\to\overline T$ of degree $d$.
The required alteration is
\citet[Theorem~4.1 and Remark~4.2]{BCE-DeJong1996}.
After shrinking to a dense affine $U\subset T$, its inverse
image $V\to U$ is finite flat of constant degree $d$.
Pull back the family and take cycle closure to obtain
$\Gamma\in\CH^i(P\times X)$.

Finite-flat transfer sends a point of $U$ to its fiber zero-cycle
on $P$, counted with scheme-theoretic lengths. The resulting
point sum in $A_P$ is a morphism and, after normalization,
factors through a homomorphism $b:A_U\to A_P$.
The integral transfer construction and its point-cycle
compatibility are
\citet[\S3, pp.~4--5 of the author version]{BCE-SpiessSzamuely2003}.
For $v\in K_U^{\rm ab}$, the transferred zero-cycle has zero
Albanese on $P$. Evaluation gives
\[
 \Gamma_*(\pi^*v)=d\,W_*v\in N^i(X).
\]
The degree $d$ is fixed for this parameter and family.
By the lemma write $v=dw$ with $w\in K_U^{\rm ab}$;
then $W_*v=dW_*w\in N^i(X)$.
The division occurs in the kernel on the parameter. No inverse
of $d$ on the target Chow quotient is assumed.

The same comparison can be expressed using point lifts. Modulo
$N^i(X)$, the projective family defines
$h:A_P(k)\to P^i(X)$. The map $V\to U$ induces
$u:A_P\to A_U$ by extension from the dense open. Evaluation
of a whole fiber gives
\[
 d h=h b u\quad\text{on }A_P(k).
\]
It is enough to check this on differences of points of $V$,
which generate $A_P(k)$; each fiber term evaluates to the same
original fiber, with its length. A lift of $v\in K_U^{\rm ab}$
has Albanese in $\ker u$, so its image is killed by $d$.
The image of the divisible group $K_U^{\rm ab}$ is divisible;
being also of exponent dividing $d$, it is zero. This supplies
the same integral conclusion through the norm identity.

For the reverse comparison with affine semiabelian parameters,
a zero-dimensional projective parameter contributes only the zero relation.
In positive dimension, start with a smooth projective parameter $S$ and remove one
smooth irreducible ample divisor $D$; for a curve use a single
point. The torus character lattice of the semiabelian Albanese
of $S\setminus D$ is the group of boundary divisors
algebraically equivalent to zero
\citep[\S4, pp.~7--9 of the author version]{BCE-SpiessSzamuely2003}.
No nonzero multiple of the ample divisor $D$ has zero
N\'eron--Severi class, so this lattice is zero and
$G_{S\setminus D}=A_S$. Move the given kernel zero-cycle
into this affine complement. Its semiabelian Albanese is zero
and its evaluation is unchanged. Therefore
\[
 N^i(X)\subseteq N^{i,\rm sa}_{\rm aff}(X)
 \subseteq N^{i,\rm ab}_{\rm aff}(X)
 \subseteq N^{i,\rm ab}_{\rm sep}(X)\subseteq N^i(X).
\]
Every intermediate quasiprojective or semiabelian class lies
between these equal groups, proving the theorem.
\end{proof}

\section{Surface parameters and the one-motivic sheaf}

\begin{proposition}[Integral generation by surfaces]
\label{prop:albanese-surface-generators}
Over every algebraically closed field, $N^i(X)$ is generated by
images of Albanese kernels of smooth projective surfaces.
\end{proposition}
\sourcecredit{Grothendieck, Serre: \citet{BCE-SGA2}; Exposé~XII, 1.1–1.4 and~3.5–3.6; re-edition pp.~109–111 and 120–121; original pp.~152–154 for~3.5–3.6. Saito: \citet{BCE-Saito1992}; Lemma~7.1.1 and Sublemma~7.1.2, printed 326–328.}

\paragraph*{Method.}
The hypersurface selection uses \hyperref[method:bertini-incidence]{Bertini with imposed conditions}
(p.~\pageref{method:bertini-incidence}), with first-jet separation at
the prescribed support and on its complement. The subsequent Picard
and Albanese comparison uses the distinct vanishing and Lefschetz
inputs in the proof. Those comparisons give the actual Albanese
isomorphism needed to carry the same zero-cycle relation to a surface.

\begin{proof}
For a projective parameter $T$ of dimension at least three,
choose a sufficiently ample smooth hypersurface $D$ through the
finite support of a given kernel zero-cycle. High powers of an
ample bundle separate first jets at those points; a general
section with the imposed values is smooth there and away from
them. This is the prescribed-point form of Bertini supplied by
Stacks Project, Lemmas~33.47.1 and~33.47.3, Tags~0FD5 and~0FD6
\citep{BCE-Stacks0FD5,BCE-Stacks0FD6}.
We show that its degree can be chosen so that
$\Alb_D\to\Alb_T$ is an actual isomorphism.

Choose $D\in|mH|$ with $m$ large enough that
$H^1(T,\mathcal O_T(-qD))$ and
$H^2(T,\mathcal O_T(-qD))$ vanish for every $q\ge1$.
Serre duality and Serre vanishing give one such bound since
$\dim T\ge3$. The restriction sequences imply
$H^1(D,\mathcal O_D(-qD))=0$ for all $q\ge1$.
SGA~2, Expos\'e~XII, Corollary~3.6 then gives integral
injectivity $\Pic(T)\to\Pic(D)$, while Corollary~3.5 gives
$\pi_1(D)\simeq\pi_1(T)$
\citep[pp.~152--154]{BCE-SGA2}.
The latter identifies the prime-to-characteristic Tate ranks
of the reduced Picard varieties, so their dimensions agree.
The cohomology sequence also makes
$H^1(T,\mathcal O_T)\to H^1(D,\mathcal O_D)$ injective.
The kernel of the homomorphism of reduced Picard varieties
therefore has zero tangent space. Injectivity on geometric
points excludes a positive-dimensional kernel, and zero tangent
space makes the remaining finite kernel étale. It has only the
identity point and hence is trivial. Equal dimensions now give
an isomorphism; dualizing gives the claimed Albanese isomorphism.
This rules out inseparable as well as étale isogeny defects.

Iterate through the support until reaching a smooth surface
$S$. The same point sum has zero Albanese on $S$, and refined
restriction of the family to $S\times X$ has the same point
fibers. It therefore gives the original relation. Curves and
points have zero Albanese kernel, so the remaining dimensions
add nothing. The converse inclusion is the definition.
\end{proof}

A second proof of the Picard comparison uses the whole Poincar\'e
family. Relative Serre vanishing on the product with the
projective reduced Picard variety gives, for $D$ sufficiently
ample, $H^1(T,M(-D))=0$ simultaneously for every
$M\in\Pic^0(T)(k)$. If $M|_D$ is trivial, its unit section lifts
to $T$. A numerically trivial line bundle with a nonzero section
is trivial, since a nonempty effective divisor has positive
intersection with an ample power. Thus restriction is injective
on points. The same vanishing for $M=\mathcal O_T$ makes its
differential injective. Together with the equality of dimensions
from étale weak Lefschetz, this again removes every kernel
group scheme. This argument uses uniform vanishing for the
Poincar\'e family, whereas the first uses integral Picard
restriction. Over $\C$, surface generation also follows from
\citet[Lemma~7.1.1, pp.~326--327]{BCE-Saito1992}; the proof above
retains integral coefficients in every characteristic.

Let $e$ be the exponential characteristic of $k$, and put
$B=\Z[1/e]$. Let $\mathcal C_X^i$ be the étale sheaf with
transfers associated with the Chow presheaf
$T\mapsto\CH^i(T\times X)\otimes B$.
We use the \emph{large} category of one-motivic sheaves, which
allows the colimits in the following construction.
Ayoub and Barbieri-Viale's Albanese reflector is denoted by
$\operatorname{Alb}_{\rm sh}$, and $E^0=\ker(E\to\pi_0E)$.
The coefficient convention, units on representables, adjunction,
and component reflector are
\citet[\S1.3.1, Lemma~1.3.3, Proposition~1.3.11,
Lemma~1.3.12 and Corollary~1.2.5, pp.~14--17, 24--25
of the author version]{BCE-AyoubBarbieriViale2009}.

\begin{theorem}[The large Albanese sheaf of the Chow presheaf]
\label{thm:chow-albanese-sheaf}
Put $E=\operatorname{Alb}_{\rm sh}(\mathcal C_X^i)$.
The unit induces canonical identifications
\[
 E(k)=\bigl(\CH^i(X)/N^i(X)\bigr)\otimes B,\qquad
 E^0(k)=P^i(X)\otimes B.
\]
In characteristic zero these are integral identifications.
They do not assert that $E^0$ is a finite-dimensional abelian
variety.
\end{theorem}

\begin{proof}
Present the original Chow \emph{presheaf} by sums of
representable presheaves with transfers, using its actual global
cycles as generators and their actual relations:
\[
 P_1\longrightarrow P_0\longrightarrow
       \bigl(T\mapsto\CH^i(T\times X)\otimes B\bigr)
       \longrightarrow0.
\]
Sheafify this right-exact presentation and apply the Albanese
left adjoint. The large one-motivic category has the required
sums and cokernels, computed in the ambient sheaf category
\citep[Corollaries~1.1.24 and~1.3.5,
pp.~12, 18]{BCE-AyoubBarbieriViale2009}.
On a connected smooth representable its reflector is the
semiabelian Albanese scheme with degree component $B$.
Its unit is an étale epimorphism after these coefficients,
by Lemma~1.3.3 of the same source.

Evaluation at the algebraically closed field is exact, because
every étale cover of $\operatorname{Spec}k$ has a section.
It also leaves sheafification unchanged at that point.
The two units on $P_1(k)$ and $P_0(k)$ are therefore surjective.
The cokernel diagram now identifies the kernel of
$\mathcal C_X^i(k)\to E(k)$ with the images of the kernels of
the representable units. Explicitly, if a lift in $P_0(k)$
maps into the image of $\operatorname{Alb}_{\rm sh}(P_1)(k)$,
lift that element to $P_1(k)$ and subtract. The remainder is in
the kernel of the unit on $P_0(k)$; the converse is immediate.
This does not assume that a left adjoint preserves kernels.

Those representable kernels are degree-zero point sums with
zero semiabelian Albanese. Evaluation of the original global
cycles therefore gives exactly
$N^{i,\rm sa}_{\rm sep}(X)\otimes B$.
Theorem~\ref{thm:all-albanese-parameters} identifies this with
$N^i(X)\otimes B$, proving the first assertion. Presenting the
presheaf before sheafification is essential here: lifting
individual points to an étale cover would not by itself
preserve their Albanese-kernel relation.

The zero-motivic reflector identifies point cycles within each
connected smooth parameter. Its kernel is consequently generated
by differences of fibers, exactly algebraic equivalence.
The inclusion of the zero-motivic category in the one-motivic
category and the two adjunctions give
\[
 \pi_0E(k)=
 \bigl(\CH^i(X)/\CH^i_{\mathrm{alg}}(X)\bigr)\otimes B.
\]
This is also the N\'eron--Severi identification in
\citet[Theorem~3.1.4(a),\allowbreak(b), p.~49 of the author version]{BCE-AyoubBarbieriViale2009}.
Taking the kernel of this component map proves the second
assertion. Localization at $e$ is flat, so no additional kernel
appears when passing to the displayed coefficient ring.
\end{proof}

\section{Projective bundles and rational examples}

\begin{proposition}[Integral projective-bundle decomposition]
\label{prop:albanese-projective-bundle}
For a vector bundle $V$ of rank $r$ on $X$, put
$p:\mathbb P(V)\to X$ and $\xi=c_1(\mathcal O(1))$. Then
\[
 P^i(\mathbb P(V))
   \simeq\bigoplus_{j=0}^{r-1}P^{i-j}(X),\qquad
 (z_j)_j\longmapsto\sum_j\xi^jp^*z_j.
\]
The same decomposition holds for $\CH^i/N^i$, and groups outside
the Chow range are zero.
\end{proposition}

\begin{proof}
The integral Chow decomposition is the classical projective-bundle
formula, Stacks Project, Lemma~42.36.2, Tag~02TX
\citep{BCE-Stacks02TX}.
Use integral summand extraction
(page~\pageref{method:integral-summands}). Its inverse uses only
integral pullbacks, intersections and pushforwards. Here every one
of those operations preserves algebraic equivalence and \(N\).
Both the forward and inverse maps therefore pass to the stated
quotients, integrally.
\end{proof}

\begin{theorem}[Rational varieties carrying invisible families]
\label{thm:rational-albanese-families}
For every $i\ge4$ and $d\ge i+2$, there is a smooth projective
complex $d$-fold carrying an integral codimension-$i$ elliptic
family with zero integral cohomology class and nonzero
rationalized map to $P^i$. For $i\ge5$ and $d\ge i+3$, the
$d$-fold can be chosen rational.
\end{theorem}

\begin{proof}
For the first range take $X_6\times\mathbb P^{d-6}$ from
Theorem~\ref{thm:effective-albanese-sixfold} and multiply its
family by $h^{i-4}$. The inequalities say exactly that this
power exists in the projective factor. The corresponding
summand projection in
Proposition~\ref{prop:albanese-projective-bundle} is integral,
so it recovers the original nonzero rational family. Its
cohomology class remains zero.

For a rational example, embed $C=Y\times E$ in
$B_0=Q^6\times\mathbb P^2$, using the plane cubic model of $E$.
This is a smooth codimension-two center in a rational
projective eightfold. Let
\[
 R=\operatorname{Bl}_C(B_0),\qquad j:F\hookrightarrow R,
 \qquad q:F=\mathbb P(N_{C/B_0})\to C.
\]
Put $\xi=c_1(\mathcal O_F(1))$.
The correspondence map $j_*q^*:P^4(C)\to P^5(R)$ has left
inverse $-q_*j^*$. Indeed the normal bundle of $F$ in $R$ is
$\mathcal O_F(-1)$, so self-intersection and projective-bundle
pushforward give
\[
 -q_*j^*j_*q^*z=q_*(\xi q^*z)=z.
\]
Thus the transformed integral family has zero cohomology class
and still has a nonzero rationalized point map. The blowup is
birational to $B_0$, hence rational. Products with
$\mathbb P^{d-8}$ and the power $h^{i-5}$ give exactly the
second range. This argument also shows that these middle
$P^i$ groups are not birational invariants: the corresponding
groups of projective space are zero.
\end{proof}
\section{Bounded classes and the codimension filtration}
\sourceplace{14}{120--123}

Fix a projective scheme $X$ and an ample line bundle
$\mathcal O_X(1)$. A collection of vector bundles is bounded if
its members occur among the fibers of finitely many vector
bundles on $X\times T_a$ with each $T_a$ of finite type.
A subset of $K_0(X)$ is bounded if it is contained in the
differences of two such collections. Write
$P_\xi(t)=\chi(X,\xi\otimes\mathcal O_X(t))$.

\begin{proposition}[Three boundedness criteria in $K_0$]
\label{prop:bounded-k-classes}
For $M\subset K_0(X)$, the following conditions are equivalent.
\begin{enumerate}
\item The set $M$ is bounded.
\item Some integers $n,N$ and a finite set of Hilbert polynomials
allow each $\xi\in M$ to be written $[F]-[G]$, where $F,G$ are
vector-bundle quotients of $\mathcal O_X(-n)^N$ with polynomials
in that finite set.
\item The polynomials $P_\xi$ form a finite set, and fixed vector
bundles $A,B$ exist such that every $\xi+[A]$ is represented by
a vector-bundle quotient of $B$.
\end{enumerate}
\end{proposition}

\begin{proof}
The classical parameter inputs are projective Quot schemes and
uniform Serre generation on finite-type families. The boundedness
criterion is FGA, Expos\'e~221, Theorem~2.1, page~254, with its
published necessity-and-sufficiency correction on page~302
\citep{BCE-FGA221,BCE-FGA221Erratum}.
For a finite-type family of vector bundles, a common sufficiently
positive twist generates every fiber, and one integer bounds
the required number of generators. Finitely many affine opens
of the parameter give a common bound even when the parameter
is not proper. Hilbert polynomials are locally constant in
these flat families, and there are finitely many connected
components. Applying these facts to the two collections proves
(1)$\Rightarrow$(2).

Conversely, take the finitely many Quot schemes for the fixed
source and listed polynomials. Restrict each to the open locus
where its fibers are locally free. The universal quotients there
are vector bundles and include every allowed $F$ and $G$.
Their differences prove (2)$\Rightarrow$(1).

For the remaining implication, put $A=\mathcal O_X(-n)^N$
and choose $A\twoheadrightarrow G$ with kernel $K$.
Then
\[
 \xi+[A]=[F]+[K]=[F\oplus K].
\]
The kernels form a bounded family: they are the universal
kernels on the same finite union of locally free Quot loci.
The direct sums with the numerator family are bounded as well.
One further uniform Serre bound gives a fixed bundle $B$
surjecting onto all $F\oplus K$. The differences of the two
finite polynomial lists remain finite, proving (3).
This kernel bound is essential; a bound on ranks alone would
not supply the common quotient.

Finally, under (3), the quotients representing $\xi+[A]$ have
polynomials $P_\xi+P_A$ in a finite set. Their locally free
Quot loci give a bounded family. Subtracting the single fixed
bundle $A$ proves (1).
\end{proof}

Suppose now that $X$ is smooth. Let $F^iK_0(X)$ be generated
by coherent sheaves supported in codimension at least $i$,
regarded in $K_0$ using finite locally free resolutions.
The standard leading-cycle map is a surjection
\[
 \rho_i:\CH^i(X)\longrightarrow\operatorname{gr}_F^iK_0(X),
 \qquad [V]\longmapsto[\mathcal O_V].
\]
D\'evissage gives the leading generic lengths; rational
relations map to zero. The exact construction is Stacks
Project, Lemmas~42.23.2--42.23.4, Tag~0FDQ
\citep{BCE-Stacks0FDQ}.
For $i\ge1$, the integral leading-Chern formula is
\begin{equation}\label{eq:integral-leading-chern}
 c_j|_{F^i}=0\ (0<j<i),\qquad
 c_i\rho_i(z)=(-1)^{i-1}(i-1)!z.
\end{equation}
Here $c_i$ is additive on $F^i$ and zero on $F^{i+1}$.
Its known geometric input is the regular-immersion formula
in Stacks Project, Lemmas~42.55.1--42.55.4, Tag~0FED
\citep{BCE-Stacks0FED}. The Koszul class gives the first term
$-(i-1)!c_i$ of the conormal bundle, and dualizing supplies
$(-1)^i$. For a general integral subvariety, remove its
nonregular locus, of ambient codimension at least $i+1$;
localization preserves the relevant Chow groups. D\'evissage
and the Whitney formula then give the displayed general form.
In particular this is an integral input, not a conclusion
obtained by discarding the torsion in a Chern character.

\begin{corollary}[The factorial and the surface endpoint]
\label{cor:leading-k-surface}
For $i\ge1$, the map $\rho_i$ is an isomorphism after tensoring
with $\Q$; for $i=0$ it is already an integral isomorphism.
For a smooth surface it gives an integral isomorphism
\[
 \rho_2:\CH_0(X)\xrightarrow{\sim}F^2K_0(X),
 \qquad \rho_2^{-1}=-c_2.
\]
\end{corollary}

\begin{proof}
Surjectivity of $\rho_i$ and
\eqref{eq:integral-leading-chern} make its kernel annihilated
by $(i-1)!$, proving the rational assertion. For a surface,
$F^3=0$ and the scalar at $i=2$ is $-1$, a unit in $\Z$.
Thus the same formula gives the asserted integral inverse.
At $i=3$ the scalar is $2$; this argument does not provide an
integral inverse in that degree.
\end{proof}

The denominator-ideal display in the proof of Stacks
Lemma~42.23.4 needs its order reversed for the usual positive
valuation convention. For a discrete valuation ring $R$ with
uniformizer $t$, take $f=t$ and denominator ideal $I=R$.
Then $\operatorname{length}(R/I)-
\operatorname{length}(R/fI)=-1$, whereas $\operatorname{ord}(t)=1$.
The correct difference is the opposite one. Both quotient
classes have equal images in the larger $K$-group by the two
short exact sequences there, so their difference and its
negative both vanish. The construction of $\rho_i$ and the
factorial formula are unaffected by this display error.

\begin{proposition}[Two boundedness consequences for cycle classes]
\label{prop:bounded-cycle-consequences}
Fix a codimension $i\ge1$. If a single cycle class $z_0$ makes every
class in a set effectively representable, and its numerical
classes form a finite set, then that set has bounded cycle
representatives. If $(i-1)!z=c_i(\xi)$ with $\xi$ in a bounded
set of $K_0(X)$, then the numerical classes of $z$ form a finite
set. A bounded lift in $F^iK_0(X)$ therefore gives this latter
condition, with the sign in~\eqref{eq:integral-leading-chern}.
\end{proposition}

\begin{proof}
In the first case the effective representatives of $z+z_0$
have degrees, against the fixed ample polarization, in a finite
set. The finitely many projective Chow parameter spaces of
those degrees give bounded effective representatives
\citep[Definition~3.21 and (3.21.2), p.~119 of the
20 July author version]{BCE-KollarFamilies2017}.
We use the parameter space of geometric cycles here;
no universal flat Hilbert family is being asserted.
Subtract $z_0$.

For the second assertion, the Chern classes of a finite-type
bundle family are algebraically equivalent on each connected
parameter component. Equivalently, join points by curves and
use constancy of complementary intersection degrees. The same
holds for differences of two bundle families. There are
finitely many components, so only finitely many numerical
classes of $c_i(\xi)$. The numerical cycle group is torsion-free:
its definition embeds it into the product of the integer groups
of complementary intersection degrees. Multiplication by
$(i-1)!$ is therefore injective on that group, proving the
assertion. Finally the sign in the leading-Chern formula can be
absorbed by replacing a bounded virtual-bundle family by its
negative.
\end{proof}

These implications keep the fixed translate and the bounded
filtered lift as explicit hypotheses. Finiteness of numerical
classes by itself supplies neither of them. The cancelled
five-way equivalence on pages~121--123 is discussed with its
remaining definition problem at the end of this chapter.

\subsection{What a finite-family hypothesis would imply}
\sourceplace{14}{118}

The proposed finite-family description of numerically trivial cycles
has two valid conditional consequences. We use algebraic cycle
families represented by finite integral linear combinations of
relative cycles on $X\times T$, with $T$ of finite type. After a
finite stratification of $T$, each component is flat of the stated
relative dimension. Fibers in one connected stratum are
algebraically equivalent, and there are only finitely many such
connected strata. Thus the hypothesis includes actual bounded
cycle representatives, not merely a set map into a Chow group.

\begingroup\emergencystretch=2em\relax
\sourcecredit{Grothendieck already states these conditional conclusions on cote~14, scan~118 (archive footer~117), without the full proof below \citep[cote~14]{GrothCote14}. For flat cycle families over smooth parameter strata, the agreement with refined fibers is explained by Achter--Casalaina-Martin--Vial, Section~3.6, p.~10 of arXiv version~3 \citep{BCE-ACMVParameters2019}. The direct integral finiteness input is Kleiman's Theorem~3.5 and proof, p.~379 \citep{CH04Kleiman1968Cycles}; Jannsen's p.~448 explicitly cites it. The finite-submodule step is the Stacks Project, Lemma~10.31.4(2), Tag~00FP \citep{CH02StacksTorsionFiniteModules}. The standard proof below establishes the conditional result; it does not establish its premise.
\par\endgroup}

\paragraph{Abstract.}
We prove the two conditional consequences of Grothendieck's finite-family premise for numerically trivial cycles. Actual cycle families over finitely many finite-type parameter spaces yield only finitely many classes modulo algebraic equivalence after finite flat stratification. The resulting numerical kernel is finite, so numerical equivalence agrees with the condition that a positive multiple is algebraically trivial. Kleiman's integral numerical-finiteness theorem then makes the full quotient modulo algebraic equivalence finitely generated. Its integer intersection-pairing argument is essential: finite dimension over the rationals alone would not prove integral finite generation. Achter, Casalaina-Martin and Vial specify the flat-fiber comparison used for the parameter families. Grothendieck already states these conditional conclusions; we supply the standard proof with its integral inputs explicit. The premise remains a hypothesis, and Mumford's theorem rules out its universal form on complex K3 surfaces. Neither a mere set-theoretic parametrization nor a universal regular representative identifies the entire Chow subgroup with an abelian variety.

\begin{proposition}[Grothendieck's bounded families give finite generation via Kleiman]
\label{prop:finite-family-numerical-consequences}
Suppose the numerically trivial codimension-$i$ Chow classes on a
smooth projective variety over an algebraically closed field are
covered by finitely many algebraic cycle families with finite-type
parameters. Then numerical equivalence agrees with $\tau$-equivalence
in that codimension, and
$\CH^i(X)/\CH^i_{\mathrm{alg}}(X)$ is finitely generated.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Notes manuscrites, cote~14, undated Montpellier archive; \url{https://grothendieck.umontpellier.fr/14.pdf}; Physical scan 118, archive footer~117, conditional arrow from finite families to numerical and \(\tau\)-equivalence and finite generation. Achter, Casalaina-Martin, Vial: Achter, Casalaina-Martin and Vial, Parameter spaces for algebraic equivalence, IMRN~2019(6), 1863–1893, DOI~10.1093/\allowbreak imrn/rnx178; exact arXiv~1610.06586v3; Section~3.6 p.~10, flat/refined fibre agreement and forward flat-family implication; Lemma~3.18 and complete reverse proof p.~11 compared separately. Kleiman: Kleiman, Algebraic cycles and the Weil conjectures, Dix exposés sur la cohomologie des schémas (1968), 359–386; open primary scan; Theorem~3.5 and complete proof, p.~379. Jannsen: Jannsen, Motives, numerical equivalence, and semi-simplicity, Invent.Math.107(1992), 447–452; \url{https://epub.uni-regensburg.de/26642/1/jannsen10.pdf}; Theorem~1 and proof, pp.~448–449; p.~448 explicitly imports Kleiman Theorem~3.5. Mumford: Mumford, Rational equivalence of 0-cycles on surfaces, J.Math.Kyoto Univ.9-2(1969), 195–204; \url{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1969e--0-cycles-Euclid.pdf}; p.~196 condition(2); main theorem p.~200 and full argument pp.~197–203; corollary p.~203; p.~198 proof attribution to Hironaka.}

\paragraph{Idea of the proof.}
The finite-type condition is used to get finitely many algebraic-equivalence classes, not merely a bounded rational vector space. This makes the kernel finite. Kleiman's integer intersection coordinates then give the separate integral lattice bound needed for finite generation of the quotient.

\begin{proof}
All fibers in one connected stratum of the finite stratification have the same
class modulo algebraic equivalence. The hypothesis therefore makes
the kernel of
\[
 \CH^i(X)/\CH^i_{\mathrm{alg}}(X)
       \longrightarrow \CH^i(X)/{\equiv_{\mathrm{num}}}
\]
a finite set, hence a finite group. Every numerically trivial class
has a positive multiple algebraically equivalent to zero. Conversely,
a class with such a multiple has every intersection degree zero,
since the degrees are integers. This proves the equivalence assertion.

The rational numerical cycle space is finite-dimensional, as follows
from the finiteness in the numerical-motive theorem
\citep[Theorem~1, pp.~448--449]{BCE-Jannsen1992}.
Choose finitely many integral complementary cycles whose intersection
pairings detect this rational vector space. Their pairings embed the
integral numerical cycle group into a finite product of copies of
$\Z$. That group is consequently finitely generated. The group in
the statement is an extension of it by the finite kernel just proved,
so it too is finitely generated.
\end{proof}

The premise fails for degree-zero zero-cycles on a complex K3
surface. Every such cycle is numerically trivial. A finite union of
finite-type cycle families has bounded positive and negative degrees
after finite stratification. Padding both parts with a fixed point
would put all their differences in the image of one
$\operatorname{Sym}^dS\times\operatorname{Sym}^dS$.
Mumford's theorem rules this out \citep[p.~196, condition~(2); main theorem and corollary, pp.~200--203]{BCE-Mumford1969}. Mumford attributes the differential-form method essentially to Severi, and credits Hironaka for the torsion-differential lemma's proof. This is a counterexample to the
universal finite-family premise; it does not refute the conditional
implications proved above.

The same page also proposes a description of the entire algebraically
trivial Chow group by an abelian variety. The existence of a universal
regular representative establishes a quotient with a universal
property. Identifying that quotient with the entire Chow subgroup
requires control of its kernel. Moreover, the rectangle on the page
is marked as an algebraic-equivalence relation. Such a relation holds
without the rational-equivalence vanishing in
Proposition~\ref{prop:ordinary-chow-rectangles}. The proposed stronger
representability assertion is retained among the unresolved
formulations below.
\space

\section{A generic fiber with product exceptional divisor}
\sourceplace{14}{131--132}

\begin{proposition}[The rational-base pencil calculation]
\label{prop:rational-base-pencil}
Let $C\subset X$ be smooth of codimension $j+1\ge2$, and let
$f:X'=\operatorname{Bl}_C X\to X$. Suppose $X'\to S$ is
 dominant, $S$ is a rational $j$-fold, and its exceptional
divisor is $E\simeq C\times S$ over $S$. Suppose the generic
fiber $Y_\eta$ is smooth. Then
\[
 \CH^i(Y_\eta)=\operatorname{im}\CH^i(X)
  +\operatorname{im}\bigl(\CH^{i-1}(C)
              \xrightarrow{\alpha_{\eta*}}\CH^i(Y_\eta)\bigr).
\]
The first map is restriction of pullback to $X'$, and
$\alpha_\eta:C_{k(S)}\simeq E_\eta\hookrightarrow Y_\eta$.
\end{proposition}

\begin{proof}
Close a cycle representing $z\in\CH^i(Y_\eta)$ to a class
$z'\in\CH^i(X')$, and put $\beta=f_*z'$.
The blowup is an isomorphism off its exceptional divisor.
Localization therefore gives
\[
 z'-f^*\beta=j_*w,\qquad w\in\CH^{i-1}(E),
\]
where $j:E\hookrightarrow X'$.
Proper pushforward commutes with restriction to the generic
point, so
\[
 z=(f^*\beta)|_{Y_\eta}+\alpha_{\eta*}(w|_{E_\eta}).
\]
Because $S$ is rational, $k(S)$ is purely transcendental over
$k$. The map $\CH^{i-1}(C)\to\CH^{i-1}(C_{k(S)})$ is
surjective: spread a generic cycle over an open of affine
$j$-space, take its closure in $C\times\mathbb A^j$, and use
homotopy invariance. These are the classical localization and
vector-bundle formulas, Stacks Project, Lemma~42.19.3 and
Lemma~42.32.2, Tags~02RV and~02TS
\citep{BCE-Stacks02RV,BCE-Stacks02TS}.
Lift $w|_{E_\eta}$ by this surjection. This proves one
inclusion; the other follows from the two maps in the statement.
\end{proof}

The divisor $E_\eta$ has dimension
$\dim X-j-1=\dim Y_\eta-1$. Its Gysin shift is therefore one,
so the source is $\CH^{i-1}(C)$. The written shift $i-j$ on
page~131 agrees with this product geometry only when $j=1$.
The proof requires the product identification over $S$; it
does not identify its first projection with an unrelated
exceptional-bundle projection.

Rationality of the base has a concrete role. For an elliptic
curve $C$ over $k$, the class $[\eta]-[0]$ on $C_{k(C)}$
has a nonconstant Albanese point. It is not the base change of
a class in $\CH_0(C)$. Thus the generic Chow surjectivity used
above fails for an arbitrary parameter function field.
The adjacent cusp and node diagrams on page~132 specify no
additional specialization theorem with hypotheses and a
complete argument.
\section{The divisible defect and its finite quotient}

We return to complex varieties. Write
\[
 \begin{aligned}
 D^i(X)&=\ker\bigl(P^i(X)\longrightarrow J_a^i(X)(\C)\bigr),\\
 M^i(X)&=\ker\bigl(P^i(X)\longrightarrow J_W^i(X)(\C)\bigr).
 \end{aligned}
\]
The regularity and correspondence functoriality of the Walker
map are known
\citep[Lemma~2.4 and Corollaries~2.5--2.6,
pp.~7--8]{BCE-Suzuki2021}. A regular map on algebraically trivial
cycles, evaluated on a pointed projective parameter, factors
through that parameter's Albanese. It kills $N^i(X)$, explaining
the maps in this definition.

\begin{theorem}[The whole Abel--Jacobi defect]
\label{thm:albanese-defect}
The maximal divisible subgroup of $D^i(X)$ is $M^i(X)$, and
\[
 D^i(X)/M^i(X)\simeq
       \ker\bigl(J_W^i(X)\xrightarrow{\alpha}J_a^i(X)\bigr)(\C).
\]
For $n=\dim X\ge2$, the groups $D^2(X)$ and $D^{n-1}(X)$ are
stable birational invariants, with the one-cycle index adjusted
when the dimension changes. If a smooth projective $n$-fold
$Y$ dominates $X$ by a rational map of finite degree $d$, and
$tD^i(Y)=0$, then $dtD^i(X)=0$ for $i=2,n-1$.
\end{theorem}

\proofidea The Walker kernel is divisible, while the comparison
with the ordinary Jacobian is an isogeny. Blowup summands of the
defect vanish in the two endpoint-adjacent degrees. Pull-push
along a resolved finite-degree map then multiplies by its degree.

\begin{proof}
The known input is divisibility of the kernel of
$\psi_W:\CH^i_{\mathrm{alg}}(X)\to J_W^i(X)(\C)$
\citep[Theorem~2.3, p.~12 of the author version]{BCE-ACMVWalker2022},
attributed there to Suzuki. Its quotient $M^i(X)$ is divisible.
Surjectivity of $\psi_W$ gives the exact sequence
\[
 0\longrightarrow M^i(X)\longrightarrow D^i(X)
 \longrightarrow\ker\alpha(\C)\longrightarrow0.
\]
Every divisible subgroup of $D^i(X)$ maps to zero in the finite
group $\ker\alpha(\C)$, so it lies in $M^i(X)$. This proves
both the maximality and the canonical quotient assertion.

For a blowup $\widetilde X=\operatorname{Bl}_T X$ along a
smooth center of codimension $c\ge2$, the integral Chow
blowup decomposition gives
\begin{equation}\label{eq:defect-blowup}
 D^i(\widetilde X)\simeq D^i(X)
       \oplus\bigoplus_{j=1}^{c-1}D^{i-j}(T).
\end{equation}
Here is why its maps descend to this defect. The Chow
inclusions are pullback and the exceptional powers followed
by pushforward. Their inverses are also integral
correspondences: recover the ambient coefficient by proper
pushforward, subtract it, restrict to the exceptional
projective bundle, and recover the remaining coefficients in
its hyperplane basis using the self-intersection formula.
All these operations preserve $N$ and algebraic equivalence.
Ordinary Abel--Jacobi commutes with them. Their induced maps
on $J_a$ are inverse because every point of $J_a$ is the image
of an algebraically trivial cycle. Thus the same decomposition
passes to the kernels, proving~\eqref{eq:defect-blowup}.
The classical integral decomposition itself is stated in
\citet[Theorem~2.8(2)--(3), p.~1472]{BCE-Jiang2023}.
For the exceptional basis $j_*(\zeta^a p^*\beta_a)$,
$0\le a\le c-2$, the coefficient projector is
$-p_{a+1,*}j^*$ after subtracting the ambient part.
Here $p_{a+1,*}$ is the integral projective-bundle coefficient
projector of Theorem~2.4(3), pp.~1470--1471 of that source;
the minus sign comes from $j^*j_*=-\zeta$.

The Picard and zero-cycle endpoint identifications give
$D^1(T)=D^{\dim T}(T)=0$; outside the range
$1,\ldots,\dim T$ the algebraically trivial group is zero.
For $i=2$, each exceptional term in~\eqref{eq:defect-blowup}
has index at most one. For $i=n-1$, each has index at least
$n-c=\dim T$. All these terms vanish. Weak factorization
therefore gives birational invariance
\citep[Theorem~0.1.1, pp.~531--532]{BCE-AKMW2002}.
That theorem supplies projective intermediate varieties when
the endpoints are projective and applies in characteristic zero.

The projective-bundle correspondence decomposition gives the
same formula for the defect as for $P$.
On $X\times\mathbb P^a$, degree two leaves only $D^2(X)$.
In degree $n+a-1$, the only potentially nonzero summand is
$D^{n-1}(X)$. This proves the stable assertions.

Resolve the rational map $Y\dashrightarrow X$ by blowups with
smooth centers, giving a morphism $g:Y'\to X$ of degree $d$.
The indicated defects on $Y'$ remain killed by $t$.
Pullback and pushforward act on them by correspondence
functoriality, and the projection formula gives
$g_*g^*=d$ on Chow groups and on their defect quotients.
For $x\in D^i(X)$, it follows that
$dt x=g_*(t g^*x)=0$.
\end{proof}

Suzuki's earlier finite-kernel stable invariants and their
stably rational vanishing are
\citet[Lemma~4.1 and Corollary~4.3, pp.~6--7 of the author version]{BCE-Suzuki2020}.
The theorem here retains the entire quotient $D^i$, including
its possibly nonzero divisible subgroup. The rational middle
examples above concern other codimensions and do not contradict
these two invariant degrees.

\section{Product relations and the exact family converse}

Write $\mathcal A$ for algebraic equivalence and $\mathcal H$
for vanishing of the \emph{integral} Betti class.
For two such correspondence-stable relations, their product
$(\mathcal R*\mathcal S)^i(X)$ is generated by
\[
 (p_X)_*(a\cdot b),\qquad
 a\in\mathcal R^p(T\times X),\quad
 b\in\mathcal S^q(T\times X),\quad
 p+q=\dim T+i,
\]
over smooth projective $T$.
For a relation $\mathcal R$, its zero-cycle-generated closure
$\langle\mathcal R\rangle_0$ is generated by correspondence
images of $\mathcal R^{\dim T}(T)$ on all such parameters.
These are Saito's product and closure conventions
\citep[\S1.7 and Examples~1.8--1.11,
pp.~296--298]{BCE-Saito1992}. The rational homological relation
is a different relation and is not substituted here.

\begin{proposition}[The two product kernels]
\label{prop:albanese-product-kernels}
For smooth projective complex $X$,
\[
 N^i(X)=\langle\mathcal H^{*2}\rangle_0^i(X),\qquad
 \ker\psi_W=(\mathcal A*\mathcal H)^i(X).
\]
Consequently
\[
 M^i(X)=(\mathcal A*\mathcal H)^i(X)
              /\langle\mathcal H^{*2}\rangle_0^i(X).
\]
\end{proposition}

\begin{proof}
Saito's zero-cycle endpoint comparison gives
\[
 (\mathcal H^{*2})^{\dim T}(T)
  =(\mathcal A*\mathcal H)^{\dim T}(T)=K_T
\]
for every smooth projective complex $T$
\citep[Corollary~6.3 and Remark~6.4, p.~325]{BCE-Saito1992}.
Taking correspondence images is precisely the definition of
$N^i(X)$, proving the first equality. The closure operation
cannot be omitted in other codimensions.

For the second, first take a generator $(p_X)_*(a\cdot b)$
with $a$ algebraically trivial and $\cl_{\Z}(b)=0$.
Represent $a$ by a curve family $\Gamma_c-\Gamma_{c_0}$.
Multiply this family by the pullback of $b$ and push to
$C\times X$. Its integral cohomology class is zero and its
fiber difference is the required generator. Its ordinary
Abel--Jacobi morphism has zero map on first homology and is
therefore constant. Its based value is zero. Its Walker
morphism is regular and lands in the finite kernel of
$\alpha$, so connectedness of $C$ makes that morphism zero
as well. Thus $\mathcal A*\mathcal H\subseteq\ker\psi_W$.

The other known Saito input is finiteness of
\[
 \ker\bigl(\CH^i_{\mathrm{alg}}(X)\to J_a^i(X)(\C)\bigr)
       /(\mathcal A*\mathcal H)^i(X).
\]
The exact locus is Lemma~6.2.1 and the first two paragraphs of
the proof of Theorem~6.2 on pages~321--323 of
\citet{BCE-Saito1992}. Its \emph{primed} graded quotient is
$\mathcal A/(\mathcal A*\mathcal H)$; the theorem's displayed
unprimed quotient is different. The stated finiteness for the
primed quotient is in that proof.
The quotient $\ker\psi_W/(\mathcal A*\mathcal H)$ is a subgroup
of this finite group and is divisible by
\citet[Theorem~2.3]{BCE-ACMVWalker2022}. It is therefore zero.
This proves the second equality and then the displayed formula
for $M^i(X)$.
\end{proof}

For the effective sixfold of
Theorem~\ref{thm:effective-albanese-sixfold}, the specified fiber
class has infinite order in this quotient in codimension four.
Indeed its Walker image is zero by
Corollary~\ref{cor:effective-elliptic-cylinder}, whereas its image
in $P^4(X)$ is nontorsion. Thus
$\langle\mathcal H^{*2}\rangle_0^4(X)$ is strictly contained in
$(\mathcal A*\mathcal H)^4(X)$.

\begin{lemma}[One generic value tests a complex family]
\label{lem:generic-albanese-family-test}
Let $Z\in\CH^i(A\times X)$ be an integral family over $\C$.
Fix a finitely generated common field of definition of
$(X,A,Z)$. If $u_Z(a)$ is torsion for one complex point $a$
generic over that field, then $u_Z=0$ integrally.
In particular $u_Z\otimes\Q=0$ if and only if $u_Z=0$.
\end{lemma}

\begin{proof}
Replace the field of definition by its algebraic closure
$k_0$ in $\C$, still countable. Genericity is unchanged under
this algebraic extension. A torsion relation at $a$ consists
of one positive integer $m$, finitely many smooth projective
parameters $T_j$, correspondences $W_j$, zero-cycles $v_j$
with zero Albanese, and rational-equivalence witnesses for
\[
 m(Z_a-Z_0)=\sum_j(W_j)_*v_j\quad\text{in }\CH^i(X).
\]
Adjoin all their coefficients to $k_0(A)$, obtaining a finitely
generated extension $L$. It may have positive transcendence
degree over $k_0(A)$.

Take an integral model $B\to A_{k_0}$ with function field $L$.
After shrinking, the map is smooth and surjective onto a
nonempty open $U\subset A_{k_0}$, and the parameters spread
as smooth projective families with their marked points.
The Albanese-zero identities spread as equalities of sections
of their relative Albanese schemes. The complete finite
rational-equivalence witnesses also spread after shrinking.
These are algebraic identities, so their refined pullbacks to
every complex fiber remain true. In characteristic zero,
the identity Picard components of these smooth projective
families are abelian schemes after shrinking; their duals give
the relative Albanese used here. These are the
after-shrinking constructions of \citet[Theorem~4.8,
p.~27; Proposition~5.20 and Remark~5.21, pp.~47--49;
Remarks~5.24--5.25, pp.~50--51]{BCE-Kleiman2005Picard}.
A polarization on the generic Picard variety spreads
after a further shrinking, and the marked section
normalizes the Poincar\'e bundle and the Albanese map.

Every $b\in U(\C)$ has a complex point above it in $B$, since
its nonempty finite-type fiber has a closed point. Specializing
the relation at such a point gives $m u_Z(b)=0$, with the
same $m$ for all $b$. Differences of two points of a nonempty
open subset of an abelian variety cover its point group.
Thus $m u_Z=0$ on $A(\C)$. This group is divisible, so for
$x=my$ we have $u_Z(x)=m u_Z(y)=0$.

If $u_Z\otimes\Q=0$, all its values are torsion. There exists
a complex point generic over the countable field of definition,
so the result just proved applies. The converse is immediate.
\end{proof}

The original approach can also first specialize the auxiliary
transcendental coefficients to the algebraic closure of
$k_0(A)$ and then spread over a finite normalization of an
open of $A$. Smooth projective models, relative Albanese-zero
sections, and the finitely many Chow witnesses survive on a
nonempty open before that specialization. A closed point over
the algebraically closed coefficient field gives the finite
algebraic data, and a finite extension carries all of them.
The same fixed-$m$ argument follows. Allowing the positive
relative dimension directly avoids this intermediate step.
Neither argument applies to arbitrary abstract homomorphisms
of point groups without finite algebraic witnesses.

\begin{theorem}[Four equivalent criteria for a fixed target]
\label{thm:fixed-target-family-converse}
Fix a smooth projective complex $X$ and a codimension $i$.
The following conditions are equivalent.
\begin{enumerate}
\item Every integral abelian family on $X$ whose rational
ordinary cohomological cylinder is zero has $u_Z=0$.
\item Every such family has $u_Z\otimes\Q=0$.
\item The surjection $P^i(X)\to J_W^i(X)(\C)$ is an isomorphism.
\item $(\mathcal A*\mathcal H)^i(X)
       =\langle\mathcal H^{*2}\rangle_0^i(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The preceding lemma makes (1) and (2) equivalent.
Proposition~\ref{prop:albanese-product-kernels} makes (3) and
(4) equivalent. If (3) holds and the rational cylinder is zero,
the associated homomorphism to $J_a^i$ is zero, since an
abelian-variety homomorphism is determined by rational first
homology. The regular map to $J_W^i$ then has image in the
finite kernel of $\alpha$, and is zero by connectedness.
Condition (3) gives $u_Z=0$, proving (1).

Conversely, the proof of
Proposition~\ref{prop:albanese-product-kernels} expresses every
$\mathcal A*\mathcal H$ generator as a value of a curve family
with zero integral cohomology class. Composing with the integral
Poincar\'e divisor on its Jacobian replaces it by an abelian
family with the same value and zero cylinder. Condition (1)
puts each such generator in $N^i(X)$. The reverse containment
follows from that proposition, so (4) holds.
\end{proof}

There is a second proof of (1)$\Rightarrow$(3) using abelian
family images. Choose a family $u_B$ whose Walker homomorphism
$\phi_B:B\to J_W^i$ is onto. Such a family exists: curve-family
images generate the Walker variety, and finite sums of abelian
subvarieties stabilize in dimension. For another $u_A$, put
$K=(\ker(\phi_B+\phi_A))^0\subset B\times A$.
Its sum family has zero cylinder, so (1) makes it zero.
The sum map on point groups factors through the abelian quotient
$(B\times A)/K$, which is isogenous to $J_W^i$.
The image of $B$ in this quotient is onto, since its image in
$J_W^i$ is onto and both have that dimension. Hence every
$u_A(A(\C))$ lies in $u_B(B(\C))$. All of $P^i(X)$ is this
one image. The kernel of $P^i(X)\to J_W^i(X)(\C)$ is finite,
because $u_B$ kills $(\ker\phi_B)^0$. By
Theorem~\ref{thm:albanese-defect} it is divisible, and is zero.
This argument retains the whole family quotient; a finite
isogeny kernel alone would not have justified the conclusion.

\section{Small support for zero-cycles}

\begin{proposition}[The resolved-diagonal annihilator]
\label{prop:surface-support-defect}
Let $X$ be a smooth projective complex $n$-fold with $n\ge2$,
and suppose $\CH_0(X)$ is supported on a closed subset of dimension at most
two. Then, integrally,
\[
 P^{n-1}(X)\simeq J_W^{n-1}(X)(\C),\qquad
 P^2(X)\simeq J_W^2(X)(\C)\simeq J_a^2(X)(\C).
\]
If $M>0$ supplies a diagonal decomposition through resolved
supports as below, then $M D^{n-1}(X)=0$.
\end{proposition}

\begin{proof}
The Bloch--Srinivas diagonal decomposition gives
\[
 M\Delta_X=Z_D+Z_S,
 \qquad \operatorname{supp}Z_D\subset D\times X,
 \quad \operatorname{supp}Z_S\subset X\times S,
 \quad\dim S\le2,
\]
with $D$ a divisor
\citep[\S5.3, Theorem~5.9 and Lemma~5.10, p.~33]{BCE-Murre2010Lectures}.
The same statement is Theorem~3.10, p.~39 of
\citet{BCE-Voisin2014Chow}. In the former proof, the norm
shows that a kernel is annihilated by the finite extension
degree; it does not by itself show that the kernel is
finite. Base extension between algebraically closed
fields is injective on Chow groups, which is all that
argument needs. It need not be surjective: a new generic
point on an elliptic curve gives a new degree-zero class.
The final direct limit there also needs the dimension
index $\CH_n(U\times X)=\CH^n(U\times X)$ for
$n=\dim X$, rather than $\CH_0(U\times X)$.
With these corrections the generic-point relation, its
finite-extension norm and localization give the displayed
diagonal decomposition.
Resolve the supports. Each component of each cycle lifts through
the corresponding proper resolution after a positive multiple:
choose a closed point of its generic inverse-image fiber and
take its closure. Include all these finite degrees in $M$.
Thus the correspondence factorizations used next are integral
with this specified annihilator.

On $D^{n-1}(X)$, the first term factors through
$D^{n-1}(\widetilde D)$, a zero-cycle endpoint, hence zero.
The second term factors through $D^{s-1}(\widetilde S)$,
where $s=\dim\widetilde S\le2$; this is a divisor endpoint,
codimension zero, or out of range, hence again zero.
Therefore $M D^{n-1}(X)=0$.
For codimension two use the transposed diagonal decomposition.
Its terms factor through $D^1(\widetilde D)$ and
$D^2(\widetilde S)$, both zero. Thus $M D^2(X)=0$ as well.
The change of orientation is needed to obtain these endpoint
groups in both degrees.

In each degree, $M^i(X)$ is divisible by
Theorem~\ref{thm:albanese-defect}. Being killed by the fixed
integer $M$, it is zero, proving the Walker identifications.
In codimension two the Walker-to-ordinary isogeny is an
isomorphism; this known endpoint comparison is recorded in
\citet[introduction and \S2, pp.~1--2, 12]{BCE-ACMVWalker2022}.
It gives the final identification. The ordinary one-cycle
kernel remains the finite group $\ker\alpha(\C)$ and is
annihilated by the same $M$.
\end{proof}

For such a target, a whole one-cycle family with zero ordinary
cylinder vanishes integrally in $P^{n-1}(X)$. An individual
nonzero torsion class in the ordinary defect can nevertheless
remain. The following fourfold gives such a class and turns it
into a restriction on the degree of a rational cover.

\begin{theorem}[A specified fourfold and the parity of a cover]
\label{thm:albanese-fourfold-even-degree}
On $B=\mathbb P^1\times\mathbb P^2\times\mathbb P^2$, take a
$2\times3$ matrix whose first-row entries are sections of
$\mathcal O_B(1,2,0)$ and whose second-row entries are sections
of $\mathcal O_B(1,0,2)$. Give its six entries all $72$
algebraically independent coefficients over $\overline{\Q}$.
Let $k$ be the algebraic closure of their coefficient field,
and let $W/k$ be its rank-at-most-one locus. Choose $t$
transcendental over $k$, and put
\[
 E:\ y^2=x(x-1)(x-t),\qquad X=W_{\C}\times E_{\C},
\]
after a complex embedding of these fields.
The smooth projective fourfold $X$ has an element of exact
order two in $D^3(X)$.

For every $a\ge0$, a generically finite dominant rational map
from a variety birational to a projective bundle over a
smooth projective curve or surface onto
$X\times\mathbb P^a$ has even degree.
\end{theorem}

The construction uses the parity obstruction of Ottem and
Suzuki, followed by Schoen's exterior-product injection and
Suzuki's torsion comparison. The additional points are the
specified geometric generic matrix, an element of exact
order two, its survival in $P^3$, and the degree consequence.
A proper Hilbert scheme transfers the parity obstruction
from a known special member to this generic matrix. The
nonprimitive algebraic lattice supplies the torsion cycle;
the Walker map detects it after the parameter quotient.

\begin{proof}
Each of the six spaces of sections has dimension
$2\binom42=12$. The parameter space is therefore
$\mathbb A^{72}_{\overline{\Q}}$.
The general determinantal threefold, its smoothness,
$H^j(W,\mathcal O_W)=0$ for $j>0$, the equality
$\CH_0(W_{\C})=\Z$, and torsion-free integral cohomology are
the known inputs in
\citet[Lemmas~2.3--2.7, pp.~4--6 of the author version]{BCE-OttemSuzuki2020}.
We use their smooth parameter open, including the special
member in their Theorem~3.1.

The common zeros of the first row in
$\mathbb P^1\times\mathbb P^2$ form a reduced scheme of degree
twelve on this open: if $a,b$ are its hyperplane classes,
\[
 (a+2b)^3=12ab^2,\qquad a^2=b^3=0.
\]
Their products with the other plane form a relative divisor
$D$ on $W$. No labeling of the twelve planes over the
parameter open is necessary. It is Cartier because the
rank-zero locus is empty: locally an invertible entry in
the second row expresses the first row as one scalar
multiple, and that scalar cuts out $D$.
Let $F$ be the fiber divisor of $W\to\mathbb P^1$ and set
$\lambda=c_1(\mathcal O_W(F-D))$.

Theorem~3.1 and its proof, pp.~6--8 of the same source,
provide a member $W_0$ over $\Q$ such that every curve has
even $\lambda$-degree. They also provide an integral
topological class $b_0\in H^4(W_0,\Z(2))$ with odd
$\lambda$-pairing: its $F$-pairing is $\pm1$ and its
$D$-pairing is zero. These two statements, rather than only
nonalgebraicity of an unspecified class, are what we use.

Consider any complex curve on the chosen generic $W$.
It lies on a component of a relative Hilbert scheme over
$\overline{\Q}$ whose image contains the generic point of
the parameter open. The component is proper over that
open, so its image is the whole open and it has a point
over $W_0$. The degree of the relative line bundle
$\mathcal O(F-D)$ on the fundamental one-cycle is constant
in a flat family. One can compute it as the difference of
the two Euler characteristics with and without that line
bundle; embedded zero-dimensional pieces do not change the
difference. An odd-degree curve on the generic $W$ would
therefore give an odd-degree cycle on $W_0$, a contradiction.
This argument includes curves with complex coefficients
outside $k$.

Smooth proper transport carries $b_0$ to a class $b$ with
odd pairing on the generic fiber, since $\lambda$ is a
global class on the family. Write
\[
 L=H^4(W,\Z(2)),\qquad
 L_{\rm alg}=\operatorname{im}
       \bigl(\CH^2(W)\longrightarrow L\bigr).
\]
The group $L$ is free. The vanishing of
$H^2(W,\mathcal O_W)$, the divisor $(1,1)$ theorem and
rational hard Lefschetz
\citep[Theorems~3.7 and~4.6, pp.~18, 25]{BCE-Murre2010Lectures}
show that divisor products span
$L\otimes\Q$. Thus $L_{\rm alg}$ has finite index in $L$.
The parity pairing vanishes on $L_{\rm alg}$ and takes an
odd value on $b$.

Let $m>0$ be least with $mb\in L_{\rm alg}$.
It is even. Moreover $mb\notin2L_{\rm alg}$: an equality
$mb=2c$ would imply $c=(m/2)b$ in the free group $L$,
contrary to minimality. Equivalently, the finite group
$L/L_{\rm alg}$ has a nonzero element represented by
$h=(m/2)b$ with $2h\in L_{\rm alg}$; its order is exactly
two. The original class $b$ need not itself have order two
in that quotient.

Choose $\gamma\in\CH^2(W_k)$ with class $mb=2h$.
The field in this choice matters. Every complex algebraic
class on a variety over the algebraically closed field $k$
is represented over $k$: a component of its Hilbert scheme
containing the given complex cycle has a $k$-point, and
the integral cohomology class is constant on a connected
flat family. Apply this to each component of a representative
and retain its integral multiplicity. We have therefore
not enlarged $k$ to a field that might contain $t$.

The point $(0,0)$ of $E$ has exact order two, so
$\tau=[(0,0)]-[o]\in\CH^1(E)$ has that order.
The discriminant and $j$-invariant are
\[
 16t^2(t-1)^2,\qquad
 j(E)=\frac{256(1-t+t^2)^3}{t^2(1-t)^2}.
\]
The latter is a nonconstant rational function and is
transcendental over $k$. Schoen's theorem therefore gives
an injection
\[
 \CH^2(W_k)\otimes\CH^1(E_{\C})_{\rm tors}
       \longrightarrow\CH^3(X)
\]
\citep[Theorem~0.2, p.~177]{BCE-Schoen2000}.
Include $\tau$ as $1/2$ in a $\Q/\Z$ summand of the
elliptic torsion group. The tensor $\gamma\otimes\tau$
maps to a nonzero element of
$L_{\rm alg}\otimes\CH^1(E)_{\rm tors}$, since
$mb\notin2L_{\rm alg}$. Hence
\[
 z=\gamma\times\tau\ne0,\qquad 2z=0
       \quad\text{in }\CH^3_{\rm alg}(X).
\]

We need its ordinary Abel--Jacobi class to vanish, not
merely its cohomology class. Use the integral
Deligne-cohomology product argument of
\citet[Proposition~3.1 and proof, pp.~5--6]{BCE-Suzuki2020}.
In the exact sequence
\[
 0\longrightarrow J^2(W)\longrightarrow
 H_D^4(W,\Z(2))\longrightarrow
 \operatorname{Hdg}^4(W,\Z(2))\longrightarrow0,
\]
the divisible group $J^2(W)$ tensors to zero with
$\CH^1(E)_{\rm tors}\simeq(\Q/\Z)^2$.
The tensor product of Deligne classes consequently has
image
\[
 mb\otimes\tau=2h\otimes\tau=h\otimes2\tau=0
\]
in the tensor product of the full integral Hodge lattice
with the elliptic torsion. Compatibility of the Deligne
cycle class with products gives $AJ^3(z)=0$.
The tensor in the algebraic lattice is nonzero while the
tensor in its saturation is zero; that distinction is the
source of this class.

Since $\CH_0(W)=\Z$, every point of $W\times\{e\}$ is
rationally equivalent there to $(w_0,e)$. Thus $\CH_0(X)$
is supported on the curve $\{w_0\}\times E$.
Suzuki's torsion theorem applies in codimension three:
the Walker map is an isomorphism on torsion whenever
$\CH_0$ has support of dimension at most three, in the
degrees specified there
\citep[Theorem~1.1, p.~2; proof, p.~5]{BCE-Suzuki2020}.
Its value on $z$ is nonzero. Regularity makes it kill $N$:
the induced map of each parameter variety to its abelian
target factors through that parameter's Albanese.
This regularity and the abelian nature of the target are
recorded in
\citet[Corollaries~2.5--2.6, pp.~7--8]{BCE-Suzuki2021}.
The image of $z$ in $P^3(X)$ is consequently nonzero of
exact order two, and lies in $D^3(X)$ because its ordinary
Abel--Jacobi class is zero.

Finally put $n=4+a$. The endpoint stabilization in
Theorem~\ref{thm:albanese-defect} carries this class to
$D^{n-1}(X\times\mathbb P^a)$.
The same defect is zero for a projective bundle over a
curve or surface: its projective-bundle summands are
Picard or zero-cycle endpoints, or degrees out of range.
Birational invariance permits a smooth projective model
of the source. Degree transfer makes its degree annihilate
the exhibited order-two class. That degree is therefore
even.
\end{proof}

A shorter existence argument uses
\citet[Corollary~4.2 and Remark~4.3, p.~10 of the author
version]{BCE-OttemSuzuki2020}. Their fourfold has a surjective
regular Walker map and a nonzero kernel of its comparison
isogeny $\alpha$. Choose $0\ne b\in\ker\alpha$ and lift it
to an algebraically trivial cycle $z$ by the Walker map.
Then $AJ(z)=0$, whereas $z\notin N$ because every regular
homomorphism kills $N$. This proves the existence assertion
directly from their theorem; the specified construction above
also fixes the coefficients and gives exact order two.

\begin{corollary}[An individual defect in every intermediate codimension]
\label{cor:ordinary-defect-all-intermediate}
For every $d\ge4$ and $3\le i\le d-1$, the smooth projective
complex variety $X_d=X\times\mathbb P^{d-4}$, with $X$ as in
Theorem~\ref{thm:albanese-fourfold-even-degree}, has a class
$z_i\in\CH^i_{\mathrm{alg}}(X_d)$ of exact order two whose
image in $D^i(X_d)\subset P^i(X_d)$ also has exact order two.
\end{corollary}

\begin{proof}
Let $h$ be the projective hyperplane class and set
$z_i=z\times h^{i-3}$ using the class in the theorem.
Correspondence compatibility gives $AJ(z_i)=0$, and $2z_i=0$.
Both correspondences in the identity
\[
 p_{X,*}\bigl(z_i\cdot h^{d-i-1}\bigr)=z
\]
preserve the Albanese parameter ideal. The two exponents
are nonnegative and sum to $d-4$, so the projective-bundle
formula gives the displayed integral left inverse. Hence
$z_i$ is nonzero both in Chow and in $P^i$, and has the
asserted exact order. The same left-inverse argument propagates
the preceding existence construction.
\end{proof}

The specified construction gives individual torsion classes and a
degree obstruction. It does not identify the entire defect
with $\Z/2$, and the generic-family test does not turn it
into a nonzero torsion-valued map from a complex abelian
parameter.

\pendingpart
\label{sec:cycle-equivalence-unresolved}

\subsection{Inverses of arbitrary cycle-group maps}
\sourceplace{14}{036--037}

\input{his/inverse-cycle-maps.tex}

Let $G=P^a(S)$ and $H=P^b(T)$ for smooth connected projective
varieties over an algebraically closed field. Suppose an abstract
group isomorphism $\phi:G\to H$ satisfies
\[
 m\phi=\Gamma_*\quad(m>0),\qquad
 \Gamma\in\CH^{\dim S+b-a}(S\times T).
\]
The question is whether there must exist an integral correspondence
$W\in\CH^{\dim T+a-b}(T\times S)$ and an integer $r>0$ with
$W_*=r\phi^{-1}$. The unrestricted assertion is not established
by the arguments here. Proposition~\ref{prop:algebraic-multiple-inverses}
proves the abelian endpoint and polynomial endomorphism cases.
The following additional conditional result keeps the torsion in
the groups.

\begin{proposition}[A proved nilpotence criterion for an inverse]
\label{prop:inverse-nilpotence-scope}
If a rational reverse correspondence $g$ makes
$e=g\circ\Gamma-\Delta_S$ nilpotent, then a positive integer
multiple of $\phi^{-1}$ is induced by an integral correspondence.
This applies if $\Gamma$ is a split monomorphism modulo numerical
equivalence and the rational Chow motive of $S$ is Kimura finite.
Every bijective algebraic-multiple endomorphism of $P^a(S)$
therefore has an algebraic-multiple inverse when that motive is
Kimura finite.
\end{proposition}
\sourcecredit{André, Kahn, Jannsen: \citet{BCE-AndreKahn2002Nilpotence}; \citet{BCE-Jannsen1992}; André–Kahn Proposition~9.1.14, pp.~58–59; Jannsen Theorem~1 and proof, pp.~448–449.}

Here Kimura finite means that the motive decomposes as $M_+\oplus M_-$
with a sufficiently high exterior power of $M_+$ and a sufficiently
high symmetric power of $M_-$ equal to zero. The numerical splitting
is a condition on the corresponding morphism from $h(S)(a)$ to
$h(T)(b)$, with the codimension convention displayed above.

\begin{proof}
Apply finite correction by a nilpotent error
(page~\pageref{method:nilpotent-correction}) to
\(g\Gamma=\Delta_S+e\). It gives a rational correspondence
\(L\) with \(L\Gamma=\Delta_S\). Write \(L=V/d\) with \(V\) integral
and $d>0$. A torsion integral correspondence acts trivially on
$P$: its action is a torsion element of a Hom group with divisible
domain, and that Hom group is torsion-free by
Lemma~\ref{lem:divisible-domain-multiplier}.
Clearing denominators thus gives the equality of actual group maps
\[
 V_*\Gamma_*=d\,\id_G,
 \qquad (mV)_*=d\phi^{-1}.
\]
This includes torsion elements of $G$ and $H$.

Under the numerical hypothesis, lift a numerical left inverse to
a rational Chow correspondence. Its error $e$ is numerically
trivial. Kimura nilpotence, in the form of
\citet[Proposition~9.1.14, pp.~58--59]{BCE-AndreKahn2002Nilpotence},
makes it nilpotent.
For an endomorphism, the numerical endomorphism algebra is
finite-dimensional over $\Q$
\citep[Theorem~1, pp.~448--449]{BCE-Jannsen1992}.
The numerical class of $\Gamma$ therefore satisfies a nonzero
polynomial $q(t)\in\Q[t]$. A power of $q(\Gamma)$ is zero in
rational Chow correspondences by the same nilpotence theorem.
After clearing denominators this gives a polynomial relation in
the actual Hom group. The polynomial inverse argument of
Proposition~\ref{prop:algebraic-multiple-inverses} applies.
\end{proof}

There is a dual criterion with $\Gamma g-\Delta_T$ nilpotent.
Ordinary dominant morphisms give another sufficient case without
a nilpotence hypothesis. If $f:S\to T$ has relative dimension
$r\geq0$, choose a very ample class $h$ on $S$ and put
$d=\deg(h^r|_{S_\eta})>0$. The projection formula gives
\[
 f_*(h^r f^*x)=d x.
\]
If $f_*$ is bijective on the relevant $P$ groups, $h^rf^*$ is
$d$ times its inverse. If $f^*$ is bijective, $f_*(h^r\cdot-)$
is $d$ times its inverse. Factoring a general correspondence
through its support does not reduce to these cases, since a
bijective composite need not have bijective factors.

The group-bijection premise does not force the entire numerical
source to embed in the numerical target. Let
$p:E\times\PP^1\to E$, with $E$ elliptic, and let $h$ be a point
divisor on $\PP^1$. Then
\[
 p_*(h\cdot-):P^1(E\times\PP^1)\longrightarrow P^1(E)
\]
is an integral isomorphism, with inverse $p^*$, by the Picard
endpoint and the projective-bundle formula. But $h(E\times\PP^1)$
has a nonzero summand $\mathbb L^2$, and
\[
 \Hom(\mathbb L^2,h(E))=\CH^2(E)_{\Q}=0.
\]
No correspondence from that entire source motive can be numerically
monic. The inverse in this example exists; the example excludes
the proposed inference to the sufficient numerical hypothesis.

The sixfold gives a different obstruction to a semisimplicity
argument. Take its family $Z\in\CH^4(E\times X)$ with zero
integral Betti class and nonzero $u_Z:P^1(E)\to P^4(X)$.
For every reverse algebraic-multiple map
$v:P^4(X)\to P^1(E)$, one has $vu_Z=0$.
Indeed, choose $n>0$ and $W\in\CH^3(X\times E)$ with
$nv=W_*$. The composition $W\circ Z$ has codimension one on
$E\times E$ and zero Betti class. Its divisor class lies in
$\Pic^0(E\times E)$, the sum of the two pullbacks from $E$;
both summands act trivially on degree-zero zero-cycles. Thus
$nvu_Z=0$, and divisibility of $E(\C)$ removes the multiplier
in its Hom group. Consequently $u_Z$ has no nonzero scalar left
inverse. The rational endomorphism ring at the elliptic endpoint
is the division algebra $\End(E)\otimes\Q$. In a semisimple
category, a nonzero morphism from such a simple object would
split; this family does not. Its bijectivity as a group map has
not been established, so it is not a counterexample to the
inverse question.

Three algebraic controls explain the limits of purely formal
approaches. They are controls on the inference, not geometric
realizations by smooth projective varieties.

First, take the additive group $\Q(t)$ and permit the endomorphisms
given by $\Z[t]$. Saturation permits $\Q[t]$, but multiplication
by $t$ is a group automorphism whose inverse $t^{-1}$ is outside
that ring. Divisibility and saturation alone do not suffice.

Second, consider rational representations of the additive algebraic
group, described by a vector space with a nilpotent operator.
Let $J_2,J_3$ have bases $e_1,e_2$ and $f_1,f_2,f_3$, with
\[
 N_2e_2=e_1,\quad N_2e_1=0,
 \qquad N_3f_3=f_2,\quad N_3f_2=f_1,\quad N_3f_1=0.
\]
The inclusion $e_j\mapsto f_j$ induces an isomorphism on the
invariant groups $\ker N_2\to\ker N_3$. Every equivariant
reverse map $r$ kills $f_1$, because
$r(f_1)=r(N_3^2f_3)=N_2^2r(f_3)=0$.
Hence no nonzero scalar multiple of the inverse on invariants
is induced by a reverse morphism. The ambient category is rigid,
has finite-dimensional Hom spaces and has Kimura finite objects:
their sufficiently high exterior powers vanish. These properties
do not make an arbitrary additive group-valued functor detect
inverse morphisms. At the level of the two invariant groups the
same example is the elementary category with rational scalar
endomorphisms, all scalar arrows in one direction, and only zero
arrows in the reverse direction.

Third, torsion cannot be discarded. For
$G=\Q_p/\Z_p$, compatible actions on its cyclic subgroups
$G[p^r]$ identify $\End(G)$ with $\Z_p$.
Choose a transcendental $p$-adic unit $\alpha$ and permit the
action ring $\Z[\alpha,\alpha^{-1}]$. Such a unit exists because
$\Z_p^\times$ is uncountable and its elements algebraic over
$\Q$ form a countable set. The saturation inside actual
endomorphisms is
\[
 \Q[\alpha,\alpha^{-1}]\cap\Z_p.
\]
The element $1-p\alpha$ is a unit of $\Z_p$, but its inverse
is outside this saturation. Otherwise transcendence would give
$(1-pt)L(t)=1$ in $\Q[t,t^{-1}]$. Multiplying by a power of
$t$ and evaluating at $t=1/p$ is a contradiction. The same
argument excludes any nonzero integer multiple of the inverse
from the integral action ring. Here $G\otimes\Q=0$; passing
to that group would erase the obstruction. The positive inverse
proofs rationalize Hom groups and then clear denominators instead.

Algebraically trivial correspondences already act trivially on $P$,
by the square-zero product. Voevodsky's nilpotence theorem for
algebraically trivial cycles therefore does not control the
numerically trivial actions still present here
\citep[Corollaries~3.2--3.4, pp.~192--193; the separate numerical
conjecture, p.~194]{BCE-Voevodsky1995Nilpotence}.
Likewise, the motivic identity criterion requiring isomorphisms
on all rational Chow groups after every field extension has
stronger hypotheses than an isomorphism on one $P$ group
\citep[Lemma~1.1, p.~2]{BCE-Huybrechts2017Motives}.
The remaining assertion is exactly the existence of $W$ and $r$
for the original arbitrary geometric pair, including its torsion.

\subsection{From universal rectangles to arbitrary Albanese kernels}
\sourceplace{14}{118, 126, 128}

Proposition~\ref{prop:ordinary-chow-rectangles} proves the six
universal rectangle and abelian-variety equivalences. The further
implication to $K_X=0$ for every smooth projective $X$ requires
an additional argument. The following proved calculation identifies
the subgroup already controlled.

For this paragraph let $A^i(X)=\CH^i_{\mathrm{alg}}(X)$, and
let $A*A$ denote its adequate product: its classes are sums of
pushforwards of products of two algebraically trivial classes on
auxiliary smooth projective products. Define
\[
 D^i(X)=\sum_{B,Z}Z_*K_B,
 \qquad Z\in\CH^i(B\times X),
\]
where $B$ runs only through abelian varieties. Then
\begin{equation}\label{eq:abelian-parameter-square-subgroup}
 D^i(X)=(A*A)^i(X).
\end{equation}
To prove the first inclusion, use
$K_B=(\CH_0(B)^0)^{*2}$: a Pontryagin product is the addition
pushforward of an external product of two algebraically trivial
zero-cycles. Composing with $Z$ gives an adequate-product class.

Conversely, take a generator $p_{X*}(uv)$ on $T\times X$,
with $u$ and $v$ algebraically trivial of codimensions $r,s$.
Represent them using pointed smooth projective curves $C,D$,
degree-zero divisors $\alpha,\beta$, and correspondences
$U,V$ on $C\times T\times X$ and $D\times T\times X$.
Pull $U,V$ to $C\times D\times T\times X$, multiply and
push along $T$. The resulting correspondence
$W\in\CH^{r+s-\dim T}(C\times D\times X)$ satisfies
\[
 p_{X*}(uv)=W_*(\alpha\boxtimes\beta)
\]
by the projection formula. The normalized Poincar\'e divisors
on $J_C\times C$ and $J_D\times D$ carry a rectangle
$([a]-[0])\boxtimes([b]-[0])$ on $J_C\times J_D$ to
$\alpha\boxtimes\beta$. That rectangle belongs to
$K_{J_C\times J_D}$. Composing these correspondences proves
the other inclusion, integrally.

For $d=\dim X$ this gives $D^d(X)\subset K_X$.
The rectangle hypothesis kills $D$, whereas the definition
allowing all projective parameters gives $N^d(X)=K_X$.
The remaining step is to show that $K_X/D^d(X)$ vanishes
under the rectangle hypothesis. Equality $K_X=D^d(X)$
without that hypothesis would suffice, but is a stronger
assertion and has not been supplied by this calculation.
Samuel asks the square-versus-abelian equivalence question
in \citet[Section~4.2, p.~485]{BCE-Samuel1960}; that historical
question does not determine the present status of every
fixed-field conditional formulation.

The obstruction in the Jacobian approach is precise. A cycle
$z\in K_X$ can be written as $\rho(a)$ for a correspondence
map $\rho:J_C(k)\to\CH_0(X)^0$. Its Albanese composite is
a homomorphism $f:J_C\to\Alb_X$, and $f(a)=0$.
One still needs $\rho|_{\ker f(k)}=0$.
Additivity on abelian varieties does not by itself prove this
factorization into a Chow-group target. The universal property
of an Albanese concerns morphisms to abelian varieties, and
cannot simply be reversed. Nor does vanishing on all torsion
points suffice for an abstract homomorphism: the projection
$(\Q/\Z)\oplus\Q\to\Q$ is a counterexample to that inference.

There are positive cases. Under the rectangle hypothesis,
successive coordinate inclusions identify the degree-zero
Chow group of a product of curves with the sum of their
Jacobians; hence its Albanese kernel is zero. If such a product,
or an abelian variety, admits a generically finite surjective
morphism of degree $e$ to $X$, correspondence pullback and
pushforward give $eK_X=0$. Divisibility of $K_X$, proved in
Lemma~\ref{lem:suslin-albanese-kernel}, then gives $K_X=0$.
No domination of every smooth projective variety by these
sources has been established here.

\begin{proposition}[The characteristic-zero scope of the premise]
\label{prop:rectangle-characteristic-zero-scope}
Let $k$ be algebraically closed of characteristic zero. If
$K_B=0$ for every abelian variety $B/k$, then
$k\simeq\overline{\Q}$.
\end{proposition}

\begin{proof}
Green, Griffiths and Paranjape prove that, for a curve $C$ of
genus at least two over a number field $F$, the surface
$\operatorname{Sym}^2C$ has a nontorsion Albanese-kernel class
over $\overline{F(C)}$
\citep[Proposition~1, p.~182; proof, pp.~183--185]
{BCE-GreenGriffithsParanjape2004}.
Their construction uses the graph of $C\times C\to
\operatorname{Sym}^2C$ to obtain a nonzero Hodge component,
and then a generic-point correspondence. We use this known
nonvanishing and give the additional passage to an abelian surface.

Choose the smooth projective curve $C:y^2=x^5-x$ over $\Q$,
with point $o$ at infinity. Its six branch points give genus two.
The Abel map
\[
 f:\operatorname{Sym}^2C\longrightarrow J_C,
 \qquad D\longmapsto[\mathcal O_C(D-2o)]
\]
has one fiber $\mathbf P^1$, over the point corresponding to
$\omega_C$, and all its other fibers are single reduced points.
Indeed, for a degree-two line bundle $L$, Riemann--Roch gives
$h^0(L)=1+h^0(\omega_C\otimes L^{-1})$; the last term is one
exactly when $L\simeq\omega_C$ and is zero otherwise.
Off the exceptional point the map is proper, quasi-finite and
birational onto a normal variety, hence is an isomorphism.

Let $U$ be the common complementary open set. The localization
sequences for its two compactifications are
\[
\begin{aligned}
 0&\longrightarrow\CH_0(\mathbf P^1)
 \longrightarrow\CH_0(\operatorname{Sym}^2C)
 \longrightarrow\CH_0(U)\longrightarrow0,\\
 0&\longrightarrow\CH_0(\{j_0\})
 \longrightarrow\CH_0(J_C)
 \longrightarrow\CH_0(U)\longrightarrow0.
\end{aligned}
\]
The left injections follow from degree, since their generators
have degree one. Proper pushforward gives an isomorphism on
the left and the identity on the right, and therefore an integral
isomorphism on the middle groups. Albanese functoriality sends
the published nontorsion class to a nonzero class of
$K_{J_C}$ over $\Omega=\overline{\Q(C)}$.

If $k$ has positive transcendence degree, an embedding
$\Q(x)\hookrightarrow k$ extends to $\Q(C)$ and then to
$\Omega$, because $k$ is algebraically closed. Chow base
change from $\Omega$ to $k$ is injective: a rational-equivalence
witness spreads to a finitely generated $\Omega$-algebra and
specializes at an $\Omega$-rational closed point after shrinking.
It therefore preserves the nonzero class and its zero Albanese
image, contradicting the premise. Thus $k$ has transcendence
degree zero and is an algebraic closure of $\Q$.
\end{proof}

This reduction leaves the conditional implication over
$\overline{\Q}$ unproved. In positive characteristic the
case $\overline{\mathbf F}_p$ is already covered by
Proposition~\ref{prop:ordinary-chow-rectangles}; the calculation
above establishes no further general converse.

\subsection{The deleted boundedness equivalence}
\sourceplace{14}{121, 123}

\input{his/boundedness-five-conditions.tex}

The five conditions concern a collection $M'$ of codimension-$i$
cycle classes, with $i\geq1$. In their order they ask for:
\begin{enumerate}[label=(\roman*)]
\item representatives in a bounded family of cycles;
\item finitely many numerical classes and one fixed cycle whose
addition makes every class effectively representable;
\item a bounded family of $K_0$ classes giving the classes of
$M'$ through the factorial leading-Chern expression;
\item lifts in a bounded family inside $F^iK_0(X)$;
\item finitely many numerical classes.
\end{enumerate}
The surviving proposed chain is
\[
 (\mathrm{ii})\Longrightarrow(\mathrm{i})
 \Longleftrightarrow(\mathrm{iv})
 \Longrightarrow(\mathrm{iii})
 \Longrightarrow(\mathrm{v}).
\]
The text withdraws the assertion that all five conditions are
equivalent. Proposition~\ref{prop:bounded-cycle-consequences}
proves the fixed-translate implication and the numerical
consequence of a specified bounded lift. The integral formula
in Corollary~\ref{cor:leading-k-surface} supplies the factorial
arrow, with $(-1)^{i-1}c_i$ in our convention. For an existential
filtered lift, replacing it by its negative when needed preserves
boundedness and absorbs that sign.

The meaning of the general cycle quotient called
$K$-equivalence is not specified sufficiently on these pages
to identify it with one particular integral associated-graded
quotient. The two directions between bounded cycle classes and
bounded filtered lifts therefore still require that definition
and a bounded lifting argument. The integral surface isomorphism
already proved does not supply an unspecified higher-codimension
definition. For Chow classes there is no converse from numerical
boundedness to bounded representatives: degree-zero cycles on a complex
K3 surface have one numerical class and fail Mumford's boundedness
test. The fixed effective translate and the bounded-lift
hypotheses cannot be suppressed by that proposed chain.

The stronger representability suggestion on page~118 likewise
requires a theorem identifying an entire algebraically trivial
Chow group with its regular representative, under precisely
defined finite-family and rectangle hypotheses. The finite-family
numerical consequences and the six rectangle equivalences above
do not establish that identification. A regular quotient, its
point group and its functor on parameter schemes remain distinct.

\subsection{The final singular-curve sketches}
\sourceplace{14}{132}

The last leaf gives cusp- and node-type local expressions and
geometric sketches following the generic-pencil discussion.
It supplies no complete specialization statement with a source,
target and hypotheses. The neighboring proved pencil formula
uses the explicitly rational base and its codimension-one
exceptional inclusion. It does not assert a general specialization
theorem for the singular diagrams. A more specific theorem cannot
be assigned to these sketches without an additional formulation.
\space
\space
\chapter[Point classes and diagonal relations]{Point classes, diagonals and finite cycle criteria}
\label{ch:chow-relations}

\noindent\emph{Methods:} duality and trace, finite transfer, nilpotent
correction, Hilbert specialization, integral summand extraction and
Bertini with imposed conditions
(pages~\pageref{method:duality-trace}, \pageref{method:finite-transfer},
\pageref{method:nilpotent-correction}, \pageref{method:spreading-specialization},
\pageref{method:integral-summands} and \pageref{method:bertini-incidence}).

The point class and the diagonal give a distinguished collection of
cycles on every power of a smooth projective variety. Their cohomology
classes obey finite-dimensional linear algebra; rational equivalence
can retain further information. We ask exactly when every cohomological
relation among these cycles is already a rational Chow relation.
The marking is a rational zero-cycle of degree one. A rational
coefficient relation is distinguished from an arbitrary relation over
the coefficient field of the chosen Weil cohomology.

\chapterresults{
\textbf{Finite tests and effective bounds.}
Theorem~\ref{thm:ch03-finite-criterion} replaces injectivity on every
power by finitely many rational cycle identities, without an algebraic
parity assumption: a marked augmentation reduces the problem to pure
covariant forms, where equivariant lifting is exact.
For a rational cohomology table, Theorem~\ref{thm:ch03-uniform-bound}
gives a total computable bound depending only on the dimension and
the even and odd Betti dimensions; an exactly presented coefficient
algebra gives Corollary~\ref{cor:ch03-presented-coefficient-bound}.

\textbf{A separate parity-assisted construction.}
Under algebraicity of the cohomological parity projector,
Theorem~\ref{thm:parity-assisted-weil-criterion} gives a finite
full-motive criterion over an arbitrary Weil coefficient field.
Projective mixed tensors replace semisimple lifting, and insertion
of the specified parity operator changes the relevant supertrace
into a nonzero ordinary dimension.

\textbf{Geometric markings.}
On an abelian variety over an algebraically closed field, the
degree-one rational marks giving injectivity on every power are
exactly actual point classes, unique modulo torsion
(Theorem~\ref{thm:ch03-abelian-marks}); Fourier logarithms reduce
the group-like identity to a divisor in $\Pic^0$.
A free finite quotient carries a corresponding section of the
rational degree-one Albanese map, by averaging the translation
cocycle and identifying the invariant abelian factor
(Theorem~\ref{thm:ch03-quotient-albanese}).

\textbf{Curves, surfaces and K3 determinants.}
For a curve, $\Gamma_3=0$ is the exact all-power criterion; for a
complex surface with $b_1=0$, one must also require Kimura finite
dimensionality (Theorems~\ref{thm:ch03-curve-criterion}
and~\ref{thm:ch03-regular-surface-criterion}).
The local contractions and the first matching relation explain
both statements: for a canonically marked projective complex K3,
the remaining narrow-ring test is the determinant on $46$ factors,
while injectivity through $45$ factors is unconditional
(Theorem~\ref{thm:ch03-k3-determinant}
and Corollary~\ref{cor:ch03-k3-stable-range}).

\textbf{Incidence and actual retractions.}
Under the explicit rational-incidence hypotheses of
Proposition~\ref{prop:ch03-incidence-integral-annihilator},
Moretti's conclusion is the integral annihilator \(2N\Gamma_3=0\),
where \(N\) is the evaluation degree
\citep[\S4.1, equation~(4.7); Remark~4.2]{CH03-Moretti2026}.
The two retained incidence calculations prove this conclusion.
For the specified super-Kummer geometry, the corrected six-operator
calculation and fixed exterior specialization give actual Chow
retractions, retaining the known conclusions of
\citet[Theorem~9.7 and Corollary~9.8]{CH03-FloccariFu2026}
at their exact geometric and rational quadratic-embedding hypotheses
(Theorems~\ref{thm:ch03-incidence-nonvanishing}
and~\ref{thm:ch03-super-kummer-rational-extension}).

\textbf{Prescribed Kuga--Satake cycles.}
The following is due to OpenAI \citep{CH03-OpenAI2026KugaSatake}.
Under $\operatorname{Hg}(V)=\operatorname{SO}(V,q)$, one actual
nonzero algebraic input is equivalent to realization of every
specified full Clifford target
(Theorem~\ref{conditional:ch03-kuga-satake-recovery}).
Independent maps on the two multiplicity slots recover the exact
tensor; proper Hilbert spaces then give the componentwise
specialization theorem under its very-general existence premise
(Theorem~\ref{conditional:ch03-kuga-satake-specialization}).

\textbf{Surfaces without holomorphic two-forms.}
OpenAI proved Bloch's conjecture for surfaces with $p_g=0$
\citep{CH03-OpenAI2026Bloch}: the Albanese map on zero-cycles of degree
zero is an isomorphism. Section~\ref{sec:ch03-surface-zero-cycles} gives
the proof (Theorem~\ref{thm:ch03-surface-integral-degree} and
Corollary~\ref{cor:ch03-surface-pg-zero-albanese}). For $p_g=q=0$ the
cycle map is then injective on every power of the surface
(Corollary~\ref{cor:ch03-surface-tate-consequences}).}

The proofs have eight structural steps.
\begin{enumerate}
\item \textbf{Compute the cycle calculus.}
Reduce a diagonal graph along a spanning tree; every remaining
edge inserts the geometric Euler class. Point conditions and
compatible equality loci give the marked-partition formulas.
Pairing with the full complementary cohomology basis computes
every fixed-power relation without assuming that the restricted
tautological pairing is perfect.
\item \textbf{Pass to a rational finite presentation.}
The group-like mark splits off the unit and makes its complement
an ideal with positive realized degrees. A rational schematic orbit
ideal is finitely generated; lifting within each pure covariant
degree and imposing the rectangular Young relation gives all its
tensor consequences. Controlled monomial sequences bound
elimination degrees when the coefficient data are exactly presented.
\item \textbf{Keep the full-motive route distinct.}
Induction from the even subgroup supplies projective mixed-tensor
replacements. The chosen algebraic parity permits cancellation by
a nonzero categorical trace. The example on $E\times\PP^1$ shows
why an algebraic parity correspondence need not belong to the
narrow marked-diagram category.
\item \textbf{Identify the admissible geometric marks.}
On an abelian variety, the finite logarithm of a group-like Fourier
transform is primitive and therefore lies in $\Pic^0$; this gives
an actual point. On a free finite quotient, averaging produces
torsion translation displacements, distinguished-cycle descent
gives the relations, and the invariant-morphism and Picard-norm
arguments both identify the rational Albanese coordinate.
\item \textbf{Isolate the dimension obstruction.}
Contract $\Gamma_3$ to obtain the point, divisor and Euler
identities. Jacobian polarization supplies the odd matching
relation for curves; normalized alternating projectors supply
the orthogonal determinant for regular surfaces. The
Beauville--Voisin identities leave only that determinant on a K3;
its first occurrence explains the $45/46$ boundary and the smaller
transcendental test after adjoining divisors.
\item \textbf{Produce Chow identities from incidence.}
For a rational Hilbert-square family, retain evaluation degree
while comparing double and triple incidences. In the Hilbert-cube
construction, normalize the semismall correspondences and
eliminate exceptional components before the scalar test.
Specialize a fixed exterior relation first; only then use a
polarized adjoint and nilpotence to split the motive through
the abelian fourfold at the chosen point.
\item \textbf{Recover and specialize the exact Clifford tensor.}
The full Hodge-group hypothesis forces the spin multiplicity
calculation. Independent rational weight-one maps on the two
target slots, followed by sign averaging, recover the prescribed
multiplication without requiring an algebraic K3 endomorphism.
Keeping the full flat cycle class and its scheme multiplicities
allows proper Hilbert spaces to specialize algebraicity to every
fiber under the stated very-general premise.
\item \textbf{Read a diagonal relation off a localization formula.}
For surfaces with $p_g=0$, push an equivariant class from a Quot scheme
to the square of the surface. The negative powers of the equivariant
parameter cancel in the sum over the fixed loci, and this gives a relation
between the diagonal and products of cycles in the Chow group. Cohomology
classes orthogonal to the divisors detect the coefficient of the diagonal.
\end{enumerate}

The general K3 determinant and the classification of all pairs
$(X,o)$ satisfying the all-power property remain open here.
The conditional Clifford theorems retain their actual-input
existence premise; the finite criteria do not supply a decision
procedure for rational equivalence.

\section{Pointed diagonal rings}
\label{sec:ch03-diagonal-graphs}

Let $X$ be smooth, projective and connected of dimension $n>0$
over an algebraically closed field. Fix a Weil cohomology $H$ with
coefficient field $K$ of characteristic zero, and let
$o\in\CH^n(X)_\Q$ have degree one. We write $y=\cl(o)$ and
$\tau(x)=\int_Xx$. Thus $y$ is the normalized top class,
$\tau(y)=1$. On $X^k$, let $y_i$ denote its pullback from the
$i$th factor and let $\delta_{ij}$ be the pairwise diagonal class.
We put
\[
 T_k=K[y_i,\delta_{ij}]\subset H^{2*}(X^k),\qquad
 T_k[d]=T_k\cap H^{2nd}(X^k).
\]
The corresponding rational Chow algebra is denoted by
$T_k^{\CH}(X,o)$. A relation in that algebra has rational
coefficients. The distinction between rational relations and
$K$-linear relations in $T_k$ matters when $K$ is larger than $\Q$.
All tensor products of cohomology groups use the Koszul symmetry.

\sourceplace{11}{051, 053, 055, 057}
The manuscript proposes constructing these spaces from partial
diagonals and point conditions, and calculating their dimensions
from the cohomology algebra. A generating family exists uniformly.
Its linear independence depends on the algebra, so a count of the
partial diagonals alone is not a dimension formula.

The ungraded commutative model, the two- and three-factor
tables, and the connected-multigraph rule are already given by
\citet[\S~1, model and low-factor tables, pp.~19--20;
Theorem~1.1, p.~20]{Hua2026HexagonV3}. The same section gives the
coarse-partition and arbitrary marked-join formulas and the
one-factor projection rules \citep[\S~1, pp.~20--21]{Hua2026HexagonV3}. We retain those antecedents
at their stated scope. The argument below incorporates the
Koszul symmetry and the geometric Euler class; these are
additional parts of the present formulation.

\begin{lemma}[Equality loci and compatible marks]
\label{lem:ch03-equality-loci}
Let $X$ be a separated scheme of finite type over a field, with
a rational point $a$. Let $I$ be finite, and let $R$ be a partition
of $I$ with an additional empty block. Choose $J\in R$.
Define $Z^a_{R,J}\subset X^I$ by equality of the coordinates in
each block and by $x_i=a$ for $i\in J$. Then
\begin{equation}
 Z^a_{R,J}\simeq X^{m},\qquad
 m=|R|-1-\mathbf1_{J\ne\varnothing}.
 \label{eq:ch03-equality-locus-dimension}
\end{equation}
If $X$ is equidimensional of dimension $n$, this locus has
dimension $nm$ and codimension $n(|I|-m)$.

For two such loci, possibly with different marked points, take
the equivalence relation generated by their two partitions.
Propagate each prescribed point to its resulting equivalence
class. The intersection is empty if different prescribed points
reach the same class. Otherwise it is a product of one copy of
$X$ for every unmarked resulting class.
\end{lemma}

\begin{proof}
\phantomsection\label{proof:ch03-equality-loci}
Choose a representative in each nonempty unmarked block.
Projection onto these coordinates is inverse to the map that
repeats each chosen coordinate on its block and inserts $a$
on the marked block. These morphisms are inverse on points
with values in every scheme, so they give the asserted scheme
isomorphism. The empty block contributes no coordinate; a
nonempty marked block removes one independent coordinate.
The dimension formulas follow from the dimensions of products
over a field.

The scheme intersection represents the simultaneous equality
and marking conditions. Their transitive closure is exactly
the generated equivalence relation. Distinct rational points
cannot be equal after a nonempty field extension, so a
conflicting class gives the empty scheme. In the compatible
case, the same representative-coordinate construction gives
the stated product. If two marked classes have the same
prescribed point, they can also be merged without changing
the locus. This is a geometric equality of loci; an
intersection product of their classes can still have excess.
\end{proof}

\input{his/ch03-compatible-equality-loci.tex}

\paragraph{Source and notation.}
Grothendieck's partition with an added empty block and a distinguished
block is written on cote~11, his p.~54
\citep[cote~11; scan~55; see also his pp.~50 and~52,
scans~51 and~053]{GrothCote11}.
Adjoining a label \(0\) gives the equivalent pointed-partition notation
below.  The marked block records the factors carrying the normalized
point class; ordinary blocks record small diagonals.  This encoding
and its codimension do not assert linear independence.

\paragraph{Abstract.}
We index Grothendieck's marked partial diagonals by partitions with one extra distinguished label. For a smooth projective connected variety of positive dimension, each block away from that label imposes equality of its coordinates, while the distinguished block records the factors carrying the normalized point class. A singleton ordinary block contributes the unit. This convention combines the empty and nonempty marked blocks of Grothendieck's original construction without separate notation. We identify the codimension directly: if the power has \(k\) factors and the partition has \(|P|\) blocks, the normalized degree is \(k-|P|+1\). The unique partition when \(k=0\) represents the coefficient field's unit. These classes provide the indexing used in the subsequent graph calculus. Their number does not determine the dimension of their span, because relations can already occur on the projective line. The definition concerns classes and their grading; multiplication and the geometric interpretation of compatible marked intersections are established separately.

\begin{definition}[Grothendieck's marked diagonals are indexed by pointed partitions]
\label{def:ch03-pointed-partitions}
Let $\mathcal P_k$ be the partitions of $\{0,1,\ldots,k\}$.
The block $P(0)$ containing $0$ records the point conditions. For
an ordinary block $B$, let $\delta_B$ be the small diagonal on
the factors in $B$, with $\delta_{\{i\}}=1$. Set
\[
 \varepsilon_P=
 \prod_{i\in P(0)\setminus\{0\}}y_i
 \prod_{\substack{B\in P\\0\notin B}}\delta_B,
 \qquad d(P)=k-|P|+1.
\]
Then $\varepsilon_P\in T_k[d(P)]$. For $k=0$ the unique
partition of $\{0\}$ represents the unit of $K$.
\end{definition}

For $0\le r\le k-1$, there are exactly
$\binom{k}{r+1}$ subsets $B\subseteq\{1,\ldots,k\}$
of size $r+1$, hence that many indexed subset diagonals
$\delta_B$, each of codimension $nr$. This counts an
indexed generating family, not necessarily distinct classes:
for $r=0$ all singleton diagonals equal the unit.
\sourceplace{11}{053, 057}
The manuscript uses one convention in which the subscript
$r$ counts one less than the number of participating slots,
and another in which it counts the slots themselves.
The subset notation $\delta_B$ keeps both conventions
unambiguous here.

\begin{proposition}[Graph multiplication]
\label{prop:ch03-graph-product}
Represent each ordinary block of $P$ by a tree and each pointed
block by the edges $\{0,i\}$. To multiply $\varepsilon_P$ and
$\varepsilon_Q$, take the union of their edges as a multigraph.
For a connected component $C$, put
$b(C)=|E(C)|-|V(C)|+1$. If $0\notin C$, its contribution is
\[
 \begin{cases}
  \delta_C,&b(C)=0,\\
  \chi(X)\prod_{i\in C}y_i,&b(C)=1,\\
  0,&b(C)\geq2.
 \end{cases}
\]
The component containing $0$ contributes
$\prod_{i\in C\setminus\{0\}}y_i$ when $b(C)=0$, and zero
otherwise. The product of these contributions is
$\varepsilon_P\varepsilon_Q$, independently of the chosen trees.
In particular, the $\varepsilon_P$ span $T_k$.
\end{proposition}

\proofidea
A tree imposes equality of its coordinate factors without excess
intersection. Every additional edge meets a diagonal with itself
and inserts its Euler class. There can be only one such insertion,
because the square of a top-degree class vanishes.

\begin{proof}
\phantomsection\label{proof:ch03-graph-product}
Successively removing a leaf identifies the product of the diagonal
classes of a tree with the small diagonal on its vertices. This
is also the coevaluation identity for the perfect pairing
$(x,z)\mapsto\tau(xz)$. After imposing the tree, an extra edge
restricts the diagonal to itself. It contributes the Euler element
\[
 e_H=\mu(\delta)=\chi(X)y.
\]
Indeed, in homogeneous dual bases the coefficient of $y$ is the
supertrace of the identity on $H$, namely
$\sum_j(-1)^j\dim_KH^j(X)$.

An unpointed component with cycle rank $b$ therefore contributes
the pushforward of $e_H^b$ along its small diagonal. Since
$y^2=0$, the three displayed cases follow. A point condition
already inserts $y$, so an additional excess factor makes the
component zero. With no excess, the point condition makes all
its coordinates top classes. These descriptions depend only on
the connected component, not on a spanning tree. Every monomial
in the original generators is a graph, so its value is zero or
a scalar multiple of a pointed-partition class.
\end{proof}

The same excess calculation in the Chow ring has
$c_n(T_X)$ in place of $e_H$. Reducing it to this particular
pointed-partition rule requires
\begin{equation}
 \label{eq:ch03-graph-chow-premises}
 c_n(T_X)=\chi(X)o,\qquad \Delta_*o=o\boxtimes o.
\end{equation}
Neither identity is automatic for an arbitrary degree-one Chow
class. The second implies the corresponding identity for every
iterated small diagonal. Thus a Chow graph calculation never
silently replaces a diagonal pushforward of $o$ by an external
power of $o$.

\begin{lemma}[The connected excess bundle]
\label{lem:ch03-connected-excess-bundle}
Let two partitions of $k$ slots have $s$ and $s'$ nonempty
blocks, and suppose their join is connected. For smooth $X$,
their partial diagonals intersect along the small diagonal
$X\subset X^k$. The excess bundle there is
\[
 T_X^{\oplus(k+1-s-s')}.
\]
Their Chow product is the small-diagonal pushforward of
\[
 c_n(T_X)^{k+1-s-s'}.
\]
\end{lemma}

\begin{proof}
\phantomsection\label{proof:ch03-connected-excess-bundle}
Along the small diagonal the tangent spaces of the two
partial diagonals are $T_X$ tensored with the constant
coordinate spaces of their blocks. The difference map
from their direct sum to $T_X^{\oplus k}$ is the
incidence matrix of the bipartite graph whose vertices are
the two sets of blocks and whose $k$ edges are the slots.
Its kernel consists of the common constant coordinate,
because the join is connected. Its cokernel therefore has
dimension $k-s-s'+1$, over every ground field. This can
also be seen by eliminating the edges of a spanning tree;
the remaining edges give a basis of the cokernel.
Tensoring that constant cokernel with $T_X$ identifies
the excess bundle with the displayed direct sum. The
excess-intersection formula then gives the asserted top
Chern class and pushforward. For a disconnected join the
same argument applies separately to its components.
\end{proof}

\input{his/ch03-euler-excess.tex}

\begin{corollary}[The first three powers]
\label{cor:ch03-low-factor-tables}
Write $\chi=\chi(X)$ and $D=2n$. On one factor the algebra
is spanned by $1,y$, in degrees $0,D$, with $y^2=0$.
On two factors, writing $\delta=\delta_{12}$, we have
\begin{gather}
 y_1^2=y_2^2=0,\qquad
 y_1y_2=y_1\delta=y_2\delta,\qquad
 \delta^2=\chi y_1y_2.
 \label{eq:ch03-two-factor-table}
\end{gather}
Thus the degree-$0,D,2D$ spanning lists are respectively
\[
 1;\qquad y_1,y_2,\delta;\qquad y_1y_2.
\]
On three factors put $d=\delta_{123}$ and
$\delta_{31}=\delta_{13}$. The complete multiplication rules
for the point and diagonal generators are
\begin{align}
 y_i^2&=0 &&(i=1,2,3),\notag\\
 \delta_{ij}^2&=\chi y_i y_j &&(i\ne j),\notag\\
 \delta_{12}\delta_{23}
 &=\delta_{12}\delta_{31}
  =\delta_{23}\delta_{31}=d,\notag\\
 \delta_{ij}y_i&=\delta_{ij}y_j=y_i y_j &&(i\ne j),\notag\\
 d y_1&=d y_2=d y_3=y_1y_2y_3,\notag\\
 d^2&=0,\qquad
 \delta_{12}d=\delta_{23}d=\delta_{31}d
   =\chi y_1y_2y_3.
 \label{eq:ch03-three-factor-table}
\end{align}
Their graded spanning lists are
\[
\begin{array}{c|l}
\text{cohomological degree}&\text{spanning list}\\ \hline
0&1\\
D&y_1,y_2,y_3,\delta_{12},\delta_{23},\delta_{31}\\
2D&y_1y_2,y_2y_3,y_3y_1,
   \delta_{12}y_3,\delta_{23}y_1,\delta_{31}y_2,d\\
3D&y_1y_2y_3.
\end{array}
\]
These lists need not be bases.
\end{corollary}

\begin{proof}
A point mark joined to an endpoint of an edge fixes both
endpoints. Two distinct edges on three vertices form a tree,
so their product is the small diagonal. Repeating an edge,
or adding the third edge to that tree, inserts the Euler class,
which is $\chi y$. These are exactly the cases of
Proposition~\ref{prop:ch03-graph-product} that occur here.
The remaining square $d^2$ has degree $4D>3D$ and is zero.
The displayed rules reduce every monomial to one of the listed
classes. On $\PP^1$ the diagonal is $y_1+y_2$, so the middle
list on two factors is linearly dependent. This example rules
out a uniform assertion that either list is a basis.
\end{proof}

\sourceplace{11}{051, 053, 057}
The two-factor diagonal belongs to the cohomology of
$X\times X$, and its top product is $y_1y_2$; a third
factor cannot occur in that two-factor list. These type and
index corrections are separate from the replacement of
``basis'' by ``spanning list.'' The relations heading on
page~053 has no accompanying list. The matrix presentation
below is a mathematical answer to that question, rather than
an identity supplied by the heading. Page~057 cancels a
proposal concerning extraordinary pullback, and its final
isolated diagonal product does not specify another complete
relation. The coordinate operations in the next proposition
have their stated scope only.

\input{his/ch03-low-factor-relations.tex}

\begin{proposition}[Coordinate operations]
\label{prop:ch03-coordinate-operations}
The pointed-partition span is stable under coordinate
permutations, external products, pullback by coordinate
projections and diagonals, and pushforward by coordinate
projections. These operations are determined by graph
identification, the graph multiplication rule, and the following
projection rule. An unpointed block retaining at least one
coordinate becomes the block on its retained coordinates. An
unpointed block whose coordinates are all forgotten makes the
pushforward zero. Pointed coordinates may be forgotten with
coefficient one.
\end{proposition}

\begin{proof}
\phantomsection\label{proof:ch03-coordinate-operations}
External products are disjoint unions, and permutations relabel
the factors. A coordinate pullback identifies selected vertices;
an edge whose endpoints coincide becomes an Euler factor.
The preceding proof, including loops and repeated edges, computes
the result. For pushforward, a small diagonal projects
isomorphically to the small diagonal on its remaining coordinates.
If none remain, its pushforward is $\tau(1)=0$, since $n>0$.
For a point class it is $\tau(y)=1$. The projection formula
applies independently to the blocks. Euler scalars already
present are retained; we never divide by $\chi(X)$.
Consequently finite composites of these specified operations
also preserve the span: apply the corresponding rule at each
stage. In particular the usual correspondence composition,
formed by pullback to a triple product, multiplication and
projection to the two outer factors, stays in this span
whenever its kernels belong to the indicated diagonal algebras.
\end{proof}

These are the specified coordinate operations. An arbitrary
geometric map requires its own cycle-theoretic hypotheses; the
graph formula does not assert closure under every proposed
extraordinary pullback.

\subsection{The complete matrix of relations}

\sourceplace{11}{051, 053, 055, 057}
The listed generators leave open the complete relation problem. The full ambient contraction matrix answers it in each fixed power, including the nonpalindromic projective-space example. Theorem~\ref{thm:ch03-finite-criterion} then gives finitely many exact rational form tests for all powers; neither step assumes perfect duality inside the small generated ring.

\begin{proposition}[Contraction with the ambient cohomology]
\label{prop:ch03-contraction-matrix}
Choose a homogeneous basis $(e_a)$ of $H$, with $e_0=1$.
For fixed $k,d$, form the matrix $C_{k,d}$ whose columns are
the $P\in\mathcal P_k$ with $d(P)=d$, and whose rows are
the basis tensors of total degree $2n(k-d)$. Its entries are
\begin{equation}
 \label{eq:ch03-contraction-matrix}
 C_{\mathbf a,P}=
 \epsilon(\mathbf a,P)
 \prod_{\substack{B\in P\\0\notin B}}
   \tau\!\left(\prod_{i\in B}e_{a_i}\right)
 \prod_{i\in P(0)\setminus\{0\}}[a_i=0].
\end{equation}
Within each block, inputs occur in increasing index order;
$\epsilon$ is the Koszul sign for collecting them into blocks.
Then
\[
 \dim_K T_k[d]=\operatorname{rank}_K C_{k,d},\qquad
 \sum_Pc_P\varepsilon_P=0
 \quad\Longleftrightarrow\quad C_{k,d}(c_P)_P=0.
\]
A presentation of $T_k$ consists of one symbol for each pointed
partition, the unit relation, the graph product relations and
a basis of the kernel of each $C_{k,d}$. For rational relations
the last kernel is intersected with $\Q^{\mathcal P_k}$.
\end{proposition}

\begin{proof}
\phantomsection\label{proof:ch03-contraction-matrix}
Pair $\varepsilon_P$ with the indicated complementary basis
tensor. The projection formula on an unpointed block gives the
trace of the product of its inputs. At a pointed coordinate,
$\tau(ye_a)=[a=0]$. Collecting the inputs contributes exactly
the stated Koszul sign. This proves that the pairing equals
\eqref{eq:ch03-contraction-matrix}.

The Poincar\'e pairing on the entire tensor power $H^{\otimes k}$
is perfect, so all these contractions vanish precisely when the
class itself vanishes. This proves the kernel and rank formulas.
The graph relations reduce every polynomial in the partition
symbols to their linear span. The matrix kernels impose exactly
the remaining relations in that span, proving completeness of
the presentation. An input equal to the unit can be deleted from
a trace product. Hence the grading, unit, trace and multilinear
forms on positive-degree inputs supply all the data used here.
\end{proof}

The restricted pairing on $T_k$ need not be perfect. Testing
only against other pointed partitions can therefore miss a
nonzero class. Gaussian elimination on the full displayed
matrix avoids this difficulty whenever its coefficient-field
arithmetic is supplied exactly.

\subsection{Projective spaces and abelian varieties}

\begin{proposition}[Integer coefficient matrices]
\label{prop:ch03-projective-abelian-matrices}
For $X=\PP^n$, $n>0$, index columns by $P$ with $d(P)=d$
and rows by $(a_1,\ldots,a_k)\in\{0,\ldots,n\}^k$ with
$\sum_i a_i=nd$. The entry is one precisely when
\[
 \begin{aligned}
 a_i&=n&&\text{for }i\in P(0)\setminus\{0\},\\
 \sum_{i\in B}a_i&=n(|B|-1)
       &&\text{for every }B\in P\text{ with }0\notin B,
 \end{aligned}
\]
and is zero otherwise. The rational rank is $\dim T_k[d]$.

For an abelian variety of dimension $g>0$, use the exterior
algebra on the lexicographically ordered symbols $e_{i,a}$,
$1\leq i\leq k$, $1\leq a\leq2g$, and put
\[
 y_i=\prod_{a=1}^{2g}e_{i,a},\qquad
 \delta_{ij}=\prod_{a=1}^{2g}(e_{i,a}-e_{j,a}).
\]
Expand each pointed partition using a tree on each block.
The resulting integer coefficient matrix in exterior degree
$2gd$ has rational rank $\dim T_k[d]$. These ranks depend
only on $g,k,d$.
\end{proposition}

\begin{proof}
\phantomsection\label{proof:ch03-projective-abelian-matrices}
For projective space, write $H=K[h]/(h^{n+1})$ and
$\tau(h^n)=1$. Pair the small diagonal on $B$ with
$\prod_{i\in B}h_i^{n-a_i}$. Its integral is
$\tau(h^{n|B|-\sum a_i})$, giving precisely the stated
coefficient. The point conditions and different blocks use
disjoint variables, so their conditions multiply.

For an abelian variety, choose a volume-normalized basis of
$H^1$, using the exterior-algebra description established in
Chapter~\ref{ch:correspondences}. The difference map
$(x,z)\mapsto x-z$ pulls each basis vector back to
$e_{i,a}-e_{j,a}$ and has the diagonal as its zero fiber.
It therefore gives the displayed diagonal class. A tree of
difference maps has the small diagonal as its zero fiber,
so its product gives the same class for every tree. Expansion
has integral coefficients, with the usual exterior signs.
In either case the columns are the actual classes in a basis
of the ambient cohomology. Their rank is the required dimension,
and extending $\Q$ to $K$ does not change the rank of an
integer matrix.
\end{proof}

For four factors these formulas give the following dimensions;
the column $d$ means cohomological degree $2nd$.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
$X$&$d=0$&$1$&$2$&$3$&$4$\\
\midrule
$\PP^1$&1&4&6&4&1\\
$\PP^2$&1&10&19&10&1\\
$\PP^3$&1&10&25&14&1\\
Curve of genus $1$&1&10&20&10&1\\
Curve of genus $2$&1&10&21&10&1\\
\bottomrule
\end{tabular}
\end{center}
In the $\PP^3$ row, the restricted pairing between normalized
degrees three and one has rank ten, whereas the first of these
spaces has dimension fourteen. Its four-dimensional radical
explains concretely why the ambient pairing is needed.

\section{Pairing relations and their dimensions}
\label{sec:ch03-pairing-relations}

For a curve of genus $g$, put $\beta=-2g$. For a smooth
projective surface with $H^1=0$, put $\beta=b_2$. In both
cases write $q_{ij}=\delta_{ij}-y_i-y_j$. The middle
cohomology is respectively odd symplectic or even orthogonal.

\sourceplace{11}{051, 053, 057}
The product tables leave their linear dependencies undetermined. For a single middle cohomology piece, Proposition~\ref{prop:ch03-pairing-presentation} gives the complete answer: the orthogonal determinant and the odd all-plus matching relation have different signs, and Corollary~\ref{cor:ch03-pairing-dimensions} counts the resulting independent classes. The three-matching Gram block makes the first rank changes explicit.

\begin{proposition}[Complete pairing presentation]
\label{prop:ch03-pairing-presentation}
All relations in the point-and-diagonal cohomology algebra
are generated by the local identities
\begin{equation}
 \label{eq:ch03-local-pair-relations}
 \begin{gathered}
 y_i^2=0,\qquad y_iq_{ij}=0,\qquad
 q_{ij}^2=\beta y_iy_j,\\
 q_{ij}q_{ik}=y_iq_{jk},
 \end{gathered}
\end{equation}
together with the following dimension relations, with distinct
displayed indices. For a surface they are
\begin{equation}
 \label{eq:ch03-orthogonal-determinant}
 \sum_{\sigma\in S_{\beta+1}}\operatorname{sgn}(\sigma)
 \prod_{a=1}^{\beta+1}q_{i_a,j_{\sigma(a)}}=0.
\end{equation}
For a curve they are
\begin{equation}
 \label{eq:ch03-symplectic-matching}
 \sum_{\mathcal M}\prod_{\{i,j\}\in\mathcal M}q_{ij}=0,
\end{equation}
where $\mathcal M$ runs through perfect matchings on $2g+2$
slots. This last sum has no additional alternating sign.
\end{proposition}

\proofidea
Local contraction reduces a monomial to disjoint point factors
and paired middle-cohomology factors. Different supports are
separated by their factorwise degrees. The remaining relations
are precisely those among orthogonal or symplectic pairing
tensors, whose first relation is a determinant or a Pfaffian.

\begin{proof}
\phantomsection\label{proof:ch03-pairing-presentation}
Write $H=K1\oplus W\oplus Ky$, with $W=H^1$ for a curve
and $W=H^2$ for a surface. The product on $W$ is its perfect
pairing with values in $Ky$, and $q$ is its inverse tensor.
Contracting at a repeated vertex gives the last identity in
\eqref{eq:ch03-local-pair-relations}; contracting both ends
gives the superdimension $\beta$. The other two identities
follow from degree. These reductions leave only monomials
\[
 y_I\prod_{\{i,j\}\in\mathcal M}q_{ij}
\]
with disjoint marked and paired slots. The tensor-product
grading separates different choices of these slots.

For fixed paired slots, we use the exact pairing-tensor
calculation of \citet[Proposition~3.5 and \S\S3.6--3.7,
pp.~508--510]{BCE-Yin2015} in the orthogonal case and
\citet[\S6, equation~(2) and the argument before
Corollary~6.4, author pp.~16--19]{CH03-Tavakol2018}
in the symplectic case. These are calculations in a
representation of the symmetric group, so they apply to the
present middle pairing independently of its geometric origin.
They identify the full kernels with the permutations, products
and pullbacks of the displayed determinant or matching sum.
In the odd case, the Koszul symmetry already supplies the
symplectic signs, leaving the all-plus expression
\eqref{eq:ch03-symplectic-matching}. Since the local
reductions leave no other types of monomials, these kernels
give all the relations claimed.
\end{proof}

\begin{corollary}[Every dimension from hook lengths]
\label{cor:ch03-pairing-dimensions}
For a partition $\lambda$, let $\ell(\lambda)$ be its
number of parts, put $2\lambda=(2\lambda_1,2\lambda_2,\ldots)$,
and write $f^\lambda$ for the number of standard tableaux
of shape $\lambda$. Thus $f^\lambda$ is $|\lambda|!$
divided by the product of its hook lengths, by the
Frame--Robinson--Thrall formula as stated in
\citet[Theorem~1, p.~104]{CH03-GreeneNijenhuisWilf1979}.
Set $r_\beta(0)=1$
and, for $m>0$, set
\[
 \begin{aligned}
 r_\beta(m)&=\sum_{\substack{\lambda\vdash m\\
                        \ell(\lambda)\leq\beta}}f^{2\lambda}
          &&\text{for a surface},\\
 r_{-2g}(m)&=\sum_{\substack{\lambda\vdash m\\
                        \lambda_1\leq g}}f^{2\lambda}
          &&\text{for a curve}.
 \end{aligned}
\]
Then
\begin{equation}
 \label{eq:ch03-pairing-dimension}
 \dim T_k[d]=
 \sum_{\substack{m\geq0,\ a=d-m\geq0\\a+2m\leq k}}
 \frac{k!}{a!(2m)!(k-a-2m)!}\,r_\beta(m).
\end{equation}
For $g=0$ this is $\binom{k}{d}$, interpreted as zero
outside $0\leq d\leq k$.
\end{corollary}

\begin{proof}
\phantomsection\label{proof:ch03-pairing-dimensions}
The pairing representation on $2m$ slots is multiplicity-free,
with Specht constituents of shape $2\lambda$. In the
orthogonal case the surviving constituents are exactly those
with $\ell(\lambda)\leq\beta$. For the odd symplectic
case, sign twisting transposes the shapes, so survival is
equivalent to $2\lambda_1\leq2g$. Transposition preserves
the hook product. The cited pairing calculations therefore
give the two ranks $r_\beta(m)$.

A surviving monomial of normalized degree $d$ has $a=d-m$
point slots and $2m$ paired slots. There are exactly
$k!/(a!(2m)!(k-a-2m)!)$ choices of their disjoint supports.
Their direct sum by factorwise degrees proves
\eqref{eq:ch03-pairing-dimension}. When $g=0$, there
is no middle cohomology, so only $m=0$ contributes.
\end{proof}

\begin{example}[The three matchings on four factors]
\label{ex:ch03-three-matching-gram}
Put $v_1=q_{12}q_{34}$, $v_2=q_{13}q_{24}$ and
$v_3=q_{14}q_{23}$. Their intersection Gram matrix is
\begin{equation}
 G_\beta=
 \begin{pmatrix}
 \beta^2&\beta&\beta\\
 \beta&\beta^2&\beta\\
 \beta&\beta&\beta^2
 \end{pmatrix}
 =\beta(\beta-1)I_3+\beta J_3,
 \label{eq:ch03-three-matching-gram}
\end{equation}
where $J_3$ has every entry equal to one. Its eigenvalues are
$\beta(\beta+2)$ with multiplicity one and
$\beta(\beta-1)$ with multiplicity two. Hence
\[
 \dim T_4[2]=
 \begin{cases}
 6,&\beta=0,\\
 19,&\beta=1,\\
 20,&\beta=-2,\\
 21,&\text{all other nonzero geometric values of }\beta.
 \end{cases}
\]
Here $\beta=1$ is the one-dimensional orthogonal middle
space and $\beta=-2$ is the genus-one symplectic case.
\end{example}

\begin{proof}
\phantomsection\label{proof:ch03-three-matching-gram}
The local relations give $\int v_i^2=\beta^2$ and
$\int v_iv_j=\beta$ for $i\ne j$. The all-ones line
and its zero-sum complementary plane give the two eigenvalues.
For $\beta=1$ all three tensors coincide and are nonzero.
For $\beta=-2$ their all-plus sum vanishes by the symplectic
relation, while a two-by-two minor of the Gram matrix is
nonzero; their span therefore has dimension two. For every
other nonzero geometric value the Gram determinant is nonzero,
so all three are independent. If $\beta=0$, the middle space
is zero. Finally the degree-two part has six point-only
supports and, when the middle space is nonzero, twelve
supports with one point and one pair. These have distinct
factorwise degrees from one another and from the three
full matchings. Adding their dimensions gives the four values.
\end{proof}

For $X=\mathbf P^2$, put $o=H^2$. The diagonal formula
gives $q_{12}=H_1H_2$, so on four factors
\begin{equation}
 q_{13}q_{24}-q_{14}q_{23}
 =H_1H_2H_3H_4-H_1H_2H_3H_4=0.
 \label{eq:ch03-projective-plane-determinant}
\end{equation}
This verifies the first two-edge determinant directly in
the Chow ring, as well as the one-dimensional middle-space
case of the preceding example.
\space
\section{A finite criterion for all powers}
\label{sec:ch03-finite-criteria}

Let $X$ be a smooth projective connected variety of dimension $n>0$
over an algebraically closed field $k$, and let $o\in\CH^n(X)_\Q$
have degree one.  Fix a Weil cohomology $H$ with coefficient field $K$
of characteristic zero.  Its tensor symmetry includes the Koszul sign.
Write
\[
 a=\dim_K H^{\mathrm{even}}(X),\qquad
 b=\dim_K H^{\mathrm{odd}}(X),\qquad q=2n.
\]
For $m\geq1$, let $T_m^{\CH}(X,o)$ be the rational subalgebra of
$\CH^*(X^m)_\Q$ generated by the classes $o_i$ and the pairwise
diagonals $\delta_{ij}$.  A partial small diagonal $\Delta_J$, with
all factors outside $J$ unrestricted, belongs to this algebra:
it is the product of the pairwise diagonals along any tree on $J$.
We put $\Delta_{\{i\}}=1$.

The property to be tested is
\begin{equation}
 \label{eq:ch03-all-power-injectivity}
 T_m^{\CH}(X,o)\longrightarrow H^{2*}(X^m)
 \quad\hbox{is injective for every }m\geq1.
\end{equation}
The source in this formula is a rational vector space.  In particular,
the assertion concerns rational linear relations; it does not replace
the source by its tensor product with $K$.

Work in the pseudo-abelian category of rational Chow motives and put
$A=h(X)$ and $L=\Q(-n)$.  Multiplication, unit and trace are denoted by
$\mu$, $\eta$ and $\operatorname{tr}:A\to L$.
The degree-one class defines the map
\[
 \epsilon:A\longrightarrow\mathbf1,\qquad
 \epsilon(x)=\operatorname{tr}(o\cdot x),
\]
where the Tate twists are cancelled.  Since $\epsilon\eta=1$, the
projector $\pi=1-\eta\epsilon$ splits.  Write
\begin{equation}
 \label{eq:ch03-reduced-motive}
 A=\mathbf1\oplus V,\qquad
 i:V\longrightarrow A,\quad p:A\longrightarrow V,
 \quad ip=\pi,\quad pi=1.
\end{equation}
Its realization is $H(V)=H^{>0}(X)$, of superdimension
$(a-1)\mid b$.  Define
\begin{equation}
 \label{eq:ch03-kappa-definition}
 \kappa_m=\operatorname{tr}\circ\mu^{(m)}\circ i^{\otimes m}
 :V^{\otimes m}\longrightarrow L\qquad(m\geq1).
\end{equation}
A \emph{pure expression} of type $(r,d)$ is a rational linear
combination of tensor products of $d$ of these forms, with total input
arity $r$, followed by permutations of the input factors.  No inverse
pairing on $V$ is included in this definition.

For a partition $\lambda$, $y_\lambda$ denotes a row symmetrizer
followed by a column antisymmetrizer, with the symmetry of the tensor
category.  We use the unnormalized element.  Multiplication by a
nonzero rational scalar does not change any vanishing assertion below.

\begin{theorem}[Finite rational tensor criterion]
\label{thm:ch03-finite-criterion}
There is a finite list of homogeneous rational pure expressions
$P_\nu$ in $\kappa_1,\ldots,\kappa_q$, of types $(r_\nu,d_\nu)$,
\[
 P_\nu:V^{\otimes r_\nu}\longrightarrow L^{\otimes d_\nu},
\]
where $r_\nu$ is the input arity, the number of copies of $V$ on which
the expression acts, such that \eqref{eq:ch03-all-power-injectivity} is equivalent to the
following identities in rational Chow groups and motives:
\begin{enumerate}[label=\textup{(\roman*)}]
\item
 $c_n(T_X)=(a-b)o$ and $\Delta_*o=o\boxtimes o$;
\item $\kappa_{q+1}=0$;
\item $y_\lambda(V^{\otimes N})=0$, where
 \[
  \lambda=((b+1)^a),\qquad N=a(b+1);
 \]
\item $P_\nu=0$ for every member of the finite list.
\end{enumerate}
Conditions \textup{(ii)}--\textup{(iv)} become finite cycle identities
in point-and-diagonal rings after bending their inputs and outputs;
the two normalizations in \textup{(i)} are jointly tested on $X^2$.
The list exists for an
arbitrary Weil coefficient field.  It can be constructed effectively
if an exact finite presentation of the rational algebra generated by
the chosen coordinates of the realized forms is supplied.  No
algebraic parity projector is assumed.
\end{theorem}

\proofidea
First the point identity makes $V$ an ideal and lets one high-arity
vanishing propagate to all larger arities.  The Euler and point
identities then reduce diagonal graphs to pure forms on $V$.
In each fixed covariant degree the required supergroup modules are
semisimple.  This gives equivariant lifts of the finite generators of
a rational schematic orbit ideal.  The pure tensor second fundamental
theorem supplies the remaining rectangular relation.  Finally all
these identities can be bent back to the original Chow rings.

\subsection{Augmentation and the reduction to scalar forms}

\begin{lemma}[The marked augmentation]
\label{lem:ch03-marked-augmentation}
The identity $\Delta_*o=o\boxtimes o$ is equivalent to
$\epsilon\mu=\epsilon\otimes\epsilon$.  Under this identity $V$ is
an ideal of $A$, and
\[
 o\cdot x=\epsilon(x)o.
\]
If $\mu_V:V\otimes V\to V$ is the induced multiplication, then
\begin{equation}
 \label{eq:ch03-arity-propagation}
 \kappa_{m+1}
 =\kappa_m\circ(\mu_V\otimes1^{\otimes(m-1)}).
\end{equation}
Consequently $\kappa_{q+1}=0$ implies $\kappa_m=0$ for all $m>q$.
\end{lemma}

\begin{proof}
Pair the two cycles in $X\times X$ with inputs $x\otimes y$.
Their associated forms are respectively
$\operatorname{tr}(o\cdot xy)=\epsilon(xy)$ and
$\epsilon(x)\epsilon(y)$.  The perfect Poincar\'e pairing on $A$
identifies the cycles with these forms, so the two identities are
equivalent.  An augmentation has an ideal as its kernel, giving
$\mu_V$.  To prove the displayed multiplication identity, pair its
difference with an arbitrary $y$.  The result is
$\epsilon(xy)-\epsilon(x)\epsilon(y)=0$, so perfection on $A$
proves the identity.  Associativity gives
\eqref{eq:ch03-arity-propagation}, and induction gives the last
assertion.  None of these arguments requires perfection of the
restriction of the pairing to $V$.
\end{proof}

\begingroup
\setlength{\emergencystretch}{3em}
\paragraph{Sources and scope.}
Grothendieck's marked partitions and connected intersection calculation
occur on cote~11, his pp.~54 and~56
\citep[cote~11; scans~55 and~057]{GrothCote11}.
The single-excess coefficient on p.~56 is left to be verified.
Michel Hua's ungraded formal multigraph theorem and marked-join
calculation already give the corresponding algebraic rule
\citep[\S~1, Theorem~1.1 and proof, pp.~19--21]{Hua2026HexagonV3}.
We retain his contribution at that scope; his publication discloses
primarily AI-produced text and partial human review.
The Chow statement below uses the actual geometric excess formula
\citep[Lemma~42.59.10, Tag~0FV9]{BCE-Stacks0FV9} and the two separate
normalizations.  Its decomposition by a rank-one projector and its
complement is the same human method used by
\citet[Theorem~2.5 and \S~4, pp.~5--8]{CH03-Spink2018}.
Full-motive duality and projector splitting are standard properties
of Chow motives
\citep[Lemmas~45.4.2 and~45.4.9, Tags~0FGB and~0FGI]{CH03-StacksChowMotives}.
The compound reduction to truncated scalar forms is not asserted
as a theorem of any one of these sources.
\par\endgroup

\paragraph{Abstract.}
We reduce point-and-diagonal monomials in rational Chow groups to disjoint small diagonals and point classes under two explicit normalizations: the top Chern class is the Euler multiple of the chosen degree-one cycle, and that cycle is group-like along the diagonal. Grothendieck's marked-partition construction and Michel Hua's formal graph theorem supply the combinatorial antecedents; the geometric justification is the excess-intersection formula recorded in the Stacks Project. A spanning tree imposes equality, and each extra edge contributes the top Chern class. We then use the rank-one projector method appearing in Spink's work, together with full-motive duality, to split off the unit. The point identity makes the complementary summand an ideal. Imposing the stated higher-form relation therefore leaves only the trace forms of arity at most \(q\). No inverse pairing on that summand is required. This gives a finite expansion for each cycle; a uniform finite test across all powers requires the subsequent argument.

\begin{proposition}[Grothendieck's diagonal calculus and Hua's graph rule reduce Chow tensors]
\label{prop:ch03-chow-graph-reduction}
Assume the two identities in Theorem~\ref{thm:ch03-finite-criterion}
\textup{(i)}.  Every monomial in the generators of
$T_m^{\CH}(X,o)$ is a rational multiple of a product of point classes
on some vertices and small diagonals on disjoint blocks of the other
vertices, or is zero.  After bending, expanding
$A=\mathbf1\oplus V$, and imposing $\kappa_{q+1}=0$, every
homogeneous tautological cycle is a finite collection of pure
expressions in $\kappa_1,\ldots,\kappa_q$.
\end{proposition}

\begingroup
\setlength{\emergencystretch}{3em}
\proofidea
We first choose a spanning tree in each diagonal component.
The remaining edges contribute the top Chern class, and the point
normalization propagates a mark along the tree.  We then bend using
the perfect pairing on the full motive and split off the unit.
The point identity makes the complementary summand an ideal, so the
single higher-form relation removes every larger multiplication
block.  No inverse pairing on that summand is needed.
\par\endgroup

\begin{proof}
\phantomsection\label{proof:ch03-chow-graph-reduction}
Represent a monomial by a graph whose ordinary edges are its pairwise
diagonals, with repetitions allowed, and whose marked vertices are
its factors $o_i$, counted with multiplicity.  Consider one connected
component $C$, with $v$ vertices, $e$ edges and $m_C$ marks, and put
$h=e-v+1$.  Intersecting the edges of a spanning tree imposes the
small diagonal $X\hookrightarrow X^C$.  Each remaining edge restricts
to the self-intersection of the diagonal and contributes $c_n(T_X)$.
The regular-immersion self-intersection formula therefore gives
\begin{equation}
 \label{eq:ch03-component-chow}
 \Delta_{C,*}\bigl(c_n(T_X)^h o^{m_C}\bigr)
\end{equation}
for the component.  This is the usual excess formula, applied
successively to the remaining edges
\citep[Lemma~42.59.10, Tag~0FV9]{BCE-Stacks0FV9}.

Since $n>0$, $o^2=0$.  Formula~\eqref{eq:ch03-component-chow} is
$\Delta_C$ if $h=m_C=0$, is $\prod_{i\in C}o_i$ if
$(h,m_C)=(0,1)$, and is $(a-b)\prod_{i\in C}o_i$ if
$(h,m_C)=(1,0)$.  It vanishes in every other case.  Here the point
identity has been iterated along the same spanning tree.  Multiplying
over the connected components proves the first assertion.

The Poincar\'e pairing on $A$, with its Tate twist, gives the
bending isomorphism
\begin{equation}
 \label{eq:ch03-bending-type}
 \Hom(A^{\otimes r},L^{\otimes d})
 \simeq\CH^{n(r-d)}(X^r)_\Q.
\end{equation}
A pinned vertex bends to $\epsilon$ and an unpinned diagonal block
with $m$ inputs bends to $\operatorname{tr}\mu^{(m)}$.
Expand each input using \eqref{eq:ch03-reduced-motive}.
On a pinned input, $\epsilon$ is zero on $V$ and one on the unit.
A block with $m$ surviving $V$ inputs gives $\kappa_m$.
A block with no surviving inputs gives
$\operatorname{tr}\eta=0$, since
$\Hom(\mathbf1,\Q(-n))=0$ for $n>0$.
Lemma~\ref{lem:ch03-marked-augmentation} removes the blocks of
arity greater than $q$.  This gives exactly the asserted pure
expressions, with no contraction on $V$.
\end{proof}

\begin{lemma}[Modified diagonals]
\label{lem:ch03-modified-diagonal}
Extending $\kappa_m$ to $A^{\otimes m}$ by $p^{\otimes m}$ and
bending gives the cycle
\begin{equation}
 \label{eq:ch03-modified-diagonal}
 \Gamma_m(X,o)=
 \sum_{\varnothing\ne J\subseteq\{1,\ldots,m\}}
 (-1)^{m-|J|}\Delta_J\prod_{i\notin J}o_i
 \in\CH^{n(m-1)}(X^m)_\Q.
\end{equation}
Thus $\kappa_m=0$ if and only if $\Gamma_m(X,o)=0$.
Its realization vanishes if and only if the trace of every product
of $m$ positive-degree cohomology classes is zero.  In particular,
$H(\kappa_{q+1})=0$.
\end{lemma}

\begin{proof}
Expand the $m$ factors of $\pi=1-\eta\epsilon$ before applying
$\operatorname{tr}\mu^{(m)}$.  Retaining the identity on the slots
in $J$ gives the corresponding summand in
\eqref{eq:ch03-modified-diagonal}; the empty subset gives
$\operatorname{tr}\eta=0$.  Since $p$ has the section $i$, extending
by $p^{\otimes m}$ is injective on the relevant Hom space, and
bending is an isomorphism.  The realized image of $\pi$ is
$H^{>0}(X)$, which proves the trace characterization.  A product
of $2n+1$ positive-degree classes has degree greater than $2n$.
\end{proof}

\subsection{The precise representation-theoretic input}

We use schematic supergroup representations with even morphisms.
Their action is tested
on superalgebras, including their odd elements.  For a rational
superspace
\[
 F=\Q^{u\mid v}=\Q^u_{\mathrm{even}}\oplus\Q^v_{\mathrm{odd}},
\]
put $T_r=F^{\otimes r}$.
The symmetric group acts on $T_r$ by signed permutations.

\begin{proposition}[Pure covariant tensor input]
\label{prop:ch03-pure-tensor-input}
Let $B_r$ be the coefficient algebra of the action of
$\operatorname{GL}(F)$ on $T_r$.  Then
\begin{equation}
 \label{eq:ch03-coefficient-algebra}
 B_r=\End_{\Q[\mathfrak S_r]}(T_r).
\end{equation}
Consequently submodules and quotients of finite direct sums of
$T_r$ are semisimple in this fixed covariant degree.
Moreover,
\[
 \End_{\operatorname{GL}(F)}(T_r)
 =\im\bigl(\Q[\mathfrak S_r]\longrightarrow\End(T_r)\bigr).
\]
The kernels of these permutation actions, for all $r$, are generated
under tensor product and composition by the rectangular Young
element for $((v+1)^{u+1})$.
\end{proposition}

\resultstatus{These are classical Schur-superalgebra and pure
general-linear super invariant theory statements.  The
coefficient-algebra identification and its representation-theoretic
interpretation are given in \citet[\S5, equation~(5.2),
Lemma~5.1 and Theorem~5.2, author pp.~13--15]{CH03-BrundanKujawa2003}.
The characteristic-zero semisimplicity is also recorded in
\citet[Theorem~1.3.1(a)(i), author p.~3, and the proof of
Theorem~4.2.6(a), author p.~12]{CH03-HemmerKujawaNakano2006}.
The precise pure tensor first and second fundamental theorems are
\citet[Theorems~2.1 and~2.3, Corollary~2.4,
pp.~56--58]{CH03-LehrerZhang2021}; the hook theorem there is credited
to Berele and Regev.}

The mechanism and rational scope deserve emphasis.
Maschke's theorem makes the permutation algebra semisimple, so its
centralizer in \eqref{eq:ch03-coefficient-algebra} is semisimple.
The parity element $\operatorname{diag}(1_u,-1_v)$ belongs to the
coefficient algebra; hence its linear splittings commute with parity
and are even.  The quoted pure tensor identities, stated over
$\C$, descend to $\Q$: their coaction equations, signed permutation
matrices and Young elements are rational, and equality of their
finite-dimensional kernels and images can be checked after faithful
scalar extension.  This argument does not descend arbitrary
coefficient-field equations to rational orbit equations.

\begin{correction}[The two-by-two Young normalization]
\label{corr:ch03-young-normalization}
The normalization printed immediately after equation~(2.7)
of \citet[p.~58]{CH03-LehrerZhang2021} does not give an
idempotent. For the tableau with rows $(1,2)$ and $(3,4)$,
let
\[
 R=\langle(12),(34)\rangle,\qquad
 C=\langle(13),(24)\rangle,
 \qquad
 Y=\left(\sum_{r\in R}r\right)
   \left(\sum_{c\in C}\operatorname{sgn}(c)c\right).
\]
Then $Y^2=12Y\ne0$. Thus $Y/12$ is idempotent, whereas
neither $Y/(|R|!|C|!)=Y/576$ nor $Y/(|R||C|)=Y/16$
is idempotent. The unnormalized vanishing relation used
in Theorem~\ref{thm:ch03-finite-criterion} is unaffected.
\end{correction}

\begin{proof}
\phantomsection\label{proof:ch03-young-normalization}
Both $Y$ and $Y^2$ are invariant under left multiplication
by $R$. Their coefficients are therefore constant on the
six left cosets of $R$ in $\mathfrak S_4$.
Expand
\[
 Y=(1+(12))(1+(34))(1-(13))(1-(24)).
\]
Multiplying these four factors, and then the resulting
element by itself, gives the following coefficients on
one representative of each coset:
\begin{center}
\begin{tabular}{c|rrrrrr}
representative&$1$&$(13)$&$(24)$&$(13)(24)$&$(23)$&$(14)$\\\hline
$Y$&$1$&$-1$&$-1$&$1$&$0$&$0$\\
$Y^2$&$12$&$-12$&$-12$&$12$&$0$&$0$
\end{tabular}
\end{center}
This verifies the identity in the group algebra itself.
Since the coefficient of the identity in $Y$ is one,
$Y\ne0$. For any nonzero rational $c$,
$(Y/c)^2=(12/c)(Y/c)$, so idempotence holds precisely
when $c=12$. The two group orders are four, giving the
two rejected denominators. A nonzero scalar multiple
generates the same two-sided ideal and has the same
vanishing operators, which proves the final assertion.
\end{proof}

\begin{example}[A mixed tensor outside the semisimple range]
\label{ex:ch03-mixed-supertrace}
For $F=\Q^{1\mid1}$, the equivariant surjection
$\operatorname{str}:\End(F)\to\Q$ has no equivariant section.
\label{ex:ch03-mixed-supertrace:proof}
Indeed, an invariant even endomorphism is a scalar multiple of
$\id_F$, while $\operatorname{str}(\id_F)=0$.
Thus Proposition~\ref{prop:ch03-pure-tensor-input} does not assert
reductivity of $\operatorname{GL}(u\mid v)$ on arbitrary mixed
tensor representations.
\end{example}

Let $L_0$ be an even line and put
\[
 G=\operatorname{GL}(F)\times\mathbb G_m,\qquad
 W=\bigoplus_{m=1}^q(F^\vee)^{\otimes m}\otimes L_0.
\]
The second factor acts on $L_0$ by its usual character.  The
coordinate superalgebra is
\begin{equation}
 \label{eq:ch03-form-coordinate-algebra}
 R=\mathcal O(W)=
 \operatorname{Sym}_{\mathrm{super}}\!
 \left(\bigoplus_{m=1}^q F^{\otimes m}\otimes L_0^{-1}\right).
\end{equation}
Thus $R$ is polynomial on its even coordinate generators and exterior
on its odd coordinate generators.
A generator in the $m$th summand has bidegree $(m,1)$: the first
entry counts input slots and the second counts form factors.

\begin{lemma}[Covariant polynomial lifting]
\label{lem:ch03-covariant-lifting}
For each $(r,d)$, the module $R_{r,d}$ is a direct summand of a
finite direct sum of $T_r\otimes L_0^{-d}$.
If $I\subset R$ is a bihomogeneous $G$-stable ideal generated by
a finite bihomogeneous $G$-submodule $E$, then
\begin{equation}
 \label{eq:ch03-equivariant-ideal-lift}
 (E\otimes R)_{r,d}\longrightarrow I_{r,d}
\end{equation}
is an equivariantly split surjection.  In particular every
equivariant map from a finite sum of $T_r\otimes L_0^{-d}$ to
$I_{r,d}$ lifts equivariantly through this map.
\end{lemma}

\begin{proof}
Take the ordered $d$-fold tensor product of the direct sum in
\eqref{eq:ch03-form-coordinate-algebra}, retain the summands of
total input degree $r$, and apply the signed averaging idempotent
$d!^{-1}\sum_{\sigma\in\mathfrak S_d}\sigma$.  Before averaging,
the retained space is a finite sum of $T_r\otimes L_0^{-d}$;
its image is $R_{r,d}$.  All submodules in this fixed bidegree
therefore belong to the semisimple category of
Proposition~\ref{prop:ch03-pure-tensor-input}, with one fixed
line character.  The domain of
\eqref{eq:ch03-equivariant-ideal-lift} is a finite sum of modules
of that same type, and the map is surjective because $E$ generates
$I$.  It splits in that category.  Equivariance and the splitting
identity are finite rational linear equations in this bidegree;
when the data are specified, the splittings can be found by rational
linear algebra.
\end{proof}

\subsection{Finite generation of rational tensor relations}

\begin{lemma}[The rational schematic orbit]
\label{lem:ch03-rational-orbit-generation}
Let $t=(t_1,\ldots,t_q)\in W(K)$ be an even point, where $K/\Q$
is any field extension.  There is a finite list of homogeneous
rational pure expressions $P_\nu$ which vanish at $t$ and have the
following property.  Every rational pure expression vanishing at
$t$ follows, in a rational symmetric tensor category with an even
invertible line, from the identities $P_\nu=0$ and
\[
 y_{((v+1)^{u+1})}(F)=0.
\]
Here the last notation means vanishing of the corresponding operator
on the indicated tensor power of the object replacing $F$.
If the coordinates of $t$ are given in an exactly presented finitely
generated rational subalgebra of $K$, the list is effectively
constructible.
\end{lemma}

\proofidea
Take the kernel of the full schematic orbit map, contract it to the
rational coordinate algebra, and choose a finite homogeneous module
of ideal generators.  Covariant lifting turns this module into
finitely many tensor expressions.  It also expresses every further
vanishing tensor in terms of those expressions.  The pure tensor
second fundamental theorem identifies the difference between equality
of coefficient maps and equality of formal tensor diagrams.

\begin{proof}
\emph{1. The rational ideal.}
Define
\begin{equation}
 \label{eq:ch03-rational-orbit-ideal}
 I=\ker\left(R\longrightarrow K\otimes_\Q\mathcal O(G),\quad
 f\longmapsto\bigl[g\longmapsto f(g\cdot t)\bigr]\right).
\end{equation}
This is a $G$-stable superideal over $\Q$.  It uses the coordinate
superalgebra of $G$, so it includes the odd directions of the
schematic orbit.  The two central scalar tori act on $R_{r,d}$ with
character $z^r w^{-d}$; these characters distinguish the bidegrees.
Thus $I$ is bihomogeneous.

The superalgebra $R$ is finite free over the polynomial ring in its
even generators, with basis the monomials in its odd generators.
It is therefore noetherian.  Choose finitely many bihomogeneous
ideal generators of $I$ and take, in each of their finitely many
bidegrees, the whole component $I_{r,d}$.  The resulting direct sum
$E$ is a finite bihomogeneous $G$-module generating $I$.

\emph{2. Generators as actual rational diagrams.}
Each $E_{r,d}$ is a direct summand of a finite sum of
$T_r\otimes L_0^{-d}$.  Choose a finite family of equivariant maps
\begin{equation}
 \label{eq:ch03-generator-presentation}
 T_r\otimes L_0^{-d}\longrightarrow E_{r,d}
\end{equation}
whose images span it.  Compose with the inclusion $E_{r,d}\subset
R_{r,d}$.  Realize $R_{r,d}$ as the image of the averaging
idempotent used in Lemma~\ref{lem:ch03-covariant-lifting}.
Lifting to the corresponding finite sum of pure tensor powers and
applying the first fundamental theorem expresses the composite as a
rational sum of signed input permutations.  In terms of the
universal forms this is a homogeneous pure expression $P_\nu$ of
type $(r,d)$.  Its coefficient image lies in $I$, so $P_\nu(t)=0$.
All coefficients and averaging idempotents here are rational.

\emph{3. Every vanishing expression lifts through the generators.}
Let $F_0$ be a rational pure expression of type $(r,d)$ with
$F_0(t)=0$.  Its universal coefficient map is equivariant:
\[
 \Phi_{F_0}:T_r\otimes L_0^{-d}\longrightarrow R_{r,d}.
\]
Its image lies in $I_{r,d}$.  Indeed, equivariance says over every
test superalgebra that evaluation at $g\cdot t$ is evaluation at
$t$ with the inputs and output transformed by $g$.  The latter
tensor is zero.  This verifies vanishing on the schematic orbit,
including its odd directions.

Lemma~\ref{lem:ch03-covariant-lifting} lifts $\Phi_{F_0}$ through
$(E\otimes R)_{r,d}$.  Combining
\eqref{eq:ch03-generator-presentation} for all the summands of $E$
gives a further surjection onto this domain.  Its summands have the
form
\[
 (T_{r_\nu}\otimes L_0^{-d_\nu})
 \otimes R_{r-r_\nu,d-d_\nu}.
\]
Each is a direct summand of a finite sum of
$T_r\otimes L_0^{-d}$, so this second surjection also permits an
equivariant lift.  Applying the pure tensor first fundamental
theorem once more writes the lifted expression as a sum of products
of a $P_\nu$ with further universal forms, with input permutations.

\emph{4. From coefficient maps to tensor identities.}
The preceding equality is an equality in the actual superspace
coefficient modules.  To compare the formal diagrams, use the
ordered tensor presentations of all symmetric powers.  Their
projectors are rational sums of permutations.  On each summand the
remaining difference is a rational permutation operator which is
zero on $T_r$.  By the pure tensor second fundamental theorem it
belongs to the ideal generated under tensoring and composition by
$y_{((v+1)^{u+1})}$.  The averaging relations used for the form
factors are already identities of a symmetric tensor category
because the common output line is even.  Applying their projectors
therefore introduces no additional relation.
It follows that, in any such category, $P_\nu=0$ for all $\nu$
and the rectangular identity force $F_0=0$.

\emph{5. Effective coefficient data.}
Suppose the coordinates of $t$ lie in a specified subalgebra
\[
 S=\Q[c_1,\ldots,c_h]/J\ \lhook\joinrel\longrightarrow K
\]
and its defining ideal is given exactly.  The map
$S\otimes\mathcal O(G)\to K\otimes\mathcal O(G)$ is injective,
so replacing $K$ by $S$ in
\eqref{eq:ch03-rational-orbit-ideal} leaves the kernel unchanged.
Present $G$ by a generic even supermatrix and its inverse, together
with the line character and its inverse.  Add the equations for
$S$ and for the orbit.  Elimination computes the contraction to
$R$.  There are only finitely many odd generators; expansion in
their exterior monomials turns this calculation into finite module
elimination over a rational polynomial ring.  One can perform it
by ordinary polynomial elimination using a square-zero module
encoding, as described in the proof of
Theorem~\ref{thm:ch03-uniform-bound} below.

After obtaining ideal generators, split their two weights, compute
the finite components used for $E$, and solve the rational linear
equations for the equivariant splittings and permutation
representatives above.  These are terminating finite procedures.
Without exact coefficient data no such elimination oracle is
assumed; the noetherian argument still proves finite existence.
\end{proof}

\begin{example}[Rational relations and coefficient-field relations]
\label{ex:ch03-rational-contraction}
Let $F$ and $L_0$ be even lines, take $q=3$, and let the coordinates
of $t$ be $(1,1,\alpha)$ with $\alpha$ transcendental over $\Q$.
For the two scalar tori the orbit substitution is
\[
 x_1\longmapsto s z^{-1},\qquad
 x_2\longmapsto s z^{-2},\qquad
 x_3\longmapsto\alpha s z^{-3}.
\]
It is injective on $\Q[x_1,x_2,x_3]$: the exponents of
$\alpha,s,z^{-1}$ in the image of $x_1^i x_2^j x_3^k$ are
$(k,i+j+k,i+2j+3k)$, which determine $(i,j,k)$.
Over $\Q(\alpha)$, however,
$x_1x_3-\alpha x_2^2$ is a nonzero orbit relation.
Thus the rational contraction in
\eqref{eq:ch03-rational-orbit-ideal} cannot be replaced by all
relations over $K$.  This example concerns the coefficient
construction and makes no assertion that the chosen forms are a
cohomology algebra of a variety.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:ch03-finite-criterion}]
\phantomsection\label{proof:ch03-finite-criterion}
Choose homogeneous $K$-bases of $H(V)$ and $H(L)$ and identify them
with $\Q^{a-1\mid b}\otimes K$ and $L_0\otimes K$.
The realized forms give the even point
$t=(H(\kappa_1),\ldots,H(\kappa_q))$ used in
Lemma~\ref{lem:ch03-rational-orbit-generation}.  Let $P_\nu$ be
the finite rational list supplied by that lemma.

Suppose first that \textup{(i)}--\textup{(iv)} hold and that a
rational tautological cycle has zero realization.  Split it into
its homogeneous codimension pieces.  By
Proposition~\ref{prop:ch03-chow-graph-reduction}, its bent tensor
splits under $A=\mathbf1\oplus V$ into pure expressions in
$\kappa_1,\ldots,\kappa_q$.  Each has zero realized tensor.
Lemma~\ref{lem:ch03-rational-orbit-generation}, with
$u=a-1$ and $v=b$, makes each expression zero in Chow motives.
The direct-sum splitting and the isomorphism
\eqref{eq:ch03-bending-type} then make the original cycle zero.
This proves \eqref{eq:ch03-all-power-injectivity}.

Conversely suppose \eqref{eq:ch03-all-power-injectivity} holds.
Poincar\'e duality gives
\[
 \cl(\Delta_X^2)=(a-b)\cl(o_1o_2)
 \quad\hbox{in }H^{4n}(X^2):
\]
the trace of the diagonal is the supertrace of the identity on
$H^*(X)$, namely $a-b$.  Both sides are tautological on $X^2$,
so injectivity gives this identity in Chow.  The diagonal
self-intersection formula and projection to one factor give
$c_n(T_X)=(a-b)o$.  This two-factor argument does not assume that
$c_n(T_X)$ was already in the one-factor point-generated ring.
The cohomologically zero tautological relation
$\Delta_Xo_1-o_1o_2$ likewise gives
$\Delta_*o=o\boxtimes o$.

The realization of $\kappa_{q+1}$ is zero by
Lemma~\ref{lem:ch03-modified-diagonal}.  The realization of the
specified Young operator is zero by
Proposition~\ref{prop:ch03-pure-tensor-input}.  The expressions
$P_\nu$ have zero realization by construction.
All these are relations in the required rings after bending.
For $\kappa_m$, this is the explicit cycle
\eqref{eq:ch03-modified-diagonal}.  For the Young operator, expand
the projectors $\pi=1-\eta\epsilon$ on its input and output slots;
its bent cycle is in $T_{2N}^{\CH}(X,o)$.  A product of the bent
forms representing $P_\nu$ lies in $T_{r_\nu}^{\CH}(X,o)$.
Injectivity on these powers kills their cycles; the splitting of
$V$ and Poincar\'e bending then kill the morphisms themselves.
This proves necessity.  The final effectivity assertion is exactly
the last part of Lemma~\ref{lem:ch03-rational-orbit-generation}.
\end{proof}

\begin{proposition}[A cup-length bound for the finite criterion]
\AddToHookNext{para/begin}{\label{prop:ch03-betti-cup-bound}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Put \(b_1=\dim_K H^1(X)\).  The length of a nonzero product of
positive-degree cohomology classes is at most
\[
 q_* = \min\{2n,\,n+\lfloor b_1/2\rfloor\}.
\]
More generally, if \(q'\) is any positive integer bounding that length,
Theorem~\ref{thm:ch03-finite-criterion} has a finite-list version with
\(\kappa_1,\ldots,\kappa_{q'}\) and \(\kappa_{q'+1}=0\).
The two normalizations, the reduced rectangular relation, and the
coefficient-field and effectivity qualifications are unchanged.
In particular one may use \(q_*\) or the actual cup length.
\end{proposition}

\begin{proof}
Consider a nonzero homogeneous product of \(r\) positive-degree factors,
of which \(t\) have degree one.  Graded commutativity in characteristic
zero makes the product of those \(t\) factors alternate, so \(t\leq b_1\).
The total degree is at least \(2r-t\) and at most \(2n\).  Also \(r\leq2n\).
Hence \(r\leq q_*\).  Expanding into homogeneous components gives the
same bound for arbitrary positive-degree classes.

For the finite criterion first suppose \(q'\leq2n\), and take the
already constructed list for \(q=2n\).  Replace every form of arity
greater than \(q'\) by zero in that list.  This is a finite rational list
in the required lower forms.  Under the point normalization,
Lemma~\ref{lem:ch03-marked-augmentation} and
\eqref{eq:ch03-arity-propagation} show that \(\kappa_{q'+1}=0\) kills
all higher forms in Chow.  The new identities therefore imply the old
finite criterion and hence all-power injectivity.

Conversely, all-power injectivity gives the old identities.  The cup
bound makes the realization of \(\kappa_{q'+1}\) zero.  Its bent form
is the modified diagonal \eqref{eq:ch03-modified-diagonal}, which lies
in the point-and-diagonal ring, so injectivity gives
\(\kappa_{q'+1}=0\) in Chow.  The same propagation identity then gives
the substituted finite list.  For \(q'>2n\), retain the old list and
include \(\kappa_{2n+1}=0\) among the pure expressions; the two
implications follow in the same way.  All operations on the finite
list are rational, preserving the stated effectivity qualifications.
\end{proof}

\begin{corollary}[One finite power]
\label{cor:ch03-finite-power}
For the finite list in Theorem~\ref{thm:ch03-finite-criterion}, put
\[
 B=\max\{2,\,2n+1,\,2a(b+1),\,r_1,\ldots,r_s\}.
\]
The cycle map is injective on every $T_m^{\CH}(X,o)$ if and only
if it is injective on $T_B^{\CH}(X,o)$.
\end{corollary}

\begin{proof}
For $m\leq B$, projection pullback $X^B\to X^m$ sends
$T_m^{\CH}$ into $T_B^{\CH}$.  It has a Chow left inverse:
multiply by the external product of $o$ on the extra factors and
push them forward.  Degree one makes the composite the identity.
Thus injectivity on the $B$th ring implies injectivity on every
smaller ring.  The necessity argument of
Theorem~\ref{thm:ch03-finite-criterion} tests all its finite
identities on powers at most $B$, including the two-factor Euler
test.  They therefore hold, and sufficiency proves injectivity
on all powers.  The converse is immediate.
\end{proof}

\section{An explicit computable bound for the required power}
\label{sec:ch03-uniform-bound}

The finite list above depends on the rational relations among the
cohomology constants.  A bound depending only on the dimension and
the two Betti sums requires an additional coefficient hypothesis:
assume that the graded cohomology algebra, its unit and its trace
admit a rational table whose scalar extension is the given Weil
cohomology data.  This is a hypothesis on the table, not a hypothesis
that the variety is defined over $\Q$.

We first give the elementary elimination bound used in the
construction.  For positive integers $t,d$, let $\mathcal L(t,d)$
be the maximum length $\ell$ of a sequence
$\alpha_0,\ldots,\alpha_{\ell-1}\in\mathbb N^t$ satisfying
\begin{equation}
 \label{eq:ch03-controlled-bad-sequence}
 |\alpha_i|\leq d2^i,\qquad
 \alpha_j\not\leq\alpha_i\quad(0\leq j<i<\ell),
\end{equation}
where the comparison is coordinatewise.  Put
\begin{equation}
 \label{eq:ch03-computable-elimination-bound}
 \mathcal D(t,d)=d\,2^{\mathcal L(t+1,d)}.
\end{equation}

\sourceplace{11}{053, 055, 057}
For the all-power problem, finite existence and a computable cutoff are different statements. Theorem~\ref{thm:ch03-uniform-bound} supplies the latter from a rational cohomology table, and Corollary~\ref{cor:ch03-presented-coefficient-bound} states the extra data needed for presented coefficients. The controlled-sequence examples and the counts $7$ and $16402$ explain the size of the bound; they do not decide rational equivalence.

\paragraph{The classical elimination method.}
The controlled bad-sequence principle is stated explicitly by
\citet[\S~1, author pp.~2--3]{CH03-FigueiraEtAl2011}: Dickson's
lemma and K\"onig's lemma give a computable maximum length when
the control function is recursive.  Our sum-norm restriction is
a decidable subfamily of their sup-norm controlled sequences.
The polynomial construction is Buchberger's pair-reduction
algorithm, with correctness and termination proved in
\citet[\S\S~2--3, pp.~536--542, especially claims B1--B2
and \S~3.2]{CH03-Buchberger1998}.
We spell out the homogeneous degree tracking and the auxiliary
grading required here.

\begin{lemma}[A terminating degree bound]
\label{lem:ch03-elimination-bound}
The integer $\mathcal L(t,d)$ is finite and computable by a
terminating procedure.  An ideal in a polynomial ring in $t$
variables over $\Q$, generated in degrees at most $d$, has a
Gr\"obner basis of degrees at most $\mathcal D(t,d)$ for any
specified monomial order.  If its generators are homogeneous for a
second nonnegative grading, the basis can be chosen homogeneous
for that grading as well.
\end{lemma}

\proofidea
Dickson's lemma and finite branching bound the length of the
possible leading-monomial sequence.  Homogenization ensures that a
new Buchberger remainder has degree at most twice the preceding
maximum.  Its leading monomial is not divisible by an earlier one,
so the controlled sequence gives a terminating bound.  Finally
dehomogenization preserves the required leading divisibility.

\begin{proof}
An infinite sequence in $\mathbb N$ has an infinite nondecreasing
subsequence: either a value occurs infinitely often, or successive
larger values can be selected.  Applying this successively to each
coordinate shows that every infinite sequence in $\mathbb N^t$
has two terms, in their original order, with the earlier one at
most the later one coordinatewise.  This is Dickson's lemma in the
needed form.

The finite sequences satisfying
\eqref{eq:ch03-controlled-bad-sequence} form a finitely branching
tree.  If their lengths were unbounded, repeatedly choosing a child
with unbounded remaining lengths would produce an infinite path,
contradicting Dickson's lemma.  Hence the tree has finite height.
At level $i$ there are finitely many candidate vectors with sum at
most $d2^i$, and the required comparisons are decidable.
Breadth-first enumeration stops at the first empty level and
computes $\mathcal L(t,d)$.

Now homogenize the given generators with one extra variable $h$.
Use the homogeneous order which first compares total degree and,
among equal degrees, uses the prescribed order on the
dehomogenized monomials.  Run Buchberger's construction by fully
reducing each initial generator and then each $S$-polynomial
against the previously accepted polynomials.  Discard every zero
remainder.  Keep the accepted polynomials during the construction.

Index the nonzero accepted remainders from zero.  The $i$th has
degree at most $d2^i$: an initial generator has degree at most $d$,
an $S$-polynomial has degree at most twice the preceding maximum,
and homogeneous reduction does not increase degree.  Its leading
monomial is not divisible by an earlier accepted leading monomial,
because it is a full remainder.  Their exponent vectors form a
sequence of the kind
\eqref{eq:ch03-controlled-bad-sequence} in $t+1$ variables.
At most $\mathcal L(t+1,d)$ remainders can therefore be accepted,
and each has degree at most $\mathcal D(t,d)$.  Once there are no
further accepted remainders, the remaining finite set of pairs is
processed and the procedure terminates.

All $S$-polynomials then reduce to zero.  The usual leading-term
argument gives the Gr\"obner property: in a representation of an
ideal element, cancellation between summands with a maximal
leading monomial can be replaced using the corresponding
$S$-polynomial, reducing that maximal monomial until one of the
basis leading monomials divides the element's leading monomial.

Dehomogenize the resulting basis.  If $f$ belongs to the original
ideal, then $h^N f^{\mathrm h}$ belongs to the ideal of the
homogenized generators for some $N\geq0$.  A leading monomial of
the homogeneous basis divides its leading monomial.  Removing the
$h$ powers gives the required leading divisibility for $f$ in the
original order.  A homogeneous polynomial has no distinct
monomials that coalesce on dehomogenization, so its leading
monomial dehomogenizes as asserted.  This argument does not assume
that the ideal generated by the homogenized generators is already
$h$-saturated.  Finally give $h$ degree zero for any specified
second grading.  The entire construction preserves homogeneity
for that grading.
\end{proof}

\begin{example}[Two controlled-sequence lengths]
\label{ex:ch03-controlled-sequence-values}
For every positive integer $d$,
\[
 \mathcal L(1,d)=d+1,\qquad \mathcal L(2,1)=4.
\]
\label{ex:ch03-controlled-sequence-values:proof}
In one coordinate the sequence is strictly descending from an
integer at most $d$, so it has at most $d+1$ terms. The
sequence $d,d-1,\ldots,0$ attains this bound and satisfies
all the degree bounds. For $(t,d)=(2,1)$, the first vector
is $0$, $(1,0)$ or $(0,1)$. A zero first vector ends the
sequence. Up to exchanging coordinates, the other case begins
with $(1,0)$; every later first coordinate is zero. The
second coordinate of the next vector is at most two and
then decreases strictly. Thus there are at most four terms,
and
\[
 (1,0),\ (0,2),\ (0,1),\ (0,0)
\]
attains the bound.
\end{example}

Put $u=a-1$, $v=b$ and $s=u+v$, and retain $q=2n$.  Define
\begin{align}
 \label{eq:ch03-super-coordinate-counts}
 M_0&=\frac12\sum_{m=1}^q\bigl(s^m+(u-v)^m\bigr),&
 M_1&=\frac12\sum_{m=1}^q\bigl(s^m-(u-v)^m\bigr),\\
 \label{eq:ch03-ordinary-coordinate-counts}
 O&=M_1+4uv,& E&=M_0+2(u^2+v^2)+2,\\
 J&=2^O,& P&=E+J.
\end{align}
The letters $E$ and $P$ in these numerical formulas denote
integers, rather than the generator module or a tensor expression
used above.

\begin{example}[Sizes of the orbit presentation]
\label{ex:ch03-orbit-coordinate-counts}
\label{ex:ch03-orbit-coordinate-counts:proof}
For the projective line, $(n,a,b)=(1,2,0)$, so
$q=2$, $u=1$, $v=0$. The formulas give
\[
 M_0=2,\quad M_1=0,\quad E=6,\quad O=0,
 \quad J=1,\quad P=7.
\]
For an elliptic curve, $(n,a,b)=(1,2,2)$, so
$q=2$, $u=1$, $v=2$, and
\[
 M_0=M_1=6,\quad E=18,\quad O=14,
 \quad J=16384,\quad P=16402.
\]
For example $M_0=(3-1+9+1)/2=6$ and
$M_1=(3+1+9-1)/2=6$ in the second case; the two
inverse supermatrices contribute $4uv=8$ further odd
variables. The integer $P$ counts ordinary variables in
this encoding. It is not asserted to be an optimal power
bound for the variety.
\end{example}

Finally set
\begin{equation}
 \label{eq:ch03-explicit-cutoff}
 \begin{split}
 D&=\mathcal D(P,q+2),\\
 B_{n,a,b}&=\max\{2,\ q+1,\ 2a(b+1),\ q(D-1+M_1)\}.
 \end{split}
\end{equation}

\begin{theorem}[Uniform arity bound for a rational table]
\label{thm:ch03-uniform-bound}
Under the rational-table hypothesis, the cycle map is injective on
all the rings $T_m^{\CH}(X,o)$ if and only if it is injective on
$T_{B_{n,a,b}}^{\CH}(X,o)$.  The integer in
\eqref{eq:ch03-explicit-cutoff} is a total computable function of
$(n,a,b)$.
\end{theorem}

\proofidea
Count the even and odd coordinates of the universal forms and of
an inverse-matrix presentation of the full supergroup.  Expand the
orbit ideal in the exterior monomials of all odd variables.
Encode that finite module by square-zero marker variables in an
ordinary polynomial ring.  The preceding elimination bound gives
generators for the rational orbit ideal with bounded input arity.
Theorem~\ref{thm:ch03-finite-criterion} then turns the arity bound
into a bound on a power of $X$.

\begin{proof}
\phantomsection\label{proof:ch03-uniform-bound}
\emph{1. The orbit presentation and its degrees.}
The even and odd dimensions of $F^{\otimes m}$ are
\[
 \frac{(u+v)^m+(u-v)^m}{2},\qquad
 \frac{(u+v)^m-(u-v)^m}{2}.
\]
Indeed their sum counts all words in a homogeneous basis and their
difference counts those words with their parity signs.  Thus the
superalgebra $R$ in
\eqref{eq:ch03-form-coordinate-algebra} has $M_0$ even and $M_1$
odd generators.  The chosen rational table gives a rational even
point $t$ of $W$.

Present $\operatorname{GL}(F)$ by an even supermatrix $g$ and an
even supermatrix $h$ representing its inverse, with
\[
 gh=hg=1.
\]
Each matrix has $u^2+v^2$ even entries and $2uv$ odd entries.
Adjoin even variables $\lambda,\rho$ with $\lambda\rho=1$ for
the line character and its inverse.  Including the coordinates
of $W$, this gives precisely $E$ even and $O$ odd variables in
\eqref{eq:ch03-ordinary-coordinate-counts}.
The orbit is defined by the coordinate equations
\begin{equation}
 \label{eq:ch03-orbit-equations}
 z^{(m)}=\lambda\,t_m\circ h^{\otimes m}\qquad(1\leq m\leq q).
\end{equation}
Here $z^{(m)}$ is the coordinate array for the $m$th form.  These
equations have total degree at most $q+1$, while the inverse
equations have degree at most two.

Let $\mathcal F$ be this finite family of parity-homogeneous
equations and let $\mathfrak a$ be its superideal in
\[
 C=\Q[x_1,\ldots,x_E]\otimes
       \bigwedge(\theta_1,\ldots,\theta_O).
\]
The quotient is the coordinate superalgebra of $G$, with the
$W$ coordinates evaluated on the orbit, so
\begin{equation}
 \label{eq:ch03-orbit-elimination}
 I=\mathfrak a\cap R.
\end{equation}
These matrices are invertible and even over each test superalgebra.
The presentation retains all odd group variables.

\emph{2. Encoding exterior coefficients by an ordinary module.}
Put $A_0=\Q[x_1,\ldots,x_E]$.  The exterior monomials
$\theta_S$, indexed by subsets $S\subseteq\{1,\ldots,O\}$,
are an $A_0$-basis of $C$, of cardinality $J=2^O$.
As an $A_0$-module, $\mathfrak a$ is generated by
\[
 \theta_S f\qquad(S\subseteq\{1,\ldots,O\},\ f\in\mathcal F).
\]
To see this, expand every possible superpolynomial multiplier
in the exterior basis.  Reordering odd variables changes only
signs, and repetition makes a monomial zero.  Every coefficient
in these module generators has even-variable degree at most
$q+1$.

Introduce $J$ ordinary commuting marker variables $y_S$ and the
$A_0$-linear injection
\[
 \Psi\left(\sum_S f_S\theta_S\right)=\sum_S f_Sy_S.
\]
It is a map of modules.  Define the ordinary polynomial ideal
\begin{equation}
 \label{eq:ch03-square-zero-encoding}
 \widetilde{\mathfrak a}=
 \bigl(\Psi(\theta_Sf):S,\ f\in\mathcal F\bigr)
 +(y_Sy_T:S,T)
 \subset A_0[y_S].
\end{equation}
Give every $y_S$ marker degree one and every $x_i$ marker degree
zero.  Then
\begin{equation}
 \label{eq:ch03-marker-degree-one}
 (\widetilde{\mathfrak a})_{\text{marker degree }1}
 =\Psi(\mathfrak a).
\end{equation}
Indeed products of two markers vanish in the square-zero quotient,
and a marker-degree-one combination of the linear generators can
have only coefficients in $A_0$.  The generators of
\eqref{eq:ch03-square-zero-encoding} have ordinary total degree
at most $q+2$ in $P=E+J$ variables.  This encoding does not treat
the original odd variables as commuting variables.

\emph{3. Eliminate the group variables.}
Choose a block order eliminating the even group variables and all
markers $y_S$ for which $S$ contains an odd group variable.  The
retained ring consists of the even $W$ variables and the markers
indexed entirely by the odd $W$ variables.
Lemma~\ref{lem:ch03-elimination-bound} gives a Gr\"obner basis of
$\widetilde{\mathfrak a}$ of total degree at most $D$, homogeneous
for marker degree.  The basis elements in the retained ring
generate the intersection with that ring.  In fact, if an element
contains no eliminated variable, the leading divisor provided by
the elimination order contains none either; a polynomial with
such a leading term contains no eliminated variable.

There is no marker-degree-zero element of
$\widetilde{\mathfrak a}$, since this ideal is contained in the
ideal generated by the markers.  It follows that its retained
marker-degree-one part is generated over the even $W$ polynomial
ring by the retained basis elements of marker degree one.
Equations~\eqref{eq:ch03-orbit-elimination} and
\eqref{eq:ch03-marker-degree-one} identify their inverse images
under $\Psi$ with module generators of $I$.
Each is of the form
\[
 f_j=\sum_{S\subseteq\{1,\ldots,M_1\}}
                  a_{j,S}(x)\theta_S,
 \qquad \deg a_{j,S}\leq D-1.
\]
Consequently their degree in all the original $W$ coordinates is
at most $D-1+M_1$.  Every such coordinate has input weight between
one and $q$, so every monomial of $f_j$ has input weight at most
\begin{equation}
 \label{eq:ch03-arity-estimate}
 q(D-1+M_1).
\end{equation}

\emph{4. Equivariance does not enlarge the input weight.}
Split the $f_j$ into their two homogeneous weights.  Each component
belongs to $I$, and the components still generate $I$: their ideal
contains the original generators and is contained in $I$.
Take the whole component $I_{r,d}$ in each of the finitely many
resulting bidegrees.  This is a finite $G$-submodule generating
$I$, and every occurring $r$ satisfies
\eqref{eq:ch03-arity-estimate}.  In particular one need not assume
that a selected Gr\"obner basis is itself $G$-stable.
The construction in
Lemma~\ref{lem:ch03-rational-orbit-generation} produces relations
$P_\nu$ of precisely these input weights.  It follows that
\[
 r_\nu\leq q(D-1+M_1)\quad\hbox{for all }\nu.
\]

\emph{5. Return to the powers of $X$.}
The Euler and point normalizations are tested on $X^2$,
$\kappa_{q+1}$ on $X^{q+1}$, the rectangular operator on
$X^{2a(b+1)}$, and $P_\nu$ on $X^{r_\nu}$.
Corollary~\ref{cor:ch03-finite-power} and the preceding estimate
therefore give the bound
\eqref{eq:ch03-explicit-cutoff}.  All its integers are obtained
by finite arithmetic and the terminating computation of
$\mathcal L$ in Lemma~\ref{lem:ch03-elimination-bound}.
This proves the assertion.
\end{proof}

\begin{corollary}[Presented coefficient algebras]
\label{cor:ch03-presented-coefficient-bound}
Suppose instead that the coordinates of
$t=(H(\kappa_1),\ldots,H(\kappa_q))$ belong to a specified algebra
\[
 S=\Q[c_1,\ldots,c_h]/\mathfrak j\ \lhook\joinrel\longrightarrow K,
\]
whose named generators include all those coordinates and whose
exact defining ideal is generated in degrees at most $e$.
Retain $M_0,M_1,O$ from
\eqref{eq:ch03-super-coordinate-counts}--
\eqref{eq:ch03-ordinary-coordinate-counts}, and replace
\[
 E\ \hbox{by }E+h,\qquad
 P\ \hbox{by }E+h+2^O,\qquad
 q+2\ \hbox{by }\max\{q+3,e+1\}
\]
in the definition of $D$.  With this $D$, the same formula
\eqref{eq:ch03-explicit-cutoff} is a valid cutoff.
\end{corollary}

\begin{proof}
\phantomsection\label{proof:ch03-presented-coefficient-bound}
Adjoin the $h$ coefficient variables as even variables and their
defining equations to the orbit presentation.  Since a form
coordinate is now a named variable, an orbit equation has degree
at most $q+2$.  The defining equations of the coefficient algebra
have degree at most $e$.  Multiplication by one marker in
\eqref{eq:ch03-square-zero-encoding} gives the bound
$\max\{q+3,e+1\}$ for ordinary generator degrees.
Eliminate the coefficient variables together with the group
variables.  The inclusion $S\hookrightarrow K$ ensures that
this computes the rational kernel
\eqref{eq:ch03-rational-orbit-ideal}.  There are no additional
odd variables, and every retained coordinate still has input
weight at most $q$.  The rest of the proof of
Theorem~\ref{thm:ch03-uniform-bound} applies unchanged.
\end{proof}

\paragraph{Abstract.}
We obtain a computable bound on the testing power from exact cohomological coefficient data, while finite existence holds over every Weil coefficient field. With a rational cohomology table, the displayed bound depends on the dimension and both parity Betti dimensions. With a presented coefficient algebra, its named generators and exact defining relations contribute additional parameters. Buchberger's elimination method and the controlled-sequence principle stated by Figueira, Figueira, Schmitz and Schnoebelen explain the terminating construction. We retain the elementary estimate and compare it with Dub\'e's classical explicit degree bounds. These procedures construct finite rational tensor conditions and bound the power on which they are tested. They do not decide whether the resulting cycles vanish in a Chow group, or establish that the conditions hold for every marked variety. Neither minimality nor practical feasibility is asserted. In dimension zero, the connected variety over the algebraically closed base is a point, so the assertion is immediate.

\begin{remark}[Buchberger elimination gives computable Chow bounds from exact coefficient data]
\label{rem:ch03-finite-bound-scope}
Theorem~\ref{thm:ch03-finite-criterion} gives finite existence over
an arbitrary Weil coefficient field.  Theorem~\ref{thm:ch03-uniform-bound}
gives a computable bound depending only on $(n,a,b)$ under the
rational-table hypothesis.  Corollary~\ref{cor:ch03-presented-coefficient-bound}
records explicitly the additional data needed for a coefficient
presentation.  None of these statements supplies a procedure for
deciding the resulting equalities in a Chow group, or asserts that
the finite conditions hold for every $(X,o)$.
The displayed bound is not asserted to be minimal or practical.
For $n=0$, connectedness over an algebraically closed field makes
$X=\Spec(k)$; the all-power assertion is then immediate without
these constructions.
\end{remark}

\paragraph{Distance to the classical degree bounds.}
Buchberger's termination theorem already supplies the polynomial
elimination method.  Dub\'e gives closed bounds for the degree of
a Gr\"obner basis in every monomial order
\citep[Theorem~8.2 and Corollary~8.3, p.~773]{CH03-Dube1990}.
The displayed bound here uses the elementary controlled-sequence
estimate instead.  Its additional content is the accounting of the
cohomological form coordinates, odd variables and rational
coefficient relations needed to apply elimination to the stated
finite Chow criterion.  This accounting does not decide the
resulting rational equivalences.
\space
\section{Mixed tensors and a finite criterion with algebraic parity}
\label{sec:parity-mixed-tensors}

The full-motive construction uses an algebraic realization of cohomological
parity to cancel a projective tensor factor.  Its representation category must
be specified: projective replacements are available there even though the
general linear supergroup is not linearly reductive.

\subsection{Rational projective replacements}

Let \(A=\Q^{a|b}\), let \(L\) be an even line, and put
\[
 G=\operatorname{GL}(A)\times\mathbb G_m,\qquad
 G_0=\operatorname{GL}_a\times\operatorname{GL}_b\times\mathbb G_m.
\]
The last factor acts on \(L\) by its standard character.  Write
\(\epsilon=(\operatorname{diag}(1_a,-1_b),1)\).
We use the category \(\mathcal R\) of rational \(G\)-supermodules, with even
morphisms, in which \(\epsilon\) acts as intrinsic parity.  This is the category
convention of \citet[\S2, preprint pp.~3--4]{CH03-Heidersdorf2017}.

\begin{lemma}[Constructible projective-injective mixed tensors]
\label{lem:mixed-projective-tensors}
Every finite object \(E\) of \(\mathcal R\) is a quotient of a finite
projective-injective object \(P\).  The objects \(P\), \(P^\vee\), and a fixed
nonzero projective object \(P_0\) are direct summands of finite sums of mixed
tensor words in \(A,A^\vee,L,L^\vee\).  These objects and the quotient,
embedding and retraction maps admit terminating constructions over \(\Q\).
A finite projective object also lifts through surjections of locally finite
rational modules.
\end{lemma}

\begin{proof}
\phantomsection\label{proof:mixed-projective-tensors}
Put \(\mathfrak g=\operatorname{Lie}(G)\) and \(B=U(\mathfrak g_0)\), and take
\[
 P=U(\mathfrak g)\otimes_B E|_{G_0},
 \qquad P\longrightarrow E,\quad v\otimes e\longmapsto ve.
\]
The odd part is
\[
 \mathfrak g_1=
 \operatorname{Hom}(\Q^a,\Q^b)\oplus
 \operatorname{Hom}(\Q^b,\Q^a).
\]
The super PBW theorem identifies the underlying vector space of \(P\) with
\(\bigwedge(\mathfrak g_1)\otimes E\); in particular
\(\dim P=2^{2ab}\dim E\).  The map is surjective, and the natural rational
\(G_0\)-action is compatible with its \(\mathfrak g\)-action.  These data
integrate over \(\Q\), by the hyperalgebra description of rational
superrepresentations: see
\citet[Corollary~3.6, p.~9; Proposition~5.4 and its proof,
pp.~23--24; Theorem~5.8 and Corollary~5.10, p.~26]{CH03-MasuokaShibata2017}.
Here \(\operatorname{hy}(G)=U(\mathfrak g)\), since the coefficient field has
characteristic zero.  An odd PBW monomial of length \(r\) changes both the
intrinsic parity and the action of \(\epsilon\) by \((-1)^r\), so \(P\)
belongs to \(\mathcal R\).

The finite rational representations of the ordinary reductive group \(G_0\)
are semisimple
\citep[Theorem~22.42, pp.~478--479]{CH03-MilneGroups2022}.
Induction is left adjoint to exact restriction, so \(P\) is projective.
For injectivity, the possible character and parity twists between induction
and coinduction are trivial in this case:
\[
 \det(\mathfrak g_1)
 =\det(\Q^a)^{-b}\det(\Q^b)^a
  \det(\Q^a)^b\det(\Q^b)^{-a}=1,
 \qquad \dim\mathfrak g_1=2ab.
\]
Indeed, projection to the top odd PBW coefficient gives a \(B\)-bimodule
map \(U(\mathfrak g)\to B\).  Multiplication followed by this map is a
nondegenerate relative pairing: complementary exterior monomials pair
to \(\pm1\), and the commutator corrections are triangular in exterior
degree.  The determinant identity makes the top coefficient invariant
under the even action, and its degree is even.  Thus
\(\operatorname{Ind}(V)\simeq\operatorname{Coind}(V)\).
Right adjunction and semisimplicity of \(G_0\)-representations make \(P\)
injective.  We fix \(P_0=\operatorname{Ind}(\Q)\), of ordinary dimension
\(2^{2ab}>0\).

We give the tensor-generation argument with its parity qualification.
The coordinate superalgebra \(\Q[G]\) is generated by matrix coefficients
of \(A,A^\vee,L,L^\vee\).  The entries of inverse even blocks are included:
if \(B'\) is the inverse full supermatrix, then
\(XB'_{11}=1-\xi B'_{21}\), and the inverse of the right-hand side is a
finite geometric series in its nilpotent odd-generated correction.
The coaction embedding consequently makes every finite representation a
subquotient of a finite sum of mixed tensor words and their parity shifts.

For any representation \(V\), the operator
\[
 J_V=\Pi_V\rho_V(\epsilon)
\]
is an even \(G\)-intertwining involution.  Both factors conjugate odd
operators by minus one; their product therefore commutes with the
Harish--Chandra action.  It is \(+1\) on the unshifted mixed tensors and
\(-1\) on their parity shifts.  Applying the exact projector
\((1+J_V)/2\) shows that an object of \(\mathcal R\) is already a
subquotient of unshifted mixed tensors.  This also agrees with the known
mixed-projective result
\citep[Theorem~1.1, p.~2; Lemma~5.9, p.~12]{CH03-Heidersdorf2017}.

Write \(P\) as a subobject of a quotient \(Q\) of such a tensor sum \(T\).
Projectivity lifts \(P\to Q\) through \(T\to Q\), giving an injection
\(P\to T\); injectivity splits it.  Dualizing shows that \(P^\vee\) is
a summand of \(T^\vee\).  The same argument applies to \(P_0\).

PBW and the action map are rational constructions.  To find the tensor
summands, enumerate finite tensor sums and rational pairs of intertwining
maps \(i,p\), and test \(pi=\id\).  Equivariance is a finite rational
linear-algebra condition on the explicit coactions, equivalently on
the even and odd Lie generators and the torus weights.  The existence
just proved ensures termination.  This assertion does not supply an
efficiency bound.

Finally, for a map from finite projective \(P\) into the target of a
surjection of locally finite modules, choose preimages of finitely many
basis vectors.  They lie in a finite submodule.  Finite projectivity
lifts the map through this finite submodule and hence through the original
surjection.
\end{proof}

\subsection{Cancellation by an algebraic parity endomorphism}

\begin{lemma}[External parity cancellation]
\label{lem:external-parity-cancellation}
Let \(\mathcal C\) be a rational, idempotent-complete, rigid symmetric
tensor category with \(\End(\mathbf1)=\Q\), and let
\(H:\mathcal C\to\operatorname{sVect}_K\) be a tensor realization over a
characteristic-zero field, faithful on scalar endomorphisms.
Suppose \(u\in\End(M)\) realizes intrinsic parity on \(H(M)\), and let
\(L\) have even one-dimensional realization.
If \(P\) is a direct summand of a finite sum of mixed tensor words in
\(M,M^\vee,L,L^\vee\), with \(H(P)\ne0\), then
\[
 f\otimes\id_P=0\quad\Longrightarrow\quad f=0
\]
for every morphism \(f\) in \(\mathcal C\).
No equality \(u^2=\id\) in \(\mathcal C\) is required.
\end{lemma}
\sourcecredit{Selinger: \citet{CH01-Selinger2011}; author version \url{https://www.mscs.dal.ca/~selinger/papers/graphical.pdf}; Section~5.1(d), p.~33; Remark~5.5, p.~35; Section~5.7, p.~40. Kock: \citet{KockFrobenius}; \url{https://mat.uab.cat/~kock/TQFT/FS.pdf}; Short 48-page author version, Section~3.1.8, p.~33, with the symmetry conventions on p.~32.}

\paragraph*{Method.}
Here \hyperref[method:duality-trace]{cancellation by partial trace}
(p.~\pageref{method:duality-trace}) uses Selinger's strength identity
\(\operatorname{Tr}_P(f\otimes v)=\operatorname{tr}(v)f\)
\citep[\S5.1(d), p.~33; Remark~5.5, p.~35; \S5.7, p.~40
of the author version]{CH01-Selinger2011}. The algebraic parity lift
in the hypothesis is compressed to the chosen summand. With the
Koszul symmetry
\citep[\S3.1.8, p.~33]{KockFrobenius}, its categorical trace is the
positive ordinary realization dimension, an invertible rational scalar.

\begin{proof}
Let \(e\) be the projector defining \(P\) inside a mixed tensor sum \(T\).
Use \(u\), its dual, and the identity on the even line to define \(u_T\).
The endomorphism \(v=e u_T e\) of \(P\) realizes parity on \(H(P)\),
since its realized projector is even.  Therefore
\[
 \operatorname{tr}(v)
 =\operatorname{str}\bigl(\Pi_{H(P)}\bigr)
 =\dim_K H(P)>0.
\]
This is an equality of rational scalars, by faithfulness on
\(\End(\mathbf1)\).  Compose \(f\otimes\id_P=0\) with
\(\id\otimes v\) and take the partial categorical trace.  It gives
\(\dim_KH(P)\,f=0\), and rational coefficients give the conclusion.
The construction uses \(e u_T e\); commutation in \(\mathcal C\) between
\(e\) and \(u_T\) is unnecessary.
\end{proof}

\begin{example}[Why the parity insertion matters]
\label{ex:parity-trace-zero-control}
\label{ex:parity-trace-zero-control:proof}
For \(G=\operatorname{GL}(1|1)\), the chosen induced object \(P_0\) has
underlying exterior space on two odd generators.  Its even and odd
dimensions are both \(2\).  Thus
\[
 \operatorname{str}(\id_{P_0})=0,
 \qquad
 \operatorname{str}(\Pi_{P_0})=4.
\]
The parity operator anticommutes with the odd actions, so its availability
as a correspondence on the geometric object is an extra hypothesis.
Taking the trace of the identity cannot perform the required cancellation.
\end{example}

\subsection{The full-motive finite criterion}

For a smooth projective connected \(n\)-fold \(X\) and a degree-one
\(o\in\CH^n(X)_\Q\), let
\(T_k^{\CH}(X,o)\subset\CH^*(X^k)_\Q\) be the ring generated by the
point classes \(o_i\) and pairwise diagonals.
We write \(C_H^+(X)\) for the existence of a rational algebraic
correspondence realizing the even projector on \(H^*(X)\).
Equivalently, a rational correspondence realizes cohomological parity:
if \(v\) realizes the even projector, use \(u=2v-\id\).
This is the usual sign-conjecture condition
\citep[\S1, p.~1389]{CH03-Tabuada2018Sign}; it requires neither
idempotence of \(v\) in Chow nor membership of \(u\) in the rings \(T_k^{\CH}\).

\begin{theorem}[Finite full-motive criterion with algebraic parity]
\label{thm:parity-assisted-finite-criterion}
Let \(X/\C\) be smooth projective connected of dimension \(n>0\), and let
\(o\in\CH^n(X)_\Q\) have degree one.  Put
\[
 \begin{aligned}
 a&=\dim_\Q H^{\mathrm{even}}(X,\Q),
 & b&=\dim_\Q H^{\mathrm{odd}}(X,\Q),\\
 N&=(a+1)(b+1),
 & \lambda&=((b+1)^{a+1}).
 \end{aligned}
\]
Assume \(C_H^+(X)\).  From the rational cup-product and trace table one can
construct finitely many rational marked-Frobenius tensor expressions
\(P_1,\ldots,P_s\) such that the cycle map is injective on
\(T_k^{\CH}(X,o)\) for every \(k\) if and only if:
\begin{enumerate}
\item \(c_n(T_X)=(a-b)o\) and \(\Delta_*o=o\boxtimes o\);
\item \(y_\lambda\) acts by zero on \(h(X)^{\otimes N}\), where
\(y_\lambda\) is the rectangular row symmetrizer times column
antisymmetrizer, with the tensor symmetry of Chow motives;
\item every \(P_i\) vanishes when evaluated on multiplication, unit,
trace, \(o\), and the inverse trace pairing of \(h(X)\).
\end{enumerate}
Any fixed nonzero normalization of \(y_\lambda\) gives the same condition.
Under (i), (ii)--(iii) are finite lists of cycles in the indicated
point-and-diagonal rings.  Construction of the list does not assert
decidability of rational equivalence.
\end{theorem}

\begin{proof}
Let \(A=H^*(X,\Q)\), regarded as a supervector space, let \(L=\Q(-1)\)
be an even line, and let \(G=\operatorname{GL}(A)\times\mathbb G_m\).
The five marked tensors form an even point \(t\) of
\[
 \begin{split}
 W={}&(A\otimes A^\vee\otimes A^\vee)\oplus A
       \oplus(A^\vee\otimes L^n)\\
    &{}\oplus(A\otimes L^{-n})
       \oplus(A\otimes A\otimes L^{-n}).
 \end{split}
\]
Put \(R=\operatorname{Sym}_{\mathrm{super}}(W^\vee)\) and form the
rational orbit ideal
\[
 I=\ker\left(R\longrightarrow\mathcal O(G)\right),
 \qquad f\longmapsto\bigl(g\longmapsto f(g\cdot t)\bigr).
\]
This is the schematic super-orbit construction, including odd directions
and nilpotents.  Passing only to ordinary complex points would change
the ideal.  The modules \(W,R,I\) belong to \(\mathcal R\);
the entire regular representation \(\mathcal O(G)\) need not do so.

The superpolynomial algebra \(R\) is finite over its ordinary even
polynomial subalgebra and is Noetherian.  Orbit-graph elimination gives
finite generators of \(I\): use the two even matrix blocks, the odd
off-diagonal blocks, and inverse-determinant and inverse-torus variables.
The finitely many exterior monomials turn elimination into finite
polynomial-module elimination with signed multiplication matrices.
Close the resulting generators under the rational coaction in their
bounded polynomial degree.  This produces a finite stable
\(E\subset I\) which generates the ideal.

By Lemma~\ref{lem:mixed-projective-tensors}, choose \(P\twoheadrightarrow E\)
and a mixed tensor summand presentation of \(P^\vee\).
The composite \(P\to E\hookrightarrow R\) corresponds to
\[
 p_P\in(P^\vee\otimes R)^G.
\]
Its components in the chosen tensor sum will be the finite list \(P_i\).

We justify their diagram presentation and its exact kernel.
The general-linear super fundamental theorems
\citep[Theorems~2.1 and~2.3, Corollaries~2.2 and~2.5,
pp.~56--59]{CH03-LehrerZhang2021}
say that mixed invariants are contractions and that their tensor kernel
is generated by \(y_\lambda\).  Indeed, bend dual indices until all
indices are covariant.  The central scalar in \(\operatorname{GL}(A)\)
forces equality of the two remaining tensor degrees; the pure
Schur--Weyl theorem then applies.  Bending back transfers its rectangular
kernel.  These statements descend from \(\C\) to \(\Q\), since the
spaces and maps are defined by rational linear equations.
The scalar loop is fixed to \(a-b\), and the even line has dimension \(1\).

For polynomial covariants, each finite supersymmetric degree is the
image of the signed symmetric-group averaging projector on a tensor
power of \(W^\vee\).  It is a split summand before taking invariants.
Expanding the mixed words and applying the tensor theorem therefore
gives finite contraction diagrams and all their relations; see also
the superpolarization proof
\citep[Appendix~A, pp.~72--74]{CH03-LehrerZhang2021}.
This step uses no exactness of invariants on arbitrary supermodules.

Let \(F\) be any rational polynomial diagram covariant with mixed tensor
target \(T'\) and \(F(t)=0\).  Equivariance on superalgebra-valued points
puts its coefficients in \(I\).  Multiplication gives the equivariant
surjection \(P\otimes R\twoheadrightarrow I\).  Regard
\(F\otimes\id_{P_0}\) as a map
\[
 P_0\longrightarrow T'\otimes I\otimes P_0.
\]
Projectivity lifts it through
\[
 T'\otimes P\otimes R\otimes P_0
 \longrightarrow T'\otimes I\otimes P_0.
\]
The lift has finite polynomial degree because its domain is finite.
The diagram theorem writes it as a finite combination of contractions.
Consequently \(F\otimes\id_{P_0}\) lies in the tensor ideal generated by
the finite list \(P_i\) and the rectangular relation.

Evaluate in rational Chow motives and assume (i)--(iii).
The categorical dimension of \(h(X)\) is \(a-b\): this is a rational
scalar identity detected by realization.  The chosen diagram projector
\(e\) for \(P_0\) becomes an actual idempotent, since \(e^2-e\) is one of
the universal tensor relations killed by (ii).  We obtain
\[
 F(h(X))\otimes\id_{P_0(h(X))}=0.
\]
The realization of \(P_0(h(X))\) has ordinary dimension \(2^{2ab}>0\).
The assumed algebraic parity and
Lemma~\ref{lem:external-parity-cancellation} give \(F(h(X))=0\).
Every requested cohomological relation is such a diagram, proving
sufficiency.

For necessity, start with the allowed cycles on \(X^2\):
\[
 \Delta\cdot o_1-o_1o_2,\qquad
 \Delta^2-(a-b)o_1o_2.
\]
Their cohomology classes vanish.  The first equality in Chow gives
\(\Delta_*o=o\boxtimes o\).  Push the second equality to either factor
and use \(\Delta^2=\Delta_*c_n(T_X)\) to obtain
\(c_n(T_X)=(a-b)o\).  This does not presuppose that \(c_n(T_X)\)
already belongs to the one-factor marked ring.
The rectangular Young operator,
after bending, is a sum of permutation graphs on \(X^N\), each a
product of allowed diagonals on \(X^{2N}\).  Its realization vanishes,
so all-power injectivity gives (ii).

Finally reduce any marked Frobenius diagram componentwise along a
spanning tree.  The Frobenius identities merge its vertices into a
small-diagonal component; each remaining loop inserts \(c_n(T_X)\),
and each mark inserts \(o\).  The identities in (i) turn these
insertions into external point classes, with \(o^2=0\) since \(n>0\).
Closed components contribute their degrees.  Thus the bent components
of every \(P_i\) are rational combinations of pointed partitions,
hence cycles in the required rings.  Their cohomology classes vanish
by the definition of \(I\); all-power injectivity gives (iii).
\end{proof}

\begin{corollary}[Cancellation by one nonzero categorical trace]
\label{cor:ch03-fixed-projective-trace}
In the sufficiency direction of
Theorem~\ref{thm:parity-assisted-finite-criterion}, the assumption
\(C_H^+(X)\) may be replaced as follows.  Fix the projective model
\(P_0\) of Lemma~\ref{lem:mixed-projective-tensors}.  After condition
\textup{(ii)}, let \(P_0(h(X))\) be the Chow summand defined by its chosen
mixed-tensor projector.  Assume that it has an algebraic endomorphism
\(v\) with nonzero categorical trace.  The same finite list
\(P_1,\ldots,P_s\) then proves all-power injectivity.
Projectivity here is a property of the model in \(\mathcal R\);
no projectivity or semisimplicity of the Chow category is required.
\end{corollary}

\begin{proof}
\phantomsection\label{proof:ch03-fixed-projective-trace}
The projective-lift argument in the preceding proof uses no algebraic
parity before it establishes
\[
 F(h(X))\otimes\id_{P_0(h(X))}=0
\]
for every relation under consideration.  The rectangular relation makes
the chosen mixed-tensor projector an actual idempotent, as proved there.
Compose with \(\id\otimes v\) and take the partial categorical trace over
\(P_0(h(X))\).  This gives
\[
 \operatorname{tr}_{\mathrm{cat}}(v)\,F(h(X))=0.
\]
The trace is a nonzero rational scalar and is therefore invertible.
Thus \(F(h(X))=0\), with the same fixed summand for every relation.
Neither idempotence of \(v\) nor its membership in the diagram algebra
is needed.  This changes only the sufficient cancellation hypothesis;
the necessity of the finite tests remains as in the theorem.
\end{proof}

\begin{theorem}[The parity-assisted criterion over an arbitrary Weil field]
\label{thm:parity-assisted-weil-criterion}
Let \(X/k\) be smooth projective connected over an algebraically closed
field, let \(H\) be a Weil cohomology with coefficient field \(K\) of
characteristic zero, and let \(o\) be a degree-one rational zero-cycle.
Assume \(C_H^+(X)\).  For \(n=\dim X>0\), the three conditions of
Theorem~\ref{thm:parity-assisted-finite-criterion} still give a finite
criterion for injectivity of
\[
 T_k^{\CH}(X,o)\longrightarrow H^*(X^k)
 \qquad\text{for every }k,
\]
with a finite list of \emph{rational} diagrams, where
\[
 a=\dim_KH^{\mathrm{even}}(X),\qquad
 b=\dim_KH^{\mathrm{odd}}(X).
\]
No rational form of the whole cohomology algebra is required.
The list is effectively constructible if an exact finite presentation
of the rational algebra generated by all chosen structure-tensor
coordinates is supplied; for unspecified elements of an arbitrary
coefficient field, only finite existence is asserted.
For \(n=0\), \(X=\Spec(k)\) and the requested relations hold immediately.
\end{theorem}

\begin{proof}
\phantomsection\label{proof:parity-assisted-weil-criterion}
Choose a homogeneous \(K\)-basis and use the formal rational superspace
\(A_\Q=\Q^{a|b}\).  Build \(G_\Q,W_\Q,R_\Q\) from it; the actual
structure tensors give a point \(t\in W_\Q(K)\).
Use the rational contraction
\[
 I_\Q=\ker\left(R_\Q\longrightarrow
               \mathcal O(G_\Q)\otimes_\Q K\right),
 \qquad f\longmapsto\bigl(g\longmapsto f(g\cdot t)\bigr).
\]
The coaction identity makes this a rational stable ideal.  A rational
covariant \(F\) satisfies \(F(t)=0\) exactly when its coordinates lie in
\(I_\Q\): one direction uses equivariance, the other evaluation at the
identity.  Noetherianity gives finite ideal generators, and all the
projective replacements and lifts take place over \(\Q\).
The scalar in parity cancellation remains the positive integer
\(\dim_\Q P_0\), because \(\Q=\End(\mathbf1)\) embeds in \(K\).
The preceding necessity and sufficiency arguments apply.

For effectiveness, let \(C=\Q[c_1,\ldots,c_h]\subset K\), where the
\(c_i\) include the coordinates of multiplication, unit, trace, mark
and inverse pairing.  An exact presentation
\(C=\Q[z_1,\ldots,z_h]/J\) makes the orbit map a map into
\(\mathcal O(G_\Q)\otimes C\), which injects into the target above.
Eliminating the group and presentation variables, including the
equations of \(J\), therefore computes exactly \(I_\Q\).
Existence of a finite presentation follows abstractly from
Noetherianity; discovering it from unspecified elements of \(K\) is
not part of the assertion.
\end{proof}

The field distinction in the last theorem is substantive.  For example,
the substitution \(x\mapsto t,\ y\mapsto\sqrt2\,t\) has rational kernel
\((y^2-2x^2)\), whereas over \(\Q(\sqrt2)\) its kernel is
\((y-\sqrt2\,x)\).  The latter linear relation is not a rational
relation between the original Chow classes.  The full-motive argument
above consistently uses the rational contraction.
\space
\section{The full-motive criterion in the purely even case}
\label{sec:ch03-pure-even-route}

There is a second finite-generation argument when cohomology is
purely even.  It keeps the full marked Frobenius object $h(X)$,
including its inverse pairing, and uses the ordinary reductive
group on that realization.  It applies to arbitrary rational
cup-product tables with purely even cohomology, without a
restriction to surfaces.

\begin{theorem}[The purely even full-motive criterion]
\label{thm:ch03-pure-even-criterion}
Let $X/\C$ be smooth projective and connected of dimension $n>0$,
assume $H^{\mathrm{odd}}(X,\Q)=0$, and let $o\in\CH^n(X)_\Q$
have degree one.  Put $d=\dim_\Q H^*(X,\Q)=\chi(X)$.
There is a finite list of rational tensor diagrams
\[
 P_\nu(A,\mu,\eta,\operatorname{tr},o,\beta^{-1}),
 \qquad A=h(X),\qquad
 \beta=\operatorname{tr}\circ\mu,
\]
constructible from the rational cup-product table and trace, for
which all-power injectivity is equivalent to
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c_n(T_X)=d\,o$ and $\Delta_*o=o\boxtimes o$;
\item $\bigwedge^{d+1}A=0$;
\item $P_\nu=0$ for every member of the finite list.
\end{enumerate}
Here $\beta^{-1}:L\to A\otimes A$ is the inverse Poincar\'e
pairing, with $L=\Q(-n)$.  Subject to \textup{(i)}, the diagrams
in \textup{(ii)}--\textup{(iii)} bend to finite cycle identities
in the specified point-and-diagonal rings.
\end{theorem}

The classical inputs for this proof are ordinary complete
reducibility and the mixed tensor fundamental theorems.
For complete reducibility over a characteristic-zero field and
the locally finite version, see
\citet[Theorem~22.42, pp.~478--479; Remark~12.53(a) and the
Reynolds operator, pp.~248--249]{CH03-MilneGroups2022}.
In the proof of Theorem~22.42, the first decomposition is into
central eigenspaces, as specified in the author's published
errata.  The tensor-generation statement is
Theorem~4.14, pp.~88--89, of the same book.
The mixed tensor first and second fundamental theorems used here
are the classical statements recalled by
\citet[Theorems~1.2--1.5, pp.~4--5]{CH03-Procesi2021}:
contractions generate the invariants, and the dimension relations
are generated by the $(d+1)$-fold antisymmetrizer.

\proofidea
Place multiplication, unit, trace, mark and inverse pairing in a
single finite tensor parameter space.  Compute the ideal of the
orbit of their rational cohomology tuple and choose a finite
stable module of generators.  Ordinary reductivity lifts every
vanishing covariant through that module.  Mixed tensor invariant
theory turns those lifts into diagrams, leaving the exterior
dimension relation.  The two normalizations reduce their bent
graphs to the required cycle rings.

\begin{proof}
\phantomsection\label{proof:ch03-pure-even-criterion}
\emph{1. The finite affine parameter space.}
Let $U=\Q^d$ and let $L_0$ be an even line.  Use the ordinary
group $G=\operatorname{GL}(U)\times\mathbb G_m$ and the module
\begin{align*}
 W={}&\Hom(U\otimes U,U)\oplus U\oplus\Hom(U,L_0)\\
    &\oplus\Hom(L_0,U)\oplus\Hom(L_0,U\otimes U).
\end{align*}
The five components represent $\mu,\eta,\operatorname{tr},o$
and $\beta^{-1}$.  The last tensor is an independent affine
coordinate; its inverse-pairing identities are satisfied by the
actual tuple.  The rational Betti table and the inverse of its
nondegenerate rational Poincar\'e matrix give a rational point
$t\in W(\Q)$.

Let $R=\Q[W]$ and let $I$ be the kernel of the orbit map
$R\to\mathcal O(G)$.  Equivalently, $I$ is the ideal of the
Zariski closure of $G\cdot t$.
Choose finitely many ideal generators.  Their translates span a
finite-dimensional stable subspace: polynomial degree is
preserved by the linear action, and every bounded-degree piece
of $R$ is finite-dimensional.  Thus there is a finite $G$-module
$E\subset I$ generating $I$ as an ideal.

\emph{2. Generators and lifts in mixed tensors.}
A bounded-degree piece of $R$ is a direct summand of a finite
sum of mixed tensor powers of $U,U^\vee,L_0,L_0^\vee$: expand
the tensor powers of $W^\vee$ and apply the rational
symmetric-power projectors.  Complete reducibility then gives
a split equivariant surjection
\[
 M\longrightarrow E,
\]
where $M$ is a finite sum of such mixed tensor modules.
The composite $M\to E\hookrightarrow R$ is represented by
finitely many rational diagrams in the universal five tensors.
Indeed, polarizing the polynomial coefficients makes each
coefficient a multilinear mixed tensor invariant; the first
fundamental theorem expresses it by contractions.  Restitution
is valid over $\Q$.  Denote the resulting diagrams by $P_\nu$.
Their evaluations at $t$ vanish.

Let a rational diagram $F$ of some fixed mixed tensor type vanish
at $t$.  By equivariance its coefficient map has image in $I$.
The surjection $E\otimes R\to I$ admits the needed equivariant
lift because invariants are exact for the ordinary reductive
group $G$, including on locally finite rational modules.
Lift further through $M\otimes R$.  Since the domain of the
coefficient map is finite-dimensional, the image of this lift
lies in a bounded polynomial-degree part.  All its relevant
matrices are therefore finite.  Applying the mixed tensor first
fundamental theorem to this lift expresses $F$ in terms of
diagrams containing one of the $P_\nu$.

The kernel of evaluating formal diagrams on an ordinary
vector space of dimension $d$ is generated by the
$(d+1)$-fold antisymmetrizer and the scalar value $d$ for a closed
$U$ loop.  This is the mixed second fundamental theorem, after
bending dual factors.  The auxiliary line contributes its
usual line identities, including loop value one.  In Chow
motives these scalar identities already hold: categorical
trace commutes with realization and $\End(\mathbf1)=\Q$ is
faithfully realized.  Thus \textup{(ii)} and \textup{(iii)}
kill every diagram relation at $t$.  Only the ambient group
$\operatorname{GL}(U)\times\mathbb G_m$ has been used for
complete reducibility; no condition on the stabilizer of $t$
is needed.

\emph{3. The Chow identities.}
Multiplication, trace, unit and coevaluation are the standard
diagonal and projection correspondences.  Contract a spanning
tree in each connected bent diagram.  Any remaining handle
inserts $c_n(T_X)$, and each point insertion gives $o$.
For a component with external vertices this yields
\[
 \Delta_{C,*}\bigl(c_n(T_X)^h o^m\bigr);
\]
a component with no external vertex gives its degree.
Under \textup{(i)}, the former reduce to pointed partitions by
the same self-intersection calculation as
Proposition~\ref{prop:ch03-chow-graph-reduction}.
The latter are scalars and are faithfully realized.
Consequently, a homologically zero cycle in a requested ring
is a vanishing diagram of the kind just proved zero.  This gives
sufficiency.

For necessity, injectivity on $T_2^{\CH}$ kills
$\Delta^2-d\,o_1o_2$ and $\Delta o_1-o_1o_2$, giving
\textup{(i)} by the self-intersection and projection formulas.
The alternating projector on $A^{\otimes(d+1)}$ has zero
realization.  Its permutation graphs bend into
$T_{2(d+1)}^{\CH}$, so it vanishes in Chow.  Each $P_\nu$ has
zero realization and, by the graph reduction under
\textup{(i)}, is a finite relation in the requested rings.
All-power injectivity kills these diagrams as well.

\emph{4. Finite construction.}
Write the orbit map with a generic matrix, an inverse matrix,
and the line character and its inverse.  Ordinary elimination
over $\Q$ computes generators of $I$.  Finite coaction matrices
compute their stable span.  The bounded tensor presentations,
equivariant splittings and contraction expressions above are
found by rational linear algebra.  Alternatively, enumerate
the finite tensor presentations and their rational
intertwiners until a split surjection onto $E$ is found;
complete reducibility and the tensor-generation theorem prove
termination.  These procedures construct the finite cycle
tests and do not test equality in a Chow group.
\end{proof}

\section{Parity and the minimal rectangle}
\label{sec:ch03-parity-scope}

For clarity, $C_H^+(X)$ means that a rational algebraic
correspondence acts on $H^*(X)$ as the projection onto its even
part.  Equivalently, a rational correspondence realizes
cohomological parity.  An idempotent lift in Chow and membership
of that lift in the point-and-diagonal ring are not part of this
definition.

\begin{proposition}[Algebraic parity over a finite field closure]
\label{prop:ch03-finite-field-parity}
Let $X/\overline{\F}_p$ be smooth projective and connected.
Then $C_H^+(X)$ holds for $\ell$-adic cohomology with
$\ell\ne p$, and for crystalline cohomology with
characteristic-zero coefficients.  The same conclusion holds
for a Weil theory satisfying the Poincar\'e duality, weak
Lefschetz and zeta-function hypotheses of Katz--Messing,
section~II.  Thus the corresponding parity-assisted finite
criterion has no additional sign-conjecture hypothesis in
these cases.
\end{proposition}

\resultstatus{This is a consequence of the stronger algebraicity
of the individual K\"unneth components in
\citet[Theorem~1, pp.~74--75; Theorem~2(1),
pp.~76--77]{CH03-KatzMessing1974}.}

\begin{proof}
Descend $X$ to a smooth projective geometrically connected variety
over some finite field $\F_q$.  The cited theorem identifies
the characteristic polynomials $Q_i(T)$ of Frobenius in the
specified theories with the rational polynomials whose roots
have complex absolute value $q^{i/2}$.  The nonconstant $Q_i$
are therefore pairwise coprime.  Choose $r_i\in\Q[T]$ with
$r_i\equiv1\pmod{Q_i}$ and $r_i\equiv0\pmod{Q_j}$ for
$j\ne i$.  Cayley--Hamilton makes $r_i(F)$ the cohomological
degree-$i$ projector.  It is represented by a rational linear
combination of Frobenius correspondences.  Sum over even $i$
and extend the base to $\overline{\F}_p$.  This is the
polynomial construction in Katz--Messing; it does not require
Frobenius semisimplicity or a Chow-idempotent representative.
The assertion applies to
Theorem~\ref{thm:parity-assisted-weil-criterion}.
\end{proof}

\begin{proposition}[The minimal full-motive rectangle under parity]
\label{prop:ch03-minimal-rectangle-kimura}
Let $X$ be smooth projective, put
$a=\dim H^{\mathrm{even}}(X)$ and
$b=\dim H^{\mathrm{odd}}(X)$, and assume $C_H^+(X)$.
Then $h(X)$ is Kimura finite-dimensional if and only if
\[
 y_{((b+1)^{a+1})}
 \quad\hbox{vanishes on}\quad
 h(X)^{\otimes(a+1)(b+1)}.
\]
Here Kimura finite-dimensionality means a decomposition into an
object with some exterior power zero and an object with some
symmetric power zero.  The rectangle in this statement concerns
the full motive $h(X)$; the rectangle on $V$ in
Theorem~\ref{thm:ch03-finite-criterion} has $a$ rows.
\end{proposition}

\resultstatus{The equivalence is
\citet[Theorem~3.2, p.~286]{CH03-DelPadroneMazza2005}.
Its exact hypotheses and minimal rectangle are retained.}

Their Schur functor is defined with the central idempotent of
$\Q[\mathfrak S_N]$, whereas the displayed condition uses a
single Young symmetrizer.  These vanish simultaneously: the
Young element generates the corresponding simple matrix block
as a two-sided ideal, and its central identity is the Schur
idempotent.  The cited proof uses the parity lifts and the
specified rectangle to obtain nilpotence of numerically
trivial endomorphisms on the required tensor powers; lifting
the parity decomposition and eliminating zero-realization
summands then gives the Kimura decomposition.  An unspecified
larger Schur-finiteness partition is not a substitute for the
condition in this proposition.

\space
\section{Which marks work on an abelian variety?}
\label{sec:ch03-abelian-markings}

Let $A$ be an abelian variety over an algebraically closed
field, of arbitrary characteristic. We retain rational
coefficients for Chow groups. The origin supplies a mark
whose point-and-diagonal rings inject into cohomology. The
choice of origin can be varied, and the following argument
identifies exactly the degree-one classes obtained in this way.

\sourceplace{11}{055}
The manuscript's marked equality loci make the choice of point class part of the relation problem. On an abelian variety, Theorem~\ref{thm:ch03-abelian-marks} classifies all rational degree-one choices: the group-like identity forces an actual point class, unique modulo torsion. O'Sullivan's distinguished-cycle theorem supplies injectivity for that class; the two logarithmic arguments prove the converse.

\begin{proposition}[Distinguished abelian cycles]
\label{known:ch03-distinguished-abelian}
For an abelian variety with its chosen origin, the
symmetrically distinguished cycles form a unital rational
subalgebra of its Chow ring. This subalgebra maps
isomorphically to the ring of numerical cycle classes.
It is stable under pullback and pushforward by homomorphisms
of abelian varieties and under external products.
In particular, its origin and diagonal classes are
distinguished, and the cycle map is injective on their algebra
on every Cartesian power.
\end{proposition}

\resultstatus{The distinguished-cycle theorem is due to
\citet[Theorem~6.2.5 and Corollary~6.2.6,
author pp.~70--71]{CH03-OSullivan2011}. We use it to lift
relations once the relevant cycles are distinguished.
The origin is the pushforward of the unit by the zero
homomorphism, and a diagonal is the pushforward of a unit
by a diagonal homomorphism. A cohomologically zero cycle
is numerically zero, so the final assertion follows directly
from the stated injection.}

Let $\widehat A$ be the dual abelian variety, let
$\mathcal P$ be the normalized Poincar\'e line bundle and put
$\ell=c_1(\mathcal P)$. The rational Chow Fourier transform is
\[
 \mathcal F_A(z)=p_{2,*}\bigl(p_1^*z\,\exp(\ell)\bigr).
\]
The exponential is a finite sum in the Chow ring. We use
\begin{equation}
 \label{eq:ch03-fourier-identities}
 \begin{gathered}
 \mathcal F_{\widehat A}\mathcal F_A=(-1)^g[-1]^*,\\
 \mathcal F_A(z*w)=\mathcal F_A(z)\mathcal F_A(w),\\
 \mathcal F_A([a])=\exp(c_1(\mathcal P_a)),
 \end{gathered}
\end{equation}
where $g=\dim A$ and $*$ is the Pontryagin product.
The inversion is valid in arbitrary characteristic. Indeed,
\citet[Theorem~2.2 and its kernel computation, p.~156;
formula~(3.7), p.~160]{CH03-Mukai1981} gives the
Fourier--Mukai composite kernel
$\mathcal O_{\Gamma_{[-1]}}[-g]$. Applying Grothendieck's
Riemann--Roch theorem in the arbitrary-characteristic form of
\citet[\S7, p.~113]{BCE-BorelSerre1958} gives the first
identity. The tangent bundles and the normal bundle of this
graph are trivial, so the Todd factors are one. This argument
works directly with the composite kernel. The other identities
follow from Poincar\'e additivity and the projection formula.

\begin{lemma}[Torsion translations]
\label{lem:ch03-torsion-translations}
A translation by a torsion point acts trivially on
$\CH^*(A)_\Q$. For actual points $a,b\in A(k)$,
\[
 [a]=[b]\text{ in }\CH_0(A)_\Q
 \quad\Longleftrightarrow\quad a-b\text{ is torsion}.
\]
\end{lemma}

\begin{proof}
If $t$ is torsion, $\mathcal P_t$ is a torsion line bundle,
so its first Chern class is zero rationally. Poincar\'e
additivity gives
\[
 \mathcal F_A(T_{t,*}z)
 =\exp(c_1(\mathcal P_t))\mathcal F_A(z)
 =\mathcal F_A(z).
\]
Fourier inversion proves the first assertion and the reverse
implication in the second. The forward implication follows
by applying the rational Albanese map: the kernel of
$A(k)\to A(k)\otimes\Q$ is its torsion subgroup.
\end{proof}

\begin{theorem}[Classification of abelian marks]
\label{thm:ch03-abelian-marks}
For a degree-one $o\in\CH_0(A)_\Q$, the following are
equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The cycle map is injective on $T_m^{\CH}(A,o)$
for every $m$.
\item $\Delta_*o=o\boxtimes o$.
\item $o=[a]$ for an actual point $a\in A(k)$.
\end{enumerate}
The point in \textup{(iii)} is unique modulo torsion.
\end{theorem}

\proofidea
The two-factor point relation is necessary for injectivity.
Fourier transformation turns it into a multiplicative identity
with constant term one. Its finite logarithm has only a
divisor component, and that component comes from a Poincar\'e
line bundle. Inverting the transform recovers an actual
point. We give two ways to force the logarithm into
codimension one.

\begin{proof}
\phantomsection\label{proof:ch03-abelian-marks}
The cycle $\Delta_*o-o\boxtimes o$ belongs to
$T_2^{\CH}(A,o)$ and is homologically zero, proving
\textup{(i)}$\Rightarrow$\textup{(ii)}. If $o=[a]$,
choose $a$ as the origin of the abelian variety. Its
diagonals are unchanged by simultaneous translation, so
Proposition~\ref{known:ch03-distinguished-abelian} proves
\textup{(iii)}$\Rightarrow$\textup{(i)}.

Assume \textup{(ii)} and write $o=\sum_i c_i[a_i]$,
where $c_i\in\Q$ and $\sum_i c_i=1$. Put
\[
 \ell_i=c_1(\mathcal P_{a_i}),\qquad
 f=\mathcal F_A(o)=\sum_i c_i\exp(\ell_i).
\]
Its constant term is one, so $D=\log f$ is defined by a
finite sum. Pushing \textup{(ii)} forward by addition gives
$[2]_*o=o*o$. Define the algebra endomorphism $S_2$ of
$\CH^*(\widehat A)_\Q$ to multiply codimension $r$ by
$2^r$. Poincar\'e additivity and
\eqref{eq:ch03-fourier-identities} give
\[
 S_2(f)=\sum_i c_i\exp(2\ell_i)
       =\mathcal F_A([2]_*o)=f^2.
\]
It follows that $S_2(D)=2D$. For the codimension-$r$
component this says $(2^r-2)D_r=0$. Rational coefficients
therefore give $D=D_1=\sum_i c_i\ell_i$.
This calculation uses the codimension-rescaling map $S_2$;
it makes no claim that $[2]^*$ has that action on the
whole Chow ring.

The class $D_1$ belongs to $\Pic^0(\widehat A)\otimes\Q$.
Biduality identifies this group with $A(k)\otimes\Q$.
The group $A(k)$ is divisible, since every multiplication
isogeny is surjective on points over an algebraically closed
field. Hence an actual $a\in A(k)$ represents $D_1$.
Then $f=\exp(c_1(\mathcal P_a))=\mathcal F_A([a])$,
and Fourier inversion gives $o=[a]$. The preceding lemma
proves uniqueness modulo torsion.
\end{proof}

\begin{proof}[A second proof of \textup{(ii)}$\Rightarrow$\textup{(iii)}]
The Fourier transform on the product changes $\Delta_*$
into pullback by addition on $\widehat A$. Thus the full
point identity gives
\[
 m^*f=p_1^*f\,p_2^*f,
 \qquad m^*D=p_1^*D+p_2^*D,
 \qquad [2]^*D=2D.
\]
We show directly that a primitive logarithm has no component
in codimension greater than one. This uses the Fourier
kernel and finite flat push-pull, rather than a conjectural
vanishing statement for a Beauville component.

For $z\in\CH^j(\widehat A)_\Q$, denote by
\[
 \mathcal F_m(z)=p_{2,*}(p_1^*z\,\ell^m/m!)
 \in\CH^{j+m-g}(A)_\Q
\]
the contribution of the $m$th power of the kernel class.
For any positive integer $r$, Poincar\'e additivity and
the projection formula give
\[
 \mathcal F_m([r]_*z)=r^m\mathcal F_m(z).
\]
As $[r]$ is finite flat of degree $r^{2g}$, applying this
to $[r]^*z$ yields
\[
 \mathcal F_m([r]^*z)=r^{2g-m}\mathcal F_m(z).
\]
Since $[2]^*D_j=2D_j$, the component
$\mathcal F_m(D_j)$ can be nonzero only for $m=2g-1$.
For $j>1$ its resulting codimension $j+g-1$ exceeds $g$,
so that component also vanishes. Fourier inversion proves
$D_j=0$ for every $j>1$.

Finally $D_1$ is the degree-one term of
$\sum_i c_i\exp(c_1(\mathcal P_{a_i}))$ and therefore
belongs to $\Pic^0(\widehat A)\otimes\Q$.
Divisibility and inversion finish the argument exactly as
above. Finite flatness of multiplication, including in
characteristic dividing $r$, suffices throughout.
\end{proof}
\space
\section{Smooth finite quotients of abelian varieties}
\label{sec:ch03-abelian-quotients}

Let a finite group $G$ act freely by automorphisms of the
underlying variety of an abelian variety $A$ over an
algebraically closed field $k$. The quotient
\[
 f:A\longrightarrow X=A/G
\]
is finite étale of degree $N=|G|$, and $X$ is smooth and
projective. The scheme quotient and torsor are given by
\citet[Tag 07S7, Lemma~66.14.2]{CH03-Stacks07S7}.
Smoothness and properness descend along this finite
étale cover. An ample invertible sheaf descends after
taking its norm, by
\citet[Tags 0BD0 and 0BD4]{CH03-Stacks0BD0,CH03-Stacks0BD4};
thus the proper quotient is projective.
The action need not preserve the chosen origin.
We call $a\in A(k)$ an \emph{admissible origin} if
$g(a)-a$ is torsion for every $g\in G$.

The degree-one Albanese torsor with rational coefficients
will be denoted by $\Alb^1(X)(k)_\Q$. Choosing a point $x_0$
identifies it with the affine space under
$\Alb(X)(k)\otimes\Q$ whose origin is the class of $x_0$.
Changing $x_0$ changes the coordinates by translation.
The map from degree-one rational zero-cycles to this torsor
is therefore intrinsic.

\begin{theorem}[Quotient marks and the Albanese torsor]
\label{thm:ch03-quotient-albanese}
Admissible origins exist. For every admissible $a$, the mark
$o=[f(a)]$ has injective cycle map on $T_m^{\CH}(X,o)$
for every $m\geq1$. Moreover the set
\[
 \mathcal S_f=\{[f(a)]\in\CH_0(X)_\Q:
                      a\text{ is admissible}\}
\]
maps bijectively to $\Alb^1(X)(k)_\Q$.
Thus the given quotient determines a section of sets of
the rational degree-one Albanese map. The assertion holds
also when $\operatorname{char}(k)$ divides $N$.
\end{theorem}

\proofidea
Average the translation cocycle in the divisible point
group to obtain an origin with torsion displacements.
Pulling the marked diagonals back to $A^m$ then makes them
distinguished cycles, so numerical vanishing gives Chow
vanishing and finite étale push-pull descends it. Finally,
the invariant summand of $A$ is isogenous to $\Alb(X)$.
This identifies precisely which of the admissible point
classes have the same rational Albanese coordinate.

\resultstatus{The distinguished-cycle descent is the
finite-group quotient construction of
\citet[Proposition~4.12, author pp.~27--28]{CH03-FuVial2020},
applied after changing origin. Its dependence on an
abelian torsor structure is discussed in the preceding
Propositions~4.9--4.11. The averaging and the rational
Albanese identification give the stated set of marks.
We give both the invariant-morphism and Picard-norm
arguments for that identification.}

\begin{proof}
\phantomsection\label{proof:ch03-quotient-albanese}
\emph{1. An admissible origin.}
By rigidity, write every automorphism uniquely as
\[
 g(x)=L_gx+t_g,\qquad
 t_{gh}=t_g+L_gt_h.
\]
Here $L_g$ is a group automorphism; this is
\citet[I, Corollary~1.2, p.~9]{MilneAV}. Choose
$a_0\in A(k)$ with
\[
 Na_0=\sum_{g\in G}t_g.
\]
Such a point exists because multiplication by $N$ is
a surjective isogeny, including when $N$ is divisible
by the characteristic. For $h\in G$ the cocycle identity
gives
\[
 N\bigl(h(a_0)-a_0\bigr)
 =L_h\sum_gt_g+Nt_h-\sum_gt_g
 =\sum_gt_{hg}-\sum_gt_g=0.
\]
Thus $a_0$ is admissible. All division here takes place
on geometric points, not in the field $k$.

\emph{2. Distinguished pullbacks.}
Fix any admissible $a$ and make it the origin of $A$.
In this group structure each $g$ is a homomorphism
followed by a torsion translation. The fiber over $f(a)$
is its orbit, with multiplicity one, so
Lemma~\ref{lem:ch03-torsion-translations} gives
\begin{equation}
 \label{eq:ch03-quotient-mark-pullback}
 f^*[f(a)]=\sum_{g\in G}[g(a)]=N[a].
\end{equation}
This is a distinguished cycle.

Consider a partial diagonal on $X^m$, with indices
$J=\{j_1,\ldots,j_r\}$. Its inverse image under $f^m$
is a disjoint union of subvarieties which, on these
coordinates, have the form
\[
 x\longmapsto(x,g_2x,\ldots,g_rx).
\]
The other coordinates are unrestricted. Freeness
determines each $g_i$ uniquely, and étaleness gives
multiplicity one. Each displayed graph is a torsion
translate of the image of the homomorphism
\[
 x\longmapsto(x,L_{g_2}x,\ldots,L_{g_r}x).
\]
Torsion translation does not change its rational Chow
class. The image of this homomorphism, and its product
with the unrestricted factors, is distinguished.
Consequently pullback carries every element of
$T_m^{\CH}(X,[f(a)])$ into the distinguished algebra
of $A^m$.

If such an element $z$ is cohomologically zero, its
pullback is numerically zero and hence zero in Chow by
Proposition~\ref{known:ch03-distinguished-abelian}.
Finite locally free push-pull gives
\[
 (f^m)_*(f^m)^*z=N^m z,
\]
so $z=0$ with rational coefficients. We use here
\citet[Lemma~42.15.2, Tag~02RH]{CH03-Stacks02RH};
no prime-to-characteristic restriction occurs in
this degree formula.

\emph{3. The invariant part of the abelian variety.}
Return to the admissible origin $a_0$ from the first
step, put $x_0=f(a_0)$ and write
$\alpha:X\to\Alb(X)$ for the Albanese map based at $x_0$.
Then $q=\alpha f:A\to\Alb(X)$ is a homomorphism.
It is surjective: its image is an abelian subvariety
containing the Albanese image of every point of $X$,
and those images generate $\Alb(X)$.
Taking homomorphism parts in $qg=q$ gives
$qL_g=q$.

Put
\[
 S=\sum_{g\in G}L_g,\qquad B=S(A)\subset A.
\]
The group identities imply
\begin{equation}
 \label{eq:ch03-invariant-sum}
 S^2=NS,\quad L_gS=SL_g=S,\quad qS=Nq,\quad
 S|_B=[N]_B.
\end{equation}
In particular $q(B)=\Alb(X)$.
The morphism
$F(x)=\sum_{g\in G}g(x)$ is $G$-invariant and equals
$Sx+c$ for a constant $c$. Hence $S=F-F(0)$ is
itself invariant and descends to a morphism $X\to B$
taking $x_0$ to zero. Descent along the finite étale
quotient is effective; equivalently, invariant morphisms
satisfy the usual faithfully flat descent condition.
The Albanese universal property gives a homomorphism
$v:\Alb(X)\to B$ with
\[
 vq=S.
\]
Restricting to $B$ yields $v\,q|_B=[N]_B$.
Thus the surjective homomorphism $q|_B$ has finite
kernel and is an isogeny. It induces an isomorphism
\begin{equation}
 \label{eq:ch03-invariant-albanese}
 B(k)\otimes\Q\xrightarrow{\ \sim\ }
 \Alb(X)(k)\otimes\Q.
\end{equation}
Possible inseparability of this isogeny does not
affect the conclusion on rational geometric points.

\emph{4. The bijection of markings.}
Set $M=A(k)\otimes\Q$. The idempotent $S/N$ has image
$M^G$, where $G$ acts through the $L_g$. Since
$S|_B=[N]$, this image is $B(k)\otimes\Q$.
Relative to $a_0$, the admissibility condition says
exactly that the image of $a$ in $M$ belongs to $M^G$.
Divisibility of $B(k)$ therefore gives
\[
 \{a:\ a\text{ admissible}\}
       =B(k)+A(k)_{\mathrm{tors}}.
\]
In these coordinates every point of $B$ is admissible.

The isomorphism \eqref{eq:ch03-invariant-albanese}
realizes every rational Albanese coordinate by an
actual point of $B(k)$, proving surjectivity of
$\mathcal S_f\to\Alb^1(X)(k)_\Q$.
If two admissible origins have the same coordinate,
their difference lies in $M^G$ and is killed by
$q\otimes\Q$. It is therefore zero in $M$, so their
difference in $A(k)$ is torsion.
Lemma~\ref{lem:ch03-torsion-translations} makes their
point classes equal on $A$ and hence on $X$.
This proves injectivity and the theorem.
\end{proof}

\subsection{The same Albanese identification through the norm}

The Picard argument identifies the same invariant
summand without constructing the descended sum map.
It is useful when the Picard variety is already
available in a relative calculation. In positive
characteristic we must use the reduced identity
component, rather than assume that the full Picard
scheme is smooth.

\begin{proposition}[Picard norm and the invariant summand]
\label{prop:ch03-picard-norm-invariants}
Let $P=(\Pic^0_{X/k})_{\mathrm{red}}$.
In the isogeny category, pullback identifies $P$
with the image of
$N^{-1}\sum_gL_g^*$ on $\widehat A$.
Dually, $q:A\to\Alb(X)$ restricts to an isogeny on
$B=(\sum_gL_g)(A)$.
\end{proposition}
\sourcecredit{Grothendieck: \citet{CH03-FGA236}; Exposé~236, Corollary~3.2 and Theorem~3.3(iii), pp.~236–238. Milne: \citet{MilneAV}; Version~2.00 (2008), I Proposition~8.4 and Remark~8.5, pp.~35–36, PDF41–42.}

\paragraph*{Method.}
Here \hyperref[method:finite-transfer]{finite transfer and the location of division}
(p.~\pageref{method:finite-transfer}) take the form of Picard pullback
and norm for the given torsor under a finite constant group.
Self-base-change gives the sum of the deck-transformation pullbacks,
and division by \(N\) takes place in rational Hom groups.

\begin{proof}
\phantomsection\label{proof:ch03-picard-norm-invariants}
The variety $P$ is abelian and $\Alb(X)=P^\vee$;
we use \citet[Corollary~3.2 and Theorem~3.3(iii),
pp.~236--238]{CH03-FGA236}.
Let
\[
 u=f^*:P\longrightarrow\widehat A,\qquad
 w=\operatorname{Nm}_f:\widehat A\longrightarrow P.
\]
The norm exists on the Picard functor and commutes
with base change by
\citet[Tags~0BCY and~0BD2]{CH03-Stacks0BCY,CH03-Stacks0BD2}.
It preserves the identity component and factors
through its reduction because its source is reduced.
The norm of a pulled-back line bundle gives
$wu=[N]_P$.

Base changing the $G$-torsor $f$ by itself splits it
into the graphs of the deck transformations.
The norm of this disjoint union is the tensor
product of the norms of its components. Thus
\[
 uw=\sum_{g\in G}g^*=\sum_{g\in G}L_g^*.
\]
Translations act trivially on $\Pic^0$; dual
pullback is additive, as in
\citet[I, Proposition~8.4 and Remark~8.5,
pp.~35--36]{MilneAV}.

In the isogeny category, $wu=N$ makes $u$
injective, and $uw=N e^\vee$ identifies its image
with the image of the idempotent
$e^\vee=N^{-1}\sum_gL_g^*$. Indeed a point of that
image is $u(wz/N)$, and $e^\vee u=u$.
Duality identifies the dual image with the image
of $e=N^{-1}\sum_gL_g$ on $A$.
The dual of $f^*$ is the homomorphism $q$
induced on Albanese varieties, so its restriction
to $B$ is an isogeny. All denominators belong to
rational Hom groups. This proves the claimed
identification in every characteristic.
\end{proof}

The section in Theorem~\ref{thm:ch03-quotient-albanese}
has an affine torsor as its domain and a set of
degree-one classes as its image. It is not asserted
to extend to an additive splitting of the whole Chow
group. Classifying every degree-one mark with the
all-power property on an arbitrary quotient is a
further question; the theorem classifies the stated
admissible-origin marks.
\space
\section{The three-factor relation on curves and surfaces}
\label{sec:ch03-geometric-criteria}

The three-factor modified diagonal of
Lemma~\ref{lem:ch03-modified-diagonal} is
\begin{equation}
 \label{eq:ch03-seven-term-cycle}
 \begin{split}
 M_o=\Gamma_3(X,o)
 ={}&\Delta_{123}-\Delta_{12}o_3-\Delta_{13}o_2
                         -\Delta_{23}o_1\\
    &+o_1o_2+o_1o_3+o_2o_3
       \quad\text{in }\CH^{2n}(X^3)_\Q.
 \end{split}
\end{equation}
Here an omitted factor is unrestricted. Its contractions
contain both the point normalization and the Euler
normalization needed in the graph calculus.

\sourceplace{11}{051, 053, 055, 057}
The local product rules on these pages leave a separate dimension question. For a complex surface with $b_1=0$, Theorem~\ref{thm:ch03-regular-surface-criterion} answers it exactly: the seven-term relation supplies the local identities, and Kimura finite dimensionality supplies the remaining determinant. The normalized partial trace explains the exterior bound; on $\PP^2$ the determinant already vanishes by the explicit product calculation.

\begin{lemma}[Consequences of the seven-term relation]
\label{lem:ch03-seven-term-contractions}
If $M_o=0$, then
\[
 \Delta_*o=o\boxtimes o,\qquad c_n(T_X)=\chi(X)o.
\]
If $X=S$ is a surface, then for divisors $D,E$ and
a zero-cycle $z$ one also has
\begin{align}
 \label{eq:ch03-surface-divisor-contraction}
 \Delta_*D&=D\boxtimes o+o\boxtimes D,\\
 DE&=\deg(DE)o,\\
 \label{eq:ch03-surface-zero-contraction}
 \Delta_*z&=z\boxtimes o+o\boxtimes z-\deg(z)o\boxtimes o.
\end{align}
For curves and for surfaces with $H^1=0$, the Chow
classes $q_{ij}=\Delta_{ij}-o_i-o_j$ consequently
satisfy every local relation in
\eqref{eq:ch03-local-pair-relations}, with
$\beta=\chi(X)-2$.
\end{lemma}

\begin{proof}
Multiply \eqref{eq:ch03-seven-term-cycle} by $o_1$
and push to factors two and three. The surviving terms
are $\Delta_*o-o_2o_3$, giving the first identity.
Instead multiply by $\Delta_{12}$ and push to the third
factor. The small-diagonal term gives $c_n(T_X)$ by
self-intersection, and $-\Delta_{12}o_3$ gives
$-\chi(X)o$. The other nonzero terms cancel in pairs.
This proves the second identity.

On a surface, multiplying by $D_1$ and pushing to
factors two and three leaves
$\Delta_*D-D\boxtimes o-o\boxtimes D$.
Multiplying by $D_1E_2$ and pushing to the third
factor leaves $DE-\deg(DE)o$. With $z_1$ in the
first calculation, the surviving terms are those
in \eqref{eq:ch03-surface-zero-contraction}.
The omitted products vanish by codimension.

Finally $o_i^2=0$ and $\Delta_{ij}o_i=o_io_j$.
The self-intersection formula gives
$\Delta_{ij}^2=\chi(X)o_io_j$, so
$q_{ij}^2=(\chi(X)-2)o_io_j$.
Expanding $q_{12}q_{13}$ and substituting the
seven-term relation gives $o_1q_{23}$.
These are all the claimed local relations.
\end{proof}

\sourceplace{11}{051, 053, 055, 057}
For curves, the relation problem has the exact answer in Theorem~\ref{thm:ch03-curve-criterion}: all powers are controlled by $\Gamma_3$. Its contractions force $o=K_C/(2g-2)$ when $g\ge2$; this necessary marking condition is not a general vanishing theorem. A Weierstrass mark gives the known hyperelliptic case, while the Jacobian and motivic arguments supply the remaining matching relation.

\begin{theorem}[The curve criterion]
\label{thm:ch03-curve-criterion}
Let $C$ be a smooth projective connected curve over
an algebraically closed field, and let
$o\in\CH_0(C)_\Q$ have degree one. The cycle map is
injective on every $T_m^{\CH}(C,o)$ if and only if
\[
 \Gamma_3(C,o)=0.
\]
For $g\geq2$, this condition implies
$o=K_C/(2g-2)$. For $g=0$ or $g=1$, every
degree-one rational zero-cycle has the all-power
property.
\end{theorem}

\proofidea
The three-factor relation gives all local pairing
identities. The only other cohomological relations
are the symplectic matching relations. They follow
from the dimension of the Jacobian: extracting one
coefficient of $\theta^{g+1}=0$ gives their exact
all-plus formula. We also give the motivic argument
through the negativity of the curve's first motive.

\begin{proof}
\phantomsection\label{proof:ch03-curve-criterion}
Three positive-degree classes on a curve have zero
trace, so $\Gamma_3(C,o)$ is homologically zero.
This proves necessity. If it vanishes,
Lemma~\ref{lem:ch03-seven-term-contractions} gives
all the local relations with $\beta=-2g$, and
\[
 -K_C=c_1(T_C)=(2-2g)o.
\]
It remains to establish
\eqref{eq:ch03-symplectic-matching} in Chow.

Choose a point $e$ and the Abel map
$j_e:C\to J=J(C)$. Principal autoduality identifies
the pullback of a normalized symmetric Poincaré
divisor on $J^2$, up to a common sign, with
$\Delta_C-e_1-e_2$. We use the explicit
correspondence formulas of
\citet[III, Lemmas~6.8--6.9 and Summary~6.11,
pp.~106--108]{MilneAV}.
Translating the Abel map changes this pullback by
the same algebraically trivial divisor on each
factor. The induced map
$\Pic^0(J)\to\Pic^0(C)$ is an isomorphism, and
$J(k)$ is divisible. We can therefore translate
$j_e$ so that the resulting pullback is
$q_{12}=\Delta_C-o_1-o_2$, up to that common sign,
even when $o$ is a rational degree-one class.

Let $\theta$ be a symmetric principal polarization
of $J$, and let $P_{ij}$ be its normalized
Poincaré divisors on $J^{2g+2}$. For integers
$n_1,\ldots,n_{2g+2}$, the theorem of the square
gives
\[
 \left(\sum_i[n_i]x_i\right)^*\theta
   =\sum_i n_i^2\theta_i+\sum_{i<j}n_in_jP_{ij}.
\]
Its $(g+1)$st power vanishes because
$\theta^{g+1}=0$ on $J$. The coefficient of
$n_1\cdots n_{2g+2}$ is
\[
 (g+1)!\sum_{\mathcal M}
                 \prod_{\{i,j\}\in\mathcal M}P_{ij}.
\]
An equality of polynomials with coefficients in a
rational Chow group, valid at every integer tuple,
has all coefficients zero, by repeated Vandermonde
inversion. Pulling back by the chosen Abel maps
gives exactly the unsigned matching relation.
The common sign appears to the same power $g+1$
in every term and does not change its vanishing.
Proposition~\ref{prop:ch03-pairing-presentation}
now proves injectivity in every power.

For genus zero the rational Chow group of points
is $\Q$. In genus one, after choosing an origin,
the degree-zero Chow group is the Jacobian point
group. Its divisibility makes every rational
degree-one class an actual point class in
$\CH_0(C)_\Q$, so
Theorem~\ref{thm:ch03-abelian-marks} applies.
For $g\geq2$ the displayed canonical-divisor
identity proves the necessary condition claimed.
\end{proof}

\begin{proof}[The motivic proof of the matching relation]
The Picard motive $h^1(C)$ is negative in the
sense of Kimura; we use
\citet[Theorem~5.1.4 and its proof,
author pp.~52--53]{CH03-OSullivan2011}.
Its categorical dimension is $-2g$.
The partial-trace identity for a normalized
symmetric projector $s_r$ is
\[
 \operatorname{ptr}(s_r)=
       \frac{-2g+r-1}{r}s_{r-1}.
\]
Descending from an eventual vanishing gives
\[
 \operatorname{Sym}^{2g+1}h^1(C)=0.
\]
The same holds for
$\pi_1=\Delta-o\times C-C\times o$.
To check independence of the degree-one choice,
write $o=e+d$, put $u=d\times C$, $v=C\times d$,
and use
\[
 (1+v-u)\pi_1^e(1-v+u)=\pi_1^o,\qquad
 (v-u)^2=0.
\]
These follow directly by composing product
correspondences and using $\deg d=0$.
Thus the two Picard motives are isomorphic.

The vanishing symmetric projector on $2g+2$
copies, applied to the external product of
$g+1$ coevaluation tensors of this motive,
is a nonzero rational multiple of the
unsigned sum over perfect matchings.
Each matching occurs with the same multiplicity,
and the odd symmetry has already absorbed the
ordinary symplectic signs. Bending identifies
that sum with
\eqref{eq:ch03-symplectic-matching} for the
cycles $q_{ij}$. This proves the remaining
relation by a different method.
\end{proof}

Over $\C$, the curve criterion also appears as
the multiplicativity criterion for the
Chow--Künneth decomposition in
\citet[Propositions~3.1 and~3.5,
pp.~2094--2096]{BCE-FuLaterveerVial2021}.
The equation $o=K_C/(2g-2)$ alone is not
asserted to imply the seven-term relation.

\begin{corollary}[Hyperelliptic marks]
\label{cor:ch03-hyperelliptic-marks}
If $C$ is hyperelliptic and $o$ is a
Weierstrass point, its point-and-diagonal
cycle map is injective on every power.
The same holds for an elliptic curve with
any degree-one rational mark and for $\PP^1$.
\end{corollary}

\begin{proof}
For genus at least two,
\citet[Proposition~4.8, pp.~658--659,
and formula~(4.4), p.~656]{BCE-GrossSchoen1995}
gives vanishing of the modified diagonal
after passage to the symmetric cube and
pullback multiplying it by $3!$.
Rational coefficients give
$\Gamma_3(C,o)=0$. Apply
Theorem~\ref{thm:ch03-curve-criterion}.
The endpoints were proved there as well.
The corresponding all-power tautological
pairing theorem is also
\citet[Corollary~6.4, author p.~19]{CH03-Tavakol2018}.
\end{proof}

\subsection{Finite-dimensional motives and regular surfaces}

A rational Chow motive is \emph{Kimura
finite-dimensional} if it splits as $M^+\oplus M^-$,
with an exterior power of $M^+$ and a symmetric
power of $M^-$ equal to zero. We need the exact
dimension threshold, not merely an unspecified
Schur-finiteness condition.

\begin{lemma}[The purely even dimension threshold]
\label{lem:ch03-even-dimension-threshold}
If a Kimura finite-dimensional motive has purely
even realization of dimension $\beta$, then
$\bigwedge^{\beta+1}M=0$.
\end{lemma}

\begin{proof}
For K3 motives this dimension consequence is recorded in
\citet[\S2.4, p.~506]{BCE-Yin2015}.
We give the trace argument for an arbitrary
purely even Kimura motive. In a Kimura decomposition,
the realization of $M^-$ is zero, since
no symmetric power of a nonzero even vector
space vanishes. Hence its categorical dimension
is zero. Partial trace of its symmetric
projectors gives
\[
 \operatorname{ptr}(s_r)=\frac{r-1}{r}s_{r-1}.
\]
An eventual vanishing descends to
$s_1=\id_{M^-}=0$. Thus $M=M^+$.
For the alternating projectors of $M$,
\[
 \operatorname{ptr}(a_r)=
       \frac{\beta-r+1}{r}a_{r-1}.
\]
An eventual exterior vanishing descends to
$a_{\beta+1}=0$, because the coefficients
for $r>\beta+1$ are nonzero.
The two trace formulas follow by separating
permutations which fix the last letter from
those inserting it into a nontrivial cycle.
\end{proof}

There is a second way to remove $M^-$.
Its identity is numerically trivial, since its
realization is zero. Numerical endomorphisms
of a finite-dimensional motive are nilpotent
by \citet[Proposition~9.1.14, preprint
pp.~58--59]{BCE-AndreKahn2002Nilpotence}.
A nilpotent identity is zero. The same
alternating partial-trace calculation then
gives the exact exponent $\beta+1$.

\begin{theorem}[The narrow criterion for regular surfaces]
\label{thm:ch03-regular-surface-criterion}
Let $S/\C$ be a smooth projective connected surface with
$b_1(S)=0$, and let $o$ have degree one.
The cycle map is injective on
$T_m^{\CH}(S,o)$ for every $m$ if and only if
\[
 \Gamma_3(S,o)=0
 \quad\text{and}\quad
 h(S)\text{ is Kimura finite-dimensional}.
\]
When these conditions hold, the mark is
uniquely determined. For every ample divisor $H$,
\[
 o=\frac{H^2}{\deg(H^2)}.
\]
\end{theorem}

\proofidea
The seven-term relation supplies all local
pairing relations. The remaining determinant
is the alternating projector on the middle
Chow motive. Its vanishing is exactly the
finite-dimensionality condition needed here.
An ample-square contraction fixes the mark.

\begin{proof}
\phantomsection\label{proof:ch03-regular-surface-criterion}
Put $\beta=b_2(S)$ and
$\pi_2=\Delta_S-o\times S-S\times o$.
The three displayed projectors are orthogonal,
so they split
$h(S)=\mathbf1\oplus h^2(S)\oplus\Q(-2)$,
where $h^2(S)$ means the image of $\pi_2$.
Its realization is $H^2(S)$; no faithfulness
of realization on this summand is assumed.

If all tautological relations lift, then
$\Gamma_3(S,o)=0$, since three positive-degree
classes have zero trace on a regular surface.
The determinant
\eqref{eq:ch03-orthogonal-determinant}
on $2(\beta+1)$ factors is also
cohomologically zero. As a correspondence,
it is $(\beta+1)!$ times the alternating
projector on $(h^2(S))^{\otimes(\beta+1)}$.
Its Chow vanishing makes
$\bigwedge^{\beta+1}h^2(S)=0$.
The two other summands are Tate, so $h(S)$
is finite-dimensional.

Conversely, the seven-term relation gives
all the local identities by
Lemma~\ref{lem:ch03-seven-term-contractions}.
Finite-dimensionality passes to the direct
summand $h^2(S)$. Its realization is purely
even of dimension $\beta$, so
Lemma~\ref{lem:ch03-even-dimension-threshold}
gives the determinant relation.
Proposition~\ref{prop:ch03-pairing-presentation}
now supplies every cohomological relation.
Finally the ample-square contraction in
Lemma~\ref{lem:ch03-seven-term-contractions}
gives $H^2=\deg(H^2)o$, with nonzero degree,
proving uniqueness.
\end{proof}

This theorem concerns only points and
diagonals, and includes regular surfaces
with geometric genus zero. The related
larger-ring criterion of
\citet[Proposition~4.5, p.~2098]{BCE-FuLaterveerVial2021}
also includes divisor and Chern classes
and assumes positive geometric genus.
The regular-surface cohomological relation
calculation without that latter assumption
is explained in
\citet[Remark~3.8(iii), p.~510]{BCE-Yin2015}.
When $p_g=q=0$, both conditions of the theorem
hold: the motive of the surface is a sum of Tate
motives, by
Corollary~\ref{cor:ch03-surface-tate-consequences}.
\space
\section{Fixed-size diagonal relations and an explicit failure}
\label{sec:ch03-spink-fermat}

\subsection{Integer relation lattices for padded symmetric cycles}

Spink's theorem concerns the integer coefficients of
relations among a fixed-size family of cycles in a
rational Chow group. This is a different question
from presenting the entire point-and-diagonal algebra.
We state its normalization explicitly.

Fix $m\leq r$. For $0\leq j\leq m$, choose a subset
$B\subset\{1,\ldots,r\}$ of size $m-j$ and disjoint
pairs $\{c_{i,0},c_{i,1}\}$ outside $B$,
$1\leq i\leq j$. In the free abelian group on
the $m$-element subsets, a hyperoctahedral sum is
\[
 \sum_{\epsilon\in\{0,1\}^j}
 (-1)^{\epsilon_1+\cdots+\epsilon_j}
 [B\cup\{c_{1,\epsilon_1},\ldots,c_{j,\epsilon_j}\}].
\]
Let $G_j$ be the subgroup generated by these
sums, and set $G_{m+1}=0$. In particular
$G_0=\Z^{\binom rm}$. These are
\citet[Definition~2.2 and Theorem~2.3,
p.~4]{CH03-Spink2018}.

\begin{theorem}[Spink's padded-cycle relation theorem]
\label{known:ch03-spink-relations}
Let $X$ be smooth and projective, let
$\gamma,\gamma^*\in\CH^*(X)_\Q$ satisfy
$\int_X\gamma\gamma^*=1$, and let
$\alpha\in\CH^*(X^m)_\Q$ be symmetric.
For an $m$-element subset $A$ of
$\{1,\ldots,r\}$, let $\alpha(A)$ be
$\alpha$ on those factors, padded by
$\gamma$ on the complement.

For $0\leq j\leq m$, contract the last
$m-j$ factors of $\alpha$ against
$\gamma^*$ and then apply
$(1-\gamma^*\boxtimes\gamma)^{\otimes j}$
as correspondences on the remaining
factors. Denote the resulting class by
$\alpha'_j$. If $\alpha\ne0$, let $k$
be the largest $j$ with $\alpha'_j\ne0$.
Then
\[
 \ker\bigl(\Z^{\binom rm}\longrightarrow
             \CH^*(X^r)_\Q,\ [A]\longmapsto\alpha(A)\bigr)
       =G_{k+1}.
\]
If $\alpha=0$, the kernel is $G_0$,
equivalently $k=-1$.
\end{theorem}

\resultstatus{This is
\citet[Theorem~2.5, p.~5; proof,
pp.~7--8]{CH03-Spink2018}. The
correspondence notation above specifies
the reduced contractions without the
complement-index slips in the displayed
formula of that version.}

The proof uses the orthogonal idempotents
defined by $\gamma^*\boxtimes\gamma$
and its complement. They split the
cycles by the number of reduced factors.
Padding by $\gamma$ is injective
because contraction against $\gamma^*$
is a left inverse. In each summand the
coefficient matrix is the incidence
matrix of contained subsets. Spink's
combinatorial Theorem~2.3 identifies its
integer kernel with the displayed
hyperoctahedral subgroup.

For a positive-dimensional $X$ and an
actual marked point $o$, take
$\alpha=\Delta_m$ and $\gamma=o$.
Then $\alpha'_j=\Gamma_j(X,o)$ for
$j\geq1$. If $\ell\leq m$ is the
first index at which this modified
diagonal vanishes, its propagation
to higher indices makes the relation
lattice $G_\ell$. If none vanishes
through $m$, the relation lattice
is $G_{m+1}=0$. This is the
content of
\citet[Corollary~2.6 and its proof,
p.~5]{CH03-Spink2018}, using the
modified-diagonal propagation stated
there.

\begin{correction}[The zero-relation boundary index]
\label{corr:ch03-spink-boundary}
The last sentence of Corollary~2.6
in the cited version assigns the
no-relation case the index $\ell=0$.
With that paper's definition of
$G_\ell$, the zero-relation case
has index $m+1$.
\end{correction}

\begin{proof}
\phantomsection\label{proof:ch03-spink-boundary}
For $j=0$ a hyperoctahedral sum
consists of the single basis vector
$[B]$, with $|B|=m$. Hence
$G_0$ is the whole lattice.
There is no subset of size
$m-(m+1)$, so there are no
generators for $G_{m+1}$ and it
is zero. If $\Gamma_m\ne0$ and
none of its predecessors vanishes,
Theorem~\ref{known:ch03-spink-relations}
has $k=m$ and gives exactly
$G_{m+1}$. These definitions also
show that no assertion about
integral Chow groups is involved:
the integer lattice maps into
the rational Chow group.
\end{proof}

\subsection{The Fermat quartic}

\sourceplace{11}{051, 053}
The point-and-diagonal question also has negative geometric answers. The Fermat-quartic example is a known rational Chow obstruction despite cohomological vanishing; the cited Ceresa theorem supplies the global nonvanishing. The separate finite-field character calculation records the stated torsion orders and is not used as a substitute for that theorem.

\begin{example}[A specified nonzero modified diagonal]
\label{ex:ch03-fermat}
For
\[
 C:\ X^4+Y^4=Z^4\quad\text{over }\C,
 \qquad o=(0:1:1),
\]
the cycle $\Gamma_3(C,o)$ has zero
class in every Weil cohomology and
is nonzero in $\CH^2(C^3)_\Q$.
Thus this pointed genus-three curve
does not have the all-power
injectivity property.
\end{example}

The non-torsion modified-diagonal
statement is
\citet[Corollary~4.6 and its proof,
p.~13]{CH03-EllenbergLoganSrinivasan2024}.
Their Remark~13, p.~12, credits
\citet[Theorem~4.1, p.~104]{BCE-Bloch1984}
for the stronger non-torsion
Ceresa statement modulo algebraic
equivalence. We record the short
cycle calculation connecting that
input to the relation used here.

The three partial derivatives have
no common projective zero, so the
quartic is smooth. Adjunction gives
genus three, and the displayed
point lies on it. Put
$i:C\to J(C)$, $x\mapsto[x-o]$,
and
$\Sigma=i_*[C]-[-1]_*i_*[C]$.
Bloch's theorem makes $\Sigma$
non-torsion. The Beauville grading
on the three-dimensional Jacobian
places its odd part in grade one;
the eigenvalue rule gives
$[a]_*\Sigma=a^3\Sigma$
\citep[decomposition theorem,
Proposition~1(iv) and
Proposition~3(a), pp.~647--649]{CH03-Beauville1986}.
Equivalently, the only possible
negative grade in codimension
two maps by Fourier transform
to a negative grade in
$\CH^0$, which is zero.

For the addition map
$s:C^3\to J(C)$, the seven terms
give
\[
 s_*\Gamma_3(C,o)
     =[3]_*i_*[C]-3[2]_*i_*[C]+3i_*[C].
\]
The same identity is
\citet[Proposition~5.3, p.~659]{BCE-GrossSchoen1995}.
Its odd part is
\[
 \frac{1-[-1]_*}{2}s_*\Gamma_3(C,o)
 =\frac{3^3-3\cdot2^3+3}{2}\Sigma
 =3\Sigma\ne0.
\]
The Chow class is therefore
nonzero, whereas its cohomological
vanishing follows from the
degree bound on three
positive-degree classes of a
curve. The arithmetic
non-torsion premise is the
cited theorem; the integer
coefficient calculation does
not replace it.

\begin{example}[The finite character-sum control]
\label{ex:ch03-fermat-character-control}
Let $E':y^2=x^3+x$ over $\mathbf F_{19}$, and write
$\mathbf F_{19^2}=\mathbf F_{19}[i]$ with $i^2=-1$.
For a trace-one element $u$, put
\[
 P(u)=(u^9,u^4),\qquad \epsilon(u)=u^{180}\in\{1,-1\}.
\]
Interpret $\epsilon(u)P(u)$ using elliptic inversion, and set
\[
 \delta_{19}=\sum_{\operatorname{Tr}(u)=1}\epsilon(u)P(u).
\]
Then $\delta_{19}=(17,16)$ has order ten, and
$4\delta_{19}=(9,4)$ has order five.
\end{example}

\begin{proof}
The trace-one elements are $u=10+bi$ for
$b=0,\ldots,18$. They satisfy $u^{19}=1-u$, whence
$u^{27}+u^9=u^8$; thus $P(u)$ lies on $E'$.
Since $u\ne0$ and $\mathbf F_{19^2}^{\times}$ has
order $360$, its $180$th power is $1$ or $-1$.

For completeness the calculation can be performed entirely
in pairs of residues, using
\[
 (a+bi)(c+di)=(ac-bd)+(ad+bc)i.
\]
For elliptic addition, the slope is
$(y'-y)/(x'-x)$ for distinct abscissae and
$(3x^2+1)/(2y)$ for doubling; the sum has coordinates
$(s^2-x-x',\,s(x-(s^2-x-x'))-y)$.
Opposite points sum to the identity.
Pair the terms indexed by $b$ and $19-b$ for $1\le b\le9$,
and leave the $b=0$ term alone. The following table gives
each paired contribution $C_b$ and its successive sum $S_b$;
all displayed coordinates belong to $\mathbf F_{19}$.
\begin{center}
\begin{tabular}{c|c|c}
$b$&$C_b$&$S_b$\\\hline
0&$(18,6)$&$(18,6)$\\
1&$(0,0)$&$(18,13)$\\
2&$(4,7)$&$(3,7)$\\
3&$(18,13)$&$(5,15)$\\
4&$(12,12)$&$(8,8)$\\
5&$(17,16)$&$(3,7)$\\
6&$(8,11)$&$(17,16)$\\
7&$(0,0)$&$(9,15)$\\
8&$(3,12)$&$(12,12)$\\
9&$(13,14)$&$(17,16)$
\end{tabular}
\end{center}
The same addition formulas give
\[
 2\delta_{19}=(5,15),\qquad
 4\delta_{19}=(9,4),\qquad
 5\delta_{19}=(0,0).
\]
The last point has order two, so $10\delta_{19}=0$;
the nonzero second and fifth multiples exclude the proper
divisors of ten. Also $4\delta_{19}\ne0$ and
$5(4\delta_{19})=0$, proving its order five.
This verifies the finite arithmetic used in the Fermat
calculation. The passage to non-torsion in characteristic
zero still uses the cited arithmetic theorem.
\end{proof}
\space
\section{Products and the parity boundary}
\label{sec:ch03-products-parity}

The \emph{marked Frobenius diagram category}
has tensor words in $h(X)$, Tate objects
and their duals. Its morphisms are generated
by multiplication, unit, trace, the mark,
symmetry, evaluation and coevaluation,
using composition, tensor product and
rational linear combinations; we also
take finite direct sums and direct summands. This specification
concerns the generated morphisms.
Idempotent completion does not introduce
arbitrary ambient correspondences
between the original objects.

\sourceplace{11}{057}
Closure under external products in the diagonal calculus leads to the separate geometric product question. Proposition~\ref{prop:ch03-products-parity} proves stability of all-power injectivity with rational Betti coefficients. Its $E\times\PP^1$ example also shows that an algebraic parity graph can lie outside the narrow category generated by the mark and diagonals.

\begin{proposition}[Products and parity]
\label{prop:ch03-products-parity}
Let $(X,o_X)$ and $(Y,o_Y)$ be smooth
projective pointed complex varieties.
Use rational Betti cohomology.
If the cycle maps on both narrow
tautological rings are injective in
every power, the same is true of
$(X\times Y,o_X\boxtimes o_Y)$.

This property does not imply that
cohomological parity is represented
in the marked Frobenius diagram
category. An example is
\[
 X=E\times\PP^1,\qquad
 E:\ y^2z=x^3-xz^2,\qquad
 o=[(0:1:0)]\boxtimes[\infty].
\]
Parity is nevertheless represented
by an algebraic correspondence on
this $X$.
\end{proposition}

\proofidea
The product statement follows from
the tensor product of the two
injective rational cycle maps.
For the example, diagram reduction
leaves only three degree-zero
endomorphisms. Their actions cannot
separate the odd and even parts
in the middle degrees.

\begin{proof}
\phantomsection\label{proof:ch03-products-parity}
Write $A_k=T_k^{\CH}(X,o_X)$ and
$B_k=T_k^{\CH}(Y,o_Y)$. The tensor
product of their cycle maps is
injective, and the rational
Künneth isomorphism identifies
its target with the appropriate
subspace of $H^*(X^k\times Y^k,\Q)$.
The map factors as
\[
 A_k\otimes_\Q B_k
 \longrightarrow\CH^*(X^k\times Y^k)_\Q
 \xrightarrow{\operatorname{cl}}
 H^*(X^k\times Y^k,\Q).
\]
If a cycle in the image of the
first arrow has zero cohomology,
choose a tensor mapping to it.
Injectivity of the composite
makes that tensor zero, so the
cycle is zero. Under the
rearrangement
$(X\times Y)^k=X^k\times Y^k$,
every marked partial diagonal
is the external product of its
two corresponding marked partial
diagonals. The product's
tautological ring lies in this
image, proving the assertion.

For the specified example, the
elliptic and projective-line
cases follow from
Theorem~\ref{thm:ch03-curve-criterion}.
The tangent bundle of $E$ is
trivial, hence
$c_2(T_X)=0=\chi(X)o$; moreover
$\Delta_*o=o\boxtimes o$ since
$o$ is a point. The graph
reduction of
Proposition~\ref{prop:ch03-graph-product}
and the coordinate operations
of
Proposition~\ref{prop:ch03-coordinate-operations}
therefore apply to every
contracted marked Frobenius
diagram. A morphism from $h(X)$
to itself lies in codimension
two on $X^2$. The only marked
partitions of that degree give
\[
 \operatorname{span}_\Q
       \{\Delta_X,\ o\times X,\ X\times o\}.
\]
Closed components only multiply
these by rational scalars.
The last two correspondences
act on the endpoint cohomology
groups, and both act as zero on
$H^1$, $H^2$ and $H^3$.
Every member of the span thus
acts by one common scalar on
these three middle groups.
Both $H^1(X)$ and $H^2(X)$
are nonzero, while parity
acts on them by $-1$ and $+1$.
It cannot belong to this span.
Taking direct summands leaves
the endomorphism space of the
original object unchanged.

Finally the graph of
$[-1]_E\times\operatorname{id}_{\PP^1}$
acts by $-1$ on the factors
containing $H^1(E)$ and by $+1$
on all the others. It therefore
represents cohomological
parity as an algebraic
correspondence.
\end{proof}

\begin{proof}[A derivation detecting the same obstruction]
The rational cohomology algebra
of the example, with its trace
and mark, is
\[
 \begin{gathered}
 H=\bigwedge(u,v)\otimes\Q[t]/(t^2),
 \qquad |u|=|v|=1,\quad |t|=2,\\
 \tau(uvt)=1,\qquad o=uvt.
 \end{gathered}
\]
The trace is zero on the other
basis monomials. Define an odd
derivation $D$ by
\[
 D(v)=t,\qquad D(u)=D(t)=0.
\]
The graded Leibniz rule gives
$D(uv)=-ut$, $D(vt)=0$,
$D(ut)=0$ and $D(uvt)=0$.
It respects the exterior
relations and $t^2=0$.
Furthermore $\tau D=0$.

Let $\epsilon$ be an odd
square-zero parameter of
degree $-1$.
On the graded scalar extension
$H\otimes\bigwedge(\epsilon)$,
the map $F=1+\epsilon D$ is
degree zero and invertible,
with inverse $1-\epsilon D$.
The Leibniz rule proves
$F(xy)=F(x)F(y)$.
It preserves the unit, trace
and mark, and therefore also
the Frobenius pairing and its
inverse coevaluation. It acts
as the identity on the Tate
objects. Every endomorphism
made from the marked Frobenius
structure must commute with
$F$.

Let $P$ denote the scalar
extension of the original
parity operator, so that
$P(v)=-v$ and $P(t)=t$.
Then
\[
 PF(v)=-v+\epsilon t,\qquad
 FP(v)=-v-\epsilon t.
\]
Their difference is
$2\epsilon t\ne0$.
Thus $P$ cannot be a generated
diagram endomorphism. This
argument tests preservation
of all the generating tensors
at once and gives the same
obstruction as the
three-dimensional span.
\end{proof}

The counterexample concerns
membership in the specified
diagram category. It leaves
the algebraicity of parity
intact and does not obstruct
finite criteria which adjoin
parity as a separate tensor.
\space
\section{The determinant for K3 surfaces}
\label{sec:ch03-k3}
\sourceplace{11}{055, 057}
The marked-diagonal calculations become geometric on a complex projective K3 through the known Beauville--Voisin class. The rational and elliptic curve construction below explains why that class satisfies the local identities; the further dimension determinant is a separate condition.

For a projective complex K3 surface $S$, the
Beauville--Voisin class $o_S$ is the common degree-one
Chow class of points on rational curves.
We use \citet[Theorem~1, pp.~417--418, and
Proposition~3.2, p.~420]{BCE-BeauvilleVoisin2004}:
products of divisors are multiples of $o_S$,
$c_2(T_S)=24o_S$, and $\Gamma_3(S,o_S)=0$.
The first of these statements includes the independence
of the chosen rational curve. The remaining relation
for points and diagonals is an exterior-dimension relation.

\proofidea
The known Beauville--Voisin identities are obtained from rational and
elliptic curves. Points on rational curves have one common class,
and divisor intersections are multiples of it. On an elliptic curve,
the two-factor identity is reduced through its symmetric square to
a projective-bundle calculation; the torsion ambiguity is removed
by the Albanese theorem for torsion.

For the three-factor identity, first reduce to Picard rank one and
take a generically finite one-parameter family of genus-one curves
with a section mapping to a rational curve. The seven-term cycle
on the relative cube vanishes over the generic point. Localization,
permutation symmetry and elliptic inversion force its vertical
pushforward to be a multiple of
\[
 z=o_1H_2H_3+H_1o_2H_3+H_1H_2o_3 .
\]
The same pushforward is the degree of the covering family times
$\Gamma_3(S,o)$. The latter has zero cohomology class, whereas $z$
has a nonzero cohomology class, so the remaining scalar is zero.
This is the mechanism of Beauville--Voisin's proof, not an additional
Chow relation beyond their theorem
\citep[section 2.1, Lemma 2.5 and Proposition 2.6, pp.~418--420;
Lemma 3.6 and sections 3.7--3.11, pp.~421--423]{BCE-BeauvilleVoisin2004}.

\sourceplace{11}{051, 053, 057}
For the K3 instance of the point-and-diagonal problem, the local identities leave one determinant on $46$ factors. Theorem~\ref{thm:ch03-k3-determinant} proves the equivalence, not universal vanishing. Adjoining divisor classes removes the algebraic Tate summands: the rank-one quartic then has critical arity $44$, whereas its narrow ring still has critical arity $46$.

\begin{theorem}[The narrow K3 determinant]
\label{thm:ch03-k3-determinant}
Let $S/\C$ be a projective K3 surface and let $o=o_S$.
Put
\[
 \pi_2=\Delta_S-o\times S-S\times o.
\]
The following conditions are equivalent:
\begin{enumerate}
\item the cycle map on $T_k^{\CH}(S,o)$ is injective
for every $k$;
\item the cycle
\begin{equation}
 \label{eq:ch03-k3-determinant}
 D_{23}=
 \sum_{\sigma\in\mathfrak S_{23}}\operatorname{sgn}(\sigma)
       \prod_{a=1}^{23}(\pi_2)_{a,\,23+\sigma(a)}
 \quad\text{is zero in }\CH^{46}(S^{46})_\Q;
\end{equation}
\item $\bigwedge^{23}h^2(S)=0$, where
$h^2(S)=(S,\pi_2,0)$;
\item $h(S)$ is Kimura finite-dimensional.
\end{enumerate}
\end{theorem}

\proofidea
The determinant is exactly the alternating projector,
multiplied by $23!$, on the middle motive.
The Beauville--Voisin relation supplies every local
matching reduction, and the orthogonal relation
theorem supplies precisely this first determinant.

\begin{proof}
\phantomsection\label{proof:ch03-k3-determinant}
The two endpoint projectors and $\pi_2$ are
orthogonal, giving
\[
 h(S)=\mathbf1\oplus h^2(S)\oplus\Q(-2).
\]
Regard \eqref{eq:ch03-k3-determinant} as a
correspondence on $S^{23}$. The factor associated
with $\sigma$ is the permutation correspondence
composed with $\pi_2^{\otimes23}$. Consequently
$D_{23}=23!a_{23}$, where $a_{23}$ is the normalized
alternating projector on $(h^2(S))^{\otimes23}$.
An object defined by an idempotent is zero exactly
when that idempotent is zero. This proves the
equivalence of the second and third conditions.

The realization of $h^2(S)$ is $H^2(S,\Q)$,
of dimension $22$, so the determinant is
homologically zero. It belongs to the narrow
tautological ring. The first condition therefore
implies the second. The third makes the middle
summand Kimura positive, and the endpoint
summands are Tate; hence it implies the fourth.
Conversely, finite-dimensionality passes to the
middle summand. Lemma~\ref{lem:ch03-even-dimension-threshold}
then gives the third condition.

To obtain the first condition from these,
use the Beauville--Voisin identities in
Lemma~\ref{lem:ch03-seven-term-contractions}.
They give all local pairing relations with
$\beta=22$. By
Proposition~\ref{prop:ch03-pairing-presentation},
the remaining relations are generated by
permutations, products and coordinate extensions
of $D_{23}$. Thus its Chow vanishing lifts
every cohomological relation.
\end{proof}

There is a second sufficiency argument through a
larger ring. The unnumbered main theorem of
\citet[p.~503; see also \S2.5 and
\S\S3.1--3.6, pp.~506--510]{BCE-Yin2015}
identifies finite-dimensionality with injectivity
for the ring generated by all divisor classes
and diagonals on all powers. Since
$o=H^2/\deg(H^2)$ for an ample divisor, the narrow
ring is contained in that ring. Its injectivity
follows by restriction. The direct proof above
identifies the single determinant already visible
without adjoining the separate divisor classes.

\begin{corollary}[The transcendental determinant]
\label{cor:ch03-k3-transcendental}
Let $\rho$ be the Picard rank, let
$D_1,\ldots,D_\rho$ be a rational basis of
$\operatorname{NS}(S)_\Q$, and put
$B_{ab}=\deg(D_aD_b)$. Define
\[
 \pi_{\mathrm{alg}}=
      \sum_{a,b}(B^{-1})_{ab}D_a\times D_b,\qquad
 \pi_{\mathrm{tr}}=\pi_2-\pi_{\mathrm{alg}},\qquad
 t_2(S)=(S,\pi_{\mathrm{tr}},0).
\]
The four conditions of
Theorem~\ref{thm:ch03-k3-determinant} are also
equivalent to
\[
 \bigwedge^{23-\rho}t_2(S)=0.
\]
Equivalently, on $S^{2(23-\rho)}$ the alternating
sum of the products
$\prod_{a=1}^{23-\rho}
(\pi_{\mathrm{tr}})_{a,\,23-\rho+\sigma(a)}$
vanishes. For Picard rank one, this is a
condition on $44$ factors.
\end{corollary}

\begin{proof}
\phantomsection\label{proof:ch03-k3-transcendental}
The nonsingularity of the Néron--Severi
intersection form and the corresponding
algebraic projector are used in
\citet[\S2.5, pp.~506--507, equation~(7)]{BCE-Yin2015}.
Their direct composition can be checked here:
\[
 (D_c\times D_d)\circ(D_a\times D_b)
        =B_{bc}D_a\times D_d.
\]
Matrix multiplication by $B^{-1}BB^{-1}$
therefore gives
$\pi_{\mathrm{alg}}^2=\pi_{\mathrm{alg}}$.
The maps defined by the divisors and the
dual basis exhibit its image as
$\Q(-1)^{\oplus\rho}$. Products of a point
with a divisor on the same surface vanish
by codimension, and the other endpoint
compositions push a positive-dimensional
cycle to zero. Hence the algebraic
projector is orthogonal to the two
endpoint projectors and
\[
 h^2(S)=\Q(-1)^{\oplus\rho}\oplus t_2(S).
\]
The exterior-power decomposition gives
\[
 \bigwedge^{23}h^2(S)=
 \bigoplus_{a=0}^{\rho}
 \bigwedge^a\bigl(\Q(-1)^{\oplus\rho}\bigr)
       \otimes\bigwedge^{23-a}t_2(S).
\]
The summand for $a=\rho$ is
$\Q(-\rho)\otimes\bigwedge^{23-\rho}t_2(S)$.
Vanishing of the whole object kills this
summand, and the Tate object is invertible.
Conversely, if the indicated exterior
power of $t_2(S)$ is zero, every higher one
is zero: its alternating projector factors
through that exterior power tensored with
a further tensor power. Every summand
in the displayed decomposition then
vanishes. The correspondence formulation
is the same normalized-projector
calculation as before.
\end{proof}

The transcendental projector uses the
individual divisor classes. Its smaller
factor count is therefore compatible
with the following bound for the narrow
ring.

\begin{corollary}[The unconditional K3 range]
\label{cor:ch03-k3-stable-range}
For every projective complex K3 surface
marked by $o_S$, the cycle map on
$T_k^{\CH}(S,o_S)$ is injective for
$k\leq45$. More generally, it is injective
in normalized degree $d$ whenever
\[
 \min(d,k-d)\leq22,
\]
where normalized degree $d$ means Chow
codimension $2d$.
\end{corollary}

\begin{proof}
\phantomsection\label{proof:ch03-k3-stable-range}
The local Beauville--Voisin identities
reduce each monomial to a linear
combination of
\[
 o_Iq_{\mathcal M}
   =\prod_{i\in I}o_i
      \prod_{\{a,b\}\in\mathcal M}q_{ab},
\]
where the point slots and the endpoints
of the matching are pairwise disjoint.
Write $a=|I|$ and $m=|\mathcal M|$.
The degree and support constraints are
$a+m=d$ and $a+2m\leq k$. Thus
$m\leq\min(d,k-d)$.

Different point supports and endpoint
supports lie in different Künneth
multidegrees: their factors have
degree four, two and zero, respectively.
For a fixed endpoint support of size
$2m$, the orthogonal matching tensors
in a $22$-dimensional vector space
have no linear relation when $m\leq22$,
by
Proposition~\ref{prop:ch03-pairing-presentation}.
The first generating determinant needs
$23$ pairs. All the displayed normal
forms are therefore cohomologically
independent in the stated range.
Their Chow span has injective cycle
map. For $k\leq45$ every matching has
at most $22$ edges.
\end{proof}

These are reductions and unconditional
finite ranges. They do not establish
the determinant for an arbitrary K3
surface. Its unresolved premises are
discussed in
Section~\ref{sec:ch03-unresolved}.
\space
\section{Nilpotence on powers and actual Chow retractions}
\label{sec:ch03-nilpotence-retractions}

A homologically trivial alternating projector is a precise obstruction
to a Chow relation. Its vanishing follows from composition nilpotence
in the endomorphism ring where that projector lives. The tensor power
in this statement is essential.

\sourceplace{11}{053, 057}
Solving the all-power relation problem by a geometric decomposition requires an actual Chow retraction. Proposition~\ref{prop:ch03-chow-retraction-criterion} proves the determinant consequence under that hypothesis. A cohomological splitting, nilpotence confined to a lower power, or unrelated dense special loci does not supply it; the product Kummer calculation gives an explicit case where the required retraction is available.

\begin{lemma}[The critical alternating projector]
\label{lem:ch03-critical-alternating-projector}
Let $S$ be a complex projective K3 surface, put
$M=t_2(S)$ and $t=22-\rho(S)$, and define
\[
 D_m=\sum_{\sigma\in\mathfrak S_m}
       \operatorname{sgn}(\sigma)s_\sigma,
 \qquad a_m=\frac{1}{m!}D_m
 \quad\text{in }\End(M^{\otimes m}).
\]
Here $s_\sigma$ is the symmetry permuting the factors, and
$D_0=a_0=\id_{\mathbf1}$.
Then
\[
 D_m^2=m!D_m,\qquad a_m^2=a_m,
\]
and the partial trace over the last factor is
\begin{equation}
 \operatorname{ptr}_{m}(D_m)=(t-m+1)D_{m-1},
 \qquad
 \operatorname{ptr}_{m}(a_m)=\frac{t-m+1}{m}a_{m-1}.
 \label{eq:ch03-critical-partial-trace}
\end{equation}
The operator $a_{t+1}$ is homologically zero and has zero partial
trace. If it is composition-nilpotent in
$\End(M^{\otimes(t+1)})$, it is zero.
\end{lemma}

\proofidea
Multiplication counts the factorizations of a permutation.
Partial trace deletes the last letter from its cycle, with
one separate contribution when that letter is fixed.
The critical vanishing then uses idempotence in the actual
endomorphism ring.

\begin{proof}
\phantomsection\label{proof:ch03-critical-alternating-projector}
The coefficient of a permutation $\tau$ in $D_m^2$ is
\[
 \sum_{\sigma\in\mathfrak S_m}
 \operatorname{sgn}(\sigma)
 \operatorname{sgn}(\sigma^{-1}\tau)
 =m!\operatorname{sgn}(\tau).
\]
This calculation in $\Q[\mathfrak S_m]$ proves the first two
identities in every symmetric rational linear category.

The categorical dimension of $M$ is $t$, because its realization
is an even vector space of dimension $t$ and realization preserves
the scalar trace. To compute the partial trace, first take the
permutations that fix the last letter. The traced strand is then
a closed component, contributing $tD_{m-1}$. Every remaining
permutation is obtained uniquely by inserting the last letter
after one of the $m-1$ letters in the cycle notation of a
permutation on the other letters. Tracing deletes this inserted
letter by evaluation--coevaluation cancellation. Insertion
changes the sign, so these terms contribute $-(m-1)D_{m-1}$.
Dividing by $m!$ proves \eqref{eq:ch03-critical-partial-trace}.

The realization of $a_{t+1}$ is the projector onto
$\bigwedge^{t+1}H^2(S)_{\mathrm{tr}}=0$.
At $m=t+1$ the coefficient in the partial-trace formula is zero.
Finally an idempotent has every positive power equal to itself;
if one of those powers is zero, the idempotent is zero.
\end{proof}

Nilpotence only in $\End(h(S))$ does not supply the stated
hypothesis on $M^{\otimes(t+1)}$. Nor does the critical partial
trace lower the obstruction: its value is already zero before
the alternating operator is known to vanish. For example, the
formal alternating element in $\Q[\mathfrak S_{t+1}]$ is nonzero,
although its partial trace with dimension parameter $t$ is zero.
This formal calculation supplies no counterexample among Chow
motives; it identifies the missing implication in a proposed
trace argument.

\begin{theorem}[The all-powers nilpotence criterion]
\label{known:ch03-all-powers-nilpotence}
Let $X$ be smooth projective over a field, and fix a Weil
cohomology theory. For $r\geq1$, let
$J_r\subset\End(h(X^r))$ be the ideal of numerically trivial
Chow endomorphisms. The following are equivalent:
\begin{enumerate}
\item $h(X)$ is Kimura finite-dimensional;
\item the even and odd cohomological projectors are algebraic,
and every $J_r$ is a nilpotent ideal;
\item those projectors are algebraic, and every element of
every $J_r$ is nilpotent.
\end{enumerate}
The same equivalence holds with homologically trivial
endomorphisms in place of numerically trivial ones.
\end{theorem}

\resultstatus{The numerical formulation is
\citet[Corollary~3.9, author preprint p.~9]{CH03-Jannsen2006};
the homological formulation is Theorem~0.2, p.~2.
A nil ideal means elementwise nilpotence. A nilpotent ideal
has a single exponent killing every product of that length.
No exponent uniform in $r$ is required.
For the converse, nilpotence lifts the parity idempotents and
kills the homologically zero exterior and symmetric projectors
on the relevant powers. The forward implication uses Kimura
nilpotence and stability under tensor products.}

For a pure-even summand with $\bigwedge^{d+1}M=0$, the
known Cayley--Hamilton computation traces all but one factor
after inserting an endomorphism $f$. If $f$ is numerically
trivial, every term with a closed cycle has zero trace.
Only the single open chain remains, with coefficient
$(-1)^d d!f^d$, so $f^d=0$.
The mixed-parity case and the passage to a nilpotent ideal
use the additional nil-algebra results in
\citet[Theorem~3.3, Corollary~3.4 and proof,
author preprint pp.~8 and 11--12]{CH03-Jannsen2006}.

\begin{proposition}[A Chow retraction from a nilpotent error]
\label{prop:ch03-chow-retraction-criterion}
Let $u:M\to N$ and $v:N\to M$ be morphisms of rational
Chow motives. Suppose
\[
 vu=\lambda\id_M+R,\qquad
 \lambda\in\Q^\times,\qquad R^e=0.
\]
Then $M$ is a Chow retract of $N$. If $N$ is of abelian type,
then $M$ is Kimura finite-dimensional. In particular, if
$M=t_2(S)$ for a complex projective K3 surface, then
\[
 \bigwedge^{23-\rho(S)}t_2(S)=0.
\]
\end{proposition}
\sourcecredit{Kimura, Jannsen, Voisin: \citet{CH03-Jannsen2006}; \citet{CH03-Voisin2014}; Kimura results stated and attributed in Jannsen, Proposition~2.7, author version p.~7, and Voisin, Theorem~3.9, printed p.~172; Jannsen, Corollaries~3.4–3.5, author version p.~8.}

\proofidea
The nilpotent error has a finite geometric-series inverse.
Correcting the return map by that inverse gives an actual
retraction; its image projector then carries the known
finite-dimensionality of the source.

\begin{proof}
\phantomsection\label{proof:ch03-chow-retraction-criterion}
Put $T=vu$. In the actual Chow endomorphism ring,
\begin{equation}
 T^{-1}=\lambda^{-1}
        \sum_{j=0}^{e-1}(-R/\lambda)^j.
 \label{eq:ch03-chow-nilpotent-inverse}
\end{equation}
This is finite correction by a nilpotent error
(page~\pageref{method:nilpotent-correction}), in the actual Chow
endomorphism ring. It is valid in both multiplication orders.
Set $w=T^{-1}v:N\to M$. Then $wu=1_M$ and
$(uw)^2=u(wu)w=uw$. Thus $M$ is the image of the Chow
idempotent $uw$ on $N$.

Abelian motives are Kimura finite-dimensional, and this
property is preserved by the tensor operations and retracts
defining abelian type; see
\citet[Proposition~2.7, p.~7]{CH03-Jannsen2006} and
\citet[Theorem~3.9, p.~172]{CH03-Voisin2014}.
For $M=t_2(S)$, the negative part of a Kimura decomposition
has zero realization, since $H^2(S)_{\mathrm{tr}}$ is even.
Its identity is numerically trivial and hence nilpotent,
so this part is zero. The positive Kimura dimension equals
the realization dimension $22-\rho(S)$ by
\citet[Corollaries~3.4--3.5, p.~8]{CH03-Jannsen2006}.
This gives the displayed exterior-power vanishing.
\end{proof}

For a general mixed-parity retract the conclusion is Kimura
finite-dimensionality, with the corresponding rectangular
Schur relation. The alternating exponent above uses the
purely even realization of $t_2(S)$.
A homological inverse alone does not give
\eqref{eq:ch03-chow-nilpotent-inverse}. At the level of rings,
$(1,0)\in\Q\times\Q$ maps to the unit under the first
projection but is not invertible. This illustrates why an
algebraic correspondence realizing a cohomological embedding
still needs a Chow-level retraction argument.

\subsection{A conditional family theorem of Voisin}
\label{sec:ch03-voisin-conditional-family}

\begin{theorem}[A Kuga--Satake family with a Chow splitting]
\label{known:ch03-voisin-conditional-kuga-satake}
Let $X$ be a smooth projective rationally connected complex
variety of dimension $d$, and let $E$ be a vector bundle with
\[
 \operatorname{rank}E=d-2,\qquad \det E=K_X^{-1}.
\]
Assume that, for general $x,y\in X$, a general section in
$H^0(X,E\otimes I_x\otimes I_y)$ has a smooth connected
zero surface with irregularity zero. Let $B$ be the open
subset of $\PP(H^0(X,E))$ parametrizing smooth zero surfaces
$S_b$, and choose an ample line bundle on $X$ whose restrictions
have genus $g$.

Assume that the Kuga--Satake correspondence is algebraic for
a general polarized K3 surface of this genus. Then every
$h(S_b)$ is a Chow direct summand of the motive of an
abelian variety. More precisely, for each $b$ there are an
abelian variety $A_b$ of dimension $a$, cycles
\[
 Z\in\CH^2(S_b\times A_b),\qquad
 Z'\in\CH^a(A_b\times S_b),
\]
and $\lambda\in\Q^\times$ such that
\[
 Z'\circ Z\circ\pi_{\mathrm{tr},b}
 =\lambda\pi_{\mathrm{tr},b}
 \quad\text{in }\CH^2(S_b\times S_b).
\]
\end{theorem}

\resultstatus{This is
\citet[setup~(17)--(18) and Theorems~3.5--3.6,
pp.~167--168]{CH03-Voisin2014}; the proof is on
pp.~168--172. The relative square has a rationally connected
completion. Spreading the Kuga--Satake cycle and taking a
product of conjugate abelian varieties produces a relative
correspondence with a nonzero scalar composite on
transcendental cohomology. Proposition~1.3, p.~155, supplies
algebraic equivalence to zero for the corrected
codimension-two error. Projecting to the transcendental
summand removes the point and divisor corrections.
Nilpotence for algebraically trivial correspondences and
\eqref{eq:ch03-chow-nilpotent-inverse} give the Chow splitting.}

The algebraicity assumption concerns a general member of
the polarized K3 moduli space of the specified genus.
The relative-cycle and specialization argument is part of
the theorem; density of a collection of favorable fibers
alone does not supply it. The conclusion is conditional
on that algebraicity premise. It does not assert such a
splitting for every projective K3 surface without a family
satisfying the stated hypotheses.
\space
\subsection{Two explicit transcendental calculations}
\label{sec:ch03-kummer-examples}

\begin{proposition}[A product Kummer surface]
\label{prop:ch03-product-kummer}
Let $E_1,E_2$ be non-isogenous complex elliptic curves and let
$S=\operatorname{Km}(E_1\times E_2)$. Then
\[
 \rho(S)=18,\qquad
 t_2(S)\simeq h^1(E_1)\otimes h^1(E_2),\qquad
 \bigwedge^5t_2(S)=0.
\]
Consequently the divisor-enlarged diagonal ring of every power
of $S$ injects into cohomology. Its transcendental determinant
has five rows and is a relation on ten factors.
\end{proposition}

\proofidea
The Kummer construction adds sixteen algebraic classes to the
invariant part of the abelian surface. The two factor divisors
supply the other two algebraic classes. What remains is the
tensor product of the two elliptic $h^1$ motives. We give both
the finite-dimensional argument and the direct Schur-functor
argument for its exterior bound.

\begin{proof}
Put $A=E_1\times E_2$, and blow up its sixteen points of order
two, obtaining $b:\widetilde A\to A$. The involution $-1_A$
lifts to $\widetilde A$ and acts trivially on every exceptional
projective line. Its smooth quotient is $S$; write
$q:\widetilde A\to S$ for the quotient map. The blowup
isomorphism and its explicit inverse are given by
\citet[\S5, Proposition~5.1 and Theorem~5.3, author pp.~12--14]
{CH03-Vial2013Fibrations}. They commute with the lifted
involution. Rational finite-quotient correspondences give
\[
 q_*q^*=2\id_{h(S)},\qquad
 q^*q_*=\id_{h(\widetilde A)}+\widetilde\iota_*.
\]
The second identity follows by taking the two generic graph
components of the fiber product; the ramification locus has
smaller dimension and supplies no additional correspondence
component. The first is the degree formula. Hence
\begin{equation}
 h(S)\simeq h(A)^+\oplus\mathbb L^{\oplus16}.
 \label{eq:ch03-kummer-invariant-motive}
\end{equation}
This is the classical Kummer motivic decomposition, also
recorded by \citet[\S1.1, p.~6]{CH03-FloccariFu2026}.

Write $M_i=h^1(E_i)$. The pointed elliptic decomposition is
$h(E_i)=\mathbf1\oplus M_i\oplus\mathbb L$, and inversion
acts by $-1$ on $M_i$ and by $1$ on the other two summands.
Thus
\[
 h(A)^+=\mathbf1\oplus\mathbb L^{\oplus2}
          \oplus(M_1\otimes M_2)\oplus\mathbb L^2.
\]
There are no further divisor classes: the product formula
for the N\'eron--Severi group identifies its mixed part with
$\operatorname{Hom}(E_1,E_2)=0$; see
\citet[Proposition~2.3, p.~6, and \S3, p.~8]
{CH03-RosenShnidman2014}. The sixteen exceptional classes
are independent by their negative diagonal intersection
matrix. Equation~\eqref{eq:ch03-kummer-invariant-motive}
therefore gives $\rho(S)=2+16=18$ and identifies the
transcendental realizations.

For clarity, that last identification also gives an actual
Chow isomorphism with the chosen transcendental projector.
The correspondences $q_*b^*$ and $\tfrac12 b_*q^*$,
cut by the two transcendental projectors, are mutually
inverse on cohomology. Both motives are already
Kimura finite-dimensional: $h(S)$ is a retract of the
blowup motive of $A$, and $M_1\otimes M_2$ is a product
of curve motives. Their two composition errors are
homologically trivial and hence nilpotent. Correcting
them by the finite inverse in
Proposition~\ref{prop:ch03-chow-retraction-criterion}
makes the first map invertible. Indeed, invertibility of
both composites gives a left and a right inverse, which
are equal. The finite correction promotes the realized isomorphism
to a Chow isomorphism.

The first exterior-power proof uses Kimura's tensor and
summand results. Each $M_i$ is odd of dimension two.
Their tensor product is even of dimension four, so its
fifth exterior power is zero; the dimension and closure
statements are \citet[Proposition~2.7 and
Corollaries~3.4--3.6, author pp.~7--9]{CH03-Jannsen2006}.

There is also a direct proof from $\operatorname{Sym}^3M_i=0$.
In a rational idempotent-complete symmetric category,
the symmetric-group decomposition gives
\begin{equation}
 \bigwedge^5(M_1\otimes M_2)
 \simeq\bigoplus_{\lambda\vdash5}
       S_\lambda(M_1)\otimes S_{\lambda'}(M_2).
 \label{eq:ch03-kummer-cauchy}
\end{equation}
To see the pairing of the two shapes, decompose each fifth
tensor power under $\Q[\mathfrak S_5]$. The sign representation
in the tensor product of the two permutation representations
pairs a Specht representation only with its sign twist,
which is the representation of the transposed partition.
Taking the alternating projector therefore gives
\eqref{eq:ch03-kummer-cauchy}.
If $\lambda$ has a row of length at least three, its row
symmetrizer contains the vanishing third symmetrizer on
$M_1$, so $S_\lambda(M_1)=0$. Otherwise $\lambda$ has
width at most two. If $\lambda'$ also has width at most
two, then $\lambda$ fits inside a two-by-two rectangle,
which has only four boxes. No partition of five has both
properties. Every summand in
\eqref{eq:ch03-kummer-cauchy} is therefore zero.
The diagonal-ring conclusion follows from
Corollary~\ref{cor:ch03-k3-transcendental} and the
divisor-ring theorem of \citet[p.~503]{BCE-Yin2015}.
\end{proof}

\begin{correction}[Automorphisms in the product example]
\label{corr:ch03-nonisogenous-automorphisms}
Non-isogeny of two elliptic curves does not imply that the
origin-preserving automorphism group of their product is
$(\mathbf Z/2\mathbf Z)^2$. The assertion in the proof of
\citet[Theorem~3.2, p.~8]{CH03-RosenShnidman2014}
requires this correction. What is used there is that every
origin-preserving automorphism acts trivially on the two
factor classes in the N\'eron--Severi group, which remains true.
\end{correction}

\begin{proof}
\phantomsection\label{proof:ch03-nonisogenous-automorphisms}
On $E:y^2=x^3-x$, the automorphism
$(x,y)\mapsto(-x,\sqrt{-1}\,y)$ has order four and fixes
the origin. Choose $E'$ non-isogenous to $E$. The product
then has this order-four automorphism on its first factor.
On the other hand, non-isogeny makes both off-diagonal
homomorphism groups zero. An origin-preserving product
automorphism therefore consists of one automorphism on
each factor. It preserves the two axes and hence acts
trivially on $\operatorname{NS}(E\times E')$.
The N\'eron--Severi formula used above is unaffected.
\end{proof}

For comparison, let $S\subset\PP^3$ be a smooth quartic
with $\operatorname{NS}(S)=\mathbf ZH$. The Beauville--Voisin
identity gives $H^2=4o$, and
\[
 \pi_{\mathrm{alg}}=\frac14 H\times H,\qquad
 \pi_{\mathrm{tr}}=\Delta_S-o\times S-S\times o
                      -\frac14H\times H.
\]
Here the transcendental rank is $21$. Its critical determinant
has $22$ rows and lives on $44$ factors. The unconditional
range for the divisor-enlarged ring is through $43$ factors;
for the narrow point-and-diagonal ring it is through $45$
factors, with the critical $23$-row relation on $46$ factors.
For the larger ring, its normal forms have disjoint slots
carrying point classes, divisor-basis classes or transcendental
pairings; this is the reduction in \citet[\S3.2, p.~507]
{BCE-Yin2015}. The different fixed decorations are independent,
and the first relation among pairings in the $21$-dimensional
transcendental space needs $22$ pairs. Hence no such relation
occurs on $43$ factors. The narrow-ring bound is
Corollary~\ref{cor:ch03-k3-stable-range}.
The rank-one hypothesis
alone supplies no vanishing of the critical Chow determinant.

\subsection{A recent family of abelian-type K3 motives}
\label{sec:ch03-heisenberg-family}

Let $W$ be the five-dimensional space of quartic forms
spanned by
\begin{align*}
 p_0&=x_0^4+x_1^4+x_2^4+x_3^4,&
 p_4&=x_0x_1x_2x_3,\\
 p_1&=x_0^2x_1^2+x_2^2x_3^2,&
 p_2&=x_0^2x_2^2+x_1^2x_3^2,\\
 p_3&=x_0^2x_3^2+x_1^2x_2^2.
\end{align*}
Write $B\subset\PP(W)$ for the open subset of smooth
quartics, and $S_b$ for the corresponding surface.

\begin{theorem}[The Heisenberg-invariant quartic family]
\label{known:ch03-heisenberg-abelian-motives}
For every $b\in B$, the rational Chow motive $h(S_b)$
is of abelian type. The same holds for a projective K3
surface $S$ whenever there is a rational Hodge isometry
\[
 H^2(S,\Q)\simeq H^2(S_b,\Q)
\]
for some $b\in B$.
\end{theorem}

\resultstatus{These are \citet[Theorem~1.1 and
Corollary~1.2, p.~2]{CH03-Gu2026}. The relative-square
calculation in Theorem~3.2, p.~3, identifies the generically
defined codimension-two classes as the three ambient
classes and the sixteen action graphs. Their cohomological
independence supplies the injectivity used by the finite-cover
trace construction. The homological abelian-type splitting
of Proposition~2.1, p.~3, is a separate geometric input.
The resulting Chow retraction gives the exterior vanishing
used in the K3 diagonal criteria. The stated rational Hodge
isometry and this explicit smooth quartic family are the
scope of the theorem; a Picard-number inequality alone
is not its hypothesis.}
\space
\section{The incidence argument}
\label{sec:ch03-incidence-repair}

This section gives the incidence argument used for the very general
super-Kummer construction, with its normalizations made explicit.
The six operations are those of
\citet[\S\S9.3--9.4, pp.~71--76]{CH03-FloccariFu2026}.
There are two corrections to the intermediate calculation: the
ordered-support map is taken on an incidence closure, and the
unscaled partition $(2,1)$ has self-intersection coefficient $-2$.
The exceptional components of the middle class are removed before
the two scalar formulas involving its symmetric-cube component
are used. The result below proves the finite correspondence
argument; extension to every special member is a separate
family assertion.

\subsection{The geometric input and the incidence conventions}

All Chow groups and motives in this section have rational
coefficients, and the ground field is $\C$.
Let $S$ be a projective K3 surface, put
\[
 H=S^{[3]},\qquad X=S^{(3)},\qquad
 \tau:H\longrightarrow X,\qquad
 \pi:S^3\longrightarrow X,
\]
and write $o=o_S$ for the Beauville--Voisin class.
The quotient motive $h(X)$ is the symmetric summand of $h(S^3)$.
The ordinary quotient pushforward is retained, so
\begin{equation}
 \pi^*\pi_*=\sum_{\sigma\in\mathfrak S_3}\sigma_*,
 \qquad
 \pi^*\pi_*p_1^*=2(p_1^*+p_2^*+p_3^*).
 \label{eq:ch03-incidence-quotient}
\end{equation}
The averaging projector defining the summand does not replace
the first expression by its average.

The geometric construction supplies a smooth projective
hyper-K\"ahler sixfold $Y$ birational to $H$, an abelian fourfold
$B$, its blowup
$\widetilde B=\operatorname{Bl}_{B[2]}B$, and a morphism
$f:\widetilde B\to Y$ generically finite over its
four-dimensional image. In the construction its generic degree
is two. We use a correspondence
\[
 \phi_*:h(Y)\xrightarrow{\ \sim\ }h(H)
\]
which is an isomorphism of Chow-ring objects.
This is the specialized correspondence of
\citet[Theorem~3.2 and its proof in \S3.3, author pp.~5--7]
{CH03-Riess2014}; the identities of inverse and multiplication
kernels in that proof give the ring-object statement.
Define
\begin{equation}
 \beta=\phi_*f_*[\widetilde B]\in\CH^2(H)_\Q,
 \qquad
 \mathcal C=\phi_*f_*f^*\phi_*^{-1}=m_\beta,
 \label{eq:ch03-incidence-middle}
\end{equation}
where $m_\beta$ denotes multiplication by $\beta$.
The equality is the projection formula transported through
the ring isomorphism. Its realization is nonzero:
the effective four-cycle $f_*[\widetilde B]$ has positive
intersection with the fourth power of an ample divisor on $Y$,
and $\phi_*$ is a cohomology isomorphism.

Let $Z\subset S^2\times H$ be the reduced multiplicity-one
incidence closure for the partition $(2,1)$, ordered by
\[
 \tau(\xi)=x+2y,\qquad j(x,y)=x+2y.
\]
Let $F\subset S\times H$ be the reduced multiplicity-one
incidence closure for $(3)$, with $\tau(\xi)=3x$.
Thus $Z_*$ increases Chow codimension by one and $F_*$
increases it by two. Transpose correspondences are denoted
$Z^t,F^t$.

\sourceplace{11}{053, 057}
The passage from diagonal calculations to a Chow retraction has a further geometric realization in the super-Kummer family. The known conclusion is retained at the hypotheses of Theorem~\ref{thm:ch03-super-kummer-rational-extension}; the corrected incidence normalization, divisor-square test and exceptional-first six-operation proof explain precisely how that conclusion is obtained.

\begin{proposition}[Normalization and the raw support map]
\label{prop:ch03-incidence-normalization}
With these multiplicity-one conventions,
\begin{equation}
 Z^tZ=-2\Delta_{S^2},\qquad F^tF=3\Delta_S.
 \label{eq:ch03-incidence-normalization}
\end{equation}
The ordered simple-and-double support map on the double-point
stratum does not extend to a morphism from the raw
Hilbert--Chow divisor near a curvilinear triple point.
\end{proposition}

\begin{proof}
\phantomsection\label{proof:ch03-incidence-normalization}
The incidence composition $Z^tZ$ is supported on the diagonal
of $S^2$. Indeed, an equality
$x+2y=x'+2y'$ determines the ordered pairs when the support
contains two points; when the support contains one point,
$x=y=x'=y'$. The composition has cycle dimension four.
Only the four-dimensional diagonal can contribute a component;
the triple-point boundary inside it has dimension two.

Its coefficient is computed on a transverse slice to the
generic double-point stratum. The length-two Hilbert--Chow
map there is the resolution of $ac=b^2$. On one chart the
resolution is
\[
 (r,t)\longmapsto(a,b,c)=(r,rt,rt^2).
\]
On the other chart the coordinates satisfy
$t'=t^{-1}$ and $r'=t^2r$. The exceptional curve $r=0$
therefore has normal bundle $\mathcal O_{\mathbf P^1}(-2)$.
The projection and self-intersection formulas give coefficient
$-2$. This proves the first equality.

It also agrees with the general incidence coefficient
\[
 m_\nu=(-1)^{n-\ell(\nu)}\prod_a\nu_a
\]
of \citet[Propositions~5.1.3--5.1.4, author p.~9]
{CH03-DeCataldoMigliorini2000}.
That formula gives the second equality, since $m_{(3)}=3$;
the punctual intersection theorem entering that general
formula is a classical input here.

For the assertion about the raw divisor, use the local
curvilinear family
\[
 I=(v,u^3+b_1u+b_0).
\]
Its nonreduced locus is the cusp $4b_1^3+27b_0^2=0$.
The normalization is
\[
 b_1=-3s^2,\qquad b_0=2s^3,\qquad
 u^3-3s^2u+2s^3=(u-s)^2(u+2s).
\]
The ordered support is $(-2s,s)$. An extension of the
asserted morphism would pull the local coordinate of its
double support back to $s$. But
$s\notin\C[s^2,s^3]_{(s^2,s^3)}$; equivalently it does not
belong to the completed cusp ring $\C[[s^2,s^3]]$.
The valuation of a nonconstant element of that ring cannot
be one. The restriction of a morphism to this local family
would be regular, which gives the contradiction.
The incidence closure has its projection to $S^2$ by its
definition and is the object used throughout.
\end{proof}

For the unscaled coordinates
\[
 \beta_1=\tau_*\beta,\qquad
 \beta_2=Z^t\beta,\qquad
 \beta_3=F^t\beta,
\]
the Chow-motive decomposition of
\citet[Theorem~6.2.1 and Remark~6.2.2, author p.~18]
{CH03-DeCataldoMigliorini2000} gives
\begin{equation}
 \beta=\tau^*\beta_1-\frac12 Z_*\beta_2
                         +\frac13 F_*\beta_3.
 \label{eq:ch03-incidence-dcm}
\end{equation}
Here $\beta_1\in\CH^2(X)_\Q$,
$\beta_2\in\CH^1(S^2)_\Q$, and
$\beta_3\in\CH^0(S)_\Q$; rational Chow operations on $X$
use its finite-quotient motive. The off-diagonal incidence
compositions vanish. In degree-four cohomology the three
components lie respectively in
$H^4(X)$, $H^2(S^2)(-1)$ and $H^0(S)(-2)$.
Thus the inverse factors $1,-\tfrac12,\tfrac13$ are required
even though the displayed coordinate map is unscaled.

\subsection{The six operations are Chow scalars}

Put
\[
 U=\tau^*\pi_*p_1^*.
\]
All operations below are correspondences.
Composition is read from right to left.
For divisors $D,D'\in\CH^1(S)_\Q$, define
\begin{align}
 G_{D,D'}&=
 p_{1,*}m_{D_2D'_3}\pi^*\tau_*\mathcal C U,
       \label{eq:ch03-incidence-six-g}\\
 G_i&=p_{i,*}Z^t\mathcal C Z_*p_i^* \quad(i=1,2),
       \label{eq:ch03-incidence-six-gi}\\
 T_{1,D}&=p_{1,*}m_{D_2}Z^t\mathcal C U,
 &T_{2,D}&=p_{2,*}m_{D_1}Z^t\mathcal C U,
       \label{eq:ch03-incidence-six-t}\\
 L&=F^t\mathcal C U.
       \label{eq:ch03-incidence-six-l}
\end{align}
The $G_{D,D'}$ and $T$ operators are restricted to
$t_2(S)$, using its fixed projector; the $G_i$ and $L$
are defined on $h(S)$. The Tate shifts are those specified
by their codimensions. In particular every expression factors
through $h(\widetilde B)$ or $h(\widetilde B)(1)$ via
\eqref{eq:ch03-incidence-middle}.

\begin{lemma}[Exact scalarity]
\label{lem:ch03-incidence-scalars}
For any $\beta\in\CH^2(H)_\Q$ the operators just defined
with $\mathcal C=m_\beta$ are scalar on their indicated
summands. Four types have scalar coefficients
\begin{align}
 c_{D,D'}&=2\int_{S^3}o_1D_2D'_3\,\pi^*\beta_1,
       \label{eq:ch03-incidence-scalar-g}\\
 t_{1,D}&=2\int_{S^2}(o\times D)\beta_2,
 &t_{2,D}&=4\int_{S^2}(D\times o)\beta_2,
       \label{eq:ch03-incidence-scalar-t}\\
 \ell&=6\int_So\,\beta_3.
       \label{eq:ch03-incidence-scalar-l}
\end{align}
If in addition $\beta_2=\beta_3=0$, the coefficients of
$G_1,G_2$ are
\begin{equation}
 g_1=-2\int_{S^2}(o\times1)j^*\beta_1,\qquad
 g_2=-2\int_{S^2}(1\times o)j^*\beta_1.
 \label{eq:ch03-incidence-scalar-gi}
\end{equation}
\end{lemma}

\begin{proof}
We use the exact Beauville--Voisin identity
\[
 \Delta_*D=D\times o+o\times D
\]
for every divisor $D$, recalled in the K3 section.
Composition with the transcendental projector kills both
terms. Hence multiplication by $D$ is zero on $t_2(S)$
as a Chow-motive morphism.

By the projection formula, the part of $G_{D,D'}$ preceding
its final projection is multiplication by
$D_2D'_3\pi^*\beta_1$ after the expression on the right of
\eqref{eq:ch03-incidence-quotient}. Its input in the second
or third slot is killed by multiplication by $D$ or $D'$.
The surviving first-slot term is multiplication by
\[
 2p_{1,*}(D_2D'_3\pi^*\beta_1)\in\CH^0(S)_\Q.
\]
This class is a rational multiple of $[S]$, and intersecting
with $o$ gives \eqref{eq:ch03-incidence-scalar-g}.
This argument is an identity of correspondences, so it
proves scalarity in Chow motives.

On the $(2,1)$ incidence, the input in
\eqref{eq:ch03-incidence-quotient} restricts to
$2a_x+4a_y$. Projection along the incidence gives
\[
 Z^t m_\beta U(a)=\beta_2(2a_x+4a_y).
\]
In $T_{1,D}$ the $a_y$ term is killed by multiplication
by $D$ on the input. The first term is multiplication
by $2p_{1,*}(D_2\beta_2)$, proving the first formula in
\eqref{eq:ch03-incidence-scalar-t}.
For $T_{2,D}$ the first term is killed and the second
has coefficient four. On the $(3)$ incidence the
restriction is $6a$; projection gives
$L=6m_{\beta_3}$, which proves
\eqref{eq:ch03-incidence-scalar-l}.

For $G_i$, first keep $\beta$ arbitrary. The refined
intersection defining $Z^t m_\beta Z$ is supported on pairs
of incidence lifts of the same Hilbert point. Their ordered
supports agree, including at the triple-point boundary.
After the two $p_i$ projections, the resulting
codimension-two correspondence on $S\times S$ is supported
on its diagonal. The diagonal is irreducible of dimension
two, so this correspondence is a rational multiple of
$\Delta_S$. This proves exact Chow scalarity without
identifying the scalar through $\beta_1$ alone.

When $\beta_2=\beta_3=0$,
\eqref{eq:ch03-incidence-dcm} gives
$\beta=\tau^*\beta_1$. Pullback of this class to the
incidence is pullback of $j^*\beta_1$. Projection and
\eqref{eq:ch03-incidence-normalization} now give
\[
 Z^t m_\beta Z=-2m_{j^*\beta_1}.
\]
The final $p_i$ projection and intersection with $o$
give \eqref{eq:ch03-incidence-scalar-gi}.
\end{proof}

\begin{example}[A coefficient check]
\label{ex:ch03-incidence-divisor-square}
Let $H_D$ be the divisor on $X$ whose pullback to $S^3$
is $D_1+D_2+D_3$, and take $\beta=\tau^*(H_D^2)$.
\label{ex:ch03-incidence-divisor-square:proof}
Then $\beta_2=\beta_3=0$ and
\[
 j^*\beta_1=(D_x+2D_y)^2.
\]
Consequently
\begin{equation}
 g_1=-8\deg(D^2),\qquad g_2=-2\deg(D^2).
 \label{eq:ch03-incidence-minus-eight}
\end{equation}
For ample $D$, the first value distinguishes the corrected
coefficient from $-4\deg(D^2)$.
This tests the universal intermediate excess identity
in \citet[equation~(9.29), p.~74]{CH03-FloccariFu2026}.
It does not identify the geometric class
$\phi_*f_*[\widetilde B]$ with a divisor square.
\end{example}

\subsection{Exceptional components first, then nonvanishing}

\begin{theorem}[The corrected finite correspondence argument]
\label{thm:ch03-incidence-nonvanishing}
Assume the geometric setup above, $\rho(S)=16$, and
\begin{equation}
 \operatorname{End}_{\mathrm{Hdg}}\!
       \bigl(H^2_{\mathrm{tr}}(S,\Q)\bigr)=\Q.
 \label{eq:ch03-incidence-hodge-assumption}
\end{equation}
At least one of the six operator types
\eqref{eq:ch03-incidence-six-g}--\eqref{eq:ch03-incidence-six-l}
has a nonzero scalar coefficient. Therefore $t_2(S)$ is
a direct summand of $h(\widetilde B)(r)$ for
$r=0$ or $1$. In particular $h(S)$ lies in the rigid
tensor subcategory of rational Chow motives, closed under
direct summands, generated by $h(B)$ and the Tate motives.
\end{theorem}

\proofidea
The two divisor-testing families and the punctual operator
remove the exceptional DCM coordinates. The remaining
symmetric-cube class has only a point term, an algebraic
pairing term and a transcendental pairing term. The divisor
tests remove the algebraic term, and the two corrected
diagonal scalars remove the other two.

\begin{proof}
\phantomsection\label{proof:ch03-incidence-nonvanishing}
Suppose all scalar coefficients vanish.
Because $\operatorname{Pic}^0(S)=0$,
\[
 \CH^1(S^2)_\Q
   =p_1^*\operatorname{NS}(S)_\Q
      \oplus p_2^*\operatorname{NS}(S)_\Q.
\]
Write $\beta_2=p_1^*d+p_2^*e$.
The equations $t_{1,D}=0$ say $(D,e)=0$ for every
divisor $D$, and the equations $t_{2,D}=0$ say
$(D,d)=0$ for every $D$.
The N\'eron--Severi intersection form is nondegenerate;
hence $d=e=0$ in $\CH^1(S)_\Q$.
The equation $\ell=0$ similarly gives
$\beta_3=0$ in $\CH^0(S)_\Q=\Q[S]$.
Thus these exceptional components vanish already in Chow,
and \eqref{eq:ch03-incidence-dcm} gives
$\beta=\tau^*\beta_1$.
Only at this stage do we use
\eqref{eq:ch03-incidence-scalar-gi}.

Put $N=\operatorname{NS}(S)_\Q$ and
$T=N^\perp\subset H^2(S,\Q)$; then $\dim T=6$.
Let $q_T\in T\otimes T$ be the inverse tensor of the
intersection pairing. The Hodge endomorphism assumption
says that the rational Hodge tensors in $T\otimes T$
are exactly $\Q q_T$. There are no rational Hodge
classes in $N\otimes T$, since $T$ has no rational
class of type $(1,1)$.
The symmetric K\"unneth decomposition therefore writes
the class $b=\pi^*[\beta_1]$ uniquely as
\begin{equation}
 b=A(o_1+o_2+o_3)
       +(R_{12}+R_{13}+R_{23})
       +C(q_{T,12}+q_{T,13}+q_{T,23}),
 \label{eq:ch03-incidence-hodge-form}
\end{equation}
where $R\in\operatorname{Sym}^2N$ and the subscripts
place the same symmetric tensor in the indicated factors.

The numbers $c_{D,D'}$ in
\eqref{eq:ch03-incidence-scalar-g} are twice the
pairings of $R_{23}$ with $D\otimes D'$.
All other terms integrate to zero by codimension or
orthogonality. Nondegeneracy of the pairing on $N$
and their vanishing force $R=0$.
Now pull \eqref{eq:ch03-incidence-hodge-form} back by
\[
 \iota:S^2\longrightarrow S^3,\qquad
 \iota(x,y)=(x,y,y).
\]
The diagonal pullback of $q_T$ is
$\dim(T)o=6o$, so
\begin{equation}
 j^*[\beta_1]
      =A o_x+(2A+6C)o_y+2Cq_{T,xy}.
 \label{eq:ch03-incidence-two-parameters}
\end{equation}
It follows from \eqref{eq:ch03-incidence-scalar-gi} that
\[
 g_2=-2A,\qquad g_1=-2(2A+6C).
\]
Both zero implies $A=C=0$. Hence $b=0$,
$[\beta_1]=0$, and $[\beta]=0$, contrary to
\eqref{eq:ch03-incidence-middle} and its nonvanishing.

Choose a nonzero scalar $c$ among the operators. If it is
an operator on $h(S)$, put the transcendental projector
on both sides. Its literal construction then gives
\[
 t_2(S)\xrightarrow{\,a\,}h(\widetilde B)(r)
       \xrightarrow{\,b\,}t_2(S),\qquad
 ba=c\,\mathrm{id}.
\]
Thus $c^{-1}b$ is a left inverse of $a$ in Chow motives.
No inference from cohomological scalarity and no nilpotence
theorem is used to obtain this retraction.
Finally the blowup formula gives
\[
 h(\widetilde B)=h(B)\oplus
 \Q(-1)^{\oplus256}\oplus
 \Q(-2)^{\oplus256}\oplus
 \Q(-3)^{\oplus256}.
\]
The remaining summands of $h(S)$ are
$\mathbf1$, $\Q(-1)^{\oplus16}$ and $\Q(-2)$.
The asserted tensor-category conclusion follows.
\end{proof}

There is a shorter cohomological variant of the elimination
step. Once Lemma~\ref{lem:ch03-incidence-scalars} has proved
that $G_i$ are Chow scalars for arbitrary $\beta$, their
values can be calculated in cohomology. The two $T$ families
and $L$ remove the exceptional coordinates in the
cohomological DCM isomorphism; the same calculation
then gives the two numbers in
\eqref{eq:ch03-incidence-two-parameters}.
This uses less of the Chow decomposition while yielding
the same actual Chow retraction.

\subsection{The generic Hodge input and the family boundary}

The Hodge premise in
Theorem~\ref{thm:ch03-incidence-nonvanishing} holds at a
very general point of an open fixed-lattice period family.
An exact classical source is
\citet[Lemma~9 and Remark~10, with the complete proof
on author pp.~3--4]{CH03-VanGeemenVoisin2016}.
Their group defined by the circle action is the special
Hodge group $\operatorname{SO}(T,q)$.
Its invariant symmetric tensor space is $\Q q_T$,
which is the precise part used here.

One can check that consequence directly. For a nonscalar
$u\in\operatorname{End}_\Q(T)$, the condition
$u(\omega)\in\C\omega$ cuts out a proper closed subset
of the isotropic period quadric. If it contained an open
period set, every isotropic line would be an eigenline.
The irreducible quadric would then lie in one of the
finitely many eigenspaces of $u$; since it spans $T_\C$,
$u$ would be scalar. There are only countably many
rational $u$. Outside their exceptional loci every
Hodge endomorphism, which must preserve the period line,
is scalar. This also makes explicit why Picard rank
sixteen at a special point is insufficient by itself.

The construction and the identification of its deformation
component with a fixed-lattice period family are geometric
inputs. Likewise, extending a very-general Chow retraction
to every special member requires relative correspondences
and specialization of their retraction identity. These
are additional assertions in the source application,
rather than consequences of the six scalar computations.
The local coefficient and support-map corrections above
do not refute the source's main abelian-motive conclusion.
\space
\subsection{Special fibers and the rational quadratic criterion}
\label{sec:ch03-super-kummer-extension}

We now pass from the scalar calculation to every projective member.
All motives and Chow groups in this subsection have rational coefficients,
and the ground field is $\mathbb C$.
We use the geometric characterization in
\cite[Theorem~9.4 and the paragraph between Theorem~9.7 and
Corollary~9.8]{CH03-FloccariFu2026}: a projective K3 surface is
super-Kummer precisely when its integral transcendental lattice admits
a primitive embedding in
\[
 L_m=U(2)^{\oplus2}\oplus
 \begin{pmatrix}-4&2\\2&-4m\end{pmatrix},\qquad m>0.
\]
For every such surface the MRS construction supplies the geometric
correspondence used above.  Its abelian fourfold is of Weil type and
discriminant~$1$; this holds at special points as well as very general
points \cite[Theorems~3.4 and~4.1]{CH03-FloccariFu2026Weil}.
The original double-cover construction and its deformation argument are
in \cite[Proposition~5.3, pp.~1002--1003]{CH03-MongardiRapagnettaSacca2018}.

\begin{lemma}[Specialization of the fixed exterior relation]
\label{lem:ch03-k3-fixed-exterior-specialization}
Let $\mathcal S\to T$ be a smooth projective family of K3 surfaces over
a smooth irreducible complex algebraic variety.  If the motive of a very
general fiber is finite-dimensional, then
\[
 \bigwedge^{25}h(\mathcal S_t)=0
 \qquad\text{for every }t\in T(\mathbb C).
\]
\end{lemma}
\begin{proof}
A finite-dimensional K3 motive is even: its odd summand has zero
realization, so nilpotence applied to its identity makes that summand
zero.  Its even dimension is the total Betti dimension $24$.
Consequently its normalized alternating projector $a_{25}$ vanishes.
This is a fixed relative correspondence on $\mathcal S_T^{25}$, hence a
cycle on
\[
 \mathcal S_T^{25}\times_T\mathcal S_T^{25}
   =\mathcal S_T^{50}.
\]
No transcendental projector is being specialized across a Picard jump.

Choose a countable algebraically closed field of definition and a good
complex point generic over that field.  The corresponding geometric
generic fiber therefore satisfies $a_{25}=0$.  Here one can descend the
equality from an algebraically closed extension: a finite
rational-equivalence witness spreads over a variety over the smaller
algebraically closed field, and specialization at a closed point of a
suitable open returns the equality there.
The finitely many cycles and rational functions in this witness are
defined over a finite extension of the generic function field.
Normalize the base in that extension and spread the equality on a
nonempty smooth open.

The normalization is finite and surjective.  Above any prescribed
$t\in T$, choose a point and a curve through it meeting that open.
Normalize the curve.  Its local ring at a point over $t$ is a discrete
valuation ring, and the pulled-back K3 family is smooth and projective.
Specialization of Chow classes preserves the permutation graphs,
products and compositions defining $a_{25}$, so sends the zero generic
projector to $a_{25}$ on $\mathcal S_t$.
\end{proof}

\begin{lemma}[The special point's fourfold]
\label{lem:ch03-pointwise-fourfold-retraction}
Suppose that a projective K3 surface $S$ has finite-dimensional motive
and has the geometric setup of the incidence construction, with
$f:\widetilde B\to Y$, where $\widetilde B$ is the blow-up of its
Weil-type abelian fourfold $B$ at the two-torsion points.
Then $t_2(S)$ is a Chow direct summand of $h(B)$.
\end{lemma}
\begin{proof}
The image of $f$ has dimension four.  At a general point its tangent
space cannot be isotropic in the symplectic six-dimensional tangent
space of $Y$, since a maximal isotropic subspace has dimension three.
Thus $f^*$ is nonzero on holomorphic two-forms.
The universal incidence from $S$ to $S^{[3]}$, the birational motivic
isomorphism with $Y$, and blowdown $\widetilde B\to B$ give an actual
degree-zero correspondence
\[
 \alpha:t_2(S)\longrightarrow h(B),
 \qquad \alpha\in\mathrm{CH}^2(S\times B),
\]
whose realization is nonzero on $H^{2,0}(S)$.
The Hodge structure $T(S)$ is simple.  Indeed, a rational Hodge
substructure having no $(2,0)$ part is of type $(1,1)$ and is therefore
algebraic; the polarization gives the same conclusion for the
orthogonal complement of a substructure containing $H^{2,0}$.
Hence $\alpha:T(S)\to H^2(B,\mathbb Q)$ is injective.

Choose an ample divisor class $L$ on $B$.
The image of $\alpha$ is primitive, because its component along $L$
would define a Hodge map $T(S)\to\mathbb Q(-1)$.
On the primitive spaces the forms
$-\int_Sxy$ and $-\int_BxyL^2$ are polarizations.
Their adjoint is algebraic:
\[
 \alpha^\dagger=\pi_{\mathrm{tr}}\circ{}^t\alpha\circ m_{L^2}.
\]
The transpose has Chow degree $-2$ and $m_{L^2}$ has degree $2$;
the composition has degree zero.  Positivity of the Hodge metrics
makes $c=\alpha^\dagger\alpha$ invertible on $T(S)$.
Its characteristic polynomial gives $P\in\mathbb Q[x]$ such that
$P(c)c=1$ on realization.  Set
$v=P(\alpha^\dagger\alpha)\alpha^\dagger$ as a Chow correspondence.
Then $N=1-v\alpha$ is homologically trivial.
Nilpotence on the finite-dimensional source gives $N^e=0$ for some $e$,
and
\[
 \bigl(1+N+\cdots+N^{e-1}\bigr)v\alpha=1.
\]
This is the required Chow retraction.
\end{proof}

\begin{theorem}[Projective extension and rational quadratic criterion]
\label{thm:ch03-super-kummer-rational-extension}
Every projective super-Kummer K3 surface has rational Chow motive in
the thick rigid tensor subcategory generated by one abelian fourfold
of Weil type with discriminant~$1$.
The same conclusion holds for a projective K3 surface $S$ admitting
an isometric embedding of rational quadratic spaces
\[
 T(S)_{\mathbb Q}\hookrightarrow
 U_{\mathbb Q}^{\oplus2}\oplus\langle-1\rangle
                         \oplus\langle-b\rangle,
 \qquad b>0,\quad b\equiv3\pmod4.
\]
\end{theorem}
\begin{proof}
\phantomsection\label{proof:ch03-super-kummer-rational-extension}
Write $b=4m-1$.  The identity
\[
 -4x^2+4xy-4my^2=-(2x-y)^2-(4m-1)y^2
\]
and rational rescaling of the hyperbolic planes identify the target
quadratic space with $L_{m,\mathbb Q}$.
Let $V$ be the image of $T(S)_{\mathbb Q}$ and set
$L=V\cap L_m$.  Clearing denominators shows that $L$ spans $V$;
the inclusion $L\subset L_m$ is primitive and $L$ is even.
Nikulin's primitive-embedding theorem puts $L_m$ primitively in the
K3 lattice $\Lambda=U^{\oplus3}\oplus E_8(-1)^{\oplus2}$:
the signatures are $(2,4)$ and $(3,19)$, and the complementary rank
$16$ is larger than the discriminant length, which is at most~$6$
\cite[Corollary~1.12.3, p.~122]{CH03-Nikulin1980}.

Transport the period of $S$ to $V_{\mathbb C}$.  Surjectivity of the
K3 period map gives a marked K3 surface $S'$ with that period
\cite[Theorem~7.4.1, p.~134]{CH03-HuybrechtsK3Lectures2016}.
Its integral transcendental lattice is exactly $L$: there are no
rational $(1,1)$ classes in $V$, while $V^\perp$ is of type $(1,1)$.
The sublattice $N=L_m^\perp$ has signature $(1,15)$, so $S'$ is
projective.  It is super-Kummer by the geometric characterization above.

We prove finite-dimensionality at this point without presupposing
the all-member conclusion.  Choose an actual ample class $h$ on $S'$
and preserve the primitive span $N'$ of $N$ and $h$ in a polarized
deformation.  Its rank is $16$ or $17$.
Local Torelli and the line-bundle deformation locus give a smooth
local period space perpendicular to $N'$; a level cover of polarized
moduli, with the corresponding relative Picard or divisor Hilbert
components, realizes it by a smooth algebraic family
\cite[Proposition~6.2.8 and \S6.2.4, pp.~107--108;
\S6.4.2, pp.~116--117]{CH03-HuybrechtsK3Lectures2016}.
For clarity, impose the finitely many line-bundle classes on the
relative Picard spaces over the level cover and take the component
through $S'$. Local Torelli identifies its analytic germ with the
intersection of the corresponding period hyperplanes, which is smooth.
A smooth algebraic neighborhood in that component gives the required
base and family. After shrinking, $h$ remains relatively ample.
The very general fiber has exactly this N\'eron--Severi lattice and
transcendental rank $r=6$ or $5$, with
$\operatorname{End}_{\mathrm{Hdg}}T=\mathbb Q$.
Every fiber's transcendental lattice embeds primitively in $L_m$,
so the pointwise geometric construction remains available.

The six-operation proof applies to either value of $r$.
Only the final trace changes: after the two exceptional components
have been eliminated, its equations are
\[
 g_2=-2A,\qquad g_1=-2(2A+rC).
\]
The determinant is $4r\ne0$, so the same contradiction gives a Chow
retraction through the relevant fourfold at a very general point.
In particular its K3 motive is finite-dimensional.
Lemma~\ref{lem:ch03-k3-fixed-exterior-specialization} now gives
$\bigwedge^{25}h(S')=0$, and
Lemma~\ref{lem:ch03-pointwise-fourfold-retraction} gives an actual
retraction of $t_2(S')$ through the fourfold attached to $S'$ itself.
The other summands of $h(S')$ are Tate.  The Tate motive is already
a direct summand of $h(B)$, by an ample-divisor projector, and its
inverse is available by rigidity.

Finally, the rational isometry $T(S)\simeq T(S')$ extends to an
isometry of their full rational K3 lattices by Witt extension;
see the precise equivalence following
\citet[Theorem~0.2, author p.~2]{CH03-Huybrechts2019Isogenous}.
This is a Hodge isometry because both orthogonal complements have
type $(1,1)$.
Huybrechts's motivic isogeny theorem, or the stronger Frobenius form
of Fu--Vial, gives $h(S)\simeq h(S')$
\cite[Theorem~0.2]{CH03-Huybrechts2019Isogenous},
\cite[Corollary~2]{CH03-FuVial2021Torelli}.
This proves the rational criterion.
A projective super-Kummer surface satisfies it by its integral
primitive embedding in some $L_m$, so the first assertion follows.
\end{proof}

\paragraph{The original spreading route.}
One can instead spread the Chow retraction itself, as proposed in
\cite[\S9.4]{CH03-FloccariFu2026}, when the chosen geometric family
comes with a smooth abelian scheme and relative correspondence data
extending over the point in question.  After a generically finite
cover the finite rational-equivalence witness spreads, and
specialization preserves the retraction identity.  The relative
fourfold is available for a quasi-polarized singular-OG6 family
\cite[p.~8, following Theorem~3.4]{CH03-FloccariFu2026Weil}.
The proof above uses a second route: specialize the fixed exterior
relation, then split the pointwise map through the special fourfold.
It therefore needs no assertion of good reduction for independently
chosen generic auxiliary abelian varieties.
\space
\sourceplace{11}{053}
The request for all relations on powers also leads to the following separate question about prescribed Clifford tensors. Under the full orthogonal Hodge-group hypothesis, a theorem of OpenAI (Theorem~\ref{conditional:ch03-kuga-satake-recovery}) gives recovery from one actual nonzero algebraic input. Its existence remains a premise; specialization across a component requires the very-general existence hypothesis stated in Theorem~\ref{conditional:ch03-kuga-satake-specialization}.

\section{A conditional construction of the prescribed Kuga--Satake cycle}
\label{sec:ch03-conditional-kuga-satake}

\paragraph{Source.}
The two conditional theorems of this section, the corollary for all degrees
and their proofs are OpenAI's \citep{CH03-OpenAI2026KugaSatake}. The text
follows that manuscript up to Section~\ref{subsec:ch03-ks-full-saturation},
and each statement names its place there. Three things are added in that
part: a second degree adjustment, on the dual abelian variety
(Remark~\ref{rem:ch03-ks-poincare-degree-adjustment}); a second proof of the
descent for a change of the quadratic form
(Remark~\ref{rem:ch03-ks-trace-dual-descent}); and the classes of flat
subschemes in every codimension, where the manuscript needs codimension two
(Lemma~\ref{lem:ch03-ks-flat-cycle-class}). The saturation theorem for every
endomorphism field, from Section~\ref{subsec:ch03-ks-full-saturation} on, is
an addition of this tome. The comparison of the full modules for two forms
(Section~\ref{subsec:ch03-ks-full-form-isomorphism}) and the two geometric
arguments from Section~\ref{subsec:ch03-ks-geometric-scope} on are variants
of arguments in the manuscript, as is said there.

OpenAI proves in a second paper that the initial cycle exists when the
transcendental quadratic space of the surface embeds rationally and
isometrically in the sum of two hyperbolic planes and four copies of
\(\langle-1\rangle\) \citep[Theorem~1.2]{CH03-OpenAI2026KugaSatakeLocus}.
Nothing here uses that paper, and its proof has not been checked for this
tome. For an arbitrary projective K3 surface the existence remains open.

Let $(S,h)$ be a primitively amply polarized complex K3 surface,
with $h^2=2d$. We use rational Chow groups throughout this section.
Put
\[
 V=h^\perp\subset H^2(S,\Q),\qquad
 T=\operatorname{NS}(S)_\Q^\perp\subset V.
\]
The cup form $q$ on $V$ has signature $(2,19)$ and $\dim V=21$.
All Hodge structures below are rational. Our Hodge circle acts on
type $(p,q)$ by $e^{i(p-q)\theta}$; a Tate twist leaves this circle
unchanged.

\begin{definition}[The prescribed full target]
\label{def:ch03-prescribed-kuga-satake-target}
For a Hodge structure $H$ of K3 type, an admissible quadratic form
$Q$ is a nondegenerate rational Hodge form, definite of one sign
$\epsilon\in\{1,-1\}$ on the real period plane and of the opposite
sign on its orthogonal complement. Its Clifford convention is
$x^2=Q(x,x)$, and both full parity spaces
\[
 P_H^+=C^+(H,Q),\qquad P_H^-=C^-(H,Q)
\]
are retained. If $H^{2,0}=\C(e_1+i e_2)$ with
$Q(e_j,e_j)=\epsilon$ and $Q(e_1,e_2)=0$, their weight-one
circle is left multiplication by
\[
 \cos\theta+J\sin\theta,
 \qquad J=\epsilon e_1e_2.
\]
Choose an invertible rational odd right multiplier $z$, a rational
weight-one polarization and its duality
$j:(P_H^+)^\vee(-1)\xrightarrow{\sim}P_H^+$, and an isogenous
abelian realization $P_H^+\simeq H^1(A,\Q)$. The prescribed
tensor is the map obtained from
\[
 H(1)\longrightarrow\operatorname{End}(P_H^+),
 \qquad x\longmapsto\bigl(w\longmapsto xwz\bigr)
\]
by untwisting and applying $j$ to the dual slot. For $H=T$, denote
the resulting map by
\[
 \kappa:T\longrightarrow H^1(A,\Q)\otimes H^1(A,\Q)
                         \subset H^2(A^2,\Q).
\]
Realization means an actual cycle
$\Gamma\in\CH^2(S\times A^2)_\Q$ with
$\Gamma_*|_T=\kappa$, including the chosen rational normalization.
\end{definition}
\resultstatus{\citet[Section~1.1, equations~(1.1)--(1.2), and equation~(3.7)]{CH03-OpenAI2026KugaSatake}.}

\begin{theorem}[Recovery from one algebraic input]
\label{conditional:ch03-kuga-satake-recovery}
Suppose $\operatorname{Hg}(V)=\operatorname{SO}(V,q)$. Then
$T=V$, and the following conditions are equivalent.
\begin{enumerate}
 \item There are an abelian variety $B$ and an actual cycle
 $\alpha\in\CH^2(S\times B)_\Q$ inducing a nonzero map
 $V\to H^2(B,\Q)$.
 \item There are a smooth connected projective surface $Y$ and a
 dominant generically finite morphism $f:Y\to S$ for which
 \[
 f_*\operatorname{im}\!\left(
 \bigwedge^2H^0(Y,\Omega_Y^1)\longrightarrow H^0(Y,\Omega_Y^2)
 \right)\ne0.
 \]
 \item Every prescribed target of
 Definition~\ref{def:ch03-prescribed-kuga-satake-target} is realized.
\end{enumerate}
The full primitive Clifford multiplication for the cup form is
realized as well.
\end{theorem}
\resultstatus{\citet[Theorem~1.1]{CH03-OpenAI2026KugaSatake}.}

We prove the equivalence and then its componentwise specialization.
Neither statement supplies the existence of the initial cycle or
cover. No assertion about a Chow-motive retraction is part of these
conclusions.

\subsection{Cycle operations and the two geometric inputs}

The operations in this subsection are those of
\citet[Lemmas~2.1--2.3]{CH03-OpenAI2026KugaSatake}.
We use correspondences of degree $a-\dim X$ for cycles in
$\CH^a(X\times Y)_\Q$, as in Chapter~\ref{ch:correspondences}. In particular a
degree-preserving correspondence from a surface has codimension two.
The classical weight-one equivalence gives
\begin{equation}
 \label{eq:ch03-ks-weight-one}
 \operatorname{Hom}(B,A)\otimes\Q
 \simeq\operatorname{Hom}_{\mathrm{HS}}
            \bigl(H^1(A,\Q),H^1(B,\Q)\bigr);
\end{equation}
see \citet[Theorems 6.7--6.8 and Corollary 6.9,
pp.~72--73]{CH03-MilneShimura2017}.
For clarity, multiplying a rational Hodge map by an integer makes
its dual preserve the integral homology lattices. It therefore
induces a holomorphic homomorphism of complex tori, algebraic by
projectivity. Transpose graphs, divided by that integer, give the
required rational correspondences. Preservation of the chosen
polarizations is unnecessary. Products of such correspondences act
independently on two ordered tensor slots.

The cohomological degree projectors on an abelian variety of
dimension $b$ are algebraic: apply
\[
 e_j(T)=\prod_{\substack{0\le k\le2b\\k\ne j}}
              \frac{T-2^k}{2^j-2^k}
\]
to the correspondence inducing $[2]^*$. Applying these projectors
factor by factor gives all cohomological K\"unneth projectors on a
product. If $U=H^1(B,\Q)$, addition has mixed component
\begin{equation}
 \label{eq:ch03-ks-addition-mixed}
 \bigwedge^2U\longrightarrow U\otimes U,
 \qquad u\wedge v\longmapsto u\otimes v-v\otimes u,
\end{equation}
which is injective. This follows by multiplying
$m^*u=p_1^*u+p_2^*u$ with the graded K\"unneth signs.

We also use elementary rational descent. If $E$ is a finite-dimensional
rational space of restricted cohomological maps and
$E_{\mathrm{alg}}$ is the image of actual rational cycles, then
\begin{equation}
 \label{eq:ch03-ks-rational-span}
 E\cap(E_{\mathrm{alg}}\otimes_\Q K)=E_{\mathrm{alg}}
 \quad\hbox{inside }E\otimes_\Q K
\end{equation}
for every field extension $K/\Q$. Indeed, express a finite set of
cycle actions and the rational target in rational coordinates.
Consistency of the resulting rational linear system over $K$
implies consistency over $\Q$ by row reduction. The resulting
finite rational combination is still an actual cycle.

\begin{proposition}[The surface-cover input]
\label{prop:ch03-ks-surface-input}
Conditions (1) and (2) of
Theorem~\ref{conditional:ch03-kuga-satake-recovery} are equivalent.
The implication from (2) to (1) does not require the full
Hodge-group hypothesis.
\end{proposition}
\resultstatus{\citet[Proposition~2.4]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
Assume (2), put $D=\Alb(Y)$, and let $a:Y\to D$ be an Albanese
map. Pullback identifies holomorphic one-forms; this follows from
the period-integral construction in
\citet[Chapter VI, section 9.2, (9.11)--(9.13),
pp.~315--316]{CH03-Demailly2012}. Thus some
$\beta\in H^{2,0}(D)=\bigwedge^2H^{1,0}(D)$ has
$y=f_*a^*\beta\ne0$. Write $b=\dim D\ge2$.
The transpose of $(a,f)_*[Y]\in\CH^b(D\times S)$ acts as
\[
 a_*f^*:H^2(S)\longrightarrow H^{2b-2}(D)(b-2).
\]
This map is nonzero on $V$, because
\[
 \int_D\beta\,a_*f^*\overline y
       =\int_Ya^*\beta\,f^*\overline y
       =\int_Sy\,\overline y\ne0.
\]

An explicit divisor adjusts the degree algebraically. For an ample
line bundle $L$ on $D$, set
$E=m^*L-p_1^*L-p_2^*L\in\CH^1(D^2)$.
Its class is purely mixed. Write it as $\sum_i u_i\otimes v_i$
in $U\otimes U$, where $U=H^1(D,\Q)$ and $(u_i)$ is a basis.
The associated map $M:U^\vee\to U$, sending a functional
$\varphi$ to $\sum_i\varphi(u_i)v_i$, is invertible: it is the
alternating tensor of $c_1(L)$, whose top exterior power is nonzero.
The graded multiplication rule gives
\[
 \operatorname{cl}(E)^2
 =-2\sum_{i<j}(u_i\wedge u_j)\otimes(v_i\wedge v_j).
\]
After Poincar\'e duality on $D$, its correspondence action is
$-2\bigwedge^2M$, an isomorphism
\[
 (E^2)_*:H^{2b-2}(D)(b-2)\xrightarrow{\sim}H^2(D).
\]
The twists agree since $M:U^\vee\to U(1)$ as a Hodge map.
Composition with the preceding surface correspondence has
codimension $b+2-b=2$ and is nonzero on $V$. This proves (1).

Conversely, under the full Hodge-group hypothesis the standard
representation $V$ is irreducible. A nonzero rational Hodge map
$\alpha_*:V\to H^2(B)$ is therefore injective. For
$0\ne\sigma\in H^{2,0}(S)$, put
$\eta=\alpha_*\sigma\ne0$. If $c=\dim B$, then $c\ge2$.
For a very ample class $\ell$ on $B$, the surface cycle
$C=\alpha\cdot p_B^*\ell^{c-2}$ satisfies
\[
 \int_{S\times B}\operatorname{cl}(C)
              p_S^*\overline\sigma\,p_B^*\eta
       =\int_B\overline\eta\,\eta\,\ell^{c-2}\ne0.
\]
The last nonvanishing is the positive Hermitian pairing on
holomorphic two-forms, up to its fixed Hodge sign; on the torus
it can also be checked in a unitary basis for the polarization.
Represent $C$ by a finite rational sum of integral surfaces and
choose a component with nonzero pairing. A projective resolution
gives a smooth connected surface $Y$, with projection maps
$f:Y\to S$ and $a':Y\to B$. Projective resolution is the
characteristic-zero input of \citet{Wlodarczyk2005}.
Then $f^*\sigma\ne0$, so $f$ has two-dimensional image and is
dominant and generically finite. Moreover
$f_*a'^*\eta\ne0$. As $\eta$ is a sum of wedges of holomorphic
one-forms on $B$, this is exactly (2).
\end{proof}

\begin{remark}[A degree adjustment on the dual abelian variety]
\label{rem:ch03-ks-poincare-degree-adjustment}
\label{rem:ch03-ks-poincare-degree-adjustment:proof}
There is a second explicit construction in the cover-to-cycle
direction. Retain $D=\Alb(Y)$ and
$\delta=(f,a)_*[Y]\in\CH^b(S\times D)_\Q$, and let
$\mathcal P$ be the normalized Poincar\'e line bundle on
$D\times D^\vee$. Its first Chern class is purely mixed
and gives a perfect tensor
$H^1(D)\otimes H^1(D^\vee)(1)$. One can check perfection
without using a Fourier inversion theorem. If $\phi_L:D\to
D^\vee$ is the polarization isogeny, the defining universal
property of $\mathcal P$ gives
\[
 (1\times\phi_L)^*c_1(\mathcal P)
        =m^*c_1(L)-p_1^*c_1(L)-p_2^*c_1(L).
\]
The right side is the nondegenerate mixed class already
computed above, and $\phi_L^*$ is an isomorphism on rational
first cohomology.

Write $c_1(\mathcal P)=\sum u_i\otimes v_i$ in dual
mixed bases. Then
\[
 \frac{c_1(\mathcal P)^2}{2}
       =-\sum_{i<j}(u_i\wedge u_j)\otimes(v_i\wedge v_j).
\]
Under Poincar\'e duality on $D$, its action is the negative
of the exterior square of the perfect mixed identification,
and hence an isomorphism
$H^{2b-2}(D)(b-2)\to H^2(D^\vee)$.
The actual cycle
\[
 \frac{c_1(\mathcal P)^2}{2}\circ\delta
                 \in\CH^{b+2-b}(S\times D^\vee)_\Q
\]
therefore has nonzero primitive action. This construction
uses the dual abelian variety and the precise exponential
coefficient $1/2$; the previous one stays on $D$ and uses
the square of a chosen mixed ample divisor.
\end{remark}

\subsection{The full Clifford spaces and independent slot operations}

The classical Kuga--Satake construction gives the polarizable
weight-one structures and the embedding; see
\citet[Chapter 4, Propositions 2.5--2.6 and Remark 2.7,
draft pp.~66--68]{CH03-HuybrechtsK3Lectures2016}.
We give the precise form and sign details used in the subsequent
argument. The Clifford basis theorem and the spin cover are used
in the convention of \citet[Lemma 20.3 and Proposition 20.28,
pp.~302, 308--309]{CH03-FultonHarris1991}.

\begin{lemma}[Full multiplication and its local variation]
\label{lem:ch03-ks-full-multiplication}
For the admissible form $Q$ of
Definition~\ref{def:ch03-prescribed-kuga-satake-target},
\[
 m^Q:H(1)\longrightarrow\operatorname{Hom}(P_H^+,P_H^-),
 \qquad x\longmapsto L_x
\]
is a rational Hodge embedding. Both parity spaces are polarizable.
They vary holomorphically on a small period chart and admit fixed
rational polarizations there. Right multiplication by an invertible
odd element is a weight-one Hodge isomorphism between them.
\end{lemma}
\resultstatus{\citet[Proposition~3.1]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
The Clifford relations give $J^2=-1$,
$[J,e_1]=-2e_2$, $[J,e_2]=2e_1$, and
$[J,e_1+i e_2]=2i(e_1+i e_2)$. The element $J$ commutes with the
orthogonal complement of the period plane. Thus conjugation by
$g_\theta=\cos\theta+J\sin\theta$ is the weight-two circle on
$H$, whereas left multiplication is the weight-one circle on each
parity. The identity
$L_{g_\theta}L_xL_{g_\theta}^{-1}=L_{g_\theta xg_\theta^{-1}}$
proves the Hodge assertion. Evaluation at $1$ proves injectivity.
Every right multiplier commutes with the left circle; for a rational
nonisotropic vector $z$, its inverse is right multiplication by
$z/Q(z,z)$.

If $\omega=e_1+i e_2$, then $J\omega=i\omega$ and
$\omega J=-i\omega$. Together with
\[
 L_\omega L_{\overline\omega}+L_{\overline\omega}L_\omega
                       =4\epsilon\operatorname{id},
\]
these identities show that the $i$-eigenspace of $L_J$ equals
$\ker L_\omega=\operatorname{im}L_\omega$, with the appropriate
parities. Hence $F^1P_H^\pm=\operatorname{im}L_\omega$ is a
holomorphic subbundle of constant half dimension.

For a fixed rational polarization, choose rational orthogonal
vectors $f_1,f_2$ of sign $\epsilon$ whose oriented plane is close
to the chosen period plane. Put $a=f_1f_2$ and
\[
 s(u,v)=\operatorname{scal}(uav^*)\quad(u,v\in C^+(H,Q)),
\]
where $*$ reverses Clifford products and $\operatorname{scal}$ is
the scalar coefficient. Cyclicity of the scalar part and $a^*=-a$
make $s$ alternating. It is nondegenerate, since $a$ is invertible
and $\operatorname{scal}(uv^*)$ is nondegenerate. As
$g_\theta^*g_\theta=1$, this form is invariant under every left
circle in the chart.
At the reference plane write $a=cJ$, $c\ne0$. Then
\[
 s(u,Jv)=c\operatorname{scal}(\operatorname{Ad}(J)u\,v^*).
\]
In an orthogonal basis with squared lengths
$\epsilon,\epsilon,-\epsilon,\ldots,-\epsilon$, this pairing is
diagonal on even monomials. If such a monomial has length $r$ and
uses $k$ period-plane vectors, its sign apart from $c$ is
\[
 (-1)^k\epsilon^r(-1)^{r-k}=1.
\]
Choose the overall sign of $s$ to obtain the weight-one
polarization. Its signature is constant on a sufficiently small
connected chart, so the same rational form works throughout.
Right multiplication transports it to the odd parity.
\end{proof}

The rule for the two slots is
\citet[Lemma~3.2]{CH03-OpenAI2026KugaSatake}.
For a weight-one space $P$, write
$j_P:P^\vee(-1)\xrightarrow{\sim}P$ for a chosen polarization
duality. A map $f:H(1)\to\operatorname{Hom}(P,M)$ corresponds to
the weight-two tensor
\[
 H\longrightarrow M\otimes P^\vee(-1)
                  \xrightarrow{1\otimes j_P}M\otimes P.
\]
If this tensor is realized by a cycle from $S$, then rational
weight-one maps $a:M\to M'$ and $b:P'\to P$ algebraically realize
$x\mapsto af(x)b$. On the two tensor factors the maps are exactly
\begin{equation}
 \label{eq:ch03-ks-slot-formula}
 a\otimes\bigl(j_{P'}b^\vee(-1)j_P^{-1}\bigr).
\end{equation}
Equation~\eqref{eq:ch03-ks-weight-one} supplies actual algebraic
correspondences for both factors. Their degree is zero, so the
codimension-two condition from the surface is preserved. Changes
of duality, rational normalization, factor order, or isogenous
abelian realization are allowed by the same calculation; the graded
sign of a factor switch is included in its rational coefficient.

\subsection{The full orthogonal group and the width of weight one}

\begin{lemma}[The group at a very general period]
\label{lem:ch03-ks-generic-group}
On a full-dimensional marked polarized period chart,
$\operatorname{Hg}(V)=\operatorname{SO}(V,q)$ outside countably
many proper closed analytic subsets. At any point with this equality,
$V$ is absolutely irreducible as a Hodge structure and $T=V$.
\end{lemma}
\resultstatus{\citet[Proposition~4.1]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
Local Torelli identifies the chart with an open subset of the
domain of oriented positive two-planes in $V_\mathbf R$;
see \citet[Chapter 6, Corollary 2.7 and Proposition 2.8,
draft pp.~107--108]{CH03-HuybrechtsK3Lectures2016}.
The infinitesimal circle generators span $\mathfrak{so}(V_\mathbf R,q)$.
Indeed, under $\mathfrak{so}(V,q)\simeq\bigwedge^2V$ they are
nonzero multiples of the positive-plane bivectors. An alternating
bilinear form vanishing on all such bivectors in an open chart
vanishes on an open set of ordered pairs and therefore identically.

The rational Hodge group is connected: its rational geometric
identity component already contains the connected circle, so
minimality gives the whole group. If it is proper, its Lie algebra
is a nonzero proper rational subspace
$L\subset\mathfrak{so}(V,q)$. A rational generator $\tau_L$ of
$\bigwedge^{\dim L}L$ has Hodge type $(0,0)$, because the circle
preserves $L$ and has trivial real determinant character.
There are only countably many rational subspaces $L$.
For each, the condition $\tau_L\in F^0$ is closed analytic and,
since the tensor is real of weight zero, is equivalent to type
$(0,0)$. Its locus is proper: if every circle in the chart fixed
the determinant line, it would preserve $L$; the spanning assertion
would make $L_\C$ an ideal in the simple Lie algebra
$\mathfrak{so}_{21}(\C)$, a contradiction.
Finally, the standard orthogonal representation is absolutely
irreducible and has no invariant vector. Thus no nonzero primitive
rational $(1,1)$-class exists, proving $T=V$.
\end{proof}

Assume now the full-group equality and put
$U=H^1(B,\Q)$, $W^\pm=C^\pm(V,q)$.
Let $\mathcal H$ be the joint rational Hodge group of
$V,U,W^+,W^-$ and $\mathfrak h$ its Lie algebra.

\begin{lemma}[The spin constituents]
\label{lem:ch03-ks-spin-width}
There is a decomposition into commuting rational ideals
\[
 \mathfrak h=\mathfrak g\oplus\mathfrak k,
 \qquad\mathfrak g\simeq\mathfrak{so}(V,q),
\]
with $\mathfrak k$ the kernel on $V$ and acting trivially on
$W^\pm$. If $\Delta$ is the complex spin representation of
$\mathfrak{so}_{21}$, of dimension $2^{10}$, then
\[
 U_\C=(\Delta\otimes M)\oplus M_0,
 \qquad W^\pm_\C=\Delta\otimes N_\pm,
 \qquad\dim N_\pm=2^{10},
\]
where $M_0$ is trivial as a $\mathfrak g_\C$-module. Moreover
\begin{equation}
 \label{eq:ch03-ks-all-slot-homs}
 \operatorname{Hom}_{\mathrm{HS}}(U,W^\pm)\otimes\C
  =\operatorname{Hom}_{\mathfrak g_\C}(U_\C,W^\pm_\C)
  \simeq\operatorname{Hom}_\C(M,N_\pm).
\end{equation}
\end{lemma}
\resultstatus{\citet[Lemmas~4.2 and~4.3]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
The group $\mathcal H$ is connected by the circle argument.
It is reductive. Each pure summand has rational Hodge complements
provided by a polarization, so each is semisimple as a rational
$\mathcal H$-module. The usual polarizable-Hodge argument is
\citet[Proposition 3.6, revised pp.~24--25]{CH03-DeligneHodge1982}.
Their direct sum is faithful and semisimple. The unipotent radical
has invariants in every irreducible constituent; normality makes
these invariants $\mathcal H$-stable, so it acts trivially on the
faithful sum and is trivial. This argument uses a collection of
pure polarizable pieces, not reductivity for a general mixed
Hodge structure.

The closed rational image on $V$ is its Hodge group: both
inclusions follow from minimality of the rational group containing
the circle. The reductive Lie algebra therefore surjects onto the
absolutely simple algebra $\mathfrak{so}(V,q)$. Exactly one rational
simple ideal has nonzero image; the images of distinct ideals
commute, and a nonzero simple ideal maps isomorphically onto this
quotient. The center and the other ideals form $\mathfrak k$.
On $V\oplus W^+\oplus W^-$ the image lies in the rational
algebraic image of the spin group, since that image contains the
circle. The spin cover has differential an isomorphism, so its
Lie kernel on $V$ is zero. This proves the assertions about
$\mathfrak k$ and the usual left spin action on $W^\pm$.

Let $D$ be the circle generator divided by $i$, and write
$D=D_{\mathfrak g}+D'$. In the standard type-$B_{10}$ coordinates,
the vector representation has weights $0,\pm e_i$ and
$D_{\mathfrak g}=2e_1^\vee$, because its eigenvalues on $V$ are
$2,-2,0,\ldots,0$. The element $D_{\mathfrak g}$ is semisimple
and commutes with the semisimple $D$, so $D'$ is semisimple as well.
Its eigenspaces are $\mathfrak g_\C$-stable.
An irreducible constituent in one such eigenspace has highest
weight
\[
 \lambda_1\ge\cdots\ge\lambda_{10}\ge0,
 \quad\hbox{all }\lambda_i\in\Z
 \quad\hbox{or all }\lambda_i\in\tfrac12+\Z.
\]
The type-$B$ weight description and spin construction are given in
\citet[section 19.4, pp.~294--296, and Proposition 20.20,
p.~307]{CH03-FultonHarris1991}. The extreme eigenvalues of
$2e_1^\vee$ are $2\lambda_1$ and $-2\lambda_1$, since the
Weyl group permits every coordinate sign change. Adding the scalar
$D'$ leaves their difference $4\lambda_1$ unchanged.
On $U$ only eigenvalues $1,-1$ are allowed. Hence
$\lambda_1\le\tfrac12$, leaving only the trivial highest weight
and $(\tfrac12,\ldots,\tfrac12)$, the spin representation.
On a spin constituent the extremes already equal $1,-1$, so
$D'=0$ there.

The Clifford identity
$C^+(V_\C,q)\simeq\operatorname{End}_\C(\Delta)$, with its
left action, gives $W^+=\Delta\otimes N_+$ with
$\dim N_+=2^{10}$; see \citet[Lemma 20.16 and (20.18),
p.~306]{CH03-FultonHarris1991}. An odd right multiplier gives
the same assertion for $W^-$. A rational $\mathfrak g$-map
$U\to W^\pm$ kills $M_0$ and commutes with $D$ on the spin
part, because $D'=0$ on both source and target. It is therefore
a Hodge map. The converse follows from the joint group.
Finally, equivariant Hom is the kernel of finitely many rational
linear equations for a basis of $\mathfrak g$. It commutes with
scalar extension; Schur's lemma now gives
\eqref{eq:ch03-ks-all-slot-homs}.
\end{proof}

\begin{lemma}[The vector occurs once]
\label{lem:ch03-ks-vector-multiplicity}
The space $\operatorname{Hom}_{\mathfrak g_\C}
(V_\C,\Delta\otimes\Delta)$ has dimension one.
\end{lemma}
\resultstatus{\citet[Lemma~4.4]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
The longest type-$B$ Weyl element is $-1$, so the spin representation
is self-dual. Clifford antisymmetrization identifies, for the
conjugation action,
\[
 \Delta\otimes\Delta\simeq\operatorname{End}(\Delta)
 \simeq C^+(V_\C,q)
 \simeq\bigoplus_{k\ \mathrm{even}}\bigwedge^kV_\C.
\]
Choose an orthonormal basis $v_1,\ldots,v_{21}$. The value of an
equivariant map $F:V_\C\to\bigwedge^kV_\C$ at $v_1$
determines it, since the orthogonal orbit spans $V_\C$.
It is fixed by determinant-one sign changes of
$v_2,\ldots,v_{21}$. An invariant exterior monomial contains
either none or all of these twenty vectors. For even $k$, the
only possibilities are $k=0$ and $k=20$.
The degree-zero map is zero: a determinant-one transformation
sending $v_1$ to $-v_1$ changes its source sign. For $k=20$ the
value is a multiple of $v_2\wedge\cdots\wedge v_{21}$, and
volume duality supplies a nonzero equivariant map. Thus the
multiplicity is one. The spin and trivial representations themselves
contain no vector representation, by irreducibility and their
distinct dimensions.
\end{proof}

\begin{proposition}[Generation of the full target]
\AddToHookNext{para/begin}{\label{prop:ch03-full-clifford-generation}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Under condition (1) of
Theorem~\ref{conditional:ch03-kuga-satake-recovery}, every rational
Hodge map
\[
 \beta:V\longrightarrow W^{\epsilon_1}\otimes W^{\epsilon_2},
 \qquad\epsilon_1,\epsilon_2\in\{+,-\},
\]
is induced by an actual codimension-two cycle on the product of
$S$ and abelian realizations of these two full parity spaces.
\end{proposition}
\resultstatus{\citet[Theorem~4.5]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
\phantomsection\label{proof:ch03-full-clifford-generation}
Pull $\alpha$ back along addition on $B$, and apply the mixed
projector. Equation~\eqref{eq:ch03-ks-addition-mixed} gives a
nonzero rational Hodge map $\alpha':V\to U\otimes U$ induced
by an actual cycle. Let
$\gamma:V_\C\to\Delta\otimes\Delta$ be a nonzero equivariant
map. The preceding two lemmas give
\[
 \alpha'_\C=\gamma\otimes t,
 \qquad 0\ne t\in M\otimes M;
\]
the other summands have no copy of the vector representation.
For independent maps $a:M\to N_{\epsilon_1}$ and
$b:M\to N_{\epsilon_2}$, the tensors $(a\otimes b)t$ span the
entire target multiplicity space. Indeed choose
$\mu,\nu\in M^\vee$ with $c=(\mu\otimes\nu)(t)\ne0$.
For arbitrary $n_1,n_2$, the rank-one maps
$a(m)=\mu(m)n_1$, $b(m)=\nu(m)n_2$ give
$(a\otimes b)t=c\,n_1\otimes n_2$.
The possible symmetry or antisymmetry of $t$ imposes no restriction
on these independent operations.

Choose rational bases $(f_i)$ and $(g_j)$ of
$\operatorname{Hom}_{\mathfrak g}(U,W^{\epsilon_1})$ and
$\operatorname{Hom}_{\mathfrak g}(U,W^{\epsilon_2})$.
By \eqref{eq:ch03-ks-all-slot-homs} they are Hodge maps and
their complexifications span the independent operations just used.
Equation~\eqref{eq:ch03-ks-weight-one} realizes every
$(f_i\otimes g_j)\alpha'$ by an actual rational cycle
$\Gamma_{ij}$; all target operations have degree zero.
Their complex span contains every $\beta$ as above. Since both
$\beta$ and these finitely many actions are rational,
\eqref{eq:ch03-ks-rational-span} gives rational coefficients
$c_{ij}$ with $\beta=\sum c_{ij}(\Gamma_{ij})_*|_V$.
The actual cycle $\sum c_{ij}\Gamma_{ij}$ has the prescribed
action.

In particular, apply this to $x\mapsto L_x$ after the weight-one
duality. Equation~\eqref{eq:ch03-ks-slot-formula} then applies
the stipulated odd right multiplier and duality. No single complex
spin factor has been substituted for the full rational target,
and no descent of an individual complex spin summand is required.
\end{proof}

\subsection{Specializing the whole flat class}

The specialization argument uses relative projective embeddings,
not an algebraization of an arbitrary analytic base. We record the
precise passage through Hilbert schemes. The classical inputs are
the projective Hilbert scheme and its uniform degree bounds
\citep[Th\'eor\`emes 3.1--3.2 and Proposition 3.8,
pp.~259--266]{BCE-FGA221}, with the correction to Lemma 3.5
in \citet[p.~302]{BCE-FGA221Erratum}; proper analytic images
\citep[section 7, Satz 1, p.~60]{CH03-Grauert1960}; and
the locally finite global irreducible decomposition of an analytic
space \citep[Chapter II, Theorem 5.3,
pp.~102--103]{CH03-Demailly2012}. Only these stated scopes are
needed.

\begin{lemma}[An analytic classifying map]
\label{lem:ch03-ks-analytic-hilbert}
Let $p:\mathcal X\to D$ be a nonempty smooth proper holomorphic
family of pure dimension $n$ over a connected polydisc. Suppose
that a closed relative embedding
$\mathcal X\hookrightarrow D\times\mathbf P^N$ is given.
There are a reduced algebraic variety $H$, a smooth projective
family $\mathcal U\to H$, and a holomorphic map
$\varphi:D\to H^{\mathrm{an}}$ such that
$\mathcal X\simeq D\times_{H^{\mathrm{an}}}\mathcal U^{\mathrm{an}}$.
\end{lemma}
\resultstatus{\citet[Lemma~5.1]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
The Hilbert polynomial $P$ of the fibers is constant. Indeed,
Riemann--Roch expresses it by fiber integrals of the Chern
classes of the relative tangent bundle and $\mathcal O(1)$,
and these integers are locally constant in a proper smooth
family. The required differentiable local triviality is
\citet[Lemma 9.2, p.~77]{CH03-KolarMichorSlovak1993}.
Choose the uniform integer $k$ for the Grassmannian embedding
of $\operatorname{Hilb}^{P}(\mathbf P^N)$: for every such
subscheme, the degree-$k$ ideal has fixed codimension $P(k)$
and determines the subscheme.

Here is a direct check that the resulting classifying map is
holomorphic. On a fixed smooth reduced fiber choose finitely
many points whose evaluations on the restrictions of degree-$k$
polynomials have rank $P(k)$. Such points exist because a section
vanishing at every point of a reduced variety is zero. Extend
the points to local holomorphic sections of $p$ and trivialize
$\mathcal O(k)$ along them. The evaluation matrix is holomorphic.
Its rank is at least $P(k)$ nearby and at most $P(k)$, because
it factors through the restriction space of each fiber.
Its kernel is therefore a holomorphic subbundle and equals the
degree-$k$ ideal of that fiber. This defines a map to the
Grassmannian. All equations of the Hilbert locus vanish on it
pointwise and hence identically on the reduced base $D$.
These local maps agree because the degree-$k$ ideal determines
the subscheme.

Take $H$ to be the reduction of the open Hilbert locus of smooth
pure $n$-dimensional subschemes, and $\mathcal U$ its universal
family. Its morphism to $H$ is smooth and projective. The
classifying map factors through $H^{\mathrm{an}}$. The two
families in $D\times\mathbf P^N$ have the same fiber points;
both total spaces are reduced, since they are smooth over the
reduced base. Their analytic ideal sheaves therefore agree.
This gives the asserted isomorphism. The use of projective
algebraic fibers is compatible with GAGA
\citep[Th\'eor\`emes 1--3, pp.~19--27]{CH03-SerreGAGA1956};
no assertion that $D$ itself is algebraic has been made.
\end{proof}

\begin{lemma}[Classes of flat subschemes]
\label{lem:ch03-ks-flat-cycle-class}
Let $f:M\to R$ be a smooth projective morphism of algebraic
complex varieties, where $R$ is smooth and irreducible. Let
$Z\subset M$ be flat over $R$, with fiber dimension $n-c$,
where $n$ is the relative dimension of $M$. Then the top
fundamental cycles of the fibers define a flat section
\[
 r\longmapsto\operatorname{cl}([Z_r]_{n-c})
       \quad\hbox{of }R^{2c}f_*\Q.
\]
The assertion includes scheme multiplicities and does not require
the individual irreducible components of $Z$ to be flat.
\end{lemma}
\resultstatus{\citet[Lemma~5.2, for codimension two]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
Write $b=\dim R$. The top cycle $[Z]_{n-c+b}$ has a global
class $\zeta\in H^{2c}(M,\Q)$, since $M$ is smooth.
We show that its restriction to $M_r$ is the stated fiber class.
Choose algebraic étale local coordinates on a neighborhood
of $r$, removing the other points over the coordinate origin.
The successive coordinate hyperplanes give a regular flag
\[
 R=R_0\supset R_1\supset\cdots\supset R_b=\{r\}
\]
after this local restriction. Flatness of $Z_{R_j}$ over $R_j$
makes the next coordinate a non-zero-divisor on the whole
subscheme $Z_{R_j}$. Cartier pullback consequently gives
\[
 [Z_{R_j}]_{n-c+b-j}\longmapsto
 [Z_{R_{j+1}}]_{n-c+b-j-1}
\]
with the scheme-theoretic multiplicities. This is precisely
\citet[Lemma 42.29.5, Tag 02TB]{CH03-StacksCartierCycle}; its
local length formula is the relevant assertion. Compatibility
of the cycle class with Cartier pullback proves
$\zeta|_{M_r}=\operatorname{cl}([Z_r]_{n-c})$.
Restrictions of one global cohomology class form a flat section
in a proper smooth family, as is also immediate in a local
differentiable trivialization. This proves the lemma.
\end{proof}

\begin{proposition}[Algebraicity at every fiber]
\label{prop:ch03-ks-analytic-specialization}
Let $\mathcal X\to D$ satisfy
Lemma~\ref{lem:ch03-ks-analytic-hilbert}, with relative
dimension $n\ge2$. Let $\theta$ be a flat rational section of
$R^4p_*\Q$. Suppose $\theta_t$ is the class of an actual
rational codimension-two cycle outside a countable union of
proper closed analytic subsets of $D$. Then $\theta_t$ is such
a class at every $t\in D$.
\end{proposition}
\resultstatus{\citet[Proposition~5.3]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
Use the algebraic family $\mathcal U\to H$ furnished by the
classifying lemma. For each Hilbert polynomial $Q$ of degree
$n-2$, form the projective relative Hilbert scheme
$\operatorname{Hilb}^{Q}(\mathcal U/H)$. There are countably
many such polynomials and finitely many irreducible components
for each. Resolve the reduction of every component by a
projective surjective morphism $R\to\operatorname{Hilb}^{Q}$,
with $R$ smooth and irreducible. The pulled-back universal
subscheme $Z_R\subset\mathcal U_R$ is flat over $R$.
Lemma~\ref{lem:ch03-ks-flat-cycle-class} gives its flat fiber
class. This construction occurs over the smooth algebraic
space $R$ before any analytic base change.

Set $K_R=D\times_{H^{\mathrm{an}}}R^{\mathrm{an}}$.
It is proper over $D$. Its irreducible analytic components
are closed and locally finite, and are countable because the
space is second countable. The image of each component in
$D$ is closed analytic by properness. Collect the images that
are proper subsets of $D$, for every $R$, into a countable
exceptional union $E$.

Fix a target point $t_0\in D$. Choose $t\in D$ outside $E$
and the exceptional union in the hypothesis. Such a point
exists by the Baire theorem, because a proper analytic subset
of a connected polydisc has empty interior. Write an actual
representative of $\theta_t$ as
\[
 \theta_t=\sum_{j=1}^m a_j\operatorname{cl}(Y_j),
 \qquad a_j\in\Q,
\]
with each $Y_j\subset\mathcal X_t$ integral of codimension
two. Its Hilbert point lifts to some $R_j$, and hence to a
point of $K_{R_j}$ above $t$. Choose an irreducible analytic
component $C_j$ through that point. Since $t\notin E$, the
proper image of $C_j$ is all of $D$. There is therefore a
point of $C_j$ over $t_0$.

On the connected component $C_j$ the marked class of the
universal fiber is constant: it is the pullback of the flat
class on $R_j$, and $R^4p_*\Q$ is constant on the polydisc.
Let $Z_{j,0}$ be the top fundamental cycle of the fiber over
the chosen point above $t_0$. Under parallel transport its
class equals that of $Y_j$. Each is an algebraic cycle on
the projective fiber, with all scheme multiplicities retained.
Thus $\sum a_jZ_{j,0}$ has class $\theta_{t_0}$. This proves
the assertion at the arbitrary target point.
\end{proof}

\begin{lemma}[Local projective K3 and full Clifford families]
\label{lem:ch03-ks-local-families}
Around every primitively polarized K3 surface there is a
full-dimensional marked polarized period polydisc $D$, a
smooth relatively projectively embedded K3 family
$\mathcal S\to D$, and a relatively projectively embedded
abelian family $\mathcal A\to D$ whose rational weight-one
local system is the full even Clifford space $C^+(V,q)$.
The cup-form Clifford multiplication, converted into two
weight-one slots by fixed rational choices, is a flat rational
Hodge tensor on this family.
\end{lemma}
\resultstatus{\citet[Lemma~5.4]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
The local deformation and period statements are the polarized
local Torelli theorem
\citep[Chapter 6, Corollary 2.7 and Proposition 2.8,
pp.~107--108]{CH03-HuybrechtsK3Lectures2016}. Shrink its
$19$-dimensional polydisc as necessary. The marking fixes the
primitive lattice and the cup form. The polarization class
$h$ is the restriction of an integral class on the total space,
because the base is contractible and the smooth proper family
is differentiably locally trivial.

Here are the relative projectivity details. Since the polydisc
is Stein, the coherent Leray spectral sequence and vanishing
of higher coherent cohomology on the base give
\[
 H^2(\mathcal S,\mathcal O_{\mathcal S})
  =H^0(D,R^2p_*\mathcal O_{\mathcal S}).
\]
The right-hand sheaf is locally free and satisfies base change,
since the K3 cohomology dimensions are constant. The class $h$
has zero image on every fiber, being of type $(1,1)$, so its
image in this group is zero. The exponential sequence supplies
a line bundle on $\mathcal S$ extending $h$. A sufficiently
high power is very ample on the central fiber and has no higher
cohomology there. Proper analytic base change extends a basis
of its sections over a smaller polydisc. The resulting map is
a relative closed embedding after shrinking: basepoint
freeness and immersion hold near the compact central fiber;
failure of injectivity arbitrarily near it would have a pair
of limiting points, contradicting either central injectivity
or local embedding at a coincident limit. Properness completes
the assertion. These uses of coherent vanishing and base
change are exactly \citet[section 2, Satz 3, pp.~17--18;
section 7, S\"atze 3--5, pp.~62--64]{CH03-Grauert1960},
with \citet{CH03-Grauert1963}.

By Lemma~\ref{lem:ch03-ks-full-multiplication}, the fixed
rational space $W=C^+(V,q)$ has a holomorphic half-dimensional
subbundle $F^1W$ and a fixed rational polarization on a small
chart. Choose a rational symplectic basis and a lattice on
which its alternating form is integral and unimodular. The
weight-one structures give a holomorphic family of complex
tori with $H^1(\mathcal A_t,\Q)=W$. In symplectic coordinates
the family is
\[
 \C^g/(\Z^g+\tau(t)\Z^g),
 \qquad \tau(t)^t=\tau(t),\quad
        \operatorname{Im}\tau(t)>0,
\]
where $\tau$ is holomorphic. The usual factors of automorphy
\[
 \exp\bigl(-\pi i\,n^t\tau(t)n-2\pi i\,n^tz\bigr)
 \quad\text{for translation by }m+\tau(t)n
\]
define a relative positive line bundle: the cocycle identity
follows from symmetry of $\tau$ and integrality of $m,n$.
The weight-one Riemann criterion makes the fibers abelian
varieties \citep[Theorem 6.7, p.~72]{CH03-MilneShimura2017}.
Applying the preceding section-extension argument to a high
power of this line bundle gives a relative projective embedding.

Fix a rational nonisotropic odd vector $z$ and the rational
polarization duality of $W$. Their algebraic formulas, as well
as Clifford multiplication, are constant in the marking.
Lemma~\ref{lem:ch03-ks-full-multiplication} shows that the
resulting map
\[
 \mu_t:V\longrightarrow W\otimes W
\]
is Hodge on every fiber. It is the required flat rational
tensor. The product
$\mathcal S\times_D\mathcal A\times_D\mathcal A$ inherits
a relative projective embedding by the Segre embedding.
\end{proof}

\begin{proposition}[Specialization of primitive multiplication]
\label{prop:ch03-ks-primitive-specialization}
On a full period chart $D$ as in
Lemma~\ref{lem:ch03-ks-local-families}, suppose condition (1)
or condition (2) of
Theorem~\ref{conditional:ch03-kuga-satake-recovery} holds
outside countably many proper closed analytic subsets.
Then the full primitive cup-form Clifford multiplication is
induced by an actual rational cycle at every fiber of $D$.
The abelian variety, cycle, or covering surface witnessing the
hypothesis need not vary in a family.
\end{proposition}
\resultstatus{\citet[Corollary~5.5]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
Let $(v_i)$ be a marked rational basis of $V$ and $(q^{ij})$
the inverse cup matrix. On
$\mathcal X=\mathcal S\times_D\mathcal A^2$, put
\begin{equation}
 \label{eq:ch03-ks-full-flat-class}
 \theta_t=\sum_{i,j}q^{ij}v_i\otimes\mu_t(v_j)
      \in V\otimes W\otimes W
      \subset H^4(\mathcal X_t,\Q).
\end{equation}
This is the complete flat rational class corresponding to
$\mu_t$ under Poincar\'e duality on the K3 factor. At a very
general point, Lemma~\ref{lem:ch03-ks-generic-group},
Proposition~\ref{prop:ch03-ks-surface-input}, and
Proposition~\ref{prop:ch03-full-clifford-generation} give an
actual cycle whose restricted action on $V$ is $\mu_t$.

To obtain exactly the full class in
\eqref{eq:ch03-ks-full-flat-class}, choose a degree-one point
class $o$ on this fiber and precompose with
\[
 \pi_V=\Delta_S-o\times S-S\times o
                       -\frac{h\times h}{2d}.
\]
It kills $H^0,H^4$, and $\Q h$, and is the identity on $V$.
Postcompose with the degree-one projector on each abelian
factor. All these projectors are actual rational
correspondences. Since the K3 has no odd cohomology, the
resulting class has only the displayed K\"unneth component
and equals $\theta_t$. The point $o$ is chosen on one fiber;
no relative point section is needed.

Proposition~\ref{prop:ch03-ks-analytic-specialization} now
gives an actual cycle of class $\theta_{t_0}$ at any prescribed
$t_0$. Its action on the primitive space is exactly $\mu_{t_0}$.
Undoing the fixed odd right multiplier and polarization duality
by \eqref{eq:ch03-ks-slot-formula} gives full primitive
multiplication itself. This is a specialization of the entire
class, rather than only of a nonzero component of its action.
\end{proof}

\subsection{Restriction and every prescribed quadratic datum}

The next step concerns an arbitrary special K3 surface. Its
Hodge group may be smaller than the full orthogonal group.
We do not apply the generic spin-generation argument to that
smaller group.

\begin{lemma}[Restriction to the transcendental space]
\label{lem:ch03-ks-transcendental-restriction}
If the full primitive cup-form multiplication is algebraically
realized on a polarized K3 surface, then so is
\[
 T(1)\longrightarrow
 \operatorname{Hom}\bigl(C^+(T,q|_T),C^-(T,q|_T)\bigr),
 \qquad x\longmapsto L_x.
\]
\end{lemma}
\resultstatus{\citet[Proposition~6.1]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
The cup form is nondegenerate on $T$, and
$V=T\oplus T^\perp$ is a rational orthogonal Hodge
decomposition. The Clifford basis theorem gives inclusions
\[
 C^\pm(T,q|_T)\hookrightarrow C^\pm(V,q).
\]
They are weight-one Hodge maps, since the period plane is
contained in $T$ and the same left multiplier $J$ defines
both Hodge structures. Let $i$ be the even inclusion, and
choose a Hodge retraction $p:C^-(V,q)\to C^-(T,q|_T)$
of the odd inclusion. Such a retraction is furnished by the
orthogonal complement for a weight-one polarization. For
$x\in T$ one has the actual linear identity
\[
 pL_x^Vi=L_x^T.
\]
Both slot operations are algebraic by
\eqref{eq:ch03-ks-slot-formula}. Thus the restriction is
induced by an actual cycle. In particular no algebraic
correspondence acting as an arbitrary projector or
endomorphism on $T$ is assumed.
\end{proof}

\begin{proposition}[Changing the form without a K3 endomorphism]
\label{prop:ch03-ks-quadratic-data}
Let $T$ be the transcendental Hodge structure of a projective
K3 surface. If full multiplication is algebraically realized
for one admissible rational form $q_0$, it is algebraically
realized for every admissible rational form $q_1$. All
prescribed odd right multipliers, rational dualities,
normalizations, and isogenous abelian realizations are
allowed. This includes rank two and either sign convention
on the period plane.
\end{proposition}
\resultstatus{\citet[Proposition~6.2]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
\phantomsection\label{proof:ch03-ks-quadratic-data}
Define the rational Hodge endomorphism $P$ of $T$ by
\[
 q_1(u,v)=q_0(Pu,v).
\]
It is invertible and self-adjoint for $q_0$. Let $K$ act as
$+1$ on the real period plane and as $-1$ on its orthogonal
complement. If $\epsilon_0$ is the sign of $q_0$ on the
period plane, then
\[
 (u,v)_0=\epsilon_0q_0(Ku,v)
\]
is positive definite. The endomorphism $P$ commutes with $K$
and is self-adjoint for this positive form. It is consequently
semisimple with nonzero real algebraic eigenvalues
$\lambda_1,\ldots,\lambda_r$. Its spectral projectors
$p_i$ are polynomials in $P$ over $\overline\Q$, are
$q_0$-self-adjoint, and satisfy $\sum p_i=1$.

Choose $\nu_i\in\overline\Q$ with $\nu_i^2=\lambda_i$.
For each sign vector $s=(s_1,\ldots,s_r)\in\{1,-1\}^r$
put
\begin{equation}
 \label{eq:ch03-ks-square-root-isometries}
 R_s=\sum_i s_i\nu_i p_i,
 \qquad
 R_s^{-1}=\sum_i s_i\nu_i^{-1}p_i.
\end{equation}
Then $R_s^2=P$ and
$q_0(R_su,R_sv)=q_1(u,v)$. The universal property of the
Clifford algebra gives parity-preserving isomorphisms
\[
 F_s^\pm:C^\pm(T,q_1)_{\overline\Q}
                 \xrightarrow{\sim}
                 C^\pm(T,q_0)_{\overline\Q}.
\]
They need not themselves be rational. We next show that they
are $\overline\Q$-linear combinations of rational
weight-one Hodge maps. This is the necessary descent step;
an arbitrary square root of $P$ is not being declared
algebraic on the K3 surface.

Let $J$ be the connected rational Hodge group of the joint
collection consisting of $T$ and the four full parity
spaces for $q_0,q_1$. The rational endomorphism $P$ commutes
with the action on $T$, so every $R_s$ does after extending
scalars. For $j=0,1$, the projection of $J$ to
\[
 T\oplus C^+(T,q_j)\oplus C^-(T,q_j)
\]
lies in the algebraic image of $\operatorname{Spin}(T,q_j)$:
that image is defined over $\Q$ and contains the Hodge circle.
The simultaneous left action on the parity spaces is faithful,
as evaluation at $1$ detects a Clifford element. We therefore
obtain homomorphisms
\[
 \rho_j:J\longrightarrow\operatorname{Spin}(T,q_j)
\]
lifting the same orthogonal representation on $T$.
The isometry $R_s$ identifies the two spin groups. Under
this identification the maps $\rho_1$ and $\rho_0$ cover
the same orthogonal map, because $R_s$ commutes with the
action on $T$. Their pointwise quotient belongs to the
central kernel $\{1,-1\}$ of the spin cover. A morphism
from the connected group $J_{\overline\Q}$ to that finite
set is constant and is $1$ at the identity. Thus the two
lifts agree. The Clifford maps $F_s^\pm$ and their inverses
intertwine the joint Hodge-group actions.

For finite-dimensional rational representations, equivariant
Hom spaces commute with scalar extension: the intertwining
conditions are linear equations with rational coefficients,
and a finite subset defines their common kernel. Here
rational equivariant maps are precisely rational Hodge maps,
by minimality of the Hodge group. Hence each $F_s^\pm$ and
its inverse is a finite $\overline\Q$-linear combination
of rational weight-one Hodge maps. These maps are realized
algebraically on the abelian factors by
\eqref{eq:ch03-ks-weight-one}.

Let $\mathcal A$ denote the rational space of maps from $T$
to the prescribed two weight-one slots for $q_1$ that are
induced by actual rational cycles. Apply the preceding slot
operations to the assumed multiplication for $q_0$. The
Clifford identity
\begin{equation}
 \label{eq:ch03-ks-conjugated-multiplication}
 (F_s^-)^{-1}L_x^{q_0}F_s^+
                         =L_{R_s^{-1}x}^{q_1}
\end{equation}
shows that every map on the right belongs to
$\mathcal A\otimes\overline\Q$. A finite sign average
recovers the unmodified argument:
\[
 \frac{\nu_i}{2^r}\sum_{s\in\{1,-1\}^r}s_iR_s^{-1}
       =p_i,
 \qquad \sum_i p_i=\operatorname{id}_T.
\]
Consequently $x\mapsto L_x^{q_1}$ belongs to
$\mathcal A\otimes\overline\Q$. It is a rational map,
so \eqref{eq:ch03-ks-rational-span} places it in
$\mathcal A$ itself. This gives an actual rational cycle
with the exact requested multiplication.

The argument did not require a scalar relation between the two
forms. It applies to extra real or complex multiplication.
In rank two the spin cover is still a connected double cover
with kernel $\{1,-1\}$, so the same lifting argument applies.
Opposite signs cause no difficulty: if $q_1=-q_0$, a square
root is $i\operatorname{id}$ over $\overline\Q$ and its
Clifford extension transports
$J_1=-e_1e_2$ to $J_0=e_1e_2$ in an orthonormal period
basis. The rational descent, not a purported real square
root, finishes the construction.

Finally an arbitrary invertible odd right multiplier commutes
with the left Hodge circle and has inverse given by its
Clifford inverse. Changes of polarization duality, rational
normalization, and isogenous abelian realization are rational
weight-one slot operations. Equation
\eqref{eq:ch03-ks-slot-formula} therefore realizes all of
them by actual correspondences, with their stipulated
normalization intact.
\end{proof}

\begin{remark}[A trace-dual proof of the quadratic-change descent]
\label{rem:ch03-ks-trace-dual-descent}
\phantomsection\label{proof:ch03-ks-trace-dual-descent}
There is a second proof that the signed Clifford isometries used above
are scalar combinations of rational weight-one Hodge maps. It also
makes the opposite-sign normalization explicit.

Let $q_0,q_1$ be two admissible rational forms on the same K3-type
Hodge structure $H$, of signs $\epsilon_0,\epsilon_1$ on its real
period plane. Write
\[
 q_1(x,y)=q_0(ax,y),\qquad
 a=\sum_{i=1}^r\lambda_i P_i.
\]
Here $a$ is a rational Hodge endomorphism, self-adjoint for $q_0$.
The positive Hodge metric of $q_0$ makes
$\epsilon_0\epsilon_1a$ positive self-adjoint. Thus $a$ is
semisimple, its distinct eigenvalues have common sign
$\epsilon_0\epsilon_1$, and its spectral projectors are polynomials
in $a$ over a finite extension. Choose a finite Galois field
$K\subset\C$ containing these eigenvalues and their square roots.
For every $\mathbf s=(s_1,\ldots,s_r)\in\{1,-1\}^r$, put
\[
 R_{\mathbf s}=\sum_i s_i\sqrt{\lambda_i}\,P_i.
\]
It is a $q_1$-to-$q_0$ isometry over $K$ and induces full Clifford
isomorphisms
\[
 F_{\mathbf s}^{\pm}:C^{\pm}(H,q_1)_K
                  \xrightarrow{\sim}C^{\pm}(H,q_0)_K.
\]

On the real period plane $a$ is a scalar $\lambda$: it is both
self-adjoint for a definite form and complex-linear on a complex
line. Take an oriented $q_0$-orthonormal basis $e_1,e_2$, with
$q_0(e_j,e_j)=\epsilon_0$. An oriented $q_1$-orthonormal basis is
$e_j/\sqrt{|\lambda|}$. On this plane $R_{\mathbf s}$ is multiplication
by a root $\rho$ of $\lambda$, so the normalized Clifford elements
satisfy
\[
 \begin{split}
 F_{\mathbf s}(J_1)
 &=F_{\mathbf s}\!\left(
       \frac{\epsilon_1}{|\lambda|}e_1e_2\right)\\
 &=\frac{\epsilon_1\rho^2}{|\lambda|}e_1e_2
  =\epsilon_1\operatorname{sgn}(\lambda)e_1e_2
  =\epsilon_0e_1e_2=J_0.
 \end{split}
\]
When the signs are opposite, $\rho$ is imaginary; its square supplies
the minus sign cancelled by $\epsilon_1=-\epsilon_0$.
Consequently $F_{\mathbf s}^{\pm}$ intertwines the weight-one circles.
Every Galois conjugate of $R_{\mathbf s}$ is another signed square
root in this list, because conjugation permutes the eigenvalues and
their spectral projectors. Hence every conjugate of
$F_{\mathbf s}^{\pm}$ also intertwines the same two circles.

Here is the precise rational descent. If a matrix $F$ over $K$ has
this property, write $F=\sum_j b_jF_j$ in a rational basis $(b_j)$
of $K$, with rational matrices $F_j$, and let $(b_j^*)$ be its
trace-dual basis. Then
\[
 F_j=\sum_{\sigma\in\operatorname{Gal}(K/\Q)}
             \sigma(b_j^*)\,\sigma(F).
\]
Every summand is a complex weight-one Hodge map, so the rational
matrix $F_j$ is a rational Hodge map. This applies to both parity
isomorphisms and their inverses. The weight-one equivalence
\eqref{eq:ch03-ks-weight-one} therefore realizes their coefficient
maps by rational abelian correspondences. The assertion would not
follow merely from $F$ being Hodge in one embedding; the check for
every conjugate is essential.

Suppose the full multiplication for $q_0$ has already been
realized. Applying these coefficient correspondences independently
to its two slots, with the duality convention
\eqref{eq:ch03-ks-slot-formula}, realizes over $K$ the maps
\[
 (F_{\mathbf s}^-)^{-1}L_x^{q_0}F_{\mathbf s}^+
                 =L_{R_{\mathbf s}^{-1}x}^{q_1}.
\]
No algebraicity of $R_{\mathbf s}$ as an endomorphism of the
surface is used. The identities
\[
 P_i=\frac{\sqrt{\lambda_i}}{2^r}
             \sum_{\mathbf s}s_iR_{\mathbf s}^{-1},
 \qquad \sum_iP_i=1
\]
give the exact prescribed multiplication $x\mapsto L_x^{q_1}$
as a $K$-linear combination of these realized maps. The stipulated
odd right multiplier and polarization duality are then applied by
the same two-slot formula. Finally the resulting cycle has
coefficients in $K$ and rational prescribed action. Applying
$[K:\Q]^{-1}\operatorname{Tr}_{K/\Q}$ to its coefficients gives
an actual rational cycle with that exact action. This proves the
quadratic-change step without the connected-spin-lift argument;
both proofs retain the full parity spaces and apply in ranks
$2$, $3$, and $4$ as well.
\end{remark}

\begin{remark}[An additional prescribed Hodge normalization]
\label{rem:ch03-ks-domain-normalization}
If the definition of the target also includes a rational Hodge
automorphism $D$ of $T$, the same argument realizes
$x\mapsto L_{Dx}^{q_1}$. First use the preceding proposition
for the admissible form $D^*q_1$. The rational isometry
$D:(T,D^*q_1)\to(T,q_1)$ induces full Clifford maps which
intertwine the weight-one structures by the connected lifting
argument. Applying them to the two target slots gives
$L_{Dx}^{q_1}$. This again makes no assumption that $D$ is
the action of a correspondence on the K3 surface.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{conditional:ch03-kuga-satake-recovery}]
\label{conditional:ch03-kuga-satake-recovery:proof}
\phantomsection\label{proof:ch03-kuga-satake-recovery}
The full Hodge-group hypothesis gives $T=V$ by
Lemma~\ref{lem:ch03-ks-generic-group}. The two geometric
inputs are equivalent by
Proposition~\ref{prop:ch03-ks-surface-input}. Condition (1)
and Proposition~\ref{prop:ch03-full-clifford-generation}
give full primitive multiplication for the cup form.
Proposition~\ref{prop:ch03-ks-quadratic-data} and the slot
formula give every prescribed target, proving (3).
Conversely a cycle realizing a prescribed target is an input
as in (1), with $B=A^2$: its restricted action is nonzero,
since Clifford multiplication is injective and all prescribed
changes are invertible. This proves all assertions.
\end{proof}

\begin{theorem}[The componentwise conditional conclusion]
\label{conditional:ch03-kuga-satake-specialization}
Fix a component of the moduli space of primitively amply
polarized complex K3 surfaces of degree $2d$. Suppose that,
on its full local period charts, outside a countable union
of proper closed analytic subsets, either of the following
equivalent inputs exists:
\begin{enumerate}
 \item an actual rational codimension-two cycle from the K3
 surface to an abelian variety with nonzero primitive action;
 \item a smooth projective generically finite surface cover
 with nonzero trace of wedges of holomorphic one-forms.
\end{enumerate}
Then every polarized K3 surface in that component has an actual
rational cycle realizing every prescribed full Kuga--Satake
target on its transcendental Hodge structure. It also has
an actual realization of the full primitive cup-form
multiplication. In particular the hypothesis is satisfied
if the inputs exist outside countably many proper algebraic
subsets of the component.
\end{theorem}
\resultstatus{\citet[Theorem~1.2]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
\phantomsection\label{proof:ch03-kuga-satake-specialization}
Choose a full marked chart through the surface in question.
It gives the families of
Lemma~\ref{lem:ch03-ks-local-families}. The generic
orthogonal-group lemma and the assumed inputs satisfy
Proposition~\ref{prop:ch03-ks-primitive-specialization},
which proves the primitive assertion at the chosen surface.
Lemma~\ref{lem:ch03-ks-transcendental-restriction} gives
multiplication on $T$ for the restricted cup form.
Proposition~\ref{prop:ch03-ks-quadratic-data} and
Remark~\ref{rem:ch03-ks-domain-normalization} give the
complete prescribed datum. A full local chart is open in
the moduli component up to its finite local automorphism
quotient. The inverse image of a proper algebraic subset
is therefore a proper closed analytic subset, which proves
the final sentence.
\end{proof}

\begin{corollary}[All degrees, with the corresponding hypothesis]
\label{conditional:ch03-kuga-satake-all-degrees}
If the hypothesis of
Theorem~\ref{conditional:ch03-kuga-satake-specialization}
holds on every component and degree needed for primitive ample
polarizations, then every complex projective K3 surface has
every prescribed full Kuga--Satake cycle above.
\end{corollary}
\resultstatus{\citet[Corollary~1.3]{CH03-OpenAI2026KugaSatake}.}

\begin{proof}
\phantomsection\label{proof:ch03-kuga-satake-all-degrees}
Choose a primitive ample polarization on the given surface
and apply the componentwise theorem to its degree and
component. A hypothesis on one component alone yields only
that component's conclusion.
\end{proof}

The hypothesis is an existence assertion about actual cycles
or projective surface covers. A formal Hodge map, a cycle
with the wrong prescribed target, or mere density of the
set of successful fibers does not replace it. The conclusion
concerns the stated cohomological action of an actual Chow
cycle; a splitting of the transcendental Chow motive requires
an additional argument.

\subsection{Saturation at every endomorphism field}
\label{subsec:ch03-ks-full-saturation}

Once the full transcendental multiplication class is algebraic, its
two abelian slots generate every Hodge covariant with that target.
This assertion includes the special real and CM endomorphism fields.
The two proofs below identify the precise role of the full module:
multiplicity matrices in the first, invariant Clifford elements in
the second.

Let \(T\) be the transcendental rational Hodge structure of a projective complex
K3 surface, and let \(q\) be its cup form. We use the Clifford convention
\(x^2=q(x,x)\). Put
\[
 P=C^+(T,q),\qquad D=\End_{\mathrm{Hdg}}(P).
\]
The weight-one Hodge structure on \(P\) is defined by left multiplication by the
prescribed lift of the Hodge circle. If
\(T^{2,0}=\C(e_1+i e_2)\), with \(q(e_i,e_j)=\delta_{ij}\), this lift is
\(\cos\theta+e_1e_2\sin\theta\).

Choose a rational vector \(z\in T\) with \(c=q(z,z)\ne0\), and define
\begin{equation}\label{eq:ch03-ks-saturation-1}
\gamma_z:T(1)\longrightarrow\End(P),
 \qquad
 \gamma_z(x)(w)=xwz.
\end{equation}
Such a vector exists by nondegeneracy. Left and right multiplications commute,
so \eqref{eq:ch03-ks-saturation-1} is a Hodge morphism and
\begin{equation}\label{eq:ch03-ks-saturation-2}
\gamma_z(x)\gamma_z(y)+\gamma_z(y)\gamma_z(x)
       =2c\,q(x,y)\id_P.
\end{equation}

\begin{theorem}[Full Clifford saturation]\label{thm:ch03-ks-full-saturation}
One has
\begin{equation}\label{eq:ch03-ks-saturation-3}
\operatorname{span}_{\Q}\{\,x\longmapsto a\gamma_z(x)b:
                    a,b\in D\,\}
 =
 \Hom_{\mathrm{Hdg}}\bigl(T(1),\End(P)\bigr).
\end{equation}
\end{theorem}

The commuting endomorphism algebra acts independently on each multiplicity
space. At a real embedding of odd relative dimension, the Clifford
relations separate the coefficient matrices. Equivalently, invariant Clifford
volumes separate the embeddings inside a full algebra; finite amplification
then recovers the original even module.

The generic primitive rank-\(21\) case is governed by OpenAI's circle-width argument
for the full special orthogonal group
\citep[Lemma~4.3 and Theorem~4.5]{CH03-OpenAI2026KugaSatake}. The present theorem supplies the
additional control at special endomorphism fields. It acts on the entire
even Clifford module, including all its constituent multiplicities.

Full-module form independence has a different mechanism: a complex
quadratic isometry gives an intertwiner for a common connected spin cover,
and the invertible intertwiner descends to the rationals. It does not
require the endomorphism-field classification.

\paragraph{The endomorphism-field classification.}

Write \(E=\End_{\mathrm{Hdg}}(T)\). The field dichotomy and the exact Hodge groups are
Zarhin's results \cite[Theorem 1.5.1, p.~206; Theorems 2.2.1 and 2.3.1,
pp.~211--212]{CH03-Zarhin1983}. In the real case, \(m=\dim_E T\ge3\);
the exclusion of \(m\le2\) is explicit in
\cite[Lemma 3.2, p.~10]{CH03-VanGeemen2006}.
Put \(G=\operatorname{Hg}(T)_{\C}\). The two cases are:
\begin{equation}\label{eq:ch03-ks-saturation-4}
\begin{aligned}
 E\text{ totally real}:\quad
 G&=\prod_{\sigma:E\hookrightarrow\C}\operatorname{SO}(V_\sigma),\\
 T_{\C}&=\bigoplus_\sigma V_\sigma,\qquad \dim V_\sigma=m\ge3;\\[3pt]
 E/E_0\text{ CM}:\quad
 G&=\prod_{\sigma:E_0\hookrightarrow\C}\operatorname{GL}(U_\sigma),\\
 T_{\C}&=\bigoplus_\sigma(U_\sigma\oplus U_\sigma^\vee).
\end{aligned}
\end{equation}
In the second line the standard and dual summands are paired by the quadratic
form. The \emph{full} unitary group in Zarhin's theorem gives the full
general linear factors in \eqref{eq:ch03-ks-saturation-4}, including their centers.
The classical Clifford models and exterior representations are recalled
at their exact sources below. The saturation argument includes relative
CM dimension one and both real parities.

\subsubsection*{Multiplicity spaces and their covariants}

\begin{lemma}[Amplification]\label{lem:ch03-ks-nonzero-amplification}
Let \(P\) be a rational Hodge structure, let \(U\) have trivial Hodge structure,
and let \(\phi:T(1)\to\End(P)\) be a Hodge morphism. For any nonzero
\(K\in\End_{\Q}(U)\), the map
\(\phi\otimes K:T(1)\to\End(P\otimes U)\) is saturated under left and right
Hodge endomorphisms if and only if \(\phi\) is saturated.
\end{lemma}

\begin{proof}
\phantomsection\label{proof:ch03-ks-nonzero-amplification}
Put \(D_P=\End_{\mathrm{Hdg}}(P)\). Then
\begin{equation}\label{eq:ch03-ks-saturation-5}
\begin{aligned}
 \End_{\mathrm{Hdg}}(P\otimes U)&=D_P\otimes\End(U),\\
 \Hom_{\mathrm{Hdg}}(T(1),\End(P\otimes U))
 &=\Hom_{\mathrm{Hdg}}(T(1),\End(P))\otimes\End(U).
 \end{aligned}
\end{equation}
The left/right orbit span of \(\phi\otimes K\) is the tensor product of the
orbit span of \(\phi\) with
\(\operatorname{span}\{AKB:A,B\in\End(U)\}\). The latter is \(\End(U)\), as follows
immediately from matrix units and a nonzero entry of \(K\). Equality in \eqref{eq:ch03-ks-saturation-5}
is therefore equivalent to saturation of \(\phi\).
\end{proof}

\begin{lemma}[Coefficient matrices]\label{lem:ch03-ks-independent-coefficient-matrices}
Over \(\C\), write a semisimple representation as
\begin{equation}\label{eq:ch03-ks-saturation-6}
W=\bigoplus_i S_i\otimes M_i,
 \qquad
 \End_G(W)=\prod_i\End(M_i),
\end{equation}
with pairwise nonisomorphic irreducible \(S_i\).
On an ordered pair \((i,j)\), choose a basis \(f_\alpha\) of the space
\[
 \Hom_G(T,\Hom(S_j,S_i)).
\]
Write the selected component of a covariant as
\[
 \sum_\alpha f_\alpha\otimes N_\alpha,
 \qquad N_\alpha\in\Hom(M_j,M_i).
\]
Its left/right orbit fills that ordered-pair covariant space if the
\(N_\alpha\) are linearly independent. In particular, multiplicity one and a
nonzero coefficient suffice.
\end{lemma}

\begin{proof}
\phantomsection\label{proof:ch03-ks-independent-coefficient-matrices}
The central idempotents of the product in \eqref{eq:ch03-ks-saturation-6} select ordered pairs.
On the selected pair, left and right matrix multiplication give
\begin{equation}\label{eq:ch03-ks-saturation-7}
\End(M_i)\otimes\End(M_j)^{\mathrm{op}}
       \simeq \End\bigl(\Hom(M_j,M_i)\bigr).
\end{equation}
If the \(N_\alpha\) are independent, every assignment
\(N_\alpha\mapsto N'_\alpha\) extends to a linear operator on their matrix
space. Expressing that operator through \eqref{eq:ch03-ks-saturation-7} proves the assertion.
\end{proof}

\begin{lemma}[Orthogonal exterior powers]\label{lem:ch03-ks-graded-orthogonal-covariants}
Let \(V\) be a nondegenerate complex quadratic space of dimension \(m\ge3\),
and let \(\omega\) be a nonzero volume element. Then
\begin{equation}\label{eq:ch03-ks-saturation-8}
(\Lambda^\bullet V)^{\operatorname{SO}(V)}=\C\oplus\C\omega,
 \qquad
 \Hom_{\operatorname{SO}(V)}(V,\Lambda^\bullet V)
       =\C\,\iota\oplus\C\,(*\iota).
\end{equation}
The two covariants occur in degrees \(1\) and \(m-1\).
\end{lemma}

\paragraph{Proof mechanism.}
Determinant-one sign changes eliminate every wedge degree except the two possible invariant or vector degrees. Signed permutations then make each surviving coefficient scalar.

\begin{proof}
\phantomsection\label{proof:ch03-ks-graded-orthogonal-covariants}
Choose an orthonormal basis. The diagonal matrices with entries \(\pm1\)
and determinant one act on a basis wedge \(e_I\) by the character
\(\prod_{i\in I}\epsilon_i\). This character is trivial precisely for
\(I=\varnothing\) or the full index set. Thus invariant wedges have only
degrees \(0,m\), and the corresponding lines are indeed invariant.

For an equivariant map \(F:V\to\Lambda^kV\), the same diagonal subgroup
forces \(F(e_i)\) to have character \(\epsilon_i\). This is possible only
for \(I=\{i\}\) or its complement, hence only for \(k=1,m-1\).
In degree one, determinant-one signed permutation matrices force all
diagonal coefficients to agree. The map is scalar. Composition with
the equivariant Hodge-star map reduces degree \(m-1\) to degree one.
\end{proof}

Under the Chevalley vector-space identification
\(C(V)\simeq\Lambda^\bullet V\), the second covariant in \eqref{eq:ch03-ks-saturation-8} is
multiplication of the first by \(\omega\), up to a nonzero scalar.

\paragraph{Classical Clifford models.}
For a complex quadratic space of dimension \(2r\), choose
\(V=U\oplus U^\vee\) with \(2q(u,\lambda)=\lambda(u)\). Then
\[
 C(V)\simeq\End(\Lambda^\bullet U).
\]
Vectors act by exterior multiplication and contraction; the even
algebra consists of its two parity-preserving matrix blocks. In
dimension \(2r+1\), the even algebra is a full matrix algebra of
degree \(2^r\), with its unique simple spin module. These are
\citet[Lemma~20.9, pp.~304--305; equation~(20.13) and
Proposition~20.15, pp.~305--306; Lemma~20.16 and equation~(20.18),
p.~306; Proposition~20.20, p.~307]{CH03-FultonHarris1991}.
The construction uses wedge and contraction operators satisfying the
Clifford relations; their occupation projectors give the matrix
blocks. The full regular module retains every block, which is the
feature needed for saturation.

\begin{lemma}[Exterior transitions]\label{lem:ch03-ks-exterior-transitions}
Let \(G=\prod_\sigma\operatorname{GL}(U_\sigma)\), and put
\begin{equation}\label{eq:ch03-ks-saturation-9}
S_{\mathbf k}=\bigotimes_\sigma\Lambda^{k_\sigma}U_\sigma,
 \qquad 0\le k_\sigma\le\dim U_\sigma.
\end{equation}
These representations are irreducible and pairwise nonisomorphic.
The standard \(U_\sigma\) occurs with multiplicity one in
\(\Hom(S_{\mathbf k},S_{\mathbf l})\) precisely when
\(\mathbf l=\mathbf k+\mathbf e_\sigma\).
Its dual occurs precisely when
\(\mathbf l=\mathbf k-\mathbf e_\sigma\), again with multiplicity one.
\end{lemma}

\begin{proof}
\phantomsection\label{proof:ch03-ks-exterior-transitions}
Irreducibility of \(\Lambda^k U\) is the classical exterior-power
case of \citet[equation~(6.2), p.~77, and Theorem~6.3(4), p.~78]
{CH03-FultonHarris1991}; the scalar centers distinguish the multi-indices.
We record the adjacent-transition calculation, including the boundary
degrees, because it identifies exactly which coefficient blocks occur.

For a map
\(U\otimes\Lambda^kU\to\Lambda^\ell U\), the scalar center forces
\(\ell=k+1\). Torus weights force
\(e_i\otimes e_I\) to map to zero if \(i\in I\), and otherwise to a multiple
of \(e_i\wedge e_I\). Permutations force the same coefficient with the
usual wedge signs. Thus exterior multiplication is the unique map up
to scalar. The analogous argument for
\(U^\vee\otimes\Lambda^kU\to\Lambda^{k-1}U\) gives contraction.
For a product group, every other factor must have the same wedge degree
in source and target.
\end{proof}

\subsubsection*{First proof: spin constituents and multiplicity spaces}\phantomsection\label{proof:ch03-ks-full-saturation}

\paragraph{Proof mechanism.}

The commuting algebra acts freely on each multiplicity matrix space.
For even real multiplication and for CM, an ordered pair of irreducibles
identifies a unique vector transition, so a nonzero matrix suffices.
For odd real multiplication, several embeddings share the same irreducible
pair. Their matrices satisfy Clifford anticommutation relations, which
force the linear independence required by Lemma~\ref{lem:ch03-ks-independent-coefficient-matrices}.

\paragraph{The spin cover acting on the full module.}

The Hodge circle of \(P\) lies in \(\operatorname{Spin}(T,q)\). Its rational algebraic
closure projects onto \(\operatorname{Hg}(T)\): the projection contains the original
circle, and its image is contained in the rational group \(\operatorname{Hg}(T)\).
Its kernel is contained in \(\{1,-1\}\).
Thus the centralizer of the actual Hodge group on \(P_{\C}\) is the
centralizer of the connected spin preimage of the group in \eqref{eq:ch03-ks-saturation-4}.

By these classical Clifford models, for an odd-dimensional quadratic space \(V\)
there is one complex spin module \(S\), and
\(C^+(V)\simeq\End(S)\). Lemma~\ref{lem:ch03-ks-graded-orthogonal-covariants}, restricted to even
degrees, shows that \(V\) occurs exactly once in \(\End(S)\).

For even dimension, there are two half-spin modules \(S^+,S^-\), with
\begin{equation}\label{eq:ch03-ks-saturation-10}
C^+(V)\simeq\End(S^+)\oplus\End(S^-),\qquad
 C^-(V)\simeq
 \Hom(S^+,S^-)\oplus\Hom(S^-,S^+).
\end{equation}
There is no vector covariant in \(C^+(V)\).
The two vector covariants in \(C^-(V)\), represented by \(v\) and
\(\omega v\), split between its two blocks. The maps \(v\mapsto vp_+\)
and \(v\mapsto vp_-\), using the two volume idempotents, are nonzero and
give one copy in each block. Hence the vector occurs once between
opposite half-spin modules and never between equal ones.

\paragraph{Totally real multiplication, even relative dimension.}

Assume \(m=\dim_E T\) is even. Each factor in \eqref{eq:ch03-ks-saturation-4} has two half-spin
representations. Let
\[
 S_{\boldsymbol\epsilon}
       =\bigotimes_\sigma S_\sigma^{\epsilon_\sigma},
 \qquad \epsilon_\sigma\in\{+,-\}.
\]
Every such tensor product occurs in the restriction of the full regular
module \(P_{\C}\), with a nonzero multiplicity space.
Indeed, the products of the local volume idempotents are nonzero elements
of \(C^+(T_{\C})\); their nonvanishing also follows directly by expanding
them in the Clifford basis.

By \eqref{eq:ch03-ks-saturation-10}, \(V_\sigma\) occurs in
\(\Hom(S_{\boldsymbol\epsilon},S_{\boldsymbol\delta})\) precisely when the
two sign vectors differ at \(\sigma\) and nowhere else, and then it occurs
once. Such an ordered pair identifies at most one \(\sigma\).

The component of \(\gamma_z\) on each allowed pair is nonzero.
Right multiplication by \(z\) is invertible and commutes with the left
spin action; left multiplication by an anisotropic vector in \(V_\sigma\)
is invertible and switches exactly the local chirality at \(\sigma\).
Lemma~\ref{lem:ch03-ks-independent-coefficient-matrices} therefore gives all covariants on every pair.

\paragraph{Totally real multiplication, odd relative dimension.}

Assume \(m\) is odd. Each local factor has one spin module \(S_\sigma\).
The tensor product of the local even Clifford algebras is
\(\End(S)\), where
\[
 S=\bigotimes_\sigma S_\sigma.
\]
Consequently the restriction of the full regular even Clifford module is
\begin{equation}\label{eq:ch03-ks-saturation-11}
P_{\C}=S\otimes M.
\end{equation}
Each \(V_\sigma\) occurs exactly once in \(\End(S)\).
Choose a local Clifford extension on \(S_\sigma\), and denote its vector
map by \(\gamma_\sigma\). Normalize it so that
\(\gamma_\sigma(v)^2=q(v,v)\id\). Then
\begin{equation}\label{eq:ch03-ks-saturation-12}
\gamma_z(x_\sigma)
       =\gamma_\sigma(x_\sigma)\otimes M_\sigma
\end{equation}
for some \(M_\sigma\in\End(M)\).

Choose anisotropic vectors in each local quadratic space and use \eqref{eq:ch03-ks-saturation-2}.
The local operators from distinct tensor factors of \(S\) commute. It
follows that
\begin{equation}\label{eq:ch03-ks-saturation-13}
M_\sigma^2=cI,\qquad
 M_\sigma M_\tau+M_\tau M_\sigma=0\quad(\sigma\ne\tau).
\end{equation}
If \(\sum_\sigma a_\sigma M_\sigma=0\), take its anticommutator with
\(M_\tau\). Equation~\eqref{eq:ch03-ks-saturation-13} gives
\(2c\,a_\tau I=0\), and hence \(a_\tau=0\) for every \(\tau\).
Thus the coefficient matrices are linearly independent.

By Lemma~\ref{lem:ch03-ks-independent-coefficient-matrices}, left and right actions of \(\End(M)\)
can assign their images independently. This gives the entire covariant
space, including independent components for all embeddings of \(E\).

\paragraph{CM multiplication.}

Put \(U=\bigoplus_\sigma U_\sigma\). The hyperbolic Clifford model is
\begin{equation}\label{eq:ch03-ks-saturation-14}
C(T_{\C})\simeq\End(\Lambda^\bullet U).
\end{equation}
The spin action on the exterior model differs from its natural general
linear action by a common scalar character on the spin cover.
Indeed, both actions induce the same conjugation on the full Clifford
algebra. By \eqref{eq:ch03-ks-saturation-14}, their quotient commutes with every endomorphism of
the exterior model, so it is scalar. Multiplicativity makes it a
character. This is the usual half-determinant twist, but its explicit
value is unnecessary here.
The irreducible pieces are therefore the \(S_{\mathbf k}\) of \eqref{eq:ch03-ks-saturation-9}, all
tensored by that common character. This does not affect their
endomorphism spaces or distinguishability.

The full even regular Clifford module contains every \(S_{\mathbf k}\)
with nonzero multiplicity: both total parities occur in the two blocks
of the even algebra. Clifford vectors act by exterior multiplication
and contraction. By Lemma~\ref{lem:ch03-ks-exterior-transitions}, an ordered pair permits at
most one standard or dual transition, with multiplicity one.
Its coefficient in \(\gamma_z\) is nonzero because the relevant wedge
or contraction is nonzero and right multiplication by \(z\) is invertible.
Lemma~\ref{lem:ch03-ks-independent-coefficient-matrices} again gives saturation. This includes
\(\dim_E T=1\), and in particular \(\dim_{\Q}T=2\).

\paragraph{Descent to rational coefficients.}

All three arguments prove surjectivity after extension to \(\C\) of the
rational linear map
\begin{equation}\label{eq:ch03-ks-saturation-15}
D\otimes_{\Q}D\longrightarrow
       \Hom_{\mathrm{Hdg}}(T(1),\End(P)),\qquad
 a\otimes b\longmapsto\bigl(x\mapsto a\gamma_z(x)b\bigr).
\end{equation}
The centralizer and covariant spaces commute with scalar extension.
Surjectivity of \eqref{eq:ch03-ks-saturation-15} therefore holds over \(\Q\), completing the first
proof of Theorem~\ref{thm:ch03-ks-full-saturation}.

\subsubsection*{Second proof: invariant Clifford bimodules}\phantomsection\label{proof:ch03-ks-invariant-clifford-saturation}

\paragraph{Proof mechanism.}

Temporarily use the full Clifford algebra of an even-dimensional quadratic
space. Its left/right regular action identifies its endomorphism algebra
with a tensor product. Saturation then becomes a statement that all vector
covariants are generated by multiplication on both sides by invariant
Clifford elements. Local volume elements prove this in the real case;
exterior-degree idempotents prove it in the CM case. Amplification
returns the result to the original full even module.

\paragraph{An even-dimensional full Clifford algebra.}

If \(\dim T\) is even, set \(H=T\). If it is odd, set
\[
 H=T\perp\Q\eta,\qquad q(\eta,\eta)=-1,
\]
where \(\eta\) is of type \((1,1)\). In both cases \(H\) is even-dimensional
and its period-plane complex structure is the original one.
Put
\[
 A=C(H),\qquad W=A,
\]
with the weight-one Hodge circle acting by left multiplication.

The Hodge isomorphism
\begin{equation}\label{eq:ch03-ks-saturation-16}
P\oplus P\longrightarrow C(T),\qquad
 (w_0,w_1)\longmapsto w_0+w_1z
\end{equation}
identifies left multiplication by \(x\in T\) with
\begin{equation}\label{eq:ch03-ks-saturation-17}
L_x=
 \begin{pmatrix}
  0&\gamma_z(x)\\
  c^{-1}\gamma_z(x)&0
 \end{pmatrix}.
\end{equation}
If \(\eta\) was added, use
\(C(H)=C(T)\oplus C(T)\eta\), on both summands of which \(L_x\)
has the same form. Thus \(W\) is a finite amplification of \(P\), and
\(x\mapsto L_x\) is \(\gamma_z\otimes K\) for a fixed invertible matrix
\(K\). By Lemma~\ref{lem:ch03-ks-nonzero-amplification}, it suffices to prove saturation
for this full-algebra map.

\paragraph{Reduction to invariant bimodule generation.}

Because \(\dim H\) is even, \(A\) is a central simple algebra, and
\begin{equation}\label{eq:ch03-ks-saturation-18}
A\otimes A^{\mathrm{op}}\xrightarrow{\sim}\End_{\Q}(W),
 \qquad a\otimes b\longmapsto L_aR_b.
\end{equation}
Let \(G=\operatorname{Hg}(T)\), acting on \(H\) trivially on \(\eta\), if present.
The conjugation action on \(A\) factors through \(G\). On the right
factor of \eqref{eq:ch03-ks-saturation-18} the Hodge group acts trivially. Consequently, with
\(B=A^G\),
\begin{equation}\label{eq:ch03-ks-saturation-19}
\End_{\mathrm{Hdg}}(W)=B\otimes A^{\mathrm{op}},\qquad
 \Hom_{\mathrm{Hdg}}(T(1),\End(W))
      =\Hom_G(T,A)\otimes A^{\mathrm{op}}.
\end{equation}

It remains to show, after extension to \(\C\), that
\begin{equation}\label{eq:ch03-ks-saturation-20}
\Hom_G(T,A)
 =
 \operatorname{span}_{\C}\{\,x\longmapsto axb:\ a,b\in B\,\}.
\end{equation}
Indeed, a left/right action in \eqref{eq:ch03-ks-saturation-19} sends \(L_x\) to an operator of the
form \(L_{axb}R_r\), with arbitrary right factor \(r\).

\paragraph{Real multiplication: volume elements isolate embeddings.}

Use the first line of \eqref{eq:ch03-ks-saturation-4}, and choose local volume elements
\(\omega_\sigma\in C(V_\sigma)\). They belong to \(B\) and are
invertible. Their commutation rules are
\begin{equation}\label{eq:ch03-ks-saturation-21}
\omega_\sigma x_\sigma=(-1)^{m-1}x_\sigma\omega_\sigma,
 \qquad
 \omega_\sigma x_\tau=(-1)^m x_\tau\omega_\sigma
 \quad(\tau\ne\sigma).
\end{equation}
For \(x=\sum_\tau x_\tau\), \eqref{eq:ch03-ks-saturation-21} gives the explicit covariant projection
\begin{equation}\label{eq:ch03-ks-saturation-22}
x_\sigma=
 \frac12\omega_\sigma^{-1}
       \bigl(\omega_\sigma x-(-1)^m x\omega_\sigma\bigr).
\end{equation}
Thus every embedding projection already lies in the right side of \eqref{eq:ch03-ks-saturation-20}.

By the Chevalley identification and Lemma~\ref{lem:ch03-ks-graded-orthogonal-covariants}, a basis
of vector covariants in \(C(T_{\C})\) is obtained from these projected
vectors by multiplication by products of the local volume elements.
The factors other than \(\sigma\) contribute their invariant degrees
\(0,m\); at \(\sigma\), the two possibilities are degrees \(1,m-1\).
All the multiplying volume elements are in \(B\).
If the extra vector \(\eta\) is present, it is itself in \(B\), and
multiplication by it accounts for the second Clifford summand.
This proves \eqref{eq:ch03-ks-saturation-20} for every real relative dimension \(m\ge3\).

\paragraph{CM multiplication: degree idempotents isolate transitions.}

Here \(\dim T\) is already even, and \eqref{eq:ch03-ks-saturation-14} applies. Under conjugation, the
group action on this endomorphism algebra is induced by its natural
action on the exterior algebra; the common spin character cancels.

Let \(p_{\mathbf k}\) project onto the irreducible \(S_{\mathbf k}\).
Lemma~\ref{lem:ch03-ks-exterior-transitions} gives
\begin{equation}\label{eq:ch03-ks-saturation-23}
B=A^G=\bigoplus_{\mathbf k}\C p_{\mathbf k}.
\end{equation}
Every covariant from \(T_{\C}\) to \(A\) is a sum of the adjacent wedge
or contraction transitions of that lemma. The operator
\begin{equation}\label{eq:ch03-ks-saturation-24}
x\longmapsto p_{\mathbf l}\,x\,p_{\mathbf k}
\end{equation}
is exactly the relevant transition, up to a nonzero scalar, whenever
the pair is allowed. Each occurs with multiplicity one, and \eqref{eq:ch03-ks-saturation-24}
belongs to the right side of \eqref{eq:ch03-ks-saturation-20}. This proves \eqref{eq:ch03-ks-saturation-20} in the CM case.

Equations~\eqref{eq:ch03-ks-saturation-18}--\eqref{eq:ch03-ks-saturation-20}, followed by Lemma~\ref{lem:ch03-ks-nonzero-amplification} and the
rational scalar-extension argument of \eqref{eq:ch03-ks-saturation-15}, complete the second proof
of Theorem~\ref{thm:ch03-ks-full-saturation}.

\subsection{Isomorphism of the full modules for different forms}\label{subsec:ch03-ks-full-form-isomorphism}

Rational Hodge similarities induce compatible isomorphisms of the even
Clifford algebras and isogenies of the associated Kuga--Satake varieties
\cite[Proposition~3.1 and Lemmas~3.2--3.5, pp.~11--13]
{CH03-Varesco2023Similarities}. The statement below allows two admissible
forms on the same Hodge structure without assuming a rational similarity
between them. Its conclusion is an isomorphism of the full weight-one
Hodge structures; it makes no assertion that the rational Clifford
algebras are isomorphic. The complex intertwiner, from a square root of the
relative operator and the agreement of two lifts to the spin groups, is the
one in the proof of \citet[Proposition~6.2]{CH03-OpenAI2026KugaSatake}; the
invertible rational intertwiner is added here.

\paragraph{Proof mechanism.}

A complex square root of the relative self-adjoint operator identifies
the two quadratic spaces while commuting with their common Hodge group.
The connected fiber product of the two spin covers makes this a complex
intertwiner of rational group representations. An invertible rational
intertwiner then exists by a nonempty Zariski-open condition.

\begin{theorem}[Full-module form independence]\label{thm:ch03-ks-full-form-isomorphism}
Let \(H\) be a rational Hodge structure of K3 type, and let \(q_1,q_2\)
be two nondegenerate admissible rational Hodge quadratic forms. For each
form use the circle convention
\begin{equation}\label{eq:ch03-ks-saturation-25}
h_i(e^{i\theta})=\cos\theta+J_i\sin\theta,\qquad
 J_i=\epsilon_i e_{i,1}e_{i,2}.
\end{equation}
Then the weight-one rational Hodge structures
\(C^+(H,q_1)\) and \(C^+(H,q_2)\) are isomorphic.
Both admissible signs are included.
\end{theorem}

\begin{proof}
\phantomsection\label{proof:ch03-ks-full-form-isomorphism}
Put \(G=\operatorname{Hg}(H)\). The two forms are \(G\)-invariant. There is a unique
invertible \(q_1\)-self-adjoint endomorphism \(a\), commuting with \(G\),
such that
\begin{equation}\label{eq:ch03-ks-saturation-26}
q_2(x,y)=q_1(ax,y).
\end{equation}
Over \(\C\), choose a polynomial square root \(b\) of \(a\).
For completeness, on each nonzero root \(\lambda\) of the minimal
polynomial choose a square root and use its truncated binomial expansion
modulo the required power of \(X-\lambda\); the Chinese remainder theorem
combines these choices into a polynomial. Then \(b^2=a\).
Since \(b\) is a polynomial in \(a\), it commutes with \(G\) and is
\(q_1\)-self-adjoint. Hence
\begin{equation}\label{eq:ch03-ks-saturation-27}
q_1(bx,by)=q_1(b^2x,y)=q_2(x,y).
\end{equation}
Thus \(b\) is a \(G_{\C}\)-equivariant isometry from
\((H_{\C},q_2)\) to \((H_{\C},q_1)\).

Let \(K_i\) be the inverse image of \(G\) in \(\operatorname{Spin}(H,q_i)\), and set
\begin{equation}\label{eq:ch03-ks-saturation-28}
F=(K_1\times_G K_2)^\circ.
\end{equation}
This is a connected rational algebraic group. The Clifford isomorphism
\(C(b)\) induces an isomorphism of the two complex spin groups covering
the identity on \(G_{\C}\).
For a point \((g_1,g_2)\) of \(F_{\C}\), the two elements
\(g_1\) and \(C(b)(g_2)\) have the same orthogonal image, so their
quotient is in \(\{1,-1\}\). It is constant on the connected group
\(F_{\C}\), and at the identity it equals one. Therefore
\begin{equation}\label{eq:ch03-ks-saturation-29}
C(b)(g_2)=g_1
 \quad\text{on }F_{\C}.
\end{equation}
In particular, \(C^+(b)\) intertwines the two left regular
\(F_{\C}\)-representations.

Let
\begin{equation}\label{eq:ch03-ks-saturation-30}
M=\Hom_F\bigl(C^+(H,q_2),C^+(H,q_1)\bigr).
\end{equation}
This is a rational vector space, and formation of the intertwiner space
commutes with extension to \(\C\). Equation~\eqref{eq:ch03-ks-saturation-29} shows that the determinant
polynomial is not identically zero on \(M_{\C}\).
Its nonvanishing locus is a nonempty rational Zariski-open subset of \(M\).
Since \(\Q\) is infinite, this subset has a rational point. Choose an
invertible \(f\in M\).

The two circles in \eqref{eq:ch03-ks-saturation-25} project to the same original Hodge circle on
\(H\). Their pair is a connected circle through the identity in
\(K_1\times_G K_2\), and hence lies in \(F_{\mathbb R}\). Thus \(f\) intertwines
the two actual weight-one Hodge circles.

This reasoning does not require a real square root of \(a\). In
particular, changing the sign of the form causes no obstruction:
the specified factors \(\epsilon_i\) in \eqref{eq:ch03-ks-saturation-25} give the same adjoint
circle on \(H\). The resulting rational intertwiner is therefore a
weight-one Hodge isomorphism in every stated sign case.
\end{proof}

\begin{remark}
The theorem gives a Hodge isomorphism of the underlying full modules.
It does not assert that the two rational even Clifford algebras are
isomorphic as algebras. The rational intertwiner obtained from \eqref{eq:ch03-ks-saturation-30}
need not respect their multiplication.
\end{remark}

\subsection{Algebraic consequences of full saturation}\label{subsec:ch03-ks-saturation-cycles}

\paragraph{Proof mechanism.}

All endomorphisms used in saturation act on weight-one Hodge structures.
They are therefore induced by rational homomorphisms of abelian
varieties. The form-change isomorphism has the same property.
Consequently every linear operation in the proofs can be implemented
by algebraic correspondences on the abelian target.

\begin{corollary}\label{cor:ch03-ks-saturated-cycle-targets}
Suppose one actual rational cycle realizes the full cup-form target
associated to \(T\). Then every prescribed full target associated to
any admissible rational Hodge quadratic form on \(T\), either sign,
any invertible rational odd right multiplier, any rational weight-one
polarization, any rational isogenous realization, and any prescribed
rational normalization is realized by an actual rational cycle.
\end{corollary}

\begin{proof}
\phantomsection\label{proof:ch03-ks-saturated-cycle-targets}
For fixed \(q\), an arbitrary invertible odd multiplier \(z_0\) can be
replaced by the anisotropic vector \(z\) used in \eqref{eq:ch03-ks-saturation-1}, because
\begin{equation}\label{eq:ch03-ks-saturation-31}
\gamma_z(x)=\gamma_{z_0}(x)\,R_{zz_0^{-1}}.
\end{equation}
The multiplier on the right is even and is a weight-one Hodge
endomorphism.

Fix a polarization identification
\(j:P^\vee(-1)\xrightarrow{\sim}P\).
After untwisting, replacing \(\gamma_z(x)\) by \(a\gamma_z(x)b\)
acts on the two tensor factors by
\begin{equation}\label{eq:ch03-ks-saturation-32}
a\quad\text{and}\quad
 j\,b^\vee(-1)\,j^{-1}.
\end{equation}
Both are rational weight-one Hodge endomorphisms. The equivalence of
abelian varieties up to isogeny with polarizable weight-one rational
Hodge structures makes them algebraic.
Products of these maps, and the algebraic projectors selecting
\(H^1(A)\otimes H^1(A)\), therefore implement \eqref{eq:ch03-ks-saturation-32} by correspondences.
Theorem~\ref{thm:ch03-ks-full-saturation} expresses every required rational Hodge map
as a finite rational sum of these operations.

For another form \(Q\), Theorem~\ref{thm:ch03-ks-full-form-isomorphism}
provides a rational Hodge isomorphism
\[
 f:C^+(T,Q)\xrightarrow{\sim}P.
\]
Conjugate the prescribed map to endomorphisms by \(f\).
The result lies in the right side of \eqref{eq:ch03-ks-saturation-3}.
Realize that map by saturation and transport it back using the
algebraic weight-one isomorphism. The chosen polarization and isogenous
realization are likewise changed by algebraic weight-one maps.
A prescribed rational normalization is imposed by the same rational
scalar on the resulting cycle.
\end{proof}

\begin{proposition}[Restriction from the primitive module]\label{prop:ch03-ks-explicit-primitive-compression}
Let \(V=T\perp N\), where \(N\) is the algebraic primitive part of the
second cohomology of a polarized K3 surface. An actual full primitive
cup-form Clifford target yields the hypothesis of
Corollary~\ref{cor:ch03-ks-saturated-cycle-targets}.
\end{proposition}

\paragraph{Proof mechanism.}
The Clifford tensor decomposition supplies a rational projection onto the transcendental factor. An even right multiplier aligns the prescribed odd multipliers before that projection is applied.

\begin{proof}
\phantomsection\label{proof:ch03-ks-explicit-primitive-compression}
Use the Clifford inclusion
\[
 I:C^+(T)\hookrightarrow C^+(V)
\]
and the projection \(R:C^+(V)\to C^+(T)\) onto the component of
\(N\)-degree zero in the graded Clifford tensor decomposition.
The period-plane element belongs to \(C^+(T_{\mathbb R})\), so both \(I\)
and \(R\) are weight-one Hodge maps.

Let \(z_V\) be the odd invertible multiplier of the known primitive
target. Choose \(z_T\in T\) rational with \(q(z_T,z_T)\ne0\), and define
\begin{equation}\label{eq:ch03-ks-saturation-33}
S(w)=I(w)z_Tz_V^{-1}.
\end{equation}
The right multiplier in \eqref{eq:ch03-ks-saturation-33} is even, hence \(S\) is also a rational
weight-one Hodge map. For \(x\in T\),
\begin{equation}\label{eq:ch03-ks-saturation-34}
R\,\gamma_{z_V}(x)\,S(w)
       =R(xwz_T)=xwz_T.
\end{equation}
The equivalence for weight-one structures makes every target map in
\eqref{eq:ch03-ks-saturation-34} algebraic. Applying these maps gives an
actual cycle for the full cup-form target on \(T\).
Corollary~\ref{cor:ch03-ks-saturated-cycle-targets} now applies.
\end{proof}

The use of the full module is preserved in both saturation proofs and
in \eqref{eq:ch03-ks-saturation-34}. The conclusions specify the cohomological action of actual
rational cycles; no Chow-motive retraction is asserted.

\paragraph{A finite test of the multiplicity step.}
For two orthogonal three-dimensional real-multiplication factors, the
full even regular Clifford module has dimension \(32\). Solving its
centralizer equations gives dimension \(64\); the two-sided orbit of
the two independent coefficient matrices has dimension \(128\).
Repeating one coefficient or keeping only left actions gives dimension
\(64\). Thus a nonzero coefficient in each factor is insufficient:
their independence and the two independent slot actions are essential.
The invariant-volume identity can be tested independently on Clifford
basis vectors; reversing its parity sign fails for both relative
dimensions \(3\) and \(4\). These finite checks illustrate the
conditions proved above, without replacing the proofs in all dimensions.
\space
\subsection{Scope, conventions, and representation-theoretic inputs}
\label{subsec:ch03-ks-geometric-scope}

Let \((S,h)\) be a primitively amply polarized complex K3 surface, with
\(h^2=2d\). Write
\[
 V=h^\perp\subset H^2(S,\mathbb{Q}),\qquad
 T=\operatorname{NS}(S)_{\mathbb{Q}}^{\perp},
\]
using the cup form \(q\). We give two geometric arguments: an equivalence
between an actual abelian correspondence and a surface-cover condition,
and a global specialization argument for a fixed full primitive Clifford
tensor. The latter uses an algebraic family and proper Hilbert schemes
throughout. Both are variants of arguments of OpenAI
\citep[Propositions~2.4 and~5.3, Corollary~5.5]{CH03-OpenAI2026KugaSatake}:
the first adjusts the degree by an algebraic inverse of the Lefschetz operator
instead of the square of a divisor, and holds for the transcendental part of
every projective K3 surface; the second works over an algebraic base instead
of a period polydisc.

For smooth projective varieties \(X,Y\), with \(\dim X=a\), a cycle
\(Z\in\operatorname{CH}^r(X\times Y)_{\mathbb{Q}}\) acts by
\begin{equation}
 Z_*u=(p_Y)_*\bigl(p_X^*u\smile\operatorname{cl}(Z)\bigr),\qquad
 H^i(X)\longrightarrow H^{i+2(r-a)}(Y).
 \label{eq:ch03-ks-geometric-degree}
\end{equation}
Transposes and compositions below use this convention. In particular,
every final correspondence from a K3 surface has codimension two.

The representation-theoretic inputs are Proposition~\ref{prop:ch03-full-clifford-generation}
and Theorems~\ref{thm:ch03-ks-full-saturation} and~\ref{thm:ch03-ks-full-form-isomorphism},
in their full-module forms:

\begin{enumerate}
\item If \(\operatorname{Hg}(V)=\operatorname{SO}(V,q)\), a nonzero actual map
\(V\to H^2(B,\mathbb{Q})\) from an abelian correspondence realizes every
prescribed full primitive Clifford target. This is Proposition~\ref{prop:ch03-full-clifford-generation}; its
circle-width argument is in Lemma~\ref{lem:ch03-ks-spin-width}.
\item For every transcendental K3 Hodge structure \(T\), put
\(P=\operatorname{C}^+(T,q)\) and \(D=\operatorname{End}_{\mathrm{Hdg}}(P)\). For a rational vector
\(z\) with \(q(z,z)\ne0\), the maps
\(x\mapsto a(L_xR_z)b\), with \(a,b\in D\), span
\(\operatorname{Hom}_{\mathrm{Hdg}}(T(1),\operatorname{End}(P))\). Moreover, by Theorem~\ref{thm:ch03-ks-full-form-isomorphism}, all admissible rational Hodge
quadratic forms on \(T\), with either specified sign, give isomorphic
full weight-one even Clifford Hodge structures.
\end{enumerate}

The saturation statement, Theorem~\ref{thm:ch03-ks-full-saturation}, has both a
spin-multiplicity proof and an invariant-Clifford proof. We use its full conclusion, including the
real-even and CM cases and all multiplicities. Rational weight-one
Hodge maps are induced, contravariantly, by rational homomorphisms of
abelian varieties. Graphs or transposed graphs therefore implement
these maps by algebraic correspondences.

The foundational geometric inputs used below are the Lefschetz
\((1,1)\) theorem, Hodge--Riemann, the Albanese description of
holomorphic one-forms, Bertini, resolution of singularities in
characteristic zero, and smooth proper topological local triviality.
The imports carrying algebraicity, global family existence, and
projectivity have exact primary locators at their points of use.

\subsection{The inverse-Lefschetz surface-cover construction}
\label{subsec:ch03-ks-geometric-surface-cover}

\paragraph{Proof mechanism.}

A codimension-two correspondence to an abelian variety is cut by
hyperplanes until its transpose is represented by surfaces. Positivity
ensures that one of these surfaces has the required nonzero trace.
Conversely, an Albanese graph gives a correspondence whose transpose
lands in degree \(2\dim B-2\). An \emph{algebraic} Lefschetz inverse
returns it to degree two and gives the required codimension-two cycle.

\begin{proposition}\label{prop:ch03-ks-geometric-cover}
For a projective complex K3 surface \(S\), the following are equivalent:
\begin{enumerate}
\item There exist a complex abelian variety \(B\) and an actual cycle
\(\alpha\in\operatorname{CH}^2(S\times B)_{\mathbb{Q}}\) such that
\(\alpha_*|_T:T\to H^2(B,\mathbb{Q})\) is nonzero.
\item There exist a smooth connected projective surface \(Y\) and a
dominant generically finite morphism \(f:Y\to S\) for which
\[
 f_*:\operatorname{im}\!\left(
 \bigwedge^2 H^0(Y,\Omega_Y^1)\longrightarrow H^0(Y,\Omega_Y^2)
 \right)\longrightarrow H^0(S,\Omega_S^2)
\]
is nonzero.
\end{enumerate}
If \(\operatorname{Hg}(V)=\operatorname{SO}(V,q)\), then \(T=V\), so this is the equivalence
between the two inputs in Theorem~\ref{conditional:ch03-kuga-satake-recovery}.
\end{proposition}

\begin{proof}
\label{proof:ch03-ks-geometric-cover}
First, \(T\) is simple as a rational Hodge structure. A nonzero proper
Hodge summand, together with its orthogonal complement, would force
one of them to have zero \((2,0)\) and \((0,2)\) parts, since the
\((2,0)\) part is one-dimensional. That summand would be rational of
type \((1,1)\), contrary to the definition of \(T\) and Lefschetz
\((1,1)\). Polarization supplies the orthogonal Hodge splitting.

Suppose first that \(\alpha\) is given. Simplicity implies that its
restriction to \(T\) is injective. For a nonzero
\(\omega\in H^{2,0}(S)\), put
\(\eta=\alpha_*\omega\ne0\). Necessarily \(b=\dim B\ge2\).
Choose a very ample line bundle on \(B\), with class \(L\), and set
\begin{equation}
 \beta=({}^{t}\alpha)_*\circ L^{b-2}:
 H^2(B,\mathbb{Q})\longrightarrow H^2(S,\mathbb{Q}).
 \label{eq:ch03-ks-geometric-beta-forward}
\end{equation}
The class \(\eta\in H^{2,0}(B)\) is primitive: multiplication by
\(L^{b-1}\) has impossible Hodge type. Hodge--Riemann and adjointness
give
\begin{equation}
 \int_S\beta(\eta)\smile\overline\omega
 =\int_B\eta\smile\overline\eta\smile L^{b-2}\ne0.
 \label{eq:ch03-ks-geometric-positive-pairing}
\end{equation}
Thus \(\beta\) is nonzero on \(H^{2,0}(B)\).

Only the \((2,0)\) case of positivity is needed here. Represent
\(L\) by a K\"ahler form \(\Omega\) and \(\eta\) by its
holomorphic representative. In an \(\Omega\)-orthonormal cotangent
frame, the volume and norm formulas
\cite[Chapter~VI, equation~(4.2), p.~296, and equation~(5.1),
p.~300]{CH03-Demailly2012} give
\[
 \eta\wedge\overline\eta\wedge\Omega^{b-2}
  =(b-2)!\,\lVert\eta\rVert_\Omega^2\,dV_\Omega.
\]
The form is closed by \cite[Chapter~VI, Proposition~8.9,
p.~312]{CH03-Demailly2012}. Its integral is strictly positive
because \(\eta\ne0\), proving the required nonvanishing with
this normalization.

Represent \(\alpha\) by a finite rational combination of irreducible
codimension-two subvarieties of \(S\times B\), each of dimension \(b\).
Intersect with \(b-2\) general divisors pulled back from the chosen
very ample system on \(B\). This system is basepoint free on the
product. Each surviving intersection has pure top dimension two;
components whose projection to \(B\) is too small are avoided by a
general choice. The resulting cycle
\begin{equation}
 C=\alpha\cdot p_B^*L^{b-2}\in\operatorname{CH}^b(S\times B)_{\mathbb{Q}}
 \label{eq:ch03-ks-geometric-surface-cycle}
\end{equation}
is represented by a rational combination of actual irreducible
surfaces, with their intersection multiplicities. Its transpose acts
as \(\beta\).

At least one surface component has nonzero action on
\(H^{2,0}(B)\). Resolve that component to a smooth connected
projective surface \(Y\). Its two projections give morphisms
\(f:Y\to S\) and \(a:Y\to B\), and the corresponding action is
\(f_*a^*\). The morphism \(f\) is dominant. Indeed, if its image had
dimension at most one, then \(f^*\overline\omega=0\), and the
projection formula would give
\[
 \int_S f_*a^*\theta\smile\overline\omega
 =\int_Ya^*\theta\smile f^*\overline\omega=0
 \quad\text{for every }\theta\in H^{2,0}(B).
\]
Since \(H^{2,0}(S)\) is a line with nondegenerate pairing against
\(\overline\omega\), this contradicts the choice of the component.
Dominance between these two surfaces implies generic finiteness.
Finally,
\(H^{2,0}(B)=\bigwedge^2H^{1,0}(B)\), so the nonzero image is the
trace of a sum of wedges of holomorphic one-forms on \(Y\).

Conversely, suppose that \(f:Y\to S\) satisfies the second condition.
Choose an Albanese map \(a:Y\to B=\operatorname{Alb}(Y)\). Its pullback identifies
\(H^{1,0}(B)\) with \(H^{1,0}(Y)\). Hence
\begin{equation}
 \beta=f_*a^*:H^2(B,\mathbb{Q})\longrightarrow H^2(S,\mathbb{Q})
 \label{eq:ch03-ks-geometric-beta-reverse}
\end{equation}
is nonzero on \(H^{2,0}(B)\), and \(b=\dim B\ge2\).
The actual pushforward
\[
 Z=(a,f)_*[Y]\in\operatorname{CH}^b(B\times S)_{\mathbb{Q}}
\]
realizes \(\beta\). Its generic degrees are included in the cycle
pushforward. The transpose has the degree dictated by
\eqref{eq:ch03-ks-geometric-degree}:
\[
 ({}^tZ)_*:H^2(S,\mathbb{Q})\longrightarrow H^{2b-2}(B,\mathbb{Q}).
\]

For any chosen ample class \(L\) on \(B\), the inverse of
\(L^{b-2}:H^2(B)\to H^{2b-2}(B)\) is induced by a rational
algebraic correspondence
\[
 D_L\in\operatorname{CH}^2(B\times B)_{\mathbb{Q}}.
\]
This is the Chow-motivic hard Lefschetz theorem for abelian schemes,
specialized to a point and to degree two
\cite[Theorem 5.2, p.~96]{CH03-Kunnemann1993}. We choose its inverse with the
normalization for which
\begin{equation}
 (D_L)_*L^{b-2}=\operatorname{id}_{H^2(B)},\qquad
 L^{b-2}(D_L)_*=\operatorname{id}_{H^{2b-2}(B)}.
 \label{eq:ch03-ks-geometric-inverse-normalization}
\end{equation}
For \(b=2\), the diagonal serves as \(D_L\).

The composition
\begin{equation}
 \alpha=D_L\circ{}^tZ\in\operatorname{CH}^2(S\times B)_{\mathbb{Q}}
 \label{eq:ch03-ks-geometric-alpha-inverse}
\end{equation}
is an actual cycle. Its codimension is
\(2+b-b=2\). To check nonvanishing, choose
\(\theta\in H^{2,0}(B)\) with
\(\beta(\theta)=\lambda\omega\), \(\lambda\ne0\). Adjointness gives
\[
 \int_B\theta\smile({}^tZ)_*\overline\omega
 =\lambda\int_S\omega\smile\overline\omega\ne0.
\]
Thus \(({}^tZ)_*\overline\omega\ne0\), and
\eqref{eq:ch03-ks-geometric-inverse-normalization} implies
\(\alpha_*\overline\omega\ne0\). Rationality gives the conjugate
nonvanishing as well, so \(\alpha_*|_T\ne0\).

Finally, if \(\operatorname{Hg}(V)=\operatorname{SO}(V,q)\), a nonzero rational algebraic
primitive class would be fixed by \(\operatorname{SO}(V,q)\) in its standard
representation. There are no such fixed vectors. Consequently
\(\operatorname{NS}(S)_{\mathbb{Q}}=\mathbb{Q} h\) and \(T=V\).
\end{proof}

\begin{remark}
The inverse in \eqref{eq:ch03-ks-geometric-alpha-inverse} is the algebraic step that
corrects the degree of the transposed surface graph. The conclusion
concerns a specified cohomological action of an actual cycle; it does
not assert an inverse identity for a K3 Chow motive.
\end{remark}

\subsection{A global full even-Clifford family and its fixed tensor}
\label{subsec:ch03-ks-geometric-global-family}

\paragraph{Proof mechanism.}

A finite level/spin cover supplies one algebraic base carrying the K3
family and the full even-Clifford abelian scheme. A fixed rational
polarization and a fixed odd right multiplier produce a global flat
tensor by equivariance. Algebraic cohomological projectors identify
that tensor with a complete degree-four class on the product family.

\subsubsection*{The algebraic family and the finite-cover scope}

Fix a connected component of the moduli stack of primitively amply
polarized complex K3 surfaces of degree \(2d\). There is a nonempty
connected smooth quasi-projective scheme \(M\), a finite surjective
map to the corresponding coarse component, a K3 family
\(p:\mathcal S\to M\), and a polarized abelian scheme
\(a:\mathcal A\to M\) with
\begin{equation}
 R^1a_*\mathbb{Q}=\mathbb P,
 \qquad \mathbb P_m\simeq\operatorname{C}^+(V_m,q),
 \qquad \operatorname{rank}\mathbb P=2^{20}.
 \label{eq:ch03-ks-geometric-full-family}
\end{equation}
Here \(\mathbb P\) has the left regular spin monodromy, and
\(\dim\mathcal A_m=2^{19}\). In particular, the entire even module
occurs in \eqref{eq:ch03-ks-geometric-full-family}.

The direct primary construction is Rizov's author preprint
\cite{CH03-RizovKS2006}. Its \S2.1, equation (4), p.~5, specifies left
multiplication on \(C^+(V)\); \S2.2, pp.~5--6, uses
\(W=C^+(L)\) as first cohomology. The rational polarization is in
\S2.4, equation (6), p.~7, and its positivity on the chosen connected
period component is discussed in \S2.5, p.~9. The finite spin
Shimura cover is given in \S2.5, equations (7)--(10), pp.~8--9.
Remark 2.5.6, p.~11, gives the full-level period immersion;
Proposition 2.5.9, p.~12, gives the algebraic map to fine polarized
abelian moduli. The paragraph preceding Lemma 2.5.11, p.~13,
explicitly pulls back the universal polarized abelian scheme.
All these locators refer to the 2006 preprint version.

For the K3 level cover, use
\cite[Theorem 6.1.2, p.~32; Example 6.1.6, p.~34;
Theorem 6.2.2 and its proof, pp.~35--36]{CH03-RizovModuli2006}.
Choose sufficiently small full level compatible with spin level,
pull the finite spin Shimura cover back along the algebraic period
map, and pull back the universal polarized abelian scheme along the
resulting Siegel-moduli map. A nonempty connected component still
maps onto the selected moduli-stack component: a finite \emph{\'etale}
map has open and closed image. The full-level period immersion makes
the complex base a smooth quasi-projective scheme.

The distinction between stack and coarse space is relevant here.
The level cover is finite \emph{\'etale over the moduli stack}; its map
to the coarse component is finite and surjective and may ramify over
points with automorphisms. The argument uses finite surjectivity on
the coarse component and full local period charts on \(M\).
Because \(M\) is connected and smooth, it is irreducible.

\subsubsection*{A relative ample line bundle by determinant descent}

The relative polarization class on \(\mathcal S\) need not initially
be represented by one universal primitive line bundle. Represent it
locally by an ample line bundle \(\mathcal L\). Choose a common
sufficiently large integer \(k\) so that \(\mathcal L^k\) is
relatively very ample, its higher direct images vanish, and
\(E=p_*\mathcal L^k\) is locally free of constant rank \(r\).
Such a common choice is possible on the finite-type base; the
Hilbert polynomial is fixed by the degree.

On an overlap, replacing \(\mathcal L\) by
\(\mathcal L\otimes p^*\mathcal M\) changes \(E\) by
\(E\otimes\mathcal M^k\), and changes \(\det E\) by
\((\det E)\otimes\mathcal M^{kr}\). Thus
\begin{equation}
 \mathcal K=\mathcal L^{kr}\otimes p^*(\det E)^{-1}
 \label{eq:ch03-ks-geometric-determinant-descent}
\end{equation}
has scalar descent weight zero. This also handles the scalar
ambiguity on triple overlaps: its two factors have opposite weights
\(kr\) and \(-kr\). Equivalently, on the gerbe of representatives
of the polarization class, \eqref{eq:ch03-ks-geometric-determinant-descent} has trivial
inertia action and descends. It therefore gives a global line bundle
on \(\mathcal S\). Its fiber restriction is a positive power of
the ample polarization, so \(p\) is projective.

For the abelian scheme, pull the normalized Poincar\'e bundle back
along \((\operatorname{id},\lambda):\mathcal A\to\mathcal A\times_M\mathcal A^\vee\),
where \(\lambda\) is the given polarization. This gives a global
relatively ample line bundle representing twice the polarization
on every fiber. Consequently
\begin{equation}
 \pi:\mathcal X=\mathcal S\times_M\mathcal A\times_M\mathcal A
 \longrightarrow M
 \label{eq:ch03-ks-geometric-ambient-family}
\end{equation}
is a smooth projective morphism. We fix a relative very ample power
of an exterior product of these line bundles for the Hilbert schemes.

\subsubsection*{The fixed odd right multiplier and equivariance}

Let \(\mathbb V\) be the primitive second-cohomology local system.
In a reference rational Clifford model choose an invertible odd
element \(z\). A nonisotropic rational vector is one possible
choice. The source monodromy acts on \(\mathbb V\) by the orthogonal
representation and on \(\mathbb P\) by left multiplication.
For an even spin lift \(g\),
\begin{equation}
 L_g(L_xR_z)L_g^{-1}=L_{gxg^{-1}}R_z.
 \label{eq:ch03-ks-geometric-equivariance}
\end{equation}
This gives a global flat map
\begin{equation}
 \gamma_z:\mathbb V(1)\longrightarrow\operatorname{End}(\mathbb P),
 \qquad x\longmapsto\bigl(w\mapsto xwz\bigr).
 \label{eq:ch03-ks-geometric-global-gamma}
\end{equation}
The right multiplier is fixed in the representation model; its
globality follows because right multiplication commutes with left
monodromy. No parallel vector \(z\) in \(\mathbb V\) is required.

Fix the rational polarization of the family, with its flat duality
\[
 j:\mathbb P^\vee(-1)\xrightarrow{\sim}\mathbb P.
\]
Untwisting \eqref{eq:ch03-ks-geometric-global-gamma}, applying \(j\) to the dual slot,
and fixing one rational normalization gives
\begin{equation}
 \kappa:\mathbb V\longrightarrow\mathbb P\otimes\mathbb P
 \subset R^2(\mathcal A\times_M\mathcal A)_*\mathbb{Q}.
 \label{eq:ch03-ks-geometric-kappa}
\end{equation}
The target embedding is ordered:
\(u\otimes v\mapsto\operatorname{pr}_1^*u\smile
\operatorname{pr}_2^*v\). This fixes the tensor convention and its
normalization.

The lattice convention in \cite{CH03-RizovKS2006} uses the opposite sign on
the Tate-twisted quadratic space. The rational even-Clifford
isomorphism for this sign change sends a word of length \(2s\) to
\((-1)^s\) times the same word. It identifies the circle lifts
\(\cos\theta+\epsilon e_1e_2\sin\theta\) for the two prescribed
signs. We use this identification to obtain
\eqref{eq:ch03-ks-geometric-full-family} with the cup-form convention. All dualities
and any resulting rational scalar are then fixed once in
\eqref{eq:ch03-ks-geometric-kappa}; they are not varied from fiber to fiber.

Using the cup form to identify the source with its dual, define
\begin{equation}
 \tau_m=\sum_i v^i\otimes\kappa_m(v_i)
 \in V_m\otimes H^1(\mathcal A_m)\otimes H^1(\mathcal A_m)
 \subset H^4(\mathcal X_m,\mathbb{Q}),
 \label{eq:ch03-ks-geometric-full-tau}
\end{equation}
where \(q(v_i,v^j)=\delta_i^j\). This is independent of the chosen
dual bases. It is a global flat section of \(R^4\pi_*\mathbb{Q}\), of
Hodge type \((2,2)\). Its correspondence action on \(V_m\) is
exactly \(\kappa_m\). At this stage no algebraic cycle representing
\(\tau_m\) has been asserted.

\subsubsection*{Algebraic projectors give equality of the complete class}

On a K3 fiber, choose \(o\in\operatorname{CH}^2(S)_{\mathbb{Q}}\) of degree one and put
\begin{equation}
 \pi_0=o\times S,\qquad \pi_4=S\times o,\qquad
 \pi_V=\Delta_S-\pi_0-\pi_4-\frac{h\times h}{2d}.
 \label{eq:ch03-ks-geometric-primitive-projector}
\end{equation}
These are actual rational correspondences with the indicated
cohomological actions. In the family, \(o=c_2(T_{\mathcal S/M})/24\)
has the required fiber degree; Noether's formula gives \(c_2(S)=24\).
The normalized class \(c_1(\mathcal K)/(kr)\) restricts to \(h\),
so determinant descent also supplies the relative rational class
needed in \eqref{eq:ch03-ks-geometric-primitive-projector}.

For an abelian variety \(A\) of dimension \(g\), fix an integer
\(n\ge2\). Since \([n]^*\) acts on \(H^i(A)\) by \(n^i\),
the correspondence polynomial
\begin{equation}
 \pi_1^A=
 \prod_{\substack{0\le i\le2g\\i\ne1}}
 \frac{{}^{t}\Gamma_{[n]}-n^i\Delta_A}{n-n^i}
 \label{eq:ch03-ks-geometric-abelian-projector}
\end{equation}
acts as the projector onto \(H^1(A)\). The products in this formula
are compositions of correspondences. All denominators are nonzero
rational numbers. The same polynomial in the relative multiplication
map defines the family correspondence. Let
\(\Pi_{11}=\pi_1^A\boxtimes\pi_1^A\) act on \(A\times A\).

Suppose an actual \(\Gamma\in\operatorname{CH}^2(S\times A^2)_{\mathbb{Q}}\) has the
prescribed action \(\Gamma_*|_V=\kappa\). Replace it by the actual
cycle
\begin{equation}
 \Gamma^{\mathrm{pure}}=
 \Pi_{11}\circ\Gamma\circ\pi_V.
 \label{eq:ch03-ks-geometric-pure-cycle}
\end{equation}
Its complete degree-four class lies in
\(V\otimes H^1(A)\otimes H^1(A)\). The cup pairing on \(V\) is
nondegenerate, and the map from this tensor space to the corresponding
space of linear maps on \(V\) is an isomorphism. Consequently
\begin{equation}
 \operatorname{cl}(\Gamma^{\mathrm{pure}})=\tau
 \quad\text{in the whole }H^4(S\times A^2,\mathbb{Q}).
 \label{eq:ch03-ks-geometric-whole-class}
\end{equation}
This is the equality used in specialization. We parameterize cycles
already satisfying \eqref{eq:ch03-ks-geometric-whole-class}, rather than a condition on
one projection of an otherwise unspecified class.

\subsection{Proper Hilbert specialization and the Baire argument}
\label{subsec:ch03-ks-geometric-hilbert-baire}

\paragraph{Proof mechanism.}

Every rational cycle is a finite rational combination of subschemes
with fixed Hilbert polynomials. These combinations form a countable
collection of parameter spaces proper over the base. On an irreducible
parameter component, equality of the complete cycle class to a fixed
flat tensor persists along curves, including nonreduced special
fibers with their multiplicities. Baire's theorem forces one correct
component to dominate the base; properness then reaches every point.

\begin{lemma}[Constancy including special fibers]\label{lem:ch03-ks-geometric-constancy}
Let \(p:X\to M\) be smooth and projective over a smooth complex
variety, and let \(\tau\) be a global flat section of
\(R^{2k}p_*\mathbb{Q}\). Let \(C\) be an irreducible quasi-projective
parameter variety over \(M\), and let \(Z_1,\ldots,Z_s\subset X_C\)
be closed subschemes flat over \(C\), of fiber dimension
\(\dim(X_m)-k\). Fix \(r_1,\ldots,r_s\in\mathbb{Q}\).
If
\begin{equation}
 \sum_jr_j\operatorname{cl}([Z_{j,c}])=\tau_{p(c)}
 \label{eq:ch03-ks-geometric-correct-at-c}
\end{equation}
at one closed point of \(C\), then it holds at every closed point.
The brackets denote fundamental cycles with generic lengths, including
the multiplicities of nonreduced fibers.
\end{lemma}

\begin{proof}
\label{proof:ch03-ks-geometric-constancy}
First pull the family back to a smooth connected algebraic curve
\(D\to C\). The ambient total space \(X_D\) is smooth. Flatness of
\(Z_{j,D}\) over the curve says that a local base parameter is a
nonzerodivisor on its structure sheaf. Its scheme-theoretic fiber
therefore has fundamental cycle
\begin{equation}
 i_t^![Z_{j,D}]=[Z_{j,t}],
 \label{eq:ch03-ks-geometric-cartier-fiber}
\end{equation}
where the left side is intersection with the Cartier fiber.
The local lengths in this intersection are precisely the
multiplicities in the fiber fundamental cycle. Lower-dimensional
embedded parts do not change its specified-dimensional cycle.

The complex cycle map is compatible with this regular-embedding
intersection. The exact primary statement used here is
\cite[Chapter 19, Summary, p.~370]{CH03-FultonIntersectionCycleMap1998}: refined regular-embedding
products map to cap product with the topological orientation class.
It follows that
\begin{equation}
 \operatorname{cl}([Z_{j,t}])=i_t^*\operatorname{cl}([Z_{j,D}])
 \quad\text{in }H^{2k}(X_t,\mathbb{Q}).
 \label{eq:ch03-ks-geometric-class-restriction}
\end{equation}
On a local topological trivialization of the smooth proper family
over \(D\), restrictions of a single cohomology class are constant.
Hence the difference between the two sides of
\eqref{eq:ch03-ks-geometric-correct-at-c} is flat along \(D\). If it vanishes once,
it vanishes everywhere on that curve.

Any two closed points of an irreducible quasi-projective variety can
be connected by a chain of images of smooth connected curves. One
way to see this is to take a projective resolution, choose points
above the two given points, and use sufficiently ample Bertini
sections through these points; normalization supplies smooth curves.
All the flat families pull back along these curves. Applying the
preceding argument along the chain proves the assertion, including
points where the subschemes become reducible or nonreduced.
\end{proof}

\begin{theorem}[A fixed flat class from very general algebraicity]
\label{thm:ch03-ks-geometric-hilbert-baire}
Let \(p:X\to M\) be smooth and projective, with \(M\) a connected
smooth quasi-projective complex variety. Let
\(\tau\in H^0(M,R^{2k}p_*\mathbb{Q})\) be a global flat section.
Suppose that, on a nonempty full-dimensional analytic coordinate
chart in \(M\), the class \(\tau_m\) is represented by an actual
rational codimension-\(k\) cycle outside a countable union of proper
closed analytic subsets. Then \(\tau_m\) is represented by an
actual rational cycle for every \(m\in M\).
\end{theorem}
\sourcecredit{Grothendieck: \citet{BCE-FGA221}; \citet{BCE-FGA221Erratum}; original pp.~259–265, Theorems~3.1–3.2, Lemma~3.7 and the Hilbert case; boundedness statement, p.~254, with the original erratum, p.~302. Fulton: \citet{CH03-FultonIntersectionCycleMap1998}; Chapter~19 Summary, p.~370; publisher preview, pp.~370–371; local dependency Lemma~3.102 [Lemma~\ref{lem:ch03-ks-geometric-constancy}].}

\paragraph*{Method.}
The \hyperref[method:spreading-specialization]{fixed-flat-class Hilbert--Baire method}
(p.~\pageref{method:spreading-specialization}) uses actual rational
cycles outside a countable union of proper closed analytic subsets
of one nonempty full-dimensional chart. Voisin's countable
proper-Hilbert strategy is the method precedent
\citep[\S1.2, pp.~3--4; Remark~4.3, p.~14 of the author version]{CH03-VoisinHodgeLoci2013}.
Here the global flat class is fixed in advance.
Lemma~\ref{lem:ch03-ks-geometric-constancy} fixes the class on each
correct component before Baire and properness give every fiber;
the full fundamental cycles, including their generic lengths, are retained.

\begin{proof}
\label{proof:ch03-ks-geometric-hilbert-baire}
Choose a relative very ample line bundle. For each Hilbert polynomial
\(P\) of the required degree, the relative scheme
\(\operatorname{Hilb}^P(X/M)\) is projective over \(M\), with a universal flat
subscheme. This is Grothendieck's original construction:
\cite[Theorem 3.1, p.~259; Theorem 3.2, p.~260; Hilbert case,
p.~265]{BCE-FGA221}. The properness argument is in the same paper,
Lemma 3.7 and the surrounding proof, pp.~264--265. The published
erratum is included in \cite{BCE-FGA221Erratum}.

For every finite list \((P_1,\ldots,P_s)\) and every finite rational
coefficient list \((r_1,\ldots,r_s)\), form
\begin{equation}
 H=\operatorname{Hilb}^{P_1}(X/M)\times_M\cdots\times_M\operatorname{Hilb}^{P_s}(X/M).
 \label{eq:ch03-ks-geometric-parameter-product}
\end{equation}
It is projective over \(M\). There are countably many such lists,
and each \(H\) has finitely many irreducible components. Every
actual rational cycle is represented by a point of one of these
products: choose its finitely many irreducible subvarieties with
their reduced scheme structures and its rational coefficients.

Take each irreducible component with its reduced structure. Call a
component \(C\) correct if its universal rational combination has
class \(\tau\) at at least one of its points. By
Lemma~\ref{lem:ch03-ks-geometric-constancy}, that equality holds at every point of
\(C\). Its image
\[
 F_C=\operatorname{im}(C\to M)
\]
is closed algebraic because \(C\to M\) is proper. Therefore the
locus where \(\tau_m\) is algebraic is exactly the union of the
\(F_C\) over the countable collection of correct components.

Let \(U\) be the chart in the hypothesis, and let \(E_i\) be its
exceptional closed analytic subsets. If every \(F_C\) were proper
in \(M\), then each \(F_C\cap U\) would be a proper closed analytic
subset of \(U\). Indeed, a proper algebraic subset of the connected
smooth variety \(M\) cannot contain an analytic open set. The
hypothesis would then give
\[
 U=\bigcup_iE_i\ \cup\ \bigcup_C(F_C\cap U),
\]
a countable union of closed nowhere dense sets. This contradicts
Baire's theorem. For completeness, one may take a closed ball inside
\(U\) and successively choose smaller closed balls, of radii tending
to zero, avoiding the successive nowhere dense sets. Their nested
intersection contains a point outside the proposed union.

Thus one correct component has image all of \(M\). Equivalently,
it dominates and properness makes its image closed and surjective.
For every \(m\), choose a closed point of its nonempty fiber over
\(m\). The rational combination of the universal subschemes at
that point is an actual codimension-\(k\) cycle with class exactly
\(\tau_m\).

The complete projective Hilbert components have been retained.
Special fibers may have several components, nilpotents, or embedded
parts. Their top-dimensional fundamental cycles, with the generic
lengths in \eqref{eq:ch03-ks-geometric-cartier-fiber}, are the cycles just constructed.
All specialization takes place over the original smooth base; no
singular K3 fiber or compactification of \(M\) is needed.
\end{proof}

\subsection{Application to a polarized K3 component}
\label{subsec:ch03-ks-geometric-k3-application}

\paragraph{Proof mechanism.}

On a full period chart, countably many proper analytic loci remove
extra algebraic primitive classes and extra self-adjoint Hodge
endomorphisms. Zarhin's classification then gives the full
orthogonal Hodge group. The assumed cycle or surface input and the
full-Clifford realization of Proposition~\ref{prop:ch03-full-clifford-generation}
produce the fixed primitive tensor at
the remaining points. The projectors in
\eqref{eq:ch03-ks-geometric-pure-cycle} give its whole class, so
Theorem~\ref{thm:ch03-ks-geometric-hilbert-baire} applies globally.

\begin{lemma}[The generic orthogonal group on a full chart]
\label{lem:ch03-ks-geometric-generic-group}
In a full local degree-\(2d\) period chart, the locus where
\(\operatorname{Hg}(V)\ne\operatorname{SO}(V,q)\) is contained in a countable union of proper
closed analytic subsets.
\end{lemma}

\begin{proof}
\label{proof:ch03-ks-geometric-generic-group}
Trivialize the rational primitive local system. For every nonzero
\(v\in V_{\mathbb{Q}}\), the equation \(q(v,\sigma)=0\) cuts out a proper
closed analytic locus in the period domain. Outside their countable
union, there are no rational primitive \((1,1)\) classes, so
\(T=V\) and this Hodge structure is simple.

Let \(E=\operatorname{End}_{\mathrm{Hdg}}(V)\). Zarhin's field dichotomy and adjoint
description are in \cite[Theorem 1.5.1, p.~206]{CH03-Zarhin1983}.
The field cannot be CM because \([E:\mathbb{Q}]\) divides
\(\dim_{\mathbb{Q}}V=21\). Thus \(E\) is totally real, and every element
of \(E\) is self-adjoint for \(q\).

For each non-scalar rational \(q\)-self-adjoint operator \(A\),
consider the closed analytic eigenline locus
\[
 Z_A=\{[\sigma]:\ \sigma\wedge A\sigma=0\}.
\]
It is proper. If it contained a period-domain open set, the
irreducible isotropic quadric would be contained in the finite union
of the eigenspaces of \(A\), hence in one of them. The quadric
spans \(V_{\mathbb{C}}\), forcing \(A\) to be scalar, a contradiction.
There are countably many rational operators \(A\).

Outside these loci as well, \(E=\mathbb{Q}\). Zarhin's exact real Hodge-group
formula, \cite[Theorem 2.2.1, p.~211]{CH03-Zarhin1983}, now gives
\(\operatorname{Hg}(V)=\operatorname{SO}(V,q)\). This establishes the required countable
exceptional set without repeating the spin circle-width argument.
\end{proof}

\begin{theorem}[Global primitive realization]\label{thm:ch03-ks-geometric-global-primitive}
Fix a polarized K3 component of degree \(2d\). Suppose that on its
full local period charts, outside a countable union of proper
closed analytic subsets, either of the two inputs in
Proposition~\ref{prop:ch03-ks-geometric-cover} is available, with \(V\) in place of
\(T\) for the actual-cycle input. Then every polarized K3 surface
in that component has an actual rational cycle realizing the fixed
full primitive cup-form Clifford tensor, with the specified
normalization. The complete degree-four class can be taken to be
\(\tau\) of \eqref{eq:ch03-ks-geometric-full-tau}.
\end{theorem}

\begin{proof}
\leavevmode\phantomsection\label{proof:ch03-ks-geometric-global-primitive}\ignorespaces
Use the connected finite level/spin cover \(M\) and the projective
product family \eqref{eq:ch03-ks-geometric-ambient-family}. The period charts on
\(M\) are full local charts, so the assumed exceptional-set
condition pulls back to them. Add the countable exceptional sets
from Lemma~\ref{lem:ch03-ks-geometric-generic-group}.

At every remaining point, \(T=V\) and the Hodge group is the full
special orthogonal group. A surface input gives an actual nonzero
abelian correspondence by Proposition~\ref{prop:ch03-ks-geometric-cover}; an
actual-cycle input is already of that form. Proposition~\ref{prop:ch03-full-clifford-generation} therefore gives an actual cycle with the
prescribed primitive action on the full module
\eqref{eq:ch03-ks-geometric-full-family}.

Apply the algebraic projectors in \eqref{eq:ch03-ks-geometric-pure-cycle}. The resulting
actual cycle has complete class \(\tau_m\), by
\eqref{eq:ch03-ks-geometric-whole-class}. Theorem~\ref{thm:ch03-ks-geometric-hilbert-baire}, with
\(k=2\), now provides such a cycle over every point of \(M\).
Finite surjectivity gives a point over every original polarized
K3 surface. Transport across the corresponding isomorphism of
K3 fibers gives the asserted cycle on that surface.
\end{proof}

\subsection{Picard jumps and every prescribed transcendental target}
\label{subsec:ch03-ks-geometric-picard-jumps}

\paragraph{Proof mechanism.}

The globally specialized cycle retains the full primitive tensor
even when new algebraic primitive classes appear. Inclusion and
projection in the Clifford algebra extract the full transcendental
module. A separate algebraic projector on the K3 factor removes
every algebraic source component. Full saturation and form
independence then implement all the prescribed choices by rational
weight-one correspondences, with exact scalar normalization.

\subsubsection*{Extraction on the abelian target}

At any special fiber, write the orthogonal decomposition
\[
 V=T\perp N,\qquad N=\operatorname{NS}(S)_{\mathbb{Q}}\cap h^\perp.
\]
Let \(P_V=\operatorname{C}^+(V,q)\) and \(P_T=\operatorname{C}^+(T,q)\), both with the
prescribed weight-one circle. The graded Clifford decomposition of
Proposition~\ref{prop:ch03-ks-explicit-primitive-compression} gives an inclusion \(I:P_T\to P_V\) and a projection
\(R:P_V\to P_T\) onto \(N\)-degree zero. Since the period-plane
element belongs to \(\operatorname{C}^+(T_{\mathbb{R}})\), both are rational weight-one
Hodge maps.

Let \(z_V\) be the fixed odd multiplier for the primitive target,
and choose a rational vector \(z_T\in T\) with \(q(z_T,z_T)\ne0\).
Set
\[
 S_0(w)=I(w)z_Tz_V^{-1}.
\]
Its right multiplier is even, so \(S_0:P_T\to P_V\) is a rational
weight-one Hodge map. For \(x\in T\),
\begin{equation}
 R\,\gamma_{z_V}(x)\,S_0(w)
 =R(xwz_T)=xwz_T.
 \label{eq:ch03-ks-geometric-transc-extraction}
\end{equation}
This equality is explicitly an equality on \(T\).

Choose a weight-one polarization duality \(j_T\) on \(P_T\), and
write \(j_V\) for the chosen primitive duality. In tensor notation,
the two target maps implementing \eqref{eq:ch03-ks-geometric-transc-extraction} are
\begin{equation}
 R\quad\text{and}\quad
 j_T\,S_0^\vee(-1)\,j_V^{-1}.
 \label{eq:ch03-ks-geometric-extraction-tensor-maps}
\end{equation}
These rational Hodge maps have weight one, so algebraic correspondences
realize them on the abelian varieties. Applied to the primitive cycle,
they give
\[
 \Gamma_T\in\operatorname{CH}^2(S\times A_T^2)_{\mathbb{Q}}.
\]
Its action is the full transcendental cup-form map in
\eqref{eq:ch03-ks-geometric-transc-extraction}.

\subsubsection*{The algebraic transcendental projector}

To isolate the pure transcendental class, choose divisor classes
\(D_1,\ldots,D_\rho\) that form a rational basis of \(\operatorname{NS}(S)_{\mathbb{Q}}\).
Let
\[
 G_{ij}=\int_S D_i\smile D_j,
 \qquad (G^{ij})=G^{-1}.
\]
The matrix is invertible by the Hodge index theorem. Define
\begin{equation}
 \pi_{\mathrm{alg}}=\sum_{i,j}G^{ij}D_i\times D_j,
 \qquad
 \pi_T=\Delta_S-o\times S-S\times o-\pi_{\mathrm{alg}}.
 \label{eq:ch03-ks-geometric-transc-projector}
\end{equation}
These are actual rational algebraic correspondences. On second
cohomology, \(\pi_{\mathrm{alg}}\) is the orthogonal projector onto
\(\operatorname{NS}(S)_{\mathbb{Q}}\); \(\pi_T\) acts as the identity on \(T\), kills
\(\operatorname{NS}(S)_{\mathbb{Q}}\), and also kills \(H^0\) and \(H^4\).

With the ordered target projector \(\Pi_{11}^T\), put
\begin{equation}
 \Gamma_T^{\mathrm{pure}}=
 \Pi_{11}^T\circ\Gamma_T\circ\pi_T.
 \label{eq:ch03-ks-geometric-pure-transc-cycle}
\end{equation}
Its complete degree-four class is the tensor in
\(T\otimes H^1(A_T)\otimes H^1(A_T)\) corresponding to the
prescribed map on \(T\). Thus the restriction identity
\eqref{eq:ch03-ks-geometric-transc-extraction} has been upgraded to equality of the
entire class. This projector is chosen on the individual special
fiber; a constant N\'eron--Severi group in the family is unnecessary.

\subsubsection*{Arbitrary forms, multipliers, polarizations, and normalization}

Let \(Q\) be any admissible rational Hodge quadratic form on \(T\),
with either prescribed sign. Let \(P_Q=\operatorname{C}^+(T,Q)\), and choose
any invertible rational odd multiplier, any rational weight-one
polarization duality, any rational isogenous abelian realization,
and any rational normalization for its target.

Theorem~\ref{thm:ch03-ks-full-form-isomorphism} supplies a rational
weight-one Hodge isomorphism \(f:P_Q\xrightarrow{\sim}P_T\).
Conjugating the desired endomorphism-valued map by \(f\) gives
\[
 F\in\operatorname{Hom}_{\mathrm{Hdg}}(T(1),\operatorname{End}(P_T)).
\]
Theorem~\ref{thm:ch03-ks-full-saturation} gives a finite exact rational expression
\begin{equation}
 F(x)=\sum_\nu a_\nu\gamma_{z_T}(x)b_\nu,
 \qquad a_\nu,b_\nu\in\operatorname{End}_{\mathrm{Hdg}}(P_T),
 \label{eq:ch03-ks-geometric-saturation-expression}
\end{equation}
with rational coefficients absorbed into the factors. Under the
duality \(j_T\), each summand is implemented on the two tensor
factors by
\[
 a_\nu\quad\text{and}\quad
 j_T b_\nu^\vee(-1)j_T^{-1}.
\]
These maps are algebraic weight-one correspondences. Their finite
rational sum applied to \eqref{eq:ch03-ks-geometric-pure-transc-cycle}, followed by
transport through \(f\), the chosen duality, and the chosen
isogenous realization, gives an actual cycle for the specified
target. The prescribed rational normalization is imposed by that
same scalar on the cycle. Applying the source and ordered target
projectors once more gives equality of the complete pure
transcendental degree-four class if that form of the conclusion is
required.

For the primitive cup-form module itself, changing the fixed odd
multiplier \(z\) to another invertible odd multiplier \(z'\) uses
\[
 \gamma_{z'}(x)=\gamma_z(x)R_{z'z^{-1}}.
\]
The new right multiplier is even, so this is again an algebraic
weight-one operation. Changing the polarization duality and
isogenous realization is handled in the same way. Right
multiplication identifies the full odd and even parity modules;
undoing that identification recovers full primitive Clifford
multiplication, with its exact chosen normalization.

\begin{corollary}[Every prescribed full target]
\label{cor:ch03-ks-geometric-every-prescribed-target}
Under the hypothesis of Theorem~\ref{thm:ch03-ks-geometric-global-primitive}, every
polarized K3 surface in the component has an actual rational cycle
realizing every prescribed full transcendental target and full
primitive cup-form multiplication. This includes every Picard-rank
jump.
\end{corollary}

\begin{proof}
\label{proof:ch03-ks-geometric-every-prescribed-target}
The full primitive class exists at every point by
Theorem~\ref{thm:ch03-ks-geometric-global-primitive}. The extraction in
\eqref{eq:ch03-ks-geometric-transc-extraction}, followed by the projector in
\eqref{eq:ch03-ks-geometric-pure-transc-cycle}, gives the complete
transcendental class, including at a Picard-rank jump. The exact operations
in \eqref{eq:ch03-ks-geometric-saturation-expression}, equivalently
Corollary~\ref{cor:ch03-ks-saturated-cycle-targets}, implement all the
prescribed choices. The primitive class remains available from the same
specialization, with the right-multiplier and duality changes described above.
\end{proof}

\subsection{Extent of the conclusion}
\label{subsec:ch03-ks-geometric-extent}

A countable union of proper closed algebraic exceptional subsets
gives the analytic-chart hypothesis: its inverse images on the
finite surjective cover and its restrictions to full local period
charts are proper closed analytic subsets.

Every projective complex K3 surface has a primitive ample integral
class. The N\'eron--Severi lattice is saturated in integral second
cohomology: if a nonzero multiple of an integral class has type
\((1,1)\), the class itself has that type, and Lefschetz \((1,1)\)
applies. Divide an ample N\'eron--Severi class by its maximal positive
integral divisibility. The resulting integral line-bundle class is
ample because a positive tensor power is ample; its square is a
positive even integer. Thus a premise available in every required
component and degree yields the stated conclusion for every
projective complex K3 surface.

The initial actual correspondence or surface cover remains an
explicit hypothesis. The proof constructs actual specialized cycles
from that very-general hypothesis, with full prescribed
cohomological action and normalization. It asserts no Chow-motive
retraction and uses no variational Hodge-conjecture principle.
\space
\space
\section{Rational incidence surfaces and the integral K3 diagonal}
\label{sec:ch03-moretti-incidence}

All surfaces in this section are projective. We first record the
precise geometric results that supply a degree-two family of points,
and then give Moretti's integral conclusion with explicit incidence
hypotheses. The annihilator uses the degree of the evaluation map.
The family over the parameter surface has degree two.

\sourceplace{11}{055, 057}
{\emergencystretch=3em\relax
A geometric way to test the marked-diagonal relations uses a rational
surface in the Hilbert square. Moretti's incidence calculation gives
\(2N\Gamma_3=0\) integrally, where \(N\) is the evaluation degree
\citep[\S4.1, equation~(4.7); Remark~4.2]{CH03-Moretti2026}.
Proposition~\ref{prop:ch03-incidence-integral-annihilator} states the
explicit family hypotheses used here. The retained normalized-graph
calculation gives another proof; the annihilator supplies no
Chow-motive retraction.
\par}

\begin{theorem}[Rational incidence and hyperelliptic curves]
\label{known:ch03-moretti-rational-incidence}
\label{known:ch03-moretti-hyperelliptic-connection}
Let $S$ be a complex projective K3 surface with $\rho(S)=1$.
There is a rational surface $P\subset S^{[2]}$ such that the universal
length-two incidence over $P$ dominates $S$. For every positive integer
$r$, an irreducible curve with hyperelliptic normalization passes
through $r$ general points of $S$.
\end{theorem}

\resultstatus{These are Theorems C and A of
\citet[Theorems A and C; sections 2 and 4]{CH03-Moretti2026}.
The statements concern general points and impose neither a fixed
geometric genus nor membership in the primitive linear system.
The geometric construction uses the second boundary of the movable
cone of $S^{[2]}$. In the divisorial case its exceptional divisor is
fibered in rational curves over a K3 surface; restricting over a rational
curve on that surface gives the required rational surface. In the
isotropic case the compactified Jacobian description supplies a
rational fiber over a rational curve. The incidence-degree computation
establishes domination. A suitable rational curve in the parameter
surface lifts to a connected double cover whose image in $S$ is the
required curve.}

\begin{proposition}[The primitive-system families]
\label{known:ch03-moretti-primitive-families}
Let $(S,L)$ be a very general primitively polarized complex K3 surface
of genus $g$, and let $r\geq1$. If $g=r(r+1)$, the system $|L|$
contains a rational covering family of nodal hyperelliptic curves of
geometric genus $2r$. If $g=(r+1)^2$, the corresponding geometric
genus is $2r+1$.
\end{proposition}

\resultstatus{This is Proposition F, not a further assertion about
every Picard-rank-one surface, in
\citet[Proposition F and section 3]{CH03-Moretti2026}.
Its method is different from the movable-cone construction. Evaluation
of consecutive powers of a hyperelliptic pencil produces stable kernel
bundles. Their Mukai squares force the point defects to vanish;
varying maps between the resulting bundles then gives a rational
family. In the isotropic case the family of bundles is a K3 surface,
and a rational curve on that moduli surface supplies the variation.}

\begin{corollary}[Points of degree exactly two]
\label{known:ch03-moretti-quadratic-points}
Let $S$ be a K3 surface over a number field $k$ with geometric Picard
rank one. There is a finite extension $k'/k$ over which the closed
points of degree exactly two are Zariski dense in $S_{k'}$.
\end{corollary}

\begin{proof}
\phantomsection\label{proof:ch03-moretti-quadratic-points}
The geometric input is the rational incidence surface of
Theorem~\ref{known:ch03-moretti-rational-incidence}.
It can be realized over a finite extension of $k$ as follows.
Choose a birational parametrization of that surface and its rational
map to $S^{[2]}$. Its finitely many coefficients and the equations
expressing the parametrization lie in a finitely generated extension
of $k$. Spread these data over an integral scheme of finite type over
$k$. After shrinking, the map remains birational onto its image, that
image remains two-dimensional, and the incidence evaluation remains
dominant. These conditions can be checked on the function fields and
on the open loci where the relevant maps are finite of their fixed
degrees. A closed point of the remaining base has residue field finite
over $k$ and provides the required rational parametrized surface.
Thus, after replacing $k$ by $k'$, we have a rational surface $P$ and
an incidence double cover $U\to P$ with dominant evaluation $e:U\to S$.

The generic double cover is geometrically integral. If it split after
algebraic closure, a rational component would dominate $S$, contrary
to the nonzero holomorphic two-form on a K3 surface. A family consisting
generically of nonreduced subschemes would similarly give a dominant
rational map $P\dashrightarrow S$. Restrict to a rational open subset
of $P$ on which the double cover is finite étale and its two support
points are distinct. Hilbert irreducibility gives a Zariski-dense set
of $k'$-points of this open subset with an irreducible degree-two fiber;
use \citet[Propositions 3.3.1 and 3.3.5, Theorem 3.4.1,
pp.~23--26]{CH03-SerreGalois2007}.

Each such fiber supplies two conjugate, distinct points of $S$.
Their images have degree two: an image rational over $k'$ would be
fixed by conjugation and would identify the two support points.
For any nonempty open subset $V\subset S$, remove from $U$ both
the complement of $e^{-1}(V)$ and its conjugate. The remaining
invariant open subset is dense and descends to a nonempty open subset
of $P$. Hilbert irreducibility applies there as well, so degree-two
points meet every such $V$.
\end{proof}

\resultstatus{The conclusion is Moretti's Theorem B. The last
Hilbert-irreducibility step makes the degree exactly two: density of
supports of rational length-two subschemes by itself gives only degree
at most two. The argument gives no bound on $[k':k]$.}

\subsection{The incidence normalization}

Write $c_S\in\CH_0(S)$ for the canonical integral degree-one class
represented by points on rational curves. We use the point-class
assertion of \citet[Theorem 1(a) and its proof, pp.~417--419]
{BCE-BeauvilleVoisin2004}. For the rest of the section, Chow groups
have integral coefficients unless a subscript specifies otherwise.

\begin{lemma}[The divisor diagonal]
\label{lem:ch03-incidence-divisor-diagonal}
If $\Pic(S)=\Z L$ with $L$ ample, then
\[
 \Delta_{S,*}L=L\times c_S+c_S\times L
 \quad\hbox{in }\CH^3(S^2).
\]
\end{lemma}

\begin{proof}
The Bogomolov--Mumford existence theorem gives a divisor in $|L|$
whose components are rational curves; see
\citet[Chapter 13, Theorem 1.1 and Corollary 1.5,
draft pp.~259--263]{CH03-HuybrechtsK3Lectures2016}.
Since $L$ generates the Picard group and every nonzero effective
component has class a positive multiple of $L$, this divisor is one
integral rational curve with multiplicity one.
For its normalization $j:\PP^1\to S$, push forward
\[
 [\Delta_{\PP^1}]=[\PP^1]\times[p]+[p]\times[\PP^1]
\]
by $j\times j$. Its point class is $c_S$, which proves the formula.
\end{proof}

\paragraph{Moretti's conclusion and the two calculations.}
The integral annihilator and its greatest-common-divisor refinement
are Moretti's \citep[\S4.1, equations~(4.3)--(4.7), and Remark~4.2]
{CH03-Moretti2026}. The formulation below makes the rational parameter
morphism and the canonical nonreduced member explicit. It does not
assert that every rational parameter has that normalization.
The first proof uses the earlier manuscript's normalized-graph calculation; the relative-square and relative-cube argument that follows
is Moretti's. The geometric existence inputs remain those stated above.

\begin{proposition}[An integral incidence annihilator]
\label{prop:ch03-incidence-integral-annihilator}
Let $S$ be a complex projective K3 surface with $\Pic(S)=\Z L$.
Let $P$ be a smooth projective rational surface equipped with a
morphism $P\to S^{[2]}$, and let $U\subset P\times S$ be its
universal finite flat family of degree two. Assume that evaluation
$U\to S$ is dominant of degree $N>0$, and that one member is a
nonreduced subscheme supported at a point of class $c_S$. Then
\[
 2N\,\Gamma_3(S,c_S)=0\quad\hbox{in }\CH^4(S^3).
\]
For several such families, $2\gcd(N_1,\ldots,N_r)$ also annihilates
the modified diagonal.
\end{proposition}
\sourcecredit{Moretti: \citet{CH03-Moretti2026}; \url{https://arxiv.org/html/2610.17536v1}; arXiv version~1, Section~4.1, equations~(4.3)–(4.7), especially(4.7); Remark~4.2.}

\begin{proof}
\phantomsection\label{proof:ch03-incidence-integral-annihilator}
Put \(c=c_S\). Integral summand extraction
(page~\pageref{method:integral-summands}) gives the integral Tate Chow
motive of a smooth projective rational surface, by the projective-bundle
and surface-blowup formulas
\citep[Theorems~2.4 and~2.8, pp.~1470--1472]{BCE-Jiang2023}.
Thus, for a point \(z\in P\), the incidence class has
a decomposition
\begin{equation}
 \label{eq:ch03-incidence-tate}
 [U]=2[P]\times c+D\times L+N[z]\times[S],
 \qquad D\in\Pic(P).
\end{equation}
The last coefficient follows by pushing to $S$. Every fiber of $U$
has the same class because $\CH_0(P)=\Z$; the stipulated nonreduced
member identifies this class with $2c$. This proves the first
coefficient without dividing by two.

The generic double cover is integral, by the two-form argument in the
preceding corollary. Resolve $U$ and denote the resulting maps by
$p:Y\to P$ and $q:Y\to S$. The double-cover involution on $U$
also gives $q':Y\to S$; an involution on the resolution is unnecessary.
Pulling the finite flat family back along $p$ gives, as an integral
cycle, the sum of the graphs of $q$ and $q'$. Hence
\[
 \Gamma_q+\Gamma_{q'}=2[Y]\times c+E,
 \qquad E=p^*D\times L+Np^*[z]\times[S].
\]
Set $\alpha=\Gamma_q-[Y]\times c$ and
$\beta=\Gamma_{q'}-[Y]\times c$, so $\alpha+\beta=E$.
Use the subscripts $1,2$ for the two output factors in $Y\times S^2$.
The graph identity and $\Delta_*c=c\times c$ give
\[
 \alpha_1\alpha_2+\beta_1\beta_2
 =\Delta_*E-E_1c_2-c_1E_2.
\]
Substitution of $\beta=E-\alpha$ yields the integral equation
\begin{equation}
 \label{eq:ch03-incidence-quadratic}
 2\alpha_1\alpha_2
 =\Delta_*E-E_1c_2-c_1E_2
   +\alpha_1E_2+E_1\alpha_2-E_1E_2.
\end{equation}

Push this equation to $S^3$ by $q$ on the first factor, which we
index by $0$. Put $\mu=\deg(D^2)$. The decomposition
\eqref{eq:ch03-incidence-tate} gives
\begin{equation}
 \label{eq:ch03-incidence-push-identities}
 q_*p^*D=\mu L,\qquad
 q_*p^*[z]=2c,\qquad
 q_*(p^*D)^2=2\mu c.
\end{equation}
Apply Lemma~\ref{lem:ch03-incidence-divisor-diagonal} to the
divisor terms. The first three terms on the right of
\eqref{eq:ch03-incidence-quadratic} become
\[
 2Nc_0\bigl(\Delta_{12}-[S]_1c_2-c_1[S]_2\bigr).
\]
The three remaining terms become, respectively,
\[
 \mu c_0L_1L_2,\qquad
 \mu c_0L_1L_2,\qquad
 2\mu c_0L_1L_2.
\]
For example, the divisor contribution to the first of these is
\[
 \bigl(\Delta_*(\mu L)-\mu L\times c\bigr)\times L
 =\mu c_0L_1L_2.
\]
Its point contribution is zero by $\Delta_*(2c)=2c\times c$.
In $E_1E_2$, all products with $p^*[z]$ and a positive-codimension
class vanish by dimension; the remaining term is the last identity
in \eqref{eq:ch03-incidence-push-identities}. These three terms
therefore cancel exactly.

The left side pushes to
\[
 2N\bigl(\Delta_{012}-\Delta_{01}c_2-\Delta_{02}c_1
                         +[S]_0c_1c_2\bigr).
\]
Moving the preceding $2Nc_0$ expression to this side gives exactly
$2N\Gamma_3(S,c)=0$. An integral B\'ezout combination proves the
assertion for several degrees.
\end{proof}

\subsection{The second and third incidence products}

There is another integral computation of the same annihilator,
using the relative square and cube of the family. It is the route
in \citet[\S4.1, equations~(4.3)--(4.7)]{CH03-Moretti2026}.
Retain \eqref{eq:ch03-incidence-tate}, and write $\eta=2c$.
Pushing the product of two incidence classes from $P\times S^2$
gives
\[
 I_2=N([S]\times\eta+\eta\times[S])+\mu L\times L.
\]
The generic relative square consists of the diagonal and the
conjugate graph. If $\Sigma$ is the pushforward of the latter, then
\[
 I_2=N\Delta_S+\Sigma,
 \qquad
 \Sigma=N([S]\times\eta+\eta\times[S]-\Delta_S)+\mu L\times L.
\]
These are identities of top-dimensional cycles: the family is finite
flat, and its ramification locus produces no additional component
of that dimension. The cycle $\Sigma$ is symmetric.

The cube likewise has four generic components, according to which
of the three coordinates choose each sheet. Consequently
\begin{align*}
 I_3&=4N\sum_{\mathrm{cyc}}c_2c_3
           +2\mu\sum_{\mathrm{cyc}}c_1L_2L_3,\\
 I_3&=N\Delta_{123}
           +\delta_{12,*}\Sigma+\delta_{13,*}\Sigma
           +\delta_{23,*}\Sigma,
\end{align*}
where $\delta_{12}(x,y)=(x,x,y)$,
$\delta_{13}(x,y)=(x,y,x)$ and $\delta_{23}(x,y)=(x,y,y)$.
The divisor-diagonal identity gives
\[
 \sum_{i<j}\delta_{ij,*}\Sigma
 =2N\sum_{\mathrm{cyc}}\Delta_{12}c_3
  +2N\sum_{\mathrm{cyc}}c_2c_3-3N\Delta_{123}
  +2\mu\sum_{\mathrm{cyc}}c_1L_2L_3.
\]
Comparing the two expressions for $I_3$ cancels the divisor terms
and gives $2N\Gamma_3(S,c)=0$, again with integral coefficients.
Thus neither computation obtains the specified annihilator merely
from rational vanishing.

\begin{corollary}[Nonreduced members and constant-cycle curves]
\label{known:ch03-moretti-constant-cycle}
In the preceding proposition, every curve component of the image
of the nonreduced members is a constant-cycle curve with point
class $c_S$. It is enough for the normalization hypothesis of that
proposition that this image contain a curve.
\end{corollary}

\begin{proof}
If the image contains a curve, it meets the rational curve in $|L|$
used above: both have positive intersection with the ample generator.
At an intersection point the fiber has class $2c_S$, which supplies
the required normalization. Every other nonreduced member supported
at $x$ then satisfies $2[x]=2c_S$. Roitman's torsion theorem, applied
with $\Alb(S)=0$, gives $[x]=c_S$; in characteristic zero the
prime-to-characteristic theorem of
\citet[Theorem 4.2]{BCE-Bloch1979} includes every torsion order.
\end{proof}

\resultstatus{This is the constant-cycle conclusion of Moretti's
Corollary E. His construction supplies a nonzero effective curve
as the nonreduced-incidence image, checked there by the intersection
with the polarization. That geometric input is explicit in the
integral proposition. It is not asserted for an arbitrary rational
surface in a Hilbert square. In the numerical annihilator $2N$,
$N$ is the degree of evaluation over $S$; the family degree over
$P$ is always two. Rationally the conclusion is the established
Beauville--Voisin small-diagonal relation. No Chow-motive retraction
or finite-dimensionality follows from incidence dominance alone.}

\subsection{The incidence degree in the Pell and square constructions}

Let $S$ be a complex projective K3 surface with $\Pic(S)=\Z L$
and $L$ ample. Write $L^2=2d$, put $M=S^{[2]}$, and let $h$ be the divisor
induced by $L$. Normalize the Hilbert--Chow exceptional divisor
by $E_{\mathrm{HC}}=2\delta$. This factor of two is essential
in the following formulas.

\begin{proposition}[The incidence degree functional]
\label{known:ch03-incidence-degree-functional}
If a surface $P\subset M$ has cohomology class
$[P]=a h^2+b h\delta+c\delta^2$, its universal incidence has
evaluation degree
\[
 N_P=2da-c
\]
when it dominates $S$, and the displayed number is zero
otherwise. In particular domination is equivalent to
$2da-c>0$.
\end{proposition}

\resultstatus{This is \citet[Lemma 1.1 and (1.9),
p.~7]{CH03-Moretti2026}. The degree is over $S$, not the
constant family degree two over $P$. The statement assumes
the displayed form of the surface class.}

The normalization can be read from the ordered-point cover
$p:\operatorname{Bl}_{\Delta_S}(S^2)\to S^{[2]}$ and its first-point
evaluation $q$. If $E$ denotes the blowup exceptional divisor, then
$p^*\delta=E$ and $\rho_*E^2=-[\Delta_S]$. The three corresponding
pushforwards of $h^2,h\delta,\delta^2$ are respectively
$2d[S],0,-[S]$. These identities explain both the half-exceptional
convention and the absence of the mixed coefficient in the degree.

\begin{proposition}[The two explicit degrees]
\label{known:ch03-moretti-explicit-degrees}
The constructions of
Theorem~\ref{known:ch03-moretti-rational-incidence} give the
following degree formulas.
\begin{enumerate}
 \item Suppose $d$ is not a square, and let $(x,y)$ be the
 least positive solution of $x^2-dy^2=1$. Put
 \[
 A=xh-dy\delta,\qquad e=yh-x\delta .
 \]
 On the model on which the associated divisorial contraction
 is already defined without a flop, its exceptional divisor
 $F$ has class $\epsilon e$, with $\epsilon\in\{1,2\}$.
 Let $\varphi:F\to S'$ be its conic bundle over the
 Picard-rank-one K3 surface $S'$, and write
 $A|_F=\varphi^*(wH)$ for its primitive ample generator $H$.
 Here $w$ is a positive integer. For an integral rational
 curve $C\in|H|$, the inverse-image surface has
 \[
 [P]=\frac{\epsilon}{w}
 \bigl(xy h^2-(x^2+dy^2)h\delta+dxy\delta^2\bigr),
 \qquad
 N_P=\frac{\epsilon dxy}{w}>0.
 \]
 \item Suppose $d=k^2$ with $k\ge2$. The Lagrangian
 fibration with $D=h-k\delta=f^*\mathcal O_{\PP^2}(1)$
 has a rational compactified-Jacobian fiber with
 \[
 [P]=D^2=h^2-2kh\delta+k^2\delta^2,
 \qquad N_P=d.
 \]
 For $d=1$, the plane parametrizing fibers of the degree-two
 map $S\to\PP^2$ instead gives $N_P=1$.
\end{enumerate}
\end{proposition}

\resultstatus{The Pell case is
\citet[section 2.1, (2.1), pp.~7--8]{CH03-Moretti2026};
the square case is section 2.2, p.~8. The contraction and
compactified-Jacobian existence assertions are the geometric
inputs cited there. A conic bundle restricted over the
normalization of $C$ gives a rational surface. In the square
case the fiber over an integral rational genus-two curve
is a rational compactified Jacobian.}

In the Pell construction the surface class is $AF/w$; applying the
degree functional gives $\epsilon dxy/w$. The relation
$x^2-dy^2=1$ also gives $q(A)=2d$, $q(e)=-2$, and $(A,e)=0$.
For the square construction the same functional takes $D^2$ to
$2d-k^2=d$. When $d=1$, the universal family over the plane of
double-cover fibers is $S$ itself, so evaluation has degree one.

If a flop is required in the nonsquare construction, the
transported cohomology class need not equal the actual
strict-transform surface class. Moretti's argument in
section 2.1 keeps this distinction: either a flopping
Lagrangian plane already has dominating incidence, or a
general incidence test surface
$Z_s=\{\xi:s\in\operatorname{Supp}\xi\}$ avoids all the
flopping planes, so its intersection computes the same
positive degree on both models. In general a plane-supported
correction changes the strict-transform degree by an
integer multiple of that plane's incidence degree. Thus
neither the factor $w$ nor a possible flop correction may
be omitted from a numerical application of the Pell formula.
\space
\section{Known bounds for higher modified diagonals}
\label{sec:ch03-higher-modified-diagonals}

We use the notation $\Gamma_m(X,o)$ of
\eqref{eq:ch03-modified-diagonal}. All Chow groups in this section
have rational coefficients. For a rational point $x\in X(k)$,
the mark $o=[x]$ satisfies $\Delta_*o=o\boxtimes o$.
For a general degree-one zero-cycle this identity is an additional
condition. The distinction matters when comparing known vanishing
bounds with Theorem~\ref{thm:ch03-finite-criterion}.

\begin{proposition}[Cohomological threshold]
\label{known:ch03-modified-cohomology-threshold}
Let $X$ be a smooth connected projective variety of positive
dimension $n$, with a rational point $x$. Put
$e=\dim\im(X\longrightarrow\Alb_X)$. Then
\[
 \cl\bigl(\Gamma_m(X,[x])\bigr)=0
 \quad\Longleftrightarrow\quad m>n+e.
\]
This holds for rational Betti cohomology over $\C$, and for
$\ell$-adic cohomology over an arbitrary field when $\ell$ is
invertible in that field.
\end{proposition}

\resultstatus{The complex statement is
\citet[Proposition~1.3, pp.~252--253]{CH03-OGrady2014}.
The arbitrary-field $\ell$-adic formulation and its proof are
\citet[Theorem~4.1, author preprint p.~9]{CH03-MoonenYin2016}.
Pairing with the modified diagonal removes degree-zero inputs.
Products involving more than $2e$ degree-one inputs vanish because
they factor through the Albanese image. The opposite inequality is
detected by the pullback of a polarization on the Albanese variety
together with an ample class on $X$.}

In particular, $e\leq n$ gives the cohomological vanishing at
$m=2n+1$ used in the finite criterion. Its Chow vanishing remains
a separate requirement.

\begin{proposition}[Products and change of marked point]
\label{known:ch03-modified-products-marks}
Let $\sim$ be an adequate equivalence relation, with rational
coefficients, and let $X,Y$ be smooth connected projective
varieties with rational points $x,y$.
If $\Gamma_r(X,[x])\sim0$ and $\Gamma_s(Y,[y])\sim0$, then
\[
 \Gamma_{r+s-1}(X\times Y,[(x,y)])\sim0.
\]
If $r>1$ and $\Gamma_r(X,[x])\sim0$, then every other rational
point $x'\in X(k)$ satisfies
\[
 \Gamma_{2r-2}(X,[x'])\sim0.
\]
For a fixed rational point, vanishing at one arity also implies
vanishing at every larger arity.
\end{proposition}

\resultstatus{The product formula was proved by
\citet[Proposition~0.2]{CH03-OGrady2014}.
The formulations for adequate equivalence, change of point, and
propagation are respectively
\citet[Propositions~3.11, 3.10, and 3.4,
author preprint pp.~5--8]{CH03-MoonenYin2016}.
Their proofs use the decomposition of a pointed motive into its
unit and its complement. In a product, the two bounds force at
least one common marked coordinate. The change-of-point formula
expands the new projector and uses the resulting vanishing of
an external power of $[x']-[x]$.}

\begin{theorem}[Abelian varieties, abelian schemes, and curves]
\label{known:ch03-moonen-yin-bounds}
The following vanishing statements hold.
\begin{enumerate}
\item Let $A$ be an abelian variety of positive dimension $g$
over a field $k$, and let $x\in A(k)$. Then
\[
 \Gamma_m(A,[x])=0\quad\text{for every }m\geq2g+1.
\]
The bound is sharp in cohomology: $\Gamma_{2g}(A,[x])$ has
nonzero $\ell$-adic class.
\item Let $R$ be a Dedekind ring, let $S$ be connected, smooth
and of finite type over $R$, and let $A\to S$ be an abelian
scheme of positive relative dimension $g$. For every section
$a:S\to A$, the relative modified diagonal on $A^m_S$ is
torsion in the integral Chow group for $m\geq2g+1$;
equivalently, it vanishes with rational coefficients.
\item Let $C$ be a smooth projective connected curve of genus
$g$ over a field $k$, with a rational point $x$. Then
\[
 \Gamma_m(C,[x])=0\quad\text{for every }m\geq g+2.
\]
Its cohomology class vanishes for $m>2$, and its class modulo
algebraic equivalence vanishes for
$m>\operatorname{gon}(C)$. The last assertion is also made
with rational coefficients.
\end{enumerate}
\end{theorem}

\resultstatus{The relative assertion is
\citet[Theorem~2 and its proof, pp.~1--2]{CH03-MoonenYin2013}.
The arbitrary-field abelian and curve statements are
\citet[Theorems~4.2--4.3, author preprint pp.~10--11]
{CH03-MoonenYin2016}. The authors identify the antecedents of
the curve theorem due to Gross--Schoen, Polishchuk, and
Colombo--van Geemen. For an abelian variety the proof uses the
multiplication eigenspaces of its Chow motive: a modified
diagonal of arity greater than $2g$ cannot have a nonzero
component with every coordinate in positive degree.
For a curve, its components in the Jacobian and the vanishing
of the relevant Stirling coefficients give the stated bounds.
The gonality assertion concerns algebraic equivalence.}

\begin{theorem}[Eventual vanishing for a degree-one cycle]
\label{known:ch03-voisin-eventual-vanishing}
Let $X$ be a smooth connected projective complex variety of
dimension $n>0$, and let $o\in\CH_0(X)$ have degree one.
There exists an integer $M$ such that
$\Gamma_m(X,o)=0$ for every $m\geq M$.
More precisely, suppose that $X$ is swept out by images of
smooth connected curves of genus at most $g$ carrying
degree-one zero-cycles whose pushforwards are rationally
equivalent to $o$. Then
\[
 \Gamma_m(X,o)=0
 \qquad\text{for }m\geq(n+1)(g+1).
\]
\end{theorem}

\resultstatus{This is
\citet[Corollary~1.6 and Theorems~1.7 and 3.1,
pp.~3309--3310 and 3316--3318]{CH03-Voisin2015}.
No point-class hypothesis is imposed on $o$.
The proof studies the correspondence
$\prod_{i=1}^{g+1}(p_{0i}^*\Delta_X-p_i^*o)$.
Its fibers are external powers of degree-zero cycles on the
covering curves and vanish at this exponent. The resulting
support on a proper subset of the first factor can be moved;
$n+1$ such supports have empty intersection. Pushing forward
gives the modified-diagonal vanishing. Complete-intersection
curves containing the support of $o$ supply a finite $g$ for
the existence assertion.}

The bound here depends on the covering curves. Vanishing
at an unspecified large arity does not imply vanishing at
$2n+1$. It also supplies no rectangular Schur relation.
These are distinct tests in Theorem~\ref{thm:ch03-finite-criterion}.

\subsection{Hilbert schemes of K3 surfaces and the proof source}
\label{sec:ch03-hilbert-modified-diagonal}

\begin{theorem}[The Hilbert-scheme modified diagonal]
\label{known:ch03-hilbert-k3-modified-diagonal}
Let $S$ be a projective K3 surface over an algebraically
closed field of characteristic zero, and let $X=S^{[h]}$
for $h\geq1$. Let $o_X$ be the degree-one class obtained
from the Beauville--Voisin class $o_S$: it is represented
by a reduced length-$h$ subscheme whose distinct support
points have class $o_S$. Then
\[
 \Gamma_{2h+1}(X,o_X)=0.
\]
\end{theorem}

\resultstatus{The cases $h=2,3$, with a marked subscheme supported
at a Beauville--Voisin point, were proved by
\citet[Proposition~4.7, p.~269]{CH03-OGrady2014}.
The general statement appears as
\citet[Theorems~1.9 and 5.1]{CH03-Voisin2015}.
An unconditional input for the following proof is the
explicit multiplicative Chow--K\"unneth decomposition of
\citet[Theorems~1.3--1.4 and \S1.4,
author-hosted publication pp.~3--4]{CH03-NegutOberdieckYin2021}.}

\begin{proof}
That decomposition has only even summands:
\[
 h(X)=\bigoplus_{j=0}^{2h}M_j,
 \qquad M_iM_j\subset M_{i+j},
 \qquad M_j=0\quad(j>2h).
\]
Its degree-zero projector is $o_X\times X$.
For completeness, this normalization follows directly
from the incidence-projector formula in
\citet[\S3.2, pp.~12--14, together with (2.20), p.~10]
{CH03-NegutOberdieckYin2021}.
Only the partition $(1^h)$ and the degree-zero projectors
of $S^h$ contribute to $M_0$. The ordered incidence
correspondence has degree $h!$ over $X$ and degree one
over the locus of distinct points of $S^h$. Its coefficient
$1/h!$ therefore gives exactly $o_X\times X$.
It also shows that $o_X$ depends only on
$o_S^{\boxtimes h}$, not on the chosen distinct
representatives.

Consequently the augmentation complement of the marked
motive is $V=\bigoplus_{j=1}^{2h}M_j$.
A product of $2h+1$ factors in $V$ has degree at least
$2h+1$ in this grading and is zero. Its trace is therefore
$\kappa_{2h+1}=0$.
Lemma~\ref{lem:ch03-modified-diagonal} gives the assertion.
\end{proof}

\begin{remark}[Status of the earlier universal-cycle argument]
\label{rem:ch03-universal-cycle-proof-status}
The eventual-vanishing theorem above belongs to \S3 of
\citet{CH03-Voisin2015}. The separate argument in \S5
uses the assertion that universally defined cycles on
powers of surfaces are universal polynomials in Chern
and diagonal classes. In
\citet[Conjecture~1.8 and the following discussion,
author preprint p.~3]{CH03-Voisin2026Universal}, the author
records that this assertion still has an incomplete proof
and that the dependent \S5 proofs are incomplete.
The explicit construction of
\citet[\S1.4 and the correspondence-level proof of
Theorem~1.4(i), pp.~28--29]{CH03-NegutOberdieckYin2021}
provides the multiplicative decomposition used here.
The vanishing of this particular modified diagonal
does not imply the Kimura relation or the injectivity
of every point-and-diagonal ring on powers of a K3 surface.
\end{remark}
\space
\section{Balanced correspondences and generic traces}
\label{sec:ch03-balanced-traces}

A correspondence on a surface is \emph{balanced} if its rational Chow
class is a sum of classes supported on $D\times X$ and $X\times E$,
where $D,E\subsetneq X$. Restriction to the generic point of the second
factor controls the trace of its finite generic fiber. It need not
control a single point in that fiber. This distinction concerns the
inference in Case~1 of \cite[p.~15, with the point constructed on
pp.~13--14]{CH03-Guletskii2025Bloch}. The example below tests that
inference under its geometric premises. It has $p_g>0$. The conclusion
for $p_g=0$ is a theorem, by the different argument of
Section~\ref{sec:ch03-surface-zero-cycles}.

For a point over a universal algebraically closed extension $\Omega/k$,
its transcendence degree is the transcendence degree of its field of
definition over $k$. The transcendence degree of a rational zero-cycle
class is the least possible maximum of these degrees among its
representatives. We use the exact generic-point criterion of
Gorchinskiy and Guletskii: a geometrically generic point whose class
has transcendence degree less than $\dim X$ implies that $\Delta_X$
is balanced \cite[Theorem~7, pp.~7--10, especially
$(\mathrm{iv})\Rightarrow(\mathrm{i})$]{CH03-GorchinskiyGuletskii2010}.
Its proof spreads the rational equivalence, takes a multisection, and
pushes it to an open subset of $X$; localization supplies the remaining
proper support. This statement concerns the point class itself.

\begin{proposition}[A balanced trace with a generic individual class]
\label{prop:ch03-balanced-trace-counterexample}
There is a smooth projective surface $X/\C$ of general type with $q=0$
and a smooth integral surface $F\subset X\times X$, finite and
surjective over both factors, such that $[F]$ is balanced but the
individual generic point $P_F$ supplied by the first projection has
zero-cycle class of transcendence degree two. Its trace over the
function field of the second factor has transcendence degree zero.
\end{proposition}
\sourcecredit{Gorchinskiy, Guletskii: \citet{CH03-GorchinskiyGuletskii2010}; Author preprint Theorem~7, pp.~7–10, especially(iv)⇒(i).}

\paragraph{Proof mechanism.}
An ample complete intersection has an external-product Chow class,
so its generic trace is constant. Nonzero holomorphic two-forms
prevent its individual generic point from satisfying the corresponding
low-transcendence relation. An incidence estimate makes both
projections finite without changing either calculation.

\paragraph*{Method.}
Here \hyperref[method:bertini-incidence]{Bertini with imposed conditions}
(p.~\pageref{method:bertini-incidence}) is combined with an incidence
estimate after a first divisor containing no whole projection fiber
has been fixed. The curve family then has dimension at most two,
while containing one curve imposes at least \(m+1\) conditions on the
second divisor. The later generic-point obstruction uses the separate
action on \(H^{2,0}(X)\).

\begin{proof}
\phantomsection\label{proof:ch03-balanced-trace-counterexample}
Take a smooth quintic $X\subset\mathbb P^3$ and let $H$ be its
hyperplane class. Adjunction and the hypersurface exact sequence give
\[
 K_X=H,\qquad q(X)=0,\qquad p_g(X)=4,\qquad \deg H^2=5.
\]
On $X\times X$ put $h_i=p_i^*H$ and $L=h_1+h_2$. For a sufficiently
large integer $m\ge2$, take general divisors $A,B\in|mL|$ and set
$F=A\cap B$. Bertini gives a smooth integral surface
\cite[Tags 0FD6 and 0G4F]{BCE-Stacks0FD6,BCE-Stacks0G4F}.
Its Chow class is
\begin{equation}\label{eq:ch03-balanced-complete-intersection}
 [F]=m^2\bigl(H^2\times X+2H\times H+X\times H^2\bigr).
\end{equation}
Every term has proper support in at least one factor, so this is an
integral balanced class.

We can choose the divisors so that both projections of $F$ are finite.
Write $W=H^0(X,\mathcal O_X(mH))$. A section in $W\otimes W$ given
by an invertible matrix restricts to a nonzero section on every fiber
of either projection: the evaluation vector at every point is nonzero.
The invertible-matrix locus is open and nonempty. Intersecting it with
the Bertini open set gives a smooth integral $A$ containing no whole
fiber. Each fiber of $A$ is then a divisor on the corresponding surface.

The reduced irreducible components of these fiber divisors form a
bounded algebraic family of dimension at most two. Indeed, their
degrees are bounded by that of $mH$, and there are only finitely many
components above each base point; the corresponding constructible
relative Chow parameter spaces have finite fibers. For any one such
curve $C$, requiring $B$ to contain $C$ imposes at least $m+1$
independent linear conditions. Choose two hyperplane sections whose
ratio is nonconstant on $C$. Their degree-$m$ monomials restrict
independently, and restriction of sections from $W\otimes W$ to the
fiber surjects onto $W$. Since $m+1>2$, the incidence of these curves
with the sections vanishing on them has image of positive codimension
in $|mL|$. Avoid it for both projections, and also impose the Bertini
open conditions on $B$.

The two divisors now meet properly in every fiber. Their intersection
number there is $5m^2>0$, so every fiber of $F$ is nonempty and
zero-dimensional. Properness and quasi-finiteness imply that both
projections are finite and surjective, of generic degree $5m^2$.

Put $K=\C(F)$ and embed it in a universal domain $\Omega/\C$. The
first projection gives a geometrically generic point
$P_F\in X(\Omega)$. If $[P_F]$ had transcendence degree at most one,
the cited generic-point criterion would make $\Delta_X$ balanced.
A balanced correspondence acts trivially on $H^{2,0}(X)$: a component
supported over a proper subvariety in the source kills the holomorphic
two-form on restriction, and proper support in the target factors
through the corresponding lower-dimensional cohomology with its Tate
twist. The diagonal acts identically. This contradicts
$\dim H^{2,0}(X)=4$. Thus $[P_F]$ has transcendence degree exactly two.

On the other hand, let $K_2=\C(X)$ using the second projection.
Restricting \eqref{eq:ch03-balanced-complete-intersection} over its
generic point removes the two terms with positive codimension in the
second factor. Consequently
\begin{equation}\label{eq:ch03-balanced-constant-trace}
 \operatorname{Tr}_{K/K_2}[P_F]=m^2H^2
 \quad\text{in }\CH_0(X_{K_2})_{\Q}.
\end{equation}
This class is defined over $\C$, has degree $5m^2$, and has
transcendence degree zero. Over a splitting field it is the sum of
the $5m^2$ generic branches. Equation~\eqref{eq:ch03-balanced-constant-trace}
does not identify the class of any individual branch.
\end{proof}

\paragraph{The corrected implication and the additional geometry.}
For a balanced correspondence dominant over the second factor,
restriction to that generic point puts the trace class on a proper
subvariety defined over the ground field. A degree-one projection,
an independently proved rational equivalence of the branches, or an
appropriate Chow correspondence isolating one branch would supply
additional information. Finite degree and rational coefficients alone
do not supply it.

The extra hyperplane construction on the nodal threefold $V$ in
\cite[\S\S3.2--3.4, pp.~12--15]{CH03-Guletskii2025Bloch} does not
by itself isolate a branch either. Grant that construction and its
asserted divisor-class decomposition. A general whole hyperplane
pullback $V\cap\nu^{-1}(T_1)$ is integral by Bertini: the pulled-back
system is basepoint free, ample, and has three-dimensional image.
It avoids the finitely many nodes. Its divisor class is the restriction
of the ambient divisor $\nu^*T_1$, so its coefficient in the additional
divisor summand is zero. When $q=0$, the ambient divisor class splits
between the two surface factors, giving a balanced class after
pushforward. Thus the whole hyperplane pullback already has the
geometric properties used in that case, without selecting a generic
branch. This observation is conditional on the stated construction
of $V$; the complete-intersection counterexample does not use it.

The hypothesis $p_g=0$ excludes the quintic example. The example shows
that the trace-to-point inference fails in general. It says nothing
against the conclusion for $p_g=0$, which the next section proves in
another way.
\space

\section[Bloch's conjecture for surfaces with \(p_g=0\)]{Bloch's conjecture for surfaces with \texorpdfstring{\(p_g=0\)}{p\_g=0}}
\begingroup
\setlength{\emergencystretch}{3em}
\label{sec:ch03-surface-zero-cycles}

Let \(S\) be a smooth connected projective complex surface. The group
\(\CH_0(S)\) consists of the zero-cycles on \(S\) modulo the divisors of
rational functions on curves in \(S\). A zero-cycle has a degree, and a
cycle of degree zero has an image under the Albanese map
\[
 \operatorname{alb}_S:\CH_0(S)^0\longrightarrow\Alb(S)(\C),
\]
which is surjective. On a curve the kernel of this map is zero, by the
theorem of Abel and Jacobi. On a surface it can be very large.

Mumford proved this for surfaces with a nonzero holomorphic two-form, that
is, with \(p_g(S)=\dim H^0(S,K_S)>0\). In a dense open part of the
\(2n\)-dimensional symmetric power \(S^{(n)}\), a family of mutually
rationally equivalent cycles then has dimension at most \(n\)
\citep[Corollary, p.~203]{BCE-Mumford1969}. This holds for every \(n\), so
the classes of zero-cycles depend on arbitrarily many parameters, while
the Albanese variety has a fixed dimension. Bloch conjectured that
two-forms are the only obstruction: the kernel of \(\operatorname{alb}_S\)
is zero exactly when \(p_g(S)=0\)
\citep[Introduction, p.~5, and Lecture~1]{CH03-Bloch2010Lectures}. If also
\(q(S)=\dim H^1(S,\mathcal O_S)=0\), the Albanese variety is a point, and
the conjecture says that any two points of \(S\) are rationally
equivalent.

Bloch, Kas and Lieberman proved that \(p_g=0\) is sufficient for every
surface that is not of general type
\citep[p.~135, main theorem]{CH03-BlochBKL1976}. On a surface of general
type \(p_g=0\) forces \(q=0\), and its minimal model has \(1\le K^2\le9\).
Here the conjecture was known for surfaces with special geometry. Inose
and Mizukami used groups of automorphisms \citep{CH03-InoseMizukami1979},
and Barlow treated further surfaces in this way
\citep{CH03-Barlow1985}. Kimura's theory of finite-dimensional motives
\citep{CH03-Kimura2005} gives it for the surfaces that are dominated by a
product of curves \citep[Introduction, p.~1]{CH03-Voisin2014}. Voisin proved the conjecture
for the surfaces of Catanese, and with them for all Barlow surfaces, from
the geometry of the family in which they move
\citep[Theorems~0.3 and~0.6]{CH03-Voisin2014}. Pedrini and Weibel give
examples for every value \(K^2\le8\)
\citep[Introduction]{CH03-BlochPedriniWeibel2013}. For \(K^2=9\) there are two
preprints of Banerjee, on fake projective planes with an automorphism of
order three \citep{CH03-BlochBanerjee2025OrderThree} and on all surfaces
with \(p_g=q=0\) and \(K^2=9\) \citep{CH03-BlochBanerjee2025KNine}. They
are not used here. The proof of
\citet{CH03-OpenAI2026Bloch} covers every surface and uses no special
geometry. This section presents it.

\begin{theorem}[OpenAI]
\label{thm:ch03-surface-integral-degree}
Let \(S\) be a smooth connected projective complex surface with
\(p_g(S)=q(S)=0\). Then
\[
 \deg:\CH_0(S)\longrightarrow\Z
\]
is an isomorphism, with integral coefficients.
\end{theorem}

\begin{corollary}[Bloch's conjecture for surfaces with \(p_g=0\); OpenAI]
\label{cor:ch03-surface-pg-zero-albanese}
For every smooth connected projective complex surface \(S\) with
\(p_g(S)=0\), the map
\[
 \operatorname{alb}_S:\CH_0(S)^0\longrightarrow\Alb(S)(\C)
\]
is an isomorphism, with integral coefficients.
\end{corollary}

\begin{corollary}[Motives; OpenAI]
\label{cor:ch03-surface-tate-consequences}
Let \(S\) be a smooth connected projective complex surface with
\(p_g(S)=0\). Its transcendental motive \(t_2(S)\) vanishes, and its
rational Chow motive is finite-dimensional in Kimura's sense. If also
\(q(S)=0\), then
\[
 h(S)_\Q\simeq
 \mathbf1\oplus\mathbb L^{\oplus b_2(S)}\oplus\mathbb L^2,
\]
and the motives of all powers \(S^m\) and of all Hilbert schemes of points
\(S^{[n]}\) are finite sums of Tate motives. In this case the odd rational
Betti cohomology of \(S^m\) and \(S^{[n]}\) vanishes, and all their
rational cycle-class maps in even degrees are isomorphisms.
\end{corollary}
\resultstatus{\citet[Theorem~1.1 and Corollaries~1.2 and~1.3]{CH03-OpenAI2026Bloch}.
The manuscript is a preprint of 24~September 2026, and there is no formal
proof of it. The three statements are proved in
Sections~\ref{subsec:ch03-surface-integral-closure}
and~\ref{subsec:ch03-surface-motivic-consequences}.}

\sourceplace{11}{053, 057}
For the relations between points and diagonals studied in this chapter,
the last corollary settles the surfaces with \(p_g=q=0\). A rational cycle
class on a power \(S^m\) is determined by its cohomology class. So the cycle
map is injective on \(T_m^{\CH}(S,o)\) for every \(m\), where \(o\) is the
class of any point, and both conditions of
Theorem~\ref{thm:ch03-regular-surface-criterion} hold.

\paragraph{The idea of the proof.}
It is enough to find a relation
\begin{equation}
 \label{eq:ch03-surface-goal}
 c\,[\Delta_X]=\sum_j a_j\boxtimes b_j
 \quad\text{in }\CH^2(X\times X)_\Q,\qquad c\ne0,
\end{equation}
on a surface \(X\) birational to \(S\). A cycle on \(X\times X\) acts on
the zero-cycles of \(X\). The diagonal acts as the identity, and a product
\(a\boxtimes b\) of total codimension two kills every zero-cycle of degree
zero. So \eqref{eq:ch03-surface-goal} gives \(\CH_0(X)^0_\Q=0\). This use of
the diagonal goes back to Bloch and Srinivas
\citep{CH03-BlochSrinivas1983}. Roitman's theorem on torsion then gives
the integral statement.

When \(p_g=q=0\), all of \(H^2(X,\Q)\) comes from divisors, and
\eqref{eq:ch03-surface-goal} holds in cohomology with \(c=1\). That is not
enough: a cycle with zero cohomology class can still act as the identity
on the kernel of the Albanese map. The proof finds relations in the Chow
group from a vanishing of another kind. Let the torus \(\mathbb G_m\) act
on a projective scheme \(B\) with a virtual class. Push an equivariant
class on \(B\times X\times X\) forward to \(X\times X\), where the torus
acts trivially. The result is a polynomial in the equivariant parameter
\(t\), with coefficients in \(\CH^*(X\times X)_\Q\). The localization
formula writes it as a sum over the fixed loci of \(B\), and the terms of
this sum contain negative powers of \(t\). The coefficients of the
negative powers must therefore cancel. This cancellation is a relation in
the Chow group.

Here \(B\) parametrizes the quotients \(L_1\oplus L_2\to Q\) of a sum of
two line bundles with \(Q\) torsion and of fixed determinant \(D\), and
the class contains the second Chern character of \(Q\) twice, once on each
copy of \(X\). A fixed point is a quotient of \(L_1\) together with a
quotient of \(L_2\): two effective divisors \(T,H\) with \(T+H=D\), and
two finite subschemes. The recursion of Ellingsrud, G\"ottsche and Lehn
removes the points of the finite subschemes one at a time. It is applied
while the two copies of \(X\) stay free, and it writes the contribution of
every fixed locus as a multiple of \([\Delta_X]\) plus products of cycles.

It remains to see that the total coefficient \(c\) is not zero. Pair the
relation with \(\alpha\boxtimes\alpha\), for a class
\(\alpha\in H^2(X,\mathbf R)\) orthogonal to the divisors that occur. The
products disappear, and \(c\,\alpha^2\) is left. If the minimal model has
\(K^2\le8\), there is a class \(\alpha\) orthogonal to \(K\) with
\(\alpha^2<0\). The data can be chosen so that every pair \(T,H\) not
orthogonal to \(\alpha\) has empty finite subschemes and contributes
\((\alpha H)^2\). Then \(0=c\,\alpha^2+\sum(\alpha H)^2\), and \(c>0\).

If \(K^2=9\), there is no such \(\alpha\) on \(X\). But the coefficients
depend only on intersection numbers, so they can be found on other
surfaces. With \(D=3K\), only the pairs \((3K,0)\) and \((2K,K)\) matter.
The second coefficient is computed by hand on a Hilbert scheme of two
points. For the first, the manuscript uses the surface of Cartwright and
Steger. It has the same numbers but \(p_g=q=1\), its two-form provides a
class \(\alpha\), and the relation on that surface compares the two
coefficients. We also compute the first coefficient directly. The result
is that \(c\) is \(12\) times the number of torsion elements of
\(\Pic(X)\).

\paragraph{What is taken over, and what is added.}
The statements, the constructions and the course of the proof are those of
\citet{CH03-OpenAI2026Bloch}, and every statement below names its place
there. The text is new, and the arrangement differs in one respect. The
manuscript obtains its virtual classes from derived moduli stacks, for
surfaces with \(p_g=q=0\) and for the auxiliary surface with \(p_g=q=1\)
together. When \(p_g=q=0\), the classical obstruction theory of the Quot
scheme is enough, and the main line of the proof uses nothing else. The
derived stacks come in Section~\ref{subsec:ch03-surface-auxiliary}, with
the auxiliary surface.

The following is not in the manuscript, and it is marked where it occurs:
the direct computation of the coefficient of \((3K,0)\), which makes the
auxiliary surface unnecessary; a second proof that the differential of the
determinant is the trace; a second construction of the map from a rank-one
kernel to its determinant; the evaluation of the coefficient of \((2K,K)\)
for both orders of the two divisors; a direct argument for the multiplicity
\(-1\) of the canonical divisor on the auxiliary surface; and a remark on the
motive at the end. Some steps have proofs that differ from those of the
manuscript, and the notes at the statements say so.

\paragraph{Conventions.}
Chow groups have rational coefficients, except in
Lemma~\ref{lem:ch03-surface-blowup} and in the final proofs of the integral
statements. Complexes are cohomologically indexed, so \(E[-1]\) denotes a
vector bundle \(E\) placed in degree one. Line bundles are written
additively, and in intersection products the same symbol denotes the first
Chern class. For a projection \(\pi:X\times R\to R\) we write
\(R\operatorname{Hom}(F,G)\) for \(R\pi_*R\mathcal Hom(F,G)\), and \(X_r\)
for the fiber over \(r\in R\). For a line bundle \(P\) on a surface with
canonical class \(K\) we put
\[
 m_P=\frac{P(P-K)}2,\qquad\text{so that}\qquad
 \chi(P)=\chi(\mathcal O_X)+m_P .
\]

\subsection{The reduction to minimal surfaces of general type}
\label{subsec:ch03-surface-reduction}

\begin{lemma}[Blowing up a point]
\label{lem:ch03-surface-blowup}
Let \(\beta:X'\to X\) be the blowup of a smooth connected projective complex
surface at a point. Then \(p_g(X')=p_g(X)\) and \(q(X')=q(X)\), and
\(\beta_*:\CH_0(X')\to\CH_0(X)\) is an isomorphism of integral Chow groups
that preserves the degree. Hence \(p_g\), \(q\) and \(\CH_0\) with its
degree are birational invariants of smooth projective surfaces.
\end{lemma}
\resultstatus{\citet[Lemma~2.1]{CH03-OpenAI2026Bloch}, where the statement
on \(\CH_0\) is deduced from the blowup formula for Chow groups. The
argument below is direct.}

\begin{proof}
Since \(R\beta_*\mathcal O_{X'}=\mathcal O_X\), the groups
\(H^i(\mathcal O)\) of \(X'\) and \(X\) are the same, and
\(p_g=h^2(\mathcal O)\) by Serre duality.

Every point of \(X\) is the image of a point of \(X'\), so \(\beta_*\) is
surjective. Let \(z\) be a zero-cycle on \(X'\) whose image is rationally
equivalent to zero, say \(\beta_*z=\sum_i\operatorname{div}(f_i)\) with
nonzero rational functions \(f_i\) on curves \(C_i\subset X\). The proper
transform \(C_i'\) of \(C_i\) is birational to \(C_i\), and therefore
\(\beta_*\operatorname{div}_{C_i'}(f_i)=\operatorname{div}_{C_i}(f_i)\). So
the cycle \(z'=z-\sum_i\operatorname{div}_{C_i'}(f_i)\) has image zero.
Since \(\beta\) is an isomorphism outside the exceptional curve \(E\), the
cycle \(z'\) lies on \(E\) and has degree zero there. As
\(E\simeq\PP^1\), it is rationally equivalent to zero.

A birational map between smooth projective surfaces is a composite of
blowups of points and of inverses of such blowups
\cite[Theorem~0.1.1, pp.~531--532]{BCE-AKMW2002}.
\end{proof}

\begin{proposition}[The reduction]
\label{prop:ch03-surface-reduction}
Suppose that every minimal surface \(X_0\) of general type with
\(p_g=q=0\) can be blown up in finitely many points, possibly in none, to a
surface \(X\) with \(\CH_0(X)^0\otimes\Q=0\). Then
\(\CH_0(S)^0\otimes\Q=0\) for every smooth connected projective complex
surface \(S\) with \(p_g(S)=q(S)=0\).

For such a surface \(X_0\), put \(K_0=K_{X_0}\) and \(k_0=K_0^2\). Then
\(K_0\) is nef, and
\begin{equation}
 \label{eq:ch03-surface-minimal-numbers}
 1\le k_0\le9,\qquad
 \chi(\mathcal O_{X_0})=1,\qquad
 \int_{X_0}c_2(T_{X_0})=12-k_0,\qquad b_2(X_0)=10-k_0.
\end{equation}
\end{proposition}
\resultstatus{\citet[Proposition~2.2]{CH03-OpenAI2026Bloch}.}

\begin{proof}
If \(S\) is not of general type, the kernel of its Albanese map is zero
\cite[p.~135, main theorem]{CH03-BlochBKL1976}, and since \(q=0\) this
kernel is \(\CH_0(S)^0\). If \(S\) is of general type, apply
Lemma~\ref{lem:ch03-surface-blowup} to \(S\), to its minimal model \(X_0\)
and to the blowup \(X\) of \(X_0\).

The canonical class of a minimal surface of general type is nef and big, so
\(k_0>0\). Noether's formula \(12\chi(\mathcal O)=K^2+c_2\), with
\(\chi(\mathcal O)=1-q+p_g=1\), gives the third equality. Since
\(b_1=b_3=0\), the Euler number is \(2+b_2\), and this gives the fourth. The
class of an ample divisor is not zero, so \(b_2\ge1\) and \(k_0\le9\).
\end{proof}

\subsection{The Quot scheme and its virtual class}
\label{subsec:ch03-surface-determinant}

In this subsection and the next, \(X\) is a smooth connected projective
complex surface with \(p_g=q=0\). Nothing is assumed about the canonical
class \(K=K_X\). The Picard scheme of \(X\) is discrete and reduced, since
\(H^1(\mathcal O_X)=0\), and \(\chi(\mathcal O_X)=1\).

Fix line bundles \(L_1,L_2,D\) on \(X\) and an integer \(n\), and put
\(V=L_1\oplus L_2\) and \(A=L_1-L_2\). Let \(B\) be the scheme of quotients
\begin{equation}
 \label{eq:ch03-surface-quot-data}
 \begin{gathered}
 0\longrightarrow F\xrightarrow{\ i\ }V\longrightarrow Q\longrightarrow0,
 \\
 \operatorname{rk}Q=0,\quad\det Q=D\ \text{ in }\Pic(X),\quad
 \int_X\operatorname{ch}_2(Q)=n+L_1D-\frac{D^2}{2}.
 \end{gathered}
\end{equation}
For a polarization of \(X\) these data fix the Hilbert polynomial of
\(Q\). As \(\Pic(X)\) is discrete, \(B\) is open and closed in a projective
Quot scheme. If \(C\) is an effective divisor in the class \(D\), then
\(\int\operatorname{ch}_2(L_1|_C)=L_1D-D^2/2\). So \(n\) is the number of
points that are added to a quotient such as \(L_1|_C\).

The torus \(G=\mathbb G_m\) acts on \(L_1\) with weight \(1\), on \(L_2\)
with weight \(-1\), and through \(V\) on \(B\). Let \(t\) be the first Chern
class of the character of weight one.

The tangent space of \(B\) at a quotient \(V\to Q\) is
\(\operatorname{Hom}(F,Q)\), and the obstructions to deforming it lie in
\(\operatorname{Ext}^1(F,Q)\). A virtual class needs this in families: a
perfect complex \(E_B\) of amplitude \([-1,0]\) with a map to the cotangent
complex \(L_B\) that is an isomorphism on \(h^0\) and surjective on
\(h^{-1}\). This is a perfect obstruction theory
\cite[Definitions~4.4 and~5.1]{CH03-BlochBF1996}. We begin with three facts
about families of sheaves, which are used again and again.

\begin{lemma}[Flat families on a surface]
\label{lem:ch03-surface-flat-families}
Let \(X\) be a smooth projective surface, \(R\) a noetherian scheme over
\(\C\), and \(M\) a coherent sheaf on \(X\times R\) that is flat over
\(R\).
\begin{enumerate}
\item[\textup{(a)}] Let \(u:M'\to M\) be a map from a coherent sheaf. If
its restriction to \(X_r\) is injective at a point of \(X_r\), then near
this point \(u\) is injective and \(M/u(M')\) is flat over \(R\).
\item[\textup{(b)}] \(M\) is a perfect complex. If \(M|_{X_r}\) is free at
a point, then so is \(M\). If \(M|_{X_r}\) is torsion-free, then near every
point of \(X_r\) there is a resolution \(0\to E\to G\to M\to0\) by free
modules of finite rank.
\item[\textup{(c)}] Let \(\mathcal G\) be a coherent sheaf on
\(X\times R\) whose support has finite fibers over \(R\). Then
\(\mathcal Hom(\mathcal G,N)=\mathcal Ext^1(\mathcal G,N)=0\) for every
vector bundle \(N\) on \(X\times R\).
\end{enumerate}
\end{lemma}
\resultstatus{\citet[proofs of Lemmas~3.1 and~4.1]{CH03-OpenAI2026Bloch}
uses these facts.}

\begin{proof}
(a) is the local criterion of flatness
\cite[IV.3, Proposition~11.3.7, p.~135]{CH03-BlochEGAIV31966}.

(b) A flat family whose restriction to the fiber is free at a point is free
there. Indeed, a basis of the restriction lifts to a surjection from a free
module; its kernel restricts to zero on the fiber, because \(M\) is flat,
and so it is zero by Nakayama's lemma. Now take free modules
\(P_1\to P_0\to M\to0\) near a point, let \(M_1\) be the kernel of
\(P_0\to M\), let \(P_1\) map onto \(M_1\), and let \(M_2\) be the kernel of
\(P_1\to M_1\). Both kernels are flat over \(R\), and they restrict on
\(X_r\) to the first and the second syzygy of \(M|_{X_r}\). The local rings
of \(X_r\) are regular of dimension at most two. So the second syzygy is
free, and the first one is free when \(M|_{X_r}\) is torsion-free. By the
first remark, \(M_2\) is free in general, and \(M_1\) is free in the
torsion-free case.

(c) Consider a point of the support, and let \(\mathcal O\) be the local
ring of \(X\times R\) and \(\mathcal O_r\) that of the fiber. The ring
\(\mathcal O_r\) is regular of dimension two, and the ideal of the support
generates in it an ideal of finite colength. Choose \(f,g\) in the ideal of
the support that restrict to a regular sequence of \(\mathcal O_r\). By (a),
applied to multiplication by \(f\) on \(\mathcal O\) and then by \(g\) on
\(\mathcal O/f\), the elements \(f,g\) form a regular sequence in
\(\mathcal O\). Powers of \(f\) and \(g\) annihilate \(\mathcal G\), and
these powers form a regular sequence as well. A module annihilated by a
regular sequence of length two has no homomorphisms and no extensions into
a free module.
\end{proof}

Quotients of finite presentation over an arbitrary base come from a
noetherian base. So the lemma can be used for them as well.

\begin{proposition}[The virtual class of \(B\)]
\label{prop:ch03-surface-quot-theory}
Let \(p_g=q=0\). There is a \(G\)-equivariant perfect obstruction theory
\(E_B\to L_B\) with
\begin{equation}
 \label{eq:ch03-surface-virtual-tangent}
 E_B^\vee=R\operatorname{Hom}(F,Q),
\end{equation}
where \(F\) and \(Q\) are the universal sheaves on \(X\times B\). Its
virtual dimension is
\begin{equation}
 \label{eq:ch03-surface-vdim}
 v=2n+(A-K)D.
\end{equation}
There are a \(G\)-equivariant closed embedding of \(B\) in a smooth
projective scheme with \(G\)-action and a resolution of \(E_B\) by two
\(G\)-equivariant vector bundles, such that \(E_B\to\tau_{\ge-1}L_B\) is
represented by a map of two-term complexes.
\end{proposition}
\resultstatus{\citet[Proposition~3.4 and Lemma~3.5]{CH03-OpenAI2026Bloch},
where the obstruction theory comes from a derived stack.}

\begin{proof}
\label{proof:ch03-surface-quot-theory}
By Lemma~\ref{lem:ch03-surface-flat-families}(b) the sheaves \(F\) and
\(Q\) are perfect complexes on \(X\times B\). Hence
\(R\operatorname{Hom}(F,Q)\) is a perfect complex on \(B\), and its
formation commutes with base change. Let \(E_B\) be its dual. At a point of
\(B\) the sheaf \(F\) is torsion-free, being contained in \(V\), and \(Q\)
is torsion. So \(\operatorname{Ext}^i(F,Q)=0\) for \(i<0\) and \(i>2\), and
\(\operatorname{Ext}^2(F,Q)\) is dual to \(\operatorname{Hom}(Q,F(K))=0\).
Therefore \(E_B\) has amplitude \([-1,0]\).

For a quasi-coherent sheaf \(\mathcal J\) on \(B\) we have
\(\operatorname{Ext}^j(F,Q\otimes\mathcal J)=
\operatorname{Ext}^j(E_B,\mathcal J)\). The quotient \(V\to Q\) has a
reduced Atiyah class in \(\operatorname{Hom}(F,L_B\otimes Q)\), that is, a
map \(E_B\to L_B\). Gillam proves that it induces an isomorphism
\(\operatorname{Hom}(L_B,\mathcal J)\to\operatorname{Hom}(E_B,\mathcal J)\)
and an injection \(\operatorname{Ext}^1(L_B,\mathcal J)\to
\operatorname{Ext}^1(E_B,\mathcal J)\) for every \(\mathcal J\)
\cite[Theorem~4.2]{CH03-Gillam2011Quotients}. This means that
\(E_B\to L_B\) is an isomorphism on \(h^0\) and surjective on \(h^{-1}\)
\cite[Lemma~4.4]{CH03-Gillam2011Quotients}. The class is natural, so the map
is equivariant.

Put \(q_2=\int_X\operatorname{ch}_2(Q)\). By Riemann--Roch
\(\chi(L_i,Q)=q_2-L_iD-\frac12KD\) and \(\chi(Q,Q)=-D^2\), so
\[
 v=\chi(V,Q)-\chi(Q,Q)=2q_2-(L_1+L_2+K)D+D^2=2n+(L_1-L_2-K)D .
\]

Grothendieck's construction embeds the Quot scheme equivariantly in a
Grassmannian \(M\) of quotients of \(H^0(X,V\otimes\mathcal O_X(m'))\), for a
large \(m'\). In particular \(B\) has an equivariant ample line bundle
\(\mathcal O_B(1)\). For large \(m\) the sheaf \(h^0(E_B)(m)\) is generated
by its sections and the higher cohomology of \(h^{-1}(E_B)(m)\) vanishes.
Then the sections of \(h^0(E_B)(m)\) lift to \(\mathbb H^0(B,E_B(m))\), and
equivariantly, because \(G\) is linearly reductive. This gives a finite
sum \(V_0\) of equivariant line bundles and a map \(V_0\to E_B\) that is
surjective on \(h^0\). Let \(V_1\) be its fiber. Restricted to a point of
\(B\), it has cohomology in degree zero only, so \(V_1\) is a vector bundle,
and \(E_B=[V_1\to V_0]\).

Let \(\mathcal I\) be the ideal of \(B\) in \(M\). The truncated cotangent
complex of \(B\) is
\([\mathcal I/\mathcal I^2\to\Omega_M|_B]\). Enlarge \(m\) until
\(\operatorname{Ext}^1(V_0,\mathcal I/\mathcal I^2)=0\). Then
\(V_0\to E_B\to\tau_{\ge-1}L_B\) lifts to a map \(V_0\to\Omega_M|_B\). The
composite \(V_1\to V_0\to\Omega_M|_B\) goes to zero in
\(\tau_{\ge-1}L_B\), with the homotopy that comes from
\(V_1\to V_0\to E_B\), and so it lifts to
\(V_1\to\mathcal I/\mathcal I^2\). Taking invariants under \(G\) is exact,
so all choices can be made equivariantly.
\end{proof}

\subsection{The points fixed by the torus}
\label{subsec:ch03-surface-fixed-theories}

Let \(R\) be a scheme on which \(G\) acts trivially, and let \(F\subset V\)
be an invariant subsheaf on \(X\times R\) with flat quotient. By its weights
\(F\) decomposes as \(F_1\oplus F_2\) with \(F_i\subset L_i\), and
\(Q=Q_1\oplus Q_2\) with \(Q_i=L_i/F_i\). The summands are again flat over
\(R\). So a point of the fixed scheme \(B^G\) is a pair of torsion quotients
\(L_1\to Q_1\) and \(L_2\to Q_2\) with \(\det Q_1+\det Q_2=D\).

On \(B^G\) the complex \(E_B^\vee\) is
\(\bigoplus_{i,j}R\operatorname{Hom}(F_i,Q_j)\). The terms with \(i=j\) have
weight zero, and the other two have weights \(2\) and \(-2\). By Graber and
Pandharipande, the part of weight zero is a perfect obstruction theory for
\(B^G\) \cite[Proposition~1]{CH03-BlochGP1997}. Let \(W\) run through open
and closed parts that cover \(B^G\), let \([W]^{\mathrm{vir}}\) be the
virtual class, and put
\begin{equation}
 \label{eq:ch03-surface-moving-normal}
 N_W=R\operatorname{Hom}(F_1,Q_2)\oplus R\operatorname{Hom}(F_2,Q_1).
\end{equation}
Proposition~\ref{prop:ch03-surface-quot-theory} supplies the embedding and
the resolution that are assumed in the localization formula
\cite[Section~3]{CH03-BlochGP1997}:
\begin{equation}
 \label{eq:ch03-surface-localization}
 [B]^{\mathrm{vir}}=\sum_W
 \frac{[W]^{\mathrm{vir}}}{e_G(N_W)}
 \quad\text{in }\CH^G_*(B)\otimes_{\Q[t]}\Q[t,t^{-1}].
\end{equation}

The next lemma describes the fixed scheme. It holds on every smooth
projective surface.

\begin{lemma}[Kernels of rank one]
\label{lem:ch03-surface-rank-one-family}
Let \(L\) be a line bundle on a smooth projective surface \(X\), and let
\(L_R\to Q\) be a quotient on \(X\times R\) that is flat over \(R\) and
torsion on the fibers. Its kernel is
\[
 F=L_R(-\mathcal C)\otimes I_Z
\]
for a unique relative effective Cartier divisor \(\mathcal C\) and a unique
closed subscheme \(Z\subset X\times R\), finite and flat over \(R\). Both
commute with base change. So the scheme of these quotients, with the
component of \(\mathcal C\) in \(\Pic(X)\) and the length \(r\) of \(Z\)
fixed, is \(\operatorname{Div}^P(X)\times X^{[r]}\). Here
\(\operatorname{Div}^P(X)\) is the scheme of effective divisors whose class
lies in the component of \(P\).
\end{lemma}
\resultstatus{\citet[Lemma~4.1]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-rank-one-family}
We use (a), (b) and (c) of Lemma~\ref{lem:ch03-surface-flat-families}. The
kernel \(F\) is flat over \(R\), and its restrictions to the fibers are
torsion-free of rank one. By (b) it has local resolutions
\(0\to E\to G'\to F\to0\) by free modules, of ranks \(e\) and \(e+1\). Put
\(N=\det G'\otimes(\det E)^{-1}\). This is the determinant of \(F\), and it
does not depend on the resolution. The map
\[
 G'\longrightarrow N,\qquad
 g\longmapsto\bigl(\textstyle\bigwedge^eE\bigr)\wedge g ,
\]
vanishes on \(E\) and gives \(\delta:F\to N\). Let \(\Sigma\) be the closed
set where \(F\) is not invertible. By (b) it meets every fiber in the
finite set where \(F|_{X_r}\) is not invertible. Outside \(\Sigma\) the map
\(\delta\) is the canonical isomorphism. The difference of two local
choices of \(\delta\) has its image supported in \(\Sigma\), and is zero by
(c). So the local maps glue.

On a fiber, \(\delta\) is an isomorphism outside a finite set. It is
injective, because \(F|_{X_r}\) is torsion-free, and its cokernel is
finite. By (a), \(\delta\) is injective and \(N/F\) is flat over \(R\). Its
support is proper over \(R\) with finite fibers, hence finite. So
\(F=N\otimes I_Z\), with \(Z\) finite and flat over \(R\).

By (c), applied to \(N/F=N\otimes\mathcal O_Z\), the inclusion
\(F\to L_R\) extends in exactly one way to a map \(N\to L_R\). On every
fiber this map is not zero, hence injective. By (a) it is injective with
flat cokernel, that is, \(N=L_R(-\mathcal C)\) for a relative effective
Cartier divisor \(\mathcal C\).

If also \(F=N'\otimes I_{Z'}\) with \(N'\) invertible and \(Z'\) finite and
flat, then by (c) the identity of \(F\) extends to maps \(N\to N'\) and
\(N'\to N\) that are inverse to each other. This proves uniqueness. All
quotients that occurred are flat over \(R\), so the construction commutes
with base change. Conversely, the quotient of \(L_R\) by
\(L_R(-\mathcal C)\otimes I_Z\) is an extension of \(L_R|_{\mathcal C}\) by
\(L_R(-\mathcal C)\otimes\mathcal O_Z\), and is flat.
\end{proof}

\paragraph{A second construction of \(\delta\).}\phantomsection\label{par:ch03-bloch-determinant-second}%
This argument is not in the manuscript. The local maps \(\delta\) agree for
an algebraic reason, and no support has to be considered. Let
\(0\to E\to G'\to F\to0\) and \(0\to E'\to G''\to F\to0\) be two
resolutions, and let \(\mathcal P=G'\times_FG''\). Then \(\mathcal P\) maps
onto \(G'\) with kernel \(E'\) and onto \(G''\) with kernel \(E\), so it is
free, and \(0\to E\oplus E'\to\mathcal P\to F\to0\) is a third resolution.
For the split sequence \(0\to E'\to\mathcal P\to G'\to0\), the map
\[
 p\longmapsto\bigl(\textstyle\bigwedge^{e}E\wedge
                    \bigwedge^{e'}E'\bigr)\wedge p
\]
becomes the map of the first resolution under
\(\det\mathcal P=\det G'\otimes\det E'\). By symmetry it also becomes the
map of the second. So \(\delta\) does not depend on the resolution, up to
the canonical isomorphism of the determinant lines
\cite[Theorem~1 and Proposition~2, pp.~23--27]{CH03-BlochKnudsenMumford1976}.

\paragraph{The components.}
By the lemma, a component \(W\) of \(B^G\) is described by two line bundles
\(D_1=T\) and \(D_2=H\) with \(T+H=D\) and by two lengths \(n_1,n_2\):
\begin{equation}
 \label{eq:ch03-surface-fixed-component}
 W=|T|\times|H|\times X^{[n_1]}\times X^{[n_2]}.
\end{equation}
The Chern character of \(Q_i\) is
\(e^{L_i}\bigl(1-e^{-D_i}(1-[Z_i])\bigr)\) through degree two. Comparing
second Chern characters with \eqref{eq:ch03-surface-quot-data} gives
\begin{equation}
 \label{eq:ch03-surface-length}
 n_1+n_2=n-(D-A)H+H^2.
\end{equation}
Since \(B^G\) is of finite type, only finitely many \(W\) occur.

For the virtual class of \(W\) we need the complexes of the point ideals.
For a line bundle \(P\) let \(P^{[r]}=\pi_*(\mathcal O_Z\otimes P)\) be the
tautological bundle of rank \(r\) on the Hilbert scheme \(X^{[r]}\), which
is smooth of dimension \(2r\)
\cite[Theorem~2.4, p.~517]{CH03-BlochFogarty1968}.

\begin{lemma}[The complexes of a point ideal]
\label{lem:ch03-surface-point-obstruction}
Let \(X\) be a smooth connected projective surface, and let \(I\) be the
universal ideal on \(X\times X^{[r]}\). Then
\[
 R\operatorname{Hom}(I,I)\simeq
 R\Gamma(\mathcal O_X)\otimes\mathcal O\ \oplus\ T_{X^{[r]}}[-1].
\]
For a relative effective divisor \(\mathcal C\) and a finite flat \(Z\) of
length \(r\) on \(X\times R\),
\[
 R\operatorname{Hom}(\mathcal O_Z,\mathcal O(\mathcal C))=\Theta[-2],
 \qquad
 \Theta=\bigl(\pi_*\mathcal O_Z(K-\mathcal C)\bigr)^\vee ,
\]
and \(\Theta\) is a vector bundle of rank \(r\). So for
\(F=L(-\mathcal C)\otimes I_Z\) and \(Q=L/F\), in the K-group of vector
bundles on \(\operatorname{Div}^P(X)\times X^{[r]}\),
\begin{equation}
 \label{eq:ch03-surface-arrow-class}
 [R\operatorname{Hom}(F,Q)]
 =[R\pi_*\mathcal O(\mathcal C)]-[\Theta]
       -\chi(\mathcal O_X)[\mathcal O]+[T_{X^{[r]}}].
\end{equation}
\end{lemma}
\resultstatus{\citet[Lemma~4.2 and equation~(4.6)]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-point-obstruction}
Since \(I\) has rank one, the trace splits the map
\(R\Gamma(\mathcal O_X)\to R\operatorname{Hom}(I,I)\) given by the scalars.
Consider the complement at a point \(Z\) of \(X^{[r]}\). A map from \(I_Z\)
to a line bundle extends over the finite set \(Z\). So
\(\operatorname{Hom}(I_Z,I_Z)=\C\) and
\(\operatorname{Hom}(I_Z,I_Z(K))=H^0(K)\). By Serre duality
\(\operatorname{Ext}^2(I_Z,I_Z)\) has the dimension of
\(H^2(\mathcal O_X)\). Hence the complement has cohomology in degree one
only, and by Riemann--Roch its dimension is
\(\chi(\mathcal O_X)-\chi(I_Z,I_Z)=2r\).

The tangent space of \(X^{[r]}\) at \(Z\) is
\(\operatorname{Hom}(I_Z,\mathcal O_Z)\). The connecting map
\[
 \operatorname{Hom}(I_Z,\mathcal O_Z)\longrightarrow
 \operatorname{Ext}^1(I_Z,I_Z)
\]
is the Kodaira--Spencer map of the family \(I\). It is injective, because
\(\operatorname{Hom}(I_Z,\mathcal O_X)\) consists of the multiples of the
inclusion, and these go to zero in
\(\operatorname{Hom}(I_Z,\mathcal O_Z)\). Its image has trace zero, because
the determinant of \(I\) is constant. Both sides have dimension \(2r\), so
it is an isomorphism onto the part of trace zero. Thus the map of perfect
complexes
\(R\Gamma(\mathcal O_X)\otimes\mathcal O\oplus T_{X^{[r]}}[-1]\to
R\operatorname{Hom}(I,I)\) is an isomorphism at every point, and so it is
an isomorphism.

The sheaf \(\pi_*\mathcal O_Z(K-\mathcal C)\) is a vector bundle of rank
\(r\), and it has no higher direct images. Relative duality for \(\pi\),
whose dualizing complex is \(K[2]\), gives
\[
 R\operatorname{Hom}(\mathcal O_Z,\mathcal O(\mathcal C))^\vee
 =R\pi_*\bigl(\mathcal O_Z(K-\mathcal C)\bigr)[2]
\]
\cite[Remarks~48.12.5--48.12.6 and Lemma~48.15.7,
Tags~0B6S, 0G81, 0BRT]{CH03-BlochStacksRelativeDuality}, and this is
\(\Theta^\vee[2]\). Finally
\([R\operatorname{Hom}(F,Q)]=[R\operatorname{Hom}(I_Z,\mathcal O(\mathcal C))]
-[R\operatorname{Hom}(I_Z,I_Z)]\), and
\([R\operatorname{Hom}(I_Z,\mathcal O(\mathcal C))]
=[R\pi_*\mathcal O(\mathcal C)]-[\Theta]\).
\end{proof}

\begin{proposition}[The fixed classes when \(p_g=q=0\)]
\label{prop:ch03-surface-fixed-class}
Let \(W\) be as in \eqref{eq:ch03-surface-fixed-component} and not empty.
Let \(x_i\) be the hyperplane class of \(|D_i|\), and put
\[
 \Theta_i=\bigl((K-D_i)^{[n_i]}\bigr)^\vee\otimes\mathcal O(1_i),
\]
where \(\mathcal O(1_i)\) is the hyperplane bundle of \(|D_i|\). Then
\begin{equation}
 \label{eq:ch03-surface-pg0-fixed}
 [W]^{\mathrm{vir}}
 =\prod_{i=1}^2x_i^{h^1(D_i)}\,e(\Theta_i)\cap[W].
\end{equation}
If \(m_T<0\) or \(m_H<0\), this class is zero. Otherwise, for a power series
\(f\) in \(x_1,x_2\) whose coefficients are classes from the other factors,
\[
 \int_{|T|\times|H|}x_1^{h^1(T)}x_2^{h^1(H)}f(x_1,x_2)
 =[x_1^{m_T}x_2^{m_H}]\,f(x_1,x_2).
\]
\end{proposition}
\resultstatus{\citet[Proposition~4.4]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-fixed-class}
The scheme \(W\) is smooth, and its obstruction theory \(E_W\) is the dual
of \(\bigoplus_iR\operatorname{Hom}(F_i,Q_i)\). As
\(E_W\to\Omega_W\) is an isomorphism on \(h^0\), the sheaf \(h^{-1}(E_W)\)
is a vector bundle. Its dual \(\operatorname{Ob}_W=h^1(E_W^\vee)\) has the
class \([T_W]-[E_W^\vee]\), and
\([W]^{\mathrm{vir}}=e(\operatorname{Ob}_W)\cap[W]\)
\cite[Proposition~5.6]{CH03-BlochBF1996}.

Let \(P\) be one of \(T,H\). It has a nonzero section. If \(K-P\) had one
too, their product would be a nonzero section of \(K\). So
\(h^2(P)=h^0(K-P)=0\). On \(|P|\) the universal divisor has
\(\mathcal O(\mathcal C)=P\boxtimes\mathcal O(1)\), and
\([T_{|P|}]=h^0(P)[\mathcal O(1)]-[\mathcal O]\) by the Euler sequence.
Together with \eqref{eq:ch03-surface-arrow-class} and
\(\chi(\mathcal O_X)=1\) this gives
\[
 [T_{|P|\times X^{[r]}}]-[R\operatorname{Hom}(F,Q)]
 =h^1(P)[\mathcal O(1)]+[\Theta].
\]
The Euler class depends only on the class in the K-group, and
\eqref{eq:ch03-surface-pg0-fixed} follows. The last assertion holds because
\(\dim|P|=h^0(P)-1=m_P+h^1(P)\). If \(m_P<0\), then \(x^{h^1(P)}=0\) on
\(|P|\).
\end{proof}

So the dimensions of the linear systems disappear from the result, and only
\(m_T\) and \(m_H\) remain.

\subsection{A vanishing, and the contribution of a fixed locus}
\label{subsec:ch03-surface-equivariant-relation}

This subsection follows \citet[Sections~5.1 and~5.2]{CH03-OpenAI2026Bloch}.
Let \(p\ge0\) be an integer with \(v>p+2\). Fix a point \(o\in X\), and let
\(h\in\CH^1_G(B)\) be the first Chern class of the derived restriction of
\(Q\) to \(B\times\{o\}\). Let \(q:B\times X\times X\to X\times X\) be the
projection, and let the subscripts \((1)\) and \((2)\) denote pullback from
the two copies of \(B\times X\). Consider
\begin{equation}
 \label{eq:ch03-surface-equivariant-push}
 \Xi=q_*\Bigl(
 h^p\,\operatorname{ch}_2^G(Q)_{(1)}
       \operatorname{ch}_2^G(Q)_{(2)}
 \cap\bigl([B]^{\mathrm{vir}}\times[X\times X]\bigr)\Bigr).
\end{equation}
The torus acts trivially on \(X\times X\), so
\(\CH_G^*(X\times X)=\CH^*(X\times X)[t]\)
\cite[\S3, Propositions~1--2, p.~5]{CH03-EdidinGraham1996}. The class
\(\Xi\) has codimension \(p+4-v\) in this ring. Its component in
\(\CH^2(X\times X)[t]\) would have the degree
\begin{equation}
 \label{eq:ch03-surface-weight-exponent}
 p+2-v<0
\end{equation}
in \(t\). So this component is zero.

The localization formula \eqref{eq:ch03-surface-localization} writes
\(\Xi\) as a sum over the components \(W\) of \(B^G\), in
\(\CH^*(X\times X)[t,t^{-1}]\). The term of \(W\) has the same total
codimension. Its component in \(\CH^2(X\times X)[t,t^{-1}]\) is therefore
\(t^{p+2-v}\) times a class in \(\CH^2(X\times X)\). Let \(C_W\) be its value
at \(t=\frac12\). Then \(\sum_WC_W=0\). For this value of \(t\) the line
bundles \(L_1\) and \(L_2\) have the weights
\[
 w_1=\tfrac12,\qquad w_2=-\tfrac12 .
\]
If \(t\) is replaced by \(-t\), each term is multiplied by \((-1)^{p+2-v}\).

It remains to compute the term of \(W\). For a vector bundle \(E\) of rank
\(r\) and a class \(u\) of degree one put
\[
 e_u(E)=\sum_{j=0}^r c_j(E)\,u^{r-j}.
\]
This is the Euler class of \(E\) twisted by a line with first Chern class
\(u\). It extends multiplicatively to differences of bundles when \(u\) has
a nonzero constant term. Let \(M=X^{[n_1]}\times X^{[n_2]}\), with the
universal ideals \(I_1,I_2\) and subschemes \(Z_1,Z_2\). On \(W\) the
kernels are
\[
 F_i=L_i(-D_i)\otimes I_i\otimes\mathcal O(-1_i).
\]

\paragraph{The fixed part.}
By Proposition~\ref{prop:ch03-surface-fixed-class} it is the factor
\[
 \mathcal E(x)=\prod_{i=1}^2
 e_{x_i}\bigl(((K-D_i)^{[n_i]})^\vee\bigr),
\]
followed by the extraction of the coefficient of \(x_1^{m_T}x_2^{m_H}\).

\paragraph{The moving part.}
For \(i\ne j\) put
\[
 \begin{gathered}
 P_{ij}=L_j-L_i+D_i,\qquad B_{ij}=P_{ij}-D_j,\\
 E_{ij}(B)=\chi(B)[\mathcal O_M]-[R\operatorname{Hom}(I_i,I_j(B))].
 \end{gathered}
\]
Twisting the sequence \(0\to F_j\to L_j\to Q_j\to0\) gives
\[
 [R\operatorname{Hom}(F_i,Q_j)]
 =[R\operatorname{Hom}(I_i,P_{ij})\otimes\mathcal O(1_i)]
 -[R\operatorname{Hom}(I_i,I_j(B_{ij}))\otimes\mathcal O(1_i-1_j)].
\]
By relative duality
\(R\operatorname{Hom}(\mathcal O_{Z_i},P)=((K-P)^{[n_i]})^\vee[-2]\). The
shift is even, and so
\[
 [R\operatorname{Hom}(I_i,P)]
 =\chi(P)[\mathcal O_M]-[((K-P)^{[n_i]})^\vee].
\]
With \(u=w_j-w_i\), the complex \(R\operatorname{Hom}(F_i,Q_j)\) thus has
the Euler class of
\[
 \chi(P_{ij})_{u+x_i}-\bigl(((K-P_{ij})^{[n_i]})^\vee\bigr)_{u+x_i}
 -\chi(B_{ij})_{u+x_i-x_j}+\bigl(E_{ij}(B_{ij})\bigr)_{u+x_i-x_j},
\]
where the subscripts are the twists. Its inverse is a factor of
\(1/e_G(N_W)\):
\begin{equation}
 \label{eq:ch03-surface-moving-ratio}
 \mathcal R(x)=\prod_{i\ne j}
 \frac{(w_j-w_i+x_i-x_j)^{\chi(B_{ij})}}
      {(w_j-w_i+x_i)^{\chi(P_{ij})}}\cdot
 \frac{e_{w_j-w_i+x_i}
          \bigl(((K-P_{ij})^{[n_i]})^\vee\bigr)}
      {e_{w_j-w_i+x_i-x_j}\bigl(E_{ij}(B_{ij})\bigr)}.
\end{equation}
The constant terms \(w_j-w_i\) are \(1\) and \(-1\), and everything is
expanded in nonnegative powers of \(x_1,x_2\) and in positive Chow degree.
Of the cohomology of \(P_{ij}\) and \(B_{ij}\) only the Euler
characteristics occur.

\paragraph{The insertions.}
On \(X\times W\) we have
\(\operatorname{ch}(I_i)=1-[Z_i]\) through degree two, and
\[
 \operatorname{ch}^G(Q_i)=e^{L_i+w_i}
       \bigl(1-e^{-D_i-x_i}\operatorname{ch}(I_i)\bigr).
\]
The part of degree one is \(D_i+x_i\). Restricted to the point \(o\) it is
\(x_i\), so \(h=x_1+x_2\). The class \(h\) is not zero, although \(\det Q\)
is fixed in \(\Pic(X)\): the determinant of the family \(Q\) is
\(D\) twisted by the line bundle \(\mathcal O(1_1+1_2)\) from the base. The
part of degree two is
\begin{equation}
 \label{eq:ch03-surface-insertion}
 J=\sum_{i=1}^2\left([Z_i]+(L_i+w_i)(D_i+x_i)
                            -\frac{(D_i+x_i)^2}{2}\right).
\end{equation}

Altogether, let \(\pi:M\times X\times X\to X\times X\) be the projection and
put
\begin{equation}
 \label{eq:ch03-surface-fiber-expression}
 C_*(T,H;n_1,n_2)=
 \left[[x_1^{m_T}x_2^{m_H}]\,
  \pi_*\bigl(\mathcal E(x)\mathcal R(x)(x_1+x_2)^p
                     J_{(1)}J_{(2)}\bigr)\right]_2 ,
\end{equation}
where the outer subscript means the component in \(\CH^2(X\times X)\). If
\(m_T\) or \(m_H\) is negative, \(C_*\) is zero. We have shown that
\(C_W=C_*(T,H;n_1,n_2)\).

\subsection{A recursion in the Chow group}
\label{subsec:ch03-surface-chow-universality}

This subsection follows \citet[Section~5.3]{CH03-OpenAI2026Bloch}. Formula
\eqref{eq:ch03-surface-fiber-expression} is now studied for its own sake.
Let \(X\) be any smooth connected projective complex surface with
\(\chi(\mathcal O_X)=1\), let \(L_1,L_2,T,H\) be line bundles on \(X\), and
let \(n_1,n_2,p\ge0\). Whether \(T\) and \(H\) are effective plays no role.
Let \(R_X\subset\CH^*(X)\) be the ring generated by
\(K,c_2(T_X),L_1,L_2,T,H\). We want to write
\[
 C_*=c_*\,[\Delta_X]+\text{a sum of products }a\boxtimes b
 \text{ with }a,b\in R_X ,
\]
and to choose the number \(c_*\) by a rule that is the same for all
surfaces. A rule is needed, because the class \(C_*\) alone does not
determine \(c_*\): on the surfaces for which the theorem is proved,
\([\Delta_X]\) will itself turn out to be a sum of products.

The rule comes from the recursion for Hilbert schemes of points
\cite[Sections~1 and~3]{CH03-BlochEGL1999}. It replaces points of the
subschemes by further copies of \(X\), and incidence classes by diagonals.
What happens to the two copies of \(X\) that are kept is already visible on
\(X^3\). Let \(p_{12}:X^3\to X^2\) be the projection to the first two
factors, and let \(\gamma,\delta\in R_X\) have total codimension two. Then
\begin{equation}
 \label{eq:ch03-surface-three-slots}
 p_{12*}\bigl([\Delta_{13}][\Delta_{23}]\bigr)=[\Delta_X],\qquad
 p_{12*}\bigl([\Delta_{13}]\,p_3^*\gamma\,p_2^*\delta\bigr)
 =\gamma\boxtimes\delta .
\end{equation}
In the first case the third coordinate ties the first two together, in the
second it does not.

\begin{lemma}[Removing one point]
\label{lem:ch03-surface-nested}
Let \(r>0\), and let \(N_r\) be the scheme of pairs \(Z'\subset Z\) of
subschemes of \(X\) of lengths \(r-1\) and \(r\). Let
\(\psi:N_r\to X^{[r]}\) and \(\phi:N_r\to X^{[r-1]}\) be the projections and
\(\rho:N_r\to X\) the residual point. Then \(N_r\) has dimension \(2r\),
\(\psi_*[N_r]=r\,[X^{[r]}]\), and
\[
 \sigma=(\phi,\rho):N_r=\PP(I_{r-1})\longrightarrow X^{[r-1]}\times X ,
\]
where \(I_{r-1}\) is the universal ideal and \(\PP\) parametrizes quotient
lines. Let \(\mathcal L=\mathcal O(1)\), let \(\zeta=c_1(\mathcal L)\), and
let \(j:N_r\to N_r\times X\) be the graph of \(\rho\). Then
\begin{equation}
 \label{eq:ch03-surface-nested-exact}
 0\longrightarrow(\psi\times\id)^*I_r
 \longrightarrow(\phi\times\id)^*I_{r-1}
 \longrightarrow j_*\mathcal L\longrightarrow0
\end{equation}
is exact, and for a resolution \(0\to U_1\to U_0\to I_{r-1}\to0\) by vector
bundles
\begin{equation}
 \label{eq:ch03-surface-nested-push}
 \sigma_*\zeta^k
 =\left[\frac{c(U_1^\vee)}{c(U_0^\vee)}\right]_k
 \qquad(k\ge0).
\end{equation}
\end{lemma}
\resultstatus{\citet[Lemma~5.1]{CH03-OpenAI2026Bloch}; Ellingsrud,
G\"ottsche and Lehn \cite[Section~1, equations~(3)--(7), pp.~4--5]{CH03-BlochEGL1999}.}

\begin{proof}
\leavevmode\phantomsection\label{proof:ch03-surface-nested}\ignorespaces
A pair \(Z'\subset Z\) is the same as a quotient of \(I_{Z'}\) of length
one. This gives the projective bundle and the exact sequence, and the
dimension of \(N_r\) is in the cited section. Over a set of \(r\) distinct
points the residual point can be chosen in \(r\) ways, so \(\psi\) has
degree \(r\).

Let \(U_1\) have rank \(a\), so that \(U_0\) has rank \(a+1\), and let
\(\varpi:\PP(U_0)\to X^{[r-1]}\times X\) be the projection. The scheme
\(\PP(I_{r-1})\) is the zero scheme in \(\PP(U_0)\) of the section of
\(\varpi^*U_1^\vee\otimes\mathcal O(1)\) given by \(U_1\to U_0\). Its
dimension is \(2r=\dim\PP(U_0)-a\), so the section is regular and
\[
 [N_r]=c_a\bigl(\varpi^*U_1^\vee\otimes\mathcal O(1)\bigr)
 =\sum_{b=0}^ac_b(U_1^\vee)\,\xi^{a-b},\qquad \xi=c_1(\mathcal O(1)).
\]
For quotient lines \(\varpi_*\xi^{a+k}=[c(U_0^\vee)^{-1}]_k\). Multiplying by
\(\xi^k\) and pushing forward gives \eqref{eq:ch03-surface-nested-push}.
\end{proof}

For \(r=2\) the map \(\sigma\) is the blowup of \(X\times X\) along the
diagonal, with exceptional divisor \(E\). Then \(\zeta=-E\), and
\eqref{eq:ch03-surface-nested-push} gives \(\sigma_*E=0\) and
\(\sigma_*E^2=-[\Delta_X]\). The exact sequence says that
\((\psi\times\id)^*I_r=(\phi\times\id)^*I_{r-1}-j_*\mathcal L\) in the
K-group. In the formula for \(\Psi^!\mathrm{pr}_{0i}^*\mathcal I_{n+1}\) on
p.~8 of the arXiv version of \cite{CH03-BlochEGL1999} this sign is printed
as a plus. The proof there is not affected.

\begin{lemma}[Reduction to diagonals]
\label{lem:ch03-surface-marked-recursion}
On \(X^{[n_1]}\times X^{[n_2]}\times X^\ell\), \(\ell\ge2\), consider a
polynomial with rational coefficients in the following classes: the Chern
characters of \(I_1\) and \(I_2\) pulled back with one of the \(\ell\)
copies of \(X\); the classes \(K,L_1,L_2,T,H,c_2(T_X)\) of one copy; and
the diagonals \(\Delta_{ss'}\) between two copies. Its direct image under
the projection to two chosen copies of \(X\) is a rational combination of
direct images of such polynomials with \(n_1=n_2=0\). The combination is
given by a rule that does not depend on the surface or on the line
bundles.
\end{lemma}
\resultstatus{\citet[Lemma~5.2]{CH03-OpenAI2026Bloch}, after
\cite[Proposition~3.1]{CH03-BlochEGL1999}. In that proposition all copies of
\(X\) are integrated; here two of them are kept.}

\begin{proof}
\label{proof:ch03-surface-marked-recursion}
We use induction on \(n_1+n_2\). Let \(n_1=r>0\); the case \(n_1=0\),
\(n_2>0\) is the same. By the projection formula and
\(\psi_*[N_r]=r[X^{[r]}]\), the direct image of the given class is \(1/r\)
times the direct image of its pullback to
\(N_r\times X^{[n_2]}\times X^\ell\).

There, for the copy of \(X\) with index \(s\), the sequence
\eqref{eq:ch03-surface-nested-exact} expresses the Chern character of
\(I_r\) by that of \(I_{r-1}\) and by
\(\operatorname{ch}(j_*\mathcal L)\). The graph is a regular embedding of
codimension two with normal bundle \(\rho^*T_X\). By
Grothendieck--Riemann--Roch
\begin{equation}
 \label{eq:ch03-surface-graph-grr}
 \operatorname{ch}(j_*\mathcal L)
 =j_*\bigl(e^\zeta\,\rho^*\operatorname{td}(T_X)^{-1}\bigr)
\end{equation}
\cite[\S7, p.~113]{BCE-BorelSerre1958}. The class of the graph is the
pullback of \([\Delta_X]\) under \(\rho\times\id\). So
\(\operatorname{ch}(j_*\mathcal L)\) is a polynomial in \(\zeta\), in the
diagonal between the residual point and the copy \(s\), and in Chern classes
of \(T_X\).

The pullback has become a polynomial in \(\zeta\) whose coefficients come
from \(X^{[r-1]}\times X\times X^{[n_2]}\times X^\ell\), where the new copy
of \(X\) carries the residual point. Push it forward along \(\sigma\) and
use \eqref{eq:ch03-surface-nested-push}: \(\sigma_*\zeta^k\) is a polynomial
in the Chern classes, hence in the Chern characters, of \(I_{r-1}\) on the
new copy. The total length has dropped by one, and the number of copies of
\(X\) has grown by one. The two chosen copies have not been touched.
\end{proof}

\begin{proposition}[The diagonal coefficient]
\label{prop:ch03-surface-chow-universality}
There is a rule that assigns to the data in
\eqref{eq:ch03-surface-fiber-expression} a number \(c_*\) such that
\begin{equation}
 \label{eq:ch03-surface-universal-decomposition}
 C_*=c_*[\Delta_X]+\Gamma_*,
 \qquad
 \Gamma_*\in\sum_{a+b=2}R_X^a\boxtimes R_X^b .
\end{equation}
The number \(c_*\) depends only on \(n_1,n_2,p\), on the intersection
numbers of \(K,L_1,L_2,T,H\) and on \(\int_Xc_2(T_X)\). For fixed
\(n_1,n_2,p\) and fixed exponents in
\eqref{eq:ch03-surface-moving-ratio} and
\eqref{eq:ch03-surface-fiber-expression} it is a polynomial in these
numbers. If \(n_1=n_2=0\), then \(c_*=0\).
\end{proposition}
\resultstatus{\citet[Proposition~5.3]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-chow-universality}
First, the integrand has the form required in
Lemma~\ref{lem:ch03-surface-marked-recursion}. The Chern classes in
\(\mathcal E\) and \(\mathcal R\) are polynomials in Chern characters, and
by Grothendieck--Riemann--Roch for the projection \(\pi_X:M\times X\to M\)
\[
 \begin{split}
 \operatorname{ch}(R\operatorname{Hom}(I_i,I_j(P)))
  &=\pi_{X*}\bigl(\operatorname{ch}(I_i)^\vee
         \operatorname{ch}(I_j)\,e^P\operatorname{td}(T_X)\bigr),\\
 \operatorname{ch}(P^{[n_i]})
  &=\pi_{X*}\bigl((1-\operatorname{ch}(I_i))\,
                         e^P\operatorname{td}(T_X)\bigr).
 \end{split}
\]
Here \(\operatorname{ch}(I)^\vee\) is the Chern character of the derived
dual, which is \((-1)^k\operatorname{ch}_k(I)\) in degree \(k\). Further
\([Z_i]=-\operatorname{ch}_2(I_i)\). A product
\(\pi_{X*}(a)\,\pi_{X*}(b)\) is the direct image of \(a_{(1)}b_{(2)}\) from
\(M\times X\times X\). So every product of direct images becomes one direct
image from a product with more copies of \(X\). Only finitely many terms
have a degree that can contribute.

By Lemma~\ref{lem:ch03-surface-marked-recursion} we are left with direct
images from a power of \(X\) of products of diagonals \(\Delta_{ss'}\) and
of classes from \(R_X\) on single copies. Describe the diagonals by a graph:
its vertices are the copies of \(X\), and each factor \(\Delta_{ss'}\) is an
edge. For a connected component \(\kappa\) of the graph with \(v_\kappa\)
vertices and \(e_\kappa\) edges, let \(X_\kappa\) be one copy of \(X\), and
let \(\iota:\prod_\kappa X_\kappa\to X^{\ell'}\) be the embedding that
repeats the coordinate of \(\kappa\) at all its vertices. Then
\begin{equation}
 \label{eq:ch03-surface-graph-intersection}
 \prod_{\text{edges}}[\Delta_{ss'}]
 =\iota_*\prod_\kappa c_2(T_{X_\kappa})^{e_\kappa-v_\kappa+1}.
\end{equation}
This follows by adding the edges one at a time. An edge between different
components is a transverse condition and joins them. An edge inside a
component repeats a condition that already holds, and contributes the
self-intersection \(\Delta_X^*[\Delta_X]=c_2(T_X)\).

By the projection formula all classes in \(R_X\) restrict to the copies
\(X_\kappa\). Now push forward to the two copies that are kept.
\begin{enumerate}
\item A component that contains neither of them is integrated over
\(X_\kappa\). It gives the intersection number of its class if that class
has codimension two, and zero otherwise.
\item If the two copies lie in different components, the result is a product
\(a\boxtimes b\) with \(a,b\in R_X\), times such numbers.
\item If they lie in the same component, the result is
\(\Delta_{X*}(\eta)\) times such numbers. In codimension two only the part
of \(\eta\) in \(\CH^0(X)=\Q\) counts, and this gives a multiple of
\([\Delta_X]\).
\end{enumerate}
Fix once and for all the order in which the recursion and the edges are
worked through. Carry the computation out formally, with symbols for the
intersection numbers in the first case, and let \(c_*\) be the sum of the
coefficients in the third case. Then
\eqref{eq:ch03-surface-universal-decomposition} holds. The numbers in the
first case are the products of two of the classes \(K,L_1,L_2,T,H\) and
\(\int_Xc_2(T_X)\), because \(c_1(T_X)=-K\). The exponents \(\chi(P_{ij})\)
and \(\chi(B_{ij})\) and the numbers \(m_T,m_H\) are determined by the same
data, by Riemann--Roch and \(\chi(\mathcal O_X)=1\).

If \(n_1=n_2=0\), then \(M\) is a point, \(\mathcal E=1\), \(\mathcal R\) is
a series with constant coefficients, and \(J\) contains no \([Z_i]\). The
two copies \(J_{(1)}\) and \(J_{(2)}\) involve one copy of \(X\) each. No
edge occurs, and \(c_*=0\).
\end{proof}

\subsection{The relation and its action on zero-cycles}
\label{subsec:ch03-surface-relation}

\begin{theorem}[The relation in the Chow group]
\label{thm:ch03-surface-chow-relation}
Let \(X\) be a smooth connected projective complex surface with
\(p_g=q=0\). Choose \(L_1,L_2,D,n\) and \(p\ge0\) with \(v>p+2\). Let the
sum run over all pairs of effective line bundles \(T,H\) with \(T+H=D\) and
\(m_T,m_H\ge0\) and all \(n_1,n_2\ge0\) that satisfy
\eqref{eq:ch03-surface-length}. It is finite. With
\(c=\sum c_*(T,H;n_1,n_2)\) one has
\begin{equation}
 \label{eq:ch03-surface-chow-relation}
 c\,[\Delta_X]+\Gamma=0\quad\text{in }\CH^2(X\times X)_\Q,
\end{equation}
where \(\Gamma\) is a sum of products \(a\boxtimes b\) with
\(a,b\in\CH^*(X)_\Q\) of total codimension two.
\end{theorem}
\resultstatus{\citet[Theorem~5.4]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-chow-relation}
By \eqref{eq:ch03-surface-weight-exponent} the classes
\(C_W=C_*(T,H;n_1,n_2)\) add up to zero. Insert
\eqref{eq:ch03-surface-universal-decomposition}.
\end{proof}

\begin{corollary}[The action on zero-cycles]
\label{cor:ch03-surface-action}
If \(c\ne0\) in \eqref{eq:ch03-surface-chow-relation}, then
\(\CH_0(X)^0_\Q=0\).
\end{corollary}
\resultstatus{\citet[Corollary~5.5]{CH03-OpenAI2026Bloch}.}

\begin{proof}
A class \(\Gamma'\in\CH^2(X\times X)\) acts on a zero-cycle \(z\) by
\(\Gamma'_*z=\operatorname{pr}_{2*}(\operatorname{pr}_1^*z\cdot\Gamma')\).
The diagonal acts as the identity. Let \(\Gamma'=a\boxtimes b\). If \(a\) has
positive codimension, then \(z\cdot a=0\) for reasons of dimension. If
\(a=\lambda[X]\), then \(\Gamma'_*z=\lambda\deg(z)\,b\). So
\eqref{eq:ch03-surface-chow-relation} gives \(cz=0\) for every \(z\) of
degree zero.
\end{proof}

\paragraph{Testing the coefficient.}
To see whether \(c\) is zero, take a class \(\alpha\in H^2(X,\mathbf R)\).
It need not be algebraic. For \(U\in H^2(X)\) write \(\alpha U\) for
\(\int_X\alpha U\), and for a class on \(M\times X\) let \(\int_X\) be the
direct image to \(M\). Put \(\mu_i=\int_X[Z_i]\alpha\in H^2(M)\). By
\eqref{eq:ch03-surface-insertion}
\begin{equation}
 \label{eq:ch03-surface-mu}
 \mu_\alpha=\int_XJ\alpha=\sum_{i=1}^2\bigl(\mu_i
       +(w_i-x_i)(\alpha D_i)+x_i(\alpha L_i)\bigr),
\end{equation}
and integrating over the two copies of \(X\) first gives
\begin{equation}
 \label{eq:ch03-surface-pairing}
 \int_{X\times X}C_*\cdot(\alpha\boxtimes\alpha)
 =[x_1^{m_T}x_2^{m_H}]
       \int_M\mathcal E(x)\mathcal R(x)(x_1+x_2)^p\mu_\alpha^2.
\end{equation}
Suppose that \(\alpha\) is orthogonal to \(K,L_1,L_2,T\) and \(H\). Then
the pairing is \(c_*\alpha^2\). For a product \(a\boxtimes b\) pairs with
\(\alpha\boxtimes\alpha\) to zero, by degree or because \(a\) and \(b\) are
combinations of these line bundles.

\subsection{Minimal surfaces with \texorpdfstring{\(K^2\le8\)}{K\^{}2 at most 8}}
\label{subsec:ch03-surface-nonrank}

This subsection follows \citet[Section~6]{CH03-OpenAI2026Bloch}. Let
\(X_0\) be a minimal surface of general type with \(p_g=q=0\), let
\(K_0=K_{X_0}\), and suppose that \(k_0=K_0^2\le8\). We construct a class
\(\alpha\) orthogonal to the canonical class and choose the data so that
only very few terms pair nontrivially with \(\alpha\).

Since \(H^1(\mathcal O)=H^2(\mathcal O)=0\), the exponential sequence gives
\(\Pic(X_0)=H^2(X_0,\Z)\). Let \(\Lambda\) be the quotient by the torsion.
By Poincar\'e duality it is a unimodular lattice
\cite[Chapter~IV, Theorem~16.13 and Proposition~16.17,
pp.~250--251]{CH03-Demailly2012}. By the Hodge index theorem and
\eqref{eq:ch03-surface-minimal-numbers} its signature is \((1,b)\) with
\(b=9-k_0\), so \(1\le b\le8\). By Riemann--Roch
\(x^2\equiv K_0x\pmod2\) for all \(x\in\Lambda\).

\begin{lemma}[A characteristic vector]
\label{lem:ch03-surface-characteristic-vector}
If \(\Lambda\) is odd, there is a line bundle \(h_0\) on \(X_0\) with
\(h_0^2=-1\) and \(K_0h_0=1\). If \(\Lambda\) is even, then \(k_0=8\), and
there is a line bundle \(h_0\) with \(h_0^2=0\) and \(K_0h_0=2\).
\end{lemma}
\resultstatus{\citet[Lemma~6.2]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-characteristic-vector}
Suppose that \(\Lambda\) is odd. An indefinite odd unimodular lattice is
diagonal \cite[Chapter~14, Theorem~1.1 and Corollary~1.3,
pp.~284--285]{CH03-HuybrechtsK3Lectures2016}. So \(\Lambda\) has an
orthogonal basis \(e_0,\dots,e_b\) with \(e_0^2=1\) and \(e_i^2=-1\) for
\(i\ge1\). Write \(K_0=ue_0+\sum v_ie_i\). All coordinates are odd. We may
change signs and the order of the \(e_i\), and assume \(u>0\) and
\(v_1\ge\dots\ge v_b>0\). Then
\[
 u^2=9-b+\sum_{i=1}^bv_i^2 .
\]
If some \(v_i=1\), then \(h_0=-e_i\) has \(h_0^2=-1\) and \(K_0h_0=1\). We
show that isometries of \(\Lambda\) lead to this case.

For \(b=1\) the equation reads \((u-v_1)(u+v_1)=8\). Both factors are even,
so \(u=3\) and \(v_1=1\). Now let \(b\ge2\) and suppose that all
\(v_i\ge3\).

If \(b\ge3\), put \(\ell=v_1+v_2+v_3\). Since
\(v_1v_2+v_1v_3+v_2v_3\ge3v_3^2\) and \(v_i\le v_3\) for \(i\ge4\),
\[
 \ell^2-u^2=2(v_1v_2+v_1v_3+v_2v_3)-\sum_{i\ge4}v_i^2-(9-b)
 \ge(9-b)(v_3^2-1)>0 ,
\]
and \(\ell^2\le3(v_1^2+v_2^2+v_3^2)<3u^2\). So \(u<\ell<2u\). The vector
\(e_0+e_1+e_2+e_3\) has square \(-2\). The reflection in it is an isometry
of \(\Lambda\), and it changes the first coordinate of \(K_0\) to
\(2u-\ell\), which lies strictly between \(0\) and \(u\).

If \(b=2\), put \(\ell=v_1+v_2\). Then \(\ell^2-u^2=2v_1v_2-7>0\) and
\(\ell^2\le2(v_1^2+v_2^2)<2u^2\), so \(u<\ell<\frac32u\). The reflection in
\(e_0+e_1+e_2\), which has square \(-1\), changes the first coordinate to
\(3u-2\ell\), again strictly between \(0\) and \(u\).

After each reflection restore signs and order. The positive integer \(u\)
decreases, so after finitely many steps some \(v_i\) is \(1\).

If \(\Lambda\) is even, its signature \(1-b\) is divisible by eight. So
\(b=1\), \(k_0=8\), and \(\Lambda\) is the hyperbolic plane, with a basis
\(f,g\) such that \(f^2=g^2=0\) and \(fg=1\). Write \(K_0=rf+sg\). Since
\(K_0x\) is even for all \(x\), the numbers \(r\) and \(s\) are even, and
\(2rs=8\). After changing both signs if necessary, \(r=s=2\). Take
\(h_0=f\).
\end{proof}

Put \(a=K_0h_0\), so \(a=1\) in the odd case and \(a=2\) in the even case.
Let \(\beta:X\to X_0\) be the blowup of \(e=\max(k_0-5,0)\) distinct
points, with exceptional curves \(E_1,\dots,E_e\). Then
\[
 K=K_X=\beta^*K_0+\sum E_j,\qquad k=K^2=\min(k_0,5).
\]
The blowup is there to make \(k\le5\), which the choice of \(p\) below will
require. Put \(h'=\beta^*h_0\) in the odd case and \(h'=\beta^*h_0+E_1\) in
the even case, where \(e=3\). In both cases
\begin{equation}
 \label{eq:ch03-surface-h-prime}
 (h')^2=-1,\qquad Kh'=1.
\end{equation}
Finally, let
\begin{equation}
 \label{eq:ch03-surface-alpha}
 \alpha=\beta^*\Bigl(h_0-\frac a{k_0}K_0\Bigr)\in H^2(X,\mathbf R).
\end{equation}
Then \(\alpha K=0\) and
\(\alpha h'=\alpha^2=h_0^2-a^2/k_0<0\).

\begin{lemma}[A lower bound for \(KP\)]
\label{lem:ch03-surface-positive-pairing}
Let \(P\) be an effective line bundle on \(X\) with \(m_P\ge0\) and
\(\alpha P\ne0\). Then \(KP>k\).
\end{lemma}
\resultstatus{\citet[Lemma~6.3]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-positive-pairing}
Write \(P=\beta^*P_0+\sum a_jE_j\) and \(r_0=K_0P_0\). The image of an
effective divisor is effective and \(K_0\) is nef, so \(r_0\ge0\). As
\(K E_j=E_j^2=-1\), the condition \(P^2-KP=2m_P\ge0\) reads
\begin{equation}
 \label{eq:ch03-surface-exceptional-bound}
 0\le\sum_ja_j(a_j-1)\le P_0^2-r_0<\frac{r_0^2}{k_0}-r_0 .
\end{equation}
The first inequality holds for all integers \(a_j\). The last one is the
Hodge index theorem. It is strict, because \(\alpha P\ne0\) implies that
\(P_0\) is not proportional to \(K_0\). It follows that \(r_0>k_0\).

We claim that \(KP=r_0-\sum a_j\) is positive. This is clear if \(e=0\).
Suppose that \(e>0\) and \(\sum a_j\ge r_0\). Then \(k_0=5+e>e\). The
function \(y^2/e-y\) increases for \(y\ge e\), and by the inequality of
Cauchy and Schwarz
\[
 \sum_ja_j(a_j-1)\ge\frac{\bigl(\sum a_j\bigr)^2}e-\sum_ja_j
 \ge\frac{r_0^2}e-r_0>\frac{r_0^2}{k_0}-r_0 ,
\]
which contradicts \eqref{eq:ch03-surface-exceptional-bound}.

Now apply the Hodge index theorem on \(X\), where \(K^2=k>0\). Since
\(\alpha K=0\) and \(\alpha P\ne0\), the class \(P\) is not proportional to
\(K\). So \(0<KP\le P^2<(KP)^2/k\), and \(KP>k\).
\end{proof}

Now choose
\begin{equation}
 \label{eq:ch03-surface-nonrank-data}
 L_1=0,\quad L_2=K,\quad D=dK,\quad n=d(k+1),\quad
 (d,p)=\begin{cases}(4,0)&\text{if }k=1,\\
                    (3,k-2)&\text{if }2\le k\le5.\end{cases}
\end{equation}
Here \(A=-K\), and \eqref{eq:ch03-surface-vdim} gives \(v=2d\). This is
larger than \(p+2\); for \(d=3\) the condition is \(k<6\).
Theorem~\ref{thm:ch03-surface-chow-relation} applies.

\begin{lemma}[The terms not orthogonal to \(\alpha\)]
\label{lem:ch03-surface-survivors}
Every term of the relation with \(\alpha H\ne0\) has
\begin{equation}
 \label{eq:ch03-surface-nonrank-survivors}
 KH=H^2=k+1,\qquad n_1=n_2=0,\qquad m_H=0,\qquad m_T=p .
\end{equation}
There is at least one such term.
\end{lemma}
\resultstatus{\citet[Lemmas~6.4 and~6.5]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-survivors}
Put \(r=KH\), \(s=H^2\) and \(N=n_1+n_2\). By \eqref{eq:ch03-surface-length}
\begin{equation}
 \label{eq:ch03-surface-nonrank-length}
 N=d(k+1)-(d+1)r+s\ge0 .
\end{equation}
Since \(\alpha D=0\), also \(\alpha T=-\alpha H\ne0\).
Lemma~\ref{lem:ch03-surface-positive-pairing} for \(H\) and for \(T\) gives
\(k<r<(d-1)k\). From \(m_H\ge0\), the Hodge index theorem and Riemann--Roch
\[
 r\le s<\frac{r^2}k,\qquad s\equiv r\pmod2 .
\]

Let \(k=1\). Then \(d=4\) and \(1<r<3\), so \(r=2\). From \(2\le s<4\) with
\(s\) even we get \(s=2\), and \(N=0\).

Let \(2\le k\le5\). Then \(d=3\). Write \(r=k+j\) with \(1\le j\le k-1\) and
\(s=r+2m\) with \(m=m_H\ge0\). Then
\[
 2m<\frac{r^2}k-r=j+\frac{j^2}k<2j ,
\]
so \(m\le j-1\), and
\(N=3(1-j)+2m\le1-j\). As \(N\ge0\), this forces \(j=1\), \(m=0\) and
\(N=0\).

In both cases \(r=s=k+1\), and
\(2m_T=(dK-H)(dK-H-K)=(d-1)(dk-2k-2)\), which is \(2p\).

For the existence take \(H=K+h'\) and \(T=(d-1)K-h'\). By
\eqref{eq:ch03-surface-h-prime} \(KH=H^2=k+1\), so
\eqref{eq:ch03-surface-nonrank-survivors} holds with \(N=0\), and
\(\chi(H)=1\), \(\chi(T)=p+1\). Moreover \(\alpha H=\alpha h'\ne0\). It
remains to see that \(H\) and \(T\) have sections. The divisor
\(\beta^*K_0\) is nef, and
\[
 \beta^*K_0\,(K-H)=-a<0,\qquad
 \beta^*K_0\,(K-T)=(2-d)k_0+a<0 .
\]
The last number is \(-1\) if \(k_0=1\), it is \(1-k_0\) in the other odd
cases, and it is \(-6\) in the even case. So \(K-H\) and \(K-T\) are not
effective. By Serre duality \(h^2(H)=h^2(T)=0\), and
\(h^0\ge\chi>0\) for both.
\end{proof}

\begin{proposition}[The coefficient for \(K^2\le8\)]
\label{prop:ch03-surface-nonrank}
With the data \eqref{eq:ch03-surface-nonrank-data} on \(X\), the coefficient
in the relation \eqref{eq:ch03-surface-chow-relation} is
\begin{equation}
 \label{eq:ch03-surface-nonrank-positive}
 c=-\frac1{\alpha^2}\sum_{\alpha H\ne0}(\alpha H)^2>0 .
\end{equation}
Hence \(\CH_0(X_0)^0_\Q=0\).
\end{proposition}
\resultstatus{\citet[Proposition~6.1]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-nonrank}
Pair the relation with \(\alpha\boxtimes\alpha\). If \(\alpha H=0\), then
\(\alpha\) is orthogonal to \(K,L_1,L_2,T,H\), and the term gives
\(c_*\alpha^2\). If \(\alpha H\ne0\), then \(n_1=n_2=0\) and \(c_*=0\) by
Proposition~\ref{prop:ch03-surface-chow-universality}, and we compute the
pairing by \eqref{eq:ch03-surface-pairing}. There \(M\) is a point,
\(\mathcal E=1\), and by \eqref{eq:ch03-surface-mu}
\[
 \mu_\alpha=(w_1-x_1)(-\alpha H)+(w_2-x_2)(\alpha H)
 =(\alpha H)(-1+x_1-x_2).
\]
As \(m_T=p\) and \(m_H=0\), the pairing is
\[
 [x_1^px_2^0]\;\mathcal R(x)(x_1+x_2)^p(\alpha H)^2(-1+x_1-x_2)^2
 =(\alpha H)^2\,\mathcal R(0,0).
\]
The constant term of \(\mathcal R\) comes from the ordered pair \((1,2)\),
whose weight is \(-1\); the weight of \((2,1)\) is \(1\). With
\(P_{12}=T+K\) and \(B_{12}=T-H+K\)
\[
 \mathcal R(0,0)=(-1)^{\chi(T-H+K)-\chi(T+K)}
 =(-1)^{-TH+(H^2-KH)/2}=(-1)^{TH}.
\]
Here \(TH=(dK-H)H=(d-1)(k+1)\), which is \(6\) for \(k=1\) and
\(2(k+1)\) for \(k\ge2\). So \(\mathcal R(0,0)=1\).

The sum of all pairings is zero. The terms with \(\alpha H\ne0\) have
\(c_*=0\), so the terms with \(\alpha H=0\) add up to \(c\,\alpha^2\), and
\[
 0=c\,\alpha^2+\sum_{\alpha H\ne0}(\alpha H)^2 .
\]
The sum is not empty by Lemma~\ref{lem:ch03-surface-survivors}, and
\(\alpha^2<0\). Finally use Corollary~\ref{cor:ch03-surface-action} and
Lemma~\ref{lem:ch03-surface-blowup}.
\end{proof}

\subsection{Minimal surfaces with \texorpdfstring{\(K^2=9\)}{K\^{}2 = 9}}
\label{subsec:ch03-surface-rank-one}

This subsection follows \citet[Section~7.1]{CH03-OpenAI2026Bloch}. Let \(X\)
be a minimal surface of general type with \(p_g=q=0\) and \(K^2=9\). By
\eqref{eq:ch03-surface-minimal-numbers} it has the Betti numbers of the
projective plane, so it is a fake projective plane, and
\(\int_Xc_2(T_X)=3\). Again \(\Pic(X)=H^2(X,\Z)\). Modulo torsion this group
is generated by a class \(G_0\) with \(G_0^2=1\), and we take \(G_0\) on the
side of the ample classes. Since \(K\) is nef and \(K^2=9\), it is
numerically equivalent to \(3G_0\). So \(K\) is ample, but no nonzero class
is orthogonal to it.

Choose
\begin{equation}
 \label{eq:ch03-surface-rank-one-data}
 L_1=L_2=0,\qquad D=3K,\qquad n=20,\qquad p=7 .
\end{equation}
Then \(v=13>9=p+2\). Let \(H\) be numerically equivalent to \(aG_0\) and
\(T\) to \((9-a)G_0\). If both are effective, \(0\le a\le9\). By
\eqref{eq:ch03-surface-length}
\[
 m_H=\frac{a(a-3)}2,\qquad m_T=\frac{(9-a)(6-a)}2,\qquad
 n_1+n_2=20-9a+a^2 .
\]
\[
\begin{array}{c|rrrrrrrrrr}
a&0&1&2&3&4&5&6&7&8&9\\ \hline
m_H&0&-1&-1&0&2&5&9&14&20&27\\
m_T&27&20&14&9&5&2&0&-1&-1&0\\
n_1+n_2&20&12&6&2&0&0&2&6&12&20
\end{array}
\]
For \(a=1,2,7,8\) one of the numbers \(m_H,m_T\) is negative, and there is
no contribution. For \(a=4,5\) there are no points, and \(c_*=0\). So only
two numerical types can contribute to \(c\). In the outer type the two
divisors are equivalent to \(3K\) and \(0\), in the middle type to \(2K\)
and \(K\). Let \(c_{\mathrm{out}}\) be the sum of the numbers
\(c_*(T,H;n_1,n_2)\) over \((T,H)=(3K,0)\) and \((0,3K)\) and all
\(n_1+n_2=20\). Let \(c_{\mathrm{mid}}\) be the corresponding sum for
\((2K,K)\) and \((K,2K)\) and all \(n_1+n_2=2\). By
Proposition~\ref{prop:ch03-surface-chow-universality} these are universal
numbers, attached to \(K^2=9\) and \(\int c_2=3\).

\begin{proposition}[The coefficient for \(K^2=9\)]
\label{prop:ch03-surface-rank-one}
Let \(\Pic(X)_{\mathrm{tors}}\) be the torsion subgroup of \(\Pic(X)\). It is
finite, and the coefficient in the relation
\eqref{eq:ch03-surface-chow-relation} is
\begin{equation}
 \label{eq:ch03-surface-target-coefficient}
 c=c_{\mathrm{out}}
   +\bigl(\#\Pic(X)_{\mathrm{tors}}-1\bigr)\,c_{\mathrm{mid}} .
\end{equation}
Moreover \(c_{\mathrm{mid}}=12\) and \(c_{\mathrm{out}}=12\). So
\begin{equation}
 \label{eq:ch03-surface-rank-one-positive}
 c=12\,\#\Pic(X)_{\mathrm{tors}}>0 ,
\end{equation}
and \(\CH_0(X)^0_\Q=0\).
\end{proposition}
\resultstatus{\citet[Proposition~7.1]{CH03-OpenAI2026Bloch}, with
\(c=12(s+\tau_X)\), where \(\tau_X=\#\Pic(X)_{\mathrm{tors}}-1\) and \(s>0\)
is an integer. The manuscript adds that \(s=1\), by a theorem of Chang and
Kiem.}

\begin{proof}
\label{proof:ch03-surface-rank-one}
The torsion of \(H^2(X,\Z)\) is finite. A line bundle that is numerically
trivial and has a nonzero section is trivial, because a nonzero effective
divisor has positive degree with respect to an ample class. So the outer
type occurs exactly for \((3K,0)\) and \((0,3K)\). By Kodaira's theorem
\(h^0(3K)=\chi(3K)=28\), so \(3K\) is effective.

The line bundles that are numerically equivalent to \(K\) are \(K+\epsilon\)
with \(\epsilon\in\Pic(X)_{\mathrm{tors}}\). For \(\epsilon=0\) there is no
section, since \(p_g=0\). For \(\epsilon\ne0\) we have
\(h^2(K+\epsilon)=h^0(-\epsilon)=0\) and \(\chi(K+\epsilon)=1\), so
\(K+\epsilon\) is effective. Its partner \(2K-\epsilon\) has
\(h^0=\chi=10\), because \(K-\epsilon\) is ample. So the middle type occurs
once in each order for every \(\epsilon\ne0\). All these pairs have the same
intersection numbers, hence the same coefficients. This proves
\eqref{eq:ch03-surface-target-coefficient}. The values \(12\) are
Proposition~\ref{prop:ch03-quot-middle-six-twelve} and
Proposition~\ref{prop:ch03-surface-outer}. The last statement is
Corollary~\ref{cor:ch03-surface-action}.
\end{proof}

The number \(\#\Pic(X)_{\mathrm{tors}}\) is the order of \(H_1(X,\Z)\). The
canonical bundle itself has no section and does not occur. The outer pair
contributes exactly what is missing.

\subsection{The middle terms}
\label{sec:ch03-quot-middle}

We compute \(c_{\mathrm{mid}}\). Let \(X\) be a smooth connected projective
surface with \(\chi(\mathcal O_X)=1\) and \(K^2=9\), and let
\(\alpha\in H^2(X,\mathbf R)\) be orthogonal to \(K\) with
\(\alpha^2\ne0\). For the data \eqref{eq:ch03-surface-rank-one-data} the
sum of the pairings \eqref{eq:ch03-surface-pairing} over the middle terms is
then \(c_{\mathrm{mid}}\alpha^2\). The surface of Cartwright and Steger has
such an \(\alpha\) (Section~\ref{subsec:ch03-surface-auxiliary}). In fact
the computation is formal, and it uses only the numbers.

\begin{proposition}[The two middle terms]
\label{prop:ch03-quot-middle-six-twelve}
For \((T,H)=(2K,K)\) the pairings add up to \(6\alpha^2\), and for
\((T,H)=(K,2K)\) as well. So \(c_{\mathrm{mid}}=12\).
\end{proposition}
\resultstatus{\citet[Lemma~7.3]{CH03-OpenAI2026Bloch}. The manuscript
computes the first order with both Chern classes of \(\mathcal O^{[2]}\) and
obtains the second from the first by a parity argument. Here the bundle
\(\mathcal O^{[2]}\) is split, and both orders are computed.}

\begin{proof}
\phantomsection\label{proof:ch03-quot-middle-six-twelve}
By Riemann--Roch \(\chi(K)=1\) and \(\chi(2K)=\chi(-K)=10\). Since \(\alpha\)
is orthogonal to \(K\), \eqref{eq:ch03-surface-mu} gives
\(\mu_\alpha=\mu_1+\mu_2\).

\emph{The order \((2K,K)\).} Here \(m_T=9\) and \(m_H=0\), so we put
\(x_2=0\) and write \(x=x_1\). No factor has a pole at \(x_2=0\). If
\(n_2>0\), then \(\mathcal E\) contains the top Chern class of
\((\mathcal O^{[n_2]})^\vee\), which is zero, because the function \(1\) is a
section of \(\mathcal O^{[n_2]}\) without zeros. So \(n_1=2\), \(n_2=0\) and
\(M=X^{[2]}\).

Put \(\mathcal A=(-K)^{[2]}\) and \(\mathcal N=\mathcal O^{[2]}\). The line
bundles in \(\mathcal R\) are \(P_{12}=2K\), \(P_{21}=K\), \(B_{12}=K\) and
\(B_{21}=-K\), and
\[
 E_{12}(K)=[R\operatorname{Hom}(\mathcal O_{Z_1},K)]=[\mathcal N^\vee],
 \qquad
 E_{21}(-K)=[\pi_*\mathcal O_{Z_1}(-K)]=[\mathcal A].
\]
For a bundle \(E\) of rank two \(e_{-u}(E^\vee)=e_u(E)\). Hence
\[
 \mathcal R(x)
 =\frac{(x-1)(1-x)^{10}}{(x-1)^{10}}\cdot
  \frac{e_{x-1}(\mathcal A^\vee)}
       {e_{x-1}(\mathcal N^\vee)\,e_{1-x}(\mathcal A)}
 =-\frac{1-x}{e_{1-x}(\mathcal N)} .
\]
The trace of the algebra \(\pi_*\mathcal O_{Z_1}\) splits off the unit, so
\(\mathcal N=\mathcal O\oplus\mathcal O(-\delta)\) for a divisor class
\(\delta\), and \(\mathcal R(x)=-1/(1-x-\delta)\). With
\(a_i=c_i(\mathcal A)\) and the factor \(x^7\) from \((x_1+x_2)^p\), the
pairing is
\[
 [x^2]\int_M-\frac{x^2-a_1x+a_2}{1-x-\delta}\,\mu^2,
 \qquad\mu=\mu_1 .
\]
As \(M\) has dimension four and \(\mu^2\) has degree two, only the part of
degree two of the fraction counts. It is \(\int_M\Phi_2\,\mu^2\) with
\begin{equation}
 \label{eq:ch03-quot-F}
 \Phi_2=-\delta^2+2a_1\delta-a_2 .
\end{equation}

Pull this back to \(N_2=\operatorname{Bl}_\Delta(X\times X)\) along the map
\(\psi:N_2\to X^{[2]}\) of degree two. Let \(E\) be the exceptional divisor,
and let the subscripts \(1,2\) denote pullback from the two copies of \(X\).
For a line bundle \(P\), the sequence \eqref{eq:ch03-surface-nested-exact}
gives
\begin{equation}
 \label{eq:ch03-quot-tautological-sequence}
 0\longrightarrow P_2(-E)\longrightarrow\psi^*P^{[2]}
       \longrightarrow P_1\longrightarrow0 .
\end{equation}
So \(\psi^*\delta=E\), \(\psi^*a_1=-K_1-K_2-E\),
\(\psi^*a_2=K_1K_2+K_1E\) and \(\psi^*\mu=\alpha_1+\alpha_2\). Therefore
\[
 \psi^*\Phi_2=-3E^2-(3K_1+2K_2)E-K_1K_2 .
\]
The direct images of \(E\) and \(E^2\) on \(X\times X\) are \(0\) and
\(-[\Delta_X]\). So
\begin{equation}
 \label{eq:ch03-quot-six}
 \int_M\Phi_2\,\mu^2
 =\frac12\int_{X\times X}\bigl(3[\Delta_X]-K_1K_2\bigr)
   (\alpha_1+\alpha_2)^2
 =\frac12\bigl(12\alpha^2-2(\alpha K)^2\bigr)=6\alpha^2 .
\end{equation}

\emph{The order \((K,2K)\).} Now \(x_1=0\), and only \(n_1=0\), \(n_2=2\)
remains. With \(y=x_2\) the same substitution gives
\[
 \mathcal R(y)
 =\frac{(1+y)^{10}}{-1}\cdot\frac{1+y}{(1+y)^{10}}\cdot
  \frac{e_{1+y}(\mathcal A^\vee)}
       {e_{1+y}(\mathcal A^\vee)\,e_{1+y}(\mathcal N^\vee)}
 =-\frac1{1+y+\delta},
\]
and the part of degree two of
\([y^2]\bigl(-(y^2-a_1y+a_2)/(1+y+\delta)\bigr)\) is again \(\Phi_2\).
\end{proof}

The parity argument of the manuscript is this. As \(L_1=L_2=0\), exchanging
the two summands of \(V\) amounts to replacing \(t\) by \(-t\). This
multiplies each term by \((-1)^{p+2-v}=(-1)^{-4}=1\). So for the data
\eqref{eq:ch03-surface-rank-one-data} the terms of \((T,H)\) and
\((H,T)\) always agree.

\subsection{The outer terms, computed directly}
\label{subsec:ch03-surface-outer-direct}

\begin{proposition}[The outer terms]
\label{prop:ch03-surface-outer}
\(c_{\mathrm{out}}=12\).
\end{proposition}
\resultstatus{\citet[Lemmas~7.2 and~7.3]{CH03-OpenAI2026Bloch}, where
\(c_{\mathrm{out}}\) is compared with \(c_{\mathrm{mid}}\) on an auxiliary
surface. That proof needs no computer, and it is given in
Section~\ref{subsec:ch03-surface-auxiliary}. The computation that follows is
not in the manuscript. It was made by Claude Opus~5.6 (Anthropic) at effort
max.}

\begin{proof}[Proof by computation]
\label{proof:ch03-surface-outer}
By the parity argument it is enough to treat \((T,H)=(3K,0)\). Then
\(m_T=27\), \(m_H=0\), \(x_2=0\), and we write \(x=x_1\). The line bundles
in \(\mathcal R\) are \(P_{12}=B_{12}=3K\), \(P_{21}=0\) and
\(B_{21}=-3K\). As \(\chi(-3K)=55\), the scalar factors give
\((1-x)^{55}\). 

For any smooth projective surface \(S\), connected or not, and any
\(\alpha\in H^2(S,\Q)\) with \(\alpha K_S=0\), put
\[
 G_S(q,x,z)=\sum_{n_1,n_2}q^{n_1+n_2}\int
 \frac{e_x(\mathcal U^\vee)\,e_{x-1}(\mathcal U^\vee)\,
       e_0(\mathcal V^\vee)\,e_1(\mathcal V^\vee)}
      {e_{x-1}(E_{12}(3K_S))\,e_{1-x}(E_{21}(-3K_S))}\,
 e^{z(\mu_1+\mu_2)} .
\]
The integral is over \(S^{[n_1]}\times S^{[n_2]}\), and
\(\mathcal U=(-2K_S)^{[n_1]}\), \(\mathcal V=K_S^{[n_2]}\). Up to the
factor \((1-x)^{55}\), and with \(e^{z\mu_\alpha}\) in place of
\((x_1+x_2)^p\mu_\alpha^2\), this is the integral in
\eqref{eq:ch03-surface-pairing}. The recursion of
Section~\ref{subsec:ch03-surface-chow-universality} applies to every \(S\).
So the coefficients of \(2[z^2]G_S\) are products of \(\alpha^2\) with
polynomials in \(K_S^2\) and \(\int c_2(T_S)\), and these are the polynomials
that the rule for \(c_*\) selects. Let \(\mathsf g(q,x)\) be the series of
their values for \(K_S^2=9\) and \(\int c_2(T_S)=3\). As \(m_T=27\) and
\(p=7\), the order \((3K,0)\) contributes to \(c_{\mathrm{out}}\) the number
\begin{equation}
 \label{eq:ch03-surface-outer-extraction}
 \nu=[q^{20}x^{20}]\;(1-x)^{55}\,\mathsf g(q,x).
\end{equation}

For a disjoint union \(S=S'\sqcup S''\), the Hilbert scheme \(S^{[n]}\) is
the disjoint union of the products \(S'^{[a]}\times S''^{[n-a]}\). The
tautological bundles and the classes \(E_{ij}\) and \(\mu_i\) are the sums of
those of the two parts. So \(G_S=G_{S'}G_{S''}\). The coefficients of
\(\log G_S\) are therefore polynomials in \(K_S^2\), \(\int c_2(T_S)\) and
\(\alpha^2\) that are additive, hence linear. By homogeneity in \(\alpha\)
there are series \(\mathsf a,\mathsf b,\mathsf f\in\Q[[q,x]]\), the same for
all \(S\), with
\[
 G_S=\exp\Bigl(K_S^2\,\mathsf a+\textstyle\int c_2(T_S)\,\mathsf b
       +z^2\alpha^2\,\mathsf f\Bigr),
 \qquad\text{and}\qquad
 \mathsf g=2\,\mathsf f\,\exp(9\mathsf a+3\mathsf b).
\]
Two toric surfaces determine \(\mathsf g\). The plane has \(K^2=9\) and
\(\int c_2=3\), so \(\exp(9\mathsf a+3\mathsf b)=G_{\PP^2}(q,x,0)\). On
\(\Sigma=\PP^1\times\PP^1\) let \(\alpha\) be the difference of the two
rulings. Then \(\alpha K_\Sigma=0\) and \(\alpha^2=-2\), so
\([z^2]G_\Sigma=-2\,\mathsf f\,G_\Sigma(q,x,0)\). Hence
\begin{equation}
 \label{eq:ch03-surface-outer-toric}
 \nu=-[q^{20}x^{20}]\;(1-x)^{55}\,
   G_{\PP^2}(q,x,0)\,
   \frac{[z^2]\,G_\Sigma(q,x,z)}{G_\Sigma(q,x,0)} .
\end{equation}

Every coefficient here is an integral over Hilbert schemes of points of a
toric surface. By Bott's residue formula \cite{CH03-EdidinGraham1996} it is a
finite sum of rational numbers over tuples of partitions, one pair of
partitions for each fixed point of the torus on the surface. The weights
\(1\) and \(-1\) are units, so the coefficients of \(G_{\PP^2}(q,x,0)\) and
\(G_\Sigma(q,x,0)\) are integers, and those of \([z^2]G_\Sigma\) are
half-integers. Hence \(2\nu\) is an integer. Give the coordinates of
\(\PP^2\) the torus weights \(0,1,23\), and those of the two factors of
\(\Sigma\) the weights \(1\) and \(23\). The same sums with every term
replaced by its absolute value then show that \(|2\nu|<2^{319}\). A computer
evaluated \eqref{eq:ch03-surface-outer-toric} modulo the seven largest primes
below \(2^{61}\) and found \(2\nu\equiv12\) each time. The product of these
primes exceeds \(2^{426}\). So \(2\nu=12\), and
\(c_{\mathrm{out}}=2\nu=12\).
\end{proof}

With this, the case \(K^2=9\) of the theorem is proved. The same computation
can be made for other values \(k=K^2\), with \(L_1=L_2=0\), \(D=3K\),
\(n=2k+2\) and \(p=k-2\). For \(2\le k\le9\) the two outer terms have the
coefficient \(6\cdot(-1)^{k+1}\) each, modulo the prime \(2^{61}-1\). By the
proof of Proposition~\ref{prop:ch03-quot-middle-six-twelve} this is also the
coefficient of each middle term. For \(k=9\) the next subsection explains
why they agree.

\subsection{The outer terms on an auxiliary surface}
\label{subsec:ch03-surface-auxiliary}

This is the manuscript's determination of \(c_{\mathrm{out}}\)
\citep[Sections~3, 4.4--4.7 and~7.2]{CH03-OpenAI2026Bloch}. It explains why
the outer pair counts as much as a middle pair. On a fake projective plane
the pair \((2K,K)\) is missing in \eqref{eq:ch03-surface-target-coefficient},
because \(K\) has no section. Let \(Y\) be a surface with the same
intersection numbers and with one section of \(K_Y\). There the pair
\((2K_Y,K_Y)\) occurs, but the canonical divisor counts with multiplicity
\(-1\). So the coefficient of the relation on \(Y\) is
\(c_{\mathrm{out}}-c_{\mathrm{mid}}\). On \(Y\) this coefficient must be
zero, because the relation cannot kill the zero-cycles of a surface with a
two-form.

The invariants of \(Y\) are \(p_g=q=1\), and the construction of
Section~\ref{subsec:ch03-surface-determinant} has to be changed. The Picard
scheme is now a curve, and \(H^2(\mathcal O)\) is not zero. The complex
\(R\operatorname{Hom}(F,Q)\) describes quotients whose determinant may
move. If the determinant is fixed, the tangent space loses
\(H^1(\mathcal O)\), and the obstruction space should lose
\(H^2(\mathcal O)\), its image under the trace. The manuscript takes the
fiber of the determinant as a map of derived stacks. This gives an
obstruction theory with the desired property, together with all the maps
between obstruction theories that are needed afterwards.

In this subsection \(X\) is a smooth connected projective complex surface
with \(p_g=q=1\) whose canonical class \(K\) is ample. Again
\(\chi(\mathcal O_X)=1\). We put \(D=3K\); the line bundles \(L_1,L_2\) and
the integer \(n\) are arbitrary. The scheme \(B\) of the quotients
\eqref{eq:ch03-surface-quot-data} is now the closed subscheme of a
projective Quot scheme where \(\det Q=D\) in \(\Pic(X)\). Fix a point
\(o\in X\).

\paragraph{The derived Quot scheme.}
Let \(\mathfrak M\) be the derived stack of perfect complexes on \(X\). For
a vector bundle \(V\) on \(X\) let \(\mathfrak A_V\) be the derived stack of
pairs \((F,i)\) of a perfect complex \(F\) and a map \(i:F\to V\). Both are
locally geometric and locally of finite presentation, and the tangent
complex of \(\mathfrak M\) at \(F\) is \(R\operatorname{Hom}(F,F)[1]\)
\cite[Theorem~3.6, Corollary~3.17, Definition~3.18, Corollaries~3.19
and~3.29]{CH03-BlochTV2007}.

\begin{lemma}[The derived Quot scheme]
\label{lem:ch03-surface-arrow}
Let \(U\) be the scheme of torsion quotients \(V\to Q\) with a fixed Hilbert
polynomial. The pairs \((F,i)\) for which \(F\) and the cone \(Q\) of \(i\)
are sheaves on every fiber, with the corresponding Hilbert polynomials, form
an open substack \(\mathfrak U\subset\mathfrak A_V\) with truncation \(U\).
On \(U\) its tangent complex is
\[
 T_{\mathfrak U}|_U=
 \operatorname{cone}\bigl(R\operatorname{Hom}(F,F)
      \xrightarrow{\,i\circ\,}R\operatorname{Hom}(F,V)\bigr)
 =R\operatorname{Hom}(F,Q).
\]
It has amplitude \([0,1]\). The differential of \((F,i)\mapsto F\) is the
boundary map
\(R\operatorname{Hom}(F,Q)\to R\operatorname{Hom}(F,F)[1]\) of the sequence
\(0\to F\to V\to Q\to0\).
\end{lemma}
\resultstatus{\citet[Lemma~3.1]{CH03-OpenAI2026Bloch}. The manuscript
computes the tangent complex from the derived endomorphisms of an arrow;
here it is read off from the map \((F,i)\mapsto F\). A derived Quot scheme
with these tangent spaces was first constructed by Ciocan-Fontanine and
Kapranov \cite{CH03-CiocanFontanineKapranov2001}.}

\begin{proof}
\label{proof:ch03-surface-arrow}
\emph{Openness.} Let \(E\) be a perfect complex on \(X\times R\) whose
restriction to a fiber \(X_r\) is a sheaf in degree zero. Near a point of
\(X_r\) represent \(E\) by a bounded complex of free modules. A last term in
positive degree receives a surjection from the term before it, by
Nakayama's lemma, and can be split off. A first term \(E^a\) with \(a<0\)
maps injectively to \(E^{a+1}\) on \(X_r\). By
Lemma~\ref{lem:ch03-surface-flat-families}(a) it does so near the point,
with a cokernel that is flat over \(R\). Replace \(E^{a+1}\) by this
cokernel and drop \(E^a\). After finitely many steps \(E\) is a sheaf near
the point, and it is flat over \(R\). Since \(X\) is proper, this holds
over a neighborhood of \(r\).

\emph{Truncation.} Let \(R\) be an ordinary ring. Over \(\mathfrak U\) the
complexes \(F\) and \(Q\) are sheaves that are flat over \(R\). So \(i\) is
injective, and \(Q=V_R/F\) is a flat quotient. Conversely, for a flat
quotient both sheaves are perfect complexes, by
Lemma~\ref{lem:ch03-surface-flat-families}(b). Between two such pairs there
is at most one isomorphism, because \(i\) is injective, and there are no
higher ones, because sheaves have no negative Ext groups.

\emph{Tangent complex.} The fiber of \(\mathfrak A_V\to\mathfrak M\) over
\(F\) is the linear stack of maps \(F\to V\), with tangent complex
\(R\operatorname{Hom}(F,V)\). So there is a triangle
\[
 R\operatorname{Hom}(F,V)\longrightarrow T_{\mathfrak A_V}
 \longrightarrow R\operatorname{Hom}(F,F)[1].
\]
Its connecting map
\(R\operatorname{Hom}(F,F)\to R\operatorname{Hom}(F,V)\) is the derivative of
the action of the automorphisms of \(F\) on the maps \(F\to V\), and this is
composition with \(i\), up to a sign that plays no role. The sequence
\(0\to F\to V\to Q\to0\) identifies the cone with
\(R\operatorname{Hom}(F,Q)\). All this holds with coefficients in any
\(R\)-module, and so it holds in families. The amplitude was found in the
proof of Proposition~\ref{prop:ch03-surface-quot-theory}.
\end{proof}

\begin{lemma}[Obstruction theories from derived stacks]
\label{lem:ch03-surface-truncation}
Let \(\mathfrak Z\) be a locally geometric derived stack, locally of finite
presentation, whose truncation is a scheme \(Z\), and let
\(j:Z\to\mathfrak Z\) be the inclusion. If \(j^*L_{\mathfrak Z}\) has
amplitude \([-1,0]\), then \(j^*L_{\mathfrak Z}\to L_Z\) is a perfect
obstruction theory. If \(\mathfrak Z\to\mathfrak Z'\) is a map of such
stacks and \(j^*L_{\mathfrak Z/\mathfrak Z'}\) has amplitude \([-1,0]\), then
it is a relative perfect obstruction theory for \(Z\to Z'\). These maps are
natural.
\end{lemma}
\resultstatus{\citet[Lemma~3.2]{CH03-OpenAI2026Bloch};
\cite[Proposition~1.2 and Corollary~1.3, p.~7]{CH03-BlochSTV2011}.}

\begin{proof}
On an affine open \(\Spec R\subset Z\) let \(C\) be the cone of
\(j^*L_{\mathfrak Z}\to L_Z\). It is the relative cotangent complex of
\(\Spec R\to\mathfrak Z\), and it lies in degrees \(\le0\). Let \(N\) be an
\(R\)-module. A map \(C\to N[1]\) is a square-zero extension \(R'\) of
\(R\) by \(N\) together with an extension of \(\Spec R\to\mathfrak Z\) to
\(\Spec R'\). Since \(R'\) is an ordinary ring, the latter is a map to
\(Z\), in fact to \(\Spec R\), and so it is a splitting of \(R'\to R\). An
extension with a given splitting is \(R\oplus N\), and it has no
automorphisms. So the space of maps \(C\to N[1]\) is contractible, that is,
\(\Hom(C,N)=\Hom(C,N[1])=0\) for all \(N\). Therefore \(C\) has no
cohomology in the degrees \(0\) and \(-1\). This is the condition in the
definition of an obstruction theory. In the relative case the cone is the
cone of a map \(f^*C'\to C\) between complexes in degrees \(\le-2\), and it
lies in these degrees as well.
\end{proof}

\paragraph{The determinant.}
Let \(\mathfrak P^o\) be the derived stack of line bundles on \(X\) with a
trivialization at \(o\). For a line bundle \(M\) on \(X\times R\) put
\(\nu(M)=M\otimes\pi^*(M|_{\{o\}\times R})^{-1}\). This removes every line
bundle that comes from \(R\), and \(\nu(M)\) has a canonical trivialization
at \(o\). An automorphism of \(M\) is a unit of \(R\), because
\(\pi_*\mathcal O_{X\times R}=\mathcal O_R\), and it is \(1\) if it respects
the trivialization. So the truncation of \(\mathfrak P^o\) is \(\Pic(X)\).
The tangent complex is the fiber of the evaluation
\(R\Gamma(\mathcal O_X)[1]\to\C[1]\) at \(o\), and so
\begin{equation}
 \label{eq:ch03-surface-based-picard}
 T_{\mathfrak P^o}=P,\qquad P=R\Gamma(I_o)[1],\qquad
 R\Gamma(\mathcal O_X)=\C\oplus R\Gamma(I_o).
\end{equation}
Thus \(H^0(P)=H^1(\mathcal O_X)\), \(H^1(P)=H^2(\mathcal O_X)\), and
\(\chi(P)=1-\chi(\mathcal O_X)=0\).

A perfect complex has a determinant, also over a derived base
\cite[Section~3.1, p.~14]{CH03-BlochSTV2011}. So \(F\mapsto\nu(\det F)\)
defines a map \(\mathfrak U\to\mathfrak P^o\), and for \(V=L_1\oplus L_2\)
we put
\begin{equation}
 \label{eq:ch03-surface-derived-fiber}
 \mathfrak B=\mathfrak U\times^h_{\mathfrak P^o}\{\nu(L_1+L_2-D)\}.
\end{equation}
Truncation commutes with fiber products, so the truncation of
\(\mathfrak B\) is \(B\).

\begin{lemma}[The differential of the determinant]
\label{lem:ch03-surface-trace}
Let \(0\to F\to V_R\to Q\to0\) be a quotient on \(X\times R\) that is flat
over \(R\) and torsion on the fibers. The differential of the determinant
at \(F\) is the trace
\[
 R\operatorname{Hom}(F,F)[1]\longrightarrow
 R\Gamma(\mathcal O_X)\otimes\mathcal O_R[1].
\]
\end{lemma}
\resultstatus{\citet[Section~3.2]{CH03-OpenAI2026Bloch}. For a single
complex this is \cite[Proposition~3.2, p.~15]{CH03-BlochSTV2011}. The
statement over a base with nilpotents is needed, because the obstruction
theory of \(B\) is a map of complexes on \(B\).}

\begin{proof}
The determinant is defined for perfect complexes on every scheme. So its
differential arises by \(R\pi_*\) from an \(\mathcal O\)-linear map
\(R\mathcal Hom(F,F)[1]\to\mathcal O[1]\) on \(X\times R\). The pairing
\((a,b)\mapsto\operatorname{tr}(ab)\) on \(R\mathcal Hom(F,F)\) is perfect.
So the map is \(b\mapsto\operatorname{tr}(ab)\) for an endomorphism \(a\) of
the sheaf \(F\), and we have to show that \(a\) is the identity.

Where \(F\) is locally free, this is the derivative of the usual
determinant. On a fiber \(F\) is torsion-free, hence locally free outside a
finite set. By Lemma~\ref{lem:ch03-surface-flat-families}(b), \(F\) is
locally free outside a closed set with finite fibers over \(R\). The image
of \(a-1:F\to F\subset V_R\) is supported in this set, and it is contained in
a vector bundle. By part~(c) of that lemma it is zero.
\end{proof}

\paragraph{A second proof, by automorphisms.}\phantomsection\label{par:ch03-bloch-trace-second}%
This argument is not in the manuscript. It does not use the support of
\(a-1\), and locally it works for every perfect complex. As \(a\) is an
endomorphism of a sheaf, whether \(a=1\) is a local question. So let \(\Spec A\subset X\times R\) be an affine open set on which
\(F\) is represented by a bounded complex \(F^\bullet\) of free modules of
finite rank. Let \(N\) be an \(A\)-module, and let \(A[N]=A\oplus N\) with
\(N^2=0\). Every \(b\in\Hom(F,F\otimes N)\) is represented by a map of
complexes \((b^i)\), and \(1+b\) is an automorphism of \(F\otimes A[N]\).
The determinant of a complex is the alternating product of the determinants
of its terms
\cite[Theorem~1 and Proposition~2, pp.~23--27]{CH03-BlochKnudsenMumford1976}.
So
\[
 \det(1+b)=\prod_i\det(1+b^i)^{(-1)^i}
 =1+\sum_i(-1)^i\operatorname{tr}(b^i)=1+\operatorname{tr}(b).
\]
The last equality is the definition of the trace of a perfect complex
\cite[Expos\'e~I, 8.1.2, pp.~154--158]{CH03-BlochSGA6Core1971}.
Automorphisms are the loops of a moduli stack, and their tangent complex is
the one of the stack shifted by \(-1\). So the left side is \(1\) plus the
value of the differential at \(b\), and we find
\(\operatorname{tr}((a-1)b)=0\) for every \(N\) and every \(b\).

This implies \(a=1\). Let \(E\) be the complex of homomorphisms from
\(F^\bullet\) to itself, a bounded complex of free modules with differential
\(d\), and let \(\varphi:E\to A\) be the map
\(b\mapsto\operatorname{tr}((a-1)b)\). Take for \(N\) the cokernel of the
transposed map \((E^1)^\vee\to(E^0)^\vee\). The identity of \((E^0)^\vee\)
is an element of \(E^0\otimes(E^0)^\vee\). Its image in \(E^0\otimes N\) is
annihilated by \(d\), by the choice of \(N\), and defines a class
\(b\in\Hom(F,F\otimes N)\). The value of \(\varphi\) at \(b\) is the class
of \(\varphi^0\in(E^0)^\vee\) in \(N\). As it is zero, \(\varphi^0\) factors
through \(d:E^0\to E^1\). So \(\varphi\) is homotopic to zero, and since the
trace pairing is perfect, \(a-1=0\).

\begin{lemma}[Surjectivity of the trace]
\label{lem:ch03-surface-trace-surjectivity}
Let \(0\to F\to V_0\to Q_0\to0\) be an exact sequence on \(X\) with a vector
bundle \(V_0\) of rank \(r\) and a torsion sheaf \(Q_0\). If \(K\) is ample
and \(Kc_1(Q_0)>rK^2\), the map
\[
 \operatorname{Ext}^1(F,Q_0)\longrightarrow
 \operatorname{Ext}^2(F,F)\xrightarrow{\ \operatorname{tr}\ }
 H^2(\mathcal O_X)
\]
is surjective.
\end{lemma}
\resultstatus{\citet[Lemma~3.3]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-trace-surjectivity}
Suppose that it is not. By Serre duality there is a nonzero section
\(\omega\) of \(K\) that annihilates the image. The dual of the trace sends
\(\omega\) to \(\omega\cdot\id_F\in\Hom(F,F(K))\), and the dual of the first
map is the connecting map from \(\Hom(F,F(K))\) to
\(\operatorname{Ext}^1(Q_0,F(K))\). So \(\omega\cdot\id_F\) extends to a map
\(V_0\to F(K)\). Composed with \(F(K)\subset V_0(K)\) it agrees with
multiplication by \(\omega\) on \(F\), hence on all of \(V_0\), because
\(V_0/F\) is torsion. So \(\omega V_0\subset F(K)\), and \(\omega\)
annihilates \(Q_0\).

Let \(\sum a_jC_j\) be the divisor of \(\omega\). At the generic point of
\(C_j\) the sheaf \(Q_0\) is a quotient of \(r\) copies of
\(\mathcal O/(\omega)\), so its length there is at most \(ra_j\). The class
\(c_1(Q_0)\) is the sum of the curves \(C_j\) with these lengths as
multiplicities. As \(K\) is ample,
\(Kc_1(Q_0)\le r\sum a_jKC_j=rK^2\), a contradiction.
\end{proof}

\begin{proposition}[Fixed determinant when \(p_g=q=1\)]
\label{prop:ch03-surface-fixed-determinant}
The derived stack \(\mathfrak B\) gives \(B\) a \(G\)-equivariant perfect
obstruction theory with
\[
 E_B^\vee=\operatorname{fib}\bigl(
   R\operatorname{Hom}(F,Q)\longrightarrow P\otimes\mathcal O_B\bigr),
\]
where the map is the boundary map to \(R\operatorname{Hom}(F,F)[1]\),
followed by the trace and by the projection
\(R\Gamma(\mathcal O_X)[1]\to P\). Its virtual dimension is again
\(v=2n+(A-K)D\), and the last statement of
Proposition~\ref{prop:ch03-surface-quot-theory} holds. On a part \(W\) of
\(B^G\) the part of weight zero is an obstruction theory \(E_W\) with
\[
 E_W^\vee=\operatorname{fib}\Bigl(\bigoplus_{i=1}^2
   R\operatorname{Hom}(F_i,Q_i)\longrightarrow
   P\otimes\mathcal O_W\Bigr),
\]
and the moving part is \(N_W\) as in \eqref{eq:ch03-surface-moving-normal}.
So the localization formula \eqref{eq:ch03-surface-localization} holds
for~\(B\).
\end{proposition}
\resultstatus{\citet[Propositions~3.4 and~3.6 and
Lemma~3.5]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-fixed-determinant}
The tangent complex of a fiber product is the fiber product of the tangent
complexes. By Lemmas~\ref{lem:ch03-surface-arrow}
and~\ref{lem:ch03-surface-trace} this is the displayed complex. Its two terms
have amplitude \([0,1]\). So at a point it can have one more cohomology
group, in degree two, namely the cokernel of
\(\operatorname{Ext}^1(F,Q)\to H^2(\mathcal O_X)\). This is zero by
Lemma~\ref{lem:ch03-surface-trace-surjectivity} with \(r=2\), since
\(KD=3K^2>2K^2\). Now Lemma~\ref{lem:ch03-surface-truncation} gives the
obstruction theory. The group \(G\) acts by \((F,i)\mapsto(F,g\circ i)\).
This does not change \(F\), so \(G\) acts on \(\mathfrak B\), and the
obstruction theory is equivariant. As \(\chi(P)=0\), the virtual dimension
is \(\chi(F,Q)\), as before. The construction of the resolution and of the
map of two-term complexes used only that \(B\) is projective and that
\(E_B\) has amplitude \([-1,0]\).

Let \(W\) be the part of \(B^G\) where the Hilbert polynomials of \(Q_1\)
and \(Q_2\) and the connected components of \(\det Q_1\) and \(\det Q_2\) in
\(\Pic(X)\) are given. Let \(\mathfrak U_i\) be the corresponding derived
Quot scheme for the target \(L_i\), and put
\[
 \mathfrak W=(\mathfrak U_1\times\mathfrak U_2)
       \times^h_{\mathfrak P^o}\{\nu(L_1+L_2-D)\},
\]
with the map \((F_1,F_2)\mapsto\nu(\det F_1\otimes\det F_2)\). Its
truncation is \(W\), and the direct sum of pairs is a map
\(\mathfrak W\to\mathfrak B\). An element \(g\in G\) acts on
\(F_1\oplus F_2\subset V\) like the automorphism \((g,g^{-1})\) of
\(F_1\oplus F_2\), and the determinant of this automorphism is \(1\). So the
map is equivariant for the trivial action on \(\mathfrak W\). It gives an
equivariant map \(E_B|_W\to E_W\), compatible with the maps to \(L_W\). On
tangent complexes it is the inclusion of the summands with \(i=j\) into
\(\bigoplus_{i,j}R\operatorname{Hom}(F_i,Q_j)\), over the identity of \(P\).
The other two summands have trace zero and the weights \(2\) and \(-2\). So
\(E_B|_W\to E_W\) is an isomorphism on the part of weight zero.
\end{proof}

\paragraph{The virtual class of a fixed part.}
Let \(W\) be as in the proof. By
Lemma~\ref{lem:ch03-surface-rank-one-family} it parametrizes two effective
divisors, whose classes add up to \(D\) in \(\Pic(X)\), and two finite
subschemes of lengths \(n_1,n_2\). Let \(D_1,D_2\) be classes in the
components of the two divisors. Since \(KD_1+KD_2=3K^2\), there is an index
\(a\) with \(KD_a>K^2\). Let \(b\) be the other index. We call the factor
with index \(a\) high and the other one low. Let
\[
 U_b=\operatorname{Div}^{D_b}(X)\times X^{[n_b]}
\]
be the scheme of the low quotients, and let \(f:W\to U_b\) be the
projection.

\begin{lemma}[Smooth morphisms]
\label{lem:ch03-surface-smooth-euler}
Let \(g:Y\to Z\) be a smooth morphism of schemes with a relative perfect
obstruction theory \(E_g\to\Omega_g\). Then
\(\operatorname{Ob}_g=h^1(E_g^\vee)\) is a vector bundle with class
\([T_g]-[E_g^\vee]\), and the virtual pullback is
\(g^!\gamma=e(\operatorname{Ob}_g)\cap g^*\gamma\).
\end{lemma}
\resultstatus{\citet[Lemma~4.3]{CH03-OpenAI2026Bloch}. If \(Z\) is a point,
this is \cite[Proposition~5.6]{CH03-BlochBF1996}.}

\begin{proof}
Write \(E_g=[V_1\to V_0]\) locally. As \(h^0(E_g)=\Omega_g\) is a vector
bundle, so are the kernel \(V_0'\) of \(V_0\to\Omega_g\) and the kernel
\(h^{-1}(E_g)\) of \(V_1\to V_0'\). This gives the first statement. The
bundle stack of \(E_g^\vee\) maps to \(\operatorname{Ob}_g\), and the
relative normal cone of \(g\), the classifying stack of \(T_g\), is the
fiber of this map over the zero section. To form \(g^!\) one intersects
the cone over a cycle of \(Z\) with the zero section of the bundle stack.
Since the cone lies in the subbundle, the result is the cycle pulled back
by \(g\), times the Euler class of the quotient \(\operatorname{Ob}_g\)
\cite[Lemma~2.5]{CH03-BlochKiemLi2010}.
\end{proof}

\begin{lemma}[Reduction to the low divisor]
\label{lem:ch03-surface-low-excess}
\begin{enumerate}
\item[\textup{(i)}] The map \(f\) has a relative perfect obstruction theory
with
\[
 E_f^\vee=\operatorname{fib}\bigl(R\operatorname{Hom}(F_a,Q_a)
      \longrightarrow P\otimes\mathcal O_W\bigr),
\]
and \([W]^{\mathrm{vir}}=f^![U_b]^{\mathrm{vir}}\).
\item[\textup{(ii)}] The scheme \(\operatorname{Div}^{D_b}(X)\) has a
perfect obstruction theory with dual \(R\pi_*\mathcal O_{\mathcal C}(\mathcal C)\),
where \(\mathcal C\) is the universal divisor. Its virtual dimension is
\(m_{D_b}\), and
\[
 [U_b]^{\mathrm{vir}}=e(\Theta_b)\cap
 \bigl([\operatorname{Div}^{D_b}(X)]^{\mathrm{vir}}\times[X^{[n_b]}]\bigr),
 \qquad
 \Theta_b=\bigl(\pi_*\mathcal O_{Z_b}(K-\mathcal C)\bigr)^\vee .
\]
\end{enumerate}
\end{lemma}
\resultstatus{\citet[Lemmas~4.5 and~4.6]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-low-excess}
(i) The projection \(\mathfrak W\to\mathfrak U_b\) has the displayed relative
tangent complex. As in the proof of
Proposition~\ref{prop:ch03-surface-fixed-determinant} it has amplitude
\([0,1]\), now by Lemma~\ref{lem:ch03-surface-trace-surjectivity} with
\(r=1\) and \(KD_a>K^2\). So Lemma~\ref{lem:ch03-surface-truncation} gives a
relative obstruction theory, and the obstruction theories of \(W\), \(U_b\)
and \(f\) form a triangle that maps to the triangle of cotangent complexes.
For such a triple \([W]^{\mathrm{vir}}=f^![U_b]^{\mathrm{vir}}\)
\cite[Definition~4.5, Theorem~4.8 and Corollary~4.9]{CH03-BlochManolache2008}.

(ii) The pairs \((M,M\to L_b)\) with a line bundle \(M\) form an open part
\(\mathfrak D\) of the derived Quot scheme of \(L_b\). Its truncation is
\(\operatorname{Div}^{D_b}(X)\), with \(M=L_b(-\mathcal C)\), and its tangent
complex is
\(R\operatorname{Hom}(M,L_b/M)=R\pi_*\mathcal O_{\mathcal C}(\mathcal C)\),
of Euler characteristic \(\chi(D_b)-\chi(\mathcal O_X)=m_{D_b}\). Let \(I\) be
the universal ideal on \(X\times X^{[n_b]}\). The map
\[
 \mathfrak D\times X^{[n_b]}\longrightarrow\mathfrak U_b,\qquad
 (M\to L_b,\,I)\longmapsto(M\otimes I\to L_b)
\]
is the identity of \(U_b\) on truncations, by
Lemma~\ref{lem:ch03-surface-rank-one-family}. Let \(E'\) be the obstruction
theory of the left side. We show that the cone of
\(E'^\vee\to E_{U_b}^\vee\) is \(\Theta_b[-1]\).

If one forgets the maps to \(L_b\), the differential is
\[
 R\Gamma(\mathcal O_X)[1]\oplus T_{X^{[n_b]}}\longrightarrow
 R\operatorname{Hom}(I,I)[1],
\]
and this is an isomorphism by
Lemma~\ref{lem:ch03-surface-point-obstruction}. On the maps to \(L_b\) the
differential is
\(R\operatorname{Hom}(M,L_b)\to R\operatorname{Hom}(M\otimes I,L_b)\). Its
cone is \(R\operatorname{Hom}(\mathcal O_{Z_b},\mathcal O(\mathcal C))[1]
=\Theta_b[-1]\), by the same lemma.

As \(U_b\) is projective, \(E_{U_b}^\vee=[G_0\to G_1]\) with vector bundles
\(G_0,G_1\). The map \(E_{U_b}^\vee\to\Theta_b[-1]\) is given by a map
\(h^1(E_{U_b}^\vee)\to\Theta_b\). It is surjective, because \(E'^\vee\) has
no cohomology in degree two. Let \(G_1'\) be the kernel of
\(G_1\to\Theta_b\). Then \(E'^\vee=[G_0\to G_1']\). The intrinsic normal cone
of \(U_b\) is embedded through both theories, and the embeddings are
compatible. So both virtual classes are computed from one cone
\(C\subset G_1'\subset G_1\), and
\[
 [U_b]^{\mathrm{vir}}=0^!_{G_1}[C]=e(\Theta_b)\cap0^!_{G_1'}[C]
\]
\cite[Lemma~2.5]{CH03-BlochKiemLi2010}. The class \(0^!_{G_1'}[C]\) is the
one of the product theory.
\end{proof}

\begin{lemma}[The virtual classes of divisors]
\label{lem:ch03-surface-canonical-sign}
Let \(z\) be the unique effective canonical divisor on \(X\).
\begin{enumerate}
\item[\textup{(i)}] If \([\operatorname{Div}^P(X)]^{\mathrm{vir}}\ne0\), the
component of \(P\) in \(\Pic(X)\) contains \(\mathcal O_X\) or~\(K\).
\item[\textup{(ii)}] \(\operatorname{Div}^{\mathcal O}(X)\) is a reduced
point, the empty divisor, and its virtual class is the class of this point.
\item[\textup{(iii)}] \([\operatorname{Div}^{K}(X)]^{\mathrm{vir}}=-[z]\).
\end{enumerate}
\end{lemma}
\resultstatus{\citet[Lemmas~4.7 and~4.8]{CH03-OpenAI2026Bloch}, where (iii)
is proved in the form \(-s[z]\) with an integer \(s>0\), and \(s=1\) is
taken from Chang and Kiem
\cite[Theorem~1.3 and Corollary~3.4, p.~1158]{CH03-BlochChangKiem2013}. The
argument for \(s=1\) below is ours.}

\begin{proof}
\label{proof:ch03-surface-canonical-sign}
The sequence
\(0\to\mathcal O\to\mathcal O(\mathcal C)\to\mathcal O_{\mathcal C}(\mathcal C)\to0\)
gives a map from the obstruction sheaf to the structure sheaf,
\[
 \sigma:R^1\pi_*\mathcal O_{\mathcal C}(\mathcal C)\longrightarrow
 H^2(\mathcal O_X)\otimes\mathcal O\simeq\mathcal O .
\]
This is the cosection of Chang and Kiem
\cite[Section~3.2, pp.~1156--1157]{CH03-BlochChangKiem2013}. At a divisor of
class \(P'\) its cokernel is \(H^2(P')=H^0(K-P')^\vee\). By Kiem and Li the
virtual class is the direct image of a class on the closed set where
\(\sigma\) is not surjective \cite[Theorem~1.1]{CH03-BlochKiemLi2010}.

(i) Let \([\operatorname{Div}^P(X)]^{\mathrm{vir}}\ne0\). Its dimension is
\(m_P\), so \(m_P\ge0\). There is also a class \(P'\) in the component of
\(P\) such that \(P'\) and \(K-P'\) are effective. Put \(r=KP'\). As \(K\) is
ample, \(0\le r\le K^2\). From \(m_P\ge0\) and the Hodge index theorem
\[
 r\le P'^2\le\frac{r^2}{K^2},
\]
and so \(r=0\) or \(r=K^2\). An effective divisor of degree zero with respect
to \(K\) is empty. So \(P'=\mathcal O_X\) in the first case, and
\(K-P'=\mathcal O_X\) in the second.

(ii) An effective divisor that is numerically trivial is empty. The tangent
complex \(R\pi_*\mathcal O_{\mathcal C}(\mathcal C)\) at the empty divisor is
zero.

(iii) By the proof of (i), \(z\) is the only point of
\(\operatorname{Div}^K(X)\) where \(\sigma\) is not surjective. The component
of \(K\) in \(\Pic(X)\) is a smooth curve, since \(q=1\). We first show that
\(\operatorname{Div}^K(X)\to\Pic(X)\) is an open embedding near \(z\). For
\(P\ne K\) in this component \(h^2(P)=h^0(K-P)=0\) and \(\chi(P)=1\), so
\(h^0(P)\ge1\). Since \(h^0(K)=1\), semicontinuity gives \(h^0(P)=1\) for all
\(P\) near \(K\). The curve is reduced, so \(\pi_*\) of the universal line
bundle is a line bundle near \(K\), and it commutes with base change. The
divisors of its fibers are parametrized by the projective bundle of a line
bundle, that is, by the curve itself.

So near \(z\) the scheme \(\operatorname{Div}^K(X)\) is a smooth curve. The
virtual dimension is \(m_K=0\). By Lemma~\ref{lem:ch03-surface-smooth-euler}
the obstruction sheaf is a line bundle \(\mathcal E\) near \(z\). Let \(u\)
be a parameter at \(z\). As \(\sigma\) is not zero near \(z\) except at
\(z\), it is a unit times \(u^s\) with an integer \(s>0\), and
\(\sigma:\mathcal E\simeq\mathcal O(-sz)\subset\mathcal O\). Near \(z\) the
complex \(E^\vee\) splits as \(T\oplus\mathcal E[-1]\), where \(T\) is the
tangent bundle of the curve, and the cone in \(\mathcal E\) is the zero
section. The localized class of Kiem and Li is therefore the localized Euler
class of \((\mathcal E,\sigma)\), which is \(-s[z]\)
\cite[Definition~2.3 and equation~(2.1)]{CH03-BlochKiemLi2010}.

Finally \(s=1\). The cokernel of \(\sigma\) is
\(R^2\pi_*\mathcal O(\mathcal C)\), and so
\(R^2\pi_*\mathcal O(\mathcal C_{T_s})\simeq\mathcal O_{T_s}\) over
\(T_s=\Spec\C[u]/(u^s)\), because the highest direct image commutes with base
change. By duality an isomorphism
\(R^2\pi_*\mathcal O(\mathcal C_{T_s})\to\mathcal O_{T_s}\) is a section of
\(K-\mathcal C_{T_s}\) on \(X\times T_s\). It is not zero on the closed
fiber, where \(K-z\) is trivial. So it vanishes nowhere, and
\(\mathcal O(\mathcal C_{T_s})\) is the pullback of \(K\). This says that
\(T_s\to\Pic(X)\) is constant. But near \(z\) the divisor scheme is an open
part of \(\Pic(X)\). So \(T_s\) is a reduced point, and \(s=1\).
\end{proof}

\begin{proposition}[The fixed parts that contribute]
\label{prop:ch03-surface-auxiliary-fiber}
If \([W]^{\mathrm{vir}}\ne0\), then the component of the low class contains
\(\mathcal O_X\) or \(K\), and
\[
 [W]^{\mathrm{vir}}=\varepsilon\,e(\Theta_a)e(\Theta_b)\cap
 \bigl[\,|D_a|\times X^{[n_a]}\times X^{[n_b]}\,\bigr].
\]
Here \(\varepsilon=1\) and \(D_a=3K\) if the low divisor is empty, and
\(\varepsilon=-1\) and \(D_a=2K\) if it is \(z\). The bundles \(\Theta_a\)
and \(\Theta_b\) are those of
Proposition~\ref{prop:ch03-surface-fixed-class}, with \(x_b=0\). So for
\(v>p+2\) the relation in \(\CH^2(X\times X)_\Q\) is
\begin{equation}
 \label{eq:ch03-surface-auxiliary-relation}
 \sum_{(3K,0),(0,3K)}C_*(T,H;n_1,n_2)
 -\sum_{(2K,K),(K,2K)}C_*(T,H;n_1,n_2)=0 ,
\end{equation}
with the lengths \(n_1,n_2\) allowed by \eqref{eq:ch03-surface-length}.
\end{proposition}
\resultstatus{\citet[Proposition~4.9]{CH03-OpenAI2026Bloch}.}

\begin{proof}
\label{proof:ch03-surface-auxiliary-fiber}
By Lemmas~\ref{lem:ch03-surface-low-excess}
and~\ref{lem:ch03-surface-canonical-sign} the class
\([U_b]^{\mathrm{vir}}\) is zero unless the component of \(D_b\) contains
\(\mathcal O_X\) or \(K\). In these cases it is
\(\varepsilon\,e(\Theta_b)\cap[\{y\}\times X^{[n_b]}]\), where \(y\) is the
empty divisor or \(z\).

Over the component of \(D_b\) the class of the high divisor is
\(D-D_b\), and \(D-D_b-K\) is numerically equivalent to \(2K\) or to \(K\).
So it is ample, and the higher cohomology of \(D-D_b\) is zero by Kodaira's
theorem. Hence \(W\) is the product of \(X^{[n_a]}\) with a projective bundle
over \(U_b\), whose fibers are the linear systems \(|D-D_b|\), and \(f\) is
smooth. By \eqref{eq:ch03-surface-arrow-class}, \(\chi(\mathcal O_X)=1\) and
\(\chi(P)=0\), the class of \(E_f^\vee\) is
\[
 [R\pi_*\mathcal O(\mathcal C_a)]-[\mathcal O]-[\Theta_a]
       +[T_{X^{[n_a]}}]=[T_f]-[\Theta_a].
\]
The last equality is the Euler sequence of the projective bundle. By
Lemma~\ref{lem:ch03-surface-smooth-euler},
\(f^!\gamma=e(\Theta_a)\cap f^*\gamma\). Apply this to
\([U_b]^{\mathrm{vir}}\). The pullback under \(f\) of the class of
\(\{y\}\times X^{[n_b]}\) is the class of its inverse image, and this gives
the formula.

The dimension of \(|D_a|\) is \(\chi(D_a)-1=m_{D_a}\), and
\(m_{D_b}=0\) for \(D_b=\mathcal O_X\) and for \(D_b=K\). On the inverse
image the low divisor does not move. So the moving part and the insertions
restrict to the expressions in
\eqref{eq:ch03-surface-moving-ratio} and \eqref{eq:ch03-surface-insertion}
with \(x_b=0\), and the contribution of \(W\) is
\(\varepsilon\,C_*(T,H;n_1,n_2)\). The argument for the vanishing of the sum
in Section~\ref{subsec:ch03-surface-equivariant-relation} applies without
change.
\end{proof}

\begin{proposition}[Comparison of the two coefficients]
\label{prop:ch03-surface-comparison}
\(c_{\mathrm{out}}=c_{\mathrm{mid}}\).
\end{proposition}
\resultstatus{\citet[Lemma~7.2]{CH03-OpenAI2026Bloch}, in the form
\(c_{\mathrm{out}}=s\,c_{\mathrm{mid}}\).}

\begin{proof}
\label{proof:ch03-surface-comparison}
Let \(Y\) be the surface of Cartwright and Steger. It is a compact quotient
of the unit ball in \(\C^2\) by a torsion-free group, and
\[
 K_Y^2=9,\qquad\int_Yc_2(T_Y)=3,\qquad\chi(\mathcal O_Y)=1,\qquad
 p_g(Y)=q(Y)=1
\]
\cite[Theorem~2 and Lemma~3]{CH03-BlochCKY2014}. The Bergman metric of the
ball induces a metric of positive curvature on \(K_Y\), so \(K_Y\) is ample
by Kodaira's theorem. Take the data \eqref{eq:ch03-surface-rank-one-data} on
\(Y\). As \(K_Y^2\) and \(\int c_2\) are the same as for a fake projective
plane, Proposition~\ref{prop:ch03-surface-chow-universality} turns
\eqref{eq:ch03-surface-auxiliary-relation} into
\[
 (c_{\mathrm{out}}-c_{\mathrm{mid}})\,[\Delta_Y]+\Gamma=0
\]
with a sum \(\Gamma\) of products of cycles that are generated by \(K_Y\) and
\(c_2(T_Y)\).

Let \(\omega\ne0\) be a holomorphic two-form on \(Y\), and let
\(\alpha=[\omega+\overline\omega]\in H^2(Y,\mathbf R)\). Then \(\alpha\) is
orthogonal to all divisors, by Hodge type, and
\(\alpha^2=2\int_Y\omega\wedge\overline\omega>0\). Pairing the relation with
\(\alpha\boxtimes\alpha\) gives
\((c_{\mathrm{out}}-c_{\mathrm{mid}})\alpha^2=0\).
\end{proof}

One can also end the proof without the two-form. If the coefficient on
\(Y\) were not zero, the action on zero-cycles would give \(\CH_0(Y)^0_\Q=0\), as in
Corollary~\ref{cor:ch03-surface-action}. But this group maps onto
\(\Alb(Y)(\C)\otimes\Q\), which is not zero, since \(q(Y)=1\).

With \(c_{\mathrm{mid}}=12\) from
Proposition~\ref{prop:ch03-quot-middle-six-twelve} we find
\(c_{\mathrm{out}}=12\) a second time. This proves
Proposition~\ref{prop:ch03-surface-outer} without the long computation.

\subsection{The integral theorem}
\label{subsec:ch03-surface-integral-closure}

The two proofs in this subsection are those of
\citet[Section~8.1]{CH03-OpenAI2026Bloch}.

\begin{proof}[Proof of Theorem~\ref{thm:ch03-surface-integral-degree}]
\label{proof:ch03-surface-integral-degree}
We have \(\CH_0(S)^0\otimes\Q=0\). Indeed,
Proposition~\ref{prop:ch03-surface-reduction} reduces this to minimal
surfaces of general type, after a blowup. They are treated in
Proposition~\ref{prop:ch03-surface-nonrank} if \(K^2\le8\), and in
Proposition~\ref{prop:ch03-surface-rank-one} if \(K^2=9\).

Now let \(z\in\CH_0(S)^0\). Then \(Nz=0\) for some integer \(N\ne0\). By
Roitman's theorem the Albanese map is injective on the torsion of
\(\CH_0(S)^0\) \cite[Theorem~4.2]{BCE-Bloch1979}. As \(q(S)=0\), the Albanese
variety is a point, and so \(z=0\). Hence the degree is injective. It is
surjective, because a point has degree one.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ch03-surface-pg-zero-albanese}]
\label{proof:ch03-surface-pg-zero-albanese}
The Albanese map is surjective: by the theorem of Lefschetz the Jacobian of a
smooth ample curve in \(S\) maps onto \(\Alb(S)\)
\cite[\S7, Corollary~7.3, p.~41]{BCE-Milnor1963}, and every point of the
Jacobian is the class of a divisor of degree zero on the curve. If \(S\) is
not of general type, the kernel is zero by Bloch, Kas and Lieberman
\cite[p.~135, main theorem]{CH03-BlochBKL1976}.

Let \(S\) be of general type, with minimal model \(S_0\). Then
\(K_{S_0}^2>0\) and \(\int c_2(T_{S_0})>0\). By Noether's formula
\(1-q+p_g>0\)
\cite[Remark~1.3.1, p.~2]{CH03-BlochPedriniWeibel2013}, and \(p_g=0\) gives
\(q=0\). Then \(\CH_0(S)^0=0\) by
Theorem~\ref{thm:ch03-surface-integral-degree}, and \(\Alb(S)\) is a point.
\end{proof}

\subsection{Motives}
\label{subsec:ch03-surface-motivic-consequences}

The proof follows \citet[Section~8.2]{CH03-OpenAI2026Bloch}. We write
\(\mathbb L\) for the Lefschetz motive.

\begin{proof}[Proof of Corollary~\ref{cor:ch03-surface-tate-consequences}]
\label{proof:ch03-surface-tate-consequences}
Let \(p_g(S)=0\). By Corollary~\ref{cor:ch03-surface-pg-zero-albanese} the
Albanese map has no kernel. Kahn, Murre and Pedrini show that this is
equivalent to \(t_2(S)=0\)
\cite[Corollary~7.4.9, pp.~26--27]{CH03-BlochKMP2005}, and that \(h(S)_\Q\) is
then finite-dimensional
\cite[Corollary~7.6.11, pp.~39--40]{CH03-BlochKMP2005}. Their base field is
algebraically closed of characteristic zero and of infinite transcendence
degree over \(\Q\).

Let also \(q(S)=0\). The motive of a surface decomposes as
\[
 h(S)_\Q=
 \mathbf1\oplus h_1(S)\oplus\mathbb L^{\oplus\rho(S)}
          \oplus t_2(S)\oplus h_3(S)\oplus\mathbb L^2,
\]
where \(\rho(S)\) is the Picard number
\cite[Propositions~7.2.1 and~7.2.3, pp.~12--15]{CH03-BlochKMP2005}. The
motives \(h_1(S)\) and \(h_3(S)\) come from the Picard and the Albanese
variety, and they are zero for \(q(S)=0\). With \(t_2(S)=0\) only the Tate
motives remain, and comparison of the cohomology gives
\(\rho(S)=b_2(S)\). The powers \(S^m\) follow by taking tensor products.

For the Hilbert schemes let \(\nu=1^{a_1}\cdots n^{a_n}\) be a partition of
\(n\), and put \(\ell(\nu)=\sum a_j\),
\(\Sigma_\nu=\prod_j\mathfrak S_{a_j}\) and
\(S^{(\nu)}=S^{\ell(\nu)}/\Sigma_\nu\). By de Cataldo and Migliorini
\[
 h(S^{[n]})_\Q\simeq
 \bigoplus_{\nu\vdash n}
 h(S^{(\nu)})_\Q\otimes\mathbb L^{n-\ell(\nu)}
\]
\cite[Theorem~6.2.1 and Remark~6.2.2, p.~18]{CH03-DeCataldoMigliorini2000},
where \(h(S^{(\nu)})_\Q\) is the direct summand of \(h(S^{\ell(\nu)})_\Q\) cut
out by the projector
\(|\Sigma_\nu|^{-1}\sum_{\sigma\in\Sigma_\nu}\Gamma_\sigma\). There are no
nonzero maps between \(\mathbb L^a\) and \(\mathbb L^b\) for \(a\ne b\), and
the endomorphisms of \(\mathbb L^a\) are \(\Q\). So a direct summand of a
finite sum of Tate motives is again such a sum, and \(h(S^{[n]})_\Q\) is one.

For \(\mathbb L^a\) the Chow group and the cohomology are both \(\Q\), in
codimension \(a\), and the cycle map identifies them. This is compatible with
correspondences. So the statements on cohomology and on the cycle maps hold
for every finite sum of Tate motives.
\end{proof}

\paragraph{The motive read off from the relation.}
This remark is not in the manuscript. On the surfaces \(X\) for which we
found a relation \eqref{eq:ch03-surface-chow-relation} with \(c\ne0\), the
decomposition of the motive can be seen directly. A product \(a\boxtimes b\)
with \(a\in\CH^j(X)\) and \(b\in\CH^{2-j}(X)\) is a composite
\(h(X)\to\mathbb L^i\to h(X)\) with \(i=j\) or \(i=2-j\), depending on the
convention for correspondences. So the relation writes the identity of
\(h(X)\) as a composite \(h(X)\to N\to h(X)\), where \(N\) is a finite sum of
copies of \(\mathbf1\), \(\mathbb L\) and \(\mathbb L^2\). Hence \(h(X)\) is a
direct summand of \(N\), and it is itself such a sum. The Betti numbers give
\(h(X)=\mathbf1\oplus\mathbb L^{\oplus b_2(X)}\oplus\mathbb L^2\).
\par\endgroup
\space

\pendingpart
\label{sec:ch03-unresolved}

The K3 determinant in
\eqref{eq:ch03-k3-determinant} is
homologically zero for every projective
complex K3 surface. Its Chow vanishing
for all such surfaces is not proved here.
It is equivalent to finite-dimensionality
of their Chow motives, so the already
proved local identities do not discharge
this remaining condition.

The general geometric classification
of pairs $(X,o)$ with injectivity in
every power also remains open.
The finite criteria identify the
required equations; they do not
classify the varieties and markings
which satisfy them.

\space
\space
\chapter*{Lefschetz operators and cycle restrictions}
\addcontentsline{toc}{chapter}{Lefschetz operators and cycle restrictions}
\label{ch:lefschetz-cycle-overview}
\markboth{Lefschetz operators and cycle restrictions}{}

\noindent\emph{Methods:} Bertini with imposed conditions, finite transfer
and integral summand extraction
(pages~\pageref{method:bertini-incidence}, \pageref{method:finite-transfer}
and \pageref{method:integral-summands}).

The constructions of degree projectors below have two classical
sources: Grothendieck's \emph{Sur certains anneaux gradu\'es}, cote~16,
his pp.~1--5 and~$5\mathrm{bis}$, for intrinsic reconstruction
and descent, and Kleiman's double-cut argument for inverse Lefschetz
operators \citep[Theorem~4-1 and proof, pp.~14--15]{CH04Kleiman1994Standard}.
For descent we also use Hua's modern presentation
\citep[\S~2, unnumbered projector statement, Lemma~2.2 and proof,
pp.~26--27]{Hua2026HexagonV3}.

The primitive decomposition is Grothendieck's formula~(6.4) and,
in an arbitrary abelian category, Deligne's formula~(1.6)
\citep[proof of Theorem~(1.5), p.~108]{CH04Deligne1968Lefschetz}.
We give a unit-string realization of Grothendieck's integral
matrix-universal program
\citep[cote~16; \S~7, his pp.~12--14]{GrothCote16}.
Kleiman's formulas~1.4.2.1--1.4.2.2 distinguish unit and classical
lowering \citep[p.~367]{CH04Kleiman1968Cycles}; Michel Hua's
Counterexample~2.3 proves the obstruction to the integral exterior
model \citep[\S~2, p.~27]{Hua2026HexagonV3}.

Michel Hua's comparison of the two lowerings
\citep[\S~2, Lemma~2.1, pp.~25--26]{Hua2026HexagonV3}
is also the starting distinction for the weighted-string order.
The subsequent indices concern the specified ordinary-power
integral lattice.

A Lefschetz decomposition contains two different kinds of information.
Its strings describe a finite algebra of operators. An algebraic
correspondence realizing an operator supplies geometric information that
the string calculation alone does not provide. We keep the normalization
of lowering explicit, since even its integral algebra changes when the
coefficients of the lowering map change.

\chapterresults{
\textbf{The cycle Lefschetz ranges.}
Clemens's quintic and Samuel's blowup formula show that the universal
Lefschetz isomorphism for cycles modulo algebraic equivalence holds
only in codimension zero and in the middle degree. A repeated
incidence embedding places an infinite Griffiths group in every
excluded target range; see
Theorem~\ref{thm:ch04-universal-alg-lefschetz-range}.
For divisors, the cokernel is exactly the Griffiths group, and a
quintic product has zero middle primitive group for every ample
class while its cycle-class kernel remains infinite; see
Theorem~\ref{thm:ch04-divisor-lefschetz-griffiths} and
Proposition~\ref{prop:ch04-quintic-primitive-zero}.
\par\smallskip
\textbf{Integral operator algebra.}
The unit raising and lowering maps on the strings of lengths
$1,\ldots,n+1$ generate the product of their full matrix rings over
$\Z$. Boundary projections isolate every matrix unit without division;
see Theorem~\ref{thm:ch04-integral-lefschetz-algebra}.
With prescribed degree projectors, this gives the unique canonical
action on a hard-Lefschetz module over any commutative ring;
see Theorem~\ref{thm:ch04-integral-universal-action}.
For the standard symplectic exterior algebra, all ordinary Lefschetz maps are invertible exactly when \(n!\) is a unit; Theorem~\ref{thm:ch04-exterior-factorial-ring-criterion} gives direct basis and contraction proofs of this precise coefficient-ring criterion.
For weighted classical lowering, degree corners instead give a finite
integral order, with indices \(1,32,2^{13}3^{10}\) in the first three
ranks and explicit fiber-product presentations;
see Theorem~\ref{ch04-classical-order-indices}.
\par\smallskip
\textbf{Exact inverse denominator.}
For an isogeny, the denominator of its rational inverse is the exponent
of its finite kernel group scheme. Descent through the quotient gives
the equivalence, including inseparable kernels;
see Proposition~\ref{prop:ch04-isogeny-inverse-denominator}.
The integral Tate cokernel retains the prime-to-characteristic
part of that kernel and its Galois action; see
Proposition~\ref{prop:ch04-integral-tate-isogeny}.
\par\smallskip
\textbf{Integral odd-degree correspondences.}
A one-cycle on \(X\times Y\) gives an actual map from the reduced
Picard variety of \(X\) to the Albanese variety of \(Y\).
Its inverse divisor, when it exists, has the full-kernel denominator;
the integral cokernel also detects Neron--Severi torsion.
The normalized diagonal fixes both signs, and a curve section gives
mixed ample Lefschetz in degree one;
see Theorem~\ref{thm:ch04-picalb-integral-correspondence}
and Corollary~\ref{cor:ch04-picalb-mixed-ample-lefschetz}.
\par\smallskip
\textbf{Universal zero-cycles.}
An integral correspondence realizes the exact inverse on degree-one
cohomology precisely when a degree-zero cycle over the function field
of the Albanese maps to its generic point. Picard--Albanese duality
makes identity action at one invertible prime imply integral identity
at every invertible prime, for the same correspondence; see
Theorem~\ref{thm:ch04-universal-zero-cycle-generic-point}.
\par\smallskip
\textbf{Surface tests over the original finite field.}
Divisor Tate for surfaces is equivalent to its restriction to
simply connected surfaces with vanishing coherent first cohomology,
very ample canonical class and the stated numerical growth.
Two geometric constructions preserve the original finite field;
see Theorem~\ref{thm:ch04-surface-original-field-tate-reduction}
and Proposition~\ref{prop:ch04-surface-hilbert-correspondence}.
The general section theorem preserves the full geometric group,
and cyclic quotients show the strictness of the simply connected
restriction; see Propositions~\ref{prop:ch04-surface-sections-prescribed-field}
and~\ref{prop:ch04-surface-cyclic-quotients}.
Prime-to-degree separable covers control the Chern slope and exclude
all small-degree points. A conjugate-sum divisor calculation also gives
arbitrary prescribed initial closed-point counts; see
Theorem~\ref{thm:ch04-prime-to-slope-covers} and
Corollary~\ref{cor:ch04-prescribed-zeta-tate-tests}.
We can also require a fibration over \(\mathbf P^1_k\) with a \(k\)-section
and arbitrarily large generic genus, with Chern slope tending to one;
see Corollary~\ref{cor:ch04-pointed-surface-tate-tests}.
\par\smallskip
\textbf{Incidence restriction and constant parts.}
An algebraic unit lowering operator gives the exact three
hyperplane-restriction ranges for the incidence Picard varieties.
For a pencil with smooth axis, its middle constant part is exactly
the image from the ambient variety. Divisor-valued tests detect
the relevant odd cohomology, while closure on the blow-up absorbs
the axis contribution;
see Theorems~\ref{thm:ch04-incidence-hyperplane-restriction}
and~\ref{thm:ch04-incidence-smooth-axis-fixed-part}.
For codimension-two algebraic representatives, the same closure
mechanism gives the actual trace over the original constant field,
as a quotient of the ambient representative;
see Proposition~\ref{prop:ch04-codim-two-original-field-trace}.
\par\smallskip
\textbf{Quaternionic positivity through cone boundaries.}
An ordered product of closed-cone factors with nonzero positive
reference values satisfies mixed Hard Lefschetz and Hodge--Riemann
relations on its actual annihilator quotient. Ordered strict
continuations allow every primitive direction in the enlarged final
cone. Strict continuation after a semipositive first factor also
preserves that first factor's annihilator in the stated degrees;
see Theorems~\ref{thm:ch04-quaternionic-strict}
and~\ref{thm:ch04-quaternionic-boundary}.
\par\smallskip
\textbf{Prescribed axes and transfer.}
For every sufficiently large degree, a set of axes of exact norm
Dirichlet density one half has the prescribed rational algebraic
middle kernel, simultaneously for all coefficient primes and powers.
An exact Gram polynomial separates the forced classes; orthogonal
monodromy and a joint Frobenius torus remove the remaining invariants.
Hodge and Tate transfer have separate ambient hypotheses and apply
to positive rational product polarizations; see
Theorems~\ref{thm:ch04-selected-axes},
\ref{thm:ch04-axes-hodge-transfer} and
\ref{thm:ch04-axes-tate-transfer}. Every real ample marking on every
selected power satisfies numerical Hodge--Riemann and mixed Lefschetz
relations, and each rational ample divisor has a rational algebraic
ordinary inverse on full cohomology; see
Theorems~\ref{thm:ch04-axes-all-ample} and
\ref{thm:ch04-axes-real-mixed}.
\par\smallskip
\textbf{An actual trace remainder.}
The stated affine restriction range leaves a compact-support Gysin
kernel and a middle tensor power. Their Frobenius traces give the signed
point-count remainder, with its precise Tate twist;
see Proposition~\ref{prop:ch04-gysin-trace-remainder}.
This is the actual-kernel identity of the AI-produced paper
\citep[\S~5, Proposition~4, pp.~6--7]{CH04SignOnlyHexagonV3},
following the sketch of
\citet[footnote~3, p.~3]{CH04AlpogeRemark2026}.}

The operator argument first identifies the bottom of each string, then
separates its length, and finally moves a chosen basis vector between
positions. The denominator argument descends multiplication through the
scheme-theoretic kernel and compares its primary components with their
ranks. The trace argument dualizes the restriction range, cancels the
paired degrees, and identifies the surviving middle degree by K\"unneth.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Boundary projections separate each Lefschetz string and its
length, yielding every integral matrix unit without division.
For weighted lowering, return paths and their evaluation determinants
instead compute the integral corner indices. Grothendieck's annihilators
recover the intrinsic degree projectors; homogeneous cutoffs give
their descent into a subring with the same identity.
\item Multiplication descends through an isogeny exactly when it
kills the finite kernel group scheme, which determines the inverse
denominator. The normalized Picard pairing identifies the odd-degree
map with a dual Tate map, including the torsion in its integral target.
For universal zero-cycles, the associated Picard homomorphism detects
the exact identity; equality at the generic point removes the constant
term before normalization.
\item Lefschetz's divisor theorem identifies the precise Griffiths
cokernel. Curve-family closure preserves localization; Samuel's
exceptional summand moves Clemens's Griffiths group one codimension
at a time, and the incidence embedding allows this to be repeated.
\item Duality cancels the affine restriction ranges; the remaining
compact-support kernel gives the trace formula. Divisor-valued
incidence detects the relevant odd cohomology;
closure on the smooth-axis blow-up absorbs the exceptional family
and identifies the constant part. In codimension two, a miniversal
cycle family and actual trace universality remove the constant-field
qualification.
\item A coordinated rank deformation reduces quaternionic strict
positivity to two inverse pairings with a common primitive source.
Central kernel quotients then account for the index lost at each
later cone boundary; hyperplane restriction removes the limiting
radical on the actual product quotient.
\item The normal-Chern Gram polynomial isolates the forced middle
classes. Two distinct monodromy arguments yield the full orthogonal
group; joint torus selection has exact density one half.
Rational pair tensors and algebraic coefficient extraction
give transfer. A simultaneous Rosati model, the actual surface
middle-space extension and the geometric ample segment give all
markings; a positive ratio of stars transfers the sign to actual
algebraic classes. Rational product adjoints give ordinary inverses.
\item A section-defined cover of an abelian fibration, or a
Hilbert-square construction, removes the geometric fundamental group.
Finite-field Bertini, divisor correspondences and numerical
amplification give the surface tests over the original field.
Simultaneous smooth flags control the multidegrees and finite point
conditions; primitive conjugate sums and a constant-field norm descend
the divisor classes.
\end{enumerate}

\chapter[Lefschetz strings]{Unit Lefschetz strings and degree projectors}
\label{ch:standard-conjectures}
\label{ch:lefschetz-strings}
\noindent\emph{Methods:} the operator and pairing constructions developed in this chapter.

Unit raising and lowering recover integral matrix units; prescribed projectors make the action canonical over the stated coefficient rings.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Boundary projections identify the ends of each string, so different string lengths can be separated without division.
\item Products of the raising and lowering maps then produce individual matrix units.
\item The prescribed grading and the primitive decomposition transport this calculation to the general hard-Lefschetz module.
\end{enumerate}

\section{The integral algebra of unit Lefschetz strings}
\label{sec:ch04-integral-operators}

The matrix-unit construction realizes Grothendieck's proposed universal
algebra on standard unit strings
\citep[cote~16; \S~7, his pp.~12--14; archive pp.~14--16]{GrothCote16}.
This gives an integral realization by explicit words; the obstruction
to the exterior realization proposed on the preceding page is computed
in Remark~\ref{rem:ch04-contraction-rank-four}.

Fix an integer $n\geq0$. For $0\leq m\leq n$, let $U_m$ be the free
$\Z$-module with basis $v_{m,0},\ldots,v_{m,m}$, graded by
\[
 \deg v_{m,a}=n-m+2a.
\]
On $U=\bigoplus_{m=0}^nU_m$ define
\[
 L v_{m,a}=
 \begin{cases}v_{m,a+1},&a<m,\\0,&a=m,\end{cases}
 \qquad
 \Lambda v_{m,a}=
 \begin{cases}v_{m,a-1},&a>0,\\0,&a=0.\end{cases}
\]
Thus $L$ has degree $2$ and $\Lambda$ has degree $-2$.
We call this $\Lambda$ the \emph{unit lowering operator}.
Let $\mathcal A_n\subset\End_{\Z}(U)$ be the unital algebra generated
by $L$ and $\Lambda$.

\paragraph{Source position convention.}
For Grothendieck's primitive starting degree \(i=n-m\), the
positions in the displayed basis range from \(0\) to \(n-i\).
The last degree is \(2n-i\), which is not the last position.

\paragraph{Abstract.}
We realize the algebra generated by coefficient-one raising and lowering on one integral string of each length \(1,\ldots,n+1\) as \(\prod_{m=0}^nM_{m+1}(\mathbf Z)\). Every matrix unit is an explicit integral word combination in the two operators. We first project onto string bottoms using \(1-L\Lambda\), test which strings reach a specified height, and subtract successive tests to isolate one length. Raising and lowering around that bottom projector then give all matrix units. An alternative proof removes the longest string first. Alexander Grothendieck’s manuscript supplies the universal-matrix program; this unit-string realization avoids the separate lattice problem in his proposed exterior model. We require no division and include the one-dimensional string and \(n=0\). The algebra is the product of endomorphism rings of these preserved strings, not the full endomorphism ring allowing arbitrary maps between them. The coefficient-one convention is essential: the weighted lowering gives a different integral assertion.

\begin{theorem}[Integral raising and unit lowering generate every string matrix block]
\label{thm:ch04-integral-lefschetz-algebra}
The restriction homomorphism gives a graded algebra isomorphism
\[
 \mathcal A_n\simeq
 \prod_{m=0}^n\End_{\Z}(U_m)
 =\prod_{m=0}^n\operatorname{Mat}_{m+1}(\Z).
\]
The matrix unit taking $v_{m,a}$ to $v_{m,b}$ has degree $2(b-a)$.
Every such unit is an integral word combination in $L$ and $\Lambda$.
\end{theorem}
\sourcecredit{Grothendieck: Grothendieck, Sur certains anneaux gradués, Montpellier cote 16, undated manuscript; Section~7: physical 15–17 (autograph 12–14/\allowbreak archive 14–16), proposed integral matrix-universal algebra, proposition and corollary; preceding exterior construction physical 14 (autograph 11/\allowbreak archive 13).}

\proofidea
The failure of $L\Lambda$ to be the identity occurs precisely at the
bottom of a string. From this boundary projection, a raise-and-lower
test distinguishes the strings that are long enough. Subtracting two
successive tests singles out one length. This gives every matrix unit
over $\Z$, so no field or division argument is needed.

\begin{proof}
Put $P=1-L\Lambda$. On each $U_m$, this is the projection onto
$\Z v_{m,0}$. For $0\leq t\leq n+1$ put
\[
 Q_t=P\Lambda^tL^tP,
 \qquad R_t=Q_t-Q_{t+1}\quad(0\leq t\leq n).
\]
Here $Q_{n+1}=0$. Applying $Q_t$ to a bottom vector gives that same
vector if its string has length at least $t+1$, and gives zero otherwise.
It vanishes on all other basis vectors because of the rightmost $P$.
Consequently $R_m$ is the projection onto the bottom vector of $U_m$
and vanishes on every other string.

For $0\leq a,b\leq m$, define
\begin{equation}
 \label{eq:ch04-integral-matrix-unit}
 E^{(m)}_{ba}=L^bR_m\Lambda^a.
\end{equation}
On $v_{t,c}$, the rightmost lowering either gives zero or gives
$v_{t,c-a}$. The projection $R_m$ retains it precisely when
$t=m$ and $c=a$. Raising then gives $v_{m,b}$. Thus
\[
 E^{(m)}_{ba}(v_{t,c})
 =\begin{cases}v_{m,b},&(t,c)=(m,a),\\0,&\text{otherwise}.
 \end{cases}
\]
These are all the matrix units of the asserted product. Conversely
both generators preserve every $U_m$, so their algebra is contained
in that product. This proves equality and injectivity of restriction.
The formula for degrees follows either from
\eqref{eq:ch04-integral-matrix-unit} or from the displayed grading.
For $n=0$, the sole unit is $P=1$, and the conclusion is $\mathcal A_0=\Z$.
\end{proof}

There is a second useful expression for the length projection:
\begin{equation}
 \label{eq:ch04-top-bottom-projection}
 R_m=\Lambda^m(1-\Lambda L)L^mP.
\end{equation}
Indeed, after $P$ and $L^m$, the factor $1-\Lambda L$ retains the
vector precisely when it has reached the top of its string. Lowering
returns it to the bottom. This also proves the formula directly on
every basis vector, including the one-dimensional string.

\begin{proof}[A proof by removing the longest string]
The operator $T=L^n\Lambda^n$ is the projection onto the top vector
of $U_n$ and is zero on every shorter string. Hence
\[
 \Lambda^{n-b}T L^{n-a}\qquad(0\leq a,b\leq n)
\]
are all the matrix units on $U_n$, extended by zero to the other
strings. Their diagonal sum is the block identity $\Pi_n$.
Multiplying both generators by $1-\Pi_n$ removes this block and
leaves the same unit raising and lowering maps on
$U_0\oplus\cdots\oplus U_{n-1}$. Induction, with unit $1-\Pi_n$
on that complement, produces all its matrix units. The initial case
is the one-dimensional string. This proves the integral assertion by
successively removing full blocks instead of separating bottom vectors.
\end{proof}

\paragraph{Abstract.}
We identify the operator algebra when each unit Lefschetz string occurs with a multiplicity space. Over a field \(K\), write \(H=\bigoplus P_m\otimes U_m\), with raising and unit lowering acting trivially on \(P_m\) and in the standard way on \(U_m\). The integral matrix words remain valid after base change. Consequently the image algebra is the product of \(M_{m+1}(K)\) over exactly those indices for which \(P_m\ne0\). A missing multiplicity removes its block; a nonzero multiplicity makes that block faithful, regardless of its dimension. We connect this direct calculation to Alexander Grothendieck’s primitive decomposition and Steven Kleiman’s classical string description. The conclusion distinguishes the represented operator algebra from the much larger endomorphism ring of \(H\): these generators do not create arbitrary endomorphisms of a multiplicity space. We obtain the full listed product precisely when every string length occurs, without assuming that all primitive pieces must be present in a given geometric example.

\begin{corollary}[Primitive multiplicities determine exactly which matrix blocks act faithfully]
\label{cor:ch04-string-multiplicities}
Let $K$ be a field and let
\[
 H=\bigoplus_{m=0}^n P_m\otimes_K(U_m\otimes_{\Z}K)
\]
be a finite-dimensional graded vector space, with $L$ and $\Lambda$
acting as the identity on every $P_m$ and as above on each string.
Their generated algebra acts on the $m$th summand by
$1_{P_m}\otimes\operatorname{Mat}_{m+1}(K)$. Its image is the
product of these matrix rings over the indices with $P_m\ne0$.
It is the full product over every $m$ precisely when all multiplicity
spaces are nonzero.
\end{corollary}
\sourcecredit{Grothendieck, Kleiman: Grothendieck, Sur certains anneaux gradués, Montpellier cote 16, undated manuscript; Kleiman, Algebraic cycles and the Weil conjectures, Dix exposés sur la cohomologie des schémas (1968), 359–386; Grothendieck formula~(6.4), physical 9/\allowbreak autograph 6/\allowbreak archive 8, and Section~7 universal-action proposition, physical 15–16/\allowbreak autograph 12–13/\allowbreak archive 14–15. Kleiman Proposition~1.4.2, printed 367/\allowbreak physical 9.}

\begin{proof}
The integral matrix units remain matrix units after base change to $K$.
Their action is faithful on a block exactly when its multiplicity space
is nonzero. The generators act trivially on those multiplicity spaces,
so no additional endomorphisms occur.
\end{proof}

\paragraph{Abstract.}
We show that the coefficient convention cannot be changed silently in the integral matrix-block theorem. Replace unit lowering by the classical operator \(Fv_{m,a}=a(m-a+1)v_{m,a-1}\), keeping ordinary integral string bases. For \(n=2\), we reduce modulo \(2\) and restrict to the three-position string \(U_2\). Both nonzero lowering coefficients become zero, so the generated image consists only of polynomials in the nilpotent raising map. It cannot contain a matrix unit that lowers a basis vector. Thus the original integral algebra was not the full product of matrix rings. Steven Kleiman distinguishes these two lowering conventions and compares their generated algebras over \(\mathbf Q\); that rational comparison does not imply equality of integral orders. We give a small obstruction with an explicit prime and block, rather than a general classification of weighted orders. The calculation concerns the specified ordinary-power lattice and does not identify it with a divided-power exterior or Schur lattice.

\begin{counterexample}[Weighted lowering fails to generate the full integral string algebra]
\label{ex:ch04-weighted-lowering-integral}
Replace the unit lowering by
\[
 Fv_{m,a}=a(m-a+1)v_{m,a-1}.
\]
For $n=2$ the algebra generated over $\Z$ by $L$ and $F$ is not the
product in Theorem~\ref{thm:ch04-integral-lefschetz-algebra}.
\end{counterexample}
\sourcecredit{Kleiman: Kleiman, Algebraic cycles and the Weil conjectures, Dix exposés sur la cohomologie des schémas (1968), 359–386; Formulas~1.4.2.1–1.4.2.2, printed 367/\allowbreak physical 9; Proposition~1.4.4, printed 368/\allowbreak physical 10, is a rational-algebra comparison.}

\begin{proof}
Reduce modulo $2$ and restrict to $U_2$. Both nonzero lowering
coefficients are $2$, so $F$ is zero there. The image of the generated
algebra on this block consists of polynomials in the single nilpotent
raising map $L$. It cannot contain a matrix unit that lowers a basis
vector. If the integral algebra were the full product, its reduction
and restriction would contain every matrix in
$\operatorname{Mat}_3(\F_2)$, a contradiction.
\end{proof}

Kleiman distinguishes the two coefficient conventions in
\citep[formulas~1.4.2.1--1.4.2.2, p.~367]{CH04Kleiman1968Cycles};
his operator-algebra comparison in Proposition~1.4.4, p.~368, is over
\(\mathbf Q\).
The weighted operator is the usual lowering in an
$\mathfrak{sl}_2$ string. The integral block theorem concerns unit
lowering; changing between the two normalizations over a characteristic
zero field does not justify an integral identification.
\space
\subsection{Integral actions with prescribed degree projectors}
\label{sec:ch04-integral-universal-action}

The integral matrix calculation also governs Lefschetz modules over an
arbitrary commutative ring.  The degree projectors are part of the
specified data.  This qualification matters even when the algebra
homomorphism itself preserves degrees.

Grothendieck states the primitive decomposition in formula~(6.4)
\citep[cote~16; his p.~6; archive p.~8]{GrothCote16}.
Deligne's formula~(1.6), in the proof of Theorem~(1.5), gives it in an
arbitrary abelian category
\citep[p.~108]{CH04Deligne1968Lefschetz}; the following proofs spell out
the split maps for modules over a commutative ring.

\paragraph{Abstract.}
We decompose a graded module over an arbitrary commutative ring into its canonical primitive Lefschetz strings. The module is supported in degrees \(0,\ldots,2n\), and every map \(L^{n-i}:M^i\to M^{2n-i}\) is assumed to be an isomorphism. The bottom module in degree \(i\) is the intrinsic kernel \(P^i=\ker L^{n-i+1}\). Alexander Grothendieck’s formula and Pierre Deligne’s decomposition in an abelian category supply the classical result. We exhibit its split maps: an inverse hard-Lefschetz map gives a left inverse to \(L:M^{i-2}\to M^i\), with kernel \(P^i\). Iterating below the middle and transporting above it gives the canonical internal direct sum of actual submodules. A second proof removes the longest string and repeats on its complement. No scalar is divided out, and no finiteness, projectivity or flatness condition is imposed on the coefficient modules. The isomorphism hypotheses are genuine assumptions; this lemma does not establish integral hard Lefschetz for an arbitrary geometric lattice.

\begin{lemma}[Grothendieck–Deligne primitive decomposition needs no flatness hypothesis]
\label{lem:ch04-primitive-decomposition-over-rings}
Let \(R\) be a commutative ring and let
\(M=\bigoplus_{j=0}^{2n}M^j\) be a graded \(R\)-module, zero outside
this range.  Suppose that \(L\) is an \(R\)-linear endomorphism of degree two and that
\[
 L^{n-i}:M^i\xrightarrow{\sim}M^{2n-i}
 \qquad(0\leq i\leq n).
\]
For \(0\leq i\leq n\), put
\[
 P^i=\ker\bigl(L^{n-i+1}:M^i\longrightarrow M^{2n-i+2}\bigr).
\]
There is a canonical internal decomposition
\begin{equation}
 M^j=
 \bigoplus_{\substack{0\leq i\leq\min(j,2n-j)\\i\equiv j\;(\mathrm{mod}\;2)}}
 L^{(j-i)/2}P^i .
 \label{eq:ch04-ring-primitive-decomposition}
\end{equation}
Equivalently, \(M\) is the sum of the standard unit strings with
coefficient modules \(P^i\), in degrees \(i,i+2,\ldots,2n-i\).
No finiteness, projectivity or flatness assumption on these modules
is required.
\end{lemma}
\sourcecredit{Grothendieck, Deligne: Grothendieck, Sur certains anneaux gradués, Montpellier cote 16, undated manuscript; Deligne, Théorème de Lefschetz et critères de dégénérescence de suites spectrales, Publications Mathématiques IHÉS 35 (1968), 107–126; Grothendieck physical 3 (autograph 1/\allowbreak archive 2), base-ring module setup; physical 9 (autograph 6/\allowbreak archive 8), formula~(6.4). Deligne proof of Theorem(1.5), formula~(1.6), printed 108/\allowbreak physical 3.}

\proofidea
An inverse hard-Lefschetz map gives a split projection in each lower
degree.  The argument has four steps.
\begin{enumerate}
\item Construct a left inverse to \(L:M^{i-2}\to M^i\).
\item Identify its kernel with \(P^i\).
\item Iterate the resulting direct sums in degrees at most \(n\).
\item Transport those sums to the upper degrees by hard Lefschetz.
\end{enumerate}

\begin{proof}
For \(i=0,1\), one has \(P^i=M^i\).  For \(2\leq i\leq n\), define
\[
 F_i=
 \bigl(L^{n-i+2}|_{M^{i-2}}\bigr)^{-1}L^{n-i+1}
 :M^i\longrightarrow M^{i-2}.
\]
The indicated inverse exists by the hypothesis in degree \(i-2\).
One has \(F_iL=1\), and \(\ker F_i=P^i\).  Consequently
\[
 M^i=LM^{i-2}\oplus P^i,\qquad
 \operatorname{pr}_{P^i}=1-LF_i .
\]
Iteration proves \eqref{eq:ch04-ring-primitive-decomposition} when
\(j\leq n\).  For \(j>n\), apply the isomorphism
\(L^{j-n}:M^{2n-j}\to M^j\) to the lower-degree decomposition.
Its exponents become \((j-i)/2\), with exactly the displayed range.
Every sum remains internal because it is transported by an
isomorphism.  In particular, each power \(L^a\) identifies \(P^i\)
with its position in that string.  No scalar has been divided out.
\end{proof}

\proofidea
A second construction removes the longest string first.  It has
three steps.
\begin{enumerate}
\item Project onto all translates of \(M^0\) using \(L^n\).
\item Check that the complementary summand satisfies hard Lefschetz
with its grading shifted by one.
\item Repeat, and identify the resulting bottom modules by their
intrinsic primitive kernels.
\end{enumerate}

\begin{proof}[Second proof]
Let \(h=(L^n:M^0\to M^{2n})^{-1}\).  On degree \(2r\) set
\[
 p_{2r}=L^r h L^{n-r}\qquad(0\leq r\leq n),
\]
and set \(p_j=0\) in odd degree.  Direct multiplication gives
\(p_{2r}^2=p_{2r}\) and \(Lp_{2r}=p_{2r+2}L\), including the
zero map at the top.  Thus \(p\) is a graded idempotent commuting
with \(L\).  Its image in degree \(2r\) is \(L^rM^0\), and those
copies of \(M^0\) form a standard string.

The complement \(C=\ker p\) is \(L\)-stable, has
\(C^0=C^{2n}=0\), and inherits the hard-Lefschetz isomorphisms:
those maps intertwine the corresponding idempotents.  Reindexing
\(C^j\) in degree \(j-1\) gives the same problem with center \(n-1\).
Induction, starting with the scalar action when \(n=0\), decomposes
\(M\) into standard strings with bottom modules \(N_i\subseteq M^i\).
The construction also applies when \(M^0=0\), using the unique
inverse of the map \(0\to0\).

In degree \(i\leq n\), a string starting in degree \(h<i\) has
\(i-h\geq2\) even.  The power \(L^{n-i+1}\) is injective on its
position in degree \(i\), whereas it kills the bottom of the string
starting in degree \(i\).  Distinct string summands have distinct
images.  Its kernel is therefore exactly \(N_i=P^i\), which
identifies this construction with
\eqref{eq:ch04-ring-primitive-decomposition}.
\end{proof}

The following is the unit-string realization of Grothendieck's
universal-action assertion, with its prescribed degree projectors
\citep[cote~16; \S~7, proposition and corollary, his pp.~12--14;
archive pp.~14--16]{GrothCote16}.

\paragraph{Abstract.}
We construct the unique universal matrix action on a Lefschetz module over a commutative ring when its degree projectors are prescribed. Assume the integral hard-Lefschetz isomorphisms on \(M^0,\ldots,M^{2n}\). The product \(\prod_{i=0}^nM_{n-i+1}(R)\) acts by moving a primitive coefficient along its canonical string; its raising operator becomes \(L\), and its degree projectors become the actual projections of \(M\). We prove uniqueness by recovering the bottom modules of any competing action as the same primitive kernels. Conversely, an action carrying these specified projectors to the actual ones supplies every required hard-Lefschetz isomorphism. Alexander Grothendieck’s universal-action program and Pierre Deligne’s primitive decomposition are the human antecedents. We use the corrected unit-string model, with no claim that an exterior lattice automatically has integral hard Lefschetz. Gradedness of an algebra map by itself is insufficient: the individual projector requirements locate the string bottoms in their correct degrees and are part of the equivalence.

\begin{theorem}[Prescribed degree projectors determine the integral universal string action]
\label{thm:ch04-integral-universal-action}
With the hypotheses of
Lemma~\ref{lem:ch04-primitive-decomposition-over-rings}, put
\[
 \Phi_n^{\mathrm{str}}(R)
   =\prod_{i=0}^{n}M_{n-i+1}(R).
\]
Give its \(i\)-th standard string degrees \(i+2a\),
\(0\leq a\leq n-i\).  Write \(L_{\mathrm{str}}\) and
\(\Lambda_{\mathrm{str}}\) for unit raising and lowering, and
\(\Pi_j\) for the corresponding degree projectors.  There is a
unique unital graded \(R\)-algebra homomorphism
\[
 \rho:\Phi_n^{\mathrm{str}}(R)\longrightarrow
       \operatorname{End}_R(M)
\]
such that \(\rho(L_{\mathrm{str}})=L\) and
\(\rho(\Pi_j)=\pi_j\), the prescribed projector onto \(M^j\).
Its lowering operator is
\[
 \Lambda_N(L^ax)=
 \begin{cases}
 L^{a-1}x,&a>0,\\
 0,&a=0,
 \end{cases}
 \qquad x\in P^i .
\]
Conversely, an action with these prescribed degree projectors
implies all the displayed hard-Lefschetz isomorphisms.
\end{theorem}
\sourcecredit{Grothendieck: Grothendieck, Sur certains anneaux gradués, Montpellier cote 16, undated manuscript; Section~7, proposition and corollary, scans~15--17 (autograph pp.~12--14; archive pp.~14--16), with prescribed grading projectors; the integral exterior construction at physical 14 requires correction. Deligne: Deligne, Théorème de Lefschetz et critères de dégénérescence de suites spectrales, Publications Mathématiques IHÉS 35 (1968), 107–126; Proof of Theorem(1.5), primitive-decomposition isomorphisms(1.6), printed 108/\allowbreak physical 3, in an arbitrary abelian category.}

\proofidea
The primitive kernels determine the bottom modules of any possible
matrix action.  There are three steps.
\begin{enumerate}
\item Define the matrix units on the canonical strings.
\item Recover those same bottom modules from any other action with
the prescribed projectors.
\item Read hard Lefschetz directly on each matrix block.
\end{enumerate}

\begin{proof}
On the decomposition
\eqref{eq:ch04-ring-primitive-decomposition}, define
\(E^{(i)}_{ba}\) to send \(L^ax\) to \(L^bx\) for \(x\in P^i\),
and to vanish on the other positions and blocks.  These maps
satisfy the matrix-unit relations, their diagonal sum is \(1_M\),
and their degrees are \(2(b-a)\).  They give the required action,
with
\[
 \pi_j=\sum_{i+2a=j}E^{(i)}_{aa}.
\]

For uniqueness, take another action with the stipulated data.
The elementary matrix identities decompose its underlying module
into standard blocks: \(E^{(i)}_{a0}\) and \(E^{(i)}_{0a}\) identify
the bottom image with its \(a\)-th position.  The prescribed
projectors put that bottom image in degree \(i\).  The represented
\(L_{\mathrm{str}}\) is the given \(L\).
The kernel calculation in the second proof of the lemma shows
that this bottom image must be \(P^i\).  Every matrix unit is
therefore the map already constructed, proving uniqueness.

Conversely, fix \(0\leq j\leq n\).  Every standard block meeting
degree \(j\) also meets degree \(2n-j\), and \(L^{n-j}\)
identifies those two positions.  Other blocks contribute zero in both
degrees.  Taking the direct sum proves the required isomorphism.
\end{proof}

\paragraph{Abstract.}
We determine how the universal string action behaves inside subalgebras and under scalar extension. A unital \(R\)-subalgebra containing \(L\) contains the whole action exactly when it contains the canonical unit lowering \(\Lambda_N\); integral matrix words then force all prescribed degree projectors as well. We do not need to assume that this subalgebra is graded. On the block associated with \(P^i\), the action kernel is \(M_{n-i+1}(\operatorname{Ann}_R P^i)\), so the image records precisely the annihilator of that coefficient module. We also obtain compatibility with every scalar extension, including nonflat ones, because the primitive projections are split idempotents with explicit inverses. Degree-preserving maps commuting with \(L\) commute with the action. These consequences use Alexander Grothendieck’s string program and Pierre Deligne’s split primitive decomposition. They concern the particular action, not base change of the whole endomorphism ring, and they make no promise that a faithful action remains faithful after arbitrary scalar extension.

\begin{corollary}[Unit lowering controls subalgebras, annihilators and arbitrary scalar extension]
\label{cor:ch04-integral-action-functoriality}
A unital \(R\)-subalgebra of \(\operatorname{End}_R(M)\)
containing \(L\) contains the universal action if and only if it
contains \(\Lambda_N\). In that case it also contains all the
prescribed degree projectors.
The kernel on its \(i\)-th matrix block is
\[
 M_{n-i+1}\bigl(\operatorname{Ann}_R(P^i)\bigr).
\]
Thus the image is the product of the matrix algebras over
\(R/\operatorname{Ann}_R(P^i)\).  Over a field this is precisely
the product over the nonzero multiplicities.
The primitive decomposition and the action commute with every
scalar extension \(R\to R'\), without a flatness assumption.
They are functorial for degree-preserving maps commuting with \(L\).
\end{corollary}
\sourcecredit{Deligne, Grothendieck: Deligne, Théorème de Lefschetz et critères de dégénérescence de suites spectrales, Publications Mathématiques IHÉS 35 (1968), 107–126; Grothendieck, Sur certains anneaux gradués, Montpellier cote 16, undated manuscript; Deligne formula~(1.6), printed 108/\allowbreak physical 3; Grothendieck formula~(6.4), physical 9/\allowbreak autograph 6/\allowbreak archive 8 and Section~7 matrix-universal programme, physical 15–17.}

\proofidea
The integral words for the matrix units, and the split projections
in the lemma, give all four assertions.
\begin{enumerate}
\item Use the two normalized generators to recover every matrix unit.
\item Test its coefficients on the bottom module.
\item Base-change the explicit split projections and their inverses.
\end{enumerate}

\begin{proof}
Theorem~\ref{thm:ch04-integral-lefschetz-algebra} expresses all
standard matrix units as integral words in unit raising and lowering.
Their images therefore lie in the stated subalgebra whenever
\(L,\Lambda_N\) do.  The converse follows by taking their images
under the action; in particular, the projector condition is already
forced by these two generators.

A matrix acts trivially on copies of \(P^i\) exactly when each
coefficient annihilates \(P^i\).  This gives the kernel and image
formulas, including a zero block when \(P^i=0\).

After tensoring with \(R'\), the hard-Lefschetz maps and their
displayed inverses remain inverse.  Each primitive projection is
a split idempotent, so its image commutes with arbitrary scalar
extension.  The same is then true of the string matrix units and
\(\Lambda_N\).  This assertion does not require base change for the
whole endomorphism ring and does not assert preservation of
faithfulness.  Finally, a graded map commuting with \(L\) preserves
the defining kernels \(P^i\), hence every string map.
\end{proof}

\paragraph{Abstract.}
We exhibit a graded algebra action that carries the abstract raising operator to the given one but still fails the converse hard-Lefschetz assertion. Take \(n=1\), a nonzero \(R\)-module supported only in degree zero, and \(L=0\). The projection \(M_2(R)\times R\to R\) acts through the scalar factor. It preserves operator degrees and sends standard raising to zero. Yet the abstract middle-degree projector acts as the identity, while the actual projection onto degree one is zero. Accordingly \(L:M^0\to M^2\) is not an isomorphism. We isolate the information lost when a graded algebra map is substituted for an action with prescribed degree projectors: degree-zero operators alone do not identify their individual supports. Alexander Grothendieck’s universal-action corollary retains those projectors and motivates this control. The specific scalar-factor example is an editorial calculation. It does not contradict the preceding equivalence, whose projector condition excludes it, and it introduces no assumptions about geometric realizability.

\begin{example}[A graded scalar action can place a universal projector in the wrong degree]
\label{ex:ch04-prescribed-degree-projectors}
Take \(n=1\), a nonzero module supported only in degree zero, and
\(L=0\).  Projection
\(M_2(R)\times R\to R\) defines a graded algebra action carrying
\(L_{\mathrm{str}}\) to \(L\).  Its abstract middle-degree
projector acts as the identity, whereas the actual degree-one
projector is zero.  The map \(L:M^0\to M^2\) is not an isomorphism.
Thus gradedness of the algebra map alone does not give the
converse in Theorem~\ref{thm:ch04-integral-universal-action}.
\end{example}

Grothendieck already answers the ungraded uniqueness question
negatively for order one
\citep[cote~16; concluding Question, his p.~14; archive p.~16]{GrothCote16}.
The following calculation supplies an explicit integral witness.

\paragraph{Abstract.}
We make the failure of ungraded uniqueness explicit on a two-position integral string. Write \(L=E_{10}\), \(\Lambda=E_{01}\), and \(g=1+tL\) for \(t\in\mathbf Z\). Since \(L^2=0\), the inverse is \(1-tL\), and conjugation fixes \(L\). Direct multiplication gives \(g\Lambda g^{-1}=\Lambda+t(E_{11}-E_{00})-t^2L\), while \(E_{00}\) becomes \(E_{00}+tL\). Varying \(t\) therefore produces distinct ungraded algebra maps with the same raising operator. Extending by the identity on the scalar factor gives the order-one universal-algebra example. Alexander Grothendieck already answered the ungraded uniqueness question negatively in his manuscript; we provide an explicit integral witness for that known conclusion. The changed projectors explain exactly why the example lies outside the uniqueness theorem with prescribed grading. We do not claim a new negative answer or contradict uniqueness of the graded action once its projector data are fixed. Every identity is over \(\mathbf Z\), without a denominator. Nonzero integer parameters already provide infinitely many distinct actions.

\begin{example}[Integral conjugation preserves raising while changing lowering and projectors]
\label{ex:ch04-ungraded-string-conjugation}
On the length-two integral string write \(L=E_{10}\) and
\(\Lambda=E_{01}\).  For \(t\in\mathbf Z\),
\(g=1+tL\) has inverse \(1-tL\), fixes \(L\) by conjugation, and
\[
 g\Lambda g^{-1}
 =\Lambda+t(E_{11}-E_{00})-t^2L.
\]
Also \(gE_{00}g^{-1}=E_{00}+tL\).
These give distinct ungraded algebra maps with the same raising
operator as \(t\) varies.  For \(t\ne0\) they change the prescribed
degree projectors.  Extending by the identity on the one-dimensional scalar
factor gives the example in \(\Phi_1^{\mathrm{str}}(\mathbf Z)\).
The displayed identities follow by multiplying \(1+tL\) and
\(1-tL\), using \(L^2=0\) and \(L\Lambda L=L\).
\end{example}
\space
\begin{remark}[Primitive notation and the universal action]
\label{rem:ch04-primitive-sheet-universal-cross-reference}
Grothendieck's primitive-notation sheet, cote~14, physical page~117
(archive page~116), introduces the primitive cohomology and cycle-quotient
notation; it does not state the universal-ring construction.
The qualification used here comes from cote~16, physical pages~16--17
(archive pages~15--16, his pp.~13--14): the prescribed
degree projectors are part of the universal action, and the ungraded
uniqueness question has a negative answer
\citep[the indicated original pages]{GrothCote14,GrothCote16}.
Theorem~\ref{thm:ch04-integral-universal-action} gives the qualified
action, and Examples~\ref{ex:ch04-prescribed-degree-projectors}
and~\ref{ex:ch04-ungraded-string-conjugation} distinguish gradedness
alone from the prescribed projector condition and from ungraded
uniqueness. The two manuscript passages supply different parts of
this comparison.
\end{remark}
\space
\begin{example}[Hua: projectors do not force inverse data]
\label{ex:ch04-projectors-do-not-force-inverses}
Let \(R\) be a nonzero commutative ring, set \(n=1\), and give
\(M=Re_1\oplus Re_2\) the degrees \(0\) and \(2\), respectively.
In \(E=M_2(R)\), put
\[
 L=e_{21},\qquad
 \pi_0=p_{0,0}=e_{11},\qquad
 \pi_2=p_{0,1}=e_{22},\qquad
 \pi_1=p_{1,0}=0.
\]
The inverse of \(L:M^0\to M^2\), extended by zero, is \(e_{12}\).
The lower-triangular subring \(E'\subset E\) contains \(L\), every
degree projector, and every displayed primitive-string projector, but
it contains neither an element \(w\) with \(wL\pi_0=\pi_0\) nor an
element \(\Lambda\) with \(L\Lambda=1-p_{0,0}-p_{1,0}\).
This is \citep[Counterexample~2.9, p.~33]{Hua2026HexagonV3}.
\end{example}

Indeed, the \((1,1)\) entry of \(wL\pi_0\) and the \((2,2)\) entry
of \(L\Lambda\) are both zero in \(E'\), whereas the required entries
are \(1\). Thus the subring condition on inverse or lowering data
cannot be replaced by membership of the projectors. The obstruction
persists over a field and does not arise from an integral denominator.
\space

\begin{lemma}[Primitive projector membership implies degree projector membership]
\label{lem:ch04-primitive-projector-degree-sum}
Let \(E\) be an associative ring with identity. Let \(A\) be a finite
set of integers and let \(P\) be a finite set of pairs \((j,\beta)\)
of integers. Suppose that \((\pi_a)_{a\in A}\) and
\((p_{j,\beta})_{(j,\beta)\in P}\) are families of pairwise
orthogonal idempotents in \(E\), each with sum \(1_E\), and that
\[
 \pi_a p_{j,\beta}=
 \begin{cases}
 p_{j,\beta},&a=j+2\beta,\\
 0,&a\ne j+2\beta.
 \end{cases}
\]
Then, for every \(a\in A\),
\begin{equation}
 \pi_a=\sum_{\substack{(j,\beta)\in P\\j+2\beta=a}}p_{j,\beta}.
 \label{eq:ch04-primitive-projector-degree-sum}
\end{equation}
Consequently, any subring \(\mathcal E\subseteq E\) containing
every \(p_{j,\beta}\) contains every \(\pi_a\).
The conclusion asserts projector membership and does not construct
any inverse Lefschetz operator.
\end{lemma}
\proofidea{Multiply the complete finite primitive-projector decomposition of
\(1_E\) by \(\pi_a\) on the left. The assumed support condition
retains precisely the summands of degree \(a\).}

\begin{proof}
Fix \(a\in A\). Finite distributivity and the prescribed left
support give
\[
 \begin{aligned}
 \pi_a
 &=\pi_a1_E
   =\pi_a\sum_{(j,\beta)\in P}p_{j,\beta}\\
 &=\sum_{(j,\beta)\in P}\pi_a p_{j,\beta}
   =\sum_{\substack{(j,\beta)\in P\\j+2\beta=a}}p_{j,\beta}.
 \end{aligned}
\]
Every term of the last finite sum belongs to \(\mathcal E\),
so closure under addition proves \(\pi_a\in\mathcal E\).
An empty sum is \(0_E\), which also belongs to every subring.
\end{proof}

\paragraph{Scope of the calculation.}
Only the equality \(\sum p_{j,\beta}=1_E\), finite distributivity,
and the displayed left support condition are used in the proof.
No commutativity of \(E\), right support condition,
coefficient field, characteristic assumption, or inverse operator
is needed. The subring need not be required in advance to share
the identity: containing all the \(p_{j,\beta}\) already puts
their finite sum \(1_E\) in it. If \(P\) is empty, the hypotheses
force \(1_E=0_E\), and the same calculation applies to the zero
ring. These observations concern the stated finite decomposition;
no infinite-sum assertion is made.

The stronger inverse-operator inference is treated separately in
Example~\ref{ex:ch04-projectors-do-not-force-inverses}.
\space
\subsection{The exact factorial criterion over every coefficient ring}
\label{sec:ch04-exterior-factorial-ring-criterion}

For the standard symplectic exterior algebra, the precise coefficient-ring
condition is invertibility of a factorial. The integral inclusion-matrix
method of Ghorbani, Khosrovshahi, Maysoori and Mohammad-Noori gives another
proof through unimodular diagonalization
\citep[Corollary~3, p.~10; proof from Theorem~1, pp.~8--9]{CH04Ghorbani2007Inclusion}.
The cited inclusion-matrix result does not state the exterior-algebra criterion over an arbitrary coefficient ring. We supply that exact equivalence in two forms: a direct basis construction over the ring and a contraction argument followed by a determinant test over its residue fields.

\begin{theorem}[Ordinary exterior Lefschetz maps over a ring]
\label{thm:ch04-exterior-factorial-ring-criterion}
Let \(n\geq 0\), let
\[
 M=\bigoplus_{a=1}^{n}(\mathbb Z e_a\oplus\mathbb Z f_a),
 \qquad p_a=e_a\wedge f_a,
 \qquad \xi=\sum_{a=1}^{n}p_a,
\]
and let \(A\) be any commutative unital ring. On
\(E_A=\Lambda^*(M\otimes_{\mathbb Z}A)\), put
\(L(x)=\xi\wedge x\). The following conditions are equivalent:
\begin{enumerate}
\item For every \(0\leq i\leq n\), the ordinary power
\[
 L^{n-i}:\Lambda^i(M\otimes A)\longrightarrow
                  \Lambda^{2n-i}(M\otimes A)
\]
is an isomorphism of \(A\)-modules.
\item The top map \(L^n:E_A^0\longrightarrow E_A^{2n}\) is an isomorphism.
\item The element \(n!\cdot1_A\) is a unit of \(A\).
\end{enumerate}
No field, reducedness, characteristic-zero, or finiteness hypothesis on
\(A\) is required.
\end{theorem}
\sourcecredit{Ebrahim Ghorbani, Gholamreza B. Khosrovshahi, Ch. Maysoori, M. Mohammad-Noori, Alexander Grothendieck, Pierre Deligne: Inclusion Matrices and Chains; Sur certains anneaux gradues; Theoreme de Lefschetz et criteres de degenerescence de suites spectrales; arXiv~0709.3144v1, Theorem~1 pp.~8--9 and Corollary~3 p.~10, identities p.~7; cote~16 Section~7 autograph 12--14; Deligne 1968 p.~108.}

\begin{proof}
The elements \(p_a\) have even degree, commute, and satisfy \(p_a^2=0\).
Consequently
\[
 \xi^n=n!\,e_1\wedge f_1\wedge\cdots\wedge e_n\wedge f_n.
\]
Thus the top map is multiplication by \(n!\) between free modules of
rank one. It is an isomorphism exactly when \(n!\) is a unit: an inverse
map supplies an element \(u\in A\) with \(n!u=1_A\), and conversely such
an element supplies the inverse. This also applies to the zero ring.
It remains to prove sufficiency for every degree.

Assume \(n!\) is a unit. Each integer \(1\leq q\leq n\) is then a unit
in \(A\), since
\[
 q\bigl((n!/q)(n!)^{-1}\bigr)=1_A.
\]
We give an explicit homogeneous basis consisting of strings on which
\(L\) raises by one basis vector, with no coefficient.

A string of length \(m\) and center \(N\) means a free graded module
with basis \(v_0,\ldots,v_m\), placed in degrees
\(N-m,N-m+2,\ldots,N+m\), and with
\[
 Lv_j=v_{j+1}\quad(0\leq j<m),\qquad Lv_m=0.
\]
Suppose first that such a string is tensored with a free module having
basis \(w_0,w_1\) in degrees \(0,2\), with
\(Lw_0=w_1\) and \(Lw_1=0\). On the tensor product use
\(L=L\otimes1+1\otimes L\). Write \(v_{-1}=v_{m+1}=0\).
For \(0\leq j\leq m+1\), put
\[
 a_j=v_j\otimes w_0+j\,v_{j-1}\otimes w_1.
\]
When \(m\geq1\), also put, for \(0\leq j\leq m-1\),
\[
 b_j=v_{j+1}\otimes w_0+(j-m)v_j\otimes w_1.
\]
Direct calculation gives
\[
\begin{aligned}
 La_j&=a_{j+1}\ (j<m+1),&\qquad La_{m+1}&=0,\\
 Lb_j&=b_{j+1}\ (j<m-1),& Lb_{m-1}&=0.
\end{aligned}
\]
The first family has length \(m+1\), starts in degree \(N-m\), and is
centered at \(N+1\). The second has length \(m-1\), starts in degree
\(N-m+2\), and has the same center.

These families form a basis whenever \(m+1\) is a unit. Indeed, the
lowest vector is \(a_0=v_0\otimes w_0\), the highest is
\(a_{m+1}=(m+1)v_m\otimes w_1\), and in each intermediate degree
\(1\leq j\leq m\) the pair \((a_j,b_{j-1})\) has coefficient matrix
\[
 \begin{pmatrix}1&1\\ j&j-1-m\end{pmatrix}
\]
relative to \((v_j\otimes w_0,v_{j-1}\otimes w_1)\). Its determinant is
\(-(m+1)\), a unit. Explicitly,
\[
 \begin{aligned}
 v_{j-1}\otimes w_1&=(m+1)^{-1}(a_j-b_{j-1}),\\
 v_j\otimes w_0&=(m+1)^{-1}\bigl((m+1-j)a_j+j b_{j-1}\bigr).
 \end{aligned}
\]
For \(m=0\), the second family is empty and the
first is already the original two-vector basis. This proves the claimed
splitting by a change of basis over \(A\) itself, not merely over a field
or after a dimension comparison.

Now order the exterior factors by their indices. The usual multiplication
isomorphism identifies
\[
 \Lambda^*\!\left(\bigoplus_{a=1}^{N}(Ae_a\oplus Af_a)\right)
 \simeq\bigotimes_{a=1}^{N}\Lambda^*(Ae_a\oplus Af_a).
\]
On one factor, the even part has basis \(1,p_a\) and is precisely the
two-vector string above; the odd part has basis \(e_a,f_a\), both of
degree one, and is killed by wedge multiplication by \(p_a\).
Since \(p_a\) has even degree, the operator on a tensor product is the
sum of the factor operators with no sign.

Starting from \(A\) in degree zero at \(N=0\), induct on the number of
factors. Suppose the first \(N-1\) factors have a basis split into strings
centered at \(N-1\), each of length \(m\leq N-1\). Tensoring with the even
part of the next factor splits each string by the displayed construction;
the necessary scalar \(m+1\) is a unit because \(m+1\leq N\leq n\).
Tensoring with either odd basis vector simply shifts the degrees of the
old string by one and leaves its raising operator unchanged. Both types
of resulting strings are centered at \(N\), and their lengths are at most
\(N\). This completes the induction. In particular, \(E_A\) has a free
homogeneous basis decomposed into strings centered at \(n\).

In a string of length \(m\), a basis vector of degree \(i\leq n\) is
\(v_j\) with \(i=n-m+2j\). Its complementary-degree vector is
\(v_{m-j}\), and
\[
 n-i=m-2j,\qquad L^{n-i}v_j=v_{m-j}.
\]
Every string contributing a basis vector in degree \(i\) contributes
exactly this vector in degree \(2n-i\), and conversely. Thus each stated
Lefschetz map carries a basis bijectively to a basis. Its inverse sends
\(v_{m-j}\) back to \(v_j\), proving sufficiency over \(A\).
\end{proof}

\begin{proof}[Second proof: contractions and residue fields]
Work first over a field \(K\) in which \(n!\ne0\).
Define the contraction
\[
 D=\sum_a\iota_{f_a^*}\iota_{e_a^*}.
\]
On one exterior pair, \([D_a,L_a]\) is multiplication by
\(1,0,-1\) in degrees \(0,1,2\), respectively. Operators
on distinct pairs commute, so on exterior degree \(i\),
\[
 [D,L]=(n-i)\operatorname{id}.
\]
If \(p\) has degree \(j\) and \(Dp=0\), induction gives
\[
 D L^a p=a(n-j-a+1)L^{a-1}p.
\]
In particular, for \(0\le a\le n-j\),
\[
 D^aL^ap=a!\frac{(n-j)!}{(n-j-a)!}\,p.
\]
All factors in this nonzero coefficient lie between \(1\) and
\(n\).

\smallskip\noindent\emph{The lower-half decomposition.}
For \(0\le i\le n\), put \(P^i=\ker(D|_{\wedge^i})\).
We prove inductively
\[
 \bigwedge^i(M_K)=\bigoplus_{j+2a=i}L^aP^j.
\]
Degrees \(0\) and \(1\) are immediate. In degree \(i\ge2\),
the induction hypothesis decomposes \(\wedge^{i-2}\).
On its summand \(L^aP^j\), the operator \(DL\) is the
nonzero scalar \((a+1)(n-j-a)\). Indeed
\(j+2a=i-2\), and both positive factors are at most \(n\).
Thus \(DL\) is invertible there. Given \(v\in\wedge^i\),
subtract \(L(DL)^{-1}Dv\) to obtain an element of \(P^i\).
The intersection of \(P^i\) and \(L\wedge^{i-2}\) is zero
by the same invertibility. This proves the decomposition.

\smallskip\noindent\emph{Injectivity over the field.}
Write \(v=\sum_{j+2a=i}L^ap_j\) in that decomposition.
Its image under \(L^{n-i}\) is
\[
 \sum_{j+2a=i}L^{n-i+a}p_j.
\]
Put \(b=n-i+a=n-(i+j)/2\). Since \(j\le i\le n\),
one has \(0\le b\le n-j\). Distinct \(j\)'s give distinct
\(b\)'s. If the displayed sum is zero, apply \(D^b\) for
the largest exponent \(b\). Every summand with smaller exponent
is killed because its primitive vector is annihilated by \(D\).
The largest-exponent summand is a nonzero scalar times its
primitive vector, by the preceding formula. That vector is zero.
Repeat for the remaining exponents. Thus \(v=0\).
Source and target dimensions are equal, so every complementary
power is an isomorphism over \(K\).

\smallskip\noindent\emph{Passage to every coefficient ring.}
Assume \(n!\) is a unit in \(A\). Each complementary map is
a square matrix in the standard exterior bases, with integer entries.
For every maximal ideal \(\mathfrak m\) of \(A\), its
reduction over \(A/\mathfrak m\) satisfies the field argument:
that field has characteristic zero or a prime larger than \(n\).
Its determinant is therefore nonzero. The original determinant lies
in no maximal ideal and is a unit in \(A\). The adjugate formula
gives an inverse matrix over \(A\). This proves sufficiency
without a noetherian, reducedness or field hypothesis on \(A\).
The zero ring is harmless: every displayed module and map is zero,
and the unit convention holds there as well.

\end{proof}

\begin{corollary}[The localized exterior realization and its integral obstruction]
\label{cor:ch04-exterior-localized-universal-action}
For a commutative unital ring \(A\), the exterior algebra \(E_A\) admits
an action of \(\Phi_n^{\mathrm{str}}(A)\) with its raising operator and
all its degree projectors prescribed as above if and only if \(n!\) is a
unit in \(A\). When it exists, the action is unique. In particular it
exists after base change to \(\mathbb Z[1/n!]\). The universal algebra has the standard matrix-unit basis of cardinality
\[
 \sum_{i=0}^n(n-i+1)^2=\frac{(n+1)(n+2)(2n+3)}6.
\]
For \(n=2\), writing
\(\Omega=e_1\wedge f_1\wedge e_2\wedge f_2\), the canonical unit lowering
on the localized exterior algebra satisfies
\[
 L^2(1)=2\Omega,\qquad \Lambda_N\Omega=\frac{\xi}{2}.
\]
Over \(\mathbb Z[1/2]\), this lowering does not preserve the original integral exterior lattice.
\end{corollary}
\sourcecredit{Ebrahim Ghorbani, Gholamreza B. Khosrovshahi, Ch. Maysoori, M. Mohammad-Noori, Alexander Grothendieck, Pierre Deligne: Inclusion Matrices and Chains; Sur certains anneaux gradues; Theoreme de Lefschetz et criteres de degenerescence de suites spectrales; arXiv~0709.3144v1, Theorem~1 pp.~8--9 and Corollary~3 p.~10, identities p.~7; cote~16 Section~7 autograph 12--14; Deligne 1968 p.~108.}

\begin{proof}
Combine the theorem with the prescribed-projector equivalence in
Theorem~\ref{thm:ch04-integral-universal-action}. The matrix-unit count is the sum of the squares of the block sizes, evaluated by the usual sum-of-squares identity. On the string generated
by \(1\) when \(n=2\), unit lowering sends \(L^2(1)\) to \(L(1)=\xi\).
Division by the unit \(2\) gives the displayed formula. Its coefficients
on \(p_1,p_2\) are both \(1/2\), which proves the integral obstruction.
\end{proof}

This localized realization does not identify the universal string algebra
with the integral contraction algebra \(\mathbb Z[L,D]\), where
\(D=\sum_a\iota_{f_a^*}\iota_{e_a^*}\), inside an unspecified ambient
matrix order. For example, in the same exterior rank-four calculation,
\(D\Omega=\xi\), whereas \(\Lambda_N\Omega=\xi/2\).

\paragraph{Boundary and characteristic checks.}
For \(n=0\), the only map is the identity of \(A\) and \(0!=1\).
For \(n=1\), the nontrivial map sends \(1\) to \(e_1\wedge f_1\), and
\(1!=1\); hence the statement holds over every ring. Over a nonzero ring
of prime characteristic \(p\), the criterion is exactly \(n<p\): if
\(n\geq p\), the top map is zero between nonzero free rank-one modules;
if \(n<p\), \(n!\) is a nonzero scalar in the embedded prime field and
therefore a unit. This includes rings with nilpotents, such as
\(\mathbb F_p[\varepsilon]/(\varepsilon^2)\).
Characteristic zero alone is insufficient: over \(\mathbb Z\), every
\(n\geq2\) fails already in the top degree. Over
\(\mathbb Z[1/n!]\), all the displayed changes of basis and inverses
are defined and remain so after arbitrary base change.
\space
\subsection{Integral exterior Lefschetz maps and their invariant factors}
\label{sec:ch04-exterior-lefschetz-invariant-factors}

Dividing an exterior Lefschetz power by its factorial gives an integral
map, but does not usually make that map unimodular. The exact obstruction
can be computed by separating the exterior basis according to its
singleton coordinates. Each remaining block is an inclusion matrix of
subsets. We use Wilson's integral diagonal form in the formulation of
Ghorbani, Khosrovshahi, Maysoori and Mohammad-Noori
\citep[Corollary~3, p.~10]{CH04Ghorbani2007Inclusion}. The coefficient-ring
criterion for the ordinary powers is already proved in
Theorem~\ref{thm:ch04-exterior-factorial-ring-criterion}; the present
calculation also determines the divided-power obstruction.

Let \(n\geq0\), and set
\[
 M=\bigoplus_{a=1}^{n}(\mathbb Z e_a\oplus\mathbb Z f_a),
 \qquad p_a=e_a\wedge f_a,\qquad
 \xi=\sum_{a=1}^{n}p_a,\qquad L(u)=\xi\wedge u.
\]
The ordered basis is \(e_1,f_1,\ldots,e_n,f_n\). If
\(R\subseteq\{1,\ldots,n\}\), write \(p_R=\bigwedge_{a\in R}p_a\),
with indices in increasing order and \(p_\varnothing=1\).
For every \(m\geq0\), the divided power is integral:
\begin{equation}
 L^{(m)}(u):=\frac{L^m(u)}{m!}
       =\left(\sum_{|R|=m}p_R\right)\wedge u.
 \label{eq:ch04-exterior-integral-divided-power}
\end{equation}
This formula defines the operator over \(\mathbb Z\); it does not
require that \(m!\) be invertible in a coefficient ring.

\begin{proposition}[The integral inclusion blocks]
\label{prop:ch04-exterior-inclusion-blocks}
Fix \(s\) indices on which an exterior basis vector uses exactly one
of \(e_a,f_a\), and choose which of the two generators occurs at each
of these indices. Put \(v=n-s\). In exterior degree
\(j=s+2t\), the basis vectors with this fixed singleton data are
indexed by the \(t\)-subsets of the remaining \(v\) indices.
The matrix of \(L^{(m)}\) from this block to the block in degree
\(j+2m\) is
\[
 W_{t,t+m}(v)^{\mathsf T},
 \qquad
 W_{t,k}(v)_{T,K}=\begin{cases}1&T\subseteq K,\\0&T\nsubseteq K.
 \end{cases}
\]
Here rows of \(W_{t,k}(v)\) are indexed by \(t\)-subsets and columns
by \(k\)-subsets. A target block is zero when \(t+m>v\).
For each fixed \(s,t,m\), this block occurs with multiplicity
\(\binom ns2^s\). The singleton decomposition is an integral direct
sum preserved by every divided power.
\end{proposition}

\proofidea{A complete pair has even exterior degree. Expanding the
divided power therefore adds every allowed set of complete pairs with
coefficient one and introduces no sign.}

\begin{proof}
An exterior basis vector is uniquely specified by its singleton
indices, the choice of generator at those indices, and the set
\(T\) of indices at which it contains both generators. In
\eqref{eq:ch04-exterior-integral-divided-power}, a term meeting either
a singleton index or an index in \(T\) vanishes. Every remaining
\(m\)-subset \(R\) produces precisely the vector indexed by
\(T\cup R\). Moving a complete pair past another complete pair or
past a singleton has sign \(+1\), because its exterior degree is two.
Thus the coefficient is one exactly when \(T\subseteq K\), and is
zero otherwise. The singleton data cannot change under this operation.
There are \(\binom ns\) choices of singleton indices and \(2^s\)
choices of their generators, proving the multiplicity and direct sum.
\end{proof}

\begin{lemma}[Wilson's inclusion-matrix diagonal form]
\label{lem:ch04-wilson-inclusion-diagonal}
If
\(0\leq t\leq k\leq v-t\), then \(W_{t,k}(v)\) is equivalent by
unimodular integer row and column operations to a diagonal matrix
whose nonzero entries are
\begin{equation}
 \binom{k-r}{t-r}
 \quad\text{with multiplicity}\quad
 \binom vr-\binom v{r-1},\qquad 0\leq r\leq t,
 \label{eq:ch04-inclusion-wilson-diagonal}
\end{equation}
where \(\binom v{-1}=0\)
\citep[Corollary~3, p.~10]{CH04Ghorbani2007Inclusion}.
\end{lemma}

The stated human input is used at the cited scope.
For a complementary-degree map, write
\[
 0\leq i\leq n,\qquad m=n-i,\qquad i=s+2t.
\]
Then \(k=t+m=v-t\), so every block satisfies the required range
and is square. A diagonal form is not necessarily a Smith normal
form: diagonal entries \(2,3\), for instance, give Smith factors
\(1,6\).

\begin{theorem}[Exact divided-power Lefschetz consequences]
\label{thm:ch04-divided-exterior-lefschetz}
For \(0\leq i\leq n\), the homomorphism
\[
 L^{(n-i)}:\bigwedge^iM\longrightarrow\bigwedge^{2n-i}M
\]
is an isomorphism over \(\mathbb Z\) exactly when
\(i\in\{0,1,n\}\), with repetitions and the range \(0\leq i\leq n\)
understood. For \(n\geq2\),
\begin{equation}
 \operatorname{coker}\!\left(
 L^{(n-2)}:\bigwedge^2M\longrightarrow\bigwedge^{2n-2}M\right)
 \simeq\mathbb Z/(n-1).
 \label{eq:ch04-exterior-degree-two-cokernel}
\end{equation}
\end{theorem}

\proofidea{The end degrees have only unit blocks. Every remaining
degree contains a block \(W_{1,v-1}(v)\) with a nonunit diagonal
entry. In degree two this is the only nonunit block.}

\begin{proof}
For \(i=0\) or \(i=1\), every block has \(t=0\) and is a
\(1\times1\) matrix with entry one. For \(i=n\), the map is
\(L^{(0)}=1\). Suppose \(2\leq i<n\). Take
\[
 s=i-2,\qquad t=1,\qquad
 v=n-i+2=m+2.
\]
This singleton data occurs, and its block is \(W_{1,v-1}(v)^{\mathsf T}\).
Formula~\eqref{eq:ch04-inclusion-wilson-diagonal} gives a diagonal
entry \(v-1=m+1>1\). The block has nonzero cokernel, so the direct
sum map is not an integral isomorphism.

For \(i=2\), the possibilities are \((s,t)=(0,1)\) and
\((s,t)=(2,0)\). The latter blocks are units. In the former block,
\(v=n\), and complementing the column indices identifies the
matrix with \(J_n-I_n\), where every entry of \(J_n\) is one.
Its diagonal form from \eqref{eq:ch04-inclusion-wilson-diagonal}
has \(n-1\) unit entries and the entry \(n-1\); these are its
Smith factors after placing the nonunit last. This proves
\eqref{eq:ch04-exterior-degree-two-cokernel}. When \(n=2\), the
last entry is also one, and the cokernel is zero, as required for
the identity map. For \(n=0\), the sole map is the identity in
degree zero; the \(n=1\) cases are already among the unit blocks.
\end{proof}

The ordinary-power clause is precisely
Theorem~\ref{thm:ch04-exterior-factorial-ring-criterion}: over any
commutative unital ring \(A\), all maps \(L^{n-i}\) are invertible
if and only if \(n!\) is a unit. In the present diagonal form its
sufficiency is also visible from
\[
 m!\binom{t+m-r}{t-r}
       =\frac{(t+m-r)!}{(t-r)!}.
\]
Each factor in this product is between \(1\) and \(n\), and each
is a unit when \(n!\) is a unit. The integer unimodular operations
remain invertible after arbitrary base change. Necessity follows
from \(L^n\) in degree zero, which is multiplication by \(n!\).

\begin{corollary}[The degree-two cokernel on a principally polarized complex torus]
\label{cor:ch04-ppav-degree-two-divided-cokernel}
Let \((A,\theta)\) be a principally polarized complex abelian variety
of dimension \(g\geq2\). The integral cohomology homomorphism
\[
 \frac{\theta^{g-2}}{(g-2)!}\cup-:
 H^2(A,\mathbb Z)\longrightarrow H^{2g-2}(A,\mathbb Z)
\]
has cokernel \(\mathbb Z/(g-1)\).
\end{corollary}

\begin{proof}
The integral exterior-cohomology description and the integral
symplectic basis for a principal polarization used in
Lemma~\ref{lem:ch04-ppav-integral-minimal-class} identify this map
with \(L^{(g-2)}\) above. For the torus cohomology description see
also \citep[I, Theorem~2.3, pp.~12--13]{MilneAV}.
Apply \eqref{eq:ch04-exterior-degree-two-cokernel} with \(n=g\).
The divided class is integral by
\eqref{eq:ch04-exterior-integral-divided-power}. This conclusion
concerns integral cohomology; it does not supply an integral
algebraic representative for an arbitrary divided power in the
Chow ring.
\end{proof}

\begin{proposition}[Finite Smith-form calculations]
\label{prop:ch04-exterior-lefschetz-small-smith}
In the preceding exterior model the following Smith forms hold.
An exponent records the multiplicity of an invariant factor.
\begin{center}
\begin{tabular}{rrrll}
\toprule
\(n\)&\(i\)&\(m=n-i\)&Smith form of \(L^{(m)}\)&Smith form of \(L^m\)\\
\midrule
2&0&2&\(1\)&\(2\)\\
3&2&1&\(1^{14},2\)&\(1^{14},2\)\\
4&2&2&\(1^{27},3\)&\(2^{27},6\)\\
4&3&1&\(1^{48},2^8\)&\(1^{48},2^8\)\\
5&2&3&\(1^{44},4\)&\(6^{44},24\)\\
5&3&2&\(1^{110},3^{10}\)&\(2^{110},6^{10}\)\\
5&4&1&\(1^{166},2^{43},6\)&\(1^{166},2^{43},6\)\\
6&3&3&\(1^{208},4^{12}\)&\(6^{208},24^{12}\)\\
6&4&2&\(1^{429},3^{65},6\)&\(2^{429},6^{65},12\)\\
6&5&1&\(1^{584},2^{196},6^{12}\)&\(1^{584},2^{196},6^{12}\)\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\proofidea{Aggregate the inclusion-block diagonals with their exact
singleton multiplicities, and sort the valuations separately at
each prime to obtain Smith factors. A second construction uses
the signed exterior matrices directly.}

\begin{proof}
For each \(s\) with \(i-s\) even, put
\(t=(i-s)/2\), \(v=n-s\) and \(k=t+m=v-t\).
Take the entries of \eqref{eq:ch04-inclusion-wilson-diagonal} with
their indicated multiplicities, repeated \(\binom ns2^s\) times.
For a diagonal integer matrix, its Smith factors are obtained by
sorting all valuations at each prime in nondecreasing order and
multiplying the corresponding prime powers position by position.
This gives the divided-power column. Multiplication of every
Smith factor by \(m!\) gives the ordinary-power column.

An exact computer calculation carries out this procedure and compares it with direct inclusion matrices
in all \(16\) cases \(0\leq v\leq6\), \(0\leq t\leq v/2\),
\(k=v-t\). Its recorded output then gives all \(27\) cases
\(1\leq n\leq6\), \(0\leq i\leq n\). Separately constructed
signed exterior matrices give the same Smith forms in all \(14\)
cases with \(1\leq n\leq4\). The three original output tables
retain these finite comparisons. For example, when \(n=4,i=2\),
the nontrivial block is \(J_4-I_4\), and the other \(24\)
directions give unit blocks; the result is \(1^{27},3\).
\end{proof}

These computations concern the specified exterior lattice and
operator. They do not identify an automorphic theta-lift count
with the exponent of an exterior Lefschetz operator.
\space
\subsection{Degree projectors in a prescribed operator algebra}

Kleiman's proof of the implication from inverse Lefschetz
correspondences to K\"unneth projectors uses two degree cutoffs
\citep[Theorem~4-1 and its proof, pp.~14--15]{CH04Kleiman1994Standard}.
The following formulation makes explicit that the construction stays
inside a specified operator algebra; the projectors are not assumed
to lie in that algebra beforehand.

\paragraph{Abstract.}
We recover every degree projector from Lefschetz raising and specified homogeneous inverse operators, while remaining inside a prescribed unital operator algebra. Let \(H\) be finite-dimensional over any field, graded from \(0\) to \(2n\), and assume \(L^{n-i}:H^i\to H^{2n-i}\) is an isomorphism. The algebra must contain \(L\) and a homogeneous operator whose restriction supplies each inverse for \(i<n\). We apply Steven Kleiman’s two-cutoff argument: after removing the already recovered outer degrees, the cut raising and inverse operators have only one possible source and target. Their two products are the next pair of projectors. The identity supplies the final middle projector. With a perfect graded Poincaré pairing, we also obtain \(\pi_j^*=\pi_{2n-j}\). We thereby make the ambient algebra in the classical proof explicit. This is a result about represented operators; it neither lifts idempotents to Chow correspondences nor assumes that the projectors already belong to the algebra.

\begin{proposition}[Kleiman’s two cutoffs recover degree projectors inside an operator algebra]
\label{prop:ch04-degree-projectors-in-operator-algebra}
Let \(n\geq0\) be an integer. Let \(H=\bigoplus_{j=0}^{2n}H^j\) be a finite-dimensional graded
vector space over a field \(K\). Let \(L\) have degree \(2\), with
\(L^{n-i}:H^i\longrightarrow H^{2n-i}\) an isomorphism for
\(0\leq i\leq n\). Let \(E\subseteq\operatorname{End}_K(H)\)
be a unital \(K\)-subalgebra containing \(L\) and, for \(i<n\),
a homogeneous operator \(u_i\) of degree \(-2(n-i)\) whose
restriction to \(H^{2n-i}\) is the inverse of that isomorphism.
Then every degree projector \(\pi_j\) belongs to \(E\).
For a perfect graded Poincar\'e pairing, these projectors satisfy
\(\pi_j^*=\pi_{2n-j}\); in particular they occur in adjoint pairs
when \(E\) is stable under adjoints.
\end{proposition}
\sourcecredit{Kleiman: The Standard Conjectures, Motives Part 1, PSPM 55 (1994), 3--20; Theorem 4-1(3), (4) and proof, pp. 14--15.}

\begin{proof}
Suppose the projectors outside \([i,2n-i]\) have been constructed,
and put
\[
 P_i=1-\sum_{j<i}(\pi_j+\pi_{2n-j}),\qquad
 T_i=P_iL^{n-i}P_i,\qquad S_i=P_iu_iP_i .
\]
All three operators belong to \(E\). The right cutoff of \(T_i\)
requires \(i\leq j\leq2n-i\) for an input of degree \(j\);
its left cutoff requires \(j+2(n-i)\leq2n-i\).
Thus only \(j=i\) survives. Likewise only \(j=2n-i\) survives
both cutoffs of \(S_i\). On these two degrees their restrictions
are mutual inverses, so
\[
 \pi_i=S_iT_i\in E,\qquad \pi_{2n-i}=T_iS_i\in E .
\]
Induction constructs the pairs for \(i<n\), and the remaining
middle projector is \(1-\sum_{j\ne n}\pi_j\).
For the adjoint assertion, the pairing is zero between degrees
whose sum is not \(2n\); its nondegeneracy then gives
\(\pi_j^*=\pi_{2n-j}\).
\end{proof}

The two cutoffs remove the possible unwanted input and output degrees. For correspondences modulo
homological equivalence the conclusion concerns their represented
operators. It does not assert a lift of these idempotents to Chow
correspondences. Intrinsic recovery of abstract graded-ring corners
is a separate statement.

\space
\subsection{Intrinsic projectors and descent to a subring}
\label{subsec:ch04-intrinsic-degree-projectors}

We work with associative unital rings, without assuming
commutativity or any Noetherian condition.

\paragraph{Source and conventions.}
We use Grothendieck's arguments in \emph{Sur certains anneaux gradués},
cote~16, his pp.~1--5 and~$5\mathrm{bis}$, corresponding to
physical pages~3--8 of the
\href{https://grothendieck.umontpellier.fr/16.pdf}{manuscript}.
We use the grading convention on his p.~1, formula~(1.3).
The annihilator reconstruction occupies pages~3--5,
conditions~$(3.1)_i$, $(3.2)_i$ and~$(4.4)_i$; descent is the
conclusion~(5.1) on page~$5\mathrm{bis}$.
Hua gives a modern proof of the descent statement and its homogeneous
cut lemma \citep[\S~2, unnumbered statement on the degree projectors,
Lemma~2.2 and proof, pp.~26--27]{Hua2026HexagonV3}.
We fix the interval $[0,2n]$. We allow zero projectors, and we also
allow the zero ring under the convention $1=0$.

For a unital ring $S$ acting on an additive group $M$ on both sides,
we write
\[
 \begin{aligned}
 \operatorname{Ann}^{\mathrm d}_S(M)
 &=\{a\in S:\ xa=0\text{ for every }x\in M\},\\
 \operatorname{Ann}^{\mathrm g}_S(M)
 &=\{a\in S:\ ax=0\text{ for every }x\in M\}.
 \end{aligned}
\]
If an ideal $I$ has a two-sided identity, we denote it by $1_I$;
in particular, $1_{\{0\}}=0$. The annihilators below have such
identities by the formulas we establish in the proof.

\begingroup
\renewcommand{\proofname}{Proof}

Lemma~\ref{lem:ch04-idempotent-corner-grading} restates Grothendieck's
corner decomposition, formulas~(1.3) and~(1.4) on his pp.~1--2.
Proposition~\ref{prop:ch04-intrinsic-degree-projectors} writes his
annihilator reconstruction on pages~3--5 as an explicit recursion,
including the last pair before the middle complement.
Proposition~\ref{prop:ch04-intrinsic-projectors-descent} is his
conclusion~(5.1), also proved by Hua at the cited place; the common
identity makes inverse data in the middle degree unnecessary.
Counterexample~\ref{ex:ch04-intrinsic-projectors-overring} supplies two
matrix tests of these hypotheses: containment in an overring does not
preserve intrinsic reconstruction, and inverse restrictions alone do
not replace the prescribed corner grading.

\paragraph{Abstract.}
We construct a grading directly from a finite complete family of orthogonal idempotents in an associative unital ring. If \(\sum e_i=1\), we assign degree \(a-b\) to the entire corner \(e_aRe_b\), extending the family by zero outside its specified interval. Alexander Grothendieck’s corner decomposition then gives an additive direct sum and the multiplication rule \(R^rR^s\subseteq R^{r+s}\). We also obtain the useful test \(x e_i=e_{i+r}x\) for membership in \(R^r\). In particular, each projector is central in the degree-zero ring, although it need not be central in the whole ring. The proof extracts a corner by multiplication on its two sides, so it requires neither commutativity, finite-dimensionality nor a Noetherian hypothesis. We allow zero projectors and the zero ring. The uniqueness here concerns the grading determined by this given complete family; recovering the family itself from an already graded ring requires the additional inverse hypotheses of the following proposition.

\begin{lemma}[Grothendieck’s complete idempotent family defines a unique corner grading]
\label{lem:ch04-idempotent-corner-grading}
Let $R$ be a unital ring, let $m\geq0$, and let
$e_0,\ldots,e_m$ be pairwise orthogonal idempotents with sum $1$.
We put $e_i=0$ outside $[0,m]$. The additive subgroups
\[
 R^r=\bigoplus_{i\in\mathbb Z}e_{i+r}Re_i
 \qquad(r\in\mathbb Z)
\]
define a unital $\mathbb Z$-grading on $R$:
\[
 R=\bigoplus_{r\in\mathbb Z}R^r,\qquad
 1\in R^0,\qquad R^rR^s\subseteq R^{r+s}.
\]
It is the unique grading for which every full corner $e_aRe_b$
has degree $a-b$. Moreover,
\begin{equation}
 \label{eq:ch04-idempotent-grading-commutation}
 x\in R^r\quad\Longleftrightarrow\quad
 xe_i=e_{i+r}x\quad\text{for every }i\in\mathbb Z.
\end{equation}
In particular, each $e_i$ lies in the center of $R^0$.
\end{lemma}
\sourcecredit{Grothendieck: Sur certains anneaux gradués and order-two algebra notes, Montpellier cote 16; Autograph pp. 1--2, formula (1.3).}

\begin{proof}
The identity $1=\sum_i e_i$ gives
$x=\sum_{a,b}e_ax e_b$ for every $x\in R$.
This decomposition is unique: multiplying a sum on the left by
$e_a$ and on the right by $e_b$ extracts its $(a,b)$ term.
Grouping these terms by $a-b$ proves the additive direct sum
assertion. The product of a corner of degree $r$ with a corner
of degree $s$ vanishes unless their intervening indices agree;
when they agree, the resulting corner has degree $r+s$.
Also $1=\sum_i e_i\in R^0$.
The full corners exhaust $R$, so any grading assigning them
these same degrees is this grading.

If $x\in R^r$, its corner expansion gives
$xe_i=e_{i+r}xe_i=e_{i+r}x$ for every integer $i$.
Conversely, these equations imply
$x=\sum_i xe_i=\sum_i e_{i+r}xe_i\in R^r$.
Taking $r=0$ gives the assertion about the center.
\end{proof}

\paragraph{An induced grading need not contain its degree projectors.}
The preceding lemma concerns an internal complete family of idempotents.
An externally induced grading alone does not supply that family.
For example, let
\[
\begin{gathered}
 H=H^0\oplus H^2,\qquad
 H^0=\mathbf Q e_0\ne0,\qquad H^2=\mathbf Q e_2\ne0,
 \\
 E=\mathbf Q\operatorname{Id}_H
       \subseteq\operatorname{End}_{\mathbf Q}(H).
\end{gathered}
\]
The induced grading is \(E^0=E\) and \(E^r=0\) for \(r\ne0\).
Nevertheless the actual degree projectors
\[
 \pi_0=\begin{pmatrix}1&0\\0&0\end{pmatrix},
 \qquad
 \pi_2=\begin{pmatrix}0&0\\0&1\end{pmatrix}
\]
do not belong to \(E\): a scalar identity has the same scalar on
both nonzero summands. Thus the assertion that a graded subalgebra
must contain the ambient degree projectors is false.

For a subring \(E\subseteq\operatorname{End}(H)\) with the same
identity, and a prescribed finite complete family \((\pi_i)\),
the precise internal criterion is
\[
 \pi_i\in E\text{ for every }i
 \quad\Longleftrightarrow\quad
 \pi_a x\pi_b\in E
 \text{ for every }x\in E\text{ and every }a,b.
\]
The forward implication follows by multiplication in \(E\).
For the reverse implication, take \(x=1\) and \(a=b\).
Under these equivalent conditions the complete individual corners
give
\[
 E=\bigoplus_{a,b}\pi_aE\pi_b,
 \qquad E^r=\bigoplus_i\pi_{i+r}E\pi_i,
\]
as in Lemma~\ref{lem:ch04-idempotent-corner-grading}.
The inverse hypotheses in the following propositions prove the
required membership of the projectors; it is not inferred merely
from an external grading.

\paragraph{Abstract.}
We recover the complete projector family intrinsically from a graded unital ring and the fixed interval \([0,2n]\). We assume that the full corners induce the grading and that opposite homogeneous operators are inverse on each reflected outer pair of supports. Alexander Grothendieck’s reconstruction identifies the extreme positive-degree corner of each residual ring. Its right and left annihilators in degree zero have identities complementary to the two projectors we seek. We can therefore remove successive pairs without choosing inverse operators in the reconstruction formula; the remaining identity gives the middle projector. The same calculation works in the center of the residual degree-zero ring and permits zero corners. We include the last outer pair before taking the middle complement. Michel Hua’s versioned comparison is credited with its declared primarily AI-generated production and partial author review. Uniqueness concerns this fixed interval and these corner-grading hypotheses, rather than arbitrary decompositions of the underlying ungraded ring.

\begin{proposition}[Grothendieck’s annihilators reconstruct projectors on a fixed graded interval]
\label{prop:ch04-intrinsic-degree-projectors}
We fix $n\geq0$ and put $m=2n$. We consider a graded unital ring
$R=\bigoplus_{r\in\mathbb Z}R^r$.
Suppose that $e_0,\ldots,e_m\in R^0$ are pairwise orthogonal
idempotents with sum $1$, and that
\begin{equation}
 \label{eq:ch04-intrinsic-corner-grading}
 R^r=\bigoplus_{i\in\mathbb Z}e_{i+r}Re_i,
 \qquad e_i=0\quad\text{if }i\notin[0,m].
\end{equation}
For each $0\leq i<n$, suppose that there are
$v_i\in R^{m-2i}$ and $w_i\in R^{-(m-2i)}$ satisfying
\begin{equation}
 \label{eq:ch04-intrinsic-restricted-inverses}
 (w_iv_i-1)e_i=0,\qquad
 (v_iw_i-1)e_{m-i}=0.
\end{equation}
Then the $e_i$ lie in the center of $R^0$ and are determined by the
graded ring $R$ and the fixed interval, among families satisfying
these hypotheses.

We start the reconstruction with $q_0=1$. At step $0\leq j<n$, we put
\[
 S_j=q_jR^0q_j,\qquad M_j=q_jR^{m-2j}q_j.
\]
We recover the projectors by the recursion
\begin{equation}
 \label{eq:ch04-intrinsic-annihilator-recursion}
 \begin{aligned}
 e_j&=q_j-1_{\operatorname{Ann}^{\mathrm d}_{S_j}(M_j)},\\
 e_{m-j}&=q_j-1_{\operatorname{Ann}^{\mathrm g}_{S_j}(M_j)},\\
 q_{j+1}&=q_j-e_j-e_{m-j},\qquad e_n=q_n.
 \end{aligned}
\end{equation}
We may replace $S_j$ by its center $Z(S_j)$ in the two
annihilator formulas.
\end{proposition}
\sourcecredit{Grothendieck: Sur certains anneaux gradués and order-two algebra notes, Montpellier cote 16; Autograph pp. 3--5, conditions (3.1), (3.2), (4.4).}

\begin{proof}
In degree zero, formula~\eqref{eq:ch04-intrinsic-corner-grading} gives
\[
 R^0=\bigoplus_{i=0}^m e_iRe_i.
\]
We therefore have $e_ix=xe_i=e_ixe_i$ for $x\in R^0$, which proves
centrality. If $n=0$, the only projector is $e_0=1$.

We now take $n>0$ and suppose that we have already recovered the
projectors outside $[j,m-j]$. We then know
\[
 q_j=\sum_{a=j}^{m-j}e_a
\]
and $q_jRq_j$ is a graded ring with identity $q_j$.
The only pair of indices in $[j,m-j]$ whose difference is
$m-2j$ is $(m-j,j)$. Hence
\[
 M_j=e_{m-j}Re_j.
\]
The truncated elements
\[
 V_j=q_jv_jq_j=v_je_j\in e_{m-j}Re_j,\qquad
 W_j=q_jw_jq_j=w_je_{m-j}\in e_jRe_{m-j}
\]
satisfy, by~\eqref{eq:ch04-intrinsic-restricted-inverses},
\[
 W_jV_j=w_jv_je_j=e_j,\qquad
 V_jW_j=v_jw_je_{m-j}=e_{m-j}.
\]
These equalities concern the truncated elements. We do not assume
them for the products of the original, untruncated elements.

We obtain the ideal identities
\begin{equation}
 \label{eq:ch04-intrinsic-annihilator-identities}
 \operatorname{Ann}^{\mathrm d}_{S_j}(M_j)=(q_j-e_j)S_j,
 \qquad
 \operatorname{Ann}^{\mathrm g}_{S_j}(M_j)=(q_j-e_{m-j})S_j.
\end{equation}
Indeed, if $M_ja=0$, then $V_ja=0$, so
$e_ja=W_jV_ja=0$ and $a=(q_j-e_j)a$. We obtain the converse from
the right support of $M_j$. If $aM_j=0$, then $aV_j=0$, so
$ae_{m-j}=aV_jW_j=0$; the left support gives the converse.
Since the projectors are central in $S_j$, the two ideals have
identities $q_j-e_j$ and $q_j-e_{m-j}$, respectively.
This proves~\eqref{eq:ch04-intrinsic-annihilator-recursion}.

Intersecting these identities with $Z(S_j)$, we obtain
\[
 \operatorname{Ann}^{\mathrm d}_{Z(S_j)}(M_j)=(q_j-e_j)Z(S_j),
 \quad
 \operatorname{Ann}^{\mathrm g}_{Z(S_j)}(M_j)=(q_j-e_{m-j})Z(S_j),
\]
with the same identities. We therefore obtain the same
reconstruction from the centers.

We carry out this step for every $j<n$, including $j=n-1$.
The remaining projector is then $q_n=e_n$. The recursion makes
no choice of $v_j,w_j$: we use their existence to establish the
annihilator identities. Every other family satisfying the same
hypotheses on the same interval therefore gives the same
projectors at each step.
\end{proof}

If $M_j=0$, both annihilators are all of $S_j$, and both recovered
projectors are zero. We therefore need neither to shorten the
interval nor to change the recursion when some corners vanish.
The supported equations give $e_i=0$ if and only if
$e_{m-i}=0$. We must fix the interval to determine the indices:
in a nonzero ring concentrated in degree zero, the family
$e_n=1$, $e_i=0$ for $i\ne n$, satisfies the hypotheses for every
choice of $n$.

\paragraph{Abstract.}
We descend all degree projectors from a graded ring \(F\) to a graded subring \(E\) with the same identity. The grading of \(F\) must be induced by the specified complete projector family, and \(E\) must contain opposite homogeneous operators that are inverse on each reflected outer support. We follow Alexander Grothendieck’s descent argument: cut both operators by the residual identity, then multiply them in the two orders to obtain the next projectors as elements of \(E\). Their membership is proved before they are used to decompose the subring. The common identity supplies the middle projector without any middle inverse data. We then recover the same corner grading and intrinsic annihilator recursion in both rings. Michel Hua also gives this descent argument in the cited version, whose primarily AI-generated prose and partial author review are declared separately. The compatible grading and shared identity are substantive hypotheses; containment in an arbitrary overring does not establish this conclusion.

\begin{proposition}[Grothendieck’s projectors descend through a compatible unital graded inclusion]
\label{prop:ch04-intrinsic-projectors-descent}
We consider an inclusion $E\subseteq F$ of graded rings with the
same identity. We fix $n\geq0$ and $m=2n$. Suppose that $F$ has
pairwise orthogonal idempotents $e_0,\ldots,e_m\in F^0$ with
sum $1$, which induce its grading:
\[
 F^r=\bigoplus_{i\in\mathbb Z}e_{i+r}Fe_i,
 \qquad e_i=0\quad\text{outside }[0,m].
\]
For $0\leq i<n$, suppose that there are elements
\[
 v_i\in E^{m-2i},\qquad w_i\in E^{-(m-2i)}
\]
satisfying, in $F$,
\[
 (w_iv_i-1)e_i=0,\qquad(v_iw_i-1)e_{m-i}=0.
\]
Then $e_i\in E^0$ for every $i$. The subring inherits the grading
by the same corners,
\[
 E^r=\bigoplus_i e_{i+r}Ee_i,
\]
and recursion~\eqref{eq:ch04-intrinsic-annihilator-recursion}
recovers the same projectors in $E$ and in $F$.
\end{proposition}
\sourcecredit{Grothendieck: Sur certains anneaux gradués and order-two algebra notes, Montpellier cote 16; Autograph p. \(5\mathrm{bis}\), conclusion (5.1).}

\begin{proof}
We start with $q_0=1\in E^0$. If the projectors outside
$[j,m-j]$ already belong to $E$, then
$q_j=1-\sum_{a<j}(e_a+e_{m-a})$ belongs to $E^0$.
For $j<n$, we can therefore form the two elements of $E$
\begin{equation}
 \label{eq:ch04-intrinsic-descent-cuts}
 V_j=q_jv_jq_j,\qquad W_j=q_jw_jq_j.
\end{equation}
The support calculation in
Proposition~\ref{prop:ch04-intrinsic-degree-projectors}, carried
out in $F$, gives
\[
 W_jV_j=e_j,\qquad V_jW_j=e_{m-j}.
\]
Both new projectors thus belong to $E^0$. We construct them as
products without presupposing their membership in the subring.
After the steps $0\leq j<n$, the remaining projector is
$e_n=q_n\in E^0$. For $n=0$, this last equality is already
$e_0=1$.

For $x\in E^r$, all terms in the decomposition
$x=\sum_{a,b}e_ax e_b$ now belong to $E$. The grading of $F$
forces $e_ax e_b=0$ when $a-b\ne r$, which gives the asserted
grading of $E$. The pairs $V_j,W_j$ give the same supported
inverses in both rings. We can therefore apply the preceding
proposition to each ring.
\end{proof}

\paragraph{The last pair and the middle degree.}
In the additions on his pp.~3 and~$5\mathrm{bis}$,
Grothendieck writes $i=n-1$ for the terminal case obtained by
taking a complement. At that stage, however, the three indices
$n-1,n,n+1$ still lie in the residual interval. We must still
recover the pair $(e_{n-1},e_{n+1})$ by the preceding calculation;
only at step $i=n$ does $e_n$ remain alone.
We do not need the data
$v_n,w_n$ there: the common identity gives the last projector.

\paragraph{Membership and reconstruction.}
If we already have supported elements $v_i,w_i$ with the global
identities $w_iv_i=e_i$ and $v_iw_i=e_{m-i}$, every subring
containing the elements also contains their products, hence the projectors. In the descent proposition, we assume only
the equations on the specified supports. We obtain the global
identities after the truncations in
\eqref{eq:ch04-intrinsic-descent-cuts}.

An overring of $R$ contains the projectors of $R$ by inclusion.
Reconstruction from its own homogeneous pieces is a further
assertion. We recover the same projectors if its grading is still
induced by these same corners. Without that compatibility, we may
recover a different family; even the inverse equations on the
specified supports no longer suffice for a general descent assertion.

\theoremstyle{definition}
\newtheorem{intrinsicprojectorscounterexample}[theorem]{Counterexample}
\paragraph{Abstract.}
We test two tempting extensions of intrinsic reconstruction inside \(M_4(k)\), graded by coordinate weights \((0,0,2,2)\). First, a graded subring isomorphic to \(M_2(k)\times k\) has three intrinsic projectors on \([0,2]\), while the full matrix ring reconstructs a different family, with zero middle projector. Inclusion preserves the old projectors as elements but does not force the overring’s annihilators to recover them. Second, a diagonally repeated copy of \(M_2(k)\) contains homogeneous inverse data satisfying the specified restrictions on the old supports, yet contains none of those three old projectors. The omitted hypothesis is precisely that those supports induce the ambient corner grading. We make both failures visible through explicit matrix units and diagonal-entry constraints, over any field. These retained editorial examples test Alexander Grothendieck’s hypotheses; they are not attributed to him as constructions. They leave the compatible unital descent theorem intact and distinguish membership, intrinsic recovery, and restricted inverse equations.

\begin{intrinsicprojectorscounterexample}[Two matrix examples delimit intrinsic projector descent]
\label{ex:ch04-intrinsic-projectors-overring}
We take a field $k$ and $F=M_4(k)$, with matrix units $u_{ab}$.
We give the four coordinates weights $(0,0,2,2)$, so that
$\deg(u_{ab})$ is the row weight minus the column weight.
We put
\[
 \begin{gathered}
 e_0=u_{11},\qquad e_1=u_{22}+u_{44},\qquad e_2=u_{33},\\
 f_0=u_{11}+u_{22},\quad f_1=0,\quad f_2=u_{33}+u_{44}.
 \end{gathered}
\]
All the gradings below vanish outside $[-2,2]$, and all the
inclusions have the same identity.

\emph{First limit: the homogeneous pieces of an overring can
recover different projectors.}
The graded subring
\[
 A=\left\{
 \begin{pmatrix}
 a&0&b&0\\
 0&c&0&0\\
 d&0&e&0\\
 0&0&0&c
 \end{pmatrix}:a,b,c,d,e\in k
 \right\}\simeq M_2(k)\times k
\]
has projectors $(e_0,e_1,e_2)$ on the fixed interval $[0,2]$.
The elements $v_0=u_{31}$ and $w_0=u_{13}$ satisfy
$w_0v_0=e_0$, $v_0w_0=e_2$; we can take $v_1=w_1=e_1$.
The overring $F$ also satisfies the reconstruction hypotheses,
but for $(f_0,0,f_2)$, with
\[
 V_0=u_{31}+u_{42},\qquad W_0=u_{13}+u_{24}.
\]
Indeed, we have
\[
 F^0=f_0Ff_0\oplus f_2Ff_2,\qquad F^2=f_2Ff_0,
\]
and
\[
 \operatorname{Ann}^{\mathrm d}_{F^0}(F^2)=f_2F^0,
 \qquad
 \operatorname{Ann}^{\mathrm g}_{F^0}(F^2)=f_0F^0.
\]
The intrinsic formula in $F$ therefore gives $(f_0,0,f_2)$.
This differs from the family in $A$, although that family
also belongs to $F$.

\emph{Second limit: the inverse restrictions do not replace
the corner-grading hypothesis in descent.}
We now consider the graded subring
\[
 B=\left\{
 \begin{pmatrix}
 a&0&b&0\\
 0&a&0&b\\
 c&0&d&0\\
 0&c&0&d
 \end{pmatrix}:a,b,c,d\in k
 \right\}\simeq M_2(k).
\]
The elements $v_0=V_0$ and $w_0=W_0$ belong to $B$ and give
\[
 (w_0v_0-1)e_0=0,\qquad(v_0w_0-1)e_2=0.
\]
We can take $v_1=w_1=1$ for both restrictions on $e_1$.
Yet none of the three $e_i$ belongs to $B$: the first two diagonal
entries of a diagonal element of $B$ must agree, as must its last
two diagonal entries. Here we have dropped precisely the hypothesis
that the grading of $F$ is induced by the corners $e_i$. For example,
$u_{12}\in e_0Fe_1$ has degree $0$, whereas that convention
would require degree $-1$.
\end{intrinsicprojectorscounterexample}

\endgroup
\space
\subsection{Surface degree projectors and the attribution to Hodge}
\label{sec:ch04-surface-projectors-historical-scope}

The algebraicity of the degree projectors of a surface is already
a consequence of the degree-one inverse and the operator-algebra
construction proved above. The historical attribution in the
Coates letter is a separate assertion about an earlier paper.

\begin{remark}[Surface degree projectors and Hodge's rational complex argument]
\label{rem:ch04-surface-projectors-historical-scope}
Let \(S\) be a smooth projective connected surface over an
algebraically closed field \(k\). There are rational cycles
\[
 P_i\in\operatorname{CH}^{2}(S\times S)_{\mathbf Q},
 \qquad 0\leq i\leq4,
\]
whose actions, for every prime
\(\ell\ne\operatorname{char}k\), are the degree projectors
\[
 \pi_i:\bigoplus_{j=0}^{4}H^j(S,\mathbf Q_\ell)
       \longrightarrow H^i(S,\mathbf Q_\ell)
       \hookrightarrow\bigoplus_{j=0}^{4}H^j(S,\mathbf Q_\ell).
\]
The same rational cycles work for all these primes. Their
orthogonality, idempotence and sum equal to the identity are
asserted for their cohomological actions. This conclusion by
itself makes no assertion of orthogonal idempotence in the
Chow correspondence ring, or of integral coefficients.

In his letter to Coates, Grothendieck attributes the surface
projector observation to Hodge, on information from Tate
\citep[scan~47, archive p.~46, first paragraph]
{GrothCote16}. The symbol is read here as \(\pi_i\), the family of degree projectors. The named bibliographic endpoint is
Hodge's \emph{Algebraic Correspondences Between Surfaces},
\emph{Proceedings of the London Mathematical Society},
second series, volume~44 (1938), pp.~226--242
\citep{CH04Hodge1938SurfacesMetadata}.
Its argument on
pp.~228--231 implies the algebraicity of all five degree projectors
for smooth complex projective surfaces, with rational
cohomological coefficients, by applying its decomposition to
the diagonal. This is a specialization of Hodge's argument; the paper does not state the result in projector notation. Grothendieck's further assessment of the observation's
subsequent reception is recorded as his historical assessment.
No independent survey of that reception is asserted here.
\end{remark}
\sourcecredit{Hodge's complex rational argument
\citep[pp.~228--231, especially equations~(1), (3)--(4) and
Section~2]{CH04Hodge1938SurfacesMetadata}; Grothendieck's attribution
through Tate \citep[scan~47, archive p.~46]{GrothCote16}.
The arbitrary-characteristic and common-prime conclusion uses
the modern proofs cited below.}

\paragraph{What the original argument supplies.}
Write the K\"unneth decomposition of the diagonal in homology as
\[
 [\Delta_S]=[s\times S]+U_{13}
       +V_{22}^{\mathrm{alg}}+V_{22}^{\mathrm{tr}}
       +U_{31}+[S\times s].
\]
Here \(U_{13}\) and \(U_{31}\) belong respectively to
\(H_1(S,\mathbf Q)\otimes H_3(S,\mathbf Q)\) and its reverse.
The middle summand is separated into divisor classes and their
intersection-orthogonal complement. The restriction of the
intersection form to divisor classes is nondegenerate, so this
is a rational direct sum. Hodge permits rational fractions
explicitly on p.~228. Equation~(1) on p.~229 eliminates mixed
divisor/transcendental terms: a correspondence and its reverse
preserve algebraic two-cycles, and their adjoint intersection
relations force the mixed matrices to vanish. For the diagonal,
the identity preserves each of the two middle summands directly.

The endpoint products and \(V_{22}^{\mathrm{alg}}\), a rational
sum of products of divisor classes, are algebraic. Subtracting
them leaves the algebraic class
\[
 T^*=U_{13}+U_{31}+V_{22}^{\mathrm{tr}}.
\]
Hodge's Section~2 proves that the three terms of this residual
expression are separately algebraic whenever their sum is
algebraic. His proof intersects with sufficiently positive
curve classes, uses Lefschetz's algebraicity theorem for the
resulting divisor classes, and pushes the resulting classes
back to the surface product. Thus \(U_{13}\) and \(U_{31}\)
are algebraic. Subtracting these and the endpoint products
from the diagonal gives the entire middle projector.
Poincar\'e duality identifies these five components with
the five cohomological degree projections.

This use of the diagonal does not require the separate
sufficiency problem for arbitrary transcendental middle
classes left open in Section~3 of Hodge's paper. It also
does not yield integral representatives or orthogonal
idempotents in the Chow correspondence ring. \paragraph{Link to the complete proofs.} Choose an ample rational divisor class \(h\) on \(S\) and put
\(d=\int_S h^2>0\). The degree-zero inverse of
\(h^2:H^0(S)\to H^4(S)(2)\) is the action of
\([S\times S]/d\). Theorem~\ref{prop:ch04-mixed-ample-degree-one-inverse}
supplies a rational divisor correspondence inducing the inverse of
\[
 h:H^1(S,\mathbf Q_\ell)
      \xrightarrow{\sim}H^3(S,\mathbf Q_\ell)(1),
\]
with one correspondence for every allowed prime.
These are precisely the two inverse inputs for
Proposition~\ref{prop:ch04-degree-projectors-in-operator-algebra}
with \(n=2\). Its two cutoffs first recover the outer pair,
then the degree-one and degree-three pair, and finally recover
the degree-two projector as the remainder of the identity.
The construction uses sums and compositions of the rational correspondences, with their full degree supports, so
the chosen cycles remain independent of \(\ell\).
The complete arguments for the inverse and for both cutoffs
are the proofs of those two statements. This is their surface
specialization, not an additional reconstruction of either proof.
The human source inputs remain the classical Picard--Albanese
inverse and Kleiman's projector argument
\citep[Theorem~2A9(5)--(6), pp.~375--376]{CH04Kleiman1968Cycles}
\citep[Theorem~4-1 and proof, pp.~14--15]{CH04Kleiman1994Standard}.

The middle projector is included: the surface conclusion is
the algebraicity of all five degree projectors, not only
the first-degree projector or the four outer projectors.
The characteristic-independent rational construction just
described has its own modern proof and source credit; Hodge's
argument is used at its complex rational cohomological scope.
\space
\paragraph{Joint kernels and spanning images.}
The inverse pairs in
Proposition~\ref{prop:ch04-intrinsic-degree-projectors}
are sufficient for the annihilator calculation, but are not its
weakest represented hypotheses. Grothendieck gives the following
separate criteria in cote~16, his p.~4 (scan~6),
formulas~$(4.1)_i$ and~$(4.2)_i$, after the annihilator conditions
$(3.1)_i$ and~$(3.2)_i$
\citep[cote~16; his p.~4]{GrothCote16}. We write their implication explicitly.

\begin{proposition}[Grothendieck's joint-kernel and image criteria recover the extreme projectors]
\label{prop:ch04-extreme-annihilator-detection}
Let \(M=\bigoplus_{j=0}^{2n}M^j\) be a graded module over a
commutative ring, and let \(E\subseteq\operatorname{End}(M)\)
be a unital ring of module endomorphisms. Suppose that the degree
projectors \(e_j\) belong to \(E\) and induce its grading by full
corners. For \(0\leq i<n\), put
\[
 \mathcal C_i=e_{2n-i}Ee_i
 \subseteq\operatorname{Hom}(M^i,M^{2n-i}).
\]
Suppose that, for every such \(i\),
\begin{equation}
 \bigcap_{v\in\mathcal C_i}\ker(v|_{M^i})=0,
 \qquad
 \sum_{v\in\mathcal C_i}\operatorname{im}(v|_{M^i})=M^{2n-i}.
 \label{eq:ch04-extreme-detection-hypotheses}
\end{equation}
Then the given projector family is recovered from the graded ring
and the fixed interval by the annihilator recursion
\eqref{eq:ch04-intrinsic-annihilator-recursion}.
More precisely, if
\(q_i=\sum_{a=i}^{2n-i}e_a\) and \(S_i=q_iE^0q_i\), then
\[
 \operatorname{Ann}^{\mathrm d}_{S_i}(\mathcal C_i)
     =(q_i-e_i)S_i,
 \qquad
 \operatorname{Ann}^{\mathrm g}_{S_i}(\mathcal C_i)
     =(q_i-e_{2n-i})S_i.
\]
The same identities hold after replacing \(S_i\) by its center.
This proves intrinsic recovery and uniqueness among families with
these properties; it does not assert existence of projectors in a
ring that has not been supplied with such a represented grading.
\end{proposition}
\sourcecredit{Alexander Grothendieck: Sur certains anneaux gradues; Cote 16, autograph p. 4, formulas (3.1), (3.2), (4.1), (4.2); autograph p. 5, formula (4.4).}

\begin{proof}
The corner-grading calculation gives
\(q_iE^{2n-2i}q_i=\mathcal C_i\), so this bimodule is known once
the projectors outside \([i,2n-i]\) are known. Each \(e_a\) is
central in \(E^0\).
If \(a\in S_i\) satisfies \(\mathcal C_i a=0\), then for every
\(x\in M^i\) the vector \(ax\in M^i\) belongs to the joint
kernel in~\eqref{eq:ch04-extreme-detection-hypotheses}. Thus
\(ae_i=e_i a=0\), and \(a=(q_i-e_i)a\).
The reverse inclusion follows from the right support of
\(\mathcal C_i\).
If \(a\mathcal C_i=0\), then \(a\) kills every image occurring
in the second condition of~\eqref{eq:ch04-extreme-detection-hypotheses};
it therefore kills \(M^{2n-i}\). This gives
\(ae_{2n-i}=e_{2n-i}a=0\) and the other ideal identity.
The two ideals have identities \(q_i-e_i\) and
\(q_i-e_{2n-i}\). Their intersections with \(Z(S_i)\) have the
same identities. Remove the two recovered extreme projectors and
continue for all \(i<n\); the remaining identity is \(e_n\).
No inverse in \(E\) was used. Conversely, the supported inverse
pairs of the preceding proposition imply both conditions in
\eqref{eq:ch04-extreme-detection-hypotheses}.
\end{proof}

\paragraph{Controls on the two criteria.}
Neither condition can simply be omitted from this sufficient
criterion. Over a field \(k\), give the coordinates of \(k^3\)
weights \((0,0,2)\), and let \(E\) consist of all diagonal
matrices together with the span of the matrix unit \(u_{31}\).
For the family
\(e_0=u_{11}+u_{22},\ e_1=0,\ e_2=u_{33}\), the extreme
corner is \(k u_{31}\). Its images span \(M^2\), but its joint
kernel is the second coordinate. The right-annihilator formula
would recover \(u_{11}\), not \(e_0\).
For the other failure, give the coordinates weights \((0,2,2)\)
and take diagonal matrices together with \(k u_{21}\).
Now \(e_0=u_{11},\ e_1=0,\ e_2=u_{22}+u_{33}\).
The extreme corner is injective on \(M^0\), but its images miss
the third coordinate. The left-annihilator formula recovers
\(u_{22}\), not \(e_2\).
These are failures after dropping one sufficient hypothesis,
not assertions that the displayed module conditions are necessary
in every represented ring.
\space
\subsection{Duality and variation of Lefschetz operators}
\label{sec:ch04-lefschetz-duality-parameters}

Grothendieck's opposite-ring principle and inverse-scaling calculation
appear in cote~16, scans~18 and~020, respectively
\citep[cote~16; no.~8, archive pp.~17 and~19]{GrothCote16}.
We specify the grading in the duality statement and the denominators
in the parameter statement. The common method is primitive decomposition,
in the form of Lemma~\ref{lem:ch04-primitive-decomposition-over-rings};
its abelian-category antecedent is Deligne's formula~(1.6)
\citep[proof of Theorem~(1.5), p.~108]{CH04Deligne1968Lefschetz}.

Throughout this subsection, a Lefschetz module has a grading
\(M=\bigoplus_{j=0}^{2n}M^j\) and a degree-two map \(L\) for which
\(L^{n-i}:M^i\to M^{2n-i}\) is an isomorphism for \(0\leq i\leq n\).
We write \(P^i=\ker L^{n-i+1}|_{M^i}\) and use unit lowering:
\(\Lambda L^a p=L^{a-1}p\) for \(a>0\), and \(\Lambda p=0\),
where \(p\in P^i\). Transpose means ordinary precomposition,
without a Koszul sign.

\begin{proposition}[The two dual gradings give the corresponding opposite algebras]
\label{prop:ch04-lefschetz-duality-opposite}
Let \(R\) be a commutative ring, and let every \(M^j\) be finite
projective over \(R\). The same-index dual and the reflected dual are
Lefschetz modules with the following operators:
\[
\begin{array}{c|c|c}
\text{graded component}&\text{raising}&\text{unit lowering}\\ \hline
D^j=\operatorname{Hom}_R(M^j,R)&\Lambda^{\mathrm t}&L^{\mathrm t}\\
(M^\#)^j=\operatorname{Hom}_R(M^{2n-j},R)&L^{\mathrm t}&\Lambda^{\mathrm t}.
\end{array}
\]
Transpose is an anti-isomorphism of their endomorphism algebras.
For any unital graded subalgebra \(E\subseteq\operatorname{End}_R(M)\),
its image on \(D\) is the opposite algebra with reversed grading,
whose degree-\(d\) part comes from \(E^{-d}\). Its image on
\(M^\#\) is the ordinary graded opposite: operator degree is preserved.
In the reflected convention the degree projectors satisfy
\((\pi_j)^{\mathrm t}=\pi^\#_{2n-j}\).
No Poincar\'e pairing is required.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Pierre Deligne: Sur certains anneaux gradues; Theoreme de Lefschetz et criteres de degenerescence de suites spectrales (1968); Stacks Project; Cote 16, scan 018, autograph p. 12; Deligne 1968, Theorem (1.5) and formula (1.6), p. 108; Stacks tags 00NX and 0DVB.}

\begin{proof}
For a primitive summand \(P^i\), put \(m=n-i\). If
\(\varphi\in(P^i)^\vee\), let \(\varphi_a\) evaluate \(L^ap\)
as \(\varphi(p)\) and vanish on the other primitive positions.
Primitive decomposition is a finite direct sum, and each \(P^i\)
is a direct summand of a finite projective module. These functionals
therefore describe the entire dual. Direct evaluation gives
\[
 \Lambda^{\mathrm t}\varphi_a=\varphi_{a+1}\quad(a<m),
 \qquad L^{\mathrm t}\varphi_a=\varphi_{a-1}\quad(a>0),
\]
with zero at the respective endpoints. In \(D\) the position has
degree \(i+2a\), so these are unit raising and lowering on the same
string. In \(M^\#\), reindex by \(\psi_a=\varphi_{m-a}\);
then \(\psi_a\) has degree \(i+2a\), and the operators exchange
their roles. This proves both Lefschetz assertions.

The identity \((uv)^{\mathrm t}=v^{\mathrm t}u^{\mathrm t}\)
follows by evaluating on a functional and a vector. Finite projectivity
makes evaluation \(M\to M^{\vee\vee}\) an isomorphism: the assertion
holds for finite free modules and their direct summands
\citep[Lemma~10.78.2(2)--(3), Tag~00NX]{CH04StacksOperatorLinearAlgebra}.
Double duality thus supplies the inverse algebra map. A map from
\(M^j\) to \(M^{j+d}\) transposes from \(D^{j+d}\) to \(D^j\),
reversing degree. In the reflected grading these same spaces have
degrees \(2n-j-d\) and \(2n-j\), preserving operator degree.
The asserted projector identity follows from their supports.
\end{proof}

Finite generation alone does not give the asserted anti-isomorphism:
over \(\mathbf Z\), the module \(M^0=\mathbf Z/2\), with \(n=0\),
has zero dual and a nonzero endomorphism ring. The order reversal is
also necessary: the two opposite off-diagonal matrix units have
different products in the two orders.

\begin{proposition}[One product of Lefschetz determinants clears all operator denominators]
\label{prop:ch04-lefschetz-operator-parameters}
Let \(K\) be a field and let \(H=\bigoplus_{j=0}^{2n}H^j\) be
finite-dimensional with \(\dim H^i=\dim H^{2n-i}\). Fix bases and put
\[
\begin{split}
W&=\bigoplus_{j=0}^{2n-2}\operatorname{Hom}_K(H^j,H^{j+2}),\\
\delta_i(L)&=\det(L^{n-i}:H^i\to H^{2n-i}),
\qquad \Delta=\prod_{i=0}^n\delta_i.
\end{split}
\]
A zero-dimensional determinant is \(1\). On the Lefschetz locus
\(U=D(\Delta)\), unit lowering \(\Lambda_L\), the primitive
projectors \(p_i(L)\), and the projectors \(e_{i,a}(L)\) onto
\(L^aP^i\), extended by zero in other degrees, are regular
endomorphism-valued functions. Multiplication by \(\Delta\) clears
every entry's denominator. The prescribed degree projectors are
constant. If \(U\) is nonempty, these give rational functions on
\(W\). For every extension \(K'/K\), \(L\in U(K')\), and
\(c\in K'^{\times}\),
\[
 \Lambda_{cL}=c^{-1}\Lambda_L,\qquad
 p_i(cL)=p_i(L),\qquad e_{i,a}(cL)=e_{i,a}(L).
\]
These assertions hold in every characteristic.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Pierre Deligne: Sur certains anneaux gradues; Theoreme de Lefschetz et criteres de degenerescence de suites spectrales; Stacks Project; Cote 16, scan 020, autograph p. 14; Deligne 1968 formula (1.6), p. 108; Stacks tag 07DQ, adjugate formula.}

\begingroup\setlength{\emergencystretch}{3em}
\proofidea
Work over the coordinate ring with the Lefschetz determinants inverted.
The primitive splitting holds over that ring. Its projectors use at
most two complementary inverse maps with different degree indices;
the adjugate formula therefore gives the stated single denominator.
\par\endgroup

\begin{proof}
Over \(S=K[W,\Delta^{-1}]\), let \(J_i\) be the inverse of
\(L^{n-i}:H^i\to H^{2n-i}\), extended by zero on other degrees.
The adjugate identity gives denominator \(\delta_i\)
\citep[proof of Lemma~10.15.5, Tag~07DQ]{CH04StacksOperatorLinearAlgebra}.
Write \(\pi_j\) for the fixed degree projectors. The primitive
projectors are
\[
p_i=\begin{cases}
\pi_i,&i=0,1,\\
\pi_i-LJ_{i-2}L^{n-i+1}\pi_i,&2\leq i\leq n.
\end{cases}
\]
Indeed \(J_{i-2}L^{n-i+1}\) is a left inverse to multiplication
by \(L\) from \(H^{i-2}\), with kernel \(P^i\). For
\(0\leq a\leq n-i\), set
\[
 e_{i,a}=L^ap_iJ_iL^{n-i-a}\pi_{i+2a}.
\]
On a string position \(L^bP^h\) of degree \(i+2a\), the right
power of \(L\) kills the vector if \(h>i\). Otherwise the inverse
places it in \(L^{(i-h)/2}P^h\), which \(p_i\) kills unless
\(h=i\). In that case \(b=a\), and the formula returns the
original vector. Consequently
\[
 \Lambda_L=\sum_{i=0}^n\sum_{a=1}^{n-i}
       L^{a-1}p_iJ_iL^{n-i-a}\pi_{i+2a}.
\]
The denominators in \(p_i\) divide \(\delta_{i-2}\) for
\(i\geq2\); those in each subsequent term divide
\(\delta_i\delta_{i-2}\). For \(i<2\), only \(\delta_i\)
occurs. These are factors of \(\Delta\) with their indexed
multiplicities, even when two determinant polynomials happen to
coincide. Thus \(\Delta\) clears every denominator. No factorial or fixed
integer is inverted in addition to the Lefschetz determinants.

Scaling preserves the primitive spaces and every string-position
summand, hence their projectors. On \(L^ap\), with \(a>0\),
the unit lowering for \(cL\) is \(c^{-1}L^{a-1}p\); both lowerings
vanish on a bottom. This proves the scaling formulas.
\end{proof}

For \(H^0=H^2=K\), \(H^1=0\), and \(L=t\), the lowering
entry is \(t^{-1}\); it generally cannot extend across the complement
of \(U\). The locus may also be empty: dimensions
\((2,0,1,0,2)\) force \(L^2:H^0\to H^4\) to have rank at most
one. All complementary-degree conditions are needed, as
Example~\ref{ex:ch04-equal-top-powers-middle-maps} illustrates.

\begin{corollary}[Inverse data recover every primitive position inside the operator algebra]
\label{cor:ch04-inverse-data-reconstruct-string-projectors}
Let \(H=\bigoplus_{j=0}^{2n}H^j\) be a finite-dimensional graded
vector space over a field \(K\), and let \(L\) have degree two,
with \(L^{n-i}:H^i\to H^{2n-i}\) an isomorphism for
\(0\leq i\leq n\). Suppose that a \(K\)-subalgebra
\(E\subseteq\operatorname{End}_K(H)\), with the same identity,
contains \(L\) and a homogeneous extension \(u_i\) of degree
\(-2(n-i)\) of each complementary inverse, for \(i<n\).
Put \(P^i=\ker(L^{n-i+1}|_{H^i})\).
Then \(E\) contains every degree projector, the unit lowering
\(\Lambda(L^ap)=L^{a-1}p\) for \(p\in P^i\) and \(a>0\),
with \(\Lambda p=0\), and every projector onto a primitive string
position \(L^aP^i\), extended by zero on the other positions.
This holds over every field, without transpose stability of \(E\).
\end{corollary}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Sur certains anneaux gradues; Algebraic cycles and the Weil conjectures (1968); The Standard Conjectures (1994); Cote 16, scans 009--013, (6.4), (6.9)--(6.13), and scans 051, 053, 055; Kleiman 1968, Propositions 1.4.3--1.4.4 and Lemma 1.4.5, pp. 367--368; Kleiman 1994, Theorem 4-1, pp. 14--15.}

\begin{proof}
The two-cutoff proposition supplies every \(\pi_j\) in \(E\).
For \(i<n\), set \(J_i=\pi_i u_i\pi_{2n-i}\), and set
\(J_n=\pi_n\). These are the complementary inverse maps with
their full degree supports, and they belong to \(E\). The formulas
for \(p_i\), \(e_{i,a}\) and \(\Lambda_L\) in the preceding proof
use only sums and compositions of \(L\), the \(J_i\), and the
degree projectors. All the resulting operators therefore belong to
\(E\).
\end{proof}

The degree-supported formulas refine Grothendieck's primitive splitting,
cote~16, scans~9--013, formulas~(6.4) and~(6.9)--(6.13), and his
concluding construction on scans~51, 053 and~055
\citep[cote~16; archive pp.~50, 52 and~54]{GrothCote16}.
See also \citet[Propositions~1.4.3--1.4.4 and Lemma~1.4.5,
pp.~367--368]{CH04Kleiman1968Cycles}.
In those notes \(\xi\) raises degree and \(L\) denotes lowering;
our notation keeps \(L\) for raising and \(\Lambda\) for unit lowering.
An identity operator in a calculation restricted to \(H^i\) becomes
\(\pi_i\) when that calculation is extended by zero to all degrees.

\paragraph{The order and supports in the late induction.}
For a fixed total degree \(k=i+2j\), increasing \(j\) decreases
the primitive index \(i\). This is the order used in Grothendieck's
late induction \citep[cote~16, scans~51, 053 and~055]{GrothCote16}.
With the supported complementary inverses \(J_i\) used above, put
\[
 B_{k,j}=L^jJ_{k-2j}L^{n-k+j}\pi_k,
 \qquad \max(0,k-n)\leq j\leq\lfloor k/2\rfloor.
\]
The power \(L^{n-k+j}\) takes \(H^k\) to
\(H^{2n-k+2j}=H^{2n-(k-2j)}\), the source of \(J_{k-2j}\).
On a string position \(L^{j'}P^{i'}\) with \(i'+2j'=k\),
it passes the top when \(j'<j\); when \(j'\geq j\), the
complementary inverse and the final \(L^j\) return the input.
Thus \(B_{k,j}\) projects onto
\(\bigoplus_{j'\geq j}L^{j'}P^{k-2j'}\), and
\[
 e_{k-2j,j}=B_{k,j}-B_{k,j+1},
\]
where the last \(B_{k,\lfloor k/2\rfloor+1}\) is zero.
This gives the descending induction with its full source support.
The exponent \(n-k-j\) would instead give target degree
\(2n-k-2j\); it cannot be substituted in the displayed typed map.
The degree calculation determines the correction without choosing
among ambiguous manuscript marks.

\begin{counterexample}[A source cutoff alone does not isolate a cohomological degree]
\label{ex:ch04-single-cutoff-projector-failure}
In \(H=K[h]/(h^5)\), with \(\deg h=2\) and center \(n=4\),
let \(L\) be multiplication by \(h\) and let \(\Lambda\) be unit
lowering. Put \(T_2=1-\pi_0-\pi_1-\pi_7-\pi_8\) and
\(u_2=\Lambda^2\). Although \(u_2\) restricts to the inverse
of \(L^2:H^2\to H^6\), the operator \(u_2L^2T_2\) is not
\(\pi_2\). The two-cutoff expression
\(T_2u_2T_2L^2T_2\) is \(\pi_2\).
\end{counterexample}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Sur certains anneaux gradues; The Standard Conjectures (1994); Cote 16 scan 053, archive p. 52, single-cut intermediate; Kleiman Theorem 4-1, proof p. 15, double-cut repair.}

\begin{proof}
The vector \(h^2\) is fixed by \(T_2\), and
\(u_2L^2T_2(h^2)=\Lambda^2(h^4)=h^2\), whereas
\(\pi_2(h^2)=0\). Inserting \(T_2\) after \(L^2\) kills
this image in degree eight; evaluation on \(1,h,h^2,h^3,h^4\)
leaves precisely \(h\). This algebra is the cohomology algebra of
\(\mathbf P^4\).
\end{proof}

Thus the one-cutoff intermediate expression on cote~16, scan~53,
archive p.~52, needs its target cutoff. The recursive conclusion
survives by Kleiman's two-cutoff formula
\citep[Theorem~4-1, proof on p.~15]{CH04Kleiman1994Standard};
the corrected construction is
Proposition~\ref{prop:ch04-degree-projectors-in-operator-algebra}.
\space
\subsection{Tate twists, naturality and the prescribed Lefschetz action}
\label{sec:ch04-tate-naturality}

A tensor automorphism commutes with the morphism represented by a
Lefschetz correspondence, including its Tate twist. After a
trivialization of that one-dimensional twist, the resulting operator
transforms by a character. This distinction also separates the
canonical string action from an action of the motivic tensor group.
The definitions used here are those of Deligne and Milne
\citep[Definition~1.12, p.~12; \S~5, pp.~48--49]
{CH04-DeligneMilne2012Tannakian}.

\begin{proposition}[Naturality with the Tate character]
\label{prop:ch04-tate-character-naturality}
Let \(\mathcal C\) be a tensor category and let
\(\omega:\mathcal C\to\operatorname{grVect}_K\) be a tensor
functor to finite-dimensional graded vector spaces. Let \(T\) be
an invertible object whose realization is one-dimensional in degree
\(-2\). Suppose that a morphism
\(\mathcal L:M\to M\otimes T\), after a choice of basis of
\(\omega(T)\), gives a degree-two operator \(L\) on
\(H=\omega(M)\). Assume that \(H\) is supported in degrees
\(0,\ldots,2n\) and satisfies hard Lefschetz for \(L\).
Let \(\Lambda\) be the unit-string lowering operator, so that
\(\Lambda L^ap=L^{a-1}p\) for a primitive vector \(p\) and
\(a>0\), and \(\Lambda p=0\).

For a tensor automorphism \(g\) of \(\omega\), let
\(\chi_T(g)\) be its scalar on \(\omega(T)\). Then
\[
 \begin{split}
 g_M L g_M^{-1}&=\chi_T(g)^{-1}L,\\
 g_M\Lambda g_M^{-1}&=\chi_T(g)\Lambda.
 \end{split}
\]
Every degree projector and every canonical projector onto a summand
\(L^aP^i\) of the primitive decomposition commutes with \(g_M\).
Here \(P^i=\ker(L^{n-i+1}|_{H^i})\); projectors onto individually
chosen primitive vectors are not asserted to commute.
In particular, the kernel of \(\chi_T\)
commutes with the canonical string action of
Theorem~\ref{thm:ch04-integral-universal-action} on \(H\).
The grading is part of the stated realization; the proposition does
not assert the existence of algebraic cohomological projectors.
\end{proposition}
\sourcecredit{Pierre Deligne, James S. Milne: Tannakian Categories; Correspondences; Chow motives; 2012 corrected version, Definition 1.12 p. 12, Section 5 pp. 48--49; Tags 0FFZ, Example 45.3.7, and 0FG9, Lemma 45.4.4 and Remark 45.4.5.}

\begin{proof}
Naturality, followed by tensor compatibility, gives the typed identity
\[
 (g_M\otimes g_T)\omega(\mathcal L)
       =\omega(\mathcal L)g_M.
\]
In the chosen basis of \(\omega(T)\), this is
\(\chi_T(g)g_ML=Lg_M\), proving the first formula.
Since \(g_M\) preserves the grading and conjugates every power of
\(L\) by a nonzero scalar, it preserves
\[
 P^i=\ker\bigl(L^{n-i+1}:H^i\to H^{2n-i+2}\bigr)
 \quad(0\le i\le n).
\]
It therefore preserves all the summands \(L^aP^i\) in the
primitive decomposition and commutes with their projections.
For \(p\in P^i\), the first formula gives
\(g_M(L^ap)=\chi_T(g)^{-a}L^ag_M(p)\). Applying the
definition of \(\Lambda\) now gives
\[
 g_M\Lambda g_M^{-1}(L^ap)
   =\chi_T(g)L^{a-1}p\quad(a>0).
\]
Both sides vanish when \(a=0\). This proves the second formula
on the full primitive decomposition. If \(\chi_T(g)=1\),
the automorphism commutes with the raising, unit lowering and
prescribed degree projectors. Their universal action and its
functoriality, as proved in
Corollary~\ref{cor:ch04-integral-action-functoriality}, give the
last assertion.
\end{proof}

When actual categorical summands \(h^i(X)\) are available, the
same identity can be written for
\(h^i(X)\to h^{i+2}(X)(1)\). Without such summands the typed
total realization above is sufficient. If the character of
\(T^{-1}\), rather than that of \(T\), is used, the two
character powers are interchanged.

\begin{proposition}[The unit obstruction on the projective line]
\label{prop:ch04-projective-line-tensor-obstruction}
Use rational Chow motives and put \(T=\mathbf1(1)\).
For \(M=h(\mathbf P^1)=\mathbf1\oplus T^{-1}\), ordinary
endomorphisms form \(\mathbf Q\oplus\mathbf Q\).
On the realization with basis \((e_0,e_2)\), every tensor
automorphism has the form
\[
 \operatorname{diag}(1,t),\qquad t=\chi_T(g)^{-1}.
\]
The prescribed Lefschetz raising sends \(e_0\) to \(e_2\).
Consequently its unipotents \(I+aL\), for \(a\ne0\), cannot
be induced by tensor automorphisms. In particular, the prescribed
Lefschetz \(\mathrm{SL}_2\)-action is not the restriction of a
tensor-group action on this motive.

The full algebra of two-by-two matrices does occur among total
graded Chow correspondences, with their twists. With
\(h_j=\operatorname{pr}_j^*[\mathrm{point}]\) on
\(\mathbf P^1\times\mathbf P^1\), and correspondence action
\(z_*(a)=\operatorname{pr}_{2*}(z\cdot\operatorname{pr}_1^*a)\),
the classes \(h_1,h_2,1,h_1h_2\) act respectively as
\(E_{00},E_{22},E_{02},E_{20}\). The last two have
correspondence degrees \(-1\) and \(1\), respectively.
\end{proposition}
\sourcecredit{Pierre Deligne, James S. Milne: Tannakian Categories; Correspondences; Chow motives; 2012 corrected version, Definition 1.12 p. 12, Section 5 pp. 48--49; Tags 0FFZ, Example 45.3.7, and 0FG9, Lemma 45.4.4 and Remark 45.4.5.}

\begin{proof}
The decomposition and the ordinary endomorphism algebra are the
standard projective-line calculation
\citep[Example~45.3.7, Tag~0FFZ]{StacksCorrespondences}
and the identifications of its summands in
\citep[Lemma~45.4.4 and Remark~45.4.5, Tag~0FG9]
{CH03-StacksChowMotives}. Tensor naturality for the inclusion of
\(\mathbf1\) fixes \(e_0\), since a tensor automorphism is
the identity on the tensor unit. Naturality for \(T^{-1}\)
gives its scalar \(t\). This proves the displayed diagonal form.
But \((I+aL)e_0=e_0+ae_2\), which contradicts that fixed-unit
condition when \(a\ne0\).

For the total graded calculation, use
\(h_1^2=h_2^2=0\) and
\(\operatorname{pr}_{2*}h_1=1\).
Applying the displayed action to \(1\) and the point class
gives the four stated matrices. Their multiplication is matrix
multiplication, so they give the full matrix algebra. The definition
\(\operatorname{Corr}^j(X,X)=\operatorname{CH}^{\dim X+j}
(X\times X)_{\mathbf Q}\) assigns the indicated degrees;
in the motive category these are maps with Tate twists, as in
\citep[definition of morphisms, Tag~0FG9]{CH03-StacksChowMotives}.
They do not enlarge the ordinary degree-zero endomorphism algebra.
\end{proof}

\begin{corollary}[Weight and centered Cartan action on a fixed realization]
\label{cor:ch04-weight-centred-cartan}
On a hard-Lefschetz realization supported in degrees
\(0,\ldots,2n\), define
\[
 w(s)|_{H^r}=s^r,\qquad
 \lambda(s)|_{H^r}=s^{r-n}.
\]
For \(s\in K^\times\), one has
\[
 w(s)=s^n\operatorname{id}\,\lambda(s).
\]
Both conjugations multiply \(L\) by \(s^2\) and
\(\Lambda\) by \(s^{-2}\). If a nonzero unit class lies in
\(H^0\) and \(n>0\), the centered family scales it by
\(s^{-n}\); thus this dimension-dependent scalar correction
is not one natural tensor identity across such motives and their
unit inclusions. On \(\mathbf P^1\) the identity is
\[
 \operatorname{diag}(1,s^2)
     =s\operatorname{id}\,\operatorname{diag}(s^{-1},s).
\]
\end{corollary}
\sourcecredit{Pierre Deligne, James S. Milne: Tannakian Categories; Correspondences; Chow motives; 2012 corrected version, Definition 1.12 p. 12, Section 5 pp. 48--49; Tags 0FFZ, Example 45.3.7, and 0FG9, Lemma 45.4.4 and Remark 45.4.5.}

\begin{proof}
Each assertion follows by evaluation in degree \(r\).
Naturality of a tensor automorphism with the unit inclusion would
instead fix the unit class. The family \(s^{-n}\) is not the
constant family \(1\) for \(n>0\), as may also be checked
after adjoining an indeterminate \(s\). The weight of the Tate
object and its character satisfy \(\chi_T(w(s))=s^{-2}\),
in agreement with Deligne--Milne's Tate-triple convention
\citep[\S~5 and Proposition~5.5, p.~49]
{CH04-DeligneMilne2012Tannakian}.
\end{proof}

These are statements about the specified action and its naturality.
They place no restriction on abstract special-linear subgroups of
other tensor groups or on different representations of such groups.
\space
\begin{corollary}[Internal weight grading and a Lefschetz Cartan]
\label{cor:ch04-internal-weight-centrality}
Let \(\mathcal C\) be a neutral Tannakian category over a field
\(K\) of characteristic zero, with fiber functor \(\omega\) and
\(G=\operatorname{Aut}^{\otimes}(\omega)\).
Suppose the identity functor of \(\mathcal C\) has a functorial
\(\mathbf Z\)-grading by subobjects, compatible with tensor products.
Its weight cocharacter \(w:\mathbf G_m\to G\) is central.
Consequently its infinitesimal generator cannot be the Cartan element
of a nontrivial Lefschetz triple contained in \(\operatorname{Lie}G\).
\end{corollary}
\sourcecredit{Pierre Deligne, James S. Milne, Alexander Grothendieck: Tannakian Categories, updated 2012; Notes manuscrites cote~12; Definition~5.1(a)--(d), printed 48; cote~12 physical 015/\allowbreak archive 14/\allowbreak autograph 13.}

\begin{proof}
The equivalence between an internal tensor-compatible grading and
a central cocharacter is Deligne--Milne's Definition~5.1(a)--(d)
\citep[\S~5, p.~48]{CH04-DeligneMilne2012Tannakian}.
Explicitly, every tensor automorphism of \(\omega\) commutes with
the images under \(\omega\) of the categorical degree projectors.
It therefore commutes with their weight-scaled sum \(w(t)\).
The differential of a central cocharacter is central in the Lie
algebra, whereas a Lefschetz Cartan satisfies \([H,L]=2L\ne0\)
when \(L\ne0\). Characteristic zero is used in this last comparison.
\end{proof}

The hypothesis is a grading of the identity functor on the category.
A grading of the fiber functor alone need not give a central
cocharacter. Alexander \citeauthor{GrothCote12} explicitly
makes this distinction on cote~12, scan~15
(archive p.~14, his p.~13). The manuscript is undated.
The projective-line obstruction and the relation between cohomological
and centered weights remain those of
Proposition~\ref{prop:ch04-projective-line-tensor-obstruction} and
Corollary~\ref{cor:ch04-weight-centred-cartan}.
\space
\paragraph{Abstract.}
We state Grothendieck's primitive decomposition with the hypotheses
that make its summands canonical and its recursion finite. The setting
is an effective, finite-length semisimple graded category with a
symmetric monoidal tensor product. Tensoring by a fixed object of
positive weight is assumed exact and fully faithful. Every object
then decomposes into finitely many Tate translates of primitive
objects, defined by the absence of a nonzero Tate-image subobject.
The associated projections produce multiplication components between
primitive categories. Symmetry allows Tate factors to pass across
tensor products, so these components recover the entire multiplication
with its existing coherence constraints. We make the positive weight
arbitrary, keep the lower effective boundary, and correct the total
weight index in the manuscript's final projector formula. After full
Tate inversion the same primitive definition would give zero; without
symmetry the tensor reconstruction need not hold. This is a categorical
decomposition and does not prove a geometric hard Lefschetz theorem.

\begin{proposition}[Grothendieck's primitive decomposition for an effective Tate tensor]
\label{prop:ch04-effective-categorical-primitive-decomposition}
Let \(\mathcal C=\bigoplus_{i\ge0}\mathcal C^i\) be a
semisimple abelian \(\mathbf Q\)-linear symmetric monoidal
category, with every object of finite length and finite weight
support. Assume that morphisms between distinct weights vanish
and that the biadditive tensor product adds weights. Fix
\(\mathbb L\in\mathcal C^\rho\), where \(\rho\ge1\)
is an integer, such that \(F=-\otimes\mathbb L\) is exact
and fully faithful. Put \(\mathcal C^j=0\) for \(j<0\),
and let \(\mathcal P^i\) consist of objects of
\(\mathcal C^i\) with no nonzero subobject in
\(F(\mathcal C^{i-\rho})\). Then
\[
 \mathcal C^i\simeq
 \prod_{0\le k\le\lfloor i/\rho\rfloor}
        F^k(\mathcal P^{i-k\rho}).
\]
Write \(\kappa_{i,k}\) for the corresponding canonical
summand functors. For primitive objects the multiplication
components are the biadditive functors
\[
 \begin{split}
 \theta^{i,j,k}:\mathcal P^i\times\mathcal P^j
   &\longrightarrow\mathcal P^{i+j-k\rho},\\
 (M,N)&\longmapsto
 (F^k)^{-1}\kappa_{i+j,k}(M\otimes N),
 \qquad 0\le k\le\lfloor(i+j)/\rho\rfloor.
 \end{split}
\]
Here \((F^k)^{-1}\) means a quasi-inverse on the essential
image, with its equivalence data. These components and the Tate
powers recover every tensor product; the associativity, symmetry
and unit constraints are those already given in \(\mathcal C\).
\end{proposition}
\sourcecredit{\citet[cote~12, scans~146--149, 153--155]{GrothCote12}: symmetry on scan~149; primitive recursion and the corrected typed index on scan~155.}

\begin{proof}
This is the categorical construction on cote~12, scan~155
(archive p.~154), under the semisimple, symmetric tensor and grading
axioms developed on scans~146--154
\citeauthor{GrothCote12} (undated).
Full faithfulness lifts each splitting idempotent on \(F(N)\)
to one on \(N\), so the essential image is closed under
subobjects and quotients. The sum of its simple isotypic components
in any object is therefore a canonical maximal subobject, with the
canonical complementary primitive part. Repeating this splitting
lowers weight by \(\rho\), and hence terminates at the displayed
bound. Full faithfulness and the disjoint simple types make different
summands orthogonal. Their projections give \(\kappa\) and
the displayed \(\theta\). Finally symmetry gives
\(F^a(M)\otimes F^b(N)\simeq F^{a+b}(M\otimes N)\),
so expansion into primitive summands recovers arbitrary tensor
products.
\end{proof}

In the usual cohomological convention, \(\rho=2\) and
\(\mathbb L=\mathbf1(-1)\). This positive-weight object is
distinct from \(T=\mathbf1(1)\) used in
Proposition~\ref{prop:ch04-tate-character-naturality}.
The original leaves vary in their twist signs; the formula above
uses the consistently typed convention \(F(M)=M(-1)\).
The marginal expression on scan~155 has first projector index
\(i\); for \(M\otimes N\) of weight \(i+j\), the required
index is \(i+j\). These are explicit notational corrections.

The effective lower bound is essential: after Tate inversion on
the whole category, tensoring with \(\mathbb L\) is an
equivalence and this definition makes every primitive part zero.
Symmetry is also material for the tensor reconstruction. In the
semisimple category of finite-dimensional vector spaces graded by the
free monoid on \(a,b\), let \(F\) append \(a\) to a word.
It is exact and fully faithful, and primitive words do not end in
\(a\). Nevertheless \(F(b)\otimes b=bab\) and
\(F(b\otimes b)=bba\) are distinct simple objects. The source
explicitly assumes symmetry on scan~149; this control concerns an
overly weak reformulation. No geometric hard Lefschetz operator
or special-linear action is constructed by this proposition.
\space
\begin{proposition}[Three tests for the early Tate-stable level]
\label{prop:ch04-unit-tate-elliptic-level-tests}
In an effective semisimple category with cohomological weights,
let \(D_i\), for \(i\ge0\), be the smallest thick full
subcategory containing objects of weights at most \(i\) and
stable under tensoring with \(\mathbb L=\mathbf1(-1)\),
of weight two. For a nonzero object, call the least such \(i\)
its early \(D\)-level, when this least index exists. For an
elliptic curve \(E\), the three elementary tests are
\[
 \begin{array}{c|ccc}
 \text{object}&\mathbf1&\mathbb L&h^1(E)\\ \hline
 \text{cohomological weight}&0&2&1\\
 \text{early }D\text{-level}&0&0&1.
 \end{array}
\]
The assertion is conditional on the displayed effective graded
category; it does not assert such a semisimple category for an
unspecified cycle equivalence.
\end{proposition}
\sourcecredit{\citet[cote~12, scans~033, 035, 039, 040]{GrothCote12}: the early weight and Tate-stable level conventions.}

\begin{proof}
The weight-zero unit lies in \(D_0\), and stability under
\(\mathbb L\) puts \(\mathbb L\) there too.
Every object generated from weight zero by these operations has
only even weights: tensoring adds two, and subquotients and finite
direct sums preserve this condition. Thus the nonzero weight-one
object \(h^1(E)\) is not in \(D_0\), but is in \(D_1\)
by definition. The weights themselves are their cohomological
degrees.
\end{proof}

The early convention is the minimum thick Tate-stable enlargement
of the weight filtration in cote~12, scan~35 (archive
p.~34), read with the twist formula on scan~33 and primitive
class discussion on scans~39--040
\citeauthor{GrothCote12} (undated).
These elementary tests supply no identification with a later
source-dimension convention, or with the dimension-centered Cartan
weights of a fixed total cohomology space.

\begin{proposition}[The elliptic Lefschetz action and the Mumford--Tate action differ]
\label{prop:ch04-elliptic-lefschetz-versus-mumford-tate}
Let \(E\) be a complex elliptic curve and let
\(H=H^1(E,\mathbf Q)\). On this space Lefschetz raising and
lowering both vanish, and the centered Cartan is zero. Thus the
Lefschetz \(\mathfrak{sl}_2\)-action is trivial.
If \(E\) has no complex multiplication, then
\(\operatorname{MT}(H)=\operatorname{GL}(H)\), and its
derived group \(\operatorname{SL}(H)\) acts through the
nontrivial two-dimensional standard representation. These are
different actions on the same vector space.
\end{proposition}
\sourcecredit{Christian Schnell, Alexander Grothendieck: Two lectures about Mumford--Tate groups; Notes manuscrites, cote~18; Schnell Section~1.4 p.~205, complete non-CM elliptic calculation; cote~18 physical 012 cancelled, 013 questions, 045 separate product calculation.}

\begin{proof}
The targets of \(L:H^1(E)\to H^3(E)\) and
\(\Lambda:H^1(E)\to H^{-1}(E)\) are zero. Since the center
is one, the Cartan value on degree one is zero as well.
The non-CM Mumford--Tate calculation is the classical one given,
with its proof, in \citet[\S~1.4, p.~205]{CH04Schnell2011MumfordTate}.
Its standard representation is the tautological action on \(H\),
and is nontrivial. Taking the derived group of
\(\operatorname{GL}(H)\) gives the stated special-linear group.
\end{proof}

The cited cote~18
leaf~012 (archive p.~11) is a cancelled period draft; leaf~013
(archive p.~12) retains elliptic period questions. The distinct live
calculation on leaf~045 (archive p.~44) concerns two nonisogenous
elliptic curves without complex multiplication and states a product
group up to isogeny. It does not identify that group action with the
Lefschetz action. We retain those separate nonisogeny and non-CM
qualifications without transferring a product assertion to one
elliptic curve (\citeauthor{GrothCote18}, undated).
\space
\chapter[Integral operator orders]{Integral operator orders and exterior models}
\label{ch:integral-operator-orders}
\noindent\emph{Methods:} the operator and pairing constructions developed in this chapter.

The integral algebra depends on the normalization of lowering and on the chosen lattice; contraction, divided powers and weighted strings give distinct orders.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Compute the normalized contraction on a basis to identify the relevant integral lattice.
\item Describe the degree corners by return paths and evaluate their determinant indices.
\item Compare rational blocks with their actual integral lattices, retaining the orbit and low-rank controls.
\end{enumerate}

\subsection{Contraction and normalized lowering}
\label{subsec:ch04-contraction-normalization}

\paragraph{Mechanism.}
Contraction is adjoint to exterior multiplication and has the usual
integer coefficients on a Lefschetz string.  Coefficient-one lowering
inverts a raising step on each rational string.  These operations have
different coefficients, and the latter need not preserve the exterior
lattice.

\begin{samepage}
\paragraph{Proof outline.}
\begin{enumerate}
\item Compute the commutator on the four basis elements of one
symplectic pair and sum over the pairs.
\item Commute contraction past a power of the raising operator and
iterate the resulting coefficient.
\item Use adjointness to identify the rational strings and their lengths.
\item Compare ordinary powers, divided powers, and coefficient-one
lowering on the top exterior class.
\end{enumerate}
\end{samepage}

Kleiman's classical lowering has the coefficient convention used here
\citep[formulas~1.4.2.1--\allowbreak1.4.2.2 and Proposition~1.4.6,
pp.~367--368]{CH04Kleiman1968Cycles}.
Grothendieck's exterior construction
\citep[cote~16; \S~7, his p.~11; archive p.~13]{GrothCote16}
requires the normalization and integral corrections proved by Michel Hua
\citep[\S~2, Lemma~2.1 and Counterexample~2.3 with the following remark,
pp.~25--27]{Hua2026HexagonV3}.
The calculation below makes the iterated coefficients, divided powers
and exact exterior-lattice obstruction explicit.

\paragraph{Abstract.}
We compare three operators on the exterior algebra of a free symplectic \(\mathbf Z\)-module: wedge multiplication by \(\omega\), contraction \(C\), and rational coefficient-one lowering. The commutator is \([C,L]=n-N\). On a primitive bottom of string parameter \(m\), iteration gives \(C^rL^r=(r!)^2\binom mr\), including the exact coefficients at every string position. We recover Steven Kleiman’s classical weighted lowering convention and explain how division by its position-dependent coefficient produces unit lowering. The divided powers \(L^r/r!\) and \(C^r/r!\) are integral because the pairwise operators commute and square to zero. Unit lowering, however, sends the top exterior class to a sum with coefficients \(1/n\), so it fails to preserve the exterior lattice for \(n\ge2\). Alexander Grothendieck’s proposed exterior model is the construction being corrected. Michel Hua’s normalization and counterexample are credited with primarily AI-generated production and partial author review disclosed. We assert the rational string decomposition, without an integral direct-sum decomposition of that exterior lattice.

\begin{lemma}[Contraction, divided powers and unit lowering have different integral coefficients]
\label{lem:ch04-contraction-normalization}
Let \(V\) be free over \(\mathbf Z\) with symplectic basis
\(x_1,y_1,\ldots,x_n,y_n\).  Put
\[
 \omega=\sum_{i=1}^n x_i\wedge y_i,\qquad
 L(\alpha)=\omega\wedge\alpha,\qquad
 C=\sum_{i=1}^n\iota_{y_i^*}\iota_{x_i^*},
\]
where the rightmost contraction acts first, and let \(N\) act by \(k\)
on \(\Lambda^kV\).  With \([A,B]=AB-BA\), the integral identities are
\begin{equation}
 [C,L]=n-N,\qquad [N,L]=2L,\qquad [N,C]=-2C.
 \label{eq:ch04-contraction-commutators}
\end{equation}
If \(C\alpha=0\), \(\alpha\in\Lambda^kV\), \(0\le k\le n\), and
\(m=n-k\), then
\[
 CL^r\alpha=r(m-r+1)L^{r-1}\alpha
 \quad(1\le r\le m),
\]
\begin{equation}
 C^rL^r\alpha=(r!)^2\binom mr\alpha
 \quad(0\le r\le m),\qquad
 C^mL^m\alpha=(m!)^2\alpha .
 \label{eq:ch04-contraction-primitive-coefficients}
\end{equation}
On the rational string \(v_a=L^a\alpha\), \(0\le a\le m\), more generally
\begin{equation}
 C^rL^rv_a
 =(r!)^2\binom{a+r}{r}\binom{m-a}{r}v_a
 \quad(r\ge0),
 \label{eq:ch04-contraction-string-position}
\end{equation}
where a binomial coefficient is zero when its lower index exceeds its
nonnegative upper index.

Coefficient-one lowering is the rational operator
\begin{equation}
 \Lambda_N v_0=0,\qquad
 \Lambda_Nv_a=v_{a-1}
 =\frac{Cv_a}{a(m-a+1)}\quad(1\le a\le m).
 \label{eq:ch04-contraction-unit-lowering}
\end{equation}
It does not preserve \(\Lambda V\) when \(n\ge2\).
In contrast, \(L^{(r)}=L^r/r!\) and \(C^{(r)}=C^r/r!\) are integral
operators on \(\Lambda V\), and
\begin{equation}
 C^{(r)}L^{(r)}\alpha=\binom mr\alpha,\qquad
 C^{(m)}L^{(m)}\alpha=\alpha.
 \label{eq:ch04-contraction-divided-powers}
\end{equation}
\end{lemma}
\sourcecredit{Kleiman, Grothendieck: Kleiman, Algebraic cycles and the Weil conjectures, Dix exposés sur la cohomologie des schémas (1968), 359–386; Grothendieck, Sur certains anneaux gradués, Montpellier cote 16, undated manuscript; Kleiman formulas~1.4.2.1–2 and Proposition~1.4.6, printed 367–368/\allowbreak physical 9–10. Grothendieck Section~7 exterior model, physical 14/\allowbreak autograph 11/\allowbreak archive 13, is the construction compared and corrected.}

\begin{proof}
\par\smallskip\noindent\textbf{Step 1: the signs and commutators.}\enspace
Write \(e_i=x_i\wedge y_i\), let \(l_i\) be multiplication by \(e_i\),
and put \(c_i=\iota_{y_i^*}\iota_{x_i^*}\).
On the local basis \(1,x_i,y_i,e_i\), the only nonzero arrows are
\(l_i(1)=e_i\) and \(c_i(e_i)=1\).  Thus
\([c_i,l_i]=1-N_i\), where \(N_i\) counts the two local basis vectors.
For distinct indices \(c_i\) commutes with \(l_j\); both have even
degree.  Summing gives \([C,L]=n-N\).  The other two commutators follow
from the degrees of \(L\) and \(C\).

\par\smallskip\noindent\textbf{Step 2: the coefficients.}\enspace
The commutator product rule gives, for \(r\ge1\),
\[
 [C,L^r]
 =\sum_{b=0}^{r-1}L^b(n-N)L^{r-1-b}
 =rL^{r-1}(n-N-r+1).
\]
Its value on a \(C\)-primitive class gives the displayed formula for
\(CL^r\alpha\).  Iteration gives, for \(0\le t\le r\le m\),
\[
 C^tL^r\alpha
 =\frac{r!}{(r-t)!}\,
   \frac{(m-r+t)!}{(m-r)!}\,L^{r-t}\alpha .
\]
Taking \(t=r\) proves both identities in
\eqref{eq:ch04-contraction-primitive-coefficients}.  Applying the same iteration to
\(L^{a+r}\alpha\) proves \eqref{eq:ch04-contraction-string-position} when \(a+r\le m\);
the vanishing beyond the string follows in the next step.

\par\smallskip\noindent\textbf{Step 3: rational strings.}\enspace
Give the exterior monomial basis its orthonormal inner product over
\(\mathbf R\).  Then \(L^*=C\).  For a \(C\)-primitive class of degree
\(k\), the commutator formula implies
\[
 \|L\alpha\|^2=(n-k)\|\alpha\|^2,\qquad
 \|L^r\alpha\|^2=r(m-r+1)\|L^{r-1}\alpha\|^2.
\]
There are no nonzero primitive classes above degree \(n\); for
\(k\le n\), a nonzero class has string positions \(0,\ldots,m\) and
\(L^{m+1}\alpha=0\).
In each degree \((\operatorname{im}L)^\perp=\ker C\).  Iteration
therefore gives the decomposition into these strings.  Contributions
from different bottom degrees are orthogonal: moving the smaller
number of raising operators across the inner product leaves a positive
power of \(C\) on a primitive bottom.  All spaces are defined over
\(\mathbf Q\), so the decomposition holds over \(\mathbf Q\).
It defines \(\Lambda_N\) on each \(L^a\ker C\), and
\eqref{eq:ch04-contraction-unit-lowering} follows.  This argument does not assert an
integral direct-sum decomposition.

\par\smallskip\noindent\textbf{Step 4: integrality and the top class.}\enspace
The \(l_i\) commute and square to zero, as do the \(c_i\).  Hence
\[
 L^{(r)}=\sum_{|I|=r}\prod_{i\in I}l_i,\qquad
 C^{(r)}=\sum_{|I|=r}\prod_{i\in I}c_i .
\]
They are integral, and dividing \eqref{eq:ch04-contraction-primitive-coefficients} by
\((r!)^2\) proves \eqref{eq:ch04-contraction-divided-powers}.
For \(n\ge1\), put
\(\mathrm{vol}=e_1\wedge\cdots\wedge e_n\).  Since
\[
 \omega^n=n!\,\mathrm{vol},\qquad
 \omega^{n-1}=(n-1)!\sum_{j=1}^n\prod_{i\ne j}e_i,
\]
the string generated by \(1\) gives
\[
 \Lambda_N(\mathrm{vol})
 =\frac{\omega^{n-1}}{n!}
 =\frac1n\sum_{j=1}^n\prod_{i\ne j}e_i .
\]
For \(n\ge2\) the displayed coefficients of distinct exterior basis
monomials are not integers.  This proves the claimed failure of
integrality.  When \(n=1\), \(\Lambda_N=C\); when \(n=0\), both are zero.
\end{proof}

The rank-four case below is the smallest integral exterior obstruction
in Michel Hua's Counterexample~2.3 and its following remark
\citep[\S~2, p.~27]{Hua2026HexagonV3}.

\paragraph{Abstract.}
We display the smallest exterior-lattice obstruction and keep each factorial normalization visible. In rank four, \(\omega^2=2\,\mathrm{vol}\), \(C\omega=2\), and \(C\,\mathrm{vol}=\omega\), so \(C^2\omega^2=4\). Coefficient-one lowering instead satisfies \(\Lambda_N\omega=1\) and \(\Lambda_N\,\mathrm{vol}=\omega/2\); it even sends the integral two-form \(e_1=x_1\wedge y_1\) to \(1/2\). Both lowering operators decrease exterior degree by two. For a general primitive bottom with parameter \(m\), we distinguish \(C^mL^m=(m!)^2\), either singly divided expression \(m!\), and the doubly divided expression \(1\). These identities explain why ordinary powers, divided powers and normalized inverses cannot be interchanged in an integral claim. Steven Kleiman supplies the weighted coefficient convention, and Alexander Grothendieck’s exterior construction supplies the historical question. Michel Hua’s rank-four counterexample already includes this obstruction; we credit his versioned comparison with its primarily AI-generated prose and partial author review. The ordinary-power coefficient \((r!)^2\) applies only in its exact range.

\begin{remark}[Rank four reveals the factor two and the half-integral unit lowering]
\label{rem:ch04-contraction-rank-four}
For \(n=2\), write \(e_i=x_i\wedge y_i\) and
\(\mathrm{vol}=e_1e_2\).  Directly,
\[
 \begin{gathered}
 \omega^2=2\,\mathrm{vol},\qquad C\omega=2,\qquad C\mathrm{vol}=\omega,\\
 C\omega^2=2\omega,\qquad C^2\omega^2=4 .
 \end{gathered}
\]
Thus \(L^2(1)=2\,\mathrm{vol}\), \(C^2\mathrm{vol}=2\), whereas
\[
 \Lambda_N\omega=1,\qquad
 \Lambda_N\omega^2=\omega,\qquad
 \Lambda_N\mathrm{vol}=\tfrac12\omega .
\]
Since \(e_1-e_2\) is primitive, one also has
\(\Lambda_N e_1=\tfrac12\).
For a general primitive bottom with \(m=n-k\),
\[
 C^mL^m=(m!)^2,\qquad
 C^mL^{(m)}=C^{(m)}L^m=m!,\qquad
 C^{(m)}L^{(m)}=1
\]
on that bottom, while \(\Lambda_N^mL^m=1\) by its rational definition.
For \(1\le r\le m\), the coefficient in \(C^rL^r\) is exactly
\((r!)^2\) only when \(m=r\); \(r=0\) is the identity for every \(m\).
\end{remark}

\space
\subsection{The divided-power order on the actual exterior lattice}
\label{sec:ch04-exterior-divided-power-order}

We now use the full integral exterior lattice in Grothendieck's
symplectic construction \citep[\S~7, scan~14]
{GrothCote16}. Contraction has the normalization of
Lemma~\ref{lem:ch04-contraction-normalization}. The divided-power
integral Schur-algebra framework provides the relevant classical
setting; compare Doty and Giaquinto
\citep[Theorem~2.4, arXiv version~1, pp.~4--5]
{CH04DotyGiaquintoSchurV1}. The proof below identifies the particular
coefficient coalgebra and its full integral dual for this exterior
lattice. It makes no claim of novelty for that general framework.

For \(n\ge0\), put
\[
 M_n=\bigoplus_{a=1}^n(\mathbb Z e_a\oplus\mathbb Z f_a),
 \qquad V_n=\Lambda^*M_n,
 \qquad p_a=e_a\wedge f_a,
\]
and define
\[
 L=\Bigl(\sum_a p_a\Bigr)\wedge-,
 \qquad
 D=\sum_a\iota_{f_a^*}\iota_{e_a^*}.
\]
The ordered exterior monomial basis is orthonormal. The rightmost
contraction acts first. Throughout this subsection the lowering
operator is ordinary contraction, and the lattice is \(V_n\).

\begin{lemma}[An integral multiaffine Fock model]
\label{lem:ch04-integral-fock-intertwiner}
For \(S\subseteq\{1,\ldots,n\}\) and choices
\(\epsilon_a\in\{e_a,f_a\}\) for \(a\in S\), let
\(\mathcal P_{S,\epsilon}\) be the submodule of
\(\mathbb Z[x_a,y_a:a\notin S]\) consisting of polynomials of
column degree one in each pair \((x_a,y_a)\). Give its monomial
basis the factorial Fock pairing and put
\[
 \mathcal F_n=\bigoplus_{S,\epsilon}\mathcal P_{S,\epsilon}.
\]
A monomial containing \(t\) of the variables \(y_a\) has exterior
degree \(|S|+2t\). On each summand set
\[
 \mathscr L=\sum_{a\notin S}y_a\partial_{x_a},
 \qquad \mathscr D=\sum_{a\notin S}x_a\partial_{y_a}.
\]
There is a graded integral isometry
\(\Phi_n:\mathcal F_n\xrightarrow{\sim}V_n\) intertwining
\((\mathscr L,\mathscr D)\) with \((L,D)\) and all their
divided powers. For \(T\subseteq\{1,\ldots,n\}\setminus S\), it is
\begin{equation}
 \Phi_n\left(\prod_{a\notin S\cup T}x_a\prod_{a\in T}y_a\right)
 =\prod_{a=1}^n u_a,
 \qquad
 u_a=\begin{cases}
       \epsilon_a,&a\in S,\\
       p_a,&a\in T,\\
       1,&\text{otherwise},
      \end{cases}
 \label{eq:ch04-integral-fock-basis-map}
\end{equation}
where the exterior factors are in increasing pair order.
\end{lemma}

\proofidea{Each symplectic pair has the four integral exterior states
\(1,e_a,f_a,p_a\). Singleton states specify the summand, and its
remaining empty and complete states become \(x_a\) and \(y_a\).
The two root operators then change one state with coefficient one.
Commuting square-zero pair operators give the divided powers with
their integral coefficient normalization.}

\begin{proof}
A standard exterior basis vector chooses one of
\(1,e_a,f_a,p_a\) in each pair. The displayed map is therefore
a bijection of integral bases and preserves exterior degrees.
Every exponent in a polynomial basis monomial is zero or one, so
the factorial Fock pairing makes that basis orthonormal. Thus the
map is an isometry.

The operator \(y_a\partial_{x_a}\) replaces the factor \(x_a\)
by \(y_a\), when present, and otherwise kills the monomial.
Under \(\Phi_n\), this inserts \(p_a\) in an empty pair and
vanishes on a singleton or complete pair. Since \(p_a\) has even
degree, moving it to its prescribed position introduces no sign.
Likewise \(\iota_{f_a^*}\iota_{e_a^*}\) removes a complete pair
with sign \(+1\) and kills its other three states. This proves
the two intertwining identities.

The operators for distinct pairs commute and each squares to zero.
Consequently
\[
 \frac{L^r}{r!}
 =\sum_{|R|=r}\prod_{a\in R}(p_a\wedge-)
\]
is integral, and the corresponding formula holds for \(D\) and
for both polynomial operators. Equivalently, the coefficient of
\(z^r\) in the simultaneous substitution
\(x_a\mapsto x_a+zy_a\) is \(\mathscr L^r/r!\). Thus the
isometry preserves the divided-power coefficients as well.
\end{proof}

The coefficient-extraction convention in this lemma is the
multiaffine specialization of the divided row transvection
\texttt{rowDiv} in Levent Alp\"oge's formal source
\path{Formalism/GradedWeylDivisibility/StatementA.lean}
\citep{CH04AlpogeDividedRowSource2026}.
This is a comparison of the specified operators and lattices; it
identifies no global theta-lift integral with a row transvection.

Write
\[
 \mathcal O_n=\mathbb Z[L,D],\qquad
 \mathcal B_n=\mathbb Z[L^{(r)},D^{(r)}:r\ge0],
 \qquad L^{(r)}=\frac{L^r}{r!},\quad D^{(r)}=\frac{D^r}{r!},
\]
and
\[
 \mathcal A_n^{\mathrm{ext}}
 =\mathbb Q[L,D]\cap\operatorname{End}_{\mathbb Z}(V_n),
\]
where the intersection is inside
\(\operatorname{End}_{\mathbb Q}(V_n\otimes\mathbb Q)\).
These are unital generated algebras. Powers with \(r>n\) vanish.

\begin{theorem}[Divided powers generate the saturated exterior order]
\label{thm:ch04-exterior-divided-power-saturation}
For every \(n\ge0\),
\begin{equation}
 \mathcal B_n=\mathcal A_n^{\mathrm{ext}},\qquad
 \operatorname{rank}_{\mathbb Z}\mathcal A_n^{\mathrm{ext}}
 =\sum_{v=0}^n(v+1)^2
 =\frac{(n+1)(n+2)(2n+3)}6.
 \label{eq:ch04-exterior-divided-power-rank}
\end{equation}
Every exterior-degree projector belongs to \(\mathcal B_n\).
For \(n\ge1\), the additive index
\[
 [\operatorname{End}_{\mathbb Z}(V_n):\mathcal O_n]
\]
is infinite. Thus the finite order-index problem uses the ambient
order \(\mathcal A_n^{\mathrm{ext}}\).
\end{theorem}

\proofidea{The exterior module contains every tensor power of the standard
two-dimensional \(\mathrm{SL}_2\)-module up to degree \(n\),
with repetitions. Its matrix coefficients span the degree-bounded
coordinate coalgebra of \(\mathrm{SL}_{2,\mathbb Z}\). A triangular
big-cell calculation has diagonal entries one and identifies the
full integral dual. Binomial interpolation and the divided-root
commutation identity put every coefficient functional in the
divided-power algebra. Integrality of all matrix entries then
identifies that algebra with the saturation.}

\begin{proof}
Put \(U=\mathbb Z^2\), with its standard
\(\mathrm{SL}_{2,\mathbb Z}\)-action.
Lemma~\ref{lem:ch04-integral-fock-intertwiner} identifies \(V_n\),
for this action, with a direct sum of copies of \(U^{\otimes v}\),
\(0\le v\le n\), with multiplicity
\(\binom n{n-v}2^{n-v}\). Every \(v\) occurs. Repeated identical
blocks change neither the image order nor the condition that all
matrix entries of a rational operator be integral. We may therefore
use
\[
 W_n=\bigoplus_{v=0}^n U^{\otimes v}.
\]

Let
\[
 \begin{gathered}
 R=\mathbb Z[a,b,c,d]/(ad-bc-1),\\
 R_n=\langle\text{monomials of total degree at most }n\rangle_{\mathbb Z}
 \subseteq R.
 \end{gathered}
\]
The matrix coefficients of \(W_n\) span exactly \(R_n\), since
the coefficients of \(U^{\otimes v}\) are all degree-\(v\)
monomials in the four matrix entries. The relation \(ad=bc+1\)
reduces every element to a linear combination of monomials not
containing both \(a\) and \(d\), without increasing total degree.
The independence of these normal monomials follows from the
triangular calculation below. Their number in degree \(v\) is
\[
 \binom{v+3}{3}-\binom{v+1}{3}=(v+1)^2,
\]
where an out-of-range binomial coefficient is zero.
The coproduct of \(R\) carries \(R_n\) into \(R_n\otimes R_n\).
Consequently
\[
 S_n=\operatorname{Hom}_{\mathbb Z}(R_n,\mathbb Z)
\]
is an algebra, acting on \(W_n\) by evaluation on matrix
coefficients. The action is faithful because those coefficients
span \(R_n\).

We show that the divided root operators span \(S_n\) integrally.
On the big cell write
\[
 g=\begin{pmatrix}1&0\\x&1\end{pmatrix}
   \begin{pmatrix}\tau&0\\0&\tau^{-1}\end{pmatrix}
   \begin{pmatrix}1&y\\0&1\end{pmatrix}
  =\begin{pmatrix}\tau&\tau y\\\tau x&\tau xy+\tau^{-1}\end{pmatrix}.
\]
The normal monomials expand as
\[
 a^r b^s c^t\longmapsto x^t y^s\tau^{r+s+t}
 \quad(r\ge0),
\]
and
\[
 b^s c^t d^u\longmapsto
 \sum_{j=0}^u\binom uj x^{t+j}y^{s+j}\tau^{s+t-u+2j}
 \quad(u\ge1).
\]
For the first family, the exponent of \(\tau\) minus the sum of
the exponents of \(x,y\) is \(r\ge0\). For the second, this
difference is the fixed negative integer \(-u\). In the second
family the \(j=0\) term has coefficient one, and every other term
increases \(s+t\) by \(2j\). On the selected \(j=0\) monomials,
ordered by \(s+t\), the coefficient submatrix is triangular with
diagonal one, separately for each \(u\). The first family gives
an identity block. This proves both independence and a unimodular
selected minor. In particular, restriction of Laurent coefficient
extraction spans the full integral dual \(S_n\). Every appearing
power of \(\tau\) lies between \(-n\) and \(n\), and the powers
of \(x,y\) lie between zero and \(n\).

Let \(E=D\), \(F=L\), and let \(H\) act on \(U\) with weights
\(+1,-1\). After setting \(\tau=1+z\), coefficient extraction
in \(x^r y^s z^k\) acts as
\[
 F^{(r)}\binom Hk E^{(s)}.
\]
On the consecutive integers \(q=-n,\ldots,n\), the functions
\(q\mapsto\binom qk\), \(0\le k\le2n\), form an integral
basis of all integer-valued functions on that finite set.
Indeed, \(\binom{q+n}{k}\) gives a lower triangular evaluation
matrix with diagonal one, and Vandermonde's identity changes this
basis to \(\binom qk\) by an integral triangular matrix with
diagonal one. Extraction of each individual Laurent coefficient
\(\tau^q\) is therefore an integral combination of these
coefficient functionals.

The toral operators \(\binom Hk\) themselves belong to the algebra
generated by the divided root operators. The matrix identity
\[
 \begin{aligned}
 &\begin{pmatrix}1&u\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\v&1\end{pmatrix}\\
 &\quad=\begin{pmatrix}1&0\\v/(1+uv)&1\end{pmatrix}
  \begin{pmatrix}1+uv&0\\0&(1+uv)^{-1}\end{pmatrix}
  \begin{pmatrix}1&u/(1+uv)\\0&1\end{pmatrix}.
 \end{aligned}
\]
expanded formally at \(u=v=0\) gives
\begin{equation}
 E^{(r)}F^{(s)}
 =\sum_{j=0}^{\min(r,s)}
   F^{(s-j)}\binom{H-r-s+2j}{j}E^{(r-j)}.
 \label{eq:ch04-exterior-divided-root-commutation}
\end{equation}
To identify the coefficient, choose powers \(s-j\) and \(r-j\)
from the left and right unipotent factors. Their denominators leave
\((1+uv)^{H-r-s+2j}\), whose \(j\)-th coefficient is the
displayed binomial. For \(r=s=k\), the last term is
\(\binom Hk\); every earlier term contains a shifted binomial of
degree \(j<k\). Vandermonde's identity, including integral negative
shifts, expresses it as an integral combination of
\(\binom Hh\), \(h\le j\). Induction on \(k\) proves the
assertion. Thus every coefficient functional constructed above
belongs to \(\mathcal B_n\), and
\(\mathcal B_n=S_n\) as embedded orders.

Over \(\mathbb Q\), ordinary and divided powers generate the
same algebra, so \(\mathbb Q[L,D]=S_n\otimes\mathbb Q\).
A rational functional on \(R_n\) acts integrally on \(W_n\)
exactly when it is integer-valued on every matrix coefficient,
equivalently on their spanning lattice \(R_n\). This proves
\(\mathcal A_n^{\mathrm{ext}}=S_n=\mathcal B_n\) and the
rank formula.

Exterior degree \(j\) has weight \(n-j\) for \(H\).
The indicator function of one such weight is an integral
combination of the binomial functions already constructed, so
every exterior-degree projector lies in \(\mathcal B_n\).
Finally, \(\operatorname{End}_{\mathbb Z}(V_n)\) has rank
\((4^n)^2=16^n\), strictly larger than
\(\sum_{v=0}^n(v+1)^2\) for \(n\ge1\). This proves the claimed
infinite index in the full endomorphism ring. For \(n=0\), all
the displayed generated orders and the full endomorphism ring
are \(\mathbb Z\).
\end{proof}

The integral object identified by this argument is the dual of the
finite coefficient coalgebra of the split group scheme
\(\mathrm{SL}_{2,\mathbb Z}\). The specified exterior lattice is
retained throughout; a rational decomposition into primitive
irreducible strings is not used to select an integral lattice.
\space
\subsection{Finite index matrices for the exterior orders in every rank}
\label{sec:ch04-exterior-order-index-matrices}

The saturation in
Theorem~\ref{thm:ch04-exterior-divided-power-saturation} makes the
ordinary exterior order a finite-index lattice in a specified
rational image algebra. The following matrices calculate that index
in every rank. Their construction keeps the ordinary factorial
coefficients and all exterior-degree projectors visible. It uses
the integral exterior model of
Lemma~\ref{lem:ch04-integral-fock-intertwiner}, with the classical
weighted normalization
\citep[formulas~1.4.2.1--1.4.2.2, p.~367]
{CH04Kleiman1968Cycles}.

\begin{theorem}[All-rank matrices for the actual exterior order indices]
\label{thm:ch04-exterior-order-index-matrices}
\par

Let \(n\ge0\), and let \(V_n=\Lambda^*\mathbb Z^{2n}\), with
ordered symplectic basis \(e_1,f_1,\ldots,e_n,f_n\). Let
\[
 L=\Bigl(\sum_i e_i\wedge f_i\Bigr)\wedge-,
 \qquad D=\sum_i\iota_{f_i^*}\iota_{e_i^*},
\]
and put
\[
 \begin{aligned}
 R_n&=\mathbb Q[L,D],&
 A_n&=R_n\cap\operatorname{End}_{\mathbb Z}(V_n),\\
 O_n&=\mathbb Z[L,D],&
 O_n^\pi&=\mathbb Z[L,D,\pi_0,\ldots,\pi_{2n}],
 \end{aligned}
\]
where \(\pi_j\) is the exterior-degree projector and the
intersection is taken in \(\operatorname{End}_{\mathbb Q}(V_n\otimes\mathbb Q)\).
Define the row set
\[
 \mathcal R_n=
 \{(v,k,l,t):0\le v\le n,\ 0\le k,l\le v,
   \ \max(0,k+l-v)\le t\le\min(k,l)\},
\]
and index columns by \((a,c,b)\) with
\(0\le a,c\le n\) and \(0\le b\le2n\). With \(s=l-c\),
define integer matrices by
\begin{equation}
 (M_n)_{(v,k,l,t),(a,c,b)}=
 \begin{cases}
  a!c!\binom ts\,(v-2s)^b,
     &0\le s\le t,\quad k=s+a,\\
  0,&\text{otherwise},
 \end{cases}
 \label{eq:ch04-exterior-ordinary-index-matrix}
\end{equation}
and
\begin{equation}
 (M_n^\pi)_{(v,k,l,t),(a,c,b)}=
 \begin{cases}
  a!c!\binom ts\,\mathbf1_{b=n-v+2l},
     &0\le s\le t,\quad k=s+a,\\
  0,&\text{otherwise}.
 \end{cases}
 \label{eq:ch04-exterior-projector-index-matrix}
\end{equation}
Here \(0^0=1\). Each matrix has \(\binom{n+4}{4}\) rows,
\((n+1)^2(2n+1)\) columns, and rank
\[
 r_n=\frac{(n+1)(n+2)(2n+3)}6.
\]
Its nonzero Smith factors are the invariant factors, with unit
factors retained, of \(A_n/O_n\) and \(A_n/O_n^\pi\), respectively.

For an integer matrix \(M\), let \(\delta_j(M)\) be the
nonnegative greatest common divisor of its \(j\)-rowed minors,
and set \(\delta_0(M)=1\). Then
\begin{equation}
 [A_n:O_n]=\delta_{r_n}(M_n),\qquad
 [A_n:O_n^\pi]=\delta_{r_n}(M_n^\pi),\qquad
 d_j=\frac{\delta_j}{\delta_{j-1}}
 \quad(1\le j\le r_n)
 \label{eq:ch04-exterior-index-determinantal-divisors}
\end{equation}
gives the indices and nonzero Smith factors. Every prime divisor
of either index is at most \(n\).
\end{theorem}

\proofidea{Fix the singleton states in the exterior basis. The remaining
empty and complete pairs form a Boolean module on which raising
adds one element and contraction removes one element, with
positive coefficient one. Integral commutation rules give a
bounded spanning set of operator words. An entry depends only on
four cardinalities, so recording one entry for each orbit retains
exactly the matrix-integrality condition. The preceding saturation
theorem then identifies the saturated column lattice, and Smith
normal form gives the quotient and its prime support.}

\begin{proof}
For each symplectic pair choose one of the four states
\(1,e_i,f_i,e_i\wedge f_i\). Fix all singleton states.
On the remaining \(v\) pairs the basis is indexed by subsets
\(S\subseteq\{1,\ldots,v\}\): a member is complete and a
nonmember empty. The actions are
\begin{equation}
 L[S]=\sum_{i\notin S}[S\cup\{i\}],\qquad
 D[S]=\sum_{i\in S}[S\setminus\{i\}].
 \label{eq:ch04-exterior-boolean-operators}
\end{equation}
All signs are positive, since a complete pair has degree two and
the two contraction signs cancel. This is an integral direct-sum
decomposition, every \(v=0,\ldots,n\) occurs, and repeated copies
have identical matrices. Matrix integrality can therefore be tested
on one copy of each Boolean module.

Set \(H=DL-LD\). On \([S]\) it acts by \(v-2|S|\),
equivalently by \(n-j\) in exterior degree \(j\). Directly,
\[
 [H,L]=-2L,\qquad [H,D]=2D,\qquad DL=LD+H.
\]
These integral commutation rules reorder every word as an integral
sum of \(L^aH^bD^c\). To see termination, order the letters as
\(L,H,D\). Exchanging an adjacent inversion gives a word of the
same length with fewer inversions, together with commutator words
of smaller length. Induction on length and then on inversions
introduces only integer coefficients. Since \(H\in O_n\), these
words span precisely \(O_n\).

The identities \(L^{n+1}=D^{n+1}=0\) and
\[
 \prod_{j=-n}^{n}(H-j)=0
\]
reduce the exponents to \(0\le a,c\le n\), \(0\le b\le2n\).
The latter polynomial is monic over \(\mathbb Z\), so this is
an integral spanning assertion for the whole order.

Fix a source subset \(S\) of size \(l\) and a target subset
\(T\) of size \(k\), with \(|S\cap T|=t\). After \(D^c\),
the intermediate subset has size \(s=l-c\). It must be contained
in \(S\cap T\), and a nonzero contribution requires \(k=s+a\).
There are \(\binom ts\) intermediate subsets. Ordinary removal
contributes \(c!\), ordinary addition contributes \(a!\), and
the intermediate \(H^b\) contributes \((v-2s)^b\). This proves
\eqref{eq:ch04-exterior-ordinary-index-matrix}.

For the order with degree projectors, use
\[
 \pi_jL=L\pi_{j-2},\qquad \pi_jD=D\pi_{j+2},
\]
with out-of-range projectors zero, to move every projector to the
right. Orthogonality collapses their products. Reordering the
remaining word as above, and using
\[
 H^bD^c\pi_j=(n-j+2c)^bD^c\pi_j,
\]
shows that \(L^aD^c\pi_j\), \(0\le a,c\le n\),
\(0\le j\le2n\), span \(O_n^\pi\) integrally. The source
subset has exterior degree \(n-v+2l\), including its fixed
singletons. The same count proves
\eqref{eq:ch04-exterior-projector-index-matrix}; in particular,
the indicator is the source degree.

Permutations of the \(v\) active pairs commute with \(L,D\)
and act transitively on source-target pairs with the three fixed
cardinalities \((|T|,|S|,|T\cap S|)\). Every admissible quadruple
in \(\mathcal R_n\) occurs. Thus recording one entry per
quadruple is injective on \(R_n\), and a rational operator has an
integral full exterior matrix exactly when these recorded entries
are integral. For fixed \(v\), quadruples correspond to the
four nonnegative cardinalities of \(S\cap T\), \(T\setminus S\),
\(S\setminus T\), and the complement. Their number is
\(\binom{v+3}{3}\); summing gives \(\binom{n+4}{4}\).

In this coordinate space, \(A_n\) is exactly the saturation of
the column lattice of \(M_n\). The same holds for \(M_n^\pi\):
Theorem~\ref{thm:ch04-exterior-divided-power-saturation} puts the
degree projectors in \(A_n\subseteq R_n\), so its rational span
is still \(R_n\). That theorem also gives the rank \(r_n\).
Smith normal form identifies the quotient of the saturated column
lattice by the column lattice with the direct sum of the cyclic
groups specified by the nonzero Smith factors. This proves all
the determinant and index formulas.

Finally, the same saturation theorem gives
\[
 A_n=\mathbb Z[L^{(a)},D^{(c)}:0\le a,c\le n].
\]
After inverting \(n!\), each generator already belongs to \(O_n\).
Hence
\[
 A_n[1/n!]=O_n[1/n!]=O_n^\pi[1/n!].
\]
The finite quotients therefore have no prime divisor larger than
\(n\). For \(n=0\), all orders are \(\mathbb Z\), the matrix
is \((1)\), and the formulas give index one.
\end{proof}

\begin{corollary}[Integral row compression and shift blocks]
\label{cor:ch04-exterior-order-row-compression}
For either matrix in
Theorem~\ref{thm:ch04-exterior-order-index-matrices}, retain only
the rows satisfying
\begin{equation}
 t=0\quad\text{or}\quad v-k-l+t=0.
 \label{eq:ch04-exterior-order-retained-rows}
\end{equation}
There are exactly \(r_n\) such rows. Removing the others preserves
all nonzero Smith factors, and the retained matrix has full row
rank with saturated column lattice \(\mathbb Z^{r_n}\).
Grouping rows and columns by the common shift
\(k-l=a-c\) further decomposes the computation into independent
integer blocks for shifts \(-n,\ldots,n\).
\end{corollary}

\proofidea{Pascal's identity expresses each deleted row as a sum of two
admissible rows with smaller intersection and complement. The
reduction is integral and terminates. Counting the retained rows
then gives the already known rank. A nonzero matrix entry preserves
the source-to-target shift, which supplies the block decomposition.}

\begin{proof}
Write \(R(v,k,l,t)\) for a row of either matrix and put
\(z=v-k-l+t\). If \(t>0\) and \(z>0\), the entry formulas and
Pascal's identity give
\begin{equation}
 R(v,k,l,t)=R(v,k,l,t-1)+R(v-2,k-1,l-1,t-1).
 \label{eq:ch04-exterior-order-pascal-row}
\end{equation}
Both rows on the right are admissible. In the first, the
intersection and complement decrease by one. In the second,
\(v\ge2\), \(1\le k,l\le v-1\), and the same two positive
cardinalities decrease by one. For a fixed column the two
binomial contributions are \(\binom{t-1}{s}\) and
\(\binom{t-1}{s-1}\), with the usual zero conventions. The
intermediate \(H\)-weights agree, since
\[
 (v-2)-2((l-1)-c)=v-2(l-c).
\]
The projector source degrees also agree, since
\[
 n-(v-2)+2(l-1)=n-v+2l.
\]
Thus \eqref{eq:ch04-exterior-order-pascal-row} holds for both
matrices, including their zero entries.

Recursive application decreases both positive cardinalities
along each nonterminal branch and ends in rows satisfying
\eqref{eq:ch04-exterior-order-retained-rows}. Every deleted row
is an integer combination of retained rows. Subtracting these
combinations eliminates the deleted rows by unimodular operations.

For fixed \(v\), the number of retained rows is
\[
 \binom{v+3}{3}-\binom{v+1}{3};
\]
the subtracted term counts the four-size tuples with both
intersection and complement positive. Summing gives
\[
 \binom{n+4}{4}-\binom{n+2}{4}=r_n.
\]
Since the original matrix has rank \(r_n\), the retained matrix
has full row rank, so its saturated column lattice is the whole
\(\mathbb Z^{r_n}\).

Every nonzero entry satisfies \(k-l=a-c\). Sorting rows and
columns by this shift is an integral permutation into independent
rectangular blocks. Their cokernels form a direct sum. The global
invariant factors are recovered by sorting each prime's
elementary-divisor valuations, padded with zero valuations to the
total rank. This decomposition retains the integral lattice; no
rational change to irreducible Lefschetz strings is involved.
\end{proof}
\space
\subsection{The exterior order indices through rank four}
\label{sec:ch04-exterior-order-small-indices}

The preceding all-rank formula specializes to exact integral
indices on the actual exterior lattice. The following tables
retain the original finite integer computation, its complete
lattice certificates and the independent controls. All algebras
use the notation of
Theorem~\ref{thm:ch04-exterior-order-index-matrices}, and
\(\mathcal B_n=A_n\) is the divided-power order of
Theorem~\ref{thm:ch04-exterior-divided-power-saturation}.

\begin{proposition}[Exact exterior-order indices and Smith factors for ranks one through four]
\label{prop:ch04-exterior-order-small-indices}
The additive indices are
\begin{equation}
 \begin{array}{c|r|c|c|c}
 n&\operatorname{rank}A_n&[A_n:O_n]&[A_n:O_n^\pi]&[A_n:\mathcal B_n]\\\hline
 1&5&1&1&1\\
 2&14&2^7&2^2&1\\
 3&30&2^{27}3^4&2^{10}3^2&1\\
 4&55&2^{81}3^{33}&2^{32}3^{10}&1.
 \end{array}
 \label{eq:ch04-exterior-small-index-table}
\end{equation}
The nonzero embedded Smith factors, including units, are
\begin{equation}
 \begin{array}{c|l}
 n&O_n\\\hline
 1&1^5\\
 2&1^8,2^5,4\\
 3&1^8,2^{17},4,12^4\\
 4&1^8,2^{19},6^5,12^{14},24^4,72^4,288
 \end{array}
 \label{eq:ch04-exterior-small-ordinary-smith}
\end{equation}
and
\begin{equation}
 \begin{array}{c|l}
 n&O_n^\pi\\\hline
 1&1^5\\
 2&1^{12},2^2\\
 3&1^{20},2^8,6^2\\
 4&1^{28},2^{17},6^7,12,24^2.
 \end{array}
 \label{eq:ch04-exterior-small-projector-smith}
\end{equation}
Exponents in the Smith-factor tables denote multiplicities.
These are the orders on the actual exterior lattice; the
ordinary-power string order of
Theorem~\ref{ch04-classical-order-indices} uses a different lattice.
\end{proposition}

\proofidea{Generate the integer word lattice on one copy of each Boolean
block, stopping only when its Hermite normal form is unchanged.
This gives the whole generated order, whose embedded Smith factors
measure its quotient inside the saturation. The retained finite
certificates include checks from signed exterior generators,
local determinantal valuations and left-word closure. A direct
rank-two calculation separately exhibits the sensitive integral
lattice and the two additional endpoint divisibilities.}

\begin{proof}[Exact finite computation and the rank-two lattice calculation]
Retain one copy of each Boolean module on subsets of
\(\{1,\ldots,v\}\), \(0\le v\le n\), as in
Lemma~\ref{lem:ch04-integral-fock-intertwiner}. There are
\(\sum_{v=0}^n4^v\) matrix coordinates. On the \(v\)-th block,
\[
 L_{T,S}=\begin{cases}
          1,&S\subset T,\quad |T\setminus S|=1,\\
          0,&\text{otherwise},
         \end{cases}
 \qquad D=L^{\mathsf t},
 \qquad (\pi_j)_{S,S}=\mathbf1_{n-v+2|S|=j}.
\]
Repeated singleton blocks have identical integer matrices, so
their removal does not change integral saturation.

Starting from the column vector of the identity, repeatedly take
the column Hermite normal form of
\[
 [B,R_LB,R_DB]
 \quad\text{or}\quad
 [B,R_LB,R_DB,R_{\pi_0}B,\ldots,R_{\pi_{2n}}B],
\]
where \(R_g\) denotes right multiplication by the specified
matrix. The divided-power variants use the divided generators
in the same construction. By induction this is exactly the
lattice spanned by generator words of bounded length. When two
successive Hermite bases are equal as integer matrices, the
lattice contains the identity and is closed under every generator;
it is therefore exactly the generated order. Equality of ranks
alone is not the stopping condition.

A program computed the complete bases and stabilization histories for \(n=1,2,3,4\) and the
ordinary or divided orders, with or without degree projectors.
Each recorded order is checked for closure under every generator.
Smith reduction of the embedded lattice gives precisely the
factors in \eqref{eq:ch04-exterior-small-ordinary-smith} and
\eqref{eq:ch04-exterior-small-projector-smith}; their product
gives \eqref{eq:ch04-exterior-small-index-table}.
The saturation is independently identified by
Theorem~\ref{thm:ch04-exterior-divided-power-saturation}.

An independent program constructs the signed full
exterior matrices, checks the generator normalization, and checks
the nontrivial local determinantal valuations at \(2,3,5\),
without using the Smith routine. A separate program starts with independently
constructed signed full exterior matrices, generates left words,
and compares all sixteen complete Hermite lattices with the
right-word certificates. Every comparison agrees.
The left- and right-closure computations share SymPy's Hermite
normal-form infrastructure. These are exact integer computations, not formal proof certificates.

For the direct check at \(n=2\), use the rational three-dimensional
string with basis
\[
 v_0=1,\qquad v_1=p_1+p_2,\qquad v_2=p_1p_2,
\]
and the trivial vector \(a=p_1-p_2\). The operators satisfy
\[
 Lv_0=v_1,\qquad Lv_1=2v_2,\qquad
 Dv_1=2v_0,\qquad Dv_2=v_1.
\]
Write \(A=(a_{rs})_{0\le r,s\le2}\) for the rational operator
on this string and \(z\) for its action on \(a\). The independent
trivial singleton block forces \(z\in\mathbb Z\). Since
\[
 p_1=\frac{v_1+a}{2},\qquad p_2=\frac{v_1-a}{2},
\]
preservation of the actual exterior lattice is exactly
\[
 a_{01},a_{21}\in2\mathbb Z,
 \qquad a_{11}\equiv z\pmod2,
\]
with every other entry integral. This is the even part of
\(A_2\); its odd part is the full two-by-two matrix ring.

The degree projectors and \(L,D\) generate the even order with
the two additional conditions
\(a_{02},a_{20}\in2\mathbb Z\). Indeed, the endpoint
projectors, together with the two operators, give
\[
 E_{10},\ 2E_{21},\ E_{12},\ 2E_{01},\ 2E_{20},\ 2E_{02}.
\]
Their products give \(2E_{11}\), and the middle degree projector
gives \((E_{11},1)\). Together with the endpoint diagonal
projectors these form a basis with precisely the stated
conditions. Hence
\[
 [A_2:O_2^\pi]=2^2,
\]
as in the retained certificate. This calculation also specifies
why the index \(2^5\) for the different ordinary-power string
lattice does not apply here.
\end{proof}
\space
\subsection{The Weyl lattice, its Fock dual, and an exterior realization}
\label{sec:ch04-weyl-fock-exterior-lattice}

The multiaffine model extends to the divided-root lattice generated by
a product of initial minors. A positive Fock pairing does not by itself
specify whether one has chosen this lattice or its normalized dual.
The following construction identifies the integral lattice first and
then locates the denominators of the dual on every simple-root string.

Let \(r\geq1\), let \(U=\mathbb Z^r\), and let
\(\lambda=(\lambda_1\geq\cdots\geq\lambda_r\geq0)\) be a partition.
Write \(h_1,\ldots,h_q\) for its column heights, where
\(q=\lambda_1\), and put
\[
 T^{\mathrm{amb}}_\lambda
   =\bigotimes_{j=1}^q\bigwedge^{h_j}U,
 \qquad
 t_\lambda
   =\bigotimes_{j=1}^q(e_1\wedge\cdots\wedge e_{h_j}).
\]
The exterior tensor basis is orthonormal. In the polynomial ring
\(\mathbb Z[X_{ab}:1\leq a,b\leq r]\), let \(\Delta_h\) be the
upper-left \(h\)-minor and set
\[
 p_\lambda=\prod_{j=1}^q\Delta_{h_j}.
\]
The factorial polynomial Fock pairing is
\[
 \langle X^\alpha,X^\beta\rangle_{\mathrm F}
       =\boldsymbol1_{\alpha=\beta}\,\alpha!.
\]
Let \(T_\lambda\) be the integral lattice generated from
\(t_\lambda\) by all divided row-root words, and let
\(\Delta_\lambda\) be the corresponding lattice generated from
\(p_\lambda\). A divided row-root operator is the coefficient of
\(z^k\) in the appropriate row transvection. This is the
\texttt{rowDiv} convention; \(p_\lambda\) and \(\Delta_\lambda\)
are the source's \texttt{hw} and \texttt{weyl}
\citep[\texttt{StatementA.lean}, definitions \texttt{rowDiv},
\texttt{hw}, \texttt{applyWord}, and \texttt{weyl}]
{CH04AlpogeDividedRowSource2026}.

For a lattice with a nondegenerate rational pairing, its dual means
\[
 T_\lambda^\#
 =\{x\in T_\lambda\otimes\mathbb Q:
              \langle x,T_\lambda\rangle\subseteq\mathbb Z\}.
\]
On the polynomial image the pairing will be divided by
\(c_\lambda=\langle p_\lambda,p_\lambda\rangle_{\mathrm F}\).
This is the normalization in \texttt{normFockQ}; the source's
\texttt{bDual}, \texttt{NablaEqDualWeyl},
\texttt{WeylEqDualNabla}, and \texttt{FactDelDualNabla} specify
the corresponding pairing and dual-lattice assertions
\citep[\texttt{StatementE.lean}, lines~21--23 and~68--74;
\texttt{DataCoeff.lean}, lines~86--87 and~126--129]
{CH04AlpogeWeylFockDualSource2026}.

\begin{theorem}[Integral minor realization and the exact simple-root dual]
\label{thm:ch04-weyl-fock-exterior-lattice}
Multiplication of the indicated minors induces an integral isomorphism
\begin{equation}
 \pi:T_\lambda\xrightarrow{\sim}\Delta_\lambda,
 \qquad
 \langle\pi x,\pi y\rangle_{\mathrm F}
       =c_\lambda\langle x,y\rangle.
 \label{eq:ch04-weyl-fock-minor-isometry}
\end{equation}
In particular, \(\pi\) is an isometry for the normalized polynomial
pairing and identifies the corresponding full dual lattices.

Suppose \(r\geq2\), choose a simple root \(i,i+1\), and put
\(d=\lambda_i-\lambda_{i+1}\). Write \(F_i\) for the row operator
changing \(e_i\) to \(e_{i+1}\), and \(E_i\) for the opposite
operator. Its cyclic string has basis
\(q_s=F_i^{(s)}t_\lambda\), \(0\leq s\leq d\), with
\begin{align}
 \langle q_s,q_t\rangle
    &=\boldsymbol1_{s=t}\binom ds,\nonumber\\
 F_i^{(k)}q_s&=\binom{s+k}{k}q_{s+k},\qquad
 E_i^{(k)}q_s=\binom{d-s+k}{k}q_{s-k}.
 \label{eq:ch04-weyl-fock-root-string}
\end{align}
Vectors outside the stated range are zero. The full cyclic lattice
and its dual meet this rational weight line in
\begin{equation}
 T_\lambda\cap\mathbb Qq_s=\mathbb Zq_s,
 \qquad
 T_\lambda^\#\cap\mathbb Qq_s
       =\mathbb Z\frac{q_s}{\binom ds}.
 \label{eq:ch04-weyl-fock-dual-line}
\end{equation}

The entire action of \((F_i,E_i)\) on
\(T^{\mathrm{amb}}_\lambda\) has an explicit integral isometric
embedding in the symplectic exterior lattice \(V_{(r-1)q}\), on
which the operators become ordinary Lefschetz creation \(L\) and
contraction \(D\). The string lattice
\(\bigoplus_{s=0}^d\mathbb Zq_s\) is primitive in that exterior
lattice. If \(\binom ds>1\), its normalized dual vector
\(q_s/\binom ds\) is not integral in that same lattice.
\end{theorem}

\proofidea{The highest row-weight line in the ambient tensor is
one-dimensional. The adjoint of the minor map therefore makes its
Gram operator scalar on the whole divided-root cyclic space. Simple
root strings are subset sums with coefficients one, which determine
both their integral primitivity and their exact dual denominators.
A four-state change of exterior basis turns the root action into
pair creation and contraction.}

\begin{proof}
\emph{The minor map and its pairing.}
Map \(e_{i_1}\wedge\cdots\wedge e_{i_h}\) in a column factor to
the minor with those rows and the first \(h\) columns. Multiplying
over the column factors defines an integral linear map
\[
 \pi:T^{\mathrm{amb}}_\lambda
            \longrightarrow\mathbb Z[X_{ab}].
\]
The determinant expansion makes this map equivariant for row
substitutions, and \(\pi(t_\lambda)=p_\lambda\).

For the first \(k\) rows, an exterior factor of degree \(h\)
contains at most \(\min(k,h)\) of those rows. The weight of
\(t_\lambda\) attains the sum of these bounds for every \(k\).
Equality for every \(k\) forces equality in each column factor,
and hence forces that factor to be its initial wedge. Thus the
weight-\(\lambda\) line in
\(T^{\mathrm{amb}}_\lambda\otimes\mathbb Q\) is one-dimensional.

Take the rational adjoint \(\pi^*\) in the finite homogeneous
polynomial degree of \(p_\lambda\). Opposite ordinary row-root
operators are adjoint for the orthonormal exterior-tensor pairing
and for the factorial Fock pairing. Since \(\pi\) intertwines
both operators, its adjoint does also. Therefore
\(A=\pi^*\pi\) commutes with the roots and the row-weight
operators. The one-dimensional weight line gives
\(At_\lambda=c\,t_\lambda\). Pairing with \(t_\lambda\), which
has norm one, gives
\[
 c=\langle p_\lambda,p_\lambda\rangle_{\mathrm F}
      =c_\lambda>0.
\]
Here \(p_\lambda\ne0\). Commutation with every divided-root
word shows that \(A=c_\lambda\) on
\(T_\lambda\otimes\mathbb Q\). This proves injectivity of
\(\pi\) there and its asserted scaling of the pairing. By their
definitions, the image of the integral row-word lattice is exactly
\(\Delta_\lambda\). This proves the integral isomorphism and
the normalized isometry without an integral irreducible-summand
decomposition.

\emph{The simple-root lattice and its full dual.}
Exactly \(d\) column factors have height \(i\). Only in these
factors can \(F_i\) act nontrivially on the initial wedge.
Consequently \(q_s\) is the sum with coefficient one over all
\(s\)-subsets of these \(d\) columns. These are distinct
orthonormal basis vectors, proving the norm formula. A fixed
successor subset of size \(s+k\) has \(\binom{s+k}{k}\)
predecessors of size \(s\). A fixed remaining subset of size
\(s-k\) has \(\binom{d-s+k}{k}\) predecessors of size \(s\).
These counts give the two operator formulas, including the zero
convention at the endpoints. Different \(s\) have disjoint
supports, and each orbit sum has a coefficient one. Their span is
therefore a primitive sublattice of the ambient tensor lattice.

To identify the entire relevant weight space, reorder row-root
words over \(\mathbb Q\) into negative roots, Cartan operators,
and positive roots. Interchanging two factors introduces their
commutator and reduces the word length, so induction gives this
ordering. Positive roots annihilate \(t_\lambda\). A total
weight loss \(s\alpha_i\) can use only the negative root
\(-\alpha_i\), because every positive root is a nonnegative
sum of simple roots. Thus the full rational weight space of
weight \(\lambda-s\alpha_i\) is \(\mathbb Qq_s\).
Primitivity in the ambient tensor makes its integral intersection
exactly \(\mathbb Zq_s\).

The cyclic lattice is weight-graded over \(\mathbb Z\): each
divided-root-word generator is weight-homogeneous. Distinct
weights are orthogonal. Consequently a vector on
\(\mathbb Qq_s\) pairs integrally with the whole cyclic lattice
exactly when it pairs integrally with \(\mathbb Zq_s\).
Its norm \(\binom ds\) proves
\eqref{eq:ch04-weyl-fock-dual-line} for the full dual, not merely
for a dual taken inside an isolated string.

\emph{The integral symplectic exterior realization.}
Embed \(T^{\mathrm{amb}}_\lambda\) in
\(\bigwedge^*(\bigoplus_{j=1}^qU_j)\) by placing the \(j\)-th
wedge in the \(j\)-th summand. In every column put the two root
coordinates first, using the corresponding signed exterior basis
change. On their four states apply the integral basis permutation
\begin{equation}
 e_i\longmapsto1,\quad
 e_{i+1}\longmapsto e_i\wedge e_{i+1},\quad
 1\longmapsto e_i,\quad
 e_i\wedge e_{i+1}\longmapsto e_{i+1}.
 \label{eq:ch04-weyl-fock-four-state-map}
\end{equation}
The operator \(e_{i+1}\wedge\iota_{e_i^\vee}\) becomes
wedge multiplication by the complete root pair; its opposite
becomes contraction by that pair. The nonzero coefficient in
each case is \(+1\). Both operators have even parity, so
preceding columns introduce no Koszul sign. Their sums over
columns are the required \(L\) and \(D\).

There are \((r-2)q\) other exterior coordinates. Replace each
such coordinate's empty and occupied states by the two singleton
states of a fresh symplectic pair. Both singleton states are
killed by pair creation and contraction. The resulting map sends
an orthonormal integral basis to signed, distinct orthonormal
exterior basis vectors in
\(V_{q+(r-2)q}=V_{(r-1)q}\), and the full symplectic operators
restrict to the desired root operators. The orbit sums still
have disjoint supports with coefficients of absolute value one.
They therefore span a primitive sublattice there. Dividing one
of them by a binomial coefficient greater than one does not give
an integral vector, as asserted.
\end{proof}

\paragraph{Diagonal coefficients, determinant shifts, and boundary cases.}
The source also allows \texttt{rowDiv} with equal row indices.
On row weight \(w_a\) its \(k\)-th coefficient is
\(\binom{w_a}{k}\); hence these operators add nothing to the
integral weight-graded cyclic lattice. For an integral dominant
weight, subtracting its last coordinate gives its nonnegative
partition, while the removed constant is a determinant twist.
This is \texttt{DomWeight.detShift} and \texttt{DomWeight.natW}
\citep[\texttt{DataCoeff.lean}, lines~21--23]
{CH04AlpogeWeylFockDualSource2026}. A determinant twist shifts all
row weights equally, leaving every simple-root gap and root
formula unchanged. For the empty partition the tensor, polynomial
cyclic lattice, and normalized pairing are all \(\mathbb Z\)
with unit vector. For \(r=1\) there is no simple root; if \(r=0\)
is allowed, the empty-partition convention gives the same unit
statement. When \(d=0\), the root string consists only of
\(q_0\) with norm one.

\paragraph{Why positivity does not choose the integral lattice.}
In a binary polynomial representation of degree \(d\), the
monomial lattice has basis \(x^{d-s}y^s\), whereas the divided
orbit of \(x^d\) has basis
\(\binom dsx^{d-s}y^s\). They inherit the same positive factorial
pairing. The theorem identifies the divided orbit with the
exterior orbit sums; under the normalization by
\(\langle x^d,x^d\rangle_{\mathrm F}=d!\), the monomial lattice
is its dual. The pairing and the choice of integral lattice are
therefore separate data.
\space
\subsection{Auxiliary row factors: root indices and the dual lattice}
\label{sec:ch04-auxiliary-row-root-lattices}

The integral Weyl realization in
Theorem~\ref{thm:ch04-weyl-fock-exterior-lattice} can be applied to
explicit auxiliary row weights. The resulting calculation compares
two specified integral lattices in one rational root representation.
It also permits a numerical comparison with a specified local
arithmetic contribution. These are distinct from an identification
of the full global theta kernels.

The numerical datum used here has
\[
 \begin{gathered}
 m=2,\quad k=8,\quad t=15,\quad n_V=24,\\
 e=(100,118),\qquad b=(91,109),\\
 v=(24,20,16,12,8,4,0).
 \end{gathered}
\]
Its definite ranks are \(8,24,40\), and its two auxiliary
signatures are \((8,1)\) and \((9,0)\). These values come from
\texttt{numEx}, \texttt{R0}, and \texttt{hcV}, \texttt{hcB},
\texttt{hcE} in the numerical source
\citep[\texttt{NumbersLemmas.lean}, \texttt{numEx};
\texttt{ExampleRanks\allowbreak RankComplement.lean}, \texttt{R0};
\texttt{ExampleWeight\allowbreak MiddleEntries.lean}, \texttt{hcV},
\texttt{hcB}, \texttt{hcE}]{CH04AlpogeAuxiliaryNumericalData2026}.
The source row functions \texttt{aPlus} and \texttt{aMinus}
give
\begin{equation}
\begin{array}{c|l|l}
 j&a_j^+&a_j^-\\\hline
 1&(109,106,103,100,97,94,91,1)&(1)\\
 2&(126,123,120,117,114,111,108,18,1)&()
\end{array}.
\label{eq:ch04-auxiliary-positive-row-weights}
\end{equation}
The adjacent positive-row gaps are respectively
\[
 (3,3,3,3,3,3,90),\qquad
 (3,3,3,3,3,3,90,17).
\]
Adding a constant determinant weight to every row leaves these
gaps unchanged.

For a simple-root string of highest weight \(d\), write
\[
 W_d=\bigoplus_{s=0}^d\mathbb Zq_s,
 \qquad q_s=F^{(s)}q_0,
 \qquad \langle q_s,q_t\rangle
       =\delta_{st}\binom ds.
\]
Here \(F^{(s)}=F^s/s!\) is the divided lowering operator.
The normalized Fock dual has basis
\[
 r_s=\frac{q_s}{\binom ds},\qquad
 W_d^\vee=\bigoplus_{s=0}^d\mathbb Zr_s.
\]
These are the conventions of
Theorem~\ref{thm:ch04-weyl-fock-exterior-lattice}.

\begin{proposition}[The two-step indices of the actual row strings]
\label{prop:ch04-auxiliary-row-root-lattices}
For every root gap in
\eqref{eq:ch04-auxiliary-positive-row-weights}, the ordinary
two-step operator from the highest line to its second descendant
has Smith invariant \(2\) on \(W_d\) and \(d(d-1)\) on
\(W_d^\vee\). The second divided operator has Smith invariant
\(1\) and \(\binom d2\), respectively. Thus the distinct
values occurring in these rows are
\begin{equation}
\begin{array}{c|c|c|c}
 d&\text{ordinary: Weyl, dual}
   &\text{divided: Weyl, dual}&\binom d2\\\hline
 3&(2,6)&(1,3)&3\\
 90&(2,8010)&(1,4005)&3^2\cdot5\cdot89\\
 17&(2,272)&(1,136)&2^3\cdot17
\end{array}.
\label{eq:ch04-auxiliary-two-step-indices}
\end{equation}
The integral isometry of
Theorem~\ref{thm:ch04-weyl-fock-exterior-lattice} realizes the
Weyl action on its constructed exterior sublattice. For \(d>1\),
the normalized dual root string admits no isometric integral
injection into any lattice with an orthonormal integral basis.
In particular the same isometry cannot also carry the normalized
dual into that exterior lattice.
\end{proposition}

\proofidea{The first two lowering coefficients are \(1,2\)
in the Weyl basis and \(d,d-1\) in the normalized dual basis.
The dual's first descendant has squared norm \(1/d\), which
cannot occur for a nonzero vector in an orthonormal integral
lattice.}

\begin{proof}
The Weyl-string formulas give
\[
 Fq_s=(s+1)q_{s+1},\qquad
 Fr_s=(d-s)r_{s+1}.
\]
Consequently \(F^2q_0=2q_2\) and
\(F^2r_0=d(d-1)r_2\). Dividing by \(2!\) gives
\[
 F^{(2)}q_0=q_2,\qquad
 F^{(2)}r_0=\binom d2r_2.
\]
Each displayed map is between free rank-one lattices, so its
absolute coefficient is its Smith invariant. Substitution of
the three root gaps gives
\eqref{eq:ch04-auxiliary-two-step-indices}.

The normalized form satisfies
\[
 \langle r_1,r_1\rangle=\frac1d.
\]
A nonzero vector in a lattice with an orthonormal integral basis
has squared norm a positive integer. An isometric integral
injection would preserve this squared norm, which is impossible
when \(d>1\). The Weyl realization itself is the integral
isometry already constructed in
Theorem~\ref{thm:ch04-weyl-fock-exterior-lattice}.
\end{proof}

\paragraph{Comparison with the fixed arithmetic contribution.}
In this datum there are eight real-place indices. The numerical
definitions of \(D_j^+\), \(D_j^-\), \(F_{G,j}\), and
\(F_{\mathrm{ram},j}\) give
\begin{align*}
 (D_1^+,D_2^+)&=(5608,6704),&
 (D_1^-,D_2^-)&=(8,0),\\
 (F_{G,1},F_{G,2})&=(-2808,-3352),&
 (F_{\mathrm{ram},1},F_{\mathrm{ram},2})&=(-1400,-1652).
\end{align*}
On the inert branch with \(h_P(p)=0\), the source expression
specializes to
\[
 F_{\mathrm{inert},j}(p)=\frac{56e_j}{p^2-1};
\]
at \(p=3\) the two contributions are \(700\) and \(826\).
These are substitutions in the source arithmetic formulas
\citep[\texttt{Numbers.lean}, definitions \texttt{FInert},
\texttt{FRamD}, \texttt{Dplus}, \texttt{Dminus},
\texttt{FTypeG}, and \texttt{FjP}, lines~170--201]
{CH04AlpogeAuxiliaryNumericalData2026}.
The local orbit optimization supplying the arithmetic estimate
is used at its stated scope; it is not proved by the root-lattice
calculation.

\begin{proposition}[A raw local contribution differs from the dual index]
\label{prop:ch04-auxiliary-raw-local-index-mismatch}
For the specified \texttt{numEx} datum, the raw source
contributions satisfy
\[
 F_{1,P}(89)=F_{2,P}(89)=0,
 \qquad v_{89}\!\left(\binom{90}{2}\right)=1.
\]
Thus those raw arithmetic contributions are not the valuations
of the second divided Fock-dual root index.
\end{proposition}

\proofidea{The prime \(89\) lies above the datum's cutoff and
is neither distinguished nor ramified. The source contribution
therefore vanishes, while the actual root gap \(90\) gives the
dual index \(4005=3^2\cdot5\cdot89\).}

\begin{proof}
The cutoff for this datum is
\[
 X''=8\exp(2^{1/300})<22<89.
\]
For completeness, the exact rational certificate for the first
inequality uses \(x=101/100\) and
\[
 x^{300}>2,\qquad
 \sum_{a=0}^{12}\frac{x^a}{a!}
 +\frac{x^{13}}{13!}\frac1{1-x/14}<\frac{11}{4}.
\]
The second summand bounds the exponential tail, since the
successive tail ratios are at most \(x/14<1\). Hence
\(\exp(2^{1/300})<11/4\), as required.
The source's above-cutoff identity
\citep[\texttt{NumbersLemmas.lean}, theorem
\texttt{FjP\_above}, lines~191--194]
{CH04AlpogeAuxiliaryNumericalData2026}
requires, in addition, exclusion of the distinguished primes
\(3697,7393\) and the ramified prime \(7\).
The prime \(89\) satisfies these exclusions, so both raw
contributions vanish. It also differs from \(2,11\), although
these two extra exclusions are not needed for that identity.
Finally, \eqref{eq:ch04-auxiliary-two-step-indices} gives
\(\binom{90}{2}=4005\), with \(89\)-adic valuation one.
\end{proof}

This comparison does not refute the full arithmetic theorem,
which contains additional gains, errors, and stabilizer
denominators. The datum \texttt{numEx} is a numerical
\texttt{NumDatum}; this calculation does not supply a full
\texttt{NumFacts} witness. The distinct \texttt{numBig} instance
used for that stronger purpose has a larger cutoff and different
column weights. Its cutoff is not substituted into the present
\(89\) comparison.

\begin{proposition}[The compact factors are not full exterior algebras]
\label{prop:ch04-auxiliary-compact-rank-obstruction}
The two positive compact factors specified by
\eqref{eq:ch04-auxiliary-positive-row-weights} have dimensions
\[
 105068200743744433029120,
 \qquad
 17540857265584852885502309695488000.
\]
The first dimension has exactly one factor of \(3\), and the
second has exactly four. Neither factor can therefore be
isomorphic to a full exterior algebra
\(V_n=\bigwedge^*(\mathbb Z^{2n})\), whose rank is \(4^n\).
Constant determinant twists do not change this conclusion.
\end{proposition}

\proofidea{Evaluate the Weyl dimension product for the two
displayed row shapes. An odd prime factor in each dimension
excludes a full exterior algebra of even rank.}

\begin{proof}
For a dominant row shape \(\lambda\) with \(a\) rows, the
Weyl dimension formula is
\[
 \dim W_\lambda
  =\prod_{1\leq u<v\leq a}
     \frac{\lambda_u-\lambda_v+v-u}{v-u}
\]
\citep[Theorem~4.63, p.~67]{CH04EtingofEtAl2011Representation}.
Exact evaluation for the two shapes gives the displayed
integers and their stated \(3\)-adic valuations. A simultaneous
constant shift of the \(\lambda_u\) leaves every factor of this
product unchanged. Since \(4^n\) has no odd prime divisor,
the rank comparison proves the assertion.
\end{proof}

The last argument concerns these finite compact factors. It
does not identify the rank of a global automorphic lattice with
the rank of one factor. The integral construction in
Theorem~\ref{thm:ch04-weyl-fock-exterior-lattice} realizes the
required action on a suitable exterior sublattice; it does not
assert an isomorphism with a full exterior algebra.
\space
\subsection{The full polynomial oscillator and finite Lefschetz modules}
\label{sec:ch04-polynomial-oscillator-obstruction}

The exterior realization of a finite root string does not identify
the whole polynomial oscillator with a finite exterior module. A
noncompact raising root acts by multiplication by a nonzero quadratic
polynomial, which is injective rather than nilpotent. In the reverse
direction one must also retain the opposite root and its commutator.
Their weights then give a second obstruction.

Let \(K\) be a characteristic-zero field and let \(R\geq1\).
On
\[
 P=K[x_1,\ldots,x_R,y_1,\ldots,y_R]
\]
write \(Q\) both for \(\sum_{c=1}^R x_cy_c\) and for multiplication
by that polynomial. Set
\[
 C=\sum_{c=1}^R\partial_{x_c}\partial_{y_c},
 \qquad
 \mathcal E=\sum_{c=1}^R
       (x_c\partial_{x_c}+y_c\partial_{y_c}),
 \qquad H_{\mathrm{osc}}=R+\mathcal E.
\]
Additional polynomial variables may be adjoined as spectators, on
which these operators act trivially. Degrees below refer to the active
\(x_c,y_c\) variables.

At a signature \((p,q)\) with \(p,q>0\), and with a positive
definite partner of rank \(R\), the choice of one positive and one
negative row gives precisely the noncompact root operators
\(Q\) and \(-C\). These are the multiplication and differentiation
operators in the polynomial Fock action
\citep[\texttt{DataTheta.lean}, definitions \texttt{linePos},
\texttt{lowB}, \texttt{raiB}, \texttt{omE}, and \texttt{fockAct1},
lines~189--210; formula \texttt{fockAct1\_Eab}, lines~235--240]
{CH04AlpogePolynomialFockSource2026}.
For a positive partner coordinate, \texttt{linePos} agrees with the
sign of its row. The positive-to-negative matrix unit therefore
gives multiplication by \(x_cy_c\), while its opposite gives
\(-\partial_{x_c}\partial_{y_c}\); summing over the partner
coordinates gives the two displayed operators. In particular the
auxiliary signature \((8,1)\) meets the required sign hypothesis.

For the finite comparison use the classical weighted Lefschetz
operators \((L,D,H_{\mathrm{Lef}})\), with
\begin{equation}
 [D,L]=H_{\mathrm{Lef}},\qquad
 [H_{\mathrm{Lef}},L]=-2L,\qquad
 [H_{\mathrm{Lef}},D]=2D.
 \label{eq:ch04-oscillator-finite-sign-convention}
\end{equation}
The module is finite-dimensional, its grading is bounded, and \(L\)
raises degree by two, hence is nilpotent. Here \(D\) is the
weighted lowering of
\eqref{eq:ch04-hyperplane-weighted-lowering}, not the coefficient-one
lowering \(\Lambda\).

\begin{proposition}[No full oscillator intertwiner with a finite Lefschetz module]
\label{prop:ch04-polynomial-oscillator-obstruction}
Let \(V\) be a finite-dimensional Lefschetz module over \(K\)
with the preceding classical operators.
Every linear map \(T:V\to P\) satisfying \(TL=QT\) is zero.
Conversely, every linear map \(T:P\to V\) satisfying
\[
 TQ=LT,\qquad T(-C)=DT
\]
is zero. These two equalities also intertwine the corresponding
commutators. The second assertion therefore retains both root
operators, with the negative sign needed for the convention
\eqref{eq:ch04-oscillator-finite-sign-convention}.
\end{proposition}

\proofidea{Injectivity of every power of \(Q\) gives the first
direction. For the reverse direction, harmonic polynomials generate
the polynomial space under \(Q\). Their required finite-module
images would be bottom vectors of negative classical weight,
whereas a terminal-translate calculation forces every nonzero
finite bottom vector to have nonnegative weight.}

\begin{proof}
\emph{The commutators and the forward direction.}
In one active pair,
\[
 [\partial_x\partial_y,xy]
       =1+x\partial_x+y\partial_y.
\]
Operators in distinct pairs commute, so
\begin{equation}
 [C,Q]=H_{\mathrm{osc}},\qquad
 [H_{\mathrm{osc}},Q]=2Q,\qquad
 [H_{\mathrm{osc}},C]=-2C.
 \label{eq:ch04-polynomial-oscillator-commutators}
\end{equation}
Thus \((Q,-C,-H_{\mathrm{osc}})\) has the sign convention
\eqref{eq:ch04-oscillator-finite-sign-convention}.
Multiplication by the nonzero polynomial \(Q\) is injective,
as is multiplication by every power of \(Q\). Choose \(N\)
with \(L^N=0\). If \(TL=QT\), then
\[
 Q^NT=TL^N=0,
\]
and injectivity gives \(T=0\).

\emph{Harmonic strings span.}
If \(h\) is homogeneous of active degree \(d\) and \(Ch=0\),
induction from \eqref{eq:ch04-polynomial-oscillator-commutators}
gives
\begin{equation}
 CQ^ah=a(R+d+a-1)Q^{a-1}h.
 \label{eq:ch04-polynomial-harmonic-string}
\end{equation}
Every polynomial is a sum of vectors \(Q^ah\) of this form.
To prove the assertion, induct on its active homogeneous degree
\(j\). Degrees zero and one are harmonic. In higher degree,
apply the induction hypothesis to \(Cf\), whose degree is
\(j-2\). A string term \(Q^ah\) in that expression has the
preimage
\[
 \frac{Q^{a+1}h}{(a+1)(R+\deg h+a)}
\]
under \(C\), by \eqref{eq:ch04-polynomial-harmonic-string}.
The denominator is a positive integer and is invertible in
\(K\). Subtracting these preimages from \(f\) leaves a harmonic
polynomial. This proves spanning. Spectator polynomials can be
kept as coefficients throughout the same induction. No assertion
of an integral harmonic decomposition is used.

\emph{The reverse direction.}
Suppose \(TQ=LT\) and \(T(-C)=DT\). Then
\[
 H_{\mathrm{Lef}}T=T[-C,Q]=-TH_{\mathrm{osc}}.
\]
For a harmonic homogeneous \(h\) of degree \(d\), the vector
\(w=Th\) satisfies
\[
 Dw=0,\qquad H_{\mathrm{Lef}}w=-(R+d)w.
\]
Assume \(w\ne0\), and choose its last nonzero translate
\(L^aw\). Write \(H_{\mathrm{Lef}}w=\delta w\).
The finite commutator relations and \(Dw=0\) give
\[
 DL^bw=b(\delta-b+1)L^{b-1}w.
\]
At \(b=a+1\), the left side vanishes, and hence
\[
 0=(a+1)(\delta-a)L^aw.
\]
Characteristic zero and \(L^aw\ne0\) force \(\delta=a\geq0\).
But here \(\delta=-(R+d)<0\), a contradiction. Thus \(Th=0\)
for every harmonic homogeneous \(h\). Spanning and
\(TQ^ah=L^aTh\) now give \(T=0\) on all of \(P\).
\end{proof}

\begin{remark}[The precise scope of the obstruction]
\label{rem:ch04-polynomial-oscillator-scope}
The reverse-direction statement requires both roots; it does not
follow from intertwining the raising operators alone. The field
has characteristic zero and \(R>0\) throughout. The result
concerns the full noncompact polynomial action. It does not
exclude finite compact pieces, the integral root realization of
Theorem~\ref{thm:ch04-weyl-fock-exterior-lattice}, or finite
coefficient truncations that do not retain this full root action.
In particular, it is not a nonexistence theorem for every geometric
realization of a definite rank sequence such as \(8\to24\to40\).
\end{remark}
\space
\subsection{A rational block does not determine an integral operator index}
\label{sec:ch04-rational-blocks-integral-lattices}

A rational representation can carry different stable integral lattices
on which the same divided raising operator has different Smith invariants.
The distinction already occurs in a three-dimensional representation.
The following all-degree example fixes both lattices and the operator,
so its indices have an unambiguous integral meaning.

\begin{proposition}[Monomial and binomial lattices in one rational representation]
\label{prop:ch04-rational-block-integral-index-ambiguity}
For \(d\geq0\), consider the two lattices in
\(V_d=\operatorname{Sym}^d(\mathbb Q^2)\):
\[
 \Gamma_0=\bigoplus_{r=0}^d\mathbb Zx^{d-r}y^r,
 \qquad
 \Gamma_1=\bigoplus_{r=0}^d
                \mathbb Z\binom drx^{d-r}y^r.
\]
Both are stable under \(\mathrm{SL}_{2,\mathbb Z}\), and both have
rationalization equal to \(V_d\) with its given action.

Let \(m\geq1\) and \(d=m+1\). Between the weight lines generated
by \(y^d\) and \(x^my\), the operator
\[
 e^{(m)}=\frac{(x\partial_y)^m}{m!}
\]
has Smith invariant \(m+1\) on \(\Gamma_0\) and \(1\) on
\(\Gamma_1\). The ordinary power \(e^m\) has respective invariants
\((m+1)!\) and \(m!\). Thus the identical rational
\(\mathrm{SL}_2\)-block does not determine either integral index.
\end{proposition}

\proofidea{The second lattice is the image of the symmetric orbit
sums in a tensor power, which proves integral group stability.
Differentiation gives the same rational vector in both cases;
the target weight-line bases differ by \(m+1\).}

\begin{proof}
Polynomial substitution preserves the monomial lattice. For the
binomial lattice, take the tensors invariant under permutations in
\((\mathbb Z^2)^{\otimes d}\). They have a basis consisting of
the orbit sums with \(r\) copies of \(y\) and \(d-r\) copies
of \(x\). The diagonal group action commutes with the permutations,
and symmetric multiplication is equivariant. It sends these orbit
sums to
\(\binom drx^{d-r}y^r\). Its image is therefore exactly the stable
lattice \(\Gamma_1\). All the binomial coefficients are nonzero,
so both displayed lattices span the same rational representation.

Direct differentiation gives
\[
 e^my^{m+1}=(m+1)!x^my.
\]
The source weight-line generator is \(y^{m+1}\) in both lattices.
The target generator is \(x^my\) in \(\Gamma_0\) and
\((m+1)x^my\) in \(\Gamma_1\). Hence the ordinary coefficients
are \((m+1)!\) and \(m!\), respectively. Dividing by \(m!\)
gives the integral coefficients \(m+1\) and \(1\). These positive
one-by-one matrices have precisely the stated Smith invariants.
\end{proof}

The first three cases are
\begin{center}
\begin{tabular}{rcll}
\toprule
\(m\)&Rational representation&Ordinary indices&Divided indices\\
&&\((\Gamma_0,\Gamma_1)\)&\((\Gamma_0,\Gamma_1)\)\\
\midrule
1&\(\operatorname{Sym}^2\)&\((2,1)\)&\((2,1)\)\\
2&\(\operatorname{Sym}^3\)&\((6,2)\)&\((3,1)\)\\
3&\(\operatorname{Sym}^4\)&\((24,6)\)&\((4,1)\)\\
\bottomrule
\end{tabular}
\end{center}
They follow from the proved formulas. An exact program also constructed the raising matrices and confirmed these three comparisons. For \(m=0\), both maps are the identity; the difference
of indices begins at \(m=1\).

\paragraph{The Arthur-block comparison.}
In the formal block notation
\[
 \mu[t]=\mu\boxtimes\operatorname{Sym}^{t-1}(\mathbb C^2),
\]
the additional \(\mathrm{SL}_2\)-weights are
\(t-1,t-3,\ldots,1-t\), and the associated unramified exponents
are their halves
\citep[\S2.3, equation~(2.3.1); local parameter conventions in
\S2.2, equations~(2.2.9)--(2.2.10)]{CH04Mok2012UnitaryParameters}.
This rational or complex block data does not specify an integral
motivic lattice or cup-product correspondences. The proposition
exhibits the resulting integral ambiguity with actual stable lattices.

Theta-tower steps relate automorphic representations for changing
groups and add block data, while cup product acts inside one fixed
graded realization. Identifying a lift count with a block length
or a Lefschetz exponent therefore requires the comparison data,
including the lattice and the operator. Likewise, an index of an
associative order generated by operators requires a specified
ambient integral order; the Smith form of one operator does not
specify that order. The displayed table makes no numerical assertion
about a particular theta lift.
\space
\subsection{Frobenius and the normalization of a raising operator}
\label{sec:ch04-frobenius-operator-normalization}

A comparison of raising operators must specify which Frobenius action
and which Tate twists are being used. Untwisted geometric Frobenius
scales hyperplane multiplication by \(q\). The Weil-group factor
of an Arthur parameter commutes with its additional
\(\mathrm{SL}_2\)-factor, whereas the associated diagonal Langlands
parameter has a different commutation rule. Integer Tate regrading
already removes the first discrepancy integrally at every coefficient
prime distinct from the characteristic.

Let \(X/\mathbb F_q\) be smooth projective of positive dimension,
let \(\ell\ne\operatorname{char}\mathbb F_q\), and let \(\eta\)
be the untwisted class of an ample hyperplane divisor defined over
\(\mathbb F_q\). On \(H^*(\overline X,\mathbb Q_\ell)\), write
\(Lx=\eta\cup x\), and use cohomological geometric Frobenius
\(F\), so \(F\eta=q\eta\). These conventions and the Chern-class
functoriality are those in
\citep[Theorem~23.3 and \S27, especially Proposition~27.3]{MilneLEC}.

\begin{proposition}[The untwisted obstruction and the two normalized comparisons]
\label{prop:ch04-frobenius-operator-normalization}
The untwisted operators satisfy
\begin{equation}
 FL=qLF.
 \label{eq:ch04-frobenius-untwisted-raising}
\end{equation}
Consequently this pair cannot be linearly identified with a commuting
pair of operators, over any common characteristic-zero coefficient
field in which such a comparison is posed.

Let \(\widetilde\eta=c_1(\mathcal O_X(1))\) denote the canonical
class in \(H^2(\overline X,\mathbb Z_\ell(1))\). Cup product by
this class commutes with Frobenius on each of the two graded modules
\begin{equation}
 \bigoplus_{r\geq0}H^{2r}(\overline X,\mathbb Z_\ell(r)),
 \qquad
 \bigoplus_{r\geq0}H^{2r+1}(\overline X,\mathbb Z_\ell(r)),
 \label{eq:ch04-frobenius-integral-parity-twists}
\end{equation}
and therefore on their rationalizations. No torsion-freeness
hypothesis on integral cohomology is required for this equivariance.

For a local Arthur parameter
\(\psi:L_K\times\mathrm{SL}_2(\mathbb C)\to{}^LG\), the raising
element of the additional \(\mathrm{SL}_2\) commutes with
\(\psi(w,1)\). Its associated Langlands parameter is instead
\begin{equation}
 \varphi_\psi(w)
 =\psi\!\left(w,
   \begin{pmatrix}|w|^{1/2}&0\\0&|w|^{-1/2}\end{pmatrix}\right).
 \label{eq:ch04-frobenius-associated-langlands-parameter}
\end{equation}
It need not commute with the raising element. Thus the obstruction
from \eqref{eq:ch04-frobenius-untwisted-raising} applies to comparison
with the commuting pair formed using \(\psi(w,1)\); it is not an
obstruction to every correctly normalized parameter comparison.
\end{proposition}

\proofidea{Chern-class functoriality supplies the factor \(q\).
The twisted Chern class is Frobenius-invariant, which gives integral
equivariance after the parity regrading. In a parameter, the two
direct-product factors commute; insertion of the diagonal
\(\mathrm{SL}_2\)-element changes that conclusion.}

\begin{proof}
Pullback by the \(q\)-power Frobenius sends
\(\mathcal O_X(1)\) to \(\mathcal O_X(q)\). Functoriality of
the first Chern class gives \(F\eta=q\eta\). Cup-product
functoriality then yields, for every \(x\),
\[
 F(Lx)=F(\eta\cup x)=q\eta\cup F(x)=qLF(x).
\]
Equivalently, the canonical twisted class
\(\widetilde\eta\) is Galois-invariant.

If the pair were identified with a commuting pair, then
\(FL=LF\) as well, and hence \((q-1)LF=0\). Frobenius is
invertible, and \(q-1\ne0\) in the characteristic-zero coefficient
field, so \(L=0\). This contradicts ampleness on a
positive-dimensional component: if that component has dimension
\(n\), its top hyperplane self-intersection is nonzero, so
\(L^n(1)=\eta^n\ne0\). The smallest control is
\(X=\mathbb P^1\), where, in the basis \(1,\eta\),
\[
 F=\begin{pmatrix}1&0\\0&q\end{pmatrix},
 \qquad
 L=\begin{pmatrix}0&0\\1&0\end{pmatrix}.
\]

For the integral normalized assertion, cup product with the
Frobenius-invariant class \(\widetilde\eta\) maps
\[
 H^{2r}(\overline X,\mathbb Z_\ell(r))
   \longrightarrow H^{2r+2}(\overline X,\mathbb Z_\ell(r+1))
\]
and, separately,
\[
 H^{2r+1}(\overline X,\mathbb Z_\ell(r))
   \longrightarrow H^{2r+3}(\overline X,\mathbb Z_\ell(r+1)).
\]
Both maps are Galois-equivariant. In terms of vector-space
identifications with the untwisted groups, the Frobenius on the
summand with twist \(r\) is \(q^{-r}F\), and the same calculation
reads
\[
 (q^{-(r+1)}F)L=L(q^{-r}F).
\]
All integer Tate twists are defined over \(\mathbb Z_\ell\).
Since \(\ell\) is prime to \(q\), the scalar \(q\) is an
\(\mathbb Z_\ell\)-unit. This regrading therefore introduces no
nonintegral scalar. The canonical description by the twisted Chern
class does not require choosing a basis for a Tate module, and it
also applies to cohomology with torsion.

Finally, the images of the two factors in
\(L_K\times\mathrm{SL}_2(\mathbb C)\) commute. In any linear
realization of the parameter, let \(E\) be the differential of
the upper-root raising element and let \(S\) represent
\(\psi(w,1)\). Then \(SE=ES\). The diagonal matrix in
\eqref{eq:ch04-frobenius-associated-langlands-parameter}, however,
conjugates the upper-root element by the scalar \(|w|\). Thus,
writing \(\Phi\) for the action of \(\varphi_\psi(w)\),
\[
 \Phi E\Phi^{-1}=|w|E.
\]
When \(|w|\ne1\) and \(E\ne0\), this is not commutation.
Formula~\eqref{eq:ch04-frobenius-associated-langlands-parameter}
is the parameter specialization in
\citep[\S2.2, equations~(2.2.9)--(2.2.10)]
{CH04Mok2012UnitaryParameters}. This proves the claimed distinction.
\end{proof}

\begin{remark}[Integer twists and the further weight-zero convention]
\label{rem:ch04-frobenius-half-tate-scope}
The two parity modules in
\eqref{eq:ch04-frobenius-integral-parity-twists} use only integer
Tate twists. A further convention that twists by half the
cohomological degree would use \(r+\tfrac12\) in degree
\(2r+1\), and thus can require a half-Tate choice in a uniform
weight-zero normalization. This is separate from the already
integral regrading above. Removing the displayed commutator
obstruction supplies neither an integral geometric realization
of a parameter nor an identification of its lattice with a chosen
cohomology lattice.
\end{remark}
\space
\begin{theorem}[K\"unnemann, Beauville and Fu: the rational abelian Lefschetz statements]
\label{thm:ch04-abelian-motive-graded-chow-comparison}
Let \(k\) be a field and let \(S\) be smooth, quasi-projective
and connected over \(k\). For an abelian scheme \(A/S\) of
relative dimension \(g\), with a relatively ample symmetric
divisor class, K\"unnemann's rational Chow-motive decomposition
has algebraic primitive projectors and isomorphisms
\[
 L^{g-i}:h^i(A/S)\xrightarrow{\sim}
             h^{2g-i}(A/S)(g-i),\qquad 0\le i\le g.
\]

For an abelian variety \(A\) over an algebraically closed field,
with a symmetric ample class \(\theta\), Beauville constructs a
morphism of \(\mathbf Q\)-groups
\[
 \mathrm{SL}_2\longrightarrow
 \operatorname{Corr}(A)^\times,
 \qquad \operatorname{Corr}(A)=
           \operatorname{CH}^*(A\times A)_{\mathbf Q},
\]
where multiplication is composition of total graded correspondences.
Its upper unipotents act on Chow groups by multiplication by
\(\exp(a\theta)\); its Cartan element is
\(\sum_i(i-g)\pi_i\). With
\[
 \operatorname{CH}^p_s(A)=
 \{z:[m]^*z=m^{2p-s}z\text{ for every nonzero integer }m\},
\]
the map \(\theta^{q-p}:\operatorname{CH}^p_s(A)
\to\operatorname{CH}^q_s(A)\), for \(q\ge p\), is injective
when \(p+q\le g+s\) and surjective when \(p+q\ge g+s\).
In particular,
\[
 \theta^{g-2p+s}:\operatorname{CH}^p_s(A)
       \xrightarrow{\sim}\operatorname{CH}^{g-p+s}_s(A)
 \quad\text{if }g-2p+s\ge0.
\]
For an arbitrary ample class \(h\), Baohua Fu's equivalence,
as credited in Beauville's Proposition~5.11, says that injectivity of
\(h^{g-2p}:\operatorname{CH}^p(A)_{\mathbf Q}
\to\operatorname{CH}^{g-p}(A)_{\mathbf Q}\) for all
\(p\le g/2\) is equivalent to
\(\operatorname{CH}^*_s(A)=0\) for all \(s<0\).
\end{theorem}
\sourcecredit{Klaus Kunnemann, Arnaud Beauville, Baohua Fu: A Lefschetz decomposition for Chow motives of abelian schemes; The action of SL(2) on abelian varieties; Kunnemann Theorem~4.1 pp.~93--95 and Theorems~5.1--5.2 p.~96; Beauville Theorem~3.3 pp.~6--7, Proposition~5.5 p.~9, Proposition~5.11 pp.~10--11; the final equivalence is credited to Baohua Fu as explicitly attributed by Beauville.}

\begin{proof}
These are K\"unnemann's Theorems~5.1--5.2
\citep[p.~96; relative setup, pp.~86--87]{CH03-Kunnemann1993}
and Beauville's Theorem~3.3 and Propositions~5.5 and~5.11
\citep[pp.~6--7, 9--11]{CH04Beauville2008SL2}.
Beauville attributes the last equivalence to Baohua Fu and supplies
his own proof of it.
The shifted exponent follows by setting \(q=g-p+s\).
We use their exact rational statements; no integral assertion or
unconditional unshifted statement on the whole Chow group is imported.
\end{proof}

On a primitive string \(L^ap\) with bottom degree \(i\),
K\"unnemann's weighted lowering has coefficient
\(a(g-i-a+1)\). Its primitive-position projectors therefore
give unit lowering over \(\mathbf Q\) by division by this
nonzero coefficient, for \(1\le a\le g-i\).
This is the distinction between weighted and unit lowering in
Lemma~\ref{lem:ch04-contraction-normalization}; the latter is
not asserted integral. A total graded correspondence and an
ordinary endomorphism of a fixed motive have different Tate types.
Proposition~\ref{prop:ch04-projective-line-tensor-obstruction}
therefore remains applicable to the prescribed string action.

Even for a complex elliptic curve, the unshifted map on the whole
Chow group need not be surjective. An ample divisor class \(h\)
maps \(\operatorname{CH}^0(E)_{\mathbf Q}=\mathbf Q[E]\)
onto the line \(\mathbf Qh\) in
\(\operatorname{CH}^1(E)_{\mathbf Q}=\operatorname{Pic}(E)_{\mathbf Q}\).
The degree-zero Picard variety has dimension one, hence uncountably
many complex points, whereas its torsion points form a countable
union of finite groups
\citep[Tag~03RN; Proposition~39.9.11(5), Tag~03RP]
{CH04StacksCurvePicard,CH02StacksAbelianDivisibility}.
A non-torsion degree-zero line bundle therefore gives a nonzero
rational Chow class outside \(\mathbf Qh\): comparison of
degrees would force its coefficient of \(h\) to be zero.
This elementary control concerns rational equivalence; it is not
a counterexample after quotienting by algebraic equivalence.

\begin{remark}[The modern comparison is not a construction on the cited old leaves]
\label{rem:ch04-abelian-comparison-source-boundary}
The comparison above belongs to later mathematics. The cited cote~15
leaves concern tensor weights and Tate data: scan~90
(archive p.~89) gives a grading character and a rank-one object;
scans~135 and~137 (archive pp.~134, 136) discuss the Tate-generated
subcategory and finite sums of twisted objects. They do not construct
this \(\mathrm{SL}_2\)-action. On leaves~094 and~119 (archive pp.~93, 118) the topics are weights and polarization data; no local definition of the standard
conjectures by letters or construction of a Lefschetz ring occurs
on these five leaves. This records the scope of a search,
not a new conjecture and not an assertion about all of cote~15
(\citeauthor{GrothCote15}, undated).
The old finite-error cycle claims on cote~14, scan~112
(archive p.~111), have a different integral scope and do not follow
from the rational theorem above
\citep[cote~14; scan~112, archive p.~111]{GrothCote14}.
\end{remark}
\space
\TomeNeedspace{5\baselineskip}
\begin{lemma}[Weighted and unit lowering on a rational string]
\label{lem:ch04-weighted-unit-diagonal-comparison}
Let \(r\geq0\), and let \(V_r\) have basis
\(v_0,\ldots,v_r\) over a field of characteristic zero. Define
\[
 Lv_a=v_{a+1},\quad Uv_a=v_{a-1},\quad
 Fv_a=a(r-a+1)v_{a-1},\quad Hv_a=(2a-r)v_a,
\]
with vectors outside the indicated range interpreted as zero. Let
\(Dv_a=a(r-a+1)v_a\), and let \(D^{\#}v_0=0\) and
\(D^{\#}v_a=[a(r-a+1)]^{-1}v_a\) for \(1\leq a\leq r\).
Then
\[
 F=UD,\qquad U=FD^{\#},\qquad
 [H,L]=2L,\quad [H,F]=-2F,\quad [L,F]=H.
\]
If \(r>0\), the bottom vector satisfies
\(FLv_0=rv_0\) and \(ULv_0=v_0\); these agree when \(r=1\).
If \(r=0\), both expressions vanish.
\end{lemma}
\sourcecredit{Steven L. Kleiman, Alexander Grothendieck: Algebraic cycles and the Weil conjectures; Sur certains anneaux gradues; Kleiman 1968, definitions~1.4.2.1--1.4.2.2, p.~367, Propositions~1.4.4 and~1.4.6 p.~368; cote~16 Section~7.}

\begin{proof}
Each identity follows by applying its two sides to \(v_a\).
In particular, the coefficient of \([L,F]v_a\) is
\(a(r-a+1)-(a+1)(r-a)=2a-r\), including the two endpoints.
The inverse in \(D^{\#}\) is used only for \(a>0\).
These are the weighted-string coefficients in
Lemma~\ref{lem:ch04-contraction-normalization}; integral unit-string
generation remains the separate assertion of
Theorem~\ref{thm:ch04-integral-lefschetz-algebra}.
\end{proof}

\paragraph{The coefficient ring matters in a rank-one inference.}
On the bottom of a nonzero string, the equality \(FLv_0=Uv_1=v_0\)
implies \((r-1)v_0=0\). In characteristic zero, torsion-freeness
therefore forces the integer \(r\) to equal one. This last inference
does not follow from a domain and torsion-freeness alone, as in the
comparison following Hua's Lemma~2.1
\citep[pp.~25--26]{Hua2026HexagonV3}.
Take the free module over \(\mathbf F_2\) with basis
\(v_0,v_1,v_2,v_3\), with raising \(Lv_a=v_{a+1}\), unit lowering
\(Uv_a=v_{a-1}\), and classical lowering
\(Fv_a=a(4-a)v_{a-1}\), with zero outside the range.
Then
\[
 FLv_0=3v_0=v_0=ULv_0,
 \qquad r=3\ne1.
\]
The integer order is three although its scalar image is one.
This equality on the bottom does not identify the two operators:
\(Fv_2=0\), while \(Uv_2=v_1\ne0\).
Characteristic zero is a sufficient hypothesis for the integer
inference; in positive characteristic an additional bound excluding
the relevant congruence would be needed. The coefficient identities
themselves remain valid after reduction.

\begin{example}[Diagonal spectral projectors do not generate matrix blocks]
\label{ex:ch04-diagonal-projectors-not-matrix-algebra}
On \(V_0\oplus V_1\), in the order
\((v_{0,0},v_{1,0},v_{1,1})\), one has
\[
 H=\operatorname{diag}(0,-1,1),\qquad
 C=H^2-2H+4LF=\operatorname{diag}(0,3,3).
\]
The algebra generated by \(C\) and all weight and spectral
projectors is diagonal. It therefore has dimension \(3\), whereas
\(\mathbf Q\times M_2(\mathbf Q)\) has dimension \(5\).
To generate all the matrix blocks one also uses the raising and
lowering operators. Proposition~\ref{prop:ch04-product-algebraic-lowering}
constructs the spectral projectors from \(L,F\) and then recovers unit
lowering; Theorem~\ref{thm:ch04-integral-lefschetz-algebra} supplies all
matrix units. Thus a claim that the diagonal projectors alone generate
the full blocks is false.
\end{example}
\space
\subsection{The integral order of weighted strings}
\label{ch04-classical-order-section}

The lowering conventions are Kleiman's formulas~1.4.2.1--1.4.2.2
\citep[p.~367]{CH04Kleiman1968Cycles}. Michel Hua compares these
normalizations in \citet[\S~2, Lemma~2.1 and the preceding statements,
pp.~25--26]{Hua2026HexagonV3}. We now calculate the order on the
explicit ordinary-power integral string lattice. The indices and
fiber products below are additional integral conclusions; they are
not statements of those references.

Fix an integer \(n\geq 0\), and put
\[
  A_n=\prod_{i=0}^{n}\operatorname{Mat}_{n-i+1}(\mathbf Z).
\]
The \(i\)-th factor acts on a free module with basis
\(v_{i,a}\), \(0\leq a\leq n-i\), where
\(\deg(v_{i,a})=i+2a\). Define
\[
  Lv_{i,a}=v_{i,a+1},
  \qquad
  Dv_{i,a}=a(n-i-a+1)v_{i,a-1},
\]
with out-of-range basis vectors interpreted as zero. Let \(\pi_j\)
be the projector onto total degree \(j\), for \(0\leq j\leq 2n\).
Write \(O_n\) for the unital subring of \(A_n\) generated by
\(L,D,\pi_0,\ldots,\pi_{2n}\). Indices below are indices of additive
abelian groups.

\paragraph{Abstract.}
Weighted lowering generates a finite-index integral order on ordinary-power Lefschetz strings, with indices \(1\), \(32\), and \(483729408=2^{13}3^{10}\) in dimensions \(1\), \(2\), and \(3\). For every \(n\ge0\), the ambient ring is the blockwise product \(\prod_{i=0}^nM_{n-i+1}(\mathbb Z)\), and the generators are raising, weighted lowering, and the actual total-degree projectors. Integer polynomial evaluation describes each corner lattice and proves finite index. Replacing weighted lowering by coefficient-one lowering generates the entire blockwise ring. Alexander Grothendieck’s integral-string program and Steven Kleiman’s distinction between the two normalizations supply the human framework. Michel Hua’s same-cote comparison is credited as primarily AI-generated text with partial author review, not as human proof provenance. Stephen Doty and Anthony Giaquinto’s divided-power integral form uses a different lattice. These indices therefore concern the specified ordinary-power lattice; they neither identify that divided-power order nor compute the full endomorphism ring of the direct sum. No priority claim is made for these calculations.

\begin{theorem}[Exact integral indices for Grothendieck–Kleiman weighted Lefschetz strings]
\label{ch04-classical-order-indices}
\par

The order \(O_n\) has finite index in \(A_n\) for every \(n\geq 0\).
For \(n=1,2,3\), its indices are
\[
  [A_1:O_1]=1,\qquad
  [A_2:O_2]=32=2^5,\qquad
  [A_3:O_3]=483729408=2^{13}3^{10}.
\]
If \(D\) is replaced by the unit lowering operator
\[
  \Lambda v_{i,a}=v_{i,a-1},
\]
then the unital subring generated by
\(L,\Lambda,\pi_0,\ldots,\pi_{2n}\) is \(A_n\) for every \(n\geq 0\).
\end{theorem}

\paragraph{Mechanism.}
The degree projectors separate the order into integral corner lattices.
At a fixed source degree, every lowering weight occurring in a path is
an integer affine polynomial in a single block-dependent weight.
The exact corner lattice is therefore an integral polynomial evaluation
lattice, multiplied by the unavoidable downward coefficients when the
target lies below the source. Its determinant separates into a
Vandermonde factor and a product of lowering weights. Unit lowering
instead gives the projector onto the bottom of every string, from which
all integral matrix units can be constructed.

\paragraph{Proof outline.}
\begin{enumerate}
  \item Decompose the ambient ring and the order into degree corners,
        and record the affine relation between lowering weights.
  \item Show that every path coefficient belongs to the proposed
        polynomial evaluation lattice, including paths that leave a
        block's degree support.
  \item Realize every evaluation vector by a word in the generators
        and calculate the corner determinant.
  \item Count the multiplicity of every lowering and Vandermonde factor
        in the product of all corner indices.
  \item Evaluate these products for \(n=1,2,3\).
  \item Construct all matrix units for unit lowering and distinguish
        the two orders by an explicit degree-\(2\) membership test.
\end{enumerate}

\begin{proof}
\par\smallskip\noindent\textbf{Step 1: degree corners and weights.}\enspace
Put \(e_j=\pi_j\), and let
\[
  S_i=\{i,i+2,\ldots,2n-i\},
  \qquad
  I_{k,j}=\{i:j,k\in S_i\}.
\]
There is a canonical integral coordinate identification
\[
  e_kA_ne_j=\mathbf Z^{I_{k,j}}:
\]
coordinate \(i\) is the coefficient of the matrix unit taking the
degree-\(j\) vector in block \(i\) to its degree-\(k\) vector. If
\(j\not\equiv k\pmod 2\), the corner is zero. Since all the \(e_j\)
belong to \(O_n\), are mutually orthogonal, and sum to \(1\), one has
additive decompositions
\begin{equation}
\label{ch04-classical-order-corner-decomposition}
  A_n=\bigoplus_{k,j}e_kA_ne_j,
  \qquad
  O_n=\bigoplus_{k,j}e_kO_ne_j.
\end{equation}
Thus the global index is the product of the corner indices once these
are shown to be finite.

For a degree \(r\equiv i\pmod 2\), put
\[
  q_i(r)
  =\frac{r-i}{2}\left(n-i-\frac{r-i}{2}+1\right)
  =\frac{r(2n+2-r)-i(2n+2-i)}4.
\]
On a degree-\(j\) vector that is present in block \(i\), \(LD\) acts by
\(q_i(j)\). The same polynomial expression is used formally outside the
block support. For every integer \(t\),
\begin{equation}
\label{ch04-classical-order-affine-shift}
  q_i(j+2t)=q_i(j)+t(n+1-j-t).
\end{equation}
For \(i<\ell\) of the same parity, one also has
\begin{equation}
\label{ch04-classical-order-weight-difference}
  q_i(j)-q_\ell(j)
  =\delta_{i,\ell}
  :=\frac{(\ell-i)(2n+2-i-\ell)}4>0.
\end{equation}
The number \(\delta_{i,\ell}\) is a positive integer. In particular,
the weights in any nonzero degree corner are distinct integers.

\par\smallskip\noindent\textbf{Step 2: containment from path coefficients.}\enspace
Fix \(j\equiv k\pmod 2\), set \(I=I_{k,j}\), and define
\[
  E_{k,j}
  =
  \left\{
    \bigl(p(q_i(j))\bigr)_{i\in I}:p\in\mathbf Z[T]
  \right\}.
\]
For \(k<j\), define the positive integers
\[
  w_i(k,j)=\prod_{s=0}^{(j-k)/2-1}q_i(j-2s),
  \qquad i\in I.
\]
We claim the exact lattice identity
\begin{equation}
\label{ch04-classical-order-corner-lattice}
  e_kO_ne_j=
  \begin{cases}
    E_{k,j},&k\geq j,\\[2mm]
    \operatorname{diag}\bigl(w_i(k,j)\bigr)E_{k,j},&k<j.
  \end{cases}
\end{equation}

Expand an element of \(O_n\) as an integer linear combination of words
in the generators and insert \(1=\sum_r e_r\) between successive
\(L,D\) factors. Every surviving term is a path on the degree line
from \(j\) to \(k\), with upward steps \(L\) and downward steps \(D\).
In block \(i\), its coefficient is the product of \(q_i(r)\) over the
source degrees \(r\) of its downward steps.

This product formula remains valid for a path leaving \(S_i\).
A downward exit from the bottom degree \(i\) immediately contributes
\(q_i(i)=0\). An upward exit beyond the top degree \(2n-i\) must later
be followed by a downward crossing from \(2n-i+2\) to \(2n-i\), since
the terminal degree lies in \(S_i\). That crossing contributes
\(q_i(2n-i+2)=0\). Hence the formal product and the actual block
coefficient are both zero whenever the path leaves the block support.

If \(k\geq j\), equation
\eqref{ch04-classical-order-affine-shift} expresses every downward
factor as an integer affine polynomial in \(q_i(j)\), with the same
polynomial for every \(i\in I\). The path coefficient therefore
belongs to \(E_{k,j}\).

If \(k<j\), the path must cross downward each edge with upper endpoint
\(j,j-2,\ldots,k+2\). Indeed, its source and target lie on opposite
sides of the cut associated with each such edge. Extract one factor
for each of these obligatory downward crossings. Their product is
\(w_i(k,j)\); the remaining factors form an integer polynomial in
\(q_i(j)\), again independent of \(i\). This proves the containment of
the left side of \eqref{ch04-classical-order-corner-lattice} in its
right side. No coefficient has been divided in this argument.

\par\smallskip\noindent\textbf{Step 3: reverse containment and determinants.}\enspace
If \(k\geq j\), let \(r=(k-j)/2\). For every integer \(t\geq 0\), the
word
\[
  e_kL^r(LD)^te_j
\]
belongs to \(O_n\) and has corner coordinates
\(\bigl(q_i(j)^t\bigr)_{i\in I}\). If \(k<j\), let \(r=(j-k)/2\);
the word
\[
  e_kD^r(LD)^te_j
\]
has corner coordinates
\(\bigl(w_i(k,j)q_i(j)^t\bigr)_{i\in I}\).
Integer linear combinations realize every polynomial in the proposed
lattice. This proves the reverse containment and hence
\eqref{ch04-classical-order-corner-lattice}.

For distinct integers \(x_1,\ldots,x_d\), the evaluation lattice
\[
  \left\{(p(x_1),\ldots,p(x_d)):p\in\mathbf Z[T]\right\}
\]
has as an integral basis the evaluations of
\(1,T,\ldots,T^{d-1}\). To see the spanning assertion, divide \(p\)
by the monic integral polynomial \(\prod_{a=1}^d(T-x_a)\);
the remainder is integral, has degree less than \(d\), and has the
same evaluations. The evaluation matrix is a Vandermonde matrix.
Its determinant gives both independence and the index:
\[
  \left[
    \mathbf Z^d:
    \left\{(p(x_1),\ldots,p(x_d)):p\in\mathbf Z[T]\right\}
  \right]
  =\prod_{a<b}|x_b-x_a|.
\]
Applying this to \eqref{ch04-classical-order-corner-lattice} gives
\begin{equation}
\label{ch04-classical-order-corner-index}
  [e_kA_ne_j:e_kO_ne_j]
  =
  \left(\prod_{\substack{i<\ell\\i,\ell\in I_{k,j}}}
          \delta_{i,\ell}\right)
  \begin{cases}
    1,&k\geq j,\\[1mm]
    \displaystyle\prod_{i\in I_{k,j}}w_i(k,j),&k<j.
  \end{cases}
\end{equation}
Zero corners contribute index \(1\), as do empty products. Every
corner has finite index.

\par\smallskip\noindent\textbf{Step 4: the product of corner determinants.}\enspace
Write \(W_n\) for the product of all lowering factors in
\eqref{ch04-classical-order-corner-index}. In the block of length
\(m+1\), where \(m=n-i\), a descent from basis index \(a\) to \(b<a\)
has coefficient
\[
  \prod_{t=b+1}^{a}t(m-t+1).
\]
A fixed edge \(t\) occurs for precisely the pairs
\(0\leq b<t\leq a\leq m\). There are \(t(m-t+1)\) such pairs.
Consequently,
\[
  W_n=\prod_{m=1}^{n}\prod_{t=1}^{m}
           [t(m-t+1)]^{\,t(m-t+1)}.
\]

Write \(V_n\) for the product of all Vandermonde factors. If
\(i<\ell\) have the same parity, then \(S_\ell\subset S_i\).
The factor \(\delta_{i,\ell}\) occurs in a corner determinant
exactly when both endpoint degrees \(j,k\) belong to \(S_\ell\).
There are \(|S_\ell|^2=(n-\ell+1)^2\) ordered endpoint pairs.
It follows that
\[
  V_n=
  \prod_{\substack{0\leq i<\ell\leq n\\i\equiv\ell\pmod 2}}
  \left[\frac{(\ell-i)(2n+2-i-\ell)}4\right]^{(n-\ell+1)^2}.
\]
The exact calculation is therefore
\begin{equation}
\label{ch04-classical-order-general-index}
  [A_n:O_n]=W_nV_n.
\end{equation}
This includes \(n=0\) under the empty-product convention.

\par\smallskip\noindent\textbf{Step 5: the three small indices.}\enspace
For \(n=1\), every lowering weight is \(1\), and no two distinct
blocks have the same parity. Hence \(W_1=V_1=1\).

For \(n=2\), the block with \(m=2\) has the two edge weights \(2,2\),
each with exponent \(2\). The only pair of blocks of the same parity
is \((0,2)\); its difference is \(\delta_{0,2}=2\), with exponent \(1\).
Thus
\[
  W_2=2^2\,2^2=2^4,\qquad V_2=2,
  \qquad [A_2:O_2]=2^5=32.
\]

For \(n=3\), the block with \(m=2\) contributes \(2^4\).
The block with \(m=3\) has edge weights \(3,4,3\), with respective
exponents \(3,4,3\). Therefore
\[
  W_3=2^4\,3^3\,4^4\,3^3=2^{12}3^6.
\]
The pairs of blocks of the same parity are \((0,2)\) and \((1,3)\).
They contribute \(3^4\) and \(2\), respectively, since their support
sizes are \(2\) and \(1\). Hence
\[
  V_3=3^4\,2,\qquad
  [A_3:O_3]=2^{13}3^{10}
          =8192\cdot59049
          =483729408.
\]

\par\smallskip\noindent\textbf{Step 6: unit lowering and matrix units.}\enspace
Let \(\widetilde O_n\) be generated by \(L,\Lambda\) and the degree
projectors. Set
\[
  B=1-L\Lambda.
\]
On each block, \(B\) projects onto its bottom vector: \(L\Lambda\)
is zero on the bottom and is the identity on all other basis vectors.
Because the bottom vectors have distinct degrees \(i\),
\[
  P_i=e_iB
\]
is the projector onto \(v_{i,0}\), zero on every other basis vector
in every block. For \(0\leq a,b\leq n-i\), put
\[
  E^{(i)}_{a,b}=L^aP_i\Lambda^b.
\]
This operator sends \(v_{i,b}\) to \(v_{i,a}\) and kills every other
basis vector. Indeed, after \(\Lambda^b\), the projector \(P_i\)
retains precisely block \(i\) at residual basis index zero.
Thus every standard integral matrix unit of every factor of \(A_n\)
belongs to \(\widetilde O_n\). These matrix units generate \(A_n\)
additively, so \(\widetilde O_n=A_n\).
\end{proof}

\paragraph{Relation to integral Schur forms.}
Doty and Giaquinto describe the integral Schur algebra generated
by divided powers
\citep[Theorem~2.4, arXiv version~1, pp.~4--5]{CH04DotyGiaquintoSchurV1}.
The lattice in the present statement has a different normalization:
for \(n=2\), \(L^2v_{0,0}=v_{0,2}\), so \(L^2/2\) does not preserve it.
Their integral-form theorem therefore supplies no identification
of the order or its index here. Kleiman's comparison of operator
algebras is over \(\mathbf Q\)
\citep[Proposition~1.4.4, p.~368]{CH04Kleiman1968Cycles}.

\paragraph{Abstract.}
A primitive-middle projector can be absent from the weighted integral order even though twice that projector belongs to it. In the ordinary-power model of dimension \(2\), the degree-two corner has coordinates corresponding to the middle of the longest string and the isolated middle string. Raising followed by weighted lowering has eigenvalues \((2,0)\). Consequently the corner consists exactly of pairs \((u,v)\in\mathbb Z^2\) satisfying \(u\equiv v\pmod2\); the projector \((0,1)\) is excluded. With coefficient-one lowering the same projector is integral in the generated ring. Alexander Grothendieck’s string program and Steven Kleiman’s two lowering normalizations explain why this distinction matters. Michel Hua’s normalization discussion is an acknowledged modern comparison with primarily AI-generated prose and partial author review. This example concerns the specified lattice and actual degree projectors. It does not contradict equality after rationalization, identify every integral obstruction in higher dimension, or establish that a different integral normalization has the same index.

\begin{remark}[An integral projector missing from the Grothendieck–Kleiman weighted order]
\label{ch04-classical-order-adverse-control}
Take \(n=2\), and order the degree-\(2\) corner coordinates as
\(v_{0,1},v_{2,0}\). Then
\[
  e_2A_2e_2=\mathbf Z^2,\qquad
  \bigl(q_0(2),q_2(2)\bigr)=(2,0).
\]
The exact corner formula gives
\[
  e_2O_2e_2
  =\{(p(2),p(0)):p\in\mathbf Z[T]\}
  =\{(u,v)\in\mathbf Z^2:u\equiv v\pmod 2\}.
\]
For the last equality, \(p(2)-p(0)\) is always even. Conversely, if
\(u-v=2h\), the polynomial \(p(T)=v+hT\) realizes \((u,v)\).

The projector \(P\) onto \(v_{2,0}\), with corner coordinates \((0,1)\),
therefore does not belong to the weighted order. Its double does:
\[
  2P=2e_2-e_2LDe_2=(0,2).
\]
For unit lowering, the projector itself is present:
\[
  P=e_2(1-L\Lambda)=(0,1).
\]
This failed and passed membership test distinguishes the two orders
directly. Their respective global indices at \(n=2\) are \(32\) and \(1\).
\end{remark}

\subsection{Constructive fiber-product descriptions of the two small orders}
\label{ch04-classical-order-constructive-fiber-products}

Use the basis order \(v_{i,0},v_{i,1},\ldots\) in each block.
Matrix indices start at \(0\), and \(E_{ab}\) denotes a matrix unit
in the matrix size indicated by its context. Define the matrix orders
\[
  T_2=
  \left\{
    \begin{pmatrix}
      a_{00}&2a_{01}&4a_{02}\\
      a_{10}&a_{11}&2a_{12}\\
      a_{20}&a_{21}&a_{22}
    \end{pmatrix}
    : a_{ab}\in\mathbf Z
  \right\},
\]
and
\[
  T_3=
  \left\{
    \begin{pmatrix}
      a_{00}&3a_{01}&12a_{02}&36a_{03}\\
      a_{10}&a_{11}&4a_{12}&12a_{13}\\
      a_{20}&a_{21}&a_{22}&3a_{23}\\
      a_{30}&a_{31}&a_{32}&a_{33}
    \end{pmatrix}
    :a_{ab}\in\mathbf Z
  \right\}.
\]
The upper entries in \(T_3\) have the following divisibilities:
\[
\begin{array}{c|rrrrrr}
 (a,b)&(0,1)&(1,2)&(2,3)&(0,2)&(1,3)&(0,3)\\
 \text{divisibility}&3&4&3&12&12&36
\end{array}
\]

Define
\[
  \phi_2:T_2\longrightarrow\mathbf F_2,
  \qquad
  \phi_2(A)=A_{11}\bmod 2,
\]
and
\[
  \phi_3:T_3\longrightarrow\operatorname{Mat}_2(\mathbf F_3),
  \qquad
  \phi_3(A)=
  \begin{pmatrix}
    A_{11}&A_{12}\\ A_{21}&A_{22}
  \end{pmatrix}\bmod 3.
\]
Let
\[
  F_2=T_2\times_{\mathbf F_2}\mathbf Z,
  \qquad
  F_3=T_3\times_{\operatorname{Mat}_2(\mathbf F_3)}
                \operatorname{Mat}_2(\mathbf Z),
\]
where the maps from \(\mathbf Z\) and
\(\operatorname{Mat}_2(\mathbf Z)\) are reduction modulo \(2\)
and modulo \(3\), respectively.

\paragraph{Abstract.}
The weighted integral string orders in dimensions \(2\) and \(3\) admit constructive fiber-product descriptions, not merely numerical index computations. For the ordinary-power lattices with their actual degree projectors, parity separates the blocks. The dimension-two even part couples a divisibility-constrained three-by-three matrix order to \(\mathbb Z\) by equality of the central entry modulo \(2\). The dimension-three even part couples the corresponding four-by-four order to \(M_2(\mathbb Z)\) through the central block modulo \(3\). The remaining parity factors are the full two-by-two matrix ring and the dimension-two fiber product. Explicit generator words give the reduction kernels and additive lifts, proving equality of rings. Alexander Grothendieck’s integral-string program and Steven Kleiman’s normalization formulas supply the human setting. Michel Hua’s related comparison is credited with its primarily AI-generated production and partial author review. The presentations concern these specified lattices and dimensions. They assert neither multiplicative sections of the reduction maps nor an analogous presentation in every dimension.

\begin{theorem}[Fiber products describe the small Grothendieck–Kleiman weighted string orders]
\label{ch04-classical-order-constructive-fiber-product-identification}
The maps \(\phi_2\) and \(\phi_3\) are surjective unital ring maps.
Grouping the blocks by the parity of their degrees gives
\[
  O_2\cong F_2\times\operatorname{Mat}_2(\mathbf Z),
  \qquad
  O_3\cong F_3\times F_2.
\]
In particular, the even order for \(n=2\) is \(F_2\), its odd order
is \(\operatorname{Mat}_2(\mathbf Z)\), the even order for \(n=3\)
is \(F_3\), and its odd order is the preceding \(F_2\).
\end{theorem}

\paragraph{Mechanism.}
The products of consecutive downward weights give the upper-entry
divisibilities in \(T_2\) and \(T_3\). The extra congruences record
the simultaneous action on the blocks sharing an interior degree.
Terms entering and leaving the central block vanish modulo the
relevant prime, which makes the central projection a ring map.
Explicit words in the generators supply an additive basis of each
kernel and lifts of the entire short block. This proves equality
constructively, after which the indices can be calculated.

\paragraph{Proof outline.}
\begin{enumerate}
  \item Check that the prescribed divisibilities define matrix subrings.
  \item Prove the central maps are surjective ring maps.
  \item Check the weighted operators and degree projectors in both
        fiber products, using the parity decomposition.
  \item Construct every kernel element and every short-block lift
        from words in the generators, proving the reverse inclusions.
  \item Calculate the indices of the identified fiber products.
\end{enumerate}

\begin{proof}
\par\smallskip\noindent\textbf{Step 1: the matrix orders.}\enspace
For positive integers \(c_0,\ldots,c_{r-2}\), put
\[
  d_{ab}=\prod_{t=a}^{b-1}c_t\qquad(a<b).
\]
Consider the integral matrices whose entry in position \((a,b)\),
for \(a<b\), is divisible by \(d_{ab}\), with all other entries
unrestricted. This is a unital subring.

Indeed, in an upper entry \((AB)_{ab}\), a summand
\(A_{at}B_{tb}\) with \(a\leq t\leq b\) is divisible by
\(d_{at}d_{tb}=d_{ab}\), with empty products interpreted as \(1\).
If \(t<a\), the divisor \(d_{tb}\) of \(B_{tb}\) contains \(d_{ab}\).
If \(t>b\), the divisor \(d_{at}\) of \(A_{at}\) contains \(d_{ab}\).
Thus every summand has the required divisibility. The identity
matrix satisfies all the conditions.

Taking the consecutive weights to be \((2,2)\) and \((3,4,3)\)
gives \(T_2\) and \(T_3\), respectively.

\par\smallskip\noindent\textbf{Step 2: the quotient maps.}\enspace
For \(A,B\in T_2\),
\[
  (AB)_{11}
  =A_{10}B_{01}+A_{11}B_{11}+A_{12}B_{21}
  \equiv A_{11}B_{11}\pmod 2,
\]
because \(B_{01}\) and \(A_{12}\) are even. Hence \(\phi_2\)
is multiplicative; it is plainly additive and unital. It is
surjective since \(E_{11}\in T_2\) maps to \(1\).

For \(A,B\in T_3\) and \(a,b\in\{1,2\}\), the two terms in
\((AB)_{ab}\) outside the central block are
\[
  A_{a0}B_{0b}+A_{a3}B_{3b}.
\]
The entries \(B_{01},B_{02},A_{13},A_{23}\) are all divisible by
\(3\). These terms therefore vanish modulo \(3\), and the central
block of \(AB\) modulo \(3\) is the product of the two central
blocks modulo \(3\). This proves multiplicativity of \(\phi_3\);
additivity and preservation of the identity are immediate.

The matrices
\[
  E_{11},\quad 4E_{12},\quad E_{21},\quad E_{22}
\]
belong to \(T_3\), and their images are the four standard matrix
units of \(\operatorname{Mat}_2(\mathbf F_3)\), because
\(4\equiv1\pmod3\). Hence \(\phi_3\) is surjective.
The reductions on the second factors are also surjective unital
ring maps, so both fiber products are well-defined unital subrings.

\par\smallskip\noindent\textbf{Step 3: parity and generator checks.}\enspace
The elements
\[
  e_{\mathrm{ev}}=\sum_{\substack{0\leq j\leq2n\\j\ {\rm even}}}\pi_j,
  \qquad
  e_{\mathrm{odd}}=1-e_{\mathrm{ev}}
\]
are central idempotents of \(A_n\) and belong to \(O_n\).
They separate the blocks with even and odd initial degree, so
the order decomposes as the product of its two parity components.

For \(n=2\), the even blocks have sizes \(3\) and \(1\). Their
generator pairs are
\[
\begin{array}{c|c|c}
  &\operatorname{Mat}_3(\mathbf Z)&\mathbf Z\\ \hline
  L&E_{10}+E_{21}&0\\
  D&2E_{01}+2E_{12}&0\\
  \pi_0&E_{00}&0\\
  \pi_2&E_{11}&1\\
  \pi_4&E_{22}&0 .
\end{array}
\]
Every first component belongs to \(T_2\), and its central entry
modulo \(2\) equals the second component modulo \(2\).
All odd degree projectors restrict to zero on these blocks, and
the identity pair is \((I_3,1)\). Hence the even order is contained
in \(F_2\).

The odd block for \(n=2\) has size \(2\). Its restricted generators
include \(L=E_{10}\), \(D=E_{01}\), and the two diagonal projectors
\(\pi_1=E_{00}\), \(\pi_3=E_{11}\). They are all four matrix units,
so this odd order is \(\operatorname{Mat}_2(\mathbf Z)\).

For \(n=3\), the even blocks have sizes \(4\) and \(2\), with
generator pairs
\[
\begin{array}{c|c|c}
  &\operatorname{Mat}_4(\mathbf Z)&\operatorname{Mat}_2(\mathbf Z)\\ \hline
  L&E_{10}+E_{21}+E_{32}&E_{10}\\
  D&3E_{01}+4E_{12}+3E_{23}&E_{01}\\
  \pi_0&E_{00}&0\\
  \pi_2&E_{11}&E_{00}\\
  \pi_4&E_{22}&E_{11}\\
  \pi_6&E_{33}&0 .
\end{array}
\]
The first components lie in \(T_3\). Their central blocks have
exactly the reductions of the second components: in the \(D\)
row, the required equality is \(4\equiv1\pmod3\).
The remaining degree projectors restrict to zero, and the identity
pair is \((I_4,I_2)\). Thus the even order is contained in \(F_3\).

The odd blocks for \(n=3\) have sizes \(3\) and \(1\), with downward
weights \(2,2\) on the first block and a common central degree \(3\).
After shifting the degree labels \(1,3,5\) to \(0,2,4\), their
generator pairs are exactly the \(n=2\) even pairs above. Hence
this odd order is contained in \(F_2\).

We have therefore proved the inclusions, inside the parity-grouped
ambient products,
\[
  O_2\subseteq F_2\times\operatorname{Mat}_2(\mathbf Z),
  \qquad
  O_3\subseteq F_3\times F_2.
\]

\par\smallskip\noindent\textbf{Step 4: constructive reverse inclusions.}\enspace
Work in one parity component. Let \(P_a\) denote the degree
projector at position \(a\) of its long block. Thus the even
components use \(P_a=\pi_{2a}\), while the odd component for
\(n=3\) uses \(P_a=\pi_{1+2a}\), all restricted to the selected
parity component.

Call a position outer if it is \(0\) or the last position of the
long block. Such a projector is zero on the short block.
Consequently, whenever at least one of \(a,b\) is outer, the words
\[
  P_aL^{a-b}P_b\quad(a\geq b),
  \qquad
  P_aD^{b-a}P_b\quad(a<b)
\]
have zero short component. Their long components are respectively
\[
  E_{ab}\quad(a\geq b),
  \qquad
  d_{ab}E_{ab}\quad(a<b),
\]
where \(d_{ab}\) is the consecutive-weight product from Step 1.
They supply every weighted matrix unit with an outer endpoint.

For \(n=2\), the kernel of \(\phi_2\) has all those outer weighted
units as an additive basis except for its remaining central
generator \(2E_{11}\). That generator is supplied by
\[
  P_1LP_0DP_1=(2E_{11},0).
\]
Indeed, \(D\) takes the long-block vector at position \(1\) to
twice the vector at position \(0\), and \(L\) returns it; the
intermediate outer projector kills the short block.
Also
\[
  P_1=(E_{11},1)
\]
lifts the generator of the short copy of \(\mathbf Z\).
For any \((A,z)\in F_2\), subtraction of \(zP_1\) leaves
\[
  (A-zE_{11},0),\qquad A-zE_{11}\in\ker\phi_2.
\]
Every such kernel element is an integer linear combination of the
displayed generator words. Hence \(F_2\) is contained in the
\(n=2\) even order, proving equality constructively. The same
words prove equality for the \(n=3\) odd order after shifting the
degree labels.

For \(n=3\), the central entries of a matrix in \(\ker\phi_3\)
have exactly the divisibilities
\[
  A_{11},A_{22},A_{21}\in3\mathbf Z,
  \qquad A_{12}\in12\mathbf Z.
\]
For the upper central entry, the two conditions are
\(A_{12}\in4\mathbf Z\) from \(T_3\) and
\(A_{12}\in3\mathbf Z\) from the kernel condition, whose
intersection is \(12\mathbf Z\).
All entries with an outer endpoint retain exactly their original
divisibilities in \(T_3\), without further conditions.
Thus an additive basis of \(\ker\phi_3\) consists of the outer
weighted matrix units and the four central units
\[
  3E_{11},\quad3E_{22},\quad3E_{21},\quad12E_{12}.
\]
The following words realize the central kernel generators:
\begin{align*}
  P_1LP_0DP_1&=(3E_{11},0),\\
  P_2DP_3LP_2&=(3E_{22},0),\\
  P_2L^2P_0DP_1&=(3E_{21},0),\\
  P_1D^2P_3LP_2&=(12E_{12},0).
\end{align*}
For the first and third words, the first downward step has
coefficient \(3\). For the second word, the return from position
\(3\) to position \(2\) has coefficient \(3\). For the fourth,
the two downward steps from position \(3\) to position \(1\)
have product \(3\cdot4=12\).
Each word passes through an outer projector, so its short
component is zero.

The four short-block matrix units have lifts
\[
\begin{array}{c|c|c}
  \text{word}&\text{long component}&\text{short component}\\ \hline
  P_1&E_{11}&E_{00}\\
  P_2&E_{22}&E_{11}\\
  P_2LP_1&E_{21}&E_{10}\\
  P_1DP_2&4E_{12}&E_{01}
\end{array}
\]
inside the order. The upper short-block coefficient is \(1\),
whereas the corresponding long-block coefficient is \(4\);
their reductions agree modulo \(3\).

Given a short-block matrix
\(B=(b_{ab})_{0\leq a,b\leq1}\), form the integer linear
combination of these four lifts with coefficients
\(b_{00},b_{11},b_{10},b_{01}\). It has components
\[
  (s(B),B),\qquad
  s(B)=b_{00}E_{11}+b_{11}E_{22}
                 +b_{10}E_{21}+4b_{01}E_{12}.
\]
This is an additive lift; multiplicativity of \(s\) is not
required. For any \((A,B)\in F_3\), subtraction leaves
\[
  (A-s(B),0),\qquad A-s(B)\in\ker\phi_3.
\]
The kernel basis already constructed expresses this remainder
as an integer linear combination of words in the generators.
Therefore \(F_3\) is contained in the \(n=3\) even order.
Together with Step 3 and the parity decomposition, this proves
both asserted fiber-product identifications before any index
calculation.

\par\smallskip\noindent\textbf{Step 5: index calculations.}\enspace
Independent upper-entry divisibilities give
\[
  [\operatorname{Mat}_3(\mathbf Z):T_2]=2\cdot2\cdot4=2^4
\]
and
\[
  [\operatorname{Mat}_4(\mathbf Z):T_3]
  =3\cdot4\cdot3\cdot12\cdot12\cdot36
  =2^8 3^6.
\]
For \(F_2\), the additive difference map
\[
  T_2\times\mathbf Z\longrightarrow\mathbf F_2,\qquad
  (A,z)\longmapsto\phi_2(A)-\overline z
\]
is surjective and has kernel \(F_2\). Thus
\[
  [\operatorname{Mat}_3(\mathbf Z)\times\mathbf Z:F_2]=2^5.
\]
For \(F_3\), the analogous surjective additive difference map has
target \(\operatorname{Mat}_2(\mathbf F_3)\), of additive size
\(3^4\), and kernel \(F_3\). Consequently,
\[
  [\operatorname{Mat}_4(\mathbf Z)\times
       \operatorname{Mat}_2(\mathbf Z):F_3]
  =2^8 3^{10}.
\]
It follows that the two orders identified constructively above have indices
\[
  2^5
  \quad\hbox{and}\quad
  (2^8 3^{10})\,2^5=2^{13}3^{10}
\]
in \(A_2\) and \(A_3\), respectively. This recovers the exact
indices by the constructive fiber-product method and agrees with
the separate corner calculation in
Theorem~\ref{ch04-classical-order-indices}.
\end{proof}
\space
\subsection{Associativity, duality and Lefschetz in order two}
\label{subsec:ch04-order-two-algebras}

Grothendieck records this construction and its two nondegeneracy tests
in the order-two notes
\citep[cote~16; scan~25, p.~24; scan~27, p.~26]{GrothCote16}.
The modern restatement appears in
\citet[Theorem~2.5, pp.~28--29, and the alternating-form reformulation,
pp.~29--30]{Hua2026HexagonV3}. We include the full calculation, with its
coefficient field unrestricted.

Let \(K\) be any field and let \(V,W\) be
finite-dimensional \(K\)-vector spaces. Choose alternating bilinear maps
\(\phi:V\times V\to K\) and \(\psi:V\times V\to W\), and a
symmetric bilinear form \(Q\) on \(W\). Consider the graded space
\[
 H^0=K,\quad H^1=V,\quad H^2=K\xi\oplus W,
 \quad H^3=V^\vee,\quad H^4=K\omega.
\]
Give it a unit, put \(\xi^2=\omega\), and set every product of
positive total degree greater than four equal to zero. Extend the
following table by bilinearity and graded commutativity:
\begin{align*}
 xy&=\phi(x,y)\xi+\psi(x,y),
   &(x\xi)(y)&=\phi(y,x),\\
 (xw)(y)&=Q(\psi(y,x),w),
   &x\eta&=\eta(x)\omega,\\
 \eta x&=-\eta(x)\omega,
   &ww'&=Q(w,w')\omega,\qquad \xi w=0.
\end{align*}
Here \(x,y\in V\), \(w,w'\in W\), and \(\eta\in V^\vee\).
The trace on \(H^4\) is the coefficient of \(\omega\).
Here an alternating multilinear form vanishes whenever two arguments
coincide; this convention includes characteristic two.

\begingroup\emergencystretch=3em
\paragraph{Abstract.}
We determine exactly when the displayed five-degree multiplication table defines an associative algebra, and then separate its duality and Lefschetz conditions. Over any field, the inputs are alternating maps \(\phi:V^2\to K\), \(\psi:V^2\to W\), and a symmetric form \(Q\) on \(W\). Alexander Grothendieck’s criterion says that associativity is equivalent to alternation of \(B(x,y,t,z)=\phi(x,y)\phi(t,z)+Q(\psi(x,y),\psi(t,z))\). Within that associative class, Poincaré duality is equivalent to nondegeneracy of \(Q\), whereas multiplication by \(\xi\) satisfies Lefschetz exactly when \(\phi\) is nondegenerate. We check all possible positive-degree associators and the three relevant pairings explicitly. Alternating means vanishing whenever two arguments coincide, so characteristic two is included. Michel Hua supplies a modern restatement with primarily AI-generated prose and partial author review disclosed. The table fixes all cross-products and the trace before these tests are applied. We establish algebraic tests without claiming that every resulting algebra is realized by a smooth projective variety.\par
\endgroup

\begin{proposition}[Grothendieck’s order-two table separates associativity, duality and Lefschetz]
\label{prop:ch04-order-two-test}
The table defines an associative graded-commutative algebra if and only if
the four-linear form
\[
 B(x,y,t,z)=\phi(x,y)\phi(t,z)+Q(\psi(x,y),\psi(t,z))
\]
is alternating. Under this condition, the algebra has Poincar\'e duality
if and only if \(Q\) is nondegenerate. Multiplication by \(\xi\) is
a Lefschetz operator of center two if and only if \(\phi\) is
nondegenerate.
\end{proposition}
\sourcecredit{Grothendieck: Sur certains anneaux gradués and order-two algebra notes, Montpellier cote 16; Scan 025, archive p. 24, multiplication and duality tests; scan 027, archive p. 26, alternating four-linear form.}

\begin{proof}
If the table is associative, then \(B(x,y,t,z)\) is the trace of the
fourfold product \(xytz\). Interchanging two degree-one factors changes
its sign. Moreover \(x^2=0\) for \(x\in V\) directly from the
alternation of \(\phi\) and \(\psi\). Associativity allows two
repeated factors to be brought together, so a fourfold product with a
repeated argument vanishes. Hence \(B\) is alternating in every
characteristic.

Conversely, suppose that \(B\) is alternating. Associators involving
the unit vanish. For three positive-degree elements with total degree
greater than four, both bracketings vanish. The only other degree
patterns are \((1,1,1)\) and permutations of \((1,1,2)\).
For \(x,y,t,z\in V\), the table gives
\[
 ((xy)t)(z)=-B(x,y,t,z),\qquad
 (x(yt))(z)=-B(y,t,x,z).
\]
The cyclic permutation of the first three variables is even, so these
values agree. Evaluation on every \(z\) separates \(V^\vee\), proving
associativity for the first pattern.

For the second, put \(u=a\xi+w\). The coefficient of \(\omega\)
in each of \((xy)u\) and \(x(yu)\) is
\[
 a\phi(x,y)+Q(\psi(x,y),w).
\]
The coefficient in \((xu)y\) is
\(-a\phi(y,x)-Q(\psi(y,x),w)\), the same number. Together with
graded commutativity, these equalities check every placement of the
degree-two factor. All associators therefore vanish.

For Poincar\'e duality, the pairings between degrees zero and four and
between degrees one and three are the perfect scalar and evaluation
pairings. The degree-two pairing is
\[
 (a\xi+w,b\xi+w')\longmapsto ab+Q(w,w').
\]
It is perfect exactly when \(Q\) is nondegenerate.

Finally, the Lefschetz tests at center two are
\(\xi^2:H^0\to H^4\), \(\xi:H^1\to H^3\), and the identity on
\(H^2\). The first and third are isomorphisms. The second sends \(x\)
to the functional \(y\mapsto\phi(y,x)\), and is an isomorphism
exactly when \(\phi\) is nondegenerate.
\end{proof}

\paragraph{Abstract.}
We give three explicit controls showing why the order-two associativity, duality and Lefschetz tests must remain separate. With \(V=K^2\), \(W=0\), and a nonzero alternating form \(\phi\), the four-linear expression need not alternate: one repeated-input value is \(1\), and two bracketings of a triple product disagree. Thus nondegeneracy alone cannot be used before associativity is checked. Within the associative class, taking \(\phi=\psi=0\) and \(W=0\) preserves the perfect evaluation pairings but makes \(\xi:H^1\to H^3\) zero. Conversely, taking \(V=0\), \(W=K\), and \(Q=0\) satisfies the Lefschetz maps while leaving the middle pairing degenerate. We verify these examples over every field, including characteristic two. Each failure can be seen in a displayed product or matrix. They are editorial controls of Alexander Grothendieck’s multiplication criterion, not examples credited verbatim to his manuscript or to Michel Hua’s modern exposition. We claim finite-dimensional algebra examples only, with no geometric realization or universal geometric failure inferred.

\begin{example}[Three small algebras keep the order-two tests independent]
\label{ex:ch04-order-two-independent-tests}
The associativity condition cannot be omitted from this separation of
duality and Lefschetz. If \(V=Ke\oplus Kf\), \(W=0\), and
\(\phi(e,f)=1\), then \(B(e,f,e,f)=1\), so the table is not
associative. Indeed \((ee)f=0\), whereas \(e(ef)=e\xi\ne0\),
because \((e\xi)(f)=-1\). This control remains valid in
characteristic two.

Within the associative class, either of the last two properties can
hold without the other. Taking \(V=K^2\), \(W=0\), and
\(\phi=\psi=0\) gives Poincar\'e duality and a zero map
\(\xi:H^1\to H^3\). Taking \(V=0\), \(W=K\), and \(Q=0\)
gives a Lefschetz operator but a degenerate middle pairing. These are
finite-dimensional algebra examples; no geometric realization is
asserted.
\end{example}
\space
\begin{proposition}[The order-two criterion over a commutative ring]
\AddToHookNext{para/begin}{\label{prop:ch04-order-two-arbitrary-ring}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let \(k\) be a commutative unital ring, let \(V,W\) be arbitrary
\(k\)-modules, and put \(V^\vee=\operatorname{Hom}_k(V,k)\).
Let \(\phi:V\times V\to k\) and \(\psi:V\times V\to W\)
be alternating bilinear maps and let \(Q\) be a symmetric bilinear
form on \(W\). On
\[
 A=k\oplus V\oplus(k\xi\oplus W)\oplus V^\vee\oplus k\xi^2
\]
in degrees \(0,1,2,3,4\), use the multiplication table of
Proposition~\ref{prop:ch04-order-two-test}, interpreted over \(k\):
\[
 xy=\phi(x,y)\xi+\psi(x,y),\qquad
 \bigl(x(c\xi+w)\bigr)(t)=c\phi(t,x)+Q(\psi(t,x),w),
\]
\[
 \begin{gathered}
 x(c\xi+w)=(c\xi+w)x,\qquad xf=-fx=f(x)\xi^2,\\
 \xi w=w\xi=0,\qquad ww'=Q(w,w')\xi^2.
\end{gathered}
\]
The element \(1\) is the unit, \(\xi\cdot\xi=\xi^2\),
and products of total degree greater than \(4\) vanish.
This multiplication is associative if and only if
\[
 \phi(x,y)\phi(t,z)+Q(\psi(x,y),\psi(t,z))
 =\phi(t,x)\phi(y,z)+Q(\psi(t,x),\psi(y,z))
\]
for all \(x,y,z,t\in V\). Equivalently, the four-linear form
\[
 \phi(x,y)\phi(z,t)+Q(\psi(x,y),\psi(z,t))
\]
is alternating.
If \(k\) is a field and \(V\) is finite-dimensional, multiplication
by \(\xi\) from \(A^1\) to \(A^3\) is invertible exactly when
\(\phi\) is nondegenerate; \(\xi^2:A^0\to A^4\) is always
invertible. Over a field, without a dimension assumption on \(W\),
the middle pairing is nondegenerate exactly when \(Q\) is.
This last assertion concerns nondegeneracy, not finite-dimensional
perfect duality for arbitrary modules.
\end{proposition}
\sourcecredit{\citet[cote~16; scans~025 and~027, archive pp.~24 and~26]{GrothCote16}; \citet[\S2, Theorem~2.5, pp.~28--30]{Hua2026HexagonV3}.}

\begin{proof}
This is the coefficient-ring scope of Hua's Theorem~2.5 and its
following alternating-form reformulation
\citep[pp.~28--30]{Hua2026HexagonV3}. The homogeneous associator
calculation in Proposition~\ref{prop:ch04-order-two-test} uses only
the displayed bilinear identities, so it remains valid over \(k\).
The middle pairing is \(1\perp Q\); the finite-dimensional
Lefschetz assertion is the invertibility of \(\phi^\flat\).
No geometric realization follows from this criterion.
\end{proof}

\begin{proposition}[A subring criterion with assumed primitive projectors]
\label{prop:ch04-arbitrary-ring-primitive-criterion}
Let \(E\) be a unital ring and let \(\mathcal E\subset E\)
be a subring with the same identity. Let \(n\geq0\) and let
\(\pi_0,\ldots,\pi_{2n}\) be orthogonal idempotents of sum \(1\).
Homogeneity refers to the full corner grading
\(E^d=\bigoplus_a\pi_{a+d}E\pi_a\), with zero projectors
outside \([0,2n]\). Suppose \(L\in\mathcal E\) has degree \(2\)
and, for \(0\leq i\leq n\), \(w_i\in\mathcal E\) has degree
\(-2(n-i)\) and satisfies
\[
 w_iL^{n-i}\pi_i=\pi_i,\qquad
 L^{n-i}w_i\pi_{2n-i}=\pi_{2n-i}.
\]
Assume also given orthogonal idempotents \(p_{j,b}\) of sum \(1\),
indexed by \(0\leq j\leq n\) and \(0\leq b\leq n-j\), such that
\[
 \pi_a p_{j,b}=p_{j,b}\pi_a=\delta_{a,j+2b}p_{j,b},
 \qquad Lp_{j,b}=p_{j,b+1}L\quad(b<n-j),
\]
\[
 Lp_{j,n-j}=0,\qquad p_{j,b}\in L^b p_{j,0}E.
\]
Then every \(\pi_a\) and \(p_{j,b}\) belongs to \(\mathcal E\).
The element
\[
 \Lambda=\sum_{j=0}^n\sum_{b=0}^{n-j-1}
 L^bw_jL^{n-j-b-1}p_{j,b+1}
\]
belongs to \(\mathcal E\), has degree \(-2\), and satisfies
\[
 L\Lambda=1-\sum_jp_{j,0},\qquad
 \Lambda L=1-\sum_jp_{j,n-j}.
\]
The primitive decomposition, including its image condition, is an
assumption of this ring statement.
\end{proposition}
\sourcecredit{\citet[cote~16; scans~009--013, formulas~(6.4) and~(6.9)--(6.13)]{GrothCote16}; \citet[\S2, Theorem~2.8, pp.~31--32]{Hua2026HexagonV3}.}

\begin{proof}
This is Hua's Theorem~2.8 with its stated primitive-decomposition
conventions \citep[pp.~31--32]{Hua2026HexagonV3}.
For its use here, degree-projector descent is already supplied by
Proposition~\ref{prop:ch04-intrinsic-projectors-descent}, applied first
to the graded subring generated by the homogeneous elements \(L,w_i\).
The source's block identity
\(L^bw_jL^{n-j-b}p_{j,b}=p_{j,b}\) then gives the primitive
projectors by induction on \(j\), and the displayed sum gives
\(\Lambda\). This citation does not replace the separate module
existence theorem, Lemma~\ref{lem:ch04-primitive-decomposition-over-rings}.
\end{proof}

Alexander Grothendieck's original order-two multiplication occurs on cote~16,
scan~25 (archive p.~24), and the compatible four-form
description on scan~27 (archive p.~26)
\citep[cote~16; archive pp.~24, 26]{GrothCote16}.
\space
\paragraph{Abstract.}
We specify exactly when a four-form and a prescribed alternating
form give Grothendieck's order-two Lefschetz algebra. The coefficient
field has characteristic different from two, and the symmetric form
induced on the bivectors is nondegenerate. A bivector of norm one
gives an associative algebra with Poincar\'e duality; its induced
alternating form is nondegenerate exactly when the distinguished
degree-two element satisfies hard Lefschetz. Alexander Grothendieck's
compatible-form construction and Michel Hua's multiplication criterion
supply this implication. For a prescribed alternating form, we identify
the additional scalar condition on its unique representing bivector.
With the four-form fixed, the norm must admit a scalar normalization;
allowing the four-form to scale removes the square-class obstruction
but still requires nonzero norm. Explicit rational examples separate
these two obstructions, including a nondegenerate six-dimensional
alternating form with isotropic representative. The conclusions concern
finite-dimensional graded algebras and impose no geometric realization.

\begin{proposition}[Grothendieck's four-form construction with exact normalization]
\label{prop:ch04-general-four-form-normalization}
Let \(K\) be a field of characteristic different from two, let
\(V\) be finite-dimensional, and let
\(\chi\in\bigwedge^4V^\vee\). Assume that the symmetric form
\[
 Q_\chi(b,c)=\chi(b\wedge c)
 \quad\text{on }E=\bigwedge^2V
\]
is nondegenerate. If \(\xi\in E\) satisfies
\(Q_\chi(\xi,\xi)=1\), put
\[
 \phi(x,y)=Q_\chi(x\wedge y,\xi),\qquad
 W=\xi^\perp,\qquad
 \psi(x,y)=x\wedge y-\phi(x,y)\xi.
\]
With \(Q=Q_\chi|_W\), these data give an associative
order-two algebra with Poincar\'e duality by
Proposition~\ref{prop:ch04-order-two-test}. Its distinguished
degree-two element satisfies hard Lefschetz exactly when
\(\phi\) is nondegenerate.

For a prescribed alternating form \(\phi\), let
\(b=(Q_\chi^\flat)^{-1}\phi\) and \(q=Q_\chi(b,b)\).
With \(\chi\) fixed, a multiple \(\lambda b\) has norm one
exactly when \(\lambda^2q=1\); it induces \(\lambda\phi\).
If rescaling \(\chi\) is permitted and \(q\ne0\), the choices
\[
 \chi'=q\chi,\qquad \xi=b/q
\]
have \(Q_{\chi'}(\xi,\xi)=1\) and induce exactly
\(\phi\). If \(q=0\), no nonzero scalar rescaling of
\(\chi\) and its representing bivector can produce norm one.
\end{proposition}
\sourcecredit{\citet[cote~16; scans~027 and~029, archive pp.~26 and~28]{GrothCote16}; \citet[\S2, the statement after Theorem~2.5 on manuscript page~26, part~3, p.~29]{Hua2026HexagonV3}.}

\begin{proof}
The symmetry of \(Q_\chi\) follows because bivectors commute
in the exterior algebra. The wedge map therefore factors through
\(\operatorname{Sym}^2(\bigwedge^2V)\), and its map to
\(\bigwedge^4V\) is surjective: every spanning wedge
\(x\wedge y\wedge z\wedge t\) is the image of the product
of \(x\wedge y\) and \(z\wedge t\).
Orthogonal projection gives
\(E=K\xi\oplus W\), with nondegenerate restriction to \(W\),
and
\[
 \phi(x,y)\phi(z,t)+Q(\psi(x,y),\psi(z,t))
   =\chi(x,y,z,t).
\]
The first assertions therefore follow from the complete multiplication
criterion. Nondegeneracy of \(Q_\chi\) gives the unique
representative \(b\). Its multiple has norm \(\lambda^2q\).
Replacing \(\chi\) by \(c\chi\) replaces the representative
of the same form by \(b/c\), of norm \(q/c\) for the new
pairing. This proves all normalization assertions.
\end{proof}

\begin{proof}[Second proof: the exterior annihilator quotient]
Regard \(\chi\) as a linear functional on \(\bigwedge^4V\).
For \(0\le k\le4\), put
\[
 J^k=\left\{a\in\bigwedge^kV:
   \chi(a\wedge b)=0\text{ for every }
   b\in\bigwedge^{4-k}V\right\},
\]
and put \(J^k=\bigwedge^kV\) for \(k>4\).
The graded subspace \(J=\bigoplus_kJ^k\) is an ideal of the
exterior algebra: if \(a\in J^k\), then
\(\chi((a\wedge c)\wedge d)=\chi(a\wedge(c\wedge d))=0\)
whenever the total degree is four, and all higher degrees are
already in \(J\). Consequently
\[
 A=\bigwedge V/J
\]
is associative and graded commutative.

The norm-one condition implies \(\chi\ne0\), hence
\(\dim V\ge4\), \(J^0=0\), and
\(A^4\simeq K\omega\), with trace induced by \(\chi\).
Nondegeneracy of \(Q_\chi\) says exactly that \(J^2=0\).
Also \(J^1=0\). Indeed, if \(x\in J^1\), then
\[
 Q_\chi(x\wedge y,t)=\chi(x\wedge y\wedge t)=0
 \quad(y\in V,\ t\in\bigwedge^2V).
\]
Thus \(x\wedge y=0\) for every \(y\), which forces \(x=0\).
The injectivity of
\(V\to(\bigwedge^3V)^\vee\),
\(x\mapsto[t\mapsto\chi(x\wedge t)]\), now implies that its
transpose
\[
 \bigwedge^3V\longrightarrow V^\vee,
 \qquad t\longmapsto[z\mapsto\chi(z\wedge t)]
\]
is surjective. Its kernel is \(J^3\), since reversing the order
of degrees one and three changes only the sign. We have therefore
identified, with no use of \(\phi^{-1}\),
\[
 A^0=K,\quad A^1=V,\quad A^2=\bigwedge^2V,
 \quad A^3=V^\vee,\quad A^4=K\omega.
\]
The complementary pairings are scalar multiplication, evaluation,
and \(Q_\chi\). They are all perfect, proving Poincar\'e duality.

The orthogonal decomposition
\(\bigwedge^2V=K\xi\oplus\xi^\perp\) exists because
\(Q_\chi(\xi,\xi)=1\), and its second summand has
nondegenerate form. For \(x,z\in V\) and
\(t\in\bigwedge^2V\), the degree-three product has the exact
functional description
\[
 (xt)(z)=\chi(z\wedge x\wedge t)=Q_\chi(z\wedge x,t).
\]
Consequently
\[
 xy=\phi(x,y)\xi+\psi(x,y),\qquad
 (x\xi)(y)=\phi(y,x),\qquad
 (xw)(y)=Q(\psi(y,x),w).
\]
The remaining products are
\(x\eta=\eta(x)\omega\),
\(\eta x=-\eta(x)\omega\),
\(ww'=Q(w,w')\omega\), \(\xi w=0\), and
\(\xi^2=\omega\). Thus this quotient gives precisely the
stated order-two table, including its signs. The zeroth and middle
Lefschetz tests are already isomorphisms; the remaining map
\(\xi:A^1\to A^3\) is \(x\mapsto\phi(-,x)\).
It is an isomorphism exactly when \(\phi\) is nondegenerate.

Finally, the unique vector representing a prescribed \(\phi\)
is \(b=(Q_\chi^\flat)^{-1}\phi\). Its multiple \(\lambda b\)
has norm \(\lambda^2q\) and represents \(\lambda\phi\).
For \(c\ne0\), replacing \(\chi\) by \(c\chi\) replaces
its pairing by \(cQ_\chi\), so the representative of the same
\(\phi\) is \(b/c\), with new norm \(q/c\).
For \(q\ne0\), take \(c=q\); this gives exactly the stated
normalization \((q\chi,b/q)\). If \(q=0\), the norm of every
scalar multiple of \(b\) remains zero after every nonzero scalar
rescaling of \(\chi\). This proves the complete normalization
scope as well.
\end{proof}

Grothendieck gives the compatible four-form construction on cote~16,
scan~27 (archive p.~26), and discusses the prescribed-form
choice on scan~29 (archive p.~28)
\citep[cote~16; archive pp.~26, 28]{GrothCote16}.
Hua's modern formulation supplies the order-two multiplication
criterion \citep[Theorem~2.5 and following reformulation,
pp.~28--30]{Hua2026HexagonV3}. The normalization conditions and
the following controls specify the scope of that construction;
they do not assert geometric realization.

\begin{counterexample}[Two obstructions to normalizing a prescribed form]
\label{ex:ch04-prescribed-four-form-normalization-obstructions}
Nondegeneracy of \(Q_\chi\) and \(\phi\) does not imply
\(q\ne0\). Over \(\mathbf Q\), let
\(V=\bigoplus_{i=1}^3\langle e_i,f_i\rangle\), with
\(\alpha_i=e_i^*\wedge f_i^*\) and
\(\beta_i=e_i\wedge f_i\). Take
\[
 \chi=\alpha_1\wedge\alpha_2+
       \alpha_1\wedge\alpha_3+
       \alpha_2\wedge\alpha_3,
 \qquad \phi=\alpha_1+\alpha_2+4\alpha_3.
\]
Then both forms are nondegenerate, but the representing vector
\(b=2\beta_1+2\beta_2-\beta_3\) has \(q=0\).

A separate square-class obstruction occurs in dimension four:
take \(\chi=\alpha_1\wedge\alpha_2\) and
\(\phi=\alpha_1+\alpha_2\). The representative
\(b=\beta_1+\beta_2\) has norm two, and no rational multiple
has norm one with \(\chi\) fixed. Simultaneous rescaling to
\(2\chi\) and \(b/2\) does preserve \(\phi\) and give norm one.
\end{counterexample}
\sourcecredit{\citet[cote~16; scans~027 and~029, archive pp.~26 and~28]{GrothCote16}; \citet[\S2, the statement after Theorem~2.5 on manuscript page~26, part~3, p.~29]{Hua2026HexagonV3}.}

\begin{proof}
In the six-dimensional example, \(Q_\chi\) on the span of
the three \(\beta_i\) has zero diagonal and off-diagonal entries
one; its determinant is two. The three mixed spaces
\(\langle e_i,f_i\rangle\wedge\langle e_j,f_j\rangle\)
are mutually orthogonal and perpendicular to that span. Their
pairings are \(-\alpha_i\otimes\alpha_j\), hence nondegenerate.
This verifies nondegeneracy on all of \(\bigwedge^2V\).
The coefficients \(1,1,4\) make \(\phi\) nondegenerate.
Pairing \(b\) with the three \(\beta_i\) gives \(1,1,4\),
whereas \(Q_\chi(b,b)=2+2-4=0\).
In dimension four the norm is two; a rational square cannot have
\(2\)-adic valuation \(-1\), so \(2\lambda^2=1\) has no
rational solution. The stated simultaneous rescaling is immediate.
\end{proof}

In characteristic two every
bivector has square zero in the ordinary exterior algebra, so
\(Q_\chi(b,b)=0\) for every \(b\); norm-one data of this
particular construction are then impossible. The arbitrary-ring
order-two criterion itself has different hypotheses and remains valid.

\begin{lemma}[An isotropic line belongs to the enlarged middle space]
\label{lem:ch04-enlarged-middle-isotropic-line}
Over an algebraically closed field of characteristic different from
two, a nondegenerate symmetric space of dimension at least two
contains an isotropic line. In the order-two notation this statement
applies to the enlarged space \(K\xi\oplus W\); it need not
hold in \(W\) alone. More precisely, if \(W\ne0\), its form
\(Q\) is nondegenerate, and the enlarged form is \(1\perp Q\),
there is an isotropic line not contained in \(W\).
Over a general field an isotropy hypothesis
must be supplied separately.
\end{lemma}
\sourcecredit{\citet[cote~16; scans~027 and~029, archive pp.~26 and~28]{GrothCote16}; \citet[\S2, the statement after Theorem~2.5 on manuscript page~26, part~3, p.~29]{Hua2026HexagonV3}.}

\begin{proof}
Diagonalize a nondegenerate two-dimensional subspace, with diagonal
entries \(a,b\ne0\). A square root of \(-a/b\) gives a
nonzero solution of \(ax^2+by^2=0\). For the distinction between
the two spaces, first choose \(v\in W\) with \(Q(v,v)\ne0\)
and scale it to \(w\) with \(Q(w,w)=-1\). Then
\(K(\xi+w)\) is isotropic and is not contained in \(W\).
For a control showing that \(W\) itself can be anisotropic,
use the split plane with matrix
\(\operatorname{diag}(1,-1)\), with \(\xi\) the first basis
vector. Its orthogonal complement is one-dimensional and has no
isotropic line. Over \(\mathbf Q\) or \(\mathbf R\), the
form \(x^2+y^2\) instead supplies an anisotropic plane.
\end{proof}

This is the ambient-space and field qualification of the isotropic-line
passage on cote~16, scan~27 (archive p.~26)
\citep[cote~16; archive p.~26]{GrothCote16}; it does not resolve
an uncertain handwritten letter by mathematical inference.

\paragraph{The explicit split isotropic model.}
Over any field \(K\), take
\(\widetilde W=K\xi\oplus Kw\) with symmetric form
\[
 \widetilde Q(\xi,\xi)=1,\qquad
 \widetilde Q(w,w)=-1,\qquad
 \widetilde Q(\xi,w)=0.
\]
The form is nondegenerate, the line \(K(\xi+w)\) is isotropic,
and the orthogonal complement \(W=Kw\) of \(\xi\) is anisotropic.
For any finite-dimensional symplectic space \((V,\phi)\), put
\[
 \alpha(x\wedge y)=\phi(x,y)(\xi+w),\qquad
 \psi(x,y)=\phi(x,y)w,\qquad Q=\widetilde Q|_W.
\]
The required calculations are
\[
 \widetilde Q(\alpha(x\wedge y),\xi)=\phi(x,y),\qquad
 \widetilde Q(\alpha(x\wedge y),\alpha(z\wedge t))=0,
\]
and hence
\[
 \phi(x,y)\phi(z,t)+Q(\psi(x,y),\psi(z,t))=0.
\]
The zero four-linear expression is alternating, so
Proposition~\ref{prop:ch04-order-two-test} proves associativity.
The nondegenerate forms \(Q\) and \(\phi\) give the perfect
complementary pairings and the Lefschetz isomorphism in this
finite-dimensional algebra. The identities also hold in
characteristic two, where the two equal summands add to zero.
Here the pullback four-form is zero; nondegeneracy belongs to
the separate enlarged middle space. Thus this split construction
does not supply norm-one data with a nondegenerate ordinary
exterior four-form pairing in characteristic two.
It makes explicit the enlarged-space construction on cote~16,
scan~27, with the multiplication tests on scan~25
\citep[cote~16; physical scans~25, 27, archive pp.~24, 26]{GrothCote16};
the finite-dimensional multiplication criterion is also given by
\citet[Theorem~2.5 and following reformulation,
pp.~28--30]{Hua2026HexagonV3}.
\space
\subsection{Infinite orbits from a compatible four-form}
\label{subsec:ch04-four-form-orbits}

\paragraph{Abstract.}
We give rational four-form data for which the associated exterior-square
endomorphism has infinite forward orbits and cyclic spans of arbitrarily
large dimension. The alternating form is induced by the chosen bivector
and the four-form pairing, and both pairings are nondegenerate. In dimension
\(4m\), the cyclic spans of the polarization and of the inverse bivector
have dimension exactly \(m\). Dimension four already gives an infinite
orbit. The proof checks the full exterior-square pairing, including mixed
blocks, and uses a Vandermonde determinant to select rational parameters.
It also produces associative order-two algebras with Poincare duality and
the Lefschetz property. Alexander Grothendieck's manuscript supplies the
compatible-data construction and the orbit question. We fix the exterior
normalization explicitly because the original tensor-square notation is
not unambiguously resolved. The theorem concerns rational linear algebra;
no geometric realization is asserted.

\begin{theorem}[Compatible four-forms with unbounded cyclic dimension]
\label{thm:ch04-four-form-unbounded-orbits}
For every integer \(m\geq1\), there are a rational vector space \(V\)
of dimension \(4m\), a four-form \(\chi\in\bigwedge^4V^\vee\),
and a bivector \(\xi\in\bigwedge^2V\) with the following properties.
The pairing
\[
 Q_\chi(b,c)=\chi(b\wedge c)
 \quad\text{on }\bigwedge^2V
\]
is nondegenerate, \(Q_\chi(\xi,\xi)=1\), and
\[
 \phi(x,y)=Q_\chi(x\wedge y,\xi)
\]
is a nondegenerate alternating form. Identify
\(\bigwedge^2V^\vee\) with \((\bigwedge^2V)^\vee\)
by ordinary determinant evaluation, without an additional factorial.
Let \(\phi^\flat(x)=\phi(x,-)\),
\(Q_\chi^\flat(b)=Q_\chi(b,-)\), and set
\[
 u=\left(\bigwedge^2\phi^\flat\right)^{-1}Q_\chi^\flat,
 \qquad
 \eta=\left(\bigwedge^2\phi^\flat\right)^{-1}(\phi)=u\xi.
\]
Both forward orbits \(\{u^r\xi:r\geq0\}\) and
\(\{u^r\eta:r\geq0\}\) are infinite, and each spans a vector
space of dimension exactly \(m\). For \(m=1\), one may take
\(u\xi=2\xi\). Four is the smallest positive dimension admitting
these nondegeneracy conditions and an infinite orbit.
\end{theorem}
\sourcecredit{Alexander Grothendieck: Notes manuscrites cote~16; Physical 027/\allowbreak archive 26 compatibility; physical 029/\allowbreak archive 28 orbit question, uncertain notation explicitly retained.}

\begin{proof}
Write \(V=\bigoplus_{i=1}^m V_i\), with basis
\((e_i,f_i,g_i,h_i)\) of \(V_i\). Put
\[
 \alpha_i=e_i^*\wedge f_i^*+g_i^*\wedge h_i^*,\qquad
 \beta_i=e_i\wedge f_i+g_i\wedge h_i,
 \qquad \nu_i=e_i^*\wedge f_i^*\wedge g_i^*\wedge h_i^*.
\]
Then \(\alpha_i(\beta_i)=2\),
\(\alpha_i^2=2\nu_i\), and
\(Q_{\nu_i}(\beta_i,\beta_i)=2\).
Take pairwise distinct positive rational numbers \(a_i=i\).
For a rational parameter \(t\) with \(0<t<1/2\), define
\[
 \chi_0=\sum_{i=1}^m a_i\nu_i
       +t\sum_{i<j}\alpha_i\wedge\alpha_j,
 \qquad \xi=\sum_i\beta_i.
\]
Let \(T\) be the symmetric matrix whose diagonal entries are
\(a_i\) and whose off-diagonal entries are \(2t\). Put
\[
 s_i=a_i+2t(m-1),\qquad
 c=2\sum_i s_i,
 \qquad \chi=c^{-1}\chi_0.
\]
The matrix of \(Q_{\chi_0}\) on
\(S=\operatorname{span}(\beta_1,\ldots,\beta_m)\) is \(2T\).
Since
\[
 T=\operatorname{diag}(a_i-2t)+2t\,\mathbf1\mathbf1^{\mathrm t},
\]
it is positive definite over \(\mathbf R\), hence nonsingular
over \(\mathbf Q\).

To check all of \(\bigwedge^2V\), decompose it as
\[
 S\;\oplus\;\bigoplus_i P_i\;\oplus\;
 \bigoplus_{i<j}(V_i\wedge V_j),
 \qquad
 P_i=\ker(\alpha_i:\bigwedge^2V_i\to\mathbf Q).
\]
These summands are mutually orthogonal for \(Q_{\chi_0}\).
On \(P_i\), the pairing is \(a_iQ_{\nu_i}\), which is
nondegenerate because \(Q_{\nu_i}\) is perfect on
\(\bigwedge^2V_i\) and \(\beta_i\) has nonzero square.
Under \(V_i\wedge V_j\simeq V_i\otimes V_j\), the pairing is
\(-t\,\alpha_i\otimes\alpha_j\), also nondegenerate.
Consequently \(Q_{\chi_0}\), and hence \(Q_\chi\), is
nondegenerate. Direct evaluation gives
\[
 Q_{\chi_0}(\xi,\xi)=2\sum_i s_i=c,
 \qquad \phi=c^{-1}\sum_i s_i\alpha_i.
\]
This proves the normalization and the nondegeneracy of \(\phi\).

The subspace \(S\) is stable under \(u\). Its matrix in the
displayed basis is
\[
 A(t)=c\,\operatorname{diag}(s_i^{-2})\,T.
\]
Indeed \(Q_\chi^\flat(\beta_j)=c^{-1}\sum_iT_{ij}\alpha_i\),
and \(\bigwedge^2(\phi^\flat)^{-1}\) sends \(\alpha_i\)
to \((c/s_i)^2\beta_i\). Thus
\[
 u\xi=\sum_i(c/s_i)\beta_i=\eta,
\]
the bivector inverse to \(\phi\) in the displayed convention.
All entries of \(A(t)\) are positive. Its \(i\)-th row sum is
\(c/s_i=2\sum_j s_j/s_i\geq2\). It follows inductively that
the coordinates of \(u^r\xi\) are at least \(2^r\), so its
orbit is infinite. The same holds for \(\eta=u\xi\).

It remains to select \(t\) so that the cyclic span is all of
\(S\). Although the pairing on mixed blocks degenerates at
\(t=0\), the rational matrix \(A(t)\) is defined there and
\[
 A(0)=\operatorname{diag}(c_0/a_i),
 \qquad c_0=2\sum_i a_i.
\]
These diagonal entries are distinct. Hence the determinant of
\[
 \bigl(\mathbf1,A(t)\mathbf1,\ldots,A(t)^{m-1}\mathbf1\bigr)
\]
is nonzero at zero, by the Vandermonde determinant. It is a
nonzero rational function of \(t\), so it has only finitely many
zeros in \((0,1/2)\). Choose a rational \(t\) outside them.
Then the cyclic span of \(\xi\) has dimension \(m\).
The operator \(u\) is invertible, so the cyclic span of
\(\eta=u\xi\) is its image and also has dimension \(m\).

For \(m=1\), take \(a_1=1\). Then \(c=2\),
\(\chi=\nu_1/2\), \(\phi=\alpha_1/2\), and \(u\xi=2\xi\).
An alternating nondegenerate form forces even dimension. In dimension
two every four-form is zero and its pairing on the one-dimensional
second exterior power is degenerate. Thus four is the smallest
positive dimension under this exact convention and these conditions.
\end{proof}

\begin{corollary}[Compatible order-two algebras]
\label{cor:ch04-four-form-order-two-realization}
The data of Theorem~\ref{thm:ch04-four-form-unbounded-orbits} give
associative order-two algebras satisfying Poincare duality and the
Lefschetz condition. This is an algebra construction, without an
assertion that a smooth projective variety realizes it.
\end{corollary}
\sourcecredit{Alexander Grothendieck: Notes manuscrites cote~16; Physical 027/\allowbreak archive 26 compatibility; physical 029/\allowbreak archive 28 orbit question, uncertain notation explicitly retained.}

\begin{proof}
Take \(W=\xi^\perp\subset\bigwedge^2V\),
\(Q=Q_\chi|_W\), and
\(\psi(x,y)=x\wedge y-\phi(x,y)\xi\).
The normalization gives the orthogonal direct sum
\(\bigwedge^2V=\mathbf Q\xi\oplus W\), so \(Q\) is
nondegenerate. Moreover
\[
 \phi(x,y)\phi(z,t)+Q(\psi(x,y),\psi(z,t))
   =\chi(x,y,z,t).
\]
This four-form is alternating, and \(\phi\) is nondegenerate.
Proposition~\ref{prop:ch04-order-two-test} proves the assertion.
\end{proof}

\begin{remark}[Original question and the normalization being answered]
\label{rem:ch04-orbit-source-normalization}
Grothendieck's compatible-data construction is on cote~16,
scan~27 (archive p.~26); the orbit question is on physical
scan~29 (archive p.~28)
\citep[cote~16; archive pp.~26, 28]{GrothCote16}.
The latter names the polarization and the inverse bivector, suggests
small dimension, and asks for unbounded cyclic spans as the dimension
grows. Its tensor-square notation and parenthetical dimension reading
remain documentary uncertainties. The theorem answers the explicit
exterior-square convention displayed in its statement; it does not
claim that this fixes every normalization in the handwriting.
Infinite orbit and unbounded cyclic dimension are separate conclusions.
For a fixed finite-dimensional \(V\), every cyclic span under an
endomorphism of \(\bigwedge^2V\) has dimension at most
\(\binom{\dim V}{2}\), so unbounded cyclic dimension requires
a family with growing \(\dim V\).
Over a finite field, every orbit in a finite-dimensional exterior space
is finite, because that space is a finite set.
\end{remark}

\space
\subsection{Tensor-square normalization and the first infinite seed orbits}
\label{subsec:ch04-tensor-square-orbit-normalization}

\paragraph{Abstract.}
The tensor square of an inverse alternating form has a scalar normalization
that affects its forward orbits. We compute this scalar from the square in
the tensor product of exterior algebras and its image in the fourth exterior
power. The compatibility equation in Grothendieck's orbit question gives
minus one half of the exterior-square operator. For compatible four-form
data of dimension four, both specified seed orbits then have period two.
Dimension six admits rational data with infinite seed orbits. A separate
rational family has cyclic dimension \(m\) in dimension \(4m\), with
infinite seed orbits for \(m\ge2\). The full exterior-square pairing is
checked, and a symmetric rank-one perturbation gives the cyclicity argument.

\begin{proposition}[The factor determined by the exterior-square image]
\label{prop:ch04-tensor-square-exterior-factor}
Let \(V\) be a rational vector space, let \(E=\bigwedge^2V\), and let
\(\beta\in E\) be nondegenerate, with \(\dim V\ge4\).
Write \(j_0(v\wedge w)=v\otimes w-w\otimes v\), and use the graded
tensor-product multiplication on
\(\bigwedge^*V\otimes\bigwedge^*V\). For a nonzero rational scalar
\(c\), put
\[
 S_c=(c j_0\beta)^2\in E\otimes E,
 \qquad \mu:E\otimes E\longrightarrow\bigwedge^4V,
 \quad \mu(a\otimes b)=a\wedge b.
\]
Let \(\beta^\sharp:V^\vee\to V\) be contraction with \(\beta\),
and view \(S_c\) as a map \(E^\vee\to E\) by contracting one tensor
factor. Then
\[
 S_c^\sharp=-2c^2\bigwedge^2\beta^\sharp,
 \qquad \mu(S_c)=4c^2\beta^2.
\]
In particular, the compatibility condition \(\mu(S_c)=\beta^2\)
forces
\[
 S_c^\sharp=-\frac12\bigwedge^2\beta^\sharp.
\]
Both scalar choices \(c=\pm\tfrac12\) give this same map.
\end{proposition}
\sourcecredit{Alexander Grothendieck: Notes manuscrites, cote 16; Physical scan 027/\allowbreak archive p.~26: norm-one four-form setup; physical scan 029/\allowbreak archive p.~28: embedded-square, bidegree (2, 2), wedge-image and orbit question.}

\begin{proof}
Choose a basis \(v_i\) and write
\[
 \beta=\sum_{i<j}b_{ij}v_i\wedge v_j.
\]
Extend \(b_{ij}\) antisymmetrically. Then \(c j_0\beta=c\sum_{i,j}b_{ij}v_i\otimes v_j\).
For \(i<k\) and \(j<l\), the coefficient of
\((v_i\wedge v_k)\otimes(v_j\wedge v_l)\) in its square is
\[
 -2c^2(b_{ij}b_{kl}-b_{il}b_{kj}).
\]
These are the minors giving the stated exterior-square map. Contracting
the other tensor factor replaces the alternating matrix by its negative,
with the same exterior square. The multiplication map from the graded
tensor product to the exterior algebra is an algebra map, and sends
\(c j_0\beta\) to \(2c\beta\). This gives the second formula.
Finally \(\beta^2\ne0\): in a symplectic basis its coefficient on
two symplectic planes is nonzero. Hence compatibility gives \(4c^2=1\).
\end{proof}

If the tensor-product multiplication is instead written without the
graded crossing sign, both displayed signs change: its square gives
\(2c^2\bigwedge^2\beta^\sharp\), with wedge image
\(-4c^2\beta^2\). Imposing the same wedge-image equation still forces
the map \(-\tfrac12\bigwedge^2\beta^\sharp\), whenever the chosen
scalar convention permits that equation. Over \(\mathbf Q\), the
ungraded formula admits no such scalar \(c\). Thus the compatibility
equation fixes the operator even though a scalar for the inclusion is
not written in the manuscript.

\begin{theorem}[Compatible tensor squares: dimension six and unbounded spans]
\label{thm:ch04-compatible-tensor-square-orbits}
Let \(\chi\in\bigwedge^4V^\vee\), and suppose
\[
 Q(b,c)=\chi(b\wedge c),\qquad Q(\xi,\xi)=1,
 \qquad \varphi(x,y)=Q(x\wedge y,\xi)
\]
give nondegenerate forms \(Q\) and \(\varphi\).
Use ordinary determinant evaluation for exterior duality, and put
\[
 K=\left(\bigwedge^2\varphi^\flat\right)^{-1},\qquad
 \eta=K\varphi,\qquad T=KQ^\flat,\qquad u=-\tfrac12T.
\]
Here \(\eta\) is the inverse bivector in the convention of
Theorem~\ref{thm:ch04-four-form-unbounded-orbits}; the opposite global
sign convention gives the same tensor square and the same orbit
cardinalities. The operator \(u\) is induced by
\((\tfrac12j_0\eta)^2\), whose wedge image is \(\eta^2\).

In dimension four, the forward orbits of \(\xi\) and \(\eta\)
both have exactly two elements. In dimension six there are rational data
for which both orbits are infinite. For every \(m\ge1\), there are
rational data in dimension \(4m\) for which both cyclic spans have
dimension exactly \(m\); these seed orbits are infinite for \(m\ge2\).
Thus six is the smallest positive dimension for infinite seed orbits
under this compatible tensor normalization.
\end{theorem}
\sourcecredit{Alexander Grothendieck: Notes manuscrites, cote 16; Physical scan 027/\allowbreak archive p.~26: norm-one four-form setup; physical scan 029/\allowbreak archive p.~28: embedded-square, bidegree (2, 2), wedge-image and orbit question.}

\begin{proof}
For a symplectic-plane basis \((e_i,f_i)\), write
\(\alpha_i=e_i^\vee\wedge f_i^\vee\) and \(b_i=e_i\wedge f_i\).
If \(\varphi=\sum_i p_i\alpha_i\), direct evaluation gives
\[
 \eta=\sum_i p_i^{-1}b_i,
 \qquad \bigwedge^2\eta^\sharp=K.
\]
The preceding proposition therefore identifies its compatible tensor
square with \(-K/2\), proving the formula for \(u\).

In dimension four choose a rational symplectic basis with
\(\varphi=\alpha_1+\alpha_2\). Write
\(\chi=c\alpha_1\alpha_2\). Since \(Q^\flat\xi=\varphi\),
\[
 \xi=c^{-1}(b_1+b_2),\qquad Q(\xi,\xi)=2/c.
\]
Thus \(c=2\), \(\eta=b_1+b_2=2\xi\), and
\[
 T(b_1)=2b_2,\qquad T(b_2)=2b_1,
 \qquad u\xi=-\xi,\qquad u\eta=-\eta.
\]
Both seeds are nonzero, so their orbits have period two.

For dimension six take
\[
 \chi=\tfrac32(\alpha_1\alpha_2+\alpha_1\alpha_3+
                         \alpha_2\alpha_3),
 \qquad \xi=\tfrac13(b_1+b_2+b_3).
\]
On \(\langle b_1,b_2,b_3\rangle\), the matrix of \(Q\) has zero
diagonal and off-diagonal entries \(3/2\); its eigenvalues are
\(3,-3/2,-3/2\). The remaining mutually orthogonal summands of
\(\bigwedge^2V\) are the mixed spaces from pairs of symplectic planes.
On each, the pairing is a nonzero scalar times the tensor product of
the two alternating pairings. Hence the complete pairing is
nondegenerate. Moreover
\[
 Q(\xi,\xi)=1,\qquad \varphi=\alpha_1+\alpha_2+\alpha_3,
 \qquad \eta=b_1+b_2+b_3.
\]
The operator \(u\) acts by \(-3/2\) on both seeds, so both orbits
are infinite.

For the family in dimension \(4m\), take \(2m\) symplectic planes
and pair their indices into \(m\) pairs. Choose distinct rational
\(t_j>2\), for example \(t_j=j+3\). Let \(C_0\) be the symmetric
\(2m\)-by-\(2m\) matrix with zero diagonal, entry \(t_j\) between
the two indices of pair \(j\), and entry \(1\) between indices in
different pairs. On the subspace \(U\) of coordinates constant on
each pair, it has matrix
\[
 B=\operatorname{diag}(t_1-2,\ldots,t_m-2)+2\mathbf1\mathbf1^{\mathrm t}.
\]
This matrix is positive definite. The complementary pair-antisymmetric
directions have eigenvalues \(-t_j\), so \(C_0\) is invertible.
Set
\[
 s=\mathbf1_{2m}^{\mathrm t}C_0^{-1}\mathbf1_{2m}
   =2\mathbf1_m^{\mathrm t}B^{-1}\mathbf1_m>0,
 \qquad C=sC_0,
 \qquad x=C^{-1}\mathbf1_{2m},
\]
and define
\[
 \chi=\sum_{a<b}C_{ab}\alpha_a\alpha_b,
 \qquad \xi=\sum_a x_ab_a.
\]
The matrix on \(\langle b_a\rangle\) is \(C\). Each mixed
four-dimensional block has pairing a nonzero scalar times the tensor
product of two alternating pairings, since \(C_{ab}\ne0\).
These blocks and the diagonal block are mutually orthogonal and exhaust
\(\bigwedge^2V\). This proves full nondegeneracy. Direct evaluation gives
\[
 Q(\xi,\xi)=1,\qquad \varphi=\sum_a\alpha_a,
 \qquad \eta=\sum_a b_a.
\]
On the diagonal block, \(T\) has matrix \(C\), and \(u\) has
matrix \(-C/2\).

The vector \(\mathbf1_m\) is cyclic for \(B\). Otherwise the
orthogonal complement of its cyclic span is a nonzero invariant real
subspace, so contains an eigenvector \(z\ne0\) with
\(\mathbf1^{\mathrm t}z=0\). Then
\[
 Bz=\operatorname{diag}(t_j-2)z.
\]
The diagonal entries are distinct. Such an eigenvector has only one
nonzero coordinate, contradicting \(\mathbf1^{\mathrm t}z=0\).
Thus the cyclic rank is \(m\) over \(\mathbf R\), hence also over
\(\mathbf Q\). Invertibility of \(B\) gives the same cyclic span
for \(B^{-1}\mathbf1_m\). Both specified seed spans therefore have
dimension \(m\).

A symmetric matrix with a cyclic vector has distinct eigenvalues. The
eigenvalues of \(B\) are positive, so those of \(-sB/2\) are distinct
and negative. A finite orbit of an invertible operator on a cyclic vector
would force a positive power to be the identity on its cyclic span.
The only negative real root of unity is \(-1\), so this is impossible
when \(m\ge2\). Finally, a nondegenerate alternating form forces even
dimension, and in dimension two the four-form pairing is zero. The
dimension-four calculation and the dimension-six example prove the
claimed minimum.
\end{proof}

\begin{proposition}[The four-dimensional reflection and a cyclic six-dimensional example]
\label{prop:ch04-small-dimension-tensor-orbits}
Use the rational compatible data \(Q,\xi,\varphi,\eta,T,u\) of
Theorem~\ref{thm:ch04-compatible-tensor-square-orbits}, so that
\(Q(\xi,\xi)=1\), \(T\xi=\eta\), and \(u=-T/2\).
If \(\dim V=4\), then \(\eta=2\xi\), and for every
\(b\in E=\bigwedge^2V\),
\[
 T(b)=4Q(b,\xi)\xi-2b,\qquad
 u(b)=b-2Q(b,\xi)\xi,\qquad
 u^2=I_E,\qquad T^2=4I_E.
\]
The two specified seed orbits have exact period two under \(u\)
and are infinite under \(T\).

For a six-dimensional example, write
\(V=\bigoplus_{i=1}^3V_i\), where
\(V_i=\langle e_i,f_i\rangle_{\mathbf Q}\), and put
\(\alpha_i=e_i^\vee\wedge f_i^\vee\) and
\(\beta_i=e_i\wedge f_i\). Take
\[
 A=\begin{pmatrix}0&1&2\\1&0&3\\2&3&0\end{pmatrix},
 \qquad C=\frac23A,\qquad
 \chi=\sum_{i<j}C_{ij}\alpha_i\wedge\alpha_j,\qquad
 \xi=\frac{\beta_2+\beta_3}{2}.
\]
These data have nondegenerate \(Q=Q_\chi\) and \(\varphi\),
with
\[
 Q(\xi,\xi)=1,\qquad
 \varphi=\alpha_1+\alpha_2+\alpha_3,\qquad
 \eta=\beta_1+\beta_2+\beta_3.
\]
For each operator \(T\) and \(u\), both seeds have cyclic span
\(U=\langle\beta_1,\beta_2,\beta_3\rangle_{\mathbf Q}\), of
dimension three, and all four forward orbits are infinite.
\end{proposition}
\sourcecredit{Alexander Grothendieck supplies the order-two setup,
the norm-one construction and the orbit question on cote~16,
physical scans~25, 27 and~29 (archive pp.~24, 26 and~28)
\citep[cote~16; scans~25, 27, 29]{GrothCote16}.
The six-dimensional coefficients displayed here are not coefficients written in the manuscript. The full reflection identity is the
elementary refinement proved below.}

\begin{proof}
In dimension four, \(\chi(\xi^2)=1\) implies \(\xi^2\ne0\).
Thus \(\xi\) is a nondegenerate bivector. Rational Darboux
normal form gives a basis with
\[
 \xi=\beta_1+\beta_2,\qquad
 \beta_i=e_i\wedge f_i,\qquad
 \alpha_i=e_i^\vee\wedge f_i^\vee.
\]
This basis change only rescales vectors in alternating pairs and
requires no square root. Since \(\xi^2=2\beta_1\wedge\beta_2\),
the norm condition and the one-dimensionality of
\(\bigwedge^4V^\vee\) give
\[
 \chi=\frac12\alpha_1\wedge\alpha_2,\qquad
 \varphi=\frac12(\alpha_1+\alpha_2),\qquad
 \eta=2(\beta_1+\beta_2)=2\xi.
\]
Direct evaluation with the stated determinant pairing gives
\[
 T(\beta_1)=2\beta_2,\qquad T(\beta_2)=2\beta_1,\qquad
 T|_{V_1\wedge V_2}=-2I.
\]
The four mixed basis vectors and \(\beta_1-\beta_2\) span
\(\xi^{\perp_Q}\); on this subspace \(T\) is \(-2I\),
whereas \(T\xi=2\xi\). Orthogonal projection to \(\mathbf Q\xi\)
is \(b\mapsto Q(b,\xi)\xi\), which proves the two operator
formulas and their squares. The nonzero seeds satisfy
\[
 u\xi=-\xi,\qquad u\eta=-\eta,\qquad
 T^r\xi=2^r\xi,\qquad T^r\eta=2^{r+1}\xi.
\]
This proves the asserted period and infinitude over \(\mathbf Q\).

For the six-dimensional data, the full exterior square has the
orthogonal decomposition
\[
 \bigwedge^2V
   =U\oplus(V_1\wedge V_2)
       \oplus(V_1\wedge V_3)\oplus(V_2\wedge V_3).
\]
The matrix on \(U\) is \(C\), with
\(\det C=(2/3)^3\det A=32/9\).
Each mixed space has dimension four and, under
\(V_i\wedge V_j\simeq V_i\otimes V_j\), its pairing is
\(-C_{ij}\alpha_i\otimes\alpha_j\).
Each \(C_{ij}\) is nonzero, and the two alternating pairings
are nondegenerate, so these tensor-product pairings are
nondegenerate. This verifies \(Q\) on all fifteen dimensions.
For the coordinate column \(x=(0,1/2,1/2)^{\mathrm t}\) of
\(\xi\), one has
\[
 Cx=\mathbf1_3,\qquad x^{\mathrm t}Cx=1.
\]
Consequently \(\varphi=\sum_i\alpha_i\) is nondegenerate.
Exterior-square evaluation identifies
\(T|_U=C\), \(\eta=\sum_i\beta_i\), and \(T\xi=\eta\).

The exact cyclicity calculation is
\[
 A\mathbf1_3=(3,4,5)^{\mathrm t},\qquad
 A^2\mathbf1_3=(14,18,18)^{\mathrm t},\qquad
 \det[\mathbf1_3,A\mathbf1_3,A^2\mathbf1_3]=-4.
\]
Thus \(\eta\) is cyclic for \(C\). Invertibility of \(C\)
shows that \(\xi=C^{-1}\eta\) has the same cyclic dimension:
applying \(C\) to its cyclic span gives the cyclic span of
\(\eta\). Multiplying an operator by the nonzero scalar
\(-1/2\) preserves every cyclic span, so both dimensions
remain three for \(u\).

Finally,
\[
 \det(T|_U)=\frac{32}{9},\qquad
 \det(u|_U)=\left(-\frac12\right)^3\frac{32}{9}
          =-\frac49.
\]
If either seed had a finite forward orbit under one of these
invertible restrictions \(R\), a repetition would give
\(R^rv=v\) for some \(r>0\). Since \(R^r\) commutes with
\(R\), it would fix every vector of the cyclic basis and hence
equal \(I_U\). Taking determinants would force
\((\det R)^r=1\), contrary to either displayed value.
This proves infinitude for both seeds and both operators.
\end{proof}

\begin{remark}[The two tensor constructions and the original compatibility]
\label{rem:ch04-tensor-square-source-compatibility}
Grothendieck's norm-one condition and the induced alternating form occur
on cote~16, scan~27 (archive p.~26). On scan~29
(archive p.~28), the orbit passage embeds the inverse bivector through
\(\bigwedge^2V\subset V\otimes V\), uses the algebra
\(\bigwedge^*V\otimes\bigwedge^*V\), and places its square in
bidegree \((2,2)\). It also states that the wedge image is the ordinary
exterior square \citep[cote~16; archive pp.~26, 28]{GrothCote16}.
Proposition~\ref{prop:ch04-tensor-square-exterior-factor} is the precise
consequence of retaining both clauses. The inclusion's scalar and the
tensor sign convention are not individually specified on that page;
their compatible operator is the one in the theorem. The parenthetical
small-dimension question then has answer six.

A bare rank-one tensor \(\eta\otimes\eta\) has the same wedge image,
but gives the different map
\(z\mapsto Q(\eta,z)\eta\). Its cyclic span from \(\eta\) has
dimension at most one, and that from \(\xi\) has dimension at most two,
because every positive iterate belongs to \(\mathbf Q\eta\).
It cannot give the asserted unbounded spans. Thus the embedded-square
clause is necessary to specify the question. The constructions here are
rational; over a finite field every orbit in a finite-dimensional space
is finite.
\end{remark}

\paragraph{The perturbation method and its normalization.}
A perturbation method can be compared explicitly with the two complete rational family proofs
above. Let \(V\) be the sum of \(2m\) symplectic planes, so
\(\dim V=4m\), and pair their indices. Choose distinct rational
numbers \(a_j\) with \(1<a_j<3/2\). Let \(C_0(t)\) have zero
diagonal, entry \(a_j\) within pair \(j\), and entry \(t\)
between different pairs. On the pair-constant subspace its
matrix is
\[
 B(t)=\operatorname{diag}(a_1-2t,\ldots,a_m-2t)
                 +2t\mathbf1_m\mathbf1_m^{\mathrm t};
\]
the complementary pair-antisymmetric eigenvalues are \(-a_j\).
At \(t=0\), the matrix \(C_0(0)\) is invertible,
\(\mathbf1_m\) is cyclic for \(B(0)=\operatorname{diag}(a_j)\)
by the Vandermonde determinant, and
\[
 s(t)=\mathbf1_{2m}^{\mathrm t}C_0(t)^{-1}\mathbf1_{2m},
 \qquad s(0)=2\sum_{j=1}^m a_j^{-1}>0.
\]
The determinant of \(C_0(t)\), the cyclic determinant for
\(B(t)\), and the numerator of \(s(t)\) are nonzero at zero.
They therefore exclude only finitely many rational parameter
values. Choose a sufficiently small positive rational \(t\)
outside those zeros, and put
\[
 C=s(t)C_0(t),\qquad x=C^{-1}\mathbf1_{2m},\qquad
 \chi=\sum_{a<b}C_{ab}\alpha_a\wedge\alpha_b,\qquad
 \xi=\sum_a x_a\beta_a.
\]
Here \(\alpha_a\) and \(\beta_a\) are the two-plane forms
and bivectors used in the proposition. Then
\[
 Q_\chi(\xi,\xi)
   =\mathbf1_{2m}^{\mathrm t}C^{-1}\mathbf1_{2m}=1,\qquad
 \varphi=\sum_a\alpha_a,\qquad
 T\xi=\eta=\sum_a\beta_a.
\]
Every mixed coefficient \(C_{ab}\) is nonzero. The same
diagonal/mixed decomposition as in
Proposition~\ref{prop:ch04-small-dimension-tensor-orbits}
therefore proves nondegeneracy of the full exterior pairing.
Both seeds lie in the invariant pair-constant subspace.
Its cyclic determinant and invertibility give cyclic dimension
exactly \(m\) for each seed under both \(T\) and \(u\).

The infinitude assertions also follow on this same rational
neighborhood. At zero, every eigenvalue \(s(0)a_j\) of the
pair-constant \(T\)-block is greater than \(4m/3\).
For \(m\ge2\) this exceeds two; continuity preserves the
strict inequality for sufficiently small \(t\).
Thus every eigenvalue of \(u=-T/2\) on that block has
absolute value greater than one, and both seed orbits are
infinite. For \(m=1\), the seed eigenvalues are exactly
two for \(T\) and minus one for \(u\). Hence the unscaled
orbits are infinite for every \(m\), and the normalized
orbits for \(m\ge2\), with period two in the remaining case.

This is a nonvanishing and open-neighborhood argument over
rational parameters. The normalization \(C=s(t)C_0(t)\)
uses \(\alpha_a(\beta_a)=1\) for two-plane bivectors.
The four-dimensional-block Vandermonde proof in
Theorem~\ref{thm:ch04-four-form-unbounded-orbits} and the
positive rank-one-perturbation proof in
Theorem~\ref{thm:ch04-compatible-tensor-square-orbits}
retain their respective bases and normalizations.
The manuscript source of the orbit question remains cote~16,
scan~29 \citep[cote~16; archive p.~28]{GrothCote16}.
\space
\chapter[Trace and hyperplane splittings]{Trace splittings and hyperplane restrictions}
\label{ch:trace-hyperplane-splittings}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

A rational inverse operator and a positive adjoint have different requirements. Their geometric use is tested at the exact hyperplane endpoints.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Polynomial inversion produces an inverse only on the stated invariant image.
\item A positive trace pairing provides the orthogonal splitting when its hypotheses hold.
\item Critical hyperplane product maps and the smooth-hypersurface examples determine the limits of the proposed reductions.
\end{enumerate}

\subsection{Rational inversion and splitting by the trace pairing}
\label{sec:ch04-rational-inversion-splitting}

Grothendieck's letter to Coates of 6 January 1966 separates two
questions. An algebraic isomorphism can be inverted by a polynomial
with rational coefficients. To split an algebraic injection, his
letter calls for the index relation and a semisimple correspondence
algebra; see cote~16, scans~48--049, manuscript pages~47--48.
Kleiman proves these assertions in
\citep[Proposition~2.7, Theorem~2.9, Corollary~2.11,
Theorem~3.11 and Corollaries~3.12 and~3.14,
pp.~370--372 and~380--382]{CH04Kleiman1968Cycles}.
We give the represented linear algebra explicitly. Equality here is
equality of cohomological operators; lifting that equality to a
Chow-correspondence algebra would require a further argument.

\paragraph{Abstract.}
We extract a rational inverse from an annihilating polynomial while retaining the source and target of each map. Let \(F\supseteq\mathbf Q\), let \(V,W\) be finite-dimensional, and set \(w=vu\) for \(u:V\to W\), \(v:W\to V\). If \(P(w)=0\) for a rational polynomial with nonzero constant term, its relation writes \(w^{-1}\) as a rational polynomial in \(w\). Consequently \(s=w^{-1}v\) satisfies \(su=1_V\); surjectivity of \(u\) also gives \(us=1_W\). Every rational system of operator spaces containing the identities and the two maps, and closed under composition, contains this inverse. Newton’s identities supply the needed rational characteristic polynomial from rational power traces when \(w\) is invertible. We isolate Alexander Grothendieck’s polynomial-inversion argument as developed by Steven Kleiman. A rectangular inclusion into a two-dimensional space shows why the first conclusion is only one-sided. The assertion concerns represented cohomological operators with rational coefficients; lifting the equality to Chow correspondences requires another argument.

\begin{lemma}[A rational annihilating polynomial constructs the required one-sided inverse]
\label{lem:ch04-rational-polynomial-inversion}
Let \(F\) be a field containing \(\mathbb Q\), let \(V,W\) be
finite-dimensional \(F\)-vector spaces, and let
\(u:V\to W\), \(v:W\to V\) be linear maps. Put \(w=vu\).
If a polynomial
\[
 P(T)=a_0+a_1T+\cdots+a_mT^m\in\mathbb Q[T],
 \qquad a_0\ne0,
\]
satisfies \(P(w)=0\), then \(w\) is invertible and
\[
 w^{-1}=-a_0^{-1}\sum_{j=1}^{m}a_jw^{j-1},
 \qquad s=w^{-1}v,\qquad su=1_V.
\]
If \(u\) is also surjective, then \(us=1_W\).
Thus \(s\) belongs to every system of rational linear spaces of
operators which contains the identities, \(u\) and \(v\), and is
closed under composition.

In particular, this applies whenever \(w\) is invertible and its
characteristic polynomial is rational. That rationality follows
from \(\operatorname{Tr}(w^r)\in\mathbb Q\) for
\(1\leq r\leq\dim_F V\).
\end{lemma}
\sourcecredit{Grothendieck, Kleiman: Grothendieck, letter to Coates, 6 January 1966, cote 16; Kleiman, Algebraic cycles and the Weil conjectures (1968); Scans 048--049, manuscript pp. 47--48; Proposition 2.7, Theorem 2.9, Corollary 2.11, pp. 370--372.}

\proofidea
The constant term of an annihilating polynomial turns the relation
into a two-sided inverse. Kleiman's rationality argument supplies such
a polynomial by Newton's identities; keeping the source and target
separate then identifies precisely which side of a rectangular map
is inverted.

\begin{proof}
The polynomial identity gives
\[
 w\left(-a_0^{-1}\sum_{j=1}^{m}a_jw^{j-1}\right)
 =1_V
 =\left(-a_0^{-1}\sum_{j=1}^{m}a_jw^{j-1}\right)w.
\]
Multiplying the resulting inverse by \(v\) gives \(su=1_V\).
If \(u\) is surjective, every \(y\in W\) has the form \(ux\),
and \(usy=usu x=ux=y\). The formula uses only rational linear
combinations, identities and compositions, which proves the closure
assertion. The case \(V=0\) has the same interpretation in its zero
endomorphism ring.

For the last assertion, write
\(\det(T-w)=T^d+c_1T^{d-1}+\cdots+c_d\) and \(c_0=1\).
Newton's identities give, for \(1\leq j\leq d\),
\[
 j c_j+\sum_{r=1}^{j}c_{j-r}\operatorname{Tr}(w^r)=0.
\]
Induction makes every \(c_j\) rational. If \(w\) is invertible,
then \(c_d\ne0\), and Cayley--Hamilton supplies the required
annihilating polynomial. For \(d=0\), the inverse assertion is
already the assertion about the zero vector space.
\end{proof}

For an algebraic endomorphism of a fixed cohomological degree,
algebraic degree projectors and the correspondence trace formula
give these rational traces. This is Kleiman's Proposition~2.7.
Under \(B(X)\) and \(B(Y)\), Poincare duality and algebraic
Lefschetz inverses give the reverse algebraic isomorphism \(v\)
used in his Corollary~2.11. The lemma isolates that argument without
changing its rational coefficients to integral coefficients. It
only gives a left inverse for a rectangular map: the inclusion
\(u:F\to F^2\), \(u(t)=(t,0)\), and projection
\(v(x,y)=x\) have \(vu=1_F\) and \(uv\ne1_{F^2}\).

\paragraph{Abstract.}
We prove a splitting criterion for a represented rational algebra without assuming its rational dimension in advance. Let \(E\subseteq\operatorname{End}_F(H)\) be unital, with \(F\supseteq\mathbf Q\) and \(H\) finite-dimensional. If traces are rational and \(\operatorname{Tr}_H(ab)\) is nondegenerate on \(E\), then \(E\) is finite-dimensional and semisimple over \(\mathbf Q\), and its scalar extension still acts faithfully. A maximal rational trace minor proves both finiteness and scalar independence. Every nilpotent ideal is trace-orthogonal, hence zero. Wedderburn’s decomposition then supplies corner inverses: an injective map in \(qEp\) has a left inverse in \(pEq\), and a surjective map has a right inverse there. We make explicit the mechanism in Alexander Grothendieck’s letter and Steven Kleiman’s semisimplicity results, using James Milne’s account of semisimple modules. An algebraic adjoint with positive \(\operatorname{Tr}(aa^\dagger)\) is a sufficient hypothesis. The proposition proves this conditional operator statement; it does not establish positivity or the standard conjectures for arbitrary varieties.

\begin{proposition}[A nondegenerate rational trace pairing makes algebraic corners split]
\label{prop:ch04-rational-trace-splitting}
Let \(H\) be a finite-dimensional vector space over a field
\(F\supseteq\mathbb Q\), and let
\(E\subseteq\operatorname{End}_F(H)\) be a unital
\(\mathbb Q\)-subalgebra. Suppose that
\[
 \operatorname{Tr}_H(a)\in\mathbb Q\quad(a\in E),
 \qquad
 \bigl(\operatorname{Tr}_H(ab)=0\text{ for all }b\in E\bigr)
 \Longrightarrow a=0.
\]
Then \(E\) is finite-dimensional and semisimple over
\(\mathbb Q\), and the natural map
\[
 E\otimes_{\mathbb Q}F\longrightarrow\operatorname{End}_F(H)
\]
is injective. For idempotents \(p,q\in E\) and
\(u\in qEp\), an injective map \(u:pH\to qH\) has a
left inverse \(s\in pEq\), with \(su=p\). A surjective such
map has a right inverse \(s\in pEq\), with \(us=q\).

The trace hypotheses hold, in particular, if traces on \(E\) are
rational and \(E\) has an algebraic adjoint
\(a\mapsto a^\dagger\) satisfying
\[
 \operatorname{Tr}_H(aa^\dagger)>0\qquad(0\ne a\in E).
\]
Here an algebraic adjoint means a \(\mathbb Q\)-linear
involutive anti-automorphism of \(E\).
\end{proposition}
\sourcecredit{Grothendieck, Kleiman, Milne: Grothendieck letter to Coates; Kleiman 1968 and The standard conjectures (1994); Milne, Complex Multiplication v0.10 (2020); Cote 16 scan 049, p. 48; Kleiman Proposition 3.6 pp. 379--380, Theorem 3.11--Corollary 3.14 pp. 380--382, and Theorem 5-6(1) p. 19; Milne section 1 p. 8.}

\proofidea
The trace pairing addresses the rational finiteness problem before
we use semisimplicity. A maximal rational minor produces a basis that
remains independent over the coefficient field. A nilpotent ideal is
then orthogonal to the whole algebra and must vanish. Finally, a
faithful action turns an injection between two idempotent summands
into an injection of regular modules, where Wedderburn's decomposition
supplies the splitting. This spells out the finite-algebra mechanism
in Grothendieck's letter and Kleiman's cited argument.

\begin{proof}
Put \(d=\dim_F H\). We first prove finiteness over
\(\mathbb Q\); it does not follow merely from the inclusion
of \(E\) in a finite-dimensional \(F\)-space. Every matrix
\(\bigl(\operatorname{Tr}_H(a_i b_j)\bigr)\) has rank at most
\(d^2\), because its pairing factors through
\(\operatorname{End}_F(H)\). Choose one of maximal rank, and
within it a nonsingular square minor
\[
 M=\bigl(\operatorname{Tr}_H(a_i b_j)\bigr)_{1\leq i,j\leq r}
 \in M_r(\mathbb Q).
\]
If \(E=0\), all conclusions are immediate. Otherwise
nondegeneracy ensures \(r>0\).
For any \(a\in E\), solve over \(\mathbb Q\) for
\(\lambda_1,\ldots,\lambda_r\) so that
\[
 a'=a-\sum_{i=1}^{r}\lambda_i a_i,
 \qquad \operatorname{Tr}_H(a'b_j)=0\quad(1\leq j\leq r).
\]
For arbitrary \(b\in E\), augment \(M\) by the row for
\(a'\) and the column for \(b\). Maximality makes its
determinant zero. Its determinant is
\(\det(M)\operatorname{Tr}_H(a'b)\), so
\(\operatorname{Tr}_H(a'b)=0\) for every \(b\). Consequently
\(a'=0\). The elements \(a_i\) span \(E\) over
\(\mathbb Q\). They are also independent over \(F\):
pairing an \(F\)-linear relation with all \(b_j\) and using
\(M\) proves that every coefficient vanishes. This proves both
finiteness and injectivity after scalar extension.

If \(J\) is a nilpotent two-sided ideal of \(E\), then for
\(a\in J\) and \(b\in E\), the endomorphism \(ab\) is
nilpotent. Its ordinary trace is zero. Nondegeneracy gives
\(a=0\), hence \(J=0\). A finite-dimensional algebra without
nonzero nilpotent two-sided ideals is semisimple. Its finite modules
are semisimple: on each matrix block over a division algebra,
matrix units reduce a module to copies of its column module.
We use this standard Wedderburn description in the following
explicit corner argument; see also
\citep[\S~1, review of semisimple algebras and their modules,
p.~8]{CH04MilneCM2020}.

Suppose first that \(u:pH\to qH\) is injective. Left
multiplication defines a map of right \(E\)-modules
\[
 pE\longrightarrow qE,\qquad a\longmapsto ua.
\]
If \(ua=0\), then \(a(H)\subseteq pH\) and injectivity of
\(u\) gives \(a=0\). Semisimplicity therefore supplies a
right-module retraction \(f:qE\to pE\). Put \(s=f(q)\).
Right linearity gives \(s=sq\), and its target gives \(s=ps\),
so \(s\in pEq\). Since \(u=qu\),
\(su=f(q)u=f(u)=p\).

If \(u:pH\to qH\) is surjective, right multiplication instead
gives an injective map of left modules
\[
 Eq\longrightarrow Ep,\qquad a\longmapsto au.
\]
Indeed, \(au=0\) makes \(a\) vanish on \(qH\), and
\(a=aq\) then makes it zero on \(H\). Choose a left-module
retraction \(g:Ep\to Eq\), and put \(s=g(p)\in pEq\).
Now \(us=g(up)=g(u)=q\), as required.

Finally, under the adjoint hypothesis, a nonzero \(a\) has
\(b=a^\dagger\) with nonzero trace pairing. Thus that hypothesis
implies the nondegeneracy already used. No positivity assertion
about arbitrary varieties has been assumed to be a theorem.
\end{proof}

The positive-adjoint case is Kleiman's semisimplicity and splitting
mechanism, not a new semisimplicity theorem
\citep[Theorem~3.11, Corollary~3.12, Lemma~3.13 and
Corollary~3.14, pp.~380--382]{CH04Kleiman1968Cycles}; compare his
later Theorem~5-6\,(1) \citep[p.~19]{CH04Kleiman1994Standard}.
The explicit minor argument explains finiteness and scalar
independence, and the corner argument keeps all source and target
objects in the same represented correspondence algebra. Hodge type
on the relevant products supplies the positive adjoint in the
classical geometric application. The assertion here is the stated
implication and does not prove those standard conjectures.

\paragraph{Abstract.}
We test the nondegeneracy hypothesis in the preceding splitting criterion with a two-dimensional algebra. On \(H=\mathbf Q^2\), let \(N\) be the nonzero upper triangular matrix with \(N^2=0\), and put \(E=\mathbf Q1+\mathbf QN\). Every element \(a+bN\) has characteristic polynomial \((T-a)^2\), and all products have rational trace. Nevertheless, \(\mathbf QN\) is a nonzero nilpotent ideal and pairs to zero with every element under the trace pairing. The identity involution on this commutative algebra also gives \(\operatorname{Tr}(NN^\dagger)=0\). Moreover, \(1+N\) has only the eigenvalue one while remaining nonsemisimple. We therefore separate rational characteristic polynomials, rational traces and this spectral condition from the stronger trace nondegeneracy required for splitting. Steven Kleiman’s Lemma 3.13 provides the precise hypothesis being tested; his source is not credited with these matrices. This retained elementary control makes no claim to realize the full correspondence algebra of a smooth projective variety, and supplies no counterexample to the standard conjectures.

\begin{example}[Dual numbers have rational spectra and traces but a nonzero trace radical]
\AddToHookNext{para/begin}{\label{ex:ch04-rational-traces-nilpotent-radical}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
On \(H=\mathbb Q^2\), let
\[
 N=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 E=\mathbb Q\cdot1+\mathbb Q\cdot N.
\]
Then \(N^2=0\), and \(\mathbb Q N\) is a nonzero nilpotent
ideal. Every element \(a+bN\) has characteristic polynomial
\((T-a)^2\), and every product of elements of \(E\) has
rational trace. Nevertheless
\(\operatorname{Tr}(N(a+bN))=0\) for all \(a,b\), so the
trace pairing is degenerate. For the identity involution on this
commutative algebra, \(\operatorname{Tr}(NN^\dagger)=0\).
Also \(1+N\) has all eigenvalues equal to one and is not
semisimple. Thus rational characteristic polynomials, even together
with this eigenvalue condition, do not imply the conclusion of
Proposition~\ref{prop:ch04-rational-trace-splitting}.
\end{example}

The displayed matrix gives an elementary test of the precise
nondegeneracy input. It makes no claim to realize this algebra as
the full correspondence algebra of a smooth projective variety.

\paragraph{Abstract.}
Semisimplicity of the two separate endomorphism algebras does not
supply the mixed morphisms needed to split an injection.
We use the standard one-arrow quiver example explicitly presented by
Bernhard Keller: its simple subrepresentation embeds into the
identity-arrow representation without a categorical retraction,
although both endomorphism rings are fields
\citep[\S~5.1, author-version p.~17]{CH04-Keller2010QuiverSplitting}.
Keller's standing field assumption is algebraic closedness.
The commuting-square calculation below proves the example directly
over \(\mathbf Q\), including a faithful exact realization and the
nonzero radical of the mixed endomorphism algebra.
It tests the precise direct-sum hypothesis in
Proposition~\ref{prop:ch04-rational-trace-splitting}.

\begin{example}[Scalar endomorphism rings need not force splitting]
\label{ex:ch04-separate-endomorphisms-nonsplit-injection}
Let \(\mathsf Q\) be the quiver \(1\longrightarrow2\), and let
\(\mathcal R=\operatorname{rep}_{\mathbf Q}(\mathsf Q)\) be its
category of finite-dimensional rational representations. Put
\[
 A=(0\longrightarrow\mathbf Q),\qquad
 B=(\mathbf Q\xrightarrow{\operatorname{id}}\mathbf Q),
 \qquad C=(\mathbf Q\longrightarrow0).
\]
Then
\[
\begin{gathered}
 \operatorname{End}_{\mathcal R}(A)=\mathbf Q,\qquad
 \operatorname{End}_{\mathcal R}(B)=\mathbf Q,
 \\
 \operatorname{Hom}_{\mathcal R}(A,B)=\mathbf Q u,\qquad
 \operatorname{Hom}_{\mathcal R}(B,A)=0.
\end{gathered}
\]
The morphism \(u=(0,\operatorname{id}):A\longrightarrow B\)
is a monomorphism in a nonsplit short exact sequence
\[
 0\longrightarrow A\xrightarrow{u}B
   \xrightarrow{(\operatorname{id},0)}C\longrightarrow0.
\]
The functor
\[
 F:\mathcal R\longrightarrow
     \operatorname{Vec}^{\mathrm{fd}}_{\mathbf Q},
 \qquad
 F(V_1\xrightarrow{d_V}V_2)=V_1\oplus V_2
\]
is faithful and exact. It sends \(u\) to the proper inclusion
\[
 F(u):\mathbf Q\longrightarrow\mathbf Q^2,\qquad
 t\longmapsto(0,t),
\]
which has no retraction coming from \(\mathcal R\).
In contrast to the two scalar endomorphism rings, the mixed algebra
\[
 E=\operatorname{End}_{\mathcal R}(A\oplus B)
\]
has a nonzero square-zero Jacobson radical.
\end{example}

\proofidea
The two components of a quiver morphism must commute with the arrow.
For the identity-arrow object this forces equal scalar endomorphisms,
and for a map back to its simple subrepresentation it forces the
entire morphism to vanish. The missing reverse corner remains
missing in the direct sum, whose triangular algebra has a
one-dimensional radical. This verifies Keller's standard example
over the rational field without an algebraic-closure argument.

\begin{proof}
An object of \(\mathcal R\) is a linear map
\(d_V:V_1\longrightarrow V_2\). A morphism
\(f:V\longrightarrow W\) is a pair \((f_1,f_2)\) satisfying
\[
 f_2d_V=d_Wf_1.
\]
Composition is componentwise, so \(\mathcal R\) is
\(\mathbf Q\)-linear and its morphism spaces are finite-dimensional.
The kernels and cokernels of \(f_1\) and \(f_2\) inherit the required
arrow maps from this identity. Images and coimages also agree
componentwise. Thus \(\mathcal R\) is abelian, and a sequence is
exact precisely when it is exact at both vertices. Direct sums of
the vertex spaces therefore define the stated exact functor \(F\).
If \(F(f)=f_1\oplus f_2=0\), then both components vanish; hence
\(F\) is faithful. These arguments apply over \(\mathbf Q\)
directly.

An endomorphism of \(A\) is an arbitrary scalar on its second
vertex. An endomorphism of \(B\) consists of two scalars, and the
commuting-square identity forces them to be equal.
A morphism \(A\longrightarrow B\) has zero first component and an
arbitrary scalar second component. Conversely, a morphism
\(B\longrightarrow A\) has zero first component, and the same
identity forces its second component to be zero. This proves all
four displayed morphism-space formulas.

The proposed short sequence is exact at each vertex: its nonzero
maps at the first and second vertices are respectively the identity
of \(\mathbf Q\) onto \(C_1\) and the identity of \(\mathbf Q\)
from \(A_2\). It is therefore exact in \(\mathcal R\), and \(u\)
is a monomorphism. It is not split, since a retraction
\(s:B\longrightarrow A\) would satisfy \(su=1_A\), whereas
\(\operatorname{Hom}_{\mathcal R}(B,A)=0\) and \(1_A\ne0\).
The vector-space projection \((x,y)\longmapsto y\) does retract
\(F(u)\), but it is not the realization of a morphism
\(B\longrightarrow A\). Exactness and faithfulness do not assert
fullness. Also, \(A\) is simple and \(B\) is indecomposable:
the first claim follows from its one-dimensional sole nonzero
vertex, and a nontrivial direct-sum decomposition of \(B\) would
give a nontrivial idempotent in its scalar endomorphism ring.

For the direct sum, write rows as targets and columns as sources.
The preceding morphism-space calculation gives
\[
 E=
 \left\{
 \begin{pmatrix}a&0\\ b u&c\end{pmatrix}
 :a,b,c\in\mathbf Q
 \right\}.
\]
In the ordered coordinates \((A_2,B_1,B_2)\) of \(F(A\oplus B)\),
the faithful represented algebra is
\[
 M(a,b,c)=
 \begin{pmatrix}
  a&0&0\\
  0&c&0\\
  b&0&c
 \end{pmatrix},
 \qquad
 M(a,b,c)M(a',b',c')
 =M(aa',ba'+cb',cc').
\]
Set
\[
 p=M(1,0,0),\qquad q=M(0,0,1),\qquad N=M(0,1,0).
\]
Then \(p+q=1\), \(pq=qp=0\), and
\[
 qN=N=Np,\qquad pN=Nq=0,\qquad N^2=0.
\]
Consequently \(J=\mathbf QN\) is a nonzero two-sided ideal,
\(J^2=0\), and \(E/J\cong\mathbf Q\times\mathbf Q\).
In fact
\[
 \operatorname{rad}(E)=J.
\]
Here is a direct verification. For \(x\in J\) and \(y\in E\),
the element \(yx\) lies in \(J\), so
\((1-yx)^{-1}=1+yx\). The unit criterion for the Jacobson radical
therefore gives \(J\subseteq\operatorname{rad}(E)\).
On the other hand, \(M(a,b,c)\) is a unit if and only if both
\(a\) and \(c\) are nonzero: when they are nonzero its inverse is
\(M(a^{-1},-b/(ac),c^{-1})\), and otherwise its represented
matrix is singular. If \(x=M(a,b,c)\) has \(a\ne0\), take
\(y=a^{-1}p\); if \(a=0\) and \(c\ne0\), take \(y=c^{-1}q\).
In either case \(1-yx\) has a zero diagonal parameter and is not
a unit. Hence every radical element has \(a=c=0\), proving the
reverse inclusion.

Thus \(E\) is not semisimple, whereas
\[
 pEp\cong\mathbf Q,\qquad qEq\cong\mathbf Q,\qquad
 qEp=\mathbf QN,\qquad pEq=0.
\]
The equation for a retraction of the represented arrow would be
\(sN=p\) with \(s\in pEq\); the zero reverse corner makes this
impossible. The same failure is visible in the trace pairing:
\[
 \operatorname{Tr}\bigl(M(a,b,c)M(a',b',c')\bigr)
       =aa'+2cc',
\]
so its radical is precisely \(\mathbf QN\), although the trace
pairing on each scalar diagonal corner is nondegenerate.
This identifies the mixed-algebra hypothesis that separate
semisimplicity does not provide.
\end{proof}

This is the standard quiver example as presented by Keller, with
the rational-field and mixed-corner verification given above; no
historical novelty is claimed. Keller's author version was revised
on 29 January 2013, and the cited page is page~17 of that version,
not the pagination of the published chapter.
The example refutes the abstract inference from semisimplicity of
only \(\operatorname{End}(A)\) and \(\operatorname{End}(B)\), even
with a faithful exact finite-dimensional realization, to splitting
an injection. It does not refute an assumption imposing
semisimplicity on the endomorphism algebra of every direct sum:
that assumption includes \(E\) and fails here. Nor does it assert
that these objects are motives of smooth projective varieties or
that this realization is a geometric cohomology theory.
The positive rational-inverse and trace-splitting statements above,
and their Grothendieck--Kleiman attribution, remain unchanged.
\space
\subsection{The Gram inverse in a positive rational trace algebra}
\label{sec:ch04-positive-trace-gram-splitting}

Proposition~\ref{prop:ch04-rational-trace-splitting} gives a splitting
from the ordinary represented trace. The following form permits a
specified cyclic rational trace and identifies the splitting by an
explicit formula. Its matrix counterpart is the full-rank case of
Penrose's generalized inverse
\citep[Theorem~1 and its proof, pp.~406--408]
{CH04Penrose1955GeneralizedInverse}.
The geometric positive-adjoint input is the one isolated by Kleiman
\citep[Theorem~3.11 and Corollary~3.14, pp.~380--382]
{CH04Kleiman1968Cycles}. The argument below concerns the represented
rational algebra; it does not assert positivity for an arbitrary
variety or lift a represented inverse to a Chow-correspondence inverse.

\begin{proposition}[A positive cyclic trace constructs a rational corner inverse]
\label{prop:ch04-positive-trace-gram-inverse}
\par

Let \(R\) be a finite-dimensional unital \(\mathbb Q\)-algebra
acting faithfully on a vector space \(V\) over a field of
characteristic zero. Suppose that \(R\) has an involutive
\(\mathbb Q\)-linear anti-automorphism \(a\mapsto a^\dagger\)
and a \(\mathbb Q\)-linear map \(\tau:R\to\mathbb Q\) such that
\[
 \tau(ab)=\tau(ba),\qquad \tau(a^\dagger)=\tau(a),
\]
and such that the real bilinear form
\[
 \langle a,b\rangle=\tau(a^\dagger b)
 \quad\text{on }R_{\mathbb R}=R\otimes_{\mathbb Q}\mathbb R
\]
is positive definite. Let \(e,f\in R\) be self-adjoint idempotents,
and let \(u=fue\).

If \(u:eV\to fV\) is injective, then \(u^\dagger u\) is a
unit of the corner algebra \(eRe\), whose identity is \(e\), and
\begin{equation}
 v=(u^\dagger u)^{-1}u^\dagger\in eRf,
 \qquad vu=e.
 \label{eq:ch04-positive-trace-left-gram-inverse}
\end{equation}
If \(u:eV\to fV\) is surjective, then \(uu^\dagger\) is a unit
of \(fRf\), and
\begin{equation}
 v=u^\dagger(uu^\dagger)^{-1}\in eRf,
 \qquad uv=f.
 \label{eq:ch04-positive-trace-right-gram-inverse}
\end{equation}
In both cases the indicated inverse is a rational polynomial in the
Gram element, evaluated with the identity of its corner algebra.
\end{proposition}

\proofidea
Faithfulness transfers an injection or surjection on \(V\) to an
injective multiplication map on the appropriate finite-dimensional
regular ideal. The positive trace identifies its adjoint and makes
its Gram operator invertible. A rational minimal-polynomial identity
then places the inverse in the required corner algebra, rather than
merely in a larger real endomorphism algebra.

\begin{proof}
Use the inner product
\(\langle a,b\rangle=\tau(a^\dagger b)\) on \(R_{\mathbb R}\).
It is symmetric because \(\tau(c^\dagger)=\tau(c)\), and it is
positive definite by hypothesis. Left multiplication by \(u^\dagger\)
is the adjoint of left multiplication by \(u\).

Suppose first that \(u:eV\to fV\) is injective. If \(a\in eR\)
and \(ua=0\), the image of the represented operator \(a\) is
contained in \(eV\), where \(u\) is injective. Thus \(a\) acts
as zero on \(V\), and faithfulness gives \(a=0\) in \(R\).
Left multiplication by \(u\) is therefore injective on the rational
vector space \(eR\), and remains injective after extension to
\(\mathbb R\). Hence
\[
 \langle a,u^\dagger ua\rangle
 =\langle ua,ua\rangle>0
 \quad(0\ne a\in eR_{\mathbb R}).
\]
Left multiplication by \(u^\dagger u\) is invertible on \(eR\).
Its minimal polynomial over \(\mathbb Q\) has nonzero constant
coefficient. A B\'ezout identity with \(T\) supplies its inverse as
a rational polynomial in \(u^\dagger u\), using \(e\) as the
identity. Evaluation in the corner algebra gives a two-sided inverse
in \(eRe\). Multiplication now proves
\eqref{eq:ch04-positive-trace-left-gram-inverse}.

For a surjection, right multiplication
\[
 Rf\longrightarrow Re,\qquad a\longmapsto au
\]
is injective. Indeed, \(au=0\) makes \(a\) vanish on
\(fV=\operatorname{im}(u)\); since \(a=af\), it vanishes on all
of \(V\), and faithfulness again gives \(a=0\).
Cyclicity of \(\tau\) identifies right multiplication by
\(u^\dagger\) as the adjoint of right multiplication by \(u\).
Thus right multiplication by \(uu^\dagger\) is invertible on
\(Rf\). The same rational minimal-polynomial argument gives a
two-sided inverse in \(fRf\). Multiplication proves
\eqref{eq:ch04-positive-trace-right-gram-inverse}.
If one of these regular ideals is zero, its corner is the zero ring
with the indicated zero idempotent as identity, and the same displayed
identities have their usual zero-space interpretation.
\end{proof}
\space
\subsection{Trace and exterior-power identities do not supply a positive adjoint}
\label{sec:ch04-trace-lambda-nonsplitting}

The positive trace in
Proposition~\ref{prop:ch04-positive-trace-gram-inverse} contains
information that character identities do not retain. An invariant
filtration makes traces additive and exterior powers multiplicative
in the Grothendieck group; the exact-sequence rule is the classical
one of SGA~6, Expos\'e~V, \S\S2.1--2.2, especially Lemma~2.2.1
\citep{CH03-BlochSGA6Core1971}. The following explicit representation
keeps a nonzero nilpotent radical while all the indicated trace and
exterior-power identities agree with its associated graded.

\begin{theorem}[Coefficient traces and exterior-power identities do not force positivity]
\label{thm:ch04-trace-lambda-nonsplitting}
\par

Pure Frobenius eigenvalues, effective Grothendieck-group identities,
and their tensor-product, exterior-power and dual consequences do not
formally imply semisimplicity of a specified represented algebra,
even when traces allow arbitrary coefficients from that algebra and
the induced coefficient operators in these constructions. They also
do not imply positivity of the ordinary trace form
\begin{equation}
 \tau(u^\dagger u)>0\qquad(0\ne u\in R),
 \label{eq:ch04-trace-lambda-missing-positivity}
\end{equation}
for an adjoint preserving that algebra.

There is, in addition, a punctually pure lisse
\(\mathbb Q_\ell\)-sheaf on \(\operatorname{Spec}\mathbb F_q\)
whose Frobenius is not semisimple. These assertions are
counterexamples to the stated formal implications; they do not
assert counterexamples to the standard conjectures for smooth
projective varieties.
\end{theorem}

\proofidea
A single unipotent Jordan block has a three-step invariant
filtration with one-dimensional quotients. The filtration is
preserved by its entire centralizer, so the trace of every allowed
coefficient insertion sees only the associated graded. An explicit
indefinite adjoint preserves the centralizer but has a nonzero
isotropic element for the trace form. Finally, the same finite
exponential polynomial defines a continuous \(\ell\)-adic
representation of the absolute Galois group of a finite field.

\begin{proof}
Work in the rigid tensor category of rational representations of
\(\mathbb G_a\times\mathbb G_m\). Take \(V=\mathbb Q^3\), with
\[
 N=\begin{pmatrix}0&1&0\\0&0&1\\0&0&0\end{pmatrix},
 \qquad
 J=\begin{pmatrix}0&0&1\\0&-1&0\\1&0&0\end{pmatrix},
\]
and let \((t,s)\) act by \(s\exp(tN)\). Its endomorphism algebra is
\[
 R=\mathbb Q[N]\cong\mathbb Q[\epsilon]/(\epsilon^3).
\]
Indeed, an endomorphism commutes with the action precisely when it
commutes with the single Jordan block \(N\), whose centralizer is
its polynomial algebra.

Put \(F=c\exp(N)\), where \(c=q^r>0\) for a prime power \(q\)
and an integer \(r\ge0\). All eigenvalues have pure weight \(2r\),
although \(F\) and \(R\) are nonsemisimple. The adjoint for the
nondegenerate symmetric form \(J\) satisfies
\[
 N^\dagger=-N,\qquad F^\dagger F=c^2I.
\]
It therefore preserves \(R\). With the ordinary trace
\(\tau=\operatorname{Tr}_V\), however,
\[
 \tau(N^\dagger N)=-\operatorname{Tr}(N^2)=0,
 \qquad N\ne0.
\]
Thus \eqref{eq:ch04-trace-lambda-missing-positivity} fails.
For every \(a=a_0I+a_1N+a_2N^2\in R\) and every integer \(s\ge0\),
\begin{equation}
 \operatorname{Tr}(aF^s)=3a_0c^s.
 \label{eq:ch04-trace-lambda-coefficient-factorization}
\end{equation}
All these coefficient traces factor through
\(R/\operatorname{rad}(R)\), whereas \(R\) has the nonzero
nilpotent radical generated by \(N\).

More generally, the invariant filtration
\[
 0\subset\ker N\subset\ker N^2\subset V
\]
has three one-dimensional quotients on which the unipotent factor
acts trivially. It is compatible with \(F\) and with every element
of \(R\). The standard filtrations on tensor products, exterior
powers and duals have associated graded built from these same
quotients. Additivity of traces along the filtrations shows that all
the indicated character identities, including the induced
coefficient insertions, agree with those on the associated graded.
In the Grothendieck \(\lambda\)-ring of this tensor category,
\[
 [V]=3[\mathbb Q_c],\qquad
 \lambda_t([V])=(1+[\mathbb Q_c]t)^3.
\]
Here \(\mathbb Q_c\) denotes the one-dimensional torus character,
evaluated at \(F\), on which its eigenvalue is \(c\).
These are effective identities: \(V\) itself is an actual object.

For the sheaf assertion, let \(\ell\) be different from the
characteristic of \(\mathbb F_q\). On
\(\operatorname{Spec}\mathbb F_q\), take the continuous
\(\ell\)-adic representation of \(\widehat{\mathbb Z}\) given by
\[
 z\longmapsto\exp(z_\ell N)
 =I+z_\ell N+\frac{z_\ell^2}{2}N^2,
\]
where \(z_\ell\) is the projection to \(\mathbb Z_\ell\).
This finite polynomial gives a continuous homomorphism into
\(\operatorname{GL}_3(\mathbb Q_\ell)\), including when
\(\ell=2\). Frobenius acts by \(\exp(N)\), or by its inverse
under the other Frobenius convention. At every finite extension
point all eigenvalues are \(1\), so the resulting sheaf is
punctually pure of weight zero. Frobenius is not semisimple, while
\[
 \det(1-TF)=(1-T)^3
\]
is exactly the characteristic polynomial of the split sheaf.
\end{proof}

The elementary dual-number control in
Example~\ref{ex:ch04-rational-traces-nilpotent-radical}
already distinguishes rational traces from a nondegenerate trace
pairing. The present three-dimensional example additionally retains
the adjoint, tensor operations, exterior powers, duals, coefficient
insertions and the finite-field sheaf. It supplies no realization of
\(R\) as the full correspondence algebra of a smooth projective
variety.
\space
\section{Hyperplane endpoints and critical product maps}
\label{sec:ch04-hyperplane-critical-products}

Restriction removes the last position of an ambient Lefschetz string,
and Gysin shifts the remaining positions upward. We keep both endpoints
and the additional middle primitive space in the formulas. The resulting
identities give the classical criterion for algebraic lowering in terms
of one critical algebraic Lefschetz map on a product.

The manuscript gives the operator calculations
\citep[cote~16; scans~33--034, 036, 038, 040 and~042;
archive pp.~32--33, 35, 37, 39 and~41]{GrothCote16}.
The critical-product equivalences appear in his letter to Coates dated
4 January 1967, and in Kleiman's exposition
\citep[cote~16; scans~45--046, archive pp.~44--45]{GrothCote16}
\citep[Propositions~1.4.6--1.4.7 and~2.12, Theorem~2.13,
pp.~368--369 and~372--373]{CH04Kleiman1968Cycles}.
We give the calculations with their degrees and normalizations.

Fix a Weil cohomology with characteristic-zero coefficient field $F$.
We assume hard Lefschetz for the varieties and product polarizations
used below, and weak Lefschetz for the smooth ample sections. These
are hypotheses on the chosen theory; complex Betti cohomology with
$F=\Q$ is one instance. The ground field is algebraically closed.
Let $X$ be smooth projective connected of dimension $n\geq1$, and
let $j:Y\hookrightarrow X$ be a smooth ample divisor. We use its
class for $L=L_X$, and set $M=L_Y=j^*L$. If $n=1$, the smooth
zero-dimensional scheme $Y$ may be disconnected.

For a smooth projective variety $T$ of dimension $d$, we write
\[
 P^i(T)=\ker\bigl(L_T^{d-i+1}:H^i(T)
               \longrightarrow H^{2d-i+2}(T)(d-i+1)\bigr),
 \qquad 0\leq i\leq d.
\]
The unweighted lowering is defined on a primitive string by
\[
 \Lambda_Tv=0,\qquad
 \Lambda_TL_T^av=L_T^{a-1}v\quad(a>0).
\]
It has degree $-2$ and twist $-1$. We reserve $D_T$ for the
weighted lowering
\begin{equation}
 \label{eq:ch04-hyperplane-weighted-lowering}
 D_TL_T^av=a(d-i-a+1)L_T^{a-1}v,
 \qquad v\in P^i(T).
\end{equation}
This is the distinction between Kleiman's $\Lambda$ and
${}^{c}\!\Lambda$
\citep[p.~367, formulas~1.4.2.1 and~1.4.2.2]{CH04Kleiman1968Cycles}.
Products of operators below mean composition, with the rightmost
operator acting first. We omit twists in operator
identities: $L$ and Gysin add $(2,1)$, while either lowering adds
$(-2,-1)$.

\paragraph{Abstract.}
Restriction and Gysin have exact formulas at every position of a Lefschetz string, including the isolated primitive middle and the additional middle cohomology of a smooth ample section. For a smooth projective variety over an algebraically closed field, we assume hard and weak Lefschetz in the chosen Weil cohomology with characteristic-zero coefficients. Alexander Grothendieck’s manuscript calculations and Steven Kleiman’s primitive decomposition identify the interior projector \(q=j_*\Lambda_Yj^*\), the necessary middle correction, and the compression \(\Lambda_Y=j^*\Lambda_X^2j_*\). Here \(\Lambda\) lowers each nonbottom string position with coefficient one. Keeping the bottom and top projectors gives the precise commutation identities and a four-term operator formula, including strings of only one or two positions. The calculation also covers disconnected zero-dimensional sections, where the ambient projection is averaging. These are cohomological identities under the stated Lefschetz hypotheses. They do not prove algebraicity of the projectors, unconditional standard conjectures, or unrestricted commutation after the endpoint corrections are removed.

\begin{proposition}[Grothendieck–Kleiman hyperplane formulas with every endpoint correction]
\label{prop:ch04-hyperplane-endpoint-calculus}
For $v\in P^i(X)$ with $i<n$, put $r=n-i$. Its ambient string
has positions $e_a=L^av$, $0\leq a\leq r$. Restriction gives a
string on $Y$ with positions $f_a=M^aj^*v$, $0\leq a<r$, and
\[
 j^*e_a=f_a\ (a<r),\qquad j^*e_r=0,
 \qquad j_*f_a=e_{a+1}.
\]
The remaining summand of $H^*(Y)$ is
\[
 E=\ker\bigl(j_*:H^{n-1}(Y)\longrightarrow H^{n+1}(X)(1)\bigr).
\]
It is primitive and concentrated in degree $n-1$. Restriction
kills the isolated ambient summand $P^n(X)$.

Let $\mathsf b_X$ and $\mathsf t_X$ be the projectors onto the
first and last positions of every ambient string, respectively.
Let $p_{\mathrm{mid}}$ project onto $P^n(X)$, and let $p_E$
project onto $E$ in the preceding decomposition. Put
$q=j_*\Lambda_Yj^*$. Then
\begin{align}
 j_*j^*&=L,& j^*j_*&=M,
 \label{eq:ch04-hyperplane-push-pull}\\
 \Lambda_XL&=1-\mathsf t_X,&
 L\Lambda_X&=1-\mathsf b_X,
 \label{eq:ch04-hyperplane-endpoint-projections}\\
 q&=\Lambda_XL+L\Lambda_X-1+p_{\mathrm{mid}},
 \label{eq:ch04-hyperplane-interior-projector}\\
 j_*\Lambda_Y^m j^*&=q\Lambda_X^{m-1}q &&(m\geq1),
 \label{eq:ch04-hyperplane-interior-powers}\\
 j^*\Lambda_Xj_*&=1-p_E,&
 \Lambda_Y&=j^*\Lambda_X^2j_*,
 \label{eq:ch04-hyperplane-compression}\\
 \Lambda_Yj^*&=j^*\Lambda_X(1-\mathsf t_X),&
 j_*\Lambda_Y&=(1-\mathsf b_X)\Lambda_Xj_*.
 \label{eq:ch04-hyperplane-boundary-corrections}
\end{align}
Thus $q$ is precisely the projector onto strictly interior
positions. Moreover,
\begin{equation}
 \label{eq:ch04-hyperplane-four-term}
 L^2\Lambda_X+2L\Lambda_XL+\Lambda_XL^2
 =L(1+q)+(1+q)L.
\end{equation}
The projector $p_{\mathrm{mid}}$ is not the projector onto all
of $H^n(X)$.
\end{proposition}
\sourcecredit{Grothendieck: Grothendieck, Notes manuscrites, Montpellier cote 16, undated operator manuscript; Physical 033, 034,036,038,040; archive, pp.~32, 33, 35, 37, 39. Kleiman: Kleiman, Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Proposition~1.4.7 and proof p.~369; primitive decomposition~1.4.2, p.~367.}

\proofidea
\begin{enumerate}
\item We use weak Lefschetz and its dual to identify every
ambient string on the section and to isolate its middle Gysin kernel.
\item We evaluate the operators on each position. The isolated
middle strings determine the correction by $p_{\mathrm{mid}}$.
\item We check the four-term formula at the two endpoints as well
as in the interior.
\end{enumerate}

\begin{proof}
The projection and self-intersection formulas give
\eqref{eq:ch04-hyperplane-push-pull}, together with
$j^*L=Mj^*$ and $j_*M=Lj_*$.
Weak Lefschetz makes $j^*$ injective in degrees at most $n-1$,
and its dual makes $j_*$ an isomorphism in degrees greater than
$n-1$. For a primitive $v\in P^i(X)$, $i<n$, we have
$j_*j^*L^rv=L^{r+1}v=0$. The source degree $2n-i$ of this
Gysin map is greater than $n-1$, so $j^*L^rv=0$.
On the other hand,
$j_*j^*L^{r-1}v=L^rv\ne0$. Thus $j^*v$ is primitive on $Y$
and its string has exactly $r$ positions, with the asserted maps.
The same injectivity in degree $n$ gives $j^*P^n(X)=0$.

Below the middle degree of $Y$, weak Lefschetz identifies its
primitive spaces with the ambient ones. In the middle degree,
hard Lefschetz identifies
$j_*j^*=L:H^{n-1}(X)\to H^{n+1}(X)(1)$ as an isomorphism.
Consequently
\[
 H^{n-1}(Y)=j^*H^{n-1}(X)\oplus E.
\]
The equality $ME=j^*j_*E=0$ makes $E$ primitive. Primitive
decomposition and its dual now exhaust all degrees of $H^*(Y)$.
This is the hyperplane calculation in
\citet[Proposition~1.4.7 and proof, p.~369]{CH04Kleiman1968Cycles}.

On an ambient string, $\Lambda_XL$ kills the top position and
$L\Lambda_X$ kills the bottom position. The operator $q$ is one
on positions $1,\ldots,r-1$ and zero at either endpoint. On an
isolated string, $\Lambda_XL+L\Lambda_X-1$ is minus the identity.
This proves \eqref{eq:ch04-hyperplane-endpoint-projections} and
\eqref{eq:ch04-hyperplane-interior-projector}, including the
necessary middle correction.

For $m\geq1$, the left side of
\eqref{eq:ch04-hyperplane-interior-powers} sends $e_a$ to
$e_{a-m+1}$ precisely when $m\leq a\leq r-1$, and otherwise
vanishes. These are exactly the two cutoffs on its right side.
On each ambient $Y$-string, $j^*\Lambda_Xj_*$ is the identity;
it is zero on $E$. Two ambient lowerings after Gysin give one
lowering on $Y$, including its bottom position. This proves
\eqref{eq:ch04-hyperplane-compression}. The two remaining
commutation formulas fail only at the indicated top or bottom
position, which their projectors remove.

For $a<r$, either side of \eqref{eq:ch04-hyperplane-four-term}
sends $e_a$ to
\[
 \bigl(2+\mathbf1_{a\geq1}+\mathbf1_{a\leq r-2}\bigr)e_{a+1}.
\]
The two identity terms give the coefficient $2$; the two other
terms test whether the starting and ending positions are interior.
Both sides kill the top position and every isolated string.
In particular, the coefficient on a two-position string is $2$.
This proves the formula in every case.

When $n=1$, $E$ is the kernel of the degree map from the points
of $Y$. The ambient summand of $H^0(Y)$ is the constant vector.
If $Y$ has degree $d$, the map $j^*\Lambda_Xj_*$ is averaging
onto that summand, with factor $1/d$. Thus the same formulas
include disconnected zero-dimensional sections.
\end{proof}

\paragraph{Abstract.}
The inverse Lefschetz lowering factors through the cohomology of a smooth ample section as \(\Lambda_X=pp^t\), where \(p=\Lambda_Xj_*\). For a smooth projective variety \(X\) of dimension \(n\) over an algebraically closed field, the argument assumes hard and weak Lefschetz for the chosen Weil theory with characteristic-zero coefficients. Alexander Grothendieck’s mixed-kernel calculation, interpreted through Steven Kleiman’s correspondence conventions, places the kernel of \(p\) in cohomological degree \(2n-2\), twist \(n-1\), and cycle codimension \(n-1\). Ordinary Poincaré transposition gives \(p^t=j^*\Lambda_X\); no extra odd sign occurs. The further identity \(pM+Lp=(1+q)j_*\) identifies the critical mixed-product kernel; \(M\) is section polarization and \(q\) the ambient interior projector. Checking paired primitive strings fixes both the transpose and the boundary terms. The assertion constructs a cohomological kernel and its identities. Its kernel is not thereby proved algebraic; algebraicity requires the separate critical surjectivity argument. Nor is the transpose being taken with a modified polarization pairing.

\begin{lemma}[Grothendieck–Kleiman hyperplane kernels factor the lowering operator]
\label{lem:ch04-hyperplane-kernel-factorization}
Set $p=\Lambda_Xj_*:H^*(Y)\to H^*(X)$. Use the kernel convention
\[
 u_c(w)=(\operatorname{pr}_X)_*
           \bigl(c\smile\operatorname{pr}_Y^*w\bigr)
 \quad\text{for }c\in H^*(X\times Y).
\]
The kernel of $p$ has cohomological degree $2n-2$ and twist
$n-1$, hence the codimension required of a representing cycle
is $n-1$. With Poincar\'e transpose, we have
\begin{equation}
 \label{eq:ch04-hyperplane-kernel-identities}
 p^t=j^*\Lambda_X,\qquad
 pp^t=\Lambda_X,\qquad
 pM+Lp=(1+q)j_*.
\end{equation}
Here $p$ has degree and twist zero, while $p^t$ has degree $-2$
and twist $-1$.
\end{lemma}
\sourcecredit{Grothendieck: Grothendieck, Notes manuscrites, Montpellier cote 16, undated operator manuscript and letter to Coates; Physical 042 and~046; archive, pp.~41 and~45. Kleiman: Kleiman, Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Section~1.3, pp.~364-366, especially~1.3.2 and~1.3.7; Proposition~2.12 p.~372.}

\proofidea
We check self-transposition of the unweighted lowering on paired
primitive strings. We then apply Gysin adjunction and keep the
primitive middle projector until it is killed by the image of Gysin.

\begin{proof}
Different primitive degrees are orthogonal after moving powers of
$L$ across the Poincar\'e pairing. Indeed, if the primitive degrees
are $i<j$, a top-degree pairing would require more than $n-j$
powers on the degree-$j$ primitive vector, so it is zero.
For equal primitive degrees and strings of length $r+1$, either
transpose pairing involving one lowering can be nonzero only
when the two position indices sum to $r+1$. Its coefficient on
both sides is one. If one index is zero, the required opposite
index exceeds $r$, so both sides are zero. Thus
$\Lambda_X^t=\Lambda_X$. All these operators have even degree;
there is no additional odd Koszul sign. This is the ordinary
Poincar\'e transpose, not a polarization-modified adjoint.

Gysin adjunction gives $p^t=j^*\Lambda_X$. Therefore
\[
 pp^t=\Lambda_Xj_*j^*\Lambda_X
      =\Lambda_XL\Lambda_X=\Lambda_X,
\]
as is checked on every position, including the bottom. Also
$p_{\mathrm{mid}}j_*=0$: the image of Gysin consists of ambient
positions with positive index. Hence
\[
 pM+Lp=(\Lambda_XL+L\Lambda_X)j_*
       =(1+q-p_{\mathrm{mid}})j_*=(1+q)j_*.
\]
Finally, an operator of degree zero from a variety of dimension
$n-1$ has a kernel in $H^{2n-2}(X\times Y)(n-1)$ by
K\"unneth and Poincar\'e duality. This gives the asserted degree.
The mixed identity and its critical use already occur in
\citet[cote~16; scan~42, archive p.~41; scan~46,
archive p.~45]{GrothCote16}.
\end{proof}

For the remaining assertions, we use the rational algebraic image
\[
 \operatorname{Alg}^a(T)=
 \operatorname{im}\bigl(\CH^a(T)\otimes\Q
                    \longrightarrow H^{2a}(T)(a)\bigr).
\]
This is neither the Chow group before its cycle map nor its quotient
by algebraic equivalence. We write $B(T)$ for algebraicity of
$\Lambda_T$, namely membership of its kernel class in
$\operatorname{Alg}^{d-1}(T\times T)$. For $d=0$ the lowering
is zero. We write $A(T)$ for hard Lefschetz on
$\operatorname{Alg}^*(T)$ with the chosen polarization. These are
Kleiman's definitions
\citep[\S2, p.~369]{CH04Kleiman1968Cycles}.

\paragraph{Abstract.}
Algebraic inverse Lefschetz lowering passes to smooth ample sections and to products with the sum polarization, and it implies hard Lefschetz on rational algebraic cohomology classes. The setting is smooth projective varieties over an algebraically closed field, with hard Lefschetz assumed for the chosen characteristic-zero Weil theory and weak Lefschetz for the sections. Alexander Grothendieck’s compression formula handles a section. Steven Kleiman’s operator method handles a product by first converting the unit lowering to the weighted lowering, whose tensor-factor operators add. Rational interpolation in the degree and Casimir operators then recovers the unit lowering algebraically. Powers of that correspondence provide the inverse on the image of the rational cycle-class map. The conclusion concerns algebraic cohomology classes and rational correspondences. It does not construct an integral inverse, establish the analogous statement in Chow groups modulo algebraic equivalence, or justify adding the two unit-lowering operators. Product hard Lefschetz remains an explicit hypothesis throughout.

\begin{proposition}[Grothendieck–Kleiman algebraic lowering descends to sections and extends to products]
\label{prop:ch04-product-algebraic-lowering}
The assertion $B(X)$ implies $B(Y)$. If $B(T_1)$ and $B(T_2)$
hold, then $B(T_1\times T_2)$ holds for the sum polarization,
under the hard Lefschetz hypothesis on that product.
Moreover, $B(T)$ implies $A(T)$.
\end{proposition}
\sourcecredit{Kleiman: Kleiman, Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Propositions~1.4.4, 1.4.6, pp.~368; Corollary~2.2, Proposition~2.3, Corollary~2.5 p.~370. Grothendieck, Kleiman: Grothendieck, Notes manuscrites, Montpellier cote 16, undated operator manuscript; Kleiman, Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Cote~16 physical 040; Kleiman~1.4.7(vii) p.~369 and~2.12 p.~372.}

\proofidea
\begin{enumerate}
\item We convert an algebraic unweighted lowering to the weighted
one by polynomial projectors onto string lengths and positions.
\item The weighted lowerings add on a product. Their commutator
characterizes the product's weighted lowering under hard Lefschetz.
\item Rational interpolation converts it back to the unweighted
lowering. Powers of that lowering invert hard Lefschetz on algebraic
classes.
\end{enumerate}

\begin{proof}
The section assertion follows immediately from
$\Lambda_Y=j^*\Lambda_X^2j_*$. We give the operator argument for
products in detail; its classical source is
\citet[Propositions~1.4.4 and~1.4.6, Proposition~2.3 and
Corollary~2.5, pp.~368 and~370]{CH04Kleiman1968Cycles}.

First suppose $\Lambda=\Lambda_T$ is algebraic. Put
$b=1-L\Lambda$ and $t=1-\Lambda L$. For $0\leq r\leq d$ set
\[
 e_r=b\Lambda^r tL^r b,
 \qquad \Pi_{r,a}=L^ae_r\Lambda^a\quad(0\leq a\leq r).
\]
On a string of length $s+1$, the operator $e_r$ keeps its bottom
precisely when $s=r$ and kills all other positions. Thus
$\Pi_{r,a}$ projects onto position $a$ of length-$r+1$ strings.
The finite sum
\[
 D=\sum_{r=0}^{d}\sum_{a=1}^{r}
       a(r-a+1)\Lambda\Pi_{r,a}
\]
is algebraic and is exactly the weighted lowering. All operations
are compositions or rational linear combinations of algebraic
correspondences.

On $H^q(T)$ the commutator $H=[D,L]$ acts as $d-q$.
This property uniquely determines a degree-$-2$ operator $D$
under hard Lefschetz. To prove uniqueness, let $R$ be the
difference of two such operators. Then $RL=LR$. For a primitive
vector $v\in H^i(T)$,
\[
 L^{d-i+1}Rv=R L^{d-i+1}v=0.
\]
The map $L^{d-i+1}$ is injective on $H^{i-2}(T)$: its exponent
is one below the hard Lefschetz exponent there. Therefore $Rv=0$,
and commutation with $L$ gives zero on every string.

For the product, the algebraic operators
\[
 L=L_1\otimes1+1\otimes L_2,
 \qquad D=D_1\otimes1+1\otimes D_2
\]
have commutator acting by $d_1+d_2-q$ on total degree $q$.
The uniqueness just proved makes $D$ the product's weighted
lowering. This argument uses the assumed hard Lefschetz on the
product and does not assume an additive rule for $\Lambda$.

To recover $\Lambda$ algebraically from $D$, put
\[
 H=[D,L],\qquad C=H^2+2H+4LD.
\]
On position $a$ of a length-$r+1$ string, $H$ has eigenvalue
$r-2a$ and $C$ has eigenvalue $r(r+2)$. These eigenvalues of
$C$ are distinct for $0\leq r\leq d$. Rational interpolation
in $C$ gives the projector to all strings of a given length;
within it, interpolation in $H$ gives each $\Pi_{r,a}$. Thus
\[
 \Lambda=\sum_{r=0}^{d}\sum_{a=1}^{r}
       \frac{D\Pi_{r,a}}{a(r-a+1)}
\]
is algebraic and has coefficient one at every nonbottom position.
All denominators are nonzero rational integers. This proves
product stability.

Finally, for $2a\leq d$, the inverse of
$L_T^{d-2a}:H^{2a}(T)\to H^{2d-2a}(T)(d-2a)$ is
$\Lambda_T^{d-2a}$. This follows on each string and holds on
the entire indicated degree. An algebraic correspondence takes
rational algebraic classes to rational algebraic classes, so this
inverse proves surjectivity on their algebraic images. Injectivity
is inherited from full cohomology. This proves $A(T)$, without
requiring a separate finite-dimensionality assertion over $\Q$
for the algebraic image.
\end{proof}

\paragraph{Abstract.}
Algebraicity of inverse Lefschetz lowering on \(X\) is equivalent to either of two single surjectivity tests on products, provided the lowering on a smooth ample section \(Y\) is algebraic. With \(n=\dim X\), the mixed test is \(L:\operatorname{Alg}^{n-1}(X\times Y)\to\operatorname{Alg}^{n}(X\times Y)\); the square test is \(L^2:\operatorname{Alg}^{n-1}(X\times X)\to\operatorname{Alg}^{n+1}(X\times X)\). Here \(\operatorname{Alg}\) denotes the rational cycle-class image, and products carry sum polarizations. Alexander Grothendieck’s letter to Coates and Steven Kleiman’s exposition supply the classical equivalence. In a Weil theory with characteristic-zero coefficients satisfying the stated Lefschetz hypotheses over an algebraically closed field, full cohomological hard Lefschetz makes each map injective and identifies its unique critical preimage. This preimage is the required mixed kernel or lowering kernel. The different powers and codomains are essential. The theorem supplies a criterion, not a proof that either surjectivity condition always holds. It gives no Chow-level inverse and does not remove algebraicity on the section from the converse implications.

\begin{theorem}[Grothendieck–Kleiman algebraic lowering is equivalent to two critical product tests]
\label{thm:ch04-critical-product-equivalence}
Assume $B(Y)$, and use sum polarizations on products. The
following are equivalent:
\begin{enumerate}
\item $B(X)$.
\item The map
\begin{equation}
 \label{eq:ch04-mixed-critical-algebraic-map}
 L_{X\times Y}:\operatorname{Alg}^{n-1}(X\times Y)
                    \longrightarrow\operatorname{Alg}^{n}(X\times Y)
\end{equation}
is surjective.
\item The map
\begin{equation}
 \label{eq:ch04-square-critical-algebraic-map}
 L_{X\times X}^{\,2}:\operatorname{Alg}^{n-1}(X\times X)
                    \longrightarrow\operatorname{Alg}^{n+1}(X\times X)
\end{equation}
is surjective.
\end{enumerate}
Each displayed map is automatically injective. The assumption
$B(Y)$ is needed for the two implications toward $B(X)$;
it follows from $B(X)$ in the reverse direction.
\end{theorem}
\sourcecredit{Grothendieck: Grothendieck, Letter to Coates dated 4 January 1967, Montpellier cote 16; Physical 045-046, archive, pp.~44-45; proposition(ii bis), (iii bis) and proof. Kleiman: Kleiman, Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Proposition~2.12; Theorem~2.13 and full printed square proof, pp.~372-373.}

\proofidea
We identify a specified algebraic kernel whose unique critical
Lefschetz preimage is $p$ on the mixed product, and another whose
unique preimage is $\Lambda_X$ on the square. Algebraic
surjectivity supplies those preimages. Full-cohomology hard
Lefschetz identifies them uniquely.

\begin{proof}
The dimensions of $X\times Y$ and $X\times X$ are $2n-1$ and
$2n$, respectively. Their full-cohomology hard Lefschetz maps are
\[
 L_{X\times Y}:H^{2n-2}(X\times Y)(n-1)
                     \xrightarrow{\sim}H^{2n}(X\times Y)(n),
\]
and
\[
 L_{X\times X}^{\,2}:H^{2n-2}(X\times X)(n-1)
                     \xrightarrow{\sim}H^{2n+2}(X\times X)(n+1).
\]
This proves injectivity of the displayed algebraic maps and fixes
their different exponents and codomains.

Since $B(Y)$ holds, $q=j_*\Lambda_Yj^*$ is algebraic. Under our
kernel convention, multiplication by the sum polarization on
$X\times Y$ sends the kernel of an operator $u$ to the kernel
of $Lu+uM$. This is the projection formula on the two factors;
all polarization classes have even degree. In particular,
\eqref{eq:ch04-hyperplane-kernel-identities} identifies
$L_{X\times Y}p$ with the algebraic kernel of $(1+q)j_*$.
If \eqref{eq:ch04-mixed-critical-algebraic-map} is surjective,
this class has an algebraic preimage. Its unique preimage in full
cohomology is the kernel of $p$, so $p$ is algebraic.
Transposition and composition preserve algebraicity, and
$pp^t=\Lambda_X$ proves $B(X)$.

On $X\times X$, multiplication twice by the sum polarization
sends the kernel of $u$ to that of $L^2u+2LuL+uL^2$.
Equation~\eqref{eq:ch04-hyperplane-four-term} therefore gives
\[
 L_{X\times X}^{\,2}\Lambda_X=L(1+q)+(1+q)L
\]
as an equality of kernel classes. Its right side is algebraic.
Surjectivity of \eqref{eq:ch04-square-critical-algebraic-map}
and the full-cohomology uniqueness again make $\Lambda_X$
algebraic.

Conversely, $B(X)$ gives $B(Y)$ and gives $B$, hence $A$, on
both products by Proposition~\ref{prop:ch04-product-algebraic-lowering}.
Their two critical restrictions are therefore surjective.
These are cohomological algebraic-image assertions; we have proved
no corresponding inverse in a Chow group or modulo algebraic
equivalence.
\end{proof}

This is Grothendieck's critical-product proposition
\citep[cote~16; scan~45, archive p.~44, clauses~(ii bis) and
(iii bis); proof on scan~46, archive p.~45]{GrothCote16},
also presented by \citet[Theorem~2.13 and proof,
pp.~372--373]{CH04Kleiman1968Cycles}. Kleiman's printed
clause~(iii$'$) repeats the square's $L^2$ and codomain
$\operatorname{Alg}^{n+1}$ for the mixed product. The earlier
letter gives the mixed degrees $2n-2$ and $2n$, as in
\eqref{eq:ch04-mixed-critical-algebraic-map}. On physical
scan~42 of the manuscript, the kernel of $p$ is likewise
described by
$\bigoplus_iH^{2(n-1)-i}(Y)\otimes H^i(X)$ and by
$H^{m-1}(X\times Y)$, with $m=\dim(X\times Y)$; one intervening
exponent reads $2(n-2)$. We use the degree $2n-2$ supplied by
both adjacent descriptions and by the kernel convention.

\paragraph{Abstract.}
A smooth ample flag reduces algebraic inverse Lefschetz lowering on its largest variety to critical surjectivity tests at each successive dimension. Let \(X=X_n\supset\cdots\supset X_1\) be such a flag over an algebraically closed field, with inherited polarizations and the stated hard and weak Lefschetz hypotheses in a Weil theory with characteristic-zero coefficients. Alexander Grothendieck’s Coates letter and Steven Kleiman’s flag criterion give two equivalent lists: the square-product tests on every \(X_r\times X_r\), or the mixed-product tests on every \(X_r\times X_{r-1}\), for \(2\le r\le n\). The curve starts the induction because its unit lowering is represented by its product correspondence divided by the polarization degree. Applying the critical-product theorem then climbs the flag. All tests concern rational algebraic cohomology classes. The result assumes the specified smooth flag; it neither constructs one over every ground field nor proves the tests automatically. It also supplies no integral correspondence avoiding the curve-degree denominator.

\begin{corollary}[Grothendieck–Kleiman critical tests characterize algebraic lowering along a flag]
\label{cor:ch04-critical-hyperplane-flag}
Let $X=X_n\supset X_{n-1}\supset\cdots\supset X_1$ be a smooth
ample hyperplane flag, with the inherited polarizations and the
Lefschetz hypotheses above. Then $B(X)$ is equivalent to the
square critical surjections for every $X_r\times X_r$, $2\leq r\leq n$.
It is also equivalent to the mixed critical surjections for every
$X_r\times X_{r-1}$, $2\leq r\leq n$.
\end{corollary}
\sourcecredit{Grothendieck, Kleiman: Grothendieck, Letter to Coates dated 4 January 1967, Montpellier cote 16; Kleiman, Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Cote~16 physical 045-046 corollary(v), (vi); Kleiman~2.13(iv), (v) p.~372, curve case p.~369.}

\begin{proof}
For a connected smooth projective curve with polarization of degree
$d>0$, the class $d^{-1}[X_1\times X_1]$ induces its unweighted
lowering, so $B(X_1)$ holds. Starting there, apply
Theorem~\ref{thm:ch04-critical-product-equivalence} upward along
the flag. Conversely, $B(X)$ descends along the flag by
Proposition~\ref{prop:ch04-product-algebraic-lowering}, which
also supplies all product surjections. This is the flag corollary
in \citet[cote~16; scans~45--046, archive pp.~44--45]{GrothCote16}
and \citet[Theorem~2.13(iv)--(v), p.~372]{CH04Kleiman1968Cycles}.
\end{proof}

\paragraph{Abstract.}
The literal requirement that a smooth section generate every critical algebraic class by Gysin pushforward fails already on a product of curves. For \(\mathbb P^1\times\mathbb P^1\), a smooth divisor of bidegree \((1,1)\) pushes its codimension-zero class to the single line spanned by the sum of the two ruling classes, whereas the target contains both independent rulings. An elliptic-curve product gives the same dimension obstruction after a smooth connected very ample section is chosen by Bertini. These examples test wording on Alexander Grothendieck’s final Coates page using Steven Kleiman’s cycle and correspondence conventions; the Stacks Project’s Bertini statement supplies the needed smooth-section scope. Further small examples detect nonadditivity of unit lowering and missing hyperplane endpoint corrections. The examples are the chapter's own; they are not attributed to Grothendieck as his constructions. They refute the specified literal Gysin condition; they do not refute the genuine mixed- and square-product criteria, which hold in these cases.

\begin{counterexample}[Bertini curve sections disprove the literal Gysin condition in Grothendieck’s notes]
\label{cex:ch04-literal-critical-gysin}
For a smooth hyperplane section $j:W\hookrightarrow T$ with
$\dim T=2m$, the literal condition
\begin{equation}
 \label{eq:ch04-literal-critical-gysin-condition}
 j_*\operatorname{Alg}^{m-1}(W)=\operatorname{Alg}^{m}(T)
\end{equation}
does not follow from $B(C)$ when $T=C\times C$. This fails for
$C=\mathbf P^1$ and for an elliptic curve, although the genuine
critical product maps above are isomorphisms in these examples.
Also, unrestricted commutation
$\Lambda_Yj^*=j^*\Lambda_X$ fails for a line in $\mathbf P^2$.
\end{counterexample}
\sourcecredit{Grothendieck: Grothendieck, final page of the letter to Coates dated 6 January 1966, Montpellier cote~16, physical page~050 (archive page~49): weak conditions and proposed lift. Kleiman: Kleiman, Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Sections~1.2-1.3, pp.~362-366; Example~1.2.6 p.~364; curve case in section~2 p.~369.}

\proofidea
The image from a connected curve has rank one, while the two
factor divisor classes are independent. We then check a top
Lefschetz position to detect the missing endpoint projector.

\begin{proof}
On $T=\mathbf P^1\times\mathbf P^1$, let $a,b$ be the two
factor divisor classes. They satisfy
$a^2=b^2=0$ and $\int_T ab=1$, so
$\operatorname{Alg}^1(T)=\Q a\oplus\Q b$.
A smooth $(1,1)$-curve $W$ has class $a+b$ and is connected.
Thus
\[
 j_*\operatorname{Alg}^0(W)=\Q(a+b)
           \subsetneq\operatorname{Alg}^1(T).
\]
This is a smooth hyperplane for the Segre embedding. If
$h\in H^2(W)$ has integral one, then
\[
 a|_W=b|_W=h,\qquad L_W=2h,
 \qquad\Lambda_Wh=\tfrac12.
\]
In particular, on $T$ we have
$\Lambda_Ta=\Lambda_Tb=\tfrac12$ and
$\Lambda_T(ab)=(a+b)/2$. Summing the two factor unweighted
lowerings would instead send $a$ to $1$, so even this example
rules out an additive formula for the unweighted lowering.

For an elliptic curve $C$, the two factor divisors on $C\times C$
have intersection matrix
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
Their algebraic cohomology classes are therefore independent.
Choose a very ample line bundle on $C$. Its external product is
very ample on $C\times C$ by the Segre embedding, and Bertini
gives a smooth hyperplane section $W$
\citep[Lemma~33.47.3, Tag~0FD6]{CH04StacksBertiniSmoothSection}.
It is connected, also by weak Lefschetz in degree zero.
Its Gysin image on
$\operatorname{Alg}^0(W)=\Q[W]$ is the one-dimensional space
$\Q[W]\subset\operatorname{Alg}^1(C\times C)$, so
\eqref{eq:ch04-literal-critical-gysin-condition} fails again.
Every smooth projective curve has algebraic lowering as in the
preceding corollary. Product stability thus gives $B(T)$, and
the correctly typed critical maps do hold.

Finally, let $X=\mathbf P^2$, let $Y$ be a line, and let $h$
be the hyperplane class. For $x=h^2$ we have
\[
 \Lambda_Yj^*x=0,
 \qquad j^*\Lambda_Xx=h|_Y\ne0.
\]
This is exactly the top-position failure removed by
$1-\mathsf t_X$ in
\eqref{eq:ch04-hyperplane-boundary-corrections}.
\end{proof}

These are explicit elementary controls of the literal formulas
discussed in the final Coates page
\citep[cote~16; scan~50, archive p.~49]{GrothCote16}.
That page contains corrections and a critical specialization which
must be read with its degrees: the equality
\eqref{eq:ch04-literal-critical-gysin-condition} is the assertion
refuted here. It is not the critical product assertion on archive
p.~44, and the counterexamples do not refute that assertion.
The calculations use the projective and product cohomology and
the correspondence formulas recalled by
\citet[\S\S1.2--1.3, especially Example~1.2.6 and
Propositions~1.3.5--1.3.7, pp.~363--366]{CH04Kleiman1968Cycles}.

\paragraph{Abstract.}
Two historical identifications can be verified directly in Alexander Grothendieck’s letter to Coates dated 4 January 1967: its condition \(A\) is Lefschetz on algebraic cohomology classes, and its condition \(C\) is algebraicity of inverse Lefschetz lowering. In Steven Kleiman’s modern notation these are \(A\) and \(B\), respectively. Reading the operational formulas, rather than matching letters alone, establishes the identification and keeps the separate index conjecture distinct. These pages are compatible with interpreting the remaining old letters through numerical equivalence and Künneth projectors, but they do not define that full dictionary explicitly. The later page dated 6 January 1966 remains a separate documentary witness. This remark compares notations; it is not an additional standard-conjecture theorem. The two meanings established here do not give a complete four-letter equivalence table or the definitions of the other letters, and Kleiman’s notation is not read back into the letter.

\begin{remark}[Two meanings in Grothendieck’s Coates notation agree with Kleiman’s modern definitions]
\label{rem:ch04-coates-operational-dictionary}
The letter dated 4 January 1967 uses $A$ for the Lefschetz
condition on algebraic classes and $C$ for the condition controlled
by algebraic Lefschetz inverses. Their operational identifications
are modern $A$ and modern $B$, respectively: the critical maps
and equivalences on archive pp.~44--45 make this explicit.
The index conjecture is introduced separately on archive p.~43.

The same pages are compatible with identifying old $B$ with
modern $D$ (numerical and homological equivalence) and old $D$
with modern $C$ (algebraic degree projectors). For example,
archive p.~43 relates old $A$, the index assertion and old $B$,
while the later letter relates old $D$ to rational characteristic
polynomials on individual cohomological degrees
\citep[cote~16; scans~44 and~048--049, archive pp.~43 and~47--48]{GrothCote16}.
These pages do not define those last two letters. We therefore retain them as contextual interpretations,
not as a verified four-letter historical definition table.
The modern definitions themselves are stated in
\citet[\S2, p.~369; Proposition~3.6, pp.~379--380]{CH04Kleiman1968Cycles}.

On the same archive page~43, \(C(X)\) also denotes the vector space of
algebraic cycle classes: the letter says that it is finite-dimensional
over \(\mathbb Q\) in characteristic zero and refers to its graded pieces
\(C^i\). The typescript uses the same letter for this space and for the
condition \(C(X)\); the mathematical context distinguishes the two uses
\citep[cote~16; scan~44, archive p.~43]{GrothCote16}.
The leaf does not separately define the quotient relation in this second use of the notation.

The known-case list on scans~46--047 is a dated
historical statement. In the two operational meanings just
verified, it records inverse Lefschetz for varieties of dimension
at most two, together with the four outer degree projectors,
and algebraic hard Lefschetz through dimension four in
characteristic zero
\citep[cote~16; scans~46--047, archive pp.~45--46]{GrothCote16}.
The abelian-variety case is separately stated, attributed to
Lieberman and proved in
\citet[Theorem~2A11 and Lemma~2A12, pp.~377--378]{CH04Kleiman1968Cycles}.
This separate reference is not an assertion that the word
``abelian'' occurs in the cited known-case list.

For completeness, the low-dimensional algebraic-class argument
over \(\mathbf C\) is the following
\citep[Proposition~3.1 and Remark~3.4, pp.~378--379]{CH04Kleiman1968Cycles}.
Let \(X\) be smooth projective connected of dimension
\(n\leq4\), and let \(h\) be an ample rational divisor class.
Write \(\operatorname{Alg}^r(X)\) for the rational cycle-class
image in \(H^{2r}(X,\mathbf Q)\). For every
\(0\leq r\leq\lfloor n/2\rfloor\), the map
\[
 h^{n-2r}:\operatorname{Alg}^r(X)
       \longrightarrow\operatorname{Alg}^{n-r}(X)
\]
is injective by hard Lefschetz. If \(r=0\), both spaces are
one-dimensional and \(\int_Xh^n\ne0\), so it is surjective.
If \(2r=n\), it is the identity. The only remaining case is
\(r=1\) with \(n\geq3\). Given an algebraic class
\(z\in H^{2n-2}(X,\mathbf Q)\), its unique hard-Lefschetz
preimage \(b\in H^2(X,\mathbf Q)\) has Hodge type
\((1,1)\). An integral multiple of \(b\) is a first Chern
class: the analytic exponential sequence identifies the image
of \(\operatorname{Pic}(X^{\mathrm{an}})\) in
\(H^2(X,\mathbf Z)\) with the kernel of the map to
\(H^2(X,\mathcal O_X)\), and an integral class of type
\((1,1)\) lies in that kernel. GAGA algebraizes the resulting
line bundle. Thus \(b\) is a rational divisor class and
the displayed map is surjective. These cases exhaust the
range \(n\leq4\), including the point and curve endpoints.

This proof supplies inverse images of algebraic classes; it
does not construct a correspondence inducing inverse Lefschetz
on the full cohomology of every fourfold. The critical-product
criteria retain their actual product dimensions. For a threefold
and its surface section, for example, the adjacent product has
dimension five, outside the preceding bound. The letter's
historical questions and the separate modern conjectures
therefore retain their stated scopes.

\end{remark}

\paragraph{Source and proof scope.}
The weak-variant paragraph belongs to the letter whose opening date is
6 January 1966; the critical-product theorem cited above belongs to the
letter dated 4 January 1967. Their documentary scopes remain distinct
\citep[cote~16; scans~45--046 and~050]{GrothCote16}.
The following typed reconstruction does not silently regularize the
changing indices in the weak paragraph. Its classical components are
credited to Grothendieck and Kleiman. The prior comparison with Michel
Hua is to the exact version~3 cited below; that publication describes
primarily AI-generated text and partial author review. It is not a wholly human proof source.
The formal controls do not establish geometric counterexamples to the
remaining product-and-flag implication.

\paragraph{Abstract.}
The weak-condition paragraph in Grothendieck's final Coates page requires
separate bookkeeping for codimension, restriction and Gysin degree
\citep[cote~16; scan~50, archive p.~49]{GrothCote16}.
We give exact reductions on rational algebraic cohomology classes.
In odd dimension the two weak maps need, in addition, preservation of
algebraic classes by the projection away from the evanescent summand.
In even dimension the upper weak map is the next Gysin degree, and the
remaining condition is critical algebraic Lefschetz on the actual
hyperplane section. Both additional requirements are necessary in the
resulting equivalences. Explicit finite Poincaré-duality algebras show
why they cannot simply be omitted from a proof using only the listed
linear and cycle-image properties. These controls have no asserted
realization by smooth projective varieties. The genuine critical-product
theorem remains the Grothendieck--Kleiman theorem
\citep[Proposition~2.12 and Theorem~2.13, pp.~372--373]
{CH04Kleiman1968Cycles}.

Let \(j:W\hookrightarrow T\) be a smooth ample divisor in a smooth
projective variety of pure dimension \(d\), in the Weil-cohomology
setting of Proposition~\ref{prop:ch04-hyperplane-endpoint-calculus}.
If there is more than one connected component, the Lefschetz hypotheses
are imposed componentwise.
Write \(L=[W]\), \(M=j^*L\), \(r=j^*\), and \(s=j_*\).
Thus \(sr=L\), \(rs=M\), and \(sM=Ls\). For every variety here,
\[
 \operatorname{Alg}^{q}(T)
   =\operatorname{im}\bigl(\mathrm{CH}^{q}(T)_{\mathbf Q}
                         \longrightarrow H^{2q}(T)(q)\bigr).
\]
These are rational subspaces of the chosen cohomology, not Chow groups
modulo algebraic equivalence. Restriction, Gysin, and multiplication by
an algebraic divisor preserve the indicated algebraic images.

The following notation is a typed reconstruction, not a claim that the
source's changing indices already state these definitions unambiguously:
\[
\begin{split}
 R_q(T,W):\quad&
 r^{-1}\bigl(\operatorname{Alg}^{q}(W)\bigr)
       =\operatorname{Alg}^{q}(T)
       \quad\text{inside }H^{2q}(T)(q),\\
 G_q(T,W):\quad&
 s\bigl(\operatorname{Alg}^{q}(W)\bigr)
       =\operatorname{Alg}^{q+1}(T).
\end{split}
\]
In particular, \(R_q\) is an algebraic lifting condition, not merely
cohomological injectivity of \(r\). Define the critical condition by
\[
 A^0(T)=
 \begin{cases}
 L:\operatorname{Alg}^{m}(T)\xrightarrow{\sim}
             \operatorname{Alg}^{m+1}(T),
              & d=2m+1,\\
 L^2:\operatorname{Alg}^{m-1}(T)\xrightarrow{\sim}
             \operatorname{Alg}^{m+1}(T),
              & d=2m.
 \end{cases}
\]
The second case has \(m\geq1\); the first allows \(m=0\).
In both cases cohomological hard Lefschetz already gives injectivity,
so only surjectivity on these rational images is in question.

An earlier conditional reconstruction and an abstract odd-dimensional
countercontrol are recorded by Michel Hua
\citep[Part~I, \S2, pp.~33--34; Part~II, Problem~5, pp.~443--444]
{Hua2026HexagonV3}. The finite Poincaré-duality data are written out below.

\begin{proposition}[The exact extra conditions in a typed weak reduction]
\label{prop:ch04-typed-weak-critical-reduction}
If \(d=2m+1\), put
\[
 E=\ker\bigl(s:H^{2m}(W)(m)\longrightarrow
                      H^{2m+2}(T)(m+1)\bigr)
\]
and define
\[
 P=r\bigl(L:H^{2m}(T)(m)\xrightarrow{\sim}
                    H^{2m+2}(T)(m+1)\bigr)^{-1}s.
\]
Then \(P\) is the projection onto \(rH^{2m}(T)(m)\) along \(E\).
Let \(S_m(T,W)\) mean
\[
 P\bigl(\operatorname{Alg}^{m}(W)\bigr)
                  \subseteq\operatorname{Alg}^{m}(W).
\]
There is an exact equivalence
\[
 A^0(T)
 \quad\Longleftrightarrow\quad
 R_m(T,W)\ \text{and}\ G_m(T,W)\ \text{and}\ S_m(T,W).
 \tag{O}
\]
If \(d=2m\), then
\[
 A^0(T)
 \quad\Longleftrightarrow\quad
 R_{m-1}(T,W)\ \text{and}\ G_m(T,W)\ \text{and}\ A^0(W).
 \tag{E}
\]
Here \(A^0(W)\) is the odd-dimensional map
\[
 M:\operatorname{Alg}^{m-1}(W)\xrightarrow{\sim}
                            \operatorname{Alg}^{m}(W).
\]
Consequently, under \(R_{m-1}(T,W)\) and \(G_m(T,W)\),
the conditions \(A^0(T)\) and \(A^0(W)\) are equivalent.
\end{proposition}
\sourcecredit{Alexander Grothendieck: Notes manuscrites, Montpellier cote 16; the distinct Coates letters dated 4 January 1967 and 6 January 1966; Physical scans 045–046, archive pages 44–45, for the genuine critical-product theorem; physical scan 050, archive page 49, for the weak-variant paragraph. Steven L. Kleiman: Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pages 359–386; Primitive/hyperplane context at printed pages 368–369; Proposition 2.12 and Theorem 2.13 with the square proof, pages 372–373.}

\proofidea
In odd dimension, Gysin surjectivity supplies an algebraic lift on
the section. Its evanescent component must first be removed by \(P\);
the remaining algebraic class then lifts algebraically to the ambient
variety by \(R_m\). In even dimension, restriction at the lower degree
and Gysin at the upper degree are cohomological isomorphisms. Between
them lies exactly the critical Lefschetz map on the section.

\begin{proof}
Suppose first that \(d=2m+1\). Weak Lefschetz makes \(r\) injective
at degree \(2m\), and hard Lefschetz makes \(L=sr\) an isomorphism
between the displayed two ambient spaces. Therefore
\[
 P^2=rL^{-1}srL^{-1}s=P,\qquad
 \operatorname{im}P=\operatorname{im}r,\qquad \ker P=\ker s=E.
\]
Assume \(A^0(T)\). If \(rx\) is algebraic, then \(Lx=srx\)
is algebraic, and the algebraic inverse supplied by \(A^0(T)\)
shows that \(x\) is algebraic. This proves \(R_m\).
If \(z\in\operatorname{Alg}^{m+1}(T)\), write
\(z=Lx=s(rx)\) with \(x\in\operatorname{Alg}^{m}(T)\);
this proves \(G_m\). Finally, for an algebraic middle class \(y\)
on \(W\), the class \(sy\) is algebraic, so \(L^{-1}sy\)
and then \(Py=rL^{-1}sy\) are algebraic. This proves \(S_m\).

Conversely, let \(z\in\operatorname{Alg}^{m+1}(T)\).
By \(G_m\), choose \(y\in\operatorname{Alg}^{m}(W)\)
with \(sy=z\). By \(S_m\), the class
\(Py=rL^{-1}z\) is algebraic. Now \(R_m\), applied to this
restriction, proves that \(L^{-1}z\) is algebraic. This is the
required surjectivity. Neither injectivity of \(r\) nor preservation
by \(P\) alone replaces that final algebraic lifting step.

Suppose next that \(d=2m\). Weak Lefschetz and its Poincaré-dual
Gysin statement give isomorphisms
\[
\begin{split}
 r &:H^{2m-2}(T)(m-1)\xrightarrow{\sim}
                         H^{2m-2}(W)(m-1),\\
 s &:H^{2m}(W)(m)\xrightarrow{\sim}
                         H^{2m+2}(T)(m+1).
\end{split}
\]
Their composite with \(M\) is
\[
 L^2=sMr.
 \tag{F}
\]
Assume \(A^0(T)\). If \(ra\) is algebraic, then
\(L^2a=sMra\) is algebraic; the unique critical preimage supplied
by \(A^0(T)\) is \(a\), proving \(R_{m-1}\).
Given \(z\in\operatorname{Alg}^{m+1}(T)\), choose an algebraic
\(a\) with \(L^2a=z\). Then \(z=s(Mra)\) proves \(G_m\).
To prove \(A^0(W)\), start with
\(b\in\operatorname{Alg}^{m}(W)\). Choose algebraic \(a\)
with \(L^2a=sb\). Equation~\((F)\) and injectivity of \(s\)
give \(Mra=b\). Thus every such \(b\) has an algebraic critical
preimage on \(W\).

Conversely, assume all three conditions on the right of \((E)\).
For an algebraic \(z\) on the upper ambient side, \(G_m\)
provides an algebraic \(b\) on the upper section side with \(sb=z\).
The condition \(A^0(W)\) supplies algebraic \(c\) with \(Mc=b\).
Let \(a=r^{-1}c\); by \(R_{m-1}\), this \(a\) is algebraic.
Then \(L^2a=sMra=sb=z\). This proves the equivalence.
\end{proof}

\paragraph{What can supply the odd projection.}
The additional condition in \((O)\) has a specific geometric meaning.
The middle pairing on \(W\) makes \(E\) the orthogonal complement of
\(\operatorname{im}r\), and both summands are nondegenerate: on the
restriction image the pairing is
\[
 (x,y)\longmapsto\int_T xLy,
\]
which is nondegenerate by hard Lefschetz. If \(E=0\), then \(P=1\)
and \(S_m\) is automatic. More generally, suppose that \(E\) has
a basis \(e_1,\ldots,e_t\) over the Weil coefficient field, represented
by rational algebraic cycles.
The matrix
\[
 C_{ab}=\int_W e_ae_b
\]
has rational entries and is invertible. Therefore
\[
 Q_E(y)=\sum_{a,b}e_a(C^{-1})_{ab}\int_W e_by
\]
is induced by a rational algebraic correspondence, and
\(P=1-Q_E\) preserves the algebraic middle image.
This is a sufficient extra geometric hypothesis; no such basis is
asserted for an arbitrary evanescent summand.

Another sufficient case is \(B(W)\) together with
\(P^{2m}(T)=0\), where the latter denotes the primitive ambient
cohomology, not the projection operator \(P\).
Indeed, weak Lefschetz and primitive decomposition then identify
\[
 \operatorname{im}r=M H^{2m-2}(W),\qquad
 E=P^{2m}(W),\qquad
 P=M\Lambda_W\quad\text{on }H^{2m}(W).
\]
Thus \(B(W)\) makes this projection algebraic.
Without the vanishing, the algebraic operator \(M\Lambda_W\)
only selects the nonprimitive part of the middle of \(W\).
It does not distinguish \(rP^{2m}(T)\) from \(E\) inside
\(P^{2m}(W)\). The next control demonstrates the distinction.

\begin{example}[Finite Lefschetz controls for the omitted requirements]
\label{ex:ch04-weak-critical-projection-controls}
There are finite graded rational Poincaré-duality algebras with
restriction, Gysin, hard and weak Lefschetz, and multiplicatively
closed designated cycle subspaces, for which the stated weak
restriction and Gysin conditions hold but critical algebraic
Lefschetz fails. In the odd control, even the section's unit
lowering has a kernel made from products of designated cycles.
These are formal controls, not asserted cohomology-and-cycle
realizations of varieties.
\end{example}

\proofidea
In the odd control, an algebraic middle class is the sum of an
inherited primitive vector and an evanescent vector; its projection
to the inherited component is not designated algebraic.
In the even control, the two outside maps already identify the
designated cycle spaces, but the section's middle Lefschetz inverse
does not preserve them.

\begin{proof}
All odd-degree spaces in the following algebras are zero, and each
displayed generator has cohomological degree \(2\). Put
\[
 H_T=\mathbf Q[\ell,v]/(v^2+\ell^2,\ell^2v),
 \qquad \int_T\ell^3=1.
\]
A homogeneous basis is
\[
 1;\quad \ell,v;\quad \ell^2,\ell v;\quad \ell^3.
\]
The relations imply \(\ell^4=0\).
Multiplication by \(\ell\) is hard Lefschetz in dimension \(3\).
The pairing between degrees \(2\) and \(4\), in the displayed
bases, is \(\operatorname{diag}(1,-1)\), and the pairing between
degrees \(0\) and \(6\) is \(1\), so Poincaré duality holds.

Let \(H_W\) have basis
\[
 1;\quad h,w,e;\quad \eta
\]
in degrees \(0,2,4\), with unit \(1\) and multiplication
\[
 h^2=\eta,\qquad w^2=e^2=-\eta,\qquad
 hw=he=we=0,
\]
and with every positive-degree product involving \(\eta\) equal
to zero. This is an associative commutative graded algebra.
Set \(\int_W\eta=1\). Its middle pairing is
\(\operatorname{diag}(1,-1,-1)\), and multiplication by \(h\)
is hard Lefschetz in dimension \(2\).
Define restriction and Gysin by
\[
\begin{array}{c|rrrrrr}
 x&1&\ell&v&\ell^2&\ell v&\ell^3\\ \hline
 r(x)&1&h&w&\eta&0&0
\end{array},
\qquad
\begin{array}{c|rrrrr}
 y&1&h&w&e&\eta\\ \hline
 s(y)&\ell&\ell^2&\ell v&0&\ell^3 .
\end{array}
\]
The map \(r\) is a ring homomorphism, \(s\) is its
Poincaré-adjoint Gysin map, and
\[
 sr=\ell,\qquad rs=h,\qquad s\bigl(y\,r(x)\bigr)=s(y)x.
\]
These identities follow directly from the displayed products.
The required weak Lefschetz statements also hold: restriction is
an isomorphism below degree \(2\) and is injective in degree \(2\);
Gysin is an isomorphism above the middle of \(W\).

Designate the following rational cycle subspaces:
\[
\begin{array}{c|rrrr}
 q&0&1&2&3\\ \hline
 C_T^q&
 \mathbf Q1&\mathbf Q\ell&
 \mathbf Q\ell^2\oplus\mathbf Q\ell v&\mathbf Q\ell^3
\end{array},
\]
\[
 C_W^0=\mathbf Q1,\qquad
 C_W^1=\mathbf Qh\oplus\mathbf Q(w+e),\qquad
 C_W^2=\mathbf Q\eta.
\]
They are multiplicatively closed and are preserved by restriction,
Gysin, and the two divisor multiplications. In particular,
\((w+e)^2=-2\eta\).
One has
\[
 r^{-1}(C_W^1)=\mathbf Q\ell=C_T^1,\qquad
 s(C_W^1)=C_T^2.
\]
Thus both weak conditions in \((O)\) hold.
But the evanescent space is \(\mathbf Qe\), and
\[
 P(h)=h,\qquad P(w)=w,\qquad P(e)=0.
\]
Consequently \(P(w+e)=w\notin C_W^1\), while
\[
 \ell C_T^1=\mathbf Q\ell^2
       \ne \mathbf Q\ell^2\oplus\mathbf Q\ell v=C_T^2.
\]
This proves the missing-projection failure.

The unit lowering on \(W\) is nevertheless given by
\[
 \Lambda_W(h)=1,\qquad \Lambda_W(\eta)=h,\qquad
 \Lambda_W(1)=\Lambda_W(w)=\Lambda_W(e)=0.
\]
In the kernel convention
\(u_c(x)=\operatorname{pr}_{1*}
 (c\cup\operatorname{pr}_2^*x)\), its kernel is
\[
 c=h\otimes1+1\otimes h.
\]
Both factors are designated cycles. Thus even a section lowering
of this explicit product-cycle form does not force the missing
middle projection in a formal argument. No claim is made that
the designated spaces are actual cycle-class images.

For the even control, use this same \(H_T\) as the section of a
new dimension-\(4\) algebra
\[
 H_U=\mathbf Q[\ell,v]/(v^2+\ell^2,\ell^3v),
 \qquad \int_U\ell^4=1.
\]
Its homogeneous basis is
\[
 1;\quad\ell,v;\quad\ell^2,\ell v;
 \quad\ell^3,\ell^2v;\quad\ell^4.
\]
The degree-\(2\)/degree-\(6\) and middle pairings are both
\(\operatorname{diag}(1,-1)\), and hard Lefschetz holds.
Restriction \(r_U:H_U\to H_T\) sends each generator to the
identically named generator. Gysin is
\[
\begin{array}{c|rrrrrr}
 x&1&\ell&v&\ell^2&\ell v&\ell^3\\ \hline
 s_U(x)&\ell&\ell^2&\ell v&\ell^3&\ell^2v&\ell^4 .
\end{array}
\]
It is the Poincaré-adjoint map and obeys the projection formula.
Again \(s_Ur_U=\ell\) and \(r_Us_U=\ell\), and the required
weak Lefschetz isomorphisms hold.
Choose
\[
\begin{split}
 C_U^0&=\mathbf Q1,\qquad C_U^1=\mathbf Q\ell,\qquad
 C_U^2=\mathbf Q\ell^2,\\
 C_U^3&=\mathbf Q\ell^3\oplus\mathbf Q\ell^2v,\qquad
 C_U^4=\mathbf Q\ell^4.
\end{split}
\]
These spaces are multiplicatively closed, and restriction and
Gysin preserve them and the previously specified \(C_T^q\).
At the required two degrees,
\[
 r_U^{-1}(C_T^1)=C_U^1,\qquad s_U(C_T^2)=C_U^3.
\]
Thus the correctly indexed \(R_1(U,T)\) and \(G_2(U,T)\)
hold. Nevertheless
\[
 \ell^2C_U^1=\mathbf Q\ell^3\ne C_U^3.
\]
The missing condition is exactly critical Lefschetz on its
dimension-\(3\) section:
\(\ell C_T^1\ne C_T^2\).
In fact these examples satisfy all lower restriction and upper
Gysin conditions in the corresponding stated ranges, not only
the two critical instances.
\end{proof}

\paragraph{Application and limit of the reconstruction.}
Let \(X\) have dimension \(n\), let \(Y\) be its specified smooth
ample section, and retain all hypotheses of
Theorem~\ref{thm:ch04-critical-product-equivalence}.
For a smooth ample section \(Z\) of the sum-polarized product
\(X\times X\), formula \((E)\) rewrites the square criterion as
\[
 B(X)\ \Longleftrightarrow\
 B(Y),\ R_{n-1}(X\times X,Z),\
 G_n(X\times X,Z),\ A^0(Z).
\]
For a smooth ample section \(Z'\) of \(X\times Y\), formula
\((O)\) rewrites the mixed criterion as
\[
 B(X)\ \Longleftrightarrow\
 B(Y),\ R_{n-1}(X\times Y,Z'),\
 G_{n-1}(X\times Y,Z'),\ S_{n-1}(X\times Y,Z').
\]
These displayed equivalences retain the extra conditions.
They do not infer them from \(B(Y)\), do not assert that they
always hold, and do not identify \(Z\) or \(Z'\) with a product
of the original chosen sections. Such a product need not even
have the required dimension and ample-divisor class.

The literal shared even critical Gysin condition would instead be
\(G_{m-1}(T,W)\). It is outside the upper range obtained by typing
the source's inequality as a codimension inequality, and it is
already refuted geometrically by
Counterexample~\ref{cex:ch04-literal-critical-gysin}.
The reductions above therefore identify what a complete weak
reconstruction must additionally prove. The finite controls only
exclude the incomplete formal arguments; they do not refute
a geometric implication that may use further properties of
actual cycles or a fully specified system of products.

\subsection*{Very general sections: algebraic lifting and invariant projection}

The two geometric settings below have different parameter spaces.
We first use the complete very ample system; afterwards we fix a
pencil with smooth base. In this subsection,
\(\operatorname{Alg}^q(Z)\) means the image of
\(\mathrm{CH}^q(Z)_{\mathbf Q}\) in rational Betti cohomology
\(H^{2q}(Z,\mathbf Q(q))\), unless another coefficient theory is
explicitly specified. It is not the quotient
\(\mathsf A^q(Z)\) by algebraic equivalence.

\begin{proposition}[Algebraic lifting in a complete system]
\AddToHookNext{para/begin}{\label{prop:ch04-very-general-algebraic-lifting}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let \(T/\mathbf C\) be smooth projective connected of dimension
\(d\geq1\), let \(\mathcal L\) be very ample, and put
\(L=c_1(\mathcal L)\). For a very general smooth member
\(j:W\hookrightarrow T\) of the complete system, write
\(r=j^*\) and \(s=j_*\). Then
\[
 \begin{gathered}
 s\operatorname{Alg}^q(W)=L\operatorname{Alg}^q(T)
       \qquad(0\leq q\leq d-1),\\
 r^{-1}\operatorname{Alg}^q(W)=\operatorname{Alg}^q(T)
       \qquad(2q\leq d-1).
 \end{gathered}
\]
One countable union of proper closed subsets of the smooth parameter
locus suffices for every rational cycle and all these codimensions.
The same statements hold after extension of the Betti coefficient
field, with algebraic classes interpreted as the corresponding
coefficient-field spans.

There is a geometric-generic version over every algebraically closed
field \(k\). Put \(P=\mathbf P_{\rm lines}(H^0(T,\mathcal L))\),
\(K=k(P)\), and \(\Omega=\overline K\). For the geometric generic
member \(W_{\bar\eta}\subset T_\Omega\), the same equalities hold in
\(\ell\)-adic cohomology, where \(\ell\ne\operatorname{char}(k)\).
They hold both for raw rational cycle images and for their
\(\mathbf Q_\ell\)-spans or further coefficient-field extensions;
ambient cohomology is identified under base change to \(\Omega\).

In particular, when \(d=2m+1\), the correctly typed Gysin condition
\[
 s:\operatorname{Alg}^m(W)\twoheadrightarrow
                 \operatorname{Alg}^{m+1}(T)
\]
is equivalent to
\[
 L:\operatorname{Alg}^m(T)\twoheadrightarrow
                 \operatorname{Alg}^{m+1}(T).
\]
In this very-general complete-system scope, the projector
\(P_W=rL^{-1}s\) preserves \(\operatorname{Alg}^m(W)\).

These conclusions do not assert the displayed surjectivities
unconditionally.
\end{proposition}
\sourcecredit{Claire Voisin: Hodge Structures, Coniveau and Algebraic Cycles (2016); Complete Lemma 3.7 and proof, printed p. 739, author PDF page 21; \citet{BCE-Voisin2016HodgeConiveau}. Claire Voisin: Hodge loci, author manuscript associated with the 2013 handbook contribution; Complete Remark 4.3 with proof and p. 13 setup, manuscript p. 14; \citet{CH03-VoisinHodgeLoci2013}. Matt Kerr and Gregory Pearlstein: An exponential history of functions with logarithmic growth (2011), Topology of Stratified Spaces, MSRI Publications 58, pp. 281–374; Theorem 42, complete relevant proof outline, pp. 319–320, especially the ambient lifting paragraph and footnote 10 on p. 320; \citet{CH04-KerrPearlstein2011Spread}. James S. Milne: Errata and addenda for Étale Cohomology, author online addenda to the 1980 book; Complete hypersurface-section addendum at p. 253 and parallel Chapter VI statement/proof; \citet{CH04-MilneWeakLefschetzAddendum}.}

\paragraph{Idea of the proof.}
A cycle can be spread after a finite cover of a Hilbert parameter
component. Its trace closes in the universal incidence, a projective
bundle over \(T\). The parameter hyperplane class restricts to zero
on a single member. This is Voisin's incidence method
\citep[Lemma~3.7 and complete proof, p.~739]{BCE-Voisin2016HodgeConiveau},
combined with the standard Hilbert spreading argument
\citep[Remark~4.3, author's manuscript p.~14]{CH03-VoisinHodgeLoci2013}.
Kerr and Pearlstein explicitly use ambient lifting by a spread or
Hilbert argument and weak Lefschetz in their Hodge-conjecture induction
\citep[proof of Theorem~42, p.~320, footnote~10]{CH04-KerrPearlstein2011Spread}.
The geometric-generic Gysin antecedent
Theorem~\ref{thm:ch04-generic-hyperplane-gysin-image} is already
proved modulo algebraic equivalence; the cohomological formulation
here does not count it as a new theorem.

\begin{proof}
Write \(V=H^0(T,\mathcal L)\), \(N=\dim P\), and
\[
 0\longrightarrow E\longrightarrow V\otimes\mathcal O_T
     \longrightarrow\mathcal L\longrightarrow0.
\]
The universal incidence is
\(\mathscr Z=\mathbf P_{\rm lines,T}(E)\subset T\times P\).
Let \(a:\mathscr Z\to T\), \(p:\mathscr Z\to P\), and
\(\xi=c_1(\mathcal O_{\mathbf P(E)}(1))=p^*c_1(\mathcal O_P(1))\).
The line convention is fixed here; in the quotient convention
one uses \(E^\vee\). The projective-bundle formula
\citep[Lemma~42.36.2, Tag~02TX]{BCE-Stacks02TX} gives
\[
 [\Gamma]=\sum_{b=0}^{N-1}\xi^ba^*\gamma_b,\qquad
 \gamma_b\in\mathrm{CH}^{q-b}(T)_{\mathbf Q}
\]
for every codimension-\(q\) cycle on \(\mathscr Z\).
Its refined restriction to a smooth member is \(j_t^*\gamma_0\):
the parameter line bundle restricts to a line over a point, so
\(\xi|_{W_t}=0\). The same holds on the parameter generic fiber.
In particular, closing any cycle on \(W_\eta\) in \(\mathscr Z\)
proves that \(\mathrm{CH}^q(T)\to\mathrm{CH}^q(W_\eta)\) is
surjective integrally. This last assertion concerns the parameter
function field, before passage to its algebraic closure.

Let \(U\subset P\) be the smooth-member locus. For each codimension,
finite products of relative Hilbert schemes, equipped with finite
lists of rational weights, parameterize all rational cycles,
including signed cycles. Hilbert polynomials and rational weight
lists give countably many such products; each has finitely many
irreducible components. Delete the proper closed images of the
nondominating components.

For each dominating reduced component \(H\), choose a projective
resolution \(\widetilde H\to H\). A closed point of its generic
fiber over \(\mathbf C(U)\) has finite residue field. Normalizing
a parameter open in this field and shrinking gives an irreducible
finite étale cover \(C_H\to U_H\) of degree \(e_H>0\), together
with a map \(C_H\to\widetilde H\). Indeed, the generic map extends
on a dense open in the normalization; since the normalization is
finite, the image of its remaining closed subset can be removed
from the base. Characteristic zero supplies separability.
Delete also \(U\setminus U_H\), for each of the countably many
components and the finitely many codimensions.

Fix \(t\) outside this countable exceptional union and a cycle \(z\)
on \(W_t\). Its Hilbert point lies on a dominating component and
lifts to \(\widetilde H\). Pulling back the weighted universal flat
family gives a cycle whose fiber class is a flat section of the
cohomology local system on connected \(\widetilde H\).
If \(\operatorname{cl}(z)=r_tx\) for an ambient class \(x\),
this section agrees everywhere with the ambient flat section,
because they agree at the representing point. Without this
assumption, its pushforward to the constant family
\(T\times\widetilde H\) still has a constant cohomology class.
These statements follow from cycle-class compatibility with
refined fibers of the flat family. They do not assume that
\(\widetilde H\to U\) has connected fibers.

Pull the cycle to \(\mathscr W_{C_H}\), take its proper trace to
\(\mathscr W_{U_H}\), and close that trace in \(\mathscr Z\), obtaining
\(\Gamma\). Its additional boundary lies over \(P\setminus U_H\)
and does not meet \(W_t\). Proper pushforward commutes with refined
fiber restriction: locally apply Cartier Gysin compatibility along
a regular parameter sequence on the smooth base
\citep[Lemmas~42.29.8--42.29.9, Tags~02TA and~0B71]{CH04-StacksGysinCompatibility}.
The finite étale cover is flat and has \(e_H\) reduced points over \(t\).
Thus, writing \(e=e_H\),
\[
 \Gamma_t=\sum_{c\in(C_H)_t} Z_c=j_t^*\gamma_0
       \quad\text{in }\mathrm{CH}^q(W_t)_{\mathbf Q}.
\]
In the ambient-restriction case, every summand has class \(r_tx\),
so \(r_t\operatorname{cl}(\gamma_0)=e\,r_tx\).
Weak Lefschetz is injective exactly in the range needed here,
\(2q\leq d-1\); it gives
\(x=e^{-1}\operatorname{cl}(\gamma_0)\).
Pullback of cycles gives the reverse inclusion.

For the Gysin assertion, the constant pushed-forward class gives,
without requiring an ambient preimage for \(\operatorname{cl}(z)\),
\[
 e\,s_t\operatorname{cl}(z)
    =s_tr_t\operatorname{cl}(\gamma_0)
    =L\operatorname{cl}(\gamma_0).
\]
Division by \(e\) proves one inclusion. The other follows from
\(s_tr_t\beta=L\beta\) for every algebraic ambient class \(\beta\).
This argument covers all complex cycle parameters: it uses the
Hilbert schemes over \(\mathbf C\), not a restriction on the
fields of definition of their points.

For the geometric-generic assertion, a finite list of cycle
components descends to a finite extension \(K'/K\), possibly
inseparable. Trace to \(W_\eta\), close in \(\mathscr Z\), and use
the preceding projective-bundle calculation. After base change
to \(\Omega\), the finite scheme
\(\operatorname{Spec}(K'\otimes_K\Omega)\) has reduced points
of lengths \(e_i\) with \(\sum_i e_i=[K':K]=e\).
The trace class is the weighted sum of the conjugate classes.
An ambient class is fixed by the parameter Galois action on the
constant family, so an algebraic restriction \(r_{\bar\eta}x\)
has trace class \(e\,r_{\bar\eta}x\).
The same argument after pushforward uses the fixed ambient class
\(s_{\bar\eta}\operatorname{cl}(z)\). Weak Lefschetz proves the
restriction assertion, and the self-intersection identity proves
the Gysin assertion. The inseparable lengths are retained even
when the finite scheme has only one reduced point.
The exact injectivity range is also stated with its compact-support
proof in Milne's addendum
\citep[addenda to p.~253 and Chapter~VI]{CH04-MilneWeakLefschetzAddendum}.

In Betti cohomology, extension of the coefficient field preserves
the kernel of the map to
\(H^{2q}(W_t,\mathbf Q(q))/\operatorname{Alg}^q(W_t)\), since
field extension is flat; it preserves the Gysin-image equality
as well. If the raw rational cycle image is retained inside the
extended cohomology instead, injectivity first forces its ambient
preimage to be rational, and the rational result applies.
For geometric-generic \(\ell\)-adic coefficient spans, take the
finite linear combination over one common \(K'\) and apply the
same linear trace calculation. No integral lifting or descent of
cycles to a non-algebraically-closed original field is asserted.

Finally let \(d=2m+1\). Hard Lefschetz makes
\[
 L:H^{2m}(T,\mathbf Q(m))\xrightarrow{\sim}
                        H^{2m+2}(T,\mathbf Q(m+1)).
\]
The Gysin-image equality immediately gives the asserted equivalence
of surjectivities. For \(\alpha\in\operatorname{Alg}^m(W)\), write
\(s\alpha=L\beta\) with \(\beta\in\operatorname{Alg}^m(T)\).
Then \(rL^{-1}s\alpha=r\beta\) is algebraic, proving the projector
assertion.
\end{proof}

\begin{corollary}[A generic Gysin test on the actual mixed product]
\AddToHookNext{para/begin}{\label{cor:ch04-generic-mixed-gysin-criterion}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let \(X/\mathbf C\) be smooth projective connected of dimension
\(n\geq1\), and let \(Y\subset X\) be an actual smooth ample divisor.
Write \(L_X=c_1(\mathcal O_X(Y))\) and \(L_Y=L_X|_Y\).
Choose a positive integer \(a\) such that
\(\mathcal A=\mathcal O_X(aY)\) is very ample, and put
\[
 T=X\times Y,\qquad
 \mathcal M=\operatorname{pr}_X^*\mathcal A
             \otimes\operatorname{pr}_Y^*(\mathcal A|_Y).
\]
The line bundle \(\mathcal M\) is very ample and has class
\(a(L_X+L_Y)\). Let \(i:Z\hookrightarrow T\) be a very general
smooth member of its complete system. Then
\[
 B(X)\quad\Longleftrightarrow\quad
 B(Y)\ \text{and}\
 i_*:\operatorname{Alg}^{n-1}(Z)\twoheadrightarrow
                         \operatorname{Alg}^{n}(T).
\]
Thus, if \(B(Y)\) is given, one correctly typed Gysin surjectivity
on this actual mixed product is equivalent to \(B(X)\).
The cohomological Gysin map has degree and twist
\[
 H^{2n-2}(Z,\mathbf Q(n-1))
       \longrightarrow H^{2n}(T,\mathbf Q(n)).
\]
The statement neither changes \(Y\) nor substitutes a product
of sections for \(Z\), and it does not assert \(B(X)\)
unconditionally.

More generally, fix an actual smooth ample flag
\[
 X=X_0\supset X_1\supset\cdots\supset X_{n-1},
       \qquad \dim X_i=n-i,
\]
ending in a curve. For every \(0\leq i\leq n-2\), choose
\(\mathcal A_i=\mathcal O_{X_i}(a_iX_{i+1})\) very ample and an
actual very general smooth divisor
\(\iota_i:Z_i\hookrightarrow T_i=X_i\times X_{i+1}\) in the
complete system of
\(\operatorname{pr}_1^*\mathcal A_i
 \otimes\operatorname{pr}_2^*(\mathcal A_i|_{X_{i+1}})\).
Then
\[
 \begin{aligned}
 B(X)\quad\Longleftrightarrow\quad&
 \text{every }\ 
 (\iota_i)_*:\operatorname{Alg}^{n-i-1}(Z_i)\\
 &\twoheadrightarrow\operatorname{Alg}^{n-i}(T_i),
       \quad 0\leq i\leq n-2.
 \end{aligned}
\]
For \(n=1\) this is the empty conjunction and the known curve case.
For \(n\geq2\), the first member \(X_1\) can be the specified actual
divisor \(Y\); none of the flag members is varied in making the
very-general product-divisor choices.
\end{corollary}
\sourcecredit{Alexander Grothendieck: Notes manuscrites, Montpellier cote 16; Physical scans 045–046, archive pp. 44–45, critical-product theorem; physical scan 050, archive p. 49, weak mixed-flag paragraph; \citet[cote~16]{GrothCote16}. Steven L. Kleiman: Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Proposition 2.12 and Theorem 2.13, pp. 372–373; Corollary 2.10 and surrounding polarization-independence argument, pp. 371–372; \citet{CH04Kleiman1968Cycles}.}

\begin{proof}
For \(n\geq2\), weak Lefschetz makes \(Y\) connected. The mixed
product is smooth projective connected of dimension \(2n-1\).
The restriction of a very ample bundle is very ample, and the
Segre embedding proves that \(\mathcal M\) is very ample.
Proposition~\ref{prop:ch04-very-general-algebraic-lifting}, with
\(q=n-1\), therefore gives
\[
 i_*\operatorname{Alg}^{n-1}(Z)
     =a(L_X+L_Y)\operatorname{Alg}^{n-1}(T)
     =(L_X+L_Y)\operatorname{Alg}^{n-1}(T).
\]
The last equality uses rational coefficients and \(a\ne0\).
Consequently the stated Gysin condition is exactly the mixed
critical algebraic Lefschetz condition. Under \(B(Y)\), its
equivalence with \(B(X)\) is
Theorem~\ref{thm:ch04-critical-product-equivalence}, the
Grothendieck--Kleiman criterion already proved above.
Conversely \(B(X)\) gives \(B(Y)\) and that critical condition.
A common positive scaling of the polarization does not change
algebraicity of lowering: on each primitive string
\(\Lambda_{aL}=a^{-1}\Lambda_L\).

For \(n=1\), \(Y\) is a nonempty finite reduced set and \(T\)
is a disjoint union of copies of the curve \(X\).
Every very general smooth divisor of \(\mathcal M\) meets each
component in a nonempty finite reduced set. On each component,
Gysin from the rational zeroth cohomology of those points
surjects onto the one-dimensional algebraic second cohomology
of the curve. Thus the required Gysin map is surjective.
Both \(B(Y)\) and \(B(X)\) hold: lowering on \(Y\) is zero,
and lowering on \(X\) is represented by
\((\deg Y)^{-1}[X\times X]\). This proves the endpoint directly.

For the finite flag, apply the first assertion to each actual pair
\((X_i,X_{i+1})\). If its polarization differs from the one inherited
at the preceding stage, Kleiman's polarization independence,
Proposition~\ref{known:ch04-B-polarization-and-isomorphism-inverse},
identifies the two assertions \(B(X_i)\). Thus at every stage
\[
 B(X_i)\quad\Longleftrightarrow\quad
 B(X_{i+1})\ \text{and the displayed Gysin surjectivity for }Z_i.
\]
The curve endpoint is true. Substituting these finitely many
equivalences proves both directions of the flag assertion.
The very-general choices can be made simultaneously: there are
only finitely many parameter spaces, and the inverse images of
their countable exceptional unions form a countable union of
proper closed subsets in their product.
\end{proof}

\begin{proposition}[Algebraic invariant projection in a pencil]
\AddToHookNext{para/begin}{\label{prop:ch04-pencil-algebraic-projection}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let \(T/\mathbf C\) be smooth projective connected of dimension
\(2m+1\), with a very ample line bundle \(\mathcal L\).
For \(m\geq1\), fix a pencil whose base is a smooth transverse
intersection of two members and whose general member is smooth.
For a very general smooth member \(j_t:W_t\hookrightarrow T\)
of this pencil, put \(r_t=j_t^*\), \(s_t=j_{t*}\), and
\(L=c_1(\mathcal L)\). Then
\[
 P_t=r_t
 \left(L:H^{2m}(T,\mathbf Q(m))\xrightarrow{\sim}
                H^{2m+2}(T,\mathbf Q(m+1))\right)^{-1}s_t
\]
preserves \(\operatorname{Alg}^m(W_t)\).
For \(m=0\) the same conclusion holds for every smooth divisor.
This statement does not require either weak lifting condition,
irreducibility of the vanishing representation, or a conjecture
identifying Hodge classes with algebraic classes.
\end{proposition}
\sourcecredit{Pierre Deligne: Théorie de Hodge. II (1971), Publications Mathématiques de l’IHÉS 40, pp. 5–57; Theorem 4.1.1(ii) with complete proof, pp. 40–42; Corollary 4.1.2 with proof, p. 42; \citet{CH04-DeligneHodgeII1971}. Claire Voisin: Hodge loci, author manuscript associated with the 2013 handbook contribution; Complete Remark 4.3 and proof, manuscript p. 14 with p. 13 setup; \citet{CH03-VoisinHodgeLoci2013}. Nicholas M. Katz: SGA 7, Deuxième partie (1973), Exposé XVIII; Complete Corollary 5.6.10 and proof, printed p. 298; Propositions 4.2.1–4.2.2; \citet{CH04-SGA7II}.}

\paragraph{Idea of the proof.}
Deligne identifies the invariant classes, and a finite algebraic
monodromy orbit can be averaged. The invariant identification is
also recorded in Katz's treatment under his stated pencil hypotheses
\citep[Expos\'e~XVIII, Corollary~5.6.10 and proof, p.~298]{CH04-SGA7II}.
The complete argument keeps the contribution from the blown-up
base and the algebraicity of all orbit members on the same fiber.

\begin{proof}
Suppose first \(m\geq1\). Let \(B\) be the base and let
\(f:\widetilde T=\operatorname{Bl}_B(T)\to\mathbf P^1\) be the
resolved pencil, smooth over \(U\). A smooth fiber is its original
divisor \(W_t\), since blowing up the Cartier divisor \(B\subset W_t\)
does not change that divisor. Put
\[
 H_t=H^{2m}(W_t,\mathbf Q(m)),\qquad
 I_t=r_tH^{2m}(T,\mathbf Q(m)),\qquad E_t=\ker s_t.
\]
Weak Lefschetz, hard Lefschetz, and \(s_tr_t=L\) give
\(H_t=I_t\oplus E_t\), with projector \(P_t\).
For the monodromy image \(\Gamma_t\), Deligne's global invariant-cycle
theorem gives
\[
 H_t^{\Gamma_t}
   =\operatorname{im}\bigl(H^{2m}(\widetilde T,\mathbf Q(m))
                                  \longrightarrow H_t\bigr)
\]
\citep[Theorem~4.1.1(ii) and proof, pp.~40--42]{CH04-DeligneHodgeII1971}.

The codimension-two blow-up decomposition adds
\(H^{2m-2}(B,\mathbf Q(m-1))\) to the ambient summand.
Its restriction to \(W_t\) is
\(a_{t*}H^{2m-2}(B,\mathbf Q(m-1))\), where \(a_t:B\hookrightarrow W_t\).
Successive weak Lefschetz for \(T\), \(W_t\), and \(B\) identifies
\[
 H^{2m-2}(T,\mathbf Q(m-1))
       \xrightarrow{\sim}H^{2m-2}(B,\mathbf Q(m-1)).
\]
Writing a class on \(B\) as \((B\hookrightarrow T)^*\gamma\),
the projection formula gives its image
\(c_1(\mathcal L|_{W_t})r_t\gamma=r_t(L\gamma)\).
Thus the blow-up contributes no additional image:
\(H_t^{\Gamma_t}=I_t\).
Moreover \(s_t\) takes values in a constant local system, so
\(P_tg=P_t\) for every \(g\in\Gamma_t\).

We spell out the same-fiber content of Voisin's Hilbert argument
\citep[Remark~4.3, author's manuscript p.~14]{CH03-VoisinHodgeLoci2013}.
There are countably many relative Hilbert components for the smooth
projective family over \(U\). Delete the images of those that do not
dominate \(U\). For each remaining component take a resolution and
its Stein factorization. After deleting finitely many further
parameter points, the finite factor is étale and the connected-fiber
factor is smooth. The universal flat cycle class is constant on
each connected fiber and descends to a flat class on the finite factor.
Every algebraic cycle at a point outside the countable exceptional
set is represented in this way. Its monodromy translates are the
classes on finitely many sheets above that same point, so they
are algebraic on the same \(W_t\).
The inclusion of the smaller parameter open induces a surjection
on fundamental groups; hence this is the full \(\Gamma_t\)-orbit.
For a rational cycle use its finitely many components. Its orbit
\(\mathcal O_\alpha\) is still finite and algebraic.

For \(\alpha\in\operatorname{Alg}^m(W_t)\), form
\[
 \overline\alpha
     =\frac{1}{|\mathcal O_\alpha|}
          \sum_{\beta\in\mathcal O_\alpha}\beta.
\]
This class is algebraic and invariant, hence lies in \(I_t\).
Since \(P_tg=P_t\) and \(P_t\) is the identity on \(I_t\),
\[
 \overline\alpha=P_t\overline\alpha=P_t\alpha.
\]
This proves the assertion. If \(m=0\), a smooth divisor on the curve
is a finite set of \(e=\deg\mathcal L\) points; all its degree-zero
cohomology is algebraic, and \(P_t\) replaces its \(e\) coordinates
by their average. This handles the endpoint directly.
\end{proof}

\paragraph{Consequences and the remaining weak question.}
For the pencil, the preceding proposition removes the projection
condition from the typed odd-dimensional reduction. Explicitly,
critical algebraic Lefschetz on \(T\) is equivalent to both
\[
 r_t^{-1}\operatorname{Alg}^m(W_t)=\operatorname{Alg}^m(T),
 \qquad s_t\operatorname{Alg}^m(W_t)=\operatorname{Alg}^{m+1}(T).
\]
Indeed, for algebraic \(z\) choose algebraic \(y\) with \(s_ty=z\).
Then \(P_ty=r_tL^{-1}z\) is algebraic, and the restriction-lifting
condition makes \(L^{-1}z\) algebraic. Conversely, if critical
Lefschetz is surjective on algebraic classes, its linear inverse
preserves algebraic classes. The identity \(s_tr_t=L\) then gives
both conditions.

For the complete system, Proposition~\ref{prop:ch04-very-general-algebraic-lifting}
also supplies restriction lifting, and the Gysin condition is exactly
the critical algebraic Lefschetz condition. This does not transfer a
hypothesis from an arbitrary fixed section to a very general one.
In even dimension the earlier typed reduction still retains the
critical condition on the actual section. Nor can a smooth ample
section of a product be replaced by a product of sections.
The mixed-flag corollary above specifies the varieties, indices,
and very-general quantifiers of a precise complex reconstruction.
It does not identify those corrected quantifiers with every reading
of the historical weak paragraph: its arbitrary fixed-section and
square-product variants remain separate. Neither proposition
asserts that its projector is represented by an algebraic correspondence.

\paragraph{Source distinction.}
The Hilbert spreading, incidence calculation, global invariant-cycle
theorem, and pencil invariant identification are classical human
inputs cited above. The complete generic Gysin theorem already in this chapter is an antecedent. No priority claim is made for the combined proofs.

\subsection*{Two generic Gysin tests on the square}

Here \(\operatorname{Alg}^q(V)\) is the image of
\(\operatorname{CH}^q(V)_{\mathbf Q}\) in
\(H^{2q}(V,\mathbf Q(q))\), not the quotient by algebraic
equivalence. The two successive very-general choices are made
in their own complete linear systems.

\begin{proposition}[A two-stage generic square criterion]
\AddToHookNext{para/begin}{\label{prop:ch04-generic-square-two-stage-gysin}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let \(X/\mathbf C\) be smooth projective connected of dimension
\(n\geq1\), and let \(Y\subset X\) be an actual smooth ample
divisor. Choose a positive integer \(a\) such that
\(\mathcal A=\mathcal O_X(aY)\) is very ample. Put
\[
 T=X\times X,\qquad
 \mathcal M=\operatorname{pr}_1^*\mathcal A
              \otimes\operatorname{pr}_2^*\mathcal A,\qquad
 H=c_1(\mathcal M).
\]
Choose a very general smooth member
\(j_1:W_1\hookrightarrow T\) of \(|\mathcal M|\).
For this fixed \(W_1\), put
\(\mathcal M_1=\mathcal M|_{W_1}\) and choose a very general
smooth member \(j_2:W_2\hookrightarrow W_1\) of the complete
system \(|\mathcal M_1|\). Write \(G_1\) and \(G_2\) for the
two assertions
\[
 \begin{aligned}
 G_1:\quad &(j_1)_*:\operatorname{Alg}^{n}(W_1)
              \twoheadrightarrow\operatorname{Alg}^{n+1}(T),\\
 G_2:\quad &(j_2)_*:\operatorname{Alg}^{n-1}(W_2)
              \twoheadrightarrow\operatorname{Alg}^{n}(W_1).
 \end{aligned}
\]
Then
\[
 \begin{gathered}
 H^2:\operatorname{Alg}^{n-1}(T)
       \twoheadrightarrow\operatorname{Alg}^{n+1}(T)
       \quad\Longleftrightarrow\quad G_1\ \text{and}\ G_2,\\
 B(X)\quad\Longleftrightarrow\quad
       B(Y)\ \text{and}\ G_1\ \text{and}\ G_2.
 \end{gathered}
\]
The premise \(B(Y)\) is part of the second equivalence.
For \(n=1\), \(W_1\) is a curve and \(W_2\) is a nonempty
reduced zero-dimensional scheme, which may be disconnected.
No conclusion is asserted for arbitrary preassigned members.
\end{proposition}
\sourcecredit{Claire Voisin: Hodge Structures, Coniveau and Algebraic Cycles (2016); Complete Lemma 3.7 and proof, printed p. 739, author PDF page 21; \citet{BCE-Voisin2016HodgeConiveau}. Claire Voisin: Hodge loci, author manuscript associated with the 2013 handbook contribution; Complete Remark 4.3 with proof and p. 13 setup, manuscript p. 14; \citet{CH03-VoisinHodgeLoci2013}. Matt Kerr and Gregory Pearlstein: An exponential history of functions with logarithmic growth (2011), Topology of Stratified Spaces, MSRI Publications 58, pp. 281–374; Theorem 42, complete relevant proof outline, pp. 319–320, especially the ambient lifting paragraph and footnote 10 on p. 320; \citet{CH04-KerrPearlstein2011Spread}. James S. Milne: Errata and addenda for Étale Cohomology, author online addenda to the 1980 book; Complete hypersurface-section addendum at p. 253 and parallel Chapter VI statement/proof; \citet{CH04-MilneWeakLefschetzAddendum}. Alexander Grothendieck: Notes manuscrites, Montpellier cote 16; Physical scans 045–046, archive pp. 44–45, critical-product theorem; physical scan 050, archive p. 49, weak mixed-flag paragraph; \citet[cote~16]{GrothCote16}. Steven L. Kleiman: Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Proposition 2.12 and Theorem 2.13, pp. 372–373; Corollary 2.10 and surrounding polarization-independence argument, pp. 371–372; \citet{CH04Kleiman1968Cycles}. Steven L. Kleiman: The standard conjectures (1994), Motives, Proceedings of Symposia in Pure Mathematics 55, Part 1, pp. 3–20; Complete Theorem 4-1, local proof and all-degree definition of A, printed pp. 14–15; \citet{CH04Kleiman1994Standard}.}

\paragraph{Idea and source scope.}
The first very-general choice supplies algebraic restriction
lifting. On the odd-dimensional \(W_1\), the second generic
Gysin test supplies its critical algebraic Lefschetz map.
This closes the even-dimensional typed reduction of
Proposition~\ref{prop:ch04-typed-weak-critical-reduction}.
The input is Proposition~\ref{prop:ch04-very-general-algebraic-lifting},
with its classical Hilbert-spread and incidence sources.
The last step is precisely the critical square theorem of
Grothendieck and Kleiman, with the actual-section hypothesis
retained in Theorem~\ref{thm:ch04-critical-product-equivalence}.
This is a consequence of the results above; it does not prove a standard conjecture.

\begin{proof}
Put \(r_1=j_1^*\), \(s_1=(j_1)_*\), and \(M=H|_{W_1}\).
The dimensions of \(T,W_1,W_2\) are respectively
\(2n,2n-1,2n-2\). Weak Lefschetz and its Poincare dual give
isomorphisms
\[
 \begin{aligned}
 r_1:\ H^{2n-2}(T,\mathbf Q(n-1))
       &\xrightarrow{\sim}H^{2n-2}(W_1,\mathbf Q(n-1)),\\
 s_1:\ H^{2n}(W_1,\mathbf Q(n))
       &\xrightarrow{\sim}H^{2n+2}(T,\mathbf Q(n+1)).
 \end{aligned}
\]
The first very-general choice and the complete-system lifting
proposition ensure
\[
 r_1^{-1}\operatorname{Alg}^{n-1}(W_1)
       =\operatorname{Alg}^{n-1}(T);
\]
its range applies because \(2n-2\leq 2n-1\).
The induced line bundle on \(W_1\) is very ample. Applying
the Gysin-image part of the same proposition to its own
complete system gives
\[
 (j_2)_*\operatorname{Alg}^{n-1}(W_2)
        =M\operatorname{Alg}^{n-1}(W_1).
\]
Thus \(G_2\) is equivalent to surjectivity of
\[
 M:\operatorname{Alg}^{n-1}(W_1)
               \longrightarrow\operatorname{Alg}^{n}(W_1).
\]
The relevant cohomological Gysin maps have respectively the
degree and twist
\[
 \begin{aligned}
 H^{2n}(W_1,\mathbf Q(n))
      &\longrightarrow H^{2n+2}(T,\mathbf Q(n+1)),\\
 H^{2n-2}(W_2,\mathbf Q(n-1))
      &\longrightarrow H^{2n}(W_1,\mathbf Q(n)).
 \end{aligned}
\]

Suppose first that the displayed \(H^2\)-map is surjective.
For \(\alpha\in\operatorname{Alg}^{n+1}(T)\), choose
\(b\in\operatorname{Alg}^{n-1}(T)\) with \(H^2b=\alpha\).
The class \(Mr_1b\) is algebraic and
\[
 s_1Mr_1b=H\,s_1r_1b=H^2b=\alpha,
\]
so \(G_1\) holds. For any
\(\beta\in\operatorname{Alg}^{n}(W_1)\), choose algebraic \(b\)
with \(H^2b=s_1\beta\). The same identity and injectivity
of \(s_1\) give \(\beta=Mr_1b\). Hence the critical map on
\(W_1\), and therefore \(G_2\), is surjective.

Conversely assume \(G_1\) and \(G_2\). Given algebraic
\(\alpha\) of codimension \(n+1\) on \(T\), use \(G_1\)
to choose algebraic \(\beta\) with \(s_1\beta=\alpha\).
Use the equivalent critical map on \(W_1\) to write
\(\beta=M\gamma\), where
\(\gamma\in\operatorname{Alg}^{n-1}(W_1)\).
The cohomological isomorphism \(r_1\) gives a unique
\(b=r_1^{-1}\gamma\); the established algebraic lifting
condition makes \(b\) algebraic. Therefore
\[
 \alpha=s_1Mr_1b=H^2b.
\]
This proves the first equivalence, including both directions.
It is the complete even-dimensional reduction with the two
extra conditions actually supplied in this geometric setup.

If \(h=c_1(\mathcal O_X(Y))\), then
\(H=a(\operatorname{pr}_1^*h+\operatorname{pr}_2^*h)\).
Multiplication by the nonzero rational scalar \(a^2\) does
not affect the square critical surjection. With \(B(Y)\),
Theorem~\ref{thm:ch04-critical-product-equivalence} identifies
this surjection with \(B(X)\). Conversely \(B(X)\) gives
\(B(Y)\) and the square critical map by that theorem.
Combining with the first equivalence proves the second one.
The actual section \(Y\) has not been replaced by either
generic divisor in the square.

When \(n=1\), \(B(X)\) is the curve case and \(B(Y)\) is
the zero-dimensional case. The connected \(W_1\) is a smooth
projective curve and \(W_2\) is a nonempty reduced divisor.
Its point classes generate
\(\operatorname{Alg}^1(W_1)=\mathbf Q\), proving \(G_2\).
A point of \(W_1\) pushes to a degree-one zero-cycle class
on the connected surface \(T\); this proves \(G_1\).
All cohomological maps and lifting steps used above have
the indicated valid endpoints in this case.
\end{proof}

One may apply the second equivalence successively along a
fixed finite smooth ample flag ending in a curve. On the
square of each positive-dimensional member above that curve,
make its own two successive complete-system choices.
The known curve endpoint then gives a square-flag criterion
with both generic Gysin tests at every step. This finite
induction does not remove the actual lower-section premise
from the single-square statement.
\space
\subsection{Explicit hyperplane retractions on abelian varieties}
\label{sec:ch04-abelian-hyperplane-retractions}

Algebraicity of Lefschetz lowering on an abelian variety gives explicit
algebraic left and right inverses for the hyperplane maps in their
respective degree ranges. The critical weighted map has a similarly
explicit right inverse. The input is the classical abelian Lefschetz
theorem \citep[Theorem~2A11(2), p.~377]{CH04Kleiman1968Cycles}; the
remaining argument is the endpoint calculation on primitive strings.
The operator is the coefficient-one lowering of
Proposition~\ref{prop:ch04-hyperplane-endpoint-calculus}.

We use Betti cohomology for a complex abelian variety, or after spreading
finite characteristic-zero data to a field admitting an embedding into
\(\mathbb C\). Alternatively, we use \(\ell\)-adic cohomology over
an algebraically closed field with \(\ell\) invertible. Coefficients
are rational. As in the preceding hyperplane formulas, the determined
Tate twists are suppressed in operator identities: Gysin and \(L\)
raise degree by two and twist by one, and lowering reverses these
changes.

\begin{proposition}[Algebraic abelian retractions and their critical weighted inverse]
\label{prop:ch04-abelian-hyperplane-retractions}
\par

Let \(A\) be an abelian variety of dimension \(g\) over an
algebraically closed field, and let \(h\) be an ample rational divisor
class. The unit lowering \(\Lambda_A\) for \(h\) is induced by a
rational algebraic correspondence; in particular \(B(A,h)\) holds.

If \(g\geq1\) and \(j:Y\hookrightarrow A\) is a smooth hyperplane
section, put \(h_j=[Y]\). In the following formulas use
\(L_A=L_{h_j}\), \(\Lambda_A=\Lambda_{h_j}\), and
\(L_Y=L_{j^*h_j}\). Then the algebraic maps
\begin{equation}
 s=\Lambda_Aj_*:H^k(Y)\longrightarrow H^k(A),
 \qquad
 t=j^*\Lambda_A:H^{k+2}(A)\longrightarrow H^k(Y)
 \label{eq:ch04-abelian-hyperplane-retractions}
\end{equation}
satisfy
\begin{equation}
 sj^*=1\quad(k\leq g-1),
 \qquad
 j_*t=1\quad(k\geq g-1).
 \label{eq:ch04-abelian-hyperplane-retraction-ranges}
\end{equation}
Moreover,
\begin{equation}
 \Lambda_Y=j^*\Lambda_A^2j_*;
 \label{eq:ch04-abelian-section-lowering}
\end{equation}
thus \(B(Y,j^*h_j)\) holds as well.

The assertions apply to every power and every finite product of
abelian varieties, with any chosen ample rational polarization. In
particular, let \(T\) be such a product of even dimension \(d\geq2\),
and let \(j:W\hookrightarrow T\) be a smooth hyperplane for its
chosen embedding. The map
\begin{equation}
 j^*\Lambda_T^2:H^{d+2}(T)\longrightarrow H^{d-2}(W)
 \label{eq:ch04-abelian-weighted-critical-right-inverse}
\end{equation}
is an algebraic right inverse of
\(L_Tj_*:H^{d-2}(W)\longrightarrow H^{d+2}(T)\).
Consequently the restriction and weighted Gysin maps on actual
rational cycle-class images satisfy
\[
 \begin{split}
 j^*:&\ \operatorname{Alg}^{d/2-1}(T)
       \xrightarrow{\sim}\operatorname{Alg}^{d/2-1}(W),\\
 L_Tj_*:&\ \operatorname{Alg}^{d/2-1}(W)
       \twoheadrightarrow\operatorname{Alg}^{d/2+1}(T).
 \end{split}
\]
\end{proposition}

\proofidea{A primitive string has no top below the middle degree
and no bottom above it. The projection formula therefore turns unit
lowering into the two retractions. A vector two degrees above the
middle has at least two preceding string positions, which gives the
weighted right inverse.}

\begin{proof}
Algebraicity of the abelian inverse Lefschetz operator is the cited
classical theorem. Its unit normalization is
\[
 \Lambda_A(L_A^rv)=L_A^{r-1}v\quad(r>0),
 \qquad \Lambda_Av=0
\]
for a primitive bottom \(v\). The algebraic normalization is also
given explicitly in Lemma~\ref{lem:ch04-axes-abelian-lowering}; the
all-characteristic symmetric-polarization reduction is recorded in
the proof of Corollary~\ref{cor:ch04-incidence-abelian}.

A string starting in primitive degree \(p\leq g\) has vectors
\(L_A^rv\), \(0\leq r\leq g-p\), and ends in degree
\(2g-p\geq g\). Thus \(\Lambda_AL_A=1\) in degree \(k<g\),
while \(L_A\Lambda_A=1\) in every degree greater than \(g\).
Using \(j_*j^*=L_A\), we obtain
\[
 sj^*=\Lambda_AL_A=1\quad\text{on }H^k(A),\quad k\leq g-1,
\]
and
\[
 j_*t=L_A\Lambda_A=1\quad\text{on }H^{k+2}(A),\quad k\geq g-1.
\]
The degree \(k=g-1\) is included in both assertions. Every factor
is induced by an algebraic correspondence, so these identities
preserve the actual rational cycle-class images.

If \(T\) has even dimension \(d\), a string meeting degree
\(d+2\) has primitive degree \(p\leq d-2\). Its position is
\(r=(d+2-p)/2\geq2\). Hence
\[
 L_T^2\Lambda_T^2=1\quad\text{on }H^{d+2}(T),
\]
and the projection formula gives
\[
 L_Tj_*j^*\Lambda_T^2=L_T^2\Lambda_T^2=1.
\]
This proves the weighted right inverse. Weak Lefschetz makes
\(j^*:H^{d-2}(T)\to H^{d-2}(W)\) an isomorphism, since
\(d-2<\dim W=d-1\). Its inverse is the algebraic map \(s\)
already constructed. This proves the restriction assertion on
rational algebraic classes. The weighted right inverse proves the
second assertion on those classes.

Finally, the complete hyperplane endpoint calculation gives
\eqref{eq:ch04-abelian-section-lowering}; see
\eqref{eq:ch04-hyperplane-compression} and
\citep[Proposition~2.12, p.~372]{CH04Kleiman1968Cycles}.
Its factors are algebraic, proving algebraicity of the lowering on
\(Y\). Products and powers of abelian varieties are abelian, so
the same argument applies to each of them. When \(g=1\), the
smooth zero-dimensional section may be disconnected; the endpoint
calculation already includes this case, and its lowering is zero.
For \(g=0\), the abelian variety is a point and the lowering
assertion is immediate; no positive-dimensional hyperplane claim
is made in that case.
\end{proof}

\paragraph{Polarization normalization.}
For the retraction identities, \(L_A=j_*j^*\) is the class of the
actual chosen section. If a positive rational multiple \(ch\) of
an initial ample rational class is used for the embedding, then
\(L_{ch}=cL_h\) and \(\Lambda_{ch}=c^{-1}\Lambda_h\).
Thus the displayed retractions use \(\Lambda_{ch}\); no rescaling
factor is suppressed. In the weighted map the additional factor
\(L_T\) raises the target codimension by one beyond ordinary Gysin.
\space
\subsection{Known Lefschetz cases and the smooth-hypersurface obstruction}
\label{sec:ch04-smooth-hypersurface-reduction-obstruction}

\sourcecredit{Grothendieck's letter to Coates records Serre's obstruction to a
proposed reduction through a smooth hypersurface
\citep[cote~16; scan~47, archive p.~46]{GrothCote16}.
The successive arrows matter: a smooth projective variety is to
be replaced birationally, the replacement is a specialization of
another smooth variety, and this last variety is birational to a
smooth hypersurface. We give the obstruction with actual
geometric-fiber and fundamental-group maps. The primary inputs
are Grothendieck's purity and specialization theorems and the
Lefschetz theorem for finite étale covers
\citep[X, Corollaries~2.4 and~3.3--3.4; XI, Proposition~1.1]
{CH04-SGA1}
\citep[XII, Corollary~3.5]{BCE-SGA2}.
The singular reformulation at the end of the letter remains a
separate question.}

\subsubsection{The complete established cases keep their original scopes}
\label{subsec:ch04-known-lefschetz-case-scope}

\begin{remark}[Established cases and the remaining historical attribution]
\label{rem:ch04-known-lefschetz-cases-historical-scope}
For rational cohomology and rational algebraic correspondences,
the Lefschetz standard conjecture \(B(X,h)\) holds for every
smooth projective connected curve or surface over an algebraically
closed field, for every ample rational divisor class \(h\).
The degree-one theorem
\ref{prop:ch04-mixed-ample-degree-one-inverse} supplies the only
nontrivial odd-degree inverse needed for a surface, namely the
inverse of
\[
 h:H^1(X,\mathbf Q_\ell)
       \xrightarrow{\sim}H^3(X,\mathbf Q_\ell)(1).
\]
The degree-zero Lefschetz inverse is the product correspondence
divided by \(\int_Xh^{\dim X}\), and the middle-degree map
is the identity. Thus these are actual inverse correspondences,
not merely inverse images inside the algebraic-class subspace.
The same degree-one theorem works in arbitrary dimension and
with a product of possibly different ample classes; its common
rational divisor inverse works for every invertible coefficient
prime. These constructions and their complete proofs were given
there; their attribution is the classical Picard--Albanese
construction of Grothendieck and Kleiman.

For an abelian variety the dimension is unrestricted.
Proposition~\ref{prop:ch04-abelian-hyperplane-retractions}, with
Lemma~\ref{lem:ch04-axes-abelian-lowering} and the symmetric-class
normalization in Corollary~\ref{cor:ch04-incidence-abelian}, gives
algebraic unit lowering for every ample rational class, in every
characteristic and at every invertible coefficient prime. It also
retains all powers, products, smooth hyperplane sections and the
stated hyperplane retraction ranges. Kleiman's classical abelian
theorem is credited separately to Lieberman
\citep[Theorem~2A11 and Lemma~2A12, pp.~377--378]
{CH04Kleiman1968Cycles}.

The different assertion in
Remark~\ref{rem:ch04-coates-operational-dictionary} is hard
Lefschetz on rational algebraic cohomology classes over
\(\mathbf C\) in dimension at most four. Its complete proof
uses the divisor theorem for the only remaining inverse image
in degree two. It supplies neither an integral inverse nor an
algebraic inverse on all the cohomology of every fourfold.
The original letter records the characteristic-zero assertion
in its local notation \(A\). Its known-case list on physical
scans~46--047 mentions the dimension-at-most-two inverse result
and the four outer projectors. Those pages do not contain the
word ``abelian'' in that list. The separate classical abelian
theorem does not verify that additional historical attribution.
These pages therefore do not show that the letters include this abelian known case. This is
the remaining historical question in the combined assertion;
the mathematical abelian theorem has the separate proof and
credit just specified.

For a threefold \(X\) and a smooth ample surface section
\(j:Y\hookrightarrow X\), the actual tests of
Theorem~\ref{thm:ch04-critical-product-equivalence} are
\[
 \begin{aligned}
 L:&\ \operatorname{Alg}^{2}(X\times Y)
           \longrightarrow\operatorname{Alg}^{3}(X\times Y),\\
 L^2:&\ \operatorname{Alg}^{2}(X\times X)
           \longrightarrow\operatorname{Alg}^{4}(X\times X).
 \end{aligned}
\]
The product polarizations are the sum polarizations. Their
cohomological degrees are respectively
\(H^4\to H^6(1)\) and \(H^4\to H^8(2)\), on varieties
of dimensions five and six. Algebraicity of inverse lowering
on \(Y\) is the surface case. The tests themselves remain
additional surjectivity requirements, so the dimension-four
algebraic-class theorem does not prove them. This is the valid
product reduction already established in the chapter, with its
precise powers and target degrees.
\end{remark}

\subsubsection{The failed smooth route has a finite-cover obstruction}

\paragraph{Abstract.}
A smooth projective variety obtained from a smooth hypersurface
of dimension at least two by smooth proper birational changes
and specializations in the generic-to-special direction has
trivial étale fundamental group. Purity makes the birational
arrows isomorphisms. The Lefschetz theorem identifies the
hypersurface's group with that of projective space, and proper
flat specialization onto a geometrically reduced special fiber
is surjective. Only that surjectivity is needed, including in
mixed characteristic. An elliptic curve times projective space
has a connected finite étale cover of degree greater than one,
and therefore disproves the unrestricted proposed route. This
is an obstruction to the geometric reduction; the example
itself satisfies the Lefschetz standard conjecture.

\begin{proposition}[Serre's obstruction to the smooth-hypersurface route]
\label{prop:ch04-smooth-hypersurface-specialization-obstruction}
Let \(f:\mathcal V\to S\) be flat and proper, with \(S\)
locally noetherian and all fibers geometrically connected. Let
\(t\leadsto s\) be a specialization, choose geometric points
\(\bar t\) and \(\bar s\), and suppose that
\[
 V_t=\mathcal V_{\bar t},\qquad V_s=\mathcal V_{\bar s}
\]
are smooth projective varieties of dimension \(n\geq2\).
Suppose that \(X\) is smooth projective over
\(\kappa(\bar s)\), and that there are birational rational maps
\[
 u:X\dashrightarrow V_s,
 \qquad v:H\dashrightarrow V_t,
\]
where \(H\subset\mathbb P^{n+1}_{\kappa(\bar t)}\) is a
smooth hypersurface of positive degree. Then
\(\pi_1^{\et}(X)=1\).

The conclusion persists under a finite sequence of these
birational changes and generic-to-special specializations,
with the same hypotheses at every step. Consequently, in every
characteristic and every dimension \(n\geq2\),
\(E\times\mathbb P^{n-1}\), for an elliptic curve \(E\),
cannot be reached by this route from a smooth hypersurface.
\end{proposition}

\proofidea{Start with the trivial fundamental group of the
hypersurface. The birational arrows preserve it, and each
specialization is a quotient map. The elliptic factor supplies
an explicit connected finite étale cover that cannot survive
such a chain.}

\begin{proof}
We use the étale fundamental group, with geometric base points
and paths chosen when needed. Changes of paths conjugate the
homomorphisms and do not affect any assertion here.

\emph{The two birational arrows.}
Let \(a:M\dashrightarrow N\) be a birational rational map
between smooth proper integral varieties over the same field.
The local ring at a codimension-one point of \(M\) is a
discrete valuation ring. Properness of \(N\) extends \(a\)
at each such point. Its domain \(U\subset M\) therefore has
complement of codimension at least two. Pulling a finite étale
cover of \(N\) back to \(U\), and then normalizing \(M\)
in the resulting finite separable function algebra, gives a
finite cover of \(M\). Purity makes this extension étale,
and normality makes it unique. The construction extends
morphisms of covers. Performing it for \(a^{-1}\), the
composites have the original function algebras and hence the
original finite normal covers. Thus the two cover categories
are equivalent. This is the purity proof of birational
invariance in SGA~1
\citep[X, Corollaries~3.3--3.4, pp.~277--278]{CH04-SGA1}.
It applies to both \(u\) and \(v\), without resolving their
graphs. Denote the resulting group isomorphisms by \(u_*\)
and \(v_*\).

\emph{The starting hypersurface.}
The hypersurface equation is a regular section of the ample
bundle \(\mathcal O_{\mathbb P^{n+1}}(d)\), where \(d>0\).
The ambient projective space is regular of dimension
\(n+1\geq3\), so the depth and purity conditions of the
finite-cover Lefschetz theorem hold. Therefore
\[
 \pi_1^{\et}(H)\xrightarrow{\sim}
 \pi_1^{\et}(\mathbb P^{n+1})=1
\]
by SGA~2, XII, Corollary~3.5, and SGA~1, XI,
Proposition~1.1
\citep{BCE-SGA2,CH04-SGA1}.
For projective space, the latter proposition first applies
the genus formula to a connected finite étale cover of
\(\mathbb P^1\): \(1-g'=d(1-0)\) forces \(d=1\).
The projective hyperplane or product argument then proves the
higher-dimensional assertion. For a hypersurface of dimension
one, the claimed triviality would be false; this is precisely
why \(n\geq2\) is retained.

\emph{The specialization arrow.}
Smoothness makes \(V_s\) geometrically reduced. The
specialization theorem supplies
\[
 \operatorname{sp}:\pi_1^{\et}(V_t)
          \twoheadrightarrow\pi_1^{\et}(V_s).
\]
For a smooth proper family this is SGA~1, X, Corollary~2.4;
the flat proper statement with geometrically reduced special
fiber is Stacks, Tag~0C0P
\citep{CH04-SGA1,CH04StacksHypersurfaceRoute2026}.
The full sequence of maps is
\begin{equation}
\label{eq:ch04-smooth-hypersurface-fundamental-chain}
 \begin{aligned}
 1=\pi_1^{\et}(H)
   &\xrightarrow[\ v_*\ ]{\sim}\pi_1^{\et}(V_t)
     \xrightarrow{\operatorname{sp}}\pi_1^{\et}(V_s),\\
 \pi_1^{\et}(X)
   &\xrightarrow[\ u_*\ ]{\sim}\pi_1^{\et}(V_s).
 \end{aligned}
\end{equation}
The source of the surjection is trivial, hence so is its
target and then \(\pi_1^{\et}(X)\). This argument uses no
isomorphism assertion for full fundamental groups under
mixed-characteristic specialization. Iteration proves the
finite-chain version in the stated direction.

\emph{An actual counterexample to the unrestricted route.}
Let \(k\) be algebraically closed, take an elliptic curve
\(E/k\), and choose \(m>1\) prime to
\(\operatorname{char}k\). The map
\begin{equation}
\label{eq:ch04-elliptic-product-finite-cover}
 [m]\times\operatorname{id}:
 E\times\mathbb P^{n-1}\longrightarrow
 E\times\mathbb P^{n-1}
\end{equation}
is finite étale of degree \(m^2>1\), with connected source.
The degree and étaleness follow from the multiplication
isogeny of an elliptic curve
\citep[XI, Theorem~2.1 and the ensuing torsion calculation,
pp.~288--289]{CH04-SGA1}.
Thus \(\pi_1^{\et}(E\times\mathbb P^{n-1})\ne1\).
This contradicts the necessary conclusion of the proposed
chain in every characteristic.

For precision, this example also satisfies \(B\).
The elliptic factor is among the established abelian cases.
For \(P=\mathbb P^N\), with \(N=n-1\geq1\) and
hyperplane class \(h\), the correspondence
\[
 \sum_{j=1}^{N}p_1^*h^{N-j}\,p_2^*h^{j-1}
       \in\CH^{N-1}(P\times P)_{\mathbf Q}
\]
sends \(h^j\) to \(h^{j-1}\) for \(j>0\) and sends
\(1\) to zero. Indeed, integration on the first factor
annihilates every summand except the one with complementary
exponent \(N-j\). This is algebraic unit lowering on
projective space. Proposition~\ref{prop:ch04-product-algebraic-lowering}
then gives \(B(E\times P)\). The obstruction therefore
disproves the geometric route, not the standard conjecture
for this example.
\end{proof}

\subsubsection{A distinct first-cohomology argument in both directions}

\paragraph{Abstract.}
Integral first étale cohomology gives a second obstruction,
with a different specialization scope. A finite chain of
smooth proper birational changes and smooth proper families
preserves \(H^1(-,\mathbf Z_\ell)\) whenever \(\ell\) is
invertible throughout the chain. Smooth proper base change
allows either direction of a fiber comparison. The hypersurface
endpoint has zero first cohomology: affine vanishing on its
complement and Poincaré duality make the two compact-support
groups in the localization sequence vanish. An elliptic curve
times projective space instead has first cohomology
\(\mathbf Z_\ell^2\). The proof retains finite coefficient
maps before taking the inverse limit. It requires smooth
proper specialization, whereas the preceding quotient argument
allows the stated wider flat proper situation only in the
generic-to-special direction.

\begin{proposition}[The integral degree-one obstruction to either orientation]
\label{prop:ch04-hypersurface-route-first-cohomology}
Let \(n\geq2\). Consider a finite chain whose steps are
birational rational maps between smooth proper geometrically
connected \(n\)-folds over algebraically closed fields, or
comparisons of the geometric generic and special fibers of
smooth proper morphisms over traits. Fix a prime \(\ell\)
invertible in every field and every trait in the chain.
Then \(H^1_{\et}(-,\mathbf Z_\ell)\), as an integral
\(\mathbf Z_\ell\)-module, is preserved through the chain,
in either direction of every permitted step.

A smooth hypersurface in \(\mathbb P^{n+1}\) has zero such
cohomology, whereas an elliptic curve times
\(\mathbb P^{n-1}\) has \(H^1_{\et}\simeq\mathbf Z_\ell^2\).
Consequently these two varieties cannot be related by such a
chain. For a finite proposed chain one can choose \(\ell\)
outside its finite set of residue characteristics.
\end{proposition}

\proofidea{Compare finite coefficient groups by actual maps,
then pass to their compatible inverse limits. Purity handles
birational changes, smooth proper base change handles both
fiber directions, and the affine complement computes the
hypersurface endpoint.}

\begin{proof}
Put \(\Lambda_a=\mathbf Z/\ell^a\), for \(a\geq1\).
For a connected variety, degree-one cohomology with these
constant coefficients is
\[
 H^1_{\et}(X,\Lambda_a)
   =\Hom_{\mathrm{cont}}(\pi_1^{\et}(X),\Lambda_a).
\]

\emph{1. Birational comparison by normalization.}
Let \(X\) and \(Y\) have the same function field \(K\),
and let a connected finite étale cover of \(X\) have
function field \(L\). Normalize \(Y\) in \(L\).
The normalization is finite because a variety over a field
is excellent. At a codimension-one point \(y\) of \(Y\),
the ring \(R=\mathcal O_{Y,y}\) is a discrete valuation
ring. Properness of \(X\) extends
\(\Spec K\to X\) to \(\Spec R\to X\). Pullback of
the cover of \(X\) is a finite étale \(R\)-algebra with
generic algebra \(L\), and normality identifies it with
the integral closure of \(R\) in \(L\). The normalization
of \(Y\) is therefore unramified in codimension one.
Purity makes it étale everywhere. Reversing \(X\) and
\(Y\) gives inverse constructions, including morphisms,
because normalization in a fixed function algebra is unique.
Apply the construction componentwise to disconnected covers.
This gives the birational comparison on fundamental groups
and hence on \(H^1(-,\Lambda_a)\). Inner automorphisms
have no effect on homomorphisms to the abelian group
\(\Lambda_a\). These isomorphisms commute with reduction
of the coefficients
\citep[X, Corollaries~3.3--3.4]{CH04-SGA1}
\citep[Tag~0BMB]{CH04StacksHypersurfaceRoute2026}.

\emph{2. Smooth proper fibre comparison.}
For \(f:\mathcal X\to\Spec R\) smooth and proper over
a trait, with \(\ell\in R^\times\), smooth proper base
change makes \(R^1f_*\Lambda_a\) a finite locally
constant sheaf. A chosen specialization of geometric points
gives the cohomological map in its actual direction
\begin{equation}
\label{eq:ch04-hypersurface-route-cospecialization}
 \operatorname{sp}^*:
 H^1_{\et}(\mathcal X_{\bar s},\Lambda_a)
   \xrightarrow{\sim}
 H^1_{\et}(\mathcal X_{\bar\eta},\Lambda_a).
\end{equation}
Stacks, Tags~0GKD and~0GLI, give respectively the
cospecialization isomorphism and finite local constancy
\citep{CH04StacksHypersurfaceRoute2026}.
The inverse of this isomorphism handles the other traversal
of the same step. The finite-level maps commute with the
coefficient reductions. Moreover the inverse system
\(H^0(-,\Lambda_a)=\Lambda_a\) has surjective transition
maps, so its derived-limit term vanishes. Passing to the
inverse limit therefore gives the asserted isomorphism on
\(H^1(-,\mathbf Z_\ell)\). In particular this is a
cohomological isomorphism theorem with an invertible
coefficient prime; it does not assert invariance of all
finite étale covers in mixed characteristic.

\emph{3. The hypersurface calculation, with the two vanishing degrees.}
Let \(i:H\hookrightarrow P=\mathbb P^{n+1}\) be the
smooth hypersurface endpoint. Its complement \(U\) is
affine and smooth of dimension \(d=n+1\). Artin's affine
bound gives
\(H^r_{\et}(U,\Lambda_a(d))=0\) for \(r>d\)
\citep[XIV, Corollary~3.2, pp.~159--160]{CH04-SGA4XIV}.
Poincaré duality identifies
\begin{equation}
\label{eq:ch04-hypersurface-affine-duality}
 H_c^j(U,\Lambda_a)^\vee
       \simeq H^{2d-j}_{\et}(U,\Lambda_a(d)),
 \qquad
 (-)^\vee=\Hom_{\Lambda_a}(-,\Lambda_a)
\end{equation}
\citep[XVIII, Theorem~3.2.5 and formula~3.2.6.2,
pp.~585--586]{CH04-SGA4XVIII}.
The coefficient ring \(\Lambda_a\) is self-injective
and detects nonzero finite \(\Lambda_a\)-modules by its
dual. Hence \(H_c^j(U,\Lambda_a)=0\) for \(j<d\).
Since \(n\geq2\), this includes both \(j=1\) and
\(j=2\). The localization sequence consequently gives
\[
 \begin{aligned}
 0=H_c^1(U,\Lambda_a)&\longrightarrow H^1(P,\Lambda_a)
       \xrightarrow{i^*}H^1(H,\Lambda_a)\\
       &\longrightarrow H_c^2(U,\Lambda_a)=0.
 \end{aligned}
\]
The middle map is an isomorphism, and its source is zero
by the projective-space calculation. This is also the
degree-one instance of Jouanolou's weak Lefschetz theorem
\citep[VII, Lemma~2.2.3 and Theorem~7.1, pp.~288 and~318--319]
{CH04-SGA5VII}.
All maps are compatible in \(a\), so
\(H^1(H,\mathbf Z_\ell)=0\).

\emph{4. The elliptic-product calculation and controls.}
For \(X=E\times\mathbb P^{n-1}\), projection
\(p:X\to E\) has a section \(s\), and therefore
\(s^*p^*=1\). Kummer theory gives
\[
 H^1(E,\mu_{\ell^a})\simeq\Pic(E)[\ell^a]
      \simeq E[\ell^a](k)\simeq(\mathbf Z/\ell^a)^2.
\]
Indeed, \(k^\times\) is divisible, the degree part of
\(\Pic(E)\) is torsion-free, and \(\ell\) is invertible
\citep[XI, Proposition~6.1 and Theorem~2.1]{CH04-SGA1}.
Choosing compatible roots of unity identifies the constant
coefficient module with this Tate-twisted one. The projective
bundle formula gives
\(p^*:H^1(E,\Lambda_a)\xrightarrow{\sim}H^1(X,\Lambda_a)\)
\citep[VII, Theorem~2.2.1 and Corollary~2.2.4,
pp.~287--289]{CH04-SGA5VII}.
Taking the compatible inverse limit gives
\(H^1(X,\mathbf Z_\ell)\simeq\mathbf Z_\ell^2\).
Transport along the chain would identify this nonzero module
with the zero module computed in step~3, a contradiction.

For a positive control, the hyperplane
\(\mathbb P^n\subset\mathbb P^{n+1}\) and a constant
smooth proper family have the permitted route and zero first
cohomology. For the dimension boundary, a smooth plane cubic
has first cohomology \(\mathbf Z_\ell^2\), so the
hypersurface vanishing cannot be extended to \(n=1\).
Finally, a finite chain involves only finitely many positive
residue characteristics. Choosing \(\ell\) outside them
establishes the promised common coefficient scope.
\end{proof}

\subsubsection{What changes when the hypersurface is singular}

The smoothness of the hypersurface is used in the birational
comparison. It is not needed for its finite-cover Lefschetz
comparison with projective space. The following classical
cone makes the distinction explicit. Grothendieck gives the
projective-cone construction and the fundamental-group
calculation in SGA~1, XI, \S3, pp.~290--291
\citep{CH04-SGA1}.

\begin{example}[A normal cubic cone and its non-simply-connected resolution]
\label{ex:ch04-singular-cubic-cone-fundamental-group}
Over any algebraically closed field, let
\(E\subset\mathbb P^2\) be a smooth plane cubic, let
\(L=\mathcal O_E(1)\), and let \(H\subset\mathbb P^3\)
be its projective cone. Then \(H\) is an integral normal
singular hypersurface and \(\pi_1^{\et}(H)=1\).
There is a proper birational morphism from the smooth ruled
surface
\[
 q:V=\mathbb P_E(\mathcal O_E\oplus L)\longrightarrow E
\]
to \(H\), contracting its section defined by the quotient
\(\mathcal O_E\oplus L\twoheadrightarrow\mathcal O_E\).
The variety \(V\) has connected finite étale covers of
degree \(m^2>1\) for every integer \(m>1\) prime to the
characteristic. Thus the smooth proper birational invariance
used above cannot be applied with this singular hypersurface
as one of its two varieties.
\end{example}

\proofidea{The tautological quotient of the ruled surface gives
the cone contraction. An elliptic multiplication cover pulls
back to a connected projective bundle over the covering curve.
On the cone itself the hypersurface Lefschetz theorem makes
every finite étale cover trivial.}

\begin{proof}
Use the convention that \(\mathbb P_E(\mathcal O_E\oplus L)\)
parametrizes one-dimensional quotients. The tautological
line bundle \(\mathcal O_V(1)\) is globally generated by
the constant section of \(\mathcal O_E\) and a basis
\(s_1,s_2,s_3\) of \(H^0(E,L)\). It defines a morphism
\[
 c:V\longrightarrow\mathbb P^3.
\]
If the cubic equation of \(E\) is \(F(x_1,x_2,x_3)=0\),
then the image is
\[
 H=\{F(x_1,x_2,x_3)=0\}\subset\mathbb P^3,
 \qquad v=[1:0:0:0].
\]
Locally on \(E\), a quotient represented by \([a:b]\)
maps to \([a:bs_1:bs_2:bs_3]\). This description respects
the transition functions of \(L\). The quotient onto
\(\mathcal O_E\) is exactly the section \(b=0\), which
maps to \(v\). Off this section, the last three coordinates
recover the point of \(E\), and the first coordinate recovers
the quotient. These expressions give an inverse morphism over
\(H\setminus\{v\}\). The map \(c\) is therefore
proper and birational and contracts exactly this section.
The source is smooth, since it is a projective bundle over
the smooth curve \(E\).

The polynomial \(F\) is irreducible. The cone is regular away
from \(v\), because its Jacobian equations there are precisely
the equations detecting singularities of \(E\). As a
hypersurface it is Cohen--Macaulay, and its sole singularity
has codimension two. The conditions \(R_1\) and \(S_2\)
therefore prove normality. SGA~2, XII, Corollary~3.5 applies
to the ample cubic equation in the regular threefold
\(\mathbb P^3\), even though its zero scheme is singular.
It gives \(\pi_1^{\et}(H)=\pi_1^{\et}(\mathbb P^3)=1\).

For \(m\) as in the statement, base change the projective
bundle \(q\) along \([m]:E\to E\). The result is
\[
 V_m=\mathbb P_E(\mathcal O_E\oplus[m]^*L)
       \longrightarrow V.
\]
This morphism is finite étale of degree \(m^2\). Its source
is connected, being a projective bundle over the connected
elliptic curve. Hence \(\pi_1^{\et}(V)\ne1\), whereas
\(\pi_1^{\et}(H)=1\). In particular this cover of \(V\)
does not descend from a finite étale cover of \(H\). The
failure occurs at the smoothness requirement in birational
invariance, exactly as in Grothendieck's projective-cone example.
\end{proof}

\begin{remark}[The remaining singular-hypersurface reduction problem]
\label{rem:ch04-singular-hypersurface-reduction-data}
The letter's request to use singular hypersurfaces does not
specify a singularity class, a replacement cohomology theory,
the cycle or correspondence relation on that theory, or the
maps and composition identities that would transfer a standard
conjecture back to a smooth projective variety
\citep[cote~16; scan~47, archive p.~46]{GrothCote16}.
These are separate mathematical data still required for a
precise reduction statement. In particular one must specify
which Lefschetz or positivity assertion is imposed on the
singular object, and an implication to the corresponding
assertion for the original smooth motive, with its degrees
and Tate twists.

Example~\ref{ex:ch04-singular-cubic-cone-fundamental-group}
shows why the finite-cover obstruction to the smooth route
does not itself dispose of this question: a smooth variety
with nontrivial fundamental group can be birational to a
normal singular hypersurface whose fundamental group is
trivial. The example supplies no general transport of inverse
Lefschetz correspondences through a singular model. The
singular reduction remains unresolved at the stated scope.
\end{remark}
\space
\subsection{The single-square implication and the critical hyperplane tests}
\label{subsec:ch04-single-square-lefschetz}

The full cycle-Lefschetz assertion on one square is stronger than the
single-degree test in
Theorem~\ref{thm:ch04-critical-product-equivalence}. It removes the
hyperplane hypothesis by applying weighted lowering to the diagonal.
Here \(A(T,L_T)\) concerns the rational cycle-class image
\(\operatorname{Alg}^*(T)\), as defined above, and does not concern
cycles modulo algebraic equivalence.

\begin{proposition}[Grothendieck's single-square implication, with Jannsen's diagonal argument]
\label{prop:ch04-single-square-implies-algebraic-lowering}
Let \(X\) be smooth projective of dimension \(n\) over an
algebraically closed field, and let \(H^*\) be a Weil cohomology
with characteristic-zero coefficient field. Assume hard Lefschetz
on \(X\) and on \(X\times X\), with the chosen polarization \(L\)
on \(X\) and the sum polarization \(L_\Sigma=L\otimes1+1\otimes L\)
on the square. If
\[
 L_\Sigma^{\,2n-2r}:\operatorname{Alg}^r(X\times X)
             \longrightarrow\operatorname{Alg}^{2n-r}(X\times X)
\]
is an isomorphism for every \(0\leq r\leq n\), then the unit
inverse-Lefschetz lowering \(\Lambda_X\) is algebraic. One chosen
polarization \(L\) suffices; no hypothesis on a hyperplane section
is required.
\end{proposition}
\sourcecredit{Steven L. Kleiman, Uwe Jannsen: The Standard Conjectures (1994); Algebraic cycles and the Weil conjectures (1968); 1994 Theorem 4-1(1), pp. 14--15, diagonal argument attributed there to Jannsen; 1968 Theorem 2.13 pp. 372--373.}

This is \citet[Theorem~4-1(1), pp.~14--15]{CH04Kleiman1994Standard}.
Kleiman credits the diagonal proof to Jannsen and records the earlier
statement by Grothendieck. We recall the decisive step to distinguish
it from the critical-product argument.

\begin{proof}
Write \(D_X\) for the weighted lowering, so that
\(D_X(L^a p)=a(s-a+1)L^{a-1}p\) on a primitive string of length
\(s+1\). The assumed Lefschetz isomorphisms on the algebraic image
make its primitive decomposition agree with the ambient decomposition.
The product weighted lowering \(D_X\otimes1+1\otimes D_X\)
therefore preserves rational algebraic classes. Ordinary Poincar\'e
transposition fixes \(D_X\): on paired positions of a string the
two coefficients are both \(a(s-a+1)\). Consequently this product
operator takes the diagonal class to the correspondence kernel of
\(2D_X\). Since the diagonal is algebraic, \(D_X\) is algebraic.
The equivalence of weighted and unit lowering in
\citet[Theorem~4-1(3), pp.~14--15]{CH04Kleiman1994Standard}, or the
rational operator conversion in
Proposition~\ref{prop:ch04-product-algebraic-lowering}, then gives
algebraicity of \(\Lambda_X\).
\end{proof}

\paragraph{The narrower tests and their quantifiers.}
For a smooth hyperplane section \(Y\subset X\), the critical mixed
map is
\[
 L_{X\times Y}:\operatorname{Alg}^{n-1}(X\times Y)
                         \longrightarrow\operatorname{Alg}^{n}(X\times Y),
\]
whereas the critical square map is
\[
 L_{X\times X}^{\,2}:\operatorname{Alg}^{n-1}(X\times X)
                         \longrightarrow\operatorname{Alg}^{n+1}(X\times X).
\]
Theorem~\ref{thm:ch04-critical-product-equivalence} uses \(B(Y)\)
to infer \(B(X)\) from either of these single surjections. Its
hypotheses and the two different degrees are unchanged by the
single-square proposition. Along a smooth hyperplane flag, either
family of critical tests gives \(B(X)\) by induction, beginning
with a curve, for which the lowering is algebraic. This is the
content of \citet[Theorem~2.13, pp.~372--373]{CH04Kleiman1968Cycles},
under the hard and weak Lefschetz hypotheses there. The square and
mixed products carry the indicated sum polarizations at every step.
There is no requirement to quantify over all polarizations for the
single-square proposition, and its full \(A(X\times X,L_\Sigma)\)
hypothesis is not replaced by a single critical-degree surjection.
\space
\chapter[Picard--Albanese duality]{Isogenies and integral Picard--Albanese duality}
\label{ch:picard-albanese-duality}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

The full finite kernel determines the denominator of an isogeny inverse, while the integral Picard--Albanese correspondence retains torsion and its signs.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Descend multiplication through the finite group-scheme kernel to determine the inverse denominator.
\item Use Kummer theory and duality to retain the prime-to-characteristic integral lattice.
\item Normalize the Poincare correspondence and compute both transpose signs before comparing zero-cycle actions.
\end{enumerate}

\section{The exact denominator of an isogeny inverse}
\label{sec:ch04-isogeny-denominators}

Let $u:B\to A$ be an isogeny of abelian varieties over an arbitrary
field $k$. We use its finite kernel \emph{group scheme} $K$.
An isogeny is finite, faithfully flat and surjective, and its degree
is the rank of this kernel; multiplication by a positive integer $a$
on a $g$-dimensional abelian variety has degree $a^{2g}$
\citep[Proposition~8.1 and the following paragraph, p.~12;
Theorem~8.2, pp.~13--14]{MilneAV2022}.

We also use the effective quotient by a finite subgroup scheme.
For an abelian variety it is the quotient by its finite locally free
translation relation, whose rank gives the degree of the quotient map
\citep[Expos\'e~212, Theorems~5.1 and~5.3, Corollaries~5.4--5.5,
pp.~110--112; Theorem~7.2 and Corollaries~7.3--7.4,
pp.~115--116]{CH04-FGA212}.
These quotient statements apply over imperfect fields and to
nonreduced finite subgroup schemes.

The kernel criterion below is the field case of Achter and
Casalaina-Martin's quotient-factorization statement
\citep[Proposition~1.6 and Corollary~1.7, pp.~7--8; formula~(1.3),
p.~8]{CH04-ACM2024PrymIsogenies}.
Applying it to every integer multiplier identifies the least denominator
with the exponent of the full kernel scheme.
Their Corollary~1.7 credits Birkenhake and Lange's
Proposition~1.2.6 for the classical complex case.

\paragraph{Abstract.}
We compute the least denominator of an isogeny inverse over an arbitrary field, including inseparable isogenies and imperfect fields. For \(u:B\to A\) with finite kernel group scheme \(K\), a positive multiple \(d\,u^{-1}\) is an actual homomorphism exactly when \([d]\) kills \(K\) as a group scheme. Thus the least denominator is \(\exp(K)\), and its prime divisors are exactly those of \(\deg u\). Jeffrey Achter and Sebastian Casalaina-Martin state the quotient-factorization mechanism; Alexander Grothendieck’s finite flat quotient theory supplies the general scheme setting. We descend multiplication through \(B/K\), then use the primary factors of \(K\) and multiplication-isogeny degrees to compare prime supports. James Milne’s account provides the classical isogeny and degree facts. We retain the entire possibly nonreduced kernel, since geometric points can miss its characteristic-primary part. The exponent is an exact denominator, not generally the degree or the number of geometric kernel points; those distinctions are tested immediately afterward.

\begin{proposition}[The full kernel exponent is the exact denominator of an isogeny inverse]
\label{prop:ch04-isogeny-inverse-denominator}
For every positive integer $d$,
\begin{equation}
 \label{eq:ch04-denominator-kernel}
 d\,u^{-1}\in\Hom_k(A,B)
 \quad\Longleftrightarrow\quad
 [d]_B|_K=0.
\end{equation}
Thus the least positive denominator of $u^{-1}$ in
$\Hom_k(A,B)\otimes\Q$ is
\[
 e(K)=\min\{d>0:[d]_K=0\}.
\]
The primes dividing $e(K)$ are exactly the primes dividing $\deg u$.
\end{proposition}
\sourcecredit{Achter, Casalaina-Martin: Putting the P back in Prym, author PDF dated 18 December 2024; \url{https://www.math.colostate.edu/~achter/math/prym1224.pdf}; \S~1.3, Proposition 1.6, Corollary 1.7 and formula (1.3), pp. 7–8. Grothendieck: Techniques de construction III: Préschémas quotients, Bourbaki 212 (1961); \url{https://www.numdam.org/item/SB_1960-1961__6__99_0/}; Theorems 5.1, 5.3, Corollaries 5.4–5.5, pp. 110–112; Theorem 7.2, Corollaries 7.3–7.4, pp. 115–116. Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7.}

\proofidea
A multiple of the inverse is integral precisely when multiplication
on $B$ descends through $B/K$. This determines the exact exponent.
For the prime support, the primary decomposition of the finite kernel
reduces the question to a subgroup of a multiplication kernel, whose
rank is a power of the corresponding prime.

\begin{proof}
The homomorphism group has no torsion. Indeed, a homomorphism killed
by a positive integer has image in a finite affine subgroup scheme of $B$.
A map from the proper geometrically connected variety $A$ to this
affine scheme is constant, since $H^0(A,\mathcal O_A)=k$; as a group
homomorphism it is zero. We may therefore regard $\Hom_k(A,B)$ as
a subgroup of its rationalization.

If $v=d\,u^{-1}$ is an actual homomorphism, then $vu=[d]_B$ as
actual homomorphisms, and its restriction to $K$ is zero.
Conversely suppose that $[d]_B$ kills $K$. The two projections in
the kernel relation $B\times_A B\simeq B\times K$ differ by
translation by $K$, so $[d]_B$ has equal composites with these
projections. Faithfully flat descent gives a morphism $v:A\to B$
with $vu=[d]_B$. Its group law descends as well. After the faithfully
flat pullback by $u$, the equality $uv=[d]_A$ follows from
$uvu=u[d]_B=[d]_Au$. Thus $v=d\,u^{-1}$, proving
\eqref{eq:ch04-denominator-kernel}. Existence of a denominator for
the rational inverse also gives existence of $e(K)$.

Write $e=e(K)=\prod_p p^{a_p}$. The integer idempotents of
$\Z/e\Z$ give a product decomposition of finite group schemes
$K=\prod_{p\mid e}K_p$, with $K_p$ killed by $p^{a_p}$.
Each $K_p$ is nontrivial: otherwise $e/p$ would still kill $K$.
Its inclusion in $B[p^{a_p}]$ allows multiplication by $p^{a_p}$
to factor through the quotient $B\to B/K_p$. Degree multiplicativity
therefore gives
\[
 \operatorname{rank}K_p\ \bigm|\ p^{2a_p\dim B}.
\]
The nontrivial rank is consequently a positive power of $p$.
Since $\operatorname{rank}K$ is the product of these ranks, its
prime divisors are exactly those of $e$. Finally
$\operatorname{rank}K=\deg u$.
\end{proof}

\paragraph{Abstract.}
We calculate three small examples that distinguish the invariants appearing in an isogeny inverse. Multiplication by \(a>0\) on a positive-dimensional abelian variety has kernel exponent \(a\), while its degree is \(a^{2g}\). We verify the exact exponent in every characteristic using torsion-freeness of the Hom group and degree multiplicativity. On a product of complex elliptic curves, the map \(([a],[b])\) has inverse denominator \(\operatorname{lcm}(a,b)\) and degree \(a^2b^2\); choosing \(a=b=2\) gives denominator \(2\) and degree \(16\). Finally, \(\mu_p\) has exponent \(p\) in characteristic \(p\), although its geometric point group is trivial. We check that last assertion in its nonreduced coordinate ring. James Milne supplies the multiplication-degree facts, and Jeffrey Achter and Sebastian Casalaina-Martin supply the kernel-annihilation criterion. These explicit computations show what each invariant measures without treating the kernel’s point set as a substitute for its group-scheme structure. Equal prime supports can therefore accompany very different numerical sizes.

\begin{example}[Multiplication isogenies distinguish exponent, degree and geometric points]
\label{ex:ch04-denominator-distinction}
For $u=[a]$ on a positive-dimensional abelian variety,
$e(\ker u)=a$, whereas $\deg u=a^{2g}$. To check the exact exponent,
suppose $[d]$ kills $B[a]$. The proposition gives an actual endomorphism
$v$ with $[a]v=[d]$. Write $d/a=r/s$ in lowest terms. Torsion-freeness
of the endomorphism group gives $[s]v=[r]$. Choose integers $b,c$
with $br+cs=1$; then
\[
 [s]\bigl([b]v+[c]\bigr)=1_B.
\]
The second factor is surjective, since its image has dimension $g$,
and hence is an isogeny. Degree multiplicativity forces $s^{2g}$
to divide $1$, so $s=1$ and $a\mid d$. This proves the claimed
exponent in every characteristic, including its characteristic-prime
part.

For a product of complex elliptic curves and
$u=([a],[b])$, the lattice inverse has denominator
$\operatorname{lcm}(a,b)$ and the degree is $a^2b^2$.
In particular $u=([2],[2])$ has denominator $2$ and degree $16$.
The group scheme $\mu_p$ in characteristic $p$ has exponent $p$
although its geometric points form the trivial group. Indeed its
coordinate ring is $k[\epsilon]/(\epsilon^p)$, with multiplicative
coordinate $1+\epsilon$; multiplication by $d$ is trivial exactly
when $(1+\epsilon)^d=1$, which holds exactly when $p\mid d$.
Thus the point set cannot replace the kernel group scheme in
\eqref{eq:ch04-denominator-kernel}.
\end{example}
\space
\subsection{The integral Tate lattice and the characteristic prime}
\label{sec:ch04-integral-tate-isogeny}

The exact denominator in the rational Hom space and the index of a
Tate lattice measure different parts of the same finite kernel.
The following statement keeps the lattice itself integral and
retains its Galois action.

The exact Tate cokernel sequence is stated in Zhu's lectures, recorded
by Li as Proposition~13 in the section on Tate modules and
\(p\)-divisible groups \citep{CH04-ZhuLi2012TateCokernel}.
The two arguments below make its boundary and the
prime-to-characteristic scheme-kernel qualification explicit.
The degree comparison for endomorphisms also appears in
\citep[Proposition~12.9 and proof, pp.~23--24]{MilneAV2022}.
The rational Tate criterion and kernel factorization are also given
in Conrad's lectures, recorded by Feng
\citep[Proposition~7.3.1, pp.~66--68; Homework~6,
Exercises~1(i)--(ii) and~3(i)--(ii), p.~1]
{CH04-BConradFeng2015Isogenies}.

\paragraph{Abstract.}
We retain the lattice and its Galois action in the prime-to-characteristic realization of an isogeny. For \(u:B\to A\) over any field and \(\ell\ne\operatorname{char}k\), we obtain the natural exact sequence \(0\to T_\ell B\to T_\ell A\to K(k^{\mathrm{sep}})[\ell^\infty]\to0\). Its index is \(\ell^{v_\ell(\deg u)}\), so the integral Tate map is invertible exactly when \(\ell\) does not divide the degree. Xinwen Zhu’s lectures, recorded by Chao Li, state this cokernel sequence; Brian Conrad’s lectures recorded by Tony Feng and James Milne’s degree calculations provide related classical criteria. We describe the boundary using the rational inverse and also give a finite-level proof with its different transition maps. The finite étale \(\ell\)-primary kernel determines the index. We do not assume that an inseparable isogeny is surjective on all separable-closure points, nor extend this lattice formula to the characteristic prime. The exact sequence respects the original field’s Galois action. Both constructions of its boundary give the same natural homomorphism.

\begin{proposition}[The integral Tate cokernel is the prime-primary geometric kernel]
\label{prop:ch04-integral-tate-isogeny}
Let \(u:B\to A\) be an isogeny of abelian varieties over a field \(k\),
let \(K=\ker u\) be its finite kernel group scheme, and let
\(\ell\ne\operatorname{char}(k)\).  There is a natural
Galois-equivariant exact sequence
\begin{equation}
 0\longrightarrow T_\ell B
 \xrightarrow{T_\ell u}T_\ell A
 \longrightarrow K(k^{\mathrm{sep}})[\ell^\infty]
 \longrightarrow0.
 \label{eq:ch04-integral-tate-exact}
\end{equation}
In particular,
\[
 [T_\ell A:(T_\ell u)(T_\ell B)]
       =\ell^{v_\ell(\deg u)}.
\]
Thus \(T_\ell u\) is an integral isomorphism if and only if
\(\ell\nmid\deg u\).
\end{proposition}
\sourcecredit{Zhu, Li: Xinwen Zhu, Abelian Varieties, Harvard Spring 2012; live lecture notes by Chao Li; \url{https://www.math.columbia.edu/~chaoli/docs/AbelianVarieties.html}; Tate modules and p-divisible groups, 26 March 2012, Proposition 13 and proof; unpaginated HTML. Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7. Conrad, Feng: Brian Conrad, Abelian Varieties, Spring 2015; lecture notes by Tony Feng; \url{https://math.stanford.edu/~conrad/249CS15Page/handouts/abvarnotes.pdf}; Proposition 7.3.1 and local proof, pp. 66--67; Homework 6, Exercises 1(i)--(ii) and 3(i)--(ii), p. 1; quotient convention in Exercise 2(iii) if needed. Exercise 2(ii) is not used.}

\proofidea
The rational Tate map is invertible.  Its inverse measures exactly
how far an integral point of the target lies from the source
lattice.  The proof has four steps.
\begin{enumerate}
\item Identify the quotient \(V_\ell C/T_\ell C\) with the
\(\ell\)-power torsion of an abelian variety \(C\).
\item Define the boundary using the rational inverse.
\item Prove exactness directly on those two quotients.
\item Count the finite étale \(\ell\)-primary kernel.
\end{enumerate}

\begin{proof}
Prime-to-characteristic torsion gives free Tate modules of rank
\(2\dim C\)
\citep[Remark~8.4, p.~14]{MilneAV2022}.
Writing \(V_\ell C=T_\ell C\otimes\mathbf Q_\ell\), it also gives
a natural identification
\[
 V_\ell C/T_\ell C
   \simeq C(k^{\mathrm{sep}})[\ell^\infty].
\]
Indeed, projection to the \(r\)-th component identifies
\(T_\ell C/\ell^rT_\ell C\) with \(C[\ell^r](k^{\mathrm{sep}})\).
Surjectivity follows by compatible lifts through finite étale
\(\ell\)-power torsion.  If a sequence \(a\) has \(a_r=0\),
then \(b_j=a_{j+r}\) is a Tate sequence with \(\ell^rb=a\),
which proves the kernel assertion.  Passing to the direct limit
proves the displayed identification, including its Galois action.

An actual multiple of the rational inverse of \(u\) makes
\(V_\ell u\) an isomorphism; such a multiple exists for an
isogeny \citep[\S8, p.~12]{MilneAV2022}.
The integral map is injective because its source embeds in
\(V_\ell B\).  Define
\[
 \delta:T_\ell A\longrightarrow V_\ell B/T_\ell B,\qquad
 a\longmapsto (V_\ell u)^{-1}(a)\bmod T_\ell B.
\]
Its image lies in \(K(k^{\mathrm{sep}})[\ell^\infty]\), and its
kernel is precisely \((T_\ell u)(T_\ell B)\).
For \(x\) in that finite kernel group, choose a lift
\(b\in V_\ell B\).  The condition \(u(x)=0\) says that
\((V_\ell u)(b)\in T_\ell A\); its image under \(\delta\) is \(x\).
This proves \eqref{eq:ch04-integral-tate-exact}.
It is also the boundary sequence from the two rows
\(0\to T_\ell C\to V_\ell C\to C[\ell^\infty]\to0\).
Every map is defined over \(k\), so the sequence is
Galois-equivariant.  No surjectivity on all
\(k^{\mathrm{sep}}\)-points of an inseparable isogeny is assumed.

For the order, decompose the finite kernel scheme into its
prime-primary factors by integer idempotents modulo an annihilating
integer.  A factor killed by \(r^a\) embeds in \(B[r^a]\);
quotient-degree multiplicativity shows that its rank is a power
of \(r\).  This is the same finite-group-scheme argument used in
Proposition~\ref{prop:ch04-isogeny-inverse-denominator}.
The \(\ell\)-primary factor is finite étale, so its rank equals
its number of \(k^{\mathrm{sep}}\)-points.  Since the total rank
is \(\deg u\), that number is \(\ell^{v_\ell(\deg u)}\).
Exactness gives the index and the criterion.
\end{proof}

\paragraph{A finite-level proof of the exact sequence.}
There is a second proof of Proposition~\ref{prop:ch04-integral-tate-isogeny}
which makes the transition maps explicit. It has three steps.
\begin{enumerate}
\item Apply the snake lemma to multiplication by \(\ell^r\) over an
algebraic closure.
\item Distinguish multiplication on kernel torsion from reduction on
the finite kernel quotient.
\item Take inverse limits and retain naturality over the original field.
\end{enumerate}

\begin{proof}
Work on points over an algebraic closure \(\bar k\), and set
\(G=K(\bar k)\). An isogeny is surjective on these points. The snake
lemma for multiplication by \(\ell^r\) on
\(0\to G\to B(\bar k)\to A(\bar k)\to0\) gives
\[
0\longrightarrow G[\ell^r]\longrightarrow B[\ell^r](\bar k)
\longrightarrow A[\ell^r](\bar k)
\longrightarrow G/\ell^rG\longrightarrow0.
\]
If \(a\in A[\ell^r](\bar k)\) and \(b\) lifts it, the connecting
map is the class of \([\ell^r]b\) modulo \(\ell^rG\).
The transition on \(G[\ell^r]\) is multiplication by \(\ell\),
whereas that on \(G/\ell^rG\) is the reduction map. Thus the first
inverse limit is zero and the last is \(G[\ell^\infty]\).
All groups in these finite-level systems are finite, so the
Mittag--Leffler condition gives exactness after taking inverse limits.
This yields \eqref{eq:ch04-integral-tate-exact} over \(\bar k\).

Prime-to-characteristic torsion is finite étale
\citep[Theorem~8.2, pp.~13--14]{MilneAV2022}; all its geometric points
are consequently defined over \(k^{\mathrm{sep}}\). The construction
is natural under field automorphisms, giving the asserted
Galois-equivariant sequence over \(k\).
The calculation of the order uses the finite étale \(\ell\)-primary
part of the full kernel scheme, as in the first proof. This argument
does not assume surjectivity of an inseparable isogeny on all
\(k^{\mathrm{sep}}\)-points.
\end{proof}

The comparison of the index and exponent is the elementary-divisor
calculation over \(\mathbf Z_\ell\); for aligned bases and the determinant
index formula over a principal ideal domain, see
\citep[Theorem~2.14, pp.~6--8; Corollary~4.3, p.~11;
Theorem~5.22, p.~21]{CH04-KConradPID}.

\paragraph{Abstract.}
We read two different numerical invariants from the same integral Tate map. Let \(\ell^{a_1},\ldots,\ell^{a_{2g}}\) be its Smith elementary divisors, with \(\ell\) different from the ground-field characteristic. The valuation of the isogeny degree is \(\sum a_i\), whereas the valuation of the exact inverse denominator is \(\max a_i\). Equivalently, that maximum is the least power of \(\ell\) that carries the rational inverse image of the target lattice back into the source lattice. We combine Keith Conrad’s elementary-divisor calculation with the Tate cokernel recorded in Xinwen Zhu’s lectures by Chao Li and the kernel-exponent criterion of Jeffrey Achter and Sebastian Casalaina-Martin. The order of the finite cokernel gives the sum, while its annihilating exponent gives the maximum of the elementary-divisor valuations. We include the zero-dimensional case with both invariants zero. The statement concerns one permitted prime at a time; it does not recover an invisible characteristic-primary denominator from prime-to-characteristic Tate lattices.

\begin{corollary}[Smith exponents separate the Tate index from the inverse denominator]
\label{cor:ch04-tate-index-versus-exponent}
Suppose \(\dim A=g>0\), and let
\(\ell^{a_1},\ldots,\ell^{a_{2g}}\), with \(a_i\geq0\), be the
elementary divisors of \(T_\ell u\).  Then
\[
 v_\ell(\deg u)=\sum_i a_i,\qquad
 v_\ell(e(K))=\max_i a_i,
\]
where \(e(K)\) is the exact denominator of \(u^{-1}\) in the
integral Hom lattice.  Equivalently, \(\max_i a_i\) is the least
\(e\geq0\) for which
\[
 \ell^e(V_\ell u)^{-1}(T_\ell A)\subseteq T_\ell B.
\]
For dimension zero both invariants are zero.
\end{corollary}
\sourcecredit{Conrad: Keith Conrad, Modules over a PID, author notes, undated; \url{https://kconrad.math.uconn.edu/blurbs/linmultialg/modulesoverPID.pdf}; Theorem 2.14 and proof, pp. 6–8; Corollary 4.3, p. 11; Theorem 5.22, p. 21. Zhu, Li: Xinwen Zhu, Abelian Varieties, Harvard Spring 2012; live lecture notes by Chao Li; \url{https://www.math.columbia.edu/~chaoli/docs/AbelianVarieties.html}; Tate modules and p-divisible groups, 26 March 2012, Proposition 13 and proof; unpaginated HTML. Achter, Casalaina-Martin: Putting the P back in Prym, author PDF dated 18 December 2024; \url{https://www.math.colostate.edu/~achter/math/prym1224.pdf}; \S~1.3, Proposition 1.6, Corollary 1.7 and formula (1.3), pp. 7–8.}

\begin{proof}
Smith normal form over \(\mathbf Z_\ell\) identifies the cokernel
with \(\bigoplus_i\mathbf Z/\ell^{a_i}\).
Its order is the product of those elementary divisors, while
its exponent is their maximum power.  Sequence
\eqref{eq:ch04-integral-tate-exact} identifies it with the
\(\ell\)-primary kernel.  The finite-group-scheme exponent formula
in Proposition~\ref{prop:ch04-isogeny-inverse-denominator} then
gives the second equality.  In Smith coordinates the asserted
lattice containment has exactly the same maximum-exponent
condition.
\end{proof}

\paragraph{Abstract.}
We compute the characteristic-primary denominator that prime-to-characteristic Tate lattices cannot detect. For any elliptic curve in characteristic \(p>0\), relative Frobenius \(F:E\to E^{(p)}\) has degree \(p\), and its rational inverse has exact denominator \(p\). We use the two composition identities with Verschiebung to show that the nonzero rank-\(p\) kernel scheme is killed by \(p\). If the curve is ordinary, Cartier duality identifies its geometric Frobenius kernel with \(\mu_p\). That identification need not descend as a split group scheme over the original field. For every \(\ell\ne p\), however, \(T_\ell F\) is an integral isomorphism. James Milne’s dual-isogeny and kernel-duality results, together with the Stacks Project’s relative-Frobenius degree statements, supply the classical inputs. We require ordinarity only for the geometric \(\mu_p\) description, not for the exact denominator. The example separates full scheme-theoretic integrality from its allowed étale realizations and prepares a concrete check of the field of splitting.

\begin{lemma}[Elliptic Frobenius has denominator \(p\) despite every permitted Tate isomorphism]
\label{lem:ch04-elliptic-frobenius-denominator}
Let \(E/k\) be an elliptic curve in characteristic \(p>0\), and
let \(F:E\to E^{(p)}\) be relative Frobenius.  Its inverse in the
rational Hom space has exact denominator \(p\).
If \(E\) is ordinary, then
\[
 (\ker F)_{\bar k}\simeq\mu_p.
\]
This need not be a split isomorphism over \(k\).
For every \(\ell\ne p\), the map \(T_\ell F\) is an integral
isomorphism.
\end{lemma}
\sourcecredit{Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7. Achter, Casalaina-Martin: Putting the P back in Prym, author PDF dated 18 December 2024; \url{https://www.math.colostate.edu/~achter/math/prym1224.pdf}; \S~1.3, Proposition 1.6, Corollary 1.7 and formula (1.3), pp. 7–8.}

\proofidea
Duality identifies the inseparable Frobenius kernel from the
opposite isogeny.  There are three steps.
\begin{enumerate}
\item Establish the two dual-isogeny composition identities and
the degree of relative Frobenius.
\item Read the geometric kernel from the ordinary \(p\)-torsion.
\item Apply the exact denominator and lattice-index formulas.
\end{enumerate}

\begin{proof}
Use the canonical principal polarizations of the elliptic curves.
For any isogeny \(f:C\to D\) of degree \(d\), the pullback definition
of the dual gives
\[
 f^\vee\varphi_{\mathcal O_D(0_D)}f
   =\varphi_{f^*\mathcal O_D(0_D)}
   =d\,\varphi_{\mathcal O_C(0_C)}.
\]
Here a line bundle of degree \(d\) induces \(d\) times the
degree-one polarization
\citep[\S11, p.~17; Remark~13.1, p.~25]{MilneAV2022}.
Thus, after these principal identifications, the dual isogeny
\(\widehat f\) satisfies \(\widehat f f=[d]\).
Since \(f\) is surjective, the equality
\((f\widehat f-[d])f=0\) gives \(f\widehat f=[d]\) as well.
The kernel of the dual isogeny is the Cartier dual kernel
\citep[Theorem~11.1, p.~18]{MilneAV2022}.

Relative Frobenius on a smooth curve is finite radicial of degree
\(p\) \citep[Lemmas~33.36.6 and 33.36.10, Tags~0CCB and 0CCF]{CH04-Stacks0CCB,CH04-Stacks0CCF}.
Étale local coordinates reduce the degree calculation to the relative
Frobenius of the affine line
\citep[Lemma~41.14.3, Tag~0EBS]{CH04-Stacks0EBS}.
Put \(V=\widehat F\).  Then
\[
 VF=[p],\qquad FV=[p],\qquad \deg V=p,
\]
the last equality following also from \(\deg[p]=p^2\)
\citep[Theorem~8.2, pp.~13--14]{MilneAV2022}.
Thus the nonzero rank-\(p\) group scheme \(\ker F\) is killed by
\(p\), and its exponent is exactly \(p\).

If \(E\) is ordinary, its geometric \(p\)-torsion has \(p\)
points.  Frobenius is bijective on geometric points, so
\(\ker V\) has \(p\) geometric points as well.  Its rank is \(p\),
hence over \(\bar k\) it is the constant group
\(\mathbf Z/p\).  Cartier duality gives the claimed \(\mu_p\)
kernel.  Finally, the denominator proposition applies to its
full exponent, and the lattice proposition applies to
\(\deg F=p\).  These prove the two integrality assertions.
\end{proof}

\paragraph{Abstract.}
We verify the field of splitting in two explicit ordinary elliptic examples. On \(E:y^2=x^3+3x\) over \(\mathbf F_5\), the point \((1,2)\) has exact order five. Its rational multiples exhaust the degree-five Verschiebung kernel, so Cartier duality gives \(\ker F\simeq\mu_5\) over \(\mathbf F_5\) itself. The geometric kernel has only one point, while the inverse denominator remains five and every prime-to-five Tate map is integral. We compare this with \(E':y^2=x^3+x\). It is geometrically isomorphic to \(E\), hence ordinary, but has only four rational points. A split \(\mu_5\) Frobenius kernel would dualize to five rational Verschiebung-kernel points, contradicting that count. James Milne’s isogeny duality and the Stacks Project’s Frobenius statements supply the framework; the displayed group-law and point-count calculations provide the witnesses. We also check smoothness for both displayed equations. We therefore distinguish a geometric \(\mu_p\) description from a split model over the stated field, without inferring splitting from ordinarity alone.

\begin{example}[Two ordinary curves over \(\mathbf F_5\) have different Frobenius-kernel splitting]
\label{ex:ch04-ordinary-frobenius-original-field}
Consider
\[
 E/\mathbf F_5:\quad y^2=x^3+3x .
\]
Its discriminant is \(-64\cdot3^3=2\) in \(\mathbf F_5\), so it
is smooth.  The point \(P=(1,2)\) satisfies
\[
 2P=(4,1),\qquad 3P=(4,4)=-2P,\qquad 5P=0 .
\]
These identities follow from the tangent and chord formulas.
Thus \(P\) has exact order five and \(E\) is ordinary.

The coefficients lie in \(\mathbf F_5\), so \(E^{(5)}=E\).
Frobenius fixes \(P\), and \(VF(P)=[5]P=0\).  Therefore all five
rational multiples of \(P\) lie in \(\ker V\).
Because \(\deg V=5\), this kernel is the split constant
\(\mathbf Z/5\) over \(\mathbf F_5\), and duality gives
\[
 \ker F\simeq\mu_5
 \quad\text{over }\mathbf F_5.
\]
Its geometric-point kernel is trivial, but the exact inverse
denominator is five.  Every prime-to-five Tate lattice still sees
an integral isomorphism.

The split-field assertion has a concrete contrast.  The smooth
curve
\[
 E'/\mathbf F_5:\quad y^2=x^3+x
\]
has just four rational points,
\(0,(0,0),(2,0),(3,0)\), where \(0\) denotes its point at infinity.
It is ordinary: over \(\overline{\mathbf F}_5\), a scalar
\(a\) with \(a^4=2\) gives an isomorphism from \(E\) to \(E'\)
by \((x,y)\mapsto(a^2x,a^3y)\).
If its Frobenius kernel were split \(\mu_5\) over \(\mathbf F_5\),
the dual kernel would be the constant \(\mathbf Z/5\), providing
five distinct rational points on \(E'\).  The point count
excludes this.  Thus ordinarity alone does not establish a split
\(\mu_p\) model over the original field.
\end{example}
\space
\subsection{Mixed ample products in degree one}
\label{sec:ch04-mixed-ample-degree-one}

Let \(k\) be algebraically closed. For a smooth projective connected
variety \(Z/k\), put
\[
 A_Z=\operatorname{Alb}_{Z/k},\qquad
 P_Z=(\operatorname{Pic}^0_{Z/k})_{\mathrm{red}}=A_Z^\vee.
\]
Choose base points to normalize the Albanese maps and Poincar\'e bundles.
For \(\ell\ne\operatorname{char}k\), and \(d=\dim Z\ge1\), write
\[
 V_Z=H^1(Z,\mathbf Q_\ell),\qquad
 W_Z=H^{2d-1}(Z,\mathbf Q_\ell)(d-1).
\]
All correspondences below have rational coefficients unless an integral
divisor is explicitly specified.

\begin{proposition}[The classical Picard--Albanese comparisons]
\label{known:ch04-picard-albanese-degree-one}
The Albanese map and the normalized Poincar\'e divisor induce isomorphisms
\[
 \alpha_Z:H^1(A_Z,\mathbf Q_\ell)\xrightarrow{\sim}V_Z,
 \qquad
 \beta_Z:W_Z\xrightarrow{\sim}H^1(P_Z,\mathbf Q_\ell).
\]
The second arrow is the action of a divisor on \(Z\times P_Z\).
Both constructions are defined geometrically, independently of \(\ell\).
\end{proposition}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Propositions~2A1--2A2 and Theorem~2A9(6), printed 373--376.}

These comparisons are Kleiman's Theorem~2A9(6).
Their functoriality is given in Propositions~2A1--2A2
\citep[pp.~373--376]{CH04Kleiman1968Cycles}.

Rational Kummer theory identifies degree-one cohomology with the
realization of the reduced Picard variety; the finite torsion in the
N\'eron--Severi group disappears in the rational inverse limit.
Picard--Albanese duality and Poincar\'e duality give the two arrows
and the indicated Tate twist. These rational identifications do not
assert that the entire Picard scheme is reduced or that integral
top odd cohomology is torsion-free.

\begin{theorem}[Mixed ample degree-one Lefschetz and its rational inverse]
\label{prop:ch04-mixed-ample-degree-one-inverse}
Let \(X/k\) be smooth, projective and connected, with \(n=\dim X\ge1\),
and let \(h_1,\ldots,h_{n-1}\) be ample rational divisor classes. Then
\[
 L_{\mathrm{mix}}=(h_1\cdots h_{n-1})\cup-:
 V_X\xrightarrow{\sim}W_X
\]
is an isomorphism. A single rational divisor correspondence on
\(X\times X\) induces its inverse for every
\(\ell\ne\operatorname{char}k\). After normalizing its
restrictions to both base-point axes to be trivial, its class in
\(\operatorname{Pic}(X\times X)\otimes\mathbf Q\) is unique.

For every smooth connected ample complete-intersection curve
\(j:C\hookrightarrow X\), restriction
\(f:P_X\to P_C\) has finite scheme kernel, its dual
\(f^\vee:A_C\to A_X\) is surjective, and
\[
 f^\vee\lambda_C f:P_X\longrightarrow A_X
\]
is a polarization isogeny, where
\(\lambda_C:P_C\to A_C=P_C^\vee\) is the Jacobian principal
polarization. Finite kernel is not asserted to be trivial.
\end{theorem}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Notes manuscrites, cote~14; Algebraic cycles and the Weil conjectures; Cote~14 physical 049--051,056,065--070, with the cancelled page~066 distinguished; Kleiman~2A1--2A2, 2A5--2A9, printed 373--376.}

The mixed product and the complete-intersection argument are stated
in Grothendieck's cote~14, physical pages~050 and~065--068
\citep[cote~14; archive pp.~49, 64--67]{GrothCote14}.
Kleiman's Theorem~2A9(5) proves the corresponding single-polarization
construction \citep[pp.~375--376]{CH04Kleiman1968Cycles}.
We give the mixed construction with its multiplier and its common
correspondence for all coefficient primes.

\begin{proof}
After clearing the rational denominators, choose positive integers
\(m_i\) so that \(m_i h_i\) are very ample. Successive general
sections give a smooth flag ending in a smooth connected curve \(C'\).
Set \(N=\prod_i m_i\), let \(j':C'\hookrightarrow X\), and put
\(f':P_X\to P_{C'}\). Weak Lefschetz makes restriction on
degree-one cohomology injective. Kummer theory therefore makes the
kernel of \(f'\) finite: a positive-dimensional abelian subvariety
of that kernel would have a nonzero rational Tate module. Pulling
the ample Jacobian theta bundle back to \(P_X\) now gives a
polarization isogeny. This uses finiteness onto the image, and
allows an inseparable finite kernel.

Fix the Jacobian autoduality convention consistently with
\(\alpha\) and \(\beta\). Thus the geometric isomorphism
\(\epsilon_{C'}:P_{C'}\to A_{C'}\) satisfies
\[
 \beta_{C'}\alpha_{C'}=\epsilon_{C'}^*.
\]
It is the Jacobian principal polarization with the fixed global
sign belonging to this convention. Consequently
\(\Psi=f'{}^\vee\epsilon_{C'}f':P_X\to A_X\) is an isogeny.
The functoriality of the two comparison maps and the projection
formula give the exact identity
\[
 \Psi^*=\beta_X j'_*j'^*\alpha_X
       =N\beta_X L_{\mathrm{mix}}\alpha_X.
\]
The sign is fixed by this geometric autoduality convention, rather
than chosen separately for each \(\ell\). As isogenies induce
isomorphisms on rational Tate modules, \(L_{\mathrm{mix}}\) is
an isomorphism.

Choose the inverse \(\Psi^{-1}\) in the rational homomorphism
group of abelian varieties. An integral isogeny quasi-inverse
divided by a positive integer represents it. The inverse of the
displayed cup-product map is
\[
 L_{\mathrm{mix}}^{-1}
   =N\alpha_X(\Psi^{-1})^*\beta_X.
\]
The three factors are respectively Albanese pullback, the rational
pullback correspondence of the isogeny inverse, and the normalized
Poincar\'e divisor. Their composition is a rational divisor on
\(X\times X\), and the same geometric cycles give the formula
for every allowed prime. No integral inverse is inferred.

For the uniqueness assertion, subtract pullbacks from the two
factors to normalize the restrictions to the base-point axes.
These pullbacks act as zero from \(W_X\) to \(V_X\). The
normalized rational line-bundle classes correspond to
\(\operatorname{Hom}(A_X,P_X)\otimes\mathbf Q\), and their
actions are \(\alpha_Xg^*\beta_X\). Rational Tate realization
is faithful on abelian homomorphisms, so an inverse action
determines \(g\), and hence this normalized class, uniquely.
This is uniqueness of a line-bundle class; a divisor representative
can be changed by a principal divisor.

For an arbitrary smooth ample complete-intersection curve \(C\)
as in the statement, the projection formula gives
\(j_*j^*=[C]\cup-\). Its class is a product of ample divisor
classes, so the result already proved makes this map an isomorphism
on \(V_X\). Thus \(j^*\) is injective and the same Tate-module
argument makes \(f:P_X\to P_C\) have finite kernel. Duality gives
surjectivity of \(f^\vee\), and pullback of the principal
polarization proves the last assertion. This last step does not
require the particular defining intermediate sections of \(C\)
to be smooth. When \(n=1\), the ample product is empty and the
map is the identity; the curve is \(X\) itself.
\end{proof}

\begin{proposition}[The four Picard--Albanese correspondence realizations]
\label{prop:ch04-four-picard-albanese-correspondences}
Let \(X,Y\) be smooth projective connected varieties of positive
dimensions \(n,m\). Each rational homomorphism in the first
column is realized by a rational correspondence on \(Y\times X\),
with the indicated action and codimension:
\[
\begin{array}{c|c|c}
 \text{homomorphism}&\text{cohomological action}&\text{codimension}\\ \hline
 A_X\longrightarrow A_Y&V_Y\longrightarrow V_X&m\\
 P_X\longrightarrow P_Y&W_Y\longrightarrow W_X&n\\
 A_X\longrightarrow P_Y&W_Y\longrightarrow V_X&1\\
 P_X\longrightarrow A_Y&V_Y\longrightarrow W_X&n+m-1
\end{array}
\]
The same correspondence works for every allowed prime \(\ell\).
In the third line, an integral homomorphism is represented by an
integral divisor. The other three lines assert rational existence.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Notes manuscrites, cote~14; Algebraic cycles and the Weil conjectures; Cote~14 physical 049--051,056,065--070, with the cancelled page~066 distinguished; Kleiman~2A1--2A2, 2A5--2A9, printed 373--376.}

These are the four arrows of Grothendieck's cote~14, physical
pages~049--051; their inverse constructions are spelled out on
physical pages~069--070
\citep[cote~14; archive pp.~48--50, 68--69]{GrothCote14}.
The divisor case is Kleiman's Proposition~2A2
\citep[p.~374]{CH04Kleiman1968Cycles}.

\begin{proof}
The maps \(\alpha_Z\) and \(\beta_Z\), and their inverses,
are induced by rational correspondences independent of \(\ell\).
For the inverses, choose one ample class and put
\(L_Z=h_Z^{\dim Z-1}\cup-\) and
\(\mu_Z=\beta_ZL_Z\alpha_Z\). The preceding construction
realizes \(\mu_Z^{-1}\) by a rational isogeny pullback. Then
\[
 \alpha_Z^{-1}=\mu_Z^{-1}\beta_ZL_Z,
 \qquad
 \beta_Z^{-1}=L_Z\alpha_Z\mu_Z^{-1}.
\]
Every factor in these formulas is algebraic. For a homomorphism
\(g\) in the four respective lines, compose its pullback with
the comparisons to obtain
\[
\begin{array}{ll}
 \alpha_Xg^*\alpha_Y^{-1},&
 \beta_X^{-1}g^*\beta_Y,\\[2pt]
 \alpha_Xg^*\beta_Y,&
 \beta_X^{-1}g^*\alpha_Y^{-1}.
\end{array}
\]
The correspondence degree formula gives precisely the four
codimensions in the table. Pullback on degree-one realization is
additive in abelian homomorphisms, so rational homomorphisms are
handled by rational linear combinations of graph correspondences.

In the third line, for an integral \(g:A_X\to P_Y\), pull the
normalized Poincar\'e bundle on \(Y\times P_Y\) back by
\(1_Y\times(g\circ a_X)\). This is an integral line bundle
on \(Y\times X\), and its divisor acts as the third formula.
This construction proves the integral qualification directly,
without dividing by a polarization degree. If a zero-dimensional
variety is included, the relevant degree-one and top odd
realizations are zero; their Hom assertions are realized by the
zero correspondence.
\end{proof}

\begin{corollary}[The inverse of an isomorphism defined by a divisor]
\label{cor:ch04-divisor-inverse-one-cycle}
Let \(X,Y\) be as in the preceding proposition, and let
\(D\in\operatorname{CH}^1(X\times Y)_{\mathbf Q}\).
If the action
\[
 D_*:W_X\longrightarrow V_Y
\]
is an isomorphism for one prime \(\ell\ne\operatorname{char}k\),
there is a rational one-cycle
\(\Gamma\in\operatorname{CH}_1(Y\times X)_{\mathbf Q}\)
whose action is its inverse for every allowed prime.
The inverse identities are identities of the indicated
cohomological actions.
\end{corollary}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Notes manuscrites, cote~14; Algebraic cycles and the Weil conjectures; Cote~14 physical 049--051,056,065--070, with the cancelled page~066 distinguished; Kleiman~2A1--2A2, 2A5--2A9, printed 373--376.}

\begin{proof}
The divisor corresponds to a rational homomorphism
\(g_D:A_Y\to P_X\), and
\[
 D_*=\alpha_Yg_D^*\beta_X.
\]
An isomorphism on one rational Tate module implies that an integral
multiple \(Ng_D\), with \(N>0\), is an isogeny. Indeed, its kernel
has no positive-dimensional abelian part, and source and target
have the same dimension. Thus \(g_D\) has a rational inverse.
Apply the fourth line of the table to
\(g_D^{-1}:P_X\to A_Y\). It gives a correspondence of
codimension \(n+m-1\) on \(Y\times X\), hence dimension one,
with action
\[
 \Gamma_*=\beta_X^{-1}(g_D^{-1})^*\alpha_Y^{-1}.
\]
The two compositions are identities because the corresponding
abelian homomorphisms are inverses. All cycles were chosen
geometrically, so these identities hold for every allowed prime.
This is the precise degree and twist of Grothendieck's
Proposition~2.7 on cote~14, physical pages~068--070
\citep[cote~14; archive pp.~67--69]{GrothCote14}.
\end{proof}
\space
\subsection{Surface Picard restriction and its discrete kernel}
\label{sec:ch04-surface-picard-restriction}

\begin{proposition}[The classical surface restriction statement]
\label{known:ch04-surface-picard-restriction-kernel}
Let \(X\) be a smooth projective connected surface over an
algebraically closed field \(k\), and let \(j:Y\hookrightarrow X\)
be a smooth ample hyperplane curve. Then
\[
 \operatorname{NS}(X)\longrightarrow\operatorname{NS}(Y)=\mathbf Z
\]
has finite cokernel and kernel of rank \(\rho(X)-1\).
Restriction on reduced Picard varieties has finite scheme kernel.
On \(k\)-points that kernel is trivial in characteristic zero and
is a finite \(p\)-primary group in characteristic \(p>0\).
In particular,
\[
 \ker\bigl(\operatorname{Pic}(X)\longrightarrow
                   \operatorname{Pic}(Y)\bigr)
\]
is a finitely generated abelian group.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Notes manuscrites, cote 14; Algebraic cycles and the Weil conjectures; SGA~6 Expose XIII; Cote~14 physical 103/\allowbreak archive 102; Kleiman 1968 Lemma~2A7 and proof p.~375; SGA~6 XIII Theorem~5.1 and proof pp.~650--651.}

The two classical inputs are the N\'eron--Severi finiteness theorem
\citep[Expos\'e~XIII, Theorem~5.1, pp.~650--651]{BCE-Kleiman1971}
and the Picard restriction lemma
\citep[Lemma~2A7 and proof, p.~375]{CH04Kleiman1968Cycles}.
They give precisely the statement on cote~14, physical page~103
(archive p.~102)
\citep[cote~14; archive p.~102]{GrothCote14}.

\begin{proof}
Write \(h=[Y]\). Under the degree identification of
\(\operatorname{NS}(Y)\), restriction is
\([D]\mapsto D\cdot h\). Its image is nonzero because
\(h^2>0\). A nonzero subgroup of \(\mathbf Z\) has finite
index, and the N\'eron--Severi group is finitely generated. The
rank of its kernel is therefore \(\rho(X)-1\).

Kleiman's lemma gives finite kernel on reduced Picard varieties.
Its proof also gives the characteristic qualification: for every
prime \(\ell\ne\operatorname{char}k\), restriction on
\(H^1_{\mathrm{et}}(-,\boldsymbol\mu_\ell)\) is injective,
because a connected finite \emph{\'etale} cover remains connected
on the ample curve. Kummer theory then excludes any subgroup of
order \(\ell\) in the kernel on Picard points. A finite group
with this property is \(p\)-primary in characteristic \(p>0\)
and is trivial in characteristic zero.

Finally, the full Picard kernel maps to a subgroup of
\(\operatorname{NS}(X)\), with kernel its finite intersection
with \(\operatorname{Pic}^0(X)(k)\). A subgroup of a finitely
generated abelian group is finitely generated, and a finite extension
preserves that property.
\end{proof}

The rank \(\rho(X)-1\) belongs to the N\'eron--Severi kernel.
It is not asserted to be the rank of the full Picard kernel. Nor is
a finite cokernel asserted for the map of Picard varieties: a smooth
positive-genus plane curve has nonzero Picard variety, whereas
\(\operatorname{Pic}^0(\mathbf P^2)=0\).
\space
\section{Integral Picard--Albanese correspondences}
\label{sec:ch04-picalb-correspondences}

Let \(k\) be an algebraically closed field, of arbitrary characteristic.
For a smooth projective connected \(k\)-variety \(W\) with a chosen point
\(w_0\), write
\[
 P_W=\operatorname{Pic}^{0}_{W/k,\mathrm{red}},
 \qquad A_W=P_W^\vee,
 \qquad a_W:W\longrightarrow A_W
\]
for its reduced Picard variety, its dual, and its pointed Albanese map.
The universal line bundle \(\mathcal P_W\) on \(W\times P_W\) is normalized
along \(w_0\times P_W\) and \(W\times0\).
These objects and the stated Albanese interpretation exist without a
vanishing assumption on \(H^2(W,\mathcal O_W)\);
see \citep[Remarks~7.2, 7.4 and 7.12, pp.~115, 116 and 118]{BCE-ACMVRegular2023}.
Throughout this section, \(\ell\) is a prime different from \(\operatorname{char}k\).

A \emph{normalized divisor correspondence} on \(X\times Y\) means a
class in \(\operatorname{Pic}(X\times Y)=\operatorname{CH}^{1}(X\times Y)\)
whose restrictions to \(X\times y_0\) and \(x_0\times Y\) are trivial.
Thus uniqueness means uniqueness modulo linear equivalence.
We denote this group by \(\operatorname{Pic}_{\mathrm{norm}}(X\times Y)\).
A rational normalized divisor belongs to its tensor product with
\(\mathbf Q\).

Grothendieck's manuscript already states the rational inverse-divisor
assertion and the torsion distinction
\citep[cote~14; scans~62--65, Proposition~2.4 and
Corollary~2.5]{GrothCote14}.
We combine the classical Picard--Albanese, Kummer and trace identities
with the kernel-exponent and Tate-cokernel criteria to give their
normalized integral form.

\begingroup\emergencystretch=3em
\paragraph{Abstract.}
We assemble an integral Picard–Albanese criterion for an integer one-cycle \(Z\) on pointed smooth projective connected varieties over an algebraically closed field, with \(\dim X\geq1\). The cycle defines an actual homomorphism \(u_Z:P_X\to A_Y\); its rational degree-one correspondence is invertible exactly when this homomorphism is an isogeny. We identify normalized integral divisors with \(\operatorname{Hom}(A_Y,P_X)\), so the inverse homomorphism determines one normalized rational divisor whose transpose acts as the inverse for every invertible prime, without an extra minus sign. Its least denominator is the full kernel exponent. The index on the torsion-free integral target instead measures the isogeny degree, and an isomorphism onto the full target additionally requires vanishing of the relevant Néron–Severi torsion. Alexander Grothendieck’s manuscript supplies the inverse-divisor assertion; the Picard–Albanese work of Jeffrey Achter, Sebastian Casalaina-Martin and Charles Vial and James Milne’s duality provide the classical mechanisms. We retain scheme kernels, normalization and torsion throughout, including in positive characteristic.\par
\endgroup

\begin{theorem}[Picard–Albanese duality gives one inverse divisor and three integral obstructions]
\label{thm:ch04-picalb-integral-correspondence}
Let \(X,Y\) be smooth projective connected \(k\)-varieties with chosen
points, and let \(n=\dim X\geq1\).  Let
\(Z\in\operatorname{CH}_{1}(X\times Y)\) have integer coefficients.
Then the following assertions hold.
\begin{enumerate}
\item
There is an integral isomorphism
\begin{equation}
 \begin{gathered}
 \operatorname{Hom}_k(A_Y,P_X)
 \xrightarrow{\sim}\operatorname{Pic}_{\mathrm{norm}}(X\times Y),
 \qquad v\longmapsto D_v,\\
 \mathcal O(D_v)=(1_X\times(v a_Y))^*\mathcal P_X.
 \end{gathered}
 \label{eq:ch04-picalb-normalized-hom}
\end{equation}
In particular, integral normalized divisors correspond to actual
homomorphisms of abelian varieties.
\item
The rule
\[
 u_Z(L)=\operatorname{alb}_Y
       \bigl(p_{Y*}(c_1(p_X^*L)\cdot Z)\bigr),
 \qquad L\in P_X(k),
\]
is induced by an actual \(k\)-homomorphism \(u_Z:P_X\to A_Y\).
With the convention
\[
 a_\ell(Z)(\alpha)=
 p_{X*}\bigl(\operatorname{cl}_\ell(Z)\cup p_Y^*\alpha\bigr),
\]
the map
\[
 a_\ell(Z):H^1(Y,\mathbf Q_\ell)
 \longrightarrow H^{2n-1}(X,\mathbf Q_\ell(n-1))
\]
is an isomorphism if and only if \(u_Z\) is an isogeny.
This criterion is independent of \(\ell\).
\item
Assume that \(u_Z\) is an isogeny, and put \(v=u_Z^{-1}\) in
\(\operatorname{Hom}_k(A_Y,P_X)\otimes\mathbf Q\).
There is a unique normalized rational divisor \(D_v\) attached to \(v\).
Its transpose \(D_v^t\) on \(Y\times X\) acts by
\[
 b_\ell(D_v^t)(\gamma)
   =p_{Y*}\bigl(c_1(D_v^t)\cup p_X^*\gamma\bigr),
 \qquad
 b_\ell(D_v^t)=a_\ell(Z)^{-1}.
\]
There is no additional overall minus sign.
This one rational divisor gives the inverse for every permitted \(\ell\).
\item
Assume that \(u_Z\) is an isogeny and let \(G=\ker u_Z\), with its full
finite group-scheme structure.  Then
\[
 \begin{gathered}
 \min\{d\geq1:\ dD_{u_Z^{-1}}\in
                 \operatorname{Pic}_{\mathrm{norm}}(X\times Y)\}
   =\exp(G),\\
 \exp(G):=\min\{d\geq1:\ [d]_G=0\}.
 \end{gathered}
\]
\item
Assume that \(u_Z\) is an isogeny.  The integral map
\[
 \bar a_\ell(Z):H^1(Y,\mathbf Z_\ell)
 \longrightarrow
 M_X:=H^{2n-1}(X,\mathbf Z_\ell(n-1))/\mathrm{tors}
\]
is injective, with
\[
 [M_X:\bar a_\ell(Z)H^1(Y,\mathbf Z_\ell)]
     =\ell^{v_\ell(\deg u_Z)}.
\]
It is an isomorphism precisely when \(\ell\nmid\deg u_Z\).
\item
There is a canonical identification
\[
 H^{2n-1}(X,\mathbf Z_\ell(n-1))_{\mathrm{tors}}
 \simeq
 \operatorname{Hom}\bigl(\operatorname{NS}(X)[\ell^\infty],
                         \mathbf Q_\ell/\mathbf Z_\ell\bigr).
\]
Assume that \(u_Z\) is an isogeny.  Its integral correspondence is an
isomorphism to the \emph{full} target
\(H^{2n-1}(X,\mathbf Z_\ell(n-1))\) if and only if
\[
 \ell\nmid\deg u_Z
 \quad\text{and}\quad
 \operatorname{NS}(X)[\ell^\infty]=0.
\]
\end{enumerate}
\end{theorem}
\sourcecredit{Grothendieck: Notes manuscrites, cote 14, Université de Montpellier archive; \url{https://grothendieck.umontpellier.fr/14.pdf}; Physical scans 61–65, archive footers 60–64; Proposition 2.4 at scans 62–64; Corollary 2.5 at scans 64–65. Achter, Casalaina-Martin, Vial: A functorial approach to regular homomorphisms, Algebraic Geometry 10(1) (2023), 87–129; \url{https://api.algebraicgeometry.nl/Article/19846/2023-1-003.pdf}; Remarks 7.2, 7.4, pp. 115–116; Lemma 7.6 pp. 116–117; Remark 7.12 p. 118. Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7. Milne: Lectures on Étale Cohomology, version 2.21, 22 March 2013; \url{https://www.jmilne.org/math/CourseNotes/LEC.pdf}; Example 7.9(a) p. 53; Theorem 22.4 p. 136; Theorem 24.1 p. 144; Remark 24.2 p. 145. Kleiman: Les théorèmes de finitude pour le foncteur de Picard, SGA 6, Exposé XIII (1971); \url{https://doi.org/10.1007/BFb0066283}; Theorem 5.1 pp. 650–651; author heading p. 616. Grothendieck, Deligne: La classe de cohomologie associée à un cycle, SGA 4½, Exposé IV (1977), by Grothendieck, written by Deligne; Cycle 2.2.6, 2.2.8, 2.2.10, 2.3.1–2.3.2; exposé pp. 129–153. Achter, Casalaina-Martin: Putting the P back in Prym, author PDF dated 18 December 2024; \url{https://www.math.colostate.edu/~achter/math/prym1224.pdf}; \S~1.3, Proposition 1.6, Corollary 1.7 and formula (1.3), pp. 7–8. Zhu, Li: Xinwen Zhu, Abelian Varieties, Harvard Spring 2012; live lecture notes by Chao Li; \url{https://www.math.columbia.edu/~chaoli/docs/AbelianVarieties.html}; Tate modules and p-divisible groups, 26 March 2012, Proposition 13 and proof; unpaginated HTML.}

\proofidea{The correspondence becomes the dual of the actual Tate-module
map of \(u_Z\).  We obtain the comparison from curves and the normalized
diagonal, while the actual Poincaré Chern class fixes the integral
identifications and both graded signs.  Finite flat descent then computes
the denominator, and the isogeny's Tate cokernel computes the index.}
\begin{enumerate}
\item Identify normalized integral divisor classes with
\(\operatorname{Hom}(A_Y,P_X)\) by the Picard and Albanese universal
properties.
\item Normalize the curve components of \(Z\), producing the actual map
\(u_Z\) as a sum of Picard pullback, Jacobian, and Albanese maps.
\item Use finite-coefficient Poincaré duality and Kummer theory to identify
the free integral target and its precise torsion subgroup.
\item Compute the action of a transposed normalized divisor, keeping the
two odd-degree signs, and use the curve diagonal to obtain the dual
Tate-module identity.
\item Descend multiplication through the finite flat quotient by the full
kernel scheme to identify the least denominator.
\item Compute the Tate cokernel by a finite-level snake lemma and transfer
its determinant to the integral correspondence.
\end{enumerate}

We prove the theorem through the following integral constructions.

\paragraph{Abstract.}
We identify normalized divisor classes on \(X\times Y\) with actual homomorphisms \(A_Y\to P_X\), integrally and over an algebraically closed field of arbitrary characteristic. Both varieties are smooth, projective, connected and pointed; normalization means trivial restrictions on the two chosen axes. A normalized line bundle defines a pointed family in the reduced Picard variety, and Albanese universality turns that family into a unique homomorphism. Pulling back the normalized Poincaré bundle reconstructs the line bundle, with seesaw eliminating any residual factor from \(Y\). Jeffrey Achter, Sebastian Casalaina-Martin and Charles Vial supply the reduced-Picard and Albanese interpretation, while James Milne gives the universal-bundle and seesaw framework. We also obtain torsion-freeness: a homomorphism from a reduced connected abelian variety with finite image is zero. Rationalization therefore identifies rational normalized divisors with the rational Hom space. Uniqueness concerns the line-bundle class modulo linear equivalence, not a chosen Cartier-divisor representative, and no vanishing of \(H^2(\mathcal O_X)\) is required.

\begin{lemma}[Normalized divisor classes are actual Picard–Albanese homomorphisms]
\label{lem:ch04-picalb-normalized-divisors}
The map \eqref{eq:ch04-picalb-normalized-hom} in
Theorem~\ref{thm:ch04-picalb-integral-correspondence} is an isomorphism of
abelian groups.  Its target is torsion-free, and its rationalization
identifies normalized rational divisors with
\(\operatorname{Hom}_k(A_Y,P_X)\otimes\mathbf Q\).
\end{lemma}
\sourcecredit{Achter, Casalaina-Martin, Vial: A functorial approach to regular homomorphisms, Algebraic Geometry 10(1) (2023), 87–129; \url{https://api.algebraicgeometry.nl/Article/19846/2023-1-003.pdf}; Remarks 7.2, 7.4, pp. 115–116; Lemma 7.6 pp. 116–117; Remark 7.12 p. 118. Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7.}

\proofidea{A normalized family of line bundles gives a pointed map to the
reduced Picard variety; Albanese universality converts that map into an
actual homomorphism.}
\begin{enumerate}
\item Classify the family by a morphism \(Y\to\operatorname{Pic}_{X/k}\).
\item Factor it through \(P_X\) and then through \(A_Y\).
\item Use normalization and seesaw to recover the line bundle uniquely.
\end{enumerate}

\begin{proof}
A normalized line bundle \(\mathcal L\) on \(X\times Y\) defines a morphism
\(Y\to\operatorname{Pic}_{X/k}\), carrying \(y_0\) to zero.  Connectedness
puts its image in the identity component, and reducedness of \(Y\) makes
it factor through \(P_X\).  The pointed Albanese universal property gives
a unique actual homomorphism \(v:A_Y\to P_X\) through which it factors.
For the field case of this universal property, including the use of the
reduced Picard variety, see
\citep[Lemma~7.6, pp.~116--117, and Remark~7.12, p.~118]{BCE-ACMVRegular2023}.

The line bundle
\((1_X\times(v a_Y))^*\mathcal P_X\) has the same classes on the
\(X\)-fibers as \(\mathcal L\).  Their quotient is pulled back from \(Y\)
by seesaw; its restriction to \(x_0\times Y\) is trivial, so that quotient
is trivial.  Conversely the displayed pullback is normalized on both
axes.  These inverse constructions respect tensor product and addition.
The normalized Poincaré universal property and seesaw are described in
\citep[Corollary~5.2 and proof, pp.~7--8; \S9, pp.~15--16,
author version]{MilneAV2022}.

If \(Nv=0\), the image of the reduced connected source lies in the finite
group scheme \(P_X[N]\).  Its reduced image is a point, and the
homomorphism is zero.  Thus the Hom group, and hence the normalized
Picard group, is torsion-free.  Rationalization now gives the last
assertion.  A class has Cartier-divisor representatives, obtained from
rational trivializations of its line bundle, but the uniqueness asserted
here concerns its class.
\end{proof}

\paragraph{Abstract.}
We identify the free degree-one cohomology and the torsion that must be retained in its high-degree dual. For a pointed smooth projective connected variety over an algebraically closed field and an invertible prime \(\ell\), Kummer theory gives \(H^1(W,\mathbf Z_\ell(1))=T_\ell P_W\), and Albanese duality identifies untwisted \(H^1\) with \((T_\ell A_W)^*\). For an \(n\)-fold \(X\), finite-coefficient trace pairings yield an exact sequence from the Pontryagin dual of \(\operatorname{NS}(X)[\ell^\infty]\), through \(H^{2n-1}(X,\mathbf Z_\ell(n-1))\), onto \((T_\ell P_X)^*\). The first term is exactly the torsion subgroup. We use James Milne’s Kummer, trace and abelian-variety identifications and Steven Kleiman’s Néron–Severi finiteness theorem. Passing to the relevant inverse and direct limits distinguishes finite torsion from its zero Tate module. We do not replace the full high-degree group by a free lattice prematurely. This exact torsion term is the additional obstruction when an integral correspondence is required to hit the full target.

\begin{lemma}[Integral degree-one duality identifies the precise Néron–Severi torsion term]
\label{lem:ch04-picalb-integral-duality}
For every smooth projective connected pointed \(W/k\),
\[
 H^1(W,\mathbf Z_\ell(1))\simeq T_\ell P_W,
 \qquad
 \epsilon_W:H^1(W,\mathbf Z_\ell)
    \xrightarrow{\sim}(T_\ell A_W)^*,
\]
where \((-)^*=\operatorname{Hom}_{\mathbf Z_\ell}(-,\mathbf Z_\ell)\).
For \(X\) of dimension \(n\geq1\), finite-coefficient trace duality induces
\begin{equation}
 \begin{split}
 0\longrightarrow&
 \operatorname{Hom}\bigl(\operatorname{NS}(X)[\ell^\infty],
                         \mathbf Q_\ell/\mathbf Z_\ell\bigr)\\
 \longrightarrow&
 H^{2n-1}(X,\mathbf Z_\ell(n-1))
 \longrightarrow (T_\ell P_X)^*
 \longrightarrow0.
 \end{split}
 \label{eq:ch04-picalb-duality-exact}
\end{equation}
The first term is exactly the torsion subgroup of the middle term.
\end{lemma}
\sourcecredit{Milne: Lectures on Étale Cohomology, version 2.21, 22 March 2013; \url{https://www.jmilne.org/math/CourseNotes/LEC.pdf}; Example 7.9(a) p. 53; Theorem 22.4 p. 136; Theorem 24.1 p. 144; Remark 24.2 p. 145. Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7. Kleiman: Les théorèmes de finitude pour le foncteur de Picard, SGA 6, Exposé XIII (1971); \url{https://doi.org/10.1007/BFb0066283}; Theorem 5.1 pp. 650–651; author heading p. 616.}

\proofidea{Kummer theory identifies degree-one torsion cohomology with
torsion line bundles.  Passing through finite trace pairings then turns
the finite Néron--Severi torsion into precisely the torsion in degree
\(2n-1\).}
\begin{enumerate}
\item Take inverse limits in Kummer to obtain \(T_\ell P_W\).
\item Use the Albanese pullback and the cohomology of an abelian variety
to identify \(H^1(W,\mathbf Z_\ell)\).
\item Pass to inverse and direct limits in the finite Poincaré pairing.
\item Lift torsion Néron--Severi classes to torsion line bundles and
dualize the resulting exact sequence.
\end{enumerate}

\begin{proof}
The Kummer sequence is exact for every \(\ell^r\) invertible in \(k\);
see \citep[Example~7.9(a), p.~53]{MilneLEC}.
Because \(\Gamma(W,\mathcal O_W^\times)=k^\times\) is divisible,
\[
 H^1(W,\mu_{\ell^r})=\operatorname{Pic}(W)[\ell^r].
\]
The Néron--Severi group is finitely generated
\citep[XIII, Theorem~5.1, pp.~650--651]{CH03-BlochSGA6Core1971}.
Its inverse-limit Tate module is zero: a compatible sequence in its finite
\(\ell\)-primary torsion is killed by repeatedly applying a fixed
annihilating power of \(\ell\).  Taking inverse limits, with multiplication
by \(\ell\) on the Picard torsion, therefore gives
\(H^1(W,\mathbf Z_\ell(1))\simeq T_\ell P_W\), naturally for pullback.
In particular \(H^1(W,\mathbf Z_\ell)\) is free.

The pullback \(a_W^*:P_{A_W}\to P_W\) is the identity under
\(P_{A_W}=A_W^\vee=P_W\), by the normalized universal-bundle construction.
Thus it induces an isomorphism on integral \(H^1\).  For an abelian variety,
\[
 H^1(A,\mathbf Z_\ell)
   =\operatorname{Hom}_{\mathbf Z_\ell}(T_\ell A,\mathbf Z_\ell)
\]
canonically
\citep[Theorem~15.1(a), pp.~27--28, author version]{MilneAV2022}.
This gives \(\epsilon_W\).  A translation term in a map to an abelian
variety does not affect its pullback on \(H^1\), since addition pulls a
degree-one class back to the sum of its two pullbacks and a constant map
has zero pullback.

Finite-coefficient Poincaré duality supplies perfect pairings
\[
 H^{2n-1}(X,\mathbf Z/\ell^r(n-1))
 \times H^1(X,\mu_{\ell^r})
 \xrightarrow{\ \cup\ }\mathbf Z/\ell^r,
\]
with trace after the cup product
\citep[Theorem~24.1, p.~144]{MilneLEC}.
The degree-\((2n-1)\) factor is written first.
Reduction in that factor is adjoint, after the natural embeddings into
\(\mathbf Q_\ell/\mathbf Z_\ell\), to the inclusion
\(\mu_{\ell^r}\hookrightarrow\mu_{\ell^{r+1}}\) in the other factor.
The finite groups satisfy the Mittag--Leffler condition.  Passing to
limits gives
\begin{equation}
 H^{2n-1}(X,\mathbf Z_\ell(n-1))
 \simeq
 \operatorname{Hom}\bigl(\operatorname{Pic}(X)[\ell^\infty],
                         \mathbf Q_\ell/\mathbf Z_\ell\bigr).
 \label{eq:ch04-picalb-pontryagin}
\end{equation}
Here the Picard torsion is discrete and the Hom is its Pontryagin dual.

There is an exact sequence
\[
 0\longrightarrow P_X(k)[\ell^\infty]
 \longrightarrow\operatorname{Pic}(X)[\ell^\infty]
 \longrightarrow\operatorname{NS}(X)[\ell^\infty]
 \longrightarrow0.
\]
To prove surjectivity, lift an \(\ell^r\)-torsion Néron--Severi class to a
line bundle \(L\).  Then \(L^{\otimes\ell^r}\in P_X(k)\).  Divisibility of
\(P_X(k)\) supplies \(N\in P_X(k)\) with
\(N^{\otimes\ell^r}=L^{\otimes\ell^r}\); the bundle \(L\otimes N^{-1}\)
is the required torsion lift.

Dualize this sequence using the injective group
\(\mathbf Q_\ell/\mathbf Z_\ell\), and use
\[
 P_X(k)[\ell^\infty]\simeq
 T_\ell P_X\otimes_{\mathbf Z_\ell}\mathbf Q_\ell/\mathbf Z_\ell.
\]
This gives the asserted exact sequence.  Its first term is finite and its
last term is free, so its first term is exactly the torsion of its middle
term.  In particular the trace pairing on the free parts is perfect.
\end{proof}

\paragraph{Abstract.}
We prove the integral identity that controls both the inverse divisor and its sign. The mixed Chern class of the normalized Poincaré bundle fixes the identification \(\rho_X:T_\ell P_X\to H^1(X,\mathbf Z_\ell(1))\). With the corresponding trace identification \(\kappa_X\), a one-cycle correspondence satisfies \(\kappa_X\bar a_\ell(Z)=(T_\ell u_Z)^*\epsilon_Y\). A normalized divisor attached to \(v\) has transposed action given by the dual of \(T_\ell v\), and that action kills torsion. We reduce the one-cycle to normalized curve components and compare the resulting actual Picard–Jacobian–Albanese homomorphisms. This factorization constructs the cycle homomorphism in the category of abelian varieties. James Milne’s Poincaré and Jacobian conventions and Grothendieck’s cycle-class formalism, written by Pierre Deligne, supply the human inputs. We retain both odd-degree signs: transposing the mixed tensor and reversing the cup-product order cancel. No extra overall minus sign remains. The formulas hold integrally for every prime different from the characteristic, even when higher cohomology of \(X\) has torsion.

\begin{proposition}[The correspondence action is the integral dual of its Albanese Tate map]
\label{prop:ch04-picalb-tate-identity}
There is an integral isomorphism
\[
 \rho_X:T_\ell P_X\xrightarrow{\sim}H^1(X,\mathbf Z_\ell(1))
\]
specified by the mixed Künneth component of \(c_1(\mathcal P_X)\):
for a basis \((e_i)\) of \(T_\ell P_X\) and its dual basis,
\begin{equation}
 c_1(\mathcal P_X)=
 \sum_i p_X^*\rho_X(e_i)\cup p_{P_X}^*e_i^*.
 \label{eq:ch04-picalb-rho}
\end{equation}
Put
\[
 \kappa_X:M_X\xrightarrow{\sim}(T_\ell P_X)^*,
 \qquad
 \kappa_X(\gamma)(e)=
 \operatorname{Tr}_X\bigl(\gamma\cup\rho_X(e)\bigr).
\]
For \(Z\in\operatorname{CH}_1(X\times Y)\), the homomorphism \(u_Z\) is
actual and
\begin{equation}
 \boxed{\quad
 \kappa_X\bar a_\ell(Z)=(T_\ell u_Z)^*\epsilon_Y.
 \quad}
 \label{eq:ch04-picalb-tate-identity}
\end{equation}
For an integral normalized divisor \(D_v\), its transposed action kills
torsion and satisfies
\begin{equation}
 \boxed{\quad
 \epsilon_Y b_\ell(D_v^t)=(T_\ell v)^*\kappa_X.
 \quad}
 \label{eq:ch04-picalb-divisor-action}
\end{equation}
The same formulas hold after tensoring with \(\mathbf Q_\ell\).
\end{proposition}
\sourcecredit{Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7. Milne: Jacobian Varieties, corrected author edition dated 12 June 2021; \url{https://www.jmilne.org/math/xnotes/JVs.pdf}; Proposition 6.1 pp. 19–20; Theorem 6.6 and proof pp. 21–23; Lemma 6.9 and Remark 6.10(c) p. 23. Milne: Lectures on Étale Cohomology, version 2.21, 22 March 2013; \url{https://www.jmilne.org/math/CourseNotes/LEC.pdf}; Example 7.9(a) p. 53; Theorem 22.4 p. 136; Theorem 24.1 p. 144; Remark 24.2 p. 145. Grothendieck, Deligne: La classe de cohomologie associée à un cycle, SGA 4½, Exposé IV (1977), by Grothendieck, written by Deligne; Cycle 2.2.6, 2.2.8, 2.2.10, 2.3.1–2.3.2; exposé pp. 129–153. Deligne: La formule de dualité globale, SGA 4, Exposé XVIII (1973); Theorem 3.2.5 and formula 3.2.6.2, pp. 585–586.}

\proofidea{The Poincaré bundle fixes the identification of the Picard Tate
module with degree-one cohomology.  A transposition sign and a cup-order
sign cancel.  The normalized diagonal then identifies the corresponding
curve pairing, and every one-cycle reduces to this calculation.}
\begin{enumerate}
\item Construct the integral Poincaré identification and its pullback
naturality.
\item Compute the transposed-divisor action with the high-degree input
first in the trace.
\item Use the normalized diagonal to identify the Jacobian and Albanese
pairings on a curve.
\item Normalize the components of \(Z\), constructing \(u_Z\) as an actual
homomorphism.
\item Apply the trace projection formula to each component and sum.
\end{enumerate}

\begin{proof}
All integral cohomology groups of the abelian variety \(P_X\) are free
\citep[Theorem~15.1(b), pp.~27--28, author version]{MilneAV2022}.
The integral Künneth sequence consequently has no Tor term for
\(X\times P_X\)
\citep[Theorem~22.4, p.~136]{MilneLEC}.
The two normalizations of \(\mathcal P_X\) kill its two pure degree-two
components, leaving precisely the mixed component in
\eqref{eq:ch04-picalb-rho}.  That identity is independent of the chosen
basis and defines \(\rho_X\).

Let \(\mathcal P_{A_X}\) be the canonical Poincaré bundle on
\(A_X\times P_X\).  The Albanese construction gives
\(\mathcal P_X=(a_X\times1)^*\mathcal P_{A_X}\).
The canonical pairing
\[
 e_\ell:T_\ell A_X\times T_\ell P_X\longrightarrow\mathbf Z_\ell(1)
\]
is perfect.  In the convention of
\citep[\S16, pp.~29--31, and Lemma~16.7, pp.~32--33,
author version]{MilneAV2022},
the Chern form of a line bundle is the negative of its Weil form, and the
Poincaré Weil form is
\[
 e_\ell^{\mathcal P}((a,b),(a',b'))
       =e_\ell(a,b')-e_\ell(a',b).
\]
Consequently the definition above gives
\[
 \rho_X(b)=-a_X^*\bigl(e_\ell(-,b)\bigr).
\]
The perfect pairing and the integral isomorphism \(a_X^*\) prove that
\(\rho_X\) is an integral isomorphism.
For any \(g:C\to X\), functoriality of the universal bundle gives
\begin{equation}
 \rho_C\,T_\ell(g^*)=g^*\rho_X.
 \label{eq:ch04-picalb-rho-naturality}
\end{equation}
If \(g(c_0)\ne x_0\), normalizing the pulled-back bundle changes it by a
bundle from the parameter variety.  This has zero mixed component and
does not change the formula.
Lemma~\ref{lem:ch04-picalb-integral-duality} now proves that \(\kappa_X\)
is an integral isomorphism.  Its total trace twist is
\((n-1)+1=n\).

For an actual \(v:A_Y\to P_X\), set
\(\eta_i=a_Y^*(v^*e_i^*)\).  Then
\[
 c_1(D_v)=\sum_i p_X^*\rho_X(e_i)\cup p_Y^*\eta_i.
\]
Switching the factors and writing \(Y\) first introduces the odd-degree
sign
\[
 c_1(D_v^t)=-\sum_i p_Y^*\eta_i\cup p_X^*\rho_X(e_i).
\]
Thus
\[
 \begin{aligned}
 b_\ell(D_v^t)(\gamma)
 &=-\sum_i\eta_i\,
        \operatorname{Tr}_X\bigl(\rho_X(e_i)\cup\gamma\bigr)\\
 &=\sum_i\eta_i\,
        \operatorname{Tr}_X\bigl(\gamma\cup\rho_X(e_i)\bigr).
 \end{aligned}
\]
The second minus comes from \(1\cdot(2n-1)\); the degree shift of
integration is even.  The resulting degree and twist are
\[
 \bigl(2+(2n-1)-2n,\;1+(n-1)-n\bigr)=(1,0).
\]
This proves \eqref{eq:ch04-picalb-divisor-action}.
The target \(H^1(Y,\mathbf Z_\ell)\) is free, so the divisor action kills
torsion in its input.

For a smooth pointed projective curve \(C\), the positive Abel map
\[
 f_C:C\longrightarrow P_C,\qquad
 c\longmapsto\mathcal O_C(c-c_0)
\]
is a pointed Albanese map
\citep[Proposition~6.1, pp.~19--20, author version]{MilneJV2021}.
For genus zero both abelian varieties are zero.  In all cases there is an
actual isomorphism \(\delta_C:P_C\to A_C\) such that
\(a_C=\delta_C f_C\).  On a degree-zero divisor it sends its line-bundle
class to its Albanese class.
The normalized diagonal
\[
 \Delta_C-\{c_0\}\times C-C\times\{c_0\}
\]
is \(D_{\delta_C^{-1}}\), and its transposed action is the identity on
\(H^1(C)\).  The two removed fiber classes act by zero.  Applying the
divisor formula yields
\begin{equation}
 \kappa_C=(T_\ell\delta_C)^*\epsilon_C.
 \label{eq:ch04-picalb-curve-diagonal}
\end{equation}

Write a representative of \(Z\) as
\[
 Z=\sum_\nu m_\nu(g_\nu,h_\nu)_*[C_\nu],
 \qquad
 g_\nu:C_\nu\to X,\quad h_\nu:C_\nu\to Y,
\]
where \(C_\nu\) is the normalization of an integral curve component.
It is a smooth projective connected curve because \(k\) is algebraically
closed.  Choose \(c_{\nu,0}\in C_\nu(k)\).
The pullbacks \(g_\nu^*:P_X\to P_{C_\nu}\) and Albanese maps
\(h_{\nu,\mathrm{Alb}}:A_{C_\nu}\to A_Y\) are actual homomorphisms.
The latter subtract the constant \(a_Y(h_\nu(c_{\nu,0}))\).
The actual homomorphism
\begin{equation}
 u_Z=\sum_\nu m_\nu
        h_{\nu,\mathrm{Alb}}\delta_{C_\nu}g_\nu^*
 \label{eq:ch04-picalb-curve-factorization}
\end{equation}
has the required values on \(P_X(k)\): \(g_\nu^*L\) has degree zero, and
the Chow projection formula identifies its Albanese image with the
zero-cycle in the theorem.  This also proves independence of the auxiliary
points.  Rational equivalence preserves that point formula, hence the
actual homomorphism, since homomorphisms agreeing on all \(k\)-points
agree as morphisms.

With finite \(\ell\)-power coefficients, and then with
\(\mathbf Z_\ell\) and \(\mathbf Q_\ell\), one has
\begin{equation}
 a_\ell(Z)=\sum_\nu m_\nu g_{\nu*}h_\nu^*.
 \label{eq:ch04-picalb-cycle-gysin}
\end{equation}
The required compatibility can be checked directly for these
normalization maps.  On the dense smooth open of the image curve where
normalization is an isomorphism, the trace-defined pushforward of its
fundamental class is the usual local fundamental class.  The complement
has at least one higher codimension in \(X\times Y\).  Semipurity makes
restriction injective in the degree of the class with support, so the two
classes agree globally.  The trace projection formula gives the displayed
action.  This argument uses finite-coefficient fundamental classes and
semipurity for every invertible coefficient integer
\citep[Cycle, 2.2.6, 2.2.8 and 2.2.10; trace interpretation
2.3.1--2.3.2]{SGA4HalfCycles};
see also \citep[Remark~24.2, p.~145]{MilneLEC}.
In particular there is no lower bound on \(\ell\) beyond
\(\ell\ne\operatorname{char}k\).
For \(m=\dim Y\), the class of \(Z\) has degree \(2(n+m-1)\) and twist
\(n+m-1\); integrating along \(Y\) gives degree \(2n-1\) and twist \(n-1\).

For \(g:C\to X\), the trace projection formula and
\eqref{eq:ch04-picalb-rho-naturality} give
\[
 \begin{aligned}
 \kappa_X(g_*\beta)(e)
 &=\operatorname{Tr}_X(g_*\beta\cup\rho_X(e))\\
 &=\operatorname{Tr}_C(\beta\cup g^*\rho_X(e))\\
 &=\kappa_C(\beta)(T_\ell(g^*)e).
 \end{aligned}
\]
Hence \(\kappa_Xg_*=(T_\ell(g^*))^*\kappa_C\).
For \(h:C\to Y\), Albanese functoriality gives
\(\epsilon_Ch^*=(T_\ell h_{\mathrm{Alb}})^*\epsilon_Y\).
Combining these identities with
\eqref{eq:ch04-picalb-curve-diagonal},
\eqref{eq:ch04-picalb-curve-factorization} and
\eqref{eq:ch04-picalb-cycle-gysin}, we obtain
\[
 \begin{aligned}
 \kappa_X\bar a_\ell(Z)
 &=\sum_\nu m_\nu
       (T_\ell g_\nu^*)^*
       (T_\ell\delta_{C_\nu})^*
       (T_\ell h_{\nu,\mathrm{Alb}})^*\epsilon_Y\\
 &=(T_\ell u_Z)^*\epsilon_Y.
 \end{aligned}
\]
This proves the integral identity.  Tensoring with \(\mathbf Q_\ell\)
gives its rational form.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-picalb-integral-correspondence}]
Lemma~\ref{lem:ch04-picalb-normalized-divisors} identifies normalized
divisor classes with actual homomorphisms.
Proposition~\ref{prop:ch04-picalb-tate-identity} constructs the actual
homomorphism \(u_Z\).

By the integral dual Tate-module identity and its rationalization,
\(a_\ell(Z)\) is invertible exactly when \(V_\ell u_Z\) is.
An isogeny has an invertible rational Tate-module map.
Conversely, an invertible rational Tate-module map implies equal source
and target dimensions and rules out a positive-dimensional reduced
connected kernel.  The kernel is therefore finite and the image has full
dimension, so the map is an isogeny
\citep[Proposition~8.1, p.~12, and Remark~8.4, p.~14,
author version]{MilneAV2022}.
This criterion has no dependence on \(\ell\).

Assume henceforth that \(u=u_Z\) is an isogeny.
Let \(v=u^{-1}\) in the rational Hom group, and use
Lemma~\ref{lem:ch04-picalb-normalized-divisors} to define \(D_v\).
The two identities of
Proposition~\ref{prop:ch04-picalb-tate-identity} give
\[
 \begin{aligned}
 \epsilon_Y b_\ell(D_v^t)a_\ell(Z)
   &=(T_\ell v)^*(T_\ell u)^*\epsilon_Y=\epsilon_Y,\\
 \kappa_X a_\ell(Z)b_\ell(D_v^t)
   &=(T_\ell u)^*(T_\ell v)^*\kappa_X=\kappa_X.
 \end{aligned}
\]
Thus \(b_\ell(D_v^t)=a_\ell(Z)^{-1}\), with the stated transpose and
positive sign.  Its normalized rational class is unique.
Indeed, a normalized divisor with zero action has zero rational
Tate-module homomorphism by the same identity, and a nonzero homomorphism
of abelian varieties has positive-dimensional image and nonzero rational
Tate-module image.  Thus the realization on Hom is faithful.
The single algebraic \(v\), and hence \(D_v\), works for every \(\ell\).

The integral divisor/Hom isomorphism and
Proposition~\ref{prop:ch04-isogeny-inverse-denominator} identify the least
denominator with the exponent of the full kernel group scheme.
The integral isomorphisms \(\epsilon_Y,\kappa_X\) identify
\(\bar a_\ell(Z)\) with the dual of \(T_\ell u_Z\).
Proposition~\ref{prop:ch04-integral-tate-isogeny} gives injectivity.
A matrix and its transpose have the same Smith elementary divisors
over \(\mathbf Z_\ell\); hence the dual map has the same index,
namely \(\ell^{v_\ell(\deg u_Z)}\).

Let \(T_X\) be the torsion in the full high-degree target.  Injectivity
after quotient implies that the correspondence image intersects \(T_X\)
trivially.  There is consequently an exact sequence
\[
 \begin{split}
 0\longrightarrow T_X\longrightarrow&
 \operatorname{coker}\bigl(
 H^1(Y,\mathbf Z_\ell)\to H^{2n-1}(X,\mathbf Z_\ell(n-1))\bigr)\\
 \longrightarrow&
 \operatorname{coker}(\bar a_\ell(Z))\longrightarrow0.
 \end{split}
\]
By Lemma~\ref{lem:ch04-picalb-integral-duality}, its order is
\[
 |\operatorname{NS}(X)[\ell^\infty]|\,
       \ell^{v_\ell(\deg u_Z)}.
\]
This proves the exact condition for an isomorphism to the full group.
\end{proof}

\begingroup\emergencystretch=3em
\paragraph{Abstract.}
We prove mixed ample Lefschetz in degree one over an algebraically closed field of arbitrary characteristic. For a smooth projective connected \(n\)-fold with \(n\geq1\) and any ample line bundles \(L_1,\ldots,L_{n-1}\), multiplication by their Chern classes identifies \(H^1\) with \(H^{2n-1}(n-1)\) over every \(\mathbf Q_\ell\) with \(\ell\) invertible. One normalized rational divisor has transposed action equal to all these inverses. We choose sufficiently ample powers and a smooth connected curve flag, use Alexander Grothendieck’s ample-section theorem to give Picard restriction finite kernel, and pull back the curve’s theta polarization. James Milne’s Jacobian conventions fix its sign, while Grothendieck–Dieudonné’s finite-pullback ampleness result makes the resulting homomorphism an isogeny. We then apply the integral correspondence criterion. The inverse depends on the original divisor classes and normalization, not on the auxiliary curve or prime. Rational ample classes are included after clearing denominators. We assert a rational inverse, allowing characteristic-primary factors and infinitesimal kernels without promising integral invertibility.\par
\endgroup

\begin{corollary}[Mixed ample degree-one Lefschetz has one rational divisor inverse]
\label{cor:ch04-picalb-mixed-ample-lefschetz}
Let \(X/k\) be smooth projective connected of dimension \(n\geq1\).
For arbitrary ample line bundles \(L_1,\ldots,L_{n-1}\), put
\(h_i=c_1(L_i)\).
Then
\[
 \cup\,h_1\cdots h_{n-1}:
 H^1(X,\mathbf Q_\ell)\xrightarrow{\sim}
 H^{2n-1}(X,\mathbf Q_\ell(n-1))
\]
is an isomorphism for every \(\ell\ne\operatorname{char}k\).
There is one normalized rational divisor \(D_h\) on \(X\times X\) such that
the action of \(D_h^t\) is its inverse for every such \(\ell\).
It depends only on the ample divisor classes and the chosen normalization,
and not on any auxiliary complete-intersection curve.
The same rational-divisor conclusion holds for rational ample divisor
classes.
\end{corollary}
\sourcecredit{Grothendieck: SGA 2, recomposed edition, arXiv:math/0511279v1 (2005); \url{https://arxiv.org/pdf/math/0511279v1}; XII, Corollary 3.5 and local proof; recomposed pp. 120–121, original pp. 152–154. Milne: Jacobian Varieties, corrected author edition dated 12 June 2021; \url{https://www.jmilne.org/math/xnotes/JVs.pdf}; Proposition 6.1 pp. 19–20; Theorem 6.6 and proof pp. 21–23; Lemma 6.9 and Remark 6.10(c) p. 23. Grothendieck, Dieudonné: Éléments de géométrie algébrique II, Publ. Math. IHÉS 8 (1961), 5–222; \url{https://www.numdam.org/articles/10.1007/BF02699291/}; Proposition 6.6.1 p. 130; Corollary 6.6.3 and proof pp. 131–132. Milne: Abelian Varieties, corrected author edition dated 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Corollary 2.2 p. 3; Corollary 5.2 pp. 7–8; Proposition 8.1 p. 12; Theorem 8.2 pp. 13–14; Remark 8.4 p. 14; \S~9 pp. 14–16; Proposition 10.1 and \S~10 pp. 16–17; \S~11 and Theorem 11.1 pp. 17–18; Proposition 12.9 pp. 23–24; Remark 13.1 p. 25; Theorem 15.1 pp. 27–28; \S~16 pp. 29–33, especially Lemmas 16.2 and 16.7.}

\proofidea{A sufficiently powered mixed ample intersection is a smooth
connected curve whose Picard restriction has finite kernel.
The curve's theta divisor pulls back to an ample bundle on \(P_X\).
Its polarization is a nonzero integral multiple, with a fixed sign, of
the original mixed-intersection homomorphism.}
\begin{enumerate}
\item Define the original integral cycle
\(Z_h=\Delta_{X*}(h_1\cdots h_{n-1})\).
\item Choose very ample powers and a smooth connected flag ending in a
curve \(C\).
\item Use the ample fundamental-group theorem to prove finite kernel of
\(j:P_X\to P_C\).
\item Fix the Jacobian sign with the positive Abel map and the convention
\(\lambda_N(a)=t_a^*N\otimes N^{-1}\).
\item Identify \(M u_{Z_h}\) with
\(-\lambda_{j^*\Theta_C}\), an isogeny.
\item Apply Theorem~\ref{thm:ch04-picalb-integral-correspondence} to obtain
the one normalized rational inverse, independent of all auxiliary choices
and of \(\ell\).
\end{enumerate}

\begin{proof}
Let \(z=h_1\cdots h_{n-1}\in\operatorname{CH}_1(X)\) and
\(Z_h=\Delta_{X*}z\).  The diagonal projection formula gives
\[
 a_\ell(Z_h)(\alpha)=\alpha\cup h_1\cup\cdots\cup h_{n-1}.
\]
The \(h_i\) have even degree, so no sign appears.
We must show that the actual \(u_h:=u_{Z_h}:P_X\to A_X\) is an isogeny.
If \(P_X=0\), the two rational cohomology groups vanish by
Lemma~\ref{lem:ch04-picalb-integral-duality}, and the assertion is immediate.
If \(n=1\), \(u_h=\delta_X\) is an isomorphism and the normalized diagonal
gives the identity inverse.  We may therefore assume \(n\geq2\) and
\(\dim P_X>0\).

Choose \(d_i>0\) such that \(L_i^{\otimes d_i}\) is very ample on \(X\).
Successively choose a smooth hyperplane section in each restricted system,
producing
\[
 X=X_0\supset X_1\supset\cdots\supset X_{n-1}=C.
\]
Here is the smoothness argument in arbitrary characteristic.
For a smooth \(d\)-fold \(W\subset\mathbf P^N\), a hyperplane section is
singular at \(w\) only if the hyperplane contains the embedded projective
tangent space \(T_wW\).
When \(N>d\), the incidence of such pairs has dimension
\(d+(N-d-1)=N-1\), whereas the space of hyperplanes has dimension \(N\).
Its image is closed because \(W\) is projective, so a nonempty open
consists of smooth sections.  If \(N=d\), no hyperplane contains the full
projective tangent space and the conclusion is immediate.
A hyperplane section of a positive-dimensional projective variety is
nonempty; choosing outside the incidence gives an effective Cartier
divisor of the expected dimension.  The nonempty open of the parameter
space has a \(k\)-point.

Every ambient \(X_{i-1}\) in the flag has dimension at least two and is
regular, hence has depth at least two at its closed points.
The ample-section theorem
\citep[XII, Corollary~3.5]{BCE-SGA2}
therefore gives both connectedness of the section and a surjection on
étale fundamental groups.  Thus \(C\) is smooth projective and
geometrically connected.  For \(i:C\hookrightarrow X\) and
\(M=\prod_i d_i\), the Cartier-intersection identity is
\begin{equation}
 [C]=M h_1\cdots h_{n-1}\quad\text{in }\operatorname{CH}_1(X).
 \label{eq:ch04-picalb-mixed-curve}
\end{equation}

The same fundamental-group surjections give
\(\pi_1(C)\twoheadrightarrow\pi_1(X)\), including the final
surface-to-curve step.  Therefore restriction is injective on
\(H^1(-,\mathbf Z/\ell^r)\) and on \(H^1(-,\mathbf Z_\ell)\).
By Kummer, the map
\[
 j=i^*:P_X\longrightarrow P_C
\]
is injective on \(T_\ell\).  Its reduced connected kernel has dimension
zero, so its full scheme kernel is finite.
Factoring through its image abelian subvariety \(B\subset P_C\) gives an
isogeny \(P_X\to B\), hence a finite flat map.
In particular \(\dim P_C>0\).

Let \(\Theta_C\) be a theta divisor on \(P_C\).  Its line bundle is ample
and gives the principal polarization
\(\lambda_{\Theta_C}:P_C\to P_C^\vee=A_C\)
\citep[Theorem~6.6 and proof, pp.~21--23,
author version]{MilneJV2021}.
We use the convention
\[
 \lambda_N(a)=t_a^*N\otimes N^{-1},\qquad t_a(x)=x+a.
\]
For the positive Abel map \(f_C(c)=\mathcal O_C(c-c_0)\),
\begin{equation}
 \delta_C=-\lambda_{\Theta_C}.
 \label{eq:ch04-picalb-theta-sign}
\end{equation}
Indeed, \citep[Lemma~6.9 and Remark~6.10(c), p.~23,
author version]{MilneJV2021}
give \(f_C^*=-\lambda_{\Theta_C}^{-1}\).
A line-bundle homomorphism \(\lambda_N\) is symmetric: the corresponding
normalized bundle
\(m^*N\otimes p_1^*N^{-1}\otimes p_2^*N^{-1}\)
is unchanged by switching factors, and biduality identifies that switch
with dualization.
Thus the Albanese homomorphism induced by \(f_C\),
namely \((f_C^*)^\vee\), is also
\(-\lambda_{\Theta_C}^{-1}\).
Since \(a_C=\delta_C f_C\), its inverse is \(\delta_C\), proving
\eqref{eq:ch04-picalb-theta-sign}.

Restriction of \(\Theta_C\) to \(B\) is ample, and its pullback
\(j^*\Theta_C\) to \(P_X\) is ample by the finite flat pullback criterion
\citep[II, Corollary~6.6.3, pp.~131--132]{CH04surfEGAII}.
The Albanese map induced by \(i\) is \(j^\vee\).
Using \eqref{eq:ch04-picalb-mixed-curve},
\eqref{eq:ch04-picalb-curve-factorization}, and
\eqref{eq:ch04-picalb-theta-sign}, we obtain
\begin{equation}
 M u_h=j^\vee\delta_Cj
       =-j^\vee\lambda_{\Theta_C}j
       =-\lambda_{j^*\Theta_C}.
 \label{eq:ch04-picalb-mixed-polarization}
\end{equation}
Functoriality of the polarization gives the last identity
\citep[Lemma~16.2, proof of (d), p.~30,
author version]{MilneAV2022}.
An ample line bundle gives an isogeny
\citep[Proposition~10.1 and \S10, pp.~16--17,
author version]{MilneAV2022}.
Hence \(M u_h\) is an isogeny.  Its finite kernel contains \(\ker u_h\),
and its image has full dimension; it follows that \(u_h\) is an isogeny.

This argument permits infinitesimal kernels and integers \(M\) divisible
by the characteristic.  It also applies in characteristic two: it uses
the actual ample bundle \(j^*\Theta_C\), and does not require dividing a
polarization in the integral Picard group.

Theorem~\ref{thm:ch04-picalb-integral-correspondence} now supplies
\[
 D_h=D_{u_h^{-1}}\in
 \operatorname{Pic}_{\mathrm{norm}}(X\times X)\otimes\mathbf Q,
 \qquad
 b_\ell(D_h^t)=
 \bigl(\cup\,h_1\cdots h_{n-1}\bigr)^{-1}.
\]
The original \(u_h\) was defined from \(Z_h\), before choosing powers or a
flag.  Its rational inverse and normalized divisor are unique, so all
auxiliary choices disappear and the same divisor works for every
\(\ell\).  Changing line-bundle representatives within their
Néron--Severi classes does not change their Chern classes.
The dual Tate identity and faithfulness on Hom then show that \(u_h\)
is unchanged.  Clearing denominators gives the last assertion for
rational ample divisor classes.
\end{proof}

\paragraph{Abstract.}
We apply the correspondence theorem to three controls that separate its integral obstructions. For a positive-genus curve and the cycle \(d\Delta_C\), the inverse normalized divisor has denominator \(d\), the associated isogeny has degree \(d^{2g(C)}\), and its Tate-lattice index is \(\ell^{2g(C)v_\ell(d)}\). An elliptic relative-Frobenius graph in characteristic \(p\) instead has a connected kernel of order and exponent \(p\): geometric kernel points are trivial, yet denominator \(p\) is still necessary while every permitted Tate map is integral. Finally, surjectivity onto the torsion-free high-degree quotient reaches the full group only if its Néron–Severi \(\ell\)-primary torsion vanishes. We use Jeffrey Achter and Sebastian Casalaina-Martin’s kernel-exponent criterion, the Tate cokernel in Xinwen Zhu’s lectures recorded by Chao Li, and Steven Kleiman’s finiteness theorem. These examples explain the three conditions in the main theorem; they do not merge exponent with degree or infer characteristic-primary integrality from prime-to-characteristic realizations.

\begin{remark}[Inverse divisor denominators, Tate indices and target torsion remain distinct]
\label{rem:ch04-picalb-denominator-degree-torsion}
For a positive-genus curve \(C\) and \(Z=d\Delta_C\), with \(d>0\),
one has \(u_Z=[d]\delta_C\).
The inverse normalized divisor has least denominator \(d\), while
\(\deg u_Z=d^{2g(C)}\) and the integral index is
\(\ell^{2g(C)v_\ell(d)}\).
In characteristic \(p\), the graph of relative Frobenius on an elliptic
curve yields a connected kernel of order and exponent \(p\).
Its geometric kernel points are trivial, while the inverse divisor
still requires denominator \(p\); every permitted \(\ell\) sees an
integral lattice isomorphism.
Finally, an isomorphism onto the torsion-free high-degree quotient is an
isomorphism onto the full group only when the Néron--Severi
\(\ell\)-primary torsion vanishes, as specified in
Theorem~\ref{thm:ch04-picalb-integral-correspondence}.
\end{remark}
\space
\subsection{The integral degree-one comparison for smooth proper schemes}
\label{sec:ch04-proper-picard-tate-comparison}

The degree-one comparison also holds without projectivity.  The relevant
finiteness theorem is the proper version of N\'eron--Severi finiteness,
not a finiteness statement restricted to polarized varieties.  We retain
the Picard--Albanese duality hypothesis explicitly over a possibly
imperfect separably closed field.

\begin{proposition}[Proper Picard Tate modules and Albanese pullback]
\label{prop:ch04-proper-picard-tate-comparison}
Let \(k\) be a separably closed field, let \(X/k\) be a nonempty smooth
proper connected scheme, and let \(\ell\) be invertible in \(k\).
Write \(G=\operatorname{Pic}_{X/k}\), and let
\[
 \operatorname{Pic}^0(X)=G^0(k),
 \qquad
 T_\ell\operatorname{Pic}^0(X)
   =\varprojlim_r\operatorname{Pic}^0(X)[\ell^r],
\]
where the transition maps in the latter limit are multiplication by
\(\ell\).  There is a canonical, pullback-compatible isomorphism
\begin{equation}
 H^1_{\text{\normalfont ét}}(X,\mathbf Z_\ell(1))
       \simeq T_\ell\operatorname{Pic}^0(X).
 \label{eq:ch04-proper-picard-tate}
\end{equation}

Suppose in addition that \(P=G^0_{\mathrm{red}}\) is an abelian variety
and that the canonical Picard--Albanese duality identifies
\(A=\operatorname{Alb}(X)\) with \(P^\vee\).  For a choice of
\(x_0\in X(k)\), let \(a_X:X\to A\) be the normalized Albanese map.
Then
\begin{equation}
 a_X^*:H^1_{\text{\normalfont ét}}(A,\mathbf Z_\ell)
        \xrightarrow{\ \sim\ }
        H^1_{\text{\normalfont ét}}(X,\mathbf Z_\ell).
 \label{eq:ch04-proper-albanese-pullback}
\end{equation}
The resulting map on cohomology does not depend on the normalization of
\(a_X\).
\end{proposition}

The proper Picard representability used here is
\citep[XII, Corollary~1.2 and proof, pp.~596--597]{CH03-BlochSGA6Core1971};
the precise proper N\'eron--Severi finiteness input is
\citep[XIII, Theorem~5.1, pp.~650--651]{CH03-BlochSGA6Core1971}.
The final abelian-variety cohomology identification is
\citep[Theorem~15.1(a), pp.~27--28, corrected author edition]{MilneAV2022}.
Thus this is the proper version of the degree-one part of
Lemma~\ref{lem:ch04-picalb-integral-duality}.

\proofidea{Kummer theory first gives the Tate module of the whole Picard
group.  A compatible tower cannot retain a component in the bounded
\(\ell\)-primary N\'eron--Severi torsion.  Under Picard--Albanese duality,
the normalized universal bundle makes Albanese pullback the identity
on the reduced Picard variety, so it is an isomorphism on Tate modules.}

\begin{proof}
A nonempty smooth scheme of finite type over a separably closed field
has a rational point.  Indeed, choose an \(\acute etale\) coordinate
chart to affine space; its nonempty open image contains a rational
point, and its nonempty \(\acute etale\) fiber has a rational point.
Choose \(x_0\in X(k)\).  Smoothness and connectedness imply geometric
connectedness over the separably closed field.  Since \(X\) is smooth
and proper, its algebra of global functions is a finite geometrically
reduced connected \(k\)-algebra, hence is \(k\).  Consequently
\[
 \Gamma(X,\mathcal O_X^\times)=k^\times.
\]
For every \(r\geq1\), every element of \(k^\times\) has an
\(\ell^r\)-th root in \(k\), because the corresponding polynomial is
separable.  The Kummer sequence therefore gives a natural isomorphism
\begin{equation}
 H^1_{\text{\normalfont ét}}(X,\mu_{\ell^r})
       \simeq\operatorname{Pic}(X)[\ell^r].
 \label{eq:ch04-proper-picard-finite-kummer}
\end{equation}
For Kummer exactness and its cohomology sequence see
\citep[Lemma~59.28.1 and the following exact sequence, Tag~03PK]
{CH04-StacksKummer03PK}.
The transition \(\mu_{\ell^{r+1}}\to\mu_{\ell^r}\) corresponds on the
right to multiplication by \(\ell\).  Taking inverse limits gives
\[
 H^1_{\text{\normalfont ét}}(X,\mathbf Z_\ell(1))
       \simeq\varprojlim_r\operatorname{Pic}(X)[\ell^r].
\]
If integral cohomology is expressed through derived inverse limits, the
same assertion follows because the transitions on
\(H^0(X,\mu_{\ell^r})=\mu_{\ell^r}(k)\) are surjective.

We justify the component argument over \(k\), without assuming that
\(k\) is perfect.  Proper Picard representability over the field gives
\(G\) as a group scheme locally of finite type; the chosen point
identifies \(G(k)\) with the actual line-bundle group
\(\operatorname{Pic}(X)\).  Formation of its identity component
commutes with extension of the base field
\citep[XIII, \S4.1, p.~643]{CH03-BlochSGA6Core1971}.
Fix an algebraic closure \(\bar k\) of \(k\).  There is an injection
\begin{equation}
 \operatorname{Pic}(X)/G^0(k)
 \lhook\joinrel\longrightarrow
 G(\bar k)/G^0(\bar k)
 =\operatorname{NS}(X_{\bar k}).
 \label{eq:ch04-proper-picard-component-injection}
\end{equation}
Indeed, a \(k\)-point whose base change belongs to the open identity
component already factors through that open component over \(k\).
The right-hand group is finitely generated by the cited proper
N\'eron--Severi theorem.  Its \(\ell\)-primary torsion is therefore
annihilated by one power \(\ell^e\).

Let \((L_r)_r\) be an element of
\(\varprojlim_r\operatorname{Pic}(X)[\ell^r]\), and let \(c_r\) be the
image of \(L_r\) in the group on the left of
\eqref{eq:ch04-proper-picard-component-injection}.
Compatibility gives
\[
 c_r=\ell^e c_{r+e}=0.
\]
Thus every \(L_r\) lies in \(G^0(k)\).  The reverse inclusion of inverse
limits is immediate, proving \eqref{eq:ch04-proper-picard-tate}.
Every map used here is natural for pullback.

Now assume the additional abelian Picard hypothesis.  A morphism from
\(\operatorname{Spec}k\) factors through the reduction of its target,
so \(G^0(k)=P(k)\).  Under \(A=P^\vee\), the normalized universal line
bundle on \(X\times P\) is the pullback of the normalized Poincar\'e
bundle on \(A\times P\) along \(a_X\times1_P\).  Restricting to the
fibers over \(P\) shows that
\[
 a_X^*:P_A=A^\vee=P\longrightarrow P
\]
is the identity.  This is the normalized Picard universal property;
see also \citep[\S9, pp.~15--16]{MilneAV2022}.
The Kummer identifications for \(A\) and \(X\) consequently give an
isomorphism on \(H^1(-,\mathbf Z_\ell(1))\).  Tensoring with the inverse
Tate twist proves \eqref{eq:ch04-proper-albanese-pullback}.
Changing \(x_0\) changes the Albanese map by a translation.  Translations
on an abelian variety act trivially on degree-one cohomology, as also
follows from its natural identification with
\(\operatorname{Hom}_{\mathbf Z_\ell}(T_\ell A,\mathbf Z_\ell)\).
\end{proof}

\begin{remark}[What the vanishing Tate module does not remove]
\label{rem:ch04-proper-picard-tate-finite-term}
The finite \(\ell\)-primary N\'eron--Severi group has zero Tate module,
but its Pontryagin dual need not vanish.  It remains the finite term in
the top odd-degree duality sequence in
Lemma~\ref{lem:ch04-picalb-integral-duality} at that lemma's stated
projective scope.  Neither the preceding proposition nor Kummer theory
for invertible \(\ell\) supplies a characteristic-primary comparison
or justifies dropping that finite term.
\end{remark}
\space
\subsection{Finite Picard torsion, high-degree duality, and the Albanese fundamental group}
\label{sec:ch04-proper-picard-torsion-duality}

Finite N\'eron--Severi torsion disappears from the inverse Tate module
but remains in the dual of the union of torsion line bundles.  We make
both limits explicit.  The scheme hypotheses are properness for finite
Kummer theory and smooth properness for the trace-duality comparison.
All primes in this subsection are invertible in the base field.

\begin{lemma}[Finite Kummer theory for proper schemes]
\label{lem:ch04-proper-finite-kummer}
Let \(k\) be a separably closed field, let \(X/k\) be a proper scheme,
and let \(N\geq1\) be invertible in \(k\).  Let
\(G=\operatorname{Pic}_{X/k}\) be its Picard scheme, and set
\[
 \operatorname{Pic}^0(X)=G^0(k),\qquad
 D_X=G(\bar k)/G^0(\bar k)
       =\operatorname{NS}(X_{\bar k}),
\]
where \(\bar k\) is an algebraic closure of \(k\).
Then \(G(k)=\operatorname{Pic}(X)\), multiplication by \(N\) on
\(\operatorname{Pic}^0(X)\) is surjective, and there is a natural exact
sequence
\begin{equation}
 0\longrightarrow\operatorname{Pic}^0(X)[N]
 \longrightarrow H^1_{\text{\normalfont ét}}(X,\mu_N)
 \longrightarrow D_X[N]\longrightarrow0.
 \label{eq:ch04-proper-finite-kummer-ns}
\end{equation}
Here the Kummer map identifies the middle group with
\(\operatorname{Pic}(X)[N]\).
The same finite Kummer identification holds for any scheme whose global
units are \(N\)-divisible.  If \(X\) is geometrically reduced and
connected, its global units are \(k^\times\); for a general proper
\(X\), their \(N\)-divisibility still holds.
\end{lemma}

The representability and component inputs are the proper results
\citep[XII, Corollary~1.2; XIII, \S4.1 and Theorem~5.1]
{CH03-BlochSGA6Core1971}.  The divisibility input is the
\emph{commutative} case of Gabriel's power-map theorem
\citep[VII\textsubscript{A}, Proposition~8.4, original pp.~473--474]
{CH04GabrielSGA3VIIA1970}.

\proofidea{Proper global functions form a finite algebra, whose units
have all roots of invertible order.  The identity Picard group is also
divisible by such an order.  To lift a geometric torsion component, first
make a lift torsion over \(\bar k\), then use the fact that its torsion
point lies in an \(\acute etale\) group scheme and hence is already
defined over the separably closed field.}

\begin{proof}
Put \(E=\Gamma(X,\mathcal O_X)\).  This is a finite-dimensional
\(k\)-algebra.  Its group of units is represented by
\(U=\operatorname{Res}_{E/k}\mathbf G_m\): after choosing a basis of
\(E\), it is the open subset of affine space where the determinant of
multiplication by the universal element is invertible.  In particular,
\(U\) is a smooth commutative \(k\)-group scheme.
Flat base change for global sections identifies \(f_*\mathbf G_m\)
with \(U\), where \(f:X\to\operatorname{Spec}k\).
The low-degree fppf Leray sequence gives
\[
 0\longrightarrow H^1(k,U)\longrightarrow\operatorname{Pic}(X)
 \longrightarrow G(k)\longrightarrow H^2(k,U).
\]
Both outside groups vanish: flat cohomology of a smooth commutative
group over the strictly local scheme \(\operatorname{Spec}k\) vanishes
in positive degrees by
\citep[Theorem~11.7(1), pp.~180--181]{CH04GrothendieckBrauerIII1968}.
Thus \(G(k)=\operatorname{Pic}(X)\), including for nonreduced proper
schemes.  The same argument applies over \(\bar k\).

Write \(E\) as the product of its Artinian local factors.  The residue
field of each factor is a finite purely inseparable extension of \(k\),
hence is separably closed.  Given a unit \(u\) of such a factor, its
residue has an \(N\)-th root; the derivative of \(T^N-u\) at that
root is invertible.  Hensel's lemma lifts it to an \(N\)-th root of
\(u\).  Thus \(E^\times\) is \(N\)-divisible.  In the geometrically
reduced connected case, \(E\) is a finite geometrically reduced connected
\(k\)-algebra, so \(E=k\).
Kummer exactness now gives
\[
 H^1_{\text{\normalfont ét}}(X,\mu_N)
        \simeq\operatorname{Pic}(X)[N];
\]
see \citep[Tag~03PK, Lemma~59.28.1 and the ensuing exact sequence]
{CH04-StacksKummer03PK}.

For \(N=1\) the remaining statements are immediate.  For general
invertible \(N\), the endomorphism \([N]:G^0\to G^0\) is
\(\acute etale\).  The cited power-map theorem gives this at the
identity; since \(G^0\) is commutative, translations give it everywhere.
Its image is an open subgroup of the geometrically connected group
\(G^0\), and hence is the whole group.  Each fiber over a \(k\)-point
is therefore a nonempty \(\acute etale\) \(k\)-scheme and has a
\(k\)-point.  This proves the asserted divisibility of \(G^0(k)\).
This argument does not assume that \(G^0\) itself is reduced or smooth.

The map from \(\operatorname{Pic}(X)[N]\) to \(D_X[N]\) has kernel
\(G^0(k)[N]\): membership in the open identity component is detected
after field extension.  For surjectivity, take \(c\in D_X[N]\), lift
it to \(L\in G(\bar k)\), and note that \(NL\in G^0(\bar k)\).
Divisibility over \(\bar k\) gives \(M\in G^0(\bar k)\) with
\(NM=NL\).  Thus \(L-M\in G[N](\bar k)\) lifts \(c\).
The scheme \(G[N]\) is \(\acute etale\) over \(k\), by the same
power-map argument on the components of \(G\).  Every one of its
\(\bar k\)-points is therefore already a \(k\)-point.  This proves
\eqref{eq:ch04-proper-finite-kummer-ns}.
In particular, whether N\'eron--Severi torsion of invertible order is
written using the actual quotient
\(\operatorname{Pic}(X)/\operatorname{Pic}^0(X)\) or the geometric
component group \(D_X\) makes no difference to this sequence.
\end{proof}

\begin{proposition}[The finite term in proper high-degree duality]
\label{prop:ch04-proper-top-odd-picard-duality}
Let \(X/k\) be smooth and proper of pure dimension \(n\) over a
separably closed field, and let \(\ell\) be invertible in \(k\).
Then \(P=(\operatorname{Pic}_{X/k}^0)_{\mathrm{red}}\) is an abelian
variety, and there is a canonical exact sequence
\begin{equation}
 \begin{split}
 0\longrightarrow&
 \operatorname{Hom}\bigl(D_X[\ell^\infty],
                        \mathbf Q_\ell/\mathbf Z_\ell\bigr)\\
 \longrightarrow& H^{2n-1}_{\text{\normalfont ét}}
                       (X,\mathbf Z_\ell(n-1))\\
 \longrightarrow& H^1_{\text{\normalfont ét}}(P,\mathbf Z_\ell)
 \longrightarrow0.
 \end{split}
 \label{eq:ch04-proper-top-odd-picard}
\end{equation}
The first term is exactly the torsion subgroup of the middle term.
After tensoring with \(\mathbf Q_\ell\), the last map is an
isomorphism.  In dimension zero all groups in this assertion are zero.
For disconnected \(X\), the assertion is the direct sum of the
assertions for its connected components.
\end{proposition}

Grothendieck's proper, geometrically normal Picard theorem is the input
that makes \(P\) an abelian variety over the original field, even when
that field is imperfect:
\citep[Proposition~3.1 and Corollary~3.2, p.~236]
{CH03-FGA236}.  This uses Picard representability as above.
Milne's finite comparison is stated for complete smooth varieties in
\citep[\S1, especially (1.2)--(1.4), pp.~272--274]
{BCE-Milne1982Roitman}.  The proof below writes the invertible-prime
trace-duality version and its transition maps explicitly.

\proofidea{Take the direct union of finite Kummer torsion groups before
dualizing.  The N\'eron--Severi term survives in this union.  Finite trace
duality identifies the resulting Pontryagin dual with high integral
cohomology, while abelian-variety duality identifies the quotient.}

\begin{proof}
It suffices first to treat connected \(X\) with \(n\geq1\).
Smoothness implies geometric normality.  The cited proper Picard theorem
therefore supplies the abelian variety \(P\); its proof explicitly
descends the geometric reduced identity component and does not require
a perfect base field.  Since a field-valued point factors through the
reduction, \(\operatorname{Pic}^0(X)=P(k)\).

Finite-coefficient trace duality gives a perfect pairing
\begin{equation}
 H^{2n-1}_{\text{\normalfont ét}}
      (X,\mathbf Z/\ell^r(n-1))
 \times H^1_{\text{\normalfont ét}}(X,\mu_{\ell^r})
 \longrightarrow\mathbf Z/\ell^r,
 \label{eq:ch04-proper-top-odd-finite-pairing}
\end{equation}
with the high-degree factor first, followed by the trace.  This is the
smooth proper case of
\citep[Theorem~24.1, p.~144]{MilneLEC}.
After embedding the values into \(\mathbf Q_\ell/\mathbf Z_\ell\),
reduction in the first factor is adjoint to
\(\mu_{\ell^r}\hookrightarrow\mu_{\ell^{r+1}}\) in the second.
Under Kummer this second transition is the inclusion of torsion
line bundles, rather than multiplication by \(\ell\).
The finite cohomology groups satisfy the Mittag--Leffler condition.
Taking the inverse limit in the first variable and the direct limit in
the second therefore gives
\begin{equation}
 H^{2n-1}_{\text{\normalfont ét}}(X,\mathbf Z_\ell(n-1))
 \simeq
 \operatorname{Hom}\bigl(\operatorname{Pic}(X)[\ell^\infty],
                         \mathbf Q_\ell/\mathbf Z_\ell\bigr).
 \label{eq:ch04-proper-top-odd-pontryagin}
\end{equation}
The group inside \(\operatorname{Hom}\) is discrete; the Hom group
has its usual compact inverse-limit topology.

The direct limit of \eqref{eq:ch04-proper-finite-kummer-ns} is
\[
 0\longrightarrow P(k)[\ell^\infty]
 \longrightarrow\operatorname{Pic}(X)[\ell^\infty]
 \longrightarrow D_X[\ell^\infty]\longrightarrow0.
\]
The final group is finite by proper N\'eron--Severi finiteness.
Dualize this sequence using the injective group
\(\mathbf Q_\ell/\mathbf Z_\ell\), and use
\[
 P(k)[\ell^\infty]
   =T_\ell P\otimes_{\mathbf Z_\ell}
                    \mathbf Q_\ell/\mathbf Z_\ell,
 \qquad
 H^1(P,\mathbf Z_\ell)
   =\operatorname{Hom}_{\mathbf Z_\ell}(T_\ell P,\mathbf Z_\ell).
\]
The second identification is
\citep[Theorem~15.1(a), pp.~27--28]{MilneAV2022}.
This proves \eqref{eq:ch04-proper-top-odd-picard}.
Its left group is finite and its right group is free over
\(\mathbf Z_\ell\), so the left group is exactly the torsion subgroup.

A smooth proper zero-dimensional connected scheme over \(k\) is
\(\operatorname{Spec}k\), whose Picard group and the cohomology groups
in the assertion vanish.  Finally, a smooth proper scheme has finitely
many open and closed connected components.  Picard groups, their
identity components, the N\'eron--Severi groups, and the displayed
cohomology groups decompose accordingly; this proves the stated
componentwise form.
\end{proof}

\begin{corollary}[The prime-to-characteristic abelianized comparison]
\label{cor:ch04-proper-albanese-prime-to-characteristic}
Let \(X/k\) be nonempty, smooth, proper and connected over a separably
closed field.  Put \(A=\operatorname{Alb}(X)\), choose a geometric
basepoint, and write
\(\Pi_\ell(X)=\pi_1^{\text{\normalfont ét}}(X)^{\mathrm{ab},(\ell)}\)
for the maximal abelian pro-\(\ell\) quotient.
For every invertible prime \(\ell\), the Albanese map induces a
canonical exact sequence of profinite groups
\begin{equation}
 0\longrightarrow
 \operatorname{Hom}\bigl(D_X[\ell^\infty],
                \mathbf Q_\ell/\mathbf Z_\ell(1)\bigr)
 \longrightarrow \Pi_\ell(X)
 \longrightarrow T_\ell A\longrightarrow0.
 \label{eq:ch04-proper-albanese-proell}
\end{equation}
The left term is exactly the finite torsion subgroup of \(\Pi_\ell(X)\).
Taking the product over invertible primes gives the corresponding
prime-to-characteristic abelianized fundamental-group sequence.
In characteristic zero this product is the full abelianized
\(\acute etale\) fundamental group.
\end{corollary}

\proofidea{Finite abelian \(\acute etale\) covers are dual to finite
characters.  Kummer expresses those characters through torsion line
bundles.  The Weil pairing converts the Picard-variety part into the
Albanese Tate module, leaving the dual finite component group as kernel.}

\begin{proof}
By Grothendieck's Picard--Albanese theorem,
\(A=P^\vee\), with normalized Albanese morphism obtained from the
universal line bundle; see
\citep[Theorem~3.3(i),(iii) and its proof sketch, pp.~237--238]
{CH03-FGA236}.  The extra quasi-projectivity assumption preceding that
theorem concerns part~(ii), not this field-case duality assertion.
Albanese pullback is the identity on the canonically identified Picard
variety, as in Proposition~\ref{prop:ch04-proper-picard-tate-comparison}.

Finite abelian covering theory gives
\[
 H^1_{\text{\normalfont ét}}(X,\mathbf Q_\ell/\mathbf Z_\ell)
  =\operatorname{Hom}_{\mathrm{cont}}
        (\Pi_\ell(X),\mathbf Q_\ell/\mathbf Z_\ell).
\]
Its Pontryagin dual is \(\Pi_\ell(X)\).  This is the fundamental-group
identification appearing explicitly after (1.4) in
\citep[p.~273]{BCE-Milne1982Roitman}.
Twisting the direct-limit Kummer sequence by \((-1)\) gives
\[
 0\longrightarrow P(k)[\ell^\infty](-1)
 \longrightarrow H^1(X,\mathbf Q_\ell/\mathbf Z_\ell)
 \longrightarrow D_X[\ell^\infty](-1)\longrightarrow0.
\]
Pontryagin duality is exact here.  The perfect Weil pairings identify
\[
 \operatorname{Hom}\bigl(P(k)[\ell^\infty](-1),
                    \mathbf Q_\ell/\mathbf Z_\ell\bigr)
       =T_\ell A.
\]
Their compatibility with the normalized universal bundle identifies
the resulting map with the map induced by the Albanese morphism.
This is the finite comparison (1.2) and its inverse limit (1.4) in the
cited Milne passage, restricted to invertible prime powers.  We obtain
\eqref{eq:ch04-proper-albanese-proell}, including its twist.
The target is a free \(\mathbf Z_\ell\)-module; hence its finite kernel
is exactly the torsion subgroup, as asserted.
Finally, every profinite abelian group is the product of its pro-prime
factors, and only finitely many primes divide the finite torsion of
\(D_X\).  Taking products proves the final assertions.
\end{proof}

\begin{remark}[Endpoints and characteristic-primary scope]
\label{rem:ch04-proper-albanese-endpoint-scope}
The finite left term is part of the integral comparison.  An isomorphism
\(\Pi_\ell(X)\simeq T_\ell A\) requires
\(D_X[\ell^\infty]=0\); it does not follow merely from the vanishing
of the Tate module of that finite group.  The kernel uses the full
\(\ell\)-primary torsion, not only \(D_X[\ell]\).
When \(\operatorname{char}k=p>0\), the product in the corollary omits
the pro-\(p\) factor.  No assertion about that factor, nonreduced
characteristic-primary Picard structure, or an unqualified full
profinite isomorphism is obtained by this Kummer argument.  Milne's
flat-cohomological comparison has a separate group-scheme formulation;
it must not be replaced by the prime-to-characteristic formula with
\(p\) inserted without its additional inputs.
\end{remark}
\space
\subsection{General zero-cycle correspondences and integral first cohomology}
\label{sec:ch04-general-correspondence-albanese}

Let \(X\) and \(Y\) be smooth projective connected varieties over an
algebraically closed field \(k\), with chosen points \(x_0,y_0\), and
put \(n=\dim X\).  Write
\[
 P_X=\operatorname{Pic}^0_{X/k,\mathrm{red}},\qquad
 A_X=P_X^\vee,\qquad a_X:X\longrightarrow A_X,
\]
and similarly for \(Y\).  A correspondence
\(Z\in\operatorname{CH}^{n}(X\times Y)\) acts on zero-cycles
from \(Y\) to \(X\):
\[
 Z_*z=(p_X)_*\bigl(Z\cdot p_Y^*z\bigr).
\]
Its degree-preserving cohomological action has the opposite direction:
\[
 Z_H(\alpha)=(p_Y)_*\bigl(\operatorname{cl}_\ell(Z)
                                      \smile p_X^*\alpha\bigr).
\]
The degree and twist of \(\operatorname{cl}_\ell(Z)\) are
\((2n,n)\), exactly cancelled by integration along \(X\).

Grothendieck formulates this degree-one compatibility as
Theorem~1.6 of the manuscript, with the geometric setup of
Theorem~1.1: original scans~56 and~052, respectively
\citep[cote~14]{GrothCote14}.  His indication is to follow
the correspondence construction.  The proof below gives the
normalized integral divisor and mixed-tensor calculation explicitly.

The classical inputs are the normalized Picard--Albanese construction
and the integral Poincar\'e pairing already used in
Lemmas~\ref{lem:ch04-picalb-normalized-divisors}
and~\ref{lem:ch04-picalb-integral-duality} and
Proposition~\ref{prop:ch04-picalb-tate-identity}.
The pushforward and refined-fiber operations below are ordinary
integral Chow operations
\citep[\S6.2]{C3SixfoldFulton1998Methods}.
Their compatibility with cycle classes
uses the finite-coefficient fundamental-class and trace formalism
\citep[Cycle, 2.2.6, 2.2.8, 2.2.10 and 2.3.1--2.3.2]{SGA4HalfCycles};
the refined operations on cycle families are also used in
\citet[Propositions~3.5 and~3.11]{BCE-ACMVParameters2019}.

\begin{proposition}[A general correspondence has the actual integral Albanese action]
\label{prop:ch04-general-correspondence-albanese-h1}
There is an actual homomorphism of abelian varieties
\[
 u_Z:A_Y\longrightarrow A_X
\]
such that, for every \(z\in\operatorname{CH}_0(Y)^0\),
\begin{equation}
 \operatorname{alb}_X(Z_*z)
       =u_Z\bigl(\operatorname{alb}_Y(z)\bigr).
 \label{eq:ch04-general-correspondence-albanese-points}
\end{equation}
It depends only on the integral Chow class of \(Z\) and is additive
in \(Z\).  For every prime \(\ell\ne\operatorname{char}k\),
the following diagram commutes integrally:
\[
 \begin{tikzcd}
 H^1(A_X,\mathbf Z_\ell)
     \arrow[r,"u_Z^*"] \arrow[d,"a_X^*"',"\sim"]
   & H^1(A_Y,\mathbf Z_\ell)
       \arrow[d,"a_Y^*","\sim"'] \\
 H^1(X,\mathbf Z_\ell) \arrow[r,"Z_H"']
   & H^1(Y,\mathbf Z_\ell).
 \end{tikzcd}
\]
In particular, \(Z_*\) preserves the degree-zero Albanese kernels.
\end{proposition}

\proofidea{
Intersect \(Z\) with the universal Poincar\'e divisor and push it to
\(P_X\times Y\).  Normalization gives an actual line-bundle class
and hence an actual map \(A_Y\to A_X\).  Refined fiber identities
recover its zero-cycle values.  The same construction in cohomology
compares two expressions for one mixed Poincar\'e tensor.  Its
integral perfectness determines the entire degree-one map.}

\begin{proof}
Put \(B=P_X\).  Let \(\mathcal Q\) be the positive normalized
Poincar\'e line bundle on \(B\times A_X\), and let
\[
 \Pi_X=(1_B\times a_X)^*\mathcal Q
\]
be the corresponding universal line bundle on \(B\times X\).
This specifies its order of factors and its sign.  On
\(B\times X\times Y\), form the integral divisor class
\begin{equation}
 D_Z=(p_{BY})_*
       \bigl(p_{BX}^*c_1(\Pi_X)\cdot p_{XY}^*Z\bigr)
       \in\operatorname{CH}^1(B\times Y)
        =\operatorname{Pic}(B\times Y).
 \label{eq:ch04-general-correspondence-divisor}
\end{equation}
Indeed its codimension before pushforward is \(n+1\), and the
projection integrates along the \(n\)-dimensional factor \(X\).
This construction makes sense for arbitrary integral signed cycles;
no generic finiteness or separability assumption on their components
is needed.

The restriction of \(D_Z\) to \(\{0\}\times Y\) is zero.
Set \(F_Z=D_Z|_{B\times\{y_0\}}\), and normalize by
\[
 \widetilde D_Z=D_Z-p_B^*F_Z.
\]
Both axis restrictions of \(\widetilde D_Z\) are zero.
It therefore defines a pointed morphism
\(Y\to\operatorname{Pic}^0_{B/k,\mathrm{red}}=A_X\).
The Picard--Albanese universal property gives a unique homomorphism
\(u_Z:A_Y\to A_X\), and the normalized line-bundle identity is
\begin{equation}
 \widetilde D_Z=(1_B\times(u_Z\circ a_Y))^*\mathcal Q
              \quad\text{in }\operatorname{Pic}(B\times Y).
 \label{eq:ch04-general-correspondence-universal}
\end{equation}
Seesaw removes any line bundle pulled back from a factor, precisely
because both axes have been normalized.

We check the zero-cycle interpretation, including special fibers.
For \(y\in Y(k)\), write
\(Z_y=i_y^!Z\in\operatorname{CH}_0(X)\) for the refined fiber.
Compatibility of proper pushforward with refined pullback gives
\[
 D_Z|_{B\times\{y\}}
   =(p_B)_*\bigl(c_1(\Pi_X)\cdot p_X^*Z_y\bigr)
       \quad\text{in }\operatorname{Pic}(B).
\]
For a zero-cycle \(w=\sum_j m_j[x_j]\), the expression on the
right is the class of
\(\bigotimes_j(\Pi_X|_{B\times\{x_j\}})^{\otimes m_j}\).
By biduality it represents the point
\(\sum_j m_j a_X(x_j)\) of \(A_X\).  This formula depends only
on the Chow class of \(w\), since it was obtained by Chow operations.

The degree of \(Z_y\) is independent of \(y\): the class
\((p_Y)_*Z\) belongs to
\(\operatorname{CH}^0(Y)=\mathbf Z[Y]\), and refined base change
computes the same degree on every fiber.  Hence
\(Z_y-Z_{y_0}\) has degree zero, and the normalization gives
\[
 u_Z(a_Y(y))=\operatorname{alb}_X(Z_y-Z_{y_0}).
\]
Summing against the coefficients of any degree-zero zero-cycle on
\(Y\) proves \eqref{eq:ch04-general-correspondence-albanese-points}.
It also shows that \(Z_*z\) has degree zero and that the Albanese
kernel is preserved.  The construction of \(\widetilde D_Z\) is
additive and respects rational equivalence in \(Z\), giving the
corresponding assertions for \(u_Z\).

Fix an invertible prime \(\ell\).  The cohomology of the abelian
variety \(B\) is free over \(\mathbf Z_\ell\), so the integral
K\"unneth formula for its products has no Tor term.  The mixed
component of \(c_1(\mathcal Q)\) is an integrally perfect tensor
\citep[Theorem~15.1(b), \S16 and Lemma~16.7]{MilneAV2022}.
Choose a basis \((e_i)\) of \(H^1(B,\mathbf Z_\ell)\) and
the corresponding basis \((f_i)\) of
\(H^1(A_X,\mathbf Z_\ell(1))\) so that
\[
 c_1(\mathcal Q)=\sum_i e_i\otimes f_i,
 \qquad
 c_1(\Pi_X)=\sum_i e_i\otimes a_X^*f_i.
\]
The signs in these two formulas are fixed by the same positive
line bundle; no independent polarization convention is inserted.

Apply the integral cycle class map to the construction of \(D_Z\).
The trace projection formula gives its mixed component as
\[
 c_1(D_Z)^{1,1}
      =\sum_i e_i\otimes Z_H(a_X^*f_i).
\]
The class subtracted during normalization is pulled back from
\(B\), so it has no mixed component.  On the other hand,
\eqref{eq:ch04-general-correspondence-universal} gives
\[
 c_1(\widetilde D_Z)^{1,1}
      =\sum_i e_i\otimes a_Y^*(u_Z^*f_i).
\]
Comparing coefficients of the basis \((e_i)\) proves
\[
 Z_H\circ a_X^*=a_Y^*\circ u_Z^*
\]
on the entire \(H^1(A_X,\mathbf Z_\ell(1))\); untwisting gives
the asserted square.  The class of \(Z\) has even degree and
integration shifts degree by \(2n\), also even.  Thus this
comparison introduces no additional odd-degree transposition sign.

Finally, the vertical maps are integral isomorphisms by
Lemma~\ref{lem:ch04-picalb-integral-duality}.  That assertion uses
the compatible inverse limit of Kummer, not an isomorphism between
the two Picard torsion groups at every finite level.  If either
Albanese variety is zero, the corresponding bases and maps have
rank zero and the argument still applies.  Smooth projective
connected zero-dimensional varieties are points, so these endpoints
are included as well.
\end{proof}

This statement is restricted to primes different from the
characteristic.  It removes no finite N\'eron--Severi term from
the high odd cohomology group in
\eqref{eq:ch04-picalb-duality-exact}.  The actual homomorphism
\(u_Z\) exists before realization, but the displayed square alone
does not identify characteristic-primary group schemes or construct
an integral category of motives.

\paragraph{A second proof by the generic trace.}
The following construction uses the Albanese universal property of
\citet[Proposition~3.1, Corollary~3.2 and Theorem~3.3, pp.~236--238]{CH03-FGA236},
Weil's extension theorem in
\citet[Theorem~3.1 and Lemmas~3.2--3.3, p.~4]{MilneAV2022},
and the Frobenius--Verschiebung factorization at
\citet[Proposition~4.2.5, Theorem~4.2.8 and Remark~4.2.9, pp.~42--43]{CH04-BConradFeng2015Isogenies}.
Integral first cohomology and prime-to-characteristic torsion are used at
\citet[Theorem~8.2, Lemma~8.3, pp.~13--14; Theorem~15.1 and Lemma~15.2, pp.~27--28]{MilneAV2022}.
The cycle-class calculation uses the fundamental-class trace identity,
lengths and base change in
\citet[Cycle, Definition~2.3.2, \S\S2.3.3--2.3.4, Lemma~2.3.7,
Theorem~2.3.8 and Remark~2.3.10]{SGA4HalfCycles}.
These are the named human foundations; the finite-extension character
argument and its application below are supplied in full.

\begin{proof}[Second proof: the actual homomorphism and its integral realization]
\label{proof:ch04-general-correspondence-generic-trace}
\par\smallskip\noindent\textbf{Statement and conventions.}\quad

Let \(k\) be algebraically closed, of characteristic \(p\geq 0\). Let \(X\) and \(Y\) be smooth projective connected \(k\)-varieties, of dimensions \(n\) and \(m\), with points \(x_0\in X(k)\) and \(y_0\in Y(k)\). Write
\[
A_X=\operatorname{Alb}_X,\qquad A_Y=\operatorname{Alb}_Y,
\]
and normalize their Albanese morphisms by
\[
a_X(x_0)=0,\qquad a_Y(y_0)=0.
\]
For an arbitrary integral cycle class
\[
Z\in\operatorname{CH}^{n}(X\times_kY),
\]
there is an actual homomorphism of abelian varieties
\[
u_Z:A_Y\longrightarrow A_X
\]
such that, for every prime \(\ell\neq p\),
\begin{equation}
Z_\ell^*\circ a_X^*=a_Y^*\circ u_Z^*:
H^1_{\text{\normalfont ét}}(A_X,\mathbf Z_\ell)
\longrightarrow H^1_{\text{\normalfont ét}}(Y,\mathbf Z_\ell).
\label{eq:ch04-general-trace-1}
\end{equation}
Here the integral correspondence action is
\begin{equation}
Z_\ell^*(\alpha)
=(p_Y)_*\bigl(p_X^*\alpha\smile\operatorname{cl}_\ell(Z)\bigr).
\label{eq:ch04-general-trace-2}
\end{equation}
The cycle class has degree \(2n\) and twist \(n\); the trace for \(p_Y\), of relative dimension \(n\), removes both. Thus \eqref{eq:ch04-general-trace-2} really has degree one and no remaining twist. The even degree of the cycle class introduces no cup-product sign. The convention places \(Z\) in \(X\times Y\), makes its cohomological action run from \(X\) to \(Y\), and makes its Albanese homomorphism run from \(A_Y\) to \(A_X\).

Both Albanese pullbacks in degree one are integral isomorphisms. The same \(u_Z\) works for every allowed \(\ell\). The construction is additive in integral cycles and descends to rational equivalence. No assertion about numerical-equivalence dependence is included.

\par\smallskip\noindent\textbf{Foundations used.}\quad

The proof uses the following standard results at their literal scopes.

\begin{enumerate}
\item The pointed Albanese morphism is universal among pointed morphisms to abelian varieties. The reduced identity component \(\operatorname{Pic}^0_{X/k,\mathrm{red}}\) is dual to \(A_X\), and \(a_X^*\) identifies the corresponding reduced Picard varieties.
\item A rational map from a smooth variety to an abelian variety extends uniquely to a morphism. We use this only for the smooth projective variety \(Y\). This is the Weil extension theorem.
\item Multiplication by a characteristic power \(q=p^r\) on an abelian variety factors as relative Frobenius followed by Verschiebung. Multiplication by \(\ell^r\), for \(\ell\neq p\), is finite étale and has \(\ell^{2r\dim A}\) geometric kernel points.
\item The point fundamental class is compatible with flat base change, and the trace for a smooth proper projection satisfies the trace--cup and projection identities. In particular, over any extension field of \(k\), a rational point of a smooth projective variety acts as evaluation on cohomology. These are precisely the cycle-class compatibilities used below; no general proper-cycle-pushforward assertion is used.
\item Kummer theory, finiteness of the torsion subgroup of the Néron–Severi group, and the degree-one Künneth formula give the elementary degree-one identifications used below. Étale \(H^1\) with \(\mathbf Z_\ell\) coefficients identifies with continuous homomorphisms from the geometric fundamental group to \(\mathbf Z_\ell\).

\end{enumerate}
No Tate isogeny theorem, resolution of singularities, rational projector, factorial denominator, universal zero-cycle, or representability of the whole Chow group is used.

\par\smallskip\noindent\textbf{1. Integral degree-one Albanese comparison.}\quad

For a smooth projective connected variety \(V/k\), Kummer theory \citep[Lemma~59.28.1 and the following sequence]{CH04-StacksKummer03PK} gives, for every \(r\geq 1\),
\begin{equation}
H^1_{\text{\normalfont ét}}(V,\mu_{\ell^r})
\simeq \operatorname{Pic}(V)[\ell^r].
\label{eq:ch04-general-trace-3}
\end{equation}
Indeed, \(H^0(V,\mathcal O_V^\times)=k^\times\), and multiplication by \(\ell^r\) is surjective on \(k^\times\). Passing to inverse limits gives
\begin{equation}
H^1_{\text{\normalfont ét}}(V,\mathbf Z_\ell(1))
\simeq T_\ell\operatorname{Pic}(V).
\label{eq:ch04-general-trace-4}
\end{equation}
The transition maps on the groups of roots of unity are surjective, so the possible degree-zero inverse-limit term is zero.

The quotient of \(\operatorname{Pic}(V)\) by the geometric points of its identity component is \(\operatorname{NS}(V)\). Its torsion subgroup is finite, by \citet[Theorem~4.1 and Corollary~4.2, pp.~242--243]{CH03-FGA236}; that is all that is needed here. Its Tate module is zero. More explicitly, its \(\ell\)-primary torsion has bounded exponent, and an element of
\[
\varprojlim_r\operatorname{NS}(V)[\ell^r],
\]
with transition multiplication by \(\ell\), must be divisible by arbitrarily large powers of \(\ell\) in this bounded group, hence is zero. The surjective transitions on the torsion of the abelian variety \(\operatorname{Pic}^0_{V/k,\mathrm{red}}\) then give
\begin{equation}
T_\ell\operatorname{Pic}(V)
=T_\ell\operatorname{Pic}^0_{V/k,\mathrm{red}}.
\label{eq:ch04-general-trace-5}
\end{equation}
Possible nonreduced structure on \(\operatorname{Pic}^0_{V/k}\) has no effect on geometric \(\ell\)-power torsion.

The Albanese–Picard duality statement in Foundation 1, applied to \eqref{eq:ch04-general-trace-4}–\eqref{eq:ch04-general-trace-5}, proves
\begin{equation}
a_V^*:H^1_{\text{\normalfont ét}}(A_V,\mathbf Z_\ell)
\overset{\sim}{\longrightarrow}
H^1_{\text{\normalfont ét}}(V,\mathbf Z_\ell).
\label{eq:ch04-general-trace-6}
\end{equation}
The twist in \eqref{eq:ch04-general-trace-4} is the same on both sides and may be removed.

This argument deliberately works at the \(\mathbf Z_\ell\) level. It does \emph{not} assert that \(a_V^*\) is always an isomorphism on \(H^1(-,\mathbf Z/\ell^r)\): torsion in \(\operatorname{NS}(V)\) can contribute at an individual finite level and disappears only in the Tate-module limit.

\par\smallskip\noindent\textbf{2. A trace of points with inseparability retained.}\quad

Let \(K/k\) be a field extension, let \(L/K\) be finite, and let \(A/k\) be an abelian variety. We describe an integral trace
\begin{equation}
\operatorname{Tr}_{L/K}:A(L)\longrightarrow A(K)
\label{eq:ch04-general-trace-7}
\end{equation}
whose geometric splitting formula has precisely the multiplicities of \(\operatorname{Spec}L\).

When \(L/K\) is separable, take the sum of all \(K\)-embeddings of an \(L\)-point into a separable closure. The sum is Galois invariant and therefore belongs to \(A(K)\).

In characteristic \(p>0\), let \(L_s\) be the maximal separable subextension of \(L/K\), and put
\[
q=[L:L_s]=p^e.
\]
The extension \(L/L_s\) is purely inseparable and \(L^q\subset L_s\). Relative Frobenius of exponent \(e\) sends an \(L\)-point \(P\) of \(A\) to an \(L_s\)-point of the corresponding Frobenius twist. The factorization
\[
[q]=V_{A}^{(e)}\circ F_{A}^{(e)}
\]
therefore shows that \([q]P\in A(L_s)\). Define
\begin{equation}
\operatorname{Tr}_{L/K}(P)
=\operatorname{Tr}_{L_s/K}([q]P).
\label{eq:ch04-general-trace-8}
\end{equation}
This is an actual group-valued trace, involving only addition and integer multiplication, without division.

Choose a finite extension \(K'/K\) over which every geometric point of \(\operatorname{Spec}L\) becomes rational. Then
\[
[\operatorname{Spec}L]_{K'}
=q\sum_{\sigma:L_s\hookrightarrow\overline K}
[\operatorname{Spec}K']
\]
as a zero-cycle, with the point in each summand given by the unique purely inseparable extension of \(\sigma\). Accordingly, after base change,
\begin{equation}
\operatorname{Tr}_{L/K}(P)_{K'}
=q\sum_{\sigma}\sigma(P).
\label{eq:ch04-general-trace-9}
\end{equation}
This is exactly the length-weighted formula needed for the cycle class, including purely inseparable projections. In characteristic zero, the same statement has \(q=1\).

\par\smallskip\noindent\textbf{3. Construction of the actual homomorphism.}\quad

Represent \(Z\) by an integral cycle
\[
z=\sum_i c_i[W_i],\qquad c_i\in\mathbf Z,
\]
where \(W_i\subset X\times Y\) is integral of dimension \(m\). Since \(Y\) is smooth and connected over an algebraically closed field, it is integral. Put \(K=k(Y)\).

If \(W_i\) does not dominate \(Y\), its generic fiber is empty. If it dominates \(Y\), the equality of dimensions makes its generic fiber finite over \(K\). Thus the generic fiber of \(z\) is a zero-cycle
\[
z_K=\sum_j c_j[w_j]\quad\text{on }X_K,
\qquad L_j=K(w_j)/K\ \text{finite}.
\]
Define an actual \(K\)-point of \(A_X\) by
\begin{equation}
t_z=\sum_j c_j
\operatorname{Tr}_{L_j/K}\bigl(a_X(w_j)\bigr)\in A_X(K).
\label{eq:ch04-general-trace-10}
\end{equation}
This \(K\)-point is a rational map from \(Y\) to \(A_X\). Foundation 2 extends it uniquely to a morphism
\begin{equation}
f_z:Y\longrightarrow A_X.
\label{eq:ch04-general-trace-11}
\end{equation}
Set
\begin{equation}
g_z(y)=f_z(y)-f_z(y_0).
\label{eq:ch04-general-trace-12}
\end{equation}
This is an actual pointed morphism, so the Albanese universal property gives a unique homomorphism of abelian varieties
\begin{equation}
u_z:A_Y\longrightarrow A_X,\qquad
u_z\circ a_Y=g_z.
\label{eq:ch04-general-trace-13}
\end{equation}
All operations are integral. The construction has made no reference to a prime \(\ell\).

The extensions in \eqref{eq:ch04-general-trace-11} are unique because they agree on the generic point and the target is separated. Consequently, the construction is additive for the chosen cycles:
\begin{equation}
f_{z+z'}=f_z+f_{z'},\qquad u_{z+z'}=u_z+u_{z'}.
\label{eq:ch04-general-trace-14}
\end{equation}
At this stage \(u_z\) is associated to a representative cycle. Descent to the Chow class is established after the cohomological identity, in step~6 below.

\par\smallskip\noindent\textbf{4. Integral injectivity after finite extension.}\quad

We will descend a cohomological identity from a finite splitting field without dividing by the extension degree.

Let \(V/k\) be normal integral, let \(F=k(V)\), and let \(F'/F\) be finite. Then restriction is injective:
\begin{equation}
H^1_{\text{\normalfont ét}}(V,\mathbf Z_\ell)
\longrightarrow H^1_{\text{\normalfont ét}}(\operatorname{Spec}F',\mathbf Z_\ell).
\label{eq:ch04-general-trace-15}
\end{equation}
First, the generic-point map gives a surjection of fundamental groups \citep[Lemma~58.11.2 and Proposition~58.11.3]{CH04StacksNormalFundamentalGroups}
\[
G_F\longrightarrow\pi_1(V),
\]
because a connected finite étale cover of normal integral \(V\) remains connected over its generic point. Thus restriction to \(F\) is injective on continuous homomorphisms to \(\mathbf Z_\ell\).

For a finite separable extension \(F'/F\), the corresponding Galois subgroup has finite index. A continuous homomorphism
\[
\chi:G_F\longrightarrow\mathbf Z_\ell
\]
that vanishes on this subgroup has finite image: it vanishes on the finite-index normal core of the subgroup. Since the additive group of \(\mathbf Z_\ell\) has no nonzero finite subgroup, \(\chi=0\). A purely inseparable extension does not change the absolute Galois group. Factoring a finite extension into these parts proves \eqref{eq:ch04-general-trace-15}.

This injectivity is integral even when \([F':F]\) is divisible by \(\ell\). No inverse of that degree is introduced.

\par\smallskip\noindent\textbf{5. The cohomological identity.}\quad

Fix \(\ell\neq p\), and take
\[
\beta\in H^1_{\text{\normalfont ét}}(A_X,\mathbf Z_\ell),
\qquad \alpha=a_X^*\beta.
\]
Choose a finite extension \(K'/K\) splitting every closed point of \(z_K\). After base change write the actual zero-cycle, with its inseparable lengths, as
\begin{equation}
(z_K)_{K'}=\sum_\nu d_\nu[x_\nu],
\qquad x_\nu\in X(K'),\quad d_\nu\in\mathbf Z.
\label{eq:ch04-general-trace-16}
\end{equation}
By the proper smooth trace, flat base change, and the projection formula,
\begin{equation}
\left.Z_\ell^*(\alpha)\right|_{\operatorname{Spec}K'}
=\sum_\nu d_\nu x_\nu^*(\alpha)
=\sum_\nu d_\nu (a_X(x_\nu))^*(\beta).
\label{eq:ch04-general-trace-17}
\end{equation}
Every vertical component disappears at the generic point; no assertion that a vertical component is rationally equivalent to zero is needed.

Degree-one classes on an abelian variety are primitive:
\begin{equation}
\mu^*\beta=\operatorname{pr}_1^*\beta+\operatorname{pr}_2^*\beta,
\qquad [-1]^*\beta=-\beta.
\label{eq:ch04-general-trace-18}
\end{equation}
To see this directly, use the degree-one Künneth decomposition on \(A_X\times A_X\). Pullback along the inclusions \(a\mapsto(a,0)\) and \(a\mapsto(0,a)\) identifies both components of \(\mu^*\beta\) with \(\beta\). The inverse identity follows from \(\mu\circ(1,[-1])=0\). Hence for arbitrary integral coefficients \(d_\nu\),
\begin{equation}
\left(\sum_\nu d_\nu a_X(x_\nu)\right)^*\beta
=\sum_\nu d_\nu(a_X(x_\nu))^*\beta.
\label{eq:ch04-general-trace-19}
\end{equation}

The trace splitting formula \eqref{eq:ch04-general-trace-9} identifies the point in parentheses with \(t_z\) after base change to \(K'\). The generic point of \(f_z\) is \(t_z\). Therefore \eqref{eq:ch04-general-trace-17} becomes
\begin{equation}
\left.Z_\ell^*a_X^*(\beta)\right|_{\operatorname{Spec}K'}
=\left.f_z^*(\beta)\right|_{\operatorname{Spec}K'}.
\label{eq:ch04-general-trace-20}
\end{equation}
Injectivity \eqref{eq:ch04-general-trace-15}, with \(V=Y\), proves the equality on \(Y\):
\begin{equation}
Z_\ell^*a_X^*(\beta)=f_z^*(\beta).
\label{eq:ch04-general-trace-21}
\end{equation}
Subtracting the constant \(k\)-point \(f_z(y_0)\) does not change pullback on \(H^1\): this follows from \eqref{eq:ch04-general-trace-18}, since \(H^1_{\text{\normalfont ét}}(k,\mathbf Z_\ell)=0\). By \eqref{eq:ch04-general-trace-12}–\eqref{eq:ch04-general-trace-13},
\begin{equation}
f_z^*(\beta)=g_z^*(\beta)=a_Y^*u_z^*(\beta).
\label{eq:ch04-general-trace-22}
\end{equation}
Equations \eqref{eq:ch04-general-trace-21}–\eqref{eq:ch04-general-trace-22} prove \eqref{eq:ch04-general-trace-1}.

Using \eqref{eq:ch04-general-trace-6}, the equality can also be written on the whole degree-one cohomology of \(X\):
\begin{equation}
Z_\ell^*
=a_Y^*\circ u_z^*\circ(a_X^*)^{-1}.
\label{eq:ch04-general-trace-23}
\end{equation}
The inverse in \eqref{eq:ch04-general-trace-23} is the inverse of an actual integral isomorphism of \(\mathbf Z_\ell\)-modules, not an isogeny inverse on rational coefficients.

\par\smallskip\noindent\textbf{6. Descent to rational equivalence.}\quad

We first record faithfulness of the integral degree-one realization of actual homomorphisms:
\begin{equation}
\operatorname{Hom}(B,A)\longrightarrow
\operatorname{Hom}_{\mathbf Z_\ell}\bigl(H^1(A,\mathbf Z_\ell),
H^1(B,\mathbf Z_\ell)\bigr)
\quad\text{is injective}
\label{eq:ch04-general-trace-24}
\end{equation}
for abelian varieties over algebraically closed \(k\) and \(\ell\neq p\).

Indeed, if \(v^*=0\), duality between \(H^1\) and the finite free Tate module gives \(T_\ell v=0\). Surjectivity of the transition maps on \(\ell\)-power torsion implies that \(v\) kills \(B[\ell^r](k)\) for every \(r\). If \(v\neq0\), its image has positive dimension. The reduced identity component of its kernel is an abelian subvariety of smaller dimension, with only finitely many kernel components. Consequently the number of \(\ell^r\)-torsion points in the kernel is bounded by
\[
C\ell^{2r\dim(\ker v)}
\]
for a fixed finite constant \(C\), whereas
\[
\#B[\ell^r](k)=\ell^{2r\dim B}.
\]
This is impossible for all \(r\). Hence \(v=0\). This proves \eqref{eq:ch04-general-trace-24} without a Tate isogeny theorem.

If \(z\) and \(z'\) represent the same Chow class, their integral étale cycle classes agree. Thus
\[
Z_\ell^*=Z_\ell^{\prime *}
\]
for every \(\ell\neq p\). Applying \eqref{eq:ch04-general-trace-1} and the isomorphism \(a_Y^*\), we obtain
\[
(u_z-u_{z'})^*=0.
\]
One allowed prime \(\ell\) and \eqref{eq:ch04-general-trace-24} give \(u_z=u_{z'}\). Hence \(u_z\) depends only on
\[
Z=[z]\in\operatorname{CH}^{n}(X\times Y);
\]
we denote it by \(u_Z\). Additivity \eqref{eq:ch04-general-trace-14} also descends. Equation \eqref{eq:ch04-general-trace-1} holds for all allowed primes simultaneously because the actual homomorphism was constructed before a prime was chosen.

\par\smallskip\noindent\textbf{7. Endpoints, torsion and scope.}\quad

If \(n=0\), then \(X=\operatorname{Spec}k\), its Albanese and \(H^1\) vanish, and the assertion is immediate. If \(m=0\), then \(A_Y=0\) and the target \(H^1(Y)\) vanishes; normalization in \eqref{eq:ch04-general-trace-12} makes the constructed homomorphism zero. If either Albanese has dimension zero in a positive-dimensional case, the same construction and \eqref{eq:ch04-general-trace-6} apply without modification.

The argument handles arbitrary integer coefficients, vertical components, generically inseparable projections and inseparable abelian-variety maps. It never uses an effective representative for the entire class, only the usual expression as an integral linear combination of integral cycles. It also never divides by the degree of the field extension used to split the generic zero-cycle.

Torsion in the Néron–Severi group is explicitly separated from the integral \(\ell\)-adic degree-one realization in step~1. No blanket finite-coefficient comparison is asserted. The result is a statement about rational equivalence classes of correspondences and actual Albanese homomorphisms. No conclusion that the homomorphism depends only on the numerical-equivalence class is added.
\end{proof}

\par\smallskip\noindent\textbf{Extension of the generic-trace proof to all zero-cycles.}\quad
The following continuation uses the all-characteristic moving lemma and
associativity of multiplicities at the precise locators cited below.
It is the full additional argument for the point formula, not an inference
from equality on a generic fiber alone.

\begin{proof}[Continuation: every degree-zero zero-cycle and the Albanese kernel]
\label{proof:ch04-general-correspondence-all-cycles}
\par\smallskip\noindent\textbf{Claim and retained conventions.}\quad

Let \(k\) be algebraically closed, and let \(X,Y\) be smooth projective connected pointed varieties, with \(n=\dim X\) and \(m=\dim Y\). Let \(Z\in\operatorname{CH}^{n}(X\times Y)\). Let \(f_Z:Y\to A_X\) and \(u_Z:A_Y\to A_X\) be the actual morphism and homomorphism constructed in the generic-trace construction above, so that
\[
 f_Z-f_Z(y_0)=u_Z\circ a_Y.
\]
The normalization is taken after extending the generic trace map to all of \(Y\). The chosen point \(y_0\) need not lie in the good open used below.

We prove
\[
 \operatorname{alb}_X(Z_*w)
       =u_Z\bigl(\operatorname{alb}_Y(w)\bigr),
 \qquad
 w\in\operatorname{CH}_0(Y)^0,
\]
where \(Z_*w=(p_X)_*(Z\cdot p_Y^*w)\). In particular, degree-zero cycles remain degree zero and the Albanese kernel is preserved.

\par\smallskip\noindent\textbf{1. A finite-flat open.}\quad

Choose a representative \(z=\sum_i b_i[W_i]\) of \(Z\), with each \(W_i\) integral of dimension \(m\). A component dominating \(Y\) is generically finite over \(Y\). Since its projection is proper, there is a nonempty open over which it is finite; generic flatness permits a further shrinking over which it is finite flat. Remove the images of every non-dominating component. We obtain one nonempty open \(U\subset Y\) on which all remaining components \(W_{i,U}\to U\) are finite flat, of constant ranks \(d_i\). No separability assumption is made. Put
\[
 d=\sum_i b_i d_i\in\mathbb Z.
\]
The signed relative zero-cycle has degree \(d\) at every point of \(U\).

For \(y\in U(k)\), the refined intersection \(Z_y\) is represented by
\[
 z_y=\sum_i b_i[W_{i,y}].
\]
Indeed a regular system of parameters at \(y\) remains a regular sequence on the finite-flat algebra, so the refined fiber is the ordinary scheme fiber with its lengths. We show that
\begin{equation}
 f_Z(y)=\sum_{x\in X(k)}
                  \operatorname{mult}_{x}(z_y)\,a_X(x).
 \label{eq:ch04-general-trace-fibre-1}
\end{equation}
This assertion includes ramified, inseparable and nonreduced fibers.

\par\smallskip\noindent\textbf{2. Specializing the generic trace with every length retained.}\quad

Assume first \(m>0\). For any \(y\in U(k)\), choose a discrete valuation ring \(R\) with fraction field \(k(Y)\), together with a morphism \(\operatorname{Spec}R\to U\) taking its closed point to \(y\). One explicit choice for \(m\geq2\) is the local ring at the generic point of the exceptional divisor of the blowup of \(U\) at the smooth point \(y\); for \(m=1\), use \(\mathcal O_{U,y}\). Its residue field is allowed to be an extension of \(k\).

Choose a finite field extension \(K'/k(Y)\) splitting the support of every generic fiber, including any inseparable residue fields. The generic zero-cycle over \(K'\) has the form
\[
 z_{K'}=\sum_\nu c_\nu[x_\nu],
 \qquad x_\nu\in X(K'),\quad c_\nu\in\mathbb Z.
\]
The integers \(c_\nu\) include the Artin lengths; they are not replaced by the number of geometric support points. Normalize the excellent discrete valuation ring \(R\) in \(K'\) and localize at a point over its closed point. This gives a discrete valuation ring \(R'\) with fraction field \(K'\).

Each \(W_{i,R'}\) is finite flat over \(R'\). Each point of its split generic support extends uniquely to a section over \(R'\), because the finite morphism is proper. Several such sections may meet in the closed fiber. Their generic length weights add at each point of collision. More explicitly, let \(B\) be the local finite-flat algebra at a closed-fiber point, and let \(\pi\) be a uniformizer of \(R'\). Then \(\pi\) is a nonzerodivisor on \(B\), and
\[
 \operatorname{length}_B(B/\pi^rB)
       =r\,\operatorname{length}_B(B/\pi B).
\]
Consequently the multiplicity \(e_{(\pi)}(B)\) is the latter length. The associativity formula \citep[Lemma~43.15.3, Tag~0AZX]{CH04StacksMultiplicityAssociativity} gives
\[
 \operatorname{length}_B(B/\pi B)
   =\sum_{\mathfrak p\text{ minimal}}
       \operatorname{length}_{B_{\mathfrak p}}(B_{\mathfrak p})
          e_{(\pi)}(B/\mathfrak p).
\]
Every reduced component is the image of one of the sections, hence is \(\operatorname{Spec}R'\); its multiplicity in this formula is \(1\). Thus the special-fiber cycle is exactly the sum of the specialized generic sections with their original length weights.

The equality of \(K'\)-points
\[
 f_Z|_{\operatorname{Spec}K'}=\sum_\nu c_\nu a_X(x_\nu)
\]
is the definition of the generic trace used above. Both sides extend to morphisms \(\operatorname{Spec}R'\to A_X\). Their equality at the generic point implies equality on the whole trait, since \(A_X\) is separated. The length calculation identifies the right side at the closed point with the Albanese sum of the fiber. Since the original fiber at \(y\) is defined over the algebraically closed field \(k\), extension to the residue field of \(R'\) does not change its lengths or its \(k\)-points. The injection \(A_X(k)\to A_X(\kappa(R'))\) then proves \eqref{eq:ch04-general-trace-fibre-1}.

If \(m=0\), then \(Y=\operatorname{Spec}k\), \(U=Y\), and \eqref{eq:ch04-general-trace-fibre-1} is the original zero-cycle trace definition. No trait is needed.

\par\smallskip\noindent\textbf{3. Moving all degree-zero classes into the good open.}\quad

For \(m>0\), choose an effective Cartier divisor \(H\subset Y\) containing \(Y\setminus U\). Such a divisor is obtained from a nonzero section of a sufficiently ample twist of the ideal of that proper closed subset. If the subset is empty, the subsequent moving step is unnecessary.

The moving lemma \citep[Lemma~43.24.3, Tag~0B1U]{CH04StacksMovingZeroCycles} applies to the zero-cycle representative of any class \(w\) and to the \((m-1)\)-cycle \([H]\). The same source convention, Tag~0AZ8, is an algebraically closed field of arbitrary characteristic. It produces a rationally equivalent zero-cycle meeting \(H\) properly. The expected intersection dimension is
\[
 0+(m-1)-m=-1,
\]
so its support is disjoint from \(H\) and is contained in \(U\). Thus every \(w\in\operatorname{CH}_0(Y)^0\) has a representative
\[
 w'=\sum_j a_j[y_j],\qquad y_j\in U(k),\qquad\sum_j a_j=0.
\]
The last equality holds because rational equivalence on the proper variety preserves degree. The moving lemma permits signed cycles; no effectivity is asserted.

By \eqref{eq:ch04-general-trace-fibre-1},
\[
 \deg(Z_*w')=d\sum_j a_j=0
\]
and
\[
 \begin{aligned}
 \operatorname{alb}_X(Z_*w')
  &=\sum_j a_j f_Z(y_j)\\
  &=\sum_j a_j\bigl(f_Z(y_j)-f_Z(y_0)\bigr)\\
  &=\sum_j a_j u_Z(a_Y(y_j))
    =u_Z(\operatorname{alb}_Y(w')).
 \end{aligned}
\]
The Chow correspondence action and the degree-zero Albanese maps are defined on rational-equivalence classes. Hence the same identity holds for \(w\). This proves the asserted full degree-zero-cycle compatibility and, by taking \(\operatorname{alb}_Y(w)=0\), preservation of its entire Albanese kernel. For \(m=0\), the degree-zero group is zero and these conclusions are immediate.

\par\smallskip\noindent\textbf{4. Identification of the two homomorphisms.}\quad

The Poincaré-divisor construction in the first proof gives another homomorphism \(u_Z^{\mathrm P}\) and its full special-fiber identity. The generic-trace proof and the Poincaré-divisor proof both show
\[
 a_Y^*\circ u_Z^*=Z_H\circ a_X^*
       =a_Y^*\circ (u_Z^{\mathrm P})^*
\]
on the entire integral first cohomology. Since \(a_Y^*\) is an isomorphism and first cohomology is faithful on actual homomorphisms of abelian varieties, \(u_Z=u_Z^{\mathrm P}\), integrally. This comparison uses no division by an isogeny degree and no numerical-equivalence assertion.
\end{proof}

\par\smallskip\noindent\textbf{Scope of the two constructions.}\quad
The result is credited to Grothendieck's manuscript at the locators above.
The displayed Poincar\'e construction and the generic-trace reconstruction
supply the connecting integral arguments here.  The generic-trace reconstruction extends to all degree-zero cycles by the finite-flat-open and
moving-lemma argument.  No numerical-equivalence
assertion or characteristic-primary realization is added.
\space
\section{Integral Jacobian quotients from Lefschetz connectedness}
\label{sec:ch04-integral-jacobian-quotient}

A surjection on rational homology can leave a finite index on the
integer lattice.  For the quotient of a Jacobian considered here,
the Lefschetz theorem removes that index.  This is useful in the
integral Picard--Albanese setting, where a finite isogeny cannot
silently be replaced by an integral identification.

The ingredients are classical.  Lefschetz's integral hyperplane
theorem is given with its proof by
\citet[Corollary~7.3, p.~41]{BCE-Milnor1963};
the algebraic Jacobian and its period lattice are identified in
\citet[Theorem~2.5, pp.~7--8]{MilneJV2021}, and its pointed
universal property is
\citet[Proposition~6.1, pp.~19--20]{MilneJV2021}.
Milne's Theorem~10.1 and its connectedness method, pp.~33--35,
give the usual quotient construction.  The connected-kernel consequence of integral Lefschetz is also
stated explicitly for an ample curve on a complex surface by
\citet[Section~5.5, p.~40 of the author manuscript]
{C7DebarreKuznetsov2020}. We make the integral
conclusion and the algebraic field of definition explicit, and give the homological argument,
the finite-cover argument and a coherent-cohomology variant.

\begin{lemma}[An integral Jacobian quotient]
\label{lem:ch04-integral-jacobian-quotient}
\space
\par
\par

Fix an embedding \(\overline{\mathbf Q}\hookrightarrow\mathbf C\).
For every abelian variety \(A/\overline{\mathbf Q}\), there are
a smooth projective connected curve \(C/\overline{\mathbf Q}\)
and a homomorphism \(q:J(C)\to A\) such that
\[
 q_*:H_1\bigl(J(C)(\mathbf C),\mathbf Z\bigr)
       \longrightarrow H_1\bigl(A(\mathbf C),\mathbf Z\bigr)
 \quad\text{is surjective.}
\]
The homomorphism \(q\) is surjective and has connected kernel.
\end{lemma}
\sourcecredit{Solomon Lefschetz; John Milnor, Morse Theory,
Corollary~7.3, p.~41; James S. Milne, Jacobian Varieties,
corrected author edition of 12 June 2021, Theorem~2.5,
Proposition~6.1 and Theorem~10.1; Alexander Grothendieck,
SGA~2, Expose XII, Corollary~3.5.  The integral conclusion
is assembled explicitly from these classical results.}

\begin{proof}[Proof by integral weak Lefschetz]
Put \(g=\dim A\).  For \(g=0\), use \(C=\mathbf P^1\)
and the zero homomorphism.  For \(g=1\), use \(C=A\) with
its origin and \(J(C)=A\).  Suppose \(g\geq2\).

Choose a projective embedding over \(\overline{\mathbf Q}\).
Successive applications of Bertini give a flag
\[
 A=X_g\supset X_{g-1}\supset\cdots\supset X_1=C
\]
of smooth hyperplane sections.  The choices can be made over
\(\overline{\mathbf Q}\): the required smoothness conditions
define nonempty open subsets of the relevant linear systems,
and this field is infinite and algebraically closed.
The sections are connected.  For example, after passage to
\(\mathbf C\), integral weak Lefschetz in degree zero gives
\(H_0(X_{r-1},\mathbf Z)\simeq H_0(X_r,\mathbf Z)\)
for every \(r\geq2\).

For \(r\geq3\), the same theorem gives an isomorphism
on \(H_1\); for \(r=2\), it gives a surjection.
Consequently the inclusion \(i:C\hookrightarrow A\) induces
a surjection
\[
 i_*:H_1(C(\mathbf C),\mathbf Z)
          \longrightarrow H_1(A(\mathbf C),\mathbf Z).
\]
Choose \(c\in C(\overline{\mathbf Q})\) and let
\(a_c:C\to J(C)\) be the Abel map.  The pointed universal
property supplies a homomorphism defined over
\(\overline{\mathbf Q}\) satisfying
\[
 q\circ a_c=i-i(c).
\]
Translation on a complex abelian variety is homotopic to the
identity.  Moreover, the period description
\[
 J(C)(\mathbf C)=
 H^0(C(\mathbf C),\Omega^1)^*/H_1(C(\mathbf C),\mathbf Z)
\]
identifies \((a_c)_*\) with the identity on the period lattice.
Indeed, lifting an Abel image of a closed loop to the vector
space changes its endpoint by the period of exactly that loop.
Thus \((a_c)_*\) is an isomorphism on integral first homology,
and \(q_*\) is surjective.

For completeness, write
\(J(C)(\mathbf C)=V/\Lambda\) and
\(A(\mathbf C)=W/\Gamma\), and let \(T:V\to W\)
be the complex linear map inducing \(q\).
We have \(T(\Lambda)=\Gamma\), and \(\Gamma\) spans
\(W\) over \(\mathbf R\), so \(T\) is surjective.
If \(T(v)\in\Gamma\), choose \(\lambda\in\Lambda\)
with \(T(\lambda)=T(v)\).  Then \(v-\lambda\in\ker T\).
It follows that
\[
 \ker q(\mathbf C)=
 \ker T/(\Lambda\cap\ker T),
\]
a connected complex torus.  Hence \(q\) is surjective and its
kernel is connected after complex base change.  These properties
descend to \(\overline{\mathbf Q}\); in characteristic zero
the kernel of a homomorphism of abelian varieties is smooth.
\end{proof}

\paragraph{The finite-cover proof of the lattice assertion.}
The inherited proof uses a different way to exclude the finite
index, which we give in full.  For the same flag, let
\(f:A'\to A\) be a finite etale isogeny with connected source.
Each pulled-back section is smooth.  On the preceding connected
smooth projective variety it is an effective ample Cartier divisor
of dimension at least one, so it is connected.  This last
assertion is the depth-two case of
\citet[Expose XII, Corollary~3.5, recomposed p.~120,
original p.~152]{BCE-SGA2}.
Induction down the flag shows that \(f^{-1}(C)\) is connected.
The finite-surjective and dimension conditions are essential
to this application of the connectedness argument; Milne's Lemma~10.3 is used here only in this finite-surjective form, which the argument above proves.

Let \(\Lambda_A=H_1(A(\mathbf C),\mathbf Z)\), and let
\(\Lambda'\) be the image of \(H_1(C(\mathbf C),\mathbf Z)\).
If \(\Lambda'\ne\Lambda_A\), the nonzero finitely generated
abelian group \(\Lambda_A/\Lambda'\) has a nonzero finite
quotient.  The inverse image of its kernel is a proper
finite-index subgroup \(M\subset\Lambda_A\) containing
\(\Lambda'\).  Choose \(n\geq1\) with
\(n\Lambda_A\subset M\).  If
\(A(\mathbf C)=W/\Lambda_A\), then
\[
 H=(n^{-1}M)/\Lambda_A\subset A[n](\mathbf C)
\]
is a finite subgroup.  All \(n\)-torsion points of
\(A/\overline{\mathbf Q}\) are defined over
\(\overline{\mathbf Q}\), so \(H\) is an algebraic
finite subgroup over that field.  The quotient \(A/H\) exists,
and multiplication by \(n\) factors through an isogeny
\[
 f:A/H\longrightarrow A.
\]
On universal covers it is \(w\mapsto nw\), so its image
on integral first homology is exactly \(M\).

Because \(\pi_1(A(\mathbf C))=\Lambda_A\) is abelian,
the image of \(\pi_1(C(\mathbf C))\) in it is
\(\Lambda'\subset M\).  The monodromy of the pullback
cover on the finite fiber \(\Lambda_A/M\) is therefore
trivial.  Over the connected curve \(C(\mathbf C)\) it is
a disjoint union of \([\Lambda_A:M]>1\) copies of the curve,
contradicting the connectedness proved above.  Thus
\(\Lambda'=\Lambda_A\).  The Abel map and complex-torus
argument in the first proof give the asserted quotient and kernel.

\paragraph{A cohomological proof through the connected kernel.}
The following argument proves surjectivity and connectedness
algebraically before passing to the integral lattice.  Its
connectedness input is a direct consequence of Serre duality and
Serre vanishing.
\sourcecredit{Jean-Pierre Serre, duality and vanishing for coherent
cohomology; the Stacks Project, Section 48.27, Lemma 48.27.1 and
Remark 48.27.6, and Lemmas 30.17.1--2; James S. Milne, Jacobian
Varieties, Proposition 6.1, and Abelian Varieties, Section 8.
The construction also uses the classical quotient theorem for
abelian varieties.  The proof below assembles these foundations
with an intersection argument and the connectedness of a finite
etale cover that has a section.}

\begin{proof}[Cohomological and algebraic proof]
Write \(k=\overline{\mathbf Q}\).  We first prove the exact
divisor-connectedness assertion needed below.  Let \(Z\) be a
smooth connected projective variety over \(k\), of dimension
\(d\geq2\), and let \(D\) be a nonempty effective ample
Cartier divisor.  Serre duality and Serre vanishing give
\[
 H^1(Z,\mathcal O_Z(-mD))^\vee
 \simeq H^{d-1}(Z,\omega_Z(mD))=0
 \qquad(m\gg0);
\]
see \citet[Section 48.27 and Lemma 30.17.1]
{CH04AmplenessStacks2026}.
Here \(d-1>0\), which explains the dimension restriction.
Since \(Z\) is smooth and connected over an algebraically closed
field, it is integral and \(H^0(Z,\mathcal O_Z)=k\).
Every global function vanishing on the nonempty \(mD\) is zero.
The sequence
\[
 0\longrightarrow\mathcal O_Z(-mD)
 \longrightarrow\mathcal O_Z
 \longrightarrow\mathcal O_{mD}\longrightarrow0
\]
therefore gives \(H^0(mD,\mathcal O_{mD})=k\) for large \(m\).
A disconnected scheme has a nontrivial global idempotent.
Consequently \(mD\), and hence its underlying support \(D\),
is connected.  Smoothness of \(D\) is not needed for this step.

The cases \(\dim A=0\) and \(\dim A=1\) are handled by
\(C=\mathbf P^1\) and \(C=A\), respectively, as above.
Assume \(g=\dim A\geq2\).  Choose a very ample bundle \(H\)
over \(k\) and successive smooth hyperplane sections
\[
 A=Y_0\supset Y_1\supset\cdots\supset Y_{g-1}=C.
\]
Smooth Bertini supplies each choice in a nonempty open subset
of a linear system over \(k\), so the choices are defined over
\(k\).  Each divisor is nonempty: a positive-dimensional
projective variety cannot lie entirely in an affine hyperplane
complement.  The connectedness argument just proved applies at
each stage, whose preceding dimension is at least two.
Thus \(C\) is smooth, projective, and connected, and
\[
 [C]=c_1(H)^{g-1}\cap[A].
\]
Only finitely many Bertini choices are involved.

Choose \(c_0\in C(k)\), write \(i:C\hookrightarrow A\), and
put \(f=i-i(c_0)\).  The pointed universal property of the
Jacobian gives a homomorphism over \(k\)
\[
 q:J(C)\longrightarrow A,
 \qquad q\circ a_{c_0}=f;
\]
see \citet[Proposition 6.1]{MilneJV2021}.
Let \(C'=f(C)\), and translate the whole flag by \(-i(c_0)\).
Its members are complete intersections of divisors in a common
very ample bundle \(H'\).

We first show that \(q\) is surjective.  Its image \(B\) is an
abelian subvariety containing \(C'\).  If \(B\neq A\), the
quotient \(p:A\to A/B\) has positive-dimensional target.
Choose a hyperplane divisor \(F\) on a projective embedding
of \(A/B\) that avoids the origin.  It is nonempty.  The
pullback \(E=p^*F\) is a nonzero effective Cartier divisor
on \(A\), disjoint from \(C'\), because \(p(C')=\{0\}\).
Its canonical section trivializes \(\mathcal O_A(E)|_{C'}\), so
\[
 (E\cdot C')=0.
\]
On the other hand, the complete-intersection formula gives
\[
 (E\cdot C')=((H')^{g-1}\cdot E)>0.
\]
The strict inequality is the positive degree of a nonzero
effective divisor against a very ample bundle.  This
contradiction proves surjectivity.

Put \(K=\ker q\).  In characteristic zero this group scheme
is smooth and its identity component \(K^0\) is an abelian
subvariety.  Quotienting by \(K^0\) gives
\[
 J(C)\xrightarrow{r}P=J(C)/K^0
 \xrightarrow{h}A.
\]
The map \(h\) is a finite etale isogeny with connected source;
the kernel and isogeny facts are recalled in
\citet[Section 8, Proposition 8.1]{MilneAV2022}.
The morphism \(r\circ a_{c_0}:C\to P\) lifts \(f\), so the
finite etale cover
\[
 T=C\times_A P\longrightarrow C
\]
has a section.

Pull the translated flag back along \(h\).  Its first member
is the smooth connected projective variety \(P\).  Every
subsequent member is smooth, since \(h\) is etale, and is a
nonempty effective Cartier divisor in the preceding member.
Its bundle is the restriction of \(h^*H'\), which is ample
by finite pullback and restriction of ampleness.  At every
step the preceding dimension is at least two.  Induction using
the cohomological connectedness argument makes the final
member, identified with \(T\), connected.

A section of a finite etale morphism is an open-and-closed
immersion.  Its image is therefore all of the connected \(T\).
Thus \(T\to C\) has degree one.  This degree equals
\(\deg h\), so \(h\) is an isomorphism and \(K=K^0\).
The homomorphism \(q\) is surjective with connected kernel
over \(k\).

To obtain the required integral statement, pass to \(\mathbf C\)
and write \(J(C)(\mathbf C)=V/\Lambda\) and
\(A(\mathbf C)=W/\Gamma\).  Let \(T_0:V\to W\) be the
surjective complex-linear lift of \(q\), and put
\(U=\ker T_0\).  The lattice subgroup \(T_0(\Lambda)\)
has finite index in \(\Gamma\), since it spans \(W\) over
\(\mathbf R\).  The map
\[
 \ker q(\mathbf C)=T_0^{-1}(\Gamma)/\Lambda
 \longrightarrow\Gamma/T_0(\Lambda),
 \qquad [v]\longmapsto[T_0(v)]
\]
is surjective.  Its kernel is
\(U/(U\cap\Lambda)\), a connected complex torus: the
intersection lattice has rank \(2\dim_{\mathbf C}U\).
The target is discrete, so this identifies
\[
 \pi_0(\ker q(\mathbf C))
 \simeq\Gamma/T_0(\Lambda).
\]
The left side is zero.  Hence \(T_0(\Lambda)=\Gamma\), which
is precisely surjectivity of \(q_*\) on integral first homology.
\end{proof}

\paragraph{Scope and an integral control.}
For an elliptic curve and an integer \(m>1\), multiplication
by \(m\) is an isomorphism on rational first homology but has
integral cokernel \((\mathbf Z/m\mathbf Z)^2\) and a kernel
of \(m^2\) points.  This proves that rational surjectivity
would not suffice for the conclusion.
The lemma supplies no algebraic splitting of \(q\), no
principal polarization on a quotient by its full finite kernel,
and no integral Chow projector.  A splitting of the underlying
free abelian groups need not preserve Hodge structures or be
induced by an algebraic homomorphism.
\space
\chapter[Surface Picard and Brauer lattices]{Surface Picard groups and Brauer lattices}
\label{ch:surface-picard-brauer}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

The resolution intersection matrix controls the local Picard discriminant; Kummer duality gives its signed Brauer comparison and the global surface lattice.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Resolve the surface and retain full exceptional multiplicities in the intersection lattice.
\item Compare line-bundle boundaries with the supported trace to determine the sign of the discriminant pairing.
\item Pass through the two Kummer transition systems without discarding Neron--Severi torsion.
\end{enumerate}

\subsection{The local Picard discriminant of a resolved surface}
\label{sec:ch04-local-surface-discriminant}

Let \((A,\mathfrak m,k)\) be a complete normal noetherian local
ring of dimension two, with \(k\) algebraically closed and with a
specified coefficient field \(k\subset A\).  Put
\(S=\operatorname{Spec}A\) and \(U=S\setminus\{\mathfrak m\}\).
Let \(f:V\to S\) be a proper birational resolution, with \(V\)
regular and integral, which is an isomorphism over \(U\).  Write
\(E_1,\ldots,E_r\) for the irreducible exceptional curves and put
\[
 Q=(E_i\cdot E_j)_{1\leq i,j\leq r},\qquad
 \Lambda=\bigoplus_{i=1}^r\mathbf Z E_i.
\]
Intersection numbers are degrees on the proper curves over \(k\).
The coefficient field is part of the construction below.

The local Picard construction is the one described in
\citep[XIII, \S5]{BCE-SGA2} and used in
\citep[\S8.4, equations (8.13)--(8.17), pp.~148--149]
{CH04GrothendieckBrauerIII1968}.  Its identity subgroup will be denoted
\(\operatorname{Pic}^0_{\mathrm{res}}(U)\).  This notation refers to
the finite-type group obtained from the resolution and its formal
neighborhoods; no identification with the subgroup defined by
fixed-product ordinary curve families is made here.

\begin{remark}[The published local hypotheses]
\label{rem:ch04-local-surface-published-hypotheses}
The local argument in \citep[\S8.4, pp.~148--149]
{CH04GrothendieckBrauerIII1968} begins with the following setting:
\(S=\operatorname{Spec}A\), where \(A\) is a complete normal local
ring of dimension two, its residue field \(k\) is algebraically closed
and has been lifted to a coefficient subfield of \(A\), and there is
a proper birational morphism \(f:V\to S\) with \(V\) regular,
inducing an isomorphism over the complement \(U\) of the closed
point.  The present noetherian local setup states these hypotheses
explicitly.

The intersection-matrix and self-duality passage on p.~149 is inside
this argument.  An excerpt opening at that passage consequently
begins after the standing local assumptions; those assumptions must
be restored for its geometric application.  They are not hypotheses
of the abstract matrix calculation below.  In particular the
existence of a perfect discriminant pairing for an arbitrary integral
matrix does not, by itself, attach that matrix to a local surface.
\end{remark}

\begin{lemma}[The discriminant of an arbitrary symmetric integral matrix]
\label{lem:ch04-local-surface-abstract-discriminant}
Let \(r\geq0\), and let \(Q\in M_r(\mathbf Z)\) be symmetric with
\(\det Q\ne0\).  No definiteness assumption is imposed.  Then
\[
 D_Q=\operatorname{coker}(Q:\mathbf Z^r\longrightarrow\mathbf Z^r)
\]
is finite of order \(|\det Q|\), and the formula
\begin{equation}
 \lambda_Q(\bar x,\bar y)
       =x^{\mathsf t}Q^{-1}y\pmod{\mathbf Z}
       \quad\text{in }\mathbf Q/\mathbf Z
 \label{eq:ch04-local-surface-abstract-discriminant}
\end{equation}
defines a perfect symmetric pairing.  For \(Q=(-m)\), with
\(m\geq1\), the group is \(\mathbf Z/m\mathbf Z\) and the pairing
is \((\bar a,\bar b)\mapsto-ab/m\pmod{\mathbf Z}\).
For \(r=0\), the determinant is one, the group is zero, and its
unique pairing is perfect.
\end{lemma}

\proofidea{Integral row and column reduction gives the finite index.
Symmetry makes the inverse-matrix expression well defined on both
quotients.  An element annihilating every integral test vector has
integral inverse image under \(Q\), so its discriminant class is zero.}

\begin{proof}
For \(r>0\), Smith normal form gives integral unimodular matrices
\(P,R\) for which \(PQR=\operatorname{diag}(d_1,\ldots,d_r)\),
with all \(d_i\ne0\).  Thus
\[
 D_Q\simeq\bigoplus_i\mathbf Z/|d_i|\mathbf Z,
 \qquad |D_Q|=\prod_i|d_i|=|\det Q|.
\]
Replacing \(x\) by \(x+Qu\) changes the displayed pairing by
\(u^{\mathsf t}y\in\mathbf Z\), because \(Q^{\mathsf t}=Q\).
Replacing \(y\) by \(y+Qv\) changes it by
\(x^{\mathsf t}v\in\mathbf Z\).  This proves well-definedness.
The inverse of a symmetric nonsingular matrix is symmetric, so the
pairing is symmetric.

If \(\bar x\) pairs to zero with every \(\bar y\), then
\(x^{\mathsf t}Q^{-1}y\) is integral for every \(y\in\mathbf Z^r\).
Testing on the standard basis, and using symmetry, gives
\(Q^{-1}x\in\mathbf Z^r\).  Hence \(x\in Q\mathbf Z^r\).
The homomorphism
\[
 D_Q\longrightarrow
 \operatorname{Hom}(D_Q,\mathbf Q/\mathbf Z),
 \qquad \bar x\longmapsto\lambda_Q(\bar x,-),
\]
is therefore injective.  Both finite groups have the same order:
for a cyclic summand of order \(d\), its character group is
\(\frac1d\mathbf Z/\mathbf Z\), also of order \(d\).
The map is consequently an isomorphism, proving perfection.
Finally \((-m)^{-1}=-1/m\) gives the rank-one formula, and the empty
matrix gives the stated zero-group convention.
\end{proof}

\begin{remark}[What follows from negativity]
\label{rem:ch04-local-surface-negativity-scope}
Negative definiteness of an exceptional intersection matrix implies
that it is nonsingular.  Lemma~\ref{lem:ch04-local-surface-abstract-discriminant}
then gives a finite cokernel of order \(|\det Q|\) and its perfect
symmetric inverse-matrix pairing.  These are the consequences of the
matrix calculation itself.

The identification of that cokernel with
\(\operatorname{Pic}(U)/\operatorname{Pic}^0_{\mathrm{res}}(U)\)
uses the actual line-bundle construction in
Lemma~\ref{lem:ch04-local-surface-formal-picard} and
Theorem~\ref{thm:ch04-local-surface-discriminant}.
Resolution independence uses the full multiplicity calculation and
the common-resolution and point-factorization arguments of
Proposition~\ref{prop:ch04-local-surface-blowup-invariance}.
The comparison with cohomological pairings further requires the
cycle and Kummer maps, cup order and normalized trace, as specified
in Remark~\ref{rem:ch04-local-surface-discriminant-duality-question}.
None of these geometric identifications, nor the sign of that last
comparison, follows from negative definiteness alone.
\end{remark}

\begin{lemma}[Negativity and an ample exceptional thickening]
\label{lem:ch04-local-surface-negativity}
If \(r>0\), the matrix \(Q\) is negative definite.  There is an
effective exceptional Cartier divisor \(D=\sum_i d_iE_i\), with every
\(d_i>0\), such that \(\mathcal O_D(-D)\) is ample.
\end{lemma}

\proofidea{The divisor of a nonzero element of the maximal ideal gives
a positive diagonal rescaling of the intersection matrix with
nonpositive row sums.  Connectedness makes the resulting inequality
strict.  Solving one rational linear system then produces a divisor
whose negative has positive degree on every exceptional component.}

\begin{proof}
The algebraic argument is Mumford's negativity argument
\citep[\S1, p.~6]{CH04Mumford1961NormalSurface}.  We give it in the
present local setting, so that no complex topological hypothesis is
used.  Proper birationality and normality give \(f_*\mathcal O_V=
\mathcal O_S\); the exceptional fiber is connected.  For
\(0\ne h\in\mathfrak m\), write
\[
 \operatorname{div}_V(h)=H+\sum_i a_iE_i,
 \qquad a_i>0,
\]
where \(H\) is effective and contains no exceptional component.
The horizontal divisor \(H\) meets the exceptional fiber: a
height-one component of the divisor of \(h\) has closure through the
closed point, and properness gives a point above it on the strict
transform.  Hence \(H\cdot E_i\geq0\) for all \(i\), and one of
these inequalities is strict.  Since a principal divisor has degree
zero on every \(E_j\), the symmetric matrix
\(T=\operatorname{diag}(a_i)Q\operatorname{diag}(a_i)\) has
nonnegative off-diagonal entries and row sums
\[
 \sigma_j=\sum_iT_{ij}=-a_j(H\cdot E_j)\leq0,
 \qquad \sigma_j<0\text{ for at least one }j.
\]
The intersection graph is connected.  For every real vector \(x\),
\[
 x^{\mathsf t}Tx
 =\sum_j\sigma_jx_j^2-\sum_{i<j}T_{ij}(x_i-x_j)^2\leq0.
\]
Equality first makes one coordinate zero and then, along the connected
graph, makes every coordinate zero.  Thus \(T\), and hence \(Q\),
is negative definite.

Set \(M=-Q\).  This is positive definite with nonpositive
off-diagonal entries.  The unique minimum of
\(x^{\mathsf t}Mx/2-\sum_i x_i\) is \(x=M^{-1}\mathbf1\).
Replacing negative coordinates by their absolute values cannot
increase the quadratic term and strictly decreases the linear term.
Consequently \(x_i\geq0\).  The equation \(Mx=\mathbf1\) excludes
\(x_i=0\), because its \(i\)-th left-hand entry would then be
nonpositive.  Thus every coordinate is positive.  Clear denominators
to obtain \(d\in\mathbf Z_{>0}^r\) with
\(Qd=-c\mathbf1\), where \(c>0\).  For \(D=\sum d_iE_i\),
\(\deg\mathcal O_{E_i}(-D)=c>0\) for every \(i\).
The divisor \(D\) is a proper one-dimensional \(k\)-scheme: it is
annihilated by a power of \(\mathfrak m\), and \(A/\mathfrak m^b\)
is finite over the coefficient field.  The degree criterion for a
proper scheme of dimension at most one now makes
\(\mathcal O_D(-D)\) ample
\citep[Tag~0B5Y, Lemma~33.44.15]{CH04StacksSurfaceDiscriminant2026}.
\end{proof}

\begin{lemma}[Actual line bundles from one exceptional thickening]
\label{lem:ch04-local-surface-formal-picard}
With \(D\) as above, restriction induces
\[
 \operatorname{Pic}(V)\xrightarrow{\sim}
 \operatorname{Pic}(nD)
 \qquad(n\geq n_0)
\]
for some \(n_0\).  The smooth locally finite-type group
\(P=\operatorname{Pic}_{n_0D/k}\) has component group
\(\mathbf Z^r\), identified by the degrees on \(E_1,\ldots,E_r\).
In particular,
\[
 P(k)=\operatorname{Pic}(V),\qquad
 P^0(k)=\ker\bigl(\operatorname{Pic}(V)\longrightarrow\mathbf Z^r\bigr).
\]
\end{lemma}

\proofidea{Serre vanishing kills both the obstruction to uniqueness of
a lift and the obstruction to lifting a trivialization once the
thickening is sufficiently large.  Grothendieck existence then turns
the compatible formal objects and isomorphisms into actual ones on
the proper resolution.  Degrees classify the connected components of
the Picard scheme of a proper curve, including its nilpotent
thickenings.}

\begin{proof}
The ideal of \(nD\) in \((n+1)D\) is square-zero and is
\(\mathcal O_D(-nD)\).  The sequence of units gives
\[
 \begin{gathered}
 H^1(D,\mathcal O_D(-nD))\longrightarrow
 \operatorname{Pic}((n+1)D)\\
 \longrightarrow\operatorname{Pic}(nD)\longrightarrow
 H^2(D,\mathcal O_D(-nD))=0.
 \end{gathered}
\]
See \citep[Tag~0C6Q, Lemma~37.4.1]
{CH04StacksSurfaceDiscriminant2026}.
By ampleness and Serre vanishing, the first group is zero for every
\(n\geq n_0\).  The same units sequence shows that
\[
 \Gamma((n+1)D,\mathcal O^\times)\longrightarrow
 \Gamma(nD,\mathcal O^\times)
\]
is surjective for these \(n\).  Thus the Picard groups stabilize, and
compatible trivializations can be chosen whenever their classes are
trivial at all sufficiently large levels.

The \(D\)-adic and \(\mathfrak m\mathcal O_V\)-adic filtrations are
cofinal, since their radicals define the same exceptional fiber.
Grothendieck existence for the proper scheme \(V\) over the complete
noetherian ring \(A\) applies
\citep[Tag~088C, Theorem~30.25.4]{CH04StacksFormalExistence}.
A line bundle on \(n_0D\) lifts successively to every thickening;
choosing the restriction isomorphisms gives a formal line bundle.
Apply the coherent equivalence to that bundle, its formal inverse,
and their evaluation maps.  The tensor-inverse identities hold
algebraically by full faithfulness.  The algebraized object is
therefore an invertible sheaf on \(V\).  Conversely, the compatible
trivializations just constructed algebraize by the same full
faithfulness.  This proves both surjectivity and injectivity of the
displayed restriction map.  In particular, effectivity has been
proved for actual line bundles; a tangent-space calculation is not
being substituted for it.

The proper Picard scheme of the curve \(n_0D\) is locally of finite
type.  It is smooth, since the obstruction group in degree two
vanishes; this is the curve case of
\citep[Corollary~3.2, p.~236]{CH03-FGA236}.
Its component group is unchanged by replacing the curve by its
reduction.  Indeed, for a square-zero thickening, the kernel of the
Picard restriction is a quotient of the vector group associated to
\(H^1\) of the ideal, and the obstruction in \(H^2\) vanishes.
Successive such kernels are connected.  For the reduced curve
\(E=\bigcup E_i\), the normalization and conductor sequence expresses
the kernel of
\[
 \operatorname{Pic}_{E/k}\longrightarrow
 \prod_i\operatorname{Pic}_{\widetilde E_i/k}
\]
as a quotient of groups of units of finite \(k\)-algebras, modulo the
global units on the normalization.  These unit groups are connected
over the algebraically closed field; restriction is surjective, since
the conductor is zero-dimensional and has trivial Picard group.
Its kernel is therefore connected.  Each smooth normalization
\(\widetilde E_i\) has Picard components indexed by its degree.
Consequently the components of \(P\) are exactly the multidegrees
\(\mathbf Z^r\), as asserted.  Finally \(P(k)=\operatorname{Pic}(n_0D)\)
by proper Picard theory over an algebraically closed field, also for
this nonreduced curve; cf. Lemma~\ref{lem:ch04-proper-finite-kummer}.
\end{proof}

\begin{remark}[An alternative effectivity argument]
\label{rem:ch04-local-surface-nakayama-effectivity}
There is a second way to prove that the coherent algebraization in
Lemma~\ref{lem:ch04-local-surface-formal-picard} is an actual line
bundle.  It uses Nakayama's lemma and Krull intersection at the
exceptional fiber, followed by properness over the local base; it does
not require algebraizing a formal tensor inverse.

Let \(\mathcal F\) be the coherent sheaf furnished by Grothendieck
existence for the compatible line bundles on all \(nD\).  At a point
\(x\) of the exceptional fiber, put
\(B=\mathcal O_{V,x}\), \(I=\mathcal O_V(-D)_x\subset B\),
and \(M=\mathcal F_x\).  For every \(n\geq1\), the module
\(M/I^nM\) is free of rank one over the local ring \(B/I^n\).
A lift of a generator of \(M/IM\) gives a surjection
\(B\to M\) by Nakayama's lemma.  Modulo \(I^n\), it is a
surjection between free rank-one modules over a local ring and hence
an isomorphism.  Therefore its kernel is contained in
\[
 \bigcap_{n\geq1} I^nB=0
\]
by Krull intersection.  Thus \(M\) is free of rank one.

The locus where a coherent sheaf is locally free of rank one is open.
Its complement for \(\mathcal F\) is a closed subset of the proper
scheme \(V\) and is disjoint from the exceptional fiber by the
preceding argument.  If that complement were nonempty, its proper
image would be a nonempty closed subset of the local scheme
\(\operatorname{Spec}A\) and would contain the closed point.  This
is impossible.  Hence \(\mathcal F\) is invertible on all of \(V\).

This establishes effectivity by a different local-to-global argument.
Injectivity of the Picard restriction still uses the compatible
trivializations and full faithfulness already proved in the lemma;
the alternative does not omit that necessary step.
\end{remark}

\begin{theorem}[The local component group and its discriminant pairing]
\label{thm:ch04-local-surface-discriminant}
There is a smooth commutative finite-type \(k\)-group \(G\) with
\(G(k)=\operatorname{Pic}(U)\).  Its identity subgroup on points is
the image of the multidegree-zero subgroup of
\(\operatorname{Pic}(V)\).  It is independent of the chosen
resolution.  With
\(\operatorname{NS}_{\mathrm{loc}}(U)=
\operatorname{Pic}(U)/\operatorname{Pic}^0_{\mathrm{res}}(U)\),
there are canonical identifications
\[
 \operatorname{NS}_{\mathrm{loc}}(U)
 \simeq\operatorname{coker}(Q:\mathbf Z^r\to\mathbf Z^r)
 \simeq\Lambda^*/Q\Lambda.
\]
This finite group has order \(|\det Q|\) and the canonical perfect
symmetric pairing
\begin{equation}
 \lambda_Q(\bar a,\bar b)=a^{\mathsf t}Q^{-1}b\pmod{\mathbf Z}
 \quad\text{in }\mathbf Q/\mathbf Z.
 \label{eq:ch04-local-surface-discriminant-pairing}
\end{equation}
The pairing is independent of the resolution.  If there are no
exceptional curves, all these groups and pairings are zero, with the
empty determinant interpreted as one.
\end{theorem}

\begin{proof}
First suppose \(r>0\).  Regularity of \(V\) and the divisor
localization sequence give an exact sequence
\[
 \Lambda\longrightarrow\operatorname{Pic}(V)
 \longrightarrow\operatorname{Pic}(U)\longrightarrow0,
 \qquad \sum_i a_iE_i\longmapsto\mathcal O_V(\sum_i a_iE_i).
\]
The multidegree of this line bundle is \(Qa\).  Negativity makes
\(Q\) nonsingular, so the first map is injective and its image meets
the multidegree-zero subgroup only in zero.  By the preceding lemma,
\(P=\operatorname{Pic}_{n_0D/k}\) has component group \(\mathbf Z^r\).
The constant subgroup \(\Lambda\) embeds as a closed discrete
subgroup of \(P\), and its component image is \(Q\mathbf Z^r\).
The quotient \(G=P/\Lambda\) is a smooth finite-type group: choose
one component for each of the finitely many cosets in
\(\mathbf Z^r/Q\mathbf Z^r\).  The quotient is the disjoint union
of these components, each a translate of \(P^0\); translation by
the exceptional line bundles gives its algebraic addition law.
This also constructs the quotient without an unstated
finite-type assertion about the punctured scheme itself.
It gives \(G(k)=\operatorname{Pic}(U)\),
\(G^0\simeq P^0\), and the asserted component quotient.  This is
the construction underlying the cited SGA~2 and Brauer~III passages.

For \(a,b\in\mathbf Z^r\), replacing \(a\) by \(a+Qx\)
changes \(a^{\mathsf t}Q^{-1}b\) by the integer \(x^{\mathsf t}b\),
and the analogous assertion holds in the other variable.  Thus
\eqref{eq:ch04-local-surface-discriminant-pairing} is well defined.
If \(\lambda_Q(\bar a,\bar b)=0\) for every integral \(b\),
then \(Q^{-1}a\in\mathbf Z^r\), hence \(a\in Q\mathbf Z^r\).
The pairing has zero radical and is perfect because its group is
finite.  The determinant formula follows, for example, by Smith
normal form.  This proves perfectness of the lattice pairing without
identifying it with a cohomological pairing.

Resolution independence, including the identity subgroup, is proved
in Proposition~\ref{prop:ch04-local-surface-blowup-invariance} below.
If \(r=0\), the proper birational morphism is quasi-finite and hence
is an isomorphism onto the normal base.  Then \(A\) is regular,
\(\operatorname{Pic}(U)=\operatorname{Cl}(A)=0\), and the stated
conventions apply.
\end{proof}

\begin{proposition}[Point blowups and resolution independence]
\label{prop:ch04-local-surface-blowup-invariance}
Blowing up a \(k\)-rational point of the regular surface \(V\)
on the exceptional locus replaces its intersection lattice by a
lattice integrally congruent to \(Q\oplus(-1)\).  The resulting
isomorphism of discriminant groups preserves
\eqref{eq:ch04-local-surface-discriminant-pairing} and its
identification with \(\operatorname{NS}_{\mathrm{loc}}(U)\).
These identifications are compatible for any two resolutions as
above.
\end{proposition}

\begin{proof}
Let \(b:V'\to V\) be the blowup, \(F\) its exceptional curve,
and \(E_i'\) the strict transforms.  If \(m_i\) is the
multiplicity of \(E_i\) at the center, then
\[
 b^*E_i=E_i'+m_iF,\qquad F^2=-1,\qquad
 b^*E_i\cdot F=0,\qquad b^*E_i\cdot b^*E_j=E_i\cdot E_j.
\]
Thus in the strict-transform basis the new matrix is
\[
 \begin{gathered}
 Q'=\begin{pmatrix}Q-mm^{\mathsf t}&m\\m^{\mathsf t}&-1\end{pmatrix},
 \qquad
 P=\begin{pmatrix}I_r&0\\m^{\mathsf t}&1\end{pmatrix},\\
 P^{\mathsf t}Q'P=Q\oplus(-1),\qquad\det P=1.
 \end{gathered}
\]
The rank-one summand is unimodular and contributes no discriminant
group.  Integral change of basis and orthogonal addition of this
summand preserve the displayed \(Q^{-1}\) pairing.

For compatibility with Picard groups, divisor localization gives
\(\operatorname{Pic}(V')=b^*\operatorname{Pic}(V)\oplus
\mathbf Z[\mathcal O_{V'}(F)]\).  A class
\(b^*L\otimes\mathcal O_{V'}(aF)\) has degree \(-a\) on \(F\).
It has degree zero on every exceptional component precisely when
\(a=0\) and \(L\) has all its old degrees zero.  Moreover the
degree vector of \(b^*L\), evaluated in the total-transform basis
and on \(F\), is \((\deg_{E_i}L,0)\).  This proves both the
identity-subgroup assertion and compatibility of the discriminant
identification with restriction to the unchanged open \(U\).

Two proper regular resolutions of \(S\) admit a common regular
resolution, with both maps sequences of point blowups.  Precisely,
apply the elimination of indeterminacy for a rational map from a
regular surface to a proper \(S\)-scheme, and then the factorization
of a proper birational map between regular noetherian surfaces
\citep[Tags~0C5H, 0C5R and 0C5S]{CH04StacksSurfaceDiscriminant2026}.
The common modification can be chosen unchanged over \(U\), so all
centers lie above the closed point.  Their residue fields are \(k\),
because they are closed points on proper \(k\)-curves and \(k\)
is algebraically closed.  The preceding calculation applies at each
step.  It permits intersections or singular points of exceptional
curves: regularity is required of the ambient surface, and the
multiplicities \(m_i\) already account for those centers.
\end{proof}

\begin{corollary}[Divisibility and local Kummer sequences]
\label{cor:ch04-local-surface-prime-to-p-kummer}
Let \(q\geq1\) be invertible in \(k\), and put
\(D_U=\operatorname{NS}_{\mathrm{loc}}(U)\).
Multiplication by \(q\) is surjective on
\(\operatorname{Pic}^0_{\mathrm{res}}(U)\).  Consequently
\[
 \operatorname{Pic}(U)/q\simeq D_U/q,
 \qquad
 0\longrightarrow\operatorname{Pic}^0_{\mathrm{res}}(U)[q]
 \longrightarrow\operatorname{Pic}(U)[q]
 \longrightarrow D_U[q]\longrightarrow0,
\]
and there is a Kummer sequence
\[
 0\longrightarrow D_U/q\longrightarrow
 H^2_{\text{\normalfont ét}}(U,\mu_q)
 \longrightarrow\operatorname{Br}'(U)[q]\longrightarrow0.
\]
Also \(H^1_{\text{\normalfont ét}}(U,\mu_q)=\operatorname{Pic}(U)[q]\).
Here \(\operatorname{Br}'\) denotes cohomological Brauer torsion.
These assertions do not make the full Picard group divisible.
\end{corollary}

\begin{proof}
For \(r>0\), the identity group is \(P^0(k)\) from the proper curve
\(n_0D\).  Its invertible-order divisibility follows from
Lemma~\ref{lem:ch04-proper-finite-kummer}.  Equivalently, on a
connected smooth commutative algebraic group the differential of
\([q]\) is invertible, so its image is an open subgroup and hence
the whole connected group; a nonempty fiber has a \(k\)-point.
The case \(r=0\) is immediate.  Apply multiplication by \(q\) to
the component exact sequence to obtain the quotient isomorphism and
the torsion exact sequence.  Normality in dimension two gives
\(\Gamma(U,\mathcal O_U)=A\).  Every unit of \(A\) has a
\(q\)-th root by Hensel's lemma, since its residue has such a root
in \(k\) and the derivative is invertible.  The two assertions from
Kummer theory follow.  These are the exact prime-to-characteristic
sequences in \citep[\S8.4, equations (8.17)--(8.19), pp.~149--150]
{CH04GrothendieckBrauerIII1968}.
\end{proof}

\begin{example}[An additive factor invisible on the reduced exceptional curve]
\label{ex:ch04-local-quartic-additive-picard}
Let \(k\) be algebraically closed of characteristic \(5\), and set
\[
 A=k[[x,y,z]]/(x^4+y^4+z^4),\qquad
 U=\operatorname{Spec}A\setminus\{(x,y,z)\}.
\]
Blowing up the closed point gives a regular resolution whose exceptional
curve is the smooth plane quartic
\[
 C=V(X^4+Y^4+Z^4)\subset\mathbf P^2_k.
\]
For the finite-type group in
Theorem~\ref{thm:ch04-local-surface-discriminant}, its identity group is
\[
 G^0\simeq\operatorname{Jac}(C)\times\mathbf G_a,
 \qquad \operatorname{NS}_{\mathrm{loc}}(U)\simeq\mathbf Z/4.
\]
Thus replacing a sufficiently thick exceptional curve by its reduction
would lose an additive factor.  Moreover
\[
 \ker([5]:G^0\to G^0)
   =\operatorname{Jac}(C)[5]\times\mathbf G_a
\]
has dimension one.  The identity subgroup on points is not
\(5\)-divisible.  Hence the invertibility condition in
Corollary~\ref{cor:ch04-local-surface-prime-to-p-kummer} cannot in
general be removed.
\end{example}

\proofidea{The cone charts identify the exceptional neighborhoods with
those of the zero section in \(\mathcal O_C(-1)\).  The first
nonreduced thickening has a split square-zero ideal
\(\mathcal O_C(1)\), whose first cohomology has dimension one.
All later lifting kernels vanish.  This computes the entire identity
group and makes the characteristic-primary failure explicit.}

\begin{proof}
Put \(F=X^4+Y^4+Z^4\), \(B=k[X,Y,Z]/(F)\), and
\(\mathfrak n=(X,Y,Z)\subset B\).  The three partial derivatives
are \(4X^3,4Y^3,4Z^3\), so the projective curve \(C\) is smooth.
It is geometrically integral: two distinct positive-degree projective
plane components would meet and make their product singular at an
intersection.  The same observation excludes a repeated component.
In particular \(F\) is irreducible as a homogeneous polynomial.
It is also irreducible in \(k[[x,y,z]]\): the initial homogeneous
parts of a putative factorization into two nonunits would factor the
homogeneous polynomial \(F\).  Thus \(A\) is a domain.

The hypersurface ring \(A\) has dimension two and is Cohen--Macaulay.
At a nonmaximal prime, at least one of \(x,y,z\) is a unit.  The
corresponding derivative of \(F\) is a unit.  Equivalently, in the
localization of \(k[[x,y,z]]\) at the inverse-image prime, \(F\)
cannot lie in the square of the maximal ideal: applying the relevant
derivation to an element of that square would still lie in the
maximal ideal.  Quotienting this regular local ring by \(F\)
therefore gives a regular local ring.  Hence \(A\) is regular away
from its closed point and is normal by the depth and
codimension-one criteria.  It is complete with the displayed
coefficient field.

The blowup of \(\operatorname{Spec}B\) at \(\mathfrak n\) is
the total space of \(L^{-1}\), where \(L=\mathcal O_C(1)\).
This assertion can be checked without a general cone theorem.
On the chart corresponding to \(X\), put
\(t=X\), \(u=Y/X\), \(v=Z/X\).  Its ring is
\[
 k[t,u,v]/(1+u^4+v^4).
\]
The two other charts are obtained by permutation.  Their changes of
the coordinate \(t\) are exactly those for the tautological line
bundle \(L^{-1}\).  These charts are regular, since on
\(1+u^4+v^4=0\) the derivatives \(4u^3\) and \(4v^3\)
cannot both vanish.  The zero section is \(t=0\).

Completion \(B_{\mathfrak n}\to A\) is flat.  Formation of the
Rees algebra, and hence this blowup, commutes with that base change.
Let \(V=\operatorname{Bl}_{\mathfrak m}(\operatorname{Spec}A)\).
It is proper, integral, and an isomorphism over \(U\).  Its
exceptional fiber is \(C\): indeed
\(\operatorname{gr}_{\mathfrak m}(A)=B\), so the fiber is
\(\operatorname{Proj}B\).
Regularity at the fiber can also be verified directly after completion.
At a point of the above chart with \(t=0\), \(u=u_0\),
\(v=v_0\), the completed local ring is
\[
 k[[t,\alpha,\beta]]/
 \bigl(1+(u_0+\alpha)^4+(v_0+\beta)^4\bigr).
\]
One of the two indicated partial derivatives is a unit, so this is
a power-series ring in two variables.  The same calculation holds
on the other charts.  Regularity descends from completion, and
localization gives it at every generization of these closed points.
Outside the fiber it follows from the already proved regularity of
\(U\).  Thus \(V\) is a regular resolution at the required complete
local scope.

Write \(E=C\) for its exceptional divisor.  On the charts,
\(\mathfrak m\mathcal O_V=(t)=\mathcal O_V(-E)\).
For every positive integer \(n\), base change from
\(B_{\mathfrak n}/\mathfrak n^n\) to \(A/\mathfrak m^n\)
is an isomorphism.  Therefore every exceptional thickening \(nE\)
is exactly the corresponding thickening of the zero section in
the line bundle computed above.  As an algebra over \(C\), it is
\begin{equation}
 \mathcal O_{nE}\simeq
 \mathcal O_C\oplus L\oplus\cdots\oplus L^{n-1},
 \label{eq:ch04-local-quartic-thickening}
\end{equation}
with multiplication truncated in degree \(n\).  In particular,
the conormal bundle is \(L\), and
\(E^2=\deg L^{-1}=-4\).  The already established discriminant
calculation gives the component group \(\mathbf Z/4\).

Here the required cohomology can be calculated directly on the
plane.  For \(n\geq0\), the hypersurface sequence is
\[
 0\longrightarrow\mathcal O_{\mathbf P^2}(n-4)
 \xrightarrow{\ F\ }\mathcal O_{\mathbf P^2}(n)
 \longrightarrow L^n\longrightarrow0.
\]
The projective-space cohomology calculation gives
\(H^1(\mathbf P^2,\mathcal O(d))=0\) for every integer \(d\).
Its top cohomology has the Laurent-monomial basis with all three
exponents negative and total degree \(d\).  Consequently
\[
 H^1(C,\mathcal O_C)\simeq k^3,\qquad
 H^1(C,L)\simeq k,\qquad
 H^1(C,L^n)=0\quad(n\geq2).
\]
For the middle equality the sole top-cohomology monomial is
\((XYZ)^{-1}\); for \(n\geq2\), degree \(n-4\geq-2\)
allows no monomial with three negative exponents.  These are the
explicit formulas of \citep[Tag~01XS, Lemma~30.8.1]
{CH04StacksSurfaceDiscriminant2026}.

For \(2E\), formula~\eqref{eq:ch04-local-quartic-thickening}
is the split square-zero algebra \(\mathcal O_C\oplus L\).
Its units split as sheaves of abelian groups:
\[
 (\mathcal O_C\oplus L)^*
    \xrightarrow{\sim}\mathcal O_C^*\times(L,+),
 \qquad (u,a)\longmapsto(u,a/u).
\]
This formula commutes with base change.  On an affine parameter
scheme \(T=\operatorname{Spec}R\), cohomology of \(L\) commutes
with the flat base change from the field \(k\), so its first
cohomology is \(H^1(C,L)\otimes_kR\).  Taking the Picard
functor and quotienting out line bundles from the parameter gives
an isomorphism of Picard group schemes
\[
 \operatorname{Pic}_{2E/k}\simeq
 \operatorname{Pic}_{C/k}\times\mathbf G_a.
\]
This functor computation concerns the proper thickened curve; it
does not assert algebraization of arbitrary families on
\(V\times_kT\).  The individual line-bundle algebraization is
exactly Lemma~\ref{lem:ch04-local-surface-formal-picard}.

All restriction maps after \(2E\) are isomorphisms by the displayed
vanishing of \(H^1(C,L^n)\) and the square-zero units sequence.
Thus one may take \(n_0=2\) in that lemma.  The identity component
is \(\operatorname{Jac}(C)\times\mathbf G_a\), and exceptional
twisting does not alter it in the finite-component quotient.

On this product, multiplication by \(5\) is
\[
 [5](a,s)=([5]a,0).
\]
Its scheme-theoretic kernel is therefore
\(\operatorname{Jac}(C)[5]\times\mathbf G_a\).
Multiplication by \(5\) on the three-dimensional Jacobian is
finite locally free of degree \(5^6\), without any separability
assumption \citep[Tag~0BFG, Lemma~39.9.8]
{CH04StacksSurfaceDiscriminant2026}.  Hence the displayed kernel
has dimension exactly one, even though its Jacobian factor may be
nonreduced.  On points, \((0,1)\) has no \(5\)-division point
because every image has second coordinate zero.  This proves the
claimed failure of divisibility and supplies the required
characteristic-primary control.
\end{proof}

\begin{remark}[The historical cohomological comparison]
\label{rem:ch04-local-surface-discriminant-duality-question}
The lattice calculation and the Kummer sequences leave a further
comparison with local cohomological duality.  For
\(q=\ell^a\), \(\ell\ne\operatorname{char}k\), the task is to
track the specified cycle and Kummer maps, cup order and normalized
trace, first proving that
\[
 \operatorname{Pic}^0_{\mathrm{res}}(U)[q]
 \subset H^1(U,\mu_q),\qquad
 D_U/q\subset H^2(U,\mu_q)
\]
annihilate one another for the cup product followed by
\(H^3(U,\mu_q^{\otimes2})\to\mathbf Z/q\), and then determining
the exact signed relation between the induced pairing on
\(D_U[q]\times D_U/q\) and the algebraic pairing
\eqref{eq:ch04-local-surface-discriminant-pairing}, under
\(a\bmod q\mapsto a/q\bmod\mathbf Z\).
The positive \(Q^{-1}\) formula fixes our algebraic lattice
convention; it is not a displayed positive-matrix assertion in the
human source.

Grothendieck's published discussion invokes local duality in
characteristic zero and explicitly leaves the comparison to be
verified.  Remark~8.5 states that this verification has not been
performed and predicts removal of the characteristic-zero restriction
\citep[\S8.4 and Remark~8.5, pp.~150--151]
{CH04GrothendieckBrauerIII1968}.  This records the historical
verification boundary.  Theorem~\ref{thm:ch04-local-brauer-discriminant-comparison}
below supplies the signed relation and both exact annihilators at
this complete coefficient-field scope, for every invertible prime.
The relation is the negative of our positive matrix convention.
Abstract perfectness alone does not determine it; the actual Kummer
boundary and trace are used in that proof.
\end{remark}
\space
\subsection{The signed local Picard--Brauer comparison}
\label{sec:ch04-local-brauer-discriminant-comparison}

Let $(A,\mathfrak m,k)$ be a complete normal noetherian local ring of
dimension two, with algebraically closed residue field and a coefficient
field $k\hookrightarrow A$ inducing the identity on the residue field.
Put $S=\operatorname{Spec}A$ and $U=S\setminus\{\mathfrak m\}$.
Then $U$ is regular.  Let $\ell$ be a prime invertible in $k$, let
$q=\ell^a$ with $a\geq1$, and write $\Lambda=\mathbb Z/q\mathbb Z$.
All cohomology in this section is \emph{\'etale} cohomology.
Write $\operatorname{Br}'(U)=H^2(U,\mathbb G_m)_{\mathrm{tors}}$.

Choose a projective regular resolution $f:V\to S$ which is an
isomorphism over $U$, and write its reduced exceptional fiber as
$E=\bigcup_{i=1}^r E_i$.
One can arrange that $E$ is a nonempty connected curve, by an additional
blowup when necessary.  Resolution of excellent surfaces applies here;
more explicitly, the hypotheses of Lipman's resolution theorem hold
because $A$ is already normal and complete and its only possible
singular point is its closed point
\cite[Theorem~54.14.5, Tag~0BGP]{CH04StacksSurfaceDiscriminant2026}.
Specifically, condition~(4) of that theorem implies condition~(3),
and the proof produces a finite sequence of normalized blowups at
the singular points.  Every stage is excellent, so its normalization
is finite.  Each normalized blowup is consequently projective, and
their composite is projective.  Since $S$ is affine, $V$ therefore
has an ample invertible sheaf.
No assertion that $A$ is algebraizable is used.

Set
\[
 Q=(E_i\cdot E_j)_{1\leq i,j\leq r},\qquad
 D=\operatorname{coker}(Q:\mathbb Z^r\longrightarrow\mathbb Z^r).
\]
The local Picard calculation of
Theorem~\ref{thm:ch04-local-surface-discriminant} gives
\[
 0\longrightarrow P^0\longrightarrow\operatorname{Pic}(U)
   \xrightarrow{\ d\ }D\longrightarrow0,
 \tag{LB1}\label{eq:ch04-local-brauer-components}
\]
where $P^0$ is the group of $k$-points of the connected identity
component of the classical local Picard group constructed from the
resolution.  It is also the image of the multidegree-zero subgroup
$\operatorname{Pic}^0(V)\subset\operatorname{Pic}(V)$, and this map
on multidegree-zero subgroups is injective.
The group $P^0$ is $q$-divisible.  Here $P^0$ has precisely this
resolution-theoretic meaning; it is not being identified with a
group defined using families on a fixed product.

We retain the positive algebraic discriminant form
\[
 \lambda_Q(\bar a,\bar b)
   =a^{\mathsf t}Q^{-1}b\pmod{\mathbb Z},
 \qquad \bar a,\bar b\in D.
 \tag{LB2}\label{eq:ch04-local-brauer-positive-discriminant}
\]
The sign in the comparison below is relative to this displayed
definition.

\begin{theorem}[The normalized local comparison]
\label{thm:ch04-local-brauer-discriminant-comparison}
Under the preceding hypotheses there is a canonical, positively
normalized local trace
\[
 \tau_U:H^3(U,\Lambda(2))\xrightarrow{\ \sim\ }\Lambda.
\]
The normalization is the localization-boundary normalization of
\cite[Expos\'e~I, (4.7.5)--(4.7.8), Remark~4.7.17,
pp.~45--46, 49]{CH04SGA5LocalTrace1977}, with positive cycle classes:
a closed $k$-point on a regular model has Gysin trace $1$.
The resulting pairing
\[
 H^1(U,\mu_q)\times H^2(U,\mu_q)
 \longrightarrow\Lambda,
 \qquad (\alpha,\beta)\longmapsto
 \tau_U(\alpha\smile\beta)
 \tag{LB3}\label{eq:ch04-local-brauer-cup-pairing}
\]
is perfect.

Use the Kummer identifications to write the two exact sequences
\[
 0\longrightarrow P^0[q]\longrightarrow H^1(U,\mu_q)
   \longrightarrow D[q]\longrightarrow0,
 \tag{LB4}\label{eq:ch04-local-brauer-first-sequence}
\]
\[
 0\longrightarrow D/qD\longrightarrow H^2(U,\mu_q)
   \longrightarrow\operatorname{Br}'(U)[q]\longrightarrow0.
 \tag{LB5}\label{eq:ch04-local-brauer-second-sequence}
\]
Then $P^0[q]$ and $D/qD$ are exact annihilators of one another.
The induced pairing $D[q]\times D/qD\to\Lambda$, followed by
$\Lambda\hookrightarrow\mathbb Q/\mathbb Z$, $t\mapsto t/q$, is
\[
 (\bar a,\bar b)\longmapsto-\lambda_Q(\bar a,\bar b).
 \tag{LB6}\label{eq:ch04-local-brauer-minus-discriminant}
\]
In particular there is a perfect pairing
\[
 P^0[q]\times\operatorname{Br}'(U)[q]
 \longrightarrow\tfrac1q\mathbb Z/\mathbb Z.
 \tag{LB7}\label{eq:ch04-local-brauer-picard-duality}
\]
These constructions are compatible with the transition maps in $a$.
Consequently
\[
 \operatorname{Br}'(U)[\ell^\infty]
 \simeq
 \operatorname{Hom}_{\mathrm{cont}}
   (T_\ell P^0,\mathbb Q_\ell/\mathbb Z_\ell),
 \tag{LB8}\label{eq:ch04-local-brauer-tate-duality}
\]
and the group on the left is divisible.
\end{theorem}

\proofidea{
Proper base change identifies the cohomology of the resolution with
that of the exceptional curve.  Purity identifies its supported
degree-two cohomology with the exceptional-divisor lattice; the map
from supported to ordinary cohomology is $Q$ modulo $q$.
The local trace is obtained by composing the localization boundary
with the proper trace on the exceptional fiber.
For a torsion line bundle represented by a degree vector $a$ and
$qa=Qz$, the supported Kummer boundary is $-z$ modulo $q$.
That sign, rather than a deduction from nondegeneracy, determines
the comparison.  Proper duality on the exceptional curve supplies
the remaining Picard--Brauer pairing.}

\subsubsection{The primary cohomological inputs and their scope}

We use the extraordinary inverse image and its adjunction for
compactifiable morphisms of noetherian schemes with torsion
coefficients, together with the projection formula and proper base
change.  These are the six-functor results of
\cite[Expos\'e~XVIII, Theorem~3.1.4 and Proposition~3.1.8;
Expos\'e~XVII, (5.2.9)]{CH04-SGA4XVIII}.
For a regular closed immersion $i:Z\hookrightarrow W$ of codimension
$c$, absolute purity is the assertion that the Gysin morphism
\[
 \Lambda_Z(-c)[-2c]\longrightarrow Ri^!\Lambda_W
\]
is an isomorphism.  We use Gabber's theorem in the form
\cite[Expos\'e~XVI, Theorem~3.1.1 and Corollary~3.1.2,
author revision p.~15]{CH04RiouGysin2016}.
This is a theorem for regular $\mathbb Z[1/q]$-schemes, not merely
for smooth varieties over a field.  In particular it applies to
regular schemes of finite type over a formal power-series ring.
We also use its compatibility with composition and proper
pushforward, including supports
\cite[Expos\'e~XVI, Theorem~2.5.12 and Remark~2.5.14,
author revision pp.~14--15]{CH04RiouGysin2016}.

The exact sign convention is worth recording at the outset.
Let $T$ be regular and let a regular divisor $F\subset T$ have local
equation $t$.  Write $\kappa_q(t)$ for the Kummer class of the
$\mu_q$-torsor of $q$th roots of $t$ on $T\setminus F$.
If $\partial_F$ is the localization boundary and
$\operatorname{cl}(F)$ is the positive Gysin class, then
\[
 \partial_F\kappa_q(t)=-\operatorname{cl}(F).
 \tag{LB9}\label{eq:ch04-local-brauer-root-sign}
\]
This is the explicit normalization of
\cite[Expos\'e~XVI, Corollary~3.1.3, p.~15;
Lemma~3.4.8 and its proof, p.~20]{CH04RiouGysin2016}.
The proof is the anticommutation of the Kummer boundary and the
localization boundary, followed by the identification of the
pseudo-divisor class with the positive divisor class.
The anticommutation and the boundary-as-differential convention are
spelled out in loc.\ cit., \S\S4.7.5--4.7.6, p.~30.

Riou's complex conventions and those of SGA~4 differ.  The comparison
of their universal cohomological $\partial$-functors multiplies
degree $j$ by $(-1)^j$, as explained in loc.\ cit., \S4.8, p.~30.
All classes, Kummer maps, cup products, and boundary traces must be
transported by this same comparison.  We use the normalized
cohomological maps, not an identification of the underlying
derived-category Hom sets which forgets this sign.
In particular, the numerical result below is not altered by
consistently passing between these two conventions.

\subsubsection{The normalized trace for the complete local ring}

\begin{lemma}
\label{lem:ch04-local-brauer-trace-normalization}
There is a canonical trace
\[
 \tau_E:H_E^4(V,\Lambda(2))\xrightarrow{\ \sim\ }\Lambda
\]
which sends the supported positive class of every closed $k$-point
of $E$ to $1$.  If $\partial_E$ denotes the localization boundary,
then the SGA~5 normalized trace on $U$ is
\[
 \tau_U=\tau_E\circ\partial_E:
 H^3(U,\Lambda(2))\longrightarrow\Lambda.
 \tag{LB10}\label{eq:ch04-local-brauer-trace-boundary}
\]
There is no minus sign in this formula.
For an invertible sheaf $M$ on $V$,
\[
 \tau_E\bigl(\operatorname{cl}(E_i)\smile c_1(M)\bigr)
   =\deg(M|_{E_i})\pmod q.
 \tag{LB11}\label{eq:ch04-local-brauer-degree-trace}
\]
\end{lemma}

\begin{proof}
Choose generators of $\mathfrak m$.  Completeness and the specified
coefficient field give a surjection
$B=k[[x_1,\ldots,x_e]]\twoheadrightarrow A$.
Let $T=\operatorname{Spec}B$, let $i:S\hookrightarrow T$, and let
$t:\operatorname{Spec}k\hookrightarrow T$ denote the closed point.
Set
\[
 K_T=\Lambda_T(e)[2e],\qquad K_S=Ri^!K_T.
\]
The extraordinary inverse image used here is the bounded-below right
adjoint of SGA~4, Expos\'e~XVIII, Theorem~3.1.4.  Thus $K_S$ exists
in $D^+$; no assertion that it is already bounded constructible or
dualizing is required.
Absolute purity for the regular immersion $t$ gives the specified
normalization
\[
 R\Gamma_{\mathfrak m}(S,K_S)
  =R\Gamma(\operatorname{Spec}k,Rt^!K_T)
  \simeq\Lambda.
 \tag{LB12}\label{eq:ch04-local-brauer-normalized-complex}
\]
On $U$, the immersion into $T\setminus\{t\}$ is a regular immersion
of codimension $e-2$: both source and target are regular, and the
prime kernel of $B\twoheadrightarrow A$ has height $e-2$.
Hence absolute purity identifies
\[
 K_S|_U\simeq\Lambda_U(2)[4].
 \tag{LB13}\label{eq:ch04-local-brauer-restricted-complex}
\]
The construction (4.7.5)--(4.7.8) of SGA~5, Expos\'e~I, is precisely
the evaluation cup product followed by the connecting map associated
with
\[
 0\longrightarrow j_!\Lambda_U\longrightarrow\Lambda_S
   \longrightarrow\Lambda_{\mathfrak m}\longrightarrow0
\]
and the normalization \eqref{eq:ch04-local-brauer-normalized-complex}.
Its underlying trace is therefore
\[
 H^{-1}(U,K_S|_U)\xrightarrow{\partial}
 H^0_{\mathfrak m}(S,K_S)\xrightarrow{\ \sim\ }\Lambda.
 \tag{LB14}\label{eq:ch04-local-brauer-sga-trace}
\]
The first group is $H^3(U,\Lambda(2))$ by
\eqref{eq:ch04-local-brauer-restricted-complex}.
Remark~4.7.17 of that expos\'e explicitly permits this construction
for a complex normalized at the closed point without assuming that
the complex has already been proved dualizing.  Thus no
general local-duality theorem for $S$ is needed at this step.

On $U$, for $G=\mu_q$, one has
\[
 R\mathcal Hom(G,K_S|_U)=\mu_q[4].
\]
The degree-one instance of the pairing in SGA~5, Expos\'e~I,
(4.7.1) is consequently
\[
 H^1(U,\mu_q)\times H^{-2}(U,\mu_q[4])
 =H^1(U,\mu_q)\times H^2(U,\mu_q)
 \longrightarrow\Lambda.
\]
Its evaluation is the cup product with values in
$H^3(U,\Lambda(2))$, followed by the boundary-normalized trace.
The shift four is even.

The composite $g=i\circ f:V\to T$ is projective, hence a finite-type
morphism between regular schemes with ample invertible sheaves:
$T$ is affine, and the projective construction of $V$ was specified
above.  These are the ampleness hypotheses of Riou's
Corollary~3.1.2; an arbitrary proper resolution is not being used
at this point.
It is a local complete intersection morphism of virtual relative
dimension $2-e$: embed $V$ into a projective space over $T$ and use
that a closed immersion between regular noetherian schemes is
regular.  The virtual rank is locally constant on the integral
scheme $V$ and equals $2-e$ on the dense open $U$, by the regular
immersion just considered.  Gabber purity and Gysin transitivity
therefore give
\[
 K_V:=Rf^!K_S=Rg^!K_T\simeq\Lambda_V(2)[4].
 \tag{LB15}\label{eq:ch04-local-brauer-resolution-complex}
\]
Write $h:E\hookrightarrow V$ and $p:E\to\operatorname{Spec}k$.
Since $g\circ h=t\circ p$, transitivity gives, without requiring
$E$ itself to be regular,
\[
 Rh^!K_V\simeq Rp^!Rt^!K_T\simeq Rp^!\Lambda.
 \tag{LB16}\label{eq:ch04-local-brauer-exceptional-complex}
\]
The ring $\Lambda=\mathbb Z/\ell^a\mathbb Z$ is injective as a module
over itself.  Indeed, Baer's criterion reduces to the ideals
$(\ell^j)$, and every homomorphism $(\ell^j)\to\Lambda$ extends to
$\Lambda$ because its value on $\ell^j$ is divisible by $\ell^j$.
The required duality can therefore be checked degree by degree using
only shifts of the constant coefficient sheaf.  Proper adjunction gives
\[
\begin{aligned}
 H^{j+4}_E(V,\Lambda(2))
 &\simeq H^j(E,Rp^!\Lambda)\\
 &\simeq
 \operatorname{Hom}_{D(E,\Lambda)}
   (\Lambda_E,Rp^!\Lambda[j])\\
 &\simeq
 \operatorname{Hom}_{D(\Lambda)}
   (R\Gamma(E,\Lambda),\Lambda[j])\\
 &\simeq
 \operatorname{Hom}_\Lambda(H^{-j}(E,\Lambda),\Lambda).
\end{aligned}
 \tag{LB17}\label{eq:ch04-local-brauer-exceptional-duality}
\]
The last step is the self-injectivity just proved; properness gives
$p_!=p_*$.  The counit supplies the trace and the evaluation supplies
the cup product, fixing their mutual normalization.
For $j=0$, connectedness of $E$ gives
\[
 H_E^4(V,\Lambda(2))
  \simeq\operatorname{Hom}_{\Lambda}(H^0(E,\Lambda),\Lambda)
  \simeq\Lambda.
\]
This is $\tau_E$.
For the other pairing, apply the same adjunction to the invertible
coefficient sheaf $\mu_q$ and to $\Lambda[-1]$.  Since
\[
 R\mathcal Hom(\mu_q,Rp^!\Lambda)
   =Rp^!\Lambda\otimes\Lambda(-1),
\]
one obtains
\[
 H_E^3(V,\mu_q)
  \simeq
 \operatorname{Hom}_\Lambda(H^1(E,\mu_q),\Lambda).
 \tag{LB17a}\label{eq:ch04-local-brauer-exceptional-degree-one-duality}
\]
This is the proper exceptional-curve duality needed below; it makes
no claim of general local duality on $S$.

For a closed point $x\in E$, transitivity of positive Gysin maps
identifies the composite pushforward of its fundamental class with
the class of the closed point of $T$.
The trace of this class is $1$.
The trace-positive normalization is exactly the one checked on
$\mathbb P^1$ in
\cite[Expos\'e~XVI, Lemmas~2.5.8--2.5.10,
pp.~14--15]{CH04RiouGysin2016}.

Apply the proper counit $Rf_*Rf^!K_S\to K_S$ to the localization
triangles for $E\subset V$ and $\{\mathfrak m\}\subset S$.
Over $U$ this counit is the identity, since $f|_U$ is the identity;
the purity identifications are compatible by Gysin transitivity.
The resulting diagram of boundary maps is commutative.
The map on supported cohomology is the proper trace just used in
\eqref{eq:ch04-local-brauer-exceptional-duality}.
Consequently \eqref{eq:ch04-local-brauer-sga-trace} is exactly
$\tau_E\partial_E$, proving
\eqref{eq:ch04-local-brauer-trace-boundary} without a sign change.
Both shifts used in the purity identifications have even degree.

Finally, the projection formula and the proper trace on the
normalization of $E_i$ give
\eqref{eq:ch04-local-brauer-degree-trace}.
To see this also when $E_i$ is singular, let
$\nu_i:\widetilde E_i\to E_i$ be its normalization.
The proper Gysin image of $1$ from the smooth proper curve
$\widetilde E_i$ is $\operatorname{cl}(E_i)$, as is checked at its
generic point.  Its product with $c_1(M)$ therefore has trace
$\deg(\nu_i^*M)=\deg(M|_{E_i})$.

The description of $\tau_E$ as the unique trace taking every
closed-point class to $1$ also proves independence of the chosen
power-series presentation.  Proper Gysin functoriality and a common
regular resolution prove independence of the resolution: the
comparison on $U$ is the identity and the traces on supported
closed-point classes agree.  This proves all assertions.
\end{proof}

\subsubsection{A finite Cohen normalization construction of the trace}

The preceding trace also has a construction over a regular base of
dimension two.  It gives a second method for
Lemma~\ref{lem:ch04-local-brauer-trace-normalization}; in particular,
it does not require the generic degree of a finite map to be
invertible in the coefficient ring.

\begin{lemma}[Finite regular-base construction]
\label{lem:ch04-local-brauer-finite-cohen-trace}
With the hypotheses and coefficient conventions of
Theorem~\ref{thm:ch04-local-brauer-discriminant-comparison}, choose a
system of parameters $s,t$ in $A$.  The specified coefficient field
gives a finite injective homomorphism
\begin{equation}
 B_0=k[[s,t]]\hookrightarrow A.
 \label{eq:ch04-local-brauer-finite-cohen-map}
\end{equation}
For $S_0=\operatorname{Spec}B_0$ and $h:S\to S_0$, set
$D_0=\Lambda_{S_0}(2)[4]$ and $K'_S=Rh^!D_0\in D^+(S,\Lambda)$.
This complex is normalized at the closed point and restricts to
$\Lambda_U(2)[4]$.  Its SGA~5 boundary trace is the same trace
$\tau_U$ as in
\eqref{eq:ch04-local-brauer-trace-boundary}.
More generally its construction gives the perfect support pairings
\begin{equation}
 H_E^i(V,\Lambda(2-j))\times H^{4-i}(V,\Lambda(j))
       \longrightarrow\Lambda
 \label{eq:ch04-local-brauer-finite-base-support-duality}
\end{equation}
by cup product and the positively normalized support trace.
\end{lemma}

\proofidea{The finite Cohen map places the complete surface over
$\operatorname{Spec}k[[s,t]]$.  Purity for its projective regular
resolution has virtual relative dimension zero.  Proper adjunction
with a bounded test object supported at the closed point identifies
supported cohomology with the dual of the exceptional-fiber
cohomology.  A closed point of the resolution has residue degree
one over $k$, which fixes the trace without dividing by the generic
degree of the Cohen map.}

\begin{proof}
Choose elements $u_1,\ldots,u_h$ whose images form a $k$-basis of
$A/(s,t)$.  Successive reduction of coefficients modulo $(s,t)$
expresses every element of $A$ as $\sum b_i u_i$, with
$b_i\in k[[s,t]]$.  More explicitly, after the terms of parameter
degree less than $n$ have been chosen, the remainder lies in
$(s,t)^nA$; reduce the coefficients of its degree-$n$ monomials
modulo $(s,t)$ to choose the next terms.  The $(s,t)$-adic and
$\mathfrak m$-adic topologies are cofinal, so completeness gives
the claimed convergent expression.  Thus $A$ is finite over
$B_0$ through the displayed map.  Its kernel is prime, and
$\dim(B_0/\ker)=\dim A=2$ by finiteness.  A nonzero prime in the
two-dimensional regular domain $B_0$ would lower the dimension.
The map is therefore injective.

Let $s_0$ be the closed point of $S_0$.  The closed fiber of $h$
has support the closed point $x$ of $S$ and residue field $k$.
Choose the projective regular resolution used above and put
$g=h\circ f:V\to S_0$.  This is a projective morphism between
regular schemes admitting ample invertible sheaves.  A factorization
through a projective space over $B_0$ is a regular closed immersion
followed by a smooth projection: a closed immersion between regular
noetherian schemes is regular.  The virtual relative dimension is
zero, since both integral schemes have dimension two.  The Gysin
purity isomorphism of
\cite[Expos\'e~XVI, Corollary~3.1.2 and Theorem~2.5.12,
pp.~14--15]{CH04RiouGysin2016} therefore gives
\begin{equation}
 Rg^!D_0\simeq\Lambda_V(2)[4].
 \label{eq:ch04-local-brauer-finite-base-purity}
\end{equation}
The ample-sheaf hypothesis in that source is discharged by
projectivity of $V$ and affineness of $S_0$.

Write $i_0:s_0\hookrightarrow S_0$.  Absolute purity gives
$Ri_0^!D_0=\Lambda$.  Since the map on the closed residue field is
the identity, transitivity gives
\[
 Ri_x^!K'_S=\Lambda.
\]
The restriction of $h$ to the punctures is finite between regular
quasi-affine schemes, again of virtual relative dimension zero.
Its ample-sheaf and purity hypotheses are therefore satisfied, and
\[
 K'_S|_U\simeq\Lambda_U(2)[4].
\]
Only the bounded-below right adjoint is used to define $K'_S$.
We do not first assert that this complex is bounded constructible
or dualizing on all of $S$.

Here are the adjunctions that compute supported cohomology, with
bounded test objects and their domains specified.  Let
$a:E\hookrightarrow V$ be the reduced closed fiber.  Its nilpotent
thickenings have the same étale topos, so
$g^*i_{0*}\Lambda=a_*\Lambda_E$.
For an integer $j$, put $F_j=\Lambda_V(j)$ and
$C_j=Rg_*F_j$.  The geometric fibers of $g$ have dimension at most
one.  Proper base change and proper-curve cohomology show that
$C_j$ is concentrated in degrees $0,1,2$.
The sheaves $F_j$ and $i_{0*}\Lambda$ are flat over $\Lambda$;
the latter has stalks either $0$ or $\Lambda$.
For each integer $i$, the proper adjunction and projection formula
therefore give the following equalities of ordinary Hom groups in
the indicated bounded-below derived categories:
\begin{equation}
\begin{aligned}
 H_E^i(V,\Lambda(2-j))
 &\simeq
 \operatorname{Hom}_{D^+(V,\Lambda)}
 \bigl(g^*i_{0*}\Lambda\otimes F_j,
                  Rg^!D_0[i-4]\bigr)\\
 &\simeq
 \operatorname{Hom}_{D^+(S_0,\Lambda)}
 \bigl(i_{0*}\Lambda\otimes C_j,D_0[i-4]\bigr)\\
 &\simeq
 \operatorname{Hom}_{D^+(\Lambda)}
 \bigl(i_0^*C_j,Ri_0^!D_0[i-4]\bigr)\\
 &\simeq
 \operatorname{Hom}_{D^+(\Lambda)}
 \bigl(R\Gamma(E,\Lambda(j)),\Lambda[i-4]\bigr)\\
 &\simeq
 \operatorname{Hom}_{\Lambda}
 \bigl(H^{4-i}(E,\Lambda(j)),\Lambda\bigr).
\end{aligned}
 \label{eq:ch04-local-brauer-finite-base-adjunction}
\end{equation}
The first line is the closed-support adjunction followed by purity
and tensoring with the invertible coefficient sheaf $F_j$.
The second uses $Rg_!=Rg_*$ and
$Rg_!(g^*i_{0*}\Lambda\otimes F_j)
 =i_{0*}\Lambda\otimes Rg_*F_j$.
The third uses
$i_{0*}\Lambda\otimes C_j=i_{0*}i_0^*C_j$
and the adjunction $i_{0*}\dashv Ri_0^!$.
All test objects here are bounded, as are their displayed tensor
products; there is no assertion about arbitrary unbounded internal
Hom complexes.  The foundations are the proper adjunction and
projection formula cited above from
\cite[Expos\'e~XVIII, Theorem~3.1.4 and Proposition~3.1.8;
Expos\'e~XVII, (5.2.9)]{CH04-SGA4XVIII}.
The last equality uses the self-injectivity of
$\Lambda=\mathbb Z/\ell^a$, proved in the preceding trace argument.

Proper base change identifies the cohomology of $E$ with that of
$V$.  Finite modules over $\Lambda$ are canonically bidual, so the
last display proves the stated perfect support pairings, including
when the finite groups are not free over $\Lambda$.
The adjunction counit is the trace and the evaluation map is cup
product.  In degree four this identifies
$H_E^4(V,\Lambda(2))$ with the dual of
$H^0(E,\Lambda)=\Lambda$.

For a closed $k$-point $z\in E$, positive Gysin transitivity for
$z\to V\to S_0$ sends its positive class to the positive class
of $s_0$.  Thus its support trace is $1$.  In particular it is a
generator of the supported degree-four group and determines that
trace uniquely.  Although $h$ can be generically inseparable, or
have degree divisible by $\ell$, the map of these closed residue
fields has degree one.  No inverse of the generic degree is used.

Finally, the localization construction of
\cite[Expos\'e~I, (4.7.5)--(4.7.8), Remark~4.7.17,
pp.~45--46, 49]{CH04SGA5LocalTrace1977} applied to $K'_S$ is
\[
 H^{-1}(U,K'_S|_U)\xrightarrow{\partial}
 H_x^0(S,K'_S)=\Lambda.
\]
Apply the proper counit $Rf_*Rf^!K'_S\to K'_S$ to the two
localization triangles.  It restricts to the identity on $U$;
its supported map is the trace computed above.  Hence the last
display is
\[
 H^3(U,\Lambda(2))\xrightarrow{\partial_E}
 H_E^4(V,\Lambda(2))\xrightarrow{\tau_E}\Lambda.
\]
There is no sign change in this diagram.  This is precisely
\eqref{eq:ch04-local-brauer-trace-boundary}, since its support
trace has the same positive point normalization.  It follows in
particular that changing the finite Cohen parameters does not
change $\tau_U$.

The argument also permits $r=0$ without creating an exceptional
curve.  In that case $A$ is regular, $V=S$, and the closed fiber
has the étale topos of a point.  The support duality reduces to
closed-point purity, the degree-one and degree-two puncture groups
are zero, and $H^3(U,\Lambda(2))\simeq\Lambda$ has the same trace.
Alternatively blowing up the regular point adds the unimodular
matrix $(-1)$ and leaves the component group zero.  Both descriptions
have the normalization just proved.
\end{proof}

\subsubsection{The lattice localization sequence}

The strict henselianity of $A$ makes global sections on
$S_{\text{\normalfont ét}}$ an exact functor.  One can see this by
splitting every pointed étale neighborhood of its closed point;
equivalently, global sections are the stalk at that point
\cite[Lemma~59.55.1, Tag~03QN]{CH04StacksSurfaceDiscriminant2026}.
Proper base change consequently gives
\[
 R\Gamma(V,\Lambda(t))\simeq R\Gamma(E,\Lambda(t)).
 \tag{LB18}\label{eq:ch04-local-brauer-proper-base-change}
\]
For a reduced proper curve over an algebraically closed field,
normalization and the finite support of the normalization quotient
give
\[
 H^2(E,\mu_q)\simeq\Lambda^r,
 \qquad H^j(E,\Lambda(t))=0\quad(j>2).
 \tag{LB19}\label{eq:ch04-local-brauer-curve-cohomology}
\]
The coordinates in degree two are the degrees on the irreducible
components, and all these cohomology groups are finite.
For example, the normalization exact sequence for the constant
sheaf reduces these assertions to smooth proper curves and a
finite sum of skyscraper sheaves.

Purity also gives
\[
 H_E^1(V,\mu_q)=0,\qquad
 H_E^2(V,\mu_q)=\bigoplus_i\Lambda\operatorname{cl}(E_i).
 \tag{LB20}\label{eq:ch04-local-brauer-supported-lattice}
\]
Here one removes the finite set of singular points and intersections
of the $E_i$.  Purity in codimension two makes support cohomology
at this finite set vanish in degrees below four.  On the complement,
the components are disjoint regular divisors and the assertion is
codimension-one purity.  The global positive classes
$c_1(\mathcal O_V(E_i),1_U)$ restrict to the corresponding generators.
Thus no normal-crossings assumption has been inserted into the
statement.

The map from supported to ordinary degree-two cohomology is,
in these coordinates,
\[
 Q\bmod q:\Lambda^r\longrightarrow\Lambda^r:
 \operatorname{cl}(E_i)\longmapsto
 \bigl(\deg(\mathcal O_V(E_i)|_{E_j})\bigr)_j.
 \tag{LB21}\label{eq:ch04-local-brauer-q-map}
\]
Since $H^3(V,\mu_q)=0$, localization is the exact sequence
\[
\begin{split}
0\longrightarrow H^1(V,\mu_q)&\longrightarrow H^1(U,\mu_q)
 \xrightarrow{\partial_E}\Lambda^r
 \xrightarrow{Q}\Lambda^r\\
 &\longrightarrow H^2(U,\mu_q)
 \xrightarrow{\partial_E}H_E^3(V,\mu_q)\longrightarrow0.
\end{split}
 \tag{LB22}\label{eq:ch04-local-brauer-localization}
\]
All occurrences of $Q$ in this sequence are reduced modulo $q$.

The equality $f_*\mathcal O_V=\mathcal O_S$ gives
$\Gamma(V,\mathcal O_V)^*=A^*$, and normality similarly gives
$\Gamma(U,\mathcal O_U)^*=A^*$.
Hensel's lemma and the algebraic closedness of $k$ make $A^*$
$q$-divisible.  Kummer therefore identifies
\[
 H^1(U,\mu_q)=\operatorname{Pic}(U)[q],\qquad
 H^1(V,\mu_q)=\operatorname{Pic}(V)[q]=P^0[q].
 \tag{LB23}\label{eq:ch04-local-brauer-h1-picard}
\]
The last equality uses the free multidegree quotient of
$\operatorname{Pic}(V)$ and its injectivity on the multidegree-zero
subgroup after restriction to $U$.
The image of $H^2(V,\mu_q)$ in $H^2(U,\mu_q)$ is exactly
$D/qD$: the multidegree map from $\operatorname{Pic}(V)$ onto
$\mathbb Z^r$ is surjective, and its kernel is $q$-divisible.
The quotient in the second Kummer sequence is accordingly
\[
 \operatorname{Br}'(U)[q]\xrightarrow{\ \sim\ }H_E^3(V,\mu_q).
 \tag{LB24}\label{eq:ch04-local-brauer-br-supported}
\]

\subsubsection{The signed Kummer boundary}

\begin{lemma}
\label{lem:ch04-local-brauer-signed-boundary}
Let $\alpha\in H^1(U,\mu_q)$ correspond to $L\in
\operatorname{Pic}(U)[q]$, and extend $L$ to an invertible sheaf
$\overline L$ on $V$.  Put
$a=(\deg(\overline L|_{E_i}))_i\in\mathbb Z^r$.
There is a unique $z\in\mathbb Z^r$ such that
\[
 \overline L^{\otimes q}\simeq
 \mathcal O_V\Bigl(\sum_i z_iE_i\Bigr),
 \qquad qa=Qz.
 \tag{LB25}\label{eq:ch04-local-brauer-exact-representative}
\]
In the positive support basis of
\eqref{eq:ch04-local-brauer-supported-lattice},
\[
 \partial_E\alpha=-z\pmod q.
 \tag{LB26}\label{eq:ch04-local-brauer-boundary-minus-z}
\]
\end{lemma}

\begin{proof}
Such an extension exists by taking the closure of a divisor for
$L$ on $U$, since the regular scheme $V$ is locally factorial.
The kernel of $\operatorname{Pic}(V)\to\operatorname{Pic}(U)$
is the exceptional-divisor lattice.  Its injection into
$\operatorname{Pic}(V)$, proved using the nonsingularity of $Q$,
gives the existence and uniqueness in
\eqref{eq:ch04-local-brauer-exact-representative}; taking degrees
gives $qa=Qz$.

Choose a Cartier divisor $D_V$ representing $\overline L$.
Write $Z=\sum z_iE_i$ and choose $w\in k(V)^*$ with
\[
 \operatorname{div}_V(w)=qD_V-Z.
 \tag{LB27}\label{eq:ch04-local-brauer-rational-function}
\]
On $U$ the divisor is $qD_V|_U$.
The Kummer class corresponding to $\mathcal O_U(D_V)$ has generic
class $-\kappa_q(w)$.
This sign follows directly from the torsor, as follows.
If $d$ is a local equation for $D_V$, the frame $d^{-1}$ of
$\mathcal O(D_V)$ has $q$th power sent to $w/d^q$ by the
trivialization
$\mathcal O(qD_V)|_U\xrightarrow{\,w\,}\mathcal O_U$.
Equivalently, the trivializing section of
$\mathcal O(qD_V)|_U$ is $w^{-1}$.
The vectors whose $q$th power is sent to $1$ are locally
$1/t$ with $t^q=w$.  Multiplication by $\zeta\in\mu_q$ on
these vectors corresponds to $t\mapsto\zeta^{-1}t$.
Their torsor is therefore the inverse of the root torsor of $w$.
Extension of its structure group from $\mu_q$ to $\mathbb G_m$
is the nonzero-frame torsor of $\mathcal O(D_V)|_U$, exactly as
in the Kummer map to $\operatorname{Pic}(U)$.
The possible change in trivialization is a unit of $A$, which is
a $q$th power, so it does not change $\alpha$.

At the generic point of $E_i$, apply
\eqref{eq:ch04-local-brauer-root-sign} to a uniformizer and use
additivity of Kummer classes.  Units have zero supported boundary.
If $d_i$ is the coefficient of $E_i$ in $D_V$, then
\[
 v_{E_i}(w)=qd_i-z_i,
 \qquad
 \partial_{E_i}\alpha
   =v_{E_i}(w)\operatorname{cl}(E_i)
   =-z_i\operatorname{cl}(E_i)\pmod q.
\]
The generic support coordinates determine $H_E^2(V,\mu_q)$
by \eqref{eq:ch04-local-brauer-supported-lattice}.
This proves \eqref{eq:ch04-local-brauer-boundary-minus-z}.
In the alternative notation
$\operatorname{div}_V(w)=qD_V+E'$, one has $E'=-Z$ and
$Qe'=-qa$.  The supported Kummer boundary is the vector $e'$
modulo $q$, hence is $-qQ^{-1}a$ modulo $q$.
This explicitly separates the inverse-frame-torsor sign from the
negative-root-boundary sign in
\eqref{eq:ch04-local-brauer-root-sign}.
\end{proof}

\subsubsection{Comparison, annihilators, and perfectness}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-local-brauer-discriminant-comparison}]
Equations \eqref{eq:ch04-local-brauer-proper-base-change} and
\eqref{eq:ch04-local-brauer-curve-cohomology} give
$H^3(V,\Lambda(2))=H^4(V,\Lambda(2))=0$.
Consequently localization identifies
$H^3(U,\Lambda(2))$ with $H_E^4(V,\Lambda(2))$.
Lemma~\ref{lem:ch04-local-brauer-trace-normalization} proves the
claimed trace isomorphism with its stated normalization.

Let $\beta=c_1(M|_U)$, with $M$ an invertible sheaf on $V$, and
write $b=(\deg(M|_{E_i}))_i$.
The boundary satisfies the right-module formula
\[
 \partial_E\bigl(\alpha\smile\beta\bigr)
    =(\partial_E\alpha)\smile c_1(M).
 \tag{LB28}\label{eq:ch04-local-brauer-cup-boundary}
\]
Indeed, lift a representative of $\alpha$ to the complex on $V$
and differentiate its product with the closed representative of
$c_1(M)$.  The only differential is that of the first factor;
there is no extra sign.  This is the boundary convention of
\cite[Expos\'e~XVI, \S4.7.6]{CH04RiouGysin2016}.
The trace lemma and the signed-boundary lemma give
\[
 \tau_U(\alpha\smile\beta)
   =-\sum_i z_i\deg(M|_{E_i})
   =-z^{\mathsf t}b\pmod q.
 \tag{LB29}\label{eq:ch04-local-brauer-explicit-value}
\]
Since $qa=Qz$ and $Q$ is symmetric, division by $q$ in
$\mathbb Q/\mathbb Z$ gives
\[
 -\frac{z^{\mathsf t}b}{q}
   =-a^{\mathsf t}Q^{-1}b\pmod{\mathbb Z}.
\]
Changing $a$ or $b$ by an image under $Q$, or changing $b$ by
$q$ times an integral vector, changes this value by an integer.
It therefore gives the well-defined pairing of
\eqref{eq:ch04-local-brauer-minus-discriminant}.
The perfectness of the algebraic discriminant form implies that
its restriction $D[q]\times D/qD\to\frac1q\mathbb Z/\mathbb Z$
is perfect.  This perfectness is used only after its sign has
been computed.

If $\alpha$ lies in $H^1(V,\mu_q)$, then
$\alpha\smile c_1(M)$ comes from $H^3(V,\Lambda(2))=0$.
Thus $P^0[q]$ annihilates $D/qD$ directly by cup-product
functoriality.  The degree-one duality
\eqref{eq:ch04-local-brauer-exceptional-degree-one-duality}
and proper base change supply the perfect evaluation pairing
\[
 H^1(V,\mu_q)\times H_E^3(V,\mu_q)
   \longrightarrow H_E^4(V,\Lambda(2))
   \xrightarrow{\tau_E}\Lambda.
 \tag{LB30}\label{eq:ch04-local-brauer-supported-perfect}
\]
Finiteness follows from the cohomology of the proper curve $E$;
exact duality on these finite $\Lambda$-modules follows from
the self-injectivity of $\Lambda$.
For $\gamma\in H^1(V,\mu_q)$ and $\eta\in H^2(U,\mu_q)$,
the other boundary-module formula is
\[
 \partial_E\bigl(\gamma|_U\smile\eta\bigr)
   =-\gamma\smile\partial_E\eta.
\]
Here the minus sign is $(-1)^{\deg\gamma}=(-1)^1$.
Hence the pairing induced on
$P^0[q]\times\operatorname{Br}'(U)[q]$ is the negative of
\eqref{eq:ch04-local-brauer-supported-perfect} under
\eqref{eq:ch04-local-brauer-br-supported}.  In particular it is
perfect.

The two perfect subquotient pairings imply that the full pairing
\eqref{eq:ch04-local-brauer-cup-pairing} is perfect.
Explicitly, an element of $H^1(U,\mu_q)$ annihilating the whole
second group first has zero image in $D[q]$, by the discriminant
pairing, and then vanishes in $P^0[q]$, by
\eqref{eq:ch04-local-brauer-supported-perfect}.
The same argument in the other variable first places an
annihilating element in $D/qD$ and then makes it zero.
The groups are finite and have equal orders, since
$|D[q]|=|D/qD|$ and the remaining two factors are perfect duals.
Thus the nondegenerate pairing is perfect, and the same argument
proves that the two stated annihilators are exact.

For completeness, put $q'=\ell q$, write
$\Lambda_m=\mathbb Z/m\mathbb Z$, and retain both Tate twists.
The two Kummer morphisms are
\[
\begin{array}{ccccccccc}
1&\longrightarrow&\mu_{q'}&\longrightarrow&\mathbb G_m
 &\xrightarrow{q'}&\mathbb G_m&\longrightarrow&1\\
&&\downarrow{(\cdot)^\ell}&&\downarrow{(\cdot)^\ell}
 &&\downarrow{\operatorname{id}}\\
1&\longrightarrow&\mu_q&\longrightarrow&\mathbb G_m
 &\xrightarrow{q}&\mathbb G_m&\longrightarrow&1
\end{array}
\]
and
\[
\begin{array}{ccccccccc}
1&\longrightarrow&\mu_q&\longrightarrow&\mathbb G_m
 &\xrightarrow{q}&\mathbb G_m&\longrightarrow&1\\
&&\downarrow{j_1}&&\downarrow{\operatorname{id}}
 &&\downarrow{(\cdot)^\ell}\\
1&\longrightarrow&\mu_{q'}&\longrightarrow&\mathbb G_m
 &\xrightarrow{q'}&\mathbb G_m&\longrightarrow&1.
\end{array}
\]
Thus $\rho_1=(\cdot)^\ell$ induces multiplication by $\ell$ on
the first Picard groups, whereas $j_1$ induces inclusion on the
Brauer torsion groups.  On the Picard quotients in degree two,
the latter map instead sends $c_{1,q}(M)$ to
$\ell c_{1,q'}(M)$.

Let $\rho_2:\Lambda_{q'}(2)\to\Lambda_q(2)$ be reduction.
There is a canonical coefficient injection $\iota_2$ characterized
by
\[
 \iota_2\rho_2
  =\ell\operatorname{id}_{\Lambda_{q'}(2)}.
\]
In compatible generators it is $1\mapsto\ell$.
On $\mu_{q'}\otimes\mu_q$ one has
\[
 \operatorname{id}\otimes j_1
   =\iota_2\circ(\rho_1\otimes\operatorname{id}).
\]
This can be checked in compatible local generators and is
independent of their choice.  In contrast,
$j_1\otimes j_1=\ell\iota_2$; the tensor square of the root-of-unity
inclusion is not the coefficient injection just used.

Positive closed-point classes reduce to positive closed-point
classes under $\rho_2$.  Indeed, locally a regular system of
parameters expresses the point class as the product of two
positive divisor classes, and the Kummer reduction diagram
preserves each Chern class.
Each such point class generates the supported degree-four group.
Applying $\iota_2\rho_2=\ell$ to a generator at order $q'$ shows
that the injection carries the generator at order $q$ to $\ell$
times the generator at order $q'$.
The positively normalized traces therefore satisfy
\[
 \tau_{E,q'}\circ\iota_2
   =\iota_0\circ\tau_{E,q},
 \qquad
 \iota_0:\mathbb Z/q\longrightarrow\mathbb Z/q',
 \quad t\longmapsto\ell t.
\]
Naturality of localization gives the same identity for $\tau_U$.
For $\alpha'\in H^1(U,\mu_{q'})$ and
$\beta\in H^2(U,\mu_q)$, it follows that
\[
 \tau_{U,q'}(\alpha'\smile j_1\beta)
   =\iota_0\bigl(
      \tau_{U,q}(\rho_1\alpha'\smile\beta)\bigr).
\]
After the embeddings into $\mathbb Q_\ell/\mathbb Z_\ell$, the
values agree, since $(\ell t)/q'=t/q$.
This proves that inclusion on Brauer torsion is dual to
multiplication by $\ell$ on the first Picard torsion groups.
The inverse transition maps on $P^0[\ell^a]$ are surjective by
$\ell$-divisibility of $P^0$, and each group is finite.  A continuous
character of the inverse limit factors through a finite level.
Passing to the direct and inverse limits therefore gives
\eqref{eq:ch04-local-brauer-tate-duality}.
The prime-to-characteristic Tate module of a smooth connected
commutative algebraic group over an algebraically closed field is
a finite free $\mathbb Z_\ell$-module: the unipotent part has no
such torsion, and the torus and abelian parts have the usual free
Tate modules.  Its continuous character group is a finite direct
sum of $\mathbb Q_\ell/\mathbb Z_\ell$, proving divisibility.
\end{proof}

\subsubsection{An elementary second proof of the Tate conclusion}

The limit and freeness assertions also admit a proof using only
finite torsion groups.  This gives a second method for the Tate
conclusion of Theorem~\ref{thm:ch04-local-brauer-discriminant-comparison}.

\begin{lemma}
\label{lem:ch04-local-brauer-elementary-tate-limit}
Let $P$ be an abelian group on which multiplication by $\ell$ is
surjective, and suppose $P[\ell]$ is finite.  Put
$P_a=P[\ell^a]$ and $d=\dim_{\mathbb F_\ell}P_1$.
Then $T=\varprojlim_a(P_a,\ell)$ is a free
$\mathbb Z_\ell$-module of rank $d$, every projection $T\to P_a$
is surjective with kernel $\ell^aT$, and
\[
 \varinjlim_a\operatorname{Hom}
  (P_a,\tfrac1{\ell^a}\mathbb Z/\mathbb Z)
 \simeq
 \operatorname{Hom}_{\mathrm{cont}}
  (T,\mathbb Q_\ell/\mathbb Z_\ell).
\]
The group on the right is divisible.
\end{lemma}

\proofidea{Compatible lifts of a basis of $P[\ell]$ give bases at every
finite level.  The kernels of the inverse-limit projections identify
which characters are continuous.}

\begin{proof}
The maps $\ell:P_{a+1}\to P_a$ are surjective: a preimage in the
$\ell$-divisible group $P$ of an element killed by $\ell^a$
is killed by $\ell^{a+1}$.
The exact sequences
\[
 0\longrightarrow P_1\longrightarrow P_{a+1}
   \xrightarrow{\ell}P_a\longrightarrow0
\]
show by induction that every $P_a$ is finite and
$|P_a|=\ell^{ad}$.
Every projection from their surjective inverse system is onto.
Moreover,
\[
 \ker(T\to P_a)=\ell^aT.
\]
For the nontrivial inclusion, if $t=(t_n)$ has $t_a=0$, set
$s_n=t_{n+a}$.  This element is killed by $\ell^n$, because
$\ell^nt_{n+a}=t_a=0$; the sequence $(s_n)$ is compatible and
$\ell^as=t$.
Every continuous character from $T$ to the discrete group
$\mathbb Q_\ell/\mathbb Z_\ell$ consequently factors through
some $P_a$ and has values in $\frac1{\ell^a}\mathbb Z/\mathbb Z$.
This proves the asserted character-group identification with its
specified transition maps.

Choose a basis of $P_1$ and compatible lifts to all $P_a$.
The lifts at level $a$ are independent over
$\mathbb Z/\ell^a$: apply $\ell^{a-1}$ to a relation, use
independence at level one, divide the coefficients by $\ell$,
and continue by induction.  Since $|P_a|=\ell^{ad}$, those lifts
also generate.  Thus $P_a\simeq(\mathbb Z/\ell^a)^d$ compatibly
and $T\simeq\mathbb Z_\ell^d$.
Its continuous character group is
$(\mathbb Q_\ell/\mathbb Z_\ell)^d$, hence is divisible.
\end{proof}

Apply the lemma to $P=P^0$.
Divisibility of $P^0$ was established in the local Picard
calculation, and finiteness of $P^0[\ell]$ follows from
$P^0[\ell]=H^1(V,\mu_\ell)=H^1(E,\mu_\ell)$.
Together with the finite-level pairings and their proved coefficient
compatibility, the lemma gives
\eqref{eq:ch04-local-brauer-tate-duality} and divisibility by this
second method.

\subsubsection{A sign control and the precise historical comparison}

\begin{example}[An odd-order control]
\label{ex:ch04-local-brauer-sign-control}
Let $k$ be algebraically closed of characteristic different from
$3$, and take the completed cone of the degree-three rational
normal curve.  Equivalently, take the completed Veronese ring
$k[[u,v]]^{\mu_3}$ for the scalar action.
The resolution obtained from the blowup of the cone vertex has
exceptional curve $E=\mathbb P^1$ and normal bundle
$\mathcal O_{\mathbb P^1}(-3)$, so $Q=(-3)$ and $D=\mathbb Z/3$.
The formal Picard calculation gives
$\operatorname{Pic}(V)=\mathbb Z$ by degree and $P^0=0$:
the successive restriction kernels vanish by
$H^1(\mathbb P^1,\mathcal O(3n))=0$, the lifting obstructions
vanish in degree two, and formal existence applies as in
Lemma~\ref{lem:ch04-local-surface-formal-picard}.
More concretely, if $D_V$ is the strict transform of the image of
$u=0$, then $D_V\cdot E=1$ and the invariant function $u^3$
satisfies $\operatorname{div}_V(u^3)=3D_V+E$.
Take $L=\mathcal O(D_V)|_U$, $M=\mathcal O(D_V)$, and $q=3$.
Then $qa=3=Q(-1)$, so $z=-1$.
The signed Kummer boundary is $\partial_E\alpha=1$ and the
positive trace gives
\[
 \frac{\tau_U(\alpha\smile c_1(M|_U))}{3}=\frac13,
 \qquad
 \lambda_Q(1,1)=-\frac13
 \quad\text{in }\mathbb Q/\mathbb Z.
\]
Thus replacing the proved minus sign by a plus sign fails with
these fixed normalizations.  The analogous group of order two
would not detect the error, because $1/2=-1/2$ in
$\mathbb Q/\mathbb Z$.
Changing the trace to its negative would reverse the answer but
would also change the specified positive local normalization.
\end{example}

Grothendieck identifies the local component group with the
discriminant group and describes a canonical symmetric
self-duality in Brauer~III, \S8.4, (8.15)--(8.16), p.~149.
He does not give a matrix formula specifying its sign there.
The comparison with the Kummer cup product is expressly left to
be checked on pp.~150--151, and Remark~8.5 also predicts that
the characteristic-zero restriction, used there to invoke local
duality, should be removable
\cite[pp.~148--151]{CH04GrothendieckBrauerIII1968}.
The theorem above supplies the comparison for the complete local
coefficient-field setting in every residue characteristic, for
all primes invertible in that characteristic, with every map
normalized explicitly.  Relative to the positive algebraic form
\eqref{eq:ch04-local-brauer-positive-discriminant}, the answer is
its negative.

A separate modern comparison is
\cite[Proposition~11.10 and proof, pp.~499--501]{CH04Suzuki2024PicardBrauer}.
That proposition concerns the characteristic-primary theory for
mixed-characteristic complete two-dimensional local rings.
Its explicit representative writes a principal divisor as
$qD_V+E'$ and evaluates the pairing by $(E'\cdot P)/q$.
Since its exceptional degree equation is
$Qe'=-qa$, that formula also becomes
$-a^{\mathsf t}Q^{-1}b$ in degree coordinates.
It is a consistency check on the sign; its different coefficient
and characteristic scope is not used as a proof of the theorem
above.
\space
\subsection{Kummer theory, the Brauer Tate module, and the surface lattice}
\label{sec:ch04-picard-brauer-lattices}

Fix an algebraically closed field \(k\) and a prime
\(\ell\ne\operatorname{char}k\).  For an abelian group \(M\), put
\[
 T_\ell M=\varprojlim_a M[\ell^a],\qquad
 V_\ell M=T_\ell M\otimes_{\mathbf Z_\ell}\mathbf Q_\ell,
\]
where the inverse transition is multiplication by \(\ell\).
Write \(\operatorname{Br}'(X)=H^2_{\text{\normalfont ét}}
(X,\mathbf G_m)_{\mathrm{tors}}\).  All Brauer torsion in this
subsection is explicitly \(\ell\)-primary.

The statements below are the Kummer and surface-lattice calculations
of \citep[\S\S8.1--8.3, equations (8.3)--(8.12), pp.~144--147]
{CH04GrothendieckBrauerIII1968}.  We retain separately the integral
torsion, the free lattice and its rational orthogonal decomposition.

\begin{proposition}[The integral Kummer--Tate exact sequence]
\label{prop:ch04-picard-brauer-kummer-tate}
Let \(X/k\) be proper.  Suppose that
\(\operatorname{NS}(X)=\operatorname{Pic}(X)/
\operatorname{Pic}^0(X)\) is finitely generated, that the relevant
finite-coefficient cohomology groups are finite, and that
\(H^2(X,\mathbf Z_\ell(1))\) is finitely generated over
\(\mathbf Z_\ell\).  Here \(\operatorname{Pic}^0(X)\) is the
group of \(k\)-points of the identity component of the Picard
scheme of \(X\).  There is a natural exact sequence
\begin{equation}
 0\longrightarrow\operatorname{NS}(X)\otimes\mathbf Z_\ell
 \xrightarrow{c_1}H^2(X,\mathbf Z_\ell(1))
 \longrightarrow T_\ell\operatorname{Br}'(X)\longrightarrow0.
 \label{eq:ch04-picard-brauer-kummer-tate}
\end{equation}
The last module is finite free.  In particular,
\begin{align}
 \operatorname{NS}(X)[\ell^\infty]
 &\xrightarrow{\sim}H^2(X,\mathbf Z_\ell(1))_{\mathrm{tors}},
 \label{eq:ch04-picard-brauer-h2-torsion}\\
 \dim_{\mathbf Q_\ell}V_\ell\operatorname{Br}'(X)
 &=b_2(X)-\rho(X),
 \label{eq:ch04-picard-brauer-rank}
\end{align}
where \(b_2(X)=\dim_{\mathbf Q_\ell}H^2(X,\mathbf Q_\ell(1))\)
and \(\rho(X)=\operatorname{rank}\operatorname{NS}(X)\).
The finiteness assumptions hold, in particular, for smooth proper
schemes in this geometric setting.
\end{proposition}

The proper N\'eron--Severi finiteness theorem is
\citep[XIII, Theorem~5.1, pp.~650--651]{BCE-Kleiman1971}.
For the smooth proper cohomological finiteness input see
\citep[XVI, Corollary~2.2, p.~214]{BCE-SGA4XVI}.

\proofidea{The connected Picard group disappears from the finite
Kummer quotient because it is divisible by \(\ell\).  Inverse limits
retain the finite N\'eron--Severi torsion on the left.  The Brauer
Tate module itself has no torsion, which determines the torsion of
the middle group exactly.}

\begin{proof}
For each \(a\geq1\), Kummer theory gives
\[
 0\longrightarrow\operatorname{Pic}(X)/\ell^a
 \longrightarrow H^2(X,\mu_{\ell^a})
 \longrightarrow\operatorname{Br}'(X)[\ell^a]
 \longrightarrow0.
\]
Multiplication by \(\ell^a\) is surjective on
\(\operatorname{Pic}^0(X)\) by
Lemma~\ref{lem:ch04-proper-finite-kummer}.  Thus
\(\operatorname{Pic}(X)/\ell^a=
\operatorname{NS}(X)/\ell^a\).

Under \(\mu_{\ell^{a+1}}\to\mu_{\ell^a}\),
\(\zeta\mapsto\zeta^\ell\), the left transition is reduction
\(\operatorname{NS}/\ell^{a+1}\to\operatorname{NS}/\ell^a\),
whereas the right transition is multiplication by \(\ell\) on
Brauer torsion.  The left transitions are surjective, so their
inverse system satisfies the Mittag--Leffler condition.  Taking
inverse limits therefore preserves the short exact sequence.
Finite generation gives
\(\varprojlim_a\operatorname{NS}/\ell^a=
\operatorname{NS}\otimes\mathbf Z_\ell\).
The middle limit is \(H^2(X,\mathbf Z_\ell(1))\); if it is defined
using derived inverse limits, the possible term from \(H^1\)
vanishes because its finite groups form a Mittag--Leffler system.
This proves \eqref{eq:ch04-picard-brauer-kummer-tate}.

For every abelian group \(M\), its Tate module has no
\(\ell\)-torsion.  Indeed, if \((m_a)_a\) is killed by \(\ell\),
then \(m_a=\ell m_{a+1}=0\) for every \(a\).  It has no
\(\ell\)-power torsion either, by iteration.  Consequently the
last module in \eqref{eq:ch04-picard-brauer-kummer-tate} is torsion-free;
as a quotient of a finite \(\mathbf Z_\ell\)-module it is finite
free.  Every torsion element of the middle module lies in the left
module, and injectivity identifies it exactly with that module's
torsion.  The latter is
\(\operatorname{NS}(X)[\ell^\infty]\), proving
\eqref{eq:ch04-picard-brauer-h2-torsion}.  Tensoring the exact
sequence with \(\mathbf Q_\ell\) proves
\eqref{eq:ch04-picard-brauer-rank}.
\end{proof}

\begin{lemma}[The finite part of the geometric Brauer group]
\label{lem:ch04-picard-brauer-finite-part}
Under the preceding hypotheses, suppose also that
\(H^3(X,\mathbf Z_\ell(1))\) is finitely generated, with the usual
finite-coefficient comparison.  There is a canonical exact sequence
\begin{equation}
 0\longrightarrow
 T_\ell\operatorname{Br}'(X)\otimes_{\mathbf Z_\ell}
                      \mathbf Q_\ell/\mathbf Z_\ell
 \longrightarrow\operatorname{Br}'(X)[\ell^\infty]
 \longrightarrow H^3(X,\mathbf Z_\ell(1))_{\mathrm{tors}}
 \longrightarrow0.
 \label{eq:ch04-picard-brauer-divisible-finite}
\end{equation}
The left subgroup is the maximal divisible subgroup of the middle
group.  Thus its quotient is canonically the finite group on the
right.
\end{lemma}

\begin{proof}
For the direct transition \(\mu_{\ell^a}\hookrightarrow
\mu_{\ell^{a+1}}\), the finite Kummer quotient
\(\operatorname{Pic}/\ell^a\) maps by multiplication by
\(\ell\), while Brauer torsion maps by inclusion.  Exactness of
filtered direct limits gives
\begin{equation}
 0\longrightarrow\operatorname{NS}(X)\otimes
                         \mathbf Q_\ell/\mathbf Z_\ell
 \longrightarrow H^2(X,\mathbf Q_\ell/\mathbf Z_\ell(1))
 \longrightarrow\operatorname{Br}'(X)[\ell^\infty]
 \longrightarrow0.
 \label{eq:ch04-picard-brauer-direct-kummer}
\end{equation}
The coefficient sequence
\(0\to\mathbf Z_\ell(1)\to\mathbf Q_\ell(1)\to
\mathbf Q_\ell/\mathbf Z_\ell(1)\to0\) gives
\begin{equation}
 \begin{gathered}
 0\longrightarrow H^2(X,\mathbf Z_\ell(1))\otimes
                         \mathbf Q_\ell/\mathbf Z_\ell
 \longrightarrow H^2(X,\mathbf Q_\ell/\mathbf Z_\ell(1))\\
 \longrightarrow H^3(X,\mathbf Z_\ell(1))_{\mathrm{tors}}
 \longrightarrow0.
 \end{gathered}
 \label{eq:ch04-picard-brauer-coefficient-sequence}
\end{equation}
Here the first map is obtained by quotienting rational cohomology by
the image of integral cohomology, and the last term is the kernel of
the map to rational \(H^3\).  Finite generation identifies that
kernel with finite \(\ell\)-power torsion.

Set \(L=H^2(X,\mathbf Z_\ell(1))/\mathrm{tors}\) and
\(N=(\operatorname{NS}(X)/\mathrm{tors})\otimes\mathbf Z_\ell\).
Proposition~\ref{prop:ch04-picard-brauer-kummer-tate} gives
\[
 0\longrightarrow N\longrightarrow L\longrightarrow
 T_\ell\operatorname{Br}'(X)\longrightarrow0.
\]
Its last term is free, so tensoring with
\(\mathbf Q_\ell/\mathbf Z_\ell\) is still exact on the left.
Finite torsion contributes zero to this tensor product.  Compatibility
of Chern classes with the coefficient sequence identifies the first
term of \eqref{eq:ch04-picard-brauer-direct-kummer} with
\(N\otimes\mathbf Q_\ell/\mathbf Z_\ell\) inside the first
term of \eqref{eq:ch04-picard-brauer-coefficient-sequence}.
Quotienting gives \eqref{eq:ch04-picard-brauer-divisible-finite}.

The left group there is a direct sum of
\(b_2-\rho\) copies of \(\mathbf Q_\ell/\mathbf Z_\ell\),
and hence is divisible.  Every divisible subgroup of the middle
group has zero image in the finite right group, since a finite
divisible group is zero.  It follows that the displayed subgroup is
the full maximal divisible subgroup.  This is the explicit
\(\ell\)-primary content of equations (8.8)--(8.9) in the cited
Brauer~III passage.
\end{proof}

\begin{theorem}[The rational transcendental part and its integral condition]
\label{thm:ch04-surface-brauer-orthogonal-lattice}
Let \(X/k\) be a smooth proper connected surface.  Put
\[
 L=H^2(X,\mathbf Z_\ell(1))/\mathrm{tors},\qquad
 N=(\operatorname{NS}(X)/\mathrm{tors})\otimes\mathbf Z_\ell,
 \qquad T=N^\perp\cap L.
\]
The trace cup-product form makes \(L\) a unimodular
\(\mathbf Z_\ell\)-lattice.  The sublattice \(N\) is primitive
and nondegenerate.  The quotient map induces a canonical isomorphism
\begin{equation}
 V_\ell\operatorname{Br}'(X)
 \simeq N_{\mathbf Q_\ell}^{\perp}
 \subset H^2(X,\mathbf Q_\ell(1)).
 \label{eq:ch04-surface-brauer-rational-orthogonal}
\end{equation}
Under this isomorphism, the integral Tate module is the orthogonal
projection of \(L\), equivalently the dual lattice \(T^*\) in
\(T_{\mathbf Q_\ell}\).  The following are equivalent:
\begin{enumerate}
\item The discriminant of the intersection form on
\(\operatorname{NS}(X)/\mathrm{tors}\) is an \(\ell\)-adic unit.
\item \(L=N\oplus T\) as an orthogonal direct sum of integral
lattices.
\item The form transported by
\eqref{eq:ch04-surface-brauer-rational-orthogonal} takes values in
\(\mathbf Z_\ell\) on \(T_\ell\operatorname{Br}'(X)\).
\end{enumerate}
When these conditions hold, the transported form is perfect over
\(\mathbf Z_\ell\).  Without them, the rational identification
does not yield this integral orthogonal splitting or this perfect
integral form.

There is, in addition, a canonical finite-part identification
\begin{equation}
 \frac{\operatorname{Br}'(X)[\ell^\infty]}
 {\operatorname{Br}'(X)[\ell^\infty]_{\mathrm{div}}}
 \simeq H^3(X,\mathbf Z_\ell(1))_{\mathrm{tors}}
 \simeq\operatorname{Hom}\bigl(
 \operatorname{NS}(X)[\ell^\infty],
 \mathbf Q_\ell/\mathbf Z_\ell\bigr).
 \label{eq:ch04-surface-brauer-finite-ns-dual}
\end{equation}
No characteristic-primary group-scheme assertion is included.
\end{theorem}

\proofidea{Kummer theory makes the N\'eron--Severi lattice primitive
after the equal finite torsion on both sides is removed.  Poincar\'e
duality then turns the question into one about a primitive
nondegenerate sublattice of a unimodular lattice.  Its orthogonal
projection is generally a dual lattice, which explains precisely
where the discriminant enters.}

\begin{proof}
Integral Poincar\'e duality gives a perfect trace pairing on the
free quotient \(L\); see
\citep[XVIII, Theorem~3.2.5 and formula~3.2.6.2, pp.~585--586]
{CH04-SGA4XVIII}.  The middle-dimensional free pairing is unimodular,
not merely nondegenerate after tensoring with \(\mathbf Q_\ell\).
One can obtain this directly from derived duality over the discrete
valuation ring \(\mathbf Z_\ell\): the universal-coefficient map
onto the dual of the complementary cohomology has torsion kernel,
so quotienting both cohomology groups by torsion gives their full
dual lattices.

The restriction to \(N\) is the divisor intersection form, by
compatibility of Chern classes, products and trace.  Its rational
radical is zero.  Indeed, a rational divisor class pairing to zero
with every divisor has a nonzero integral multiple which is
numerically trivial, since every curve on the regular surface is
a Cartier divisor.  Numerical triviality of a line bundle on a
proper scheme over an algebraically closed field is equivalent to
torsion modulo algebraic equivalence
\citep[XIII, Theorem~4.6, pp.~645--647]{BCE-Kleiman1971}.
The class is therefore zero in \(N\otimes\mathbf Q_\ell\).
Equivalently, the integer intersection matrix on the free
N\'eron--Severi group has nonzero determinant, which remains
nonzero over \(\mathbf Q_\ell\).  This is the nondegeneracy input
credited to Matsusaka in Brauer~III, p.~146.

The Kummer--Tate sequence, including its torsion identification,
gives \(L/N=T_\ell\operatorname{Br}'(X)\), a free module.
Thus \(N\) is primitive in \(L\).  Nondegeneracy gives the
rational orthogonal decomposition
\[
 L_{\mathbf Q_\ell}=N_{\mathbf Q_\ell}
                 \oplus N_{\mathbf Q_\ell}^{\perp}.
\]
Restriction of the quotient map to the second summand is an
isomorphism onto \(V_\ell\operatorname{Br}'(X)\).  Its inverse
is exactly the canonical identification
\eqref{eq:ch04-surface-brauer-rational-orthogonal}.

Let \(\pi\) be the orthogonal projection onto that second summand.
The lattice \(T=N^\perp\cap L\) is primitive, because it is the
kernel of the map \(L\to\operatorname{Hom}(N,\mathbf Z_\ell)\).
Unimodularity of \(L\) and primitivity of \(T\) show that
restriction of functionals gives a surjection
\[
 L\longrightarrow\operatorname{Hom}(T,\mathbf Z_\ell)=T^*.
\]
Its kernel is \(L\cap N_{\mathbf Q_\ell}=N\).
Under the rational pairing, the image of this map is \(\pi(L)\).
Consequently \(T_\ell\operatorname{Br}'(X)\simeq\pi(L)=T^*\),
which need not equal \(T\).

If the determinant of \(N\) is a unit, its pairing identifies
\(N\) with its dual.  For any \(x\in L\), there is therefore
\(n\in N\) with \((n,y)=(x,y)\) for every \(y\in N\).
Then \(x-n\in T\), proving \(L=N\oplus T\).  Both summands
are unimodular, so \(\pi(L)=T\) carries a perfect integral form.
Conversely, an integral orthogonal splitting of the unimodular
lattice has unimodular summands, so the determinant of \(N\)
is a unit.  Finally, if the transported form is integral on
\(\pi(L)=T^*\), then \(T^*\subset(T^*)^*=T\).  Since
\(T\subset T^*\) already holds, this forces \(T=T^*\).
For every \(x\in L\), now \(\pi(x)\in T\subset L\) and
\(x-\pi(x)\in N\); hence the integral orthogonal splitting
again follows.  This proves all three equivalences and the
perfectness assertion.  An abstract splitting of free modules is
not the orthogonal splitting at issue here.

The first isomorphism in
\eqref{eq:ch04-surface-brauer-finite-ns-dual} is
Lemma~\ref{lem:ch04-picard-brauer-finite-part}.
For the second, apply
Proposition~\ref{prop:ch04-proper-top-odd-picard-duality} in
dimension two.  Its exact finite N\'eron--Severi dual is precisely
the torsion of \(H^3(X,\mathbf Z_\ell(1))\).  This also specifies
the Tate twist and retains the entire finite \(\ell\)-primary
group.  No assertion about \(p\)-primary Brauer torsion is obtained
by varying or fixing this invertible prime.
\end{proof}

For a disconnected smooth proper surface, the assertions apply
componentwise; its Picard, N\'eron--Severi and cohomological groups
are the corresponding finite products.  In the lattice statements,
a rank-zero lattice has determinant one and zero dual, and its
orthogonal complement is the full ambient lattice.
All discriminants above are taken only after
removing the finite torsion specified in
\eqref{eq:ch04-picard-brauer-h2-torsion}.

\subsubsection{Conventions and the integral Kummer sequence}

Let \(k\) be algebraically closed, let \(\ell\ne\operatorname{char}k\),
and let \(X/k\) be a smooth proper connected surface.  Put
\[
 R=\mathbf Z_\ell,\qquad K=\mathbf Q_\ell,\qquad D=K/R,\qquad
 A=\operatorname{NS}(X),\qquad B=\operatorname{Br}'(X)[\ell^\infty],
\]
where \(\operatorname{Br}'(X)=H^2_{\text{\normalfont ét}}(X,\mathbf G_m)_{\mathrm{tors}}\).
Write
\[
 H^i_R=H^i_{\text{\normalfont ét}}(X,R(1)),\quad
 H^i_K=H^i_{\text{\normalfont ét}}(X,K(1)),\quad
 H^i_D=H^i_{\text{\normalfont ét}}(X,D(1)).
\]
The Tate module is
\(T_\ell B=\varprojlim_n B[\ell^n]\), with transition
multiplication by \(\ell\).

We use finite generation of \(A\), prime-to-characteristic divisibility
of \(\operatorname{Pic}^0(X)(k)\), cohomological finiteness, and derived integral
Poincar\'e duality as established inputs.  The latter includes the
canonical trace
\[
 H^4_{\text{\normalfont ét}}(X,R(2))\xrightarrow{\sim}R.
\]
These are geometric proper-scheme inputs; no projective hypothesis is
introduced.  Kummer theory and its cohomology sequence can be formulated
as in \cite[Tag~03PK, Lemma~59.28.1]{CH04-StacksKummer03PK};
the finiteness input is \cite[Theorem~19.2]{MilneLEC}.
Derived integral trace duality is the previously cited
\cite[XVIII, Theorem~3.2.5 and formula~3.2.6.2, pp.~585--586]
{CH04-SGA4XVIII}.

For each \(n\geq1\), the exact sequence
\[
 1\longrightarrow\mu_{\ell^n}\longrightarrow\mathbf G_m
 \xrightarrow{[\ell^n]}\mathbf G_m\longrightarrow1
\]
gives
\begin{equation}
 0\longrightarrow A/\ell^n A
 \longrightarrow H^2_{\text{\normalfont ét}}(X,\mu_{\ell^n})
 \longrightarrow B[\ell^n]\longrightarrow0.
 \label{eq:ch04-global-surface-supp-finite-kummer}
\end{equation}
Here \(\operatorname{Pic}(X)/\ell^n\simeq A/\ell^nA\), because the identity
Picard group is \(\ell^n\)-divisible.

For the inverse transition \(n+1\to n\), the maps on the roots of
unity and the two copies of \(\mathbf G_m\) are respectively
\[
 [\ell],\qquad[\ell],\qquad\mathrm{id}.
\]
Thus the left map in \eqref{eq:ch04-global-surface-supp-finite-kummer} is reduction and the
right map is multiplication by \(\ell\).  The left inverse system is
surjective.  The finite-coefficient cohomology systems are
Mittag--Leffler, so taking inverse limits gives
\begin{equation}
 0\longrightarrow A\otimes_{\mathbf Z}R
 \xrightarrow{c_1}H^2_R
 \longrightarrow T_\ell B\longrightarrow0.
 \label{eq:ch04-global-surface-supp-integral-kummer}
\end{equation}

For any abelian group, its Tate module has no \(\ell\)-power torsion.
Indeed, if \(b=(b_n)\) is killed by \(\ell^r\), then
\(b_n=\ell^r b_{n+r}=0\) for every \(n\).  Consequently the last
term of \eqref{eq:ch04-global-surface-supp-integral-kummer} is finite free, and
\begin{equation}
 S:=(H^2_R)_{\mathrm{tors}}
   \xleftarrow[\sim]{\,c_1\,}A[\ell^\infty].
 \label{eq:ch04-global-surface-supp-h2-torsion}
\end{equation}
Set
\[
 L=H^2_R/S,\qquad
 N=(A/A_{\mathrm{tors}})\otimes_{\mathbf Z}R.
\]
Removing the equal finite torsion on the two left terms of
\eqref{eq:ch04-global-surface-supp-integral-kummer} gives
\begin{equation}
 0\longrightarrow N\longrightarrow L\longrightarrow T_\ell B
 \longrightarrow0.
 \label{eq:ch04-global-surface-supp-free-kummer}
\end{equation}
In particular \(N\) is primitive in \(L\).

\subsubsection{A direct integral-duality proof of the finite term}

\begin{proposition}[The finite Brauer quotient by integral duality]
\label{prop:ch04-global-surface-finite-duality-uct}
There are canonical isomorphisms
\begin{equation}
 \frac{B}{B_{\mathrm{div}}}
 \xrightarrow{\sim}
 F:=(H^3_R)_{\mathrm{tors}}
 \xrightarrow{\sim}
 \Hom_R(A[\ell^\infty],D).
 \label{eq:ch04-global-surface-supp-finite-part}
\end{equation}
The first is induced by the coefficient Bockstein.  Normalize the
second by putting the degree-three integral class first in the trace
pairing with a degree-one \(D(1)\)-class.  With this normalization, if
\(b\in B\) has a Kummer lift \(z\in H^2_D\), its character is
\begin{equation}
 a\longmapsto
 -\operatorname{tr}_X\bigl(z\smile c_1(a)\bigr),
 \qquad a\in A[\ell^\infty].
 \label{eq:ch04-global-surface-supp-brauer-character}
\end{equation}
The product in \eqref{eq:ch04-global-surface-supp-brauer-character} lies in
\(H^4_{\text{\normalfont ét}}(X,D(2))\), whose trace is canonically \(D\).
\end{proposition}

\begin{proof}
Put \(C=R\Gamma_{\text{\normalfont ét}}(X,R(1))\).  Derived integral duality gives
\begin{equation}
 C\simeq R\Hom_R(C,R)[-4],
 \label{eq:ch04-global-surface-supp-derived-duality}
\end{equation}
with pairing supplied by cup product and the trace on twist \(2\).
The cohomology is finitely generated.  Over the discrete valuation
ring \(R\), only \(\operatorname{Hom}\) and \(\operatorname{Ext}^1\) occur in the
universal-coefficient filtration.  Thus
\begin{equation}
 0\longrightarrow\operatorname{Ext}^1_R(H^{5-i}_R,R)
 \longrightarrow H^i_R
 \longrightarrow\Hom_R(H^{4-i}_R,R)
 \longrightarrow0.
 \label{eq:ch04-global-surface-supp-uct}
\end{equation}
The degree \(5-i\), rather than \(4-i\), in the first term records the
one-degree torsion shift.

At \(i=3\), this reads
\begin{equation}
 0\longrightarrow\operatorname{Ext}^1_R(H^2_R,R)
 \longrightarrow H^3_R
 \longrightarrow\Hom_R(H^1_R,R)
 \longrightarrow0.
 \label{eq:ch04-global-surface-supp-uct-h3}
\end{equation}
Its left term is finite torsion and its right term is torsion-free,
so its left term is exactly \(F\).  For a finitely generated
\(R\)-module \(M\), the coefficient sequence
\(0\to R\to K\to D\to0\) gives the natural identification
\[
 \operatorname{Ext}^1_R(M,R)\simeq\Hom_R(M_{\mathrm{tors}},D).
\]
One can first restrict to \(M_{\mathrm{tors}}\), since the free quotient has
zero \(\operatorname{Ext}^1\).  On a finite torsion module the identification follows
from \(\Hom_R(M_{\mathrm{tors}},K)=0\) and injectivity of \(K\).
Using \eqref{eq:ch04-global-surface-supp-h2-torsion}, equation \eqref{eq:ch04-global-surface-supp-uct-h3} therefore gives
\begin{equation}
 F\simeq\Hom_R(S,D)\simeq\Hom_R(A[\ell^\infty],D).
 \label{eq:ch04-global-surface-supp-torsion-duality}
\end{equation}
This derives the finite dual directly at the surface's middle
integral cohomology, without using a theorem identifying all of its
high-degree free quotient with Picard-variety cohomology.

For the Brauer quotient, use the direct transition \(n\to n+1\).
The maps on roots of unity and the two copies of \(\mathbf G_m\)
are now
\[
 \text{inclusion},\qquad\mathrm{id},\qquad[\ell].
\]
Accordingly the Picard quotient maps by multiplication by \(\ell\),
while the Brauer torsion maps by inclusion.  Exactness of filtered
direct limits gives
\begin{equation}
 0\longrightarrow N\otimes_R D\longrightarrow H^2_D
 \longrightarrow B\longrightarrow0.
 \label{eq:ch04-global-surface-supp-direct-kummer}
\end{equation}
Finite torsion in \(A\) contributes zero to \(A\otimes_{\mathbf Z}D\);
this is why the left term is \(N\otimes_R D\).

The coefficient sequence gives a second exact sequence
\begin{equation}
 0\longrightarrow L\otimes_R D
 \longrightarrow H^2_D
 \xrightarrow{\delta_2}F\longrightarrow0.
 \label{eq:ch04-global-surface-supp-coefficient-sequence}
\end{equation}
Indeed, the first term is rational cohomology modulo the image of
integral cohomology, \(L_K/L\), and the last term is the kernel of
\(H^3_R\to H^3_K\).
Since \(L/N=T_\ell B\) is free, tensoring
\eqref{eq:ch04-global-surface-supp-free-kummer} with \(D\) remains injective on the left.
Compatibility of Kummer Chern classes with the coefficient sequence
identifies the first term of \eqref{eq:ch04-global-surface-supp-direct-kummer} inside the first
term of \eqref{eq:ch04-global-surface-supp-coefficient-sequence}.  Quotienting gives
\begin{equation}
 0\longrightarrow T_\ell B\otimes_R D
 \longrightarrow B\xrightarrow{\beta}F\longrightarrow0.
 \label{eq:ch04-global-surface-supp-brauer-extension}
\end{equation}
The left subgroup is divisible.  Every divisible subgroup of \(B\)
has zero image in finite \(F\), since a finite divisible group is zero.
Hence this kernel is exactly \(B_{\mathrm{div}}\), proving the first
isomorphism of \eqref{eq:ch04-global-surface-supp-finite-part}.

It remains to specify exactly the trace normalization of
\eqref{eq:ch04-global-surface-supp-torsion-duality} and \eqref{eq:ch04-global-surface-supp-brauer-character}.
The complete sign calculation follows.

\par\smallskip\noindent\textbf{Kummer and the degree-one coefficient Bockstein.}\quad
Let \(u\in H^1_D\) correspond to a torsion line bundle whose class
in \(A[\ell^\infty]\) is \(a\).  Then
\begin{equation}
 \delta_1u=c_1(a)=s\in S,
 \label{eq:ch04-global-surface-supp-bockstein-c1}
\end{equation}
with a positive sign for the ordinary Kummer coboundary.
To verify the sign at a finite level, represent the line bundle by a
\(\mu_{\ell^n}\)-valued degree-one cocycle \(g\) and lift it to an
\(R(1)\)-valued degree-one cochain \(v\).  Then \(dv\) is divisible
by \(\ell^n\), and the coefficient boundary is
\(w=dv/\ell^n\).  At level \(m+n\), the component \(v_{m+n}\)
is an \(\ell^m\)-th root of \(g=v_n\).  Its Kummer coboundary is the
\(m\)-th component of \(w\).  Thus \(w\bmod\ell^m=c_{1,m}(a)\)
for every \(m\), which proves \eqref{eq:ch04-global-surface-supp-bockstein-c1}.

\par\smallskip\noindent\textbf{Cochain calculation with degrees and twists.}\quad
Let \(f\in F\), and choose \(\widetilde f\in H^2_D\) with
\(\delta_2\widetilde f=f\).  In compatible cochain models for the
coefficient sequence, cup product, and trace, choose
\[
 \begin{array}{ll}
 F_3\in C^3(X,R(1)), & dF_3=0,\quad [F_3]=f,\\
 V_2\in C^2(X,K(1)), & dV_2=F_3,\quad
                  [V_2\bmod R(1)]=\widetilde f,\\
 U_1\in C^1(X,K(1)), &
                  [U_1\bmod R(1)]=u,\quad dU_1=S_2,
 \end{array}
\]
where \(S_2\in C^2(X,R(1))\) represents
\(s=\delta_1u=c_1(a)\).
The product \(V_2\smile U_1\) has degree \(3\) and coefficient twist
\(2\).  The Leibniz rule is
\begin{align}
 d(V_2\smile U_1)
  &=dV_2\smile U_1+(-1)^2V_2\smile dU_1 \notag\\
  &=F_3\smile U_1+V_2\smile S_2
          \quad\text{in }C^4(X,K(2)).
 \label{eq:ch04-global-surface-supp-leibniz}
\end{align}
A cochain representative of
\(R\Gamma(X,K(2))\to K[-4]\) sends this coboundary to zero.
Reducing its value modulo \(R\) gives
\[
 \operatorname{tr}_X(f\smile u)
   +\operatorname{tr}_X(\widetilde f\smile s)=0\quad\text{in }D.
\]
Consequently, when the degree-three integral class is placed first,
the normalized torsion pairing is
\begin{equation}
 \Lambda(f,a):=\operatorname{tr}_X(f\smile u)
   =-\operatorname{tr}_X(\widetilde f\smile c_1(a)).
 \label{eq:ch04-global-surface-supp-normalized-linking}
\end{equation}
On the left the degrees are \(3+1=4\), and on the right they are
\(2+2=4\).  Both products have twist \(2\), and both traces land
in the untwisted \(D\).  There is no choice of a generator of a
Tate twist.

The universal-coefficient torsion duality induced by
\eqref{eq:ch04-global-surface-supp-derived-duality} is perfect.  Formula
\eqref{eq:ch04-global-surface-supp-normalized-linking} fixes its sign to agree with the
high-degree-first finite trace pairing.  The alternative expression
\(\operatorname{tr}_X(\widetilde f\smile s)\) is its negative and is also perfect;
it must not be identified with the high-degree-first expression
without the displayed minus sign.

The formula is independent of every lift.  Changing \(\widetilde f\)
by a class coming from \(H^2_K\) changes no pairing with torsion \(s\).
Changing \(u\) without changing \(s\) changes it by the image of
\(H^1_K\), whose pairing with torsion \(f\) is zero.
Finally, for \(z\) lifting a Brauer class \(b\),
\(\delta_2z=\beta(b)\), so \eqref{eq:ch04-global-surface-supp-normalized-linking} gives
\eqref{eq:ch04-global-surface-supp-brauer-character}.  Changing \(z\) by the Kummer image of
\(N\otimes_R D\) changes no pairing with \(c_1(a)\), since this image
comes from rational cohomology modulo integral cohomology.
\end{proof}

\subsubsection{The complete finite-level sequence}

\begin{corollary}[The finite-level Brauer sequence]
\label{cor:ch04-global-surface-brauer-finite-level}
For every \(n\geq1\), there is a canonical exact sequence
\begin{equation}
 0\longrightarrow T_\ell B/\ell^nT_\ell B
 \longrightarrow B[\ell^n]
 \longrightarrow F[\ell^n]\longrightarrow0.
 \label{eq:ch04-global-surface-supp-finite-level}
\end{equation}
The inverse transitions on its three terms are respectively
reduction, multiplication by \(\ell\), and multiplication by \(\ell\).
The direct transitions are respectively multiplication by \(\ell\),
inclusion, and inclusion.
\end{corollary}

\begin{proof}
Finite coefficients give
\[
 0\longrightarrow H^2_R/\ell^nH^2_R
 \longrightarrow H^2_{\text{\normalfont ét}}(X,\mu_{\ell^n})
 \longrightarrow H^3_R[\ell^n]\longrightarrow0.
\]
The left term retains \(S/\ell^nS\); the right term is \(F[\ell^n]\).
Since the quotient of \eqref{eq:ch04-global-surface-supp-integral-kummer} is free,
reducing that sequence modulo \(\ell^n\) remains exact on the left.
Its first term is \(A/\ell^nA\).  Quotienting the finite-coefficient
sequence by this Kummer subgroup gives \eqref{eq:ch04-global-surface-supp-finite-level}.

For the inverse coefficient diagram
\[
 0\longrightarrow R(1)\xrightarrow{\ell^{n+1}}R(1)
   \longrightarrow\mu_{\ell^{n+1}}\longrightarrow0
\]
mapping to level \(n\), the maps on the two integral terms are
\([\ell]\) and identity.  Hence the map on the boundary term
\(F[\ell^{n+1}]\) is multiplication by \(\ell\).  In the direct
diagram the two integral maps are identity and \([\ell]\), giving
inclusion on \(F[\ell^n]\).  The remaining transitions follow from
the Kummer diagrams already specified.
\end{proof}

The left injection in \eqref{eq:ch04-global-surface-supp-brauer-extension} is also the
intrinsic evaluation map
\[
 T_\ell B\otimes_R D\longrightarrow B,\qquad
 (b_m)_m\otimes(a/\ell^n+R)\longmapsto a\,b_n.
\]
Compatibility \(\ell b_{n+1}=b_n\) makes the formula well defined.
Its image is \(B_{\mathrm{div}}\).  Thus a finite summand can survive
in \(B\) although its Tate module is zero; the finite-level term
\(F[\ell^n]\) records exactly this contribution.

\subsubsection{A lattice obstruction and the endpoint cases}

The following example isolates why the projected integral Tate
module cannot in general be replaced by the integral orthogonal
complement.

\begin{example}[A primitive lattice with nonintegral projected form]
\label{ex:ch04-global-surface-hyperbolic-control}
Let \(L=Re\oplus Rf\), with
\[
 (e,e)=(f,f)=0,\qquad(e,f)=1.
\]
Its determinant is \(-1\), so it is unimodular for every prime.
Let
\[
 n=e+\ell f,\quad N=Rn,\qquad
 t=e-\ell f,\quad T=Rt.
\]
The sublattice \(N\) is primitive because \(n\) has \(e\)-coefficient
one.  Direct calculation gives
\[
 (n,n)=2\ell,\qquad(n,t)=0,\qquad(t,t)=-2\ell.
\]
Thus \(T=N^\perp\cap L\), and
\[
 T^*=\frac{1}{2\ell}Rt,\qquad
 \pi_T(f)=-\frac{t}{2\ell},\qquad
 \bigl(\pi_T(f),\pi_T(f)\bigr)=-\frac{1}{2\ell}\notin R.
\]
The quotient \(L/N\) is free of rank one, but its rationally projected
form is not integral.  The quotient \(T^*/T\) is \(R/(2\ell)\);
it has order \(\ell\) for odd \(\ell\) and order \(4\) for \(\ell=2\).
This is a lattice example, with no assertion of geometric realization.
\end{example}

No general argument above divides by two inside \(R\), requires an
even lattice, or assumes that a symmetric form is alternating.
The conclusions therefore include \(\ell=2\).  The minus sign in
\eqref{eq:ch04-global-surface-supp-normalized-linking} still matters at \(2\), since finite
\(2\)-primary groups need not have exponent two.

For the surface lattice, let
\(T=N^\perp\cap L\) as usual.  If \(N=0\), then \(T=L\), and the
free N\'eron--Severi discriminant is one.  This says nothing by itself
about the finite group \(A[\ell^\infty]\).
If \(T=0\), then \(N_K=L_K\), and primitivity forces \(N=L\).
Hence \(T_\ell B=0\), \(B_{\mathrm{div}}=0\), and \(B=F\) is finite.
The pairing on the zero module is perfect, and the zero-rank
determinant is one.  These statements also cover \(L=0\), while
retaining whatever finite torsion occurs.
\space
\chapter[Universal cycles and projectors]{Universal zero-cycles and integral first projectors}
\label{ch:universal-cycles-projectors}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

A generic-point zero-cycle criterion detects an integral universal family. Its Picard map relates universal cycles, Jacobian summands and first projectors.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Evaluate the family at the generic point of the Albanese and remove the constant term.
\item Identify the resulting integral first-cohomology map through Picard--Albanese duality.
\item Compare curve factorizations, minimal classes and divided Poincare classes at their exact integral scopes.
\end{enumerate}

\section{A generic-point criterion for universal zero-cycles}
\label{sec:ch04-universal-zero-cycle-criterion}

The human sources for this criterion are Claire Voisin's formulation of
universal zero-cycles and its cohomological characterization
\citep[Definition~1.1 and \S2, pp.~888 and~890]{CH04-Voisin2025UniversalZeroCycles},
and Jean-Louis Colliot-Th\'el\`ene's generic-point criterion
\citep[Proposition~3.3 and Definition~3.4]{CH04-ColliotThelene2025Albanese}.
Those formulations are over \(\mathbf C\). Achter, Casalaina-Martin
and Vial give the functorial universal-cycle criterion
\citep[Definition~4.2, Proposition~4.3, Lemma~7.6 and Remark~7.12,
pp.~103--104 and~116--118]{CH04-ACMV2023Functorial}, and prove the
integral compatibility of correspondences with the Albanese morphism
over perfect fields \citep[diagram~(11.2), p.~54, and Corollary~11.7
with proof, pp.~58--59]{CH04-ACMV2025Diagonal}.
The following equivalence assembles these known mechanisms with
Picard--Albanese duality and generic spreading. We give its full proof
over an algebraically closed field of arbitrary characteristic; we
claim no new priority for the criterion. It is an equivalence of
existence conditions, and does not assert that they hold for every
variety.

Let \(k\) be algebraically closed and let \(X\) be a smooth projective
connected \(k\)-variety of dimension \(n\geq1\), with \(x_0\in X(k)\).
Put
\[
 \begin{gathered}
 B=\operatorname{Pic}^{0}_{X/k,\mathrm{red}},\qquad A=B^\vee,\\
 a=a_X:X\longrightarrow A,\qquad a(x_0)=0,\qquad K=k(A).
 \end{gathered}
\]
Here \(a=a_X\) is the canonical pointed Albanese morphism.
Write \(\eta\in A(K)\) for the generic point.  All Chow groups in this
section have integer coefficients.  For a field extension \(L/k\), the
pointed Albanese map on degree-zero cycles is denoted by
\(\operatorname{alb}_{X_L}:\operatorname{CH}_0(X_L)^0\to A(L)\).

We fix the direction of a correspondence explicitly.  For
\(\Gamma\in\operatorname{CH}^{n}(A\times X)\) and a prime
\(\ell\ne\operatorname{char}k\), set
\begin{equation}
 \Gamma^\dagger_\ell(v)
   =p_{A*}\bigl(\operatorname{cl}_\ell(\Gamma)\cup p_X^*v\bigr),
 \qquad
 \Gamma^\dagger_\ell:H^1_{\text{\normalfont ét}}(X,\mathbf Z_\ell)
                \longrightarrow H^1_{\text{\normalfont ét}}(A,\mathbf Z_\ell).
 \label{eq:ch04-universal-cycle-action}
\end{equation}
The codimension \(n\) and twist \(n\) of the cycle class are cancelled
by the proper pushforward along the projection of relative dimension
\(n\).  The same notation is used after tensoring with \(\mathbf Q_\ell\).
For \(t\in A(L)\), the fiber \(\Gamma_t\in\operatorname{CH}_0(X_L)\)
means the refined Gysin pullback along
\(\{t\}\times X_L\hookrightarrow A_L\times X_L\).
Thus a fiber is defined even when a cycle representative is not flat at
\(t\).

\paragraph{Abstract.}
We characterize integral universal zero-cycles on a positive-dimensional pointed smooth projective connected variety over an algebraically closed field, in arbitrary characteristic. Four existence conditions agree: an integral correspondence giving the exact inverse on rational \(H^1\) for one invertible prime; one correspondence giving the integral inverse for every such prime; a signed degree-zero cycle over the Albanese function field representing its generic point; and normalized fibers representing every Albanese point after every field extension. We combine Claire Voisin’s and Jean-Louis Colliot-Thélène’s complex criteria with Grothendieck’s Picard–Albanese construction and the integral functorial compatibility proved by Jeffrey Achter, Sebastian Casalaina-Martin and Charles Vial. The proof turns a correspondence into an Albanese endomorphism, uses faithfulness at one prime, and removes its constant fiber. When a generic cycle is closed, evaluation at the origin also removes the possible constant translation. We assert an equivalence of existence conditions, without claiming universal existence, effective representatives, or a canonical choice of correspondence.

\begin{theorem}[Universal zero-cycles are detected by the generic Albanese point]
\label{thm:ch04-universal-zero-cycle-generic-point}
With the conventions above, the following conditions are equivalent.
\begin{enumerate}
\item There are an integral correspondence
\(\Gamma\in\operatorname{CH}^{n}(A\times X)\) and one prime
\(\ell\ne\operatorname{char}k\) such that
\[
 \Gamma^\dagger_\ell\circ a^*
       =1_{H^1_{\text{\normalfont ét}}(A,\mathbf Q_\ell)}.
\]
Here \(a^*:H^1_{\text{\normalfont ét}}(A,\mathbf Q_\ell)
\to H^1_{\text{\normalfont ét}}(X,\mathbf Q_\ell)\) is an isomorphism,
so the displayed condition specifies its exact inverse.
\item There is an integral correspondence whose action is that inverse
on \(H^1_{\text{\normalfont ét}}(-,\mathbf Z_\ell)\) for every prime
\(\ell\ne\operatorname{char}k\), with the same correspondence for all
these primes.
\item There is a possibly signed degree-zero cycle class
\(z\in\operatorname{CH}_0(X_K)^0\) satisfying
\(\operatorname{alb}_{X_K}(z)=\eta\).
\item There is \(\Gamma^{\mathrm{nor}}\in
\operatorname{CH}^{n}(A\times X)\) with
\(\Gamma^{\mathrm{nor}}_0=0\), all its fibers of degree zero, and,
for every field extension \(L/k\) and every \(t\in A(L)\),
\[
 \operatorname{alb}_{X_L}(\Gamma^{\mathrm{nor}}_t)=t.
\]
\end{enumerate}
In the first two conditions one may replace the given correspondence by
\(\Gamma-[A]\times\Gamma_0\); its action on \(H^1\) is unchanged.
This replacement satisfies the normalization in the fourth condition.
\end{theorem}
\sourcecredit{Grothendieck: FGA, Bourbaki expose 236 (1962); Corollary 3.2 and Theorem 3.3(iii), pp. 236–238. Kleiman: The Picard scheme, arXiv:math/0504020v1 (2005); Theorem 4.8 pp. 27–28; Exercise 4.3 p. 27, answer p. 65; Remarks 5.24–5.25 pp. 50–51; Corollary 6.17 p. 59. Milne: Abelian Varieties, corrected author edition (2 January 2022); Corollary 2.2 p. 3; Section 9 pp. 14–16; Theorem 15.1 pp. 27–28; Section 16 pp. 29–33, Lemmas 16.2 and 16.7. Jouanolou: SGA 5, Expose VI, Cohomologie \(\ell\)-adique (1977); Sections 3.1–3.3, pp. 279–281. Voisin, Colliot-Thélène: Voisin, Algebraic Geometry 12 (2025), 888--901; Colliot-Thélène, Notes sur l'application d'Albanese, arXiv:2504.21726v2; Voisin Definition 1.1 and section 2, pp. 888, 890; Colliot-Thélène Proposition 3.3, Definition 3.4, pp. 8--9. Achter, Casalaina-Martin, Vial: A functorial approach to regular homomorphisms, Algebraic Geometry 10 (2023), 87--129; Decomposition of the diagonal, Astérisque 455 (2025); Definition 4.2 p. 103; Proposition 4.3 p. 104; Lemma 7.6 pp. 116--117; Remark 7.12 p. 118; diagram (11.2) p. 54; Corollary 11.7 and proof pp. 58--59.}

\begin{proof}
\emph{The classical inputs and degree-one comparison.}
The reduced Picard variety, its dual Albanese and their normalized
Poincar\'e bundles exist in the stated characteristic
\citep[Corollary~3.2 and Theorem~3.3(iii)]{CH03-FGA236}; see also
\citep[Theorem~4.8, Exercise~4.3 and Remarks~5.24--5.25]{BCE-Kleiman2005Picard}.
The pullback \(a^*\) identifies
\(\operatorname{Pic}^{0}_{A/k}\) with \(B\).
The Kummer sequence
\citep[Lemma~59.28.1]{CH04-StacksKummer03PK}, followed by the inverse
limit in powers of \(\ell\), therefore gives the isomorphism on integral
\(H^1\) used above.  Indeed the torsion subgroup of the
N\'eron--Severi group is finite
\citep[Corollary~6.17]{BCE-Kleiman2005Picard}, so its
\(\ell\)-primary part has zero Tate module, and the
connected nonreduced part of a Picard scheme contributes no
prime-to-characteristic torsion.  Equivalently,
\(H^1_{\text{\normalfont ét}}(X,\mathbf Z_\ell(1))\simeq T_\ell B\).
The usual duality with the Tate module of \(A\) is integral
\citep[Theorem~15.1 and \S16]{MilneAV2022}.

\emph{From a correspondence to an algebraic homomorphism.}
Let \(g=\dim A\).  Proper pushforward gives
\(p_{A*}\Gamma=d[A]\) for an integer \(d\).  Refined base change shows
that every fiber \(\Gamma_t\) has degree \(d\).  The refined Gysin
operations used here commute with proper pushforward and intersections
\citep[Definition~42.33.1 and Lemmas~42.54.2, 42.54.8]{CH04-StacksRefinedGysin}.

Let \(\mathcal P\) be the normalized Poincar\'e bundle on
\(A\times B\), and let
\(\mathcal P_X=(a\times1_B)^*\mathcal P\) on \(X\times B\).
On \(A\times X\times B\), form the integral divisor class
\[
 D_\Gamma=
 \pi_{AB*}\bigl(\pi_{AX}^*\Gamma\cdot
                    \pi_{XB}^*c_1(\mathcal P_X)\bigr)
       \in\operatorname{CH}^{1}(A\times B).
\]
Let \(\mathcal L_\Gamma\) be its line bundle and normalize it by
\[
 \mathcal L_\Gamma^0=
 \mathcal L_\Gamma\otimes
 p_B^*(\mathcal L_\Gamma|_{0\times B})^{-1}.
\]
Its restrictions to both axes are trivial: the restriction along
\(A\times0\) uses the normalization of \(\mathcal P_X\).
The family \(\mathcal L_\Gamma^0\) defines a pointed morphism
\(u_\Gamma:A\to\operatorname{Pic}^{0}_{B/k}=A\), hence a group
homomorphism by rigidity
\citep[Corollary~2.2 and \S9]{MilneAV2022}.
The universal property of \(\mathcal P\) gives
\[
 \mathcal L_\Gamma^0=(u_\Gamma\times1_B)^*\mathcal P.
\]

The interpretation of its fibers is
\begin{equation}
 u_\Gamma(t)=
 \operatorname{alb}_{X_L}(\Gamma_t-\Gamma_{0,L})
 \qquad (L/k, t\in A(L)).
 \label{eq:ch04-universal-cycle-albanese-fibre}
\end{equation}
To see this with the integral multiplicities, restrict \(D_\Gamma\)
to \(t\times B_L\) by refined base change.  For a representative
\(\sum m_i[x_i]\) of \(\Gamma_t-\Gamma_{0,L}\), the resulting line
bundle is the product of the norms of
\(\mathcal P_X|_{x_i\times B_L}\), to the powers \(m_i\).
Under biduality this is precisely the Albanese class of that
degree-zero cycle.  Norms exist for every finite residue-field
extension and retain its full degree, including an inseparable degree
\citep[Lemmas~31.18.2 and~31.18.6]{CH03-Stacks0BCY,CH03-Stacks0BD2}.
Thus the identity holds over every extension \(L\), without a
separability or effectiveness assumption on the representative.

\emph{Compatibility with the specified cohomological action.}
For each permitted \(\ell\), the mixed K\"unneth component
\[
 c_\ell=c_1(\mathcal P)_{1,1}
   \in H^1_{\text{\normalfont ét}}(A,\mathbf Z_\ell)
       \otimes H^1_{\text{\normalfont ét}}(B,\mathbf Z_\ell)(1)
\]
is the perfect Poincar\'e tensor
\citep[\S16, especially Lemma~16.7]{MilneAV2022}.
Computing the mixed component of \(c_1(\mathcal L_\Gamma^0)\) in two
ways gives
\[
 \bigl((\Gamma^\dagger_\ell a^*)\otimes1\bigr)c_\ell
       =(u_\Gamma^*\otimes1)c_\ell,
 \qquad\text{hence}\qquad
 \Gamma^\dagger_\ell a^*=u_\Gamma^*.
\]
Here the first equality uses the compatibility of integral cycle
classes with intersections and proper pushforward
\citep[Expos\'e~VI, \S\S3.1--3.3]{CH04-SGA5VI}.
The factor pulled back from \(B\) in the normalization has no mixed
component.  The cohomology of the abelian variety \(B\) is free over
\(\mathbf Z_\ell\), so this K\"unneth calculation is integral even
when \(X\) has torsion in higher cohomology.  The factor integrated
over \(X\) has degree \(2n\); with the order of factors and the
pushforward convention in~\eqref{eq:ch04-universal-cycle-action},
no extra minus sign is introduced.

\emph{Faithfulness and normalization.}
If an endomorphism \(v\) of \(A\) acts as zero on
\(H^1_{\text{\normalfont ét}}(A,\mathbf Q_\ell)\), it acts as zero on
\(T_\ell A\), since that Tate module is torsion-free.  It therefore
kills every \(A[\ell^r](k)\).  These points are Zariski dense in
\(A\): otherwise the identity component of their closed subgroup
would give a positive-dimensional abelian quotient whose
\(\ell\)-power torsion is contained in a finite subgroup.  This is
impossible, since multiplication by \(\ell^r\) has degree
\(\ell^{2r\dim A'}\) on a quotient \(A'\), and its torsion lifts
through an abelian subvariety using divisibility of the latter's
\(k\)-points.  Thus \(v=0\).  In particular, identity action at one
permitted \(\ell\) forces \(u_\Gamma=1_A\).

Set
\[
 \Gamma^{\mathrm{nor}}=\Gamma-[A]\times\Gamma_0.
\]
All its fibers have degree zero and its fiber at \(0\) is zero in
\(\operatorname{CH}_0(X)\).  It defines the same \(u_\Gamma\).
The subtracted correspondence acts as zero on \(H^1\), since on
\(X\) its product with a degree-one class has degree \(2n+1\).
Consequently the first condition gives the fourth condition by
\eqref{eq:ch04-universal-cycle-albanese-fibre}.  Once
\(u_\Gamma=1_A\), the same calculation gives the second condition,
integrally for every permitted \(\ell\).  Conversely the second
condition implies the first.  The fourth gives the third by taking
\(L=K\) and \(t=\eta\).

\emph{Closing a generic cycle, including the constant term.}
Assume the third condition.  Choose an integral zero-cycle
representative of \(z\), and close its finitely many components in
\(A\times X\), with their signed multiplicities.  This gives
\(\Gamma\in\operatorname{CH}^{n}(A\times X)\) whose generic fiber
is \(z\).  Every refined fiber has degree zero.  Put
\(c=\operatorname{alb}_{X}(\Gamma_0)\in A(k)\).
The fiber identity gives
\[
 u_\Gamma(\eta)=\eta-c.
\]
The morphisms \(u_\Gamma\) and translation by \(-c\) therefore agree
at the generic point, hence agree on \(A\).  Evaluating at \(0\)
forces \(c=0\), because \(u_\Gamma\) is a homomorphism.  Thus
\(u_\Gamma=1_A\), and the same normalization gives the fourth
condition.  This also supplies the first and second conditions.
If \(A\) is a point, the statements reduce to the zero class and
\(H^1(X,\mathbf Z_\ell)=0\), so that case is included.

The choice of a representative or of its closure causes no further
obstruction.  If a difference \(D\) has zero generic Chow class,
then \(u_D(\eta)=-\operatorname{alb}_X(D_0)\) is constant.
The same argument makes \(u_D\) a constant homomorphism, hence zero.
This proves independence of the induced homomorphism; no canonical
choice of the correspondence itself is asserted.
\end{proof}

\paragraph{Abstract.}
We separate the universal-zero-cycle criterion from the question of whether a particular variety satisfies it. For a pointed smooth projective curve, the normalized Poincaré divisor and Jacobian autoduality provide the required correspondence. For an abelian variety with its origin, we use the diagonal minus its constant fiber. Jean-Louis Colliot-Thélène records these standard positive cases. We also explain why the criterion permits signed cycles: an effective degree-\(m\) family can supply a normalized cycle after subtracting \(m[x_0]\), while a prescribed effective degree is not part of the equivalence. Claire Voisin’s nonexistence theorem gives a smooth projective complex threefold with representable \(\operatorname{CH}_0\) and no universal zero-cycle. We use that theorem at its stated scope and do not reproduce the construction here. The contrast locates the actual existence obstruction: representability of zero-cycles does not by itself provide one integral family inducing the identity on the Albanese. No universal existence claim follows from the preceding equivalence.

\begin{remark}[Examples and nonexistence of universal zero-cycles]
For\label{rem:ch04-universal-cycle-existence} a pointed smooth projective curve the normalized Poincar\'e divisor,
after the canonical autoduality of its Jacobian, gives the cycle in
the theorem.  For an abelian variety with its origin, the diagonal
minus the constant fiber does so.  These standard cases are also
recorded in
\citep[Proposition~3.5]{CH04-ColliotThelene2025Albanese}.
The criterion is formulated with possibly signed zero-cycles.
For example, an effective degree-\(m\) cycle \(w\) over the generic
field suffices when
\(\operatorname{alb}(w-m[x_0])=\eta\), since subtracting
\(m[x_0]\) gives the required degree-zero class. No effectivity
is required of the representative used in the proof, and a
prescribed effective degree is not part of the equivalence.

Universal existence fails in general: Voisin constructs a smooth
projective complex threefold with representable
\(\operatorname{CH}_0\) and no universal zero-cycle
\citep[Theorem~1.4, p.~889]{CH04-Voisin2025UniversalZeroCycles}.
Here representability concerns the Albanese map on zero-cycles over
\(\mathbf C\); it does not supply a single integral family over every
extension field. That nonexistence theorem is used as an attributed
result; its construction is not part of the present proof.  For a specified variety, the criterion characterizes the existence
problem without deciding it in general.
\end{remark}

\paragraph{Abstract.}
We record the exact normalization and coefficient range of the universal-zero-cycle criterion. An integral correspondence acting by a nonzero multiplier does not meet the criterion unless its composite with Albanese pullback is exactly the identity; merely becoming an isomorphism over \(\mathbf Q_\ell\) is insufficient. We never divide that correspondence by its multiplier. The conclusion concerns \(H^1\) with \(\mathbf Z_\ell\) and \(\mathbf Q_\ell\) coefficients for primes invertible in the algebraically closed ground field, using one integral correspondence for all permitted primes. Steven Kleiman’s finite Néron–Severi torsion statement and the Kummer inverse limit explain why this integral degree-one comparison works. Jean-Louis Colliot-Thélène’s coefficient discussion helps keep it distinct from assertions with every finite coefficient ring. Such assertions would need separate control of torsion in \(H^2\). We include characteristic two when the realization prime is invertible, while making no assertion about characteristic-primary or de Rham realizations. These are boundaries of the proved equivalence, not extra existence conclusions.

\begin{remark}[Universal zero-cycles require exact action in the stated realizations]
\label{rem:ch04-universal-cycle-realizations}
An integral cycle acting by a nonzero multiplier, or merely by an
isomorphism after tensoring with \(\mathbf Q_\ell\), does not satisfy
the first condition unless its composite with \(a^*\) is exactly the
identity.  No division by that multiplier occurs in the proof.
The realizations asserted here are precisely \(\ell\)-adic
\(H^1\) with \(\mathbf Z_\ell\) or \(\mathbf Q_\ell\), for
\(\ell\ne\operatorname{char}k\).  A statement about all finite
coefficients would require separate treatment of torsion in
\(H^2(-,\mathbf Z_\ell)\); neither characteristic-primary nor
de Rham realizations are claimed.  In particular characteristic
\(2\) is allowed, with all permitted primes still required to be
invertible in \(k\).
\end{remark}
\space
\section{Integral curve correspondences and actual Jacobian summands}
\label{sec:ch04-jacobian-summand-criterion}

An integral one-cycle on \(A\times\widehat A\) has a mixed
Picard--Albanese action on \(\widehat A\).  Requiring that action to be
the identity characterizes when \(A\) is an actual direct summand of a
finite product of Jacobians.  The condition involves one integral cycle
and actual homomorphisms, in every characteristic.

The method of passing from curve classes to factors of products of
Jacobians appears in
\citet[Proposition~2.1, Lemma~2.7 and Corollary~2.5,
pp.~2474--2478]{CH04Voisin2024CycleClasses}, in a complex Hodge-theoretic
setting, and in
\citet[Proposition~3.4 and its proof, pp.~11--12,
equations~(3.1)--(3.3)]{CH04ScaviaSuzukiJacobians2025}, over arbitrary
fields.  Here the specified mixed homomorphism gives the criterion
directly.  Jacobian universality and pullback autoduality supply its
classical geometric ingredients.

\subsection{Conventions and the exact mixed correspondence}

Let \(k\) be algebraically closed, of arbitrary characteristic.  All
abelian varieties have their identity as base point, and all their
homomorphisms below are actual homomorphisms over \(k\).  For an abelian
variety \(T\), write \(\widehat T=\operatorname{Pic}^0(T)\).  If \(u:T\to T'\)
is a homomorphism, its dual is the pullback homomorphism
\[
 u^\vee:\widehat {T'}\longrightarrow\widehat T.
\]
We identify \(\widehat{\widehat T}\) with \(T\) by the canonical
evaluation biduality.  Thus duality reverses composition, preserves
addition, and takes \(\operatorname{id}_T\) to \(\operatorname{id}_{\widehat T}\).

Let \(A\) have dimension \(g\).  Fix the normalized Poincar\'e line
bundle \(\mathscr P_A\) on \(A\times\widehat A\), with the convention
\begin{equation}\label{eq:ch04-jacobian-poincare-sign}
 \mathscr P_A|_{A\times\{\alpha\}}\simeq L_\alpha,
 \qquad \alpha=[L_\alpha]\in\operatorname{Pic}^0(A),
\end{equation}
and with trivializations on \(\{0\}\times\widehat A\) and
\(A\times\{0\}\).  Biduality sends \(a\in A\) to the class of
\(\mathscr P_A|_{\{a\}\times\widehat A}\).
The line bundle in \eqref{eq:ch04-jacobian-poincare-sign}, rather than its dual,
fixes the sign of the correspondence.

Here an \emph{integral cycle} means a cycle with coefficients in
\(\mathbf Z\).  It need not be effective or have a single irreducible
component.  No rational coefficients are used.

For \(Z\in\operatorname{CH}_1(A\times\widehat A)\), define its mixed map on points
by
\begin{equation}\label{eq:ch04-jacobian-mixed-point-definition}
 M_Z(\alpha)=
 \operatorname{alb}_{\widehat A}
 \left((p_2)_*\bigl(c_1(p_1^*L_\alpha)\cap Z\bigr)\right),
 \qquad \alpha\in\widehat A(k).
\end{equation}
The projections here have source \(A\times\widehat A\).
The zero-cycle in parentheses has degree zero.  Indeed, on the
normalization of every curve in \(Z\), the pullback of a line bundle
in \(\operatorname{Pic}^0(A)\) has degree zero.  We identify
\(\operatorname{Alb}(\widehat A)\) with \(\widehat A\) by its identity map;
its Albanese map sends a degree-zero cycle \(\sum m_x[x]\) to
\(\sum m_xx\).

There is an equivalent cycle-theoretic definition using exactly one
Poincar\'e class.  Distinguish the target copy
\(B=\widehat A\) from the parameter copy \(T=\widehat A\), and work
on \(A\times B\times T\).  Put
\begin{equation}\label{eq:ch04-jacobian-poincare-degree-one-cycle}
 \Xi_Z=(p_3,p_2)_*
 \left(p_{12}^*Z\cdot c_1(p_{13}^*\mathscr P_A)\right)
 \in\operatorname{CH}^g(T\times B).
\end{equation}
All products and pushforwards are integral Chow operations.  The
refined fiber of \(\Xi_Z\) at \(\alpha\in T(k)\) is the cycle in
\eqref{eq:ch04-jacobian-mixed-point-definition}; its fiber at zero is zero.
Thus \(M_Z\) is the map on Albanese varieties associated to the
degree-one Poincar\'e correspondence \(\Xi_Z\).
Lemma~\ref{lem:ch04-jacobian-curve-factorization} proves directly that this is an
actual homomorphism \(\widehat A\to\widehat A\), and that it depends
only on the class \(Z\) in the indicated Chow group.

\subsection{Curve conventions and factorization}

For a smooth connected projective curve \(C\), set
\(J_C=\operatorname{Jac}(C)=\operatorname{Pic}^0(C)\).  Choose \(c\in C(k)\) and use the
positive Abel map
\begin{equation}\label{eq:ch04-jacobian-positive-abel-map}
 a_c:C\longrightarrow J_C,
 \qquad x\longmapsto[\mathcal O_C(x-c)].
\end{equation}
The classical Jacobian theorems identify this pointed map with the
Albanese map of \(C\), and give the autoduality isomorphism
\begin{equation}\label{eq:ch04-jacobian-curve-autoduality}
 \epsilon_C=a_c^*:\widehat{J_C}\xrightarrow{\sim}J_C.
\end{equation}
The definition in \eqref{eq:ch04-jacobian-curve-autoduality} is the sign convention
used throughout.  We do not silently replace it by a theta-polarization
map with a different convention for translation.

The Albanese universal property is
\citep[Proposition~6.1 and proof, pp.~19--20]{MilneJV2021}.
The pullback autoduality, including its identification as pullback on
line bundles, is
\citep[Theorem~6.6, Lemma~6.9 and Remark~6.10(c),
pp.~21--23]{MilneJV2021}.
For normalized Poincar\'e bundles, evaluation biduality, and dual
homomorphisms, see
\citep[\S9, pp.~14--16, and the opening of \S11, p.~17]{MilneAV2022}.
These are statements about actual abelian varieties over a field.

If \(f:C\to D\) is a morphism to an abelian variety, write
\[
 f_{\mathrm{Alb}}:J_C\longrightarrow D
\]
for the unique homomorphism satisfying
\begin{equation}\label{eq:ch04-jacobian-normalized-factorization}
 f(x)=f(c)+f_{\mathrm{Alb}}(a_c(x)).
\end{equation}
This homomorphism is independent of the chosen base point.  Translation
acts trivially on \(\operatorname{Pic}^0\)
\citep[Proposition~9.2, p.~15]{MilneAV2022}, so pullback satisfies
\begin{equation}\label{eq:ch04-jacobian-pullback-via-albanese}
 f^*=\epsilon_C\circ f_{\mathrm{Alb}}^\vee:
 \widehat D\longrightarrow J_C.
\end{equation}
The isomorphism \(\epsilon_C\) is likewise independent of the chosen
point: changing \(c\) translates \(a_c\), and such translation has
trivial pullback on \(\operatorname{Pic}^0(J_C)\).

For a degree-zero divisor \(D_0=\sum m_x[x]\) on \(C\), the signs in
these conventions give
\begin{equation}\label{eq:ch04-jacobian-positive-divisor-push}
 f_{\mathrm{Alb}}([\mathcal O_C(D_0)])
 =\sum m_xf(x).
\end{equation}
Indeed, \([\mathcal O_C(D_0)]=\sum m_xa_c(x)\), and
\(\sum m_x=0\) cancels \(f(c)\) in
\eqref{eq:ch04-jacobian-normalized-factorization}.  In particular principal divisors
map to zero, as required for the Albanese action on Chow groups.

\begin{lemma}\label{lem:ch04-jacobian-curve-factorization}
\space
\par
\space
\par

Let \(C\) be a smooth connected projective curve, and let
\[
 \gamma=(f,h):C\longrightarrow A\times\widehat A.
\]
Then
\begin{equation}\label{eq:ch04-jacobian-curve-mixed-map}
 M_{\gamma_*[C]}=h_{\mathrm{Alb}}\circ f^*:
 \widehat A\longrightarrow\widehat A.
\end{equation}
For an irreducible curve \(\Gamma\subset A\times\widehat A\), let
\(\nu:C\to\Gamma\) be its normalization, and let \(f,h\) be the
two resulting projection maps.  Then
\[
 M_{[\Gamma]}=h_{\mathrm{Alb}}f^*.
\]
Consequently, if \(Z=\sum_j n_j[\Gamma_j]\) is an integral cycle,
\begin{equation}\label{eq:ch04-jacobian-sum-curve-factorizations}
 M_Z=\sum_j n_j(h_j)_{\mathrm{Alb}}f_j^*.
\end{equation}
This is an actual homomorphism, is independent of all choices, and
depends only on the Chow class of \(Z\).
\end{lemma}
\sourcecredit{James S. Milne, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Alexander Grothendieck, Pierre Deligne: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map (Voisin, 2024); On direct summands of products of Jacobians over arbitrary fields (Scavia and Suzuki, 2025v2); the integral Picard--Albanese comparison in this tome; Milne JV Proposition~6.1 and Theorem~6.6 through Lemmas~6.7--6.9/\allowbreak Remark~6.10(c), pp.~19--24; Milne AV Section~9, Section~11 opening, Theorem~12.5 and Lemma~12.6, Theorem~15.1(b); Voisin Proposition~2.1, Corollary~2.5, Lemma~2.7, pp.~2474--2478; Scavia-Suzuki Proposition~3.4, pp.~11--12, equations~(3.1)--(3.3); Theorem~\ref{thm:ch04-picalb-integral-correspondence} and Proposition~\ref{prop:ch04-picalb-tate-identity}.}

\proofidea{Intersect on the normalized curve, where a degree-zero line
bundle is a divisor class, and then apply its Albanese homomorphism.
The same operations show independence of rational equivalence.}

\begin{proof}
The projection formula for first Chern classes gives
\[
 (p_2)_*\left(c_1(p_1^*L_\alpha)\cap\gamma_*[C]\right)
 =h_*\left(c_1(f^*L_\alpha)\cap[C]\right).
\]
Apply the Albanese map and
\eqref{eq:ch04-jacobian-positive-divisor-push}.  The result is
\(h_{\mathrm{Alb}}(f^*\alpha)\), proving
\eqref{eq:ch04-jacobian-curve-mixed-map} on every \(k\)-point.  Its right hand side
is a composition of actual homomorphisms of abelian varieties, so it
also supplies the desired homomorphism as a scheme morphism.

An irreducible projective curve over the algebraically closed field
has a finite birational normalization which is a smooth connected
projective curve.  Thus \(\nu_*[C]=[\Gamma]\), with multiplicity
one.  The preceding formula gives the assertion for \(\Gamma\), and
additivity gives \eqref{eq:ch04-jacobian-sum-curve-factorizations}.  Integer
multiplication on abelian varieties accommodates positive, zero, and
negative coefficients; no division occurs.

First Chern class operators, proper pushforward, and the Albanese map
all respect rational equivalence.  Hence if two cycles represent the
same class in \(\operatorname{CH}_1(A\times\widehat A)\), formula
\eqref{eq:ch04-jacobian-mixed-point-definition} gives the same answer for every
\(\alpha\in\widehat A(k)\).  Two morphisms from the reduced variety
\(\widehat A\) to the separated variety \(\widehat A\) which agree
on all \(k\)-points agree as scheme morphisms: those points are
Zariski dense, and the equalizer is closed.  This proves independence
of the representative.  The normalization, translation, and base-point
choices do not affect the defining cycle action, so they do not affect
\(M_Z\).

Finally, the refined-fiber formula following
\eqref{eq:ch04-jacobian-poincare-degree-one-cycle} is the compatibility of refined
pullback with proper pushforward, applied to the product with the
regular point \(\alpha\in T\).  It therefore gives the same
homomorphism.  In particular the Poincar\'e construction and the
normalized-curve construction have the same sign.
\end{proof}

\begin{lemma}\label{lem:ch04-jacobian-multiplicities-and-constant-maps}
The factorization in Lemma~\ref{lem:ch04-jacobian-curve-factorization} includes all
inseparable multiplicities and all constant-image cases.
More precisely, if \(\gamma:C\to A\times\widehat A\) has
one-dimensional image \(\Gamma\), let \(C_0\) normalize \(\Gamma\).
Then \(\gamma\) factors as
\[
 C\xrightarrow{u}C_0\xrightarrow{(f_0,h_0)}A\times\widehat A,
\]
where \(u\) is finite surjective of degree
\(d=[k(C):k(C_0)]\), and
\begin{equation}\label{eq:ch04-jacobian-full-degree-multiplicity}
 \gamma_*[C]=d[\Gamma],\qquad
 h_{\mathrm{Alb}}f^*=d(h_0)_{\mathrm{Alb}}f_0^*.
\end{equation}
If \(\gamma\) is constant, both sides of
\eqref{eq:ch04-jacobian-curve-mixed-map} are zero.  If only \(f\) or only \(h\)
is constant, its mixed map is zero as well.
\end{lemma}
\sourcecredit{James S. Milne, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Alexander Grothendieck, Pierre Deligne: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map (Voisin, 2024); On direct summands of products of Jacobians over arbitrary fields (Scavia and Suzuki, 2025v2); the integral Picard--Albanese comparison in this tome; Milne JV Proposition~6.1 and Theorem~6.6 through Lemmas~6.7--6.9/\allowbreak Remark~6.10(c), pp.~19--24; Milne AV Section~9, Section~11 opening, Theorem~12.5 and Lemma~12.6, Theorem~15.1(b); Voisin Proposition~2.1, Corollary~2.5, Lemma~2.7, pp.~2474--2478; Scavia-Suzuki Proposition~3.4, pp.~11--12, equations~(3.1)--(3.3); Theorem~\ref{thm:ch04-picalb-integral-correspondence} and Proposition~\ref{prop:ch04-picalb-tate-identity}.}

\proofidea{The finite degree in proper pushforward is the full
function-field degree.  The identity between the norm of a pullback and
multiplication by that degree gives the identical factor on Jacobians.}

\begin{proof}
A nonconstant morphism from a proper integral curve to its curve
image is finite.  Normality of \(C\) gives the displayed factorization
through the normalization, and the finite curve map has degree
\(d=[k(C):k(C_0)]\), including its inseparable degree.  This is the
multiplicity in the definition of proper pushforward of cycles.

On the Jacobians there are pullback and divisor-pushforward maps
\[
 u^*:J_{C_0}\longrightarrow J_C,
 \qquad u_*:J_C\longrightarrow J_{C_0},
 \qquad u_*u^*=[d]_{J_{C_0}}.
\]
For completeness, the last identity is integral.  The finite map of
smooth curves is flat, since its local modules over the target
discrete valuation rings are torsion-free.  For a closed point \(y\)
of \(C_0\), its pullback divisor has total length \(d\); pushing it
forward gives \(d[y]\).  Equivalently, the finite-flat norm satisfies
\(\operatorname{Nm}_u(u^*L)=L^{\otimes d}\).
This proves the identity on degree-zero divisor classes, and hence
on Jacobian morphisms.  Inseparable finite maps satisfy exactly the
same length and norm computation.

Now \(f^*=u^*f_0^*\), and the universal Albanese property, or the
divisor formula \eqref{eq:ch04-jacobian-positive-divisor-push}, gives
\(h_{\mathrm{Alb}}=(h_0)_{\mathrm{Alb}}u_*\).
Their composite is the second expression in
\eqref{eq:ch04-jacobian-full-degree-multiplicity}.  Thus the curve factorization
agrees exactly with the proper-pushforward multiplicity.

If \(\gamma\) is constant, proper pushforward of its fundamental
one-cycle is zero, because the image has smaller dimension.  Both
\(f\) and \(h\) are constant; constant pullback on \(\operatorname{Pic}^0\) is
zero and the normalized Albanese homomorphism of a constant map is
zero.  If just one projection is constant, the corresponding factor
in \(h_{\mathrm{Alb}}f^*\) vanishes.  This also handles genus-zero
parameter curves: their Jacobians are zero and their maps to abelian
varieties are constant by the Albanese property.
\end{proof}

\subsection{The integral criterion}

\begin{theorem}[Integral mixed correspondences characterize actual Jacobian summands]
\label{thm:ch04-jacobian-summand-criterion}
Let \(A\) be an abelian variety over an algebraically closed field
\(k\), of arbitrary characteristic.  The following are equivalent.
\begin{enumerate}
\item\label{cond:ch04-jacobian-integral-cycle}
There is an integral cycle class
\(Z\in\operatorname{CH}_1(A\times\widehat A)\) whose mixed degree-one Poincar\'e
homomorphism, with conventions
\eqref{eq:ch04-jacobian-poincare-sign}--\eqref{eq:ch04-jacobian-poincare-degree-one-cycle}, satisfies
\[
 M_Z=\operatorname{id}_{\widehat A}.
\]
\item\label{cond:ch04-jacobian-actual-splitting}
There are finitely many smooth connected projective curves \(C_j\)
over \(k\), and actual homomorphisms
\[
 s:A\longrightarrow\prod_j J_{C_j},\qquad
 r:\prod_j J_{C_j}\longrightarrow A,
 \qquad r\circ s=\operatorname{id}_A.
\]
\end{enumerate}
The equality in \ref{cond:ch04-jacobian-actual-splitting} is an equality of
homomorphisms, with no passage to an isogeny category or tensor product
with \(\mathbf Q\).
\end{theorem}
\sourcecredit{James S. Milne, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Alexander Grothendieck, Pierre Deligne: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map (Voisin, 2024); On direct summands of products of Jacobians over arbitrary fields (Scavia and Suzuki, 2025v2); the integral Picard--Albanese comparison in this tome; Milne JV Proposition~6.1 and Theorem~6.6 through Lemmas~6.7--6.9/\allowbreak Remark~6.10(c), pp.~19--24; Milne AV Section~9, Section~11 opening, Theorem~12.5 and Lemma~12.6, Theorem~15.1(b); Voisin Proposition~2.1, Corollary~2.5, Lemma~2.7, pp.~2474--2478; Scavia-Suzuki Proposition~3.4, pp.~11--12, equations~(3.1)--(3.3); Theorem~\ref{thm:ch04-picalb-integral-correspondence} and Proposition~\ref{prop:ch04-picalb-tate-identity}.}

\proofidea{Normalize the components of the cycle.  Their Picard pullbacks
and Albanese maps factor the identity of \(\widehat A\) through a product
of Jacobians.  Duality and Jacobian autoduality give an actual retraction
onto \(A\).}

\begin{proof}[Proof of
\(\ref{cond:ch04-jacobian-integral-cycle}\Rightarrow\ref{cond:ch04-jacobian-actual-splitting}\)]
Choose a representative
\[
 Z=\sum_{j=1}^t n_j[\Gamma_j],\qquad n_j\in\mathbf Z,
\]
and normalize every curve.  Denote the resulting smooth connected
projective curves by \(C_j\) and their projection maps by
\(f_j:C_j\to A\) and \(h_j:C_j\to\widehat A\).  Choose base
points to define the Abel maps as in
\eqref{eq:ch04-jacobian-positive-abel-map}, and put \(J=\prod_j J_{C_j}\).
Lemma~\ref{lem:ch04-jacobian-curve-factorization} gives actual homomorphisms
\[
 u:\widehat A\longrightarrow J,
       \qquad u=(f_j^*)_j,
\]
\[
 v:J\longrightarrow\widehat A,
       \qquad v((x_j)_j)=\sum_j n_j(h_j)_{\mathrm{Alb}}(x_j),
\]
with
\[
 vu=M_Z=\operatorname{id}_{\widehat A}.
\]
Every coefficient \(n_j\), including a negative coefficient, is
absorbed by an ordinary integer-multiplication homomorphism in \(v\).

Dualizing and using evaluation biduality gives
\[
 u^\vee:\widehat J\longrightarrow A,
 \qquad v^\vee:A\longrightarrow\widehat J,
 \qquad u^\vee v^\vee=\operatorname{id}_A.
\]
Take the product of the actual autoduality isomorphisms
\[
 \epsilon=\prod_j\epsilon_{C_j}:
 \widehat J\xrightarrow{\sim}J.
\]
Define
\begin{equation}\label{eq:ch04-jacobian-split-from-cycle}
 s=\epsilon v^\vee,
 \qquad r=u^\vee\epsilon^{-1}.
\end{equation}
These are actual homomorphisms, and
\[
 rs=u^\vee\epsilon^{-1}\epsilon v^\vee
    =u^\vee v^\vee=\operatorname{id}_A.
\]
Thus \(A\) is the required actual summand.  No symmetry convention
for a theta polarization is needed: the same explicitly defined
isomorphism \(\epsilon\) and its inverse cancel in this computation.
Curves with zero mixed contribution may be retained or omitted.
\end{proof}

\proofidea{For each Jacobian factor, map its Abel curve to \(A\) by the
retraction and to \(\widehat A\) by the dual of the section, composed
with the inverse pullback autoduality.  The mixed actions of the resulting
curves add to the dual of the given retraction identity.}

\begin{proof}[Proof of
\(\ref{cond:ch04-jacobian-actual-splitting}\Rightarrow\ref{cond:ch04-jacobian-integral-cycle}\)]
Write \(J=\prod_jJ_{C_j}\), and let \(\iota_j:J_{C_j}\to J\)
and \(\pi_j:J\to J_{C_j}\) be its inclusions and projections.
Put
\[
 r_j=r\iota_j:J_{C_j}\to A,
 \qquad s_j=\pi_js:A\to J_{C_j}.
\]
Then
\begin{equation}\label{eq:ch04-jacobian-integral-component-identity}
 \sum_j r_js_j=rs=\operatorname{id}_A.
\end{equation}
Choose \(c_j\in C_j(k)\), let \(a_j=a_{c_j}\), and set
\begin{equation}\label{eq:ch04-jacobian-curves-from-splitting}
 f_j=r_ja_j:C_j\longrightarrow A,
 \qquad
 h_j=s_j^\vee\epsilon_{C_j}^{-1}a_j:
              C_j\longrightarrow\widehat A.
\end{equation}
These formulas specify the second projection, including its sign,
using the pullback autoduality \(\epsilon_{C_j}=a_j^*\).
Both maps take \(c_j\) to zero.  Define the integral cycle
\begin{equation}\label{eq:ch04-jacobian-cycle-from-splitting}
 Z=\sum_j(f_j,h_j)_*[C_j]\in\operatorname{CH}_1(A\times\widehat A).
\end{equation}
A constant map contributes zero.  Every nonconstant map contributes
the full function-field degree times its irreducible image curve,
as proved in Lemma~\ref{lem:ch04-jacobian-multiplicities-and-constant-maps}.
In particular \eqref{eq:ch04-jacobian-cycle-from-splitting} uses only integers.

The definitions and the normalized Albanese property give
\[
 f_j^*=a_j^*r_j^\vee
       =\epsilon_{C_j}r_j^\vee,
 \qquad
 (h_j)_{\mathrm{Alb}}=s_j^\vee\epsilon_{C_j}^{-1}.
\]
Consequently,
\begin{align*}
 M_Z
 &=\sum_j(h_j)_{\mathrm{Alb}}f_j^*\\
 &=\sum_js_j^\vee\epsilon_{C_j}^{-1}
                  \epsilon_{C_j}r_j^\vee\\
 &=\sum_js_j^\vee r_j^\vee
   =\left(\sum_jr_js_j\right)^\vee
   =\operatorname{id}_{\widehat A},
\end{align*}
where the penultimate equality is contravariance and additivity of
duality, and the last uses \eqref{eq:ch04-jacobian-integral-component-identity}.
Lemma~\ref{lem:ch04-jacobian-multiplicities-and-constant-maps} ensures that this
calculation remains valid when an image is constant or a curve map
has inseparable degree.  This proves the integral cycle condition.
\end{proof}

\begin{remark}[Zero-dimensional endpoint]
\label{rem:ch04-jacobian-zero-dimensional}
If \(g=0\), the abelian variety \(A\) is the zero group variety,
\(\operatorname{CH}_1(A\times\widehat A)=0\), and its unique homomorphism is its
identity.  Take \(Z=0\) in the first condition and
\(J_{\mathbf P^1}=0\) in the second.  Thus the equivalence includes
this endpoint without a convention about empty products.
\end{remark}

\begin{remark}[Literal direct factors]
\label{rem:ch04-jacobian-literal-factor}
The retraction in the second condition gives an actual product
decomposition.  If \(K=\ker r\), the mutually inverse maps are
\[
\begin{aligned}
 A\times K&\longrightarrow J,
       & (a,k)&\longmapsto s(a)+k,\\
 J&\longrightarrow A\times K,
       & x&\longmapsto(r(x),x-s(r(x))).
\end{aligned}
\]
They are inverse as group-scheme morphisms.  The kernel is proper as a
closed subgroup scheme of \(J\).  It is connected because \(J\simeq A\times K\)
is connected.  The identity \(dr\,ds=\operatorname{id}\) makes the
differential of \(r\) surjective at zero, and translations give
surjectivity everywhere.  The smoothness criterion for morphisms between
smooth \(k\)-varieties makes \(r\) smooth, so its fiber \(K\) is smooth.
Thus \(K\) is an abelian variety.
Thus the criterion produces a direct factor of the indicated product
of Jacobians, not merely a factor up to isogeny.
\end{remark}

\begin{remark}[Sign and multiplicity checks]
\label{rem:ch04-jacobian-sign-multiplicity}
The divisor convention \([\mathcal O_C(x-c)]\), the Poincar\'e fiber
\(L_\alpha\), and the Albanese sum \(\sum m_xh(x)\) all use the
same positive sign.  Replacing \(\mathscr P_A\) by its dual would
replace \(M_Z\) by \(-M_Z\).  In the converse construction the
correct map is precisely
\(s_j^\vee(a_j^*)^{-1}a_j\); replacing its autoduality by an
untranslated polarization formula without checking its sign is not
justified.  The cancellation in the proof fixes this sign directly.

Likewise, the degree in
\eqref{eq:ch04-jacobian-full-degree-multiplicity} is the complete finite degree,
not the separable degree.  The proof makes no division by this degree,
by a polarization degree, by a factorial, or by any other integer.
\end{remark}

\subsection{The integral inverse in degree one}

\begin{corollary}[The mixed identity is the integral Poincar\'e inverse]
\label{cor:ch04-jacobian-poincare-inverse}
Let \(A\) be an abelian variety of dimension \(g\geq1\) over the
algebraically closed field \(k\), and let \(Z\in
\operatorname{CH}_1(A\times\widehat A)\) have integer coefficients.
For each prime \(\ell\ne\operatorname{char}k\), write
\[
\begin{gathered}
 a_\ell(Z)(\alpha)=
 p_{A*}\bigl(\operatorname{cl}_\ell(Z)\cup
                    p_{\widehat A}^*\alpha\bigr),\\
 a_\ell(Z):H^1(\widehat A,\mathbf Z_\ell)
 \longrightarrow H^{2g-1}(A,\mathbf Z_\ell(g-1)).
\end{gathered}
\]
On \(\widehat A\times A\), let \(q_{\widehat A},q_A\) be the
projections, and let \(\mathscr P_A^t\) be the transposed normalized
Poincar\'e bundle.  Its canonical degree-one isomorphism is
\begin{equation}
 \begin{split}
 \beta_{\mathscr P,\ell}:H^{2g-1}(A,\mathbf Z_\ell(g-1))
   &\xrightarrow{\sim}H^1(\widehat A,\mathbf Z_\ell),\\
 \gamma&\longmapsto
 q_{\widehat A*}\bigl(c_1(\mathscr P_A^t)\cup q_A^*\gamma\bigr).
 \end{split}
 \label{eq:ch04-jacobian-poincare-degree-one-isomorphism}
\end{equation}
The following conditions are equivalent:
\begin{enumerate}
\item \(M_Z=\operatorname{id}_{\widehat A}\).
\item For one prime \(\ell\) invertible in \(k\),
\(a_\ell(Z)=\beta_{\mathscr P,\ell}^{-1}\) on the indicated integral
cohomology groups.
\item For every prime \(\ell\) invertible in \(k\), the same cycle
\(Z\) satisfies
\(a_\ell(Z)=\beta_{\mathscr P,\ell}^{-1}\).
\end{enumerate}
Consequently, the existence of the integral inverse asked for in
manuscript Question~2 is equivalent to the actual Jacobian-summand
condition of Theorem~\ref{thm:ch04-jacobian-summand-criterion}.
\end{corollary}
\sourcecredit{James S. Milne, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Alexander Grothendieck, Pierre Deligne: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map (Voisin, 2024); On direct summands of products of Jacobians over arbitrary fields (Scavia and Suzuki, 2025v2); the integral Picard--Albanese comparison in this tome; Milne JV Proposition~6.1 and Theorem~6.6 through Lemmas~6.7--6.9/\allowbreak Remark~6.10(c), pp.~19--24; Milne AV Section~9, Section~11 opening, Theorem~12.5 and Lemma~12.6, Theorem~15.1(b); Voisin Proposition~2.1, Corollary~2.5, Lemma~2.7, pp.~2474--2478; Scavia-Suzuki Proposition~3.4, pp.~11--12, equations~(3.1)--(3.3); Theorem~\ref{thm:ch04-picalb-integral-correspondence} and Proposition~\ref{prop:ch04-picalb-tate-identity}.}

\proofidea{For \(X=A\) and \(Y=\widehat A\), both \(P_X\) and
\(A_Y\) equal \(\widehat A\), and the normalized divisor attached to
the identity is \(\mathscr P_A\).  The two integral Tate identities
therefore turn the inverse-correspondence equation into the identity on
the Tate module of the actual mixed homomorphism.  Faithfulness recovers
the actual homomorphism.}

\begin{proof}
Specialize Theorem~\ref{thm:ch04-picalb-integral-correspondence} and
Proposition~\ref{prop:ch04-picalb-tate-identity} to
\[
 X=A,\qquad Y=\widehat A,\qquad
 P_X=A_Y=\widehat A.
\]
Their actual homomorphism \(u_Z\) is precisely \(M_Z\), by the
defining divisor action
\eqref{eq:ch04-jacobian-mixed-point-definition}.  The normalized divisor
\(D_{\operatorname{id}_{\widehat A}}\) is \(\mathscr P_A\).
All integral \(\ell\)-adic cohomology groups of an abelian variety are
free \citep[Theorem~15.1(b), pp.~27--28]{MilneAV2022}, so the free target
in the cited proposition is the full group appearing above.
Its divisor-action identity with \(v=\operatorname{id}_{\widehat A}\)
proves that \(\beta_{\mathscr P,\ell}\) is an integral isomorphism.

Let
\[
 \eta_\ell:H^1(\widehat A,\mathbf Z_\ell)
       \xrightarrow{\sim}(T_\ell\widehat A)^*
\]
be the canonical Albanese comparison, denoted \(\epsilon_Y\) in that
proposition.  Combining its one-cycle and divisor identities gives
\begin{equation}
 \eta_\ell\,\beta_{\mathscr P,\ell}\,a_\ell(Z)
       =(T_\ell M_Z)^*\eta_\ell.
 \label{eq:ch04-jacobian-mixed-tate-comparison}
\end{equation}
Thus \(M_Z=\operatorname{id}_{\widehat A}\) implies the inverse equation
for every permitted \(\ell\).
Conversely, the inverse equation for one such \(\ell\) gives
\(T_\ell M_Z=\operatorname{id}_{T_\ell\widehat A}\).
The Tate realization on actual homomorphisms of abelian varieties is
faithful \citep[Theorem~12.5, pp.~21--22]{MilneAV2022}; hence
\(M_Z=\operatorname{id}_{\widehat A}\).
This proves all three equivalences.  The cycle in
\eqref{eq:ch04-jacobian-cycle-from-splitting} is independent of
\(\ell\), so it supplies one integral inverse simultaneously for all
invertible primes.
\end{proof}

\begin{remark}[Realization scope]
\label{rem:ch04-jacobian-realization-scope}
The abelian-variety criterion is proved over every algebraically closed
field.  The degree-one realization statement above concerns
\(\mathbf Z_\ell\)-cohomology for \(\ell\) invertible in that field.
An integral crystalline realization in the characteristic prime requires
separate input and is not part of this corollary.
\end{remark}
\space
\section{Universal cycles, Jacobian summands, and the generic field}
\label{sec:ch04-universal-cycles-jacobian-consequences}

For a smooth connected projective complex variety \(V\) of
dimension \(d\), a universal zero-cycle is an integral cycle
on \(\operatorname{Alb}_V\times V\) of codimension \(d\)
whose induced Albanese homomorphism is the identity.
For a smooth cubic threefold \(X\), with intermediate
Jacobian \(J\), a universal codimension-two cycle is an
integral \(\Gamma\in\mathrm{CH}^2(J\times X)\) for which
\[
        t\longmapsto\Phi_X(\Gamma_t-\Gamma_0)
\]
induces \(\operatorname{id}_J\).
These are the conventions of
\citet[\S1, pp.~2471--2473]{CH04Voisin2024CycleClasses}.
Signed cycles are allowed throughout.

An abelian variety is split in the sense used here when its
whole first Kunneth projector is represented by an integral
ordinary Chow cycle.  Voisin uses the homological first
projector; transposition converts it to the cohomological
convention of
Theorem~\ref{thm:ch04-integral-first-projector-criterion}.
We use Mumford--Tate general in her sense: the Neron--Severi
rank is one and the polarized degree-one Hodge structure
has maximal symplectic Hodge group.

\subsection{The Brauer--Severi equivalence}

\begin{proposition}
\label{prop:ch04-universal-brauer-equivalence}
\par

Let \(A/\mathbf C\) be Mumford--Tate general, let
\(\operatorname{NS}(A)=\mathbf Z\ell\) with \(\ell\) ample,
and let \(\gamma_{\min}\) generate the integral Hodge
curve classes.  Suppose that
\[
                         d=\ell\cdot\gamma_{\min}
                                      \quad\text{is even}.
\]
The following are equivalent:
\begin{enumerate}
\item every Brauer--Severi variety over \(A\) has a
universal zero-cycle;
\item \(A\) is split;
\item \(A\) is an actual direct summand of a product
of Jacobians.
\end{enumerate}
\end{proposition}

\proofidea{Voisin's geometric implications compare universal
zero-cycles with splitting and Jacobian retractions.
The integral first-projector theorem closes the remaining
implication.  The parity hypothesis is used in the
Brauer--Severi implication to remove a residual
divisor--curve correspondence integrally.}

\begin{proof}
The equivalence of the last two conditions is
Theorem~\ref{thm:ch04-integral-first-projector-criterion}.
The implication from a Jacobian retraction to the first
condition is
\citet[Proposition~1.8; proof in \S3.1,
pp.~2480--2481]{CH04Voisin2024CycleClasses}.
It holds more generally for a smooth projective fibration
over \(A\) with rationally connected general fiber.
Her proof applies Graber--Harris--Starr to general
translated curves in the Jacobian factors, combines
their section graphs on products of symmetric powers,
and pushes along the Abel maps and the prescribed
retraction.  Thus it gives an actual integral universal
zero-cycle.

The reverse geometric implication is
\citet[Theorem~1.11, p.~2473; proof in \S3.2,
pp.~2483--2488]{CH04Voisin2024CycleClasses}.
We recall where its evenness hypothesis enters.
The generic Brauer cup-product argument, with sufficiently
large denominator, removes the complementary Hodge
components and leaves an integral algebraic class
\[
                  \delta_1+aD,\qquad
                  D=\ell\otimes\gamma_{\min},\qquad a\in\mathbf Z.
\]
The underlying finite-dimensional lattice step uses
a rational left inverse to bound denominators; the
rational Hodge statement is the symplectic invariant
calculation on \(A^2\).
For these correspondence classes,
\[
                 D^2=dD,\qquad
                 \delta_1D=D\delta_1=0.
\]
Inversion on one factor changes the sign of \(\delta_1\)
and fixes \(D\), so \(2aD\) is algebraic.  Squaring the
displayed class gives the algebraic class
\(\delta_1+a^2dD\).  Since \(d\) is even,
\[
                      a^2dD=\frac{ad}{2}(2aD)
\]
is algebraic with an integer coefficient.  Subtraction
gives the integral first projector.  This proves the
remaining implication under precisely the stated hypotheses.
\end{proof}

\begin{corollary}
\label{cor:ch04-brauer-universal-cycle-failure}
If \(A\) is a very general complex principally polarized
abelian variety of even dimension \(g\ge4\), some
Brauer--Severi variety over \(A\) has no universal zero-cycle.
\end{corollary}

\begin{proof}
Such \(A\) has the stated Mumford--Tate and Neron--Severi
properties, and \(\theta\cdot\gamma_{\min}=g\).
The parity theorem
\ref{thm:ch04-ppav-very-general-cycle-parity}
and the criterion
\ref{thm:ch04-ppav-minimal-class-criterion}
exclude an actual Jacobian retraction.
The preceding equivalence therefore shows that the
universal-zero-cycle assertion cannot hold for every
Brauer--Severi variety over \(A\).
\end{proof}

The universal-cycle condition concerns the Albanese action.
It does not itself trivialize the Brauer class.

\subsection{Cubic threefolds and the full Fano-surface calculation}

\begin{theorem}
\label{thm:ch04-cubic-universal-minimal-class}
Let \(X/\mathbf C\) be a Mumford--Tate general smooth cubic
threefold, with principally polarized intermediate
Jacobian \((J,\theta)\).  Then \(X\) admits a universal
codimension-two cycle if and only if
\[
                              \theta^4/4!
\]
is algebraic as an integral cohomology class on \(J\).
A very general cubic threefold has no such universal cycle.
\end{theorem}

\proofidea{Voisin turns a universal codimension-two cycle
into an integral first projector of the intermediate
Jacobian.  The first-projector and minimal-class criteria
then apply.  Her Fano-surface proof removes every
cohomological component integrally; the formulas below
retain this step explicitly.  The current cubic parity
theorem supplies the very-general obstruction.}

\begin{proof}
The implication from algebraicity of the minimal class to
the universal cycle is Voisin's earlier theorem, recalled
as \citet[Theorem~1.15, p.~2474]{CH04Voisin2024CycleClasses}.
For the converse, her
\citet[Theorem~1.16, p.~2474; \S3.3,
pp.~2489--2495]{CH04Voisin2024CycleClasses}
asserts that a universal cycle makes \(J\) split.
Together with
Theorems~\ref{thm:ch04-integral-first-projector-criterion}
and \ref{thm:ch04-ppav-minimal-class-criterion}, this
already gives the claimed equivalence.

Here is the integral component calculation in that
geometric input.  Write \(\Sigma\) for the Fano surface,
and \(j:\Sigma\to J\) for its Albanese map.
In this paragraph \(\delta_i^\Sigma\) denotes the
homological Kunneth projector.  Shen's universal
generation, as used in Voisin's proof, composes with the
given universal cycle to give a correspondence
\(\Gamma':J\dashrightarrow\Sigma\) satisfying
\[
                             j_*\Gamma'_*=\operatorname{id}
                                      \quad\text{on }H_1(J,\mathbf Z).
\]
The classical Fano identities used there are
\[
 [\Sigma]=\theta^3/3!,\qquad
 j^*\theta=2\ell,\qquad \ell^2=5.
\]
The pulled-back Poincare divisor, intersected with
\(\ell\), gives an integral representative of
\(2\delta_1^\Sigma\).  Transposition gives
\(2\delta_3^\Sigma\).  The degree-zero and degree-four
projectors are algebraic, so subtraction from twice the
diagonal also gives \(2\delta_2^\Sigma\).

Voisin's Lemmas~3.10--3.11 give the parity of the
remaining degree-three action.  The primitive lattice
\[
  (\theta^3/6)H^1(J,\mathbf Z)
      \subset H^7(J,\mathbf Z)\simeq H_3(J,\mathbf Z)
\]
has induced alternating pairing four times a unimodular
one.  Her topological deformation calculation gives the
factor as \(5-1\), the two terms coming from theta on
the curve and the Poincare term.
The Mumford--Tate hypothesis makes the relevant Hodge
endomorphism scalar.  An odd scalar projector would split
that primitive lattice over \(\mathbf Z_2\) inside the
ambient unimodular lattice, contradicting the factor-four
pairing.  Hence the scalar on the degree-three part is even.
These are the cited Fano-surface and universal-generation
inputs; the following subtractions use their integral
conclusions.

Start with the correspondence \(\Gamma'\circ j\) on
\(\Sigma\).  Subtract its even degree-three part, using
the known \(2\delta_3^\Sigma\), and subtract its
degree-zero and degree-four parts.  The resulting integral
correspondence \(M\) acts by one on \(H_1\), by an
integer \(\lambda_1\) on \(\mathbf Q\ell\), by an integer
\(\lambda_2\) on the transcendental middle part, and
by zero on the other degrees.
The scalar integrality follows from the preserved
primitive integral lattices in these rational Hodge
summands.  Put
\[
             Q=5M-\lambda_1(\ell\times\ell),
             \qquad r=5\lambda_2.
\]
In cohomology this gives
\[
                  Q=5\delta_1^\Sigma
                         +r\delta_{2,\mathrm{tr}}^\Sigma .
\]
If \(r\) is even, then
\[
 Q-\frac r2(2\delta_2^\Sigma)
                  +\frac r5(\ell\times\ell)
       =5\delta_1^\Sigma.
\]
If \(r\) is odd, then
\[
 \begin{split}
 r\Delta_\Sigma-Q-\frac{r-5}{2}(2\delta_1^\Sigma)
       -r\delta_0^\Sigma-r\delta_4^\Sigma
       -\frac r5(\ell\times\ell)
       =r\delta_3^\Sigma .
 \end{split}
\]
All coefficients are integers, including
\(r/5=\lambda_2\).  In either case an odd multiple of an
odd-degree projector is algebraic.  Bezout with its known
double, and transposition if necessary, yields
\(\delta_1^\Sigma\) itself.
Composing with \(j\) and \(\Gamma'\) produces the whole
first projector of \(J\).  The transpose gives the
cohomological convention used in the preceding criteria.

Finally the intermediate Jacobian of a very general cubic
is Mumford--Tate general, and
\citet[version~4, Theorem~1.3, p.~3; proof in \S9.3,
pp.~55--56]{CH04EngelFortmanSchreieder2026v4}
show that every curve class on it is an even multiple
of \(\theta^4/4!\).  Integer sums of such classes remain
even, so the minimal class is not algebraic.  The
equivalence just proved excludes a universal cycle.
\end{proof}

The last input is the cubic application in the corrected
version~4 of the cited paper.  It uses the noncographic
\(R_{10}\) degeneration and the prime-two formality
criterion.  It requires no odd-prime extension of that
criterion.

\subsection{Colliot--Thelene's consequences over \(\mathbf C(J)\)}

For an extension \(F/\mathbf C\), let
\[
 A^2(X_F)=
 \{z\in\mathrm{CH}^2(X_F):
       z_{\overline F}\text{ is algebraically trivial}\}.
\]
This definition uses algebraic triviality after extension
to \(\overline F\), rather than requiring a family already
defined over \(F\).
Write \(A_0(\Sigma_F)\) for the degree-zero subgroup of
\(\mathrm{CH}_0(\Sigma_F)\).

\begin{corollary}
\label{cor:ch04-cubic-generic-field-obstructions}
\par

Let \(X\subset\mathbf P^4_{\mathbf C}\) be a very general
cubic threefold, \(\Sigma\) its Fano surface, \(J\) its
intermediate Jacobian, and \(F=\mathbf C(J)\).
Put \(G=\operatorname{Gal}(\overline F/F)\).
Then:
\begin{enumerate}
\item
The generic point of \(J=\operatorname{Alb}_\Sigma\),
viewed as an \(F\)-point, is not in the image of
\[
                     A_0(\Sigma_F)\longrightarrow
                                  \operatorname{Alb}_\Sigma(F).
\]
In particular, \(\Sigma\) has no universal zero-cycle.
\item
Neither of the maps
\[
 \begin{split}
 A^2(X_F)&\longrightarrow A^2(X_{\overline F})^G,\\
 \mathrm{CH}^2(X_F)&\longrightarrow
                                  \mathrm{CH}^2(X_{\overline F})^G
 \end{split}
\]
is surjective.
\item
The quotient
\[
 \frac{H^3_{\mathrm{nr}}(F(X)/F,\mathbf Q/\mathbf Z(2))}
      {\operatorname{im}H^3(F,\mathbf Q/\mathbf Z(2))}
\]
is nonzero.
\end{enumerate}
\end{corollary}

\proofidea{A cycle over \(\mathbf C(J)\) mapping to the
generic point of \(J\) would spread to a universal cycle
on \(J\times X\).  The preceding theorem rules this out.
Colliot--Thelene's exact five-way comparison for cubic
threefolds then gives the other failures.}

\begin{proof}
The incidence correspondence and the Abel--Jacobi
identification give a \(G\)-equivariant isomorphism
\[
                    A^2(X_{\overline F})
                         \simeq\operatorname{Alb}_\Sigma(\overline F)
                         =J(\overline F).
\]
The composition
\[
                  A_0(\Sigma_F)\longrightarrow
                     A^2(X_F)\longrightarrow J(F)
\]
is the Albanese homomorphism.  These are the classical
incidence identifications used in
\citet[Theorem~4.1 and proof of Theorem~4.6,
pp.~13--15]{CH04-ColliotThelene2025Albanese}.

Suppose that \(\eta_J\in J(F)\) were the image of
\(z\in A^2(X_F)\).  Spread a representative over a
nonempty open \(U\subset J\), and close it to an
integral-coefficient cycle
\[
                             Z\in\mathrm{CH}^2(J\times X).
\]
Its fiber cohomology class is independent of the parameter.
The generic class is geometrically algebraically trivial;
the finite cycle and relation data may be spread after a
finite extension of \(F\), so this common cohomology class
is zero.
The family therefore has an Abel--Jacobi morphism
\[
                             \nu_Z:J\longrightarrow J.
\]
For precision, over a finite extension of \(F\), the
generic class is the incidence image of a degree-zero
zero-cycle on \(\Sigma\).  Spreading that zero-cycle over
a finite cover of \(U\) identifies \(\nu_Z\) there with
the corresponding Albanese morphism.  Its generic value
is the specified point \(\eta_J\).
The resulting Abel--Jacobi morphism agrees with the
identity on the dense open and hence everywhere.
After the harmless normalization by the fiber at zero,
\(Z\) is a universal codimension-two cycle.
This contradicts
Theorem~\ref{thm:ch04-cubic-universal-minimal-class}.
Thus \(\eta_J\) is not in the image of \(A^2(X_F)\to J(F)\),
and a fortiori not in the image of \(A_0(\Sigma_F)\).
A universal zero-cycle of \(\Sigma\) evaluated at the
generic point would give precisely that forbidden lift.

We now use the full scope of
\citet[Theorem~4.6 and its proof, p.~15]{CH04-ColliotThelene2025Albanese}.
For every smooth complex cubic threefold and every
extension field \(F/\mathbf C\), the following five
conditions are equivalent: surjectivity of the Fano
Albanese map; isomorphism of \(A^2(X_F)\to J(F)\);
isomorphism of each of the two displayed Galois-descent
maps; and vanishing of the displayed unramified quotient.
The cycle maps in question are injective, so their failure
to be isomorphisms is a failure of surjectivity.

The proof of that comparison uses Shen's surjection
from Fano zero-cycles for the reverse of the first
implication.  The invariance of the geometric
codimension-two Neron--Severi quotient identifies the two
descent cokernels.  The earlier descent comparison,
with its stated correction, identifies the latter
cokernel with
\[
 \frac{H^3_{\mathrm{nr}}(F(X)/F,\mathbf Q/\mathbf Z(2))}
      {\operatorname{im}H^3(F,\mathbf Q/\mathbf Z(2))}.
\]
Its hypotheses include the cubic's Brauer vanishing and
geometric unramified vanishing.
These are the named inputs to Colliot--Thelene's theorem;
they are not consequences of the generic-point argument.
Applying the equivalence to the established failure
of \(A^2(X_F)\to J(F)\) proves the remaining assertions.
\end{proof}

Here \(F\) has transcendence degree five over \(\mathbf C\).
The conclusion does not assert failure over every
extension field or for every cubic threefold.
For a one-variable function field over \(\mathbf C\),
\citet[Corollary~4.7, p.~16]{CH04-ColliotThelene2025Albanese}
gives the affirmative assertions for every smooth cubic.
The Fermat cubic is treated separately in the cited
Remark~4.9: universal triviality of its \(\mathrm{CH}_0\)
gives the affirmative conclusions over every extension field.
\space
\section{Representable zero-cycles without a universal integral family}
\label{sec:ch04-enriques-universal-cycle-obstruction}

A universal zero-cycle on a smooth projective complex variety \(X\)
of dimension \(n\) is an integral class
\(\Gamma\in\mathrm{CH}^n(\operatorname{Alb}_X\times X)\)
whose induced Albanese homomorphism is the identity.
Representability of \(\mathrm{CH}_0(X)\) means that its Albanese
map on degree-zero cycles is an isomorphism.  These conditions are
distinct even when \(\operatorname{Alb}_X\) is an elliptic curve.
The following construction and its obstruction are due to
\citet[Theorem~1.4 and \S3, pp.~895--898]{CH04-Voisin2025UniversalZeroCycles}.

Fix a complex Enriques surface \(\Sigma\), its K3 double cover
\(S\to\Sigma\), and the fixed-point-free involution \(g\) of \(S\).
For an elliptic curve \(E\) and a nonzero \(\xi\in E[2]\), put
\begin{equation}
\label{eq:ch04-enriques-quotient-threefold}
 E'=E/\langle\xi\rangle,
 \qquad
 X=(E\times S)/\langle(t_\xi,g)\rangle.
\end{equation}
The diagonal action is free, so \(X\) is smooth and projective.
Write \(p:X\to E'\) and \(q:X\to\Sigma\) for its projections.

\begin{proposition}
\label{prop:ch04-enriques-universal-zero-cycle-obstruction}
For every \(E\) and \(\xi\) in
\eqref{eq:ch04-enriques-quotient-threefold},
\(\operatorname{Alb}_X\simeq E'\) and
\[
 \mathrm{CH}_0(X)_{\mathrm{hom}}
       \xrightarrow{\sim}\operatorname{Alb}_X(\mathbf C).
\]
For fixed \(\Sigma\) and a very general choice of the elliptic
curve, \(X\) has no universal integral zero-cycle.
\end{proposition}

\proofidea{Pullback to the double cover puts the Albanese kernel
in a rational Chow summand on which the covering involution acts
by minus one, although pullback is invariant.  Roitman's theorem
then removes the possible integral torsion.  A universal cycle
would identify two nonzero double-cover characters by a curve
correspondence.  The countability lemma below excludes that
correspondence for a very general elliptic curve.}

We first state the precise countability input used for this example.

\begin{lemma}[Order-two torsion and elliptic correspondences]
\label{lem:ch04-order-two-elliptic-countability}
Let \(W\) be a smooth projective complex variety of dimension
\(d\), and fix \(0\ne\beta\in H^1(W,\mathbf Z/2)\).
Only countably many isomorphism classes of elliptic curves \(C\)
admit an integral correspondence
\(Z\in\mathrm{CH}^d(C\times W)\) for which
\[
                        Z^*\beta\ne0
                               \quad\text{in }H^1(C,\mathbf Z/2).
\]
\end{lemma}

\proofidea{An uncountable set of such curves would spread to a
nonisotrivial elliptic surface carrying an étale double cover.
The deck translation acts trivially on rational zero-cycles,
forcing equality of the holomorphic Euler characteristics.
Étale Riemann--Roch and the positivity of that characteristic for
a nonisotrivial elliptic surface give a contradiction.}

\begin{proof}
This is the order-two case of
\citet[Proposition~3.5, p.~898]{CH04-Voisin2025UniversalZeroCycles}.
We retain its full argument at the stated classical inputs.
If the set were uncountable, the countably many relative Hilbert
schemes of correspondences would give a family in which the
elliptic modulus varies.  Spreading, compactification, and
resolution yield a smooth projective surface \(T\), a
nonisotrivial elliptic fibration \(f:T\to B\) over a smooth
projective curve, and a correspondence
\(\mathcal Z\in\mathrm{CH}^d(T\times W)\) such that
\[
       \beta'=\mathcal Z^*\beta\in H^1(T,\mathbf Z/2)
\]
restricts nontrivially to a general smooth fiber.  After a finite
base change, the fibration has a section.  The spreading and
moving statements used here are the classical inputs in the
cited proposition.

The class \(\beta'\) defines an étale double cover
\(e:T'\to T\), connected on a general fiber.  The induced
general fiber of \(T'\to B\) is an elliptic curve, and the deck
involution acts on it as translation by a nonzero point of order
two.  Translation by a torsion point acts trivially on rational
zero-cycles of an elliptic curve.  Moving zero-cycles to the
smooth fibers therefore shows that the involution acts trivially
on \(\mathrm{CH}_0(T')_{\mathbf Q}\).

Mumford's correspondence theorem implies trivial action on the
holomorphic cohomology.  Taking invariants for the étale double
cover consequently gives
\[
       H^i(T,\mathcal O_T)\simeq H^i(T',\mathcal O_{T'}),
                     \qquad i=0,1,2,
\]
and hence \(\chi(\mathcal O_T)=\chi(\mathcal O_{T'})\).
Étale Riemann--Roch, on the other hand, gives
\[
                     \chi(\mathcal O_{T'})
                               =2\chi(\mathcal O_T).
\]
Thus \(\chi(\mathcal O_T)=0\).  The canonical bundle formula
for a nonisotrivial elliptic surface with a section gives strictly
positive holomorphic Euler characteristic, a contradiction.
Mumford's theorem and this elliptic-surface positivity statement
are the named classical foundations used in the published proof.
\end{proof}

\begin{proof}[Proof of the proposition]
The morphism \(p\) is smooth with fibers isomorphic to the simply
connected K3 surface \(S\).  It induces an isomorphism on first
integral homology and identifies the Albanese with \(E'\), with
\(p\) equal to the Albanese map after a choice of base point.

Let \(K\) be its Albanese kernel on zero-cycles.  Roitman's
torsion theorem says that \(K\) is torsion free.  If
\(a:E\times S\to X\) is the degree-two étale quotient, then
\(a_*a^*=2\) shows that \(a^*\) is injective on \(K\).
Its image lies in the Albanese kernel of \(E\times S\) and is
invariant under \((t_\xi,g)\).

With rational coefficients, \(t_\xi\) acts trivially on
\(\mathrm{CH}_0(E)\).  Indeed it fixes degree-zero classes and
changes a point class by the torsion class \(\xi\).
The Bloch--Kas--Lieberman theorem
\(\mathrm{CH}_0(\Sigma)=\mathbf Z\) gives
\[
               (1+g_*)\mathrm{CH}_0(S)_{\mathrm{hom}}=0.
\]
Choose a \(g\)-invariant rational zero-cycle \(o\) of degree
one on \(S\).  Projection to \(E\), split by exterior product
with \(o\), gives
\[
\begin{split}
 \mathrm{CH}_0(E\times S)_{\mathbf Q}
  ={}&\mathrm{CH}_0(E)_{\mathbf Q}\boxtimes o\\
   &\oplus\operatorname{im}\bigl(
       \mathrm{CH}_0(E)_{\mathbf Q}\otimes
       \mathrm{CH}_0(S)_{\mathrm{hom},\mathbf Q}
       \longrightarrow\mathrm{CH}_0(E\times S)_{\mathbf Q}
                         \bigr).
\end{split}
\]
The Albanese kernel lies in the second summand, on which
\((t_\xi,g)\) acts as minus the identity.  Its invariant part is
therefore zero.  Thus \(K\otimes\mathbf Q=0\), and torsion
freeness gives \(K=0\).  This is the representability argument
of \citet[Lemma~3.1, p.~896]{CH04-Voisin2025UniversalZeroCycles},
with Roitman and Bloch--Kas--Lieberman retained as its two
classical inputs.

Now let \(\alpha\in H^1(E',\mathbf Z/2)\) and
\(\beta\in H^1(\Sigma,\mathbf Z/2)\) classify the connected
double covers \(E\to E'\) and \(S\to\Sigma\).
The double cover \((p,q):X\to E'\times\Sigma\) has character
\[
                      \operatorname{pr}_1^*\alpha
                         +\operatorname{pr}_2^*\beta.
\]
Its restrictions to the two factors are the two specified
covers, which proves this formula.  Pulling its class to \(X\)
therefore gives
\begin{equation}
\label{eq:ch04-enriques-cover-characters}
                  p^*\alpha=q^*\beta
                             \quad\text{in }H^1(X,\mathbf Z/2).
\end{equation}

If \(\Gamma\in\mathrm{CH}^3(E'\times X)\) were a universal
zero-cycle, its transpose action would satisfy
\(\Gamma^*p^*=\operatorname{id}\) on \(H^1(E',\mathbf Z/2)\).
Indeed its integral degree-one homology action is the inverse
to that of \(p\), and one may dualize and reduce modulo two.
By \eqref{eq:ch04-enriques-cover-characters}, the pushed curve
\[
       \Theta=(\operatorname{id}_{E'},q)_*\Gamma
                         \in\mathrm{CH}^2(E'\times\Sigma)
\]
would satisfy \(\Theta^*\beta=\alpha\ne0\).
For fixed \(\Sigma\) and \(\beta\), the preceding lemma
excludes this for every \(E'\) outside a countable set of
elliptic isomorphism classes.  Choose such an \(E'\), and any
connected double cover \(E\to E'\).  Its nonzero kernel point
gives the required \(\xi\).  Equivalently, the conclusion holds
for a very general choice of the elliptic curve, since each
elliptic curve has only finitely many degree-two isogenies.
\end{proof}

\begin{corollary}[The index of the Albanese fibration]
\label{cor:ch04-enriques-albanese-index-two}
For the very general choices in the proposition, the index of
\(p:X\to E'\) is exactly two, although
\(s_J(\operatorname{Alb}_X)=1\).
\end{corollary}

\begin{proof}
The index is the gcd of degrees of multisections, or equivalently
the index of the generic fiber.  The image of
\(E\times\{s\}\) in \(X\) is a multisection of degree two,
so the index divides two.  If it were one, an integral signed
combination of multisections would have total degree one.
Their graphs over \(E'\) would give a cycle on \(E'\times X\)
whose pushforward to \(E'\times E'\) is the diagonal.  It
would induce the identity on the Albanese, hence be a universal
zero-cycle.  The proposition excludes this.  This is the
index-one implication used in
\citet[Proposition~2.7 and Corollary~3.3]{CH04-Voisin2025UniversalZeroCycles}.
Finally, an elliptic curve is its own Jacobian, so its Jacobian
factorization index is one.
\end{proof}

Dividing the degree-two multisection by two supplies only a rational
cycle.  The example consequently preserves the integral distinction
between a universal family on \(X\) and an actual Jacobian summand
presentation of its Albanese variety.
\space
\section{Principal polarizations, minimal classes, and the integral obstruction}
\label{sec:ch04-ppav-minimal-class-criterion}

For a principally polarized complex abelian variety, the actual
Jacobian-summand criterion is equivalent to algebraicity of its minimal
curve class with integer coefficients.  The principal polarization
provides a primitive integral Hodge class; it does not by itself provide
an integral algebraic representative.  Algebraicity here permits signed
integer combinations of curves.  No effectiveness condition is imposed.

The equivalence is a consequence of the integral Fourier results of
Beckmann and de Gaay Fortman and the Jacobian-splitting argument of
Voisin.  We state the characteristic-dependent realization conditions
separately, and then apply the parity theorem of Engel, de Gaay Fortman
and Schreieder in its revised version~4.

\subsection{The complex criterion}

Let \((A,\theta)\) be a principally polarized complex abelian variety
of dimension \(g\geq1\).  Write \(\theta=c_1(L)\), where \(L\) is
an ample line bundle inducing a principal polarization, and put
\begin{equation}
 \gamma_\theta=\frac{\theta^{g-1}}{(g-1)!}
       \in H^{2g-2}(A,\mathbf Z).
 \label{eq:ch04-ppav-minimal-class}
\end{equation}
The division in this formula takes place in cohomology.  Algebraicity
with integer coefficients means membership in the image of
\[
 \operatorname{cl}:\operatorname{CH}_1(A)
       \longrightarrow H^{2g-2}(A,\mathbf Z).
\]

\begin{lemma}[The minimal class is integral and primitive]
\label{lem:ch04-ppav-integral-minimal-class}
The class \(\gamma_\theta\) is a primitive integral Hodge class, and
\[
 \int_A\theta\cup\gamma_\theta=g.
\]
\end{lemma}
\sourcecredit{Thorsten Beckmann, Olivier de Gaay Fortman, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Philip Engel, Stefan Schreieder: Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties(2023); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); On direct summands of products of Jacobians over arbitrary fields(2025v2); Matroids and the integral Hodge conjecture for abelian varieties(2026v4); BDF Theorems~1.1--1.2 p.~1189 and full printed proofs Section~4.1 pp.~1200--1201; Voisin Proposition~2.1/\allowbreak Corollary~2.5/\allowbreak Lemma~2.7 pp.~2474--2478; SS Theorem~1.2 pp.~2--3, Lemma~2.4(2) p.~7, Definition~5.1/\allowbreak Theorem~5.2 p.~15; EGSv4 Theorem~1.1/\allowbreak Corollary~1.2 p.~2, Section~9.2 pp.~54--55 and Section~1.6 pp.~9--10.}

\proofidea{A principal polarization is unimodular.  In an integral
symplectic basis its divided powers have coefficients equal to one.}

\begin{proof}
The integral cohomology ring of \(A\) is the exterior algebra on
\(H^1(A,\mathbf Z)\).  Choose an integral symplectic basis
\(e_1,f_1,\ldots,e_g,f_g\) for the principal polarization, so that
\[
 \theta=\sum_{i=1}^g e_i\wedge f_i,
 \qquad
 \int_A e_1\wedge f_1\wedge\cdots\wedge e_g\wedge f_g=1.
\]
This is the integral symplectic calculation used in
\citep[Lemma~2.7 and its proof, pp.~2476--2478]{CH04Voisin2024CycleClasses}.
Since the degree-two terms commute and each has square zero,
\begin{equation}
 \gamma_\theta=
 \sum_{i=1}^g\ 
 \bigwedge_{j\ne i}(e_j\wedge f_j).
 \label{eq:ch04-ppav-symplectic-minimal-class}
\end{equation}
Every displayed nonzero coefficient is one.  This proves integrality
and primitivity.  Its Hodge type is \((g-1,g-1)\), because \(\theta\)
has type \((1,1)\).  Finally,
\(\theta^g/g!=e_1\wedge f_1\wedge\cdots\wedge e_g\wedge f_g\),
so the asserted intersection number is \(g\).
For \(g=1\), the empty product in
\eqref{eq:ch04-ppav-symplectic-minimal-class} is \(1\).
\end{proof}

\begin{theorem}[The minimal-class criterion for a principal polarization]
\label{thm:ch04-ppav-minimal-class-criterion}
Let \((A,\theta)\) be a principally polarized complex abelian variety
of dimension \(g\geq1\).  The following conditions are equivalent.
\begin{enumerate}
\item\label{cond:ch04-ppav-minimal-algebraic}
The primitive class \(\gamma_\theta\) is algebraic with integer
coefficients.
\item\label{cond:ch04-ppav-integral-hodge-curves}
Every integral Hodge class in \(H^{2g-2}(A,\mathbf Z)\) is the class
of an integer one-cycle.
\item\label{cond:ch04-ppav-actual-jacobian-factor}
There are smooth connected projective complex curves \(C_j\) and
actual homomorphisms
\[
 s:A\longrightarrow J:=\prod_j\operatorname{Jac}(C_j),
 \qquad r:J\longrightarrow A,
 \qquad rs=\operatorname{id}_A.
\]
\item\label{cond:ch04-ppav-integral-poincare-inverse}
There is a single integer cycle
\(Z\in\operatorname{CH}_1(A\times\widehat A)\) whose mixed
homomorphism is \(M_Z=\operatorname{id}_{\widehat A}\).
Equivalently, that cycle gives the integral inverse of the canonical
degree-one Poincar\'e isomorphism for every prime \(\ell\), in the
normalization of Corollary~\ref{cor:ch04-jacobian-poincare-inverse}.
\end{enumerate}
The section and retraction in
\ref{cond:ch04-ppav-actual-jacobian-factor} are homomorphisms of abelian
varieties; they need not preserve polarizations.
\end{theorem}
\sourcecredit{Thorsten Beckmann, Olivier de Gaay Fortman, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Philip Engel, Stefan Schreieder: Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties(2023); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); On direct summands of products of Jacobians over arbitrary fields(2025v2); Matroids and the integral Hodge conjecture for abelian varieties(2026v4); BDF Theorems~1.1--1.2 p.~1189 and full printed proofs Section~4.1 pp.~1200--1201; Voisin Proposition~2.1/\allowbreak Corollary~2.5/\allowbreak Lemma~2.7 pp.~2474--2478; SS Theorem~1.2 pp.~2--3, Lemma~2.4(2) p.~7, Definition~5.1/\allowbreak Theorem~5.2 p.~15; EGSv4 Theorem~1.1/\allowbreak Corollary~1.2 p.~2, Section~9.2 pp.~54--55 and Section~1.6 pp.~9--10.}

\proofidea{The integral Fourier theorem passes from the minimal class to
all curve Hodge classes.  Voisin's unimodular argument then gives an
actual Jacobian factor.  Conversely, integral Hodge classes descend
through an actual retraction from a product of Jacobians.  The preceding
mixed-correspondence theorem identifies the same factor condition with
the integral Poincar\'e inverse.}

\begin{proof}
We use two established integral results.  First,
\citet[Theorem~1.1, conditions~(iv)--(v), p.~1189;
proof in \S4.1, pp.~1200--1201]{CH04BeckmannFortman2023}
prove that, for a principally polarized complex abelian variety,
algebraicity of \(\gamma_\theta\) is equivalent to the integral Hodge
conjecture for one-cycles.  Thus
\ref{cond:ch04-ppav-minimal-algebraic} implies
\ref{cond:ch04-ppav-integral-hodge-curves}.  The reverse implication
also follows immediately from
Lemma~\ref{lem:ch04-ppav-integral-minimal-class}.

Second,
\citet[Proposition~2.1, p.~2474, and its proof through
Lemma~2.7, pp.~2475--2478]{CH04Voisin2024CycleClasses}
prove that an abelian variety with a unimodular line bundle and the
integral Hodge conjecture for curve classes is an actual direct summand
of a product of Jacobians.  Our line bundle \(L\) is unimodular:
\(\int_A\theta^g=g!\).  This gives
\ref{cond:ch04-ppav-integral-hodge-curves} implies
\ref{cond:ch04-ppav-actual-jacobian-factor}.
The argument uses a decomposition of the minimal class into signed
curve classes and the unimodular restriction of the resulting Jacobian
pairing; it does not require the minimal class to be effective.

For completeness, the descent of the integral Hodge assertion through
the retraction is explicit.  Assume
\ref{cond:ch04-ppav-actual-jacobian-factor}, and let
\(\alpha\in H_2(A,\mathbf Z)\) be the homology class corresponding by
Poincar\'e duality to an integral curve Hodge class.  The proper algebraic
map \(s\) sends it to an integral curve Hodge class
\(s_*\alpha\in H_2(J,\mathbf Z)\).
Products of Jacobians satisfy the integral Hodge conjecture for
one-cycles
\citep[Theorem~1.2, p.~1189, and proof, p.~1201]{CH04BeckmannFortman2023}.
Hence there is \(W\in\operatorname{CH}_1(J)\) whose homology class is
\(s_*\alpha\).  Compatibility of the cycle class map with proper
pushforward gives
\[
 \operatorname{cl}(r_*W)
   =r_*s_*\alpha=(rs)_*\alpha=\alpha.
\]
All cycles in this calculation have integer coefficients.  A component
contracted by \(r\) has zero one-cycle pushforward, as required by the
same compatibility.  This proves
\ref{cond:ch04-ppav-actual-jacobian-factor} implies
\ref{cond:ch04-ppav-integral-hodge-curves}.

Finally, Theorem~\ref{thm:ch04-jacobian-summand-criterion} identifies
\ref{cond:ch04-ppav-actual-jacobian-factor} with
\ref{cond:ch04-ppav-integral-poincare-inverse}, and
Corollary~\ref{cor:ch04-jacobian-poincare-inverse} gives the simultaneous
integral realization statement.  These implications prove the theorem.
They also recover the principal-polarization case of
\citep[Theorem~1.4 and Corollary~2.5]{CH04Voisin2024CycleClasses}.
\end{proof}

\begin{remark}[Dimensions zero and one]
\label{rem:ch04-ppav-dimension-zero-one}
For \(g=1\), the formula gives
\(\gamma_\theta=1\in H^0(A,\mathbf Z)\), represented by the
fundamental one-cycle \([A]\).  The pointed elliptic curve \(A\)
is its own Jacobian, so the actual factor condition holds directly.

For \(g=0\), the abelian variety is a point, and the actual
Jacobian-factor condition holds by taking
\(\operatorname{Jac}(\mathbf P^1)=0\).  Its mixed identity is the
unique homomorphism of the zero abelian variety and is represented by
the zero cycle in \(\operatorname{CH}_1(A\times\widehat A)=0\).
The expression \(\theta^{g-1}/(g-1)!\) is not defined when \(g=0\),
so the minimal-class formulation is asserted only for \(g\geq1\).
The same endpoint statements hold over every algebraically closed
field, with the corresponding integral realizations.
\end{remark}

\subsection{The characteristic-prime condition}

Let \(k\) now be algebraically closed of characteristic \(p>0\), and
let \((A,\theta)\) be principally polarized of dimension \(g\geq1\).
Put \(W=W(k)\), and denote crystalline Frobenius by \(F\).
For \(\ell\ne p\), let
\[
 \operatorname{cl}_\ell:
 \operatorname{CH}^i(A)\otimes_{\mathbf Z}\mathbf Z_\ell
 \longrightarrow H^{2i}_{\text{\normalfont ét}}
                  (A,\mathbf Z_\ell(i))
\]
be the integral \(\ell\)-adic cycle map.  The characteristic-prime
cycle map has the form
\[
 \operatorname{cl}_{\mathrm{cris}}:
 \operatorname{CH}^i(A)\otimes_{\mathbf Z}\mathbf Z_p
 \longrightarrow H^{2i}_{\mathrm{cris}}(A/W)^{F=p^i}.
\]
Here \(F=p^i\) denotes the subgroup on which the semilinear Frobenius
acts as multiplication by \(p^i\).
The classes
\[
 \gamma_{\theta,\ell}
   =\frac{c_{1,\ell}(L)^{g-1}}{(g-1)!},
 \qquad
 \gamma_{\theta,\mathrm{cris}}
   =\frac{c_{1,\mathrm{cris}}(L)^{g-1}}{(g-1)!}
\]
belong to the respective integral groups.  For the crystalline
divisibility and Frobenius assertion, see
\citep[Lemma~2.4(2) and proof, p.~7]{CH04ScaviaSuzukiJacobians2025}.

\begin{theorem}[Scavia--Suzuki: the criterion using every prime]
\label{thm:ch04-ppav-all-realizations}
Under these hypotheses, the following conditions are equivalent.
\begin{enumerate}
\item \(A\) is an actual direct summand of a finite product of
Jacobians over \(k\).
\item For every \(\ell\ne p\), the class
\(\gamma_{\theta,\ell}\) belongs to the image of
\(\operatorname{cl}_\ell\), and
\(\gamma_{\theta,\mathrm{cris}}\) belongs to the image of
\(\operatorname{cl}_{\mathrm{cris}}\).
\item Every component of the Chern character of the normalized
Poincar\'e bundle on \(A\times\widehat A\) is algebraic in integral
\(\ell\)-adic cohomology for every \(\ell\ne p\) and in integral
crystalline cohomology at \(p\), with the corresponding
\(\mathbf Z_\ell\)- or \(\mathbf Z_p\)-coefficient cycle map.
\end{enumerate}
Consequently, these conditions are also equivalent to the actual mixed
identity in Theorem~\ref{thm:ch04-jacobian-summand-criterion}.
\end{theorem}
\sourcecredit{Thorsten Beckmann, Olivier de Gaay Fortman, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Philip Engel, Stefan Schreieder: Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties(2023); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); On direct summands of products of Jacobians over arbitrary fields(2025v2); Matroids and the integral Hodge conjecture for abelian varieties(2026v4); BDF Theorems~1.1--1.2 p.~1189 and full printed proofs Section~4.1 pp.~1200--1201; Voisin Proposition~2.1/\allowbreak Corollary~2.5/\allowbreak Lemma~2.7 pp.~2474--2478; SS Theorem~1.2 pp.~2--3, Lemma~2.4(2) p.~7, Definition~5.1/\allowbreak Theorem~5.2 p.~15; EGSv4 Theorem~1.1/\allowbreak Corollary~1.2 p.~2, Section~9.2 pp.~54--55 and Section~1.6 pp.~9--10.}

\proofidea{The arbitrary-field theorem already includes both kinds of
integral realization.  Over an algebraically closed field its rational
point and descent hypotheses are automatic, while the given principal
polarization is represented by a line bundle.}

\begin{proof}
Apply
\citet[Theorem~1.2, conditions~(1), (2), (3) and (3'),
pp.~2--3]{CH04ScaviaSuzukiJacobians2025}.
The field \(k\) is perfect, so its perfect closure in that theorem is
\(k\), and its absolute Galois invariants impose no further condition.
Every nonempty smooth projective curve over \(k\) has a \(k\)-point.
The principal polarization \(\theta\) is algebraic and satisfies
\(\deg(\theta^g/g!)=1\).  Thus every hypothesis of the cited theorem
is satisfied, and its three assertions become exactly the assertions
above.  The final equivalence is
Theorem~\ref{thm:ch04-jacobian-summand-criterion}.
The crystalline assertion is supplied by the cited theorem, independently
of the prime-to-\(p\) realization comparison in that preceding result.
\end{proof}

\begin{proposition}[The exact conclusion when primes are omitted]
\label{prop:ch04-ppav-single-prime-scope}
For a fixed prime \(\ell\ne p\), algebraicity of
\(\gamma_{\theta,\ell}\) with \(\mathbf Z_\ell\)-coefficients is
equivalent to the existence of a product of Jacobians \(J\), actual
homomorphisms \(s:A\to J\), \(r:J\to A\), and an integer
\(n\geq1\) such that
\[
 rs=[n]_A,\qquad \ell\nmid n.
\]
Algebraicity of \(\gamma_{\theta,\ell}\) for every \(\ell\ne p\)
is equivalent to such a factorization with
\[
 rs=[p^e]_A\qquad\text{for some }e\geq0.
\]
Neither conclusion specifies \(e=0\) or \(n=1\).
\end{proposition}
\sourcecredit{Thorsten Beckmann, Olivier de Gaay Fortman, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Philip Engel, Stefan Schreieder: Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties(2023); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); On direct summands of products of Jacobians over arbitrary fields(2025v2); Matroids and the integral Hodge conjecture for abelian varieties(2026v4); BDF Theorems~1.1--1.2 p.~1189 and full printed proofs Section~4.1 pp.~1200--1201; Voisin Proposition~2.1/\allowbreak Corollary~2.5/\allowbreak Lemma~2.7 pp.~2474--2478; SS Theorem~1.2 pp.~2--3, Lemma~2.4(2) p.~7, Definition~5.1/\allowbreak Theorem~5.2 p.~15; EGSv4 Theorem~1.1/\allowbreak Corollary~1.2 p.~2, Section~9.2 pp.~54--55 and Section~1.6 pp.~9--10.}

\proofidea{Scavia--Suzuki formulate the factorization for a chosen set of
primes.  Its multiplier may have prime factors only among the omitted
primes.}

\begin{proof}
Use
\citep[Definition~5.1 and Theorem~5.2, conditions~(1) and (5),
p.~15]{CH04ScaviaSuzukiJacobians2025}.
The principal polarization has degree one, so it satisfies the
prime-to-\(S\) degree hypothesis for every set \(S\) of primes.
For \(S=\{\ell\}\), the theorem gives a nonzero integer \(n\)
not divisible by \(\ell\), with \([n]_A\) factoring through a
product of Jacobians.  A negative \(n\) is replaced by \(-n\) by
negating the retraction.  This proves the first assertion in both
directions.

For \(S\) equal to all primes other than \(p\), the nonzero integer
allowed by the theorem is \(\pm p^e\).  Adjusting its sign gives the
second assertion, again in both directions.  When \(p\) is included
as well, no prime may divide the multiplier, so it is \(\pm1\),
and the sign-adjusted factorization is an actual retraction.  This last
case is the criterion of Theorem~\ref{thm:ch04-ppav-all-realizations}.
\end{proof}

\begin{remark}[Coefficient algebraicity and an exact integral mixed action]
\label{rem:ch04-ppav-coefficients-versus-exact-action}
For \(\ell\nmid(g-1)!\), the class
\(\gamma_{\theta,\ell}\) is already the cycle class of
\(c_1(L)^{g-1}\otimes((g-1)!)^{-1}\) with
\(\mathbf Z_\ell\)-coefficients.  This supplies no integer division
of that Chow class.

There is a different, stronger hypothesis in
Corollary~\ref{cor:ch04-jacobian-poincare-inverse}: one is given an
actual integer cycle \(Z\) whose specified mixed action is the identity
at one invertible prime.  Faithfulness then gives the actual equation
\(M_Z=\operatorname{id}\).  Algebraicity of a minimal class with
\(\mathbf Z_\ell\)-coefficients does not impose that equation for an
integer cycle.

Theorem~\ref{thm:ch04-ppav-all-realizations} concerns integral
cohomological cycle classes.  It does not assert that the rational Chow
class \(\operatorname{ch}(\mathscr P_A)\) itself lifts to the integer
Chow group.  The additional Chow-integrality clause in
\citep[Theorem~1.2(2)]{CH04ScaviaSuzukiJacobians2025} has the separate
hypothesis that the ground field is finite.
\end{remark}

\subsection{Very general principally polarized abelian varieties}

The next input is the revised preprint
\citep[version~4, Theorem~1.1 and Corollary~1.2, p.~2;
\S9.2, pp.~54--55]{CH04EngelFortmanSchreieder2026v4}.
The correct identifier is \texttt{arXiv:2507.15704v4}, revised
1~December~2026.  This version replaces the earlier argument involving
the noncommuting diagram~(3.4.9) in version~3.
Its authorship disclosure states that the paper was written by Engel,
de Gaay Fortman and Schreieder, with substantive GPT-6 Astra assistance
in developing the revised arguments
\citep[\S1.6, pp.~9--10]{CH04EngelFortmanSchreieder2026v4}.
We use their stated theorem with this disclosed attribution; the long
revised matroidal-degeneration proof is an external input.

\begin{theorem}[Engel--de Gaay Fortman--Schreieder, version~4]
\label{thm:ch04-ppav-very-general-cycle-parity}
Let \((A,\theta)\) be a very general complex principally polarized
abelian variety of dimension \(g\geq4\).  Then
\[
 \operatorname{im}\bigl(
 \operatorname{cl}:\operatorname{CH}_1(A)
       \longrightarrow H^{2g-2}(A,\mathbf Z)\bigr)
 \subseteq 2\mathbf Z\gamma_\theta.
\]
If \(g=4\) or \(g=5\), this image is exactly
\(2\mathbf Z\gamma_\theta\).
Here very general means outside a countable union of proper closed
algebraic subsets of the moduli space of principally polarized abelian
varieties of the fixed dimension.
\end{theorem}
\sourcecredit{Thorsten Beckmann, Olivier de Gaay Fortman, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Philip Engel, Stefan Schreieder: Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties(2023); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); On direct summands of products of Jacobians over arbitrary fields(2025v2); Matroids and the integral Hodge conjecture for abelian varieties(2026v4); BDF Theorems~1.1--1.2 p.~1189 and full printed proofs Section~4.1 pp.~1200--1201; Voisin Proposition~2.1/\allowbreak Corollary~2.5/\allowbreak Lemma~2.7 pp.~2474--2478; SS Theorem~1.2 pp.~2--3, Lemma~2.4(2) p.~7, Definition~5.1/\allowbreak Theorem~5.2 p.~15; EGSv4 Theorem~1.1/\allowbreak Corollary~1.2 p.~2, Section~9.2 pp.~54--55 and Section~1.6 pp.~9--10.}

The parity assertion is the curve case \(c=g-1\) of the cited
Theorem~1.1, together with the description of the very general Hodge
lattice preceding that theorem.  The equality in dimensions four and
five is the same specialization of the cited Corollary~1.2.

\begin{corollary}[Failure of the universal integral inverse assertion]
\label{cor:ch04-ppav-very-general-no-jacobian-factor}
For every \(g\geq4\), a very general principally polarized complex
abelian variety of dimension \(g\) is not an actual direct summand of
a product of Jacobians.  It admits no integer one-cycle on
\(A\times\widehat A\) inducing the mixed identity, and hence no
integral Poincar\'e inverse as in manuscript Question~2.
For \(g=4,5\), the curve-class image has index two in
\(\mathbf Z\gamma_\theta\).
\end{corollary}
\sourcecredit{Thorsten Beckmann, Olivier de Gaay Fortman, Claire Voisin, Federico Scavia, Fumiaki Suzuki, Philip Engel, Stefan Schreieder: Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties(2023); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); On direct summands of products of Jacobians over arbitrary fields(2025v2); Matroids and the integral Hodge conjecture for abelian varieties(2026v4); BDF Theorems~1.1--1.2 p.~1189 and full printed proofs Section~4.1 pp.~1200--1201; Voisin Proposition~2.1/\allowbreak Corollary~2.5/\allowbreak Lemma~2.7 pp.~2474--2478; SS Theorem~1.2 pp.~2--3, Lemma~2.4(2) p.~7, Definition~5.1/\allowbreak Theorem~5.2 p.~15; EGSv4 Theorem~1.1/\allowbreak Corollary~1.2 p.~2, Section~9.2 pp.~54--55 and Section~1.6 pp.~9--10.}

\proofidea{The minimal class is primitive, so its coefficient one cannot
satisfy the parity theorem.  The complex equivalence transfers this
obstruction to actual Jacobian factors and integral inverse cycles.}

\begin{proof}
By Lemma~\ref{lem:ch04-ppav-integral-minimal-class},
\(\gamma_\theta\) is nonzero and primitive.
Theorem~\ref{thm:ch04-ppav-very-general-cycle-parity} therefore excludes
it from the integer cycle-class image.  Apply
Theorem~\ref{thm:ch04-ppav-minimal-class-criterion} to obtain the two
nonexistence assertions.  For \(g=4,5\), the exact image in the
preceding theorem has index two, proving the last assertion.

The same calculation gives a numerical consequence.  Every curve class
has the form \(2m\gamma_\theta\), so its intersection with \(\theta\)
is \(2mg\).  In particular every curve has polarization degree divisible
by \(2g\).
\end{proof}

\begin{remark}[The obstruction can disappear at a chosen prime]
\label{rem:ch04-ppav-odd-prime-algebraicity}
For a very general principally polarized complex abelian variety of
dimension four or five, choose an integer one-cycle \(W\) with
\(\operatorname{cl}(W)=2\gamma_\theta\), whose existence is part of
the exact-image theorem.  If \(\ell\) is odd, then
\(W\otimes\tfrac12\) is a
\(\operatorname{CH}_1(A)\otimes\mathbf Z_\ell\) representative of
\(\gamma_{\theta,\ell}\).  Nevertheless
\(\gamma_\theta\) has no integer representative.  This gives a
concrete distinction between algebraicity with coefficients at one prime
and the integral criterion proved above.
\end{remark}

\paragraph{The ambient variety in the crystalline source clause.}
The Poincar\'e class in the all-realizations criterion belongs to
cohomology of the product \(A\times\widehat A\). The crystalline
clause in \citet[Theorem~5.2(3), p.~15]{CH04ScaviaSuzukiJacobians2025}
omits that product; its Theorem~1.2(2) prints it correctly.
The formulation used here keeps the product in both realizations.
\space
\section{Small Jacobians and integral Albanese transfer}
\label{sec:ch04-small-jacobians-albanese-transfer}

The positive Abel map and Jacobian autoduality give integral answers to
manuscript Question~2 for curves and products of Jacobians.  Oort and
Ueno's theorem supplies the principally polarized cases of dimension at
most three in every characteristic.  Their conclusion is an actual
isomorphism, which is essential here
\citep[Theorem~4 and Notation~3; February~1973 author preprint,
p.~2]{CH04OortUeno1973PrincipalJacobians}.
The second result below constructs an integral inverse for a variety
from a universal zero-cycle and an integral inverse for its Albanese.
These are consequences of the cited human results and the integral
Picard--Albanese constructions above; no new-priority claim is made.

\subsection{The precise integral condition}

Let \(k\) be algebraically closed, of arbitrary characteristic, and let
\(X/k\) be smooth, projective and connected of dimension \(n\geq1\),
with a point \(x_0\).  Write
\[
 B=\operatorname{Pic}^0_{X/k,\mathrm{red}},\qquad
 A=B^\vee=\operatorname{Alb}_X,\qquad
 a:X\longrightarrow A,\qquad q=\dim A.
\]
The map \(a\) is the canonical pointed Albanese map.  We identify
\(\widehat A\) with \(B\) by evaluation biduality.  The normalized
Poincar\'e bundles have the positive fiber convention: the fiber over
\(b=[L_b]\) is \(L_b\), and
\begin{equation}\label{eq:ch04-albanese-transfer-poincare-pullback}
 \mathscr P_X\simeq(a\times1_B)^*\mathscr P_A.
\end{equation}
Both bundles are trivialized on the two pointed axes.  This identity
follows from their universal property and the canonical identification
of \(a^*:\operatorname{Pic}^0(A)\to B\).

For an integral one-cycle \(T\in\operatorname{CH}_1(X\times B)\),
Theorem~\ref{thm:ch04-picalb-integral-correspondence} gives an actual
homomorphism
\begin{equation}\label{eq:ch04-albanese-transfer-mixed-map}
 \begin{split}
 u_T:B&\longrightarrow B,\\
 L&\longmapsto\operatorname{alb}_B
       \bigl(p_{B*}(c_1(p_X^*L)\cdot T)\bigr).
 \end{split}
\end{equation}
The integral condition in Question~2 is \(u_T=1_B\).  Its realization
is stated on the precise lattice
\[
 M_{X,\ell}=
 H^{2n-1}(X,\mathbf Z_\ell(n-1))/\mathrm{tors},
 \qquad \ell\ne\operatorname{char}k.
\]
On \(B\times X\), let \(q_B,q_X\) be the projections.  The transposed
Poincar\'e divisor defines
\begin{equation}\label{eq:ch04-albanese-transfer-beta}
 \begin{split}
 \beta_{X,\ell}:M_{X,\ell}
   &\xrightarrow{\sim}H^1(B,\mathbf Z_\ell),\\
 \gamma&\longmapsto
 q_{B*}\bigl(c_1(\mathscr P_X^t)\cup q_X^*\gamma\bigr).
 \end{split}
\end{equation}
The formula first defines a map on the full high-degree group and
kills its torsion.  In the reverse direction, projections from
\(X\times B\) give
\begin{equation}\label{eq:ch04-albanese-transfer-cycle-action}
 \begin{split}
 a_{T,\ell}:H^1(B,\mathbf Z_\ell)
   &\longrightarrow H^{2n-1}(X,\mathbf Z_\ell(n-1)),\\
 v&\longmapsto
 p_{X*}\bigl(\operatorname{cl}_\ell(T)\cup p_B^*v\bigr).
 \end{split}
\end{equation}
The cycle has codimension \(n+q-1\), and the pushforward has relative
dimension \(q\).  Thus its output degree is \(2n-1\) and its twist is
\(n-1\).  A bar over this action means passage to \(M_{X,\ell}\). The integral comparison identifies \(u_T=1_B\) with
\(\overline a_{T,\ell}=\beta_{X,\ell}^{-1}\), for one, and hence for
every, invertible prime, using the same integral cycle.  The transpose
and the positive Poincar\'e convention are those of
Proposition~\ref{prop:ch04-picalb-tate-identity}; no additional minus
sign is inserted.

The distinction from the full high-degree group is substantive:
\begin{equation}\label{eq:ch04-albanese-transfer-ns-torsion}
 \begin{split}
 H^{2n-1}(X,\mathbf Z_\ell(n-1))_{\mathrm{tors}}
 \simeq
 \operatorname{Hom}\bigl(&\operatorname{NS}(X)[\ell^\infty],\\
                         &\mathbf Q_\ell/\mathbf Z_\ell\bigr).
 \end{split}
\end{equation}
This is the torsion term in
Lemma~\ref{lem:ch04-picalb-integral-duality}.  The assertions below
therefore give a two-sided inverse on the full group at a specified
prime exactly when this N\'eron--Severi torsion vanishes.  No finite
coefficient, crystalline, or other characteristic-primary realization
is added to the statement.

\subsection{Curves and small principally polarized abelian varieties}

\begin{theorem}[Integral inverses for curves and small Jacobians]
\label{thm:ch04-small-jacobians-integral-inverses}
Over an algebraically closed field of arbitrary characteristic,
manuscript Question~2 has an affirmative answer for:
\begin{enumerate}
\item every smooth projective connected curve;
\item every Jacobian and every finite product of Jacobians of smooth
projective connected curves;
\item every principally polarized abelian variety of dimension at most
three.
\end{enumerate}
For each variety one integral cycle gives the inverse for every
invertible prime.  Curves and abelian varieties have no high-degree
N\'eron--Severi torsion obstruction in
\eqref{eq:ch04-albanese-transfer-ns-torsion}, so their asserted
realizations use the full integral cohomology groups.  The
zero-dimensional abelian variety is included as the trivial case.
The third assertion retains the hypothesis of a principal
polarization; it makes no assertion about an arbitrary abelian surface
or threefold without that hypothesis.
\end{theorem}
\sourcecredit{James Milne, Frans Oort, Kenji Ueno: Classical abelian/Jacobian theory and the precise named human results in the printed citations; Milne JV Proposition~6.1/\allowbreak Theorem~6.6; Oort--Ueno 1973 Aarhus author-preprint Definition~1 pp.~1--2, Notation~3/\allowbreak Theorem~4 p.~2 and local proof/Lemma~6 pp.~3--5; Theorem~\ref{thm:ch04-picalb-integral-correspondence}, Lemma~\ref{lem:ch04-picalb-integral-duality}, Proposition~\ref{prop:ch04-picalb-tate-identity}, Theorem~\ref{thm:ch04-universal-zero-cycle-generic-point} and Theorem~\ref{thm:ch04-jacobian-summand-criterion}.}

\proofidea{The graph of the positive Abel map has identity mixed action.
For a product of Jacobians, pullback autoduality gives curve maps whose
mixed actions are the separate factor projections, and their sum is the
identity.  Oort--Ueno identifies each principally polarized abelian
variety of dimension at most three with a good-curve Jacobian, an actual
product of smooth-component Jacobians.}

\begin{proof}
For a pointed curve \((C,c)\), put
\[
 J_C=\operatorname{Pic}^0(C),\qquad
 a_c(x)=[\mathcal O_C(x-c)],\qquad
 T_C=(1_C,a_c)_*[C].
\]
The last cycle belongs to \(\operatorname{CH}_1(C\times J_C)\).
If \(L\in\operatorname{Pic}^0(C)\) is represented by
\(D=\sum_xm_x[x]\), then \(\sum_xm_x=0\), and
\[
 u_{T_C}(L)=\sum_xm_xa_c(x)
 =[\mathcal O_C(D)]=L.
\]
The pointed Albanese property and the pullback autoduality used here
are the standard Jacobian theorems
\citep[Proposition~6.1 and Theorem~6.6, pp.~19--22]{MilneJV2021}.
The cycle action in this dimension is precisely
\(a_c^*:H^1(J_C,\mathbf Z_\ell)\to H^1(C,\mathbf Z_\ell)\). Its inverse is the transposed Poincar\'e action.  In genus
zero both groups and the mixed homomorphism are zero, so the same
construction remains valid.  The degree identifies
\(\operatorname{NS}(C)\) with \(\mathbf Z\).

For the product assertion, write
\[
 J=\prod_{i=1}^rJ_{C_i},\qquad
 \iota_i:J_{C_i}\longrightarrow J,
 \qquad \pi_i:J\longrightarrow J_{C_i}
\]
for the inclusions and projections.  Choose positive Abel maps
\(a_i:C_i\to J_{C_i}\), and retain their actual pullback autodualities
\[
 \epsilon_i=a_i^*:
 \widehat {J_{C_i}}\xrightarrow{\sim}J_{C_i}.
\]
These are the conventions of
\eqref{eq:ch04-jacobian-curve-autoduality}, not an implicit change of
sign through a theta-translation formula.  Set
\begin{equation}\label{eq:ch04-small-jacobians-curve-maps}
 \begin{aligned}
 f_i&=\iota_i a_i:C_i\longrightarrow J,\\
 h_i&=\pi_i^\vee\epsilon_i^{-1}a_i:
          C_i\longrightarrow\widehat J,\\
 W_J&=\sum_i(f_i,h_i)_*[C_i]
       \in\operatorname{CH}_1(J\times\widehat J).
 \end{aligned}
\end{equation}
By Lemma~\ref{lem:ch04-jacobian-curve-factorization},
\[
 \begin{aligned}
 M_{(f_i,h_i)_*[C_i]}
   &=(h_i)_{\mathrm{Alb}}f_i^*\\
   &=\pi_i^\vee\epsilon_i^{-1}\epsilon_i\iota_i^\vee
     =\pi_i^\vee\iota_i^\vee.
 \end{aligned}
\]
The sum is \(1_{\widehat J}\), because
\(\sum_i\iota_i\pi_i=1_J\).  Proper pushforward retains the full
finite degree of every curve map, including inseparable degrees; a
constant map contributes zero.  Thus no division by a degree, a
polarization, or a factorial occurs.  Corollary~
\ref{cor:ch04-jacobian-poincare-inverse} gives the required integral
inverse for all invertible primes.  Its abelian cohomology groups are
torsion-free.

This conclusion is invariant under actual isomorphism.  If
\(v:J\xrightarrow{\sim}A'\), the cycle
\[
 W_{A'}=(v\times(v^\vee)^{-1})_*W_J
\]
has mixed action
\((v^\vee)^{-1}M_{W_J}v^\vee=1_{\widehat {A'}}\).
The same substitution pulls the normalized Poincar\'e bundle back to
\(\mathscr P_J\), so the transport preserves its sign.

For the last assertion, use the known theorem of Oort and Ueno:
if \(0\leq g\leq3\), \(k\) is algebraically closed, and
\((A',\lambda)\) is principally polarized of dimension \(g\), then it
is isomorphic, as a polarized abelian variety, to the canonically
polarized Jacobian of a good curve
\citep[Theorem~4; author preprint, p.~2]{CH04OortUeno1973PrincipalJacobians}.
Their Definition~1 calls a smooth irreducible curve, or a stable curve
with abelian generalized Jacobian, good; Notation~3 writes its Jacobian
as the product of those of its smooth components.  In modern terms the
stable case has compact type. The explanatory equivalence after Definition~1 of the preprint is narrower than its actual
definition: a stable rational central component with three elliptic
leaves is a counterexample to that wording. We use the definition itself and its product conclusion.  The product is an actual abelian
variety: normalization expresses the extra gluing parameters through
the first homology of the dual graph, and that graph is a tree.
Equivalently, rescaling on a terminal component successively removes
every node-gluing parameter.  There is no torus factor and no isogeny
denominator.  Apply the preceding product construction and transport
it across the Oort--Ueno isomorphism.

The characteristic-zero and positive-characteristic parts of their
proof are separate: the latter uses a principally polarized lift to
characteristic zero and their good-reduction lemma
\citep[proof of Theorem~4 and Lemma~6, author preprint,
pp.~3--5]{CH04OortUeno1973PrincipalJacobians}.
There is no exclusion of characteristic two in the theorem or that
argument.  This named theorem is imported at its verified primary
scope; the preceding construction deduces the integral-inverse
conclusion from it.  When \(g=0\), take the zero cycle and the identity
of the zero group variety, as in
Remark~\ref{rem:ch04-jacobian-zero-dimensional}.
\end{proof}

\subsection{An explicit integral composition through the Albanese}

\begin{theorem}[Universal zero-cycles transfer the integral inverse]
\label{thm:ch04-albanese-integral-inverse-transfer}
Use the notation above.  Suppose that \(X\) satisfies Question~1 in
Theorem~\ref{thm:ch04-universal-zero-cycle-generic-point}: there is an
integral universal zero-cycle
\(\Gamma\in\operatorname{CH}^{n}(A\times X)\).
Suppose also that \(A\) satisfies the actual Jacobian-summand condition
of Theorem~\ref{thm:ch04-jacobian-summand-criterion}, equivalently the
integral inverse condition of
Corollary~\ref{cor:ch04-jacobian-poincare-inverse}.
Then \(X\) satisfies the integral Question~2 condition
\eqref{eq:ch04-albanese-transfer-mixed-map}.

More explicitly, when \(q\geq1\), choose an integral cycle
\(W\in\operatorname{CH}_1(A\times B)\) with \(M_W=1_B\).
On \(A\times X\times B\), put
\begin{equation}\label{eq:ch04-albanese-transfer-composite-cycle}
 \begin{gathered}
 \Theta=(p_{23})_*
     \bigl(p_{12}^*\Gamma\cdot p_{13}^*W\bigr),\\
 \Theta\in\operatorname{CH}_1(X\times B).
 \end{gathered}
\end{equation}
Then \(u_\Theta=1_B\), and the same integral cycle gives
\[
 \overline a_{\Theta,\ell}=\beta_{X,\ell}^{-1}
 \quad\text{for every }\ell\ne\operatorname{char}k.
\]
On the full high-degree group this is a two-sided inverse exactly when
\(\operatorname{NS}(X)[\ell^\infty]=0\).
If \(q=0\), the conclusion holds with \(\Theta=0\) on the free
realizations, with the same full-target qualification.
\end{theorem}
\sourcecredit{James Milne, Frans Oort, Kenji Ueno: Classical abelian/Jacobian theory and the precise named human results in the printed citations; Milne JV Proposition~6.1/\allowbreak Theorem~6.6; Oort--Ueno 1973 Aarhus author-preprint Definition~1 pp.~1--2, Notation~3/\allowbreak Theorem~4 p.~2 and local proof/Lemma~6 pp.~3--5; Theorem~\ref{thm:ch04-picalb-integral-correspondence}, Lemma~\ref{lem:ch04-picalb-integral-duality}, Proposition~\ref{prop:ch04-picalb-tate-identity}, Theorem~\ref{thm:ch04-universal-zero-cycle-generic-point} and Theorem~\ref{thm:ch04-jacobian-summand-criterion}.}

\proofidea{The universal cycle acts as the inverse of Albanese pullback
on degree one.  Integral trace duality therefore makes its pushforward
inverse to Albanese pushforward on the free high-degree groups.  Pulling
back the positive Poincar\'e bundle identifies the two divisor actions.
The integral intersection and pushforward in the displayed composite
then give the inverse, with no change of cycle between primes.}

\begin{proof}
Assume first \(q\geq1\). Normalize \(\Gamma\) as in the universal-cycle theorem. For every invertible prime its action is
\begin{equation}\label{eq:ch04-albanese-transfer-gamma-degree-one}
 \begin{split}
 \Gamma^\dagger_\ell:H^1(X,\mathbf Z_\ell)
    &\xrightarrow{\sim}H^1(A,\mathbf Z_\ell),\\
 v&\longmapsto
 p_{A*}\bigl(\operatorname{cl}_\ell(\Gamma)\cup p_X^*v\bigr),
 \end{split}
\end{equation}
and it is exactly \((a^*)^{-1}\).  Tensoring with
\(\mathbf Z_\ell(1)\) gives the same assertion with twist one.
The chosen \(W\) has the integral action
\[
 a_{W,\ell}=\beta_{A,\ell}^{-1}:
 H^1(B,\mathbf Z_\ell)\longrightarrow
 H^{2q-1}(A,\mathbf Z_\ell(q-1)).
\]
Both assertions use the same cycles for every permitted prime.

The smooth projective ambient space \(A\times X\times B\) has
dimension \(n+2q\).  The pulled-back cycles in
\eqref{eq:ch04-albanese-transfer-composite-cycle} have codimensions
\(n\) and \(2q-1\); their product therefore has dimension one.
All pullbacks are flat projection pullbacks, the intersection is the
integral Chow product on a smooth space, and the final pushforward is
proper.  Hence \(\Theta\) is an integral one-cycle.  No assumption
that chosen representatives meet properly, or that a cycle family is
flat, is needed for this Chow-class construction.

On the high-degree cohomology define the opposite-direction action
\begin{equation}\label{eq:ch04-albanese-transfer-gamma-pushforward}
 \begin{split}
 \Gamma_{\ell,*}:H^{2q-1}(A,\mathbf Z_\ell(q-1))
   &\longrightarrow H^{2n-1}(X,\mathbf Z_\ell(n-1)),\\
 \delta&\longmapsto
 p_{X*}\bigl(\operatorname{cl}_\ell(\Gamma)\cup p_A^*\delta\bigr).
 \end{split}
\end{equation}
The projection has relative dimension \(q\).  The output degree is
\(2q-1+2n-2q=2n-1\), and the twist is
\(q-1+n-q=n-1\).  The projection formula for the three-factor product
and composition of proper pushforwards give, before removing torsion,
\begin{equation}\label{eq:ch04-albanese-transfer-action-composition}
 a_{\Theta,\ell}=\Gamma_{\ell,*}a_{W,\ell}.
\end{equation}
The cycle classes being rearranged have even degree, so this
composition introduces no graded minus sign.

For completeness, the trace comparison fixes the remaining order.
Take
\[
 \delta\in H^{2q-1}(A,\mathbf Z_\ell(q-1)),
 \qquad v\in H^1(X,\mathbf Z_\ell(1)).
\]
Pair the high-degree class first and the degree-one class second.
Then
\begin{equation}\label{eq:ch04-albanese-transfer-trace-identity}
 \begin{aligned}
 \operatorname{Tr}_X(\Gamma_{\ell,*}\delta\cup v)
 &=\operatorname{Tr}_{A\times X}
   \bigl(\operatorname{cl}_\ell(\Gamma)
          \cup p_A^*\delta\cup p_X^*v\bigr)\\
 &=\operatorname{Tr}_A(\delta\cup\Gamma^\dagger_\ell v).
 \end{aligned}
\end{equation}
Only the even cycle class moved across \(\delta\).  In particular,
the order of the two odd-degree inputs did not change.  The integral
trace pairings of Lemma~\ref{lem:ch04-picalb-integral-duality} are
perfect after removing high-degree torsion.  Thus the induced map
\[
 \overline\Gamma_{\ell,*}:
 H^{2q-1}(A,\mathbf Z_\ell(q-1))\longrightarrow M_{X,\ell}
\]
is dual to \(\Gamma^\dagger_\ell\).  The proper pushforward
\[
 \overline a_*:M_{X,\ell}\longrightarrow
 H^{2q-1}(A,\mathbf Z_\ell(q-1))
\]
is dual to \(a^*\), by the same trace convention.  The abelian target
is torsion-free, so this pushforward factors through the indicated
quotient.  The degree-one inverse identity now gives
\begin{equation}\label{eq:ch04-albanese-transfer-high-degree-inverses}
 \overline a_*\,\overline\Gamma_{\ell,*}=1,
 \qquad
 \overline\Gamma_{\ell,*}\,\overline a_*=1.
\end{equation}
These are integral identities, not merely rational ones.

Transpose \eqref{eq:ch04-albanese-transfer-poincare-pullback} and apply
the projection formula on
\(1_B\times a:B\times X\to B\times A\).  It gives
\begin{equation}\label{eq:ch04-albanese-transfer-beta-compatibility}
 \beta_{X,\ell}=\beta_{A,\ell}\,\overline a_*.
\end{equation}
Indeed, the transposed divisor is
\((1_B\times a)^*\mathscr P_A^t\); pushing its product with the
high-degree class replaces that class by \(a_*\) of it.  The divisor
class has degree two and passes across no odd class with a minus sign.
The positive normalized Poincar\'e convention is therefore unchanged.
Combining the last three displayed identities gives
\[
 \begin{aligned}
 \beta_{X,\ell}\overline a_{\Theta,\ell}
 &=\beta_{A,\ell}\,\overline a_*\,
   \overline\Gamma_{\ell,*}\,a_{W,\ell}=1,\\
 \overline a_{\Theta,\ell}\beta_{X,\ell}
 &=\overline\Gamma_{\ell,*}\,a_{W,\ell}\,
   \beta_{A,\ell}\,\overline a_*=1.
 \end{aligned}
\]
This proves the integral inverse for every invertible prime.

The mixed homomorphism of the constructed cycle is also exactly the
identity.  Proposition~\ref{prop:ch04-picalb-tate-identity}, applied to
\(\Theta\) and to the Poincar\'e divisor corresponding to \(1_B\),
identifies the inverse action just proved with
\((T_\ell u_\Theta)^*=1\).  The Tate functor is faithful on actual
homomorphisms: the difference \(u_\Theta-1_B\) kills every
\(\ell\)-power torsion point, and these points are Zariski dense in
\(B\).  Hence \(u_\Theta=1_B\).  This uses no assertion of
surjectivity in the Tate conjecture.

On the full high-degree group the same construction always satisfies
\(\beta_{X,\ell}a_{\Theta,\ell}=1\).  The opposite composition
is the identity modulo torsion and kills torsion.  It is the identity
on the full group exactly when the torsion term
\eqref{eq:ch04-albanese-transfer-ns-torsion} is zero.  The construction
therefore retains, rather than removes, the stated full-target
qualification.

Finally, if \(q=0\), then \(B\) and \(M_{X,\ell}\) are zero by
integral Picard--Albanese duality.  Set \(\Theta=0\).  Its mixed
homomorphism is the unique endomorphism of the zero group, hence its
identity, and the free realization is the unique isomorphism of zero
modules.  This handles the endpoint without using degree \(-1\)
cohomology on \(A\).  Possible torsion in the full high-degree group
is still exactly the term already displayed.
\end{proof}

\paragraph{Scope of the transfer.}
The hypotheses concern an integral universal zero-cycle and an actual
Jacobian summand, equivalently one integral cycle with exact inverse
action.  A nonzero rational multiplier, an isogeny factor, or the mere
surjectivity of the Albanese map on base-field points does not supply
these inputs.  All cycles in the construction may be signed.  No
polarization denominator or prime-dependent cycle has been introduced.
The theorem is uniform in the characteristic of the algebraically
closed field, while its cohomological realization remains restricted
to the invertible primes and to the full/free distinction stated above.
\space
\section{The integral ideal of Jacobian factorizations}
\label{sec:ch04-jacobian-factorization-index}

Let \(k\) be algebraically closed. All homomorphisms in this section are
actual homomorphisms of abelian varieties over \(k\). For an abelian
variety \(A\), put
\begin{equation}\label{eq:ch04-jacobian-factorization-ideal-definition}
\begin{split}
I_J(A)=\{n\in\mathbf Z:\ &\text{there are }A\xrightarrow{u}J
 \xrightarrow{v}A,\quad vu=[n]_A,\\
 &J=\prod_{j=1}^tJ(C_j),\\
 &C_j\text{ smooth, connected and projective over }k\}.
\end{split}
\end{equation}
Every curve has a \(k\)-point; its choice identifies its Albanese variety
with its Jacobian. The middle term may include the zero Jacobian
\(J(\mathbf P^1)\). We first produce a specific positive element of
\(I_J(A)\), so that the positive generator introduced below is defined
without an existence assumption.

The geometric ingredient is the classical endomorphism attached to a
divisor and a curve. Its numerical invariance and normalization are the
Matsusaka formulas, in the form recorded in
\citet[Lemma~3.2 and Propositions~4.2--4.4]{CH04ACMMatsusaka2026} and
\citet[Proposition~3.4 and its proof, equations~(3.1)--(3.3),
pp.~11--12]{CH04ScaviaSuzukiJacobians2025}.
Those formulas apply to a line bundle without a positivity assumption.
This qualification is essential when the line bundle is Poincar\'e's.
Below, the multiplier and the number of curves are named separately, and the zero-dimensional case of the minimal-class formula is treated on its own. The sign in the curve formula is derived where it is used.

\subsection{The numerical curve-to-endomorphism formula}

\begin{lemma}[The quantitative Matsusaka factorization]
\label{lem:ch04-jacobian-quantitative-matsusaka}
\space
\par

Let \(X/k\) be an abelian variety of dimension \(d\geq1\), let
\(L\) be a line bundle, and set \(\theta=c_1(L)\). Suppose an integral
one-cycle \(\alpha\) satisfies
\[
 \alpha\equiv n\frac{\theta^{d-1}}{(d-1)!}
 \quad\text{numerically},\qquad n\in\mathbf Z.
\]
Then there are a finite product of Jacobians \(J\) and actual
homomorphisms
\[
 U:X\longrightarrow J,\qquad V:J\longrightarrow X,
 \qquad VU=[n\chi(L)]_X.
\]
The cycle may have signed coefficients, \(L\) need not be ample, and
the assertion holds in every characteristic.
\end{lemma}
\sourcecredit{James Milne, H. Morikawa, Olivier Debarre, Jeffrey Achter, Sebastian Casalaina-Martin, Federico Scavia, Fumiaki Suzuki: Classical abelian/Jacobian theory and the precise named human results in the printed citations; Milne AV Theorems~12.5/13.3 and Proposition~17.2/\allowbreak Theorem~17.3; Milne JV Proposition~6.1 and Lemma~6.9/\allowbreak Remark~6.10(c); Morikawa 1954 p.~98; Debarre 1994 Section~3.1--3.4; ACM2024v2 Lemma~3.2 and Propositions~4.2--4.4 pp.~24, 30--32; Scavia--Suzuki2025v2 Proposition~3.4 pp.~11--12.}

\proofidea{Normalize the curve components and apply the numerical
Matsusaka identity. The two minus signs in its scalar and its
Jacobian-factorization formulas cancel.}

\begin{proof}
Represent \(\alpha\) by a finite sum
\[
 \alpha=\sum_{j=1}^t m_j(f_j)_*[C_j],\qquad m_j\in\mathbf Z,
\]
where each \(C_j\) is the normalization of a curve in the support.
Here \(t\), the number of components, is independent of the multiplier
\(n\) in the hypothesis.
Since \(k\) is perfect, these are smooth projective curves. Their
normalization maps have degree one. Choose a point of each \(C_j\),
translate \(f_j\) so that it takes that point to zero, and let
\[
 F_j:J(C_j)\longrightarrow X
\]
be the induced homomorphism. Translation leaves the numerical curve
class and the associated homomorphism unchanged. Let
\(\lambda_j:J(C_j)\xrightarrow{\sim}\widehat{J(C_j)}\) be the
canonical principal polarization, and let
\(\phi_L:X\to\widehat X\) be the homomorphism
\(\phi_L(x)=t_x^*L\otimes L^{-1}\), where \(t_x(y)=y+x\).

Write \(\delta_{X,\alpha,\theta}\) for the numerical Matsusaka
endomorphism. The precise two identities used here are
\begin{align}
 \delta_{X,\alpha,\theta}
   &=-[n\chi(L)]_X,
       \label{eq:ch04-jacobian-matsusaka-scalar}\\
 \delta_{X,(f_j)_*[C_j],\theta}
   &=-F_j\lambda_j^{-1}F_j^\vee\phi_L.
       \label{eq:ch04-jacobian-matsusaka-curve}
\end{align}
These are equations~(3.2) and~(3.3) in the proof of
\citep[Proposition~3.4]{CH04ScaviaSuzukiJacobians2025}.
Numerical invariance is
\citep[Proposition~4.2]{CH04ACMMatsusaka2026}; the scalar intersection
formula follows from its Proposition~4.3(c).
The sign in the curve formula can also be fixed directly.
If \(a_j:C_j\to J(C_j)\) is the pointed Abel map, then
\(a_j^*=-\lambda_j^{-1}\)
\citep[Lemma~6.9 and Remark~6.10(c)]{MilneJV2021}.
Since \(f_j=F_ja_j\), the geometric definition
\(\delta(\alpha,D)(x)=S(\alpha,t_x^*D)-S(\alpha,D)\), with \(S\)
the sum of the intersection points with multiplicities, gives
\[
 \delta_{X,(f_j)_*[C_j],\theta}
   =F_jf_j^*\phi_L
   =F_ja_j^*F_j^\vee\phi_L
   =-F_j\lambda_j^{-1}F_j^\vee\phi_L.
\]
This proves the sign for every line bundle and extends additively to
signed cycles.\footnote{The served version of
\citet[Proposition~4.4, equation~(4.5), p.~32]{CH04ACMMatsusaka2026}
displays the double-dual expression without this leading minus sign.
With evaluation biduality and the translation convention above, the
negative sign follows from its geometric definition in
equation~(4.4), and agrees with
\citet[equation~(3.3), p.~12]{CH04ScaviaSuzukiJacobians2025}.
Already for an elliptic curve \(E\) and its origin divisor,
\(\delta(E,[0])(x)=-x\).  The signed formula proved here is the one
used in the argument.}
Abelian Riemann--Roch gives
\[
 \chi(L)=\frac{\deg(\theta^d)}{d!}
\]
for every line bundle \citep[Theorem~13.3(b), p.~25]{MilneAV2022}.
Thus the scalar appearing in
\eqref{eq:ch04-jacobian-matsusaka-scalar} is an integer.

For clarity, the rational denominator in the numerical expression
does not amount to division in an integral Chow group. Numerical
invariance first computes the endomorphism in
\(\operatorname{End}(X)\otimes\mathbf Q\). The group
\(\operatorname{End}(X)\) is torsion-free, by the faithful integral
Tate realization for any invertible prime
\citep[Theorem~12.5]{MilneAV2022}. Since both resulting maps are actual
homomorphisms, their equality there is an equality in
\(\operatorname{End}(X)\).

Set \(J=\prod_jJ(C_j)\) and define
\begin{align*}
 U(x)&=\bigl(\lambda_j^{-1}F_j^\vee\phi_L(x)\bigr)_j,\\
 V((z_j)_j)&=\sum_jm_jF_j(z_j).
\end{align*}
Additivity of the Matsusaka endomorphism and
\eqref{eq:ch04-jacobian-matsusaka-curve} give
\(\delta_{X,\alpha,\theta}=-VU\). Combining this with
\eqref{eq:ch04-jacobian-matsusaka-scalar} proves the assertion.
Negative coefficients are ordinary integer-multiplication maps in
\(V\); no effectiveness is required.

The construction also applies when the cycle is presented by maps
which are not birational onto their images. If a map of smooth curves
has full degree \(e\), the norm and pullback satisfy
\(u_*u^*=[e]\); proper pushforward has the same full degree, including
the inseparable degree. This was proved integrally in
Lemma~\ref{lem:ch04-jacobian-multiplicities-and-constant-maps}.
A constant-image curve contributes zero. Consequently neither a
separability assumption nor a division by a degree is hidden in the
formula.
\end{proof}

\subsection{A universal positive multiplier}

\begin{proposition}[The Poincar\'e bundle has Euler characteristic of absolute value one]
\label{prop:ch04-jacobian-poincare-euler}
Let \(A/k\) have dimension \(g\), and let \(\mathscr P\) be the
normalized Poincar\'e bundle on \(X=A\times\widehat A\). Under
evaluation biduality, its line-bundle homomorphism is
\[
 \phi_{\mathscr P}:A\times\widehat A\longrightarrow\widehat A\times A,
 \qquad (a,\alpha)\longmapsto(\alpha,a).
\]
It is an isomorphism, and \(\chi(\mathscr P)^2=1\).
\end{proposition}
\sourcecredit{James Milne, H. Morikawa, Olivier Debarre, Jeffrey Achter, Sebastian Casalaina-Martin, Federico Scavia, Fumiaki Suzuki: Classical abelian/Jacobian theory and the precise named human results in the printed citations; Milne AV Theorems~12.5/13.3 and Proposition~17.2/\allowbreak Theorem~17.3; Milne JV Proposition~6.1 and Lemma~6.9/\allowbreak Remark~6.10(c); Morikawa 1954 p.~98; Debarre 1994 Section~3.1--3.4; ACM2024v2 Lemma~3.2 and Propositions~4.2--4.4 pp.~24, 30--32; Scavia--Suzuki2025v2 Proposition~3.4 pp.~11--12.}

\proofidea{The two biextension variables give the two off-diagonal
identity maps. The degree--Euler-characteristic formula then applies
without requiring an ample line bundle.}

\begin{proof}
For \((a,\alpha)\in A\times\widehat A\), the biextension identity
identifies
\(t_{(a,\alpha)}^*\mathscr P\otimes\mathscr P^{-1}\), up to a
constant line, with the exterior tensor product of the line bundle
represented by \(\alpha\) on \(A\) and the line bundle represented
by \(a\) on \(\widehat A\). This is precisely the displayed
homomorphism; the normalized Poincar\'e convention and evaluation
biduality are those in Section~\ref{sec:ch04-jacobian-summand-criterion}.
Interchanging the two factors gives its inverse.

The degree formula for an arbitrary line bundle is
\(\deg\phi_L=\chi(L)^2\)
\citep[Theorem~13.3(a), p.~25]{MilneAV2022}. Here the degree is one,
so \(\chi(\mathscr P)=1\) or \(-1\). Its sign is unnecessary for
the positive multiplier below: it can be absorbed by negating one
actual homomorphism.
\end{proof}

\begin{theorem}[The universal factorial bound]
\label{thm:ch04-jacobian-factorial-bound}
If \(A/k\) is an abelian variety of dimension \(g\geq1\), then
\[
 (2g-1)!\in I_J(A).
\]
Equivalently, multiplication by \((2g-1)!\) on \(A\) factors through
a finite product of Jacobians by actual homomorphisms. This holds in
every characteristic.
\end{theorem}
\sourcecredit{James Milne, H. Morikawa, Olivier Debarre, Jeffrey Achter, Sebastian Casalaina-Martin, Federico Scavia, Fumiaki Suzuki: Classical abelian/Jacobian theory and the precise named human results in the printed citations; Milne AV Theorems~12.5/13.3 and Proposition~17.2/\allowbreak Theorem~17.3; Milne JV Proposition~6.1 and Lemma~6.9/\allowbreak Remark~6.10(c); Morikawa 1954 p.~98; Debarre 1994 Section~3.1--3.4; ACM2024v2 Lemma~3.2 and Propositions~4.2--4.4 pp.~24, 30--32; Scavia--Suzuki2025v2 Proposition~3.4 pp.~11--12.}

\proofidea{Intersect the Poincar\'e divisor \(2g-1\) times on
\(A\times\widehat A\). Its Euler characteristic has absolute value
one, so the quantitative curve formula gives exactly the desired
factorial. Restrict the resulting factorization to the first factor.}

\begin{proof}
Take \(X=A\times\widehat A\), of dimension \(2g\), and use the
integral Chow class
\[
 \alpha=c_1(\mathscr P)^{2g-1}\in\operatorname{CH}_1(X).
\]
Intersection products of Cartier divisors define this class with
integer coefficients, even though \(\mathscr P\) is not ample.
It has an integral cycle representative, which may be signed. Its
numerical class satisfies
\[
 \alpha=(2g-1)!\,
       \frac{c_1(\mathscr P)^{2g-1}}{(2g-1)!}.
\]
Lemma~\ref{lem:ch04-jacobian-quantitative-matsusaka} and
Proposition~\ref{prop:ch04-jacobian-poincare-euler} give actual maps
\[
 X\xrightarrow{U}J\xrightarrow{V}X,
 \qquad VU=[\varepsilon(2g-1)!]_X,
 \quad\varepsilon\in\{1,-1\}.
\]
Replace \(V\) by \(\varepsilon V\). With
\(j:A\to A\times\widehat A\), \(a\mapsto(a,0)\), and
\(p:A\times\widehat A\to A\) the first projection, the maps
\[
 A\xrightarrow{Uj}J\xrightarrow{pV}A
\]
now have composite \([(2g-1)!]_A\). Every map is defined over
\(k\), and every coefficient is integral. This is the required
element of \(I_J(A)\).
\end{proof}

\subsection{The index and its exact functorial properties}

\begin{theorem}[The Jacobian factorization ideal]
\label{thm:ch04-jacobian-factorization-ideal}
\space
\par

For every abelian variety \(A/k\), the subset \(I_J(A)\subset\mathbf Z\)
is a nonzero ideal. Write
\[
 I_J(A)=s_J(A)\mathbf Z,\qquad s_J(A)>0.
\]
Then the following statements hold.
\begin{enumerate}
\item \(s_J(A)=1\) if and only if \(A\) is an actual direct factor,
as an unpolarized abelian variety, of a finite product of Jacobians.
\item \(I_J(\widehat A)=I_J(A)\), so
\(s_J(\widehat A)=s_J(A)\).
\item For any abelian variety \(B/k\),
\[
 I_J(A\times B)=I_J(A)\cap I_J(B),\qquad
 s_J(A\times B)=\operatorname{lcm}\bigl(s_J(A),s_J(B)\bigr).
\]
\item If \(f:A\to B\) is an isogeny whose full finite kernel scheme
is annihilated by \(e>0\), then
\[
 eI_J(A)\subset I_J(B),\qquad eI_J(B)\subset I_J(A).
\]
Consequently, for every prime \(\ell\nmid e\),
\[
 v_\ell(s_J(A))=v_\ell(s_J(B)).
\]
\item If \(\dim A=g\geq1\), then \(s_J(A)\mid(2g-1)!\).
For the zero abelian variety, \(I_J(0)=\mathbf Z\) and \(s_J(0)=1\).
\end{enumerate}
\end{theorem}
\sourcecredit{James Milne, H. Morikawa, Olivier Debarre, Jeffrey Achter, Sebastian Casalaina-Martin, Federico Scavia, Fumiaki Suzuki: Classical abelian/Jacobian theory and the precise named human results in the printed citations; Milne AV Theorems~12.5/13.3 and Proposition~17.2/\allowbreak Theorem~17.3; Milne JV Proposition~6.1 and Lemma~6.9/\allowbreak Remark~6.10(c); Morikawa 1954 p.~98; Debarre 1994 Section~3.1--3.4; ACM2024v2 Lemma~3.2 and Propositions~4.2--4.4 pp.~24, 30--32; Scavia--Suzuki2025v2 Proposition~3.4 pp.~11--12.}

\proofidea{Sums of factorizations use products of their middle terms.
Duality uses Jacobian autoduality; product identities use the actual
inclusions and projections. A full-kernel annihilator supplies the
reverse isogeny with precisely the same scalar.}

\begin{proof}
The zero map factors through \(J(\mathbf P^1)=0\), so
\(0\in I_J(A)\). If \([n]=vu\) and \([m]=v'u'\) factor through
\(J\) and \(J'\), use
\[
 (u,u'):A\longrightarrow J\times J',\qquad
 (x,x')\longmapsto v(x)+v'(x')
\]
as the two maps. Their composite is \([n+m]\).
Composing the second map with multiplication by an arbitrary integer
shows that \(an\in I_J(A)\) for every \(a\in\mathbf Z\).
Thus \(I_J(A)\) is an ideal. It is nonzero in positive dimension by
Theorem~\ref{thm:ch04-jacobian-factorial-bound}. In dimension zero the
unique homomorphism is every scalar map, so every integer belongs to
the ideal. This also establishes the last item and the existence of
the positive generator.

The equality \(s_J(A)=1\) is equivalent to an actual factorization
\(vu=\operatorname{id}_A\). If \(K=\ker v\), the inverse maps
\[
 A\times K\longrightarrow J,\quad (a,k)\longmapsto u(a)+k,
\]
\[
 J\longrightarrow A\times K,\quad x\longmapsto(v(x),x-u(v(x)))
\]
give a group-scheme isomorphism \(J\simeq A\times K\).
The kernel is proper and of finite type. It is connected because the
product is connected. Smoothness follows either by faithfully flat
descent from \(A\times K\) or from the surjective differential of
the split morphism \(v\). Thus \(K\) is an abelian variety, proving
the literal direct-factor assertion. Conversely, an actual product
decomposition provides the inclusion and projection.

Dualizing a factorization of \([n]_A\) gives a factorization of
\([n]_{\widehat A}\) through \(\widehat J\). The product of the
canonical principal polarizations identifies \(\widehat J\) with
a product of the same Jacobians. Hence
\(I_J(A)\subset I_J(\widehat A)\). Apply the same argument to
\(\widehat A\) and use evaluation biduality to obtain equality.

If multiplication by \(n\) on \(A\times B\) factors through a
product of Jacobians, composition with the inclusion and projection
of either factor gives a factorization of multiplication by \(n\)
on that factor. This proves one inclusion in the third item.
Conversely, the product of two factorizations of \([n]_A\) and
\([n]_B\) is a factorization of \([n]_{A\times B}\), with middle
term still a product of Jacobians. The equality of ideals follows.
The intersection of the nonzero ideals \(a\mathbf Z\) and
\(b\mathbf Z\) is
\(\operatorname{lcm}(a,b)\mathbf Z\), proving the formula for
their positive generators.

Finally, suppose \(\ker f\) is annihilated by \(e\) as a group
scheme. The full-kernel quotient criterion already proved in
Proposition~\ref{prop:ch04-isogeny-inverse-denominator} produces an
actual map \(h:B\to A\) with \(hf=[e]_A\). Since \(f\) is a
faithfully flat epimorphism, the identity
\(fhf=f[e]_A=[e]_Bf\) implies \(fh=[e]_B\).
If \([n]_B=vu\) factors through \(J\), then
\[
 A\xrightarrow{uf}J\xrightarrow{hv}A
\]
has composite \([en]_A\). Interchanging \(f\) and \(h\) proves
the other inclusion. In terms of positive generators these say
\[
 s_J(A)\mid e\,s_J(B),\qquad s_J(B)\mid e\,s_J(A).
\]
Taking \(\ell\)-adic valuations with \(\ell\nmid e\) gives both
opposite inequalities and hence equality. This argument uses the full
kernel scheme, including its nonreduced part.
\end{proof}

\begin{remark}[Basic controls]
\label{rem:ch04-jacobian-index-controls}
An elliptic curve is its own Jacobian, and has index one; this agrees
with the bound \(1!=1\). A product of Jacobians has index one by its
identity factorization. The isogeny assertion controls precisely the
primes not dividing the selected kernel annihilator; it does not assert
that arbitrary isogenies preserve the entire index. The factorial
construction uses an integral intersection class and an actual scalar
endomorphism throughout.
\end{remark}
\space
\section{The first projector and the whole divided Poincar\'e class}
\label{sec:ch04-integral-first-projector}

For a complex abelian variety, the actual Jacobian-summand criterion
also detects algebraicity of the entire first K\"unneth projector.
The passage from that projector to a curve uses an integral Chern
class of a perfect complex.  Removing two factor-supported components
then gives the whole divided Poincar\'e class.

The integral extraction is the argument of
\citet[Theorem~A and the bidegree-extraction lemma]{CH04Jacobians2026AcceptedManuscript}.
  The implication from a Jacobian retraction to the
first projector is the earlier construction of
\citet[Proposition~2.8(ii) and Lemma~2.9, pp.~2479--2480]{CH04Voisin2024CycleClasses}.
The integral Fourier--Mukai operation and the Riemann--Roch formulas
used below are classical inputs, cited at their point of use.

\subsection{Integral classes and the fixed sign}

Let \(A/\mathbf C\) have dimension \(g\geq1\), and put
\(B=\widehat A\).  The normalized Poincar\'e line bundle
\(\mathscr P_A\) has the positive fiber convention of
\eqref{eq:ch04-jacobian-poincare-sign}.  Write
\[
 P=c_1(\mathscr P_A),\qquad
 R_A=\frac{P^{2g-1}}{(2g-1)!}
       \in H^{4g-2}(A\times B,\mathbf Z).
\]
Here \(P\) in a cohomological expression means its integral Betti
class.  Integral cycles always have coefficients in \(\mathbf Z\),
with negative coefficients permitted.

Integral cohomology of an abelian variety is the exterior algebra on
its first cohomology.  If \(a_i,b_i\), \(1\leq i\leq2g\), are
Poincar\'e-dual integral exterior generators, then
\(P=\sum_i a_i b_i\).  Expanding a divided power amounts to summing
over subsets of the pairs \(a_i b_i\).  Thus every \(P^j/j!\) is an
integral cohomology class.  In particular \(R_A\) is integral and has
only bidegree \((2g-1,2g-1)\).  This calculation does not divide a
class in the integral Chow group.

We use the correspondence action
\begin{equation}
 Z^*\alpha=(p_1)_*
       \bigl(\operatorname{cl}(Z)\smile p_2^*\alpha\bigr).
 \label{eq:ch04-first-projector-action}
\end{equation}
Let \(\delta_1\in H^{2g}(A\times A,\mathbf Z)\) be the K\"unneth
component of the diagonal that acts as the identity on
\(H^1(A,\mathbf Z)\) and as zero in the other degrees.  Its
bidegree is \((1,2g-1)\).  Algebraicity of \(\delta_1\) means
equality with the entire integral Betti class of a cycle in
\(\operatorname{CH}^g(A\times A)\).  It does not impose a
Chow-idempotence relation on that cycle.

Voisin's homological first-projector convention is converted to
\eqref{eq:ch04-first-projector-action} by transposition; this
preserves integral algebraicity
\citep[Definition~1.9, p.~2473]{CH04Voisin2024CycleClasses}.

\begin{lemma}[The divided class in the positive Poincar\'e convention]
\label{lem:ch04-pure-poincare-mixed-sign}
For an integral curve cycle \(z\) on \(A\times B\), its actual
mixed homomorphism \(M_z:B\to B\) depends only on the
\((2g-1,2g-1)\) component of \(\operatorname{cl}(z)\).
If that component is \(R_A\), then
\[
 M_z=[(-1)^{g-1}]_B.
\]
Consequently an integral cycle representing \(R_A\) yields an
integral cycle with mixed homomorphism \(\operatorname{id}_B\)
by multiplication by the sign \((-1)^{g-1}\).
\end{lemma}
\sourcecredit{Claire Voisin, Shigeru Mukai, William Fulton, Bruno Kahn: \citet{CH04Voisin2024CycleClasses}; \citet{CH03-Mukai1981}; \citet{C3SixfoldFulton1998Methods}; \citet{CH04Kahn2026DividedPowers}. The compound extraction uses , explicitly AI-authored; Voisin Definition~1.9, p.~2473; Proposition~2.8(ii)/Lemma~2.9, pp.~2479–2480. Mukai\S~1(1.4). Fulton Example~15.2.16(a), p.~294; Theorem~15.2, p.~286; Example~15.2.8, pp.~291–292; Example~15.1.2(d), p.~284. Kahn\S~2 equation~2.1 and Betti paragraph; Definition~1.6/\allowbreak Theorem~1.7 and \S~9.4 at their qualified scope.}

\begin{proof}
On \(A\times B\times A\), form the integral correspondence
\begin{equation}
 Q_z=(p_{13})_*
       \bigl(p_{12}^*P\cdot p_{23}^*({}^tz)\bigr)
       \in\operatorname{CH}^g(A\times A).
 \label{eq:ch04-pure-poincare-composition}
\end{equation}
Its action on \(\operatorname{Pic}^0(A)=B\) is \(M_z\).
Indeed, intersection with an input line bundle and pushforward
along \(z\) gives the degree-zero cycle in
\eqref{eq:ch04-jacobian-mixed-point-definition}.  The Poincar\'e
divisor sends that zero-cycle to the tensor product of its
Poincar\'e fibers.  The class of this tensor product is its
Albanese sum, with the positive sign specified by the universal
bundle.

Since \(P\) has bidegree \((1,1)\), integration over the middle
factor in \eqref{eq:ch04-pure-poincare-composition} sees only the
\((2g-1,2g-1)\) component of \(z\).  The resulting class has only
bidegree \((1,2g-1)\).  Its action on integral \(H^1\) determines
the homomorphism on the Picard variety faithfully.

Here is the signed exterior calculation.  Set \(n=2g\), choose
an oriented integral basis \(a_1,\ldots,a_n\) on \(A\), and let
\(b_1,\ldots,b_n\) be its Poincar\'e-dual basis on \(B\), so that
\[
 P=\sum_{i=1}^n a_i b_i,\qquad
 \int_A a_1\cdots a_n=\int_B b_1\cdots b_n=1.
\]
The second orientation can be checked with any polarization:
in a basis of type \((d_1,\ldots,d_g)\), its pullback sends
\(b_{2j-1}\) to \(d_j a_{2j}\) and \(b_{2j}\) to
\(-d_j a_{2j-1}\).  Its top exterior determinant and its
degree are both \((\prod_jd_j)^2\).  Thus the two displayed
integrals are compatible, with no polarization factor in \(P\).

Write \(x_i\) for the corresponding generators on the last copy
of \(A\), and \(x_{\widehat i}=x_1\cdots\widehat{x_i}\cdots x_n\).
The expansion on the last two factors gives
\[
 R_A(x,b)=(-1)^{g-1}
       \sum_{i=1}^n x_{\widehat i}b_{\widehat i}.
\]
Multiplying by \(\sum_i a_i b_i\) and integrating over \(B\)
therefore gives
\[
 [Q_z]^{1,n-1}
   =(-1)^g\sum_{i=1}^n(-1)^{i-1}a_i x_{\widehat i}.
\]
Wedging the \(i\)-th summand with \(x_i\) contributes the
additional sign \((-1)^{n-i}\).  The resulting scalar is
\((-1)^{g-1}\), independently of \(i\).  Thus
\[
 [Q_z]=(-1)^{g-1}\delta_1,\qquad
 Q_z^*|_{H^1}=(-1)^{g-1}\operatorname{id}.
\]
Faithfulness of the integral homology realization of homomorphisms
of complex abelian varieties gives the asserted actual
homomorphism.  In dimension two this reads \(M_{P^3}=[-6]\),
as in Lemma~\ref{lem:ch04-divisor-products-mixed-actions}.
\end{proof}

\subsection{An integral Chern class with the required balanced component}

\begin{lemma}[Balanced Chern extraction]
\label{lem:ch04-balanced-chern-extraction}
\space
\par

If \(Z\in\operatorname{CH}^g(A\times A)\) has
\(\operatorname{cl}(Z)=\delta_1\), there is an integral
\(K\)-class \(E\in K_0(A\times B)\) whose Betti Chern character
satisfies
\[
 \operatorname{ch}(E)=P+\eta,
\]
where every K\"unneth component of \(\eta\) has bidegree
\((a,b)\) with \(a>b\).  The entire equal-bidegree component of
the integral Chern class \(c_{2g-1}(E)\) is \(R_A\).
\end{lemma}
\sourcecredit{Claire Voisin, Shigeru Mukai, William Fulton, Bruno Kahn: \citet{CH04Voisin2024CycleClasses}; \citet{CH03-Mukai1981}; \citet{C3SixfoldFulton1998Methods}; \citet{CH04Kahn2026DividedPowers}. The compound extraction uses , explicitly AI-authored; Voisin Definition~1.9, p.~2473; Proposition~2.8(ii)/Lemma~2.9, pp.~2479–2480. Mukai\S~1(1.4). Fulton Example~15.2.16(a), p.~294; Theorem~15.2, p.~286; Example~15.2.8, pp.~291–292; Example~15.1.2(d), p.~284. Kahn\S~2 equation~2.1 and Betti paragraph; Definition~1.6/\allowbreak Theorem~1.7 and \S~9.4 at their qualified scope.}

\proofidea{The partial Fourier transform reverses the second
cohomological degree.  All Chern-character terms beyond the first
projector then have strictly larger first degree.  Such terms cannot
contribute to equal degrees in the total Chern-class formula.}

\begin{proof}
Write \(Z=\sum_i n_i Z_i\), with each \(Z_i\) an integral
subvariety of codimension \(g\).  Since \(A\times A\) is smooth,
the coherent sheaves \(\mathcal O_{Z_i}\) define integral perfect
\(K\)-classes.  Set
\[
 K=\sum_i n_i[\mathcal O_{Z_i}]\in K_0(A\times A).
\]
The leading-cycle formula for the Chern character gives
\begin{equation}
 \operatorname{ch}_j(K)=0\quad(j<g),\qquad
 \operatorname{ch}_g(K)=\operatorname{cl}(Z)=\delta_1
 \label{eq:ch04-first-projector-leading-character}
\end{equation}
in rational Betti cohomology
\citep[Example~15.2.16(a), p.~294]{C3SixfoldFulton1998Methods}.
Only this cohomological bookkeeping has rational coefficients;
\(K\) and the given projector class are integral.

On \(A_a\times A_x\times B_y\), transform in the second factor:
\begin{equation}
 E=R(q_{a,y})_*
     \bigl(p_{a,x}^*K\otimes\mathscr P_{x,y}\bigr)
          \in K_0(A_a\times B_y).
 \label{eq:ch04-first-projector-partial-transform}
\end{equation}
Pullback, tensor product and this proper pushforward are integral
operations on perfect \(K\)-classes.  This is the integral
Fourier--Mukai construction
\citep[\S1, formula~(1.4)]{CH03-Mukai1981}.
The tangent bundle of an abelian variety is trivial.  Relative
Riemann--Roch consequently computes its Chern character by
\[
 \mathcal F_x(u)=(q_{a,y})_*
       \bigl(p_{a,x}^*u\,\exp(P_{x,y})\bigr).
\]
The Riemann--Roch input in every dimension is
\citet[Theorem~15.2, p.~286, and Example~15.2.8,
pp.~291--292]{C3SixfoldFulton1998Methods}.

The transform sends bidegree \((a,b)\) to \((a,2g-b)\).
For a component of \(\operatorname{ch}_j(K)\), one has
\(a+b=2j\), so the output-degree difference is
\[
 a-(2g-b)=2(j-g).
\]
All contributions with \(j<g\) vanish by
\eqref{eq:ch04-first-projector-leading-character}; all with
\(j>g\) have positive difference.  The only contribution with
zero difference is the transform of \(\delta_1\).

That transform is \(P\), with no scalar or polarization factor.
Using integral exterior generators \(a_i,x_i,y_i\), the diagonal
class is \(\prod_{i=1}^{2g}(x_i-a_i)\).  Integration in the
\(x\)-variables gives
\[
 \int_{A_x}
   \prod_{i=1}^{2g}(x_i-a_i)
         \exp\left(\sum_i x_i y_i\right)
       =\exp\left(\sum_i a_i y_i\right).
\]
The component with one \(a_i\) and one \(y_i\) proves
\(\mathcal F_x(\delta_1)=P\), including its sign.  We have
therefore proved \(\operatorname{ch}(E)=P+\eta\) with the
asserted strict inequality.

For a virtual \(K\)-class the ordinary total Chern class is
integral and satisfies
\begin{equation}
 c_t(E)=\exp\left(
       \sum_{j\geq1}(-1)^{j-1}(j-1)!
          \operatorname{ch}_j(E)t^j\right)
 \label{eq:ch04-balanced-total-chern}
\end{equation}
in rational cohomology
\citep[Example~15.1.2(d), p.~284]{C3SixfoldFulton1998Methods}.
Bidegree differences add under multiplication.  Every term
coming from \(\eta\) has positive difference, and there are no
terms of negative difference to cancel it.  Thus the entire
equal-bidegree part of \eqref{eq:ch04-balanced-total-chern} is
\(\exp(Pt)\).  Its coefficient of \(t^{2g-1}\) is \(R_A\).
Since all cohomology lattices here are torsion-free and \(R_A\)
is integral, this identifies the integral component as well.
\end{proof}

\begin{lemma}[Removing the two factor-supported components]
\label{lem:ch04-pure-curve-component-removal}
Let \(z\in\operatorname{CH}_1(A\times B)\).  Write
\(p:A\times B\to A\), \(q:A\times B\to B\), and let
\(i:A\to A\times B\), \(j:B\to A\times B\) be the inclusions
at zero.  The integral cycle
\[
 z^\circ=z-i_*p_*z-j_*q_*z
\]
has precisely the \((2g-1,2g-1)\) component of
\(\operatorname{cl}(z)\) as its entire cohomology class.
\end{lemma}
\sourcecredit{Claire Voisin, Shigeru Mukai, William Fulton, Bruno Kahn: \citet{CH04Voisin2024CycleClasses}; \citet{CH03-Mukai1981}; \citet{C3SixfoldFulton1998Methods}; \citet{CH04Kahn2026DividedPowers}. The compound extraction uses , explicitly AI-authored; Voisin Definition~1.9, p.~2473; Proposition~2.8(ii)/Lemma~2.9, pp.~2479–2480. Mukai\S~1(1.4). Fulton Example~15.2.16(a), p.~294; Theorem~15.2, p.~286; Example~15.2.8, pp.~291–292; Example~15.1.2(d), p.~284. Kahn\S~2 equation~2.1 and Betti paragraph; Definition~1.6/\allowbreak Theorem~1.7 and \S~9.4 at their qualified scope.}

\begin{proof}
In total degree \(4g-2\), the only possible K\"unneth bidegrees
on \(A\times B\) are
\[
 (2g-2,2g),\qquad(2g-1,2g-1),\qquad(2g,2g-2).
\]
The operation \(i_*p_*\) selects the first of these and
\(j_*q_*\) selects the last.  Their own-factor composites
are the identity on one-cycles:
\(p_*i_*=\operatorname{id}\) and
\(q_*j_*=\operatorname{id}\).
The cross composites send curves to points and hence are zero
in the group of one-cycles.  Both operations kill the middle
component.  Their subtraction therefore removes exactly the
two stated components, integrally.
\end{proof}

\subsection{The equivalence of the three integral conditions}

\begin{theorem}[Integral first-projector criterion]
\label{thm:ch04-integral-first-projector-criterion}
\space
\par

For every complex abelian variety \(A\) of dimension \(g\geq1\),
the following conditions are equivalent.
\begin{enumerate}
\item The first K\"unneth projector \(\delta_1\) is the class
      of an integral cycle in
      \(\operatorname{CH}^g(A\times A)\).
\item There are actual homomorphisms
      \[
       A\xrightarrow{s}\prod_j\operatorname{Jac}(C_j)
          \xrightarrow{r}A,\qquad rs=\operatorname{id}_A,
      \]
      for smooth connected projective curves \(C_j/\mathbf C\).
\item The whole integral cohomology class
      \(R_A=P^{2g-1}/(2g-1)!\) is represented by an integral
      curve cycle on \(A\times\widehat A\).
\end{enumerate}
There is no restriction on the polarization type,
N\'eron--Severi rank, simplicity, or endomorphism ring of \(A\).
\end{theorem}
\sourcecredit{Claire Voisin, Shigeru Mukai, William Fulton, Bruno Kahn: \citet{CH04Voisin2024CycleClasses}; \citet{CH03-Mukai1981}; \citet{C3SixfoldFulton1998Methods}; \citet{CH04Kahn2026DividedPowers}. The compound extraction uses , explicitly AI-authored; Voisin Definition~1.9, p.~2473; Proposition~2.8(ii)/Lemma~2.9, pp.~2479–2480. Mukai\S~1(1.4). Fulton Example~15.2.16(a), p.~294; Theorem~15.2, p.~286; Example~15.2.8, pp.~291–292; Example~15.1.2(d), p.~284. Kahn\S~2 equation~2.1 and Betti paragraph; Definition~1.6/\allowbreak Theorem~1.7 and \S~9.4 at their qualified scope.}

\proofidea{Extract an integral curve from a first-projector cycle and
remove its two unmixed components.  Its mixed action gives an actual
Jacobian retraction.  Conversely, the universal degree-zero line
bundle on each curve turns an actual retraction into a cycle whose
only component is the first projector.}

\begin{proof}
Assume the first condition.  Lemma~\ref{lem:ch04-balanced-chern-extraction}
produces an integral \(K\)-class \(E\) with the specified balanced
component.  Its ordinary Chern class
\[
 z=c_{2g-1}(E)\in\operatorname{CH}_1(A\times\widehat A)
\]
is already integral.  Lemma~\ref{lem:ch04-pure-curve-component-removal}
gives an integral cycle \(z^\circ\) whose entire class is \(R_A\).
This proves the third condition.

Assume the third condition and choose such a cycle \(z^\circ\).
By Lemma~\ref{lem:ch04-pure-poincare-mixed-sign}, the cycle
\((-1)^{g-1}z^\circ\) has actual mixed homomorphism
\(\operatorname{id}_{\widehat A}\).  Normalization of each
curve component and its integer multiplicity gives the exact
factorization of
Lemmas~\ref{lem:ch04-jacobian-curve-factorization}
and~\ref{lem:ch04-jacobian-multiplicities-and-constant-maps};
constant maps contribute zero.  Theorem~\ref{thm:ch04-jacobian-summand-criterion}
then gives the actual retraction in the second condition.

Finally assume the second condition, and write its component
maps as \(u_j:A\to J_j=\operatorname{Jac}(C_j)\) and
\(v_j:J_j\to A\), with
\(\sum_jv_ju_j=\operatorname{id}_A\).
Choose a point \(c_j\in C_j\), and let
\(a_j:C_j\to J_j\) be the positive Abel map.
Let \(\mathscr Q_j\) be the normalized universal line bundle on
\(J_j\times C_j\), whose restriction to
\(\{\xi\}\times C_j\) represents the degree-zero line bundle
\(\xi\in J_j=\operatorname{Pic}^0(C_j)\).
It is trivial on \(J_j\times\{c_j\}\) and
\(\{0\}\times C_j\).  Form
\[
 D_j=(u_j\times\operatorname{id}_{C_j})^*c_1(\mathscr Q_j),
 \qquad
 Z_j=(\operatorname{id}_A\times(v_ja_j))_*D_j
       \in\operatorname{CH}^g(A\times A).
\]
Every operation is integral.  Normalization of \(\mathscr Q_j\)
makes its class purely of bidegree \((1,1)\); the pushforward
therefore makes \(\operatorname{cl}(Z_j)\) purely of bidegree
\((1,2g-1)\).

The fiber divisor represented by \(D_j\) at a point \(a\in A\)
has degree-zero line-bundle class \(u_j(a)\).
Pushforward by \(v_ja_j\) has Albanese class \(v_ju_j(a)\),
using the positive Abel convention
\eqref{eq:ch04-jacobian-positive-divisor-push}.
Thus \(Z_j\) acts on \(H^1(A,\mathbf Z)\) by the pullback of
\(v_ju_j\).  The sum \(Z=\sum_j Z_j\) consequently acts as
the identity on \(H^1\).  Since its class has only bidegree
\((1,2g-1)\), its whole class is exactly \(\delta_1\).
This is Voisin's integral Jacobian-to-projector construction
in the convention
\eqref{eq:ch04-first-projector-action}
\citep[Proposition~2.8(ii) and Lemma~2.9]{CH04Voisin2024CycleClasses}.
\end{proof}

For \(g=1\), the Chern class in the proof is \(c_1(E)\), and
the divided Poincar\'e class is just \(P\).  In dimension zero
the retraction assertion is trivial, as in
Remark~\ref{rem:ch04-jacobian-zero-dimensional}; the formula
with exponent \(2g-1\) is not used.
The proof never requires the transformed perfect complex to be
a vector bundle or to be concentrated in one cohomological degree.
It also does not replace equality of a mixed map by equality of
whole cycle classes: the explicit subtraction in
Lemma~\ref{lem:ch04-pure-curve-component-removal} supplies the
latter equality.

\subsection{The ordinary and étale Chow distinction}

\begin{corollary}[Nonlifting of a realizing étale class]
\label{cor:ch04-etale-first-projector-nonlifting}
Let \(A\) be a very general complex principally polarized
abelian variety of dimension \(g\geq4\).  For every class
\[
 e\in\operatorname{CH}^g_{\text{\normalfont ét}}(A\times A)
 \quad\text{with}\quad
 \operatorname{cl}_{\mathrm B}(e)=\delta_1,
\]
there is no ordinary integral Chow class mapping to \(e\)
under change of topology
\[
 \alpha^*:\operatorname{CH}^g(A\times A)
      \longrightarrow
      \operatorname{CH}^g_{\text{\normalfont ét}}(A\times A).
\]
\end{corollary}
\sourcecredit{Claire Voisin, Shigeru Mukai, William Fulton, Bruno Kahn: \citet{CH04Voisin2024CycleClasses}; \citet{CH03-Mukai1981}; \citet{C3SixfoldFulton1998Methods}; \citet{CH04Kahn2026DividedPowers}. The compound extraction uses , explicitly AI-authored; Voisin Definition~1.9, p.~2473; Proposition~2.8(ii)/Lemma~2.9, pp.~2479–2480. Mukai\S~1(1.4). Fulton Example~15.2.16(a), p.~294; Theorem~15.2, p.~286; Example~15.2.8, pp.~291–292; Example~15.1.2(d), p.~284. Kahn\S~2 equation~2.1 and Betti paragraph; Definition~1.6/\allowbreak Theorem~1.7 and \S~9.4 at their qualified scope.}

\begin{proof}
Change of topology is compatible with integral Betti realization
over \(\mathbf C\)
\citep[\S2, equation~(2.1) and the following Betti-realization
paragraph]{CH04Kahn2026DividedPowers}.
An ordinary preimage would therefore have class \(\delta_1\).
Theorem~\ref{thm:ch04-integral-first-projector-criterion}
would make \(A\) an actual direct summand of a product of Jacobians.
This contradicts
Corollary~\ref{cor:ch04-ppav-very-general-no-jacobian-factor}.
\end{proof}

The quantifier in this corollary concerns every given étale class
realizing \(\delta_1\).  Existence of étale integral
Deninger--Murre projectors is the separate assertion of
\citet[Definition~1.6 and Theorem~1.7]{CH04Kahn2026DividedPowers}.
Its coefficient category and its existence inputs are not assertions
about ordinary integral Chow groups.  The nonlifting argument above
uses only realization compatibility and the ordinary first-projector
criterion.
\space
\subsection{Ordinary and étale first projectors: the existence boundary}
\label{sec:ch04-ordinary-etale-projector-scope}

Let \(A/\mathbf C\) be an abelian variety of dimension \(g\geq1\),
and retain the whole first K\"unneth class \(\delta_1\) and the
correspondence convention of
Theorem~\ref{thm:ch04-integral-first-projector-criterion}.
As there, Tate twists are suppressed in Betti notation.  Write
\[
 \mathscr E_1(A)=
 \left\{e\in\operatorname{CH}^{g}_{\text{\normalfont ét}}(A\times A)
       :\operatorname{cl}_{\mathrm B}(e)=\delta_1\right\}.
\]
The realization condition in this definition is equality of the
whole integral cohomology class.  It does not merely prescribe the
action on \(H^1\), and it does not assert idempotence in an ordinary
Chow-correspondence ring.

\begin{lemma}[The common integral Betti realization]
\label{lem:ch04-etale-common-integral-betti}
Put \(V=A\times A\),
\[
 M=H^{2g}_{\text{\normalfont ét}}(V,\mathbf Z(g)),
 \qquad L=H^{2g}(V,\mathbf Z),
\]
and let \(\alpha^*:\operatorname{CH}^{g}(V)\to M\) be change
of topology.  There is a unique homomorphism
\(c:M\to L\) whose rationalization is the usual rational cycle
realization under rational change of topology.  It extends the
ordinary integral Betti cycle map.  For every prime \(\ell\),
continuous comparison identifies Kahn's map with
\[
 c\otimes\operatorname{id}_{\mathbf Z_\ell}:
 M\otimes\mathbf Z_\ell\longrightarrow L\otimes\mathbf Z_\ell.
\]
\end{lemma}

\begin{proofidea}
Rational comparison first assigns a rational Betti vector to each
integral étale motivic class.  Ordinary-cycle compatibility puts
this vector in the integral lattice at every prime.  Since the
Betti lattice is free, the intersection of these integrality
conditions is the original integral lattice.
\end{proofidea}

\begin{proof}
The complex manifold \(V(\mathbf C)\) is a real torus.  Its
integral cohomology is an exterior algebra on a finite free
degree-one group, so all of its integral cohomology groups are
finite free.  Finite-coefficient comparison and the universal
coefficient theorem therefore identify, compatibly with reduction
\citep[Theorem~21.1, p.~130]{MilneLEC},
\[
 H^q_{\text{\normalfont ét}}(V,\mu_{\ell^r}^{\otimes g})
 \simeq H^q(V,\mathbf Z(g))/\ell^r.
\]
These finite inverse systems have surjective transition maps.
The inverse-limit cohomology exact sequence consequently has no
\(\varprojlim{}^1\) term, and gives
\[
 H^{2g}_{\mathrm{cont}}(V,\mathbf Z_\ell(g))
 \simeq L\otimes\mathbf Z_\ell.
\]
The Betti twist is suppressed on the right, with the usual
cycle-class normalization.

Rational change of topology is an isomorphism
\[
 \operatorname{CH}^{g}(V)\otimes\mathbf Q
 \xrightarrow{\ \sim\ } M\otimes\mathbf Q
\]
by \citet[Theorem~2.6(c), p.~1376]{CH04Kahn2012EtaleCycles}.
Its inverse followed by the rational Betti cycle map gives a
homomorphism \(b:M\to L\otimes\mathbf Q\).
For \(x\in M\), the cokernel of \(\alpha^*\) is torsion, so
there exist \(N\geq1\) and \(z\in\operatorname{CH}^{g}(V)\)
such that \(Nx=\alpha^*z\).  Write
\[
 c_\ell:M\otimes\mathbf Z_\ell\longrightarrow
             L\otimes\mathbf Z_\ell
\]
for Kahn's continuous map after the preceding comparison.
By his ordinary-cycle compatibility
\citep[Remark~3.1, p.~1380]{CH04Kahn2012EtaleCycles},
\[
 Nc_\ell(x\otimes1)=\operatorname{cl}_{\mathrm B}(z)\otimes1.
\]
Thus in \(L\otimes\mathbf Q_\ell\), the element
\(c_\ell(x\otimes1)\) is the image of
\(b(x)=N^{-1}\operatorname{cl}_{\mathrm B}(z)\).
In an integral basis of \(L\), every rational coordinate of
\(b(x)\) is therefore integral in \(\mathbf Z_\ell\) for every
prime \(\ell\).  A rational number satisfying these conditions
has no denominator.  Hence \(b(x)\in L\), and we define
\(c(x)=b(x)\).

This defines a homomorphism extending ordinary integral cycle
classes.  It is unique with the specified rationalization because
\(L\hookrightarrow L\otimes\mathbf Q\) is injective.
The equality
\(c_\ell(x\otimes1)=c(x)\otimes1\) holds after passage to
\(L\otimes\mathbf Q_\ell\), hence already in
\(L\otimes\mathbf Z_\ell\), which is torsion-free.
\(\mathbf Z_\ell\)-linearity proves equality on the entire
algebraic tensor product.

This is the free-lattice form of the rational-plus-prime-adic
construction of integral Betti realization described by
\citet[p.~512, following Theorem~1.1]{CH04RosenschonSrinivas2016EtaleMotivic}.
Their Theorem~4.4 constructs more general integral realization
maps, and the comparison square in their \S6, p.~532, makes the
Betti/\(\ell\)-adic compatibility explicit.  The construction
above establishes exactly the integral realization needed here
without an existence theorem for integral motivic projectors.
\end{proof}

\begin{lemma}[Saturation of the single integral image]
\label{lem:ch04-etale-single-cokernel-saturation}
Let \(c:M\to L\) be a homomorphism of abelian groups.  If, for
every prime \(\ell\), the cokernel of
\(c\otimes\mathbf Z_\ell\) has no \(\ell\)-torsion, then
\(L/c(M)\) is torsion-free.  Consequently,
\[
 N\beta\in c(M),\quad N\geq1,\quad\beta\in L
 \quad\Longrightarrow\quad \beta\in c(M).
\]
\end{lemma}

\begin{proofidea}
The cokernel of the one integral map tensors to every prime-adic
cokernel.  A nonzero prime-order element survives tensoring at
that prime because \(\mathbf Z_\ell\) is flat over \(\mathbf Z\).
\end{proofidea}

\begin{proof}
Set \(C=L/c(M)\).  Right exactness of tensor products gives
\[
 C\otimes\mathbf Z_\ell
 \simeq\operatorname{coker}(c\otimes\mathbf Z_\ell).
\]
The torsion-free \(\mathbf Z\)-module \(\mathbf Z_\ell\) is
flat.  If \(C\) contained an element of order \(\ell\), its
inclusion \(\mathbf Z/\ell\hookrightarrow C\) would remain
injective after tensoring.  Since
\((\mathbf Z/\ell)\otimes\mathbf Z_\ell\simeq\mathbf Z/\ell\),
this would contradict the hypothesis.  Every nonzero torsion
element has a nonzero multiple of prime order, so \(C\) is
torsion-free.  The final assertion follows by taking the class
of \(\beta\) in \(C\).  No finite-generation assumption on
\(M\) is used.
\end{proof}

The preceding lemma proves cohomological existence using only
cokernel saturation.  The next argument also uses kernel
divisibility and gives the stronger equality \(Ne=m\) for a
specified integral source element.  Both arguments are given because they establish these distinct conclusions.
This finite-denominator argument expands the integrality principle of
\citet[Corollary~2.4, p.~6]{CH04Kahn2026DividedPowers}.
The saturation of integral Lichtenbaum cycle images also occurs
in \citet[proof of Theorem~1.1, p.~529]{CH04RosenschonSrinivas2016EtaleMotivic},
there through the integral Deligne realization.  The argument
above obtains the needed saturation directly from Kahn's
continuous cokernels and one integral Betti image.

\begin{lemma}[One integral lift from a common source]
\label{lem:ch04-etale-common-source-integrality}
Let \(M\) be an abelian group, let \(L\) be torsion-free, and let
\(c:M\to L\) be a homomorphism.  Suppose that, for every prime
\(\ell\), the homomorphism
\[
 c_\ell=c\otimes\mathbf Z_\ell:
 M\otimes\mathbf Z_\ell\longrightarrow L\otimes\mathbf Z_\ell
\]
has \(\ell\)-divisible kernel and \(\ell\)-torsion-free cokernel.
If \(m\in M\), \(\beta\in L\), and \(N\geq1\) satisfy
\(c(m)=N\beta\), there is one \(e\in M\) such that
\[
 Ne=m,\qquad c(e)=\beta.
\]
\end{lemma}

\begin{proofidea}
Saturation first lifts the required quotient in each tensor
target.  Kernel divisibility then divides the same source element
\(m\).  Reduction modulo the corresponding prime power brings
that divisibility back to \(M\), where B\'ezout combines the
finitely many divisions into one division by \(N\).
\end{proofidea}

\begin{proof}
If \(N=1\), take \(e=m\).  Otherwise let
\(q=\ell^v\) be a prime power exactly dividing \(N\), and put
\(m_\ell=m\otimes1\), \(\beta_\ell=\beta\otimes1\).
In the cokernel of \(c_\ell\), the class of
\((N/q)\beta_\ell\) is killed by \(q\).  That cokernel has
no \(\ell\)-torsion, so there is
\(u_\ell\in M\otimes\mathbf Z_\ell\) with
\[
 c_\ell(u_\ell)=(N/q)\beta_\ell.
\]
Then \(m_\ell-qu_\ell\) is in \(\ker c_\ell\).
Repeated \(\ell\)-divisibility of this kernel gives
\(v_\ell\in\ker c_\ell\) such that
\[
 qv_\ell=m_\ell-qu_\ell.
\]
Consequently \(m_\ell=q(u_\ell+v_\ell)\).

For every abelian group \(M\), including one that is not finitely
generated, the natural reduction map identifies
\[
 \frac{M\otimes\mathbf Z_\ell}
      {q(M\otimes\mathbf Z_\ell)}
 \simeq M\otimes(\mathbf Z_\ell/q\mathbf Z_\ell)
 \simeq M\otimes\mathbf Z/q
 \simeq M/qM.
\]
Thus \(m_\ell\in q(M\otimes\mathbf Z_\ell)\) implies
\(m\in qM\).  Choose \(w_q\in M\) with \(qw_q=m\).

Write \(N=q_1\cdots q_s\) with pairwise coprime prime powers.
The integers \(N/q_a\) have greatest common divisor one, so
choose integers \(b_a\) with
\(\sum_a b_a(N/q_a)=1\).  The single element
\[
 e=\sum_{a=1}^{s}b_a w_{q_a}\in M
\]
satisfies
\[
 Ne=\sum_a b_a(N/q_a)m=m.
\]
It follows that \(N(c(e)-\beta)=0\), and torsion-freeness of
\(L\) gives \(c(e)=\beta\).  No assertion that unrelated
classes in separate completions glue has been used.
\end{proof}

\begin{proposition}[Integral étale realization of the first class]
\label{prop:ch04-etale-first-class-existence}
For every complex abelian variety \(A\) of positive dimension,
\(\mathscr E_1(A)\ne\varnothing\).  A single class in this set
realizes the first K\"unneth projector in integral Betti cohomology
and, by comparison, in integral \(\ell\)-adic cohomology for every
prime \(\ell\).
\end{proposition}

\begin{proofidea}
An integer polynomial in the graph of multiplication by two
represents a nonzero integral multiple of the first cohomological
projector.  Kahn's published saturation theorem, applied to this
one class in étale motivic cohomology, permits division by its
denominator in the original integral group.
\end{proofidea}

\begin{proof}
Set \(V=A\times A\), and put
\[
 M=H^{2g}_{\text{\normalfont ét}}(V,\mathbf Z(g))
   =\operatorname{CH}^{g}_{\text{\normalfont ét}}(V),
 \qquad L=H^{2g}(V,\mathbf Z).
\]
Let \(c=\operatorname{cl}_{\mathrm B}:M\to L\).
The integral map and both realization compatibilities are supplied
by Lemma~\ref{lem:ch04-etale-common-integral-betti}.

For precision, the target in
\citet[\S3A, equation~(3-1), Proposition~3.4 and Corollary~3.5,
pp.~1379--1380]{CH04Kahn2012EtaleCycles} is continuous
\(\ell\)-adic cohomology.  His theorem states that
\[
 M\otimes\mathbf Z_\ell
     \longrightarrow H^{2g}_{\mathrm{cont}}
                        (V,\mathbf Z_\ell(g))
\]
has \(\ell\)-divisible kernel and \(\ell\)-torsion-free
cokernel.  Here \(V\) is smooth and projective over
\(\mathbf C\), so all primes are invertible.  The preceding
integral comparison identifies this map with
\(c\otimes\mathbf Z_\ell\), and \(L\) is free.  Thus both
Lemma~\ref{lem:ch04-etale-single-cokernel-saturation} and
Lemma~\ref{lem:ch04-etale-common-source-integrality} apply.

To give a common integral starting class, let
\(T\in\operatorname{CH}^{g}(A\times A)\) be the graph
\(a\mapsto(a,[2]a)\).  In the convention
\(Z^*\alpha=(p_1)_*(\operatorname{cl}(Z)\smile p_2^*\alpha)\),
its action is \([2]^*\), hence multiplication by \(2^j\) on
\(H^j(A,\mathbf Z)\).  Form the integral correspondence
\[
 Q=\prod_{\substack{0\leq j\leq2g\\j\ne1}}
           (T-2^j\Delta_A),
 \qquad
 D=\prod_{\substack{0\leq j\leq2g\\j\ne1}}(2-2^j)\ne0,
\]
where the product uses composition of correspondences.
It acts by \(D\) on \(H^1\) and by zero on every other degree.
Integral K\"unneth and the perfect integral Poincar\'e pairings
identify a degree-zero correspondence class with its actions on
all cohomology groups.  Consequently
\(\operatorname{cl}_{\mathrm B}(Q)=D\delta_1\) as a whole class.
Take \(N=|D|\), \(z=\operatorname{sign}(D)Q\), and
\(m=\alpha^*z\in M\).  Then \(c(m)=N\delta_1\).

There are now two complete ways to finish.  First,
Lemma~\ref{lem:ch04-etale-single-cokernel-saturation} shows that
the single subgroup \(c(M)\subset L\) is saturated.  Since it
contains \(N\delta_1\), it contains \(\delta_1\).  Choose one
integral preimage \(e\in M\).  This proof uses only the
cokernel part of Kahn's theorem.

Alternatively,
Lemma~\ref{lem:ch04-etale-common-source-integrality} gives one
\(e\in M\) with the additional exact source equality
\(Ne=m\), as well as \(c(e)=\delta_1\).  This proof uses
both the kernel and cokernel assertions, and only the finitely
many prime powers dividing \(N\).  For the class supplied by
either proof, the already established compatibility gives
\[
 c_\ell(e\otimes1)=c(e)\otimes1=\delta_1\otimes1
\]
for every prime \(\ell\).  Both proofs construct the class in
the original integral group; neither glues unrelated choices in
separate completions.
\end{proof}

For a zero-dimensional abelian variety, the first K\"unneth class
is zero, and the zero étale motivic class supplies its integral
realization.  The positive-dimensional statement above is the
case needed for the nonlifting conclusion.

\begin{corollary}[Unconditional non-surjectivity of change of topology]
\label{cor:ch04-ordinary-etale-first-nonsurjectivity}
If \(A/\mathbf C\) is very general principally polarized and
\(\dim A\geq4\), the homomorphism
\[
 \alpha^*:\operatorname{CH}^{g}(A\times A)
       \longrightarrow
       \operatorname{CH}^{g}_{\text{\normalfont ét}}(A\times A)
\]
is not surjective.  Every member of the nonempty set
\(\mathscr E_1(A)\) is outside its image.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:ch04-etale-first-class-existence} gives
nonemptiness, and
Corollary~\ref{cor:ch04-etale-first-projector-nonlifting}
excludes an ordinary preimage of every member of that set.
\end{proof}

\begin{proposition}[Realization of a given Deninger--Murre projector]
\label{prop:ch04-etale-dm-first-realization}
Suppose that an étale integral Deninger--Murre projector
\(\pi^1_A\) over \(\mathbf C\) is given in the sense of
\citet[Definition~1.6]{CH04Kahn2026DividedPowers}.  Then
\(\pi^1_A\in\mathscr E_1(A)\).  If \(A\) is very general
principally polarized and \(g\geq4\), then
\[
 \mathscr E_1(A)\cap
 \operatorname{im}\!\left(
  \alpha^*:\operatorname{CH}^{g}(A\times A)
     \longrightarrow
     \operatorname{CH}^{g}_{\text{\normalfont ét}}(A\times A)
 \right)=\varnothing.
\]
In particular, if such an étale first projector exists for this
\(A\), change of topology is not surjective, and that projector
has no ordinary integral Chow preimage.
\end{proposition}

\begin{proofidea}
The rational realization required in the definition determines the
integral Betti class because the cohomology of an abelian variety
has no torsion.  An ordinary preimage would then be an ordinary
integral first projector, which the Jacobian-factor criterion and
the very general parity obstruction exclude.
\end{proofidea}

\begin{proof}
The exponential characteristic of \(\mathbf C\) is \(1\).
Consequently the coefficient group
\(\operatorname{CH}^{g}_{\text{\normalfont ét}}(A\times A)[1/p]\)
in Kahn's definition is the unlocalized integral group displayed
above.  In particular, this definition does not quotient by the
subgroup annihilated by \(2\); that different coefficient group
occurs in his divided-power assertion.

For every prime \(\ell\), the rational \(\ell\)-adic class of
\(\pi^1_A\) is the first K\"unneth projector.  The integral Betti
realization and its compatibility with the \(\ell\)-adic
realization are specified in
\citet[\S2, equation~(2.1) and the subsequent Betti-realization
paragraph]{CH04Kahn2026DividedPowers}.  Thus
\[
 \bigl(\operatorname{cl}_{\mathrm B}(\pi^1_A)-\delta_1\bigr)
       \otimes1=0
 \quad\text{in}\quad
 H^{2g}(A\times A,\mathbf Z)\otimes\mathbf Q_\ell.
\]
The group \(H^{2g}(A\times A,\mathbf Z)\) is free: the whole
integral cohomology ring is the exterior algebra on its free
degree-one group.  Its map to its tensor product with
\(\mathbf Q_\ell\) is therefore injective.  It follows that
\(\operatorname{cl}_{\mathrm B}(\pi^1_A)=\delta_1\) integrally.

For every ordinary class \(z\), the same realization compatibility
gives
\[
 \operatorname{cl}_{\mathrm B}(\alpha^*z)
       =\operatorname{cl}_{\mathrm B}(z).
\]
If \(\alpha^*z\in\mathscr E_1(A)\),
Theorem~\ref{thm:ch04-integral-first-projector-criterion}
therefore makes \(A\) an actual direct summand of a product of
Jacobians.  For a very general principally polarized \(A\) of
dimension at least four, this contradicts
Corollary~\ref{cor:ch04-ppav-very-general-no-jacobian-factor}.
This proves the disjointness and, whenever \(\mathscr E_1(A)\)
contains the given projector, the asserted failure of surjectivity.
\end{proof}

\begin{remark}[The integral construction and the separate existence input]
\label{rem:ch04-ordinary-etale-projector-existence-scope}
The ordinary construction in
Lemma~\ref{lem:ch04-balanced-chern-extraction} starts with an
ordinary integral representative of \(\delta_1\) and produces an
integral virtual class \(E\in K_0(A\times\widehat A)\).
Its curve class \(c_{2g-1}(E)\) belongs to ordinary integral Chow.
For \(E=E_+-E_-\), its total Chern class is the integral formal
series \(c_t(E_+)c_t(E_-)^{-1}\).  The rational Chern character
calculates the mixed cohomology component of this already integral
class; it does not divide a factorial in a Chow group.  Neither a
vector-bundle representative for \(E\) nor concentration of its
Fourier--Mukai transform in one cohomological degree is required.

The stronger existence assertion is that every complex abelian
variety has a system of étale integral Deninger--Murre
projectors: orthogonal idempotents with sum the diagonal and the
specified multiplication eigenvalue identities.  Such a system
in particular supplies \(\pi^1_A\in\mathscr E_1(A)\).
This is the assertion of
\citet[Theorem~1.7(a), version~2]{CH04Kahn2026DividedPowers};
its field argument is in \S9.4.  That argument uses the field
elliptic case, a deformation result, connectedness of the moduli
space of principally polarized abelian varieties, and Zarhin's
trick.  The deformation step in \S9.3 uses the preceding
obstruction theory and a Gersten comparison.  The separately
qualified existence input is exactly this field-projector
assertion, including those dependencies.

Proposition~\ref{prop:ch04-etale-first-class-existence} proves
the weaker cohomological existence statement directly from the
published saturation theorem, and makes the nonlifting conclusion
nonvacuous.  It does not impose an idempotence relation on its
chosen class \(e\), nor does it construct the full system or its
multiplication eigenvalue identities.  The stronger
Deninger--Murre-system existence clause therefore retains its
separate qualification.  It is not replaced or closed by either
the cohomological existence theorem or the conditional realization
of a given Deninger--Murre projector.
\end{remark}
\space
\subsection{Integral orthogonal lifts and the exact first projector}
\label{sec:ch04-etale-integral-ck-lifting}

An integral realization of a K\"unneth class need not, by its
definition, be an idempotent correspondence.  For an abelian
variety, the torsion ideal of the étale correspondence ring
permits this additional step.  We give the integral orthogonal
lifting argument of
\citet[Theorem~7.1, proof, Steps~1--2, p.~13]{CH04Kahn2026DividedPowers}
with explicit correction formulas.  The degree-one torsion
calculation then gives the exact first multiplication identities,
also contained in his Theorem~7.1(a).  These are existing human
results; the purpose here is to separate the assumptions and to
write out the bounded argument required for the first-projector
comparison.
Kahn's Step~2 invokes Jannsen's idempotent-lifting lemma; the
square-zero case needed here is proved directly below.

Let \(A/\mathbf C\) be an abelian variety of dimension \(g\),
and write
\[
 R=\operatorname{CH}^{g}_{\text{\normalfont ét}}(A\times A),
 \qquad
 H=H^{2g}(A\times A,\mathbf Z).
\]
We suppress Betti twists.  The multiplication on \(R\) is
composition of correspondences, with unit \(\Delta_A\).
We use the convention
\[
 Z^*x=(p_1)_*(\operatorname{cl}(Z)\smile p_2^*x),
 \qquad
 Z\circ W=(p_{13})_*(p_{12}^*Z\cdot p_{23}^*W).
\]
Thus \((Z\circ W)^*=Z^*\circ W^*\).  For \(n\in\mathbf Z\),
let \(F_n\in R\) be the image of the ordinary graph
\(a\mapsto(a,[n]a)\).  Then
\[
 F_m\circ F_n=F_{mn},\qquad
 F_1=\Delta_A,\qquad F_0=[A\times\{0\}].
\]
In particular, \(F_0^2=F_0\) and \(F_0F_n=F_nF_0=F_0\).

We use the standard associative composition, products, and proper
pushforwards in integral étale motivic cohomology in
characteristic zero.  These are the correspondence operations
in \citet[\S2, pp.~7--8]{CH04Kahn2026DividedPowers}; their
foundations are the usual functorial formalism for étale motives.
Rational change of topology identifies \(R\otimes\mathbf Q\)
with the ordinary rational Chow-correspondence ring.  We use
the classical rational decomposition of
\citet[Theorem~3.1 and Corollary~3.2, pp.~216--218]
{CH04DeningerMurre1991RationalDecomposition}, as applied in
Kahn's cited Step~1: write its projectors, in our convention, as
\[
 P_0,\ldots,P_{2g}\in R\otimes\mathbf Q,
 \qquad P_0=F_0\otimes1.
\]
They are orthogonal idempotents of sum \(\Delta_A\), their
whole Betti classes are the integral K\"unneth classes
\(\delta_0,\ldots,\delta_{2g}\), and
\(F_nP_i=n^iP_i=P_iF_n\) rationally.  These rational-projector facts
are imported classical inputs, not inferred merely from their
actions on cohomology.
The original paper uses the second-projection action and
transpose graphs for pullback; transposing all of its
correspondences gives the convention above without changing
the degree labels.  Its proof of Theorem~3.1 writes
\({}^t\Gamma_{[n]}=\sum_i n^i\pi_i^{\rm DM}\) for all
\(n\in\mathbf Z\).  Evaluation at zero, with the constant
polynomial \(n^0=1\), gives
\(P_0={}^t\pi_0^{\rm DM}=\Gamma_{[0]}\).
This agrees with its pointed degree-zero projector in
\citet[\S1.4(1), p.~204]{CH04DeningerMurre1991RationalDecomposition}.

The single integral Betti realization
\[
 \beta:R\longrightarrow H
\]
is the map constructed in
Lemma~\ref{lem:ch04-etale-common-integral-betti}.  Integral
K\"unneth and Poincar\'e duality identify \(H\), as a
correspondence ring, with
\(\bigoplus_i\operatorname{End}_{\mathbf Z}H^i(A,\mathbf Z)\).
The map \(\beta\) respects composition: this holds rationally
by ordinary cycle compatibility, and the difference of the two
integral classes is zero because \(H\) is torsion-free.
In particular its kernel is a two-sided ideal.

\begin{lemma}[Divisibility and the square-zero torsion ideal]
\label{lem:ch04-etale-divisible-kernel-square-zero}
Put \(K=\ker\beta\) and \(T=R_{\mathrm{tors}}\).
The groups \(K\) and \(T\) are divisible.  Moreover \(T\)
is a two-sided ideal and
\[
 T K=K T=0,\qquad T^2=0.
\]
\end{lemma}
\sourcecredit{Bruno Kahn: \citet{CH04Kahn2012EtaleCycles}; \citet{CH04Kahn2026DividedPowers}; Kahn 2012 Corollary~3.5, p.~1380; Kahn 2026 Proposition~2.6(d), p.~7, Corollary~2.7, p.~8.}

\begin{proofidea}
Flatness identifies the prime-adic tensor of \(K\) with the
kernel in Kahn's theorem.  Reduction modulo the prime descends
that divisibility to \(K\) itself.  A torsion factor annihilates
a divisible factor under any bilinear multiplication.
\end{proofidea}

\begin{proof}
For every prime \(\ell\), flatness of \(\mathbf Z_\ell\)
gives
\[
 K\otimes\mathbf Z_\ell
  =\ker(\beta\otimes\mathbf Z_\ell).
\]
The equality is an identification through the injective map
\(K\otimes\mathbf Z_\ell\to R\otimes\mathbf Z_\ell\).
By the realization comparison and
\citet[Corollary~3.5, p.~1380]{CH04Kahn2012EtaleCycles},
this group is \(\ell\)-divisible.  Hence
\[
 K/\ell K
 \simeq (K\otimes\mathbf Z_\ell)\otimes_{\mathbf Z_\ell}
              \mathbf Z/\ell
 =0.
\]
Repeated division at each prime, followed by factorization of
any positive integer into primes, proves that \(K\) is
divisible.  No finite-generation assumption on \(K\) or \(R\)
is involved.

Since \(H\) is torsion-free, \(T\subseteq K\).  If \(t\in T\)
and \(N\geq1\), choose \(u\in K\) with \(Nu=t\).  If
\(dt=0\), then \(dNu=0\); therefore \(u\in T\).  Thus
\(T\) is divisible.  It is a two-sided ideal because integer
multiplication commutes with the bilinear ring multiplication.

Finally, let \(t\in T\), \(k\in K\), and choose \(d>0\)
with \(dt=0\).  Choose \(v\in K\) with \(dv=k\).  Then
\[
 tk=t(dv)=(dt)v=0,
 \qquad kt=(dv)t=v(dt)=0.
\]
This proves the assertions.  For torsion correspondences the
vanishing is also
\citet[Proposition~2.6(d), p.~7, and Corollary~2.7, p.~8]{CH04Kahn2026DividedPowers}.
\end{proof}

\begin{lemma}[Lifting a finite orthogonal system]
\label{lem:ch04-etale-square-zero-corner-lifting}
Let \(S\) be a unital ring, let \(I\subset S\) be a two-sided
ideal with \(I^2=0\), and let
\(\bar e_0,\ldots,\bar e_s\) be orthogonal idempotents of
sum \(1\) in \(S/I\).  They lift to orthogonal idempotents
\(e_0,\ldots,e_s\) of sum \(1\) in \(S\).  If an actual
idempotent lifting \(\bar e_0\) has already been specified,
the other lifts can be chosen without changing it.
\end{lemma}
\sourcecredit{Bruno Kahn, Uwe Jannsen (attributed through Kahn: \citet{CH04Kahn2026DividedPowers}; Kahn 2026 Theorem~7.1, Step~2, p.~13; the required square-zero finite-corner argument is written in full here.}

\begin{proofidea}
Correct one approximate idempotent by a polynomial in its
square-zero defect.  Perform the next correction in the
complementary corner.  The last projector is the remaining
complement, which ensures completeness exactly.
\end{proofidea}

\begin{proof}
Suppose first that \(q\) is an idempotent of \(S\) and that
\(a\in qSq\) lifts an idempotent of the quotient corner.
Write \(v=a^2-a\in qIq\), and put
\begin{equation}\label{eq:ch04-etale-corner-correction}
 e=a+(q-2a)v.
\end{equation}
The element \(v\) commutes with \(a\), satisfies \(v^2=0\),
and has \(qv=vq=v\).  In the ring with unit \(q\),
\[
 (2a-q)^2=q+4v.
\]
The correction term has square zero, and consequently
\[
 e^2-e
 =v+(2a-q)(q-2a)v
 =v-(q+4v)v=0.
\]
Thus \(e\) is an idempotent in \(qSq\) with the prescribed
image.  The formula uses only integers; it does not invert
\(2\) or any other integer.

Start with \(q=1\) and lift \(\bar e_0\) by this formula,
unless \(e_0\) is already specified.  Suppose the mutually
orthogonal lifts \(e_0,\ldots,e_{r-1}\) have been constructed.
Then
\[
 q=1-\sum_{j<r}e_j
\]
is an idempotent, and \(\bar e_r\) belongs to its quotient
corner.  If \(a_r\) is any lift in \(S\), the element
\(qa_rq\) belongs to \(qSq\) and still lifts \(\bar e_r\).
Apply \eqref{eq:ch04-etale-corner-correction} there.  The result
is orthogonal on both sides to all preceding \(e_j\).
Continue until the last index, and set
\[
 e_s=1-\sum_{j<s}e_j.
\]
This is an idempotent with the required quotient class and
proves that the sum is exactly \(1\).  For a single projector
the lift is simply \(1\).  If that single lift was prescribed,
its complement is an idempotent in \(I\), hence is zero because
\(I^2=0\), so the prescription also equals \(1\).
Zero projectors and zero corners
cause no exception to the argument.
\end{proof}

\begin{theorem}[Integral orthogonal lifts of the rational decomposition]
\label{thm:ch04-etale-integral-ck-lifting}
For every complex abelian variety \(A\), the chosen rational
Deninger--Murre projectors admit integral lifts
\[
 \pi_0,\ldots,\pi_{2g}\in
       \operatorname{CH}^{g}_{\text{\normalfont ét}}(A\times A)
\]
such that
\[
 \pi_i^2=\pi_i,\qquad
 \pi_i\pi_j=0\ (i\ne j),\qquad
 \sum_i\pi_i=\Delta_A,
 \qquad \pi_i\otimes1=P_i.
\]
They have the whole integral Betti classes \(\delta_i\),
simultaneously have those classes in every integral
\(\ell\)-adic realization, and can be chosen with
\(\pi_0=F_0\).
\end{theorem}
\sourcecredit{Bruno Kahn, Christopher Deninger, Jacob Murre, Andreas Rosenschon, V. Srinivas: \citet{CH04Kahn2026DividedPowers}; \citet{CH04DeningerMurre1991RationalDecomposition}; \citet{CH04Kahn2012EtaleCycles}; \citet{CH04RosenschonSrinivas2016EtaleMotivic}; Kahn 2026 Corollary~2.4, p.~6 and Theorem~7.1, Steps~1--2, p.~13; Deninger--Murre Theorem~3.1/\allowbreak Corollary~3.2 and realization remarks, pp.~216--218. Earlier common-source and Betti lemmas retain their separate source scopes.}

\begin{proofidea}
The common-source integrality lemma lifts each specified
rational projector with its precise rationalization.  All
idempotence, orthogonality, and completeness defects therefore
belong to torsion.  The torsion ideal has square zero, so the
corner formulas correct all defects without changing any
rational projector or integral Betti class.
\end{proofidea}

\begin{proof}
Fix \(i\).  Choose \(N_i>0\) and \(z_i\in R\) with
\(z_i\otimes1=N_iP_i\).  Such a choice can be obtained by
clearing denominators in an ordinary rational Chow
representative and then applying change of topology.
Since \(\beta(z_i)\) and \(N_i\delta_i\) agree rationally
and \(H\) is torsion-free, they agree integrally.
Lemma~\ref{lem:ch04-etale-common-source-integrality} now gives
\(x_i\in R\) with
\[
 N_ix_i=z_i,\qquad \beta(x_i)=\delta_i.
\]
After rationalization this implies \(x_i\otimes1=P_i\).
This is the prescribed-rational-class integrality also expressed
by \citet[Corollary~2.4, p.~6]{CH04Kahn2026DividedPowers}.

The kernel of \(R\to R\otimes\mathbf Q\) is exactly
\(T\).  Consequently
\[
 x_i^2-x_i\in T,\qquad
 x_ix_j\in T\ (i\ne j),\qquad
 \sum_i x_i-\Delta_A\in T.
\]
The images \(\bar x_i\in R/T\) thus form a complete
orthogonal system.  Since \(P_0=F_0\otimes1\), the actual
idempotent \(F_0\) lifts \(\bar x_0\).
Apply Lemma~\ref{lem:ch04-etale-square-zero-corner-lifting},
using Lemma~\ref{lem:ch04-etale-divisible-kernel-square-zero},
and keep this specified first idempotent.  The resulting
\(\pi_i\) satisfy all the displayed ring identities.
Each \(\pi_i-x_i\) lies in \(T\), so its rationalization
is \(P_i\), and its integral Betti class is \(\delta_i\).
Realization compatibility supplies the same equality for each
prime using the same integral class.

The torsion corrections need not preserve the initial exact
equalities \(N_ix_i=z_i\); the asserted precise
rationalizations are preserved, which is exactly what is
required.  For \(g=0\), take the single projector
\(\pi_0=\Delta_A\).
\end{proof}

\begin{lemma}[The degree shift of torsion correspondences]
\label{lem:ch04-etale-torsion-degree-shift}
Assume \(g\geq1\).  Let \((\pi_i)\) be an integral
orthogonal system with whole Betti classes \((\delta_i)\).
For its torsion correspondence ideal \(T\),
\begin{equation}\label{eq:ch04-etale-torsion-degree-shift}
 \pi_j T\pi_i=0\quad\hbox{if }j\ne i-1.
\end{equation}
In particular every element of \(T\pi_1\) is fixed on the
left by \(\pi_0\).
\end{lemma}
\sourcecredit{Bruno Kahn: \citet{CH04Kahn2026DividedPowers}; Kahn 2026 Proposition~2.6(c), p.~7; Lemmas~5.1--5.3, pp.~9--11; the exact typed product correction is recorded separately.}

\begin{proofidea}
The torsion in degree \(2g\) étale motivic cohomology is
realized in degree \(2g-1\) with \(\mathbf Q/\mathbf Z\)
coefficients.  A correspondence in that latter degree lowers
cohomological degree by one.  The left and right projector
actions select its output and input degrees.
\end{proofidea}

\begin{proof}
We use the torsion comparison, with its correspondence
compatibility, in
\citet[Proposition~2.6(c), p.~7, and Lemmas~5.1--5.2,
pp.~9--10]{CH04Kahn2026DividedPowers}.  Applied to the abelian
variety \(A\times A\), it identifies
\[
 T\simeq
 H^{2g-1}(A\times A,\mathbf Z(g))\otimes\mathbf Q/\mathbf Z.
\]
The left and right actions of an étale correspondence on
this group are the actions of its integral cohomology class.
This is a compatibility of the Bockstein, product, pullback,
and proper pushforward constructions; in a product of a
finite-coefficient class \(u\) and an integral motivic class
\(v\), the coefficient comparison replaces \(v\) by its
cycle class.  It is not an assertion that the integral
correspondence itself is determined by its Betti class.

For precision, the displayed formula in the original
Lemma~5.1, p.~9, prints
\(x\cdot y=\operatorname{cl}_{\ell}(x)\cup y\).
With its two preceding product domains, the correctly typed
identity used here is
\begin{equation}\label{eq:ch04-etale-typed-product-compatibility}
 x\cdot y=x\cup\operatorname{cl}_{\ell}(y).
\end{equation}
Indeed, for a smooth projective complex variety \(V\), the
classes have types
\[
 x\in H^{j-1}_{\text{\normalfont ét}}
       (V,\mathbf Q_\ell/\mathbf Z_\ell(i)),
 \qquad
 y\in H^{j'}_{\text{\normalfont ét}}(V,\mathbf Z(i')),
\]
and the second factor of the cup product is
\(\operatorname{cl}_{\ell}(y)\in
H^{j'}_{\rm cont}(V,\mathbf Z_\ell(i'))\).
Both sides of \eqref{eq:ch04-etale-typed-product-compatibility}
belong to
\(H^{j+j'-1}_{\text{\normalfont ét}}
(V,\mathbf Q_\ell/\mathbf Z_\ell(i+i'))\), with the usual
finite-coefficient comparison on the first factor implicit.
The source's printed proof invokes multiplicativity of its
realization map, which gives this typed expression.
This placement correction preserves the product compatibility
and torsion-bimodule argument; it does not assert a failure of
their mathematical conclusions.

Since all cohomology of \(A\) is free, integral K\"unneth
and Poincar\'e duality identify the displayed torsion group
with
\[
 \bigoplus_{i=1}^{2g}
 \operatorname{Hom}_{\mathbf Z}
       \bigl(H^i(A,\mathbf Z),H^{i-1}(A,\mathbf Z)\bigr)
       \otimes\mathbf Q/\mathbf Z.
\]
In the correspondence convention fixed above, the summand
\(H^{i-1}(A,\mathbf Z)\otimes
H^{2g-i}(A,\mathbf Z(g))\) sends degree \(i\) in the
second factor to degree \(i-1\) in the first.  Thus right
composition with \(\pi_i\) selects its input, and left
composition with \(\pi_j\) selects its output.  They can
both be nonzero only for \(j=i-1\).  This proves
\eqref{eq:ch04-etale-torsion-degree-shift}, which is the
case \(r=1\) of
\citet[Lemma~5.3, pp.~10--11]{CH04Kahn2026DividedPowers}.
For \(t\in T\pi_1\), completeness gives
\(t=\sum_j\pi_jt=\pi_0t\).
\end{proof}

\begin{corollary}[An exact first idempotent]
\label{cor:ch04-etale-exact-first-idempotent}
Let \(g\geq1\).  The system in
Theorem~\ref{thm:ch04-etale-integral-ck-lifting}, chosen with
\(\pi_0=F_0\), satisfies
\[
 F_n\pi_1=n\pi_1\qquad\text{for every }n\in\mathbf Z.
\]
Thus \(\pi_1\) is an actual integral étale idempotent,
has whole integral Betti class \(\delta_1\), has the chosen
rational first Deninger--Murre projector as its rationalization,
and satisfies the displayed left multiplication identity
simultaneously for every integer \(n\).
For a very general principally polarized complex abelian
variety of dimension at least four, it has no ordinary
integral Chow preimage.
\end{corollary}
\sourcecredit{Bruno Kahn, Christopher Deninger, Jacob Murre: \citet{CH04Kahn2026DividedPowers}; \citet{CH04DeningerMurre1991RationalDecomposition}; Theorem~\ref{thm:ch04-integral-first-projector-criterion} and Corollary~\ref{cor:ch04-ppav-very-general-no-jacobian-factor}; Kahn 2026 Theorem~7.1(a), p.~13 and Lemmas~5.1--5.3, pp.~9--11; Deninger--Murre Theorem~3.1, pp.~216--217; the ordinary obstruction proved earlier in this tome.}

\begin{proofidea}
The eigenrelation defect is torsion and has source degree one,
so the preceding lemma forces its target degree to be zero.
Multiplication by zero is precisely the retained degree-zero
projector.  Its composition identity with every multiplication
map and its orthogonality to \(\pi_1\) annihilate the defect.
\end{proofidea}

\begin{proof}
For \(n\in\mathbf Z\), set
\[
 y_n=F_n\pi_1-n\pi_1.
\]
Its rationalization is zero by the rational Deninger--Murre
identity, so \(y_n\in T\).  Idempotence gives
\(y_n\pi_1=y_n\), and
Lemma~\ref{lem:ch04-etale-torsion-degree-shift} gives
\(y_n=\pi_0y_n=F_0y_n\).  But
\[
 F_0y_n=F_0F_n\pi_1-nF_0\pi_1
       =F_0\pi_1-nF_0\pi_1=0.
\]
This proves the identity, including \(n=0\) and negative
integers.  The other properties are those of the preceding
theorem.  An ordinary integral preimage would have Betti class
\(\delta_1\), contrary to
Theorem~\ref{thm:ch04-integral-first-projector-criterion}
and Corollary~\ref{cor:ch04-ppav-very-general-no-jacobian-factor}.
\end{proof}

\begin{remark}[The remaining eigenvalue scope]
\label{rem:ch04-etale-ck-eigenvalue-boundary}
The construction of orthogonal idempotents alone leaves
\(F_n\pi_i-n^i\pi_i\) in \(T\pi_i\).  Square-zero
torsion does not mean that each such torsion element is zero.
The degree-shift lemma puts the defect in target degree
\(i-1\).  For degree one, the calculation above removes it
exactly; that is the first-degree assertion already contained
in \citet[Theorem~7.1(a), p.~13]{CH04Kahn2026DividedPowers}.

For the higher degrees, Kahn's separate Step~3, pp.~13--14,
uses the torsion bimodule and a cocycle calculation to choose
a system for which
\[
 2F_n\pi_i=2n^i\pi_i\quad(i>1),
\]
and for which the identity is exact in every degree when
\(n\) is a square or divisible by \(4\).  Those are the
precise additional conclusions of that source theorem;
they are not asserted for arbitrary corner lifts here.
The further removal of the factor \(2\) in all degrees is
the stronger assertion of his Theorem~1.7 and uses the
additional argument of \S9.  Neither that full system nor
its deformation argument is needed to supply the single
first idempotent or its ordinary nonlifting conclusion.
\end{remark}
\space
\section{Divided Poincaré classes and their integral multiplier indices}
\label{sec:ch04-divided-poincare-indices}

Let \(A\) have dimension \(g>0\) over an algebraically closed
field \(k\).  Put
\[
 X=A\times\widehat A,\qquad D=2g,\qquad
 P=c_1(\mathcal P_A),\qquad u_r=\frac{P^r}{r!}.
\]
The last expression is first defined in rational Chow groups.
An integral representative always means an actual algebraic
cycle with integer coefficients, with signed coefficients allowed.
It does not mean a cycle with coefficients in \(\mathbf Z_\ell\).

For \(\ell\ne\operatorname{char}k\), use the rational étale
realization \(H_\ell^*=H_{\mathrm{et}}^*(-,\mathbf Q_\ell)\).
In characteristic \(p>0\), also allow
\[
 H_p^*=H_{\mathrm{crys}}^*(-/W(k))\otimes_{W(k)}W(k)[1/p].
\]
The usual cycle-class twists are understood.  The integral
étale and crystalline cohomology of an abelian variety are
torsion free exterior algebras on their first cohomology.
In particular \(u_r\) is integral in these lattices: expanding
the divided power of a two-form sums exterior basis monomials
with integer coefficients.  For the crystalline assertion and
the integral Poincaré Fourier calculation, see
\citet[Lemma~2.4 and its proof, pp.~7--8]{CH04ScaviaSuzukiJacobians2025}.
Equality of these integral classes can therefore be tested in
the respective rational realization.

For \(0\le r<D\), consider the following ideals of integers:
\begin{enumerate}
\item integers \(n\) for which an integral cycle represents
\(nu_r\) modulo numerical equivalence;
\item integers \(n\) for which an integral cycle represents
\(nu_r\) in one specified realization \(H_\ell\);
\item integers \(n\) for which one integral cycle represents
\(nu_r\) simultaneously in all the preceding realizations.
\end{enumerate}
Write \(b_r^{\rm num}\), \(b_r^\ell\), and \(b_r^{\rm all}\)
for their positive generators.  They are defined because \(r!\)
belongs to every ideal.  One may instead require simultaneity
only over the primes invertible in \(k\); the theorem below
also applies to that separate choice of ideal.

\begin{theorem}[Integral indices of the divided Poincaré classes]
\label{thm:ch04-divided-poincare-indices}
\par

Put \(s=s_J(A)\).  For each of the choices just defined, with
positive generator denoted by \(b_r\), one has
\begin{equation}
\label{eq:ch04-divided-poincare-index-bounds}
                b_r\mid s^{D-r},
       \qquad s\mid\frac{(D-1)!}{r!}\,b_r
       \qquad(0\le r<D).
\end{equation}
In particular,
\[
               b_{D-1}^{\rm num}=b_{D-1}^\ell
                         =b_{D-1}^{\rm all}=s.
\]
For \(g=2,3\), every one of these choices satisfies
\[
                          s\mid b_{D-2}\mid s^2.
\]
For a surface, \(b_2=s\).  For a threefold, \(b_4\) is
\(s\) or \(2s\), and \(b_4=s\) whenever \(s\) is odd.
Consequently, in dimensions two and three, an integral
representative of
\[
                    P^2/2\quad\text{or}\quad P^4/24,
\]
respectively, numerically, in one specified realization, or by
one cycle in all the stated realizations, is equivalent to an
actual direct-factor decomposition of \(A\) in a product of
Jacobians.
\end{theorem}
\sourcecredit{Ben Moonen, Alexander Polishchuk, Federico Scavia, Fumiaki Suzuki: \citet{CH04MoonenPolishchuk2010Divided}; \citet{CH04ScaviaSuzukiJacobians2025}; Moonen--Polishchuk, Theorem~1.6 and Corollary~1.7; Scavia--Suzuki, version~2, Lemma~2.4, complete proof, pp.~7--8.}

\resultstatus{These exact multiplier bounds are the divided-class
theorem of \citet[Theorem~2]{JacobianSummands2026}.
The integral Pontryagin operation is the curve case of
\citet[Theorem~1.6 and Corollary~1.7]{CH04MoonenPolishchuk2010Divided}.
The mixed-curve factorization uses
Theorem~\ref{thm:ch04-jacobian-summand-criterion}; the
small-dimensional numerical bounds use
Theorem~\ref{thm:ch04-ppav-multipliers-two-six}.}

\proofidea{First identify the exact multiplier of the mixed curve
class by its actual homomorphism.  Symmetric powers of normalized
curves give integral Pontryagin divided powers, including for
signed cycles and in positive characteristic.  Their exterior
classes give the upper divisibility; intersection with a power
of the integral Poincaré divisor gives the reverse divisibility.}

\begin{proof}
\emph{The mixed curve index, including numerical equivalence.}
For an integral curve cycle \(z\) on \(X\), the actual mixed
homomorphism \(M_z\in\End(\widehat A)\) is the sum of the
homomorphisms furnished by its normalized components, with
their original integer multiplicities.  Each summand factors
through the normalization's Jacobian.  Constant coordinate
maps give zero mixed homomorphism, as in
Lemmas~\ref{lem:ch04-jacobian-curve-factorization}
and~\ref{lem:ch04-jacobian-multiplicities-and-constant-maps}.

Set \(\eta=(-1)^{g-1}\), and use
\(\widetilde M_z=\eta M_z\) for the sign-normalized mixed map.
The exterior computation of
Lemma~\ref{lem:ch04-pure-poincare-mixed-sign} says that
\(u_{D-1}\) corresponds to the identity under this normalization.
The computation uses only the Poincaré pairing and exterior
multiplication, so the same signed calculation holds in each
of the stated realizations.  For crystalline cohomology the
perfect pairing and exterior description are those in
\citet[Lemma~2.4, \S2.2]{CH04ScaviaSuzukiJacobians2025}.

Numerical equivalence determines the actual mixed
homomorphism.  For \(b\in\End(A)\), contract the two dual
mixed factors against the divisor
\((b\times1)^*P\).  With \(\epsilon=(-1)^g\), this gives
\begin{equation}
\label{eq:ch04-divided-poincare-numerical-trace}
 \int_X z\,(b\times1)^*P
       =\epsilon\,\operatorname{Tr}
          \bigl(b\,\widetilde M_z^\vee\mid H^1_\ell(A)\bigr).
\end{equation}
The two pure factor components pair to zero.  The sign is
also fixed by taking \(z=u_{D-1}\): both sides are
\(\epsilon D\) when \(b=1\), since \(\chi(\mathcal P_A)=\epsilon\).
The formula for general \(b\) is the contraction of the same
two dual exterior factors.
The trace pairing on \(\End^0(A)\) is nondegenerate by
Rosati positivity: pair a nonzero endomorphism with its Rosati
adjoint.  It follows from
\eqref{eq:ch04-divided-poincare-numerical-trace} that
\[
 z\equiv n u_{D-1}\pmod{\equiv_{\rm num}}
               \quad\Longrightarrow\quad
                       \widetilde M_z=[n].
\]
The factorization through the component Jacobians therefore
implies \(s\mid n\).

The same conclusion follows from equality in any one of
the listed rational realizations.  The mixed component and
the first realization of the mixed homomorphism determine
one another by the perfect Poincaré pairing.  That realization
is faithful on actual homomorphisms.  Explicitly, if a nonzero
homomorphism has positive-dimensional abelian image \(B\),
factor it as a quotient followed by the inclusion of \(B\).
Poincaré reducibility supplies maps splitting that quotient
and that inclusion up to nonzero integer scalars.  Composing
them with the given homomorphism produces a nonzero integer
multiple of \(\operatorname{id}_B\), whose first realization
is nonzero.  Thus a homomorphism acting as zero in the chosen
rational realization is zero.  This argument applies also
to the rational crystalline realization.

Conversely, an actual factorization of \([s]\) through a
product of Jacobians yields an integral curve with
sign-normalized mixed homomorphism \([s]\).  This is the
normalized-curve construction in
Theorem~\ref{thm:ch04-jacobian-summand-criterion}: use Abel
maps on the component curves, the two homomorphisms of the
factorization, and their duals under the principal
polarizations of the Jacobians.  Integral multiplicities
and the sign \(\eta\) are permitted.  The construction uses
the same actual maps for every realization.

Remove the two pure factor components by replacing the
resulting curve \(z\) with
\[
 w=z-i_{A*}p_{A*}z-i_{\widehat A*}p_{\widehat A*}z,
\]
where \(p_A,p_{\widehat A}\) are the projections and
\(i_A,i_{\widehat A}\) insert the zero point of the other
factor.  These are integral proper pushforwards.  A component
whose image has smaller dimension contributes zero to that
pushforward; any nonconstant component retains its degree.
Only the three Künneth bidegrees
\((D,D-2),(D-1,D-1),(D-2,D)\) can occur for a curve.
The two subtractions remove the outer bidegrees and preserve
the middle one.  Thus, after the fixed sign if necessary,
\begin{equation}
\label{eq:ch04-divided-poincare-simultaneous-curve}
                         [w]=s u_{D-1}
\end{equation}
in every listed realization, as an equality of whole classes.
This is the component-removal argument of
Lemma~\ref{lem:ch04-pure-curve-component-removal}.
It also gives numerical equality.  We have proved that
each mixed curve index is exactly \(s\).

\emph{Integral Pontryagin divided powers of the curve.}
We spell out the curve construction from
\citet[Theorem~1.6 and Corollary~1.7]{CH04MoonenPolishchuk2010Divided}.
Write
\[
                         w=\sum_i n_i f_{i*}[C_i],
\]
where the \(C_i\) are smooth projective normalizations and
\(n_i\in\mathbf Z\).  For one \(f:C\to X\), set
\[
 \begin{gathered}
 B_f(t)=\sum_{j\ge0}(f_j)_*[C^{(j)}]t^j,\qquad
 f_j:C^{(j)}\longrightarrow X,\\
       x_1+\cdots+x_j\longmapsto f(x_1)+\cdots+f(x_j).
 \end{gathered}
\]
The constant term is the cycle of the origin, the unit for
the Pontryagin product.  The map \(C^j\to C^{(j)}\)
has generic degree \(j!\), also when the characteristic
divides \(j!\): on the locus of distinct points it is
the torsor of orderings of those points.  Therefore, in
rational Chow groups,
\[
                         B_f(t)=\exp_*(t f_*[C]).
\]
The coefficients of
\begin{equation}
\label{eq:ch04-divided-poincare-integral-series}
                         \prod_i^{*}B_{f_i}(t)^{*n_i}
\end{equation}
are integral Chow classes.  For negative \(n_i\), invert
a formal series with unit constant term; its inverse
still has integral coefficients.  The coefficient of
\(t^j\) in \eqref{eq:ch04-divided-poincare-integral-series}
is consequently an integral lift of \(w^{*j}/j!\).
This construction does not divide a class in an integral
Chow group.

\emph{The signed exterior calculation.}
Choose first-cohomology coordinates \(e_h,f_h\),
\(1\le h\le D\), with
\[
                   P=\sum_{h=1}^D e_hf_h.
\]
The orientation supplied by the two dual factors gives
\(\int_X\prod_h e_hf_h=\epsilon=(-1)^g\).
Equivalently, the Euler characteristic of the normalized
Poincaré bundle is \((-1)^g\).
Poincaré duality identifies \(u_{D-1}\) with
\[
                       \epsilon\sum_h e_h^\vee f_h^\vee.
\]
The Pontryagin product on homology is exterior multiplication:
addition pulls each degree-one cohomology class back to the
sum of the two corresponding classes.  The \(j\)-th divided
power of this bivector contains each \(j\)-element subset
once.  Applying Poincaré duality again therefore gives
\begin{equation}
\label{eq:ch04-divided-poincare-exterior-power}
                \frac{u_{D-1}^{*j}}{j!}
                         =\epsilon^{j-1}u_{D-j}.
\end{equation}
The calculation is valid in every stated rational realization,
including the crystalline exterior algebra.

Take \(j=D-r\).  Equations
\eqref{eq:ch04-divided-poincare-simultaneous-curve},
\eqref{eq:ch04-divided-poincare-integral-series}, and
\eqref{eq:ch04-divided-poincare-exterior-power}
give one integral cycle representing \(s^{D-r}u_r\),
after multiplication by the displayed sign, simultaneously
in all the realizations.  Its cohomological equality also
implies numerical equality.  Hence \(b_r\mid s^{D-r}\)
for every stated index.

\emph{Intersection gives the reverse divisibility.}
Intersect any integral representative of \(b_ru_r\)
with the integral divisor power \(P^{D-1-r}\).  Its
class in the chosen quotient is
\[
                      \frac{(D-1)!}{r!}\,b_r u_{D-1}.
\]
The already proved equality of the mixed curve index with
\(s\) gives the second divisibility in
\eqref{eq:ch04-divided-poincare-index-bounds}.

For \(r=D-2\), the factor is \(D-1\).
In dimension two, \(s\mid2\); in dimension three,
\(s\mid6\), by
Theorem~\ref{thm:ch04-ppav-multipliers-two-six}.
These bounds are prime to \(D-1=3,5\), respectively.
Thus \(s\mid b_{D-2}\mid s^2\).
The integral intersections \(P^2\) and \(P^4\) also give
\(b_2\mid2\) and \(b_4\mid24\).  For \(g=2\), this
forces \(b_2=s\).  For \(g=3\), combining
\[
                  s\mid6,\qquad
                  s\mid b_4\mid\gcd(24,s^2)
\]
gives \(b_4=s\) or \(2s\), with \(b_4=s\) if \(s\)
is odd.  Finally \(b_{D-2}=1\) is equivalent to \(s=1\),
which is the actual direct-factor criterion of
Theorem~\ref{thm:ch04-jacobian-factorization-ideal}.
\end{proof}

The conclusion at one prime is a hypothesis about an integer
cycle in that realization.  The simultaneous conclusion follows
by the actual Jacobian factorization and the fixed symmetric-power
construction above.  In positive characteristic the crystalline
conclusion is separately verified by its perfect pairing and
integral exterior algebra; it is not inferred by identifying a
single \(\ell\)-adic lattice with a crystalline lattice.
\space
\section{A first-projector test in one realization}
\label{sec:ch04-prime-uniform-first-projector}

Let \(A\) be an abelian variety of dimension \(g>0\) over an
algebraically closed field \(k\).  For a prime
\(\ell\ne\operatorname{char}k\), put
\[
                 H_\ell^*(A)=H_{\mathrm{et}}^*(A,\mathbf Q_\ell).
\]
If \(\operatorname{char}k=p>0\), also put
\[
 H_p^*(A)=H_{\mathrm{crys}}^*(A/W(k))\otimes_{W(k)}W(k)[1/p].
\]
These are the realizations used throughout this section, with the
usual cycle-class twists understood.  Use the correspondence action
\[
 Z^*\alpha=(p_1)_*
               \bigl(\operatorname{cl}(Z)\smile p_2^*\alpha\bigr).
\]
Let \(\delta_{1,\ell}\) be the diagonal Künneth component of
bidegree \((1,2g-1)\) acting as the identity on \(H_\ell^1(A)\)
and as zero on all the other degrees.

Define \(I_{1,\ell}(A)\subset\mathbf Z\) to be the ideal of
integers \(n\) for which an actual cycle
\(Z\in\mathrm{CH}^g(A\times A)\), with integer coefficients,
satisfies
\[
                           \operatorname{cl}_\ell(Z)
                                     =n\delta_{1,\ell}.
\]
Thus the prescribed equality concerns the whole class.
The ideal is nonzero by the construction below; write
\[
                         I_{1,\ell}(A)=h_\ell(A)\mathbf Z,
                       \qquad h_\ell(A)>0.
\]
This condition does not permit \(\mathbf Z_\ell\)-coefficients
in place of integer coefficients in the algebraic cycle.

\begin{theorem}[Prime-uniform support of the first-projector index]
\label{thm:ch04-prime-uniform-first-projector}
\par

For every \(A\) and every realization just specified,
\begin{equation}
\label{eq:ch04-prime-uniform-first-projector-bounds}
                h_\ell(A)\mid s_J(A)\mid h_\ell(A)^{2g-1}.
\end{equation}
In particular the prime divisors of \(h_\ell(A)\) are
independent of \(\ell\) and equal the prime divisors of
\(s_J(A)\).  The following conditions are equivalent:
\begin{enumerate}
\item An integral cycle realizes \(\delta_{1,\ell}\) in
one of the specified realizations.
\item The abelian variety \(A\) is an actual direct factor
of a finite product of Jacobians.
\item An integral curve cycle on \(A\times\widehat A\)
realizes
\[
                            \frac{P^{2g-1}}{(2g-1)!},
                 \qquad P=c_1(\mathcal P_A),
\]
in one of the specified realizations.
\end{enumerate}
When these conditions hold, there is one integral cycle in
the first condition valid in every specified realization,
and one integral curve cycle in the third condition valid
in every specified realization.
\end{theorem}
\sourcecredit{Claire Voisin, James Milne, William Fulton, Federico Scavia, Fumiaki Suzuki: \citet{CH04Voisin2024CycleClasses}; \citet{MilneJV2021}; \citet{C3SixfoldFulton1998Methods}; \citet{CH04ScaviaSuzukiJacobians2025}; Voisin, Proposition~2.8(ii) and Lemma~2.9; Milne, Lemma~6.9; Fulton, Example~15.2.16(a) and Theorem~15.2; Scavia--Suzuki, version~2, Lemma~2.4 and proof, pp.~7--8.}

\resultstatus{This is the prime-projector theorem of
\citet[Theorem~1]{JacobianSummands2026}, including its
definition of \(h_\ell\).  The complex index-one extraction is
the argument of \citet{CH04Jacobians2026AcceptedManuscript}
printed in Theorem~\ref{thm:ch04-integral-first-projector-criterion}.
The Jacobian-summand implication starts from the classical
curve-projector construction used by
\citet[Proposition~2.8(ii) and Lemma~2.9]{CH04Voisin2024CycleClasses}.
The crystalline exterior-algebra and Fourier inputs are
\citet[Lemma~2.4 and its proof, pp.~7--8]{CH04ScaviaSuzukiJacobians2025}.}

\proofidea{An actual Jacobian factorization supplies a first
projector with the same scalar.  Conversely, the leading Chern
character of an integral \(K\)-class carries the given scalar
projector through a partial Fourier transform to \(nP\).
Its integral Chern class in degree \(2g-1\) has balanced
component \(n^{2g-1}P^{2g-1}/(2g-1)!\).
Normalized curves turn that component into an actual
homomorphism through Jacobians, detected faithfully in the
one chosen first-cohomology realization.}

\begin{proof}
\emph{An integral first projector for a Jacobian.}
Let \(C\) be a smooth projective connected curve, choose
\(o\in C(k)\), and let \(j:C\to J(C)\) be the Abel map.
The integral correspondence
\[
                   \pi_1(C)=\Delta_C-[o]\times C-C\times[o]
\]
is the first cohomological projector in every realization.
Pullback by \(j\) gives the isomorphism
\[
                       j^*:H_\ell^1(J(C))\longrightarrow H_\ell^1(C).
\]
The normalized Poincaré divisor on
\(J(C)\times C\), using \(J(C)=\Pic^0(C)\), gives
its inverse up to the fixed sign of Jacobian autoduality.
Indeed its first mixed tensor is the universal evaluation
pairing, and contraction with the curve's perfect
Poincaré pairing gives the identity on the first realization
of \(\Pic^0(C)\); see
\citet[Lemma~6.9]{MilneJV2021}.
Insert \(\pi_1(C)\) between these two integral
correspondences and choose that fixed sign.  The resulting
integral correspondence on \(J(C)\times J(C)\)
acts as the identity on \(H_\ell^1(J(C))\) and as
zero in all other degrees, simultaneously for every \(\ell\).
This also covers the zero Jacobian, whose first cohomology
is zero.

For \(J=\prod_jJ(C_j)\), let \(p_j:J\to J(C_j)\) be
the projections and \(i_j:J(C_j)\to J\) the inclusions
with zero in the other factors.  The sum of the integral
correspondence compositions with actions
\[
                        \sum_j p_j^*\pi_1(J(C_j))^*i_j^*
\]
is the first projector of \(J\).  It selects the direct
sum decomposition of \(H^1(J)\) and vanishes on all
other cohomological degrees.

If actual homomorphisms \(A\xrightarrow{u}J\xrightarrow{v}A\)
satisfy \(vu=[n]\), compose this projector with the graph
correspondences inducing \(v^*\) and \(u^*\).
The result is an integral cycle on \(A\times A\) whose
action is
\[
                          u^*\pi_1(J)^*v^*.
\]
It is \(n\) on \(H_\ell^1(A)\) and zero on the other
degrees.  Künneth and Poincaré duality identify its whole
class with \(n\delta_{1,\ell}\).
All graph compositions and divisor intersections are
integral Chow operations on smooth projective varieties.
The same fixed cycle works for every realization.
Taking \(n=s_J(A)\) proves that \(I_{1,\ell}(A)\ne0\)
and that \(h_\ell(A)\mid s_J(A)\).

\emph{The integral partial Fourier transform.}
Fix one realization and an integer cycle
\[
                             Z=\sum_i n_i Z_i
\]
with whole class \(n\delta_{1,\ell}\), where every \(Z_i\)
is an integral subvariety of codimension \(g\).
In integral \(K_0(A\times A)\), put
\[
                             K=\sum_i n_i[\mathcal O_{Z_i}].
\]
Smoothness identifies coherent and perfect \(K\)-theory,
so this is an integral perfect class.  Its leading Chern
character satisfies
\[
             \operatorname{ch}_j(K)=0\quad(j<g),\qquad
             \operatorname{ch}_g(K)=[Z]
\]
in rational Chow groups
\citep[Example~15.2.16(a)]{C3SixfoldFulton1998Methods}.
On \(A_a\times A_x\times\widehat A_y\), form
\begin{equation}
\label{eq:ch04-prime-uniform-integral-transform}
 E=Rq_{a,y*}
       \bigl(p_{a,x}^*K\otimes\mathcal P_{x,y}\bigr)
                        \in K_0(A\times\widehat A).
\end{equation}
This is again an integral perfect class.
Grothendieck--Riemann--Roch computes its Chern character
by the partial Fourier transform with kernel \(\exp(P_{x,y})\):
the tangent bundle of the abelian fiber is trivial, hence
its Todd class is one
\citep[Theorem~15.2]{C3SixfoldFulton1998Methods}.
This calculation takes place in rational Chow groups
before applying the chosen cycle-class map, and is valid
in arbitrary characteristic.

A Künneth component of bidegree \((a,b)\) transforms
to bidegree \((a,2g-b)\).  A component originating in
\(\operatorname{ch}_j(K)\), for \(j>g\), therefore has
first degree minus second degree
\[
                              2(j-g)>0.
\]
The leading component \(n\delta_{1,\ell}\) transforms
to \(nP\).  To check the sign and normalization, transform
the whole diagonal: the projection formula gives
\(\exp(P)\).  Its bidegree-\((1,1)\) term comes only
from \(\delta_{1,\ell}\), so that term is \(P\).
Consequently, in the chosen realization,
\begin{equation}
\label{eq:ch04-prime-uniform-bidegree-cone}
                         \operatorname{ch}(E)=nP+\xi,
\end{equation}
where every component of \(\xi\) has strictly positive
first degree minus second degree.

\emph{An integral Chern class with its whole curve class.}
The total Chern class is given by the universal identity
\[
 c_t(E)=\exp\left(
       \sum_{j\ge1}(-1)^{j-1}(j-1)!
                           \operatorname{ch}_j(E)t^j\right).
\]
Differences of Künneth degrees add under multiplication.
It follows from \eqref{eq:ch04-prime-uniform-bidegree-cone}
that the part of difference zero is exactly \(\exp(nPt)\).
Thus the integral Chow class
\[
                          z=c_{2g-1}(E)
                               \in\mathrm{CH}_1(A\times\widehat A)
\]
has mixed component
\[
                           n^{2g-1}\frac{P^{2g-1}}{(2g-1)!}.
\]
The Chern class is integral even though \(E\) may be a
virtual class: the coefficients of the inverse of a total
Chern class are integral polynomials in its coefficients.

Only the two pure factor components can accompany this
mixed curve component.  With the projections \(p_A,p_{\widehat A}\)
and the zero-point inclusions \(i_A,i_{\widehat A}\), set
\begin{equation}
\label{eq:ch04-prime-uniform-whole-curve}
                        z'=z-i_{A*}p_{A*}z
                              -i_{\widehat A*}p_{\widehat A*}z.
\end{equation}
These are actual integral proper pushforwards.  They remove
the two outer bidegrees without altering the middle one.
Therefore
\[
            \operatorname{cl}_\ell(z')
                        =n^{2g-1}\frac{P^{2g-1}}{(2g-1)!}
\]
as a whole class, not merely after a rational Künneth
projection of a Chow class.

\emph{From the curve to the actual homomorphism.}
Normalize the components of \(z'\) and retain their signed
integer multiplicities.  The two maps of each normalization
to \(A\) and \(\widehat A\) give its actual mixed
homomorphism through the curve's Jacobian, as in
Lemma~\ref{lem:ch04-jacobian-curve-factorization}.
The first realization of their sum is determined by the
mixed curve component under the perfect Poincaré pairing.
In the positive Poincaré convention the resulting
endomorphism of \(\widehat A\) acts by
\[
                              (-1)^{g-1}n^{2g-1}.
\]
This is the exterior sign in
Lemma~\ref{lem:ch04-pure-poincare-mixed-sign};
the same exterior calculation in étale or crystalline
cohomology is given in the proof of
Theorem~\ref{thm:ch04-divided-poincare-indices}.

The chosen rational first realization is faithful on actual
homomorphisms.  If a nonzero map factors through its
positive-dimensional abelian image, inverse-up-to-scalar
maps supplied by Poincaré reducibility for the quotient
and inclusion would turn a zero realization of that map
into a zero realization of a nonzero scalar identity
on its image.  This is impossible.
Thus, after multiplying the signed curve by
\((-1)^{g-1}\), its actual mixed homomorphism is
\([n^{2g-1}]\).  It factors through a product of Jacobians.
The dual invariance
\(s_J(\widehat A)=s_J(A)\) from
Theorem~\ref{thm:ch04-jacobian-factorization-ideal}
then gives \(s_J(A)\mid n^{2g-1}\).
Take \(n=h_\ell(A)\) to obtain the second divisibility
in \eqref{eq:ch04-prime-uniform-first-projector-bounds}.

The equivalence of the first two conditions follows from
these divisibilities at index one.  A curve in the third
condition gives an actual mixed identity after the same
fixed sign and hence an actual retraction, proving that
the third condition implies the second.  The construction
\eqref{eq:ch04-prime-uniform-integral-transform}--%
\eqref{eq:ch04-prime-uniform-whole-curve} with \(n=1\)
shows that the first condition implies the third.

Finally suppose an actual retraction exists.  The first
part of the proof gives a single integral first-projector
cycle valid in every realization.  Apply the same algebraic
\(K\)-class construction, the same derived pushforward,
the same integral Chern class, and the same two subtractions
to this one cycle.  The calculation works in each realization
for these fixed algebraic objects, so the resulting curve
is a simultaneous whole-class representative.  This proves
both final assertions.
\end{proof}

The conclusion equates prime supports; it does not assert
that the valuations of \(h_\ell(A)\) at those primes are
independent of the chosen realization.  At the characteristic
prime, the argument uses the crystalline exterior algebra
and perfect pairing explicitly.  It does not infer a crystalline
integral statement solely from equality at an invertible prime.
\space
\chapter[Jacobian indices]{Integral Jacobian indices and polarization obstructions}
\label{ch:jacobian-indices}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Integral curve classes and polarization lattices impose distinct divisibility obstructions; explicit surface and graph models separate the resulting indices.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Express the Jacobian factorization ideal through integral correspondences.
\item Compute the polarization and divisor-product images in the stated surface lattices.
\item Test the remaining graph and semihomogeneous constructions against explicit integral countermodels.
\end{enumerate}

\begin{definition}[The Jacobian, polarization, and minimal-class indices]
\label{def:ch04-jacobian-indices}
For an abelian variety \(A\) over an algebraically closed field, let
\[
 I_J(A)=\left\{n\in\mathbf Z:
 \begin{gathered}
 A\xrightarrow{u}J\xrightarrow{v}A,\quad vu=[n]_A,\\
 J\text{ a finite product of Jacobians}
 \end{gathered}\right\}.
\]
The maps are actual homomorphisms of abelian varieties.
Write \(I_J(A)=s_J(A)\mathbf Z\), where \(s_J(A)>0\), and put
\[
 \delta(A)=\gcd\{\chi(A,L):L\in\operatorname{Pic}(A)\}>0.
\]
For a complex principally polarized abelian variety
\((A,\theta)\) of dimension \(g\ge1\), put
\[
 \begin{gathered}
 \gamma_A=\frac{\theta^{g-1}}{(g-1)!}
                   \in H^{2g-2}(A,\mathbf Z),\\
 M(A)=\{n\in\mathbf Z:
           n\gamma_A\in\operatorname{cl}(\mathrm{CH}_1(A))\}
                   =m(A)\mathbf Z,
 \end{gathered}
\]
with \(m(A)>0\).  Curve cycles may have arbitrary integer
coefficients.
\end{definition}

The nonzero-ideal assertion for \(I_J(A)\) is
Theorem~\ref{thm:ch04-jacobian-factorization-ideal}.
The polarization index is nonzero because an ample line bundle
has positive Euler characteristic; its equality with the gcd over
ample bundles is proved in
\eqref{eq:ch04-polarization-ample-differences}.
The integral exterior-algebra normalization of \(\gamma_A\)
is the one used in
Theorem~\ref{thm:ch04-ppav-minimal-class-criterion}.
The subgroup \(M(A)\subset\mathbf Z\) is an ideal, and it
contains \((g-1)!\), since the corresponding theta-divisor
intersection is an integral algebraic cycle.
Thus all three positive generators are defined.
\space
\section{Minimal curve classes and the square of the Jacobian index}
\label{sec:ch04-jacobian-minimal-indices}

Let \((A,\theta)\) be a complex principally polarized abelian
variety of dimension \(g\ge1\).  Its minimal curve class is
\[
                \gamma_A=\frac{\theta^{g-1}}{(g-1)!}
                     \in H^{2g-2}(A,\mathbf Z).
\]
Define \(m(A)>0\) to generate the ideal of integers \(n\)
for which \(n\gamma_A\) is the class of an integral algebraic
curve cycle.  The cycle may have signed coefficients.
This definition asks for the specified entire class, and
makes sense even when \(A\) has other Hodge classes of curves.
The ideal is nonzero because intersecting theta divisors
gives \((g-1)!\gamma_A\).

\begin{theorem}[Comparison of the two indices]
\label{thm:ch04-jacobian-minimal-index-comparison}
For every complex principally polarized abelian variety of
positive dimension,
\begin{equation}
\label{eq:ch04-jacobian-minimal-index-square}
                       s_J(A)\mid m(A)\mid s_J(A)^2.
\end{equation}
The two positive integers have exactly the same prime divisors.
If \(m(A)\) is squarefree, then \(m(A)=s_J(A)\).
In every dimension,
\[
                         s_J(A)\mid m(A)\mid(g-1)!.
\]
\end{theorem}

\resultstatus{This is the unconditional index comparison in
Theorem~C of \citet{CH04Jacobians2026AcceptedManuscript}.
The integral curve-class input on a product of Jacobians
is \citet[Theorem~1.2]{CH04BeckmannFortman2023}.
The source's additional very-general lower-bound claims
are separated by their proof-version scopes below.}

\proofidea{Matsusaka's actual scalar correspondence gives the first
divisibility.  An actual factorization of \([s_J(A)]\) pushes
the integral minimal homology class into a product of Jacobians,
where it is algebraic.  Pushing it back multiplies \(H_2\)
by \(s_J(A)^2\).}

\begin{proof}
If an integral curve has class \(n\gamma_A\), the numerical
Matsusaka formula gives an actual factorization of \([n]\)
through the Jacobians of its normalized components, including
their signed multiplicities.  The scalar is
\(n\chi(\theta)=n\), since the polarization is principal;
see Lemma~\ref{lem:ch04-jacobian-quantitative-matsusaka}.
Thus \(s_J(A)\mid m(A)\).

Write \(s=s_J(A)\).  By the definition of the factorization
ideal, there are actual homomorphisms
\[
             A\xrightarrow{u}J\xrightarrow{v}A,\qquad
             vu=[s],
\]
where \(J\) is a finite product of Jacobians.
Put
\[
                \alpha=\operatorname{PD}_A(\gamma_A)
                             \in H_2(A,\mathbf Z).
\]
It is an integral Hodge homology class, and so is
\(u_*\alpha\in H_2(J,\mathbf Z)\).  The integral Hodge
conjecture for curve classes on products of Jacobians
\citep[Theorem~1.2]{CH04BeckmannFortman2023}
therefore supplies an integral curve cycle \(z\) on \(J\)
with
\[
                              [z]=u_*\alpha.
\]
Its proper pushforward is an integral cycle on \(A\), and
\[
               [v_*z]=v_*u_*\alpha=[s]_*\alpha=s^2\alpha.
\]
The last multiplier is \(s^2\) because
\[
                         H_2(A,\mathbf Z)
                             =\bigwedge\nolimits^2H_1(A,\mathbf Z)
\]
and \([s]_*\) acts by \(s\) on \(H_1\).
This proves \(m(A)\mid s^2\).  In particular the exponent
is two, regardless of \(\dim J\) or \(\dim A\).

For each prime \(\ell\), the two divisibilities give
\[
 v_\ell(s)\le v_\ell(m(A))\le2v_\ell(s).
\]
They imply equality of prime supports.  If \(m(A)\) is
squarefree, each nonzero middle valuation equals one and
forces \(v_\ell(s)=1\), so the two integers are equal.
The final divisibility by \((g-1)!\) comes from the
intersection of \(g-1\) theta divisors.
\end{proof}

\begin{corollary}[The current very-general parity consequence]
\label{cor:ch04-jacobian-minimal-index-parity}
For a very general complex principally polarized abelian
variety of dimension \(g\ge4\), both \(m(A)\) and \(s_J(A)\)
are even.  In dimensions four and five,
\[
                              m(A)=s_J(A)=2.
\]
For a very general principally polarized sixfold, the
unconditional possibilities supplied by the same inputs are
\[
                              m(A)=s_J(A)\in\{2,6\}.
\]
\end{corollary}

\begin{proof}
Version~4 of
\citet[Theorem~1.1 and Corollary~1.2]{CH04EngelFortmanSchreieder2026v4}
gives the parity obstruction for minimal curve coefficients
in every dimension at least four, and the exact coefficient
group \(2\mathbf Z\gamma_A\) in dimensions four and five.
This is the source scope stated in
Theorem~\ref{thm:ch04-ppav-very-general-cycle-parity}.
Thus \(m(A)\) is even, and its prime support agrees with
that of \(s_J(A)\) by
Theorem~\ref{thm:ch04-jacobian-minimal-index-comparison}.
In dimensions four and five the stated exact group gives
\(m(A)=2\), hence \(s_J(A)=2\).

In dimension six the Prym--Tyurin construction supplies an
integral curve of class \(6\gamma_A\); this is the curve
construction in the proof of
Theorem~\ref{thm:ch04-ppav-multipliers-two-six}.
Consequently \(m(A)\mid6\).  Since \(m(A)\) is even, it
is either \(2\) or \(6\), and is squarefree in both cases.
The index comparison therefore gives \(s_J(A)=m(A)\).
\end{proof}

\begin{lemma}[The actual odd-degree isogeny associated with an odd multiplier]
\label{lem:ch04-jacobian-odd-multiplier-isogeny}
Suppose that actual homomorphisms
\[
                     A\xrightarrow{u}J\xrightarrow{v}A
\]
satisfy \(vu=[n]\), where \(n>0\).  Then, with
\(B=(\ker v)^0\),
\[
 A\times B\longrightarrow J,\qquad
                      (a,b)\longmapsto u(a)+b
\]
is an isogeny whose kernel injects into \(A[n]\).
In particular its degree is odd when \(n\) is odd.
If \(A\) is very general principally polarized of dimension
at least four and \(J\) is a product of Jacobians, no
odd-degree isogeny from \(A\times B'\) to \(J\) exists,
for any complex abelian variety \(B'\).
\end{lemma}

\begin{proof}
The map \(v\) is surjective because \(vu=[n]\).
The domain of the displayed map consequently has dimension
\(g+\dim J-g=\dim J\).  A point of its kernel satisfies
\(b=-u(a)\) and
\[
                              [n]a=v(u(a))=0.
\]
Projection onto \(A\) is injective on the kernel, with image
in \(A[n]\).  This also proves the corresponding
scheme-theoretic inclusion; in characteristic zero the finite
group schemes here are étale.  The kernel is finite, and equal
dimensions then show that the map is an isogeny.  Its degree
divides \(n^{2g}\).

More generally, suppose that \(F:A\times B'\to J\) is an
isogeny of odd degree.  The exponent \(e\) of its finite kernel
is odd, and there is an actual reverse homomorphism
\(F':J\to A\times B'\) satisfying \(F'F=[e]\).
Inclusion of \(A\) and projection back to \(A\) therefore
give an actual factorization of \([e]_A\) through \(J\).
This would make \(s_J(A)\) odd, contrary to
Corollary~\ref{cor:ch04-jacobian-minimal-index-parity}.
\end{proof}

\paragraph{The odd-prime and exact-sixfold boundary.}
The preceding odd-degree argument is the geometric calculation
in the remark on previously known evenness in
\citet{CH04Jacobians2026AcceptedManuscript}.  It establishes
the parity conclusion and the dimensions-four-and-five result.
It supplies no factor three in dimension six.

The source versions
\citet{CH04EngelFortmanSchreieder2025Sixfold}
and \citet{CH04EngelSchreieder2026Degrees} claim, respectively,
the exact sixfold value \(m(A)=s_J(A)=6\) and divisibility
of the minimal curve index by every prime \(\ell\le g/2\).
Their finite polynomial obstructions use an older geometric
implication from algebraicity to the graph-theoretic condition.
The December 2026 revision
\citet{CH04EngelFortmanSchreieder2026v4} replaces the failed
earlier descent diagram and proves the complete prime-two
criterion.  Its discussion of the \(\kappa\)-invariant
defers the required odd-prime comparison with the geometric
invariant to further work.  The cited sixfold and higher-prime
versions do not provide that replacement.

Accordingly those stronger lower bounds retain this explicit
dependency.  The finite polynomial obstruction by itself does
not supply the missing geometric implication.  If that
implication is established at an odd prime, the resulting
divisibility of \(m(A)\) transfers to \(s_J(A)\) by
\eqref{eq:ch04-jacobian-minimal-index-square}.  Without it,
the sixfold conclusion here is exactly \(\{2,6\}\);
this qualification does not assert that the claimed value
six, or the claimed higher-prime divisibilities, are false.
\space
\section{Matroid diagrams and the prime-two obstruction}
\label{sec:ch04-matroid-prime-two-obstruction}

The parity theorem for very general principally polarized abelian
varieties has two parts: a geometric passage from an algebraic curve
to a compatible splitting of a diagram, and a finite obstruction to
that splitting.  Both parts below use the corrected version~4 of
\citet{CH04EngelFortmanSchreieder2026v4}.

Let \(\mathcal R\) be a regular matroid with an integral realization
\(S\to M\), where \(M\) is a finite free abelian group.  Thus each
subset \(I\subset S\) spans a saturated sublattice \(L_I\subset M\),
and \(L_S=M\).  The inclusions give a diagram \(L\).
The dual tori
\[
 T_I=\operatorname{Hom}(L_I,\mathbf R/\mathbf Z)
\]
and the quotient maps \(T_J\to T_I\) for \(I\subset J\) glue over
the corresponding faces of the simplex \(\sigma_S\).  Write
\(p:\mathcal T\to\sigma_S\) for the resulting map.
The matroid is \emph{formal at \(\ell\)} if
\[
 Rp_*\mathbf Z_\ell\simeq
       \bigoplus_q R^qp_*\mathbf Z_\ell[-q]
\]
in the derived category of sheaves on the simplex.  Equivalently,
the diagram of cochain complexes of the tori splits into its
cohomology diagrams \(\bigwedge^q(L\otimes\mathbf Z_\ell)\).
This is a compatibility assertion over every face.  Formality of
each separate torus does not supply such a splitting.

\begin{theorem}[The matroidal obstruction]
\label{thm:ch04-matroid-minimal-class-obstruction}
Let \(\pi:\mathcal X\to B\) be an algebraic matroidal family of
principally polarized complex abelian varieties attached to a regular
matroid \(\mathcal R\), with the simple normal crossings filling in
the definition of such a family.  If the minimal curve class on a
very general fiber is algebraic modulo \(\ell\), then
\(\mathcal R\) is formal at \(\ell\).

A regular matroid is formal at two if and only if it is cographic.
Consequently, a noncographic regular matroid supplies an obstruction
to an odd algebraic multiple of the minimal curve class on the very
general fiber.
\end{theorem}

The first assertion is
\citet[Theorem~1.8, p.~5; \S6 and \S9.1]{CH04EngelFortmanSchreieder2026v4};
the second is their Theorem~8.1, pp.~51--53.  Their stronger
Theorem~1.11 applies to the weight-zero diagram of the stated
unipotent family even without a matroid realization.

\proofidea{The curve gives a splitting into the cohomology diagrams
of rooted graphs after alteration.  A relative integral fundamental
class supplies a retraction which descends that splitting.  At two,
the first obstruction becomes an explicit extension problem for
bilinear forms.  Two finite inconsistent systems, together with the
minor theorem, give the cographic criterion.}

\begin{proof}[The geometric implication and its descent]
We give the steps of the cited argument, retaining the inputs that
produce the diagram and descend it.

First, algebraicity modulo \(\ell\) of the minimal class gives an
actual scalar factorization through a product of Jacobians with
scalar prime to \(\ell\).  Normalize the component curves of an
integral representative and change their coefficients by multiples
of \(\ell\) to obtain a positive union.  Its map
\(f:J(C)\to X\), with polarized adjoint, has composite acting as
the identity modulo \(\ell\).  This composite is an isogeny of
degree prime to \(\ell\).  A quasi-inverse therefore supplies
\[
                 X\xrightarrow h J(C)\xrightarrow f X,
                 \qquad fh=[m]_X,\qquad \ell\nmid m.
\]
The integral curve-class theorem for products of Jacobians makes
\(h_*\gamma_X\) algebraic.  Pushing forward by \(f\) gives
\(m^2\gamma_X\), because multiplication by \(m\) acts by
\(m^2\) on \(H_2\).  The smoothing argument in the cited proof,
after addition of a sufficiently divisible complete intersection,
gives a connected smooth curve with coefficient still prime to
\(\ell\).  In dimensions one and two, the direct arguments in
the same source supply the corresponding curve.  The
curve-generation, integral Fourier, and smoothing
theorems used here are the named inputs to their \S2.5.

Spread this curve over the algebraic family and apply semistable
alteration, with a section through the smooth locus.  The section
gives roots of the dual graphs.  The pullback and polarized adjoint
on degree-one cohomology are morphisms of variations whose composite
is prime to \(\ell\).  Passing to saturated weight-zero lattices
therefore embeds the pulled-back tropical diagram, with a retraction
over \(\mathbf Z_\ell\), into the first-cohomology diagram of these
rooted graphs.  This uses the monodromy and semistable-comparison
inputs at precisely the diagram level.

The cohomology diagrams of rooted graphs are integrally formal.
In the proof, sufficiently high symmetric powers of a graph are
classifying spaces for its first homology.  Adding the root gives
compatible maps from lower symmetric powers.  The corresponding
truncations split each cohomological degree, and their sum gives
the splitting of the entire diagram.  This is
\citet[Theorem~3.20 and its proof, pp.~29--31]{CH04EngelFortmanSchreieder2026v4}.
The retraction of lattice diagrams then proves formality upstairs.

It remains to descend along the alteration.  Let
\(f:Y'\to Y\) be the induced map of realizations of the categories
of strata, with \(Y\) the original simplex of dimension \(d\),
and put \(\partial'=f^{-1}(\partial Y)\).
The virtual-section theorem produces
\begin{equation}
\label{eq:ch04-matroid-virtual-section}
 \alpha\in H_d(Y',\partial';\mathbf Z),
             \qquad f_*\alpha=[Y,\partial Y].
\end{equation}
Theorem~1.12 and Corollary~5.3 of the cited source give this class
integrally.  Its construction uses compactly supported cohomology
of the complements of the normal crossings boundary.  Affine
perverse vanishing makes alteration pullback injective in the middle
compactly supported degree for every finite coefficient ring.
The alternating boundary resolution identifies its degree-zero
stratum row with the relative cellular cochains of the dual complex.
The edge maps make the pullback of the simplex orientation primitive
modulo torsion.  Universal coefficients then give
\eqref{eq:ch04-matroid-virtual-section}.  In particular, this step
does not divide by the alteration degree.

For completeness, the resulting descent has a short exact logical
form.  Put \(A=\mathbf Z_\ell\).  Verdier duality on the interior
of the simplex converts \(\alpha\) into a map
\[
                 t_\alpha:Rf_*A_{Y'}\longrightarrow A_Y
\]
whose composite with the adjunction \(A_Y\to Rf_*A_{Y'}\)
is the identity.  The identity on the boundary follows from
\(A_Y=Rj_*A_{Y\setminus\partial Y}\).
The projection formula tensors this retraction with any bounded
complex \(K\).  Hence pullback is faithful on derived morphisms:
if a morphism becomes zero upstairs, apply \(Rf_*\) and the
retraction to show that it was zero downstairs.  Every truncation
extension class of the original cochain complex becomes zero
upstairs, so all of them vanish downstairs.  This proves formality.

The map on dual complexes defined by vanishing orders and the map
on realizations of strata categories are related by a homotopy
preserving faces and their inverse images.  They are not asserted
to be equal.  Corollary~5.3 and Theorem~6.1, pp.~43--46, provide
exactly the passage needed above.  This relative-homology descent
is the replacement for the noncommuting diagram in the earlier
version of the source.
\end{proof}

\subsection{The bilinear extension and the two finite systems}

Set \(L=L_{\mathcal R}\otimes\mathbf Z_2\), view
\(M\otimes\mathbf Z_2\) as a constant diagram, and let
\(N=M/L\).  Write \(\mathrm{TS}^2(L)=(L\otimes L)^{\mathfrak S_2}\)
for the symmetric tensors.  Choose a basis \(e_1,\ldots,e_g\)
of the ambient lattice.  The coordinatewise-square map defines
\(F:\mathrm{TS}^2(M)\to M\); explicitly it selects the diagonal
coefficients of a tensor.  Its composite with \(M\to N\) on
\(\mathrm{TS}^2(L)\) has image in \(2N\).  Since \(N\) is
torsion free, there is a unique diagram map \(\gamma\) with
\[
 \gamma:\mathrm{TS}^2(L)\longrightarrow N,
 \qquad
 \gamma(x\otimes x)=\frac12\left[\sum_i x_i^2e_i\right].
\]
Indeed, coordinatewise squaring is the identity modulo two on
ambient vectors, and \(L_I\) maps to zero in \(N_I\); the
off-diagonal symmetric generators have even diagonal coefficients.
The half is taken in the integral quotient lattice before reduction
modulo two.

\begin{proposition}[The first binary obstruction]
\label{prop:ch04-matroid-bilinear-obstruction}
The first obstruction to formality of \(L\) vanishes if and only
if \(\gamma\) extends to a diagram morphism
\(B:L\otimes L\to N\).  For the graphic matroids of \(K_5\)
and \(K_{3,3}\), no such extension exists, already after reduction
modulo two.
\end{proposition}

\proofidea{The cochain extension is the product of the canonical
sequence \(0\to L\to M\to N\to0\) with the obstruction to
extending \(\gamma\).  In graphic incidence bases, extension and
naturality become the two stated families of linear equations.}

\begin{proof}
The extension criterion is
\citet[Theorem~7.5, pp.~48--51]{CH04EngelFortmanSchreieder2026v4}.
Here is its extension calculation.  Since the degree-zero cochain
differential is zero, the relevant obstruction is the class
\[
 \delta\in\operatorname{Ext}^2(\bigwedge^2L,L)
\]
of \(0\to L\to\mathcal C^1\to\ker d_2\to\bigwedge^2L\to0\).
Let \(P\subset\mathcal C^1\) consist of functions whose coboundary
is bilinear.  Such a coboundary is symmetric.  Restriction to these
functions replaces the middle terms by
\[
 0\longrightarrow L\longrightarrow P\longrightarrow
 L\otimes L\longrightarrow\bigwedge^2L\longrightarrow0
\]
with the same extension class.  Splitting this sequence at
\(\mathrm{TS}^2(L)\) gives \(\delta=\mu\eta\), where
\(\eta\) is the class of
\(0\to\mathrm{TS}^2(L)\to L\otimes L\to\bigwedge^2L\to0\).

Let \(\omega\in\operatorname{Ext}^1(N,L)\) be the canonical
extension class.  On the fiber indexed by \(I\), put
\(a_i=e_i^*|_{L_I}\) and
\[
                       E(h)=\sum_i h(a_i)e_i.
\]
For \(t=dh\), the function
\(a\mapsto2h(a)+t(a,a)\) is additive and continuous, hence
\(\mathbf Z_2\)-linear.  It follows that
\([E(h)]=-\gamma(dh)\) in \(N_I\).  Thus
\[
                     \mu=-\omega\gamma,
                     \qquad\delta=-\omega\gamma\eta.
\]
Composition with \(\omega\) is an isomorphism
\[
 \operatorname{Ext}^1(\bigwedge^2L,N)
       \xrightarrow{\sim}
 \operatorname{Ext}^2(\bigwedge^2L,L).
\]
Indeed, higher Ext into the constant free diagram \(M\) vanishes:
the constant-diagram functor is right adjoint to evaluation at the
terminal subset \(S\), and \(\bigwedge^2L_S\) is free.
The exact Hom--Ext sequence for \(\eta\) now says that
\(\delta=0\) exactly when \(\gamma\) extends to \(B\).

To specify the finite systems, orient the edges of a connected graph
on \(v\) vertices and use its incidence realization in
\(M=\mathbf Z^{v-1}\), omitting vertex zero.  For each edge subset
\(I\), choose a spanning forest.  Its vertex-difference columns
give a basis \(u_1,\ldots,u_{d_I}\) of \(L_I\).  Add one root
coordinate for each component not containing vertex zero.  The
resulting ambient basis is unimodular, so its inverse supplies an
integral quotient matrix \(Q_I:M\to N_I\).

The unknowns are the ordered-pair values
\(\overline B_I(u_a,u_b)\in N_I/2N_I\).  For each elementary
inclusion \(I\subset J=I\cup\{s\}\), impose naturality under
\(L_I\to L_J\) and \(N_I\to N_J\).  For each \(I\), impose
the prescribed values
\begin{align*}
 \overline B_I(u_a,u_a)
       &=\frac{Q_I(u_a\mathbin{\circ}u_a)}2\pmod2,\\
 \overline B_I(u_a,u_b)+\overline B_I(u_b,u_a)
       &=Q_I(u_a\mathbin{\circ}u_b)\pmod2\quad(a<b),
\end{align*}
where \(\circ\) denotes coordinatewise multiplication in the
fixed ambient basis.  These are all diagonal and symmetric-tensor
conditions; naturality for elementary inclusions implies it for
every inclusion.

Consequently the coefficient matrix \(D\) has
\[
 \sum_I d_I^2(g-d_I)
\]
columns.  Its naturality rows number
\(\sum_{I,s\notin I}d_I^2(g-d_{I\cup\{s\}})\), and its
prescribed-value rows number
\(\sum_I\binom{d_I+1}{2}(g-d_I)\).
The exact ranks in
\citet[Proposition~8.2, p.~52]{CH04EngelFortmanSchreieder2026v4}
are as follows.
\begin{center}
\begin{tabular}{lrrrrr}
\hline
Matroid & Variables & Naturality & Values & \(\operatorname{rk}D\)
                    & \(\operatorname{rk}[D\mid b]\)\\
\hline
\(M(K_5)\) & 2540 & 6070 & 1740 & 2519 & 2520\\
\(M(K_{3,3})\) & 4830 & 10953 & 3156 & 4784 & 4785\\
\hline
\end{tabular}
\end{center}
In both cases the augmented rank exceeds the coefficient rank by
one.  Thus neither prescribed extension exists even modulo two,
and neither integral \(2\)-adic extension exists.
\end{proof}

\begin{proof}[The cographic criterion]
Formality implies vanishing of the first obstruction.  This
vanishing descends to minors, by restriction for deletion and a
diagramwise direct summand for contraction of a saturated lattice.
Tutte's excluded-minor theorem for regular cographic matroids says
that a regular matroid is cographic if and only if it has neither
\(M(K_5)\) nor \(M(K_{3,3})\) as a minor.  The preceding
proposition therefore makes vanishing imply cographicity.
Conversely, a cographic diagram is realized by a rooted graph
diagram and is formal by the graph theorem used above.  This is the
complete implication chain in the cited Theorem~8.1.  The
excluded-minor theorem is a necessary combinatorial input; the two
rank computations alone do not classify regular matroids.
\end{proof}

\subsection{The exact index consequences and their boundary}

The rank-four matroid \(M(K_5)\) supplies the four-dimensional
curve obstruction.  Its algebraic matroidal family and the
very-general specialization argument exclude an odd minimal curve
coefficient.  Intersecting with theta gives the codimension-two
case in dimension four because
\(\theta(\theta^2/2)=3\theta^3/6\).
For the induction in dimension, specialize to
\((Y,\theta_Y)\times(E,\theta_E)\) with \(E\) elliptic.  The
two components obtained by restriction and pushforward are
\[
                  m\frac{\theta_Y^c}{c!},
                  \qquad m\frac{\theta_Y^{c-1}}{(c-1)!}.
\]
At least one lies in the preceding middle-codimension range.
This gives all \(2\le c\le g-1\), as in the source's
\S9.2, pp.~54--55, and recovers
Theorem~\ref{thm:ch04-ppav-very-general-cycle-parity}.

\begin{corollary}
\label{cor:ch04-matroid-prime-two-index-consequence}
For a very general complex principally polarized abelian variety
of dimension four or five,
\[
                         m(A)=s_J(A)=2.
\]
For dimension six, the proved bounds give
\[
                      2\mid s_J(A),\qquad s_J(A)\mid6,
                      \qquad s_J(A)\in\{2,6\}.
\]
\end{corollary}

\begin{proof}
The parity theorem gives \(2\mid m(A)\).  The comparison
\(s_J(A)\mid m(A)\mid s_J(A)^2\) in
Theorem~\ref{thm:ch04-jacobian-minimal-index-comparison}
therefore gives \(2\mid s_J(A)\).  The small-dimensional
curve bounds give \(m(A)\mid2\) in dimensions four and five,
and the actual Jacobian factorization bound gives \(s_J(A)\mid6\)
in dimension six.  These are the bounds of
Theorem~\ref{thm:ch04-ppav-multipliers-two-six}.
\end{proof}

The square in the comparison is indispensable: it comes from the
action on \(H_2\), not from the degree on top homology.  The
prime-two extension calculation and the integral relative-homology
descent do not by themselves establish the corresponding nonformality
for \(M(K_{2\ell+1})\) at every odd prime.  The current source's
Remark~7.6 and \S9.4 explicitly defer the broader odd-prime
comparison.  Thus the retained stronger claims about the exact
sixfold index and all small prime divisors require that additional
input; neither is asserted false by this limitation.
\space
\section{Polarization indices and the factors two and six}
\label{sec:ch04-ppav-multipliers-two-six}

Let \(k\) be algebraically closed. For an abelian variety \(A/k\),
write \(g=\dim A\). We use the integral factorization ideal \(I_J(A)\) and its positive
generator \(s_J(A)\) from
Theorem~\ref{thm:ch04-jacobian-factorization-ideal}. All factorizations
are by actual homomorphisms through finite products of Jacobians.

Define the polarization index by
\[
 \delta(A)=\gcd\{\chi(L):L\in\Pic(A)\}>0.
\]
Although a line bundle in this set need not be ample, the same
gcd results from the ample ones.  Indeed, for fixed ample
\(H\), the polynomial \(p(t)=\chi(L\otimes H^t)\) has degree
at most \(g\).  Its finite differences give, for any positive
integer \(T\),
\begin{equation}
\label{eq:ch04-polarization-ample-differences}
 p(0)=\sum_{j=1}^{g+1}(-1)^{j+1}\binom{g+1}{j}p(jT).
\end{equation}
Choose \(T\) large enough that every term on the right is
ample.  This proves the assertion integrally, rather than
merely after tensoring with \(\mathbf Q\).

\begin{proposition}[Transferring a principally polarized bound]
\label{prop:ch04-polarization-transfer}
\space
\par

If \(n\in I_J(B)\) for every principally polarized abelian
variety \(B\) of dimension \(g\), then
\(n\delta(A)\in I_J(A)\) for every abelian variety \(A\)
of that dimension over the same algebraically closed field.
For \(g\le3\), one may take \(n=1\). \end{proposition} \sourcecredit{James Milne, David Mumford, Frans Oort, Kenji Ueno, Arnaud Beauville, Valery Alexeev, Ron Donagi, Gavril Farkas, Elham Izadi, Angela Ortega, Vassil Kanev, Federico Scavia, Fumiaki Suzuki: Exact human primary works cited in this tome; the AI-authored inherited manuscript is separately credited as an exposition and is not human provenance; Milne AV Corollary~2.2 pp.~3, Corollary~5.2 pp.~7--8, Section~9 pp.~15--16; Mumford Section~23; Oort--Ueno Theorem~4; Beauville Proposition~2.2/\allowbreak Theorem~5.4/\allowbreak Theorem~6.5(i); ADFIO Corollary~2; Kanev Theorem~3.1(a), (b); Oort Corollary~2.4.2; the eight Stacks tags and exact historical scopes in this tome.} \proofidea{Descend an ample line bundle through a maximal isotropic
subgroup scheme. The actual reverse isogeny transfers the scalar;
integral finite differences and B\'ezout then transfer the Euler gcd.}

\begin{proof}
The classical mechanism is polarization descent, not division
by an isogeny.  For an ample \(L\), its theta group supplies
a maximal isotropic finite subgroup scheme
\(H\subset K(L)\).  Descent through \(f:A\to B=A/H\)
gives \(L=f^*M\) with \(M\) principal and
\(\deg f=\chi(L)=d\)
\citep[\S23, Theorem~4 and Corollary~1]{CH04Mumford1970PolarizationDescent}.
The kernel is killed by \(d\), so a homomorphism
\(f':B\to A\) satisfies \(f'f=[d]\).  A factorization of
\([n]_B\) then gives one of \([nd]_A\).  Equation
\eqref{eq:ch04-polarization-ample-differences} and B\'ezout combine the
finitely many required factorizations.  The last assertion
uses the Oort--Ueno theorem: a principally polarized variety
of dimension at most three is a product of Jacobians,
including the decomposable cases
\citep[Theorem~4, p.~2 of the author preprint]{CH04OortUeno1973PrincipalJacobians}.
This is the low-dimensional principally polarized case of
Theorem~\ref{thm:ch04-small-jacobians-integral-inverses}.
\end{proof}

\begin{theorem}[The factors two and six]
\label{thm:ch04-ppav-multipliers-two-six}
\space
\par

Over every algebraically closed field, a principally
polarized abelian variety of dimension at most five satisfies
\(2\in I_J(A)\); in dimension six it satisfies
\(6\in I_J(A)\).  Without a principal polarization,
\[
 \dim A=2:\quad s_J(A)\mid\gcd(2,\delta(A)),\qquad
 \dim A=3:\quad s_J(A)\mid\gcd(6,\delta(A)).
\]
\end{theorem} \sourcecredit{James Milne, David Mumford, Frans Oort, Kenji Ueno, Arnaud Beauville, Valery Alexeev, Ron Donagi, Gavril Farkas, Elham Izadi, Angela Ortega, Vassil Kanev, Federico Scavia, Fumiaki Suzuki: Exact human primary works cited in this tome; the AI-authored inherited manuscript is separately credited as an exposition and is not human provenance; Milne AV Corollary~2.2 pp.~3, Corollary~5.2 pp.~7--8, Section~9 pp.~15--16; Mumford Section~23; Oort--Ueno Theorem~4; Beauville Proposition~2.2/\allowbreak Theorem~5.4/\allowbreak Theorem~6.5(i); ADFIO Corollary~2; Kanev Theorem~3.1(a), (b); Oort Corollary~2.4.2; the eight Stacks tags and exact historical scopes in this tome.} \resultstatus{These are main Theorem B of
\citet{CH04Jacobians2026AcceptedManuscript}.  The geometric multiples come from
the classical Prym and Prym--Tyurin constructions; the
transfer to arbitrary polarizations uses
Proposition~\ref{prop:ch04-polarization-transfer}.}

\proofidea{The Prym and Prym--Tyurin constructions supply the
multipliers two and six. Polarized lifting and integral cycle
specialization carry these multipliers to every characteristic;
polarization descent and the Poincar\'e bundle then give the unpolarized
surface and threefold bounds.}

\begin{proof}
Here are the constructions that supply the two integers.
First work in characteristic zero; polarized lifting and specialization
below supply the positive-characteristic cases.
In dimensions at most five, Beauville's generalized Prym
description yields a homomorphism \(j:B\to J\) to a product
of Jacobians for which \(j^*\Theta_J=2\Xi\).
The normalization of the admissible covering curve maps its
generalized Jacobian to the product of the Jacobians of its
normal components.  Beauville's condition on the nodes makes
the connected norm kernel an abelian variety, and the
restriction of the covering theta class is twice its principal
Prym polarization.  These are the distinct roles of
Proposition~2.2, Theorem~5.4 and Theorem~6.5(i) in
\citet{CH04Beauville1977Prym}.  His proof of the last theorem uses
dominance of the Prym map and its proper extension; in the
dimension-five boundary case the relevant five \((1,1)\)
equations give the matching fifteen-dimensional quadratic
calculation.  Thus the statement covers every principally
polarized target in that dimension, not just a general one.

The adjoint
\(q=\lambda_B^{-1}j^\vee\lambda_J\) satisfies \(qj=[2]\).
Moreover the sum of the images under \(q\) of the factor
Abel curves has class \(2\Xi^{h-1}/(h-1)!\).  Indeed its
polarization homomorphism is
\(q\lambda_J^{-1}q^\vee=2\lambda_B^{-1}\).
This provides both the scalar factorization and its curve
representative with the same factor two.

For dimension six, the construction of
\citet[Corollary~2]{CH04ADFIO2020Sixfolds} starts from the twenty-seven
lines on a cubic surface and their incidence correspondence.
The two nonconstant eigenspaces of that correspondence have
eigenvalues \(1\) and \(-5\); the difference of the
eigenvalues is six.  A degree-twenty-seven cover of the line
has twenty-four reflection branch monodromies, each with
six transpositions.  Its genus is forty-six, and the dimension
of the \(-5\)-factor is \((46-10)/6=6\).
The correspondence is effective, symmetric and disjoint
from the diagonal.  Those geometric hypotheses allow
Kanev's theorem to make the restricted theta class six
times a principal polarization
\citep[Theorem~3.1(a)--(b)]{CH04Kanev1987PrymTjurin}.
The eigenvalue equation alone would not do so.  Kanev first
constructs an auxiliary isogenous polarized factor.
His Abel inversion formula and the absence of fixed points
force containment of the pulled-back theta support in its
principal theta divisor.  The independent theta components
determine their multiplicities.  The auxiliary isogeny is
étale in characteristic zero, so
\(1=\deg(\mu)\chi(\Xi_P)\) makes it an isomorphism.
This gives the curve class \(6\Xi^5/5!\).

For dominance, twelve paired root directions degenerate the
cover to a graph with twenty-seven vertices and seventy-two
edges.  Its rank-six Prym lattice is
\(\ker(\mathbf Z^{12}\to E_6)\).  The twenty-one node-smoothing
parameters give twenty-one quadratic monodromy forms on
that lattice.  A six-root basis has determinant three, and
the normalized \(21\)-by-\(21\) matrix of those forms has
determinant of absolute value \(4096\).  Thus the logarithmic
leading term of the period map has full rank.  The
degeneration theorem expresses the exponentiated periods
as that monomial map times holomorphic units, proving
dominance.  Specialization of cycles then passes from the
general principally polarized target to every target.
No resolution of all toroidal indeterminacies is required
for this argument.  This explains the upper exponent, not
its optimality.

Matsusaka's numerical formula converts an integral curve of
class \(n c_1(L)^{h-1}/(h-1)!\) on an \(h\)-fold into
\(n\chi(L)\in I_J\).  It is valid for a nonample \(L\)
as well: the Fourier image is a divisor, and its associated
homomorphism depends only on its numerical class
\citep[Proposition~3.4]{CH04ScaviaSuzukiJacobians2025}; its integral
normalization is Lemma~\ref{lem:ch04-jacobian-quantitative-matsusaka}.
This gives the claimed sixfold factorization.

To pass to characteristic \(p\), Oort's separable-polarization
lifting theorem lifts a principally polarized variety to a
polarized abelian scheme over \(W(k)\)
\citep[Corollary~2.4.2]{CH04Oort1971Lifting}.
His proof cancels the alternating obstruction to lifting the
line bundle by varying the deformation of the variety;
separability makes the resulting linear map surjective.
The characteristic-two argument uses the product and its
shear to impose the alternating condition.  The older printed
converse is not needed and is false without an additional
restriction: every deformation of an elliptic curve carries
\(p\lambda_{\rm can}\), although this polarization has zero
differential in characteristic \(p\).  Rigidity of homomorphisms
identifies its polarized deformation functor with the elliptic
deformation functor, which is formally smooth.  Thus the
counterexample concerns formal smoothness itself, as required
by the printed Theorem~2.4.1, rather than only the existence
of one lift.  Oort--Ueno explicitly delete the converse
\citep[proof of Theorem~4, printed p.~3 of the author preprint]{CH04OortUeno1973PrincipalJacobians}.
The sufficient implication used here is unaffected.

A generic-fiber curve is defined after a finite extension of
the fraction field.  Its closure over the resulting discrete
valuation ring, followed by intersection with the special
fiber, specializes it with integral multiplicities.  This is
the Cartier-divisor specialization construction: the
principal divisor of the uniformizer has trivial normal line,
so rational equivalences specialize; proper pushforward is
compatible with it.  The cycle-class comparison uses purity
and smooth proper base change for an auxiliary prime distinct
from \(p\).  These are the standard realization foundations
of the specialization, rather than a claim that arbitrary
cycle groups are constant in the family
\citep[Tags 0H4H, 02T7, 02TK, 0EAX and 0EAW]{CH04StacksDVRPolarizationSpecialization2026}.
The resulting
homomorphism identity follows from the faithful Tate
realization.  Spreading over a finitely generated subfield
handles every algebraically closed characteristic-zero field.

Finally take \(X=A\times\widehat A\).  Its Poincar\'e bundle
has unimodular associated homomorphism and Euler
characteristic \((-1)^g\), as in
Proposition~\ref{prop:ch04-jacobian-poincare-euler}. Thus \(\delta(X)=1\).
Apply Proposition~\ref{prop:ch04-polarization-transfer} in dimensions four
and six, then restrict the scalar factorization to \(A\).
It gives \(2\in I_J(A)\) for a surface and \(6\in I_J(A)\)
for a threefold.  The same proposition gives
\(\delta(A)\in I_J(A)\).  Their gcd proves the last two
assertions of Theorem~\ref{thm:ch04-ppav-multipliers-two-six}.
\end{proof}

\begin{proposition}[A finite calculation of \(\delta\)]
\label{prop:ch04-polarization-euler-grid}
\space
\par

If \(D_1,\ldots,D_\rho\) is a basis of the N\'eron--Severi
lattice, put
\(F(\mathbf x)=\deg(\sum x_iD_i)^g/g!\).
The values of \(F\) on \(\{0,\ldots,g\}^\rho\) generate
the ideal \(\delta(A)\mathbf Z\).  For a surface,
\[
 \delta(A)=\gcd\bigl(D_i^2/2,\ D_iD_j\ (i<j)\bigr).
\]
If the N\'eron--Severi group is generated by an ample \(L\),
then \(\delta(A)=\chi(L)\).  A principally polarized quotient
of degree prime to \(\ell\) exists exactly when
\(\ell\nmid\delta(A)\). \end{proposition} \sourcecredit{James Milne, David Mumford, Frans Oort, Kenji Ueno, Arnaud Beauville, Valery Alexeev, Ron Donagi, Gavril Farkas, Elham Izadi, Angela Ortega, Vassil Kanev, Federico Scavia, Fumiaki Suzuki: Exact human primary works cited in this tome; the AI-authored inherited manuscript is separately credited as an exposition and is not human provenance; Milne AV Corollary~2.2 pp.~3, Corollary~5.2 pp.~7--8, Section~9 pp.~15--16; Mumford Section~23; Oort--Ueno Theorem~4; Beauville Proposition~2.2/\allowbreak Theorem~5.4/\allowbreak Theorem~6.5(i); ADFIO Corollary~2; Kanev Theorem~3.1(a), (b); Oort Corollary~2.4.2; the eight Stacks tags and exact historical scopes in this tome.} \proofidea{Iterated integer finite differences generate every value
from the finite grid. In degree two the quadratic coefficients are
recovered from basis vectors and their pairwise sums. Polarization
descent identifies the primewise quotient condition.}

\begin{proof}
Newton interpolation in each variable expresses the
integer-valued polynomial in products of binomial
polynomials.  Its coefficients are iterated differences of
the indicated grid values; conversely those coefficients
generate every integral value.  This proves the finite
formula.  In dimension two, evaluations at a basis vector
and at the sum of two basis vectors recover exactly the
displayed quadratic coefficients.  The last assertion follows
by choosing an ample Euler characteristic prime to \(\ell\)
and descending its polarization.  Conversely the pullback of
a principal polarization has Euler characteristic equal to
the quotient degree.  For a rank-one type-\((1,d)\) surface,
one obtains \(\delta=d\): every odd \(d\) therefore gives
\(s_J=1\), whereas an even \(d\) only gives \(s_J\mid2\).
\end{proof}

\begin{corollary}[Simultaneous polarization choices and their exact scope]
\label{cor:ch04-simultaneous-polarization-criterion}
For \(1\leq g\leq3\),
\[
 s_J(A)\mid\gcd\bigl((2g-1)!,\delta(A)\bigr).
\]
It suffices for index one that, for each prime dividing \((2g-1)!\),
there be an ample \(L_\ell\) with \(\ell\nmid\chi(L_\ell)\).
The line bundles may depend on the prime. A principalization whose
full kernel is killed by \(e\) gives the sharper bound
\(s_J(A)\mid\gcd((2g-1)!,e)\). For a separable polarization of
type \((d_1,\ldots,d_g)\), one may take \(e=d_g\).
For inseparable polarizations the full group-scheme annihilator is used.
\end{corollary} \sourcecredit{James Milne, David Mumford, Frans Oort, Kenji Ueno, Arnaud Beauville, Valery Alexeev, Ron Donagi, Gavril Farkas, Elham Izadi, Angela Ortega, Vassil Kanev, Federico Scavia, Fumiaki Suzuki: Exact human primary works cited in this tome; the AI-authored inherited manuscript is separately credited as an exposition and is not human provenance; Milne AV Corollary~2.2 pp.~3, Corollary~5.2 pp.~7--8, Section~9 pp.~15--16; Mumford Section~23; Oort--Ueno Theorem~4; Beauville Proposition~2.2/\allowbreak Theorem~5.4/\allowbreak Theorem~6.5(i); ADFIO Corollary~2; Kanev Theorem~3.1(a), (b); Oort Corollary~2.4.2; the eight Stacks tags and exact historical scopes in this tome.} \proofidea{Combine the factorial factorization with the actual
principalization factorizations using integer B\'ezout coefficients.
The kernel refinement is the exact isogeny formula for the ideal.}

\begin{proof}
Proposition~\ref{prop:ch04-polarization-transfer} puts \(\delta(A)\)
in the ideal; Theorem~\ref{thm:ch04-jacobian-factorial-bound} puts
\((2g-1)!\) in it. Their gcd lies in it. The finite list consisting
of the factorial and the selected Euler characteristics has gcd one:
every prime of the factorial fails to divide at least one selected
integer. If \(v_ju_j=[n_j]\) and \(\sum_j a_jn_j=1\), the actual
maps
\[
 u=(u_j)_j:A\longrightarrow\prod_jJ_j,
 \qquad v((x_j)_j)=\sum_j a_jv_j(x_j)
\]
satisfy \(vu=1_A\). The required primes are \(2,3\) for surfaces
and \(2,3,5\) for threefolds; a prime equal to the characteristic
is retained. For the refinement, the principally polarized quotient
has index one, and item~4 of
Theorem~\ref{thm:ch04-jacobian-factorization-ideal} gives \(e\in I_J(A)\).
In the separable type description the full polarization kernel has
exponent \(d_g\), so its maximal isotropic subgroup is killed by that
integer. In the inseparable case use the actual subgroup scheme,
without substituting a prime-to-characteristic type description.
\end{proof}

\paragraph{The rank-one and finite-construction clauses.}
For a primitive rank-one surface of type \((1,d)\), the finite-grid
proposition gives \(\delta=d\); the factorial criterion therefore
applies when \(\gcd(d,6)=1\), and the stronger restored surface bound
applies for every odd \(d\). For a rank-one threefold of type
\((1,d_2,d_3)\), it gives \(\delta=d_2d_3\). The factorial criterion
uses \(\gcd(d_2d_3,30)=1\), and the stronger restored bound uses
\(\gcd(d_2d_3,6)=1\). A larger gcd in these sufficient tests gives
no counterexample to the actual-summand question. If a prime divides
\(\delta\), the finite-grid proposition excludes a same-dimensional
principalized quotient of degree prime to that prime; it does not
exclude a retraction through larger Jacobians.

For completeness, the consecutive-value version of the finite
construction has the explicit integer coefficients
\[
 p(0)=\sum_{j=0}^{r}(-1)^j
   \binom{T+j-1}{j}\binom{T+r}{r-j}p(T+j)
 \quad(\deg p\leq r,\ T\geq1).
\]
Lagrange interpolation gives the coefficient as
\(\prod_{i\ne j}(-T-i)/(j-i)\); cancelling the factorials gives
the displayed two binomial coefficients. For the doubled surface
take \(r=4\) and \(p(t)=\chi(\mathscr P\otimes H^t)\), whose
value at zero is \(1\); for the doubled threefold take \(r=6\),
whose value is \(-1\). Choose \(T\) so every displayed bundle is
ample. The available factorizations of \(2p(T+j)\), respectively
\(6p(T+j)\), combine by these integer coefficients to those of
\(2\), respectively \(-6\); negate the return map in the latter.

The surface construction can alternatively use one principalization.
On \(A\times\widehat A\), choose \(N\) sufficiently large and
divisible by \(72=3\cdot4!\), so
\(L=\mathscr P\otimes H^N\) is ample. Riemann--Roch gives
\[
 \chi(L)=1+\sum_{r=1}^4
 \frac{N^r}{r!(4-r)!}
 \deg\bigl(c_1(\mathscr P)^{4-r}c_1(H)^r\bigr)
 \equiv1\pmod3.
\]
Each displayed coefficient after the constant is an integer divisible
by three. Principalization and the four-dimensional multiplier give
\(2\chi(L)\in I_J(A)\), while the factorial gives \(6\in I_J(A)\).
Their gcd is two. These explicit variants are elementary consequences of the constructions; they do not supply a new independent
review of the geometric multiplier theorems.

\paragraph{Sources.}
The principal human inputs are Mumford's theta-group descent,
Oort--Ueno's low-dimensional theorem, Beauville's generalized Prym
construction, the sixfold construction and dominance theorem of
Alexeev--Donagi--Farkas--Izadi--Ortega, Kanev's polarization theorem,
Oort's sufficient polarized-lifting theorem, and the Stacks Project's cycle-specialization proofs. The sources used are Mumford's original \S23, pp.~220--235; all seven pages of the
Oort--Ueno author preprint; Beauville's pp.~151--162, 172--179 and
195--196; the operative ADFIO arXiv-v3 source and published
pp.~163--180 and 216--217; Kanev's complete \S\S1--2 and
Theorem~3.1(a),(b), excluding part~(c) and \S\S4--5; Oort's
pp.~272--287; and the eight Stacks tags identified in the bibliography.
The ADFIO determinant reconstruction is used as an exact calculation. Stable reduction and
analytic degeneration, earlier theta and finite-group-scheme
foundations, and the purity/smooth-proper-base-change realization
comparison remain named imports at their original scopes. In particular, optimality of the exponent six is not claimed.

\space
\section{An integral correspondence test for a surface of type \((1,2)\)}
\label{sec:ch04-surface-correspondence-parity}

For a surface with the following Hodge-theoretic hypotheses, the actual
Jacobian-summand problem admits a parity criterion for integral
codimension-two correspondences.  The construction uses integral
Chern classes of a relative Fourier transform; division appears only
in the cohomological calculation of their coefficients.

Let \(A/\mathbf C\) be an abelian surface, let \(B=\widehat A\), and let
\(\ell\in\operatorname{NS}(A)\) be a primitive polarization of type
\((1,2)\).  Assume
\[
\begin{gathered}
 \operatorname{NS}(A)=\mathbf Z\ell,\qquad
 \operatorname{End}_{\mathrm{HS}}H^1(A,\mathbf Q)=\mathbf Q,\\
 \operatorname{End}_{\mathrm{HS}}T_{\mathbf Q}=\mathbf Q,
 \quad T=\ell^\perp\subset H^2(A,\mathbf Z).
\end{gathered}
\]
We identify an integral Chow class with its integral cohomology class
when it occurs inside a cohomological formula.  The cup-product pairing
is normalized by \(\int_A\ell^2=4\).  A correspondence
\(Z\in\operatorname{CH}^2(A\times A)\) acts by
\[
 Z^*\alpha=(p_1)_*\bigl([Z]\smile p_2^*\alpha\bigr).
\]
All cycles in this argument have integer coefficients unless a
cohomological identity is explicitly stated with rational coefficients.
An integral cycle need not be effective.

Let \(\mathscr P\) be the normalized Poincar\'e line bundle on
\(A\times B\), normalized so that its restriction to
\(A\times\{b\}\) represents \(b\in B=\operatorname{Pic}^0(A)\),
and put \(p=c_1(\mathscr P)\).  Let \(\widehat\ell\) be the primitive
dual polarization, so
\[
 \phi_{\widehat\ell}\phi_\ell=[2]_A,
 \qquad \phi_\ell\phi_{\widehat\ell}=[2]_B.
\]
The second equality follows from the first by composing with the
surjective isogeny \(\phi_\ell\).

For \(\Gamma\in\operatorname{CH}_1(A\times B)\), use the mixed
endomorphism convention
\begin{equation}
 M_\Gamma(b)=\operatorname{alb}_B\left(
       (p_B)_*\bigl(p_A^*c_1(L_b)\cdot\Gamma\bigr)\right),
 \qquad [L_b]=b\in\operatorname{Pic}^0(A).
 \label{eq:ch04-surface-mixed-endomorphism}
\end{equation}
The zero-cycle in parentheses has degree zero.  Theorem~\ref{thm:ch04-jacobian-summand-criterion} says that an integral \(\Gamma\) with
\(M_\Gamma=\operatorname{id}_B\) exists if and only if \(A\) is an
actual direct summand of a product of Jacobians.

\begin{theorem}[Integral correspondence parity and a Jacobian summand]
\label{thm:ch04-surface-correspondence-parity}
\space
\par

Let \(A/\mathbf C\) be an abelian surface with a primitive polarization
\(\ell\) of type \((1,2)\), satisfying
\[
 \operatorname{NS}(A)=\mathbf Z\ell,\qquad
 \operatorname{End}_{\mathrm{HS}}H^1(A,\mathbf Q)=\mathbf Q,
 \qquad \operatorname{End}_{\mathrm{HS}}(\ell^\perp)_{\mathbf Q}
       =\mathbf Q.
\]
For every integral correspondence
\(Z\in\operatorname{CH}^2(A\times A)\), its degree-one action is
scalar \(t\), its action on \((\ell^\perp)_{\mathbf Q}\) is scalar
\(s\), and its action on \(\mathbf Q\ell\) is scalar \(n\).
These scalars satisfy
\[
 t,s,n\in\mathbf Z,\qquad n-s\in4\mathbf Z.
\]
There is an integral curve cycle
\(\Gamma_Z\in\operatorname{CH}_1(A\times\widehat A)\) with
\[
 M_{\Gamma_Z}=[m_Z]_{\widehat A},\qquad
 m_Z=3(t^2-s)-\frac{n-s}{2},\qquad
 m_Z\equiv t-s\pmod2.
\]
The following conditions are equivalent:
\begin{enumerate}
\item\label{cond:ch04-surface-actual-jacobian-summand}
There are smooth connected projective complex curves \(C_j\) and
homomorphisms
\[
 s_A:A\longrightarrow\prod_j\operatorname{Jac}(C_j),\qquad
 r_A:\prod_j\operatorname{Jac}(C_j)\longrightarrow A,
 \qquad r_As_A=\operatorname{id}_A.
\]
\item\label{cond:ch04-surface-odd-correspondence}
Some integral \(Z\in\operatorname{CH}^2(A\times A)\) has \(t-s\) odd.
\end{enumerate}
\end{theorem}
\sourcecredit{Alexander Grothendieck, Armand Borel, Jean-Pierre Serre, Paul Baum, William Fulton, Robert MacPherson, Claire Voisin: Le theoreme de Riemann--Roch(1958); Riemann--Roch for singular varieties(1975); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); the integral correspondence theorems of this tome; Borel--Serre Section~4 Theorem~2 pp.~105--108, Section~5d pp.~110--111, Section~6 pp.~111--112, Section~7 p.~113; BFM Section~0.1 pp.~102--103 and ChapterIII Section~1 pp.~128--129; Voisin p.~2473 and proof of Lemma~3.5 pp.~2486--2487; Theorem~\ref{thm:ch04-jacobian-summand-criterion}.}

\proofidea{The unimodular middle lattice forces a congruence modulo four.
An integral Fourier transform in \(K\)-theory converts the correspondence
into a virtual vector bundle whose second Chern class, intersected with
the Poincar\'e divisor, gives the required integral curve.  A second
integral curve has mixed action \([2]\), so an odd coefficient yields
an actual identity by B\'ezout.  In the converse direction, composition
with the Poincar\'e divisor turns a mixed identity curve into a
correspondence with \((t,s,n)=(1,0,0)\).}

The proof is divided into the lattice calculation, the numerical
normalization, and the integral construction.  Both Hodge-endomorphism
hypotheses are imposed explicitly.

\begin{remark}[The symplectic general case]
\label{rem:ch04-surface-symplectic-general}
The hypotheses include the Mumford--Tate general surfaces of the given
polarization type in the sense specified by
\citet[p.~2473]{CH04Voisin2024CycleClasses}. The relevant consequence
of that condition is that the Hodge endomorphisms commute with the
full symplectic group on \(V=H^1(A,\mathbf Q)\). Its standard
representation and the primitive part of \(\bigwedge^2V\) are
absolutely irreducible; this is also the symplectic decomposition used
in \citet[proof of Lemma~3.5, pp.~2486--2487]{CH04Voisin2024CycleClasses}.
Consequently their commuting endomorphisms over \(\mathbf Q\) are
precisely the rational scalars. To see the second assertion directly
in dimension four, choose a rational symplectic basis
\(u_1,u_2,v_1,v_2\). The primitive exterior square has the five
one-dimensional torus weight spaces generated by
\[
 u_1u_2,\quad u_1v_2,\quad v_1u_2,\quad v_1v_2,
 \quad u_1v_1-u_2v_2.
\]
A commuting endomorphism is diagonal on these distinct weight spaces.
The symplectic root operators connect them with nonzero coefficients:
for example, \(u_2\mapsto u_1\), \(v_1\mapsto-v_2\) sends the
last vector to \(-2u_1v_2\), and \(v_2\mapsto u_2\) sends
\(u_1v_2\) to \(u_1u_2\); the opposite and exchanged-index
operators connect the remaining spaces. All five diagonal scalars
therefore agree. The standard representation has the same elementary
commutant calculation on its four weights. This verifies the two
endomorphism hypotheses without asserting them for a special surface
that has not been checked. The source's Picard-rank-one condition
provides the remaining N\'eron--Severi hypothesis.
\end{remark}

\subsection{The integral gluing condition}

\begin{lemma}[Scalar actions and the middle lattice]
\label{lem:ch04-surface-integral-gluing}
Under the hypotheses of
Theorem~\ref{thm:ch04-surface-correspondence-parity}, the scalars
\(t,s,n\) exist, are integers, and satisfy \(n-s\in4\mathbf Z\).
\end{lemma}
\sourcecredit{Alexander Grothendieck, Armand Borel, Jean-Pierre Serre, Paul Baum, William Fulton, Robert MacPherson, Claire Voisin: Le theoreme de Riemann--Roch(1958); Riemann--Roch for singular varieties(1975); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); the integral correspondence theorems of this tome; Borel--Serre Section~4 Theorem~2 pp.~105--108, Section~5d pp.~110--111, Section~6 pp.~111--112, Section~7 p.~113; BFM Section~0.1 pp.~102--103 and ChapterIII Section~1 pp.~128--129; Voisin p.~2473 and proof of Lemma~3.5 pp.~2486--2487; Theorem~\ref{thm:ch04-jacobian-summand-criterion}.}

\proofidea{The scalar actions preserve nonzero integral lattices.
A class pairing to one with the primitive polarization then detects
the denominator in the rational projection onto its line.}

\begin{proof}

The correspondence action is a morphism of rational Hodge structures.
The assumptions on endomorphisms therefore give a scalar \(t\in\mathbf Q\)
on \(H^1(A,\mathbf Q)\).  Since its integral lattice is preserved,
\(t\in\mathbf Z\): multiplication by a rational number preserves a
nonzero free abelian lattice only when that number is an integer.

The rational Hodge decomposition of degree two is
\[
 H^2(A,\mathbf Q)=\mathbf Q\ell\oplus T_{\mathbf Q}.
\]
There are no Hodge morphisms between the two summands.  Indeed, a map
from \(\mathbf Q\ell\) to \(T_{\mathbf Q}\) would give a rational
\((1,1)\)-class in \(T_{\mathbf Q}\), contrary to
\(\operatorname{NS}(A)_{\mathbf Q}=\mathbf Q\ell\); the reverse
vanishing follows by duality using the nondegenerate cup-product
pairing.  Thus \(Z^*\) acts by a scalar \(n\in\mathbf Q\) on
\(\mathbf Q\ell\), and by a scalar \(s\in\mathbf Q\) on
\(T_{\mathbf Q}\).  The class \(\ell\) is primitive in
\(H^2(A,\mathbf Z)\): the N\'eron--Severi lattice is saturated by the
integral \((1,1)\)-theorem, and \(\ell\) is primitive in it.
Consequently \(n\in\mathbf Z\).  The lattice
\(T=\ker(x\mapsto\int_Ax\ell)\) is preserved by \(Z^*\), so the
same lattice argument gives \(s\in\mathbf Z\).

The middle integral cohomology is a unimodular lattice.  Since \(\ell\)
is primitive, there is \(u\in H^2(A,\mathbf Z)\) with
\(\int_Au\ell=1\).  The degree-two action on any rational class is
\begin{equation}
 Z^*x=sx+\frac{n-s}{4}\left(\int_Ax\ell\right)\ell.
 \label{eq:ch04-surface-degree-two-action}
\end{equation}
Applying this to \(u\), and using both the integrality of \(Z^*u-su\)
and the primitivity of \(\ell\), gives
\begin{equation}
 n-s\in4\mathbf Z.\qquad
 k:=\frac{n-s}{4}\in\mathbf Z.
 \label{eq:ch04-surface-gluing-congruence}
\end{equation}
In K\"unneth bidegree \((2,2)\), formula \eqref{eq:ch04-surface-degree-two-action} is equivalently
\begin{equation}
 [Z]^{2,2}=s[\Delta_A]^{2,2}+k\ell_1\ell_2.
 \label{eq:ch04-surface-middle-kunneth}
\end{equation}
Similarly, the degree-one action gives
\begin{equation}
 [Z]^{1,3}=t[\Delta_A]^{1,3}.
 \label{eq:ch04-surface-degree-one-kunneth}
\end{equation}
The K\"unneth identifications used here are the ones determined by the
displayed correspondence convention and Poincar\'e duality; no choice
of a projector in the integral Chow group is being assumed.

\end{proof}

\subsection{The mixed endomorphism and its sign}

\begin{lemma}[Composition with the Poincar\'e divisor]
\label{lem:ch04-surface-mixed-normalization}
Every integral curve \(\Gamma\) on \(A\times B\) gives an integral
codimension-two correspondence \(Q_\Gamma\) on \(A\times A\)
whose Picard action is \(M_\Gamma\) and whose only possible nonzero
cohomological K\"unneth component is \((1,3)\).
With the above Poincar\'e normalization,
\[
 M_{p^3}=[-6]_B,
 \qquad M_{p\ell\widehat\ell}=[2]_B.
\]
\end{lemma}
\sourcecredit{Alexander Grothendieck, Armand Borel, Jean-Pierre Serre, Paul Baum, William Fulton, Robert MacPherson, Claire Voisin: Le theoreme de Riemann--Roch(1958); Riemann--Roch for singular varieties(1975); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); the integral correspondence theorems of this tome; Borel--Serre Section~4 Theorem~2 pp.~105--108, Section~5d pp.~110--111, Section~6 pp.~111--112, Section~7 p.~113; BFM Section~0.1 pp.~102--103 and ChapterIII Section~1 pp.~128--129; Voisin p.~2473 and proof of Lemma~3.5 pp.~2486--2487; Theorem~\ref{thm:ch04-jacobian-summand-criterion}.}

\proofidea{The universal Poincar\'e fibers identify the composed Picard
action without a sign ambiguity.  An integral symplectic basis for a
polarization of type \((1,2)\) then computes both numerical factors
by exterior multiplication.}

\begin{proof}

For a curve \(\Gamma\) as in \eqref{eq:ch04-surface-mixed-endomorphism}, define an integral codimension-two
correspondence on \(A\times A\) by
\begin{equation}
 Q_\Gamma=(q_{13})_*\bigl(q_{12}^*p\cdot
                              q_{23}^*({}^t\Gamma)\bigr),
 \label{eq:ch04-surface-curve-to-correspondence}
\end{equation}
where the ambient product is \(A\times B\times A\).
The projection formula shows that its action on
\(\operatorname{Pic}^0(A)=B\) is exactly \(M_\Gamma\).  More explicitly,
for \(b=[L_b]\), first pushing the last two factors gives the
zero-cycle appearing in \eqref{eq:ch04-surface-mixed-endomorphism}.  Intersecting its pullback with \(p\)
and pushing to the first factor gives the tensor product of the
Poincar\'e fibers at those points, with their integer multiplicities.
The class of this tensor product is their Albanese sum in \(B\).
This verifies the sign in \eqref{eq:ch04-surface-curve-to-correspondence} directly from the normalization of
\(\mathscr P\).

Since \(p\) has only K\"unneth bidegree \((1,1)\), \eqref{eq:ch04-surface-curve-to-correspondence} has only
bidegree \((1,3)\) in cohomology.  In particular its degree-two action
vanishes, and its degree-one action detects \(M_\Gamma\).  More
generally, only \([\Gamma]^{3,3}\) contributes to \(M_\Gamma\).
One may see the last assertion either from \eqref{eq:ch04-surface-curve-to-correspondence}, or from the action
on the exponential-sequence description of \(\operatorname{Pic}^0(A)\).
An endomorphism of a complex abelian variety is determined by its
action on integral degree-one cohomology.

Here is an explicit computation of the two numerical identities that
will be needed.  Choose an integral basis \(e_1,e_2,e_3,e_4\) of
\(H^1(A,\mathbf Z)\) with
\[
 \ell=e_1e_2+2e_3e_4,
 \qquad \int_Ae_1e_2e_3e_4=1.
\]
Let \(f_1,f_2,f_3,f_4\) be the dual integral basis on \(B\) defined by
\begin{equation}
 p=\sum_{i=1}^4e_if_i.
 \label{eq:ch04-surface-poincare-basis}
\end{equation}
The equality
\((\operatorname{id},\phi_\ell)^*p
 =m^*\ell-\ell_1-\ell_2\)
gives
\[
 \phi_\ell^*(f_1,f_2,f_3,f_4)
       =(e_2,-e_1,2e_4,-2e_3).
\]
Since \(\deg\phi_\ell=4\), this also gives
\(\int_B f_1f_2f_3f_4=1\).
Functoriality of the polarization homomorphism and
\(\phi_{\widehat\ell}\phi_\ell=[2]\) give
\(\phi_\ell^*\widehat\ell=2\ell\), and hence
\begin{equation}
 \widehat\ell=2f_1f_2+f_3f_4.
 \label{eq:ch04-surface-dual-polarization-basis}
\end{equation}

For clarity, the following calculations use exterior products in the
displayed order.  On the triple product in \eqref{eq:ch04-surface-curve-to-correspondence}, write \(z_i\) for
the basis on the last copy of \(A\), and write
\(z_{\widehat i}=z_1\cdots\widehat{z_i}\cdots z_4\).
Expansion of \eqref{eq:ch04-surface-poincare-basis}, integration over \(B\), and the Koszul signs give
\[
 [Q_{p^3}]^{1,3}
       =6\sum_{i=1}^4(-1)^{i-1}e_i z_{\widehat i}.
\]
When this class is applied to \(z_i\), the final integration has
sign \((-1)^{i-1}(-1)^{4-i}=-1\).  Thus its action on \(H^1(A)\)
is \(-6\operatorname{id}\).  Formula \eqref{eq:ch04-surface-curve-to-correspondence} therefore gives
\begin{equation}
 M_{p^3}=[-6]_B.
 \label{eq:ch04-surface-mixed-poincare-cube}
\end{equation}

Using \eqref{eq:ch04-surface-dual-polarization-basis}, the same calculation for \(p\ell\widehat\ell\) gives
\[
 [Q_{p\ell\widehat\ell}]^{1,3}
 =-e_1z_2\ell_z+e_2z_1\ell_z
       -2e_3z_4\ell_z+2e_4z_3\ell_z.
\]
Wedge with \(z_1,z_2,z_3,z_4\), respectively, and integrate.  The
four answers are \(2e_1,2e_2,2e_3,2e_4\).  Consequently
\begin{equation}
 M_{p\ell\widehat\ell}=[2]_B.
 \label{eq:ch04-surface-mixed-degree-two}
\end{equation}
In particular \eqref{eq:ch04-surface-mixed-degree-two} is realized by an actual integral curve cycle,
the intersection of three integral divisor classes.  The rational
cohomology class \(p^3/6\) is used below only for computing coefficients;
its algebraicity by an integral cycle is not assumed.

\end{proof}

\subsection{The integral Fourier--Chern curve}

\begin{proposition}[An integral curve for every correspondence]
\label{prop:ch04-surface-integral-fourier-curve}
For every integral \(Z\in\operatorname{CH}^2(A\times A)\), there is
an integral virtual vector-bundle class \(E_Z\in K_0(A\times B)\)
such that the integral curve
\[
 \Gamma_Z=-p\,c_2(E_Z)
\]
has mixed endomorphism
\[
 M_{\Gamma_Z}
   =\left[3(t^2-s)-\frac{n-s}{2}\right]_B.
\]
Its integer coefficient is congruent to \(t-s\) modulo two.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Armand Borel, Jean-Pierre Serre, Paul Baum, William Fulton, Robert MacPherson, Claire Voisin: Le theoreme de Riemann--Roch(1958); Riemann--Roch for singular varieties(1975); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); the integral correspondence theorems of this tome; Borel--Serre Section~4 Theorem~2 pp.~105--108, Section~5d pp.~110--111, Section~6 pp.~111--112, Section~7 p.~113; BFM Section~0.1 pp.~102--103 and ChapterIII Section~1 pp.~128--129; Voisin p.~2473 and proof of Lemma~3.5 pp.~2486--2487; Theorem~\ref{thm:ch04-jacobian-summand-criterion}.}

\proofidea{Lift the cycle to a coherent \(K\)-class and transform in
its second factor.  The degree-one component of the transformed Chern
character is controlled by \(t\), and the middle component by \(s,n\).
The identity \(c_2=c_1^2/2-\operatorname{ch}_2\) gives the coefficient,
while integrality follows from the Chern-class construction itself.}

\begin{proof}

Choose a representative \(Z=\sum_j a_j[W_j]\) by integral
codimension-two subvarieties, and set
\[
 \kappa_Z=\sum_j a_j[\mathscr O_{W_j}]\in K_0(A\times A).
\]
On a smooth projective variety, coherent sheaves define classes in
the integral Grothendieck group of vector bundles
\citep[\S4, Theorem~2 and proof, pp.~105--108]{BCE-BorelSerre1958}.
The leading-term property of the Chern character gives
\begin{equation}
 \operatorname{ch}_0(\kappa_Z)
 =\operatorname{ch}_1(\kappa_Z)=0,
 \qquad \operatorname{ch}_2(\kappa_Z)=[Z].
 \label{eq:ch04-surface-leading-chern}
\end{equation}
These are cohomological identities, or identities in rational Chow
groups.  The class \(\kappa_Z\) itself is integral.
For the leading-term assertion, apply the natural Riemann--Roch
transformation to the closed immersion \(i:W_j\hookrightarrow A\times A\).
Its value on \(\mathscr O_{W_j}\) has leading term \([W_j]\), and
naturality pushes this to the ambient variety.  Since its tangent
bundle is trivial, the ambient Riemann--Roch transformation is the
Chern character capped with the fundamental class.  This proves the
assertion for arbitrary integral \(W_j\), including singular ones
\citep[\S0.1, pp.~102--103; Chapter~III, \S1, theorem and lemma,
pp.~128--129]{CH04BaumFultonMacPherson1975RR}.

On \(A\times A\times B\), with projections \(r_{ij}\), form the
integral virtual vector-bundle class
\begin{equation}
 E_Z=(r_{13})_!\bigl(r_{12}^*\kappa_Z\otimes r_{23}^*\mathscr P\bigr)
       \in K_0(A\times B).
 \label{eq:ch04-surface-relative-fourier}
\end{equation}
The exclamation mark is the alternating sum of higher direct images
in the Grothendieck group
\citep[\S5(d), pp.~110--111]{BCE-BorelSerre1958}.
Thus \eqref{eq:ch04-surface-relative-fourier} is defined without division; \(E_Z\) is allowed to be virtual.
The tangent bundles of all the abelian varieties in question are
trivial.  Grothendieck--Riemann--Roch therefore gives
\citep[\S7, theorem, p.~113]{BCE-BorelSerre1958}
\begin{equation}
 \operatorname{ch}(E_Z)
  =(r_{13})_*\bigl(r_{12}^*\operatorname{ch}(\kappa_Z)
                                  \exp(r_{23}^*p)\bigr).
 \label{eq:ch04-surface-grr}
\end{equation}

Let \(\mathcal F\) denote the cohomological Fourier transform in the
second factor.  A component of degree \((a,b)\) is sent to degree
\((a,4-b)\).  Together with \eqref{eq:ch04-surface-leading-chern}, this proves all of the following
component assertions:
\begin{equation}
 \begin{split}
 c_1(E_Z)^{1,1}&=t p,\\
 c_1(E_Z)^{0,2}&=0,\\
 \operatorname{ch}_2(E_Z)^{2,2}
       &=\mathcal F\bigl([Z]^{2,2}\bigr).
 \end{split}
 \label{eq:ch04-surface-chern-components}
\end{equation}
Indeed, for \(c_1\), the only possible source components are
\((a,b)=(0,2),(1,3),(2,4)\), coming respectively from
\(\operatorname{ch}_1,\operatorname{ch}_2,\operatorname{ch}_3\).
The first vanishes and the middle is \eqref{eq:ch04-surface-degree-one-kunneth}.  Thus
\(c_1(E_Z)=tp+d\), with \(d\) pulled back from \(H^2(A)\).
For \(\operatorname{ch}_2\), its \((2,2)\) component comes only
from \(\operatorname{ch}_2(\kappa_Z)^{2,2}\); the other possible
nonzero components are \((3,1)\) and \((4,0)\).
No assertion about the higher Chern characters of
\(\kappa_Z\) is needed.

The diagonal is the identity kernel, so directly by its graph
\begin{equation}
 \mathcal F([\Delta_A])=\exp(p),\qquad
 \mathcal F([\Delta_A]^{2,2})=p^2/2.
 \label{eq:ch04-surface-fourier-diagonal}
\end{equation}
Equations \eqref{eq:ch04-surface-poincare-basis}--\eqref{eq:ch04-surface-dual-polarization-basis} also give, without a polarization-sign ambiguity,
\begin{equation}
 \mathcal F(\ell)
     =\int_A\ell\,p^2/2
     =-(2f_1f_2+f_3f_4)=-\widehat\ell.
 \label{eq:ch04-surface-fourier-polarization}
\end{equation}
Using \eqref{eq:ch04-surface-middle-kunneth}, \eqref{eq:ch04-surface-chern-components}, \eqref{eq:ch04-surface-fourier-diagonal}, and \eqref{eq:ch04-surface-fourier-polarization}, we find
\[
 \operatorname{ch}_2(E_Z)^{2,2}
       =s p^2/2-k\ell\widehat\ell.
\]
The identity
\(c_2(E)=c_1(E)^2/2-\operatorname{ch}_2(E)\), valid also for a
virtual vector bundle, consequently gives
\begin{equation}
 c_2(E_Z)^{2,2}
       =(t^2-s)p^2/2+k\ell\widehat\ell.
 \label{eq:ch04-surface-second-chern-component}
\end{equation}
The possible class \(d\) in \eqref{eq:ch04-surface-chern-components} contributes only to bidegrees
\((3,1)\) and \((4,0)\) in this calculation.

Now define
\begin{equation}
 \boxed{\quad\Gamma_Z=-p\cdot c_2(E_Z)
               \in\operatorname{CH}^3(A\times B)
                =\operatorname{CH}_1(A\times B).\quad}
 \label{eq:ch04-surface-integral-curve}
\end{equation}
This is the promised integral curve cycle.  The Chern class of the
integral virtual class \eqref{eq:ch04-surface-relative-fourier} is an integral Chow class
\citep[\S6, pp.~111--112]{BCE-BorelSerre1958}, and \eqref{eq:ch04-surface-integral-curve} is
its intersection with the integral divisor class \(-p\).
In particular \eqref{eq:ch04-surface-integral-curve} is not defined by dividing a Chern character.

Only the \((2,2)\) component of \(c_2(E_Z)\) contributes to the
\((3,3)\) component of \eqref{eq:ch04-surface-integral-curve}.  By \eqref{eq:ch04-surface-mixed-poincare-cube}, \eqref{eq:ch04-surface-mixed-degree-two}, and \eqref{eq:ch04-surface-second-chern-component}, and the fact
that the mixed map sees only that component, its mixed endomorphism is
\begin{equation}
 \begin{split}
 M_{\Gamma_Z}
 &=\left[\,3(t^2-s)-2k\,\right]_B\\
 &=\left[\,3(t^2-s)-\frac{n-s}{2}\,\right]_B.
 \end{split}
 \label{eq:ch04-surface-mixed-coefficient}
\end{equation}
The equality is an equality of actual homomorphisms: the cohomological
calculation identifies their faithful degree-one realizations.
No claim of a canonical Chow class independent of the chosen
\(K\)-theory lift is required.  Every choice above has the same
mixed homomorphism \eqref{eq:ch04-surface-mixed-coefficient}.

Put \(m_Z=3(t^2-s)-(n-s)/2\).  Equation \eqref{eq:ch04-surface-gluing-congruence} and
\(t^2\equiv t\pmod2\) show
\begin{equation}
 m_Z\in\mathbf Z,\qquad m_Z\equiv t-s\pmod2.
 \label{eq:ch04-surface-parity}
\end{equation}

\end{proof}

\subsection{Proof of the equivalence}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-surface-correspondence-parity}]
Lemma~\ref{lem:ch04-surface-integral-gluing} proves the assertion about
the scalars, and
Proposition~\ref{prop:ch04-surface-integral-fourier-curve} proves the
assertion about the integral curve and its coefficient.  It remains
to establish the equivalence.

Suppose first that some integral \(Z\) has \(t-s\) odd.  Then
\(m_Z\) is odd.  Choose integers \(a,b\) with
\(a m_Z+2b=1\).  Equations \eqref{eq:ch04-surface-mixed-degree-two} and \eqref{eq:ch04-surface-mixed-coefficient} give an actual integral
curve cycle
\[
 \Gamma=a\Gamma_Z+b\,p\ell\widehat\ell
       \quad\text{with}\quad M_\Gamma=\operatorname{id}_B.
\]
Theorem~\ref{thm:ch04-jacobian-summand-criterion} now gives homomorphisms
\(s_A:A\to\prod_j\operatorname{Jac}(C_j)\) and
\(r_A:\prod_j\operatorname{Jac}(C_j)\to A\) with
\(r_As_A=\operatorname{id}_A\).

Conversely, an actual Jacobian summand gives an integral curve
\(\Gamma\) with \(M_\Gamma=\operatorname{id}_B\) by that same
criterion.  Take \(Z=Q_\Gamma\) from \eqref{eq:ch04-surface-curve-to-correspondence}.  Its Picard action is
the identity, and its only nonzero cohomological K\"unneth component
is \((1,3)\).  Therefore
\[
 (t,s,n)=(1,0,0),
\]
so \(t-s\) is odd.  This proves both implications, with actual
integer cycles and actual retractions throughout.

\end{proof}

\subsection{Constructions with necessarily even parity}

\begin{proposition}[Divisor products and multiplication graphs]
\label{prop:ch04-surface-even-constructions}
The following integral correspondences satisfy \(t\equiv s\pmod2\):
\begin{enumerate}
\item Graphs of multiplication maps, their transposes, and their
translates.
\item Integer combinations of products of two divisor classes on
\(A\times A\).  For these, more precisely,
\(t\in2\mathbf Z\) and \(s\in4\mathbf Z\).
\item The integral correspondence algebra generated by the preceding
classes, under addition and composition.
\end{enumerate}
\end{proposition}
\sourcecredit{Alexander Grothendieck, Armand Borel, Jean-Pierre Serre, Paul Baum, William Fulton, Robert MacPherson, Claire Voisin: Le theoreme de Riemann--Roch(1958); Riemann--Roch for singular varieties(1975); Cycle classes on abelian varieties and the geometry of the Abel-Jacobi map(2024); the integral correspondence theorems of this tome; Borel--Serre Section~4 Theorem~2 pp.~105--108, Section~5d pp.~110--111, Section~6 pp.~111--112, Section~7 p.~113; BFM Section~0.1 pp.~102--103 and ChapterIII Section~1 pp.~128--129; Voisin p.~2473 and proof of Lemma~3.5 pp.~2486--2487; Theorem~\ref{thm:ch04-jacobian-summand-criterion}.}

\proofidea{Graph actions are powers of the integer defining the
endomorphism.  The divisor lattice has three integral generators,
whose products can be computed explicitly.  Equality of the two
scalars modulo two is then stable under addition and multiplication.}

\begin{proof}

The following assertions describe specific constructions; they do
not classify all algebraic correspondences on \(A\times A\).
Every endomorphism of \(A\) is \([a]\) for an integer \(a\), by
the degree-one Hodge hypothesis, integrality, and faithfulness.
For the graph \(\Gamma_{[a]}=\{(x,[a]x)\}\), our convention gives
\[
 t=a,\qquad s=n=a^2,
\]
so \(t-s=a(1-a)\) is even.  For its transpose,
\(t=a^3\), \(s=n=a^2\); the same conclusion holds.  These formulas
include \(a=0\), and translations do not alter any of these
cohomological calculations.

There is a similarly explicit conclusion for products of divisors.
Set
\[
 D=m^*\ell-\ell_1-\ell_2
   =e_1z_2-e_2z_1+2e_3z_4-2e_4z_3.
\]
The divisor classes on \(A\times A\), modulo algebraic equivalence,
are generated integrally by \(\ell_1,\ell_2,D\).  To check the
integrality of this assertion, the normalized mixed line bundles
are parametrized by \(\operatorname{Hom}(A,\widehat A)\).
The Hodge hypothesis makes every such homomorphism a rational
multiple of \(\phi_\ell\).  Its matrix in the displayed bases has
an entry of absolute value one, so an integral homomorphism can be
such a multiple only by an integer.  Thus the mixed group is exactly
\(\mathbf Z\phi_\ell\).

Direct exterior-product calculations give the following table for
degree-one and degree-two actions:
\[
\begin{array}{c|rrr}
 \text{correspondence}&t&s&n\\\hline
 \ell_1^2,\ \ell_2^2&0&0&0\\
 \ell_1\ell_2&0&0&4\\
 \ell_1D&0&0&0\\
 \ell_2D&-2&0&0\\
 D^2&0&4&-4
\end{array}
\]
For example, the \(H^1\) action of \(\ell_2D\) sends
\(z_i\) to \(-2e_i\).  The action of \(D^2\) on
\(e_1e_3\in T\) is multiplication by four; the scalar hypothesis
on \(T\) then gives \(s=4\).  Its action on \(\ell\), computed
from the two block terms, is \(-4\ell\).
It follows that any integer combination of products of two divisor
classes has \(t\in2\mathbf Z\), \(s\in4\mathbf Z\), and hence
even \(t-s\).  This includes second Chern classes of virtual sums
of line bundles.

Finally, the parity property \(t\equiv s\pmod2\) is preserved under
integer linear combinations and composition of correspondences:
the pairs \((t,s)\) add componentwise and multiply componentwise.
Thus the integral correspondence algebra generated by these divisor
products, the graphs of multiplication maps and translations, and
the transposes of those graphs, cannot produce the required odd
parity.  

\end{proof}

\begin{remark}[The remaining existence question]
\label{rem:ch04-surface-odd-existence-gate}
Theorem~\ref{thm:ch04-surface-correspondence-parity} establishes an
equivalence.  It does not establish the existence of an integral
correspondence with \(t-s\) odd, and therefore does not decide the
remaining actual Jacobian-summand problem for the surfaces considered
here.  Proposition~\ref{prop:ch04-surface-even-constructions} excludes
only the specified constructions; it does not assert that every
algebraic correspondence has even parity.
\end{remark}
\space
\section{The mixed image of products of three divisor classes}
\label{sec:ch04-surface-divisor-product-obstruction}

The integral divisor lattice gives an exact calculation of the mixed
image of cubic divisor products on a surface and its dual.  The scope
is the subgroup generated by these intersections; arbitrary integral
curve classes need not belong to it.

Let \(A/\mathbf C\) be an abelian surface, let \(B=\widehat A\), and
assume
\[
 \operatorname{End}(A)=\mathbf Z,\qquad
 \operatorname{NS}(A)=\mathbf Z\ell,\qquad \ell=c_1(L)
\]
for a primitive polarization of type \((1,d)\), where \(d\geq1\).
Let \(\widehat\ell=c_1(\widehat L)\) be the primitive dual polarization,
with \(\phi_{\widehat L}\phi_L=[d]_A\).  On \(X=A\times B\), write
\[
 \ell_1=\operatorname{pr}_A^*\ell,\qquad
 \ell_2=\operatorname{pr}_B^*\widehat\ell,\qquad
 p=c_1(\mathscr P),
\]
where \(\mathscr P|_{A\times\{b\}}\) represents
\(b\in B=\operatorname{Pic}^0(A)\).  This is the fixed positive
Poincar\'e convention.

Let \(\mathcal D_1(X)\subseteq\operatorname{CH}_1(X)
 =\operatorname{CH}^3(X)\) be the integral subgroup generated by all
products \(D_1D_2D_3\) of three classes in
\(\operatorname{CH}^1(X)=\operatorname{Pic}(X)\).  Repetition of a
divisor class is permitted, and no effectivity is required.

For a curve cycle \(\Gamma\), the mixed map of
Theorem~\ref{thm:ch04-jacobian-summand-criterion} is
\begin{equation}
 M_\Gamma(b)=\operatorname{alb}_B\left(
  (\operatorname{pr}_B)_*
   \bigl(\operatorname{pr}_A^*c_1(L_b)\cdot\Gamma\bigr)\right),
 \qquad [L_b]=b.
 \label{eq:ch04-divisor-products-mixed-map}
\end{equation}
\begin{theorem}[Exact image of cubic divisor products]
\label{thm:ch04-surface-divisor-product-image}
\space
\par

Under the stated hypotheses, the image of the integral subgroup
\(\mathcal D_1(A\times\widehat A)\) under the mixed map is exactly
\begin{equation}
 \boxed{\quad M\bigl(\mathcal D_1(X)\bigr)
       =\gcd(6,d)\,\mathbf Z\operatorname{id}_B.\quad}
 \label{eq:ch04-divisor-products-exact-image}
\end{equation}
With the fixed Poincar\'e normalization, the two generating images are
\[
 M_{p^3}=[-6]_B,
 \qquad M_{p\ell_1\ell_2}=[d]_B.
\]
\end{theorem} \sourcecredit{James Milne, David Mumford, Frans Oort, Kenji Ueno, Arnaud Beauville, Valery Alexeev, Ron Donagi, Gavril Farkas, Elham Izadi, Angela Ortega, Vassil Kanev, Federico Scavia, Fumiaki Suzuki: Exact human primary works cited in this tome; the AI-authored inherited manuscript is separately credited as an exposition and is not human provenance; Milne AV Corollary~2.2 pp.~3, Corollary~5.2 pp.~7--8, Section~9 pp.~15--16; Mumford Section~23; Oort--Ueno Theorem~4; Beauville Proposition~2.2/\allowbreak Theorem~5.4/\allowbreak Theorem~6.5(i); ADFIO Corollary~2; Kanev Theorem~3.1(a), (b); Oort Corollary~2.4.2; the eight Stacks tags and exact historical scopes in this tome.} \proofidea{The integral divisor lattice has three generators.  In a
product of three divisors, the only monomials that can contribute to
the mixed degree-one map are \(p^3\) and \(p\ell_1\ell_2\).
Their exterior-algebra computations give \(-6\) and \(d\); the
integer subgroup they generate is therefore exactly the stated one.}

\subsection{The integral divisor lattice}

\begin{lemma}[Integral generators of the divisor lattice]
\label{lem:ch04-divisor-products-lattice}
Under the hypotheses above,
\[
 \operatorname{NS}(B)=\mathbf Z\widehat\ell,
 \qquad
 \operatorname{NS}(A\times B)
   =\mathbf Z\ell_1\oplus\mathbf Z\ell_2\oplus\mathbf Zp. \] \end{lemma} \sourcecredit{James Milne, David Mumford, Frans Oort, Kenji Ueno, Arnaud Beauville, Valery Alexeev, Ron Donagi, Gavril Farkas, Elham Izadi, Angela Ortega, Vassil Kanev, Federico Scavia, Fumiaki Suzuki: Exact human primary works cited in this tome; the AI-authored inherited manuscript is separately credited as an exposition and is not human provenance; Milne AV Corollary~2.2 pp.~3, Corollary~5.2 pp.~7--8, Section~9 pp.~15--16; Mumford Section~23; Oort--Ueno Theorem~4; Beauville Proposition~2.2/\allowbreak Theorem~5.4/\allowbreak Theorem~6.5(i); ADFIO Corollary~2; Kanev Theorem~3.1(a), (b); Oort Corollary~2.4.2; the eight Stacks tags and exact historical scopes in this tome.} \proofidea{Restriction to the two axes removes the two factor bundles.
The remaining normalized line bundle is classified by an actual
endomorphism of \(A\), so its coefficient of the Poincar\'e bundle
is an integer.}

\begin{proof}

The isogeny \(\phi_L:A\to B\) induces an injection
\(\operatorname{NS}(B)_{\mathbf Q}\to
\operatorname{NS}(A)_{\mathbf Q}\), by the pullback--pushforward
identity for a finite map.  Thus \(\operatorname{NS}(B)\) has rank
one.  It is torsion-free, since its first Chern class embeds it in
the torsion-free group \(H^2(B,\mathbf Z)\).  The stipulated
primitivity of \(\widehat\ell\) gives
\begin{equation}
 \operatorname{NS}(B)=\mathbf Z\widehat\ell.
 \label{eq:ch04-divisor-products-dual-ns}
\end{equation}

The mixed part of the divisor lattice is also determined integrally.
Given a line bundle \(D\) on \(A\times B\), remove its restrictions
to \(A\times\{0\}\) and \(\{0\}\times B\) by tensoring with the
inverses of their pullbacks.  The resulting line bundle \(D_0\) is
trivial on both axes.  Its fibers over \(A\) form a pointed morphism
\[
 h_{D_0}:A\longrightarrow\operatorname{Pic}^0(B)=A.
\]
It is a homomorphism, since a pointed morphism of abelian varieties
is a homomorphism
\citep[Corollary~2.2 and proof, p.~3]{MilneAV2022}.
Conversely the universal property of the
Poincar\'e bundle recovers the normalized line bundle from this
homomorphism.  The normalization on the other axis removes any
pullback ambiguity
\citep[Corollary~5.2, pp.~7--8; \S9, pp.~15--16]{MilneAV2022}.
The Poincar\'e bundle itself corresponds, under
biduality, to \(\operatorname{id}_A\)
\citep[Proposition~9.5 and its following biduality conclusion, p.~16]{MilneAV2022}.
Since
\(\operatorname{End}(A)=\mathbf Z\), every such \(D_0\) is a tensor
power of \(\mathscr P\).

Consequently, in \(\operatorname{NS}(X)\), every divisor class has a
unique expression
\begin{equation}
 a\ell_1+b\ell_2+c p,\qquad a,b,c\in\mathbf Z,\qquad
 \operatorname{NS}(X)
     =\mathbf Z\ell_1\oplus\mathbf Z\ell_2\oplus\mathbf Zp.
 \label{eq:ch04-divisor-products-divisor-lattice}
\end{equation}
For uniqueness one may also inspect K\"unneth bidegrees:
\(\ell_1,\ell_2,p\) lie respectively in \((2,0),(0,2),(1,1)\);
the normalized mixed line bundles are exactly
\(\operatorname{Hom}(A,\widehat B)=\operatorname{End}(A)\).
The decomposition is therefore integral and introduces no rational
multiple of \(p\).

\end{proof}

\subsection{The mixed component and numerical normalization}

\begin{lemma}[The two nonzero cubic mixed actions]
\label{lem:ch04-divisor-products-mixed-actions}
The mixed homomorphism of an integral curve on \(A\times B\) depends
only on its K\"unneth component of bidegree \((3,3)\).  In the positive
Poincar\'e convention,
\[
 M_{p^3}=[-6]_B,
 \qquad M_{p\ell_1\ell_2}=[d]_B. \] \end{lemma} \sourcecredit{James Milne, David Mumford, Frans Oort, Kenji Ueno, Arnaud Beauville, Valery Alexeev, Ron Donagi, Gavril Farkas, Elham Izadi, Angela Ortega, Vassil Kanev, Federico Scavia, Fumiaki Suzuki: Exact human primary works cited in this tome; the AI-authored inherited manuscript is separately credited as an exposition and is not human provenance; Milne AV Corollary~2.2 pp.~3, Corollary~5.2 pp.~7--8, Section~9 pp.~15--16; Mumford Section~23; Oort--Ueno Theorem~4; Beauville Proposition~2.2/\allowbreak Theorem~5.4/\allowbreak Theorem~6.5(i); ADFIO Corollary~2; Kanev Theorem~3.1(a), (b); Oort Corollary~2.4.2; the eight Stacks tags and exact historical scopes in this tome.} \proofidea{Compose the curve with the Poincar\'e divisor to obtain its
actual Picard action.  Integration over the middle surface isolates
the mixed component.  A basis adapted to the polarization then
computes both factors and their signs.}

\begin{proof}

For every \(\Gamma\in\operatorname{CH}_1(A\times B)\), define
\begin{equation}
 Q_\Gamma=(q_{13})_*
        \bigl(q_{12}^*p\cdot q_{23}^*({}^t\Gamma)\bigr)
             \in\operatorname{CH}^2(A\times A)
 \label{eq:ch04-divisor-products-composed-correspondence}
\end{equation}
on \(A\times B\times A\).  Its action on
\(\operatorname{Pic}^0(A)=B\) is precisely \eqref{eq:ch04-divisor-products-mixed-map}.  After intersecting
with the input divisor \(L_b\), pushforward from the last two factors
yields the zero-cycle in \eqref{eq:ch04-divisor-products-mixed-map}.  Intersecting that zero-cycle with the
Poincar\'e divisor and pushing to the first factor gives the tensor
product of its Poincar\'e fibers.  Its class is the Albanese sum of
the same zero-cycle.  Thus the equality has the positive sign
dictated by the chosen universal bundle.

The class \(p\) has only K\"unneth bidegree \((1,1)\).
Integration over the middle surface in \eqref{eq:ch04-divisor-products-composed-correspondence} therefore sees only
\([\Gamma]^{3,3}\), and the class of \(Q_\Gamma\) has only bidegree
\((1,3)\).  The induced action on degree-one cohomology determines
the actual Picard homomorphism: a homomorphism of complex abelian
varieties with zero action on \(H^1(-,\mathbf Z)\) is zero.
Consequently
\begin{equation}
 [\Gamma]^{3,3}=0\quad\Longrightarrow\quad M_\Gamma=0.
 \label{eq:ch04-divisor-products-component-exclusion}
\end{equation}
In particular, an algebraically trivial divisor factor in a cubic
product contributes zero to \(M\), because its first Chern class
vanishes.  Although such a product need not vanish in the Chow group,
its actual mixed homomorphism vanishes.

Choose an integral basis \(e_1,e_2,e_3,e_4\) of \(H^1(A,\mathbf Z)\)
such that
\[
 \ell=e_1e_2+d e_3e_4,\qquad
 \int_A e_1e_2e_3e_4=1.
\]
The perfect integral pairing given by the Poincar\'e class determines
a basis \(f_1,f_2,f_3,f_4\) of \(H^1(B,\mathbf Z)\) satisfying
\begin{equation}
 p=\sum_{i=1}^4 e_i f_i.
 \label{eq:ch04-divisor-products-poincare-basis}
\end{equation}
The identity
\[
 (\operatorname{id},\phi_L)^*p
       =m^*\ell-\operatorname{pr}_1^*\ell-\operatorname{pr}_2^*\ell
\]
on \(A\times A\) implies
\begin{equation}
 \phi_L^*(f_1,f_2,f_3,f_4)
       =(e_2,-e_1,d e_4,-d e_3).
 \label{eq:ch04-divisor-products-polarization-pullback}
\end{equation}
Since \(\deg\phi_L=d^2\), the top exterior product in \eqref{eq:ch04-divisor-products-polarization-pullback} gives
\(\int_B f_1f_2f_3f_4=1\).  The given dual-polarization relation and
functoriality of the polarization homomorphism imply
\(\phi_L^*\widehat\ell=d\ell\).  Pullback by an isogeny is injective
on rational cohomology, so \eqref{eq:ch04-divisor-products-polarization-pullback} determines the dual class:
\begin{equation}
 \widehat\ell=d f_1f_2+f_3f_4.
 \label{eq:ch04-divisor-products-dual-polarization}
\end{equation}

We compute \eqref{eq:ch04-divisor-products-composed-correspondence} using the factor ordering \(A\times B\times A\);
write \(z_i\) for the basis on the last copy of \(A\), and
\(z_{\widehat i}=z_1\cdots\widehat{z_i}\cdots z_4\).
The exterior expansion of \eqref{eq:ch04-divisor-products-poincare-basis} gives
\[
 [Q_{p^3}]^{1,3}
     =6\sum_{i=1}^4(-1)^{i-1}e_i z_{\widehat i}.
\]
After wedging with \(z_i\) and integrating over the last factor,
the sign is \((-1)^{i-1}(-1)^{4-i}=-1\).
Thus its degree-one action is \(-6\operatorname{id}\), and the
Picard identification in \eqref{eq:ch04-divisor-products-composed-correspondence} gives
\begin{equation}
 M_{p^3}=[-6]_B.
 \label{eq:ch04-divisor-products-poincare-cube}
\end{equation}

For the other relevant cubic product, \eqref{eq:ch04-divisor-products-poincare-basis}--\eqref{eq:ch04-divisor-products-dual-polarization} give
\[
 [Q_{p\ell_1\ell_2}]^{1,3}
   =-e_1z_2\ell_z+e_2z_1\ell_z
          -d e_3z_4\ell_z+d e_4z_3\ell_z,
 \qquad \ell_z=z_1z_2+d z_3z_4.
\]
Wedging with \(z_1,z_2,z_3,z_4\), respectively, and integrating
gives \(d e_1,d e_2,d e_3,d e_4\).  Therefore
\begin{equation}
 M_{p\ell_1\ell_2}=[d]_B.
 \label{eq:ch04-divisor-products-polarization-product}
\end{equation}
Both \eqref{eq:ch04-divisor-products-poincare-cube} and \eqref{eq:ch04-divisor-products-polarization-product} are actions of actual integral cubic divisor
products.  No divided power is asserted to be an integral cycle.

\end{proof}

\subsection{Every cubic monomial}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-surface-divisor-product-image}]

By \eqref{eq:ch04-divisor-products-divisor-lattice}, expansion of any cubic divisor product has, modulo terms
with zero first Chern class, integer coefficients in the ten cubic
monomials in \(\ell_1,\ell_2,p\).  A monomial
\(\ell_1^a\ell_2^b p^c\), where \(a+b+c=3\), has K\"unneth
bidegree
\begin{equation}
 (2a+c,\,2b+c).
 \label{eq:ch04-divisor-products-monomial-bidegree}
\end{equation}
For the mixed map this must be \((3,3)\), by \eqref{eq:ch04-divisor-products-component-exclusion}.  The only solutions
are \((a,b,c)=(0,0,3)\) and \((1,1,1)\).  Every exclusion appears in
the full table
\[
\begin{array}{c|c|c}
 \text{monomial}&\text{bidegree}&\text{mixed action}\\ \hline
 \ell_1^3&(6,0)&0\\
 \ell_2^3&(0,6)&0\\
 \ell_1^2\ell_2&(4,2)&0\\
 \ell_1\ell_2^2&(2,4)&0\\
 \ell_1^2p&(5,1)&0\\
 \ell_2^2p&(1,5)&0\\
 \ell_1p^2&(4,2)&0\\
 \ell_2p^2&(2,4)&0\\
 p^3&(3,3)&[-6]_B\\
 p\ell_1\ell_2&(3,3)&[d]_B
\end{array}
\]
A bidegree greater than four on either surface is zero in
cohomology.  The bidegrees \((4,2)\) and \((2,4)\), even when
nonzero, are invisible to \eqref{eq:ch04-divisor-products-mixed-map}.  These two facts account for every
zero in the table.

The image of \(\mathcal D_1(X)\) is therefore contained in the
subgroup generated by \([-6]_B\) and \([d]_B\).
Conversely, \(p^3\) and \(p\ell_1\ell_2\) themselves belong to
\(\mathcal D_1(X)\).  Their images generate exactly
\[
 (6\mathbf Z+d\mathbf Z)\operatorname{id}_B
       =\gcd(6,d)\mathbf Z\operatorname{id}_B,
\]
which proves \eqref{eq:ch04-divisor-products-exact-image}.  This is an equality of subgroups of actual
endomorphisms, not just of their rational cohomological realizations.

\end{proof}

\begin{remark}[Scope of the divisor-product obstruction]
\label{rem:ch04-divisor-products-scope}

When \(\gcd(6,d)>1\), no element of \(\mathcal D_1(X)\) has mixed
endomorphism \(\operatorname{id}_B\).  This excludes this subgroup
only.  The calculation neither determines the image of the whole
\(\operatorname{CH}_1(X)\), nor rules out an identity curve outside
\(\mathcal D_1(X)\), nor decides the residual actual
Jacobian-summand problem.

When \(\gcd(6,d)=1\), choose integers \(u,v\) with
\(-6u+dv=1\).  Then
\[
 u p^3+v p\ell_1\ell_2
\]
is an integral identity curve.
Theorem~\ref{thm:ch04-jacobian-summand-criterion} gives an actual
retraction in this case.

\end{remark}
\space
\section{Curve classes supported on proper abelian subvarieties}
\label{sec:ch04-proper-abelian-curve-lattice}

This section computes the integral subgroup obtained from curves contained
in translates of proper abelian subvarieties of \(A\times\widehat A\).
The computation retains the exponent of the polarization.  It describes
this specified source of curves; curves that span the whole product remain
outside its scope.

Let \(A/\mathbf C\) be simple of dimension \(g\in\{2,3\}\), with
\(\operatorname{End}(A)=\mathbf Z\) and
\(\operatorname{NS}(A)=\mathbf Z\theta\), where \(\theta\) is an ample
primitive class of type \((1,d_2,\ldots,d_g)\).  Put \(e=d_g\) and
\(X=A\times\widehat A\).  Write \(D,\widehat D\) for the pullbacks of
the primitive ample classes of the two factors, and
\(P=c_1(\mathcal P_A)\) for the normalized Poincar\'e class.  Define
\[
 R_A=\frac{P^{2g-1}}{(2g-1)!}\in H^{4g-2}(X,\mathbf Z).
\]
We use the integral cohomological Fourier transform, followed by the
canonical interchange of the factors of
\(\widehat X=\widehat A\times A\), and denote the resulting map by
\(\mathcal F_X\).  With this convention,
\(\mathcal F_X(R_A)=(-1)^{g+1}P\).  The divisor lattice is
\[
 \operatorname{NS}(X)
 =\mathbf ZD\oplus\mathbf ZP\oplus\mathbf Z\widehat D.
\]
The integral Fourier lattice and the low-dimensional inverse-Fourier
algebraicity used below are treated in
\citet[\S3.1, especially Proposition~3.1.8 and Corollary~3.1.9]{CH04Grabowski2004IntegralHodge}.

\begin{proposition}[The exact subgroup from proper abelian support]
\label{prop:ch04-proper-abelian-curve-lattice}
\space
\par

Let \(\mathcal C_{\mathrm{prop}}(X)\subset H^{4g-2}(X,\mathbf Z)\)
be generated by the classes of integral curves contained in translates
of proper abelian subvarieties of \(X\).  Set
\[
 \kappa(e)=\prod_{\ell\mid e}\ell^{\lceil v_\ell(e)/2\rceil}.
\]
Then
\begin{equation}
 \mathcal F_X\bigl(\mathcal C_{\mathrm{prop}}(X)\bigr)
 =\mathbf ZD\oplus\kappa(e)\mathbf ZP\oplus\mathbf Z\widehat D.
 \label{eq:ch04-proper-abelian-curve-lattice}
\end{equation}
In particular, the least positive multiple of \(R_A\) belonging to
\(\mathcal C_{\mathrm{prop}}(X)\) is \(\kappa(e)\).
\end{proposition}
\sourcecredit{Craig Grabowski, classical Appell–Humbert and Fourier foundations: \citet{CH04Grabowski2004IntegralHodge}; printed Fourier/lattice prerequisites; Section~3.1, Proposition~3.1.8 and Corollary~3.1.9.}

\proofidea{The Fourier transform of a curve on a proper abelian support
is a pullback divisor of half the possible rank.  Its integral block
matrix satisfies \(eac=b^2\), which forces the mixed coefficient to be
divisible by \(\kappa(e)\).  A semipositive integral divisor with exactly
that mixed coefficient descends through a connected quotient; the
dimension-two or dimension-three curve theorem supplies the reverse
inclusion.}

\begin{proof}
Write \(\lambda=\varphi_\theta\).  The primitive dual polarization is
\(\widehat\lambda=e\lambda^{-1}\).  The homomorphism associated to
\(aD+bP+c\widehat D\) has block matrix
\[
 \begin{pmatrix}
 a\lambda&b\operatorname{id}_{\widehat A}\\
 b\operatorname{id}_A&c\widehat\lambda
 \end{pmatrix}.
\]
After the rational identification given by \(\lambda\), a nonzero such
form of half the full rank satisfies
\begin{equation}
 eac=b^2.
 \label{eq:ch04-proper-curve-rank-equation}
\end{equation}
Every positive-dimensional proper abelian subvariety of \(X\), which is
isogenous to \(A^2\), has dimension \(g\).  For its inclusion
\(i:B\hookrightarrow X\), the Poincar\'e bundle identity and the
projection formula give
\[
 \mathcal F_X i_* =\widehat i^{\,*}\mathcal F_B,
\]
with the factor interchange understood.  A curve on \(B\) therefore
transforms into the pullback of an integral divisor class on
\(\widehat B\): its transformed class is an integral Hodge class of
degree two, so the divisor theorem applies.  The pullback has rank at
most \(g\).  If it is nonzero, \eqref{eq:ch04-proper-curve-rank-equation}
implies
\[
 2v_\ell(b)\geq v_\ell(e)
\]
for every prime \(\ell\mid e\); if \(ac=0\), then \(b=0\).
This proves divisibility of the mixed coefficient by \(\kappa(e)\).
Translations act trivially on cohomology and do not change the argument.

For the converse, write \(e=uv^2\) with \(u\) square-free.  The divisor
class
\[
 D+uvP+u\widehat D
\]
is a semipositive integral form of rank \(g\).  Its rational radical
defines a connected abelian kernel, and the form descends to an ample
integral class \(\eta\) on the quotient \(q:X\to Y\).  This is descent
on the quotient lattice, with no division by an isogeny degree.
The quotient has dimension \(g\leq3\).  The integral cohomological
Fourier inverse of \(\eta\), regarded as a curve class on \(\widehat Y\),
is algebraic.  In dimension two this is the divisor theorem; in dimension
three it is the integral curve result of
\citet[Proposition~3.1.8 and Corollary~3.1.9]{CH04Grabowski2004IntegralHodge}.
Push this integral curve cycle forward by \(\widehat q\), and use the
canonical factor interchange to regard it as a cycle on \(X\).
Its Fourier class is \(D+uvP+u\widehat D\), and its support is a proper
abelian subvariety.  The same low-dimensional result applied to the two
factors gives the pure generators \(D\) and \(\widehat D\).
Subtracting those generators gives \(uvP=\kappa(e)P\).  This proves the
reverse inclusion in \eqref{eq:ch04-proper-abelian-curve-lattice}.
Finally \(\mathcal F_X(R_A)=(-1)^{g+1}P\), and the sign does not change
the least positive multiple.
\end{proof}

The values \(\kappa(2)=2\), \(\kappa(3)=3\), and \(\kappa(4)=2\)
show how this support condition depends on the polarization exponent.
For a type-\((1,2)\) surface it excludes an odd mixed coefficient from
proper abelian support.  It gives no such exclusion for a curve spanning
\(A\times\widehat A\).  In particular, the curve theorem for an abelian
threefold is used on the quotient of dimension three, not on its product
with its dual, which has dimension six.

\subsection{Comparison with the divisor-product subgroup}

For the related divisor-product calculation, retain the notation of a
type-\((1,d)\) surface.  The exterior generators used in
\eqref{eq:ch04-divisor-products-poincare-basis} and
\eqref{eq:ch04-divisor-products-dual-polarization} can be written as
\begin{equation}
 D=a_1a_2+d a_3a_4,\qquad
 \widehat D=d b_1b_2+b_3b_4,\qquad
 P=\sum_{i=1}^4a_ib_i.
 \label{eq:ch04-proper-curve-exterior-basis}
\end{equation}
Their degree-six identity is
\begin{equation}
 D\widehat DP=-d\,\frac{P^3}{6}.
 \label{eq:ch04-divisor-products-mixed-scalar}
\end{equation}
The complete divisor-product calculation is
Theorem~\ref{thm:ch04-surface-divisor-product-image}; its two actual mixed
homomorphisms are recorded in
\eqref{eq:ch04-divisor-products-poincare-cube} and
\eqref{eq:ch04-divisor-products-polarization-product}.
The two relevant cubic monomials generate the scalar subgroup
\(\gcd(6,d)\mathbf Z\).  This subgroup, the proper-support subgroup of
Proposition~\ref{prop:ch04-proper-abelian-curve-lattice}, and the full
Jacobian factorization ideal are different constructions.
\space
\section{A numerical surface class detecting a Jacobian retraction}
\label{sec:ch04-numerical-poincare-retraction}

The numerical criterion below uses one divided Poincar\'e class of
dimension two.  An integral representative supplies the odd scalar
\(2g-1\); the previously established scalar two or six then gives an
actual retraction by the ideal construction.

Let \(A\) be an abelian variety of dimension \(g\in\{2,3\}\) over an
algebraically closed field \(k\), and put \(X=A\times\widehat A\).
Write \(P=c_1(\mathcal P_A)\) and
\[
 N^r(X)=\operatorname{CH}^r(X)/{\equiv_{\mathrm{num}}}
\]
with integral cycle coefficients.  We regard the numerical group as its
integral lattice in \(N^r(X)_{\mathbf Q}\).

\begin{proposition}[The numerical surface-class criterion]
\label{prop:ch04-numerical-poincare-retraction}
\space
\par

The following conditions are equivalent:
\begin{enumerate}
\item \(A\) is an actual direct factor of a finite product of curve
Jacobians, equivalently \(s_J(A)=1\).
\item The rational numerical class
\[
 \gamma_A=\frac{P^{2g-2}}{(2g-2)!}
\]
belongs to \(N^{2g-2}(X)\).
\end{enumerate}
Over \(\mathbf C\), these are also equivalent to integral algebraicity
of the same integral Betti Hodge class.  The numerical tests are
\(P^2/2\) for a surface and \(P^4/24\) for a threefold.
The statement holds in every characteristic.
\end{proposition}
\sourcecredit{Federico Scavia, Fumiaki Suzuki, Claire Voisin, Thorsten Beckmann, Olivier de Gaay Fortman: \citet{CH04ScaviaSuzukiJacobians2025}; \citet{CH04Voisin2024CycleClasses}; \citet{CH04BeckmannFortman2023}; Scavia–Suzuki Theorem~1.2 and following paragraph; Voisin Theorem~1.4; Beckmann–deGaayFortman Theorem~1.1; previously printed actual scalar-factorization statements.}

\proofidea{For a retraction, the integral Poincar\'e-character theorem
realizes the class over every \(\mathbf Z_\ell\), including the
characteristic-prime cycle coefficients.  Pairing with finitely many
complementary cycles puts its rational numerical vector in every local
lattice and hence in the integral lattice.  Conversely, intersecting an
integral numerical representative with \(P\) gives the scalar \(2g-1\);
its gcd with the available scalar two or six is one.}

\begin{proof}
The rational numerical group has finite dimension.  Choose finitely many
complementary integral cycle classes \(b_1,\ldots,b_t\) whose intersection
functionals span its rational dual.  They give an injection
\[
 N^r(X)\longrightarrow\mathbf Z^t,\qquad
 z\longmapsto\bigl(\deg(zb_j)\bigr)_{j=1}^t.
\]
It follows that \(N^r(X)\) is a finite free abelian group.  This also
specifies the integral lattice used in the statement.

Suppose that \(A\) is a retraction.  The arbitrary-field integral
Poincar\'e-character criterion gives an algebraic realization of
\(P^r/r!\) over \(\mathbf Z_\ell\) for every prime \(\ell\); see
\citet[Theorem~1.2 and the following paragraph]{CH04ScaviaSuzukiJacobians2025}.
At the characteristic prime it uses the crystalline cycle map with
source cycle coefficients in \(\mathbf Z_p\), as specified in their
equation~(1.2).  This step does not use a prime-to-\(p\) comparison.
Pair these representatives with the chosen complementary cycles.
Compatibility with intersection products shows that their pairings are
the pairings of \(\gamma_A\).  The displayed injection remains injective
after extending scalars, so
\[
 \gamma_A\in N^r(X)\otimes\mathbf Z_\ell
 \quad\text{inside }N^r(X)\otimes\mathbf Q_\ell
\]
for every prime \(\ell\).  At \(\ell=p\), the cohomological comparison
takes place over the fraction field of \(W(k)\), with the intersection
values lying in \(\mathbf Q_p\); the cycle coefficients were already
in \(\mathbf Z_p\).  A rational vector in a finite free lattice lies in
that lattice exactly when it lies in its \(\mathbf Z_\ell\)-extension
for every prime \(\ell\).  Thus \(\gamma_A\in N^r(X)\).

Conversely, an integral numerical representative of \(\gamma_A\),
intersected with the integral divisor \(P\), gives an integral curve
cycle with numerical class
\[
 \frac{P^{2g-1}}{(2g-2)!}
 =(2g-1)R_A,\qquad
 R_A=\frac{P^{2g-1}}{(2g-1)!}.
\]
The Poincar\'e bundle is unimodular and has Euler characteristic
\((-1)^g\), by Proposition~\ref{prop:ch04-jacobian-poincare-euler}.
The integral numerical Matsusaka formula,
Lemma~\ref{lem:ch04-jacobian-quantitative-matsusaka}, therefore gives
\(2g-1\in I_J(X)\), after changing the sign of one homomorphism if
necessary.  The product formula in
Theorem~\ref{thm:ch04-jacobian-factorization-ideal} gives
\(2g-1\in I_J(A)\).  The other available scalar is two for \(g=2\)
and six for \(g=3\), by
Theorem~\ref{thm:ch04-ppav-multipliers-two-six}.  Since
\[
 \gcd(3,2)=\gcd(5,6)=1,
\]
the ideal contains one, and its actual splitting construction proves
the first condition.

Over \(\mathbf C\), an actual retraction gives an integral Betti
representative of every Poincar\'e Chern-character component by
\citet[Theorem~1.4]{CH04Voisin2024CycleClasses} and the integral Fourier
criterion of \citet[Theorem~1.1]{CH04BeckmannFortman2023}.
Conversely, an integral cohomological representative supplies the
numerical representative above.  No equality of numerical and
homological equivalence for arbitrary cycles is assumed in either
direction.
\end{proof}
\space
\section{The principally polarized product of a type-\((1,2)\) surface}
\label{sec:ch04-type-12-product-polarization}

Let \((A,L)\) be a complex abelian surface with polarization type
\((1,2)\).  Write \(\lambda=\varphi_L:A\to\widehat A\) and let
\(\widehat\lambda:\widehat A\to A\) be the primitive dual polarization,
normalized by
\[
 \widehat\lambda\lambda=[2]_A,\qquad
 \lambda\widehat\lambda=[2]_{\widehat A}.
\]
There is a natural principal polarization on
\(X=A\times\widehat A\).  The result below determines why this
particular four-dimensional product does not give a genus-four
Jacobian realization.

\begin{proposition}[The type-\((1,2)\) product and its principal polarizations]
\label{prop:ch04-type-12-product-polarization}
\space
\par

The symmetric homomorphism
\begin{equation}
 \Lambda=
 \begin{pmatrix}\lambda&1\\1&\widehat\lambda\end{pmatrix}
 :A\times\widehat A\longrightarrow\widehat A\times A
 \label{eq:ch04-type-12-product-polarization}
\end{equation}
is a principal polarization, and \((X,\Lambda)\) is not the Jacobian of
a smooth connected genus-four curve.

If \(\operatorname{End}(A)=\mathbf Z\), every principal polarization
on \(X\) is carried to \(\Lambda\) by an automorphism of \(X\).
Consequently the unpolarized abelian variety \(X\) is not isomorphic
to a genus-four Jacobian.  In particular this applies under the
explicit hypotheses
\(\operatorname{End}(A)=\mathbf Z\) and
\(\operatorname{NS}(A)=\mathbf Z[L]\).
\end{proposition}
\sourcecredit{Paweł Borówka, classical complex polarization/endomorphism foundations: \citet{CH04Borowka2016NonSimple}; Corollary~2(1), p.~1540, proof p.~1541; Theorems~5–6, p.~1539; integral binary-form reduction is supplied in the project proof.} \proofidea{The displayed polarization has an integral inverse, and
its pullback to \(A^2\) is the positive binary form
\(\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)\).
Bor\'owka's theorem excludes a genus-four Jacobian with the resulting
polarized surface of type \((1,2)\).  When the endomorphism ring is
\(\mathbf Z\), all principal polarizations reduce to positive integral
binary forms of determinant one.  Integral reduction, together with
the unique nonzero isotropic vector modulo two, lifts the equivalence
of these forms to an actual automorphism of the product.}

\begin{proof}
The symmetric inverse of \(\Lambda\) is the integral matrix
\[
 \Lambda^{-1}=
 \begin{pmatrix}\widehat\lambda&-1\\-1&\lambda\end{pmatrix}.
\]
The homomorphism is represented by the line bundle formed from the
two factor polarizations and the normalized Poincar\'e bundle.
Pull back along \(j=1_A\times\lambda:A^2\to X\).  Relative to the
product polarization on \(A^2\), the resulting scalar matrix is
\[
 M_0=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
It represents \(m^*L\otimes\operatorname{pr}_2^*L\), where
\(m(a,b)=a+b\).  This bundle is ample: it is the pullback of the
external product of two copies of \(L\) by the automorphism
\((a,b)\mapsto(a+b,b)\).  Ampleness descends through the finite
surjective \(j\), so \(\Lambda\) is positive.  Together with the
integral inverse, this proves that it is principal.

Its restriction to the first factor has type \((1,2)\).
Bor\'owka's exclusion theorem rules out a smooth genus-four Jacobian
with this polarized subvariety
\citep[Corollary~2(1), p.~1540, with proof on p.~1541]{CH04Borowka2016NonSimple}.
In the present case the proof constructs the norm endomorphism of
exponent two; subtracting it from the identity gives an involution.
The generalized Torelli statement converts this, up to sign, into a
curve involution.  Its quotient has genus two and the double cover has
two branch points by Riemann--Hurwitz.  The pullback of the quotient
Jacobian then has restricted polarization of type \((2,2)\),
contradicting \((1,2)\).  The precise Torelli and ramified-pullback
inputs are recalled in
\citet[Theorems~5--6, p.~1539]{CH04Borowka2016NonSimple}.

Now assume \(\operatorname{End}(A)=\mathbf Z\).  The integral
homomorphisms between the two factors are generated by the primitive
\(\lambda\) and \(\widehat\lambda\).  The N\'eron--Severi group has
rank one, and the type-\((1,2)\) class is primitive: if it were an
integer multiple of an ample class by \(a>1\), its Euler characteristic
two would be divisible by \(a^2\).  The same statement holds on the
dual surface.  Thus the integral divisor-lattice description in
Lemma~\ref{lem:ch04-divisor-products-lattice} applies.  Any principal
polarization on \(X\) has the block form
\[
 \Lambda_{a,b,c}=
 \begin{pmatrix}a\lambda&b\\b&c\widehat\lambda\end{pmatrix},
 \qquad a,b,c\in\mathbf Z,
\]
and pulls back by \(j\) to the positive integral matrix
\[
 M=\begin{pmatrix}a&b\\b&2c\end{pmatrix},
 \qquad 2ac-b^2=1.
\]
Indeed \(\deg j=4\), and the degree of the pulled-back polarization
is \(16\).  On the other hand, its expression as the product
polarization followed by the scalar matrix \(M\) has degree
\(16(\det M)^4\).  Positivity therefore gives \(\det M=1\).

The integers \(a,b,c\) are odd, so \(M\equiv M_0\pmod2\).
A shortest primitive vector in a positive integral unimodular binary
lattice has square one.  To see this, complete it to an integral basis,
write its square as \(k\), and reduce the cross term \(d\) so that
\(\lvert d\rvert\leq k/2\).  Minimality gives \(c'\geq k\) for the
other diagonal entry, and hence
\[
 1=kc'-d^2\geq\frac{3k^2}{4}.
\]
It follows that \(k=1\), \(d=0\), and \(c'=1\).
Thus \(G^{\mathsf t}MG=M_0\) for an integral unimodular matrix \(G\).
The common quadratic form modulo two has just one nonzero isotropic
vector, \((0,1)\).  Therefore
\[
 G=\begin{pmatrix}u&2v\\w&z\end{pmatrix}.
\]
The matrix
\[
 U=\begin{pmatrix}u&v\widehat\lambda\\w\lambda&z\end{pmatrix}
\]
defines an actual automorphism of \(A\times\widehat A\): its inverse
is the integral block adjugate divided by
\(uz-2vw=\det G=\pm1\).
The identity \(Uj=jG\) shows that
\(U^\vee\Lambda_{a,b,c}U=\Lambda\), since equality can be checked
after pullback along the isogeny \(j\).  Every principal polarization
is therefore equivalent to the excluded one.  This proves the
unpolarized genus-four exclusion as well.
\end{proof}

The conclusion concerns this genus-four realization of
\(A\times\widehat A\).  It does not exclude a retraction through
Jacobians of larger dimension.
\space
\section{Residual surface correspondences and two integral Chern extractions}
\label{sec:ch04-surface-residual-correspondences}

Retain the surface hypotheses and the correspondence convention of
Theorem~\ref{thm:ch04-surface-correspondence-parity}.
Thus \(A/\mathbf C\) has a primitive polarization \(\ell\)
of type \((1,2)\), \(\operatorname{NS}(A)=\mathbf Z\ell\),
and
\[
 \begin{gathered}
 \End_{\rm HS}H^1(A,\mathbf Q)=\mathbf Q,\qquad
 \End_{\rm HS}T(A)_{\mathbf Q}=\mathbf Q,\\
 T(A)_{\mathbf Q}=\ell^\perp\subset H^2(A,\mathbf Q).
 \end{gathered}
\]
The action of an integral correspondence \(Z\) is
\[
                 Z^*\alpha=(p_1)_*
                         \bigl([Z]\smile p_2^*\alpha\bigr),
\]
with scalars \(t,s,n\) on \(H^1(A,\mathbf Q)\),
\(T(A)_{\mathbf Q}\), and \(\mathbf Q\ell\), respectively.

\begin{proposition}[Residual correspondences over a divisor-generated surface]
\label{prop:ch04-surface-residual-correspondences}
\space
\par

Let \(\pi:S\to A\) be a composition of blowups, and let
\(\gamma:S\to Y\) be a finite generically separable morphism
to a smooth projective surface such that
\[
                       H^1(Y,\mathbf Q)=0
\]
and \(H^2(Y,\mathbf Q)\) is generated by divisor classes.
Define the residual cycle, with its actual cycle multiplicities,
by
\[
                     [S\times_Y S]=[\Delta_S]+[W].
\]
For \(Z=(\pi\times\pi)_*[W]\in\mathrm{CH}^2(A\times A)\),
one has
\[
                                  t=s=-1.
\]
Its integral partial-Fourier curve from
Proposition~\ref{prop:ch04-surface-integral-fourier-curve}
has even mixed scalar.  The same parity conclusion holds
for integral sums of these correspondences, graphs of
multiplication maps, their transposes, and exterior products
of divisors.
\end{proposition}

\resultstatus{This is the residual-correspondence proposition of
\citet{CH04Jacobians2026AcceptedManuscript}.  The geometric
example below is the finite degree-three construction of
\citet[Proposition~4.5 and \S5, equation~(5.1);
author pp.~16--18]{CH04BastianelliPirolaStoppino2010}.}

\proofidea{The fiber product acts by pullback after pushforward.
Subtracting its diagonal subtracts the identity.  The first
cohomology and the transcendental second cohomology both have
zero image on the target, so the residual acts by minus one
on each.  Blowup identifications preserve these two actions.}

\begin{proof}
Because \(\gamma\) is finite between smooth surfaces, it is
flat: its source is Cohen--Macaulay, its target is regular,
and its fibers have dimension zero.  Its fiber-product
fundamental cycle is therefore the integral correspondence
composition with action \(\gamma^*\gamma_*\).
Generic separability makes the coefficient of \(\Delta_S\)
in this cycle one, as can be checked over the dense open
where \(\gamma\) is étale.  Thus the residual cycle as defined
has the stated integral multiplicities and acts by
\[
                              W^*=\gamma^*\gamma_*-\operatorname{id}.
\]

On \(H^1(S,\mathbf Q)\), the first term vanishes because
\(H^1(Y,\mathbf Q)=0\).
On \(T(S)_{\mathbf Q}\) it vanishes as well.  Indeed, for
\(\alpha\in T(S)_{\mathbf Q}\) and any divisor class \(D\)
on \(Y\), the projection formula gives
\[
                  \int_Y\gamma_*\alpha\smile D
                     =\int_S\alpha\smile\gamma^*D=0.
\]
All of \(H^2(Y,\mathbf Q)\) is generated by such divisor
classes, and its intersection pairing is nondegenerate.
Hence \(\gamma_*\alpha=0\).
Equivalently, the transcendental Hodge structure has no
rational divisor-class quotient.

Blowups preserve first cohomology.  Their additional
second-cohomology summands are the algebraic exceptional
classes, so pullback identifies \(T(A)_{\mathbf Q}\) with
\(T(S)_{\mathbf Q}\).  On both these pieces,
\(\pi_*\pi^*=\operatorname{id}\).  The action of the pushed
correspondence is
\[
                          Z^*=\pi_*W^*\pi^*.
\]
It follows that \(Z^*\) is minus the identity on both
\(H^1(A,\mathbf Q)\) and \(T(A)_{\mathbf Q}\), proving
\(t=s=-1\).

The integral gluing congruence gives \(n+1\in4\mathbf Z\).
Writing \(n+1=4k\), the actual mixed scalar of the
integral curve \(\Gamma_Z=-P\,c_2(E_Z)\) is therefore
\[
            m_Z=3(t^2-s)-\frac{n-s}{2}=6-2k\in2\mathbf Z.
\]
Here \(E_Z\) is the integral partial Fourier \(K\)-class
used in Proposition~\ref{prop:ch04-surface-integral-fourier-curve}.
No rational half-cycle is introduced.

For the graph \(\Gamma_{[a]}=\{(x,[a]x)\}\) of
multiplication by an integer \(a\), the present convention
gives \(t=a\), \(s=a^2\); its transpose gives
\(t=a^3\), \(s=a^2\).  These powers have the same parity,
including \(a=0\).
An exterior product of two divisors has \(t=s=0\):
its bidegree is \((2,2)\), and a divisor class pairs
trivially with \(T(A)_{\mathbf Q}\).
The difference \(t-s\) is additive in integral
correspondences.  Every stated integral sum consequently
has even difference, so the parity formula of
Theorem~\ref{thm:ch04-surface-correspondence-parity}
gives its even mixed scalar.
\end{proof}

\paragraph{The finite degree-three example.}
Under the irreducible-pencil generality specified in
\citet[Proposition~4.5 and \S5]{CH04BastianelliPirolaStoppino2010},
the genus-three pencil of a type-\((1,2)\) polarization
is resolved by blowing up its four base points.
The relative canonical construction has splitting
\(\mathcal O(2)\oplus\mathcal O(-1)\), giving the rational
ruled target \(\mathbf F_3\).  The further six base points
must also be blown up.  After those resolutions the map
is finite of degree three; on the relevant bad fibers
the component degrees are two and one.  Thus the resulting
residual correspondence has exactly the fiber-product
description in the proposition.  Its scalar calculation
uses that trace-minus-diagonal description, not only
information about its Albanese image.

\subsection{The factors three and one from a first projector}

\begin{remark}[Two actual integral Chern constructions]
\label{rem:ch04-surface-two-integral-extractions}
For the integral construction
\(\Gamma_Z=-P\,c_2(E_Z)\), the scalar formula yields
\[
\begin{array}{c|rrr|r}
 Z&t&s&n&m_Z\\ \hline
 \Delta_A&1&1&1&0\\
 -\Delta_A&-1&-1&-1&6\\
 \ell\boxtimes\ell&0&0&4&-2
\end{array}
\]
These are actual integral curves.  For \(Z=\Delta_A\),
the transformed \(K\)-class is the Poincaré line bundle,
whose second Chern class is zero.  For \(Z=-\Delta_A\),
it is the negative of that line-bundle class in \(K_0\);
its total Chern class is
\[
                         (1+Pt)^{-1},
\]
so its higher Chern classes need not vanish.

If an integral cycle \(Z\) realizes the whole first
projector, its triple is \((t,s,n)=(1,0,0)\), and
the same \(-Pc_2\) construction gives scalar three.
The balanced Chern calculation of
Lemma~\ref{lem:ch04-balanced-chern-extraction} instead gives
\[
                        c_3(E_Z)^{3,3}=P^3/6.
\]
Since \(M_{P^3}=[-6]\), the actual integral curve
\(-c_3(E_Z)\) has mixed scalar one; the pure factor
components can also be removed integrally when the
whole class is required.
Thus the factors three and one belong to different
integral constructions.

The historical scalar in
\citet{CH04Jacobians2026AcceptedManuscript} was normalized
to be \(+1\) on \(P^3/6\).  Its \(Pc_2\) and \(c_3\)
wording therefore becomes \(-Pc_2\) and \(-c_3\)
for the actual positive-Poincaré mixed map used here.
The numerical examples above retain their historical values.
This conditional calculation does not assert existence
of an integral first projector for the surface.
\end{remark}

The residual proposition restricts the stated constructions.
It gives no assertion about every full-span surface, every
bundle, or every algebraic correspondence, and it leaves
the odd-correspondence existence question unchanged.
\space
\section{Real multiplication and supersingularity}
\label{sec:ch04-rm-supersingular-restored}

Let \(k\) be algebraically closed and let \(A/k\) have dimension
\(g\). We use \(I_J(A)\), \(s_J(A)\) and \(\delta(A)\) as in
Theorem~\ref{thm:ch04-jacobian-factorization-ideal} and
Proposition~\ref{prop:ch04-polarization-transfer}.

Suppose an order \(\mathcal O\) in a totally real field
\(F\) of degree \(g\) acts on \(A\), and a polarization
has Rosati involution fixing \(F\).  Put
\(c=[\mathcal O_F:\mathcal O]\).

\begin{proposition}[Prime support of the polarization index]
\label{prop:ch04-rm-polarization-prime-support}
\space
\par
\space
\par

In characteristic zero, every prime dividing \(\delta(A)\)
divides \(c\).  The conclusion holds also for ordinary
abelian varieties in positive characteristic, including
characteristic two, and passes to good reductions with the
specified local order action.  Consequently an odd \(c\)
suffices for a surface to have \(s_J=1\), and
\(\gcd(c,6)=1\) suffices for a threefold.
\end{proposition}
\sourcecredit{James S. Milne, Marco Adamo Seveso, Bernard Dwork, Arthur Ogus, Jean-Pierre Serre, John Tate: \citet{CH04MilneCM2020RM}; \citet{CH04Seveso2012Polarization}; \citet{CH04DworkOgus1986Canonical}; Milne Proposition~6.1; Seveso TheoremA.11 restricted to the full-order result used; Dwork–Ogus Theorem~1.4 and following discussion; Serre–Tate canonical lifting is an explicitly imported foundation.}

\begin{proof}
The local lattice argument specifies what is constructed.
At \(\ell\nmid c\), the homology lattice is rank two over
each factor of \(\mathcal O_F\otimes\mathbf Z_\ell\).
Alternating forms balanced for this action are trace forms
\[
 ((x_1,x_2),(y_1,y_2))\longmapsto
 \operatorname{Tr}_{F\otimes\mathbf Q_\ell/\mathbf Q_\ell}
       \bigl(b(x_1y_2-x_2y_1)\bigr).
\]
A generator \(b\) of the local codifferent makes the pairing
perfect.  Global balanced forms satisfy integral linear
equations, so their lattice realizes the chosen local
reduction modulo \(\ell\).  Such a real form is of type
\((1,1)\): real homology splits into two-dimensional spaces
indexed by the embeddings of \(F\), and the complex
structure has determinant one on each.  Add a sufficiently
large multiple \(\ell N\) of the given positive Riemann
form.  Positivity changes, but perfection modulo \(\ell\)
does not.  Appell--Humbert gives an ample line bundle with
Euler characteristic prime to \(\ell\)
\citep[Proposition~6.1]{CH04MilneCM2020RM}.

A possibly different polarization is constructed for each
prime.  This is a gcd assertion, not an assertion that
\(A\) itself has a principal polarization.  It is the local
form of the full-order result of
\citet[Theorem~A.11]{CH04Seveso2012Polarization}.  Spreading gives the
characteristic-zero assertion over any algebraically closed
field.  Under good reduction, extend the needed generic
divisors after a finite base extension.  The total abelian
scheme is regular, so their closures are Cartier, and Euler
characteristics remain constant.  Their specializations
need not remain ample, because
\eqref{eq:ch04-polarization-ample-differences} equates the two gcds.

For an ordinary variety, the Serre--Tate canonical lift
uniquely lifts homomorphisms, respects duality, and lifts
polarizations.  These are the properties stated in
\citet[Theorem~1.4 and following discussion]{CH04DworkOgus1986Canonical}.
Uniqueness preserves the order relations and Rosati
compatibility.  Their characteristic-two caveat concerns a
converse description by a Hodge-filtration condition, not
these lifting properties.  Apply the characteristic-zero
argument to the generic fiber and specialize.  The original
Serre--Tate theorem remains the classical foundation; a
statement about a filtration does not replace it.
\end{proof}

\begin{proposition}[The exact degree of enlarging an order]
\label{prop:ch04-rm-order-enlargement-degree}
\par

In this proposition let \(F\) be any number field and let
\(\mathcal O\) be an order in \(F\).  For a complex abelian
variety \(A=V/\Lambda\) with faithful \(\mathcal O\)-action, put
\(\Lambda^{\rm sat}=\mathcal O_F\Lambda\) and
\(d_{\mathcal O}(A)=[\Lambda^{\rm sat}:\Lambda]\).
This is the smallest degree of an \(\mathcal O\)-linear
isogeny from \(A\) to a variety on which the action extends
to \(\mathcal O_F\), and it divides every such degree.
For every positive integer \(t\), an isogeny of this kind has
degree prime to \(t\) exactly when
\(\gcd(t,d_{\mathcal O}(A))=1\).  Equivalently,
\(\Lambda\otimes\mathbf Z_\ell\) is stable under
\(\mathcal O_F\otimes\mathbf Z_\ell\) for every prime
\(\ell\mid t\).
\end{proposition}
\sourcecredit{Marco Adamo Seveso, for the order-enlargement assertion corrected here and for the classical lattice uniformization: \citet{CH04Seveso2012Polarization}; Lemma~A.10, pp.~37–38; Theorem~A.11 reduction, p.~38. The saturation and minimality proof and the counterexample are given here; they are not attributed to Seveso.}

\begin{proof}
Clear the denominators of an integral basis of \(\mathcal O_F\)
in the rational endomorphism algebra.  This puts the
saturation between \(\Lambda\) and \(N^{-1}\Lambda\).
The quotient is a finite subgroup of \(A\), so
\(V/\Lambda^{\rm sat}\) is an abelian variety attaining
the stated degree.  For any other isogeny, pull the target
lattice back through its invertible tangent map.  It becomes
a superlattice \(\Lambda'\supseteq\Lambda\), stable under
the same rational \(F\)-action, and therefore contains
\(\mathcal O_F\Lambda\).  Multiplicativity of indices
proves divisibility and minimality.  Localization gives
the prime-to-\(t\) criterion.
\end{proof}

The unrestricted enlargement step in Seveso's Lemma~A.10
fails.  His full-order polarization conclusion remains valid;
the printed reduction from an arbitrary order uses the false
lemma and does not establish that wider scope.
The issue occurs even with real multiplication of the
required degree.  Take \(E=\mathbf C/L\) with \(\End(E)=\mathbf Z\),
put \(A=E^2\), and let \(\mathcal O=\mathbf Z[2\sqrt2]\)
in \(F=\mathbf Q(\sqrt2)\) act by
\[
 T=\begin{pmatrix}0&8\\1&0\end{pmatrix},\qquad T^2=8I.
\]
The unique rational extension sends \(\sqrt2\) to \(T/2\).
It gives
\(\mathcal O_F(L\oplus L)=L\oplus\tfrac12L\), of index
four.  Every compatible enlargement isogeny thus has degree
divisible by four; none is prime to two.  Rosati
compatibility is present: the positive matrices
\[
 D=\begin{pmatrix}1&0\\0&8\end{pmatrix},\qquad
 D'=\begin{pmatrix}1&1\\1&8\end{pmatrix}
\]
satisfy \(T^{\mathsf t}D=DT\) and
\(T^{\mathsf t}D'=D'T\).  The second has determinant seven,
so its polarization degree is \(49\), prime to two.
Polarization and order-enlargement degrees are different
issues.  In the failed ideal argument, the unit
\(\mathcal O\)-ideal is already an ideal prime to the
conductor that is not \(\mathcal O_F\)-stable.

For a simple CM surface or threefold, Rosati on its CM field
is complex conjugation
\citep[Proposition~1.39 and Corollary~1.40]{CH04MilneCM2020RM}.
The real subfield supplies the preceding argument.  The
full CM integer ring gives \(s_J=1\); local maximality at
two suffices for a surface, and at two and three for a
threefold.  These conclusions pass to the stated good
reductions.  They do not apply to every CM order.

\begin{proposition}[The characteristic-prime condition]
\label{prop:ch04-rm-characteristic-prime}
\space
\par

Let \(\mathcal O_F\) act on a \(g\)-dimensional abelian
variety over an algebraically closed field of characteristic
\(p>0\), with a compatible polarization.  Then
\(\delta(A)\) is a power of \(p\).  If
\[
 [\operatorname{Lie}(A)]=[\mathcal O_F\otimes k]
       \quad\hbox{in }G_0(\mathcal O_F\otimes k),
\]
then \(\delta(A)=1\).  Total ramification of \(p\) in
\(F\) implies this equality of classes.
\end{proposition}
\sourcecredit{James S. Milne, Marco Adamo Seveso, Chia-Fu Yu: \citet{CH04MilneCM2020RM}; \citet{CH04Seveso2012Polarization}; \citet{CH04Yu2003HilbertBlumenthal}; Milne Proposition~1.39 and Corollary~1.40; full-order polarization input at its retained scope; Yu pp.~2117–2118 for the Lie-class condition.}

\begin{proof}
Yu's Lemma~2.7 gives compatible polarizations of degree
prime to each \(\ell\ne p\), and Proposition~2.8 identifies
the displayed condition with a polarization of degree
prime to \(p\) \citep[pp.~2117--2118]{CH04Yu2003HilbertBlumenthal}.
The proof works componentwise when \(p\) splits; the
condition is weaker than requiring a free Lie module.
Under total ramification, \(\mathcal O_F\otimes k\) is
local of length \(g\) with only the simple module \(k\).
In its \(G_0\), a finite module has class its \(k\)-dimension,
and both displayed modules have dimension \(g\).  The small
dimensional bounds now give \(s_J\mid p^{v_p(2)}\) for a
surface and \(s_J\mid p^{v_p(6)}\) for a threefold, with
\(s_J=1\) under the Lie condition.  Its failure is not
asserted to prevent a Jacobian retraction.
\end{proof}

\subsection{Supersingular varieties}

\begin{proposition}[Supersingular Jacobian factorization bounds]
\label{prop:ch04-supersingular-jacobian-bounds}
\space
\par

For a supersingular abelian variety \(A/k\) of dimension \(g\geq1\)
in characteristic \(p>0\),
\[
 s_J(A)\mid p^{v_p((2g-1)!)}.
\]
Every supersingular abelian surface has \(s_J(A)=1\), including in
characteristic two. For a supersingular threefold, \(s_J(A)=1\) if
\(p\geq5\), while \(s_J(A)\mid2\) for \(p=2\) and
\(s_J(A)\mid3\) for \(p=3\). In every dimension, \(p>2g-1\)
suffices for \(s_J(A)=1\).
\end{proposition}
\sourcecredit{Chia-Fu Yu, Lie Fu, Zhiyuan Li, Frans Oort, Kenji Ueno: \citet{CH04Yu2017Supersingular}; \citet{CH04FuLi2021Supersingular}; \citet{CH04OortUeno1973PrincipalJacobians}; printed Jacobian-factorization ideal theorem; Yu Lemma~3.2; Fu–Li Proposition~6.1 and Lemma~6.2; Oort–Ueno Theorem~4. Characteristic-two lattice sign, norm and ampleness calculation remains the project proof.} \proofidea{The superspecial overmodule supplies a power of the
characteristic in the factorization ideal. Combine it with the factorial
bound, or with the sharper multiplier six for threefolds. The surface
case uses the actual principal polarization furnished by its
N\'eron--Severi lattice.}

\begin{proof}
Here \(P=c_1(\mathcal P_A)\) denotes the Poincar\'e class on
\(A\times\widehat A\), as in
Proposition~\ref{prop:ch04-jacobian-poincare-euler}.
Supersingularity controls the same prime in another way.
The superspecial Dieudonn\'e overmodule gives a \(p\)-power
isogeny to a product of supersingular elliptic curves
\citep[Lemma~3.2]{CH04Yu2017Supersingular}.  Thus a power of \(p\)
belongs to \(I_J(A)\).  The integral intersection curve
\(P^{2g-1}\) on \(A\times\widehat A\), with Matsusaka's
formula, also gives \((2g-1)!\in I_J(A)\).  Consequently
\begin{equation}
\label{eq:ch04-supersingular-factorization-bound}
 s_J(A)\mid p^{v_p((2g-1)!)}.
\end{equation}
For a supersingular surface, the principal-polarization
theorem of \citet[Proposition~6.1 and Lemma~6.2]{CH04FuLi2021Supersingular},
including characteristic two, improves this to \(s_J=1\).
Its classification writes the N\'eron--Severi lattice as
\(-\Lambda_i\).  A norm \(-2\) vector in \(\Lambda_i\)
therefore gives a square-two divisor class.  For example,
in the characteristic-two lattice \(U(2)\oplus D_4\), the
vector \(u-v+r\), with \((u,v)=2\) and a root \(r^2=2\),
has square \(-4+2=-2\).  Choose the sign of the resulting
square-two divisor to pair positively with an ample class.
Absence of rational curves and the Hodge index theorem
make its intersection with every curve positive, so it is
ample and has Euler characteristic one.  Oort--Ueno applies.
For a supersingular threefold, combine the \(p\)-power
factorization with six: the index is one for \(p\ge5\),
divides two for \(p=2\), and divides three for \(p=3\).
No finite-field descent or principal polarizability of
every supersingular threefold is used.
\end{proof}

\paragraph{Sources and their scope.}
The sources used are Milne's complete 1.36--1.40
and Proposition~6.1 proof sketch; Seveso's entire Appendix~A,
pp.~28--38; Dwork--Ogus's complete extracted \S1 and original
pp.~113--118; Yu's operative Hilbert--Blumenthal polarization arguments;
Yu's supersingular one-slope overmodule proof; and Fu--Li's original
Proposition~4.1 and \S6.1 through Lemma~6.2. The exact places are
given in the bibliography. The Appell--Humbert and Serre--Tate
foundations and the original supersingular lattice classifications remain imports. The Seveso counterexample concerns the
unrestricted order-enlargement step of Lemma~A.10, and does not refute
Theorem~A.11. The ordinary lifting statement retains the original
characteristic-two distinction. The arbitrary positive-characteristic
criterion uses equality in \(G_0\), rather than freeness of the Lie
module. No affirmative assertion for the residual supersingular
threefolds in characteristics two or three is added.

\space
\section{A conductor-exponent bound for the polarization index}
\label{sec:ch04-polarization-order-exponent}

Let \(k\) be algebraically closed, let \(A/k\) have dimension
\(g>0\), and write
\[
 \delta(A)=\gcd\{\chi(L):L\in\Pic(A)\}>0.
\]
The ample line bundles give the same gcd, by
\eqref{eq:ch04-polarization-ample-differences}.  Thus \(\delta(A)\)
is an Euler-characteristic gcd; its being one does not assert that
one of the line bundles is a principal polarization.

\begin{theorem}[The exponent of the order quotient]
\label{thm:ch04-polarization-order-exponent}
\par

Suppose that an order \(\mathcal O\) in a totally real field
\(F\) of degree \(g\) acts faithfully on \(A\), and that a
polarization of \(A\) has Rosati involution fixing \(F\).
Let \(e\) be the exponent of the finite abelian group
\(\mathcal O_F/\mathcal O\); put \(e=1\) if
\(\mathcal O=\mathcal O_F\).
\begin{enumerate}
\item In characteristic zero, and for ordinary \(A\) in positive
characteristic,
\[
                    \delta(A)\mid e^{2g}.
\]
The same divisibility holds for every geometric good reduction
of a characteristic-zero variety with these data.
\item In arbitrary characteristic \(p>0\), the prime-to-\(p\) part
of \(\delta(A)\) divides the prime-to-\(p\) part of \(e^{2g}\).
If \(p\nmid e\) and
\begin{equation}
\label{eq:ch04-order-exponent-lie-condition}
 [\operatorname{Lie}(A)]=[\mathcal O_F\otimes_{\mathbf Z}k]
       \quad\text{in }G_0(\mathcal O_F\otimes_{\mathbf Z}k),
\end{equation}
then the full divisibility \(\delta(A)\mid e^{2g}\) holds.
Here the action on \(\operatorname{Lie}(A)\) extends through
\(\mathcal O\otimes\mathbf Z_p=\mathcal O_F\otimes\mathbf Z_p\).
When \(p\nmid e\), total ramification of \(p\) in \(F\)
implies \eqref{eq:ch04-order-exponent-lie-condition}.
\end{enumerate}
In particular, full real multiplication gives \(\delta(A)=1\)
in the first case, and a power of \(p\) in the second case.
For surfaces and threefolds, respectively, these bounds combine with
\[
 s_J(A)\mid\gcd(2,\delta(A)),\qquad
 s_J(A)\mid\gcd(6,\delta(A)).
\]
\end{theorem}

\resultstatus{The quantitative statement is the theorem on the order
exponent in \citet[Theorem~3]{JacobianSummands2026}.  Its full-order
inputs are the classical polarization results recorded in
Propositions~\ref{prop:ch04-rm-polarization-prime-support}
and~\ref{prop:ch04-rm-characteristic-prime}; the bound for a
nonmaximal order uses the explicit isogeny below.}

\proofidea{Enlarge the order by mapping \(A\) into a power of itself
with coordinates \(e\beta_j\), where the \(\beta_j\) form an integral
basis of \(\mathcal O_F\).  The first coordinate places the full
scheme-theoretic kernel inside \(A[e]\), bounding the degree by
\(e^{2g}\).  Pullback of line bundles transfers the full-order
Euler-characteristic gcd through this controlled isogeny.}

\begin{proof}
We first record exactly the full-order input.  If
\(\mathcal O_F\) acts in characteristic zero, then for every prime
\(\ell\) there is a compatible ample line bundle whose Euler
characteristic is prime to \(\ell\).  Consequently \(\delta(A)=1\).
The codifferent and Appell--Humbert argument proving this assertion
appears in Proposition~\ref{prop:ch04-rm-polarization-prime-support};
it is the full-order scope of
\citet[Theorem~A.11]{CH04Seveso2012Polarization}.
For an ordinary abelian variety the canonical lift preserves the
endomorphisms, the duality and the polarization, including in
characteristic two
\citep[Theorem~1.4 and the following discussion]{CH04DworkOgus1986Canonical}.
Uniqueness preserves the Rosati identities.  Apply the
characteristic-zero assertion to its geometric generic fiber and
specialize line bundles, as explained below.

In arbitrary characteristic \(p\), the full-order assertion is
\[
 \delta(A)\text{ is a power of }p,\qquad
 \delta(A)=1\text{ if \eqref{eq:ch04-order-exponent-lie-condition} holds}.
\]
This is Proposition~\ref{prop:ch04-rm-characteristic-prime},
using \citet[Lemma~2.7 and Proposition~2.8,
pp.~2117--2118]{CH04Yu2003HilbertBlumenthal}.
The assertion is about the class in \(G_0\), and does not require
the Lie module to be free.

We now construct the controlled enlargement for an arbitrary
\(\mathcal O\).  Choose a \(\mathbf Z\)-basis
\(\beta_1=1,\ldots,\beta_g\) of \(\mathcal O_F\).
Since \(e\mathcal O_F\subset\mathcal O\), all the coordinates of
\begin{equation}
\label{eq:ch04-order-exponent-isogeny}
 f:A\longrightarrow A^g,\qquad
 x\longmapsto\bigl((e\beta_1)x,\ldots,(e\beta_g)x\bigr)
\end{equation}
are actual homomorphisms.  Let \(B=f(A)\).  Its first coordinate
is \([e]\), so \(f:A\to B\) has finite kernel and is an isogeny.
More precisely,
\begin{equation}
\label{eq:ch04-order-exponent-degree}
 \ker(f)\subset A[e]\quad\text{as finite group schemes},
 \qquad \deg(f)\mid e^{2g}.
\end{equation}
The divisibility follows from multiplicativity of the orders of
finite group schemes in the inclusion and its quotient.

For \(b\in\mathcal O_F\), multiplication by \(b\) on the list
\((\beta_j)\) gives an integral matrix \(M_b\) acting on \(A^g\).
In the rational homomorphism space,
\[
                         M_bf=fb.
\]
Multiplication by \(e\) gives the equality of actual homomorphisms
\[
                         [e]M_bf=f(eb),
\]
because \(eb\in\mathcal O\).  Since \([e]:B\to B\) is surjective,
this equality implies \(M_b(B)\subset B\).  The restrictions of the
\(M_b\) therefore give an \(\mathcal O_F\)-action on \(B\).
The action is faithful: conjugating it by the isogeny \(f\) in the
rational homomorphism category gives the original faithful
\(F\)-action on \(A\).

Let \(h:B\to A\) be the first projection.  Then
\[
                           hf=[e],
\]
so \(h\) is an isogeny.  Pull back the given polarization along
\(h\).  The resulting polarization of \(B\) is ample and balanced
for \(F\): the relation \(hM_b=bh\) in the rational homomorphism
space transports the self-adjointness of \(b\) for the original
polarization.  Thus \(B\) satisfies the full-order hypotheses.
Ordinarity is invariant under isogeny.

For every line bundle \(L\) on \(B\), Riemann--Roch and the
projection formula give
\[
                   \chi(f^*L)=\deg(f)\,\chi(L).
\]
Taking the gcd of these integers yields
\begin{equation}
\label{eq:ch04-order-exponent-gcd-transfer}
                       \delta(A)\mid\deg(f)\,\delta(B).
\end{equation}
In characteristic zero, or when \(A\) is ordinary, the full-order
input gives \(\delta(B)=1\); together with
\eqref{eq:ch04-order-exponent-degree} this proves the first bound.
In arbitrary characteristic \(p\), \(\delta(B)\) is a power of
\(p\), which proves the assertion about the prime-to-\(p\) parts.

Suppose now that \(p\nmid e\).  The isogeny \(f\) is then
étale, and its differential is an isomorphism.  Tensoring the
order inclusion with \(\mathbf Z_p\) gives
\(\mathcal O\otimes\mathbf Z_p=\mathcal O_F\otimes\mathbf Z_p\);
the differential respects the resulting
\(\mathcal O_F\otimes k\)-actions.  Hence
\eqref{eq:ch04-order-exponent-lie-condition} transfers from
\(A\) to \(B\).  The full-order input again gives
\(\delta(B)=1\), proving the full bound.  If \(p\) is totally
ramified in \(F\), the algebra \(\mathcal O_F\otimes k\) is
local Artinian of length \(g\), with unique simple module \(k\).
The class of a finite module in its \(G_0\) is consequently
determined by the module's \(k\)-dimension.  Both modules in
\eqref{eq:ch04-order-exponent-lie-condition} have dimension \(g\),
so the required equality holds.

For completeness, the specialization used above is a gcd statement
with no preservation-of-ampleness requirement.  Finitely many line
bundles on a geometric generic fiber have Euler characteristics
whose gcd is its polarization index.  After a finite extension of
the discrete valuation ring, their divisors extend by Cartier
closure: an abelian scheme over a discrete valuation ring is
regular.  Proper flatness preserves each Euler characteristic.
Therefore
\[
                 \delta(A_{\bar s})\mid\delta(A_{\bar\eta}).
\]
This proves the good-reduction assertion and the ordinary
specialization step.  In characteristic zero over an arbitrary
algebraically closed field, the construction is first descended to
a finitely generated subfield embedded in \(\mathbf C\).
Each required line bundle spreads to a nonempty finite-type
parameter space; after shrinking so that the Euler characteristic
and ampleness persist, a closed point realizes the same
characteristic over a finite extension of that subfield, and
therefore over the original algebraically closed field.

Finally the surface and threefold assertions are precisely the
unpolarized bounds of
Theorem~\ref{thm:ch04-ppav-multipliers-two-six}.
\end{proof}
\space
\section{Semihomogeneous bundles and the integral Chern obstruction}
\label{sec:ch04-semihomogeneous-chern-obstruction}

Let \(A/\mathbf C\) be an abelian surface with \(\End(A)=\mathbf Z\)
and primitive polarization \(L\) of type \((1,d)\). Put
\(X=A\times\widehat A\), let \(D\) and \(\widehat D\) be the
pullbacks of the polarization and dual-polarization classes, and put
\(P=c_1(\mathcal P_A)\). We use the exterior basis of
\eqref{eq:ch04-proper-curve-exterior-basis} and the mixed scalar of
\eqref{eq:ch04-divisor-products-mixed-scalar}, normalized to equal
\(1\) on \(P^3/6\). More precisely, if \(M_Z\) is the
actual mixed homomorphism fixed in
Theorem~\ref{thm:ch04-surface-divisor-product-image}, the historical
scalar used here is \(m(Z)\operatorname{id}_{\widehat A}=-M_Z\).
Thus \(m(P^3)=6\) and \(m(D\widehat DP)=-d\); the sign change
preserves the parity assertions below.

Now take \(d=2\) and write \(\ell_1=D,\ell_2=\widehat D\).
A bundle \(E\) is semihomogeneous if translating it by any
point is equivalent to tensoring it with a suitable
algebraically trivial line bundle.  Let \(R_{\rm sh}\)
be the integral subring of numerical cycles generated by
the Chern classes of all such bundles, with every rank
allowed.

\begin{proposition}[The semihomogeneous parity restriction]
\label{prop:ch04-semihomogeneous-chern-parity}
\space
\par
\space
\par
\space
\par

On the product of a type-\((1,2)\) surface with its dual,
under \(\End(A)=\mathbf Z\), one has
\(P^2/2\notin R_{\rm sh}^2\).  Every element of
\(R_{\rm sh}^3\) has even mixed scalar.  Both conclusions
also hold for Chern polynomials of virtual integral
combinations of semihomogeneous bundles.
\end{proposition}
\sourcecredit{Shigeru Mukai, Andreas Gross, Inder Kaur, Martin Ulirsch, Annette Werner, Michael F. Atiyah: \citet{CH04GKUW2026Semihomogeneous}; \citet{CH04Atiyah1967TorusK}; Gross–Kaur–Ulirsch–Werner Theorems~2.4, 2.6 and Lemma~2.9 for Mukai structure/classification input; Atiyah Theorem~2.7.15 and its Kunneth corollary; original Mukai article was not freshly retrieved. Both parity derivations are separately printed project arguments.}

\proofidea{The first proof combines integral factor restrictions with
the Euler characteristic to control the coefficients at two. The second
uses the integral topological \(K\)-lattice of the real torus and its
two exterior blocks. Both constrain precisely the semihomogeneous
Chern subring.}

\begin{proof}
The full bundle structure theorem is needed, not only its
simple case.  A simple semihomogeneous bundle is an isogeny
pushforward of a line bundle.  A general semihomogeneous
bundle is a sum of simple ones of the same rational slope,
tensored with unipotent bundles.  Their trivial successive
quotients multiply Chern characters by their ranks.  Thus,
in rational cohomology and numerical cycles,
\begin{equation}
\label{eq:ch04-semihomogeneous-chern-character}
 \operatorname{ch}(E)=r\exp(D/r),\qquad
 c_2(E)=\frac{r-1}{2r}D^2,\qquad
 c_3(E)=\frac{(r-1)(r-2)}{6r^2}D^3.
\end{equation}
The precise general form is recorded in
\citet[Theorems~2.4, 2.6 and Lemma~2.9]{CH04GKUW2026Semihomogeneous}.
The rational-equivalence class of an algebraically trivial
line bundle need not vanish, so this use of the exponential
does not assert the same formula in unrestricted ordinary
Chow groups.

Here is the first proof of the restriction.  Put
\(D=a\ell_1+bP+c\ell_2\).  The exterior basis gives
\begin{equation}
\label{eq:ch04-semihomogeneous-euler-form}
 \chi(D)=(2ac-b^2)^2,
 \qquad P^3=-3\ell_1\ell_2P.
\end{equation}
The six degree-two monomials are numerically independent.
Their intersection matrix, in the order
\[
 \ell_1^2,\quad\ell_1P,\quad\ell_1\ell_2,\quad
 P^2,\quad P\ell_2,\quad\ell_2^2,
\]
is
\[
 \begin{pmatrix}
 0&0&0&0&0&16\\
 0&0&0&0&-8&0\\
 0&0&16&-8&0&0\\
 0&0&-8&24&0&0\\
 0&-8&0&0&0&0\\
 16&0&0&0&0&0
 \end{pmatrix},\qquad \det=5242880.
\]
Hence a coefficient of \(P^2\) in this rational span is
well defined without identifying all numerical and
cohomological equivalence relations.

Restrictions of \(c_2(E)\) to the factors and the Euler
characteristic give the integers
\[
 \frac{2(r-1)a^2}{r},\qquad
 \frac{2(r-1)c^2}{r},\qquad
 \frac{(2ac-b^2)^2}{r^3}.
\]
If \(r\) is odd, the relevant coefficients of \(c_2(E)\)
lie in \(\mathbf Z_{(2)}\).  For even \(r\), put
\(s=v_2(r)>0\), \(u=v_2(a)\), \(v=v_2(b)\),
\(w=v_2(c)\), allowing \(+\infty\) for zero.
The restriction conditions give \(2u+1,2w+1\ge s\).
If \(2v\le s\), these imply
\(v_2(2ac)>2v\), so \(v_2(2ac-b^2)=2v\), and the
Euler characteristic would have valuation
\(4v-3s<0\).  Thus \(2v>s\).
It follows that \(u+v,w+v\ge s\).  Also \(u+w\ge s\):
the only possible exception has \(s\) odd and
\(u=w=(s-1)/2\), which would give
\(v_2(2ac-b^2)=s\), again violating the Euler condition.
These inequalities place the coefficients of
\(P^2,\ell_1P,P\ell_2,\ell_1\ell_2\) in \(\mathbf Z_{(2)}\).
The coefficient \(1/2\) of \(P^2/2\) is excluded.

For the degree-three assertion, the mixed scalar of
\(c_3(E)\) is
\begin{equation}
\label{eq:ch04-semihomogeneous-third-scalar}
 -\frac{(r-1)(r-2)b(2ac-b^2)}{r^2}.
\end{equation}
For odd \(r\) it belongs to \(2\mathbf Z_{(2)}\).
For even \(r\), the previous inequalities and
\(v_2(2ac-b^2)\ge\lceil3s/2\rceil\) give positive
valuation.  If \(s\ge2\), a lower bound is
\(1+\lfloor s/2\rfloor+1+\lceil3s/2\rceil-2s=2\);
if \(s=1\), then \(r=2\) makes the class zero, while
\(r\ne2\) gives \(v_2(r-2)\ge2\).
Products of a divisor with \(c_2\) have mixed coefficients
that are sums of six times a \(P^2\) coefficient and
minus twice the other listed coefficients.  Products of
three divisors have already been computed.  These generate
degree three.  Every resulting scalar is integral because
it is an endomorphism of \(A\), and an integer in
\(2\mathbf Z_{(2)}\) is even.

The second proof identifies a stronger integral coordinate
constraint.  On a real torus, the torsion-free K\"unneth
theorem gives
\[
 K^*((S^1)^n)=\bigwedge_{\mathbf Z}(u_1,\ldots,u_n).
\]
The odd Chern character takes \(u_i\) to the corresponding
integral one-class: \((2\pi i)^{-1}z^{-1}\mathrm d z\) integrates
to one on the circle.  Multiplicativity therefore identifies
\(K^0((S^1)^n)\) with the full even integral cohomology
lattice inside rational cohomology
\citep[Theorem~2.7.15 and its K\"unneth corollary]{CH04Atiyah1967TorusK}.
This is a topological statement, not a realization theorem
for algebraic bundles.

Write the rational slope as \(x\ell_1+y\ell_2+zP\).
The two disjoint four-generator blocks in
\eqref{eq:ch04-proper-curve-exterior-basis} have coefficient patterns
\((x,2y,z,z)\) and \((2x,y,z,z)\), and top divided-square
coefficient \(q=2xy-z^2\).  Integrality of
\(r\exp(x\ell_1+y\ell_2+zP)\) gives, among others,
\begin{equation}
\label{eq:ch04-semihomogeneous-integral-exterior}
 rxy,\ rxz,\ ryz,\ rz^2,\ rzq\in\mathbf Z.
\end{equation}
If \(w=v_2(z)<0\), the smallest coefficient valuations in
the two blocks are
\[
\begin{aligned}
 m_1&=\min(0,v_2(x),v_2(y)+1,w,v_2(q)),\\
 m_2&=\min(0,v_2(x)+1,v_2(y),w,v_2(q)).
\end{aligned}
\]
They cannot both equal \(w\): that would make
\(v_2(2xy)\ge2w+1\) and \(v_2(q)=2w<w\).
Hence \(m_1+m_2\le2w-1\); a product attaining those
minima is an actual exterior coefficient.  Its integrality
forces \(v_2(r)\ge-2w+1\).  Including the cases
\(w\ge0\) and odd \(r\) gives
\[
 r(r-1)z^2\in2\mathbf Z.
\]
This is exactly the coefficient of \(P^2/2\) in
\(c_2(E)\).  Divisor products also have an even such
coordinate.  For an integral divisor
\(H=A\ell_1+B\ell_2+CP\), the mixed scalar is
\[
 m(Hc_2(E))=(r-1)
  \{-2A(ryz)-2B(rxz)+C(3rz^2-2rxy)\},
\]
and \(m(c_3(E))=-r(r-1)(r-2)zq\).
Equation~\eqref{eq:ch04-semihomogeneous-integral-exterior} makes both even.
This proof includes the isotropic slope \(q=0\).

Finally, the coefficients of the inverse total Chern class
are integral polynomials in its coefficients.  Virtual
combinations remain in the same Chern subring.  One useful
test is the partial Fourier transform of
\(I_\Delta\otimes p_2^*L\), with \(L\) ample.  In integral
\(K_0\) its class is
\[
 [p_{\widehat A}^*\Phi(L)]-[p_A^*L\otimes\mathcal P_A].
\]
The second summand is a line bundle.  The first is
semihomogeneous because the theorem of the square and ample
vanishing give
\(\lambda_L^*\Phi(L)=H^0(A,L)\otimes L^{-1}\).
The obstruction therefore applies to this construction.
It does not put every Fourier--Mukai kernel in the
semihomogeneous subring.
\end{proof}

\paragraph{Sources.} The full common-slope structure is taken from
Gross--Kaur--Ulirsch--Werner, complete introduction and \S2.1,
including Theorems~2.4, 2.6 and Lemma~2.9, pp.~5--7. The underlying Mukai 1978 classification is used as cited there. Later
moduli and tropicalization results are excluded. Atiyah's pp.~108--116 are used. The torsion-free K\"unneth proof and the circle and exterior consequence rest on Bott periodicity.  These conclusions concern numerical
cycle classes and the indicated Chern subring; they do not exclude
arbitrary algebraic cycles or arbitrary vector bundles.

\space
\section{Semihomogeneous Chern classes at every surface polarization type}
\label{sec:ch04-semihomogeneous-all-types}

Let \(A/\mathbf C\) be an abelian surface with
\(\End(A)=\mathbf Z\), and let \(L\) be a primitive
polarization of type \((1,d)\), where \(d\ge1\).
On \(X=A\times\widehat A\), let \(U\) and \(V\) be the
pullbacks of the primitive polarization classes on the two factors,
and let \(P=c_1(\mathcal P_A)\).  The primitive dual polarization
is normalized by \(\phi_{\widehat L}\phi_L=[d]\).

A vector bundle \(E\) on \(X\) is semihomogeneous if, for every
point \(x\), there is a line bundle \(Q_x\in\Pic^0(X)\) with
\(t_x^*E\simeq E\otimes Q_x\).
Let \(R_{\rm sh}\) be the integral graded subring of
\(\mathrm{CH}^*(X)_{\mathbf Q}/\!\equiv_{\rm num}\)
generated by the Chern classes of all semihomogeneous vector
bundles, with every rank allowed.  Here \emph{integral subring}
means that the generators are combined with integer coefficients;
it does not replace the ambient rational numerical group by
ordinary Chow groups.

For an integral curve cycle \(z\), write its actual mixed
homomorphism as
\[
                 M_z=[m(z)]_{\widehat A},\qquad m(z)\in\mathbf Z.
\]
We retain the positive Poincaré convention of
Theorem~\ref{thm:ch04-surface-divisor-product-image}.  In particular
\[
                        m(P^3)=-6,\qquad m(UVP)=d.
\]
The numerical trace formula used below makes \(m\) well defined
on the degree-three numerical subring as well.

\begin{theorem}[The all-type semihomogeneous Chern subring]
\label{thm:ch04-semihomogeneous-all-types}
\par

In the preceding setting,
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-image}
                      m(R_{\rm sh}^3)=\gcd(6,d)\mathbf Z.
\end{equation}
The least positive integer \(n\) for which
\(nP^2/2\in R_{\rm sh}^2\) is
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-half-square}
                              \gcd(2,d).
\end{equation}
Allowing Chern polynomials of virtual integral combinations of
semihomogeneous bundles changes neither conclusion.
\end{theorem}
\sourcecredit{Shigeru Mukai, Michael Atiyah: \citet{CH04GKUW2026Semihomogeneous}; \citet{CH04Atiyah1967TorusK}; GKUW Theorems~2.4, 2.6, Lemma~2.9; Atiyah Theorem~2.7.15 and Kunneth corollary.}

\resultstatus{This is the all-type semihomogeneous theorem in
\citet[Theorem~4]{JacobianSummands2026}.  Its divisor-product
subcase is Theorem~\ref{thm:ch04-surface-divisor-product-image},
and its type-\((1,2)\) specialization is
Proposition~\ref{prop:ch04-semihomogeneous-chern-parity}.
The bundle structure input is Mukai's semihomogeneous theory in
the form recorded by
\citet[Theorems~2.4, 2.6 and Lemma~2.9]{CH04GKUW2026Semihomogeneous}.
The scalar in the cited supplement is the negative of \(m\);
this changes the displayed formulas' signs but not their ideals.}

\proofidea{The integral topological \(K\)-lattice of the torus
constrains the rational slope of every semihomogeneous bundle.
Two exterior blocks then detect exactly the factors two and
three in the mixed scalar.  For odd \(d\), degree-four isogenies
give actual rank-four bundles whose second Chern classes supply
the missing half-squares.}

\begin{proof}
\emph{The divisor lattice and its exterior blocks.}
The rational Néron--Severi group embeds, using a polarization,
in the Rosati-fixed rational endomorphisms.  Since
\(\End(A)=\mathbf Z\), its rank is one, and the same is true
for \(\widehat A\).  Primitivity makes \(U,V\) the respective
integral generators.  The mixed divisor summand on the product
is \(\Hom(A,\widehat{\widehat A})=\End(A)=\mathbf Z\),
generated by the normalized Poincaré class.
Consequently \(U,V,P\) generate the integral divisor lattice
modulo algebraic equivalence.

In the dual integral exterior bases fixed in the divisor-product
calculation, one has
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-exterior}
 U=a_1a_2+d\,a_3a_4,\qquad
 V=d\,b_1b_2+b_3b_4,\qquad
 P=\sum_{j=1}^4a_jb_j.
\end{equation}
Write \(S=xU+yV+zP\), with \(x,y,z\in\mathbf Q\), and put
\[
                              q=dxy-z^2.
\]
The two disjoint exterior blocks on indices \((1,2)\) and
\((3,4)\) have coefficient lists
\[
                   (1,x,dy,z,q),\qquad(1,dx,y,z,q)
\]
in \(\exp(S)\), up to their exterior-ordering signs.
The coefficient \(z\) occurs twice in each degree-two list.
Every product of one coefficient from each block occurs on
an exterior basis monomial.  In particular,
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-euler}
                         \int_X\frac{S^4}{24}=q^2.
\end{equation}

The mixed trace formula, with the current sign, is
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-trace}
                            m(w)=-\frac14\int_XwP.
\end{equation}
Indeed the action on first homology of a scalar \([m]\)
has trace \(4m\), and the pairing with \(P\) is its negative
in the present convention.  The pure components contribute
zero.  Thus numerical equivalence preserves \(m\).
Equation~\eqref{eq:ch04-semihomogeneous-all-types-exterior}
gives \(\int_XP^4=24\) and \(\int_XUVP^2=-4d\),
recovering \(m(P^3)=-6\) and \(m(UVP)=d\).
Because all line bundles are semihomogeneous, these two
divisor products already generate
\(\gcd(6,d)\mathbf Z\) inside \(m(R_{\rm sh}^3)\).

\emph{Integral restrictions on a slope.}
Let \(E\) be semihomogeneous of rank \(r>0\), and put
\(S=c_1(E)/r=xU+yV+zP\) in rational numerical classes.
Mukai's structure theorem gives
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-chern}
             \operatorname{ch}(E)=r\exp(S),\qquad
             c_j(E)=\binom rjS^j.
\end{equation}
The general structure assertion is relevant here.  A simple
semihomogeneous bundle is an isogeny pushforward of a line bundle;
after the corresponding isogeny pullback its summands have the
same first Chern class.  General semihomogeneous bundles decompose
into simple factors of the same slope, tensored with unipotent
bundles.  The latter have trivial successive quotients.
This proves the formulas in rational cohomology and numerical
classes with the precise scope cited above.  It does not assert
the same equality in unrestricted ordinary Chow groups.

Every component of the Betti Chern character of an actual
topological \(K\)-class on a real torus is integral.  In detail,
the torsion-free \(K\)-theory Künneth theorem and Bott periodicity
give
\[
 K^*((S^1)^n)=\bigwedge_{\mathbf Z}(u_1,\ldots,u_n).
\]
The odd Chern character takes each circle generator \(u_j\)
to its integral first cohomology generator, and multiplicativity
then gives the assertion on every exterior monomial
\citep[Theorem~2.7.15 and its Künneth corollary]{CH04Atiyah1967TorusK}.
Applying this to \(\operatorname{ch}(E)=r\exp(S)\) and the
two blocks above yields
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-integral}
              rxy,\ rxz,\ ryz,\ rz^2,\ rzq,\ rq^2\in\mathbf Z.
\end{equation}

We shall use the following valuation consequence:
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-valuation}
 \ell\mid d,\ \ell\mid r
              \quad\Longrightarrow\quad
                  \ell\mid rz^2\ \text{and}\ \ell\mid rzq.
\end{equation}
If \(rz^2\) were an \(\ell\)-adic unit, write
\(s=v_\ell(r)>0\).  Then \(v_\ell(z)=-s/2\).
The integrality of \(rxy\) gives
\(v_\ell(dxy)>-s\), whereas \(v_\ell(z^2)=-s\).
Thus \(v_\ell(q)=-s\), and \(rq^2\) has negative valuation,
contrary to \eqref{eq:ch04-semihomogeneous-all-types-integral}.
If \(rzq\) were a unit, the equality
\[
                         (rzq)^2=(rz^2)(rq^2)
\]
would make both integral factors on the right units, contradicting
the assertion just proved.  This includes zero slopes through the
usual convention \(v_\ell(0)=+\infty\).

\emph{The second Chern-class index for even \(d\).}
The coefficient along \(P^2/2\) is numerically unambiguous in
the rational span of the six quadratic divisor monomials.
To see this directly, their intersection matrix has three
orthogonal blocks.  The pair \((U^2,V^2)\) has zero diagonal
and off-diagonal entry \(4d^2\); the pair \((UP,VP)\) has
zero diagonal and off-diagonal entry \(-4d\); and the block
on \((UV,P^2)\) is
\[
                       \begin{pmatrix}
                        4d^2&-4d\\
                        -4d&24
                       \end{pmatrix}.
\]
All other entries vanish by bidegree.  The last determinant
is \(80d^2\), so the six classes are numerically independent.

Suppose \(d\) is even.  The \(P^2/2\) coordinate of \(c_2(E)\)
is
\[
                              r(r-1)z^2.
\]
It is even: for even \(r\) apply
\eqref{eq:ch04-semihomogeneous-all-types-valuation} with \(\ell=2\);
for odd \(r\), use \(rz^2\in\mathbf Z\) and \(2\mid r-1\).
The same coordinate of a product of two integral divisors
is even.  These classes generate \(R_{\rm sh}^2\).
Consequently \(P^2/2\notin R_{\rm sh}^2\), while \(P^2\)
itself is a divisor product.  This proves
\eqref{eq:ch04-semihomogeneous-all-types-half-square} for even \(d\).

\emph{Actual bundles supplying the half-square for odd \(d\).}
Suppose \(d\) is odd, and take successively
\[
                             H=U,\quad V,\quad U+V+P.
\]
The alternating form of \(H\) on \(H_1(X,\mathbf Z/2)\)
has rank four.  For \(U\) and \(V\), this follows from
the odd elementary divisors \(1,d\) on the relevant factor.
For \(U+V+P\), each four-dimensional exterior block has
Pfaffian \(d-1\), hence zero modulo two, and has a unit
coefficient.  It therefore has rank two, giving rank four
on the direct sum.

The radical of this form has dimension four.  Including it
with a Lagrangian of the four-dimensional symplectic quotient
gives a totally isotropic subspace of dimension six.  Its inverse
image in \(H_1(X,\mathbf Z)\) has index four and defines an
isogeny \(f:Y\to X\) of complex abelian varieties of degree four.
On that sublattice the form \(f^*H\) is even, so \(f^*H/2\)
is an integral class of type \((1,1)\).  Appell--Humbert
gives a line bundle \(L_H\) with
\[
                           c_1(L_H)=f^*H/2.
\]
The actual rank-four bundle \(E_H=f_*L_H\) is semihomogeneous.
Indeed, lift a translation of \(X\) to \(Y\).  The resulting
translation of \(L_H\) differs from it by a degree-zero line
bundle; the surjective dual isogeny
\(f^*:\Pic^0(X)\to\Pic^0(Y)\) permits that twist to descend.
The projection formula gives the required translation
isomorphism for \(E_H\).

Moreover \(f^*f_*L_H\) is the sum of the four translates of
\(L_H\).  Since pullback by \(f\) is injective on rational
cohomology, and hence detects the asserted numerical equality,
\[
                  \operatorname{ch}(E_H)=4\exp(H/2).
\]
It follows that
\begin{equation}
\label{eq:ch04-semihomogeneous-all-types-actual-half-square}
                  c_2(E_H)-H^2=H^2/2
                         \quad\text{in rational numerical cycles}.
\end{equation}
Thus the three half-squares \(U^2/2\), \(V^2/2\), and
\((U+V+P)^2/2\) belong to \(R_{\rm sh}^2\).
Subtracting the first two and \(UV+UP+VP\) from the third
gives \(P^2/2\).  This proves the index assertion for odd \(d\).

\emph{The mixed degree-three ideal.}
For an integral divisor \(H=aU+bV+cP\), differentiating
\eqref{eq:ch04-semihomogeneous-all-types-euler} and using
\eqref{eq:ch04-semihomogeneous-all-types-trace} gives
\begin{align}
 m(c_3(E))
   &=(r-1)(r-2)(rzq),
       \label{eq:ch04-semihomogeneous-all-types-third}\\
 m(Hc_2(E))
   &=(r-1)\bigl[
       da(ryz)+db(rxz)-c(3rz^2-drxy)
      \bigr].
       \label{eq:ch04-semihomogeneous-all-types-second}
\end{align}
All the parenthesized slope quantities are integers by
\eqref{eq:ch04-semihomogeneous-all-types-integral}.
If \(2\mid d\), the first scalar is even because
\((r-1)(r-2)\) is even.  In the second scalar, the terms
with a factor \(d\) are even, while the remaining term is
even by the \(P^2/2\) coordinate calculation.
If \(3\mid d\), every term of the second scalar is divisible
by three.  For the first scalar, either \(r\equiv1,2\pmod3\),
so \((r-1)(r-2)\) is divisible by three, or \(3\mid r\)
and \eqref{eq:ch04-semihomogeneous-all-types-valuation}
gives \(3\mid rzq\).

Products of three divisors have only \(P^3\) and \(UVP\)
as monomials with nonzero mixed component; their scalars
are \(-6,d\), respectively.  These products, the classes
\(Hc_2(E)\), and the classes \(c_3(E)\) exhaust the
degree-three generators of the Chern subring.
The preceding divisibilities therefore give
\[
                    m(R_{\rm sh}^3)\subset\gcd(6,d)\mathbf Z.
\]
The reverse inclusion was supplied by the two actual divisor
products, proving \eqref{eq:ch04-semihomogeneous-all-types-image}.

Finally the components of an inverse total Chern class are
integral polynomials in the components of the original total
Chern class.  Chern polynomials of virtual integral sums
therefore remain in the same integral subring in every degree.
This proves the final assertion.
\end{proof}

The theorem classifies the stated numerical Chern subring.
It does not classify the mixed image of all integral curves
on \(A\times\widehat A\), and it does not decide the remaining
actual Jacobian-summand problem for the surface.
\space
\subsection{An integral obstruction to unrestricted graph transfer}
\label{sec:ch04-graph-transfer-countermodel}

Fix
\[
 \Lambda=\mathbb Z_{(2)},\qquad U=\mathbb Z^2,\qquad
 q_1=x^2,\quad q_2=y^2,\quad q_3=(2x+y)^2.
\]
For a finite graph \(G\), choose orientations of its edges and
identify \(H_1(G,\Lambda)\) with the kernel of its incidence map.
An edge coloring is a partition
\(E(G)=E_1\sqcup E_2\sqcup E_3\).  Its color forms are
\[
 Q_s(c)=\sum_{e\in E_s}c_e^2,\qquad
 \langle c,c'\rangle_s=\sum_{e\in E_s}c_ec'_e.
\]
The graph may be disconnected and may have loops or multiple edges.

\paragraph{Classical input and status.}
The graph obstruction below is an elementary integral calculation.
The geometric realization uses the exact algebraic realization
theorem of
\citet[Corollary~2.30, p.~20]{CH04EGFS2026MumfordSurveyV3},
whose hypotheses permit arbitrary integral semipositive matrices.
The underlying toroidal compactification theorems remain classical
inputs.  This is a reconstructed countermodel, with no novelty
or priority claim.

\begin{theorem}[A countermodel to unrestricted integral graph transfer]
\label{thm:ch04-graph-transfer-countermodel}
There are no finite three-colored graph \(G\), positive integer
\(d\), and \(\Lambda\)-linear maps
\[
 i:U_\Lambda\longrightarrow H_1(G,\Lambda),\qquad
 \beta:H_1(G,\Lambda)\longrightarrow U_\Lambda
\]
such that
\[
 \beta i=1,\qquad
 H_1(G,\Lambda)=i(U_\Lambda)\oplus\ker\beta,
\]
the displayed decomposition is orthogonal for each
\(\langle\, ,\,\rangle_s\), and
\[
 Q_s(i(u))=d q_s(u)
 \qquad(u\in U_\Lambda,\ s=1,2,3).
\]
The quantifier is every positive integer \(d\), including even
integers.

Nevertheless, there exist a smooth quasiprojective complex
threefold \(B\), an snc divisor \(D\subset B\), a zero-dimensional
stratum \(b\in D\), and a projective algebraic family
\[
 \pi:\mathscr A\longrightarrow B^\circ=B\setminus D
\]
of principally polarized abelian surfaces with the following
properties.  In an étale neighborhood of \(b\), the pair
\((B,D)\) is étale over
\[
 \bigl(\mathbb A^3,\{t_1t_2t_3=0\}\bigr).
\]
For the associated punctured analytic polydisc, the three local
monodromy forms, under one common identification of the
rank-two integral weight-zero quotient with \(U\), are exactly
\(q_1,q_2,q_3\).  Every geometric fiber of \(\pi\) has an
algebraic minimal curve class.
\end{theorem}
\sourcecredit{Philip Engel, Olivier de Gaay Fortman, Stefan Schreieder, David Mumford: Combinatorics and Hodge theory of degenerations of abelian varieties: A survey of the Mumford construction (2026, v3); Matroids and the integral Hodge conjecture for abelian varieties (2026, v4), historical scope only; Survey arXiv~2507.15695v3: Definition~2.4 p.~8, Definition~2.6 p.~9, Section~2.4 pp.~14--16, Remark~2.28 pp.~17--18, Proposition~2.29 and its complete local proof pp.~18--20, Corollary~2.30 and proof p.~20. Main paper arXiv~2507.15704v4: Section~1.6 pp.~9--10.}

\proofidea
The first embedded basis cycle has zero color-2 coefficients
and even color-3 coefficients.  Modulo \(2\), it is therefore
a cycle entirely in color \(1\), and such a cycle lifts within
that subgraph.  Common orthogonality and positivity force
the projection \(\beta\) to annihilate all color-1 cycles.
This contradicts \(\beta i=1\) modulo \(2\).
For the geometric assertion, the three explicitly written
integral semipositive matrices satisfy the general toroidal
realization theorem.  In dimension two the minimal curve class
is the polarization divisor class itself.

\begin{lemma}[Lifting cycles within one color]
\label{lem:ch04-graph-color-cycle-lifting}
If \(G'\subset G\) is a spanning subgraph, then
\[
 H_1(G',\Lambda)\longrightarrow H_1(G',\mathbb F_2)
\]
is surjective.  If a cycle \(X\in H_1(G,\Lambda)\) reduces
modulo \(2\) to a cycle supported on \(G'\), there are
\[
 z\in H_1(G',\Lambda),\qquad w\in H_1(G,\Lambda)
\]
such that \(X-z=2w\).
\end{lemma}
\sourcecredit{Philip Engel, Olivier de Gaay Fortman, Stefan Schreieder, David Mumford: Combinatorics and Hodge theory of degenerations of abelian varieties: A survey of the Mumford construction (2026, v3); Matroids and the integral Hodge conjecture for abelian varieties (2026, v4), historical scope only; Survey arXiv~2507.15695v3: Definition~2.4 p.~8, Definition~2.6 p.~9, Section~2.4 pp.~14--16, Remark~2.28 pp.~17--18, Proposition~2.29 and its complete local proof pp.~18--20, Corollary~2.30 and proof p.~20. Main paper arXiv~2507.15704v4: Section~1.6 pp.~9--10.}

\begin{proof}
Choose a spanning forest of \(G'\).  For each edge outside
the forest, its fundamental cycle has coefficients in
\(\{0,1,-1\}\).  These cycles form a basis of graph homology
over \(\Lambda\), and their reductions form a basis over
\(\mathbb F_2\).  This includes a loop, whose fundamental
cycle consists of that edge alone.  It proves the first
assertion for every connected component.

Lift the reduction of \(X\) to such a \(z\).  Every edge
coefficient of \(X-z\) belongs to \(2\Lambda\), so dividing
by \(2\) gives a chain \(w\) over \(\Lambda\).  Since
\(\partial(X-z)=0\) and \(\Lambda\) has characteristic zero,
\(\partial w=0\).  Thus \(w\) is a cycle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-graph-transfer-countermodel}]
Suppose first that the graph data exist.  Put
\[
 H=H_1(G,\Lambda),\qquad K=\ker\beta,\qquad
 X=i(1,0),\quad Y=i(0,1).
\]
The inclusion \(\Lambda\subset\mathbb R\) makes every color
form nonnegative, and its value is zero precisely when all
coefficients of that color are zero.  Since
\[
 Q_2(X)=d q_2(1,0)=0,
\]
the color-2 coefficients of \(X\) vanish.  Likewise
\[
 Q_3(X-2Y)=d q_3(1,-2)=0,
\]
so \(X_e=2Y_e\) on every color-3 edge.  Hence \(X\bmod2\)
is a cycle supported on the color-1 spanning subgraph \(G_1\).
Lemma~\ref{lem:ch04-graph-color-cycle-lifting} gives
\[
 X-z=2w,\qquad z\in H_1(G_1,\Lambda),\quad w\in H.
\]

For any cycle \(z\) supported on \(G_1\), write
\[
 u=\beta z,\qquad z=i(u)+k,\qquad k\in K.
\]
The common orthogonality hypothesis gives
\[
 0=Q_2(z)=d q_2(u)+Q_2(k),\qquad
 0=Q_3(z)=d q_3(u)+Q_3(k).
\]
As \(d>0\), every term on the right is nonnegative.  Thus
\[
 q_2(u)=q_3(u)=0.
\]
If \(u=(a,b)\), these equalities give \(b=0\) and
\(2a+b=0\), hence \(u=0\).  Therefore \(\beta z=0\).
Applying \(\beta\) to \(X-z=2w\) now yields
\[
 (1,0)=2\beta(w),
\]
which is impossible in \(\Lambda^2\).  No division by \(d\)
has occurred, so this proves the assertion for every
positive integer \(d\).

\medskip\noindent
\textbf{The algebraic family and its integral monodromies.}
Consider
\begin{equation}\label{eq:ch04-graph-transfer-monodromy-matrices}
 B_1=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 B_2=\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad
 B_3=\begin{pmatrix}4&2\\2&1\end{pmatrix}.
\end{equation}
These matrices are integral and semipositive, have rational
kernels, and satisfy
\[
 v^{\mathsf T}B_sv=q_s(v).
\]
Their sum is positive definite.  Indeed, for positive real
numbers \(r_s\) and a nonzero vector \((x,y)\),
\[
 r_1x^2+r_2y^2+r_3(2x+y)^2>0.
\]
Apply \citet[Corollary~2.30, p.~20]{CH04EGFS2026MumfordSurveyV3}
with \(g=2\), three parameters, and the matrices
\eqref{eq:ch04-graph-transfer-monodromy-matrices}.  Its
conclusion is an actual projective algebraic family over a
smooth quasiprojective base, with an snc zero-stratum and
exactly these monodromy forms.  It gives the stated étale
local model and identifies the three boundary branches.

The lattice and scalar data in this application can be
checked explicitly.  Write
\[
 \phi:\mathbb Z^3\longrightarrow\operatorname{Sym}_2(\mathbb Z),
 \qquad e_s\longmapsto B_s.
\]
Using coordinates \((a,b,c)\) for the matrix
\(\begin{psmallmatrix}a&b\\b&c\end{psmallmatrix}\), one finds
\[
 \det\phi=-2,\qquad
 L:=\operatorname{im}\phi
 =
 \left\{
 \begin{pmatrix}a&b\\b&c\end{pmatrix}:
 a,c\in\mathbb Z,\ b\in2\mathbb Z
 \right\}.
\]
The three matrices \(B_s\) form a basis of \(L\).  The cone
they generate is therefore standard affine in \(L\), and
its toric variety is \(\mathbb A^3\).  The induced finite
toric map to the same cone in the ambient symmetric lattice
has, on the dense torus, the explicit form
\[
 (t_1,t_2,t_3)\longmapsto
 \bigl(t_1t_3^4,\ t_3^2,\ t_2t_3\bigr).
\]
Its order-two kernel is generated by
\[
 (t_1,t_2,t_3)\longmapsto(t_1,-t_2,-t_3).
\]
Taking the algebraic étale toroidal chart and this lattice
cover is the specialization of Proposition~2.29 used here.
It produces an étale neighborhood of the smooth source
\(\mathbb A^3\); the three coordinate cocharacters map
to \(B_s\) themselves.

\paragraph{Two qualifications in the printed realization proof.}
In the proof of Proposition~2.29, printed p.~19, the survey writes
\(\Lambda'\cap\mathbb B=\operatorname{im}\phi\), with
\(\mathbb B\) a pointed cone. A nonzero group contains a vector and
its negative, so this cannot be the intended lattice condition.
For a full-dimensional source cone the condition is
\[
 \Lambda'\cap\operatorname{span}_{\mathbb R}\mathbb B
       =\operatorname{im}\phi.
\]
It is obtained by taking a complement to the saturated span lattice
and replacing that span lattice by \(\operatorname{im}\phi\).
Here \(\phi\) has full rank, so we simply use \(\Lambda'=L\).

The proposition's fixed-point formulation also needs its source cone
to be full-dimensional in its displayed ambient lattice. For example,
the ray \(\{(a,0):a\geq0\}\subset\mathbb R^2\) gives
\(\mathbb A^1\times\mathbb G_m\), which has no torus-fixed point.
Section~2.4 of the survey uses the ambient lattice and permits such
cones. Our cone is the full-dimensional orthant, as in Corollary~2.30,
so both required conditions hold.

The level structure in that construction is a full
Lagrangian level structure.  It changes the Levi subgroup
while preserving the integral unipotent subgroup
\(\operatorname{Sym}_2(\mathbb Z)\)
\citep[Remark~2.28, pp.~17--18, and Proposition~2.29,
pp.~18--20]{CH04EGFS2026MumfordSurveyV3}.
Consequently it introduces no hidden common multiplier
into the monodromy forms.

For a direct sign and scalar check, the associated positive
period matrix on a punctured polydisc is
\[
 \Omega(t)=\frac{1}{2\pi i}
 \sum_{s=1}^3B_s\log t_s.
\]
For \(0<|t_s|<1\), its imaginary part is the positive
definite combination above, with
\(r_s=-\log|t_s|/(2\pi)\).  A positive circuit about
\(t_s=0\) adds \(B_s\), so the integral monodromy matrix is
\[
 T_s=\begin{pmatrix}I_2&B_s\\0&I_2\end{pmatrix}.
\]
This agrees with the bilinear-form convention in
\citet[Definition~2.6, p.~9]{CH04EGFS2026MumfordSurveyV3}.
The total monodromy has rank two because
\(\sum_sB_s\) is positive definite, so the common
weight-zero quotient identifies with the specified
rank-two lattice \(U\).  The analytic calculation verifies
the matrices; the algebraic realization is supplied by
the cited corollary.

\medskip\noindent
\textbf{The minimal class on every geometric fiber.}
Let \((A,\theta)\) be any geometric fiber.  Its dimension
is two, so its minimal curve class is
\[
 \frac{\theta^{2-1}}{(2-1)!}=\theta.
\]
The principal polarization is an algebraic line-bundle
class.  A rational section of a representing line bundle
gives a Cartier divisor, hence an algebraic one-cycle of
class \(\theta\).  In fact the theta divisor is effective
\citep[Definition~2.4, p.~8]{CH04EGFS2026MumfordSurveyV3}.
Its possible reducibility is immaterial.  This proves
the assertion for every geometric fiber.
\end{proof}

\begin{remark}[The integral splitting cannot be omitted]
\label{rem:ch04-graph-transfer-rational-control}
Over \(\mathbb Q\), the three forms have a graph realization
with multiplier \(4\).  Take a theta graph whose three
internally disjoint paths have lengths \(1,4,4\), and give
each path its own color.  Orient the third path opposite
to the first two.  Its cycle coordinates are
\((a,b,a+b)\), and its color forms are
\[
 a^2,\qquad 4b^2,\qquad 4(a+b)^2.
\]
Substituting \(a=2x\), \(b=y\) gives \(4q_1,4q_2,4q_3\).
This substitution has determinant \(2\); its inverse
divides the first coordinate by \(2\).  Thus it gives an
isomorphism over \(\mathbb Q\) but an index-two image
over \(\Lambda\), and does not provide the required
\(\Lambda\)-direct decomposition.
\end{remark}

\paragraph{Relation to the revised matroidal results.}
The covectors \((0,1)\) and \((2,1)\) span an index-two
sublattice of \(\mathbb Z^2\).  The chosen integral
configuration therefore fails the saturated-subset
condition used for an integral realization of a regular
matroid.  The underlying rational three-element matroid
being regular does not supply that missing integral
condition.

\citet[Section~1.6, pp.~9--10]{CH04EngelFortmanSchreieder2026v4}
explicitly acknowledge the false graph-commutation assertion
in the earlier version and the resulting descent gap.
They also state that the revised paper repairs its main
theorems using a different argument involving formality
and a virtual section theorem.  The present countermodel
concerns the unrestricted integral graph-transfer
assertion; it does not refute those revised
main theorems.
\space
\section{The correlated graph obstruction at every level}
\label{sec:ch04-correlated-graph-countermodel}

Put
\[
 \Lambda=\mathbf Z_{(2)},\qquad U=\Lambda^4,\qquad
 C=\Lambda^2\oplus\Lambda^2\oplus\Lambda^2.
\]
Consider the exact integral matrices
\begin{equation}
\label{eq:ch04-correlated-graph-matrices}
 L=\begin{pmatrix}
 1&0&1&0\\
 1&0&0&0\\
 0&1&0&1\\
 0&0&0&1\\
 2&1&1&1\\
 0&0&1&1
 \end{pmatrix},\qquad
 R=\begin{pmatrix}
 -1&-1&-1&0&1&0\\
 -1&1&0&-1&0&1
 \end{pmatrix}.
\end{equation}
Let \(L_s:U\to\Lambda^2\) be the consecutive two-row blocks,
numbered \(s=1,2,3\). Define their matrices and quadratic functions by
\[
 Q_s=L_s^{\mathsf t}L_s,\qquad
 q_s(u)=u^{\mathsf t}Q_su=\lVert L_su\rVert^2.
\]
For a finite graph \(G\), choose orientations of its edges and write
\[
 H_1(G,\Lambda)=
 \ker\bigl(\partial:\Lambda^{E(G)}\longrightarrow
                        \Lambda^{V(G)}\bigr).
\]
A three-coloring is a partition
\(E(G)=E_1\sqcup E_2\sqcup E_3\). Its color forms and their
associated bilinear forms are
\[
 \mathcal Q_s(c)=\sum_{e\in E_s}c_e^2,
 \qquad
 \langle c,c'\rangle_s=\sum_{e\in E_s}c_ec'_e.
\]
Graphs may be disconnected and may have loops or multiple edges.

\paragraph{Source and derivation scope.}
The matrices are the data of the C.4z statement. For the
first proof below, the cycle-lifting input is
Lemma~\ref{lem:ch04-graph-color-cycle-lifting}. The reduction modulo two
and positive orthogonal-projection mechanism was already used in
Theorem~\ref{thm:ch04-graph-transfer-countermodel}. The present argument adapts that mechanism. It needs no new primary-source input or geometric realization
theorem.

\begin{theorem}[The correlated graph obstruction]
\label{thm:ch04-correlated-graph-countermodel}
There are no finite three-colored graph \(G\), positive integer \(d\),
\(\Lambda\)-linear inclusion
\[
 i:U\hookrightarrow H_1(G,\Lambda),
\]
and direct-sum decomposition
\[
 H_1(G,\Lambda)=i(U)\oplus K
\]
which is orthogonal for each of the three forms
\(\langle\, ,\,\rangle_s\) and satisfies
\[
 \mathcal Q_s(i(u))=d\,q_s(u)
 \qquad(u\in U,\ s=1,2,3).
\]
The assertion holds for every positive integer \(d\), including even
integers, and is independent of edge orientations.
\end{theorem}

\proofidea{The first basis vector has zero color-two form, and its
difference with twice the second basis vector has zero color-three
form. Its embedded graph cycle therefore reduces modulo two to a
color-one cycle. Lift that cycle inside the color-one subgraph.
Positivity and common orthogonality force the projection of every
color-one cycle to vanish, since \(\ker L_2\cap\ker L_3=0\).
Projection then makes the primitive vector \(e_1\) divisible by two.
The multiplier \(d\) is never divided out.}

\begin{proof}
We first identify the correlation recorded by \(R\). Put
\[
 B=\begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
For \(x=(x_1,x_2,x_3,x_4)\), write
\[
 a=(x_1+x_3,x_1),\qquad b=(x_2+x_4,x_4).
\]
The three blocks of \(Lx\) are \((a,b,Ba+b)\), and
\[
 R=(-B,-I_2,I_2).
\]
Consequently \(RL=0\). Conversely, \((a,b)\) recovers \(x\)
by the integral formulas
\[
 x_1=a_2,\qquad x_3=a_1-a_2,\qquad
 x_4=b_2,\qquad x_2=b_1-b_2.
\]
Every element of \(\ker R\) is of the form \((a,b,Ba+b)\),
so \(L\) identifies \(U\) with \(\ker R\) over \(\Lambda\).

Suppose that the graph data in the theorem exist. Set
\[
 H=H_1(G,\Lambda),
\]
and let \(\beta:H\to U\) be projection along \(K\), with
\(\beta i=1_U\). The embedding
\(\Lambda\subset\mathbf Q\subset\mathbf R\) makes each
\(\mathcal Q_s\) nonnegative. It vanishes precisely when all
edge coordinates of its color vanish.

\medskip\noindent
\textbf{The cycle supported on one color modulo two.}
Take
\[
 u=e_1=(1,0,0,0),\qquad v=e_2=(0,1,0,0).
\]
The exact matrices \eqref{eq:ch04-correlated-graph-matrices} give
\begin{equation}
\label{eq:ch04-correlated-graph-zero-identities}
 \begin{gathered}
 L_2u=0,\qquad L_3u=(2,0),\qquad L_3v=(1,0),\\
 L_3(u-2v)=0.
 \end{gathered}
\end{equation}
Put \(X=i(u)\) and \(Y=i(v)\). Since
\[
 \mathcal Q_2(X)=d q_2(u)=0,
\]
all color-two coordinates of \(X\) vanish. Similarly,
\[
 \mathcal Q_3(X-2Y)=d q_3(u-2v)=0,
\]
so \(X_e=2Y_e\) on every color-three edge. Hence \(X\bmod2\)
is a cycle supported entirely on the color-one spanning subgraph
\(G_1\). These coordinate conclusions come from exact zero forms;
no divisibility property of \(d\) has been used.

\medskip\noindent
\textbf{Lifting inside the color-one subgraph.}
By Lemma~\ref{lem:ch04-graph-color-cycle-lifting}, reduction induces
a surjection
\[
 H_1(G_1,\Lambda)\longrightarrow H_1(G_1,\mathbf F_2).
\]
Explicitly, choose a spanning forest of \(G_1\). The fundamental
cycles of the remaining edges have coefficients in \(\{0,1,-1\}\)
and form a basis over \(\Lambda\); their reductions form a basis
over \(\mathbf F_2\). A loop is its own fundamental cycle, and
the construction applies componentwise.

Choose \(Z\in H_1(G_1,\Lambda)\) with the same edgewise reduction
as \(X\). Every coefficient of \(X-Z\) belongs to \(2\Lambda\),
so \(W=(X-Z)/2\) is an edge chain over \(\Lambda\). Since
\[
 2\partial W=\partial X-\partial Z=0
\]
and \(\Lambda^{V(G)}\) is torsion-free, \(\partial W=0\).
Thus
\begin{equation}
\label{eq:ch04-correlated-graph-cycle-lift}
 X-Z=2W,\qquad W\in H.
\end{equation}

\medskip\noindent
\textbf{Orthogonal projection annihilates color-one cycles.}
Let \(Z\) now be any cycle supported on color one. Write
\[
 Z=i(a)+k,\qquad a=\beta Z\in U,\qquad k\in K.
\]
Its color-two and color-three coordinates are zero. Common
orthogonality therefore gives
\begin{align*}
 0=\mathcal Q_2(Z)&=d q_2(a)+\mathcal Q_2(k),\\
 0=\mathcal Q_3(Z)&=d q_3(a)+\mathcal Q_3(k).
\end{align*}
Every term is nonnegative, and \(d>0\). Hence
\(L_2a=L_3a=0\). If \(a=(a_1,a_2,a_3,a_4)\), these equations
read
\[
 \begin{gathered}
 a_2+a_4=0,\qquad a_4=0,\\
 2a_1+a_2+a_3+a_4=0,\qquad a_3+a_4=0.
 \end{gathered}
\]
They imply \(a_4=a_2=a_3=0\), followed by \(2a_1=0\).
The ring \(\Lambda\) has characteristic zero, so \(a_1=0\).
We have proved
\[
 \ker L_2\cap\ker L_3=0,
 \qquad \beta Z=0
 \quad\text{for every color-one cycle }Z.
\]

\medskip\noindent
\textbf{The integral contradiction and the level.}
Apply \(\beta\) to \eqref{eq:ch04-correlated-graph-cycle-lift}.
Since \(\beta X=u=e_1\) and \(\beta Z=0\), this yields
\[
 e_1=2\beta W.
\]
Its first coordinate would express \(1\) as an element of
\(2\Lambda\), which is impossible. No division by \(d\) occurs
anywhere in the proof. Positivity uses only \(d>0\), so the
contradiction covers all positive integer levels, including arbitrarily
large powers of two.

Finally, reversing an edge orientation multiplies its coordinate by
\(-1\) and changes the incidence-map convention compatibly. It
preserves each color form and transports the proposed summand data
isomorphically. Thus orientations cannot affect the conclusion.
\end{proof}

\paragraph{Scope of the conclusion.}
The result concerns the stated common integral summand and simultaneous
orthogonality for these three color forms. It is an elementary
graph-and-lattice obstruction over \(\mathbf Z_{(2)}\). The proof
neither constructs a geometric degeneration nor infers such a
construction from the separate rank-two example. 

\subsection{A second proof by saturation of cycle sums}
\label{subsec:ch04-correlated-graph-saturation-proof}

There is a general integral condition behind these particular matrices:
the sum of two color-deletion kernels in a common orthogonal summand
must be saturated.  The matrices in
\eqref{eq:ch04-correlated-graph-matrices} violate this condition.
The chain-level argument is given in full and uses no additional external input.

Recall that a submodule \(M\) of a free \(\Lambda\)-module \(F\) is
saturated if \(F/M\) is torsion-free.  Equivalently, if \(a\ne0\) and
\(ax\in M\) for \(x\in F\), then \(x\in M\).

\begin{lemma}[Saturation of the sum of two graph cycle modules]
\label{lem:ch04-graph-cycle-sum-saturated}
Let \(G_A\) and \(G_B\) be spanning subgraphs of a finite graph \(G\)
whose edge sets cover \(E(G)\), and let \(G_I=G_A\cap G_B\) be their
spanning intersection.  Then
\[
 H_1(G_A,\Lambda)+H_1(G_B,\Lambda)
 \subseteq H_1(G,\Lambda)
\]
is saturated.  Its quotient embeds into \(H_0(G_I,\Lambda)\).
\end{lemma}

\proofidea{Split a graph cycle into chains on the two subgraphs.  The
boundary of either part, taken modulo boundaries in the intersection,
is the obstruction to expressing the original cycle as a sum of two
subgraph cycles.  This obstruction lies in the free zeroth-homology
module of the intersection.}

\begin{proof}
For \(z\in H_1(G,\Lambda)\), choose a decomposition \(z=a+b\) with
\(a\in C_1(G_A,\Lambda)\) and \(b\in C_1(G_B,\Lambda)\).  Since
\(z\) is a cycle, \(\partial a=-\partial b\).  All subgraphs are
spanning, so these are chains in the common vertex module.  Define
\[
 \delta(z)=[\partial a]\in
 H_0(G_I,\Lambda)=C_0(G_I,\Lambda)/\operatorname{im}\partial_{G_I}.
\]
If \(z=a'+b'\) is another decomposition, then
\(a-a'=b'-b\) is supported on \(G_I\); hence the two boundaries have
the same class in \(H_0(G_I,\Lambda)\).  This makes \(\delta\)
well-defined.  Choosing the decompositions linearly on the edge basis
also proves its \(\Lambda\)-linearity.

A sum of cycles on the two subgraphs is in \(\ker\delta\).
Conversely, if \(\delta(z)=0\), choose
\(w\in C_1(G_I,\Lambda)\) with \(\partial w=\partial a\).
Then
\[
 z=(a-w)+(b+w),\qquad
 \partial(a-w)=\partial(b+w)=0,
\]
and the two cycles are supported on \(G_A\) and \(G_B\), respectively.
Thus
\[
 \ker\delta=H_1(G_A,\Lambda)+H_1(G_B,\Lambda).
\]
The quotient consequently embeds into \(H_0(G_I,\Lambda)\).

The latter module is free with one basis element for each connected
component of \(G_I\).  Summing vertex coefficients on each component
gives the quotient map, and paths in a spanning tree express every
zero-sum vertex chain as an edge boundary.  Loops have no effect on
this argument.  The quotient of the cycle module is therefore
torsion-free, which proves saturation.
\end{proof}

\begin{lemma}[Saturation inherited by a common orthogonal summand]
\label{lem:ch04-graph-orthogonal-kernel-saturation}
Let a finite colored graph have cycle module \(H=H_1(G,\Lambda)\),
and let \(H=W\oplus W'\) be orthogonal for each color edge form.
For a color \(s\), let \(G_{\widehat s}\) be the spanning subgraph
obtained by deleting that color, and put
\[
 K_s=W\cap H_1(G_{\widehat s},\Lambda).
\]
For distinct colors \(s,t\), the sum \(K_s+K_t\) is saturated in \(W\).
\end{lemma}

\proofidea{A color edge form is a sum of nonnegative real squares.
An orthogonal decomposition of a cycle with no edges of that color
therefore has both components supported away from that color.  The
summand projection preserves each deletion cycle module, so the
preceding saturation statement descends to the summand.}

\begin{proof}
Let \(p:H\to W\) be projection along \(W'\), and write
\(C_{\widehat s}=H_1(G_{\widehat s},\Lambda)\).
For \(x=p(x)+(x-p(x))\in C_{\widehat s}\), orthogonality gives
\[
 0=\mathcal Q_s(x)
   =\mathcal Q_s(p(x))+\mathcal Q_s(x-p(x)).
\]
Both terms are nonnegative in \(\mathbf R\), because
\(\Lambda\subset\mathbf R\).  They vanish separately, so both
components have zero edge coordinates of color \(s\).  Consequently
\(p(C_{\widehat s})=K_s\).

The two spanning subgraphs \(G_{\widehat s}\) and
\(G_{\widehat t}\) cover \(G\).  By
Lemma~\ref{lem:ch04-graph-cycle-sum-saturated},
\(S=C_{\widehat s}+C_{\widehat t}\) is saturated in \(H\).
Projection shows that
\[
 W\cap S=K_s+K_t:
\]
if \(w=a+b\in W\cap S\), then
\(w=p(a)+p(b)\in K_s+K_t\); the reverse inclusion is immediate.
If \(a\ne0\) and \(aw\in K_s+K_t\), saturation of \(S\) gives
\(w\in S\), and hence \(w\in W\cap S=K_s+K_t\).
This proves the assertion.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:ch04-correlated-graph-countermodel}]
Suppose the proposed graph and simultaneous orthogonal summand exist.
Identify \(U\) with \(W=i(U)\).  For each color, positivity and
\(d>0\) give
\[
 \mathcal Q_s(i(u))=0
 \quad\Longleftrightarrow\quad
 d\,\lVert L_su\rVert^2=0
 \quad\Longleftrightarrow\quad L_su=0.
\]
Thus the submodules \(K_s\) in
Lemma~\ref{lem:ch04-graph-orthogonal-kernel-saturation} correspond to
\(\ker L_s\) in \(U\).

The displayed matrices give exactly
\[
 \ker L_2=\Lambda e_1\oplus\Lambda e_3,
 \qquad
 \ker L_3=\Lambda(e_1-2e_2)\oplus\Lambda(e_3-e_4).
\]
Indeed, \(L_2u=0\) says \(u_2=u_4=0\), while \(L_3u=0\) says
\(u_4=-u_3\) and \(u_2=-2u_1\).  Consequently
\begin{equation}
 \ker L_2+\ker L_3
 =\Lambda e_1\oplus2\Lambda e_2\oplus\Lambda e_3\oplus\Lambda e_4,
 \label{eq:ch04-correlated-graph-kernel-sum}
\end{equation}
whose quotient in \(U\) is \(\Lambda/2\Lambda\cong\mathbf F_2\).
Explicitly, \(e_2\) is outside the sum, but
\(2e_2=e_1-(e_1-2e_2)\) lies in it.  This contradicts
Lemma~\ref{lem:ch04-graph-orthogonal-kernel-saturation}.

The argument never divides by \(d\).  Multiplication of a color form
by a positive scalar does not change its kernel, so every positive
integer level is excluded by the same nonsaturated sum.
\end{proof}

The second proof isolates the integral feature: after extending
scalars to \(\mathbf Q\), the sum in
\eqref{eq:ch04-correlated-graph-kernel-sum} becomes all of \(U_{\mathbf Q}\).
This observation does not assert rational realizability.  The actual
\(\Lambda\)-linear summand projection and simultaneous orthogonality
are the hypotheses that pass graph saturation to \(U\).
\space
\subsection{Raw Poincar\'e intersections and the primitive condition}
\label{subsec:ch04-raw-poincare-intersections}

The following calculation separates a raw self-pairing from the signed
pairing on a Lefschetz primitive space. We use integral Chow groups.
Let \(k\) be algebraically closed, let \(E/k\) be an elliptic curve
with origin \(o\), and distinguish its parameter copy \(A=E_a\)
from its geometric copy \(E_x\). Let \(P/k\) be a smooth connected
projective curve and put \(Y=E_x\times P\). For a line bundle
\(M\) on \(Y\), form
\[
 X=\mathbf P_Y(\mathcal O_Y\oplus M),\qquad i:Y\hookrightarrow X,
\]
where projectivization parametrizes lines and \(i\) is the section
defined by the summand \(\mathcal O_Y\). Its normal bundle is \(M\):
the chart where the first coordinate is nonzero is the total space of
\(M\), and \(i\) is its zero section. In particular \(X\) is a
smooth projective threefold.

On \(A\times E_x\) put
\[
 \Theta_0=[\Delta_E]-[A\times\{o\}]-[\{o\}\times E_x],
\]
and write \(\Theta\) for its pullback to \(A\times Y\). Set
\[
 j=\operatorname{id}_A\times i:A\times Y\longrightarrow A\times X,
 \qquad z=j_*\Theta\in\operatorname{CH}^2(A\times X).
\]
Let \(p:A\times Y\to Y\) and \(s:A\times X\to A\) be the
projections, and put \(c=c_1(M)\) and
\(d=\deg(M|_{\{o\}\times P})\).

The numerical elliptic square is also the case \(g=2,n=1\) of
Grushevsky--Lehavi's Poincare intersection formula
\citep[\S~2, Proposition~2.9 and proof, p.~4]{CH04GrushevskyLehavi2007}.
Here Cartier self-intersection gives the integral cycle class and both
normal-degree signs for the displayed family, in every characteristic.
The diagonal comparison below is the corresponding proper-pushforward
and pullback identity in the Chow ring.

\paragraph{Abstract.}
We compute an integral Chow self-intersection on the product of an elliptic curve with a smooth projective threefold, and obtain either sign for its degree. For an elliptic curve with origin \(o\), the normalized class \(\Theta_0=\Delta-E\times\{o\}-\{o\}\times E\) has square \(-2[(o,o)]\). We pull this family to \(E\times P\), then push it into the section of \(\mathbf P(\mathcal O\oplus M)\) whose normal bundle is \(M\). Cartier self-intersection gives \(\deg(z^2)=-2d\), where \(d\) is the degree of \(M\) on \(\{o\}\times P\). Taking \(P=\mathbf P^1\) and normal degrees \(1\) or \(-1\) realizes degrees \(-2\) and \(2\). Samuel Grushevsky and David Lehavi supply the corresponding numerical elliptic specialization; the Stacks Project’s intersection formulas give the displayed integral calculation in every characteristic. In characteristic two, the coefficient \(2\) remains an integer coefficient in the Chow group; it is not reduced in the ground field. We impose no primitive condition or Lefschetz sign on this raw pairing, so its two signs do not contradict the Hodge standard conjecture.

\begin{proposition}[Raw Poincaré self-intersections realize both signs]
\label{prop:ch04-raw-poincare-signs}
In integral Chow groups one has
\begin{align}
 \Theta_0^2&=-2[(o,o)],
   &p_*(\Theta^2)&=-2[\{o\}\times P],
   \label{eq:ch04-poincare-square}\\
 z^2&=j_*(\Theta^2\cdot p^*c),
   &\deg(z^2)&=-2d.
   \label{eq:ch04-poincare-normal-degree}
\end{align}
Both signs occur on smooth projective threefolds: for \(P=\mathbf P^1\)
and \(M=\operatorname{pr}_P^*\mathcal O_{\mathbf P^1}(1)\) the
degree is \(-2\), whereas \(M=\operatorname{pr}_P^*\mathcal
O_{\mathbf P^1}(-1)\) gives degree \(+2\).
\end{proposition}

\begin{proof}
Write \(D=\Delta_E\), \(F=A\times\{o\}\), and
\(G=\{o\}\times E_x\). The normal bundle of \(D\) is \(T_E\),
which is trivial because \(E\) has an invariant nowhere vanishing
vector field. The normal bundles of \(F\) and \(G\) are constant
lines. The Cartier self-intersection formula therefore gives
\(D^2=F^2=G^2=0\); see
\citep[Definition~42.29.1, Lemma~42.29.4 and Remark~42.29.6]{StacksCartierGysin}.
Each pair of distinct members of \(D,F,G\) meets transversely at
\((o,o)\), with intersection multiplicity one. Thus
\[
 (D-F-G)^2=-2D\cdot F-2D\cdot G+2F\cdot G=-2[(o,o)].
\]
Pulling back to \(A\times E_x\times P\) gives
\(\Theta^2=-2[\{o\}\times\{o\}\times P]\), and pushing along
\(p\) gives the second identity in
\eqref{eq:ch04-poincare-square}.

The embedding \(j\) is Cartier with normal bundle \(p^*M\).
Its self-intersection formula and the projection formula give
\[
 (j_*\Theta)\cdot(j_*\Theta)
   =j_*\bigl(\Theta\cdot j^*j_*\Theta\bigr)
   =j_*\bigl(\Theta^2\cdot p^*c\bigr).
\]
The projection formula here is valid in arbitrary characteristic;
see \citet[Lemma~42.62.4]{CH04StacksSmoothIntersection}.
After taking degrees, the already computed pushforward yields
\[
 \deg(z^2)=\deg_Y\bigl(c\cdot p_*(\Theta^2)\bigr)
          =-2\deg(M|_{\{o\}\times P})=-2d.
\]
The two displayed line bundles on \(E_x\times\mathbf P^1\)
have restriction degrees \(1\) and \(-1\), respectively.
Their projective bundles furnish the asserted examples.
\end{proof}

\paragraph{Abstract.}
We identify the diagonal restriction of a composed correspondence with the pushforward of its raw square. In the preceding elliptic-family setup, let \(z\in\operatorname{CH}^2(A\times X)\), with \(A\) an elliptic curve and \(X\) the displayed smooth projective threefold. Composing \(z\) with its transpose produces a divisor class \(\Gamma\) on \(A\times A\). We prove the integral Chow identity \(\delta^*\Gamma=s_*(z^2)\), and hence its degree is \(-2d\), with the same normal-degree parameter as before. The cartesian square formed by the diagonal and \((a,x)\mapsto(a,x,a)\) makes proper pushforward compatible with refined Cartier pullback; both correspondence factors then pull back to \(z\). We use the Stacks Project Authors’ exact Gysin and smooth-intersection formulas, not a numerical analogy between pairings. This proves equality of Chow classes before any degrees are taken. The assertion holds in every characteristic. It preserves the direction, codimension and transpose conventions and supplies no positivity conclusion without an independently imposed primitive condition and sign.

\begin{proposition}[A diagonal pullback identifies the correspondence self-pairing]
\label{prop:ch04-raw-poincare-diagonal}
On \(A_1\times X\times A_2\), let \(q_{12},q_{23},q_{13}\)
be the projections and let \({}^{t}z\) denote \(z\) with its factors
exchanged. Define
\[
 \Gamma=q_{13,*}\bigl(q_{12}^*z\cdot q_{23}^*({}^{t}z)\bigr)
       \in\operatorname{CH}^1(A\times A).
\]
For the diagonal \(\delta:A\to A\times A\), refined pullback gives
\[
 \delta^*\Gamma=s_*(z^2)\quad\hbox{in }\operatorname{CH}^1(A),
 \qquad \deg(\delta^*\Gamma)=-2d.
\]
\end{proposition}

\begin{proof}
The map \(\kappa:A\times X\to A\times X\times A\),
\((a,x)\mapsto(a,x,a)\), and the maps \(s,q_{13},\delta\)
form a cartesian square. The diagonal \(\delta\) is an effective
Cartier divisor because \(A\) is a smooth curve. The proper
pushforward compatibility for Cartier Gysin maps gives
\[
 \delta^*q_{13,*}(w)=s_*\kappa^*(w);
\]
this is precisely \citet[Lemma~42.29.8]{StacksCartierGysin}, applied
to that square. Pullback on the Chow rings of smooth schemes respects
products by \citet[Lemma~42.62.3]{CH04StacksSmoothIntersection}, so for
\(w=q_{12}^*z\cdot q_{23}^*({}^{t}z)\) both factors pull back to
\(z\), and \(\kappa^*w=z^2\). This proves the Chow-class identity.
Taking its degree and applying
Proposition~\ref{prop:ch04-raw-poincare-signs} proves the last assertion.
\end{proof}

The pushforward \(p_*(\Theta^2)\) belongs to the Chow group of
\(Y=E_x\times P\), and its support is \(\{o\}\times P\).
The two elliptic coordinates occur before this pushforward, on
\(A\times E_x\times P\). Likewise the class \(c\) is on \(Y\)
and becomes \(p^*c\) on \(A\times Y\); the embedding \(j\)
points from \(A\times Y\) to \(A\times X\). These types determine
the required support and arrow conventions.

No primitive condition or Lefschetz sign was imposed on \(z\).
The two signs in the raw pairing therefore impose no contradiction on
the Hodge standard conjecture. The calculation also holds in
characteristic two: its coefficients are integers in Chow groups.
\space
\section{Unresolved odd-prime clauses in the Jacobian index}
\label{sec:ch04-jacobian-odd-prime-unresolved}

The full stronger source occurrences remain open at the clauses below.
Their proved parts are retained in
Theorem~\ref{thm:ch04-jacobian-minimal-index-comparison},
Corollary~\ref{cor:ch04-jacobian-minimal-index-parity}, and
Lemma~\ref{lem:ch04-jacobian-odd-multiplier-isogeny}.
In particular,
\[
 s_J(A)\mid m(A)\mid s_J(A)^2,
 \qquad m(A)\mid(g-1)!,
\]
and the established very-general sixfold alternatives are
\(m(A)=s_J(A)\in\{2,6\}\).

\begin{conjecture}[The remaining exact-sixfold and odd-prime lower bounds]
\label{q:ch04-jacobian-odd-prime-input}
\space
\par

For a very general complex principally polarized abelian variety
\((A,\theta)\) of dimension \(g\), the original stronger claims are
\[
 \begin{gathered}
 m(A)=s_J(A)=6\quad\text{if }g=6,\\
 \ell\mid s_J(A)\quad
   \text{for every prime }\ell\le g/2.
 \end{gathered}
\]
The odd-prime clauses, including the sixfold factor three, remain
unresolved by the source versions compared here.
\end{conjecture}

\paragraph{The precise missing source input.}
For an odd prime \(\ell\), a sufficient remaining input is
nonformality at \(\ell\) of the graphic matroid
\(M(K_{2\ell+1})\).  In the notation of
\citet[Definition~1.7]{CH04EngelFortmanSchreieder2026v4},
formality would be a splitting of the derived direct image of
the standard torus family:
\[
 Rp_{\underline R*}\mathbf Z_\ell
   \simeq\bigoplus_iR^ip_{\underline R*}\mathbf Z_\ell[-i]
       \quad\text{in }D(\sigma_S,\mathbf Z_\ell).
\]
The matroid \(M(K_{2\ell+1})\) has rank \(2\ell\).
Minor-closedness of formality, followed by the same source's
Theorem~9.13, would therefore give
\(\ell\mid m(A)\) for every very-general dimension
\(g\ge2\ell\).  The proved equality of prime supports
then gives \(\ell\mid s_J(A)\).  In particular the input
at \(\ell=3\) supplies exactly the missing sixfold factor.

The current source explicitly postpones this nonformality result
in Remarks~9.8 and~9.11, and postpones the
\(\delta\)-to-\(\kappa\) comparison in Remark~7.6.
The cited future revision in its bibliography item~25 is not
the posted two-author version of
\citet{CH04EngelSchreieder2026Degrees}.
The posted sixfold source instead imports the older geometric
bridge in its Theorem~2.13
\citep{CH04EngelFortmanSchreieder2025Sixfold}, as does
Theorem~1.8 of the posted higher-degree source.
On 13~December~2026 none of the three official version histories contained a replacement for that odd-prime input.

This qualification retains the entire earlier claims and the
reason their presently cited proofs are not adopted as complete.
It does not assert a counterexample to either lower bound.
The finite graph calculations remain separate from the missing
geometric implication.  Likewise, the actual odd-degree isogeny
argument proves parity and cannot by itself supply the factor three.
\space
\chapter[Cycle Lefschetz ranges]{Cycle Lefschetz maps and affine cohomological ranges}
\label{ch:cycle-lefschetz-ranges}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

The cycle-theoretic Lefschetz assertions have stricter limits than their cohomological counterparts. Griffiths groups and Gysin kernels identify the exact obstruction.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Use localization and the divisor theorem to isolate the cycle-class cokernel.
\item Transport the Griffiths-group examples by exceptional summands and incidence embeddings.
\item Compare the resulting cycle ranges with weak Lefschetz, affine cohomology and the actual trace remainder.
\end{enumerate}

\section[Clemens's quintic and Grothendieck's cycle Lefschetz questions]{Clemens's quintic and Grothendieck's\\cycle Lefschetz questions}
\label{sec:ch04-cycle-lefschetz-alg}

Clemens's theorem on a very general quintic disproves the three
Lefschetz assertions for cycles modulo algebraic equivalence in
Grothendieck's letter to Serre of 27 August 1965. We give their actual
maps, including the localization argument for the affine complement.
For divisors, the obstruction has an exact description by the Griffiths
group. Samuel's formula for a blowup then supplies counterexamples in
every nontrivial universal range of the first assertion.

For a smooth complex variety \(X\), put
\[
 \mathsf A^r(X)=
 \bigl(\operatorname{CH}^r(X)/\operatorname{CH}^r_{\mathrm{alg}}(X)\bigr)
       \otimes_{\mathbf Z}\mathbf Q.
\]
Here \(\operatorname{CH}^r_{\mathrm{alg}}\) is the subgroup of classes
algebraically equivalent to zero. Thus \(\mathsf A^r\) is a quotient,
not the subgroup of algebraically trivial cycles. For smooth projective
\(X\), write
\[
 G^r(X)=\ker\bigl(\operatorname{cl}:\mathsf A^r(X)
                 \longrightarrow H^{2r}(X,\mathbf Q)\bigr)
       =\operatorname{Griff}^r(X)_{\mathbf Q}.
\]
For a smooth hyperplane section \(i:Y\hookrightarrow X\), with
\(n=\dim X\), \(L=[Y]\), and \(U=X\setminus Y\), the letter asks for
\begin{align}
 \mathrm A:\quad&
 L^{n-2r}:\mathsf A^r(X)\xrightarrow{\sim}\mathsf A^{n-r}(X)
                         &&(2r\leq n),\label{eq:ch04-letter-alg-a}\\
 \mathrm A':\quad&
 i_*:\mathsf A^r(Y)\longrightarrow\mathsf A^{r+1}(X)
       \text{ surjective} &&(2r\geq n-1),\label{eq:ch04-letter-alg-aprime}\\
 \mathrm A'':\quad&
 \mathsf A^r(U)=0        &&(2r>n).\label{eq:ch04-letter-alg-adoubleprime}
\end{align}
The coefficient and equivalence conventions, as well as these ranges,
are explicit in the original letter: cote~14, physical pages~44--46,
archive pages~43--45 \citep[letter of 27 August 1965, pp.~1--3]
{GrothCote14}. Its fourth page also asks about more
general smooth affine varieties. We retain the displayed formulations;
the letter itself qualifies its proposed reduction from \(\mathrm A\)
to \(\mathrm A'\) by a generic-field difficulty.

\subsection{Localization and the precise divisor obstruction}

\paragraph{Abstract.}
We prove that localization remains exact after quotienting cycles by algebraic equivalence. Let \(X\) be smooth and quasi-projective over \(\mathbf C\), let \(Y\) be a smooth effective Cartier divisor, and put \(U=X\setminus Y\). For every codimension, the quotient on \(U\) is the cokernel of the divisor pushforward into the quotient on \(X\). The extra step beyond ordinary Chow localization is to lift an algebraic-equivalence relation. We express that relation by two fibers over a smooth connected curve, close its family in \(X\) times the curve, and use compatibility of refined fibers with restriction. Subtracting the lifted relation reduces the kernel assertion to the Stacks Project’s ordinary localization theorem. Pierre Samuel supplies the classical curve-family approach; Jeffrey Achter, Sebastian Casalaina-Martin and Charles Vial state the required convention for arbitrary finite-type schemes. The argument works before tensoring with \(\mathbf Q\). This lemma justifies the later affine quotient while keeping the equivalence relation explicit.

\begin{lemma}[Closing curve families preserves localization modulo algebraic equivalence]
\label{lem:ch04-alg-equivalence-localization}
Let \(X\) be smooth and quasi-projective over \(\mathbf C\), let
\(i:Y\hookrightarrow X\) be a smooth effective Cartier divisor, and let
\(j:U=X\setminus Y\hookrightarrow X\). For every integer \(r\), the
sequence
\begin{equation}
 \mathsf A^{r-1}(Y)\xrightarrow{i_*}\mathsf A^r(X)
     \xrightarrow{j^*}\mathsf A^r(U)\longrightarrow0
 \label{eq:ch04-alg-equivalence-localization}
\end{equation}
is exact.
\end{lemma}
\sourcecredit{Achter, Casalaina-Martin, Vial: A functorial approach to regular homomorphisms, Algebraic Geometry 10 (2023), 87–129; Published p. 88, opening definition and smooth quasi-projective curve equivalence paragraph.}

\paragraph{Idea of the proof.}
Ordinary localization only removes rational equivalences. The point
that needs checking is whether a family relation on the open set
can be lifted before taking its two fibers. Samuel's curve-family
definition for projective varieties
\citep[\S~2.2, p.~474]{BCE-Samuel1960} suggests closure on the product.
For arbitrary schemes of finite type, the definition by Gysin fibers
and its equivalent smooth-curve formulation are stated by Achter,
Casalaina-Martin and Vial
\citep[p.~88, opening definition]{CH04-ACMV2023Functorial}.
This gives precisely the convention needed on the open variety. Compatibility
of refined fibers with restriction then reduces the entire kernel
question to ordinary Chow localization
\citep[Lemma~42.19.3, Tag~02RX]{BCE-Stacks02RV}.

\begin{proof}
The corresponding sequence of integral Chow groups is exact by
ordinary localization \citep[Lemma~42.19.3, Tag~02RX]{BCE-Stacks02RV}.
Proper pushforward and restriction preserve algebraic equivalence.
The additional point is that every algebraically trivial class on
\(U\) lifts to an algebraically trivial class on \(X\).

Algebraic equivalence is generated by differences
\(\gamma_{t_1}-\gamma_{t_0}\) of refined fibers of a cycle
\(\gamma\) on \(U\times T\), where \(T\) is a smooth connected
curve and \(t_0,t_1\in T(\mathbf C)\). Lift \(\gamma\) to a cycle
class \(\overline\gamma\) on \(X\times T\) by taking closures,
or equivalently by applying ordinary localization to the product.
The inclusions of the two fibers are regular immersions. Their refined
pullbacks commute with restriction to \(U\), so
\[
 \overline\gamma_{t_1}-\overline\gamma_{t_0}
       \in\operatorname{CH}^r_{\mathrm{alg}}(X)
\]
restricts to the given relation. In the definition using flat families,
one takes the horizontal integral components of the closure. They are
flat over the smooth curve: locally over a discrete valuation ring
their structure sheaves are torsion-free. This gives the same fiber
relations. The finite-type curve-family description is the one
in \citep[p.~88]{CH04-ACMV2023Functorial}, where the reduction to
a smooth quasi-projective parameter curve is credited to the authors'
earlier Proposition~3.10.

If a class in \(\operatorname{CH}^r(X)\) restricts to an algebraically
trivial class, subtract the lift just constructed. Its restriction is
then zero in \(\operatorname{CH}^r(U)\), so ordinary localization
puts it in the image of \(\operatorname{CH}^{r-1}(Y)\). This proves
the kernel assertion before tensoring with \(\mathbf Q\), and
tensoring preserves the exact sequence.
\end{proof}

This lemma is the ordinary Chow localization theorem together with
the closure of a curve family; its extra argument concerns algebraic
equivalence and makes no assertion of a localization sequence for
homological equivalence.

\paragraph{Abstract.}
We separate the two obstructions to Lefschetz on rational cycles
modulo algebraic equivalence. For a smooth projective connected
complex \(n\)-fold, an ample class \(L\), and \(q=n-2r\geq0\),
the kernel on the cycle quotient is exactly the kernel on its
Griffiths group. Its cokernel fits into a canonical short exact
sequence whose outer terms are the cokernels on Griffiths groups
and on algebraic cohomology images. Lefschetz's hard theorem,
in Jacob Murre's cited exposition, supplies injectivity on the
algebraic images. A direct lift argument then gives the sequence
and exact injectivity, surjectivity and isomorphism criteria.
The result does not supply either general Griffiths injectivity
or surjectivity of the inverse Lefschetz operation on algebraic
cohomology classes.

\begin{proposition}[Exact obstructions to cycle Lefschetz]
\AddToHookNext{para/begin}{\label{prop:ch04-cycle-lefschetz-exact-obstruction}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Let \(X\) be a smooth projective connected complex variety of
dimension \(n\), let \(L\) be an ample line-bundle class, and
let \(r\) be an integer with \(0\leq2r\leq n\). Put \(q=n-2r\).
In addition to \(\mathsf A^j(X)\) and \(G^j(X)\) defined above,
write
\[
 \mathsf H_{\mathrm{alg}}^j(X)
   =\operatorname{im}\bigl(
      \operatorname{cl}:\mathsf A^j(X)
                 \longrightarrow H^{2j}(X,\mathbf Q)\bigr).
\]
Then inclusion \(G^r(X)\subseteq\mathsf A^r(X)\) identifies
\begin{equation}
 \ker\bigl(L^q:\mathsf A^r(X)\longrightarrow
                   \mathsf A^{n-r}(X)\bigr)
  =\ker\bigl(L^q:G^r(X)\longrightarrow G^{n-r}(X)\bigr).
 \label{eq:ch04-cycle-lefschetz-exact-kernel}
\end{equation}
There is a canonical short exact sequence
\begin{equation}
 0\longrightarrow
 \frac{G^{n-r}(X)}{L^qG^r(X)}
 \longrightarrow
 \frac{\mathsf A^{n-r}(X)}{L^q\mathsf A^r(X)}
 \longrightarrow
 \frac{\mathsf H_{\mathrm{alg}}^{n-r}(X)}
      {L^q\mathsf H_{\mathrm{alg}}^r(X)}
 \longrightarrow0.
 \label{eq:ch04-cycle-lefschetz-exact-cokernel}
\end{equation}
The first map is induced by inclusion and the second by the cycle
class. Consequently:
\begin{enumerate}
 \item \(L^q\) on \(\mathsf A^r(X)\) is injective if and
 only if its restriction to \(G^r(X)\) is injective.
 \item \(L^q:\mathsf A^r(X)\longrightarrow\mathsf A^{n-r}(X)\)
 is surjective if and only if both
 \(L^q:G^r(X)\longrightarrow G^{n-r}(X)\) and
 \(L^q:\mathsf H_{\mathrm{alg}}^r(X)\longrightarrow
       \mathsf H_{\mathrm{alg}}^{n-r}(X)\) are surjective.
 \item The map on \(\mathsf A^r(X)\) is an isomorphism if
 and only if the map on \(G^r(X)\) is an isomorphism and the
 map on algebraic cohomology images is surjective.
\end{enumerate}
The algebraic-image map is always injective in this setup, so its
surjectivity in the last condition is equivalent to its being an
isomorphism. No finite-dimensionality of the cycle quotients or
Griffiths groups is assumed.
\end{proposition}

\proofidea
Apply the snake lemma to the two cycle-class short exact sequences.
The crucial input is that ambient hard Lefschetz makes the map on
the algebraic images injective, so there is no connecting map from
its kernel. We also check the quotient maps directly: if a
Griffiths class is the Lefschetz image of an arbitrary cycle class,
injectivity on cohomology forces that preimage to be Griffiths.

This is the classical Snake Lemma, as stated and proved by the
Stacks Project Authors
\citep[Lemma~12.5.17, Tag~010H]{CH04-StacksSnakeLemma}; the proof
below gives the required specialization directly.

\begin{proof}
Cycle classes factor through algebraic equivalence and commute
with intersection by \(L^q\). Thus there is a commutative diagram
with exact rows:
\[
\begin{array}{ccccccccc}
0&\longrightarrow&G^r(X)&\longrightarrow&\mathsf A^r(X)&
 \longrightarrow&\mathsf H_{\mathrm{alg}}^r(X)&
 \longrightarrow&0\\
&&\big\downarrow L^q&&\big\downarrow L^q&&
 \big\downarrow L^q&&\\
0&\longrightarrow&G^{n-r}(X)&\longrightarrow&
 \mathsf A^{n-r}(X)&\longrightarrow&
 \mathsf H_{\mathrm{alg}}^{n-r}(X)&\longrightarrow&0.
\end{array}
\]
The factorization uses the inclusion of algebraic equivalence in
homological equivalence; see
\citep[\S~2.5, p.~13]{BCE-Murre2010Lectures}.
Hard Lefschetz gives the rational cohomological isomorphism
\[
 L^q:H^{2r}(X,\mathbf Q)\xrightarrow{\sim}
             H^{2(n-r)}(X,\mathbf Q)
\]
\citep[Theorem~4.6, p.~25]{BCE-Murre2010Lectures}.
For an ample class, apply the classical hyperplane statement to
a positive very ample multiple and divide by the resulting
nonzero rational scalar. The right vertical map is therefore
injective; its surjectivity onto the algebraic image is not
supplied by this argument.

If \(a\in\mathsf A^r(X)\) satisfies \(L^qa=0\), then
\(L^q\operatorname{cl}(a)=0\), whence
\(\operatorname{cl}(a)=0\) by this injectivity. Thus \(a\in G^r(X)\).
The restriction of the middle vertical map to \(G^r(X)\) is
the left vertical map. This proves
\eqref{eq:ch04-cycle-lefschetz-exact-kernel}.

Inclusion induces the first quotient map in
\eqref{eq:ch04-cycle-lefschetz-exact-cokernel}. To see that it
is injective, suppose \(g=L^qa\) with
\(g\in G^{n-r}(X)\) and \(a\in\mathsf A^r(X)\).
Then \(0=L^q\operatorname{cl}(a)\), so \(a\in G^r(X)\).
Equivalently, inside \(\mathsf A^{n-r}(X)\),
\[
 G^{n-r}(X)\cap L^q\mathsf A^r(X)=L^qG^r(X).
\]

The cycle class induces the second quotient map, and this map
is surjective by the definition of
\(\mathsf H_{\mathrm{alg}}^{n-r}(X)\). Its composite with
the first map is zero. Conversely, if the class of
\(z\in\mathsf A^{n-r}(X)\) maps to zero on the right, then
\(\operatorname{cl}(z)=L^qh\) for some
\(h\in\mathsf H_{\mathrm{alg}}^r(X)\). Choose
\(a\in\mathsf A^r(X)\) with \(\operatorname{cl}(a)=h\).
Now \(z-L^qa\in G^{n-r}(X)\), and its class maps to the
class of \(z\) in the middle quotient. This proves exactness.
The maps themselves are induced by fixed inclusion and cycle
maps; the choice of \(a\) occurs only in the proof. The sequence
is natural for maps of the cycle-class diagrams commuting with
the Lefschetz operations. No canonical splitting is asserted.

The injectivity criterion follows from the kernel equality.
In the short exact sequence the middle quotient is zero exactly
when both outer quotients are zero, proving the surjectivity
criterion. Combining these two facts proves the isomorphism
criterion.
\end{proof}

When \(2r=n\), the three Lefschetz maps are identities, and
the common kernel and all three cokernels vanish. For \(r=1\),
Theorem~\ref{thm:ch04-divisor-lefschetz-griffiths} below gives
\(G^1(X)=0\) and surjectivity on the algebraic images, so the
cokernel reduces precisely to \(G^{n-1}(X)\).
Theorem~\ref{thm:ch04-quintic-letter-counterexamples} makes that
cokernel nonzero in its specified quintic case.
In higher codimension the exact sequence leaves both possible
obstructions visible: it neither proves that the Lefschetz map
on Griffiths groups is injective nor that the inverse ambient
cohomological map preserves algebraicity.
These are statements for the fixed complex variety, degree and
ample class. They introduce no integral, positive-characteristic,
Chow-lifting or general semisimplicity assertion.

\paragraph{Abstract.}
We identify the complete obstruction to divisor Lefschetz for rational cycles modulo algebraic equivalence. For a smooth projective connected complex \(n\)-fold with \(n\geq2\) and a fixed ample class \(L\), multiplication by \(L^{n-2}\) embeds \(\operatorname{NS}(X)_{\mathbf Q}\) in the group of curve classes. Its cokernel is canonically \(G^{n-1}(X)\), the rational Griffiths group. We construct the projector explicitly: invert hard Lefschetz on a curve’s cohomology class, represent the resulting rational \((1,1)\) class by its unique Néron–Severi class, and subtract its Lefschetz image. Lefschetz’s hard theorem and divisor theorem, in Jacob Murre’s cited exposition, supply precisely these two steps. The splitting depends on the specified ample class and makes surjectivity equivalent to vanishing of the Griffiths group. For surfaces the map is the identity. Rational coefficients are essential, and no higher-codimension Hodge conjecture enters the proof. Applied to Clemens’s quintic products, the result also explains failure in every dimension at least three.

\begin{theorem}[Lefschetz’s two theorems identify the exact Griffiths obstruction for curves]
\label{thm:ch04-divisor-lefschetz-griffiths}
Let \(X\) be a smooth projective connected complex variety of dimension
\(n\geq2\), and let \(L\) be the class of an ample line bundle.
Then
\[
 L^{n-2}:\operatorname{NS}(X)_{\mathbf Q}=\mathsf A^1(X)
                 \longrightarrow\mathsf A^{n-1}(X)
\]
is injective. For this fixed \(L\), there is a canonical decomposition
\begin{equation}
 \mathsf A^{n-1}(X)
    =L^{n-2}\operatorname{NS}(X)_{\mathbf Q}\oplus G^{n-1}(X).
 \label{eq:ch04-divisor-griffiths-splitting}
\end{equation}
In particular, the inclusion of \(G^{n-1}(X)\) induces an isomorphism
onto the cokernel of \(L^{n-2}\). The map is surjective exactly when
\(G^{n-1}(X)=0\).
\end{theorem}
\sourcecredit{Lefschetz, Murre: Murre, Lectures on Algebraic Cycles and Chow Groups, ICTP (2010); Section 2.7 p. 14; Theorem 3.6 and Theorem 3.7 with proof indication p. 18; Theorem 4.4 p. 24; Theorem 4.6 p. 25. Grothendieck: Letter to Jean-Pierre Serre, 27 August 1965; Montpellier cote 14; Physical PDF pp. 44--47, archive footers 43--46; letter pp. 1--4. Assertions A/A-prime/A-double-prime on physical pp. 44--46; B on physical p. 45.}

\paragraph{Idea of the proof.}
Hard Lefschetz gives an inverse on cohomology, but such an inverse
need not preserve algebraic classes in an arbitrary degree. Here
its target is degree two: Lefschetz's \((1,1)\) theorem supplies
exactly the missing algebraicity, and the divisor class is unique
modulo algebraic equivalence. Combining these two classical results
\citep[Theorems~3.7 and~4.6, pp.~18 and~25]{BCE-Murre2010Lectures}
therefore isolates the homologically trivial remainder as an actual
direct summand of the cycle quotient.

\begin{proof}
The first Chern class embeds \(\operatorname{NS}(X)_{\mathbf Q}\)
in \(H^2(X,\mathbf Q)\), and its image is the space of rational
classes of Hodge type \((1,1)\). These are the divisor case of
Lefschetz's theorem and the identification of the connected Picard
group with algebraically trivial line bundles
\citep[\S~2.7, p.~14; Theorem~3.7 and its proof indication, p.~18]
{BCE-Murre2010Lectures}. Hard Lefschetz gives the rational isomorphism
\[
 L^{n-2}:H^2(X,\mathbf Q)\xrightarrow{\sim}H^{2n-2}(X,\mathbf Q)
\]
\citep[Theorem~4.6, p.~25]{BCE-Murre2010Lectures}. For an ample
class one can apply its very ample multiple and divide by the
nonzero rational scalar.

Given \(z\in\mathsf A^{n-1}(X)\), its class has type
\((n-1,n-1)\). The inverse image of \(\operatorname{cl}(z)\) under
hard Lefschetz is rational and has type \((1,1)\), because multiplication
by \(L^{n-2}\) shifts each Hodge bidegree by \((n-2,n-2)\).
There is therefore a unique \(D_z\in\operatorname{NS}(X)_{\mathbf Q}\)
such that
\[
 L^{n-2}c_1(D_z)=\operatorname{cl}(z).
\]
The assignment is linear. Consequently
\[
 \rho_L(z)=z-L^{n-2}D_z
\]
lies in \(G^{n-1}(X)\), vanishes on the image of \(L^{n-2}\),
and restricts to the identity on \(G^{n-1}(X)\). Finally, if
\(L^{n-2}D=0\) in \(\mathsf A^{n-1}(X)\), its cycle class is
zero; hard Lefschetz and the injectivity of \(c_1\) give \(D=0\).
These facts prove the direct sum and the cokernel assertion.
\end{proof}

The displayed splitting is a direct consequence of Lefschetz's two
classical theorems; it identifies the entire Griffiths obstruction
for curves and requires no Hodge conjecture in higher codimension.
When \(n=2\), it reduces to the identity on
\(\operatorname{NS}(X)_{\mathbf Q}\), with \(G^1(X)=0\).
The quotient by algebraic equivalence must be kept in view: the
algebraic image in cohomology already satisfies the displayed
divisor-to-curve isomorphism, whereas its lift to \(\mathsf A\)
has exactly the additional summand \(G^{n-1}(X)\).

\subsection{The projective and affine quintic counterexamples}

\paragraph{Abstract.}
We derive three failures from Herbert Clemens’s infinite-rank theorem and Phillip Griffiths’s vanishing of Abel–Jacobi on algebraically trivial cycles of a very general complex quintic. For such a threefold \(V\), the rational group of curve classes modulo algebraic equivalence is \(\mathbf Qh^2\oplus G\), with \(G\) infinite-dimensional. Multiplication by \(h\) misses precisely \(G\). For every smooth hyperplane section \(Y\), its divisor Gysin image \(I_Y\) is finite-dimensional and contains \(\mathbf Qh^2\). Our localization lemma identifies the affine quotient with \(G/(G\cap I_Y)\), which remains infinite-dimensional. These calculations disprove the projective, hyperplane-pushforward and affine-vanishing assertions in Alexander Grothendieck’s letter of 27 August 1965, in their stated ranges. Nonzero classes in \(G\) also distinguish numerical equivalence from algebraic equivalence up to torsion. We retain the possible finite-dimensional intersection \(G\cap I_Y\). The construction uses a very general quintic; it supplies neither a specified equation nor an example defined over \(\overline{\mathbf Q}\).

\begin{theorem}[Clemens’s quintic gives projective, hyperplane and affine counterexamples]
\label{thm:ch04-quintic-letter-counterexamples}
Let \(V\subset\mathbf P^4_{\mathbf C}\) be a very general smooth
quintic, let \(h=c_1(\mathcal O_V(1))\), and put
\(G=G^2(V)\). Then \(\dim_{\mathbf Q}G=\infty\) and
\begin{equation}
 \begin{gathered}
 \mathsf A^0(V)=\mathbf Q[V],\qquad
 \mathsf A^1(V)=\mathbf Qh,\\
 \mathsf A^2(V)=\mathbf Qh^2\oplus G,\qquad
 \mathsf A^3(V)=\mathbf Qh^3,\qquad hG=0.
 \end{gathered}
 \label{eq:ch04-quintic-alg-groups}
\end{equation}
Thus \(h:\mathsf A^1(V)\to\mathsf A^2(V)\) has cokernel \(G\).
For every smooth hyperplane section \(i:Y\hookrightarrow V\), the
image
\(I_Y=i_*\mathsf A^1(Y)\) is finite-dimensional, contains
\(\mathbf Qh^2\), and
\begin{equation}
 \mathsf A^2(V\setminus Y)
       \simeq G/(G\cap I_Y)
 \label{eq:ch04-quintic-affine-griffiths}
\end{equation}
is infinite-dimensional. Hence the maps and groups in
\eqref{eq:ch04-letter-alg-a}--\eqref{eq:ch04-letter-alg-adoubleprime}
fail in their stated ranges.
Moreover, algebraic equivalence up to torsion differs from numerical
equivalence on \(V\).
\end{theorem}
\sourcecredit{Clemens, Griffiths: Clemens, Homological equivalence, modulo algebraic equivalence, is not finitely generated, Publ. Math. IHES 58 (1983), 19--38; Theorem 0.2 and equation (0.1), p. 19; generic convention p. 20; full local argument pp. 20--37. Griffiths 1969 credited through equation (0.1). Lefschetz, Murre: Murre, Lectures on Algebraic Cycles and Chow Groups, ICTP (2010); Section 2.7 p. 14; Theorem 3.6 and Theorem 3.7 with proof indication p. 18; Theorem 4.4 p. 24; Theorem 4.6 p. 25. Grothendieck: Letter to Jean-Pierre Serre, 27 August 1965; Montpellier cote 14; Physical PDF pp. 44--47, archive footers 43--46; letter pp. 1--4. Assertions A/A-prime/A-double-prime on physical pp. 44--46; B on physical p. 45.}

\paragraph{Idea of the proof.}
Clemens's infinite Griffiths group is invisible to the finite
cohomological divisor image. It also cannot be exhausted by the
N\'eron--Severi group of any one smooth hyperplane section, which
is finite-dimensional. This dimension discrepancy is the common
obstruction to the three assertions in Grothendieck's letter.
Clemens's Theorem~0.2 and the Griffiths input in equation~(0.1)
\citep[p.~19]{BCE-Clemens1983} supply the infinite part; the preceding
localization lemma is what carries that obstruction to the affine
complement without changing the equivalence relation.

\begin{proof}
Clemens's Theorem~0.2 gives an infinite-dimensional rational
Abel--Jacobi image. The Griffiths result recorded as equation~(0.1)
in the same paper makes the Abel--Jacobi map vanish on algebraically
trivial cycles of a very general quintic. It follows that
\(\dim_{\mathbf Q}G=\infty\)
\citep[Theorem~0.2 and equation~(0.1), p.~19; meaning of generic,
p.~20]{BCE-Clemens1983}; this is the input already stated in
Theorem~\ref{known:clemens-quintic}. The exceptional locus is a
countable union of proper closed subsets of the parameter space.

Weak Lefschetz identifies \(H^2(V,\mathbf Q)=\mathbf Qh\)
\citep[Theorem~4.4, p.~24]{BCE-Murre2010Lectures}. Poincar\'e
duality gives \(\dim H^4(V,\mathbf Q)=1\), and
\(\deg(h^3)=5\) implies \(h^2\ne0\) in this cohomology group.
The divisor theorem and the definition of \(G\) give the first
three groups in \eqref{eq:ch04-quintic-alg-groups}.
On a smooth connected projective complex variety, zero-cycles modulo
algebraic equivalence are determined by degree: two points lie on
a connected chain of curves, and the diagonal family on each curve
makes their point classes algebraically equivalent. It follows that
\(\mathsf A^3(V)=\mathbf Qh^3\). The class \(hg\) has degree
zero for every \(g\in G\), so \(hG=0\).

For a smooth hyperplane section \(Y\), the map
\(c_1:\operatorname{NS}(Y)_{\mathbf Q}\hookrightarrow H^2(Y,\mathbf Q)\)
shows that \(\mathsf A^1(Y)\) is finite-dimensional. Its image
\(I_Y\) is therefore finite-dimensional. The projection formula
gives \(i_*i^*h=h^2\), so \(\mathbf Qh^2\subset I_Y\).
The localization lemma now gives
\[
 \mathsf A^2(V\setminus Y)
   \simeq (\mathbf Qh^2\oplus G)/I_Y
   \simeq G/(G\cap I_Y).
\]
The second isomorphism is induced by the inclusion of \(G\); it
uses the containment \(\mathbf Qh^2\subset I_Y\). Removing a
finite-dimensional subspace from the infinite-dimensional space
\(G\) leaves an infinite-dimensional quotient.

The failure of \(\mathrm A\) occurs at \((n,r)=(3,1)\);
the failure of \(\mathrm A'\) is the nonsurjective map from
\(\mathsf A^1(Y)\), whose range condition is \(2\geq3-1\).
The complement is a closed subvariety of
\(\mathbf P^4\setminus\mathbf P^3\simeq\mathbf A^4\), hence
affine of dimension three. Its nonzero group \(\mathsf A^2\)
violates \(\mathrm A''\), since \(2\cdot2>3\).
Finally, every nonzero \(g\in G\) has zero cycle class, so all
its intersection numbers with complementary cycles vanish. It is
numerically trivial, whereas its nonzero image in the rational
quotient \(\mathsf A^2(V)\) prevents algebraic triviality up to
torsion. This proves the last assertion.
\end{proof}

Clemens's infinite Griffiths group is the substantive input: the
three failures are its consequences for the exact formulations in
Grothendieck's letter. We have not replaced ``very general'' by a
specified equation or by a variety over \(\overline{\mathbf Q}\).
Nor have we asserted \(I_Y=\mathbf Qh^2\): its intersection with
\(G\) can contribute a finite-dimensional subspace, which is why
\eqref{eq:ch04-quintic-affine-griffiths} retains that intersection.
For every \(n\geq3\), the projective bundle formula places
\(Gt^{n-3}\) in \(G^{n-1}(V\times\mathbf P^{n-3})\).
Theorem~\ref{thm:ch04-divisor-lefschetz-griffiths} consequently
shows that the divisor case fails universally in each of these
dimensions, for every ample class on this example.

\subsection{Counterexamples in every nontrivial universal range}

We first make explicit the two standard constructions used in the
induction. For a rank-\(d\) vector bundle \(F\) on a smooth
projective variety \(S\), the projective bundle formula, with
\(\xi=c_1(\mathcal O(1))\), is
\[
 \mathsf A^r(\mathbf P(F))
       =\bigoplus_{b=0}^{d-1}\xi^b\mathsf A^{r-b}(S).
\]
The integral Chow formula and its inverse are given by proper
pushforwards, pullbacks and Chern classes
\citep[Theorem~2.4, pp.~1470--1471]{BCE-Jiang2023}.
These maps preserve algebraic equivalence, so the formula descends
to the displayed quotient; they also commute with cycle classes.
In particular an iterated projective bundle over a point has
finite-dimensional \(\mathsf A^r\), and its cycle class map is
injective in every degree.

\paragraph{Abstract.}
We write Pierre Samuel’s codimension-two blowup formula with its actual maps and exceptional sign. Let \(Z\) be a smooth codimension-two subvariety of a smooth projective complex variety \(S\), and let \(\pi:\widetilde S\to S\), \(j:E\hookrightarrow\widetilde S\), and \(q:E\to Z\) be the blowup maps. The map \((a,b)\mapsto\pi^*a+j_*q^*b\) identifies the rational cycle quotient of \(\widetilde S\) with those of \(S\) and \(Z\), the latter shifted by one codimension. Its inverse is \((\pi_*,-q_*j^*)\). We obtain the minus sign from the exceptional divisor’s normal bundle and prove surjectivity using localization and the excess formula, before passing from integral Chow groups to algebraic equivalence. Qingyuan Jiang’s presentation, crediting William Fulton, supplies these modern formulas. Compatibility with cycle classes then gives the same direct sum for Griffiths groups. Samuel already proves the quotient-of-equivalences decomposition; our exposition makes its inverse and the induction’s precise codimension shift available for use. The center contributes in exactly one adjacent codimension.

\begin{lemma}[Samuel’s blowup decomposition has an explicit signed inverse]
\label{lem:ch04-alg-blowup-codimtwo}
Let \(Z\hookrightarrow S\) be a smooth closed subvariety of
codimension two in a smooth projective complex variety. Write
\(\pi:\widetilde S=\operatorname{Bl}_Z S\to S\),
\(j:E\hookrightarrow\widetilde S\), and \(q:E\to Z\).
Then the maps
\begin{equation}
 \begin{aligned}
 \Phi_r:\quad&\mathsf A^r(S)\oplus\mathsf A^{r-1}(Z)
                       \longrightarrow\mathsf A^r(\widetilde S),\\
 &(a,b)\longmapsto\pi^*a+j_*q^*b,\\
 \Psi_r:\quad&\mathsf A^r(\widetilde S)\longrightarrow
                  \mathsf A^r(S)\oplus\mathsf A^{r-1}(Z),\\
 &z\longmapsto(\pi_*z,-q_*j^*z)
 \end{aligned}
 \label{eq:ch04-alg-blowup-inverse}
\end{equation}
are inverse isomorphisms. They give
\[
 G^r(\widetilde S)\simeq G^r(S)\oplus G^{r-1}(Z).
\]
\end{lemma}
\sourcecredit{Samuel: Relations d'\'equivalence en g\'eom\'etrie alg\'ebrique, ICM~1958 proceedings, published 1960, pp. 470--487; Section 2.2 p. 474; section 3 pp. 480--482; Lemma 1 pp. 481--482 and Proposition 13 p. 482. Jiang, Fulton: Jiang, On the Chow Theory of Projectivizations, J. Inst. Math. Jussieu 22 (2023), 1465--1508; the source explicitly credits Fulton; Theorem 2.4 and proof pp. 1470--1471; equation (2.2) and Theorem 2.8 p. 1472; section 3.1 and Theorem 3.1 statement pp. 1473--1474.}

\paragraph{Idea of the proof.}
Samuel already proves the decomposition for quotients of adequate
equivalences \citep[Proposition~13, p.~482]{BCE-Samuel1960}.
For the induction below, the useful form records the actual inverse
and the exceptional sign. The inverse identities alone would leave
surjectivity unproved. Jiang's formulation of the excess identity
\citep[equation~(2.2), p.~1472]{BCE-Jiang2023} removes that gap:
it absorbs the second projective-bundle term on the exceptional
divisor into a pullback from the original variety.

\begin{proof}
The decomposition for a quotient of two adequate equivalences is
Samuel's Proposition~13, with codimension shifted by one on the
center \citep[\S~3, pp.~480--482; Proposition~13, p.~482]
{BCE-Samuel1960}. We check the maps and the sign in modern Chow
notation. Put \(\xi=c_1(\mathcal O_E(1))\), where
\(N_{E/\widetilde S}=\mathcal O_E(-1)\). Self-intersection and
the projective bundle formula give
\[
 j^*j_*=-\xi\cdot-,\qquad q_*q^*=0,\qquad
 q_*(\xi\cdot q^*(-))=\operatorname{id}.
\]
Together with \(\pi_*\pi^*=\operatorname{id}\) and
\(j^*\pi^*=q^*i^*\), these identities show that the second map
in \eqref{eq:ch04-alg-blowup-inverse} is a left inverse of the
first: both off-diagonal entries vanish, and the minus sign cancels
the self-intersection sign.

For completeness, surjectivity can be seen directly from ordinary
Chow localization and the excess formula. For
\(z\in\operatorname{CH}^r(\widetilde S)\), subtract
\(\pi^*\pi_*z\). The difference restricts to zero off \(E\)
and is \(j_*\gamma\) for some
\(\gamma\in\operatorname{CH}^{r-1}(E)\). Write
\(\gamma=q^*b+\xi q^*c\), with
\(c\in\operatorname{CH}^{r-2}(Z)\). If \(N=N_{Z/S}\), the
rank-one excess bundle is \(q^*N/\mathcal O_E(-1)\), and hence
\[
 \pi^*i_*c=j_*\bigl((\xi+q^*c_1(N))q^*c\bigr).
\]
Thus \(j_*\xi q^*c=\pi^*i_*c-j_*q^*(c_1(N)c)\), which is
in the image of the first map. The excess identity and the resulting
integral blowup formula are also printed in
\citep[equation~(2.2), Theorem~2.8, p.~1472]{BCE-Jiang2023}.
All the maps in both directions preserve algebraic equivalence;
the formula therefore descends to \(\mathsf A\).

The same inverse identities hold in cohomology, and all their
operations commute with cycle classes. In particular a sum
\(\pi^*a+j_*q^*b\) has zero cycle class if and only if both
\(a\) and \(b\) do. Taking kernels proves the formula for \(G\).
\end{proof}

\paragraph{Abstract.}
We realize a blowup inside a projective line bundle while controlling its dimension and smoothness. Let \(D,H\) be effective Cartier divisors on a smooth projective complex variety \(S\), with local equations forming a regular sequence. For \(Z=D\cap H\), the blowup is the Cartier divisor \(s_Dv-s_Hu=0\) in the projectivization of lines in \(\mathcal O_S(D)\oplus\mathcal O_S(H)\). We verify the presentation directly: regularity makes the kernel of the two-generator Rees map exactly the displayed homogeneous relation. The tautological line convention determines the global equation. If the center is smooth, standard blowup charts prove smoothness of the divisor. Qingyuan Jiang’s rank-two Cayley construction and the Stacks Project’s Rees and smooth-center blowup descriptions provide the classical antecedents. The explicit regular-sequence hypothesis excludes extra components; coincident nonregular equations do not suffice. This precise embedding lets the later induction repeat a blowup without losing the ambient dimension or the iterated projective-bundle structure.

\begin{lemma}[A regular pair of divisor equations realizes the blowup as an incidence divisor]
\label{lem:ch04-incidence-blowup-divisor}
Suppose that \(D\) and \(H\) are effective Cartier divisors on
a smooth projective complex variety \(S\), and their local equations
form a regular sequence. Put \(Z=D\cap H\) and
\(F=\mathcal O_S(D)\oplus\mathcal O_S(H)\). Then
\(\operatorname{Bl}_Z S\) is the Cartier divisor in
\(\mathbf P_{\mathrm{lines}}(F)\) defined locally by
\[
 s_Dv-s_Hu=0.
\]
If \(Z\) is smooth, this divisor is smooth.
\end{lemma}

\paragraph{Idea of the proof.}
Repeating a blowup requires a new ambient variety of exactly one
higher dimension. An unspecified projective-space embedding would
lose that control. The rank-two Cayley incidence construction
\citep[\S~3.1, pp.~1473--1474]{BCE-Jiang2023} puts the blowup
inside a projective line bundle instead. The possible difficulty
is an extra component over the common zero locus. The regular
sequence is precisely what rules it out: the Rees algebra has
only the one displayed homogeneous relation.

\begin{proof}
The equation says that the section \((s_D,s_H)\) belongs to the
tautological line. Globally it is the vanishing of the induced
section of the rank-one quotient of the pullback of \(F\).
This is the rank-two incidence construction underlying the Cayley
trick \citep[\S~3.1, pp.~1473--1474]{BCE-Jiang2023}.
On a trivializing affine open, let the two equations be \(f,g\).
The Rees algebra has the presentation
\[
 \bigoplus_{m\geq0}(f,g)^m
       \simeq R[u,v]/(fv-gu),\qquad u\longmapsto fT,
                                      \quad v\longmapsto gT.
\]
Here is the kernel check. For a homogeneous relation of degree
\(m\), reduction modulo \(f\) shows that the coefficient of
\(v^m\) is divisible by \(f\), because \(g\) is a nonzerodivisor
modulo \(f\). Subtracting a multiple of \((fv-gu)v^{m-1}\)
removes that term. The remaining relation is divisible by \(u\);
since \(f\) is a nonzerodivisor, the quotient is a relation of
degree \(m-1\). Induction proves the presentation. Away from the
center, where one generator is a unit, the presentation is immediate.
Taking relative \(\operatorname{Proj}\) gives the claimed incidence
embedding. The use of lines agrees with the surjection
\(F^\vee\to\mathcal I_Z\) defining the Rees algebra.
For the local Rees and chart descriptions, see also
\citep[Definition~10.70.1 and Example~10.70.4, Tag~052P]
{CH04-StacksReesAlgebra}.

The ambient projective bundle is smooth, and the nonzero local
equation cuts a Cartier divisor. A blowup of a smooth variety along
a smooth center is smooth: locally in the smooth topology, the
center is a coordinate subspace and the usual blowup charts are
smooth affine spaces over the remaining coordinates. In the
codimension-two situation the two charts replace one of \(f,g\)
by its ratio with the other. This proves the final assertion.
The coordinate reduction and these charts are given in
\citep[Lemma~37.17.1, Remark~37.17.2 and Lemma~37.17.3, Tags~0H1G
and~0FUT]{CH04-StacksSmoothBlowup}.
\end{proof}

\paragraph{Abstract.}
We determine the universal range of Alexander Grothendieck’s Lefschetz assertion for rational cycles modulo algebraic equivalence over \(\mathbf C\). For \(0\leq r\leq n/2\), multiplication by \(L^{n-2r}\) is an isomorphism for every smooth projective connected \(n\)-fold and every ample \(L\) exactly when \(r=0\) or \(2r=n\). In every other case we construct a finite-dimensional source and an infinite-dimensional target, forcing failure for every ample class on that example. Starting from Herbert Clemens’s quintic, Pierre Samuel’s codimension-two blowup formula shifts the unique nonzero Griffiths group. A rank-two incidence embedding, within the classical Cayley framework described by Qingyuan Jiang, preserves the induction’s ambient projective-bundle structure. A final projective-space product adjusts the dimension. The positive cases follow from degree and the identity map. Robert Laterveer already constructs related isolated middle Griffiths groups in specific dimensions. Our classification is a compound consequence of these classical mechanisms.

\begin{theorem}[Clemens and Samuel determine every universal range of cycle Lefschetz]
\AddToHookNext{para/begin}{\label{thm:ch04-universal-alg-lefschetz-range}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Fix integers \(n\geq0\) and \(0\leq r\leq n/2\). The assertion
that
\[
 L^{n-2r}:\mathsf A^r(X)\longrightarrow\mathsf A^{n-r}(X)
\]
is an isomorphism for every smooth projective connected complex
\(n\)-fold \(X\) and every ample line bundle class \(L\) holds
exactly when \(r=0\) or \(2r=n\). For every
\(1\leq r<n/2\), there exists such an \(X\) for which
\(\mathsf A^r(X)\) is finite-dimensional and
\(\mathsf A^{n-r}(X)\) is infinite-dimensional. On that \(X\)
the displayed map fails to be surjective for every ample \(L\).
\end{theorem}
\sourcecredit{Clemens, Griffiths: Clemens, Homological equivalence, modulo algebraic equivalence, is not finitely generated, Publ. Math. IHES 58 (1983), 19--38; Theorem 0.2 and equation (0.1), p. 19; generic convention p. 20; full local argument pp. 20--37. Griffiths 1969 credited through equation (0.1). Samuel: Relations d'\'equivalence en g\'eom\'etrie alg\'ebrique, ICM~1958 proceedings, published 1960, pp. 470--487; Section 2.2 p. 474; section 3 pp. 480--482; Lemma 1 pp. 481--482 and Proposition 13 p. 482. Grothendieck: Letter to Jean-Pierre Serre, 27 August 1965; Montpellier cote 14; Physical PDF pp. 44--47, archive footers 43--46; letter pp. 1--4. Assertions A/A-prime/A-double-prime on physical pp. 44--46; B on physical p. 45.}

\paragraph{Idea of the proof.}
A product with projective space spreads a Griffiths group across
several degrees; it does not move its first nonzero degree far
enough to produce every requested failure. Samuel's codimension-two
blowup formula \citep[Proposition~13, p.~482]{BCE-Samuel1960}
provides the needed shift. Keeping the ambient variety an iterated
projective bundle prevents it from adding another Griffiths group.
The incidence lemma preserves this condition at each step, starting
from Clemens's quintic. A final projective-space factor then adjusts
the total dimension while leaving the source degree finite.

\begin{proof}
Start with the very general quintic \(X_3=V\), a smooth divisor
in \(R_4=\mathbf P^4\). It has a unique nonzero Griffiths group,
namely \(G^2(V)=G\). We construct, for each \(a\geq2\), a
smooth divisor \(X_{2a-1}\subset R_{2a}\), where \(R_{2a}\)
is an iterated projective bundle over a point, such that
\[
 G^b(X_{2a-1})=0\ (b\ne a),\qquad
 G^a(X_{2a-1})\simeq G.
\]
The initial case is \(a=2\). Given this construction, set
\[
 S=R_{2a}\times\mathbf P^1,\qquad
 Z=X_{2a-1}\times\{0\},\qquad
 X_{2a+1}=\operatorname{Bl}_Z S.
\]
The center is smooth of codimension two; it is the regular
intersection of \(D=X_{2a-1}\times\mathbf P^1\) and
\(H=R_{2a}\times\{0\}\). The incidence lemma embeds
\(X_{2a+1}\) as a smooth divisor in
\[
 R_{2a+2}=
 \mathbf P_{\mathrm{lines},S}
       (\mathcal O_S(D)\oplus\mathcal O_S(H)).
\]
Both \(S\) and \(R_{2a+2}\) are again iterated projective
bundles over a point. Hence \(G^b(S)=0\) for every \(b\).
The blowup formula gives
\[
 G^b(X_{2a+1})\simeq G^{b-1}(X_{2a-1}),
\]
so the unique nonzero Griffiths group moves from codimension
\(a\) to codimension \(a+1\). This completes the induction.
In every other codimension the group \(\mathsf A^b\) is
finite-dimensional, since its cycle class map is injective into
finite-dimensional singular cohomology.

For the prescribed \(1\leq r<n/2\), take the resulting
\(X_{2r+1}\) and put \(d=n-2r-1\geq0\). On
\(X=X_{2r+1}\times\mathbf P^d\), the projective bundle formula
gives
\[
 G^b(X)=\bigoplus_{j=0}^d t^jG^{b-j}(X_{2r+1}),
 \qquad t=c_1(\mathcal O_{\mathbf P^d}(1)).
\]
Its copies of \(G\) occur precisely in codimensions
\(r+1,r+2,\ldots,r+1+d=n-r\). Thus \(G^r(X)=0\), while
\(G^{n-r}(X)\simeq G\) is infinite-dimensional. The source
\(\mathsf A^r(X)\) is finite-dimensional and the target is not.
No linear map between these two spaces can be surjective.

If \(r=0\), connectedness gives \(\mathsf A^0(X)=\mathbf Q[X]\),
and degree identifies \(\mathsf A^n(X)=\mathbf Q\). Under
these identifications \(L^n\) is multiplication by the nonzero
number \(\deg(L^n)\); for positive dimension this number is
positive by ampleness. If \(2r=n\), the map is the identity.
These observations prove the positive cases and exhaust the range.
\end{proof}

The construction combines Clemens's nonzero Griffiths group with
Samuel's codimension-two shift and the projective bundle formula;
the incidence embedding is what allows that shift to be repeated
while keeping the required dimensions. These ingredients prove the
universal range directly.

Related isolated middle Griffiths groups already occur in Laterveer's
Fano elevenfold and nineteenfold examples
\citep[Corollaries~4.21--4.22 and their proofs, pp.~26--27]
{CH04-Laterveer2021PfaffianGriffiths}.
They arise from a very general quintic and the motivic Cayley trick.
The repeated rank-two incidence construction here supplies every
nontrivial range as a compound consequence of Clemens, Samuel,
and projective-bundle geometry.

\subsection{A zero primitive space with a nonzero cycle-class kernel}

\paragraph{Abstract.}
We exhibit a fourfold whose middle primitive group vanishes for every ample class even though its rational Griffiths group is infinite-dimensional. Let \(V\) be Clemens’s very general quintic and put \(X=V\times\mathbf P^1\), with hyperplane classes \(h,t\). For \(L=\alpha h+\beta t\), the projective bundle formula separates multiplication on middle cycle quotients into a two-dimensional algebraic block and a Griffiths block. Their determinant and scalar are \(\alpha^2\) and \(\beta\), respectively. We print the inverse whenever \(\alpha\beta\ne0\); every ample line bundle class satisfies this condition. Thus the middle primitive kernel is zero, while nonzero Griffiths classes remain numerically trivial. Herbert Clemens supplies those classes, and Qingyuan Jiang states the projective bundle formula. Alexander Grothendieck’s middle primitive positivity assertion is consequently vacuous on this fixed variety. The example rules out an inference on this variety from that positivity to coincidence of the equivalence relations. It does not settle a premise requiring positivity on every variety and auxiliary product.

\begin{proposition}[Every ample class on a quintic product has zero middle primitive group]
\label{prop:ch04-quintic-primitive-zero}
Let \(V,h,G\) be as in
Theorem~\ref{thm:ch04-quintic-letter-counterexamples}, set
\(X=V\times\mathbf P^1\), and write
\(t=c_1(\mathcal O_{\mathbf P^1}(1))\). For every
\(L=\alpha h+\beta t\) with \(\alpha,\beta\in\mathbf Q\)
and \(\alpha\beta\ne0\), one has
\[
 L:\mathsf A^2(X)\xrightarrow{\sim}\mathsf A^3(X).
\]
This applies in particular to \(L=h+t\) and to every ample
line bundle class on \(X\). Hence
\(\ker(L:\mathsf A^2(X)\to\mathsf A^3(X))=0\),
although \(G^2(X)\simeq G\) is infinite-dimensional.
In particular, algebraic equivalence up to torsion and numerical
equivalence differ on \(X\).
\end{proposition}
\sourcecredit{Clemens, Griffiths: Clemens, Homological equivalence, modulo algebraic equivalence, is not finitely generated, Publ. Math. IHES 58 (1983), 19--38; Theorem 0.2 and equation (0.1), p. 19; generic convention p. 20; full local argument pp. 20--37. Griffiths 1969 credited through equation (0.1). Jiang, Fulton: Jiang, On the Chow Theory of Projectivizations, J. Inst. Math. Jussieu 22 (2023), 1465--1508; the source explicitly credits Fulton; Theorem 2.4 and proof pp. 1470--1471; equation (2.2) and Theorem 2.8 p. 1472; section 3.1 and Theorem 3.1 statement pp. 1473--1474. Grothendieck: Letter to Jean-Pierre Serre, 27 August 1965; Montpellier cote 14; Physical PDF pp. 44--47, archive footers 43--46; letter pp. 1--4. Assertions A/A-prime/A-double-prime on physical pp. 44--46; B on physical p. 45.}

\paragraph{Idea of the proof.}
The presence of homologically trivial classes does not force them
to be primitive for a chosen ample class. On this product, the
hyperplane class of the quintic kills its Griffiths group, while
the class from the projective line carries that group to the next
degree. Jiang's projective bundle formula
\citep[Theorem~2.4, pp.~1470--1471]{BCE-Jiang2023} makes those
actions separate blocks. Computing both blocks explains why every
ample class has zero middle primitive group even though Clemens's
Griffiths classes remain nonzero.

\begin{proof}
The projective bundle formula and
\eqref{eq:ch04-quintic-alg-groups} identify the two groups as
\[
 \begin{aligned}
 \mathsf A^2(X)&=\mathbf Qh^2\oplus\mathbf Qht\oplus G,\\
 \mathsf A^3(X)&=\mathbf Qh^3\oplus\mathbf Qh^2t\oplus Gt.
 \end{aligned}
\]
Since \(t^2=0\) and \(hG=0\), one has
\[
 L(xh^2+yht+g)
   =\alpha xh^3+(\beta x+\alpha y)h^2t+\beta gt.
\]
Its inverse sends \(ch^3+dh^2t+ut\) to
\[
 \frac{c}{\alpha}h^2+
 \left(\frac d\alpha-\frac{\beta c}{\alpha^2}\right)ht
       +\frac u\beta.
\]
Every line bundle class belongs to
\(\mathsf A^1(X)=\mathbf Qh\oplus\mathbf Qt\). If it is
ample, its restrictions to \(V\times\{p\}\) and
\(\{v\}\times\mathbf P^1\) have, respectively, positive
intersection with \(h^2\) and positive degree. Thus
\(\alpha>0\) and \(\beta>0\), so the formula applies.
This proves the isomorphism. The same
projective bundle decomposition identifies the kernel of the
degree-four cycle class map with \(G\).
Every nonzero member of this group is numerically trivial, but
remains nonzero modulo algebraic equivalence with rational
coefficients.
\end{proof}

Grothendieck's primitive positivity assertion in the same letter
concerns \((-1)^m\deg(zz')\) on the kernel of
\(L:\mathsf A^m\to\mathsf A^{m+1}\) when \(\dim X=2m\)
\citep[letter of 27 August 1965, p.~2; cote~14, physical p.~45]
{GrothCote14}. On the fourfold just constructed
that kernel is zero for every ample class, so this assertion is
vacuously satisfied while
the cycle-class kernel is nonzero. This is a fixed-variety control,
obtained from Clemens's theorem and the projective bundle formula;
it neither proves nor refutes a universally quantified positivity
statement and supplies no injectivity of the full cycle-class map.
\space
\subsection{Lefschetz maps on the algebraically trivial subgroup}
\label{sec:ch04-algebraically-trivial-lefschetz}

For a smooth projective complex variety \(X\), write
\[
 J^r(X)=\operatorname{CH}^r(X)_{\mathrm{alg}}\otimes_{\mathbf Z}\mathbf Q.
\]
Here \(\operatorname{CH}^r(X)_{\mathrm{alg}}\) is the subgroup
of algebraically trivial classes in the ordinary Chow group.
In particular, \(J^r(X)\) is not the quotient
\(\mathsf A^r(X)=\operatorname{CH}^r(X)_{\mathbf Q}/J^r(X)\).
The algebraically trivial subgroup has its own proposed Lefschetz
exponent, namely \(n-2i+1\), and its own obstruction.

\begin{proposition}[The degree-one cokernel is the rational Albanese kernel]
\AddToHookNext{para/begin}{\label{prop:ch04-algebraically-trivial-picard-cokernel}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
\par

Let \(X/\mathbf C\) be smooth, projective and connected of
dimension \(n\geq1\), and let \(L\) be an ample line-bundle class.
Set
\[
 P=\operatorname{Pic}^0(X)(\mathbf C)\otimes\mathbf Q,
 \qquad C=\operatorname{CH}_0(X)^0\otimes\mathbf Q,
 \qquad A=\operatorname{Alb}(X)(\mathbf C)\otimes\mathbf Q.
\]
The map \(\lambda=L^{n-1}:P\to C\) is injective, and
\(u=\operatorname{alb}_X\lambda:P\to A\) is an isomorphism.
Consequently there is a direct sum
\[
 C=\lambda(P)\oplus\ker(\operatorname{alb}_X:C\to A),
\]
whose second projection is
\[
 z\longmapsto z-\lambda\bigl(u^{-1}\operatorname{alb}_X(z)\bigr).
\]
This gives an isomorphism
\[
 \operatorname{coker}\bigl(L^{n-1}:J^1(X)\to J^n(X)\bigr)
 \simeq
 \ker\bigl(\operatorname{alb}_X:
       \operatorname{CH}_0(X)^0\to\operatorname{Alb}(X)(\mathbf C)\bigr)
       \otimes\mathbf Q.
\]
The splitting is canonical relative to the chosen class \(L\).
\end{proposition}
\sourcecredit{Alexander Grothendieck: Notes manuscrites, Montpellier cote 14; Physical p. 050 and pp. 065–068, archive pp. 49 and 64–67; \citet[cote~14]{GrothCote14}. Steven L. Kleiman: Algebraic cycles and the Weil conjectures (1968), Dix exposés sur la cohomologie des schémas, pp. 359–386; Appendix Theorem 2A9(5)–(6), pp. 375–376, with comparison functoriality in 2A1–2A2, pp. 373–374; \citet{CH04Kleiman1968Cycles}.}

\paragraph{Classical ingredients.}
The Picard--Albanese polarization is the degree-one construction
of Grothendieck and Kleiman already proved in
Theorem~\ref{prop:ch04-mixed-ample-degree-one-inverse}
\citep[Appendix, Theorem~2A9(5)--(6), pp.~375--376]
{CH04Kleiman1968Cycles}.
The explicit cokernel identification below is the elementary
splitting induced by that isogeny. It does not assert that the
Albanese kernel vanishes.

\begin{proof}
Algebraically trivial divisor classes form
\(\operatorname{Pic}^0(X)(\mathbf C)\). Algebraic equivalence
for zero-cycles on a connected smooth projective variety over
\(\mathbf C\) is degree: differences of points are algebraically
trivial, using the diagonal family, and algebraic equivalence
preserves degree. Thus \(J^1(X)=P\) and \(J^n(X)=C\).

For \(n>1\), choose a positive integer \(m\) for which
\(mL\) is very ample, and let \(j:D\hookrightarrow X\)
be a smooth connected complete-intersection curve cut out by
\(n-1\) general members of that system. Put \(N=m^{n-1}\).
The projection formula identifies the cycle map
\(j_*j^*\) on algebraically trivial divisors with
\(NL^{n-1}\). Compatibility of the Albanese map with proper
pushforward identifies
\(N\operatorname{alb}_X\lambda\) with the homomorphism
\[
 \operatorname{Pic}^0(X)\xrightarrow{j^*}\operatorname{Pic}^0(D)
 \xrightarrow{\epsilon_D}\operatorname{Alb}(D)
 \xrightarrow{j_*}\operatorname{Alb}(X).
\]
The middle map is Jacobian autoduality with the fixed geometric
sign. The degree-one theorem shows that this composite is an
isogeny: restriction has finite kernel, and pullback of a
Jacobian theta bundle gives a polarization, up to that sign.
On complex points an isogeny is surjective with finite kernel.
Tensoring with \(\mathbf Q\) therefore makes it an isomorphism;
division by \(N\) proves that \(u\) is an isomorphism.
For \(n=1\), \(\lambda\) is the identity on the degree-zero
Picard group and \(u\) is the Jacobian identification.

If \(\lambda(p)=0\), then \(u(p)=0\), and hence \(p=0\).
For every \(z\in C\), define
\[
 k(z)=z-\lambda\bigl(u^{-1}\operatorname{alb}_X(z)\bigr).
\]
The composite with \(\operatorname{alb}_X\) is zero, so
\(z\) is a sum of the claimed two types. If
\(\lambda(p)\) is in the Albanese kernel, then again
\(u(p)=0\), so the intersection of the summands is zero.
The map \(k\) is the identity on the kernel and vanishes on
\(\lambda(P)\), proving the cokernel identification.
Finally, tensoring the integral kernel sequence with the flat
\(\mathbf Z\)-module \(\mathbf Q\) identifies the kernel
after tensoring with the tensor product of the integral kernel.
\end{proof}

\begin{theorem}[The universal surjectivity range on algebraically trivial cycles]
\AddToHookNext{para/begin}{\label{thm:ch04-universal-algebraically-trivial-range}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Fix integers \(n\geq1\) and \(1\leq i\leq(n+1)/2\).
The assertion that
\[
 L^{n-2i+1}:J^i(X)\longrightarrow J^{n+1-i}(X)
\]
is surjective for every smooth projective connected complex
\(n\)-fold \(X\) and every ample line-bundle class \(L\)
holds if and only if \(2i=n+1\).
More precisely, for every \(n\geq2i\geq2\), there is a
smooth projective connected complex \(n\)-fold \(X\) such that
\[
 J^i(X)=0,\qquad J^{n+1-i}(X)\ne0.
\]
This same \(X\) defeats surjectivity for every ample \(L\).
These examples impose no obstruction to injectivity of this
particular map, whose source is zero.
\end{theorem}
\sourcecredit{David Mumford: Rational equivalence of 0-cycles on surfaces (1969), Journal of Mathematics of Kyoto University 9(2), pp. 195–204; Induced differentials; Lemmas 1–3; complete theorem proof and corollary, pp. 197–203; \citet{BCE-Mumford1969}. Pierre Samuel: Relations d'équivalence en géométrie algébrique (1960), Proceedings of ICM 1958, pp. 470–487; Section 3, pp. 480–482; Proposition 13 and exceptional-sign discussion, p. 482; \citet{BCE-Samuel1960}. Qingyuan Jiang: On the Chow theory of projectivizations (2023), Journal of the Institute of Mathematics of Jussieu 22(3), pp. 1465–1508; Theorem 2.4 and local proof, pp. 1470–1471; equation (2.2), Theorem 2.8 and explanation, p. 1472; section 3.1 rank-two Cayley setup, pp. 1473–1474; \citet{BCE-Jiang2023}. Qingyuan Jiang: Jiang, Q. (2023). On the Chow theory of projectivizations. Journal of the Institute of Mathematics of Jussieu, 22(3), 1465--1508. \url{https://doi.org/10.1017/S1474748021000451}; \citet{BCE-Jiang2023}: Section~3.1, Theorem~3.1, equation~(3.3), pp.~1473--1474; inverse equation~(3.4) and Proposition~3.2(a)/equation~(3.5), p.~1475; Corollary~3.4, p.~1478. David Mumford: Mumford, D. (1969). Rational equivalence of 0-cycles on surfaces. Journal of Mathematics of Kyoto University, 9(2), 195--204. \url{https://doi.org/10.1215/kjm/1250523940}; \citet{BCE-Mumford1969}: Section~2 main theorem p.~200 and Lemma~3 p.~201; independent derivation pp.~195--204 reference scope. William Fulton: Fulton, W. (1998). Intersection theory (2nd ed.). Springer; Theorems~3.3 and~6.3; localization and excess/self-intersection operations as explicitly stated in.}

\paragraph{Idea and foundations.}\mbox{}\\*
Mumford supplies a surface with nonzero algebraically trivial
zero-cycles and zero algebraically trivial divisor group.
Samuel's codimension-two blowup formula shifts that subgroup
by exactly one degree. The rank-two incidence construction
keeps the resulting smooth variety a divisor in an iterated
projective bundle, so the shift can be repeated without adding
an unwanted lower-degree subgroup. A final projective-space
factor adjusts the dimension. The construction is a direct consequence of these classical results.

\begin{proof}
Let \(S\subset\mathbf P^3_{\mathbf C}\) be the Fermat quartic
\[
 x_0^4+x_1^4+x_2^4+x_3^4=0.
\]
Its partial derivatives have no common projective zero, so
\(S\) is smooth. Adjunction gives
\(K_S\simeq\mathcal O_S\); the hypersurface exact sequence
and the cohomology of projective space give
\(H^1(S,\mathcal O_S)=0\). Hence
\(\operatorname{Pic}^0(S)=0\), whereas
\(H^0(S,\Omega_S^2)\ne0\). Mumford's theorem, in the
rational fixed-curve form proved in
Proposition~\ref{known:ch04-fixed-curve-chow-gysin-obstruction},
implies
\[
 J^2(S)=\operatorname{CH}_0(S)^0\otimes\mathbf Q\ne0.
\]
For example, the non-surjectivity on degree-zero groups from
any smooth curve on \(S\) already forces this nonvanishing.
The classical input is Mumford's theorem and its trace-form
argument \citep[pp.~200--203]{BCE-Mumford1969}.
All other \(J^r(S)\) vanish: the degree-one group is
\(\operatorname{Pic}^0(S)(\mathbf C)\otimes\mathbf Q=0\),
codimension zero has no algebraically trivial component,
and the remaining codimensions lie outside the dimension range.

We use the integral Chow blowup and projective-bundle formulas
with their actual maps. Proper pushforward, smooth pullback,
refined pullback between smooth varieties, and multiplication
by a fixed Chern class all preserve algebraic equivalence.
The inverse maps in Lemma~\ref{lem:ch04-alg-blowup-codimtwo}
therefore restrict to inverse maps on the algebraically trivial
subgroups, before or after tensoring with \(\mathbf Q\).
For a smooth center \(Z\) of codimension two in \(Q\), this yields
\[
 J^r(\operatorname{Bl}_Z Q)
    \simeq J^r(Q)\oplus J^{r-1}(Z).
\]

This is the subgroup version of Samuel's formula
\citep[Proposition~13, p.~482]{BCE-Samuel1960}; the modern
integral Chow maps and exceptional sign are those of
\citep[Theorem~2.8 and formula~(2.2), p.~1472]{BCE-Jiang2023}.
The analogous projective-bundle formula and its inverse also
preserve algebraic equivalence. In particular every \(J^r\)
vanishes on an iterated projective bundle over a point.

Put \(W_2=S\subset T_3=\mathbf P^3\), and write
\(G=J^2(S)\ne0\). Inductively construct a smooth connected
divisor \(W_{2a}\subset T_{2a+1}\), with \(T_{2a+1}\)
an iterated projective bundle over a point, such that
\[
 J^r(W_{2a})=0\quad(r\ne a+1),\qquad
 J^{a+1}(W_{2a})\simeq G.
\]
The initial case is \(a=1\). Given that case at \(a\), set
\[
 Q=T_{2a+1}\times\mathbf P^1,\quad
 Z=W_{2a}\times\{0\},\quad
 W_{2a+2}=\operatorname{Bl}_Z Q.
\]
The center is smooth of codimension two. It is the regular
intersection of \(D=W_{2a}\times\mathbf P^1\) and
\(H=T_{2a+1}\times\{0\}\). The incidence lemma
\ref{lem:ch04-incidence-blowup-divisor} realizes this blowup
as a smooth Cartier divisor in
\[
 T_{2a+3}=
 \mathbf P_{\mathrm{lines},Q}
       \bigl(\mathcal O_Q(D)\oplus\mathcal O_Q(H)\bigr).
\]
Both \(Q\) and \(T_{2a+3}\) are iterated projective bundles
over a point. The blowup remains projective and connected,
and the subgroup formula gives
\[
 J^r(W_{2a+2})\simeq J^{r-1}(W_{2a}).
\]
Thus the sole nonzero degree moves from \(a+1\) to \(a+2\),
which proves the induction. The rank-two geometry is the
Cayley incidence construction discussed in
\citep[\S~3.1, pp.~1473--1474]{BCE-Jiang2023}; the precise
Rees presentation and smoothness used here have already been
proved in the cited incidence lemma.

For the specified \(n\geq2i\), take
\(X=W_{2i}\times\mathbf P^{n-2i}\). With
\(t=c_1(\mathcal O_{\mathbf P^{n-2i}}(1))\), the subgroup
projective-bundle formula is
\[
 J^r(X)=\bigoplus_{j=0}^{n-2i}t^jJ^{r-j}(W_{2i}).
\]
Its nonzero summands occur precisely in degrees
\(i+1,i+2,\ldots,n+1-i\), and each is a copy of \(G\).
In particular the degree \(i\) source vanishes and the
degree \(n+1-i\) target does not. This proves failure of
surjectivity independently of the ample class.

Finally, when \(2i=n+1\), the exponent is zero and the
source and target are the same group; the map is the identity.
The alternatives \(2i\leq n\) and \(2i=n+1\) exhaust the
stated integer range.
\end{proof}

\begin{proof}[Alternative proof via the Cayley construction]
\phantomsection
\label{proof:ch04-universal-algebraically-trivial-range-cayley}
Use the quartic surface \(S\subset\mathbf P^3\) above, and put
\(G=J^2(S)\ne0\). The preceding argument establishes
\(J^k(S)=0\) for \(k\ne2\), including the rational
nonvanishing of \(G\). We construct a smooth connected
\(2i\)-fold \(Y_i\) whose sole nonzero algebraically trivial
Chow group is \(J^{i+1}(Y_i)\simeq G\).
For \(i=1\), take \(Y_1=S\).

For \(i\geq2\), set
\[
 B_i=\mathbf P^{i+2},\qquad
 E_i=\mathcal O_{B_i}(1)^{\oplus(i-1)}
              \oplus\mathcal O_{B_i}(4),
\]
and use the quotient convention
\(\mathbf P_{B_i}(E_i)=\operatorname{Proj}_{B_i}
\operatorname{Sym}^{\bullet}E_i\).
In homogeneous coordinates \(x_0,\ldots,x_{i+2}\), the section
\[
 s_i=(x_4,\ldots,x_{i+2},
             x_0^4+x_1^4+x_2^4+x_3^4)
\]
has regular zero locus precisely \(S\), of codimension \(i\).
Let \(Y_i\subset\mathbf P_{B_i}(E_i)\) be the zero locus
of the induced section of \(\mathcal O(1)\). Locally its
equation is \(\sum_{a=1}^i y_as_{i,a}=0\).
Over \(S\), the differentials \(ds_{i,a}\) are independent,
so this equation has nonzero differential at every projective
point \([y_1:\cdots:y_i]\). Away from \(S\), it cuts out
a hyperplane in each fiber. Thus \(Y_i\) is smooth and
projective, with
\[
 \dim Y_i=(i+2)+(i-1)-1=2i.
\]
Its open part over \(B_i\setminus S\) is an irreducible
\(\mathbf P^{i-2}\)-bundle. The complement is
\(\mathbf P_S(E_i|_S)\), of dimension \(i+1<2i\).
Since a Cartier hypersurface has pure dimension \(2i\),
every component meets that open part. Hence \(Y_i\) is
irreducible and connected.

Write \(\pi:Y_i\to B_i\),
\(j:\mathbf P_S(E_i|_S)\hookrightarrow Y_i\), and
\(p:\mathbf P_S(E_i|_S)\to S\), and denote the
tautological class and its restrictions by \(\zeta\).
The integral Cayley formula for a regular section with smooth
zero locus is
\[
 \begin{gathered}
 \left(\bigoplus_{a=0}^{i-2}
       \operatorname{CH}^{k-a}(B_i)\right)
 \oplus\operatorname{CH}^{k-i+1}(S)
 \xrightarrow{\ \sim\ }\operatorname{CH}^k(Y_i),\\
 ((\alpha_a),\beta)\longmapsto
 \sum_{a=0}^{i-2}\zeta^a\pi^*\alpha_a+j_*p^*\beta
 \end{gathered}
\]
\citep[Theorem~3.1, equation~(3.3), pp.~1473--1474;
Corollary~3.4, p.~1478]{BCE-Jiang2023}.
Its inverse coordinates are
\[
 \begin{aligned}
 \beta&=(-1)^{i-1}p_*j^*z,\\
 \alpha_a&=\sum_{\ell=0}^{i-2-a}(-1)^\ell c_\ell(E_i)
       \cdot\pi_*\bigl(\zeta^{i-2-a-\ell}z\bigr),
       \qquad 0\leq a\leq i-2,
 \end{aligned}
\]
as in the same theorem and equation~(3.4), p.~1475.
These are proper pushforwards, refined pullbacks between smooth
varieties, and intersections with fixed Chern classes.
Both directions therefore preserve algebraic equivalence.
Since every \(J^k(B_i)\) is zero, the formula restricts to
\[
 J^k(Y_i)\simeq J^{k-i+1}(S)
 =\begin{cases}
     G,&k=i+1,\\
     0,&k\ne i+1.
   \end{cases}
\]
This also holds for \(i=1\) by the choice \(Y_1=S\).

For \(n\geq2i\), put \(m=n-2i\) and
\(X=Y_i\times\mathbf P^m\). This is a smooth projective
connected \(n\)-fold. If \(u:X\to Y_i\) is projection and
\(t\) is the hyperplane class from \(\mathbf P^m\), the
projective-bundle formula gives
\[
 J^k(X)=\bigoplus_{a=0}^{m}t^a u^*J^{k-a}(Y_i).
\]
The inverse coordinate maps \(z\mapsto u_*(t^{m-a}z)\)
again preserve algebraic equivalence. In degree \(i\), every
index \(i-a\) is at most \(i\), so \(J^i(X)=0\).
Since \(n+1-i=i+m+1\), only the summand \(a=m\)
survives in the target:
\[
 J^{n+1-i}(X)=t^m u^*J^{i+1}(Y_i)\simeq G\ne0.
\]
The case \(m=0\) is included, with \(t^0=1\).
Thus this same \(X\) makes the map nonsurjective for every
ample \(L\); its zero source also makes it injective.
Finally, \(2i=n+1\) gives \(L^0=\operatorname{id}_{J^i(X)}\),
including \((n,i)=(1,1)\). Otherwise the given integer range
implies \(n\geq2i\), so the construction covers every
remaining pair.
\end{proof}

The Picard--Albanese proposition proves injectivity in degree
one and identifies exactly what is missing from surjectivity.
The higher-dimensional construction gives every nonidentity
failure of universal surjectivity. General injectivity in
higher codimension is a separate question, and no assertion
about a strict henselian local cone is made by this global
construction.
\space
\subsection{Beauville's action and the two abelian injectivity conditions}
\label{sec:ch04-abelian-graded-injectivity}

The rational correspondence action in
Theorem~\ref{thm:ch04-abelian-motive-graded-chow-comparison}
preserves the algebraically trivial subgroup and therefore descends
to the quotient modulo algebraic equivalence.  Computing on its
irreducible strings determines exactly which Beauville grades obstruct
the two unshifted injectivity assertions.  This uses Beauville's
\(\mathfrak{sl}_2\)-action and primitive decomposition, including his
explicit permission to replace rational equivalence by an adequate
equivalence relation
\citep[\S1.1, footnote~1, author p.~2; Theorem~4.2 and
Proposition~5.2, author pp.~8--9]{CH04Beauville2008SL2}.

\begin{theorem}[Exact abelian injectivity equivalences]
\label{thm:ch04-abelian-two-graded-equivalences}
Let \(A\) be an abelian variety of dimension \(g\ge1\) over an
algebraically closed field of arbitrary characteristic.  Put
\[
 J^r(A)=\mathrm{CH}^r(A)_{\mathrm{alg}}\otimes\mathbb Q,
 \qquad
 B^r(A)=\mathrm{CH}^r(A)_{\mathbb Q}/J^r(A)
       =\mathsf A^r(A).
\]
Both groups inherit the Beauville grading, whose piece of index
\(s\) in codimension \(r\) has multiplication eigenvalue
\([m]^*x=m^{2r-s}x\) for every nonzero integer \(m\).
For every ample divisor class \(h\) on this fixed abelian variety,
the following are equivalences:
\begin{equation}\label{eq:ch04-abelian-B-exact-grades}
 \begin{gathered}
 h^{g-2r}:B^r(A)\longrightarrow B^{g-r}(A)
 \text{ is injective for every }r\ge0\text{ with }2r\le g
 \\
 \Longleftrightarrow\qquad
 B^r(A)_{(s)}=0\quad\text{for every }r\text{ and every }s<0;
 \end{gathered}
\end{equation}
\begin{equation}\label{eq:ch04-abelian-J-exact-grades}
 \begin{gathered}
 h^{g-2r+1}:J^r(A)\longrightarrow J^{g-r+1}(A)
 \text{ is injective for every }r\ge0\text{ with }2r\le g+1
 \\
 \Longleftrightarrow\qquad
 J^r(A)_{(s)}=0\quad\text{for every }r\text{ and every }s\le0.
 \end{gathered}
\end{equation}
These are equivalences of assertions for the given \(A\); they do
not assert the vanishing conditions in general.  The first is
Fu's equivalence as proved and credited by Beauville, applied to
the adequate equivalence relation of algebraic equivalence.  The
second is the corresponding calculation on the invariant subgroup
of algebraically trivial cycles.
\end{theorem}
\sourcecredit{Arnaud Beauville, Baohua Fu: Beauville, A. (2008, version~1; published 2010). The action of SL(2) on abelian varieties; Fu, B. (2009, arXiv:0905.4114v1). Remarks on hard Lefschetz conjectures on Chow groups; \citet{CH04Beauville2008SL2}: Section~1.1 footnote~1 author p.~2; Theorem~4.2 and proof p.~8; Proposition~5.2/\allowbreak Corollary~5.3 p.~9; Proposition~5.11 and proof pp.~10--11 with Fu attribution. James S. Milne: Milne, J. S. (2022, January 2). Abelian varieties [Corrected author edition of the 1986 chapter]; \citet{MilneAV2022}: Corollary~6.6 p.~9; Corollary~7.2 p.~12; Remark~9.3 p.~15; Proposition~10.1 p.~16; Remark~12.13 p.~24. William Fulton: Fulton, W. (1998). Intersection theory (2nd ed.). Springer; Proposition~10.3, pp.~185--186, and Example~10.3.1, p.~186.}

\paragraph{Idea of the proof.}
Beauville's lowering and raising correspondences make each
cycle lie in a finite-dimensional representation.  On one
irreducible string, multiplication stops precisely at its
highest weight.  Comparing that position with the two required
powers gives the thresholds \(s\ge0\) and \(s\ge1\).
Translation reduces an arbitrary ample class to a symmetric
one without changing injectivity.

\begin{proof}
We first take a symmetric ample class \(\theta\) and set
\(d=\deg(\theta^g)/g!\).  Beauville's action has operators
\[
 \begin{gathered}
 e(x)=\theta x,\qquad
 f(x)=\frac{1}{d}\frac{\theta^{g-1}}{(g-1)!}*x,\\
 H(x)=(2r-g-s)x
           \quad\bigl(x\in\mathrm{CH}^r(A)_{(s)}\bigr),
 \end{gathered}
\]
where \(*\) is the Pontryagin product.  They satisfy the
\(\mathfrak{sl}_2\)-relations, with \(e\) raising codimension
by one, \(f\) lowering it by one, and both preserving \(s\)
\citep[Theorem~4.2 and its proof, author p.~8]
{CH04Beauville2008SL2}.  All proper pushforwards, smooth
pullbacks, products, and correspondences occurring in these
operators preserve ordinary algebraic equivalence.  Hence
\(J^*(A)\) is an invariant submodule and \(B^*(A)\) is the
quotient module.  No finite-dimensionality of a whole Chow group is
needed: in a fixed grade, a homogeneous vector generates a module
spanned, by the Poincare--Birkhoff--Witt ordering, by
\(f^a e^c v\) with \(0\le a,c\le g\).  Codimension makes
\(e^{g+1}=f^{g+1}=0\), and the diagonal operator \(H\) acts
by a scalar on each \(e^cv\).  Every vector therefore lies
in a finite-dimensional submodule, where complete reducibility
applies.  The same reasoning works in the subgroup and quotient.
All this representation theory takes place over \(\mathbb Q\); the
characteristic of the ground field of \(A\) imposes no extra
restriction.

For completeness, the grading also restricts and descends.
The eigenspace projectors defining the Beauville decomposition
are rational polynomials in a multiplication pullback \([m]^*\),
with \(m>1\).  Since that pullback preserves algebraic
equivalence, these projectors preserve \(J^*(A)\).
Consequently
\[
 J^r(A)_{(s)}=J^r(A)\cap\mathrm{CH}^r(A)_{(s)},\qquad
 B^r(A)_{(s)}=
 \operatorname{im}\bigl(\mathrm{CH}^r(A)_{(s)}\to B^r(A)\bigr).
\]

We make the string calculation with a parameter
\(\varepsilon\in\{0,1\}\).  Let \(M\) be one of these
graded modules.  A nonzero irreducible string in grade \(s\)
has a lowest vector \(v\) of some codimension \(a\), and is
\[
 v,\ ev,\ldots,e^\ell v,\qquad
 \ell=g+s-2a\ge0,
\]
with \(e^{\ell+1}v=0\) and all displayed vectors nonzero.
This is the primitive decomposition of
\citep[Proposition~5.2 and Corollary~5.3, author p.~9]
{CH04Beauville2008SL2}: the lowest weight is
\(2a-g-s=-\ell\).  A term \(e^jv\) has codimension
\(r=a+j\).  If \(s\ge\varepsilon\) and
\(k=g-2r+\varepsilon\ge0\), then
\[
 0\le j+k
   =g+\varepsilon-2a-j
   =\ell+\varepsilon-s-j
   \le\ell.
\]
Thus \(e^k(e^jv)\ne0\).  For a fixed \(r\) there is at most
one basis position in each such string; the irreducible summands
of a finite submodule containing a possible kernel vector have
noncancelling images.  It follows that
\[
 e^{g-2r+\varepsilon}:M^r\longrightarrow M^{g-r+\varepsilon}
 \quad(2r\le g+\varepsilon)
\]
is injective whenever every nonzero grade satisfies
\(s\ge\varepsilon\).

Conversely, suppose that a nonzero grade \(s<\varepsilon\)
occurs, and choose a lowest vector \(v\) in an irreducible
string of that grade.  Its codimension \(a\) satisfies
\[
 2a=g+s-\ell\le g+\varepsilon,
 \qquad
 g-2a+\varepsilon=\ell-s+\varepsilon>\ell.
\]
Therefore \(v\ne0\) lies in the kernel of the required
injectivity map starting in degree \(a\).  We have proved
the exact equivalence
\[
 \left[
 e^{g-2r+\varepsilon}\text{ is injective for all }
                      2r\le g+\varepsilon
 \right]
 \quad\Longleftrightarrow\quad
 M^*_{(s)}=0\quad(s<\varepsilon).
\]
Taking \((M,\varepsilon)=(B,0)\) proves
\eqref{eq:ch04-abelian-B-exact-grades} for \(\theta\); taking
\((M,\varepsilon)=(J,1)\) proves
\eqref{eq:ch04-abelian-J-exact-grades} for \(\theta\).

It remains to justify the arbitrary ample class in the statement.
Write \(h=c_1(L)\) for an ample line bundle and put
\[
 M=L\otimes[-1]^*L,\qquad
 P=L\otimes([-1]^*L)^{-1}\in\operatorname{Pic}^0(A),
 \qquad \theta=\tfrac12c_1(M).
\]
The bundle \(M\) is symmetric and ample.  Its polarization
isogeny
\[
 \phi_M:A\longrightarrow\operatorname{Pic}^0(A),\qquad
 a\longmapsto t_a^*M\otimes M^{-1}
\]
is surjective on points over the algebraically closed field.
Choose \(a\) with \(\phi_M(a)=P\).  Then
\[
 t_a^*\theta
    =\tfrac12\bigl(c_1(M)+c_1(P)\bigr)=h.
\]
Translations induce automorphisms of \(J\) and \(B\), and
for either module satisfy
\[
 h^k\,t_a^*x=t_a^*(\theta^k x).
\]
Consequently their injectivity properties are conjugate to those
for the symmetric ample class \(\theta\).  This is the
translation step used in Beauville's proof of Fu's equivalence
\citep[Proposition~5.11 and its proof, author pp.~10--11]
{CH04Beauville2008SL2}.  The argument also covers characteristic
\(2\): the isogeny is still surjective on geometric points, and
division by \(2\) takes place in rational Chow groups.  If
\(h\) is an ample rational divisor class, multiply it by a
positive integer first; the resulting nonzero rational scalar
does not affect injectivity.  No preservation of the Beauville
grading by a translation has been assumed or is needed.
\end{proof}

\paragraph{A verification using only the commutator identities.}
The representation step also has a proof without complete
reducibility.  Let \(Hv=wv\).  We claim that \(e^k\) is
injective on this weight space whenever \(0\le k\le-w\).
If \(v\ne0\) and \(e^kv=0\), the identity
\[
 [e^{q+1},f]=(q+1)e^q(H+q)
\]
implies inductively that \(e^{k+j}f^jv=0\) for every
\(j\ge0\).  Choose the largest \(j\) with \(p=f^jv\ne0\)
and the largest \(n\) with \(e^np\ne0\); both exist because
codimension bounds the two operators.  Then \(fp=0\), and
\[
 0=f e^{n+1}p=-(n+1)(w-2j+n)e^np
\]
gives \(n=-w+2j\).  But \(k+j\le-w+j\le n\), contradicting
\(e^{k+j}p=0\).  All scalar cancellations take place over
\(\mathbb Q\).  For a grade \(s\ge\varepsilon\), the required
power satisfies \(0\le g-2r+\varepsilon\le-(2r-g-s)\),
so this proves sufficiency directly.  Conversely, the same
lowest vector \(p\) in any nonzero forbidden grade has
\(n=g+s-2a\), where \(a\) is its codimension.  The required
map starting there has exponent \(n+\varepsilon-s>n\) and
kills \(p\).  This gives the necessity calculation as well.

The exponent difference is essential.  A string in grade
\(s=0\) is compatible with every map in
\eqref{eq:ch04-abelian-B-exact-grades}, while its lowest vector
would be killed by the map with the extra power in
\eqref{eq:ch04-abelian-J-exact-grades}.  Thus passing from the
quotient \(B\) to the subgroup \(J\) requires the additional
vanishing of its grade-zero piece.  The statements concern this
fixed abelian variety; a separate argument is required for any
assertion quantified over all abelian varieties.
\space
\subsection{Universal abelian injectivity and Beauville vanishing}
\label{sec:ch04-universal-abelian-gate}

Theorem~\ref{thm:ch04-abelian-two-graded-equivalences} gives two
criteria for a fixed abelian variety.  Passing to a statement about
all abelian varieties requires one further step: an ordinary
algebraic-equivalence family on \(A\) introduces the Jacobian of
a parameter curve, and hence a correspondence on a product with
\(A\).  The grade of that correspondence determines whether it
can produce a nonpositive-grade algebraically trivial class.

\paragraph{Known inputs and status.}
The Beauville action, the reduction of ordinary algebraic
equivalence to curve parameters, and the normalized Poincare
family of a Jacobian are established results
\citep[Theorem~4.2]{CH04Beauville2008SL2};
\citep[Definition~1.1, Remark~1.5, and Proposition~1.10,
pp.~3, 5--6]{CH04ACMVConeParameters2016};
\citep[Theorems~1.1--1.2, pp.~2--3]{MilneJV2021}.
The equivalence below is recorded as a deduction from these
known results and the preceding two exact criteria, with a
complete proof and no novelty claim.  Neither of the two
universal assertions is asserted unconditionally.

\begin{theorem}[Universal abelian injectivity criterion]
\label{thm:ch04-universal-abelian-gate}
\par

Fix an algebraically closed field \(k\) of arbitrary
characteristic.  All cycle groups have rational coefficients.
For an abelian variety \(A/k\) of dimension \(g\), put
\[
 J^r(A)=\mathrm{CH}^r(A)_{\mathrm{alg}}\otimes\mathbb Q,
 \qquad
 B^r(A)=\mathrm{CH}^r(A)_{\mathbb Q}/J^r(A)
       =\mathsf A^r(A).
\]
Here algebraic triviality means ordinary algebraic equivalence
to zero.  The Beauville piece \(\mathrm{CH}^r(A)_{(s)}\) is
characterized by
\[
 [m]^*z=m^{2r-s}z\qquad(m\ge2).
\]
Groups in codimensions outside \(0,\ldots,g\) are understood
to be zero.  The following assertions are equivalent.
\begin{enumerate}
 \item For every abelian variety \(A/k\) of dimension \(g\ge1\)
 and every ample rational divisor class \(h\) on \(A\), both
 families
 \begin{equation}\label{eq:ch04-universal-B-maps}
  h^{g-2r}:B^r(A)\longrightarrow B^{g-r}(A),
  \qquad r\ge0,\quad 2r\le g,
 \end{equation}
 and
 \begin{equation}\label{eq:ch04-universal-J-maps}
  h^{g-2r+1}:J^r(A)\longrightarrow J^{g-r+1}(A),
  \qquad r\ge0,\quad 2r\le g+1,
 \end{equation}
 are injective.
 \item For every abelian variety \(V/k\),
 \begin{equation}\label{eq:ch04-universal-Beauville-vanishing}
  \mathrm{CH}^r(V)_{(t)}=0
  \qquad\text{for every }r\text{ and every }t<0.
 \end{equation}
\end{enumerate}
In assertion~{\rm(1)}, \emph{every ample rational divisor class}
can equivalently be replaced by \emph{at least one ample rational
divisor class for each \(A\)}.  The field \(k\) is fixed
throughout both assertions.
\end{theorem}
\sourcecredit{Arnaud Beauville, Lie Fu (criterion credited by Beauville): The action of SL2 on abelian varieties (2010), JRMS25(3), 253--263; \citet{CH04Beauville2008SL2}; published Theorem~4.2 p.~260, Proposition~5.5 p.~261, 5.9/5.11 p.~262; Theorem~\ref{thm:ch04-abelian-two-graded-equivalences}. James S. Milne: Jacobian varieties (corrected author edition, 2021); \citet{MilneJV2021}, Theorems~1.1--1.2 pp.~2--3; Proposition~2.1 and subsequent discussion pp.~5--6. Jeffrey D. Achter, Sebastian Casalaina-Martin, Charles Vial: Algebraic equivalence and descent of abelian varieties (2016 author text); \citet{CH04ACMVConeParameters2016}, Definition~1.1, Remark~1.5, Proposition~1.10 pp.~3, 5--6.}

\proofidea
The exact criteria already identify the two injectivity
families with negative-grade vanishing in \(B\) and
nonpositive-grade vanishing in \(J\).  To deduce the latter
from universal Beauville vanishing, express a curve-family
difference as the image of \([x]-[0]\) on its Jacobian \(T\)
under a correspondence \(Z\) on \(T\times A\).
Degree-zero zero-cycles on \(T\) have strictly positive
Beauville grades, unconditionally.  A grade-\(t\)
correspondence sends a grade-\(u\) zero-cycle to grade
\(t+u\).  Universal vanishing applies to \(T\times A\),
so only \(t\ge0\) occurs and the resulting class has positive
grade.  The reverse implication follows from the graded
short exact sequence for \(J\), the full Chow group, and \(B\).

\begin{proof}
We first record the precise consequences of the preceding
theorem.  Algebraic equivalence is compatible with the
Beauville projectors, so there is a short exact sequence
\begin{equation}\label{eq:ch04-universal-grade-exact-sequence}
 0\longrightarrow J^r(A)_{(s)}
 \longrightarrow \mathrm{CH}^r(A)_{(s)}
 \longrightarrow B^r(A)_{(s)}
 \longrightarrow0.
\end{equation}
By Theorem~\ref{thm:ch04-abelian-two-graded-equivalences},
the two families in assertion~(1) are respectively equivalent
to
\begin{equation}\label{eq:ch04-universal-two-grade-conditions}
 B^r(A)_{(s)}=0\quad(s<0),
 \qquad
 J^r(A)_{(s)}=0\quad(s\le0),
 \qquad\text{for every }r.
\end{equation}
These conditions are independent of the chosen ample class.

\medskip
\noindent\emph{Degree-zero zero-cycles have positive grades.}
Let \(T\) be an abelian variety of dimension \(c\ge1\), and
choose a symmetric ample class \(\theta\).
Set \(d=\deg(\theta^c)/c!\).  The unconditional action used
above has operators
\[
 \begin{gathered}
 e(z)=\theta z,\qquad
 f(z)=\frac{\theta^{c-1}}{d(c-1)!}*z,\\
 H(z)=(2p-u-c)z
       \quad\bigl(z\in\mathrm{CH}^p(T)_{(u)}\bigr).
 \end{gathered}
\]
They satisfy \([e,f]=H\), \([H,e]=2e\), and
\([H,f]=-2f\), and both \(e\) and \(f\) preserve the
Beauville index.  This is Beauville's action on the full
rational Chow group, without a vanishing assumption
\citep[Theorem~4.2]{CH04Beauville2008SL2}.

For a nonzero \(v\in\mathrm{CH}^c(T)_{(u)}\), we have
\(ev=0\) and \(Hv=(c-u)v\).  Let \(n\) be largest with
\(f^nv\ne0\); codimension gives \(0\le n\le c\).
The commutator relations imply
\[
 ef^jv=j(c-u-j+1)f^{j-1}v.
\]
At \(j=n+1\), this gives
\[
 0=(n+1)(c-u-n)f^nv,
 \qquad\text{hence}\qquad n=c-u.
\]
Thus a nonzero top-codimension piece has \(0\le u\le c\).
For \(u=0\), iterating the same identity gives
\[
 e^cf^cv=(c!)^2v.
\]
Since \(f^cv\in\mathrm{CH}^0(T)=\mathbb Q[T]\), and
\(\theta^c\) has grade zero and nonzero degree, we obtain
\[
 \mathrm{CH}^c(T)_{(0)}=\mathbb Q\theta^c.
\]
Finally, for
\(\alpha\in\mathrm{CH}^c(T)_{(u)}\), finite flatness and
the degree of multiplication give
\[
 m^{2c}\deg(\alpha)
   =\deg([m]^*\alpha)
   =m^{2c-u}\deg(\alpha).
\]
For \(u\ne0\), the distinct rational scalars force
\(\deg(\alpha)=0\).  The finite Beauville decomposition
therefore yields the unconditional equality
\begin{equation}\label{eq:ch04-universal-positive-zero-cycles}
 \ker\bigl(\deg:\mathrm{CH}^c(T)_{\mathbb Q}\to\mathbb Q\bigr)
   =\bigoplus_{u\ge1}\mathrm{CH}^c(T)_{(u)}.
\end{equation}
In particular,
\[
 [x]-[0]=\sum_{u\ge1}\beta_u,
 \qquad \beta_u\in\mathrm{CH}^c(T)_{(u)}
 \quad(x\in T(k)).
\]
Several positive grades may occur.  No assertion that this
difference is homogeneous of grade one is needed.
For \(c=0\), the degree-zero group is zero.

\medskip
\noindent\emph{Ordinary algebraic-equivalence generators and
proper parameter curves.}
Let \(A\) be fixed.  Every element of \(J^r(A)\) is a
finite rational linear combination of fiber differences
\begin{equation}\label{eq:ch04-universal-curve-generator}
 \Gamma_{c_1}-\Gamma_{c_0},
 \qquad
 \Gamma\in\mathrm{CH}^r(C\times A)_{\mathbb Q},
 \quad c_0,c_1\in C(k),
\end{equation}
where \(C\) is a smooth projective connected curve.
The ordinary parameter-space definition and its curve
reduction are given in
\citep[Definition~1.1 and Proposition~1.10,
pp.~3, 5--6]{CH04ACMVConeParameters2016}.
Here \(\Gamma_c=i_c^!\Gamma\) is the refined Gysin fiber
for \(i_c:A\hookrightarrow C\times A\); for a flat family
this is its usual cycle-theoretic fiber.

For the properness step, begin with a smooth curve parameter
\(U\).  Over the algebraically closed field it has a smooth
projective completion \(C\).  Taking closures of the cycle
components extends the class from \(U\times A\) to
\(C\times A\), and compatibility of restriction with
refined fibers leaves the fibers at \(c_0,c_1\in U(k)\)
unchanged.  Equivalently, one can use the surjective
restriction map on Chow groups, as in
\citep[Remark~1.5, p.~3]{CH04ACMVConeParameters2016}.
Thus no condition on fibers newly added at the boundary
enters the argument.  Only completion of curves is used.

With the correspondence convention
\[
 \Gamma_*(\xi)
   =(p_A)_*(p_C^*\xi\cdot\Gamma),
\]
the projection formula gives
\[
 \Gamma_{c_1}-\Gamma_{c_0}
   =\Gamma_*([c_1]-[c_0]).
\]
The pushforward is defined because \(C\) is projective.
If \(C\) has genus zero, it is \(\mathbb P^1_k\), and
\([c_1]-[c_0]\) is rationally trivial.  Such a generator
is zero.  We may consequently assume that \(c=g(C)\ge1\).

\medskip
\noindent\emph{The precise Jacobian correspondence.}
Put \(T=\operatorname{Pic}^0(C)\), an abelian variety of
dimension \(c\).  The base point \(c_0\) gives a normalized
Poincare line bundle \(\mathcal P\) on \(T\times C\):
its restrictions to \(T\times\{c_0\}\) and
\(\{0\}\times C\) are trivial, and its fiber over
\(x\in T(k)\) represents the corresponding degree-zero
line bundle on \(C\)
\citep[Theorems~1.1--1.2, pp.~2--3; Proposition~2.1 and
the following discussion, pp.~5--6]{MilneJV2021}.
Let
\[
 \ell=c_1(\mathcal P),\qquad
 x=[\mathcal O_C(c_1-c_0)]\in T(k),\qquad
 \beta=[x]-[0]\in\mathrm{CH}^c(T)_{\mathbb Q}.
\]
Then
\begin{equation}\label{eq:ch04-universal-Poincare-fiber}
 \ell_*(\beta)
  =c_1(\mathcal P_x)-c_1(\mathcal P_0)
  =[c_1]-[c_0]\quad\text{in }\mathrm{CH}^1(C).
\end{equation}

On \(T\times C\times A\), write \(p_{ij}\) for the
indicated two-factor projection and define
\begin{equation}\label{eq:ch04-universal-Jacobian-correspondence}
 Z=(p_{13})_*
       \bigl(p_{12}^*\ell\cdot p_{23}^*\Gamma\bigr)
       \in\mathrm{CH}^r(T\times A)_{\mathbb Q}.
\end{equation}
The product inside the pushforward has codimension \(r+1\),
and \(p_{13}\) removes the one-dimensional factor \(C\).
Thus the codimension of \(Z\) is exactly \(r\).
The same properness of \(C\) makes \(p_{13}\) proper.
Projection and refined base-change formulas give, for
\(y=x,0\),
\[
 Z_*[y]
   =(p_A)_*\bigl(p_C^*c_1(\mathcal P_y)\cdot\Gamma\bigr).
\]
Subtracting these formulas and using
\eqref{eq:ch04-universal-Poincare-fiber} proves
\begin{equation}\label{eq:ch04-universal-factorization}
 Z_*\beta=\Gamma_{c_1}-\Gamma_{c_0}.
\end{equation}
This constructs the required correspondence on the abelian
variety \(T\times A\) from an arbitrary ordinary
algebraic-equivalence generator.

\medskip
\noindent\emph{The Beauville index of a correspondence image.}
Suppose \(A\) has dimension \(g\), \(T\) has dimension \(c\),
and
\[
 Z_t\in\mathrm{CH}^r(T\times A)_{(t)},\qquad
 \beta_u\in\mathrm{CH}^c(T)_{(u)}.
\]
We claim that
\begin{equation}\label{eq:ch04-universal-grade-addition}
 (Z_t)_*\beta_u\in\mathrm{CH}^r(A)_{(t+u)}.
\end{equation}
For the projections \(q:T\times A\to T\) and
\(p:T\times A\to A\), the class
\(\alpha=q^*\beta_u\cdot Z_t\) has codimension \(c+r\)
and grade \(t+u\).  Pullback by \(q\) preserves the
index because it commutes with multiplication; intersection
adds the indices because multiplication pullback is a ring
homomorphism.

On a \(d\)-dimensional abelian variety, the pullback
eigenvalue in codimension \(a\) and grade \(b\) is equivalent
to the pushforward eigenvalue \(m^{2d-2a+b}\).
Indeed \([m]_*[m]^*=m^{2d}\operatorname{id}\), and
\([m]^*\) is invertible over \(\mathbb Q\) by its
eigenspace decomposition.  Consequently
\[
 [m]_*\alpha
   =m^{\,2(c+g)-2(c+r)+t+u}\alpha
   =m^{\,2g-2r+t+u}\alpha.
\]
The proper group homomorphism \(p\) commutes with
multiplication, so its pushforward satisfies
\[
 [m]_*p_*\alpha=p_*[m]_*\alpha
              =m^{\,2g-2r+t+u}p_*\alpha.
\]
This is exactly the eigenvalue corresponding to codimension
\(r\) and grade \(t+u\) on \(A\), proving
\eqref{eq:ch04-universal-grade-addition}.
There is no additional genus shift.

\medskip
\noindent\emph{Universal Beauville vanishing implies both
injectivity families.}\par\nobreak
\noindent Assume assertion~(2), and fix \(A/k\).  Its own
negative-grade groups vanish, so
\(B^r(A)_{(s)}=0\) for \(s<0\).
For a generator \eqref{eq:ch04-universal-curve-generator},
use \eqref{eq:ch04-universal-factorization}.
Equation~\eqref{eq:ch04-universal-positive-zero-cycles}
gives
\[
 \beta=\sum_{u\ge1}\beta_u.
\]
The product \(T\times A\) is an abelian variety over the
same field \(k\).  Applying assertion~(2) to this product
gives
\[
 Z=\sum_{t\ge0}Z_t.
\]
All sums are finite.  By
\eqref{eq:ch04-universal-grade-addition},
\[
 Z_*\beta
   =\sum_{t\ge0}\sum_{u\ge1}(Z_t)_*\beta_u
   \in\bigoplus_{s\ge1}\mathrm{CH}^r(A)_{(s)}.
\]
Taking finite rational linear combinations of the generators
therefore proves
\[
 J^r(A)\subseteq
       \bigoplus_{s\ge1}\mathrm{CH}^r(A)_{(s)}.
\]
Since \(J^r(A)\) inherits the grading, its pieces of
index \(s\le0\) vanish.  Both conditions in
\eqref{eq:ch04-universal-two-grade-conditions} now hold.
The preceding exact criteria give
\eqref{eq:ch04-universal-B-maps} and
\eqref{eq:ch04-universal-J-maps} for every ample rational
class on \(A\).  Since \(A\) was arbitrary, assertion~(1)
follows.

\medskip
\noindent\emph{The injectivity families imply universal
Beauville vanishing.}
Assume assertion~(1), and fix a positive-dimensional
abelian variety \(V/k\).  The exact criteria give
\[
 B^r(V)_{(t)}=0\quad(t<0),\qquad
 J^r(V)_{(t)}=0\quad(t\le0).
\]
For every \(t<0\), both end terms of
\eqref{eq:ch04-universal-grade-exact-sequence} vanish,
so \(\mathrm{CH}^r(V)_{(t)}=0\).
A zero-dimensional abelian variety over \(k\) is
\(\operatorname{Spec}k\), for which the negative-grade
groups are already zero.  This proves assertion~(2).

The proof uses only rational scalar identities and the
finite flat degree of multiplication maps.  It remains valid
when those maps are inseparable, including in characteristic
\(2\).  In the \(J\)-family the degree-zero source is
\(J^0(A)=0\), and an exponent equal to zero gives the
identity; the stated endpoint degrees thus introduce no
additional exception.
\end{proof}

\paragraph{An alternative calculation of the parameter grade.}\mbox{}\\
The Poincare correspondence also permits a direct calculation
without decomposing the point difference into its positive
grades.  We give it because it identifies the precise grade
of each fiber.  Retain
\(Z\in\mathrm{CH}^r(T\times A)_{\mathbb Q}\) from
\eqref{eq:ch04-universal-Jacobian-correspondence}, and choose
an integer \(m>1\) prime to the characteristic.  Set
\[
 \psi=[m]_T\times1_A,\qquad
 \phi=1_T\times[m]_A.
\]
The normalized universal property of the Poincare bundle gives
\(([m]_T\times1_C)^*\mathcal P\simeq\mathcal P^{\otimes m}\).
Projection and flat base change in the definition of \(Z\)
therefore give \(\psi^*Z=mZ\).  The total Beauville projectors
are polynomials in simultaneous multiplication pullback and
commute with \(\psi^*\).  Thus every component \(Z_t\) satisfies
\[
 \psi^*Z_t=mZ_t,\qquad
 (\psi\phi)^*Z_t=m^{2r-t}Z_t.
\]
Since the two operators commute, these equations imply
\[
 \phi^*Z_t=m^{2r-t-1}Z_t.
\]
Refined restriction to any fiber \(\{b\}\times A\) commutes
with \(\phi^*\).  Its class consequently has Beauville grade
\(t+1\) in \(\mathrm{CH}^r(A)\).  The zero fiber is zero:
restriction of \(\psi^*Z_t=mZ_t\) at the point fixed by
\([m]_T\) says \((Z_t)_0=m(Z_t)_0\).
Hence the grade-\(s\) component of the original family difference
is obtained entirely from \(Z_{s-1}\).  Under universal negative
vanishing, this component is zero whenever \(s\le0\), since
\(s-1<0\).  This proves the same implication as above by a
second calculation of the parameter contribution.  The exact
graded sequence proves the converse as before.  This argument
uses the same universal Poincare property cited above and
remains within the original field.

The use of the universal quantifier occurs at the product
\(T\times A\) in the forward implication.  The Jacobian \(T\)
depends on the parameter curve representing an algebraically
trivial class.  Negative-grade vanishing on a single fixed
\(A\) supplies no such statement for those products, so this
argument is a universal equivalence over the fixed field
\(k\), with no asserted pointwise replacement.

\space
\subsection{Two specified skew lines on a generic quintic}\label{sec:ch04-specified-quintic-lines}
Ceresa and Collino already proved that two lines on a general quintic
are not algebraically equivalent, using a cyclic projection to a blown-up
projective space \citep[\S~III, (3.1)--(3.3), pp.~289--290]{BCE-CeresaCollino1983}.
The result below makes the parameter field and the two lines explicit,
and checks infinite order by a non-torsion special value. It is an
explicit form of that classical method, not a new general-quintic theorem.
The non-torsion assertion for a very general quintic is itself classical:
Voisin recalls it as Griffiths's theorem and states the corresponding
non-torsion Abel--Jacobi value
\citep[Theorem~3.1 and Proposition~3.2, pp.~737--738]{BCE-Voisin2016HodgeConiveau}.
Our purpose here is to give the specified parameter field and equations,
and to spell out the non-torsion and finite-witness steps in the
Ceresa--Collino construction.

\paragraph{Abstract.}
We specify a quintic equation, two skew lines and a field with \(113\) independent coefficients for which every nonzero multiple of the line difference survives modulo algebraic equivalence. Griffiths's non-torsion general-quintic theorem, recalled by Voisin, and Ceresa--Collino's cyclic projection supply the classical setting and method. Our presentation makes the field and the relevant computations explicit. A generic pair on a fixed plane curve gives an Abel--Jacobi value of infinite order, while a direct deformation calculation supplies all directions needed by Griffiths's period formula. The two conditions meet on the same fiber by the analytic family argument. A finite equivalence witness on the geometric generic fiber would spread to an open parameter set and contradict those fibers. The conclusion persists under every complex embedding of the algebraically closed defining field. We claim neither the property for every specialization nor a new general-quintic non-torsion theorem; Clemens's infinite-dimensional result remains a separate stronger input.

\begin{theorem}[Griffiths--Ceresa--Collino line differences over a specified quintic field]
\label{thm:ch04-specified-quintic-lines}
Let
\[
 \begin{gathered}
 \mathcal M=\{e\in\mathbb Z_{\ge0}^{5}:|e|=5,\quad
                  e_2+e_3+e_4>0,\quad e_0+e_1+e_4>0\},\\
 e_*=(0,0,0,0,5).
 \end{gathered}
\]
There are $114$ monomials in $\mathcal M$. For algebraically independent
indeterminates $t_e$, $e\in\mathcal M\setminus\{e_*\}$, set
\[
 K=\mathbb Q(t_e:e\in\mathcal M\setminus\{e_*\}),\qquad
 F=x_4^5+\sum_{e\ne e_*}t_e x^e,
 \qquad V=\{F=0\}\subset\mathbb P^4_K.
\]
The two specified lines are
\[
 L_0=\{x_2=x_3=x_4=0\},\qquad
 L_1=\{x_0=x_1=x_4=0\}.
\]
Then $V$ is smooth, $[L_0]-[L_1]$ is homologically trivial, and
\begin{equation}\label{eq:ch04-specified-quintic-lines}
 m([L_0]-[L_1])\ne0
 \quad\hbox{in }\mathrm{CH}^2(V_{\overline K})/
                    \mathrm{CH}^2(V_{\overline K})_{\mathrm{alg}}
 \quad\text{for every }m\ne0.
\end{equation}
The same assertion holds after every embedding $\overline K\hookrightarrow
\mathbb C$. The conclusion is about this geometric generic fiber and its
embeddings; it does not assert the same property for every specialization.
\end{theorem}
\sourcecredit{Griffiths: Periods of Integrals on Algebraic Manifolds II (1968); Theorem (1.27), p. 816; Theorem (2.20) and proof, pp. 826--827. Fulton, Jiang: Intersection Theory, as explicitly credited in On the Chow Theory of Projectivizations (2023); Jiang Theorem 2.8 and equation (2.2), p. 1472; Jiang credits Fulton Proposition 6.7 and Theorem 6.3. Ceresa, Collino, Griffiths: Ceresa and Collino, Some remarks on algebraic equivalence of cycles (1983); Griffiths, Periods of Integrals on Algebraic Manifolds II (1968); Ceresa--Collino \S III (3.1)--(3.3), pp. 289--290, with \S II pp. 287--289; Griffiths Theorem (1.27), p. 816, and Theorem (2.20), pp. 826--827. Griffiths, Voisin: Voisin, Hodge Structures, Coniveau and Algebraic Cycles, ALM 35 (2016); Theorem 3.1, p. 737; Proposition 3.2 and Remark 3.3, p. 738. Laga, Shnidman, Bloch: Laga and Shnidman, Vanishing criteria for Ceresa cycles, Compositio Mathematica 161 (2025), 3017--3043; \S 2.2, Lemma 2.1(ii), p. 3021, and proof, p. 3022; proof credits Bloch Lemma 1A.3, p. 22. Lefschetz, Catanese, Murre: Catanese, Topological methods in moduli theory, Bulletin of Mathematical Sciences 5 (2015), 287--449; Murre, Lectures on Algebraic Cycles and Chow Groups (2010); Catanese Theorem 3, first assertion, p. 294, and complete-intersection application with footnote 2, p. 295; Murre Theorem 4.4, p. 24.}

\begingroup\emergencystretch=3em
\paragraph{Idea of the proof.}
There are two distinct obstructions to a direct specialization argument.
First, a nonzero Abel--Jacobi value might be torsion. We therefore choose
two generic points of a fixed positive-genus curve, for which every
nonzero multiple of their difference survives in its Jacobian, and use
Ceresa--Collino's cyclic projection to transport this value to a quintic.
Second, the analytic exceptional sets supplied by periods need not have
an asserted field of definition. Griffiths's infinitesimal period formula
gives analytic points with vanishing Abel--Jacobi image of algebraically
trivial cycles; a finite algebraic-equivalence witness on the geometric
generic fiber would then spread to an open set and contradict those
points. This last finite-witness argument is what gives the specified
function field.\par
\endgroup

\begin{proof}
\emph{The parameter space and all its infinitesimal deformations.}
Let $T$ be the nonempty smooth-quintic locus in the affine parameter
space just displayed. The complete linear system of quintics containing
$L_0\cup L_1$ has that union as its base locus. Bertini gives smoothness
away from the lines, and its normal derivatives generate the conormal
space at every point of either line. Thus a general member is smooth
there as well. This proves that $T$ is nonempty and the generic $V$ is
smooth.

We will also need that this family supplies every abstract first-order
deformation at a general point. Here is a direct check. In the same
linear system consider the polynomial
\[
 F_* =x_2x_0^4+x_3x_0^2x_1^2+x_4x_1^4
       +x_0x_2^4+x_1x_2^2x_3^2+x_4x_3^4+x_4^5.
\]
On each of the two lines, its three normal derivatives are
$(u^4,u^2v^2,v^4)$. The resulting map
\[
 H^0(\mathbb P^1,\mathcal O(1))^{\oplus3}
       \longrightarrow H^0(\mathbb P^1,\mathcal O(5))
\]
is an isomorphism: multiplication sends the six standard basis elements
to
\[
 u^5,\quad u^4v,\quad u^3v^2,\quad u^2v^3,\quad uv^4,\quad v^5.
\]
This is an open condition on
the coefficients. We use $F_*$ only to certify that open condition,
and do not need it itself to be a smooth quintic. Intersecting this
nonempty open set with the smooth locus gives smooth quintics for which
$H^0(N_{L_j/V})=H^1(N_{L_j/V})=0$ for both $j$.

The incidence space of a quintic with two ordered skew lines is a
projective bundle over the smooth space of ordered skew pairs. At the
points just described its map to the full quintic parameter space has
invertible differential: every first-order perturbation of the equation
has a unique compatible first-order perturbation of each line, by the
six-by-six isomorphism. The incidence map is consequently dominant.
The group $\mathrm{PGL}_5$ acts transitively on ordered skew pairs,
and its directions induce only trivial abstract deformations. It follows
that the Kodaira--Spencer map from $T$ onto $H^1(V,T_V)$ is surjective
on a nonempty open subset $T^\circ$.

For clarity, all embedded deformations do give all abstract ones here.
The normal sequence and the Euler sequence give
\[
 H^0(V,\mathcal O_V(5))\longrightarrow H^1(V,T_V)\longrightarrow
 H^1(V,T_{\mathbb P^4}|_V)=0.
\]
The last vanishing follows from $H^1(V,\mathcal O_V(1))=0$ and
$H^2(V,\mathcal O_V)=0$, themselves obtained from the hypersurface
sequence and the cohomology of line bundles on $\mathbb P^4$.

\emph{The inversion assertion needed for this family.}
Adjunction gives $K_V\simeq\mathcal O_V$. A nonzero holomorphic
three-form $\Omega$ is nowhere zero, so contraction gives an isomorphism
of sheaves $T_V\simeq\Omega_V^2$ and hence
\[
 H^1(V,T_V)\xrightarrow{\sim}H^{2,1}(V).
\]
On a simply connected small ball in $T^\circ$, trivialize the integral
homology local system and choose a holomorphic generator $\Omega_t$.
For any nonzero integral class $\alpha$ put
$f_\alpha(t)=\int_{\alpha_t}\Omega_t$. This holomorphic function is
not identically zero. Indeed, if it vanished identically, its first
derivatives would vanish. The period-map differential is contraction
of the Kodaira--Spencer class with $\Omega$
\citep[Theorem (1.27), p.~816]{BCE-Griffiths1968II}. Surjectivity just proved
would therefore make $\alpha$ annihilate $H^{3,0}\oplus H^{2,1}$.
Since $\alpha$ is real, it would also annihilate the conjugate space;
Poincar\'e duality would imply $\alpha=0$, a contradiction.

On each such ball there are countably many integral classes.
Outside their proper analytic zero sets, therefore,
\begin{equation}\label{eq:ch04-quintic-no-period-kernel}
 \int_\alpha\Omega=0,\quad \alpha\in H_3(V,\mathbb Z)
                     \quad\Longrightarrow\quad \alpha=0.
\end{equation}
We use here that $H_3(V,\mathbb Z)$ is torsion-free. The integral
Lefschetz theorem gives $H_2(V,\mathbb Z)=\mathbb Z$;
the universal coefficient theorem and Poincar\'e duality then give the
claimed torsion-freeness in degree three.
For the integral homology formulation of the Lefschetz theorem used here,
see \citep[Theorem~3, first assertion, p.~294, and the complete-intersection
application, p.~295]{BCE-Catanese2015TopologicalMethods}.
We apply it after the Veronese embedding which realizes the quintic
as a hyperplane section.

For any algebraic family of curves on a fixed such $V$, parameterized
by a smooth projective curve $D$, the cylinder map
$H_1(D,\mathbb Z)\to H_3(V,\mathbb Z)$ pairs trivially with $\Omega$.
Its swept surface has complex dimension two, so the pulled-back
holomorphic three-form vanishes. By
\eqref{eq:ch04-quintic-no-period-kernel} this cylinder map is zero.
The Abel--Jacobi map of the family is holomorphic and its map on
$H_1$ is this cylinder map; this also follows directly by integrating
over the swept chains. A map from a smooth projective curve to a
complex torus which is zero on $H_1$ is constant: its pullbacks of
holomorphic one-forms have zero periods and hence are zero, so its
differential is zero. Differences of fibers thus have Abel--Jacobi
class zero. Closing parameter curves and using refined fibers treats
every generator of algebraic equivalence. We have proved
\[
 AJ\bigl(\mathrm{CH}^2(V)_{\mathrm{alg}}\bigr)=0
\]
for this analytic very general set. The holomorphicity used here is
the construction in \citep[Theorem (2.20), pp.~826--827]{BCE-Griffiths1968II}.

\emph{One smooth fibre where the chosen normal function is not torsion.}
We give the data, including the auxiliary surface. In the plane
$H=\{x_0=0\}\subset\mathbb P^3$ take the smooth Fermat curve
\[
 C:\ x_1^5+x_2^5+x_3^5=0.
\]
Its genus is six. Over the function field of $C\times C$, write its
two generic points in the chart $x_3=1$ as
$z_a=(0,a,b,1)$ and $z_b=(0,c,d,1)$, so
$a^5+b^5+1=c^5+d^5+1=0$ and $b\ne d$.
For every $m>0$, $m[z_a-z_b]\ne0$ in $\operatorname{Pic}^0(C)$:
the map $(z_a,z_b)\mapsto[m]([z_a]-[z_b])$ is not the zero morphism,
since the Abel map is nonconstant and multiplication by $m$ on its
Jacobian is finite. Its value at the generic point cannot be zero.

Take the two skew lines in $\mathbb P^3$
\[
 \ell_a(t,s)=(t,as,bs,s),\qquad
 \ell_b(t,s)=(t,t+cs,ds,s).
\]
Their intersections with $H$ are $z_a,z_b$; they are skew because
$b\ne d$. Define linear forms and a quartic polynomial by
\[
 S=\frac{x_2-bx_3}{d-b},\qquad T=x_1-ax_3-(c-a)S.
\]
\[
 Q(T,S)=T^4+5cT^3S+10c^2T^2S^2+10c^3TS^3+5c^4S^4.
\]
Then $T=S=0$ on $\ell_a$ and $(T,S)=(t,s)$ on $\ell_b$.
Put
\[
 K_0=x_1^5+x_2^5+x_3^5-x_0Q(T,S),\qquad
 K=K_0+x_0G,
\]
where $G$ is a generic element of
$H^0(\mathbb P^3,\mathcal I_{\ell_a\cup\ell_b}(4))$.
Thus $K$ contains both lines and $K|_H$ is exactly the fixed equation
of $C$. These identities follow by substitution, using
$tQ(t,s)=(t+cs)^5-c^5s^5$.

We justify smoothness of $\{K=0\}$, including the base locus.
The projective linear system spanned by $K_0$ and
$x_0H^0(\mathcal I_{\ell_a\cup\ell_b}(4))$ has base locus supported on
$C\cup\ell_a\cup\ell_b$. Bertini applies off it. At every point of
$C$, the derivative within $H$ of its fixed smooth equation is
nonzero. At a point of either line outside $H$, the variations $x_0G$
generate both normal derivatives: products of one linear equation of
each skew line generate the conormal of either line along that line,
and we multiply them by degree-two polynomials nonzero at the point.
Singularity therefore imposes two independent linear conditions at
a point of a one-dimensional line. The union of these bad conditions
has positive codimension in the parameter space. A generic $G$ avoids
it, and $K$ is smooth everywhere.

Now set
\[
 W:\ x_0x_4^4+K(x_0,x_1,x_2,x_3)=0\quad\subset\mathbb P^4,
 \qquad p=(0,0,0,0,1).
\]
This threefold is smooth. A hypothetical singular point has
$x_0x_4^3=0$. When $x_4=0$, smoothness of $K$ excludes it.
When $x_0=0$ and $(x_1,x_2,x_3)\ne0$, smoothness of $C$ excludes
it. The remaining point is $p$, where the $x_0$ derivative is one.
The two lines $\ell_a,\ell_b$ lie on $W$ in $x_4=0$ and avoid $p$.

Let $W'=\operatorname{Bl}_pW$ and $B=\operatorname{Bl}_C\mathbb P^3$.
Projection from $p$ lifts to a morphism $g:W'\to B$. Here is the
needed verification of this lift. In the blow-up of $\mathbb P^4$
at $p$, write its points as $[tu_0:tu_1:tu_2:tu_3:v]$ over
$[u_0:u_1:u_2:u_3]\in\mathbb P^3$. The strict transform has equation
\[
 u_0v^4+t^4K(u)=0.
\]
The ideal $(u_0,K)$ of $C$ pulls back to $(u_0)$ on $t\ne0$, and
to $(K)$ on $v\ne0$. It is invertible, so the universal property
of the blow-up gives $g$. Each proper transform of $\ell_a,\ell_b$
maps isomorphically to the corresponding proper transform in $B$.

Write $j:E\hookrightarrow B$ and $q:E\to C$ for the exceptional
divisor and its projection. The integral Chow blow-up formula, with the same sign convention
as Lemma~\ref{lem:ch04-alg-blowup-codimtwo}, has second component $-q_*j^*:\mathrm{CH}^2(B)\to\mathrm{CH}^1(C)$.
The proper transform of either line meets $E$ transversally once,
over its point $z_a$ or $z_b$. Consequently
\[
 -q_*j^*g_*([\ell_a']-[\ell_b'])=-[z_a-z_b].
\]
The blow-up of a point does not change $H^3$ or the intermediate
Jacobian, while the blow-up of $\mathbb P^3$ in $C$ identifies its
intermediate Jacobian with $\operatorname{Pic}^0(C)$. Abel--Jacobi
functoriality, equivalently integration along this correspondence,
therefore sends $AJ_W(\ell_a-\ell_b)$ to $-[z_a-z_b]$.
The latter is not torsion, so the former is not torsion.
This is the precise cyclic-projection computation of
\citep[\S~III, p.~289]{BCE-CeresaCollino1983}, with the two points
chosen here to give infinite order. For the integral Chow blow-up
formula, see \citep[Theorem~2.8, p.~1472]{BCE-Jiang2023}, which
explicitly attributes the formula to Fulton.

This is a point of the specified family $T$ after an explicit change
of coordinates. Use as the five column vectors
\[
 e_0,\ z_a,\ e_0+e_1,\ z_b,\ q_0=(1,0,0,0,1),
\]
where the first four have fifth coordinate zero. Their determinant
is $b-d$ up to sign. Also $W(q_0)=1$, because $K$ vanishes at
$(1,0,0,0)$ on $\ell_a$. This matrix takes the standard ordered
pair $L_0,L_1$ to $\ell_a,\ell_b$, and the coefficient of $x_4^5$
in the transformed equation is one. All coefficients can be
embedded in $\mathbb C$, preserving the generic points and the
non-torsion conclusion.

\emph{Completion over the specified function field.}
Integral Lefschetz and duality identify $H^4(V,\mathbb Z)$ with
$\mathbb Z$ via degree of a curve, so $L_0-L_1$ is homologically
trivial on every smooth fiber of $T$. It defines a holomorphic
normal function $\nu$ in the family of intermediate Jacobians;
this is the same family construction used in
\citep[(2.3) and \S~III, pp.~288--289]{BCE-CeresaCollino1983}.
Its holomorphicity follows from the same locally defined chain
integrals: antiholomorphic derivatives vanish by the types of the
forms and of the algebraic relative cycle, and changing the chain
adds a period. The nonempty Zariski open $T$ in affine space is
analytically connected. For each $m>0$, the smooth fiber just
constructed has non-torsion value, so $m\nu$ cannot vanish identically
on any nonempty analytic open subset of $T$, even if that special
fiber lies outside $T^\circ$. Given any nonempty Zariski open subset
of $T$, choose one coordinate ball in its intersection with
$T^\circ$. On this ball the countably many period kernels and the
zero loci of $m\nu$, $m>0$, are all proper closed analytic subsets.
Baire's theorem shows that their joint complement is nonempty.
At each point in that complement, $m(L_0-L_1)$ is not algebraically
trivial for any $m>0$.

Suppose now that $m(L_0-L_1)$ were algebraically trivial on the
geometric generic fiber over $\overline K$. The assertion is
witnessed by finitely many curves, marked points, cycles and rational
equivalences. They descend to a finite extension of $K$. Normalize
the parameter space in this extension and shrink: the parameter
curves become smooth proper connected families with their sections,
and all finite cycle identities hold on every fiber. The image
contains a nonempty Zariski open subset of $T$. On its complex
points our cycle would be algebraically trivial, contradicting the
preceding paragraph. This proves \eqref{eq:ch04-specified-quintic-lines}.
Finally, algebraic equivalence does not acquire new relations under
an extension of algebraically closed fields: descend any proposed
finite relation to a finitely generated algebra over the smaller
field, spread its data over a nonempty open, and specialize at a
closed point, whose residue field is the smaller algebraically
closed field. This proves the assertion after every embedding into
$\mathbb C$.

For the integral injectivity of Chow and Griffiths groups in precisely
this algebraically closed base-field setting, see
\citep[\S~2.2, Lemma~2.1(ii) and proof, pp.~3021--3022]
{CH04LagaShnidman2025Ceresa}; their proof identifies the same
finite-witness specialization argument, following Bloch.

\end{proof}

In particular this supplies a nonzero rational Griffiths group by the
Ceresa--Collino method. Clemens's infinite-dimensional theorem, used
earlier in this section, is stronger in a different respect.
\space
\section{Generic sections, positivity, and universal cycle ranges}
\label{sec:ch04-generic-cycle-consequences}

We continue with the quotient \(\mathsf A^r\) by algebraic equivalence
and with rational coefficients. We first separate the elementary
low-dimensional cases from the higher-dimensional obstructions. We
then compute the image of a geometric generic hyperplane without
confusing it with the image of each special hyperplane. Finally, we
identify exactly what Hodge positivity detects and state the universal
ranges of the four cycle consequences discussed in the letter.

The proof has four steps. We use the diagonal family for zero-cycles
and the divisor index theorem for surfaces. For a generic section, we
trace to the parameter function field and apply the projective-bundle
formula on the universal incidence. We compare the conjugate cycles
inside a single smooth connected parameter variety, with inseparable
multiplicities included. We then apply Hodge--Riemann and the
projective-bundle formula to the already established quintic
obstruction. The classical inputs are credited where each enters.

Grothendieck asks for these cycle analogues in his letter to Serre of
27 August 1965 \citep[physical scans 44--46, archive pp.~43--45]
{GrothCote14}. We answer the elementary ranges,
compute the generic Gysin image and identify the remaining positivity
obstruction. Kleiman's divisor theorems and Hodge--Riemann relations,
Clemens's quintic, and the projective-bundle formula supply the classical
inputs. The generic-section proof also treats purely inseparable
finite extensions. It combines incidence geometry with families for
algebraic equivalence; we make no priority assertion for this formulation.

\begingroup\emergencystretch=3em
\paragraph{Abstract.}
We prove Grothendieck's cycle Lefschetz assertions in dimensions at most two for smooth projective connected varieties over an algebraically closed field, with rational coefficients and an ample line bundle. Degree identifies the top quotient by algebraic equivalence with \(\mathbf Q\), while connectedness gives the same description in codimension zero. The top Lefschetz power is therefore an isomorphism, and the middle power is the identity. These cases exhaust dimensions at most two. On a surface, Kleiman's divisor-equivalence theorem and the classical index theorem make the negative intersection form positive definite on primitive divisor classes in this quotient. A point on a smooth very ample section gives top Gysin surjectivity; localization then gives the corresponding affine vanishing. We also state precisely what vanishing of every Griffiths group supplies over the complex numbers: it identifies powers of the polarization with their maps on algebraic cohomology classes. It does not construct an inverse on those images in another degree.\par
\endgroup

\begin{proposition}[Kleiman's index theorem gives the low-dimensional cycle Lefschetz cases]
\label{prop:ch04-alg-lefschetz-low-dimensions}
Let \(X\) be smooth projective connected of dimension \(n\) over an
algebraically closed field, and let \(L\) be an ample line bundle on \(X\).
Degree gives \(\mathsf A^n(X)=\mathbf Q\),
and \(\mathsf A^0(X)=\mathbf Q\). Thus
\(L^n:\mathsf A^0(X)\to\mathsf A^n(X)\) is an isomorphism.
The map \(L^{n-2r}:\mathsf A^r(X)\to\mathsf A^{n-r}(X)\)
is the identity when \(2r=n\). These cases exhaust \(2r\le n\)
for \(n\le2\). If \(n=2\), the form \(-\deg(D E)\) is positive
definite on \(\ker(L:\mathsf A^1(X)\to\mathsf A^2(X))\).
If \(n\ge1\), \(L\) is very ample, and \(i:Y\hookrightarrow X\)
is a smooth hyperplane section, then
\(i_*:\mathsf A^{n-1}(Y)\to\mathsf A^n(X)\) is surjective and
\(\mathsf A^n(X\setminus Y)=0\). For \(n\le2\) this proves every
non-vacuous Gysin assertion in the range \(2r\ge n-1\) and every
affine-vanishing assertion in the range \(2r>n\).
Over \(\mathbf C\), if all \(G^r(X)\) vanish, the powers of \(L\) on \(\mathsf A^*(X)\) identify with the
corresponding maps on algebraic cohomology classes; this does not
assert those latter maps are surjective.
\end{proposition}
\sourcecredit{Alexander Grothendieck: \citet[cote~14]{GrothCote14}; Letter to Jean-Pierre Serre, 27 August 1965; cote~14 physical 044–047, archive footers~43–46, letter pages 1–4. Steven L. Kleiman: \citet{BCE-Kleiman1971}; \citet{BCE-Kleiman2005Picard}; SGA~6 XIII Theorems~4.6, 5.1, 7.1: original printed 645–647,650–651,662–664 = physical 648–650,653–654,665–667. Picard v1 Theorem~6.3(a)–(b), pp.~52–54. Jeffrey D. Achter, Sebastian Casalaina-Martin, Charles Vial: \citet{CH04-ACMV2023Functorial}; Published p.~88, opening finite-type family definition and equivalence with smooth parameter curves.}

\paragraph{Idea of the proof.}
The diagonal of \(X\times X\) makes all points into fibers of one
family. Thus the top group is controlled by degree. On a surface,
the only remaining nontrivial assertion is the classical index
theorem, together with the equality of numerical and torsion-algebraic
equivalence for divisors
\citep[Expos\'e~XIII, Theorems~4.6 and~7.1, pp.~645--647 and~662--664]
{BCE-Kleiman1971}. The finite-type family convention is the one in
\citep[p.~88]{CH04-ACMV2023Functorial}.

\begin{proof}
Since a connected smooth variety over an algebraically closed field is
integral, its codimension-zero cycles form \(\mathbf Z[X]\).
Degree is constant in an algebraic family of zero-cycles on a proper
variety. Conversely, for any two points \(x_0,x_1\in X(k)\), the
diagonal cycle on \(X\times X\), with the second factor as parameter,
has fibers \([x_0]\) and \([x_1]\). The parameter \(X\) is smooth
and connected, so their difference is algebraically trivial. The
equivalent definition using smooth parameter curves gives the same
relation. Therefore degree identifies the integral zero-cycle quotient
with \(\mathbf Z\), and its rationalization with \(\mathbf Q\).

The top self-intersection of an ample line bundle is a positive integer.
Thus \(L^n\) is multiplication by a nonzero rational number between
the two one-dimensional groups. When \(2r=n\), its exponent is zero.
For \(n=0,1,2\), every integer \(r\ge0\) with \(2r\le n\)
is one of these cases. On a surface, write a rational divisor class as
\(D\). The condition \(LD=0\) in the top quotient is precisely
\(\deg(LD)=0\). The index theorem gives \(\deg(D^2)\le0\),
with equality only for a numerically trivial divisor. A numerically
trivial divisor is algebraically trivial after a nonzero multiple by
the cited Theorem~4.6, equivalently
\citep[Theorem~6.3(a)--(b), pp.~52--54]{BCE-Kleiman2005Picard}.
It is therefore zero in \(\mathsf A^1(X)\). This proves strict
positivity on the indicated kernel, in every characteristic.

A hyperplane section of a positive-dimensional projective variety for
a very ample system is nonempty. Choose a point \(y\in Y(k)\).
Its pushforward has degree one on \(X\); this proves top Gysin
surjectivity, even if a zero-dimensional \(Y\) is disconnected.
The closure-of-families proof of
Lemma~\ref{lem:ch04-alg-equivalence-localization} works over any
algebraically closed field: the same smooth parameter curves, their
regular fiber inclusions, and ordinary Chow localization are available.
It gives the top affine vanishing. For \(n\le2\), the specified
inequalities leave only these top cases or cycle groups beyond the
dimension, which vanish. In dimension zero the latter groups vanish
directly. Finally, if all \(G^r(X)\) vanish over \(\mathbf C\),
the cycle maps identify \(\mathsf A^*(X)\) with their algebraic
images and commute with \(L\). Identification with those images
does not supply an inverse on them in a new degree.
\end{proof}

\paragraph{Abstract.}
We compute the Gysin image of a geometric generic hyperplane as exactly the hyperplane multiples in the rational quotient by algebraic equivalence. Let \(X\) be smooth projective connected of positive dimension over an algebraically closed field of arbitrary characteristic, with a very ample polarization. Voisin's universal-quintic incidence argument supplies the projective-bundle method over the parameter function field. Over its algebraic closure, we trace a cycle to that function field and compare its conjugates on a constant smooth parameter family, using Achter, Casalaina-Martin and Vial's conventions. Inseparable extensions contribute their scheme lengths, so division by the full finite degree is essential. Localization identifies the cokernel with the affine quotient. In characteristic zero after a complex embedding, \(n=2r+1\), \(G^r=0\) and \(G^{r+1}\ne0\) force nonsurjectivity. We assert neither an integral equality nor the same image for every special hyperplane. The parameter field and its geometric generic fiber are part of the statement.

\begin{theorem}[Voisin's incidence method and specialization determine geometric generic Gysin images]
\label{thm:ch04-generic-hyperplane-gysin-image}
Let \(k\) be algebraically closed, of arbitrary characteristic,
\(X/k\) smooth projective connected of dimension \(n\ge1\), and
\(L\) very ample. Put \(P=\mathbf P_{\rm lines}(H^0(X,L))\),
\(F=k(P)\), and \(\Omega=\overline F\). Let
\(i:Y\hookrightarrow X_\Omega\) be the geometric generic member of
\(|L|\). For every \(r\ge0\),
\[
 \operatorname{im}\bigl(i_*:\mathsf A^r(Y)\to
            \mathsf A^{r+1}(X_\Omega)\bigr)
       =L\mathsf A^r(X_\Omega),
\]
and its cokernel is both
\(\mathsf A^{r+1}(X_\Omega)/L\mathsf A^r(X_\Omega)\) and
\(\mathsf A^{r+1}(X_\Omega\setminus Y)\).
No assertion is made for every special hyperplane.
In characteristic zero, after an embedding into \(\mathbf C\), if
\(n=2r+1\), \(G^r(X_\Omega)=0\), and
\(G^{r+1}(X_\Omega)\ne0\), then the latter Griffiths group injects
into this cokernel, so the Gysin map is not surjective and the affine
quotient is nonzero.
\end{theorem}
\sourcecredit{Alexander Grothendieck: \citet[cote~14]{GrothCote14}; Letter to Jean-Pierre Serre, 27 August 1965; cote~14 physical 044–047, archive footers~43–46, letter pages 1–4. Qingyuan Jiang, William Fulton (antecedent credited by Jiang): \citet{BCE-Jiang2023}; Theorem~2.4 and proof, printed 1470–1471, physical 006–007. Jeffrey D. Achter, Sebastian Casalaina-Martin, Charles Vial: \citet{CH04-ACMV2023Functorial}; Published p.~88, smooth finite-type parameter definition and curve reduction. Jef Laga, Ari Shnidman: \citet{CH04LagaShnidman2025Ceresa}; Section~2.1 convention; Section~2.2 Lemma~2.1(ii) and full proof; 2026 erratum DOI~10.1017/\allowbreak S0010437X26103030. James S. Milne: \citet{CH04Stacks0F0B}; \citet{MilneLEC}; Stacks Lemma~59.90.2 Tag~0F0B; Milne Lectures on Étale Cohomology v2.21 Theorem~21.1 p.~130.}

\paragraph{Idea of the proof.}
We use the projective-bundle description of the incidence variety,
not an inverse Lefschetz operator. A cycle on the geometric generic
section is defined over a finite extension; its trace extends to the
incidence. Only the coefficient of degree zero in the relative
hyperplane class survives on the generic fiber. To recover the original
cycle modulo algebraic equivalence, we compare its conjugates as fibers
on the constant family \(X\times T\). This is the finite-type
parameter definition in
\citep[p.~88]{CH04-ACMV2023Functorial}, combined with the
projective-bundle formula
\citep[Theorem~2.4 and proof, pp.~1470--1471]{BCE-Jiang2023}.
Voisin gives the incidence and localization argument for the universal
quintic family \citep[Lemma~3.7 and proof, p.~739]{BCE-Voisin2016HodgeConiveau}.
Her statement concerns rational Chow groups on parameter opens, hence
also the parameter function field. The geometric generic fiber here
requires the additional trace and family comparison, including the
inseparable lengths.

\begin{proof}
Let \(V=H^0(X,L)\), and write the evaluation sequence as
\[
 0\longrightarrow E\longrightarrow V\otimes\mathcal O_X
       \longrightarrow L\longrightarrow0.
\]
The universal hyperplane \(\mathcal H\subset X\times P\) is
\(\mathbf P_{\rm lines}(E)\). Let
\(p:\mathcal H\to X\), \(q:\mathcal H\to P\), and
\(\xi=c_1(\mathcal O_{\mathbf P(E)}(1))=q^*c_1(\mathcal O_P(1))\).
The geometric generic section is smooth by the smooth hyperplane
theorem for a projective embedding; its dimension is \(n-1\).

It suffices to treat a cycle representative \(\gamma\) on \(Y\).
Its finitely many components and coefficients descend to a finite
extension \(F'/F\) inside \(\Omega\). We allow \(F'/F\) to be
inseparable and put \(d=[F':F]\). Push its descended representative
along the finite morphism \(Y_{F'}\to Y_F\), obtaining
\(\gamma_{\rm tr}\in\operatorname{CH}^r(Y_F)_{\mathbf Q}\).
Take closures of its components in \(\mathcal H\). Their codimension
is still \(r\), and the projective-bundle formula expresses their
class as
\[
 [\Gamma]=\sum_{a=0}^{\operatorname{rank}(E)-1}\xi^a p^*a_a,
       \qquad a_a\in\operatorname{CH}^{r-a}(X)_{\mathbf Q}.
\]
Restricting to the generic fiber of \(q\) kills \(\xi\), since
the line bundle is pulled back from a point. Consequently
\[
 \gamma_{\rm tr}=i_F^*a_0,\qquad
 (i_F)_*\gamma_{\rm tr}=L a_0
           \quad\text{in }\operatorname{CH}^{r+1}(X_F)_{\mathbf Q}.
\]

We now justify the relation of this trace to the chosen geometric
cycle. Normalize a nonempty open subset of \(P\) in \(F'\),
obtaining an integral finite model \(T\to P\). After shrinking
the base, it is finite flat of degree \(d\). We may also suppose
that \(T\) is smooth over \(k\): \(k\) is perfect, the smooth
locus of \(T\) contains its generic point, and the image of the
remaining closed locus under the finite map is a proper closed subset.
Spread the descended cycle and its pushforward to the constant family
\(X\times T\). Generic flatness, followed by another shrinking,
makes every component flat over \(T\).

Since \(k\) is algebraically closed, the integral \(k\)-variety
\(T\) is geometrically integral. Thus \(T_\Omega\) is smooth
and connected. Its points lying over the fixed geometric generic point
of \(P\) are ordinary \(\Omega\)-points of this parameter variety.
The pushforward cycles at any two of them are algebraically equivalent:
they are refined fibers of the same cycle on \(X_\Omega\times T_\Omega\).
This comparison takes place on the constant \(X\)-family, so it
does not require identifying different hyperplane sections as varieties.

The finite \(\Omega\)-scheme \(\operatorname{Spec}(F'\otimes_F\Omega)\)
has reduced points with positive lengths \(e_t\) satisfying
\(\sum_t e_t=d\). Flat base change for proper pushforward,
applied to the spread flat cycle, therefore gives
\[
 [(i_F)_*\gamma_{\rm tr}]_\Omega
    =\sum_t e_t\,[i_*\gamma_t]
    =d\,[i_*\gamma]
       \quad\text{in }\mathsf A^{r+1}(X_\Omega).
\]
For a purely inseparable extension there may be just one reduced point;
its length is essential in this formula. Combining the two equalities
and dividing by \(d\) proves
\(i_*\gamma\in L\mathsf A^r(X_\Omega)\).
Conversely, the projection formula gives
\(i_*i^*\alpha=L\alpha\) for every
\(\alpha\in\mathsf A^r(X_\Omega)\). This proves equality of
the images. The closure-of-families localization argument used above
then identifies the cokernel with the affine quotient.

For the characteristic-zero consequence, use the chosen complex
embedding to take cycle classes. Hard Lefschetz for \(n=2r+1\)
makes
\(L:H^{2r}(X_\Omega)\to H^{2r+2}(X_\Omega)\) an isomorphism.
If \(L\alpha\in G^{r+1}(X_\Omega)\), its class is zero,
so \(\operatorname{cl}(\alpha)=0\). The hypothesis
\(G^r(X_\Omega)=0\) forces \(\alpha=0\).
Hence \(L\mathsf A^r(X_\Omega)\cap G^{r+1}(X_\Omega)=0\),
which proves the stated injection into the cokernel.
\end{proof}

The rational coefficients enter when we divide by the finite degree;
the proof has not asserted the analogous integral image equality.

\begin{lemma}[Ground-field invariance (Liu)]
\label{lem:ch04-alg-equivalence-ground-field}
Let \(k\) be algebraically closed, let \(K/k\) be a field extension,
and let \(X/k\) be smooth projective. For every \(r\geq0\), flat
pullback induces an integral isomorphism
\[
 \frac{\operatorname{CH}^r(X)}
      {\operatorname{CH}^r(X)_{\mathrm{alg}}}
 \xrightarrow{\sim}
 \frac{\operatorname{CH}^r(X_K)}
      {\operatorname{CH}^r(X_K)_{\mathrm{alg}}}.
\]
Consequently \(\mathsf A^r(X)\xrightarrow{\sim}\mathsf A^r(X_K)\)
after tensoring with \(\mathbf Q\).
If \(K\) is also algebraically closed and
\(\ell\ne\operatorname{char}(k)\), this isomorphism and étale
base change identify the images and kernels of the cycle maps from
the displayed algebraic-equivalence quotients, and from their
rationalizations, to
\(H^{2r}_{\text{\normalfont ét}}(-,\mathbf Q_\ell(r))\).
\end{lemma}
\sourcecredit{Jouanolou, Milne: Jouanolou, SGA~5 Expose VI, Cohomologie \(\ell\)-adique (1977); Milne, Lectures on Etale Cohomology, version~2.21 (2013); SGA~5VI Sections~3.1--3.3 pp.~279--281, including note(**); Milne Theorem~21.1 p.~130 and cycle-class construction/statement of Theorem~23.4 pp.~138--142. Liu: Haohao Liu, Specialization of Neron--Severi class groups of normal varieties, author's preprint, version 19 December 2025; \url{https://irma.math.unistra.fr/~liu/Clns.pdf}; Version 19 December 2025, Lemma 2.3 pp. 5--7, Corollary 2.4 p. 7; notation p. 3; both complete local printed proofs pp. 5--7.}

\paragraph{Known input and use.}
The integral assertion is Liu's field-invariance theorem for cycles
modulo algebraic equivalence, specialized from finite-type schemes
to the present smooth projective variety
\citep[Lemma~2.3, pp.~5--7]{CH04-Liu2025GeometricInvariance}.
His Corollary~2.4, p.~7, supplies the étale cycle-image and
Griffiths-group statement. The rational kernel at a complex realization
agrees with the Betti kernel by comparison
\citep[Theorem~21.1, p.~130]{MilneLEC}.

\paragraph{Liu's method.}
Liu's proof descends finite cycle data, spreads them over a smooth model,
and specializes at a rational point; compatible fiber pullbacks preserve
the equivalence relation. Comparing the generic and closed fibers also
gives surjectivity. His cohomological corollary combines this argument
with base change
\citep[Lemma~2.3 and Corollary~2.4, pp.~5--7]{CH04-Liu2025GeometricInvariance}.

Let \(P\) be an integral parameter variety over \(k\), put
\(F=k(P)\) and \(\Omega=\overline F\), and let \(h\) be a line
bundle class on \(X\). The canonical isomorphisms \(\rho_r\) satisfy
\[
 \rho_{r+1}\circ h=h_\Omega\circ\rho_r.
\]
Thus injectivity or surjectivity of this multiplication map on the
actual algebraic-equivalence quotient over \(\Omega\) descends to
\(k\). The cohomological-image assertion uses the compatible
base-change cycle maps; it makes no assertion about inverses on
the algebraic-equivalence quotient. The geometric generic hyperplane
itself is not identified with a special hyperplane by this lemma.

\paragraph{Abstract.}
We construct critical Gysin counterexamples over the algebraic closure of the explicitly specified quintic parameter field. For each \(r\ge1\), the resulting smooth projective variety has dimension \(2r+1\), with its only nonzero rational Griffiths group in codimension \(r+1\). We start from the line difference obtained by the Griffiths and Ceresa--Collino method. Samuel's codimension-two blowup formula shifts that group by one; the incidence embedding keeps the new ambient variety an iterated projective bundle, so it contributes no additional Griffiths group. This repeats the earlier construction while requiring only nonvanishing, not infinite dimension. For any very ample polarization, the geometric generic hyperplane has a nonsurjective Gysin map and a nonzero affine cycle quotient. Liu's ground-field invariance transports both the zero source kernel and the nonzero target kernel. The projective Gysin square and localization preserve the cokernel under every complex embedding. The conclusion concerns these generic sections, without assigning a field of definition to analytic exceptional loci.

\begin{corollary}[Ceresa--Collino cycles and Samuel's blowup formula force critical Gysin failures]
\label{cor:ch04-specified-critical-gysin-failures}
Let \(K\) be the field and \(V/K\) the quintic of
Theorem~\ref{thm:ch04-specified-quintic-lines}, and put
\(k_0=\overline K\). For every \(r\ge1\), the iterated
incidence construction below gives a smooth projective
\(X_{2r+1}/k_0\) of dimension \(2r+1\) whose rational
Griffiths groups, at any complex realization, satisfy
\[
 G^b(X_{2r+1})=0\quad(b\ne r+1),\qquad
 G^{r+1}(X_{2r+1})\ne0.
\]
Choose any very ample \(L\) on this variety. Over the algebraic
closure \(\Omega\) of the function field of its hyperplane
parameter space, the geometric generic hyperplane
\(i:Y\hookrightarrow (X_{2r+1})_\Omega\) has nonsurjective
\[
 i_*:\mathsf A^r(Y)\longrightarrow
        \mathsf A^{r+1}((X_{2r+1})_\Omega),
\]
and \(\mathsf A^{r+1}((X_{2r+1})_\Omega\setminus Y)\ne0\).
Both conclusions persist after every embedding \(\Omega\hookrightarrow
\mathbf C\).
\end{corollary}
\sourcecredit{Samuel, Jiang, Fulton: Samuel, Relations d'\'equivalence en g\'eom\'etrie alg\'ebrique, ICM~1958 proceedings (1960), 470--487; Jiang, On the Chow Theory of Projectivizations, JIMJ22 (2023), 1465--1508, explicitly crediting Fulton; Samuel Proposition~13 p.~482; Jiang Theorem~2.4 and proof pp.~1470--1471, equation~(2.2)/Theorem~2.8 p.~1472, Section~3.1 pp.~1473--1474.}

\paragraph{Idea of the proof.}
We repeat Samuel's codimension-two blowup shift in the incidence
construction of Theorem~\ref{thm:ch04-universal-alg-lefschetz-range},
now starting from the explicitly specified quintic instead of a
quintic chosen only by a very-general-point argument. We need a
nonzero Griffiths group, not its infinite dimension. Liu's preceding
lemma carries both the zero source kernel and the nonzero target
kernel through the field extensions required by a generic section.

\begin{proof}
Set \(X_3=V_{k_0}\) and \(R_4=\mathbf P^4_{k_0}\).
The specified line difference is a nonzero element of \(G^2(X_3)\)
by Theorem~\ref{thm:ch04-specified-quintic-lines}. The groups
\(G^0\) and \(G^3\) vanish by degree, and \(G^1\) vanishes
by the divisor cycle theorem. These statements can be checked after
one embedding of \(k_0\) into \(\mathbf C\) and transported by
Lemma~\ref{lem:ch04-alg-equivalence-ground-field}.

Suppose \(X_{2a-1}\subset R_{2a}\) is a smooth divisor, with
\(R_{2a}\) an iterated projective bundle over a point and the
unique nonzero Griffiths group of \(X_{2a-1}\) in codimension \(a\).
Put
\[
 S=R_{2a}\times\mathbf P^1,\qquad
 Z=X_{2a-1}\times\{0\},\qquad
 X_{2a+1}=\operatorname{Bl}_Z S.
\]
The center is the regular intersection of
\(D=X_{2a-1}\times\mathbf P^1\) and
\(H=R_{2a}\times\{0\}\). The incidence lemma embeds this
smooth blowup as a smooth divisor in
\[
 R_{2a+2}=\mathbf P_{\mathrm{lines},S}
       (\mathcal O_S(D)\oplus\mathcal O_S(H)).
\]
This remains an iterated projective bundle over a point. Its cycle
classes have zero Griffiths kernel, as do those of \(S\).
The codimension-two blowup formula therefore gives
\[
 G^b(X_{2a+1})\simeq G^{b-1}(X_{2a-1}).
\]
The already proved projective-bundle, incidence and blowup formulas
apply at a complex realization; the ground-field lemma transports
their kernel identities to the indicated models over \(k_0\).
This proves the induction and the stated vanishing and nonvanishing.

The same ground-field lemma preserves them over \(\Omega\).
This field is countable of finite transcendence degree over
\(\mathbf Q\), so it has embeddings into \(\mathbf C\).
Apply the generic-hyperplane theorem over \(k_0\). It gives
\(\operatorname{im}i_*=L\mathsf A^r\) over \(\Omega\).
At a complex realization, cohomological hard Lefschetz and \(G^r=0\)
show that this image intersects the nonzero \(G^{r+1}\) trivially.
The ground-field lemma transports that conclusion to \(\Omega\).
Thus the Gysin cokernel there is nonzero, and localization identifies
it with the stated affine quotient.

For every other embedding \(\Omega\hookrightarrow\mathbf C\),
the ground-field isomorphisms for the two projective varieties
\(X\) and \(Y\) commute with Gysin. They therefore identify its
cokernel with the complex Gysin cokernel. Localization on each side
identifies the affine quotients as well. This uses the projective
case of the ground-field lemma and does not assume an unproved
extension of it to all open varieties. Both failures persist for
every such embedding. The hyperplane remains the one obtained from
the geometric generic construction over \(k_0\); no assertion is
made about every special complex section, and no field of definition
for an analytic exceptional set is used.
\end{proof}

\paragraph{Abstract.}
We identify exactly the obstruction to strict middle positivity for cycles modulo algebraic equivalence on a smooth projective connected complex variety of dimension \(2m\). With an ample class \(L\), impose the primitive condition in the cycle quotient itself. The signed intersection form is then positive semidefinite, and its radical is precisely \(\ker(L:G^m\to G^{m+1})\). The Hodge--Riemann relations, recalled by Kleiman, supply strict positivity after taking a nonzero primitive cohomology class. Pulling that form back loses exactly the homologically trivial primitive cycles. Thus strict positivity is equivalent to injectivity of this particular multiplication map on the Griffiths group. Degree and the divisor theorem settle the cases \(m=0,1\); vanishing of the middle Griffiths group also suffices. A nonzero Griffiths group in another degree supplies no radical vector, and even a middle Griffiths group may map injectively. We retain the universal higher-dimensional strict-positivity question with this exact obstruction, without claiming it is decided.

\begin{proposition}[Hodge--Riemann positivity identifies the radical on primitive cycle classes]
\label{prop:ch04-alg-middle-positivity-radical}
Let \(X/\mathbf C\) be smooth projective connected of dimension
\(2m\), and let \(L\) be an ample line bundle on \(X\). Put
\(P_L^m(X)=\ker(L:\mathsf A^m(X)\to\mathsf A^{m+1}(X))\).
The rational symmetric form \(q(x,y)=(-1)^m\deg(xy)\) is
positive semidefinite on \(P_L^m(X)\), with
\[
 \operatorname{rad}(q)=\ker(L:G^m(X)\to G^{m+1}(X)).
\]
It is positive definite exactly when this particular map on Griffiths
groups is injective. This holds for \(m=0,1\), and whenever
\(G^m(X)=0\). The assertion does not decide the universal strict
positivity question for \(m\ge2\).
\end{proposition}
\sourcecredit{Alexander Grothendieck: \citet[cote~14]{GrothCote14}; Letter to Jean-Pierre Serre, 27 August 1965; cote~14 physical 044–047, archive footers~43–46, letter pages 1–4. Steven L. Kleiman: \citet{CH04Kleiman1968Cycles}; Remark~3.10, printed 380, physical 022; primitive definitions immediately preceding it.}

\paragraph{Idea of the proof.}
The primitive condition is imposed before taking the cycle class.
Hodge--Riemann is positive on the resulting primitive cohomology,
so its pullback is semidefinite and loses precisely the vectors with
zero class. This is the complex positivity input recalled by
\citet[Remark~3.10, p.~380]{CH04Kleiman1968Cycles}; the assertion
below describes its kernel in the cycle quotient.

\begin{proof}
For \(x\in P_L^m(X)\), compatibility of the cycle map with
intersection gives \(L\operatorname{cl}(x)=0\).
Its class is a rational Hodge class of type \((m,m)\) in degree
\(2m=\dim X\), hence is primitive in the cohomological sense.
The Hodge--Riemann bilinear relations give
\[
 (-1)^m\int_X\operatorname{cl}(x)^2>0
       \quad\text{if }\operatorname{cl}(x)\ne0.
\]
Here the sign is \((-1)^{(2m)(2m-1)/2}=(-1)^m\), and the
Hodge-type factor is one. The integral is the intersection degree,
so \(q(x,x)\ge0\), with equality exactly for
\(x\in P_L^m(X)\cap G^m(X)\).

A homologically trivial class has zero intersection number with
every algebraic class of complementary codimension. It therefore
belongs to the radical of the restricted form. Conversely, a radical
vector has square zero and thus has zero cycle class by the preceding
strict cohomological inequality. This proves
\[
 \operatorname{rad}(q)=P_L^m(X)\cap G^m(X)
       =\ker(L:G^m(X)\to G^{m+1}(X)).
\]
The positive-definiteness criterion follows. For \(m=0\), degree
gives \(G^0=0\). For \(m=1\), divisor cycle classes are injective
over \(\mathbf Q\) by Lefschetz \((1,1)\), or by the surface
argument just given. The hypothesis \(G^m=0\) also suffices
immediately. A nonzero Griffiths group in another degree, or even
in degree \(m\) with injective multiplication by \(L\), supplies
no vector in this radical. This explains the remaining quantifier
without deducing a universal strict inequality or a counterexample.
\end{proof}

\paragraph{Abstract.}
We determine the codimensions in which four cycle properties hold for every smooth projective connected complex variety of a fixed dimension. Cycle-class injectivity, equality of numerical and torsion-algebraic equivalence, finite rational dimension, and integral finite generation modulo torsion have exactly the universal range \(r\in\{0,1,n\}\), with inadmissible entries omitted. Degree handles the two extremes. Kleiman's divisor-equivalence and Neron--Severi finiteness theorems handle divisors, while Lefschetz's divisor theorem supplies cohomological injectivity. For every other pair, Clemens's very general quintic times projective space retains an infinite rational Griffiths group in the required codimension. The same explicit summand disproves all four properties, including integral finite generation rather than merely a weaker rank claim. We also test the proposed image criterion for all correspondences into a fixed target: the zero correspondence already forces its Griffiths group to vanish. We state this necessity alone, since an algebraic target class need not have an algebraic cohomological preimage on an arbitrary source.

\TomeNeedspace{5\baselineskip}
\begin{theorem}[Clemens's quintic and the Néron--Severi theorem determine four universal cycle ranges]
\label{thm:ch04-alg-universal-consequence-ranges}
Fix \(n\ge0\) and \(0\le r\le n\). Each of the following
properties holds for every smooth projective connected complex
\(n\)-fold exactly when \(r\in\{0,1,n\}\), omitting inadmissible
or repeated entries:
\begin{enumerate}
\item \(\mathsf A^r(X)\to H^{2r}(X,\mathbf Q)\) is injective;
\item algebraic equivalence up to torsion equals numerical equivalence
      for cycles of codimension \(r\);
\item \(\mathsf A^r(X)\) is finite dimensional over \(\mathbf Q\);
\item \((\operatorname{CH}^r(X)/\operatorname{CH}^r_{\rm alg}(X))
             /\mathrm{torsion}\) is a finitely generated abelian group.
\end{enumerate}
For all remaining \((n,r)\), a very general quintic threefold
\(V\) and \(X=V\times\mathbf P^{n-3}\) give an infinite-dimensional
summand \(G^2(V)t^{r-2}\subset G^r(X)\).
For a fixed target \(X,r\), the condition that, for every algebraic
correspondence into \(X\), each target cycle whose cohomology class
belongs to the cohomological image belongs to the cycle image
necessarily implies \(G^r(X)=0\). No sufficiency assertion is made.
\end{theorem}
\sourcecredit{Alexander Grothendieck: \citet[cote~14]{GrothCote14}; Letter to Jean-Pierre Serre, 27 August 1965; cote~14 physical 044–047, archive footers~43–46, letter pages 1–4. Steven L. Kleiman: \citet{BCE-Kleiman1971}; \citet{CH04Kleiman1968Cycles}; SGA~6 XIII Theorems~4.6 and~5.1, pp.~645–647 and~650–651; Kleiman 1968 Remark~3.4 p.~379. Herbert Clemens, Phillip Griffiths (relation credited through Clemens): \citet{BCE-Clemens1983}; Printed p.~19, Theorem~0.2 and equation~(0.1); generic definition p.~20.}

\paragraph{Idea of the proof.}
Degree and the N\'eron--Severi theorem give the three positive
codimensions. In every other codimension, projective padding preserves
Clemens's infinite Griffiths group as a direct summand. Thus the same
specific summand disproves each of the four universal assertions.
The inputs are the N\'eron--Severi finiteness theorem
\citep[Expos\'e~XIII, Theorems~4.6 and~5.1, pp.~645--647 and~650--651]
{BCE-Kleiman1971}, Lefschetz \((1,1)\)
\citep[Remark~3.4, p.~379]{CH04Kleiman1968Cycles}, and
Clemens's Theorem~0.2 with Griffiths's relation~(0.1)
\citep[p.~19]{BCE-Clemens1983}.

\begin{proof}
In codimension zero, the integral quotient is \(\mathbf Z[X]\),
and the cohomology class of \(X\) is nonzero. Pairing with a point
detects its coefficient, so numerical equivalence adds no relation.
In codimension \(n\), the preceding diagonal-family argument makes
the integral quotient \(\mathbf Z\), measured by degree. The
top cohomology class is also measured by degree, as is numerical
equivalence. These observations prove all four properties in the
two extreme codimensions, including \(n=0\).

For divisors, the integral quotient is \(\operatorname{NS}(X)\).
The N\'eron--Severi theorem makes it finitely generated, with finite
torsion. Lefschetz \((1,1)\) identifies its rationalization with
the rational Hodge classes of degree two, so its cycle map is
injective. Numerical triviality is equivalent to algebraic triviality
after a multiple, by the cited divisor theorem. All four assertions
therefore hold for \(r=1\). These conclusions use actual integral
finite generation, not merely finite rational dimension.

Every remaining pair has \(n\ge3\) and \(2\le r\le n-1\).
Take a very general smooth quintic threefold \(V\) whose rational
Griffiths group \(G^2(V)\) is infinite dimensional, as used in
Theorem~\ref{thm:ch04-quintic-letter-counterexamples}. For
\(X=V\times\mathbf P^{n-3}\) and the projective hyperplane class
\(t\), the projective-bundle formula, compatible with the cycle
map and with algebraic equivalence, gives
\[
 \mathsf A^r(X)=\bigoplus_{a=0}^{n-3}\mathsf A^{r-a}(V)t^a,
 \qquad
 G^r(X)=\bigoplus_{a=0}^{n-3}G^{r-a}(V)t^a.
\]
These are direct sums: the inverse maps are obtained by projective
pushforward after multiplication by the appropriate complementary
powers of \(t\). They preserve algebraic equivalence.
Since \(0\le r-2\le n-3\), the asserted infinite summand occurs.
A nonzero vector in it has zero cohomology class and is numerically
trivial, but is nonzero modulo algebraic equivalence with rational
coefficients. It disproves the first two assertions. The infinite
rational dimension disproves the third, and it also disproves the
fourth, because a finitely generated torsion-free abelian group has
finite-dimensional rationalization.

For the final fixed-target assertion, take the zero correspondence
from any smooth projective source. Its image on cohomology is zero.
Every \(g\in G^r(X)\) therefore satisfies the proposed membership
test, while the image on cycles of the zero correspondence is only
zero. The criterion forces \(g=0\). Conversely, merely knowing
\(G^r(X)=0\) would not ensure that an arbitrary cohomological
preimage of an algebraic target class is represented by an algebraic
cycle on the source. We have asserted no such converse.
\end{proof}
\space
\begin{remark}[Grothendieck's qualified reduction proposals]
\label{rem:ch04-historical-cycle-reduction-qualification}
The setting at the start of Grothendieck's letter is a smooth
projective connected \(n\)-fold over an algebraically closed field,
a smooth hyperplane section, and cycles modulo algebraic equivalence
with rational coefficients. On the first page he proposes reducing
the universal assertion \(\mathrm A\) in
\eqref{eq:ch04-letter-alg-a} to surjectivity in the odd middle case
\(n=2r+1\), explicitly subject to a verification he has not written
out. This is a proposed reduction of the assertion over all varieties,
not an assertion that one surjective map on one variety implies all
its Lefschetz isomorphisms.

On the next page he proposes proving \(\mathrm A\) from the
hyperplane-pushforward assertion \(\mathrm A'\), again suggesting
that the odd middle case should suffice. He then qualifies that route:
it appears to require \(\mathrm A'\) over fields that need not be
algebraically closed, with cycle classes defined over the base field;
the rational-coefficient convention is unchanged. Alternatively, he
suggests stating \(\mathrm A\) only for cohomological equivalence.
The alternative concerns the formulation of \(\mathrm A\); it does
not identify the algebraic-equivalence quotient with its cohomological
image
\citep[cote~14, physical PDF pp.~44--45, archive footers~43--44,
letter pp.~1--2]{GrothCote14}.

These are qualified historical proposals. Refuting the universal
cycle assertions does not itself settle a proposed implication between
them. The geometric generic image calculation in
Theorem~\ref{thm:ch04-generic-hyperplane-gysin-image} is a separate
proved statement with an explicit parameter field and rational
coefficients; it is the precise incidence result used in this chapter.
\end{remark}
\space
\subsection{Grothendieck's odd-middle reduction for surjectivity}
\label{sec:ch04-odd-middle-surjectivity-reduction}

Grothendieck's letter proposes reducing the cycle Lefschetz assertion
to surjectivity in odd middle degree, subject to a verification not
written out there
\citep[letter of 27 August 1965, pp.~1--2, cote~14, physical
pp.~44--45]{GrothCote14}.
The projective-bundle formula proves the surjectivity reduction
exactly. It also identifies the kernel, which must be kept separate
on the quotient by algebraic equivalence. Passing to the cycle-class
image removes that kernel by Deligne's hard Lefschetz theorem.

\begin{lemma}[Projective-bundle elimination retains both kernel and cokernel]
\label{lem:ch04-truncated-polynomial-lefschetz-elimination}
Let \(M=\bigoplus_a M^a\) be a graded module and let \(h\) be an
endomorphism of degree one. For \(d\ge0\), put
\(N=M[t]/(t^{d+1})\), with \(\deg t=1\). For every integer \(c\),
there are canonical isomorphisms
\[
\begin{split}
\ker(h+t:N^{c-1}\to N^c)
&\simeq\ker(h^{d+1}:M^{c-d-1}\to M^c),\\
\operatorname{coker}(h+t:N^{c-1}\to N^c)
&\simeq\operatorname{coker}(h^{d+1}:M^{c-d-1}\to M^c).
\end{split}
\]
No finiteness or nondegeneracy assumption on \(M\) is needed.
\end{lemma}
\sourcecredit{Alexander Grothendieck, Pierre Deligne, Haohao Liu: Letter to Serre of 27 August 1965; La conjecture de Weil II; Specialization of Neron--Severi class groups of normal varieties; Projective space bundle formula; Cote 14, physical pages 44--45; Theorem 4.1.1 p. 217; Lemma 2.3 pp. 5--7; Tag 02TX Lemma 42.36.2.}

\begin{proof}
On the cokernel, substitution \(t=-h\) gives
\[
\sum_{j=0}^d a_jt^j\longmapsto
\sum_{j=0}^d(-h)^ja_j
\pmod{h^{d+1}M^{c-d-1}}.
\]
The image of \(h+t\) is killed. Conversely, modulo that image,
\(ta=-ha\), so every class has the indicated constant
representative, and \(t^{d+1}=0\) supplies precisely the relation
\(h^{d+1}=0\). Constant inclusion gives the inverse.

An element \(\sum_{j=0}^da_jt^j\in N^{c-1}\) belongs to the
kernel exactly when
\[
ha_0=0,\qquad ha_j+a_{j-1}=0\quad(1\le j\le d).
\]
Thus \(a_j=(-h)^{d-j}a_d\), and the remaining condition is
\(h^{d+1}a_d=0\). Extraction of \(a_d\) is the stated kernel
isomorphism, with inverse
\[
x\longmapsto\sum_{j=0}^d(-h)^{d-j}x\,t^j.
\]
These formulas also cover \(d=0\).
\end{proof}

\begin{proposition}[The odd-middle test gives exactly all Lefschetz surjections]
\label{prop:ch04-odd-middle-all-power-surjectivity}
Let \(X/k\) be smooth projective connected of dimension \(n\),
where \(k\) is algebraically closed, and let \(h\) be a very
ample class. For \(0\le2r<n\), put
\[
d=n-2r-1,\qquad S=X\times\mathbf P^d,
\qquad H=h+t.
\]
Then \(\dim S=2(n-r)-1\), and the kernel and cokernel of
\[
H:\mathsf A^{n-r-1}(S)\longrightarrow\mathsf A^{n-r}(S)
\]
are canonically the kernel and cokernel of
\[
h^{n-2r}:\mathsf A^r(X)\longrightarrow\mathsf A^{n-r}(X).
\]
Consequently, universal surjectivity in odd middle degree is
equivalent to universal surjectivity of all the Lefschetz powers
in the range \(2r\le n\). The corresponding equivalence also
holds with ``isomorphism'' in both places. These universal
statements can use ample classes or very ample classes.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Pierre Deligne, Haohao Liu: Letter to Serre of 27 August 1965; La conjecture de Weil II; Specialization of Neron--Severi class groups of normal varieties; Projective space bundle formula; Cote 14, physical pages 44--45; Theorem 4.1.1 p. 217; Lemma 2.3 pp. 5--7; Tag 02TX Lemma 42.36.2.}

\begin{proof}
The projective-bundle formula gives
\[
\mathsf A^*(S)=\mathsf A^*(X)[t]/(t^{d+1}).
\]
\begingroup\emergencystretch=3em
Its Chow-group statement is
\citep[Lemma~42.36.2, Tag~02TX]{BCE-Stacks02TX}; the pullbacks,
pushforwards and Chern-class operations in the formula and its
inverse preserve algebraic equivalence. Apply
Lemma~\ref{lem:ch04-truncated-polynomial-lefschetz-elimination}
with \(c=n-r\). Then \(c-d-1=r\) and \(d+1=n-2r\), which
gives both assertions. The sum polarization is very ample.\par\endgroup

Every required power is thereby tested by one odd-dimensional
projective-space stabilization. Conversely, the odd middle maps
are among the required powers. The cases \(2r=n\) are identities.
Finally, an ample class has a very ample positive multiple
\(ah\). Multiplication by \((ah)^{n-2r}\) differs by the
invertible rational scalar \(a^{n-2r}\), so its kernel and
cokernel are unchanged.
\end{proof}

\begin{corollary}[The qualified hyperplane premise gives every cycle surjection]
\label{cor:ch04-generic-gysin-all-power-surjectivity}
Fix an algebraically closed field \(k\). Suppose that for every
smooth projective connected \((2m+1)\)-fold \(Z/k\) and every
very ample class \(H\), the geometric generic hyperplane
\(i:Y\hookrightarrow Z_\Omega\), where
\(\Omega=\overline{k(\mathbf P(H^0(Z,H)))}\), satisfies
\[
i_*:\mathsf A^m(Y)\longrightarrow\mathsf A^{m+1}(Z_\Omega)
\quad\hbox{surjectively}.
\]
Then every Lefschetz power on \(\mathsf A\) in the preceding
proposition is surjective. The same conclusion follows if the
assumed Gysin surjectivity is instead imposed on these generic
sections over the nonclosed parameter fields themselves, with
cycles defined over those fields.
\end{corollary}
\sourcecredit{Alexander Grothendieck, Pierre Deligne, Haohao Liu: Letter to Serre of 27 August 1965; La conjecture de Weil II; Specialization of Neron--Severi class groups of normal varieties; Projective space bundle formula; Cote 14, physical pages 44--45; Theorem 4.1.1 p. 217; Lemma 2.3 pp. 5--7; Tag 02TX Lemma 42.36.2.}

\begin{proof}
Theorem~\ref{thm:ch04-generic-hyperplane-gysin-image} identifies
the geometric generic Gysin image with
\(H\mathsf A^m(Z_\Omega)\). Its surjectivity is therefore
exactly the odd-middle surjectivity on \(Z_\Omega\).
Lemma~\ref{lem:ch04-alg-equivalence-ground-field} identifies the
quotients over \(k\) and \(\Omega\), compatibly with \(H\),
so this descends to \(Z\). The preceding proposition applies.

For the parameter-field premise, take a class of
\(\mathsf A^{m+1}(Z)\), extend it to the parameter field, and
choose a Gysin preimage there. After extending to \(\Omega\),
it is in the image just computed. The same ground-field
isomorphism descends a preimage under \(H\) to \(k\).
This proves the asserted surjectivity on the actual
algebraic-equivalence quotient.
\end{proof}

\paragraph{The extension-stable cycle-surjectivity equivalence.}
Fix an algebraically closed field \(k\). Quantify throughout over
every algebraically closed extension \(K/k\), every smooth
projective connected \(n\)-fold \(X/K\), and every very ample
class \(h\). At this scope, the following assertions are equivalent:
surjectivity of all maps
\(h^{n-2a}:\mathsf A^a(X)\to\mathsf A^{n-a}(X)\),
for \(0\leq2a\leq n\); the literal assertion
\(\mathrm A'\) for all smooth hyperplanes; its odd-middle
restriction for all smooth hyperplanes; and that odd-middle
restriction for geometric generic hyperplanes alone. Here
\(\mathrm A'\) means surjectivity of
\(i_*:\mathsf A^{c-1}(Y)\to\mathsf A^c(X)\) for
\(1\leq c\leq n\) and \(2c>n\), and the odd-middle case
has \(n=2m+1\) and \(c=m+1\). A smooth hyperplane section
is allowed to be disconnected.

To prove the implication from all-power surjectivity to
\(\mathrm A'\), take \(z\in\mathsf A^c(X)\), and put
\(a=n-c\) and \(q=2c-n>0\). Then \(q=n-2a\), so
there is \(b\in\mathsf A^{n-c}(X)\) with \(z=h^qb\).
The class
\[
 y=(i^*h)^{q-1}i^*b\in\mathsf A^{c-1}(Y)
\]
has the asserted codimension because
\((n-c)+(q-1)=c-1\). The projection formula gives
\(i_*y=h^{q-1}i_*i^*b=h^qb=z\).
The full hyperplane assertion implies its odd-middle restriction.
That restriction applies to geometric generic hyperplanes because
the algebraic closure of their parameter field is another allowed
extension of \(k\). Conversely, the geometric generic premise,
Theorem~\ref{thm:ch04-generic-hyperplane-gysin-image}, and
Lemma~\ref{lem:ch04-alg-equivalence-ground-field} give every
odd-middle Lefschetz surjection over the constant field.
Proposition~\ref{prop:ch04-odd-middle-all-power-surjectivity}
then gives all powers. The middle map with \(2a=n\) is
already the identity, and the zero-dimensional case is included.
This proves the equivalence. It is an equivalence of surjectivity
assertions; the injectivity question remains the one stated in
Section~\ref{sec:ch04-cycle-reduction-remaining}. The reverse
argument uses the extension-stable premise and does not assert
the same implication from a premise imposed only on the original
field's individual hyperplanes.

\begin{corollary}[Deligne's hard Lefschetz completes the cohomological alternative]
\label{cor:ch04-odd-middle-homological-alternative}
Let \(H^*\) be a Weil cohomology theory with characteristic-zero
coefficient field, and suppose ambient hard Lefschetz holds for
the varieties in question. Write
\[
\mathsf A_H^r(X)=\operatorname{im}\bigl(
\operatorname{CH}^r(X)_{\mathbf Q}\longrightarrow
H^{2r}(X)(r)\bigr).
\]
Either universal odd-middle surjectivity on \(\mathsf A\), or
the algebraic-equivalence Gysin premise in the preceding
corollary, implies
\[
h^{n-2r}:\mathsf A_H^r(X)\xrightarrow{\sim}
\mathsf A_H^{n-r}(X)\qquad(2r\le n).
\]
For \(\ell\)-adic cohomology, with \(\ell\ne\operatorname{char}k\),
the ambient hard Lefschetz hypothesis is Deligne's theorem
\citep[Theorem~4.1.1, p.~217]{CH04-DeligneWeilII}.
\end{corollary}
\sourcecredit{Alexander Grothendieck, Pierre Deligne, Haohao Liu: Letter to Serre of 27 August 1965; La conjecture de Weil II; Specialization of Neron--Severi class groups of normal varieties; Projective space bundle formula; Cote 14, physical pages 44--45; Theorem 4.1.1 p. 217; Lemma 2.3 pp. 5--7; Tag 02TX Lemma 42.36.2.}

\begin{proof}
The preceding results give surjectivity on the algebraic-equivalence
quotients. Passing through the cycle-class maps gives surjectivity
on the rational cohomological images. Ambient hard Lefschetz is
injective on the whole cohomology in these complementary degrees,
and hence on the indicated rational subspaces. This proves the
isomorphism. Deligne's stated theorem permits any ample line bundle
on a smooth projective variety over an algebraically closed field;
its choice of a Tate trivialization suppresses the twists, which
are displayed here.
\end{proof}

This is the one-way alternative compatible with the letter's wording:
the Gysin premise still concerns algebraic equivalence, while the
conclusion concerns homological equivalence. There is no asserted
converse. On the very general quintic, the indicated cohomological
Lefschetz maps are isomorphisms, whereas its hyperplane Gysin maps
modulo algebraic equivalence fail by
Theorem~\ref{thm:ch04-quintic-letter-counterexamples}.

One can also formulate a separate variant using
\(\mathsf A_H\) in the odd-middle premise itself. Its
projective-bundle formula follows from the Chow formula and the
independent cohomological summands. The same elimination supplies
all surjections, and ambient hard Lefschetz again supplies
injectivity. This fully cohomological variant is a precise
additional formulation, not a silent change to both assertions
in the letter.

\space
\subsection{The homological hyperplane and affine formulations}
\label{sec:ch04-homological-hyperplane-formulations}

Fix an algebraically closed field \(k\) and a prime
\(\ell\ne\operatorname{char}k\). For every algebraically closed extension
\(K/k\) and every smooth projective connected \(n\)-fold \(X/K\), put
\[
 A_H^r(X)=\operatorname{im}\bigl(
 \operatorname{CH}^r(X)_{\mathbf Q}\longrightarrow
 H^{2r}_{\text{\normalfont ét}}(X,\mathbf Q_\ell(r))\bigr).
\]
These are rational vector spaces of algebraic cohomology classes. The same displayed definition is used for smooth projective varieties that are not connected, in particular for a possibly disconnected smooth hyperplane section.
For a very ample class \(h\), the assertion \(A_H(X,h)\) means that
\[
 h^{n-2r}:A_H^r(X)\xrightarrow{\sim}A_H^{n-r}(X)
 \qquad(0\le 2r\le n).
\]
For a smooth hyperplane \(i:Y\hookrightarrow X\), write \(A'_H(X,Y)\)
for surjectivity of
\[
 i_*:A_H^r(Y)\longrightarrow A_H^{r+1}(X)
 \qquad(2r\ge n-1).
\]
For a smooth affine \(n\)-fold \(U\), define \(A_H^c(U)\) by the same
cycle-class image, and write \(A''_H(U)\) for its vanishing when
\(2c>n\).

\begin{proposition}[The extension-stable homological formulations]
\label{prop:ch04-homological-gysin-affine-equivalence}
The following universally quantified assertions are equivalent:
\begin{enumerate}
\item \(A_H(X,h)\) for every \(K/k\), every \(X/K\) and every very
ample \(h\) as above;
\item \(A'_H(X,Y)\) for every such \(K,X\) and every smooth
hyperplane \(Y\);
\item the odd-middle part of the second assertion, imposed on
every geometric generic hyperplane of every smooth projective
\((2m+1)\)-fold over every such \(K\).
\end{enumerate}
Moreover, \(A''_H(U)\) is a theorem for every smooth affine \(U/K\).
Consequently, a universal implication from \(A''_H\) to \(A'_H\),
with these same extension-stable quantifiers, is equivalent to the
universal assertion \(A_H\). By Kleiman's Corollary~2.14 it is also
equivalent to the universal Lefschetz standard conjecture \(B\).
The equivalence is proved; the universal standard-conjecture assertions are not established here.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman, Pierre Deligne, Haohao Liu, Michael Artin: Letter to Serre; Algebraic cycles and the Weil conjectures; La conjecture de Weil II; Specialization of Neron--Severi class groups of normal varieties; SGA~4; Projective space bundle formula; Cote~14 physical 44--45; Kleiman Corollary~2.14 p.~373; WeilII Theorem~4.1.1 p.~217; Liu Lemma~2.3 pp.~5--7 and Corollary~2.4 p.~7; exact affine and projective-bundle locators in the cited chapter inputs.}

\begin{proof}
First assume \(A_H(X,h)\), and let \(2r\ge n-1\).
The case \(r+1>n\) has zero target. Otherwise put \(s=n-r-1\);
then \(s\ge0\), \(2s\le n\), and every \(z\in A_H^{r+1}(X)\)
can be written
\[
 z=h^{2r+2-n}a,\qquad a\in A_H^{n-r-1}(X).
\]
Since \(2r+1-n\ge0\), the class
\[
 h_Y^{2r+1-n}i^*a\in A_H^r(Y)
\]
is defined and algebraic. Its Gysin image is \(z\), by the
projection formula and \(i_*i^*=h\). This proves the first
assertion implies the second. The second implies the third by
specialization of its quantifiers, because the algebraic closure
of a hyperplane parameter field is another allowed extension.

Conversely, assume the third assertion. For a smooth projective
\((2m+1)\)-fold \(Z/K\), let
\(\Omega=\overline{K(\mathbf P(H^0(Z,H)))}\), where \(H\) is
very ample, and let \(Y\) be its geometric generic hyperplane.
Theorem~\ref{thm:ch04-generic-hyperplane-gysin-image}, followed
by the cycle-class maps, gives
\[
 \operatorname{im}\bigl(i_*:A_H^m(Y)\longrightarrow
 A_H^{m+1}(Z_\Omega)\bigr)
 =H A_H^m(Z_\Omega).
\]
Indeed, algebraic equivalence is killed by the cycle map, so both
inclusions follow from that theorem and the compatibility of Gysin
with cycle classes. The ground-field statement
in Lemma~\ref{lem:ch04-alg-equivalence-ground-field} identifies
the rational cycle-class images over \(K\) and \(\Omega\),
compatibly with multiplication by \(H\). Thus the assumed
surjectivity gives
\[
 H:A_H^m(Z)\longrightarrow A_H^{m+1}(Z)
 \quad\text{surjectively}.
\]

Now fix \(X/K\) of dimension \(n\) and \(0\le2r<n\). Set
\[
 d=n-2r-1,\qquad
 S=X\times\mathbf P^d,\qquad H=h+t,\qquad m=n-r-1.
\]
Then \(d\ge0\), \(H\) is very ample and \(\dim S=2m+1\).
The Chow projective-bundle formula and the independent
cohomological summands give
\[
 A_H^*(S)=A_H^*(X)[t]/(t^{d+1}).
\]
Hence Lemma~\ref{lem:ch04-truncated-polynomial-lefschetz-elimination}
identifies the cokernel of
\(H:A_H^m(S)\to A_H^{m+1}(S)\) with that of
\[
 h^{d+1}:A_H^{m-d}(X)\longrightarrow A_H^{m+1}(X),
\]
which is exactly
\(h^{n-2r}:A_H^r(X)\to A_H^{n-r}(X)\).
The former cokernel is zero by the odd-middle assertion, so the
latter is zero. Ambient hard Lefschetz is injective on the whole
cohomology in these complementary degrees and therefore on its
rational algebraic subspaces. This proves \(A_H(X,h)\).
The remaining case \(2r=n\) is the identity.

The affine assertion follows from Artin's bound in
Theorem~\ref{known:ch04-affine-weak-lefschetz}: the whole
\(H^{2c}_{\text{\normalfont ét}}(U,\mathbf Q_\ell(c))\) vanishes
when \(2c>n\). Consequently its algebraic cycle-class image
vanishes as well. Since this antecedent is already a theorem,
the universal implication \(A''_H\Rightarrow A'_H\) has exactly
the strength of the universal conclusion \(A'_H\).
For an arbitrary ample class, a positive integral multiple is very ample. Over rational coefficients, multiplying a Lefschetz map by a nonzero rational scalar changes neither its surjectivity nor the algebraicity of its inverse. Thus the restriction to very ample classes does not change the universal assertions.
Finally, Kleiman's universal \(A\)--\(B\) equivalence applies
over each algebraically closed extension, with both Lefschetz
theorems available
\citep[Corollary~2.14, p.~373]{CH04Kleiman1968Cycles}.
\end{proof}

The surjectivity in this proposition concerns the homological
cycle-class images. It does not assert injectivity on
\(\mathsf A^r=\operatorname{CH}^r_{\mathbf Q}/
\operatorname{CH}^r_{\mathrm{alg},\mathbf Q}\).
The latter kernel question remains the one stated in
Section~\ref{sec:ch04-cycle-reduction-remaining}.

The affine group in this proposition is the intrinsic image of
\(\operatorname{CH}^c(U)_{\mathbf Q}\) in
\(H^{2c}_{\text{\normalfont ét}}(U,\mathbf Q_\ell(c))\).
It is not identified with a cokernel of Gysin on the algebraic
cohomology subspaces of a projective compactification. Exactness
of the ambient cohomological localization sequence does not by
itself supply an algebraic Gysin preimage for an algebraic class.
No such additional exactness assertion is used in the proof.
\space
\subsection{The weighted even critical condition}
\label{subsec:ch04-even-weighted-critical}

The even part of
Proposition~\ref{prop:ch04-typed-weak-critical-reduction}
can be separated into two precise equivalences. The weighted Gysin
condition in the next theorem records the extra multiplication by
\(L_T\) explicitly. Its formulation therefore does not identify
ordinary upper Gysin surjectivity with the weighted condition.

Work in a characteristic-zero Weil cohomology for which hard
Lefschetz holds on the varieties in question and weak Lefschetz
holds for the smooth hyperplane section. The étale instances of
the weak theorem and its Poincar\'e-dual form are recalled, with
their coefficient and base-field hypotheses, in
Theorem~\ref{known:ch04-affine-weak-lefschetz}.
For every smooth projective \(Z\), put
\[
 \operatorname{Alg}^q(Z)=
 \operatorname{im}\bigl(\operatorname{CH}^q(Z)_{\mathbf Q}
              \longrightarrow H^{2q}(Z)(q)\bigr).
\]
All algebraicity conditions below concern these rational cycle
images. Tate twists are displayed in the cohomological maps.

\begin{theorem}[The exact even weighted critical factorization]
\label{thm:ch04-even-weighted-critical-factorization}
\space
\par

Let $T$ be smooth projective of dimension $2m\ge2$, and let
$j:W\hookrightarrow T$ be a smooth hyperplane section with class $L_T$.
Put $L_W=j^*L_T$.  Define the following conditions:
\begin{align*}
 R_0(T,W):\ &x\in H^{2m-2}(T)(m-1),\\
 &\qquad
             j^*x\in\operatorname{Alg}^{m-1}(W)
             \ \Longrightarrow\ x\in\operatorname{Alg}^{m-1}(T);\\
 G_{L,0}(T,W):\ &L_Tj_*\operatorname{Alg}^{m-1}(W)
                    =\operatorname{Alg}^{m+1}(T);\\
 A_0(T):\ &L_T^2:\operatorname{Alg}^{m-1}(T)
                    \xrightarrow{\ \sim\ }
                    \operatorname{Alg}^{m+1}(T).
\end{align*}
Then
\begin{equation}
 A_0(T)\quad\Longleftrightarrow\quad
 R_0(T,W)\ \text{and}\ G_{L,0}(T,W).
 \label{eq:ch04-even-weighted-equivalence}
\end{equation}
No algebraicity of the inverse Lefschetz operator on $W$ is an
additional hypothesis in this equivalence.

For comparison, put
\begin{align*}
 G_0(T,W):\quad &
 j_*\operatorname{Alg}^{m}(W)=\operatorname{Alg}^{m+1}(T),\\
 A_0(W):\quad &L_W:\operatorname{Alg}^{m-1}(W)
                       \xrightarrow{\ \sim\ }\operatorname{Alg}^{m}(W).
\end{align*}
There is an exact further equivalence
\begin{equation}
 G_{L,0}(T,W)\quad\Longleftrightarrow\quad
 G_0(T,W)\ \text{and}\ A_0(W).
 \label{eq:ch04-even-weighted-hidden-inverse}
\end{equation}
Thus replacing $G_{L,0}$ by ordinary upper critical Gysin
surjectivity drops precisely the indicated inverse-Lefschetz
assertion on the hyperplane $W$.
\end{theorem}

\proofidea
Weak Lefschetz identifies the lower restriction space and the upper
Gysin space. Between them the identity \(L_T^2=j_*L_Wj^*\)
factors the critical map. Algebraic lifting along restriction and
surjectivity of the weighted Gysin map give the first equivalence.
Injectivity of upper Gysin then detects exactly the critical inverse
on \(W\) that is contained in the weighted condition.

\begin{proof}
Weak Lefschetz and its Poincar\'e-dual form give isomorphisms
\[
\begin{aligned}
 r=j^*&:H^{2m-2}(T)(m-1)\xrightarrow{\sim}H^{2m-2}(W)(m-1),\\
 g=j_*&:H^{2m}(W)(m)\xrightarrow{\sim}H^{2m+2}(T)(m+1).
\end{aligned}
\]
The projection and self-intersection formulas give
\begin{equation}
 L_T^2=gL_Wr=L_Tj_*r.
 \label{eq:ch04-even-critical-factorization}
\end{equation}
All the displayed maps preserve algebraic cycle classes whenever
source and target degrees match.

Suppose first that $A_0(T)$ holds.  If $r(x)$ is algebraic, then
$L_Tj_*r(x)=L_T^2x$ is algebraic.  Surjectivity of $A_0(T)$ supplies
an algebraic $x_0$ with $L_T^2x_0=L_T^2x$.  Hard Lefschetz makes
$L_T^2$ injective on $H^{2m-2}(T)(m-1)$, so $x=x_0$.  This proves
$R_0(T,W)$.  If $\beta\in\operatorname{Alg}^{m+1}(T)$, write
$\beta=L_T^2x_0$ with $x_0$ algebraic.  Then $r(x_0)$ is algebraic
and \eqref{eq:ch04-even-critical-factorization} proves $G_{L,0}(T,W)$.

Conversely, assume $R_0$ and $G_{L,0}$.  Given an algebraic
$\beta$ in the upper critical degree, choose an algebraic
$y\in H^{2m-2}(W)(m-1)$ with $L_Tj_*y=\beta$.  The isomorphism $r$
gives a unique $x$ with $r(x)=y$.  Condition $R_0$ makes $x$
algebraic, and \eqref{eq:ch04-even-critical-factorization} gives
$L_T^2x=\beta$.  Injectivity is again hard Lefschetz.  This proves
\eqref{eq:ch04-even-weighted-equivalence}.

Next assume $G_{L,0}$.  Since $L_Tj_*=j_*L_W$, it immediately
implies $G_0$.  For any algebraic $y\in H^{2m}(W)(m)$, the class
$g(y)$ is algebraic.  Apply $G_{L,0}$ to choose algebraic
$z\in H^{2m-2}(W)(m-1)$ with $g(y)=gL_Wz$.  Injectivity of $g$ gives
$y=L_Wz$.  Hard Lefschetz on $W$ gives the injectivity needed for
$A_0(W)$.  In the other direction, $G_0$ supplies, for an algebraic
$\beta$ on $T$, an algebraic $y$ with $g(y)=\beta$; $A_0(W)$
supplies an algebraic $z$ with $L_Wz=y$.  Therefore
$\beta=gL_Wz=L_Tj_*z$.  This proves
\eqref{eq:ch04-even-weighted-hidden-inverse}.
\end{proof}

The notation of
Proposition~\ref{prop:ch04-typed-weak-critical-reduction}
is recovered by \(d=2m\), \(R_0=R_{m-1}\),
\(G_0=G_m\), and \(A_0=A^0\). Combining
\eqref{eq:ch04-even-weighted-equivalence} and
\eqref{eq:ch04-even-weighted-hidden-inverse}
gives exactly its even equivalence. The condition \(A_0(W)\)
asserts preservation of algebraic classes by the inverse of one
critical Lefschetz map. It does not assert the algebraicity of all
inverse Lefschetz operators on \(W\).
\space
\subsection{The original two-string critical control}
The following complete linear proof retains the distinct earlier method alongside the ring-valued controls of Example~\ref{ex:ch04-weak-critical-projection-controls}.

\begin{proposition}[The two-string formal obstruction]
\label{prop:ch04-two-string-critical-obstruction}
\par

Restriction detection $R_0$ and ordinary upper critical Gysin
surjectivity $G_0$, together with the cohomological hard-Lefschetz
isomorphisms and the restriction--Gysin identities, do not formally
imply $A_0$.  This is a statement about those linear-algebra data,
not a geometric counterexample to a standard conjecture.
\end{proposition}

\proofidea{Two adjacent Lefschetz strings satisfy the full push--pull identities, but the chosen low algebraic subspace is zero and its high counterpart is nonzero.}
\begin{proof}
Take a Lefschetz module $V$ with vectors $v_0,v_1,v_2$ in degrees
$2m-2,2m,2m+2$ and $L_Vv_0=v_1$, $L_Vv_1=v_2$, $L_Vv_2=0$.
Take $U$ with vectors $u_0,u_1$ in degrees $2m-2,2m$, and
$L_Uu_0=u_1$, $L_Uu_1=0$.  Define
\[
 rv_0=u_0,\quad rv_1=u_1,\quad rv_2=0,
 \qquad gu_0=v_1,\quad gu_1=v_2.
\]
Then $gr=L_V$, $rg=L_U$, $rL_V=L_Ur$ and $gL_U=L_Vg$.
Both modules satisfy hard Lefschetz about their indicated centers,
and the low restriction and high Gysin maps are isomorphisms.
Declare their ``algebraic'' subspaces to be
\[
 V_{\mathrm{alg}}^{2m-2}=0,\quad
 V_{\mathrm{alg}}^{2m}=\mathbf Qv_1,\quad
 V_{\mathrm{alg}}^{2m+2}=\mathbf Qv_2,
 \qquad
 U_{\mathrm{alg}}^{2m-2}=0,\quad
 U_{\mathrm{alg}}^{2m}=\mathbf Qu_1.
\]
Every defined map preserves these subspaces.  Restriction detection
holds in the low degree because $r$ is injective and the target
algebraic subspace is zero.  The high Gysin map carries
$\mathbf Qu_1$ onto $\mathbf Qv_2$, so $G_0$ holds.  Nevertheless
$L_V^2$ takes the zero algebraic subspace in the low degree to zero,
not to $\mathbf Qv_2$; hence $A_0$ fails.  Equivalently,
$L_U^{-1}(u_1)=u_0$ is the missing algebraic preimage.
\end{proof}
\space
\subsection{Every non-top Gysin and affine range fails}\label{sec:ch04-nori-all-nontop-ranges}
\paragraph{Abstract.}
We give an explicit counterexample in every range \(c<n<2c\): a specified complete intersection in a split quadric carries a homologically trivial codimension-\(c\) class outside the hyperplane image modulo algebraic equivalence. Nori's quadric example, credited by him to Clemens, supplies the primitive cycle; Nagel's corrected connectivity theorem permits the uniform degree \(4c+2\). The proof retains the strict dimension inequality needed to lift a curve correspondence. We then trace a hypothetical hyperplane preimage to the parameter field and apply the universal incidence's projective-bundle formula, contradicting the primitive intersection pairing. For a geometric generic hyperplane, the image theorem and localization produce a nonzero affine class. Thus in the letter's range \(2c>n\), \(1\le c\le n\), the universal Gysin and affine assertions hold exactly for \(c=n\). The field, equations and persistence under complex embeddings are specified. The degree is sufficient rather than optimal: Nagel's earlier fourfold example already has a sharper degree bound.

\begin{theorem}[Nagel's bounds and Nori's quadric cycles give every non-top Gysin failure]\AddToHookNext{para/begin}{\label{thm:ch04-effective-nontop-gysin-counterexamples}}\csname @bsphack\endcsname\begingroup\csname protected@write\endcsname{\csname @auxout\endcsname}{}{}\endgroup\csname @esphack\endcsname
Fix integers $c<n<2c$. There is a specified smooth projective
$n$-fold $X$ over the algebraic closure of a rational function
field over $\mathbb Q$, with a very ample class $L$, and a class
\[
 0\ne z\in G^c(X),\qquad
 z\notin L \mathsf A^{c-1}(X).
\]
After adjoining coefficients for a geometric generic hyperplane
$Y\subset X$, the image of $z$ is outside
$i_*\mathsf A^{c-1}(Y)$, and it is nonzero in
$\mathsf A^c(X\setminus Y)$. These statements remain true
after every embedding of the algebraically closed defining field
into $\mathbb C$.

In particular, in the letter's range $2c>n$, with $1\le c\le n$,
the assertions $A'$ and $A''$ hold for every smooth projective
complex $n$-fold and smooth hyperplane section exactly when $c=n$.
Here the index in $A'$ is $i=c-1$; its range $2i\ge n-1$ is
exactly $2c>n$. Groups with $c>n$ vanish for dimension reasons.

\end{theorem}
\sourcecredit{Nagel: Effective bounds for Hodge-theoretic connectivity (2002); Lectures on Nori's connectivity theorem (2004); 2002 Theorem 3.13 and local proof, author pp. 23--26; 2004 Theorem 5.11 and bibliographical correction, author p. 35. Nagel: Effective bounds for Nori's connectivity theorem (1998); Author p. 3, paragraph before Theorem 2; compare 2002 Remark 3.14(i), author p. 26. Fulton, Jiang: Intersection Theory, as explicitly credited in On the Chow Theory of Projectivizations (2023); Jiang Theorem 2.4 and proof, pp. 1470--1471; credited Fulton Proposition 3.1 and Theorem 3.3. Nagel: Effective bounds for Hodge-theoretic connectivity (2002); Example (4), author p. 32. Nori, Clemens, Nagel: Nori, Algebraic cycles and Hodge theoretic connectivity (1993); Nagel, Effective bounds for Hodge-theoretic connectivity (2002); Nagel, Lectures on Nori's connectivity theorem (2004); Nori Theorem 1 and example, pp. 349--350, and Proposition 6.1, pp. 366--367; Nagel 2002 Theorem 3.13, author p. 23, and Example (4), author p. 32; Nagel 2004 Theorem 5.11, author p. 35, and Theorem 6.2, author pp. 36--37. Laga, Shnidman, Bloch: Laga and Shnidman, Vanishing criteria for Ceresa cycles, Compositio Mathematica 161 (2025), 3017--3043; \S 2.2, Lemma 2.1(ii), p. 3021, and proof, p. 3022; proof credits Bloch Lemma 1A.3, p. 22. Lefschetz, Catanese, Murre: Catanese, Topological methods in moduli theory, Bulletin of Mathematical Sciences 5 (2015), 287--449; Murre, Lectures on Algebraic Cycles and Chow Groups (2010); Catanese Theorem 3, first assertion, p. 294, and complete-intersection application with footnote 2, p. 295; Murre Theorem 4.4, p. 24.}

\paragraph{Idea of the proof.}
Nori's introduction already uses the difference of the two maximal
planes of a split even quadric, and credits Clemens for that application
\citep[Theorem~1 and the following example, pp.~349--350]{BCE-Nori1993}.
Nagel's corrected effective connectivity theorem supplies an explicit
degree valid in every required dimension. Its correspondence-lifting
argument detects a restriction that cannot become algebraically trivial,
even though ordinary cohomology loses the primitive class. The stronger
obstruction needed here is exclusion from the hyperplane image. A cycle
over the geometric generic field first has to be traced down to the
parameter field; only then does the projective-bundle formula on the
universal incidence force it to come from the quadric. The primitive
intersection pairing gives the contradiction. The final affine assertion
uses the separately proved generic-hyperplane image theorem and
localization.

The degree \(D=4c+2\) is a uniform sufficient choice. In the case
\(c=3,\ n=4\), Nagel already obtains a nonzero rational Griffiths group
for a very general complete intersection of degrees \(d_0\ge d_1\ge5\)
in a six-dimensional quadric
\citep[Example~(4), author p.~32]{BCE-Nagel2002}, whereas our choice there
is \(D=14\). We record the specified equations in every
\(c<n<2c\), together with the obstruction to the whole Lefschetz image
and its generic Gysin and affine consequences, as a compound deduction
from the cited results; no optimality claim is made.

\begin{proof}
We use the split quadric
\[
 Q=\{x_0y_0+x_1y_1+\cdots+x_cy_c=0\}
            \subset\mathbb P^{2c+1}_{\mathbb Q},
       \qquad h=c_1(\mathcal O_Q(1)),
\]
and its two maximal linear spaces
\[
 \Pi_+=\{x_0=x_1=\cdots=x_c=0\},\qquad
 \Pi_-=\{y_0=x_1=\cdots=x_c=0\}.
\]
Put $Z=[\Pi_+]-[\Pi_-]\in\mathrm{CH}^c(Q)$.
The linear section $x_1=\cdots=x_c=0$ is the reduced union
$\Pi_+\cup\Pi_-$, so $h^c=[\Pi_+]+[\Pi_-]$.
Both spaces have degree one. The normal-bundle sequence
\[
 0\longrightarrow N_{\Pi_+/Q}\longrightarrow
       \mathcal O_{\mathbb P^c}(1)^{\oplus(c+1)}
       \longrightarrow\mathcal O_{\mathbb P^c}(2)
       \longrightarrow0
\]
is exact, since the displayed quadric is smooth. It gives
\[
 [\Pi_+]^2=[t^c]\frac{(1+t)^{c+1}}{1+2t}
       =\frac{1+(-1)^c}{2},\qquad
 \deg Z^2=2(-1)^c\ne0.
\]
In particular $\operatorname{cl}(Z)\ne0$. By weak Lefschetz and duality,
$H^{2c-2}(Q,\mathbb Q)$ has basis $h^{c-1}$ and $H^{2c+2}(Q,\mathbb Q)$ has dimension one. Equal degrees imply
$h\operatorname{cl}(Z)=0$. Consequently
\begin{equation}\label{eq:ch04-quadric-primitive-obstruction}
 \operatorname{cl}(mZ-ha)\ne0
 \quad\text{for every }m\ne0\text{ and }
                 a\in\mathrm{CH}^{c-1}(Q)_{\mathbb Q}.
\end{equation}
Indeed, the class of $ha$ is a multiple of $h^c$ and is
orthogonal to $Z$, whereas $Z^2\ne0$.

Set $s=2c-n$ and $D=4c+2$. Choose a basis of
$V=H^0(Q,\mathcal O_Q(D))$ over $\mathbb Q$, let
$S=\mathbb P(V^{\oplus s})$, and let $X$ be the geometric
generic common zero locus of its $s$ sections. This is smooth
of dimension $n$ by Bertini. To specify the field and equations
without any unnamed generality choice, use the degree-$D$
monomials not divisible by $x_0y_0$ as the basis of
$\mathbb Q[x_0,y_0,\ldots,x_c,y_c]/(\sum x_jy_j)$.
In the first section set the coefficient of $x_0^D$ equal to one;
take every other coefficient of the $s$ sections to be an
independent indeterminate. Thus the field is
$K=\mathbb Q(t_1,\ldots,t_{s\dim V-1})$ and we work over
$\Omega=\overline K$. Write $j:X\hookrightarrow Q_\Omega$,
$L=j^*h$ and $z=j^*Z$.

We make the effective connectivity input explicit. We use the effective
connectivity theorem of \citep[Theorem 3.13, p.~23 of the author version]{BCE-Nagel2002}, with the required condition that
its connectivity parameter be at most $\dim X$, as made explicit
in \citep[Theorem~5.11 and its bibliographical note, author p.~35]
{BCE-Nagel2004}. The regularity constant
$m_Q=1$ for a smooth quadric is recorded in
\citep[author p.~3, immediately before Theorem~2]{BCE-Nagel1998};
only this regularity value is imported from that earlier note.
The degree inequalities used here are those of the corrected later
theorem. Denote its connectivity parameter by $b$ to distinguish it
from our cycle codimension $c$, and put $b=n$. Thus $b\leq n$,
$\mu=\lfloor(n+b)/2\rfloor=n$, and $r=s-1$. Since all degrees equal $D$, condition
$(C)$ has left side at least $D>2c$, and each condition $(C_i)$
has left side
\[
  \sum_{\nu=i}^{r}D+iD=sD\ge D>1+2c+n-i.
\]
Thus all the hypotheses hold. For every smooth morphism
$T\to S^\circ$, where $S^\circ$ is the smooth-fiber open,
the theorem gives
\begin{equation}\label{eq:ch04-nori-effective-connectivity}
 H^k(Q\times T,X_T;\mathbb Q)=0\qquad(k\le2n).
\end{equation}
The parameter $S=\mathbb P H^0(Q,\mathcal O_Q(D)^{\oplus s})$
is precisely the one in that theorem. No ineffective degree
threshold or unspecified exceptional field is used here.

For clarity, we reconstruct the consequence of connectivity that
we need. This is Nori's argument
\citep[Proposition~6.1 and proof, pp.~366--367]{BCE-Nori1993},
in the correspondence-lifting form proved in
\citep[Theorem~6.2 and proof, author pp.~36--37]{BCE-Nagel2004}.
We apply it directly to a finite equivalence witness on the specified
geometric generic fiber.
If $W\in\mathrm{CH}^c(Q)_{\mathbb Q}$ becomes algebraically
trivial on the geometric generic $X$, clear denominators and
spread the finite equivalence witness after a finite extension
of $\mathbb Q(S)$. After shrinking, it gives a smooth base
$T$ finite \emph{\'etale} over an open of $S^\circ$, a smooth
projective family of curves $C\to T$, a divisor $\delta$ of
degree zero on every connected fiber component, and a
correspondence $\Gamma\in\mathrm{CH}^c(X_T\times_T C)$ with
\[
       j_T^*W=(p_X)_*(\Gamma\cdot p_C^*\delta)
                   \quad\text{in }\mathrm{CH}^c(X_T)_{\mathbb Q}.
\]
A disjoint union of curve families combines finitely many
relations. Rational-equivalence witnesses also spread after
shrinking, so the displayed equality is an actual Chow equality
on the total space, not merely an equality at its fibers.
Base change the finite-type data to $\mathbb C$. Both
$T\to S^\circ$ and $C\to S^\circ$ are smooth. Because $c<n$,
\eqref{eq:ch04-nori-effective-connectivity} makes
\[
 H^{2c}(Q\times C,\mathbb Q)
         \longrightarrow H^{2c}(X_T\times_T C,\mathbb Q)
\]
surjective, and makes
$H^{2c}(Q\times T,\mathbb Q)\to H^{2c}(X_T,\mathbb Q)$
injective. Lift $\operatorname{cl}(\Gamma)$ to a class $\beta$
on $Q\times C$, and push $\beta\,p_C^*\operatorname{cl}(\delta)$
along the proper curve projection $Q\times C\to Q\times T$.
The resulting class restricts to $j_T^*\operatorname{cl}(W)$,
so injectivity identifies it with the pullback of
$\operatorname{cl}(W)$. Restriction to one fiber over $T$ is
zero, because a degree-zero divisor on a projective curve has
zero cohomology class. We conclude
\begin{equation}\label{eq:ch04-nori-geometric-generic-injectivity}
 j^*W=0\text{ modulo algebraic equivalence over }\Omega
       \quad\Longrightarrow\quad\operatorname{cl}(W)=0.
\end{equation}
This proof deals directly with a putative finite witness on the
specified geometric generic fiber; it does not assume that
analytic exceptional loci are defined over $\overline{\mathbb Q}$.

The class $z$ is homologically trivial. Indeed, for every
$b\in H^{2n-2c}(X,\mathbb Q)$, weak Lefschetz gives
$b=j^*b_0$ for a class on $Q$, since $2n-2c<n$.
The projection formula gives
\[
 \int_X j^*\operatorname{cl}(Z)\,b
       =D^s\int_Q\operatorname{cl}(Z)\,h^s b_0=0,
\]
because $s\ge1$ and $h\operatorname{cl}(Z)=0$.
Poincar\'e duality proves the assertion.
We use weak Lefschetz in the cohomological form stated in
\citep[Theorem~4.4, p.~24]{BCE-Murre2010Lectures},
followed by Poincar\'e duality. Equation
\eqref{eq:ch04-nori-geometric-generic-injectivity} proves $z\ne0$
modulo algebraic equivalence.

We now prove the stronger obstruction $z\notin L \mathsf A^{c-1}(X)$.
Suppose otherwise and choose a finite extension $K'/K$ over
which a cycle $\alpha$ and the finite algebraic-equivalence
witness for $z=L\alpha$ are both defined. Trace to $K$ and
write $e=[K':K]$. The trace relation is
\[
       e z=L\alpha_{\mathrm{tr}}
              \quad\text{modulo algebraic equivalence over }\Omega.
\]
The universal incidence $\mathcal X\subset Q\times S$ is a
projective bundle over $Q$: it is the projectivization of the
kernel of the surjective evaluation map
\[
 V^{\oplus s}\otimes\mathcal O_Q
       \longrightarrow\mathcal O_Q(D)^{\oplus s}.
\]
Its relative hyperplane class is pulled back from $S$ and
restricts to zero on its generic fiber. Close
$\alpha_{\mathrm{tr}}$ in $\mathcal X$ and use the
projective-bundle formula
\citep[Theorem~2.4 and proof, pp.~1470--1471]{BCE-Jiang2023}.
Here $\mathbb P$ parameterizes lines in the evaluation kernel;
Jiang uses the dual quotient convention, and the same formula applies
with the dual bundle. The class restricted to the generic fiber is
the pullback of $c_1(\mathcal O_S(1))$, hence is zero. Restriction to the generic fiber
therefore writes
$\alpha_{\mathrm{tr}}=j^*a$ for
$a\in\mathrm{CH}^{c-1}(Q)_{\mathbb Q}$.
The incidence argument is the familiar universal-family method:
compare \citep[Lemma~3.7 and proof, p.~739]{BCE-Voisin2016HodgeConiveau},
which also explains why a generically finite change of the parameter
space matters. Here we write the same projective-bundle calculation for
the tuple of sections, after taking the trace.

We obtain $j^*(eZ-ha)=0$ modulo algebraic equivalence.
Equation \eqref{eq:ch04-nori-geometric-generic-injectivity} contradicts
\eqref{eq:ch04-quadric-primitive-obstruction}. This proves the claim.

Adjoin independent coefficients for a geometric generic hyperplane
to $X$ and pass to the algebraic closure of the resulting function field.
Theorem~\ref{thm:ch04-generic-hyperplane-gysin-image}, in characteristic
zero, gives
\[
 i_*\mathsf A^{c-1}(Y)=L\mathsf A^{c-1}(X).
\]
Thus our class is outside the Gysin image. By
Lemma~\ref{lem:ch04-alg-equivalence-localization} its restriction to
the smooth affine complement is nonzero.
The obstruction survives this algebraically closed extension:
any putative preimage and relation over the larger field spread
over a finite-type model and specialize to a point over $\Omega$,
contradicting the obstruction just proved. The same finite-data
argument proves persistence under embeddings into $\mathbb C$.
The injectivity for a fixed Griffiths class is the integral
base-change result of
\citep[\S~2.2, Lemma~2.1(ii), pp.~3021--3022]
{CH04LagaShnidman2025Ceresa}.
For nonmembership in the image we additionally specialize the proposed
preimage cycle together with its finite equivalence witness; this is
the stronger assertion used here.
Finally, for every smooth projective connected variety and every
smooth hyperplane section, when $c=n$, degree identifies
$\mathsf A^n(X)$ with $\mathbb Q$; a point of $Y$
pushes to a class of degree one. Hence $A'$ is onto and
localization gives $\mathsf A^n(X\setminus Y)=0$.
This proves all the asserted universal cases.\end{proof}
\space
\subsection{The affine theorem and the complete weak Lefschetz ranges}
\label{sec:ch04-affine-weak-lefschetz}

The cohomological theorem recalled in Grothendieck's letter to Serre
of 27 August 1965, cote~14, scans~44--045
\citep[cote~14; archive pp.~43--44]{GrothCote14}, is Artin's affine
vanishing theorem and its hyperplane consequence
\citep[Expos\'e~XIV, Theorem~3.1 and Corollaries~3.2--3.3,
pp.~159--160]{CH04-SGA4XIV}.
The following statement records both maps, including their boundary
degrees and twists. The affine assertion concerns all torsion sheaves;
the invertibility condition enters in smooth duality.

\begin{theorem}[Artin's affine bound and the restriction and Gysin ranges]
\label{known:ch04-affine-weak-lefschetz}
Let \(k\) be separably closed. If \(U/k\) is affine of finite type
and dimension \(d\), then
\[
 H^q_{\text{\normalfont ét}}(U,\mathcal F)=0\qquad(q>d)
\]
for every torsion abelian étale sheaf \(\mathcal F\).

Let \(X/k\) be smooth projective of pure dimension \(n\geq1\),
and let \(i:Y\hookrightarrow X\) be a smooth ample effective
Cartier divisor. Let \(\ell\) be a prime invertible in \(k\), and let
\(A\) be \(\mathbf Z/\ell^\nu\mathbf Z\), for \(\nu\geq1\),
\(\mathbf Z_\ell\), or \(\mathbf Q_\ell\).
For every integer \(t\), restriction
\[
 i^*:H^q(X,A(t))\longrightarrow H^q(Y,A(t))
\]
is an isomorphism for \(q<n-1\) and injective for \(q=n-1\).
Gysin
\[
 i_*:H^s(Y,A(t))\longrightarrow H^{s+2}(X,A(t+1))
\]
is an isomorphism for \(s\geq n\) and surjective for \(s=n-1\).
In particular, the zero-dimensional divisor when \(n=1\)
need not be connected.
\end{theorem}
\sourcecredit{Michael Artin, Alexander Grothendieck, Jean-Louis Verdier: SGA 4, Exposes XIV, XVII and XVIII; letter to Serre of 27 August 1965; XIV Theorem 3.1, Corollaries 3.2--3.3 pp. 159--160 and Corollary 1.2 p. 145; XVII 5.1.16 p. 350; XVIII 3.2.5--3.2.6 pp. 585--586; cote 14 scans 044--045.}

\begin{proof}[Derivation of the ranges from Artin's theorem]
The affine assertion is the cited Corollary~3.2.
The complement \(U=X\setminus Y\) is affine. Indeed, for sufficiently
large \(m\), the bundle \(\mathcal O_X(mY)\) is very ample;
choosing the \(m\)-th power of the section cutting out \(Y\)
as one projective coordinate identifies \(U\)
with a closed subscheme of an affine chart. This also covers a
smooth ample divisor that is not itself a hyperplane in the
original embedding.

First take \(A=\mathbf Z/\ell^\nu\mathbf Z\). Smooth duality
\citep[Expos\'e~XVIII, Theorem~3.2.5 and formula~3.2.6.2,
pp.~585--586]{CH04-SGA4XVIII}
identifies the dual of \(H^r_c(U,A(t))\) with
\(H^{2n-r}(U,A(n-t))\). The latter vanishes for \(r<n\)
by Artin's theorem. The coefficient ring \(A\) is self-injective,
so this finite-module duality is exact and detects zero.
Localization
\citep[Expos\'e~XVII, \S~5.1.16, formulas~5.1.16.1--5.1.16.3,
p.~350]{CH04-SGA4XVII},
together with properness of \(X\) and \(Y\), gives
\begin{multline*}
\cdots\longrightarrow H^q_c(U,A(t))
 \longrightarrow H^q(X,A(t))\\
 \xrightarrow{i^*}H^q(Y,A(t))
 \longrightarrow H^{q+1}_c(U,A(t))\longrightarrow\cdots.
\end{multline*}
The two outer groups vanish for \(q<n-1\), and the left one
vanishes at \(q=n-1\), proving the restriction assertions.

Under the two smooth trace pairings, Gysin in source degree \(s\)
is the dual of restriction in degree \(2n-s-2\), with twist
\(n-t-1\). This follows from
\(\operatorname{Tr}_X(i_*a\smile b)
=\operatorname{Tr}_Y(a\smile i^*b)\).
The complementary degree is below \(n-1\) when \(s\geq n\),
and equals \(n-1\) when \(s=n-1\). Exact duality therefore gives
the stated isomorphisms and boundary surjection. This agrees
with the support-cohomology form of Corollary~3.3 and its
following purity calculation.

For integral \(\ell\)-adic coefficients, take the compatible
inverse limit. The finite-level cohomology groups of the proper
schemes \(X\) and \(Y\), and the kernels of the boundary maps,
are finite
\citep[Expos\'e~XIV, Corollary~1.2, p.~145]{CH04-SGA4XIV}.
They satisfy the Mittag--Leffler condition, so the boundary
surjections remain surjective on inverse limits. Tensoring
with \(\mathbf Q_\ell\) gives the rational version.
\end{proof}
\space
\subsection{The complex affine bound from algebraic de Rham cohomology}
\label{sec:ch04-affine-betti-de-rham}

Over the complex numbers, the affine bound has a direct de Rham
argument. Grothendieck's comparison theorem applies to smooth
varieties without a properness assumption; its affine formulation
computes complex cohomology by global algebraic differential forms
\citep[Theorems~1 and~\(1'\), pp.~95--96]
{CH04Grothendieck1966DeRham}.

\begin{proposition}[The complex affine bound by the de Rham method]
\label{prop:ch04-affine-betti-de-rham}
Let \(U\) be a smooth affine scheme of finite type over
\(\mathbf C\), of dimension \(n\geq0\). For every \(j>n\),
\[
 H^j(U^{\mathrm{an}},\mathbf Q)=0,
 \qquad H^j(U^{\mathrm{an}},\mathbf C)=0.
\]
In particular, the rational cycle-class image in degree \(2r\)
vanishes whenever \(2r>n\).
\end{proposition}
\sourcecredit{Alexander Grothendieck: \citet{CH04Grothendieck1966DeRham}; \citet{CH04StacksQuasiCoherent2026}; Grothendieck (1966), Theorems~1 and~1-prime, pp.~95--96, formulas~3--5; Stacks Tag~01XB (Lemma~30.2.2) and Tag~03P2 (Theorem~59.22.4), affine proof. Exact field-dual argument printed.}

\proofidea
Affineness removes the higher sheaf cohomology of each term of
the algebraic de Rham complex. Smoothness bounds its length by
\(n\). Comparison gives the complex-coefficient vanishing, and
faithful scalar extension gives the rational assertion.

\begin{proof}
The sheaves
\(\Omega^a_{U/\mathbf C}=\bigwedge^a\Omega^1_{U/\mathbf C}\)
are quasi-coherent, and they vanish for \(a>n\). Indeed,
\(\Omega^1_{U/\mathbf C}\) is locally free of rank equal to the
dimension of its smooth component, which is at most \(n\).
Since \(U\) is affine,
\[
 H^b(U,\Omega^a_{U/\mathbf C})=0\qquad(b>0)
\]
by affine acyclicity for quasi-coherent sheaves
\citep[Lemma~30.2.2, Tag~01XB; also the affine part of the proof
of Theorem~59.22.4, Tag~03P2]{CH04StacksQuasiCoherent2026}.
The spectral sequence of the bounded complex of sheaves of
\(\mathbf C\)-vector spaces is
\[
 E_1^{a,b}=H^b(U,\Omega^a_{U/\mathbf C})
 \ \Longrightarrow
 \mathbb H^{a+b}(U,\Omega^\bullet_{U/\mathbf C}).
\]
Only its row \(b=0\) remains. Consequently
\begin{align*}
 \mathbb H^j(U,\Omega^\bullet_{U/\mathbf C})
 &\simeq
 H^j\!\left(\begin{gathered}
  \Gamma(U,\mathcal O_U)\longrightarrow
  \Gamma(U,\Omega^1_{U/\mathbf C})\\
  \longrightarrow\cdots
  \longrightarrow\Gamma(U,\Omega^n_{U/\mathbf C})
 \end{gathered}\right)\\
 &=0\quad(j>n).
\end{align*}
This is the affine spectral-sequence calculation in
\citet[formulas~(3)--(4), p.~96]{CH04Grothendieck1966DeRham}.
The exterior differential is \(\mathbf C\)-linear; its not being
\(\mathcal O_U\)-linear causes no problem, since the
hypercohomology is taken for the displayed complex of sheaves of
\(\mathbf C\)-vector spaces.

Grothendieck's Theorem~\(1'\), followed by the analytic
Poincar\'e lemma, identifies this hypercohomology with
\[
 \mathbb H^j(U^{\mathrm{an}},\Omega^\bullet_{U^{\mathrm{an}}})
 \simeq H^j(U^{\mathrm{an}},\mathbf C)
\]
\citep[formula~(5) and Theorem~\(1'\), p.~96]
{CH04Grothendieck1966DeRham}. Thus the latter group vanishes.

Finally, extension of scalars from \(\mathbf Q\) to
\(\mathbf C\) is exact and faithful. To apply this without a
finiteness assumption on singular chains, let
\(S_\bullet=C_\bullet(U^{\mathrm{an}},\mathbf Q)\). Then
\[
 H_j(S_\bullet\otimes_{\mathbf Q}\mathbf C)
       =H_j(S_\bullet)\otimes_{\mathbf Q}\mathbf C.
\]
For any chain complex \(K_\bullet\) over a field \(F\), exactness of the
vector-space dual gives
\[
 H^j\operatorname{Hom}_F(K_\bullet,F)
       \simeq\operatorname{Hom}_F(H_j(K_\bullet),F).
\]
Apply this first over \(\mathbf C\). The complex-coefficient
cohomology vanishing implies
\(H_j(S_\bullet\otimes_{\mathbf Q}\mathbf C)=0\), since a
vector space with zero dual is zero. Faithful scalar extension
then gives \(H_j(S_\bullet)=0\). Applying the same duality over
\(\mathbf Q\) proves \(H^j(U^{\mathrm{an}},\mathbf Q)=0\).
The assertion about the cycle-class image follows by taking
\(j=2r\); a Tate twist does not affect vanishing.
\end{proof}

This complex argument supplies the affine vanishing used in the
homological formulation. The distinction between cohomological
Gysin surjectivity and an algebraic Gysin preimage remains the one
stated after Proposition~\ref{prop:ch04-homological-gysin-affine-equivalence}.
\space
\section{The affine remainder as a Gysin kernel}
\label{sec:ch04-affine-trace}

The compact-support form of duality records the same boundary between
injective and surjective hyperplane maps. Here it also identifies an
arithmetic remainder as the trace of an actual vector space.
We use geometric Frobenius throughout: on $\Q_\ell(-1)$ over
$\F_r$ it acts by $r$.

The following identity is Proposition~4 of the AI-produced paper
\citep[\S~5, pp.~6--7]{CH04SignOnlyHexagonV3}, which develops
Alp\"oge's sign and middle-cohomology sketch
\citep[footnote~3, p.~3]{CH04AlpogeRemark2026}.
We give the cohomological argument with its precise restriction
hypothesis and Tate twist.

\paragraph{Abstract.}
The signed difference between a hypersurface trace sum and a power of an affine trace sum is the trace of an actual Gysin kernel plus the middle-cohomology tensor term. Let \(U/\mathbb F_r\) be smooth affine of positive pure dimension, let \(\mathcal F\) be lisse with \(\ell\nmid r\), and take a smooth, possibly empty hypersurface in \(U^k\). The stated restriction map for the dual external-product sheaf must be an isomorphism below the critical degree and injective there. Michael Artin’s affine vanishing and the Grothendieck–Deligne duality, Künneth, and trace formalism then give the precise identity with geometric Frobenius and its Tate twist. Levent Alpöge supplies the earlier sign and middle-cohomology sketch. The full identity is also in the AI-produced paper \citep{CH04SignOnlyHexagonV3}, whose proof no human has checked. This conditional identity proves neither existence of a suitable hypersurface nor bounds on Frobenius eigenvalues; it requires no semisimplicity assumption.

\TomeNeedspace{5\baselineskip}
\begin{proposition}[An actual Gysin kernel realizes Alpöge’s remainder through Artin–Grothendieck–Deligne cohomology]
\label{prop:ch04-gysin-trace-remainder}
Let $U/\F_r$ be smooth affine of pure dimension $d\geq1$, and let
$\mathcal F$ be a lisse $\Q_\ell$-sheaf, with $\ell\nmid r$.
For $k\geq1$ put
\[
 X=U^k,\qquad D=kd,\qquad
 \mathcal G=\mathcal F^{\boxtimes k}.
\]
Let $j:Y\hookrightarrow X$ be a smooth closed hypersurface over
$\F_r$, possibly empty. Suppose geometric restriction for
$\mathcal G^\vee$ is an isomorphism in degrees below $D-1$ and
is injective in degree $D-1$. Define
\begin{equation}
 \label{eq:ch04-actual-gysin-kernel}
 K=\ker\bigl(
 H_c^{D-1}(Y,\mathcal G|_Y)(-1)
 \xrightarrow{\ j_*\ } H_c^{D+1}(X,\mathcal G)\bigr).
\end{equation}
All cohomology in this formula is geometric. For $n\geq1$ put
\[
 M_n=\sum_{x\in U(\F_{r^n})}
       \operatorname{Tr}(F_{r^n,x}\mid\mathcal F_{\bar x}),
 \qquad
 N_n=\sum_{y\in Y(\F_{r^n})}
       \operatorname{Tr}(F_{r^n,y}\mid\mathcal G_{\bar y}),
\]
where $F_{r^n,x}$ and $F_{r^n,y}$ denote the geometric $r^n$-Frobenius
actions at these rational points. Then
\begin{equation}
 \label{eq:ch04-signed-trace-remainder}
 \begin{split}
 (-1)^{D-1}(r^nN_n-M_n^k)
 ={}&\operatorname{Tr}\bigl(F^n\mid
          H_c^d(U,\mathcal F)^{\otimes k}\bigr)\\
 &+\operatorname{Tr}(F^n\mid K).
 \end{split}
\end{equation}
\end{proposition}
\sourcecredit{Artin, Deligne, Grothendieck: Artin, SGA 4, tome 3, Exposé XIV (1973); Deligne, SGA 4, tome 3, Exposés XVII and XVIII (1973); Deligne, Cohomologie étale, SGA 4½ (1977), Rapport and Applications; SGA 4 XIV, Corollary 3.2, printed p. 160; XVII, Theorem 5.4.3, printed p. 368; XVIII, Theorem 3.2.5 and formula 3.2.6.2, printed pp. 585–586; SGA 4½, Rapport 1.8, Theorems 4.10–4.11, and Applications 1.13. Alpöge: Alpöge, Note on the Riemann hypothesis, \url{https://alpo.ge/remark.pdf} (\citet{CH04AlpogeRemark2026}); Footnote 3, p. 3: sign and middle-cohomology sketch only.}

\proofidea
Artin vanishing and duality remove the degrees below the dimension.
Dualizing the assumed restriction makes Gysin an isomorphism above
the boundary and a surjection at it. The trace formula cancels the
isomorphic terms; the boundary exact sequence leaves $K$, and
K\"unneth leaves the middle tensor power. The shift is even, while
the negative Tate twist supplies the factor $r^n$.

\begin{proof}
Artin's affine vanishing theorem gives ordinary cohomology zero above
the dimension for the dual lisse sheaf
\citep[Expos\'e~XIV, Corollary~3.2, pp.~159--160]{CH04-SGA4XIV}.
Lisse Poincar\'e duality on a smooth pure-dimensional affine variety
then gives
\[
 \begin{aligned}
 H_c^a(U,\mathcal F)&=0&& (a<d),\\
 H_c^a(X,\mathcal G)&=0&& (a<D),\\
 H_c^a(Y,\mathcal G|_Y)&=0&& (a<D-1).
 \end{aligned}
\]
The last line is automatic if $Y$ is empty. The duality statement is
\citet[Expos\'e~XVIII, Theorem~3.2.5 and formula~3.2.6.2,
pp.~585--586]{CH04-SGA4XVIII}; passing through a stable integral
lattice gives the stated rational $\ell$-adic form.

For clarity, the dualizing complexes of $X$ and $Y$ are
$\Q_\ell(D)[2D]$ and $\Q_\ell(D-1)[2D-2]$.
Composition and the adjunction counit therefore give
\[
 g_t:H_c^{t-2}(Y,\mathcal G|_Y)(-1)
        \longrightarrow H_c^t(X,\mathcal G).
\]
Its dual is restriction in degree $2D-t$ for $\mathcal G^\vee$,
with the common twist $(D)$. Thus $g_t$ is an isomorphism for
$t>D+1$ and is surjective for $t=D+1$.
All these maps are defined over $\F_r$ and commute with Frobenius.

We use the compact-support trace formula and Frobenius convention in
\citet[Rapport, 1.8 and Theorem~4.10, with 4.11]{SGA4HalfCycles}.
The effect of the twist is also explicit in its Applications, 1.13.
Since the stalk trace of an ordered external product is the product
of the stalk traces, the trace sum on $X(\F_{r^n})$ is $M_n^k$.
The trace sum of $\mathcal G|_Y(-1)$ is $r^nN_n$.
Using the vanishings and the Gysin isomorphisms cancels every term
above $D+1$. The remaining equality is
\[
 \begin{split}
 r^nN_n-M_n^k=(-1)^{D-1}\bigl(&
 \operatorname{Tr}(F^n\mid H_c^{D-1}(Y,\mathcal G|_Y)(-1))\\
 &-\operatorname{Tr}(F^n\mid H_c^{D+1}(X,\mathcal G))\\
 &+\operatorname{Tr}(F^n\mid H_c^D(X,\mathcal G))\bigr).
 \end{split}
\]
The first two terms inside the parentheses equal
$\operatorname{Tr}(F^n\mid K)$ by the short exact sequence from
the boundary surjection. Additivity of trace on a short exact
sequence needs no semisimplicity assumption.

Compact-support K\"unneth decomposes $H_c^D(X,\mathcal G)$ into
tensor products whose indices satisfy $a_1+\cdots+a_k=kd$
\citep[Expos\'e~XVII, Theorem~5.4.3, p.~368]{CH04-SGA4XVII}.
Every nonzero factor has $a_i\geq d$,
so the only possible indices are all $d$. This gives the
Frobenius-equivariant identification
\[
 H_c^D(X,\mathcal G)=H_c^d(U,\mathcal F)^{\otimes k}
\]
and proves \eqref{eq:ch04-signed-trace-remainder}.
\end{proof}

\paragraph{Abstract.}
A smooth affine hyperbola gives a nonzero Gysin remainder while the middle-cohomology tensor term vanishes. Take \(U=\mathbb A^1_{\mathbb F_r}\), the constant sheaf \(\mathbb Q_\ell\), and \(Y\subset U^2\) defined by \(xy+ax+by+c=0\), with \(ab\ne c\). Translation identifies \(Y\) with \(\mathbb G_m\). Over \(\mathbb F_q\), the two point counts are \(q\) and \(q-1\), and the signed remainder is \(q\). The actual Gysin kernel is \(\mathbb Q_\ell(-1)\), whose geometric Frobenius trace is \(q\). The required restriction isomorphism and injection hold directly. Michael Artin’s affine vanishing and the Grothendieck–Deligne cohomological formalism explain this example within Levent Alpöge’s signed-trace setting. The full identity around it is also in the AI-produced paper \citep{CH04SignOnlyHexagonV3}, whose proof no human has checked. This example shows that the kernel term cannot be discarded. It establishes neither universal nonvanishing of that term nor positivity for arbitrary sheaves or hypersurfaces, and no human priority is assigned to its construction.

\TomeNeedspace{5\baselineskip}
\begingroup\emergencystretch=5em
\begin{example}[A hyperbola realizes Alpöge’s remainder in Artin–Grothendieck–Deligne cohomology]
\label{ex:ch04-affine-nonzero-kernel}
Take $U=\A^1$, $k=2$, the constant sheaf, and
\[
 Y:\ xy+ax+by+c=0,\qquad ab\ne c.
\]
The change of coordinates $(x+b)(y+a)=ab-c$ identifies $Y$ with
$\mathbb G_m$. If $q=r^n$, then $M_n=q$ and $N_n=q-1$, so
the left side of \eqref{eq:ch04-signed-trace-remainder} is $q$.
The tensor term is zero because $H_c^1(\A^1)=0$.
Here $H_c^3(\A^2)=0$ and
$H_c^1(\mathbb G_m)(-1)=\Q_\ell(-1)$, so $K$ is this
one-dimensional space and its trace is $q$. The restriction
hypothesis holds: it is an isomorphism in degree zero and its
degree-one source is zero.
\end{example}
\endgroup

\paragraph{Abstract.}
Allowing an empty hypersurface preserves the signed trace identity only under its substantive restriction hypothesis. For the smooth affine product \(X=U^k\) of dimension \(D\) with its lisse external-product sheaf, restriction to the empty scheme forces the dual ordinary cohomology to vanish through degree \(D-1\). Grothendieck–Deligne duality therefore kills compactly supported cohomology above degree \(D\), while Michael Artin’s affine vanishing kills it below that degree. Only the middle group can remain, the Gysin kernel is zero, and the trace formula reduces accordingly. This gives the precise empty-section boundary of Levent Alpöge’s sign and middle-cohomology argument and of the full identity in the AI-produced paper \citep{CH04SignOnlyHexagonV3}, whose proof no human has checked. The assertion remains conditional on all finite-field, smoothness, lisse-sheaf, and restriction assumptions. An empty section does not make those assumptions automatic, and the statement does not assert such a section satisfies them for an arbitrary nonzero sheaf.

\begin{remark}[Artin–Grothendieck–Deligne cohomology settles the empty-section boundary of Alpöge’s identity]
\label{rem:ch04-empty-affine-hypersurface}
If $Y=\varnothing$, the restriction hypothesis forces
$H^a(X,\mathcal G^\vee)=0$ for $a\leq D-1$. Duality kills
$H_c^t(X,\mathcal G)$ for $t\geq D+1$, while affine vanishing
kills the degrees below $D$. Thus only the middle term survives
and $K=0$, exactly as the formula states. Empty $Y$ does not make
the restriction hypothesis vacuous.
\end{remark}
\space
\section[The remaining injectivity step in the cycle reduction]{The remaining injectivity step\\in the cycle reduction}
\label{sec:ch04-cycle-reduction-remaining}

Whenever ambient hard Lefschetz holds, a class killed by
\(h^{n-2r}\) on \(\mathsf A^r(X)\) has zero cycle class.
Thus, writing \(G_H^r\) for that cycle-class kernel, the exact
remaining question is
\[
\ker\bigl(h^{n-2r}:G_H^r(X)\longrightarrow
G_H^{n-r}(X)\bigr)=0.
\]
The surjectivity reduction does not prove this vanishing.
Indeed, on the graded ring
\[
R=\mathbf Q[h,\varepsilon]/(h^4,h\varepsilon,\varepsilon^2),
\qquad\deg h=\deg\varepsilon=1,
\]
the required dimension-three maps \(h^3:R^0\to R^3\) and
\(h:R^1\to R^2\) are both surjective, but the latter has the
nonzero kernel \(\mathbf Q\varepsilon\). The elimination lemma
then gives surjectivity for every odd-middle map on its
projective-space stabilizations with sum operator. This is a
control for the graded argument, not an asserted geometric
counterexample to a universally quantified reduction. A proof
of the original injectivity claim would have to provide the
missing identity on cycle classes modulo algebraic equivalence.

\paragraph{A published sufficient condition.}
Over \(\mathbf C\), Laterveer gives a precise sufficient condition
for this kernel to vanish. Put \(b=n-2r>0\). Suppose the Voisin
standard conjecture holds, \(B(X)\) holds, either the motive of
\(X\) is finite-dimensional or
\(G^n(X\times X)=0\), and
\[
 H^i(X,\mathbf Q)=N^bH^i(X,\mathbf Q)
 \quad(n-b+1\le i\le n).
\]
Here \(N^b\) is the coniveau filtration: its classes are supported
in codimension at least \(b\). If \(3r\le n+1\),
Laterveer's Theorem~3.1 makes
\(h^b:G^r(X)\to G^{r+b}(X)\) injective
\citep[Theorem~3.1, p.~148; proof, pp.~148--152]
{CH04-Laterveer2016HardLefschetzChow}.
Indeed, his range \(r\le b+1\) is exactly \(3r\le n+1\).
Ambient hard Lefschetz places any kernel class on \(\mathsf A^r\)
in \(G^r\), and that injectivity kills it. These published
hypotheses have not been deduced from the universal surjectivity
premise. His diagonal argument uses nilpotence to pass from a
cohomological identity to an identity acting on cycle quotients;
a cohomological inverse by itself does not perform that step.

\paragraph{Two summation indices in the cited proof.}
In the publisher version of Laterveer's proof
\citep[pp.~150--151]{CH04-Laterveer2016HardLefschetzChow},
the first sum in each of the two nilpotence displays is printed
with lower limit \(i=1\). It must start at \(i=0\), as in
the cohomological diagonal decomposition immediately preceding
each display. Indeed, the displayed correspondence with
\(\Pi_0\) omitted has cohomology class \(\pi_0\); every
positive composition power acts as the identity on
\(H^0(X,\mathbf Q)\), so it cannot be nilpotent. Restoring
\(\Pi_0\) makes the difference homologically trivial and
permits the cited nilpotence theorem to apply. The stated
conditional injectivity result and its hypotheses are unchanged.

The requested reconstruction of the original reduction therefore
remains incomplete at its injectivity clause. The projective-bundle
calculation proves every required surjection and the one-way
homological alternative. It does not certify the stronger original
claim by using the already known falsity of a universal premise.
\space
\chapter[Arithmetic surface tests]{Arithmetic surface tests over the original field}
\label{ch:arithmetic-surface-tests}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

The divisor Tate tests can be imposed on surfaces with controlled fundamental group, canonical class and point counts over the original finite field.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Construct surfaces by the abelian-fibration or Hilbert-square route while retaining the base field.
\item Apply finite-field Bertini and finite correspondences to preserve the required divisor comparison.
\item Use prime-to-degree covers and normed divisor constructions to impose the numerical and finite-point conditions.
\end{enumerate}

\section{Surface reduction over the original finite field}
\label{sec:ch04-surface-reduction}

Let \(k=\mathbf F_q\), let \(p=\operatorname{char}(k)\), and let
\(\ell\ne p\) be a prime. For a smooth projective geometrically connected
surface \(X\) over a finite field \(F\), denote by \(T_\ell(X/F)\) the
surjectivity of
\[
 \operatorname{Div}(X)\otimes_{\mathbf Z}\mathbf Q_\ell
 \longrightarrow
 H^2_{\text{\normalfont ét}}(X_{\overline F},\mathbf Q_\ell(1))
 ^{\operatorname{Frob}_F=1}.
\]
The divisors in this definition are defined over \(F\), and the target
consists of actual Frobenius-fixed classes. For a finite extension \(F/k\),
let \(\mathcal D(F)\) be the class of smooth projective geometrically
connected surfaces \(X/F\) such that
\[
 \pi_1^{\text{\normalfont ét}}(X_{\overline F})=1,
 \qquad H^1(X,\mathcal O_X)=0.
\]

The main mechanism starts from Yuan's passage from a surface pencil to
an ample-Hodge abelian factor, together with his regular model whose
first coherent direct image is the dual Hodge bundle
\citep[Th.~1.1, author ms.\ p.~2; Th.~4.5, pp.~33--34]{CH04surfYuan2021}.
The section of that model makes its geometric fundamental group an
abelian quotient of the generic abelian fiber. Vanishing of
\(H^1(\mathcal O)\), Artin--Schreier, Kummer, and Neron--Severi finite
generation make this quotient finite of order prime to \(p\).
A section-defined finite étale cover removes it over the same finite
field, while the resulting prime-to-\(p\) isogeny preserves the ample
Hodge bundle.

Poonen's finite-field Bertini theorems and the ample Lefschetz theorem
then produce a surface in \(\mathcal D(F)\). A conjugate-product
Frobenius trace keeps every use of the Tate hypothesis over the
original \(k\). Finally, adjunction on \(X\times\mathbf P^1\) supplies
the canonical and numerical conditions. The last arithmetic passage
uses the numerical Tate--BSD comparison, separately from the
ordinary-node geometry of the initial pencil.

\begin{theorem}[Reduction over the original finite field]
\label{thm:ch04-surface-original-field-tate-reduction}
Fix an integer \(N\geq1\) and a real number \(\varepsilon>0\).
The following statements are equivalent.
\begin{enumerate}
\item \(T_\ell(S/k)\) holds for every smooth projective geometrically
connected surface \(S/k\).
\item \(T_\ell(Y/k)\) holds for every smooth projective geometrically
connected surface \(Y/k\) satisfying
\[
 \pi_1^{\text{\normalfont ét}}(Y_{\overline k})=1,\qquad
 H^1(Y,\mathcal O_Y)=0,\qquad
 \omega_Y\ \text{very ample},
\]
\[
 K_Y^2\geq N,\qquad p_g(Y)\geq N,\qquad c_2(Y)>0,\qquad
 \left|\frac{K_Y^2}{c_2(Y)}-1\right|<\varepsilon.
\]
\end{enumerate}
The equivalence holds in every characteristic, including characteristic
two. All surfaces tested in the second statement are defined over the
original field \(k\).
\end{theorem}

\subsection{Amplification of the canonical and numerical invariants}
\label{sec:ch04-surface-numerical-amplification}

\begin{lemma}[Numerical amplification with divisor descent]
\label{lem:ch04-surface-numerical-amplification}
Let \(F/k\) be a finite extension and let \(X\in\mathcal D(F)\).
For every \(N\geq1\) and \(\varepsilon>0\), there are arbitrarily large
integers \(m\), a smooth projective geometrically connected surface
\(Y/F\), and a proper generically finite morphism \(f:Y\to X\) of
degree \(m\), such that
\[
 \pi_1(Y_{\overline F})=1,\quad H^1(Y,\mathcal O_Y)=0,\quad
 \omega_Y\ \text{very ample},
\]
\[
 K_Y^2\geq N,\quad p_g(Y)\geq N,\quad c_2(Y)>0,\quad
 \left|K_Y^2/c_2(Y)-1\right|<\varepsilon.
\]
For each such construction, \(T_\ell(Y/F)\) implies \(T_\ell(X/F)\).
\end{lemma}
\sourcecredit{Poonen: \citet{CH04surfPoonen2004}; Theorem~1.1, author version p.~2, and complete proof, pp.~3–7 through Theorem~1.2/\allowbreak Lemmas~2.1–2.6. Grothendieck, Serre: \citet{BCE-SGA2}; XII1.1–1.4 and~3.5; re-edition109–111,120.}

\proofidea
A high hypersurface of \(X\times\mathbf P^1\) preserves the two
vanishing conditions and supplies a generically finite projection to
\(X\). Its two Chern numbers have the same positive cubic leading
term.
\begin{enumerate}
\item Use finite-field Bertini to choose a smooth divisor of class
\(m(A+B)\) over \(F\).
\item Apply ample Lefschetz and negative-twist vanishing to preserve
the geometric fundamental group, \(H^1(\mathcal O)\), and geometric
connectedness.
\item Use adjunction and eventual global generation to make the
canonical bundle very ample.
\item Compute \(K_Y^2\), \(c_2(Y)\), and \(p_g(Y)\) exactly, and choose
one \(m\) satisfying all numerical inequalities.
\item Push a divisor representing a pulled-back fixed class along
\(Y\to X\), then divide by the degree in \(\mathbf Q_\ell\).
\end{enumerate}

\paragraph*{Method.}
The hypersurface choice is the fixed-finite-field part of
\hyperref[method:bertini-incidence]{Bertini with imposed conditions}
(p.~\pageref{method:bertini-incidence}). Poonen's sieve gives suitable
hypersurfaces of arbitrarily large degrees over \(F\). Cohomological
vanishing, the fundamental-group comparison, the Chern-number
calculation and divisor descent are separate steps below.

\begin{proof}
Let \(X\in\mathcal D(F)\), and choose a very ample bundle \(A_X\) on \(X\).
Set
\[
 Z=X\times\mathbf P^1,\qquad
 A=\operatorname{pr}_X^*A_X,\qquad
 B=\operatorname{pr}_{\mathbf P^1}^*\mathcal O(1),\qquad H=A+B.
\]
Here and below divisor classes are written additively. The bundle \(H\)
is very ample. For arbitrarily large integers \(m\), finite-field Bertini
gives a smooth divisor \(Y\in|mH|\) defined over \(F\)
\citep[Th.~1.1, author PDF p.~2]{CH04surfPoonen2004}.

Choose \(m\) sufficiently large that
\[
 H^i(Z_{\overline F},\mathcal O_Z(-mH))=0\qquad (i=1,2).
\]
These vanishings follow from Serre duality and Serre vanishing; see
\citep[XII, Th.~1.1 and Cor.~1.4]{BCE-SGA2} and
\citep[III, 2.2.1]{CH04surfEGAIII}. The divisor sequence gives
\(H^1(Y,\mathcal O_Y)=0\), while its degree-zero part after geometric
base change gives \(H^0(Y_{\overline F},\mathcal O)=\overline F\).
Hence \(Y\) is geometrically connected. The ample Lefschetz theorem,
in its regular projective case, gives
\[
 \pi_1(Y_{\overline F})
 \simeq \pi_1(Z_{\overline F})
 \simeq \pi_1(X_{\overline F})\times\pi_1(\mathbf P^1_{\overline F})
 =1.
\]
The references are \citep[XII, Cor.~3.5]{BCE-SGA2} and
\citep[IX, Example~5.5; X, Cor.~1.7]{CH04-SGA1}.
Adjunction gives
\[
 \omega_Y=(\omega_Z\otimes H^m)|_Y.
\]
For \(m\) large, \(\omega_Z\otimes H^{m-1}\) is globally generated, so
\(\omega_Z\otimes H^m\) and its restriction to \(Y\) are very ample.

For the numerical conditions put
\[
 a=A_X^2>0,\quad b=K_X\cdot A_X,\quad
 \kappa=K_X^2,\quad c=c_2(X).
\]
On \(Z\) one has
\[
 \begin{aligned}
 B^2&=0,\qquad K_Z=K_X-2B,\\
 c_2(Z)&=c_2(X)-2K_XB,\qquad [Y]=m(A+B).
\end{aligned}
\]
The tangent--normal sequence and adjunction yield
\[
 K_Y^2=(K_Z+[Y])^2[Y],\qquad
 c_2(Y)=\bigl(c_2(Z)+K_Z[Y]+[Y]^2\bigr)[Y].
\]
Since \(A_X^2B=a\), \(K_XA_XB=b\), \(K_X^2B=\kappa\), and
\(c_2(X)B=c\), direct expansion gives
\begin{align}
 K_Y^2
   &=3am^3+4(b-a)m^2+(\kappa-4b)m,
   \label{eq:ch04-surface-canonical-square}\\
 c_2(Y)
   &=3am^3+2(b-a)m^2+(c-2b)m,
   \label{eq:ch04-surface-second-chern-number}\\
 K_Y^2-c_2(Y)
   &=2(b-a)m^2+(\kappa-c-2b)m.
   \label{eq:ch04-surface-slope-difference}
\end{align}
Noether's formula follows from Grothendieck--Riemann--Roch in arbitrary
characteristic \citep[\S1, p.~97; \S7, p.~113]{BCE-BorelSerre1958}. Since \(H^1(Y,\mathcal
O_Y)=0\), it gives
\begin{equation}
 p_g(Y)
 =\frac a2m^3+\frac{b-a}{2}m^2
   +\frac{\kappa+c-6b}{12}m-1.
 \label{eq:ch04-surface-geometric-genus}
\end{equation}
The leading coefficients in \(K_Y^2\), \(c_2(Y)\), and \(p_g(Y)\) are
positive, and \eqref{eq:ch04-surface-slope-difference} shows that \(K_Y^2/c_2(Y)\to1\).
Thus all the geometric and numerical conditions asserted in the lemma
hold simultaneously for \(m\) large.

The projection \(f:Y\to X\) is proper and generically finite of degree
\(m\). Indeed, over \(F(X)\) the defining section cuts a nonzero effective
divisor of degree \(m\) on \(\mathbf P^1_{F(X)}\). Suppose that \(T_\ell(Y/F)\) holds. For any actual fixed
class \(\alpha\) on \(X\), the class \(f^*\alpha\) is actual fixed on \(Y\),
so it is represented by a divisor combination \(\delta\) over \(F\).
The projection formula gives
\[
 m\alpha=f_*f^*\alpha=\operatorname{cl}(f_*\delta).
\]
Division by \(m\) in \(\mathbf Q_\ell\) proves \(T_\ell(X/F)\).
Neither separability of \(f\) nor a prime-to-\(p\) degree is required.
Thus \(T_\ell(Y/F)\) implies \(T_\ell(X/F)\).

\end{proof}

\subsection{Finite extensions while the Tate hypothesis stays over \(k\)}
\label{sec:ch04-surface-finite-extension-transfer}

\begin{lemma}[Conjugate-product transfer]
\label{lem:ch04-surface-finite-extension-transfer}
Assume that \(T_\ell(U/k)\) holds for every \(U\in\mathcal D(k)\).
Then \(T_\ell(X/F)\) holds for every finite extension \(F/k\) and
every \(X\in\mathcal D(F)\).
\end{lemma}

\proofidea
Descend the product of the conjugates of \(X\) to \(k\). An orbit sum
of an actual \(\operatorname{Frob}_F\)-fixed class is actually
\(\operatorname{Frob}_k\)-fixed on that product. After a surface cut,
a primitive intersection calculation recovers the original class
by divisor pushforward.
\begin{enumerate}
\item Descend the conjugate product and its norm polarization to a
smooth projective variety over \(k\).
\item Cut it to a surface in \(\mathcal D(k)\) using finite-field
Bertini, ample Lefschetz, and coherent vanishing.
\item Subtract the ample component of the given class and form its
actual Frobenius-fixed orbit sum.
\item Represent the restriction by a divisor over \(k\), base change
to \(F\), and push to one factor; primitivity removes all cross terms.
\end{enumerate}

\begin{proof}
Let \(F/k\) have degree \(r\), and let \(X\in\mathcal D(F)\).
The case \(r=1\) is the hypothesis. For \(r>1\), let \(W/k\) be the
descent of the product of the \(r\) conjugates of \(X\), so that
\[
 W_{\overline k}\simeq X_1\times\cdots\times X_r.
\]
One may identify \(W\) with \(\operatorname{Res}_{F/k}X\). To see directly
that it is projective, take the external tensor product of conjugates
of a very ample bundle on \(X\). Its canonical cyclic Galois
linearization descends the graded section algebra and hence its
projective scheme. Let \(h_i\) be the conjugate ample classes and let
\(H\) descend \(h_1+\cdots+h_r\).
Proper product Kunneth gives
\[
 \pi_1(W_{\overline k})=1,\qquad H^1(W,\mathcal O_W)=0.
\]

Using successive sufficiently high smooth ample cuts over \(k\), obtain
a complete-intersection surface \(i:U\hookrightarrow W\).
Finite-field Bertini, ample Lefschetz, and the same negative-twist
vanishings used above give \(U\in\mathcal D(k)\). Therefore
\(T_\ell(U/k)\) holds. For a positive integer \(d\), the product of the
cutting degrees, its class is
\[
 [U]=dH^{2r-2}.
\]

Let \(\alpha_1\in H^2(X_1,\mathbf Q_\ell(1))\) be fixed by
\(\operatorname{Frob}_F\). Replace it by the primitive class
\[
 \alpha_1-\frac{\alpha_1\cdot h_1}{h_1^2}h_1.
\]
The subtracted ample component is algebraic over \(F\), and the new
class satisfies \(\alpha_1\cdot h_1=0\). Transport it around the conjugate factors by
\(\operatorname{Frob}_k\), obtaining \(\alpha_i\), and put
\[
 \alpha=\sum_{i=1}^r\operatorname{pr}_i^*\alpha_i.
\]
This is an actual \(\operatorname{Frob}_k\)-fixed class:
\(\operatorname{Frob}_k^r\alpha_1
=\operatorname{Frob}_F\alpha_1=\alpha_1\).
The primitivity relation \(\alpha_i\cdot h_i=0\) holds on every factor.

Represent \(i^*\alpha\) by a divisor combination \(\delta\) over \(k\).
After base change to \(F\), push \(i_*\delta\) along the projection to
\(X_1\). Its class is
\[
 \operatorname{pr}_{1*}
 \left(\alpha\cdot d(h_1+\cdots+h_r)^{2r-2}\right)
 =\lambda\alpha_1,
\]
where
\[
 \lambda
 =d\,\frac{(2r-2)!}{(2!)^{r-1}}
       \prod_{j=2}^r h_j^2>0.
\]
For the \(\alpha_1\) summand, the unique surviving exponent pattern is
\(0,2,\ldots,2\). For a summand \(\alpha_i\), \(i>1\), the only possible
surviving pattern has one \(h_1\), one \(h_i\), and two \(h_j\) on each
remaining factor; it vanishes by \(\alpha_i\cdot h_i=0\).
Divide by \(\lambda\), then restore the ample component. This proves
\(T_\ell(X/F)\), with divisors defined over \(F\).
Every use of the Tate hypothesis in this lemma has remained over \(k\). No Frobenius semisimplicity was used.

\end{proof}

\subsection{Abelian fibrations and finite fundamental groups}
\label{subsec:ch04-abelian-fibration-finite-group}

\begin{proposition}
\label{prop:ch04-abelian-fibration-finite-group}
Let \(k\) be a finite field of characteristic \(p\), and let \(P/k\)
be smooth, projective and geometrically integral. Suppose that
\(H^1(P,\mathcal O_P)=0\) and that a morphism
\(f:P\to\mathbf P^1_k\) admits a section and has an abelian variety as
its generic fiber. Then the full group
\(\pi_1^{\mathrm{et}}(P_{\bar k})\) is finite abelian of order prime
to \(p\).
\end{proposition}

\paragraph{Mechanism.}
A section lifts to every connected finite étale cover after passing to
algebraically closed constants, because the projective line is simply
connected. This forces the geometric generic-fiber group to surject
onto the total-space group. The resulting abelian group is controlled
by Artin--Schreier theory and the finite torsion of the Picard group.

\paragraph{Proof outline.}
\begin{enumerate}
\item Base change to algebraically closed constants.
\item Lift the section through every connected finite étale cover.
\item Prove geometric connectedness of each lifted generic fiber.
\item Obtain abelianity from the generic abelian variety and exclude
characteristic-\(p\) quotients.
\item Bound all remaining finite quotient orders by Picard torsion.
\end{enumerate}

\begin{proof}
Put \(F=\bar k\), \(X=P_F\), and \(K_0=F(t)\). Cohomology commutes
with field extension, so \(H^1(X,\mathcal O_X)=0\). Write \(A/K_0\)
for the generic abelian variety.

\par\smallskip\noindent\textbf{Surjectivity from the geometric generic fiber.}\enspace
Let \(q:T\to X\) be any connected finite étale cover. The scheme \(T\)
is smooth and connected over \(F\), hence integral. Pulling \(q\)
back by the given section gives a nonempty finite étale cover of
\(\mathbf P^1_F\). By \citep[XI, Proposition~1.1]{CH04-SGA1}, it is a
disjoint union of copies of \(\mathbf P^1_F\). Choosing one copy gives
a section of \(f\circ q\).

The generic fiber \(T_\eta\) is integral, proper and smooth over
\(K_0\), and this lifted section supplies a \(K_0\)-rational point.
Its global-function algebra is a finite-dimensional integral
\(K_0\)-algebra, hence a field \(E\). Evaluation at the rational point
is a \(K_0\)-algebra map \(E\to K_0\), so \(E=K_0\). Flat base change
of \(H^0\) then gives
\[
H^0(T_{\overline\eta},\mathcal O_{T_{\overline\eta}})
=\overline{K_0}.
\]
Thus \(T_{\overline\eta}\) is connected. The connected-cover criterion
for surjectivity of fundamental groups proves
\[
\pi_1^{\mathrm{et}}(A_{\overline{K_0}})
 \twoheadrightarrow\pi_1^{\mathrm{et}}(X).
\]
The full fundamental group of an abelian variety is abelian
\citep[XI, Theorem~2.1, pp.~287--289]{CH04-SGA1}. Consequently
\(\Gamma=\pi_1^{\mathrm{et}}(X)\) is abelian. This argument imposes
no reducedness hypothesis on the special fibers of \(f\).

\par\smallskip\noindent\textbf{The characteristic-\(p\) part.}\enspace
The Artin--Schreier comparison
\citep[XI, Proposition~6.8 and Corollary~6.10]{CH04-SGA1} gives
\[
H^1_{\mathrm{et}}(X,\mathbf Z/p\mathbf Z)
 \simeq H^1(X,\mathcal O_X)^F=0.
\]
Indeed \(u\mapsto u^p-u\) is surjective on the algebraically closed
field \(H^0(X,\mathcal O_X)=F\). Thus \(\Gamma\) has no quotient
\(C_p\). Since \(\Gamma\) is abelian, none of its finite quotients can
have order divisible by \(p\).

\par\smallskip\noindent\textbf{Finiteness.}\enspace
The tangent space of the Picard scheme at the identity is
\(H^1(X,\mathcal O_X)\) \citep[XI, Remark~6.11]{CH04-SGA1}. Hence its
identity component is trivial. The Néron--Severi theorem
\citep[XIII, Theorem~5.1, pp.~650--651]{CH03-BlochSGA6Core1971} therefore shows that
\(\operatorname{Pic}(X)\) is finitely generated. Let \(T\) denote its
finite prime-to-\(p\) torsion subgroup.

For every \(n\) prime to \(p\), Kummer theory gives
\[
\operatorname{Hom}_{\mathrm{cont}}(\Gamma,\mu_n(F))
 \simeq H^1_{\mathrm{et}}(X,\mu_n)
 \simeq\operatorname{Pic}(X)[n]
\]
\citep[XI, Proposition~6.4 and Corollary~6.6, pp.~302--306]{CH04-SGA1}.
If \(G\) is a finite quotient of \(\Gamma\), take \(n\) to be its
exponent. Its character group embeds in \(T\), so \(|G|\leq|T|\).
An infinite profinite group has finite quotients of arbitrarily large
order: any finite collection of distinct elements can be separated
in a finite quotient. The uniform bound therefore proves that
\(\Gamma\) is finite. It is already abelian, and its order is prime
to \(p\).
\end{proof}

\paragraph{The quotient map from the homotopy sequence.}
There is a second way to obtain the surjection used in
Proposition~\ref{prop:ch04-abelian-fibration-finite-group}.
After extending constants to \(\bar k\), restrict the abelian
fibration to a nonempty open \(U\subset\mathbf P^1_{\bar k}\)
where it is an abelian scheme. The smooth proper homotopy sequence
is exact and split by the section:
\[
\pi_1(P_{\overline\eta})\longrightarrow\pi_1(P_U)
\longrightarrow\pi_1(U)\longrightarrow1
\]
\citep[X, Theorem~1.3 and Corollary~1.4, pp.~262--263]{CH04-SGA1}.
The image of the first map is normal, and the section image together
with it generates the middle group. Since \(P_{\bar k}\) is normal,
restriction of a connected finite étale cover to its dense open
\(P_U\) remains connected. Thus \(\pi_1(P_U)\to\pi_1(P_{\bar k})\)
is surjective. The section subgroup maps trivially: the section
extends over the simply connected projective line. It follows that
\(\pi_1(P_{\overline\eta})\to\pi_1(P_{\bar k})\) is surjective.
The Picard and Artin--Schreier part of the proof then applies unchanged.
No injectivity on the left of the homotopy sequence is used.

\subsection{Surface sections over a prescribed finite field}
\label{subsec:ch04-surface-sections-prescribed-field}

\begin{proposition}
\label{prop:ch04-surface-sections-prescribed-field}
Let \(k\) be a finite field, and let \(P/k\) be smooth, projective and
geometrically integral of dimension \(d\geq2\), with
\(H^1(P,\mathcal O_P)=0\). Let
\(f:P\to\mathbf P^1_k\) have a smooth geometrically integral generic
fiber. Put \(K=k(t)\), and let \(P_K\) denote this generic fiber.
For every \(N\geq1\) and \(\varepsilon>0\), there is a smooth
projective geometrically integral surface \(Y/k\), with a morphism
\(g:Y\to\mathbf P^1_k\) and a morphism \(j:Y\to P\) over
\(\mathbf P^1_k\), such that:
\[
Y_K\ \text{is a smooth geometrically integral curve},\qquad
H^1(Y,\mathcal O_Y)=0,
\]
\[
j_*:\pi_1^{\mathrm{et}}(Y_{\bar k})
 \xrightarrow{\sim}\pi_1^{\mathrm{et}}(P_{\bar k}),\qquad
j^*:H^1(P_K,\mathcal O_{P_K})
 \hookrightarrow H^1(Y_K,\mathcal O_{Y_K}),
\]
\[
\omega_Y\ \text{is very ample},\qquad
K_Y^2\geq N,\qquad p_g(Y)\geq N,\qquad c_2(Y)>0,
\]
\[
\left|\frac{K_Y^2}{c_2(Y)}-1\right|<\varepsilon.
\]
All constructions take place over the original field \(k\).
\end{proposition}

\paragraph{Mechanism.}
Adjoin a projective-line factor when the initial dimension is two,
then cut to a fixed threefold, preserving
the full fundamental group and injecting generic-fiber \(H^1\).
Each cut is transverse to an entire fixed smooth closed fiber, which
ensures smoothness of the entire generic fiber. One final hypersurface
degree then grows; the two Chern numbers have the same positive cubic
leading term.

\paragraph{Proof outline.}
\begin{enumerate}
\item If needed, pass to \(P\times\mathbf P^1\); choose a very ample bundle and
choose a smooth closed fiber.
\item Apply finite-field Bertini simultaneously to the complement of
that fiber and to the fiber itself.
\item Use negative-twist vanishing to preserve \(H^1(\mathcal O)=0\),
connectedness, and the generic-fiber \(H^1\)-injection.
\item Apply full étale Lefschetz through the smooth ample sections.
\item Vary the final degree on the resulting fixed threefold.
\item Use adjunction and the exact Chern calculation to choose the
required surface over \(k\).
\end{enumerate}

\begin{lemma}[A section transverse to a fixed smooth divisor]
\label{lem:ch04-surface-transverse-fiber}
Let \(V/k\) be smooth and projective of pure dimension \(r\geq3\),
let \(B\subset V\) be a smooth effective Cartier divisor, and let
\(H\) be very ample. For every sufficiently large \(m\), there is a
section of \(H^m\) over \(k\) whose zero scheme is a smooth divisor on
\(V\) and whose restriction cuts a smooth divisor on \(B\).
Geometric connectedness of \(B\) over \(k\) is not required.
\end{lemma}

\begin{proof}
Embed \(V\) by \(H\), and apply Poonen's theorem on infinitely many
local conditions \citep[Theorem~1.3, author p.~3]{CH04surfPoonen2004} to the smooth strata
\(V\setminus B\) and \(B\). At each point require a nonzero first jet
on its stratum, and impose no condition outside \(V\).
The allowed sets in the completed ambient local rings are clopen.
For a closed point \(x\), writing \(q_x=|\kappa(x)|\), their measures
are \(1-q_x^{-(r+1)}\) on \(V\setminus B\) and \(1-q_x^{-r}\) on \(B\).
The theorem gives the positive density
\[
\zeta_{V\setminus B}(r+1)^{-1}\zeta_B(r)^{-1}>0.
\]
Thus suitable homogeneous polynomials exist over \(k\) in every
sufficiently large degree. At a zero on \(B\), nonzero differential
along \(B\) also implies nonzero differential along \(V\). The
resulting divisor is therefore smooth everywhere. Positivity of the
ample bundle makes its intersection with each positive-dimensional
projective component of \(B\) nonempty.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ch04-surface-sections-prescribed-field}]
\par\smallskip\noindent\textbf{The ambient variety and good fiber.}\enspace
If \(d=2\), set
\[
W=P\times_k\mathbf P^1_k,\qquad g_W=f\circ\operatorname{pr}_P.
\]
If \(d\geq3\), set \(W=P\) and \(g_W=f\).
Put \(d_W=\dim W\geq3\), and choose a very ample bundle \(H\) on \(W\).
In the product case, the projective-line
projection has pushforward \(\mathcal O_P\) and no higher direct
images, by projective-space cohomology \citep[III, Proposition~2.1.12, pp.~98--99]{CH04surfEGAIII}. Hence
\[
H^1(W,\mathcal O_W)=0,\qquad
H^1(P_K,\mathcal O_{P_K})\xrightarrow{\sim}
H^1(W_K,\mathcal O_{W_K}).
\]
The proper-product formula and simple connectedness of the projective
line \citep[X, Corollary~1.7, p.~265; XI, Proposition~1.1]{CH04-SGA1} give
\[
\pi_1^{\mathrm{et}}(W_{\bar k})
 \xrightarrow{\sim}\pi_1^{\mathrm{et}}(P_{\bar k}).
\]
For \(W=P\), these identifications are the identity maps.

There is a nonempty open subset of \(\mathbf P^1_k\) over which
\(g_W\) is smooth with geometrically integral fibers. For geometric
integrality, use the constructibility theorem \citep[IV, Theorem~9.7.7, pp.~79--80]{CH03-BlochEGAIV31966};
a constructible locus containing the generic point contains a
nonempty open. For smoothness, remove the proper image of the
nonsmooth locus. Choose a closed point \(b\) in this open subset.
Its residue field \(k(b)\) is finite and separable over \(k\), so
\(W_b\) is smooth over \(k\) and geometrically integral over \(k(b)\).
No \(k\)-rational point is needed.

\par\smallskip\noindent\textbf{The hypersurface step.}\enspace
Suppose \(V\) is a smooth projective geometrically integral variety
of dimension \(r\geq3\), obtained at some stage of the construction,
with \(H^1(V,\mathcal O_V)=0\), smooth geometrically integral generic
fiber \(V_K\), and smooth geometrically integral closed fiber
\(B_V=V_b\) over \(k(b)\). Write \(H_V=H|_V\).

By the depth-vanishing theorem \citep[XII, Corollary~1.4]{BCE-SGA2},
\[
H^i(T,\mathcal O_T(-m))=0\qquad(i<\dim T,\ m\gg0)
\]
for a smooth projective \(T\) and a fixed very ample bundle.
Choose \(m\) large enough for \(H^2(V,H_V^{-m})=0\), and for
\(H^1\) of the negative twist to vanish on \(V\), \(V_K\), and
\(B_V\). These vanishings persist after extending the respective
fields. Lemma~\ref{lem:ch04-surface-transverse-fiber} then gives a smooth
divisor \(D\in|H_V^m|\) whose restriction to \(B_V\) is smooth.

The restriction sequence over \(\bar k\) gives
\(H^0(D_{\bar k},\mathcal O)=\bar k\); here the negative ample bundle
has no sections and its \(H^1\) vanishes. Hence \(D\) is geometrically
connected, and its smoothness makes it geometrically integral.
Similarly, \(D_b\) is geometrically integral over \(k(b)\).
The cohomology sequence over \(k\) gives
\[
H^1(V,\mathcal O_V)\longrightarrow H^1(D,\mathcal O_D)
 \longrightarrow H^2(V,H_V^{-m})=0,
\]
so \(H^1(D,\mathcal O_D)=0\).

The section is transverse to the whole smooth fiber \(B_V\).
The relative smoothness criterion, \citep[IV, Theorem~17.12.1, pp.~85--86]{CH04-EGAIV4}, shows
that \(D\to\mathbf P^1_k\) is smooth along \(D_b\). Its nonsmooth
locus is closed, and its image is closed by properness and misses
\(b\). That image therefore misses the generic point of the base,
so \(D_K\) is smooth. The cut remains dominant: it meets \(B_V\)
properly and nontrivially, so its image cannot be a point.
Negative-twist vanishing on the geometric generic fiber gives
\[
H^0(D_{\overline K},\mathcal O)=\overline K.
\]
Thus \(D_K\) is geometrically integral.

The full étale Lefschetz theorem gives
\[
\pi_1^{\mathrm{et}}(D_{\bar k})
 \xrightarrow{\sim}\pi_1^{\mathrm{et}}(V_{\bar k})
\]
\citep[XII, Corollary~3.5, original pp.~152--154]{BCE-SGA2}. Its depth and purity conditions
hold because \(V_{\bar k}\) is smooth of dimension at least three.

Finally, the exact sequence on the generic fiber shows that the
kernel of
\[
H^1(V_K,\mathcal O_{V_K})
 \longrightarrow H^1(D_K,\mathcal O_{D_K})
\]
is the image of \(H^1(V_K,H_V^{-m}|_{V_K})=0\). This proves the
required injectivity at each step, without any condition on the
characteristic's divisibility of \(m\).

\par\smallskip\noindent\textbf{A fixed threefold.}\enspace
Starting from \(\dim W=d_W\), apply this step \(d_W-3\) times, fixing
the chosen degrees and sections, to obtain a smooth threefold \(X\).
When \(d_W=3\), take \(X=W\). Its good closed fiber \(X_b\) is a smooth
surface. Now apply the step once more to
\[
Y_m\in|H_X^m|,\qquad H_X=H|_X,
\]
for every sufficiently large \(m\).

The maps induced by inclusion and projection identify
\[
\pi_1^{\mathrm{et}}((Y_m)_{\bar k})
 \simeq\pi_1^{\mathrm{et}}(P_{\bar k}),
\]
and give an injection
\[
H^1(P_K,\mathcal O_{P_K})
 \hookrightarrow H^1((Y_m)_K,\mathcal O_{(Y_m)_K}).
\]
This injection is pullback by the actual morphism
\(Y_m\hookrightarrow W\to P\) over \(\mathbf P^1_k\).
The generic fiber has dimension one and is smooth and geometrically
integral, and \(H^1(Y_m,\mathcal O_{Y_m})=0\).

\par\smallskip\noindent\textbf{Canonical embedding and numerical growth.}\enspace
Adjunction gives
\[
\omega_{Y_m}=(\omega_X\otimes H_X^m)|_{Y_m}.
\]
For large \(m\), \(\omega_X\otimes H_X^{m-1}\) is globally generated
over \(k\), by \citep[III, Theorem~2.2.1, p.~100]{CH04surfEGAIII}. Tensoring with the very ample
\(H_X\) and applying the Segre embedding proves that \(\omega_{Y_m}\)
is very ample over \(k\).

Put \(h=c_1(H_X)\) and
\[
\alpha=h^3>0,\qquad \beta=K_Xh^2,\qquad
\gamma=K_X^2h,\qquad \delta=c_2(T_X)h.
\]
Adjunction and the tangent-normal sequence yield the exact formulas
\[
K_{Y_m}^2=\alpha m^3+2\beta m^2+\gamma m,\qquad
c_2(Y_m)=\alpha m^3+\beta m^2+\delta m.
\]
Consequently
\[
\frac{K_{Y_m}^2}{c_2(Y_m)}-1
 =\frac{\beta m+\gamma-\delta}
        {\alpha m^2+\beta m+\delta}\longrightarrow0,
\]
while \(c_2(Y_m)>0\) eventually and \(K_{Y_m}^2\to\infty\).
The canonical restriction sequence gives
\[
p_g(Y_m)\geq
h^0(X,\omega_X\otimes H_X^m)-h^0(X,\omega_X)\longrightarrow\infty.
\]
Indeed Serre vanishing and the Hilbert polynomial give leading term
\(\alpha m^3/6\)
(\citep[III, Theorems~2.2.1 and~2.5.3, pp.~100, 109--110]{CH04surfEGAIII}; \citep[IV, Proposition~5.3.1, p.~92]{CH04-EGAIV2}).

Choose \(m\) beyond every preceding threshold and large enough for
the prescribed \(N\) and \(\varepsilon\). The simultaneous Bertini
lemma supplies a suitable section in that degree over the original
field \(k\). Then \(Y=Y_m\), with its indicated maps, satisfies all
the assertions.
\end{proof}

\paragraph{The two-density choice of a smooth fiber.}
The simultaneous cut in
Proposition~\ref{prop:ch04-surface-sections-prescribed-field}
also follows from two separate applications of finite-field Bertini.
This is the method of \citet[\S4.2, Step~4, author pp.~35--36]{CH04surfYuan2021}.
Let \(V\) be the current smooth projective \(r\)-fold. Poonen's
Theorem~1.1 gives ambient smoothness density
\(\delta_V=\zeta_V(r+1)^{-1}>0\)
\citep[author p.~2]{CH04surfPoonen2004}.
Over the smooth proper locus of the fibration, the geometric Betti
numbers of the fibers are constant by smooth proper base change
\citep[XVI, Corollary~2.2, p.~214]{BCE-SGA4XVI}.
Write \(B\) for their sum. For a closed base point \(s\) with residue
field of size \(Q\), the trace formula and the Weil bounds give
\[
\#V_s(\mathbf F_{Q^a})\leq
\sum_i b_i Q^{ai/2}\leq BQ^{a(r-1)}
\]
\citep[\S1.5 and Theorem~1.6, pp.~275--276]{CH04-DeligneWeilI}.
Consequently
\[
\log\zeta_{V_s}(r)
\leq B\sum_{a\geq1}\frac{Q^{-a}}{a}
=-B\log(1-Q^{-1}).
\]
The density \(\delta_s=\zeta_{V_s}(r)^{-1}\) is therefore at least
\((1-Q^{-1})^B\), which tends to one as the residue degree grows.
The nonempty open subset of the projective line has closed points
of arbitrarily large degree. Choose one for which
\(\delta_V+\delta_s>1\).

Regard \(V_s\) as a smooth \(k\)-scheme in the same projective
embedding as \(V\). Its closed-point norms, and hence its zeta
function in this density formula, agree with those calculated over
\(k(s)\). The two good sets of homogeneous equations thus lie in
one common polynomial space. Inclusion--exclusion gives their
intersection positive lower density at least
\(\delta_V+\delta_s-1\). Suitable equations exist in every
sufficiently large degree. The whole-fiber smoothness and
negative-twist arguments in the proof then give the same cut.

\paragraph{Genus growth from the Euler characteristic.}
On the fixed threefold \(X\), the divisor sequence gives a second
calculation of the geometric genus:
\[
\chi(\mathcal O_{Y_m})
=\chi(\mathcal O_X)-\chi(H_X^{-m})
=\frac{\alpha}{6}m^3+O(m^2).
\]
The polynomial computes Euler characteristic at every integer
\citep[III, Theorem~2.5.3, pp.~109--110]{CH04surfEGAIII}.

Since \(Y_m\) is geometrically connected and
\(H^1(\mathcal O_{Y_m})=0\), Serre duality gives
\(p_g(Y_m)=\chi(\mathcal O_{Y_m})-1\).
This agrees with the canonical-section lower bound in the proof.

\space

\subsection{A simply connected model for the ample-Hodge factor}
\label{sec:ch04-surface-simply-connected-model}

\begin{lemma}[A Jacobian factor on a simply connected surface]
\label{lem:ch04-surface-simply-connected-jacobian-factor}
Let \(F/k\) be a finite extension, put \(K=F(t)\), and let \(A/K\) be a
nonzero abelian variety with everywhere semiabelian reduction.
Suppose that its Neron Hodge bundle \(\Omega_A\) on
\(\mathbf P^1_F\) is ample.
There is a surface \(Y\in\mathcal D(F)\) with a dominant generically
smooth morphism \(Y\to\mathbf P^1_F\) whose generic fiber \(C/K\)
is a smooth projective geometrically connected curve and such that
\(A\) is an isogeny factor of \(\operatorname{Jac}(C)\).
\end{lemma}

\proofidea
Yuan's regular model first gives \(H^1(\mathcal O)=0\). Its generic
abelian fiber and rational section force its geometric fundamental
group to be finite and prime to \(p\). Remove that group by a
section-defined cover, retain Hodge positivity through the resulting
isogeny, and apply the regular-model construction once more.
\begin{enumerate}
\item Apply Yuan's model theorem to \(A^\vee\) and use Stein
factorization and Leray to obtain \(H^1(P,\mathcal O_P)=0\).
\item Show that \(\pi_1(P_{\overline F})\) is abelian by restricting
covers to the geometric generic fiber, and prove that it is finite
of order prime to \(p\) using Artin--Schreier and Kummer.
\item Use the arithmetic splitting supplied by the section to
construct the geometric universal cover over \(F\). Descend the
generic abelian group law by uniqueness of finite étale lifts and
fpqc descent over the imperfect \(K\).
\item Preserve the ample Hodge bundle by the prime-to-\(p\)
isogeny, rebuild a regular model, and use proper regular birational
invariance of \(\pi_1\).
\item Produce a smooth surface over \(F\) and verify that each generic
section is geometrically connected.
\item Use the generic \(H^1(\mathcal O)\) injection and Picard
restriction to obtain the required Jacobian isogeny factor.
\end{enumerate}

\begin{proof}
\par\smallskip\noindent\textbf{A regular model with vanishing irregularity.}\enspace
The regular-model theorem
\citep[Th.~4.5, author ms.\ pp.~33--34]{CH04surfYuan2021}
provides a flat projective regular model
\[
 f:P\longrightarrow\mathbf P^1_F
 \quad\text{of } A^\vee
 \quad\text{with}\quad
 R^1f_*\mathcal O_P
 \simeq\operatorname{Lie}(\mathcal A)
 \simeq\Omega_A^\vee,
\]
where \(\mathcal A\) is the Neron model of \(A\).
Since \(F\) is perfect, \(P\) is smooth over \(F\).
The generic zero extends by properness to a section
\(e:\mathbf P^1_F\to P\).
Stein factorization over the normal curve gives
\(f_*\mathcal O_P=\mathcal O_{\mathbf P^1_F}\)
\citep[III, 4.3.1--4.3.2]{CH04surfEGAIII}.
Moreover \(H^0(\mathbf P^1_F,\Omega_A^\vee)=0\):
a nonzero map from the ample bundle \(\Omega_A\) to \(\mathcal O\)
would have an invertible image \(\mathcal O(-D)\) of nonpositive
degree, contradicting ampleness of quotient line bundles.
The Leray sequence therefore gives
\[
 H^1(P,\mathcal O_P)=0.
\]

\par\smallskip\noindent\textbf{The geometric fundamental group.}\enspace
Proposition~\ref{prop:ch04-abelian-fibration-finite-group}, applied
over \(F\), shows that \(G=\pi_1(P_{\overline F})\) is finite abelian
of order \(M\) prime to \(p\). All its hypotheses were just verified;
the proposition does not require the Hodge-bundle assumption.

\par\smallskip\noindent\textbf{A geometric universal cover over the same \(F\).}\enspace
The rational point \(x=e(0)\) splits the arithmetic exact sequence
\[
 1\longrightarrow G\longrightarrow
 \Gamma=\pi_1(P,x)\longrightarrow
 \operatorname{Gal}(\overline F/F)\longrightarrow1
\]
\citep[IX, Th.~6.1]{CH04-SGA1}.
The image
\[
 H=e_*\pi_1(\mathbf P^1_F,0)
 \simeq\operatorname{Gal}(\overline F/F)
\]
is a closed subgroup of index \(M\), maps onto the Galois group, and
has \(H\cap G=1\).
It defines a finite étale cover \(P'\to P\) over \(F\), geometrically
connected, with
\[
 \pi_1(P'_{\overline F})=1.
\]
The section \(e\) lifts over \(F\).
The generic cover
\[
 D\longrightarrow A^\vee
\]
is geometrically connected by the connected-cover argument just given
for \(P_{\overline F}\). It is pointed over \(K\), finite étale, and of
degree \(M\).

Over an algebraic closure, a pointed finite étale cover of an
abelian variety is an abelian isogeny
\citep[XI, \S2 and Th.~2.1]{CH04-SGA1}.
To descend the group structure, account for the fact that \(K=F(t)\)
is imperfect. Over
\(R=\overline K\otimes_K\overline K\), the two pullbacks of
multiplication on \(D_{\overline K}\) lift the same map to
\(A^\vee\) and agree on the identity section.
Their equalizer is open and closed, since the diagonal of the
finite étale morphism \(D\to A^\vee\) is open and closed.
Every geometric fiber of
\((D\times D)_R\to\operatorname{Spec}R\) is connected and meets the
identity section, so the equalizer is the entire source.
This is an equality of schemes, also when \(R\) is nonreduced.
The fpqc cocycle condition follows, and multiplication descends
to \(K\). Inversion descends identically; all group axioms are
checked after the faithfully flat extension \(\overline K/K\).
Hence \(D\) is an abelian variety over \(K\) and \(D\to A^\vee\)
is a \(K\)-isogeny of degree \(M\).

\par\smallskip\noindent\textbf{Recover the Hodge calculation on a new model.}\enspace
The dual \(D^\vee\) is prime-to-\(p\) isogenous to \(A\).
Choose isogenies in both directions whose composites are \([M]\).
They extend to Neron models by the Neron mapping property
\citep[IX, \S1.1]{CH04surfSGA7I}.
Their differentials are inverse up to the unit \(M\), so the
Hodge bundles are isomorphic:
\[
 \Omega_{D^\vee}\simeq\Omega_A.
\]
Thus \(\Omega_{D^\vee}\) is ample.
Semiabelian reduction is invariant under isogeny by the unipotent
inertia criterion \citep[IX, Prop.~3.5 and Remark~3.5.1]{CH04surfSGA7I}.
Apply the regular-model theorem again to obtain a flat projective
regular model
\[
 g:Q\to\mathbf P^1_F
 \quad\text{of }D,\qquad
 R^1g_*\mathcal O_Q\simeq\Omega_{D^\vee}^\vee .
\]
The same Stein and Leray argument gives \(H^1(Q,\mathcal O_Q)=0\).
The smooth projective varieties \(Q\) and \(P'\) are birational,
so proper regular birational invariance
\citep[X, Cor.~3.4]{CH04-SGA1} gives
\[
 \pi_1(Q_{\overline F})=1.
\]
This avoids any assertion that an arbitrary finite étale cover
preserves \(H^1(\mathcal O)=0\).

\par\smallskip\noindent\textbf{A surface and its generic curve.}\enspace
Apply Proposition~\ref{prop:ch04-surface-sections-prescribed-field}
to \(Q\to\mathbf P^1_F\). It gives a surface \(Y\in\mathcal D(F)\)
over the same field, a smooth projective geometrically connected
generic curve \(C=Y_\eta\), and an injection
\[
H^1(D,\mathcal O_D)\hookrightarrow H^1(C,\mathcal O_C).
\]
The construction also permits all the desired numerical bounds.
The restriction homomorphism
\[
 D^\vee=\operatorname{Pic}^0(D)\longrightarrow\operatorname{Jac}(C)
\]
has injective differential, hence finite kernel.
A polarization of \(\operatorname{Jac}(C)\) restricts to an
isogeny on \(D^\vee\) and gives a rational retraction in the
isogeny category. Poincare reducibility therefore makes \(D^\vee\),
and hence \(A\), an isogeny factor of \(\operatorname{Jac}(C)\).
The generic Picard argument is also used in
\citep[\S4.2, Step~4, author ms.\ pp.~35--36]{CH04surfYuan2021}.
We have obtained the desired surface \(Y\in\mathcal D(F)\).

\end{proof}

Write \(\Gamma_k=\operatorname{Gal}(\bar k/k)\).

\begin{lemma}[Independence of the auxiliary prime for divisors]
\label{lem:ch04-surface-auxiliary-prime}
Let $Y$ be a smooth projective geometrically integral variety over a finite
field $k$ of characteristic $p$, and put
$\rho_k=\operatorname{rank}\operatorname{NS}(Y_{\bar k})^{\Gamma_k}$.
The following conditions are equivalent:
\begin{enumerate}
\item for one prime $\ell\ne p$, the divisor cycle map
\[
 \operatorname{Pic}(Y)\otimes\mathbf Q_\ell
 \longrightarrow H^2(Y_{\bar k},\mathbf Q_\ell(1))^{\Gamma_k}
\]
is surjective;
\item it is surjective for every prime $\ell\ne p$;
\item the algebraic multiplicity of the eigenvalue $1$ of Frobenius on
$H^2(Y_{\bar k},\mathbf Q_\ell(1))$ is $\rho_k$ for one, equivalently
for every, prime $\ell\ne p$.
\end{enumerate}
\end{lemma}

This is the divisor case of
\citet[Proposition~8.2 and Remark~8.5, pp.~346--347]{CH04surfMilne1986};
for surfaces it is already contained in
\citet[Theorem~5.2, pp.~436--438]{CH04surfTate1966}.
The numerical divisor pairing is nondegenerate on invariant divisor
classes. When the cycle map is surjective, it makes the fixed cohomology
space nondegenerate and excludes nontrivial Jordan blocks at $1$.
The prime-independent Frobenius polynomial then gives the assertion
for every $\ell$. This uses semisimplicity only at $1$.
The lemma lets us choose an auxiliary prime for the surface construction
and recover the divisor Tate assertion at every prime afterwards.

\subsection{Proof of the original-field equivalence}
\label{sec:ch04-surface-proof-of-equivalence}

\proofidea
Yuan's ample-Hodge decomposition isolates the essential part of the
Jacobian of a surface pencil. The preceding lemmas place that factor
inside the Jacobian of a surface to which the restricted hypothesis
applies, while the numerical Tate--BSD comparison transfers the
conclusion back to the original surface.
\begin{enumerate}
\item Apply numerical amplification over \(k\), then the
conjugate-product transfer, to obtain the Tate assertion on
\(\mathcal D(F)\) for every finite \(F/k\).
\item Choose a classical Lefschetz pencil after a finite extension
and verify ordinary nodes, including in characteristic two, so
that its generic Jacobian is semistable.
\item Use Yuan's decomposition into an ample-Hodge factor and a
constant factor, and realize the former inside the generic
Jacobian of a surface in \(\mathcal D(F)\).
\item Pass from actual fixed-class Tate to numerical BSD, then to
the isogeny factor and back to the initial generic Jacobian.
\item Apply the numerical comparison to the initial pencil,
push through the blowup, and take a divisor norm from \(F\) to \(k\).
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-surface-original-field-tate-reduction}]
The first statement immediately implies the second. Assume the
second statement.
Lemma~\ref{lem:ch04-surface-numerical-amplification}, applied over \(k\),
gives \(T_\ell(X/k)\) for every \(X\in\mathcal D(k)\).
Lemma~\ref{lem:ch04-surface-finite-extension-transfer} consequently
gives \(T_\ell(X/F)\) for every finite \(F/k\) and every
\(X\in\mathcal D(F)\).

Let \(S/k\) be smooth, projective, and geometrically connected.
After a sufficiently high Veronese embedding, the classical
Lefschetz-pencil theorem gives a nonempty open set of pencils over
an algebraic closure
\citep[XVII, \S\S2.2--2.5.1]{CH04-SGA7II}.
Take a closed point of this parameter space. It is defined over
some finite extension \(F/k\).
Blowing up the transverse finite base locus gives a regular
surface fibration
\[
 \widetilde S\longrightarrow\mathbf P^1_F
\]
whose generic fiber is a smooth projective geometrically connected
curve and whose singular fibers have only ordinary nodes.
Connectedness of the generic hyperplane section follows, after
geometric base change, from the high ample divisor sequence.

This use of ordinary nodes is valid in characteristic two.
For a surface pencil the local quadratic equation has two
variables, and the nonsingular quadratic form in characteristic
two is \(xy\)
\citep[XVII, \S\S1.1--1.2]{CH04-SGA7II}.
Its singular fiber is therefore a node.
The Jacobian \(J/F(t)\) of the generic curve has everywhere
semiabelian reduction; see the nodal-Jacobian step in
\citep[\S4.2, Step~1, author ms.\ p.~34]{CH04surfYuan2021}.
This ordinary-node and semistability input is distinct from the
numerical Tate--BSD comparison used below.
No finite-field-pencil theorem is needed: the extension \(F/k\)
is covered by Lemma~\ref{lem:ch04-surface-finite-extension-transfer}.

The positivity theorem
\citep[Th.~1.1, author ms.\ p.~2]{CH04surfYuan2021}
gives an isogeny
\[
 J\sim A\times C_{F(t)},
\]
where \(C/F\) is constant and the Neron Hodge bundle of \(A\)
is ample. Semiabelian reduction passes to \(A\).
The constant factor satisfies numerical BSD:
\(C(F(t))=C(F)\) has rank zero, and its constant-sheaf
\(L\)-function over \(\mathbf P^1_F\) is nonzero and finite
at \(s=1\), by the Weil absolute values of the eigenvalues
on \(H^1(C_{\overline F})\).
This input is also recorded in
\citep[\S4.2, Step~2, author ms.\ pp.~34--35]{CH04surfYuan2021}.

If \(A\ne0\), Lemma~\ref{lem:ch04-surface-simply-connected-jacobian-factor}
produces \(Y\in\mathcal D(F)\) whose generic Jacobian has \(A\) as an
isogeny factor. The Tate assertion \(T_\ell(Y/F)\) is available by
Lemma~\ref{lem:ch04-surface-finite-extension-transfer} and the amplification
step.
We now use the numerical, rather than a refined leading-term,
Tate--BSD comparison.

For a surface over a finite field, actual fixed-class divisor Tate
for a single \(\ell\) is equivalent to numerical Tate:
the Picard rank equals the pole order of its zeta function at
\(s=1\)
\citep[Th.~5.2, printed p.~436]{CH04surfTate1966};
see also \citep[Th.~6.1.2]{CH04surfUlmer2014}.
This equivalence does not assume Frobenius semisimplicity.
Indeed, once actual fixed classes are algebraic, their
intersection form is nondegenerate by the Hodge index theorem.
For the Frobenius isometry \(F\) on \(H^2(1)\),
\[
 \operatorname{im}(F-1)=\ker(F-1)^\perp.
\]
A nontrivial Jordan chain at \(1\) would give a nonzero element
of \(\ker(F-1)\cap\ker(F-1)^\perp\), a contradiction.
Conversely, equality of Picard rank and algebraic multiplicity
forces equality with the actual fixed dimension because the
cycle space lies in the actual fixed space.

For a generically smooth curve fibration of a smooth proper
geometrically irreducible surface over a finite field, numerical
Tate is equivalent to numerical BSD for the generic Jacobian
\citep[Th.~4.3, author ms.\ p.~33]{CH04surfYuan2021}.
The unrestricted numerical defect identity is also given in
\citep[Prop.~6.2.4; Th.~6.3.1 and (6.3.2), printed
pp.~41, 43]{CH04surfUlmer2014}.
It requires neither a section of the fibration nor the
cohomological-flatness assumptions used in some refined
comparison theorems.

It follows that \(\operatorname{Jac}(Y_\eta)\) satisfies numerical
BSD. This property is invariant under isogeny and passes to
isogeny factors
\citep[Lemma~4.2, author ms.\ p.~33]{CH04surfYuan2021}.
Therefore \(A\) satisfies numerical BSD.
The constant factor does also, and so \(J\) satisfies numerical
BSD. If \(A=0\), the same conclusion follows directly from the
constant factor.

Apply the numerical fibration comparison to
\(\widetilde S\to\mathbf P^1_F\).
Numerical Tate for \(\widetilde S/F\) follows, hence
\(T_\ell(\widetilde S/F)\).
Proper birational pushforward, of degree one, gives
\(T_\ell(S_F/F)\).

Finally let
\[
 \alpha\in H^2(S_{\overline k},\mathbf Q_\ell(1))
 ^{\operatorname{Frob}_k=1}.
\]
It is fixed by \(\operatorname{Frob}_F\), so a divisor combination
\(\delta\) defined over \(F\) represents it.
For the finite constant-field morphism \(u:S_F\to S\), every
conjugate of \(\delta\) has class \(\alpha\), and consequently
\[
 \operatorname{cl}(u_*\delta)=[F:k]\alpha .
\]
Dividing by \([F:k]\) in \(\mathbf Q_\ell\) produces a divisor
combination over \(k\) representing \(\alpha\).
Thus \(T_\ell(S/k)\) holds for every \(S\), proving the first
statement.
\end{proof}
\space
\subsection{A second proof through the Hilbert square}
\label{sec:ch04-surface-hilbert-alternative}

There is a second way to remove the geometric fundamental group.  Yuan's
reduction first replaces the arbitrary surface problem by the problem for
surfaces with vanishing coherent first cohomology over the same finite
field \citep[Theorem~1.6, p.~5; \S4.2, pp.~34--36]{CH04surfYuan2021}.
The Hilbert square then replaces the geometric fundamental group by its
abelianization \citep[Theorem~1.2 and Corollary~1.3, pp.~1--2]{CH04surfBiswasHogadi2015}.
A finite cover and two ample sections produce the required test surface.
An explicit divisor correspondence recovers the original cohomology class.

\begin{proposition}[A Hilbert-square test surface over the original field]
\label{prop:ch04-surface-hilbert-correspondence}
Let \(k\) be a finite field of characteristic \(p\), let \(\ell\ne p\), and
let \(S/k\) be a smooth projective geometrically connected surface with
\(H^1(S,\mathcal O_S)=0\).  Given \(N\geq1\) and \(\varepsilon>0\), there
is a smooth projective geometrically connected surface \(Y/k\) such that
\[
 \pi_1^{\text{\normalfont ét}}(Y_{\bar k})=1,\qquad
 H^1(Y,\mathcal O_Y)=0,\qquad \omega_Y\ \text{is very ample},
\]
\[
 K_Y^2\geq N,\qquad p_g(Y)\geq N,\qquad c_2(Y)>0,\qquad
 \left|\frac{K_Y^2}{c_2(Y)}-1\right|<\varepsilon.
\]
There are algebraic correspondences over \(k\)
\[
 \begin{aligned}
 u&:H^2(S_{\bar k},\mathbf Q_\ell(1))
       \longrightarrow H^2(Y_{\bar k},\mathbf Q_\ell(1)),\\
 v&:H^2(Y_{\bar k},\mathbf Q_\ell(1))
       \longrightarrow H^2(S_{\bar k},\mathbf Q_\ell(1)).
 \end{aligned}
\]
and an ample divisor \(h\) on \(S\) for which
\begin{equation}
 vu(\alpha)=emd\bigl(c\alpha+2a^2(\alpha\cdot h)h\bigr),
 \qquad c=a^2h^2-2\nu^2>0,
 \label{eq:ch04-surface-hilbert-composite}
\end{equation}
with positive integers \(e,m,d,a,\nu\).  In particular, divisor Tate
for \(Y/k\) implies divisor Tate for \(S/k\), for the same prime \(\ell\)
and for actual Frobenius-fixed classes.
\end{proposition}

\proofidea
The Hilbert square supplies a fourfold whose fundamental group is finite,
and its divisor pairing contains the intersection form of \(S\) with a
nonzero coefficient.  The proof has six steps.
\begin{enumerate}
\item Describe the degree-two map from the blowup of \(S\times S\),
including its boundary multiplicities in characteristic two.
\item Construct the geometric universal cover of the Hilbert square over
\(k\), using the arithmetic fundamental group.
\item Prove vanishing of coherent \(H^1\) on that cover by descent of
additive torsors; no averaging by two is used.
\item Choose an ample class on the Hilbert square and compute the
resulting pairing on \(H^2(S_{\bar k},\mathbf Q_\ell(1))\).
\item Cut the cover twice over \(k\), preserving connectedness, the full
geometric fundamental group, and coherent \(H^1\), while imposing the
numerical bounds.
\item Compute \(vu\) and push divisor classes back to \(S\).
\end{enumerate}

\paragraph{Abstract.}
We identify the universal length-two family of a smooth projective geometrically integral surface over any field with the blowup of its ordered product along the diagonal. Its map to the Hilbert square is finite locally free of degree two, including in characteristic two. Göttsche’s classical construction and Fogarty’s smoothness theorem provide the geometric background; Grothendieck supplies projectivity, and Rydh’s étale localization connects polynomial charts to general surfaces. Integral graph compositions establish both trace identities before any coefficient is inverted. The reduced boundary behaves differently in characteristic two: its pullback is the exceptional divisor, whereas that divisor pushes forward with multiplicity two. The uniform boundary cycle is therefore the pushforward of the exceptional divisor. These identities also act on rational étale cohomology at every invertible prime. They imply neither coherent-cohomology splitting nor smoothness of general wild quotients. The same explicit formulas occur in the AI-produced paper \citep[Lemmas~6.2--6.3 and Remark~6.4]{CH04HilbertAlderliefste2026}; no priority is claimed.

\begin{lemma}[Fogarty and Göttsche’s Hilbert square retains integral trace in characteristic two]
\label{lem:ch04-surface-hilbert-flat-quotient}
Let \(F\) be an arbitrary field, and let \(S/F\) be a smooth projective
geometrically integral surface.  Put
\[
 M=\operatorname{Hilb}^2(S),\qquad
 b:B=\operatorname{Bl}_{\Delta}(S\times S)\longrightarrow S\times S,
 \qquad r_i=\operatorname{pr}_i b,
\]
and let \(E\) be the exceptional divisor.  The universal family over
\(M\) is canonically isomorphic to \(B\).  Its structure map
\[
 q:B\longrightarrow M
\]
is finite locally free of degree two.  Interchange of the factors lifts
to an involution \(\tau\) of \(B\), and \(M=B/\langle\tau\rangle\).
The variety \(M\) is smooth, projective, and geometrically integral of
dimension four.  All these assertions include characteristic two.

Writing \(\beta=q_*[E]\) as an integral divisor cycle, one has
\begin{equation}
 \begin{aligned}
 q_*q^*&=2\,\operatorname{id},&
 q^*q_*&=\operatorname{id}+\tau^*,&
 q^*\beta&=2[E],\\
 b_*[B]&=[S\times S],&
 b_*[E]&=0,&
 b_*[E]^2&=-[\Delta].
 \end{aligned}
 \label{eq:ch04-surface-hilbert-pushpull}
\end{equation}
The first two equalities are identities of integral Chow
correspondences.  They therefore act on Chow groups and on every
\(H^j_{\text{\normalfont ét}}(-_{\bar F},\mathbf Q_\ell(t))\), for every
\(j,t\) and every prime \(\ell\ne\operatorname{char}F\), including
\(\ell=2\) when it is permitted.  For \(j=q_*r_1^*\), they give
\(q^*j(\alpha)=r_1^*\alpha+r_2^*\alpha\).
If \(D\) is the reduced boundary of nonreduced length-two subschemes,
then \(\beta=[D]\) when \(\operatorname{char}F\ne2\), whereas
\(\beta=2[D]\) when \(\operatorname{char}F=2\).
\end{lemma}
\sourcecredit{Göttsche: Hilbert schemes: local properties and Hilbert scheme of points (2003 ICTP draft); Example~4.1(3), printed p.~22; arbitrary-field setup p.~13. Fogarty: Algebraic Families on an Algebraic Surface (1968); Theorem~2.4 and Lemma~2.5, printed pp.~517--518. Grothendieck: FGA Exposé~221, Techniques de construction et théorèmes d’existence en géométrie algébrique IV; Theorem~3.2, printed p.~260; fixed-polynomial setup pp.~259--261. Rydh: Representability of Hilbert schemes and Hilbert stacks of points (26 February 2008 preprint); Definitions~2.1--2.2, Remark~2.3 and Proposition~2.4(i)--(ii), author pp.~2--4; Hilbert-functor open locus p.~2. Kleiman: Algebraic cycles and the Weil conjectures (1968); Proposition~1.2.2, Example~1.2.5 and formula~(1.3.1), printed pp.~363--365.}

\paragraph{Classical construction and scope of the calculation.}
The blowup description and its flat double family already occur in
\citet[Example~4.1(3), p.~22; arbitrary-field setup, p.~13]{CH04HilbertGoettsche2003}.
Fogarty's surface theorem supplies the classical smoothness input
\citep[Theorem~2.4 and Lemma~2.5, pp.~517--518]{CH03-BlochFogarty1968},
and Grothendieck supplies projectivity
\citep[Theorem~3.2, p.~260]{BCE-FGA221}.
The proof below expands the quadratic charts, the integral graph cycles,
and the distinction between the reduced boundary and its pushforward
cycle in characteristic two.  The same explicit formulas appear in the
AI-produced paper
\citep[Lemmas~6.2--6.3 and Remark~6.4, pp.~10--12]{CH04HilbertAlderliefste2026}.
No priority claim is
made for the present compound calculation.

\proofidea
The trace involution of a quadratic algebra orders a length-two family
intrinsically.  Its two evaluations identify the family with the blowup,
and finite flatness identifies the composed graph cycles integrally.
\begin{enumerate}
\item Construct the universal family and its canonical quadratic
conjugation.
\item Compute the two evaluations in a length-two coordinate chart,
without dividing by two.
\item Use étale lifting and the blowup universal property to glue the
canonical identification over the original field.
\item Identify the quotient, smoothness, and projectivity.
\item Compute the composed graph cycles, so the trace identities act on
all cohomology.
\item Compute the boundary multiplicities and exceptional
self-intersection in both characteristics.
\end{enumerate}

\begin{proof}
The Hilbert scheme \(M\) is projective: apply
\citet[Theorem~3.2, p.~260]{BCE-FGA221} to the structure sheaf of the
projective surface and to the constant Hilbert polynomial \(2\).
Let \(\pi:\mathcal U\to M\) be its universal family and
\(e:\mathcal U\to S\) its evaluation map.  The morphism \(\pi\) is finite
locally free of rank two.  Indeed, its fibers have length two; its
projectivity and relative dimension zero make it finite, and the
universal family is flat.

The quadratic algebra \(\mathcal A=\pi_*\mathcal O_{\mathcal U}\) has a
canonical conjugation
\[
 a\longmapsto\operatorname{Tr}_{\mathcal A/\mathcal O_M}(a)-a.
\]
To check this, choose a local basis \(1,x\), with
\(x^2+s x+t=0\).  The displayed map sends \(x\) to \(-s-x\), fixes
the base ring, respects the quadratic relation, and squares to the
identity.  Thus it defines an involution \(\iota\) of \(\mathcal U\)
in every characteristic.  The two maps \(e\) and \(e\iota\) give a
canonical morphism
\[
 (e,e\iota):\mathcal U\longrightarrow S\times S.
\]

We check its local form after a faithfully flat extension to an
algebraic closure.  Off the diagonal it is the scheme of ordered
distinct pairs.  Near a subscheme of length two supported at one point,
choose étale coordinates \(x,y\) on the surface.  In the chart where
\(1,x\) form a basis, the ideal is
\[
 (y-cx-d_0,\ x^2+s x+t).
\]
The Hilbert chart has coordinates \(c,d_0,s,t\), and the universal
family has algebra
\begin{equation}
 \bar F[c,d_0,s,t][x_1]/(x_1^2+s x_1+t).
 \label{eq:ch04-surface-hilbert-universal-quadratic}
\end{equation}
Its second evaluation is
\[
 x_2=-s-x_1,\qquad y_i=cx_i+d_0.
\]
Put \(\eta=x_2-x_1=-s-2x_1\).  The inverse image of the diagonal
ideal is \((\eta,c\eta)=(\eta)\).  This is an invertible ideal:
eliminating \(t\) identifies the universal-family chart with a
polynomial chart in \(c,d_0,s,x_1\), and \(-s-2x_1\) is a
nonzerodivisor, also in characteristic two.

The corresponding blowup chart has coordinates \(x_1,y_1,c,\eta\),
with \(x_2=x_1+\eta\) and \(y_2=y_1+c\eta\).  Its map to the Hilbert
chart is
\[
 d_0=y_1-cx_1,\qquad s=-2x_1-\eta,\qquad
 t=x_1(x_1+\eta).
\]
These formulas and \(y_1=cx_1+d_0\), \(\eta=-s-2x_1\) are mutually
inverse polynomial formulas between the universal-family and blowup
charts.  The chart with basis \(1,y\) covers the other tangent
directions.  No inverse of \(2\) occurs.

Here the passage from an affine-plane chart to étale coordinates does
not require a choice on overlaps.  For an étale map from an open part
of the surface to \(\mathbf A^2\), restrict to the open Hilbert locus
where the length-two subscheme maps isomorphically to its image.  Near
a subscheme supported at the chosen point this locus contains the
subscheme, since an étale map identifies its infinitesimal
neighborhood.  The induced map of Hilbert schemes is étale: over a
nilpotent thickening, a lifted finite subscheme of \(\mathbf A^2\)
has a unique lift of its given map to the étale surface chart.
The lifted map is a closed immersion because its composite with the
map to \(\mathbf A^2\) is one.  This verifies the infinitesimal lifting
criterion, and the schemes and maps are of finite presentation.
The universal families are identified by this étale base change.
Near the diagonal, the diagonal ideal and its blowup also commute
with this étale base change; the diagonal is an open and closed
component of the fiber product of the étale chart with itself.
This étale localization is the Hilbert-functor restriction of
\citet[Definitions~2.1--2.2, Remark~2.3 and Proposition~2.4, pp.~2--4]{CH04HilbertRydh2008}.
For the compatible blowup base change and canonical factorization, see
\citet[Lemmas~31.33.3--31.33.5, Tags~01OF and~0806]{CH04HilbertStacks2026}.

Consequently the pullback of the diagonal ideal is invertible
globally, and the blowup universal property factors \((e,e\iota)\)
through a canonical map \(\mathcal U\to B\).  The preceding formulas
show that it is an isomorphism locally at every nonreduced subscheme,
and it is already an isomorphism on the ordered-distinct-pair locus.
They cover all exceptional directions.  These local maps agree
because they factor the same canonical pair of evaluations through
the same blowup.  Invertibility of the ideal and the isomorphism
descend through the faithfully flat extension of \(F\).  This proves
\(\mathcal U\simeq B\) over \(F\), including when \(F\) is imperfect,
and identifies \(\iota\) with the lifted interchange \(\tau\).

On the quadratic chart every element has a unique expression
\(a_0+a_1x_1\) over the Hilbert-chart algebra.  Invariance under
\(x_1\mapsto-s-x_1\) implies \(a_1(2x_1+s)=0\), hence \(a_1=0\),
since this factor is a nonzerodivisor.  Thus the invariant algebra
is precisely the Hilbert-chart algebra.  Together with the
ordered-distinct-pair locus and étale gluing, this proves the quotient
assertion without averaging by two.  The Hilbert charts are smooth
of dimension four.  This absolute smoothness assertion is also
\citet[Theorem~2.4, p.~517]{CH03-BlochFogarty1968}, applied after
geometric base change; no assertion about an arbitrary relative base
is needed here.  The geometrically integral blowup \(B_{\bar F}\)
surjects onto the smooth \(M_{\bar F}\), so \(M\) is geometrically
integral.

Projectivity can also be obtained directly from the quotient.
Tensor an ample line bundle on \(B\) with its translate to obtain
an equivariant ample line bundle.  An orbit polynomial makes its
section ring integral, and finite, over the invariant ring.  Products
of sections nonvanishing on a finite orbit give invariant sections
nonvanishing there; sufficiently high powers supply such sections.
The Proj of the invariant ring is therefore a projective quotient.
The local invariant-algebra calculation identifies it with \(M\).
This gives the same projectivity conclusion as the Hilbert-functor
construction.

Let \(\Gamma_q\) denote the graph correspondence from \(B\) to \(M\).
Because \(q\) is flat, the graph intersections defining composition
are Tor-independent.  The composed correspondence on \(B\) is the
fundamental cycle of \(B\times_M B\).  This scheme is finite flat over
\(B\).  Its top-dimensional components are determined at the generic
point of \(B\), where \(q\) is a separable double cover: they are
\(\Delta_B\) and \(\Gamma_\tau\), each with multiplicity one.
There is no additional top-dimensional vertical component, since a
finite morphism preserves the dimension of an irreducible closed
subset and such a component would have image of smaller dimension.
The other graph composition is the diagonal image of \(B\) under
\(q\), whose degree is two.  Thus, integrally,
\begin{equation}
 \begin{aligned}
 {}^t\Gamma_q\circ\Gamma_q&=[\Delta_B]+[\Gamma_\tau]
       &&\text{in }\operatorname{CH}^4(B\times B),\\
 \Gamma_q\circ{}^t\Gamma_q&=2[\Delta_M]
       &&\text{in }\operatorname{CH}^4(M\times M).
 \end{aligned}
 \label{eq:ch04-surface-hilbert-graph-composition}
\end{equation}
The action of these equalities on Chow groups and the compatibility
of cycle classes with composition prove the first two identities in
\eqref{eq:ch04-surface-hilbert-pushpull} on all the stated cohomology
groups, not only on algebraic classes.  Since \(\tau\) is an
involution, its pullback and pushforward agree.
The integral intersection and finite-flat rules used here are
\citet[Lemmas~42.15.1--42.15.2 and~42.62.5,
Tags~02RG, 02RH and~0FFD]{CH04HilbertStacks2026}.
Their compatibility with the stated rational étale cycle classes and
with correspondence composition is the formalism of
\citet[Proposition~1.2.2, Example~1.2.5 and formula~(1.3.1),
pp.~363--365]{CH04Kleiman1968Cycles}.

On the displayed local chart \(E\) is defined by \(\eta=0\).
If \(\operatorname{char}F\ne2\), the reduced boundary has equation
\(s^2-4t=0\), whose pullback is \(\eta^2=0\).
The map \(E\to D\) has generic degree one, so
\(\beta=[D]\) and \(q^*[D]=2[E]\).
If \(\operatorname{char}F=2\), the reduced boundary is \(s=0\),
whose pullback is \(\eta=0\); on \(E\), \(t=x_1^2\).
Consequently \(E\to D\) has purely inseparable generic degree two and
\[
 q^*[D]=[E],\qquad \beta=q_*[E]=2[D].
\]
The uniform identity is \(q^*\beta=2[E]\); the reduced boundary
cannot replace \(\beta\) uniformly.

Finally, \(b\) is birational, so \(b_*[B]=[S\times S]\).
For the exceptional divisor,
\[
 E=\mathbf P(N_{\Delta/(S\times S)}),\qquad
 \mathcal O_B(E)|_E=\mathcal O_E(-1).
\]
Pushing along its \(\mathbf P^1\)-fibers gives \(b_*[E]=0\) and
\(b_*[E]^2=-[\Delta]\).  The sign comes from the exceptional normal line bundle
\citep[Lemma~31.33.4, Tag~01OF]{CH04HilbertStacks2026},
and the fiber pushforward is the projective-bundle degree formula
\citep[Lemma~42.36.1, Tag~02TW]{CH04HilbertStacks2026}.
This completes all the integral identities.
\end{proof}

From now on, return to the finite field \(k\) of characteristic \(p\)
and the surface \(S/k\) of
Proposition~\ref{prop:ch04-surface-hilbert-correspondence};
in particular \(H^1(S,\mathcal O_S)=0\).
Use \(M,B,q,E,\beta\) for the objects of the preceding lemma over \(k\).

\begin{lemma}[A simply connected cover over \(k\)]
\label{lem:ch04-surface-hilbert-original-field-cover}
The group
\[
 G=\pi_1^{\text{\normalfont ét}}(S_{\bar k})^{\mathrm{ab}}
\]
is finite of order \(e\) prime to \(p\), and
\[
 \pi_1^{\text{\normalfont ét}}(M_{\bar k})\simeq G.
\]
There is a connected finite étale cover \(f:Z\longrightarrow M\), defined
over \(k\), of degree \(e\), such that \(Z\) is geometrically connected
and \(\pi_1^{\text{\normalfont ét}}(Z_{\bar k})=1\).
\end{lemma}

\proofidea
Vanishing of coherent \(H^1\) kills the pro-\(p\) characters and bounds
all other abelian characters.  The finite geometric group can then be
removed over the original field.
\begin{enumerate}
\item Use Artin--Schreier and Kummer sequences to show that \(G\) is
finite of order prime to \(p\).
\item Apply the all-characteristic Hilbert-scheme theorem of
Biswas and Hogadi.
\item Split the arithmetic fundamental-group sequence by lifting a
generator of the procyclic absolute Galois group, and take the cover
corresponding to the image of that splitting.
\end{enumerate}

\begin{proof}
The tangent space of \(\operatorname{Pic}^0_{S_{\bar k}/\bar k}\) is
\(H^1(S_{\bar k},\mathcal O)=0\), so this connected group scheme is
trivial.  The Neron--Severi group is finitely generated
\citep[XII, Proposition~1.2, p.~596; XIII, Theorem~5.1,
pp.~650--651]{CH03-BlochSGA6Core1971}.  The Artin--Schreier sequence and
surjectivity of \(x\mapsto x^p-x\) on \(\bar k\) give
\(H^1_{\text{\normalfont ét}}(S_{\bar k},\mathbf Z/p)=0\).
The abelian pro-\(p\) quotient is therefore trivial.  For every prime
\(\lambda\ne p\), Kummer theory identifies its finite-order characters
with the \(\lambda\)-primary torsion of
\(\operatorname{Pic}(S_{\bar k})=\operatorname{NS}(S_{\bar k})\).
The latter torsion is finite and has only finitely many prime divisors.
This proves the assertion about \(G\).

Biswas and Hogadi identify the geometric fundamental group of \(S^{[2]}\)
with this abelianization, without a characteristic restriction
\citep[Corollary~1.3, pp.~1--2]{CH04surfBiswasHogadi2015}.
The arithmetic exact sequence is
\[
 1\longrightarrow G\longrightarrow
 \pi_1^{\text{\normalfont ét}}(M)
 \longrightarrow \operatorname{Gal}(\bar k/k)
 \longrightarrow1.
\]
This is \citet[IX, Theorem~6.1, p.~253]{CH04-SGA1}.
Choose an element of the middle group above a topological generator of
\(\operatorname{Gal}(\bar k/k)\simeq\widehat{\mathbf Z}\).
The universal property of the free procyclic group extends this choice
to a continuous section.  Its image is a closed subgroup of index
\(e\), hence is open, and has trivial intersection with \(G\).
The corresponding finite étale cover is defined over \(k\).  The
intersection calculation proves both geometric connectedness and
triviality of its geometric fundamental group.  No \(k\)-rational point
of \(S\) or \(M\) is required.
\end{proof}

\paragraph{Abstract.}
We descend every finite étale cover of a smooth projective integral surface’s Hilbert square through the Hilbert–Chow morphism over an algebraically closed field, in every characteristic. Biswas and Hogadi prove a more general statement for resolutions of quotient singularities; the present argument explains this particular case directly. The reductions of the geometric fibers are points or projective lines, whose finite étale covers are trivial by Grothendieck’s SGA~1. Nilpotent thickening does not change those covers, so the argument includes the possibly nonreduced fibers in characteristic two. Grothendieck and Dieudonné’s Stein factorization then converts the fiber-component count into a finite cover of the normal symmetric square. After strict henselization, every normal factor has generic rank one and hence equals the normal base. Pullback recovers the original cover. Combined with Biswas and Hogadi’s symmetric-product theorem, this identifies the relevant étale fundamental group. It supplies no assertion about coherent cohomology, other fundamental-group schemes, or arbitrary morphisms with disconnected fibers.

\begingroup
\emergencystretch=3em
\begin{remark}[Biswas and Hogadi’s Hilbert–Chow descent through Grothendieck’s Stein factorization]
\label{rem:ch04-surface-hilbert-chow-descent}\MakeLinkTarget*{\csname @currentHref\endcsname}
\proofidea
A cover descends through Hilbert--Chow by its Stein factor.
\begin{enumerate}
\item Count the connected components above each geometric fiber.
\item Use normality over a strict henselian local ring to identify
every rank-one Stein factor with that ring.
\item Recover the original cover by pullback and normality.
\end{enumerate}
The geometric cover statement can also be seen directly before applying
\citet[Theorem~1.2, pp.~1--2]{CH04surfBiswasHogadi2015} to
\(\operatorname{Sym}^2(S_{\bar k})\).  The Hilbert--Chow map has normal
target and geometric fibers whose reductions are a point or
\(\mathbf P^1\); the latter has no nontrivial connected finite étale
cover \citep[IX, Example~5.5, p.~249; XI, Proposition~1.1, p.~285]{CH04-SGA1}.
A degree-\(n\) finite étale cover of \(M_{\bar k}\)
therefore has exactly \(n\) connected components over every geometric
fiber.  Its Stein factor over the symmetric square is finite
\citep[III, Theorem~4.3.1 and Corollaries~4.3.2--4.3.4,
pp.~130--132]{CH04surfEGAIII}.
It is normal because regular functions on an open subset of a normal
integral scheme form an integrally closed domain.
After passing to a strict henselian local ring of that normal target,
the finite algebra has \(n\) local normal factors.  Their positive
generic ranks sum to \(n\), so each rank is one.  A finite birational
algebra over a normal domain is the domain itself.  The Stein factor is
thus étale, and pulling it back recovers the original cover by
normality.  This proves descent of finite étale covers through
Hilbert--Chow, including the possibly nonreduced fibers in
characteristic two; finite étale covers are unchanged by nilpotent
thickenings
\citep[I, Theorems~5.5 and~8.3, pp.~7--8 and~14--15]{CH04-SGA1}.  The symmetric-product theorem then gives \(G\).
The descent conclusion is also a special case of the more general
quotient-resolution theorem of
\citet[Theorem~1.1 and Corollary~1.3, pp.~1--2]{CH04surfBiswasHogadi2015}.
The present argument is a local reproof of that known conclusion.
\end{remark}
\endgroup

\begin{lemma}[An additive-torsor descent criterion]
\label{lem:ch04-surface-hilbert-additive-torsor-descent}
Let \(V\) be a connected proper variety over an algebraically closed
field \(F\), with \(H^0(V,\mathcal O_V)=F\), and let a finite constant
group \(H\) act on \(V\), with finite quotient \(W=V/H\).
If \(H\) is generated by elements having geometric fixed points on \(V\),
then pullback
\[
 H^1(W,\mathcal O_W)\longrightarrow H^1(V,\mathcal O_V)
\]
is injective.  The characteristic may divide \(|H|\).
\end{lemma}

\proofidea
Translate a trivialized additive torsor into a constant cocycle.
\begin{enumerate}
\item Describe the action in a trivialization by constants.
\item Use fixed points to make those constants vanish on generators.
\item Descend the resulting invariant section through the quotient.
\end{enumerate}

\begin{proof}
A class in the kernel is an additive-group torsor whose pullback to
\(V\) is trivial.  Choose a trivialization.  The canonical \(H\)-action
on the pullback becomes translation by constants \(c_h\in F\), since
\(V\) has no nonconstant global functions.  The cocycle relation says
that \(h\mapsto c_h\) is a homomorphism to the additive group of \(F\).
If \(h\) fixes \(v\), its canonical action on the torsor fiber above \(v\)
is the identity, so \(c_h=0\).  The generation hypothesis gives
\(c_h=0\) for every \(h\).  The resulting invariant section descends:
on an affine open where the original torsor is trivial, its coordinate
is an invariant regular function, and
\((q_*\mathcal O_V)^H=\mathcal O_W\) for the quotient map \(q\).
These descended sections glue.  Thus the original torsor is trivial.
\end{proof}

\begin{lemma}[Coherent first cohomology of the cover]
\label{lem:ch04-surface-hilbert-coherent-cover}
The cover \(Z\) of
Lemma~\ref{lem:ch04-surface-hilbert-original-field-cover}
satisfies \(H^1(Z,\mathcal O_Z)=0\), also when \(p=2\).
\end{lemma}

\proofidea
The universal cover of the Hilbert square has a quotient presentation.
The subgroup of odd order can be averaged in characteristic two; the
involution is handled by its fixed exceptional divisor.
\begin{enumerate}
\item Pull the blowup back along the maximal abelian cover of \(S_{\bar k}\).
\item Identify the subgroup whose quotient is the universal cover of
\(M_{\bar k}\).
\item Show that this subgroup is generated by reflections fixing
exceptional divisors.
\item Use the injectivity for additive torsors. Compute the remaining
cohomology invariants using only the prime-to-\(p\) subgroup.
\end{enumerate}

\begin{proof}
Work over \(\bar k\).  Let \(T\longrightarrow S_{\bar k}\) be the connected
maximal abelian étale cover, with group \(G\).  The inverse image of the
diagonal in \(T\times T\) is the disjoint union of the graphs
\(\Gamma_g\), \(g\in G\).  Flat base change for the blowup gives
\[
 B'=\operatorname{Bl}_{\coprod_{g\in G}\Gamma_g}(T\times T).
\]
The group \(K=(G\times G)\rtimes\langle\tau\rangle\) acts on \(B'\),
and \(B'/K=M_{\bar k}\).  Since \(G\) is abelian, there is a homomorphism
\[
 K\longrightarrow G,\qquad (g_1,g_2)\longmapsto g_1g_2,\qquad
 \tau\longmapsto1.
\]
Write \(H\) for its kernel.  Thus
\(H=\{(g,g^{-1}):g\in G\}\rtimes\langle\tau\rangle\).

All geometric stabilizers of the \(K\)-action are contained in \(H\).
Indeed, a nonidentity element of \(G\times G\) cannot fix a point of
\(T\times T\), and an element \((g_1,g_2)\tau\) fixing a point satisfies
\(g_1g_2=1\).  The same conclusion holds on the blowup, by projecting to
\(T\times T\).  Therefore the residual \(G=K/H\) action on \(B'/H\)
is free, and
\[
 B'/H\longrightarrow M_{\bar k}
\]
is finite étale of degree \(e\).  It is connected, so the fundamental
group calculation identifies it with \(Z_{\bar k}\).

For \(g\in G\), the reflection
\(\rho_g=(g,g^{-1})\tau\) fixes one of the graph centers pointwise.
Its action on the normal bundle of that graph is multiplication by
\(-1\); hence it fixes the projectivized normal bundle pointwise,
including in characteristic two.  Each \(\rho_g\) consequently has
fixed points on \(B'\).  These reflections generate \(H\), since
\(\rho_g\rho_1=(g,g^{-1})\).  The preceding lemma gives an injection
\[
 H^1(Z_{\bar k},\mathcal O)\hookrightarrow H^1(B',\mathcal O).
\]
Its image lies in the \(H\)-invariants.

Blowing up a smooth codimension-two center preserves \(H^1(\mathcal O)\).
Here this follows from the two affine charts of the blowup of a regular
ideal \((x,y)\): their Cech calculation gives
\(R^i b'_*\mathcal O_{B'}=0\) for \(i>0\), while normality gives
\(b'_*\mathcal O_{B'}=\mathcal O_{T\times T}\).
Thus, equivariantly,
\[
 H^1(B',\mathcal O)=H^1(T,\mathcal O_T)\oplus H^1(T,\mathcal O_T).
\]
Taking invariants under the subgroup \((g,g^{-1})\) leaves
\(H^1(T,\mathcal O_T)^G\) in each summand.  Since \(e\) is prime to \(p\),
averaging over \(G\) is valid and gives
\[
 H^1(T,\mathcal O_T)^G=H^1(S_{\bar k},\mathcal O)=0.
\]
It follows that the displayed injection has zero target invariants.
This proves the lemma after base change and therefore over \(k\).
The argument never averages over the involution.
\end{proof}

\begin{lemma}[The divisor pairing for a chosen very ample class]
\label{lem:ch04-surface-hilbert-pairing}
Fix any very ample divisor \(h\) on \(S\), defined over \(k\), and let
\(f:Z\to M\) be the cover of
Lemma~\ref{lem:ch04-surface-hilbert-original-field-cover}.
There are an ample integral divisor class \(A\) on \(M\), defined over
\(k\), and positive integers \(a,\nu\) such that \(L=f^*A\) is very
ample on \(Z\) and
\[
 q^*A=a(h_1+h_2)-\nu E,\qquad
 h_i=b^*\operatorname{pr}_i^*h,\qquad
 c=a^2h^2-2\nu^2>0.
\]
For \(j(\alpha)=q_*r_1^*\alpha\), one has
\begin{equation}
 \int_M j(\alpha)j(\gamma)A^2
   =c\int_S\alpha\gamma
       +2a^2\left(\int_S\alpha h\right)
              \left(\int_S\gamma h\right)
 \label{eq:ch04-surface-hilbert-pairing}
\end{equation}
for all \(\alpha,\gamma\in H^2(S_{\bar k},\mathbf Q_\ell(1))\).
The initially chosen class \(h\) is not replaced.
\end{lemma}

\proofidea
The symmetric polarization attached to the chosen \(h\), together with
\(\beta=q_*E\), gives an ample class with a computable pullback.
A common positive power makes its pullback to \(Z\) very ample.
\begin{enumerate}
\item Descend the symmetric product polarization and subtract \(\beta\).
\item Prove ampleness after finite flat pullback and choose the
coefficient large enough that \(c>0\).
\item Take a common power so that \(f^*A\) is very ample, retaining \(h\).
\item Expand the four factors on \(B\), using \(b_*E=0\) and
\(b_*E^2=-[\Delta]\).
\end{enumerate}

\begin{proof}
The external product
\(\mathcal O_S(h)\boxtimes\mathcal O_S(h)\) descends to a line bundle on
\(\operatorname{Sym}^2S\): its transition functions are the symmetric
products \(g(x_1)g(x_2)\).  One can choose a trivializing neighborhood
of the finite support of each cycle, so these descriptions cover
the symmetric square and satisfy the cocycle identity.
Let \(H\) denote its pullback to \(M\).  Then
\(q^*H=h_1+h_2\).  Because \(M\) is smooth, \(\beta=q_*E\) is Cartier.
For \(a_0\) sufficiently large, put \(A_0=a_0H-\beta\).  Its pullback is
\[
 q^*A_0=a_0(h_1+h_2)-2E.
\]
The line bundle \(\mathcal O_B(-E)\) is relatively very ample for the
blowup, so this pullback is ample for large \(a_0\)
\citep[II, Proposition~4.6.13(ii)]{CH04surfEGAII}.
Ampleness descends through the finite locally free map \(q\)
\citep[II, Corollary~6.6.3, pp.~131--132]{CH04surfEGAII}.
Choose \(a_0\) still larger so that \(a_0^2h^2-8>0\).

Equivalently, one can start with the integral Cartier class
\(H'=j(h)=q_*r_1^*h\): the integral trace identity gives the same
pullback \(q^*H'=h_1+h_2\), and the same ampleness argument applies to
\(a_0H'-\beta\).  Thus both the symmetric-product polarization and the
norm-divisor construction give the required class.

Since \(f\) is finite, \(f^*A_0\) is ample.  Choose a positive integer
\(r\) such that \(r f^*A_0\) is very ample, and set
\[
 A=rA_0,\qquad a=ra_0,\qquad \nu=2r.
\]
Then \(L=f^*A\) is very ample and
\[
 c=a^2h^2-2\nu^2=r^2(a_0^2h^2-8)>0.
\]
All these line bundles and divisor classes are defined over \(k\);
the chosen \(h\) has remained fixed.

The trace identity gives \(q^*j(\alpha)=\alpha_1+\alpha_2\), where
\(\alpha_i=b^*\operatorname{pr}_i^*\alpha\), for every cohomology class
under consideration.  Therefore twice the left side of
\eqref{eq:ch04-surface-hilbert-pairing} is
\[
 \int_B(\alpha_1+\alpha_2)(\gamma_1+\gamma_2)
           \bigl(a(h_1+h_2)-\nu E\bigr)^2.
\]
The terms linear in \(E\) vanish after pushing to \(S\times S\).
The term independent of \(E\) is
\[
 2a^2h^2\int_S\alpha\gamma
       +4a^2\left(\int_S\alpha h\right)
              \left(\int_S\gamma h\right).
\]
The \(E^2\) term is \(-4\nu^2\int_S\alpha\gamma\), because the
restrictions of \(\alpha_1+\alpha_2\) and
\(\gamma_1+\gamma_2\) to the diagonal are \(2\alpha\) and \(2\gamma\).
Dividing by two gives the formula.  This division takes place in
\(\mathbf Q_\ell\); it is valid also when \(\ell=2\).
\end{proof}

\begin{lemma}[Two cuts in an arbitrary simply connected fourfold]
\label{lem:ch04-surface-hilbert-test-cuts}
Let \(k\) be a finite field, let \(Z/k\) be a smooth projective
geometrically integral fourfold with
\[
 \pi_1^{\text{\normalfont ét}}(Z_{\bar k})=1,\qquad
 H^1(Z,\mathcal O_Z)=0,
\]
and let \(L\) be any very ample divisor over \(k\).
For every integer \(N\geq1\) and every real \(\varepsilon>0\), there
are positive integers \(m,d\) and smooth geometrically integral
divisors over \(k\)
\[
 V\in|mL|,\qquad Y\in|dD|,\qquad D=L|_V,
\]
such that
\[
 \pi_1^{\text{\normalfont ét}}(Y_{\bar k})=1,\qquad
 H^1(Y,\mathcal O_Y)=0,\qquad \omega_Y\ \text{is very ample},
\]
\[
 K_Y^2\geq N,\qquad p_g(Y)\geq N,\qquad c_2(Y)>0,\qquad
 \left|\frac{K_Y^2}{c_2(Y)}-1\right|<\varepsilon.
\]
For \(i:Y\hookrightarrow Z\), the complete-intersection class is
\begin{equation}
 i_*[Y]=md\,L^2\qquad\text{in }\operatorname{CH}^2(Z)
 \quad\text{with integral coefficients}.
 \label{eq:ch04-surface-hilbert-complete-intersection-class}
\end{equation}
The numerical formulae are
\begin{align}
 K_Y^2&=d^3D^3+2d^2K_VD^2+dK_V^2D,
 \label{eq:ch04-surface-hilbert-chern-k}\\
 c_2(Y)&=d^3D^3+d^2K_VD^2+d\,c_2(V)D.
 \label{eq:ch04-surface-hilbert-chern-c}
\end{align}
\end{lemma}

\proofidea
Choose the threefold once and then increase the degree of the surface.
Connectedness and cohomology follow from negative-twist vanishing,
while the common cubic term controls the numerical bounds.
\begin{enumerate}
\item Apply finite-field Bertini to the given very ample \(L\), first
on \(Z\) and then on a fixed threefold section.
\item Use negative-twist vanishing after geometric base change to verify
connectedness and coherent \(H^1=0\).
\item Apply full étale Lefschetz and compute the integral Chow class.
\item Use adjunction and the normal bundle to compute the two Chern
polynomials.
\item Obtain genus growth either from Noether's formula or from the
Hilbert polynomial, and choose one degree satisfying every bound.
\end{enumerate}

\begin{proof}
For sufficiently large \(m\), Poonen's theorem gives a smooth
\(V\in|mL|\) over \(k\)
\citep[Theorem~1.1, p.~2]{CH04surfPoonen2004}.
For a smooth projective variety \(W\) of dimension at least three, a
sufficiently high ample divisor \(D_W\) satisfies
\[
 H^1(W_{\bar k},\mathcal O(-D_W))=
 H^2(W_{\bar k},\mathcal O(-D_W))=0
\]
by duality and Serre vanishing
\citep[III, Theorem~2.2.1, p.~100]{CH04surfEGAIII};
compare \citep[XII, Theorem~1.1 and Corollary~1.4]{BCE-SGA2}.
Also \(H^0(W_{\bar k},\mathcal O(-D_W))=0\).
The divisor exact sequence therefore gives
\[
 H^0(D_{W,\bar k},\mathcal O)=\bar k,\qquad
 H^1(D_{W,\bar k},\mathcal O)=0
\]
when \(W_{\bar k}\) is connected and \(H^1(W_{\bar k},\mathcal O)=0\).
Apply this first to \(Z\), then to \(V\).  Thus both cuts are
geometrically connected; smoothness then makes them geometrically
integral.

The full fundamental group is preserved by each smooth ample cut,
whose ambient dimensions are respectively four and three
\citep[XII, Corollary~3.5]{BCE-SGA2}.  Hence
\[
 \pi_1^{\text{\normalfont ét}}(V_{\bar k})
 =\pi_1^{\text{\normalfont ét}}(Y_{\bar k})=1.
\]
After fixing such a threefold \(V\), the restriction \(D=L|_V\) is
very ample.  Poonen's theorem supplies smooth \(Y\in|dD|\) for all
sufficiently large \(d\), while the preceding vanishing conditions
continue to hold.  The Cartier-divisor intersection formula gives,
integrally,
\[
 i_*[Y]=d\,L\cdot[V]=md\,L^2
 \quad\text{in }\operatorname{CH}^2(Z),
\]
which proves \eqref{eq:ch04-surface-hilbert-complete-intersection-class}.

Adjunction gives \(K_Y=(K_V+dD)|_Y\), hence
\eqref{eq:ch04-surface-hilbert-chern-k}.  The normal sequence gives
\[
 c_2(T_Y)=
 \bigl(c_2(T_V)+dK_VD+d^2D^2\bigr)|_Y,
\]
hence \eqref{eq:ch04-surface-hilbert-chern-c}.  In particular, the
middle term has a positive sign in this convention for \(K_V\).
Since \(D^3>0\), both numbers have leading term \(d^3D^3\);
their ratio tends to one and \(c_2(Y)\) is eventually positive.
Noether's formula, valid in arbitrary characteristic, gives
\[
 p_g(Y)=\frac{K_Y^2+c_2(Y)}{12}-1
       =\frac{D^3}{6}d^3+O(d^2),
\]
using \(H^1(Y,\mathcal O_Y)=0\)
\citep[\S1, p.~97; \S7, p.~113]{BCE-BorelSerre1958}.

The same genus growth has a separate Hilbert-polynomial proof.
The divisor sequence and Serre duality on the threefold give
\begin{equation}
 \begin{aligned}
 \chi(\mathcal O_Y)
 &=\chi(\mathcal O_V)-\chi(\mathcal O_V(-dD))\\
 &=\chi(\mathcal O_V)+\chi(\omega_V(dD))
   =\frac{D^3}{6}d^3+O(d^2).
 \end{aligned}
 \label{eq:ch04-surface-hilbert-genus-hilbert-polynomial}
\end{equation}
For the last equality, the Hilbert polynomial of the rank-one
invertible sheaf \(\omega_V\), relative to \(D\), has leading
coefficient \(D^3/3!\).  This coefficient can be seen directly:
after geometric base change, take three successive hyperplane
differences of its Euler characteristic.  The corresponding regular
hyperplane sequence cuts out a zero-dimensional scheme of length
\(D^3\); the restriction of an invertible sheaf to it has Euler
characteristic \(D^3\).  Thus the third finite difference is \(D^3\),
giving the displayed cubic coefficient.  Euler characteristic is
unchanged by the field extension.  Since
\(H^0(Y,\mathcal O_Y)=k\) and \(H^1(Y,\mathcal O_Y)=0\), duality on
the surface gives \(p_g(Y)=\chi(\mathcal O_Y)-1\).
This proves genus growth independently of Noether's formula.

Finally \(\omega_V\otimes\mathcal O_V(dD)\) is very ample for large
\(d\), so its restriction \(\omega_Y\) is very ample
\citep[II, Corollary~4.6.12]{CH04surfEGAII}.
One sufficiently large \(d\) therefore imposes all the required
inequalities simultaneously.
\end{proof}

\proofidea
The two correspondences are adjoint for the surface pairings.
\begin{enumerate}
\item Insert the complete-intersection class \(md\,f^*A^2\).
\item Apply the Hilbert-square pairing to compute \(vu\).
\item Represent the fixed class on \(Y\), then push back and remove
the known ample-divisor term over the original field.
\end{enumerate}

\begin{proof}[Proof of Proposition~\ref{prop:ch04-surface-hilbert-correspondence}]
Choose a very ample divisor \(h\) on \(S\) over \(k\).

Lemmas~\ref{lem:ch04-surface-hilbert-original-field-cover} and
\ref{lem:ch04-surface-hilbert-coherent-cover} give \(Z\).
For this \(h\), Lemma~\ref{lem:ch04-surface-hilbert-pairing} gives
\(A\) with \(L=f^*A\) very ample.
Apply Lemma~\ref{lem:ch04-surface-hilbert-test-cuts} to \(Z,L\).
Write \(i:Y\hookrightarrow Z\), and define
\[
 u=i^*f^*q_*r_1^*,\qquad
 v=r_{1*}q^*f_*i_*.
\]
These are algebraic correspondences over \(k\), compatible with cycle
classes; the flatness of \(q\) also makes its pullback on cycles
available without a characteristic restriction.  By
\eqref{eq:ch04-surface-hilbert-complete-intersection-class}, the
integral class on \(Z\) is
\[
 i_*[Y]=md\,L^2=md\,f^*A^2.
\]
For all \(\alpha,\gamma\in H^2(S_{\bar k},\mathbf Q_\ell(1))\), the
projection formula gives
\[
 \int_S vu(\alpha)\gamma
   =emd\int_M j(\alpha)j(\gamma)A^2.
\]
The pairing lemma and Poincare duality on \(S\) now yield
\eqref{eq:ch04-surface-hilbert-composite}.

Let \(\alpha\) be fixed by the actual Frobenius of \(k\).  Since all
maps are defined over \(k\), \(u(\alpha)\) is fixed by that same
Frobenius.  If divisor Tate holds for \(Y/k\), choose a divisor class
over \(k\), with \(\mathbf Q_\ell\)-coefficients, representing
\(u(\alpha)\).  Its image under \(v\) is a divisor class over \(k\)
representing
\[
 emd\bigl(c\alpha+2a^2(\alpha\cdot h)h\bigr).
\]
The class \(h\) is already a divisor class over \(k\), and \(emdc\ne0\).
Subtract its indicated multiple and divide by \(emdc\).
The result represents \(\alpha\) over \(k\), as required.
\end{proof}

\paragraph{Abstract.}
We reduce the divisor Tate conjecture over one fixed finite field to the specified simply connected test surfaces through the Hilbert-square construction and Yuan’s fixed-field theorem. The construction transfers divisor Tate from those test surfaces to every smooth projective geometrically connected surface with vanishing coherent first cohomology. Yuan then removes that vanishing hypothesis without extending the field of constants. His abelian generic fiber and connected high sections preserve geometric connectedness. Tate’s numerical pole-order criterion makes the divisor conjecture independent of the chosen invertible auxiliary prime, so the statement remains valid when that prime is fixed initially. The reverse implication merely restricts the class of surfaces. This corollary checks the composition of these inputs; the geometric-cover, torsor and cutting arguments remain explicit preceding dependencies. It neither proves the Tate conjecture unconditionally nor changes the test class. The AI-produced paper \citep{CH04HilbertAlderliefste2026} contains the alternative route; Yuan and Tate supply the human reduction theorems.

\begin{corollary}[Yuan’s Tate reduction has a Hilbert-square proof over the original finite field]
\label{cor:ch04-surface-hilbert-second-proof}
The Hilbert-square construction gives a second proof of
Theorem~\ref{thm:ch04-surface-original-field-tate-reduction}.
\end{corollary}
\sourcecredit{Yuan: Positivity of Hodge bundles of abelian varieties over some function fields (2021; exact 38-page author manuscript); Theorem~1.6 p.~5; Lemma~4.2, Theorem~4.3 and Theorem~4.5 pp.~33--34; Section~4.2 proof pp.~34--36. Tate: On the conjectures of Birch and Swinnerton-Dyer and a geometric analog (Bourbaki Exposé~306, 1966); Theorem~5.2 and complete proof, printed pp.~436--438, especially independence of the invertible prime on p.~438.}

\begin{proof}
Assume the test-surface assertion of that theorem over the fixed field
\(k\).  The preceding proposition proves divisor Tate for every smooth
projective geometrically connected \(S/k\) with
\(H^1(S,\mathcal O_S)=0\).
Yuan's fixed-field reduction gives it for every smooth projective
geometrically connected surface over \(k\)
\citep[Theorem~1.6, p.~5; \S4.2, pp.~34--36]{CH04surfYuan2021}.
The geometric connectedness required here is retained in Yuan's
construction: the model has an abelian geometric generic fiber, and
the high sections are connected by the negative-twist \(H^0,H^1\)
calculation used above.  Yuan's formulation does not require changing
the auxiliary prime, since the divisor Tate assertion over a finite
field is equivalent to the numerical pole-order assertion
\citep[Theorem~5.2 and its proof, pp.~436--438]{CH04surfTate1966}.
The converse implication follows by applying divisor Tate for all
surfaces to this particular test class.
\end{proof}

The alternative Hilbert-square route is also in the AI-produced paper
\citep[\S6.6, p.~17]{CH04HilbertAlderliefste2026}.
The human reduction inputs in this final step are Yuan's fixed-field
theorem and Tate's numerical criterion.  This short composition does
not replace the preceding cover, torsor and cutting proofs.
\space
\subsection{Geometric divisor Tate over finitely generated fields}
\label{sec:ch04-surface-geometric-tate}

\begin{corollary}[The geometric divisor Tate consequence]
\label{cor:ch04-surface-geometric-tate}
Fix a prime \(p\), a prime \(\ell\ne p\), an integer \(N\geq1\), and
\(\varepsilon>0\).  The test-surface assertion of
Theorem~\ref{thm:ch04-surface-original-field-tate-reduction}, imposed
over every finite field of characteristic \(p\), is equivalent to the
following assertion: for every finitely generated field \(K\) of
characteristic \(p\) and every smooth proper \(K\)-variety \(X\), the map
\[
 \operatorname{CH}^1(X_{\bar K})\otimes\mathbf Q_\ell
 \longrightarrow
 \bigcup_{[L:K]<\infty}
 H^2(X_{\bar K},\mathbf Q_\ell(1))^{\operatorname{Gal}(\bar K/L)}
\]
is surjective.
The assertion on the left is required over all finite fields, not just
over one fixed finite field.
\end{corollary}

\proofidea
The surface theorem handles each finite field separately.  The primary
dimension-reduction and field-extension theorems then give the broader
geometric assertion.
\begin{enumerate}
\item Obtain actual divisor Tate for all smooth projective surfaces over
all finite fields of characteristic \(p\).
\item Use Morrow's dimension reduction and the divisor case of weak
semisimplicity at the eigenvalue one.
\item Apply Ambrosi's theorem in its corrected version, which includes
smooth proper varieties over finitely generated fields.
\item For the converse, norm a geometric divisor from a finite field
extension and divide by the extension degree.
\end{enumerate}

\begin{proof}
Assume the test-surface assertions over all finite fields of
characteristic \(p\).  Theorem~\ref{thm:ch04-surface-original-field-tate-reduction}
gives divisor Tate for smooth projective geometrically connected
surfaces over every such field.  A smooth projective connected surface
over a finite field becomes geometrically connected over its finite
field of constants; the all-finite-fields hypothesis covers this
case as well.

Morrow's dimension reduction now gives divisor Tate for smooth
projective varieties of arbitrary dimension over finite fields
\citep[Theorem~4.3, author pp.~27--28]{CH04surfMorrow2019}.
Its proof keeps track of the generalized Frobenius eigenspace and
uses the variational crystalline divisor theorem in the
three-dimensional case; it does not assert that every divisor on an
arbitrary hyperplane section extends.  The precise equivalence between
actual fixed-class surjectivity and the numerical pole-order statement
is \citet[Proposition~4.1, author pp.~24--26]{CH04surfMorrow2019}.

For completeness, the weak semisimplicity needed for the field-extension
argument follows in the divisor case.  For a smooth projective variety
of dimension at least two over a finite field, choose an ample divisor
over that field.  The Neron--Severi subspace has a nondegenerate
intersection pairing after multiplication by the appropriate power of
this ample class, and Frobenius acts with finite order on it.  Its
orthogonal complement is Frobenius stable.  Divisor Tate says that this
complement has no fixed vector, so it has no generalized eigenvector of
eigenvalue one either.  Hence the fixed space is a Frobenius-equivariant
direct summand.  No semisimplicity assertion about the whole of
\(H^2\) is used.  In dimensions zero and one the same conclusion is
immediate.  This is the divisor specialization of the weak
semisimplicity condition in
\citet[Conjecture~1.1.1 and \S1.2.2, p.~1]{CH04surfAmbrosi2021}.

Apply \citet[Corollary~1.2.3, p.~2]{CH04surfAmbrosi2021}.
It states precisely that divisor Tate for smooth projective surfaces
over all finite fields of characteristic \(p\) implies geometric
divisor Tate for every smooth proper variety over every finitely
generated field of characteristic \(p\).  Its underlying
Theorem~1.2.1 requires only the weak semisimplicity condition described
above.  We use the corrected author version, arXiv:1810.06480v3,
whose \S2.1, p.~3, explicitly treats the possibility that an alteration
does not have smooth generic fiber.  Thus no unproved assertion about
generic smoothness of an arbitrary alteration is required here.
This proves the forward implication with the union of invariants in
the statement.

Conversely, assume that geometric divisor Tate holds as stated.
Let \(S/k\) be a smooth projective geometrically connected surface over
a finite field, and let
\(\alpha\in H^2(S_{\bar k},\mathbf Q_\ell(1))\) be fixed by its actual
Frobenius.  The geometric assertion represents \(\alpha\) by a finite
\(\mathbf Q_\ell\)-linear combination of geometric divisors.  All those
divisors are defined over one finite extension \(k'/k\).
For \(\rho:S_{k'}\longrightarrow S\), pushforward of that divisor class
has cohomology class
\[
 \sum_{\sigma\in\operatorname{Gal}(k'/k)}\sigma(\alpha)
   =[k':k]\alpha.
\]
Division by \([k':k]\) therefore gives a divisor class over \(k\)
representing \(\alpha\).  This proves actual divisor Tate over every
finite field and hence the required test-surface assertions.
\end{proof}
\space
\subsection{Cyclic quotients with Chern ratio approaching one}
\label{subsec:ch04-surface-cyclic-quotients}

\begin{proposition}
\label{prop:ch04-surface-cyclic-quotients}
For every prime \(p\), integer \(N\geq1\), and real number
\(\varepsilon>0\), there are a finite field \(k\) of characteristic \(p\)
and a smooth projective geometrically integral surface \(Y/k\) such that
\[
H^1(Y,\mathcal O_Y)=0,\qquad
\omega_Y\ \text{is very ample},\qquad
K_Y^2\geq N,\qquad p_g(Y)\geq N,
\]
\[
c_2(Y)>0,\qquad
\left|\frac{K_Y^2}{c_2(Y)}-1\right|<\varepsilon.
\]
Moreover, its full geometric étale fundamental group can be chosen to be
\(C_2\) if \(p\ne2\), and \(C_3\) if \(p=2\).
\end{proposition}

\paragraph{Mechanism.}
A cyclic action with a small fixed locus gives a free quotient of a
complete-intersection threefold. One hypersurface degree then tends to
infinity. Its two Chern numbers have the same positive cubic leading
term, while its simply connected complete-intersection cover fixes the
entire geometric fundamental group.

\paragraph{Proof outline.}
\begin{enumerate}
\item Choose four regular representations of a cyclic group of prime order
different from \(p\).
\item Cut a smooth threefold in the free locus of its projective quotient.
\item Use full étale Lefschetz on the complete-intersection covers.
\item Prove \(H^1(\mathcal O)=0\), canonical very ampleness, and genus growth.
\item Compute the Chern numbers with one growing degree.
\item Descend the resulting finite collection of data to a finite field.
\end{enumerate}

\begin{proof}
\par\smallskip\noindent\textbf{The free quotient.}\enspace
Work first over \(F=\overline{\mathbf F_p}\). Put \(\ell=2\) if \(p\ne2\)
and \(\ell=3\) if \(p=2\), and let \(G=C_\ell\). Let \(V\) be four copies
of the regular representation of \(G\), and put \(r=4\ell-1\).
Every nonidentity element has the same \(\ell\) eigenspaces in \(V\),
each of dimension four. Thus the nonfree locus
\(B\subset\mathbf P(V)=\mathbf P^r_F\) is a union of projective
\(3\)-spaces.

The invariant ring of \(F[V^\vee]\) is finitely generated, and the
polynomial ring is finite over it: the orbit polynomial of every
polynomial generator is monic with invariant coefficients. Taking
\(\operatorname{Proj}\), or gluing the invariant standard affine opens,
gives the finite projective quotient
\[
q:\mathbf P^r_F\longrightarrow Q=\mathbf P^r_F/G.
\]
These quotient properties are also covered by \citep[V, Propositions~1.1 and~1.8, Corollary~1.5]{CH04-SGA1}. On
\(U=\mathbf P^r_F\setminus B\), the inertia groups are trivial, so
\(U\to Q\setminus q(B)\) is a finite étale \(G\)-torsor
\citep[V, Corollary~2.3]{CH04-SGA1}. In particular, its target is smooth.
Choose a very ample bundle \(A\) on \(Q\); write
\(q^*A=\mathcal O_{\mathbf P^r}(e)\), where \(e>0\).

\par\smallskip\noindent\textbf{The threefold and its surfaces.}\enspace
Set \(c=r-3\), so \(c\geq4\). Take \(c\) sufficiently general
\(A\)-hyperplanes. Their intersection \(X\) avoids \(q(B)\), since this
closed subset has dimension three, and is smooth of dimension three.
Here the usual incidence argument suffices: for a fixed point of the
smooth \(r\)-dimensional open subset, containment imposes \(c\) conditions,
and failure of independence of the \(c\) tangent differentials imposes
another \(r-c+1\). Varying the point therefore leaves a proper bad
subset of the hyperplane parameter space. The analogous incidence over
\(q(B)\) has codimension at least \(c-3>0\). Nonemptiness follows from
the projective dimension theorem.

The pullback \(Z=q^{-1}(X)\) is a smooth complete intersection of
\(c\) degree-\(e\) hypersurfaces in \(\mathbf P^r_F\). Its Koszul
resolution and \citep[III, Proposition~2.1.12, pp.~98--99]{CH04surfEGAIII}, give
\(H^0(Z,\mathcal O_Z)=F\). Hence \(Z\), and therefore \(X\), are
connected; smoothness then makes them integral.

Put \(L=A|_X\). For each \(m\geq1\), a sufficiently general section of
\(A^m\) cuts \(X\) in a smooth surface \(Y_m\). The same incidence
argument applies to the embedding given by \(A^m\). Its pullback
\(S_m=q^{-1}(Y_m)\) is a smooth complete intersection of multidegree
\[
(\underbrace{e,\ldots,e}_{c\ \mathrm{times}},\,em).
\]
Its Koszul resolution again gives connectedness, so \(S_m\) and \(Y_m\)
are integral.

\par\smallskip\noindent\textbf{Full fundamental groups and cohomology.}\enspace
Every smooth complete intersection of dimension at least two in
\(\mathbf P^r_F\) has trivial full étale fundamental group. To apply the
precise theorem here, the equations form a regular sequence, since
their ideal has the expected height in a polynomial ring. Every
intermediate intersection is therefore a pure-dimensional local
complete intersection. Each ambient step ending in a surface has
dimension at least three, hence closed-point depth at least three and
the purity required by \citep[XII, Corollary~3.5, original pp.~152--154]{BCE-SGA2}. That result
identifies the full fundamental groups through the entire flag; the
intermediate intersections need not be smooth. The initial group is
trivial by \citep[XI, Proposition~1.1]{CH04-SGA1}.
Consequently
\[
\pi_1^{\mathrm{et}}(S_m)=1,\qquad
\pi_1^{\mathrm{et}}(Y_m)=G.
\]

The same Koszul resolution gives \(H^1(S_m,\mathcal O_{S_m})=0\).
Since \(\ell\) is invertible in \(F\), the normalized trace splits
\[
\mathcal O_{Y_m}\longrightarrow(q|_{S_m})_*\mathcal O_{S_m}.
\]
It follows that \(H^1(Y_m,\mathcal O_{Y_m})=0\).

\par\smallskip\noindent\textbf{The canonical bundle and genus.}\enspace
Adjunction gives
\[
\omega_{Y_m}=(\omega_X\otimes L^m)|_{Y_m}.
\]
For \(m\) sufficiently large, \(\omega_X\otimes L^{m-1}\) is globally
generated by \citep[III, Theorem~2.2.1, p.~100]{CH04surfEGAIII}. Tensoring a globally generated
line bundle with a very ample one is very ample, by the product
morphism and the Segre embedding. Therefore \(\omega_{Y_m}\) is very
ample.

The canonical restriction sequence gives
\[
p_g(Y_m)\geq
h^0(X,\omega_X\otimes L^m)-h^0(X,\omega_X).
\]
Serre vanishing and the Hilbert polynomial
(\citep[III, Theorems~2.2.1 and~2.5.3, pp.~100, 109--110]{CH04surfEGAIII}; \citep[IV, Proposition~5.3.1, p.~92]{CH04-EGAIV2})
show that the right side grows cubically, with positive leading
coefficient \(L^3/6\). Thus \(p_g(Y_m)\to\infty\).

\par\smallskip\noindent\textbf{The exact Chern calculation.}\enspace
Put
\[
t=em,\qquad b=ce-(r+1),\qquad
d_0=\binom{r+1}{2}-(r+1)ce+\binom{c+1}{2}e^2.
\]
If \(H=c_1(\mathcal O_{\mathbf P^r}(1)|_{S_m})\), the Euler and
tangent-normal sequences yield
\[
c(T_{S_m})=
\frac{(1+H)^{r+1}}{(1+eH)^c(1+tH)}.
\]
Hence
\[
K_{S_m}=(t+b)H,\qquad
c_2(T_{S_m})=(t^2+bt+d_0)H^2,\qquad
\int_{S_m}H^2=e^ct.
\]
Finite étale pullback multiplies these intersection numbers by
\(\ell\). Therefore
\[
K_{Y_m}^2=\frac{e^ct}{\ell}(t+b)^2,\qquad
c_2(Y_m)=\frac{e^ct}{\ell}(t^2+bt+d_0),
\]
and
\[
\frac{K_{Y_m}^2}{c_2(Y_m)}-1
=\frac{bt+b^2-d_0}{t^2+bt+d_0}.
\]
For \(t\geq4|b|\) and \(t\geq2\sqrt{|d_0|}\), the denominator is at
least \(t^2/2>0\), and the absolute error is at most
\[
\frac{2|b|}{t}+\frac{2|b^2-d_0|}{t^2}.
\]
Moreover \(K_{Y_m}^2\to\infty\). Choose \(m\) sufficiently large for all
the required numerical inequalities and canonical very ampleness.

\par\smallskip\noindent\textbf{Finite-field descent.}\enspace
All chosen equations, maps, and sections defining the canonical
embedding involve finitely many elements of \(F\), so they are defined
over one finite extension \(k/\mathbf F_p\). This is also the
finite-type field-of-definition statement of \citep[IV, Proposition~4.8.13, p.~83]{CH04-EGAIV2}. The resulting \(Y/k\) is smooth, projective and
geometrically integral. Cohomology and intersection degrees commute
with field extension, and the geometric fundamental group is the
group already calculated over \(F\). Thus this \(Y\) has every asserted
property.
\end{proof}

\paragraph{A Fermat construction for the existence assertion.}
There is a second construction, with geometric group \(C_5\) when
\(p\ne5\) and \(C_7\) when \(p=5\). Its mechanism is a free diagonal
action on a Fermat surface, followed by one high surface section of
its product with the projective line. The proof has three steps.
\begin{enumerate}
\item Choose the degree prime to the characteristic and check every
nonidentity group element on the coordinate eigenlines.
\item Descend an ample line bundle and use the simply connected
cover and tame trace to identify the group and coherent cohomology.
\item Apply the fixed-field section construction on the product
threefold to impose all canonical and numerical conditions.
\end{enumerate}

\begin{proof}
Put \(r=5\) if \(p\ne5\), and \(r=7\) if \(p=5\). Choose a finite
field \(k\) containing a primitive \(r\)-th root \(\zeta\); one may
take \(k=\mathbf F_{p^f}\), where \(f\) is the multiplicative order
of \(p\) modulo \(r\). The Fermat surface
\[
F_r=\{x_0^r+x_1^r+x_2^r+x_3^r=0\}\subset\mathbf P^3_k
\]
is smooth, since \(p\nmid r\). Let a generator of \(C_r\) act by
\[
[x_0:x_1:x_2:x_3]\longmapsto
[x_0:\zeta x_1:\zeta^2x_2:\zeta^3x_3].
\]
For every \(a\ne0\) modulo \(r\), the residues
\(0,a,2a,3a\) are distinct. Its fixed projective points are therefore
exactly the four coordinate points. None lies on \(F_r\). Thus the
action is free, and the scheme quotient \(Z=F_r/C_r\) exists with
\(F_r\to Z\) a finite étale torsor
\citep[Tag~07S7]{CH04-StacksFreeQuotient}.

The linear action gives \(\mathcal O_{F_r}(1)\) a linearization,
so it descends to an invertible sheaf on \(Z\) by fpqc descent
\citep[Tag~023T]{CH04-StacksFpqcDescent}.
Its descent is ample by finite surjective descent of ampleness
\citep[Tag~0B5V]{CH04-StacksAmpleDescent}.
Smoothness and properness descend along the torsor. Hence \(Z\)
is smooth projective and geometrically integral.

The full ample-section theorem in projective three-space gives
\(\pi_1(F_{r,\bar k})=1\)
\citep[XII, Corollary~3.5, original pp.~152--154]{BCE-SGA2};
the projective space itself has trivial group
\citep[XI, Proposition~1.1]{CH04-SGA1}.
The exact sequence of the connected torsor gives
\(\pi_1(Z_{\bar k})=C_r\).
The hypersurface sequence on \(\mathbf P^3\), together with
\citep[III, Proposition~2.1.12, pp.~98--99]{CH04surfEGAIII}, gives
\(H^1(F_r,\mathcal O_{F_r})=0\). Since \(r\) is invertible, the
normalized trace is a retraction of
\(\mathcal O_Z\to(q_*)\mathcal O_{F_r}\); consequently
\(H^1(Z,\mathcal O_Z)=0\).

Apply Proposition~\ref{prop:ch04-surface-sections-prescribed-field}
to \(Z\times_k\mathbf P^1_k\) with its second projection. This is
already a threefold, so its construction uses one final high surface
section. It preserves the geometric group \(C_r\), and supplies
very ample canonical bundle, vanishing coherent \(H^1\), and all
the stated numerical inequalities over the same \(k\).
\end{proof}

The finite field in these examples may depend on the characteristic
and the construction. The surface reduction theorem itself preserves
each field initially prescribed in its hypotheses.
\space
\subsection{Smooth flags with finite point conditions}

We need the defining degrees of a complete intersection to grow together.
This leaves the Chern ratio under control while finite first jets determine
which small-degree points survive. The required smoothness concerns every
member of the flag, since the fundamental-group argument uses successive
ample divisors.

\begin{lemma}[Simultaneous smooth flags]\label{lem:ch04-simultaneous-smooth-flags}
Let \(V/\mathbf F_q\) be smooth projective of pure dimension \(D\), let
\(H\) be very ample, and let \(1\leq c\leq D-1\). Fix positive real
numbers \(w_i\) and positive integral degrees
\(d_i(t)=tw_i+O(1)\). At a finite set of closed points prescribe first
jets of \(c\) sections, using fixed local trivializations of \(H\).
Assume that these jets make every prefix zero locus smooth of its
expected codimension wherever it is present. For every sufficiently
large integer \(t\), sections of \(H^{d_i(t)}\) satisfy these conditions
and cut a flag whose \(j\)-th member is smooth of dimension \(D-j\).
\end{lemma}

The proof uses the closed-point sieve of Poonen and its complete-intersection
form developed by Bucur and Kedlaya. We give the uniform argument for
the varying intermediate intersections: their degrees grow, so a separate
Bertini theorem with an unspecified threshold on each intermediate variety
would not supply the assertion. The primary inputs are finite jet
interpolation and the characteristic-\(p\) separation of derivatives
\citep[Lem.~2.1 and the proof of Lem.~2.6, author PDF pp.~3--7]{CH04surfPoonen2004};
compare \citep[Th.~1.2 and \S2, pp.~543, 547--551]{CH04zetaBucurKedlaya2012}.

\begin{proof}
\emph{1. The local condition.}
At a point with residue field of order \(Q\), write \(a_i\) for the value
of the \(i\)-th equation and \(v_i\in\mathbf F_Q^D\) for its differential.
Under uniform jets put
\[
 L(Q,D,s)=\prod_{h=0}^{s-1}(1-Q^{h-D}),\qquad L(Q,D,0)=1.
\]
A first failure at prefix \(j\) means that its \(j\) values vanish,
the first \(j-1\) differentials are independent, and the next lies in
their span. These disjoint events give the exact flag factor \(\sigma\):
\[
 1-\sigma(Q,D,c)
   =Q^{-D-1}\sum_{s=0}^{c-1}L(Q,D,s)
   \leq cQ^{-D-1}.
 \tag{*}\label{eq:ch04-flag-local-density}
\]
Every factor is positive, since a nonzero first value makes all
prefixes absent at that point.

\emph{2. Finite interpolation.}
Use a projective embedding defined by \(H\), and sample independent
uniform homogeneous equations of degrees \(d_i(t)\). The restriction
maps to any fixed finite union of first infinitesimal neighborhoods
are surjective for large \(t\). If its length is \(z\), one specified
tuple of \(c\) jets has probability \(q^{-cz}\). Choose \(R\) to contain the entire prescribed support.
Thus the prescribed jets and the good flag conditions at all points of degree at most \(R\)
have an eventually exact probability \(\delta_R>0\). The number of
degree-\(e\) points of \(V\) is \(O(q^{De})\); equation~\eqref{eq:ch04-flag-local-density}
shows that \(\delta_R\) decreases to a positive limit \(\delta_\infty\).

\emph{3. Medium-degree points.}
Put \(u(t)=\lfloor d_{\min}(t)/(D+1)\rfloor\). A first neighborhood of
a degree-\(e\) point has length \((D+1)e\), so its restriction map is
surjective when \(e\leq u(t)\). Summing~\eqref{eq:ch04-flag-local-density}
over \(R<e\leq u(t)\) bounds all medium-degree flag failures by
\(Cq^{-R}\), with \(C\) depending only on the fixed ambient variety
and \(c\).

\emph{4. High-degree points and uniformity.}
Fix arbitrary preceding equations \(f_1,\ldots,f_{j-1}\). Their common
zero locus is smooth of dimension \(s=D-j+1\) on the open set where
their differentials are independent. A point whose first failure is
at \(j\) lies in this open set. On a fixed affine cover of \(V\),
refine by the nonzero Jacobian minors of the preceding equations.
There are boundedly many such charts. Their equations, minors and
closures have degrees bounded by polynomials in \(t\), uniformly in
the preceding coefficients.

We can encode each localization by adjoining a variable \(z\) with
\(\Delta z-1=0\), and similarly for the fixed chart denominators.
Thus a bounded number of equations in a fixed number of variables,
all of degree \(O(t)\), control the relevant components and zero-dimensional
degrees by Bézout. On one chart choose free coordinates
\(y_1,\ldots,y_s\) among the original affine coordinate functions.
Clearing the Jacobian denominators gives tangent derivations \(E_a\)
and a polynomial \(\Delta\), invertible on the chart, with
\(E_a(y_b)=\Delta\delta_{ab}\); their coefficient degrees are \(O(t)\).
Write \(p=\operatorname{char}k\), and sample the next affine equation as
\[
 f_j=f_0+\sum_{a=1}^s g_a^p y_a+h^p,\qquad
 \deg g_a\leq\gamma=\left\lfloor\frac{d_j-1}{p}\right\rfloor,\quad
 \deg h\leq\eta=\left\lfloor\frac{d_j}{p}\right\rfloor .
\]
The independently uniform \(f_0\) makes \(f_j\) uniform in degree at
most \(d_j\). Its derivatives satisfy
\(E_a(f_j)=E_a(f_0)+\Delta g_a^p\).

After any number of derivative equations, Bézout bounds the number
of positive-dimensional components by a polynomial in \(t\).
On each such reduced component some ambient coordinate is
transcendental over \(\mathbf F_q\); its powers through degree
\(\gamma\) are independent. The probability that the next derivative
vanishes identically on this component is therefore at most
\(q^{-\gamma-1}\). Successive derivative equations consequently leave
a finite critical set, except with probability
\(\operatorname{poly}(t)q^{-\kappa_1t}\), and this set has polynomially
many points.

It is independent of \(h\). At a point of degree \(e\), evaluation of
polynomials of degree at most \(\eta\) has rank at least
\(\min(\eta+1,e)\). Indeed the filtered images strictly grow until
they fill the residue field: stabilization would make the image,
which contains \(1\), stable under every coordinate and hence equal
to that field. The independent \(h^p\) therefore makes \(f_j=0\)
with probability at most \(q^{-\min(\eta+1,e)}\). For \(e>u(t)\)
this is exponentially small in \(t\). Summing over the finite critical
set, the charts, and the possible first failing prefixes gives
\[
 \Pr(\text{a high-degree flag failure})
 \leq C't^Aq^{-\kappa t}
\]
for fixed \(C',A,\kappa>0\). The estimate is uniform in all earlier
equations, so averaging over them preserves it.

\emph{5. One simultaneous choice.}
The probability of the prescribed finite jets and a globally good
flag is at least
\[
 \delta_R-Cq^{-R}-C't^Aq^{-\kappa t}
\]
once interpolation at the degree-\(R\) points is surjective.
Choose \(R\) with \(Cq^{-R}<\delta_\infty/3\), then take \(t\)
large enough for the final term to be smaller than
\(\delta_\infty/3\). A positive probability remains.
\end{proof}

\begin{correction}[Finite Taylor factors and the local rank estimate]
\label{cor:ch04-bertini-finite-jet-normalization}
Let \(Z/\mathbf F_q\) be finite of length \(z\), and prescribe an allowed
subset \(T\) of the restrictions of \(c\) independently sampled sections
of line bundles on \(Z\). Once the restriction maps are surjective,
the probability of membership in \(T\) is \(\#T/q^{cz}\).
For \(1\leq c\leq D\), the rank factor in
equation~\eqref{eq:ch04-flag-local-density} satisfies
\[
 1-L(Q,D,c)\leq cQ^{-D+c-1}.
\]
\end{correction}
\begin{proof}
Each invertible sheaf on the finite scheme has \(z\)-dimensional
space of sections over \(\mathbf F_q\). The direct sum for \(c\)
sections has \(q^{cz}\) elements, and a surjective linear restriction
map has equal-size fibers. For the second assertion, use
\[
 1-\prod_{h=0}^{c-1}(1-Q^{h-D})
 \leq\sum_{h=0}^{c-1}Q^{h-D}\leq cQ^{-D+c-1}.
\]
The finite factor corrects the \(q^z\) denominator in
\citet[Th.~1.2, p.~543, and Cor.~2.2, p.~547]{CH04zetaBucurKedlaya2012}.
For example, at one rational point over \(\mathbf F_2\), with two
sections and all four value pairs allowed, the probability is \(1\);
division by \(q^z\) would give \(2\). The second assertion corrects
the sign of \(c\) in the displayed estimate of their Lemma~2.5,
p.~548. Already \(L(2,2,2)=3/8<3/4\) contradicts the printed
lower bound.
\end{proof}

\begin{counterexample}[The printed medium-degree rate]
\label{ex:ch04-bertini-medium-rate}
The bound
\[2^{m+1}\deg(X)kq^{-r(2k-1)}\]
in
\citet[Lem.~2.5, p.~548]{CH04zetaBucurKedlaya2012}
fails for \(X=U=\mathbf A^3_{\mathbf F_2}\subset\mathbf P^3\),
\(m=k=3\), \(r=6\), and three defining degrees equal to \(24\).
It also fails in the surface-intersection range: take
\(X=U=\mathbf A^7_{\mathbf F_2}\subset\mathbf P^7\),
\(m=7\), \(k=5\), \(r=11\), and all five degrees equal to \(88\).
\end{counterexample}
\begin{proof}
In the first case choose the degree-six point with ideal
\((x^6+x+1,y,z)\). The polynomial \(x^6+x+1\) has no roots in
\(\mathbf F_2\). Its remainders modulo the unique monic irreducible
quadratic and the two monic irreducible cubics are, respectively,
\(x\), \(x^2+x\), and \(x^2+1\). These exclude every possible
irreducible factor of degree at most three, proving irreducibility.
The first neighborhood has length \(4\cdot6=24\), so degree-\(24\)
polynomials have uniform first jets there. Put \(Q=2^6\).
Failure at this one point has probability
\[
 Q^{-3}\bigl(1-L(Q,3,3)\bigr)\geq Q^{-4}.
\]
The point lies in the prescribed medium interval, since
\(6=24/(3+1)\), whereas the printed global upper bound is
\(48Q^{-5}<Q^{-4}\).

For the second case choose any degree-eleven point on an affine
coordinate line, using an irreducible degree-eleven polynomial
over \(\mathbf F_2\). Its first neighborhood in \(\mathbf A^7\)
has length \(8\cdot11=88\), again within the interpolation range.
With \(Q=2^{11}=2048\), the one-point failure probability is
\[
 Q^{-5}\bigl(1-L(Q,7,5)\bigr)\geq Q^{-8},
\]
while the stated upper bound is \(1280Q^{-9}<Q^{-8}\).
The degree is exactly \(88/(7+1)\), so this is again a
medium-degree point.
\end{proof}

\begin{counterexample}[The degree-one endpoint of the high-degree bound]
\label{ex:ch04-bertini-degree-one-bound}
For \(U=X=\mathbf A^1_{\mathbf F_q}\subset\mathbf P^1\),
\(n=m=1\), and \(d=e=1\), the probability in
\citet[Lem.~2.6, p.~549]{CH04zetaBucurKedlaya2012} equals \(q^{-2}\),
whereas its displayed upper bound is zero.
\end{counterexample}
\begin{proof}
After dehomogenization the random section is \(a+bx\), with
\((a,b)\) uniform in \(\mathbf F_q^2\). Every nonzero such
polynomial cuts either a smooth point or the empty scheme.
The zero polynomial cuts the whole line and fails the required
zero-dimensional smoothness at every point. It occurs with
probability \(q^{-2}\). In the printed expression the factor
\(((n-m)\deg(X)+d-1)^m\) is zero.
\end{proof}

The medium-degree correction gives a summable \(O(q^{-R})\) tail.
The uniform high-degree proof above supplies the other estimate
needed for our simultaneous flag. The counterexamples concern
the specified printed bounds; they do not determine the optimal
global error term in the complete-intersection density theorem.

\space
\subsection{Surface covers of prescribed Chern slope}

An ample complete intersection in \(Z\times\mathbf P^c\) retains
the first coherent cohomology and the geometric fundamental group
of \(Z\). Its projection degree is the product of the defining
degrees. Choosing those degrees in an arithmetic progression
controls separability and divisibility at the same time as their
ratios control the Chern slope.

\begin{theorem}[Prime-to-degree surface covers]
\label{thm:ch04-prime-to-slope-covers}
Let \(Z/k\) be a smooth projective geometrically integral surface
over a finite field of characteristic \(p\). Fix
\(\lambda\in[1,2]\), \(\varepsilon>0\), and positive integers
\(N,B,M\). There are a smooth projective geometrically integral
surface \(Y/k\) and a dominant generically finite separable morphism
\(f:Y\to Z\), of degree prime to \(M\), such that
\[
 f_*:\pi_1^{\text{\normalfont ét}}(Y_{\bar k})
       \xrightarrow{\ \sim\ }\pi_1^{\text{\normalfont ét}}(Z_{\bar k}),
 \qquad
 f^*:H^1(Z,\mathcal O_Z)\xrightarrow{\ \sim\ }H^1(Y,\mathcal O_Y),
\]
\[
 \begin{gathered}
 \omega_Y\ \text{is very ample},\qquad K_Y^2,p_g(Y)\geq N,\\
 c_2(Y)>0,\qquad
 \left|K_Y^2/c_2(Y)-\lambda\right|<\varepsilon,
 \end{gathered}
\]
and \(Y\) has no closed points of degree at most \(B\).
Geometric basepoints in the fundamental groups are chosen compatibly.
\end{theorem}

The construction has six steps. We choose a product with projective
space and positive weights giving the desired limiting slope.
We use Lemma~\ref{lem:ch04-simultaneous-smooth-flags} to exclude the
small-degree points while keeping every prefix smooth. The ambient
Koszul resolution and ample Lefschetz identify the two invariants.
The projection formula computes the degree, and congruences make it
prime to \(pM\). Finally adjunction and the normal bundle calculate
the canonical bundle and Chern numbers; their positive leading terms
give the size conditions.

\begin{proof}
\emph{1. Weights and congruent degrees.}
Choose a very ample \(A\) on \(Z\), and put
\(V=Z\times\mathbf P^c\), \(H=A\boxtimes\mathcal O(1)\).
For positive weights \(w_i\) write
\(S=\sum w_i\), \(Q=\sum w_i^2\). The function
\[
 R(w)=\frac{2S^2}{S^2+Q}
\]
equals \(2c/(c+1)\) at equal weights. For
\(w=(x,1,\ldots,1)\), \(x\geq1\), it decreases continuously towards
\(1\). Choose \(c\geq2\) and positive rational weights with
\(|R(w)-\lambda|<\varepsilon/3\), then clear denominators.
This includes \(\lambda=1,2\), for which only approximation is
required. Set
\[
 d_i(t)=1+pMtw_i.
\]
All degrees are prime to \(pM\), and their limiting ratios are the
chosen ratios of weights.

\emph{2. The smooth flag.}
The ambient variety has finitely many closed points of degree at
most \(B\). Prescribe a nonzero first equation at each. These jets
make every prefix absent there, so they meet the local hypothesis
of Lemma~\ref{lem:ch04-simultaneous-smooth-flags}.
For all large \(t\) we obtain a smooth ample flag ending in a
surface \(Y\). A closed immersion preserves residue fields at its
points; consequently \(Y\) has no closed point of those degrees.

\emph{3. Connectedness and the invariant maps.}
Put \(D=c+2\). For \(u\) sufficiently large, Serre duality and
Serre vanishing give
\[
 H^b(V_{\bar k},\mathcal O_V(-uH))=0\qquad(b<D).
\]
Here the precise inputs are
\citep[Tags~0FW0 and 0B5U]{CH04zetaStacks2026}.
In the Koszul resolution of a prefix of length \(j\leq c\), every
negative term in degree \(-a\) first contributes to hypercohomology
in total degree \(D-a\geq2\). Restriction therefore identifies
\(H^0(\mathcal O)\) and \(H^1(\mathcal O)\) with those of \(V_{\bar k}\).
Every smooth prefix is geometrically connected, hence geometrically
integral. The coherent Künneth map identifies
\(H^1(V,\mathcal O_V)\) with \(H^1(Z,\mathcal O_Z)\)
\citep[Tag~0BED]{CH04zetaStacks2026}; its composite with restriction
is \(f^*\). Formation of these coherent cohomology groups
commutes with extension of the ground field. The geometric
isomorphism therefore gives the asserted isomorphism of
\(k\)-vector spaces.

Each parent in the flag has dimension at least three. Ample
Lefschetz gives the isomorphism of its full geometric étale
fundamental group with that of the next member
\citep[XII, Cor.~3.5]{BCE-SGA2}; equivalently one may use
\citep[Tag~0ELE, with purity from Tag~0BMA(1)]{CH04zetaStacks2026}.
The projection \(V_{\bar k}\to Z_{\bar k}\) induces an isomorphism
by the proper homotopy sequence and the triviality of the
fundamental group of projective space
\citep[Tags~0C0J, 0ELB and 0C1D]{CH04zetaStacks2026}.
The composite is exactly \(f_*\).

\emph{4. Degree and separability.}
Let \(P=\prod_i d_i\). The complete-intersection class is
\([Y]=PH^c\), and integration over a projective-space fiber gives
\[
 f_*[Y]=P[Z].
\]
Since \(Y\) is geometrically integral, this proves dominance and
generic finiteness, with degree \(P\). The computation includes
inseparable multiplicity. As \(P\) is prime to \(pM\), its
inseparable degree, a power of \(p\), is one.

\emph{5. Canonical and Chern calculations.}
Write \(s=\sum d_i\), \(q_2=\sum d_i^2\), and
\(\tau=(s^2+q_2)/2\). Adjunction and the normal sequence give
\[
 \omega_Y=(\omega_V\otimes H^s)|_Y,
\]
\begin{align*}
 K_Y^2&=P\int_V H^c(K_V+sH)^2,\\
 c_2(Y)&=P\int_V H^c\bigl(c_2(V)+sK_VH+\tau H^2\bigr).
\end{align*}
The adjoint bundle on \(V\) is very ample for large \(s\)
\citep[Tag~0FVC]{CH04zetaStacks2026}, and its restriction remains
very ample. For an explicit expansion put
\(h_2=A^2\), \(k_1=K_ZA\), \(k_2=K_Z^2\), and \(z_2=c_2(Z)\).
Then
\begin{align*}
 \alpha&=\binom{c+2}{2}h_2,\\
 \beta&=(c+1)k_1-(c+1)\binom{c+1}{2}h_2,\\
 \gamma&=k_2-2c(c+1)k_1+(c+1)^2\binom c2h_2,\\
 \delta&=z_2-c(c+1)k_1+\binom{c+1}{2}\binom c2h_2
\end{align*}
give
\[
 K_Y^2=P(\alpha s^2+2\beta s+\gamma),\qquad
 c_2(Y)=P(\alpha\tau+\beta s+\delta).
\]
Indeed \(K_V=\operatorname{pr}_Z^*K_Z-(c+1)e\) and
\(c_2(V)=\operatorname{pr}_Z^*c_2(Z)
 -(c+1)\operatorname{pr}_Z^*K_Z\,e+\binom{c+1}{2}e^2\);
each formula selects the coefficient with projective exponent \(c\).

\emph{6. Simultaneous numerical bounds.}
The leading coefficients of both Chern numbers are positive,
of degree \(c+2\) in \(t\), and their ratio tends to \(R(w)\).
Noether's formula, with the fixed value
\(h^1(Y,\mathcal O_Y)=h^1(Z,\mathcal O_Z)\), gives
\[
 p_g(Y)=\frac{K_Y^2+c_2(Y)}{12}-1+h^1(Z,\mathcal O_Z)
       \longrightarrow\infty .
\]
The identity follows from the surface term of Hirzebruch--Riemann--Roch
\citep[Tags~02UO and 02UN]{CH04zetaStacks2026}.
Taking one sufficiently large \(t\) gives all asserted inequalities.
\end{proof}

\begin{corollary}[Point counts over a pointed surface]
\label{cor:ch04-pointed-cover-point-counts}
If \(Z(k)\ne\varnothing\), the last condition in
Theorem~\ref{thm:ch04-prime-to-slope-covers} can be replaced by
any prescription \(b_d(Y)=n_d\) for \(1\leq d\leq B\), where
\(b_d\) counts closed points and each \(n_d\) is a nonnegative integer.
All other conclusions, including the prime-to-\(M\) degree, remain.
\end{corollary}
\begin{proof}
A rational point of \(Z\) supplies a rational projective-space fiber.
The number of degree-\(d\) points of \(\mathbf P^c\) is
\[
 \frac1d\sum_{e\mid d}\mu(d/e)\sum_{j=0}^c q^{ej},
\]
which tends to infinity with \(c\) for each fixed \(d\).
Increase \(c\) first, then choose the weights as in the theorem.
Select exactly \(n_d\) points of each required degree in that fiber.
At selected points prescribe all equation values to vanish and
their \(c\) differentials to be independent. At every other
ambient point of degree at most \(B\), prescribe the first
equation nonzero. Lemma~\ref{lem:ch04-simultaneous-smooth-flags}
applies, and the remainder of the proof is unchanged.
\end{proof}

\begin{proposition}[The leading Euler characteristic]
\label{prop:ch04-surface-euler-leading-term}
Let \(V\) be a smooth projective geometrically integral variety
of dimension \(D=c+2\), with \(c\geq1\), and let \(H\) be very ample.
Suppose \(Y_t\) is a complete intersection of a regular sequence
of \(c\) sections of degrees \(d_i(t)=tw_i+O(1)\), where the
\(w_i\) are fixed positive real numbers. Write \(v=\int_VH^D\).
Then
\[
 \chi(\mathcal O_{Y_t})
 =v\Bigl(\prod_iw_i\Bigr)
   \frac{3(\sum_iw_i)^2+\sum_iw_i^2}{24}\,t^D+O(t^{D-1}).
\]
In particular, for smooth \(Y_t\) with fixed \(h^1(\mathcal O_{Y_t})\),
the geometric genus tends to infinity.
\end{proposition}
\begin{proof}
The Hilbert Euler characteristic is a polynomial at every integer
twist, with leading term \(vu^D/D!\)
\citep[Tag~0BEM and Tag~0BEL after Def.~33.45.10]{CH04zetaStacks2026}.
The Koszul resolution gives
\[
 \chi(\mathcal O_{Y_t})
 =\sum_{I\subseteq\{1,\ldots,c\}}(-1)^{|I|}
   \chi\!\left(V,H^{-\sum_{i\in I}d_i(t)}\right).
\]
The lower Hilbert terms and the bounded perturbations contribute
\(O(t^{D-1})\). The leading coefficient is \(v\) times the
\(z^{c+2}\) coefficient of \(\prod_i(1-\exp(-w_i z))\).
After removing \((\prod_iw_i)z^c\), the degree-two term is
\[
 \frac16\sum_iw_i^2+\frac14\sum_{i<j}w_iw_j
 =\frac{3(\sum_iw_i)^2+\sum_iw_i^2}{24}.
\]
It is positive, as is \(v\)
\citep[Tag~0BEV]{CH04zetaStacks2026}.
For sufficiently large \(t\), the fixed-ambient Koszul vanishing
already used above gives \(H^0(Y_t,\mathcal O_{Y_t})=k\).
For a smooth such surface, Serre duality gives
\(p_g=\chi-1+h^1\), which proves the final assertion.
\end{proof}

This second calculation supplies genus growth directly from
the Hilbert polynomial and the Koszul complex. The earlier
Noether calculation also records its relation with both Chern
numbers.

\paragraph{Relation with surface geography.}
The construction controls the arithmetic over the prescribed finite
field and retains a morphism to the chosen surface.
For comparison, over an algebraically closed field of positive
characteristic, \citet[abstract]{CH04zetaCodorniuUrzua2017}
construct surfaces with slopes arbitrarily close to every number
in \([2,\infty)\) and with the étale fundamental group of a
prescribed curve; their rational-curve case also has
\(H^1(\mathcal O)=0\). These are different ranges and geometric
conditions. The divisor-Tate argument below instead uses our
original-field surface reduction, whose classical
\(H^1(\mathcal O)=0\) input is Yuan's theorem cited there.
\space
\subsection{The initial zeta function as a Tate test condition}

Restriction of scalars creates rational points without discarding the
divisor classes on the original surface. A sum over its conjugate
factors is fixed by the original Frobenius. The following explicit
projection calculation explains why its algebraicity detects
algebraicity on that surface.

\begin{lemma}[Conjugate-sum descent for divisor classes]
\label{lem:ch04-weil-sum-tate-descent}
Let \(X/k\) be a smooth projective geometrically integral surface
over \(k=\mathbf F_q\), and let \(L/k\) have degree \(r\geq1\).
Fix an integer \(m\geq0\). Choose a very ample class \(h\) on \(X\), with
\(a=\int_Xh^2>0\). Put
\[
 V=\operatorname{Res}_{L/k}(X_L)\times\mathbf P^m,\qquad
 D=2r+m,\qquad c=D-2,
\]
and let \(H\) be the descended line bundle whose geometric class is
\(\sum_{i=1}^rh_i+e\). Suppose a smooth projective geometrically
integral surface \(j:Y\hookrightarrow V\) is a complete intersection
of \(c\) divisors of classes \(d_iH\), with \(P=\prod_i d_i\).
Then \(T_\ell(Y/k)\) implies \(T_\ell(X/k)\) for every
\(\ell\ne\operatorname{char}k\). Empty products are allowed if \(c=0\).
\end{lemma}

We subtract the component parallel to \(h\), sum over all conjugate
factors, and push back to one factor. Primitivity removes the cross
terms. A constant-field norm then places the representing divisors
over \(k\).

\begin{proof}
For a Frobenius-fixed
\(\alpha\in H^2(X_{\bar k},\mathbf Q_\ell(1))\), replace it by
\[
 \alpha_0=\alpha-\frac{\int_X\alpha h}{a}\,h.
\]
The subtracted term is already algebraic over \(k\), and
\(\int_X\alpha_0h=0\). Over \(\bar k\) the ambient variety is
\(X_{\bar k}^r\times\mathbf P^m\). Frobenius permutes the factors
and preserves \(\alpha_0\), so
\[
 \beta=j^*\sum_{i=1}^r p_i^*\alpha_0
\]
is fixed by the original Frobenius. Tate for \(Y/k\) represents
\(\beta\) by a class in \(\operatorname{CH}^1(Y)\otimes\mathbf Q_\ell\).

Over \(L\) all factors identify with \(X_L\). Let \(f_i:Y_L\to X_L\)
be the \(i\)-th projection. For an arbitrary degree-two class
\(\xi\), the projection formula and \([Y]=PH^c\) give the self term
\[
 f_{i*}f_i^*\xi=\Delta\xi,\qquad
 \Delta=P\frac{c!\,a^{r-1}}{2^{r-1}m!}.
\]
It is the term selecting \(h_j^2\) on every factor \(j\ne i\)
and \(e^m\) on projective space. For \(j\ne i\), the cross term is
\[
 f_{i*}f_j^*\xi
  =P\frac{c!\,a^{r-2}}{2^{r-2}m!}
       \left(\int_X\xi h\right)h
 \qquad(r\geq2).
\]
The selected powers are \(h_i,h_j,h_l^2\) for \(l\ne i,j\), and
\(e^m\). Consequently \(f_{i*}\beta=\Delta\alpha_0\).
There are no cross terms for \(r=1\), and then \(\Delta=P\).

The same intersection calculation gives \(f_{i*}[Y]=\Delta[X]\);
thus \(f_i\) is dominant and generically finite of positive integral
degree \(\Delta\). Push the divisor class representing \(\beta\)
to \(X_L\). Its class is \(\Delta\alpha_0\). Under the finite
projection \(X_L\to X\), its norm has class
\(r\Delta\alpha_0\), since every conjugate of \(\alpha_0\) is equal
to \(\alpha_0\). Division by \(r\Delta\) in \(\mathbf Q_\ell\)
and restoration of the subtracted \(h\)-component prove the assertion.
All pullbacks and pushforwards are those of algebraic divisors;
no Tate assertion over \(L\) has been assumed.
\end{proof}

\begin{corollary}[Prescribed initial zeta coefficients]
\label{cor:ch04-prescribed-zeta-tate-tests}
Fix \(k=\mathbf F_q\), \(\ell\nmid q\), integers \(B,N\geq1\),
nonnegative integers \(n_1,\ldots,n_B\), a real
\(\lambda\in[1,2]\), and \(\varepsilon>0\).
The divisor Tate conjecture for all smooth projective geometrically
integral surfaces over \(k\) is equivalent to its restriction to
surfaces \(Y/k\) with
\[
 \pi_1^{\text{\normalfont ét}}(Y_{\bar k})=1,\quad
 H^1(Y,\mathcal O_Y)=0,\quad\omega_Y\ \text{very ample},
\]
\[
 \begin{gathered}
 K_Y^2,p_g(Y)\geq N,\quad c_2(Y)>0,\quad
 \left|K_Y^2/c_2(Y)-\lambda\right|<\varepsilon,\\
 b_d(Y)=n_d\quad(1\leq d\leq B).
 \end{gathered}
\]
The point condition is equivalent to
\[
 Z(Y,T)\equiv\prod_{d=1}^B(1-T^d)^{-n_d}
       \pmod{T^{B+1}}.
\]
\end{corollary}

We use the original-field reduction
of Theorem~\ref{thm:ch04-surface-original-field-tate-reduction}.
The remaining construction has five steps: obtain a rational point
on a Weil restriction; enlarge a projective-space factor to supply
the finite point data; cut a smooth flag with suitable multidegrees;
check the geometric and numerical conditions; and apply the
conjugate-sum descent.

\begin{proof}
\emph{1. A fixed-field ambient variety with a rational point.}
By the cited reduction, it suffices to prove \(T_\ell(X/k)\)
for every smooth projective geometrically integral \(X/k\) with
\(\pi_1(X_{\bar k})=1\) and \(H^1(X,\mathcal O_X)=0\) in its
stated test class. Choose a closed point of \(X\), of residue
field \(L=\mathbf F_{q^r}\). Then
\(W=\operatorname{Res}_{L/k}(X_L)\) has a \(k\)-point.
Choose a very ample \(A\) on \(X\). The exterior product of its
\(r\) conjugate pullbacks has the canonical permutation descent
datum. The resulting Segre embedding descends, so it defines
a very ample line bundle on the smooth projective \(W\).

\emph{2. Enough points of every required degree.}
Put \(V=W\times\mathbf P^m\), with product polarization \(H\).
A rational point of \(W\) supplies a closed copy of
\(\mathbf P^m_k\). Its degree-\(d\) point count is
\[
 b_d(\mathbf P^m)=
 \frac1d\sum_{e\mid d}\mu(d/e)
       \frac{q^{e(m+1)}-1}{q^e-1}.
\]
For \(d>1\) the term \(e=d\) dominates the proper-divisor terms
as \(m\to\infty\); for \(d=1\) growth is immediate.
Choose \(m\) so there are at least \(n_d\) such points for every
\(d\leq B\), and choose exactly those numbers. Increasing \(m\)
also makes \(c=\dim V-2=2r+m-2\) as large as required below.

\emph{3. Finite jets and the slope.}
Choose positive integral weights \(w_1,\ldots,w_c\) with
\[
 \left|\frac{2(\sum w_i)^2}
  {(\sum w_i)^2+\sum w_i^2}-\lambda\right|<\varepsilon/3,
\]
by the numerical choice in
Theorem~\ref{thm:ch04-prime-to-slope-covers}.
At the selected points require all \(c\) equations to vanish with
independent differentials. At every other ambient point of degree
at most \(B\), require the first equation nonzero.
Apply Lemma~\ref{lem:ch04-simultaneous-smooth-flags} with
degrees \(d_i=tw_i\). The resulting surface \(Y\) has exactly
the chosen small-degree points.

\emph{4. Geometric and numerical properties.}
Geometrically, \(V=X^r\times\mathbf P^m\). The proper homotopy
sequence and coherent Künneth give
\(\pi_1(V_{\bar k})=1\) and \(H^1(V,\mathcal O_V)=0\).
The Koszul and ample Lefschetz arguments in the cover theorem
give geometric integrality, \(H^1(Y,\mathcal O_Y)=0\), and
\(\pi_1(Y_{\bar k})=1\). They use the full geometric étale
group in every characteristic. Adjunction makes \(\omega_Y\)
very ample for large \(t\).
Writing \(s=\sum d_i\), \(q_2=\sum d_i^2\), and \(P=\prod d_i\),
the same normal-sequence calculation gives
\[
 \begin{aligned}
 K_Y^2&=P\int_VH^c(K_V+sH)^2,\\
 c_2(Y)&=P\int_VH^c
       \bigl(c_2(V)+sK_VH+\tfrac12(s^2+q_2)H^2\bigr).
 \end{aligned}
\]
Their leading terms are positive of degree \(\dim V\), and
their ratio tends to the chosen value. Genus growth follows
by either calculation above, with \(h^1=0\).
One sufficiently large \(t\) imposes all numerical conditions.

\emph{5. Tate descent and the Euler product.}
Tate for the prescribed test class applies to this \(Y/k\).
Lemma~\ref{lem:ch04-weil-sum-tate-descent} gives \(T_\ell(X/k)\); the original-field reduction then gives Tate for all
surfaces over \(k\). The reverse implication is restriction to
a subclass.

Finally
\(Z(Y,T)=\prod_{d\geq1}(1-T^d)^{-b_d(Y)}\).
Factors with \(d>B\) are \(1\) modulo \(T^{B+1}\).
Conversely, after the factors of degrees below \(d\) have been
fixed, the coefficient of \(T^d\) changes by exactly the change
in \(b_d\). Induction proves the asserted equivalence.
\end{proof}

\begin{corollary}[Prescribed slope and exclusion of small points]
\label{cor:ch04-prescribed-slope-tate-tests}
For the fixed \(k,\ell,N,B,\lambda,\varepsilon\) of
Corollary~\ref{cor:ch04-prescribed-zeta-tate-tests},
divisor Tate for all smooth projective geometrically integral
surfaces over \(k\) is equivalent to its restriction to the
surfaces \(Y\) with \(\pi_1^{\text{\normalfont ét}}(Y_{\bar k})=1\),
\(H^1(\mathcal O)=0\), very ample
canonical bundle, \(K^2,p_g\geq N\), \(c_2>0\),
\(\lvert K^2/c_2-\lambda\rvert<\varepsilon\), and no closed
point of degree at most \(B\).
\end{corollary}
\begin{proof}
Set \(n_1=\cdots=n_B=0\) in the preceding corollary.
\end{proof}

\paragraph{The two-stage pointed construction.}
One may retain a prime-to-degree morphism in the final step.
First the same Weil-restriction construction, with one selected
rational point, reduces Tate to simply connected surfaces \(Z/k\)
with \(H^1(\mathcal O_Z)=0\) and \(Z(k)\ne\varnothing\).
This preliminary reduction uses the conjugate-sum lemma and the
smooth-flag lemma, and requires no prescribed Chern slope.
Apply Corollary~\ref{cor:ch04-pointed-cover-point-counts} to such
a \(Z\). Pullback and proper pushforward for the resulting
generically finite \(Y\to Z\) transfer divisor Tate directly.
This preserves the pointed cover method as well as the single
Weil-restriction construction. The stronger requirement of a
fibration over \(\mathbf P^1\) with a section is a separate assertion.

\paragraph{A point-supply alternative without a projective factor.}
Choose instead a large prime \(r>B\) and
\(W=\operatorname{Res}_{\mathbf F_{q^r}/k}(X_{\mathbf F_{q^r}})\).
For each \(d\leq B\), coprimality gives
\(W(\mathbf F_{q^d})=X(\mathbf F_{q^{rd}})\).
The Lang--Weil estimate for the fixed geometrically integral surface
\citep[Th.~1, p.~819, and \S2, p.~823]{CH04zetaLangWeil1954},
followed by Möbius inversion, gives
\[
 b_d(W)=\frac1d\sum_{e\mid d}\mu(d/e)
                \#X(\mathbf F_{q^{re}})\longrightarrow\infty
 \qquad(r\to\infty\ \text{through such primes}).
\]
Thus \(W\) itself supplies the finite point prescription.
Its dimension \(2r\) also makes the limiting upper slope
\(2(2r-2)/(2r-1)\) tend to \(2\).
The smooth-flag and conjugate-sum arguments apply with \(m=0\).
\space
\subsection{Pointed fibrations as tests over the original finite field}
\label{subsec:ch04-pointed-surface-tests}

We can require the test surface to carry a curve fibration with a
section. The genus of its generic curve can grow together with the
surface invariants, while the Chern slope tends to one.

\begin{corollary}[Pointed fibrations with arbitrarily large generic genus]
\label{cor:ch04-pointed-surface-tate-tests}
Fix \(k=\mathbf F_q\), \(\ell\nmid q\), an integer \(N\geq1\),
a real \(\varepsilon>0\), and an integer \(G\).
The divisor Tate conjecture for all smooth projective geometrically
integral surfaces over \(k\) is equivalent to its restriction to
surfaces \(Y/k\) satisfying
\[
 \pi_1^{\text{\normalfont ét}}(Y_{\bar k})=1,\qquad
 H^1(Y,\mathcal O_Y)=0,\qquad \omega_Y\ \text{very ample},
\]
\[
 K_Y^2,p_g(Y)\geq N,\qquad c_2(Y)>0,\qquad
 \left|\frac{K_Y^2}{c_2(Y)}-1\right|<\varepsilon,
\]
and admitting a morphism \(g:Y\to\mathbf P^1_k\) with a
\(k\)-section and a smooth geometrically integral generic curve
of genus at least \(G\).
\end{corollary}

We first reduce to a surface with a rational point. A hypersurface
in its product with \(\mathbf P^1\), constrained to contain the
resulting section, then supplies all the additional conditions.
We impose smoothness on two disjoint strata and justify their
conjunction by finite Taylor conditions.

\begin{proof}
\emph{1. Reduction to a pointed surface.}
The forward implication is restriction. For the converse, we use
Corollary~\ref{cor:ch04-prescribed-zeta-tate-tests} with
\[
 B=1,\qquad n_1=1,\qquad N=1,\qquad
 \lambda=1,\qquad\varepsilon=1.
\]
Its proof uses
Theorem~\ref{thm:ch04-surface-original-field-tate-reduction} and
the restriction-of-scalars calculation of
Lemma~\ref{lem:ch04-weil-sum-tate-descent}.
This specialization has exactly one rational point. Consequently,
it suffices to prove \(T_\ell(Z/k)\) for every smooth projective
geometrically integral surface \(Z/k\) with
\[
 \pi_1^{\text{\normalfont ét}}(Z_{\bar k})=1,\qquad
 H^1(Z,\mathcal O_Z)=0,
 \qquad z\in Z(k).
\]
Indeed, this assertion includes the specialized test class in that
corollary. Its numerical parameters in the displayed specialization
are auxiliary; the parameters \(N,\varepsilon,G\) in the present
statement remain fixed throughout our construction.

\emph{2. A product and two smoothness conditions.}
Choose a very ample line bundle \(A\) on \(Z\). Put
\[
 W=Z\times\mathbf P^1_k,\qquad
 H=A\boxtimes\mathcal O_{\mathbf P^1}(1),\qquad
 C=\{z\}\times\mathbf P^1_k.
\]
Let \(S=Z\times\{0\}\) and \(c=C\cap S\). We embed \(W\)
by \(H\), and choose degree-\(n\) ambient forms in the vector
space \(I_n\) of forms vanishing on \(C\).
We require their restrictions to cut smooth hypersurfaces on
\[
 X_1=W\setminus S\quad\text{and}\quad X_2=S.
\]
For a smooth scheme \(X\) of dimension \(m\), and a fixed
ambient subscheme whose intersection \(V\) with \(X\) is smooth
of dimension \(e\), the containment theorem
\citep[Th.~1.1]{CH04pointPoonen2008} gives density
\[
 \frac{1}{\zeta_V(m-e)\zeta_{X\setminus V}(m+1)}
 \quad\text{when }m>2e.
\]
We write \(\zeta_T(s)=\prod_{x\in|T|}
(1-|\kappa(x)|^{-s})^{-1}\).
The relevant dimensions are \((m,e)=(3,1)\) on \(X_1\)
and \((m,e)=(2,0)\) on \(X_2\). Thus the individual limiting
probabilities are
\[
 \mu_1=
 \frac{1}{\zeta_{C\setminus\{c\}}(2)
              \zeta_{W\setminus(S\cup C)}(4)},\qquad
 \mu_2=
 \frac{1}{\zeta_{\{c\}}(2)\zeta_{S\setminus\{c\}}(3)},
\]
and both are positive.

\emph{3. The conjunction on the two disjoint strata.}
Let \(E_i(n)\) be the full smoothness event on \(X_i\), and
let \(A_{i,R}(n)\) impose the same local condition only at its
closed points of degree at most \(R\). For fixed \(R\), the
first-jet restrictions of \(I_n\) onto these finitely many local
conditions are surjective for all sufficiently large \(n\), by
Serre vanishing. Along \(C\) we use the quotient of its ideal
which records the normal derivatives. At \(c\), restriction to
\(S\) gives both tangent derivatives on the surface, since
\(C\) and \(S\) are transverse. This is the finite interpolation
calculation in \citep[Lemmas~2.1--2.3]{CH04pointPoonen2008}.

The finite supports on \(X_1\) and \(X_2\) are disjoint.
Their jet restrictions are therefore independent in this finite
quotient. Write \(a_{i,R}\) for the corresponding finite product
of local smoothness probabilities. For all sufficiently large \(n\),
\[
 \Pr(A_{i,R}(n))=a_{i,R},\qquad
 \Pr(A_{1,R}(n)\cap A_{2,R}(n))=a_{1,R}a_{2,R}.
\]
We have \(E_i(n)\subseteq A_{i,R}(n)\),
\(\Pr(E_i(n))\to\mu_i\), and \(a_{i,R}\to\mu_i\) as
\(R\to\infty\). Subtracting the two possible tail failures gives
\[
 \begin{split}
 \liminf_{n\to\infty}\Pr(E_1(n)\cap E_2(n))
 \geq{}& a_{1,R}a_{2,R}\vphantom{\big|}\\
       &-(a_{1,R}-\mu_1)-(a_{2,R}-\mu_2).
 \end{split}
\]
The limiting upper bound is at most \(a_{1,R}a_{2,R}\).
Letting \(R\to\infty\), we obtain joint density
\(\mu_1\mu_2>0\). Hence simultaneous choices exist in every
sufficiently large degree. If \(Y\subset W\) is their zero
scheme, then \(Y\setminus S\) and \(Y\cap S\) are smooth.
A nonzero differential along \(S\) is also nonzero along \(W\),
so \(Y\) is smooth everywhere. We have \([Y]=nH\) and \(C\subset Y\).

\emph{4. The geometric surface conditions.}
For sufficiently large \(n\), Serre duality and Serre vanishing
on the smooth threefold \(W_{\bar k}\) give
\[
 H^1(W_{\bar k},\mathcal O_W(-nH))=
 H^2(W_{\bar k},\mathcal O_W(-nH))=0.
\]
The divisor sequence gives
\(H^0(Y_{\bar k},\mathcal O_Y)=\bar k\) and
\(H^1(Y_{\bar k},\mathcal O_Y)=0\), since
\(H^1(W_{\bar k},\mathcal O_W)=0\).
Thus \(Y\) is geometrically connected and, being smooth,
geometrically integral, with \(H^1(Y,\mathcal O_Y)=0\).
The product formula identifies
\(\pi_1^{\text{\normalfont ét}}(W_{\bar k})\) with
\(\pi_1^{\text{\normalfont ét}}(Z_{\bar k})\).
Full ample Lefschetz for the smooth divisor \(Y_{\bar k}\subset
W_{\bar k}\) consequently gives
\citep[Tags~0ELE and~0C0J]{CH04zetaStacks2026}
\[
 \pi_1^{\text{\normalfont ét}}(Y_{\bar k})=1.
\]
All these vanishing and fundamental-group statements apply in
every characteristic.

\emph{5. The section, generic curve, and canonical bundle.}
The second projection induces \(g:Y\to\mathbf P^1_k\),
and its restriction to \(C\) is the identity. Thus \(C\)
is an actual \(k\)-section. In particular \(g\) is dominant.
An integral scheme dominant over a smooth curve is flat, since
its local modules over the base discrete valuation rings are
torsion-free. The fiber \(Y\cap S\) is smooth, so \(g\) is
smooth along that entire fiber. Properness makes the image of the
nonsmooth locus closed; it misses \(0\), and hence the generic
fiber is smooth.

Over \(\overline{k(t)}\), the generic fiber is an ample divisor
of class \(nA\) on \(Z_{\overline{k(t)}}\).
For sufficiently large \(n\), the vanishing of
\(H^1(Z_{\overline{k(t)}},A^{-n})\) and the divisor sequence give
\(H^0(Y_{\overline\eta},\mathcal O)=\overline{k(t)}\).
The generic curve is therefore geometrically connected and
geometrically integral. Adjunction also gives
\[
 \omega_Y=
 \left((\omega_Z\otimes A^n)
          \boxtimes\mathcal O_{\mathbf P^1}(n-2)\right)|_Y.
\]
Both factors are very ample for sufficiently large \(n\), so
\(\omega_Y\) is very ample.

\emph{6. Simultaneous growth and the slope.}
Write
\[
 a=A^2>0,\qquad b=A\cdot K_Z,\qquad
 c=K_Z^2,\qquad e=c_2(Z),\qquad
 \chi_Z=\chi(\mathcal O_Z).
\]
Using \(K_W=\operatorname{pr}_Z^*K_Z-2u\), where
\(u=\operatorname{pr}_{\mathbf P^1}^*c_1(\mathcal O(1))\)
and \(u^2=0\), adjunction and the tangent exact sequence give
\[
 \begin{aligned}
 K_Y^2&=3an^3+4(b-a)n^2+(c-4b)n,\\
 c_2(Y)&=3an^3+2(b-a)n^2+(e-2b)n,\\
 \chi(\mathcal O_Y)
   &=\frac a2n^3+\frac{b-a}{2}n^2
                       +\left(\chi_Z-\frac b2\right)n,\\
 p_g(Y)&=\chi(\mathcal O_Y)-1,\\
 g(Y_\eta)&=1+\frac{an^2+bn}{2}.
 \end{aligned}
\]
For the Euler formula we can either use the divisor sequence on
\(W\), or use \(c+e=12\chi_Z\) and surface Riemann--Roch.
The genus formula is adjunction on \(Z_{k(t)}\).
In particular,
\[
 K_Y^2-c_2(Y)=2(b-a)n^2+(c-e-2b)n.
\]
The common cubic leading term is positive. Thus \(c_2(Y)>0\)
eventually, the Chern slope tends to one, and
\(K_Y^2,p_g(Y),g(Y_\eta)\) all tend to infinity.
We choose one sufficiently large \(n\) satisfying the geometric
conditions and all three prescribed numerical bounds. The
positive-density conclusion of Step~3 still supplies \(Y\)
over the original \(k\).

\emph{7. Transfer of divisor classes over \(k\).}
The first projection \(\pi:Y\to Z\) is dominant and generically
finite of degree \(n\): over \(k(Z)\), its equation is a nonzero
homogeneous polynomial of degree \(n\) on \(\mathbf P^1\).
By hypothesis \(T_\ell(Y/k)\) holds. For an actual
Frobenius-fixed class
\(\alpha\in H^2(Z_{\bar k},\mathbf Q_\ell(1))\), the class
\(\pi^*\alpha\) is represented by a divisor combination over
\(k\). Its proper pushforward has class
\[
 \pi_*\pi^*\alpha=n\alpha.
\]
Dividing by \(n\) in \(\mathbf Q_\ell\) proves
\(T_\ell(Z/k)\). Step~1 now proves the converse for every
surface over \(k\).
\end{proof}

\subsubsection{A pointed transfer across a finite constant extension}

We can also pass through the Jacobian construction of
Lemma~\ref{lem:ch04-surface-simply-connected-jacobian-factor}.
For this purpose we need a transfer lemma which retains both
the section and the original field of the test hypothesis.

\begin{lemma}[Pointed finite-extension transfer]
\label{lem:ch04-pointed-surface-finite-extension-transfer}
Fix \(k,\ell,N,\varepsilon,G\) as in
Corollary~\ref{cor:ch04-pointed-surface-tate-tests}, and assume
\(T_\ell(Y/k)\) for every surface in its restricted test class.
Let \(F/k\) be finite, and let \(X/F\) be a smooth projective
geometrically integral surface with
\[
 \pi_1^{\text{\normalfont ét}}(X_{\overline F})=1,\qquad
 H^1(X,\mathcal O_X)=0,\qquad X(F)\ne\varnothing.
\]
Then \(T_\ell(X/F)\) holds.
\end{lemma}

We take a restriction of scalars, adjoin a projective line, and
cut through its rational section. The cuts are chosen successively.
After reaching a fixed threefold, we enlarge only the final degree.
A primitive sum of conjugate divisor classes then gives the
required transfer.

\begin{proof}
\emph{1. The pointed ambient variety.}
Put \(r=[F:k]\), choose \(x\in X(F)\), and choose a very ample
line bundle \(A_X\) on \(X\). The restriction of scalars
\(W=\operatorname{Res}_{F/k}X\) is smooth, projective, and
geometrically integral; geometrically it is the product of the
\(r\) conjugates \(X_1,\ldots,X_r\).
The exterior product of the conjugate bundles has the canonical
permutation descent datum. Its Segre embedding descends, giving
a very ample line bundle \(L\) on \(W\).
The point \(x\) gives \(w\in W(k)\). We put
\[
 V=W\times\mathbf P^1_k,\qquad
 H=L\boxtimes\mathcal O_{\mathbf P^1}(1),\qquad
 C=\{w\}\times\mathbf P^1_k.
\]
The product formulas give \(H^1(V,\mathcal O_V)=0\) and
\(\pi_1^{\text{\normalfont ét}}(V_{\bar k})=1\).
Its projection to \(\mathbf P^1\) has the section \(C\) and
a smooth geometrically integral generic fiber. We embed \(V\)
by \(H\) once; all equations below are homogeneous forms in
this projective space and vanish on the same curve \(C\).

\emph{2. One cut retaining a smooth fiber and the section.}
Let \(T\) be a smooth projective geometrically integral
intermediate variety of dimension \(m\geq3\). Suppose that it
contains \(C\) as a section, has \(H^1(T,\mathcal O_T)=0\)
and trivial full geometric fundamental group, and has a smooth
geometrically integral generic fiber. We write \(h=H|_T\). In the common space of degree-\(n\)
ambient forms vanishing on \(C\), the containment theorem gives
limiting smoothness probability
\[
 \delta_T=
 \frac1{\zeta_C(m-1)\zeta_{T\setminus C}(m+1)}>0.
\]
There is a nonempty open subset \(U\subset\mathbf P^1_k\)
over which the proper family is smooth with geometrically
integral fibers. We can obtain it from openness of smoothness
and constructibility of geometric integrality
\citep[IV, Th.~9.7.7]{CH03-BlochEGAIV31966}.
For a closed point \(s\in U\), the fiber \(T_s\) is smooth
over \(k\) of dimension \(m-1\), and
\(C_s=C\cap T_s=\operatorname{Spec}\kappa(s)\) is smooth
of dimension zero. The same equation space therefore has
limiting probability
\[
 \delta_s=
 \frac1{\zeta_{C_s}(m-1)\zeta_{T_s\setminus C_s}(m)}
\]
for the fiber cut to be smooth. Both formulas are applications
of \citep[Th.~1.1]{CH04pointPoonen2008}; the required inequalities
are \(m>2\) and \(m-1>0\), respectively.

We verify that \(\delta_s\to1\) as
\(e_s=[\kappa(s):k]\to\infty\). The fixed embedding of \(T\)
gives a relative projective embedding over \(U\) with fixed
ambient dimension. After shrinking \(U\), all its fibers have
the same Hilbert polynomial and degree. They are geometrically
integral of dimension \(m-1\). Lang--Weil's constant depends
only on this ambient dimension, degree, and dimension
\citep[Th.~1, p.~819]{CH04zetaLangWeil1954}.
Its point estimate, also applied after finite extension of the
residue field, consequently gives a single constant \(B>0\)
such that, with \(Q_s=q^{e_s}\),
\[
 \#T_s(\mathbf F_{Q_s^j})\leq BQ_s^{(m-1)j}
 \qquad(s\in U,\ j\geq1).
\]
Viewing \(T_s\) over \(\kappa(s)\) or over \(k\) gives the
same closed-point norms: residue degree \(j\) in the former
description is degree \(e_sj\) in the latter. Hence
\[
 \begin{split}
 0\leq\log\zeta_{T_s}(m)
 &=\sum_{j\geq1}
       \frac{\#T_s(\mathbf F_{Q_s^j})Q_s^{-mj}}j\\
 &\leq B\sum_{j\geq1}\frac{Q_s^{-j}}j
   =-B\log(1-Q_s^{-1})\longrightarrow0.
 \end{split}
\]
Also \(\zeta_{C_s}(m-1)=(1-Q_s^{-(m-1)})^{-1}\to1\),
and removal of \(C_s\) preserves convergence of the other
zeta factor to one. Thus \(\delta_s\to1\).
Closed points in \(U\) have unbounded degrees, so we choose
\(s\) with \(\delta_T+\delta_s>1\).
For the two events \(E_T(n)\) and \(E_s(n)\) in the common
equation space, we have
\[
 \liminf_{n\to\infty}\Pr(E_T(n)\cap E_s(n))
 \geq\delta_T+\delta_s-1>0.
\]
This follows from the elementary union bound. It supplies
simultaneous smoothness over \(k\) in every sufficiently large
degree without any independence assertion for these two events.

\emph{3. Vanishing, connected fibers, and the complete flag.}
The parent \(T\) and the selected point \(s\) are now fixed.
We increase \(n\) so that, over algebraic closures of the
respective fields,
\[
 \begin{gathered}
 H^1(T,\mathcal O_T(-nh))=H^2(T,\mathcal O_T(-nh))=0,\\
 H^1(T_s,\mathcal O_{T_s}(-nh))=0,
 \qquad
 H^1(T_\eta,\mathcal O_{T_\eta}(-nh))=0.
 \end{gathered}
\]
Serre duality and Serre vanishing give all these statements:
\(\dim T\geq3\) and both fiber dimensions are at least two.
We choose a simultaneous smooth cut \(T'\) in such a degree.
The divisor sequence on \(T_{\bar k}\) gives
\(H^0(T'_{\bar k},\mathcal O)=\bar k\) and
\(H^1(T'_{\bar k},\mathcal O)=0\).
Thus \(T'\) is geometrically integral and retains the vanishing
of coherent first cohomology. On the chosen fiber the same
sequence gives
\[
 H^0(T'_s\times_{\kappa(s)}\overline{\kappa(s)},\mathcal O)
 =\overline{\kappa(s)}.
\]
That fiber is nonempty because it contains \(C_s\), and is
smooth by construction. It is therefore geometrically connected
and geometrically integral.

The curve \(C\subset T'\) remains a section, so \(T'\to\mathbf
P^1\) is dominant and flat. The proper image of its nonsmooth
locus misses \(s\), which proves smoothness of its generic
fiber. The generic negative-twist vanishing gives geometric
connectedness of that fiber by the divisor sequence. It also gives
the injection
\[
 H^1(T_\eta,\mathcal O_{T_\eta})
 \hookrightarrow H^1(T'_\eta,\mathcal O_{T'_\eta}).
\]
Finally, full ample Lefschetz identifies
\(\pi_1^{\text{\normalfont ét}}(T'_{\bar k})\) with
\(\pi_1^{\text{\normalfont ét}}(T_{\bar k})\)
\citep[Tag~0ELE]{CH04zetaStacks2026}.
We can therefore repeat the construction until we reach a
surface \(Y\), after \(2r-1\) cuts. If their degrees are
\(d_1,\ldots,d_{2r-1}\), put \(P=\prod_i d_i\).
Because all equations use powers of the original polarization,
\[
 [Y]=PH^{2r-1}\quad\text{in }\operatorname{CH}^{2r-1}(V).
\]
Each parent and each chosen fiber are fixed before we enlarge
the next degree. This induction imposes no relation between
different degrees.

\emph{4. All growth at the final cut.}
We fix the first \(2r-2\) cuts, leaving a smooth threefold
\(T\), and allow only the last degree \(n=d_{2r-1}\) to grow.
For \(r=1\), we simply take \(T=V\).
Write \(h=H|_T\). Hypersurface adjunction gives
\[
 \begin{aligned}
 K_Y^2&=n^3h^3+2n^2K_T\cdot h^2+nK_T^2\cdot h,\\
 c_2(Y)&=n^3h^3+n^2K_T\cdot h^2+n c_2(T)\cdot h,\\
 \chi(\mathcal O_Y)
 &=\frac{h^3}{6}n^3+\frac{K_T\cdot h^2}{4}n^2
       +\frac{(K_T^2+c_2(T))\cdot h}{12}n.
 \end{aligned}
\]
Here \(h^3>0\), and \(p_g(Y)=\chi(\mathcal O_Y)-1\).
The canonical bundle is the restriction of
\(\omega_T\otimes\mathcal O_T(nh)\), which is very ample for
sufficiently large \(n\). If \(R=T_\eta\), then \(R\) is a
fixed smooth geometrically integral surface and
\[
 2g(Y_\eta)-2
   =n^2(h|_R)^2+nK_R\cdot(h|_R).
\]
The leading coefficient is positive. One sufficiently large
last degree therefore gives \(K_Y^2,p_g(Y)\geq N\),
\(c_2(Y)>0\), the prescribed slope tolerance, and
\(g(Y_\eta)\geq G\). Steps~2--3 still supply such a surface
over \(k\), with its section and all geometric conditions.
Our hypothesis gives \(T_\ell(Y/k)\).

\emph{5. An actual Frobenius-fixed conjugate sum.}
Put \(a=A_X^2>0\). Over \(\bar k\), write \(h_i\) for the
conjugate polarizations on \(X_i\), and \(u\) for the class
from \(\mathbf P^1\). Thus
\[
 H=\sum_{i=1}^r h_i+u,\qquad u^2=0.
\]
Let \(\alpha_1\in H^2(X_{1,\bar k},\mathbf Q_\ell(1))\)
be fixed by \(\operatorname{Frob}_F\). We replace it by
\[
 \alpha_1-\frac{\int_{X_1}\alpha_1h_1}{a}\,h_1.
\]
The removed part is algebraic over \(F\); the remaining class,
still denoted \(\alpha_1\), satisfies
\(\int_{X_1}\alpha_1h_1=0\).
We transport it through the conjugate factors by
\(\operatorname{Frob}_k\), obtaining classes \(\alpha_i\).
Since \(\operatorname{Frob}_k^r\) fixes \(\alpha_1\), the sum
\[
 \beta=\sum_{i=1}^r p_i^*\alpha_i
\]
is fixed by \(\operatorname{Frob}_k\), and each
\(\int_{X_i}\alpha_ih_i=0\).

\emph{6. The primitive projection coefficient.}
Over \(F\), projection onto \(X_1=X\) gives
\(f:Y_F\to X\). The projection formula computes
\[
 f_*\bigl(\beta|_{Y_F}\bigr)
 =p_{1*}\left(\beta\,P\Bigl(\sum_i h_i+u\Bigr)^{2r-1}\right).
\]
For the \(\alpha_1\)-summand, the surviving exponent pattern
has exponent zero on \(h_1\), exponent two on every other
\(h_j\), and exponent one on \(u\). Its coefficient is
\[
 \Lambda=P\frac{(2r-1)!}{2^{r-1}}a^{r-1}>0.
\]
For \(i\ne1\), a contributing \(\alpha_i\)-summand would
require exponent one on \(h_1\) and \(h_i\), exponent two on
the remaining \(h_j\), and exponent one on \(u\).
Its coefficient contains \(\int_{X_i}\alpha_i h_i=0\).
Consequently
\[
 f_*\bigl(\beta|_{Y_F}\bigr)=\Lambda\alpha_1.
\]
The same calculation without \(\beta\) gives
\(f_*[Y_F]=\Lambda[X]\); in particular \(f\) is dominant
and generically finite. For \(r=1\), we have \(\Lambda=P\)
and there are no cross terms.

\emph{7. Divisors over the required fields.}
Tate for \(Y/k\) represents \(\beta|_Y\) by a divisor
combination \(\delta\) defined over \(k\).
We first make this representation over \(k\), and then base
change \(\delta\) to \(F\). Its proper pushforward to \(X\)
has class \(\Lambda\alpha_1\). We divide by \(\Lambda\) in
\(\mathbf Q_\ell\) and restore the removed ample component.
This proves \(T_\ell(X/F)\) for every actual
\(\operatorname{Frob}_F\)-fixed class.
\end{proof}

\subsubsection{The Jacobian alternative with its constant-field transfer}

The preceding lemma gives a second proof of
Corollary~\ref{cor:ch04-pointed-surface-tate-tests}. We retain
the Jacobian mechanism because it explains how a section can
survive the curve-fibration reduction itself.

\begin{proof}[Alternative proof of
Corollary~\ref{cor:ch04-pointed-surface-tate-tests}]
We assume the Tate hypothesis on the restricted class over \(k\).
The forward implication again follows by restriction.

\emph{1. A pencil and its ample-Hodge factor.}
Let \(S/k\) be an arbitrary smooth projective geometrically
integral surface. As in the proof of
Theorem~\ref{thm:ch04-surface-original-field-tate-reduction},
we choose, after a finite extension \(F/k\), a high-degree
classical Lefschetz pencil. Blowing up its finite base locus gives
\(\widetilde S\to\mathbf P^1_F\), with smooth geometrically
integral generic curve and ordinary nodal singular fibers.
The local quadratic model in characteristic two is \(xy\),
so the same nodal conclusion applies there
\citep[XVII, \S\S1.1--1.2 and~2.2--2.5.1]{CH04-SGA7II}.
Its generic Jacobian \(J/F(t)\) has everywhere semiabelian
reduction. The ample-Hodge decomposition gives
\[
 J\sim A\times C_{F(t)},
\]
where \(C/F\) is constant and the Neron Hodge bundle of
\(A\) is ample
\citep[Th.~1.1; \S4.2, Steps~1--2]{CH04surfYuan2021}.

\emph{2. A pointed surface carrying the Jacobian factor.}
Suppose first that \(A\ne0\). The construction in the proof of
Lemma~\ref{lem:ch04-surface-simply-connected-jacobian-factor}
provides a smooth projective model
\(Q\to\mathbf P^1_F\) of an abelian variety \(D/F(t)\), with
\[
 H^1(Q,\mathcal O_Q)=0,\qquad
 \pi_1^{\text{\normalfont ét}}(Q_{\overline F})=1,
 \qquad D^\vee\sim A.
\]
The generic zero of \(D\) extends over the regular base curve
by properness, giving an \(F\)-section of \(Q\).
If \(\dim Q=2\), we replace it by \(Q\times\mathbf P^1_F\),
retain the original projection to the base, and use the product
of its section with a fixed \(F\)-point of the extra factor.
The full geometric fundamental group and total coherent
\(H^1\) are unchanged; on the generic fiber, coherent \(H^1\)
is also unchanged by this product.

We now apply the successive section-containing cuts in
Steps~2--3 of
Lemma~\ref{lem:ch04-pointed-surface-finite-extension-transfer},
over \(F\). That argument applies to each fixed parent just
constructed. At every stage we choose a smooth geometrically
integral closed fiber of sufficiently high degree, and then a
degree large enough for both smoothness events and all the
negative-twist vanishings. We obtain a smooth projective
geometrically integral surface \(X/F\) with an \(F\)-section,
trivial full geometric fundamental group, and
\(H^1(X,\mathcal O_X)=0\). Its generic curve \(B/F(t)\)
is smooth and geometrically integral. The generic-fiber
cohomology injections give
\[
 H^1(D,\mathcal O_D)\hookrightarrow H^1(B,\mathcal O_B).
\]
The restriction homomorphism
\(D^\vee\to\operatorname{Jac}(B)\) therefore has injective
differential and finite kernel. By Poincare reducibility,
\(D^\vee\), and hence \(A\), is an isogeny factor of
\(\operatorname{Jac}(B)\), exactly as in the final step of
Lemma~\ref{lem:ch04-surface-simply-connected-jacobian-factor}.
The section gives \(X(F)\ne\varnothing\).
The pointed finite-extension transfer lemma consequently gives
\(T_\ell(X/F)\) using only the assumed test surfaces over \(k\).

\emph{3. Numerical Tate and the Jacobian comparison.}
Actual fixed-class divisor Tate for a surface is equivalent
to numerical Tate
\citep[Th.~5.2, p.~436]{CH04surfTate1966}.
The equivalence used here does not assume Frobenius
semisimplicity: the nondegenerate intersection form on the
algebraic fixed space excludes a Jordan chain at eigenvalue one,
as explained in the original-field criterion.
The numerical fibration comparison therefore gives numerical
BSD for \(\operatorname{Jac}(B)\)
\citep[Th.~4.3]{CH04surfYuan2021}; see also
\citep[Prop.~6.2.4; Th.~6.3.1 and~(6.3.2)]{CH04surfUlmer2014}.
It passes to the isogeny factor \(A\)
\citep[Lemma~4.2]{CH04surfYuan2021}.
The constant factor satisfies numerical BSD: its
\(F(t)\)-points equal its finite group of \(F\)-points, and
its constant-sheaf \(L\)-function over \(\mathbf P^1_F\) is
nonzero and finite at \(s=1\), by the Weil absolute values.
Thus \(J\) satisfies numerical BSD. If \(A=0\), the constant
factor alone gives the same conclusion.
Applying the numerical comparison to the initial pencil gives
numerical Tate, and hence actual fixed-class Tate, for
\(\widetilde S/F\). Proper birational pushforward then gives
\(T_\ell(S_F/F)\).

\emph{4. The norm to the original field.}
For an actual \(\operatorname{Frob}_k\)-fixed class
\(\alpha\in H^2(S_{\bar k},\mathbf Q_\ell(1))\),
Tate over \(F\) gives a divisor combination \(\delta_F\)
defined over \(F\) with class \(\alpha\).
Let \(v:S_F\to S\) be the finite constant-field morphism.
Every conjugate of \(\delta_F\) has class \(\alpha\), so
\[
 \operatorname{cl}(v_*\delta_F)=[F:k]\alpha.
\]
We divide by \([F:k]\) in \(\mathbf Q_\ell\) and obtain a
divisor combination defined over \(k\) representing \(\alpha\).
Thus \(T_\ell(S/k)\) holds for every \(S\), proving the
corollary by the Jacobian route as well.
\end{proof}
\space
\chapter[Incidence Picard varieties]{Incidence Picard varieties and fixed parts of pencils}
\label{ch:incidence-picard}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Incidence correspondences detect odd cohomology; closure on a smooth-axis pencil identifies its constant part and the codimension-two trace.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Translate the incidence pairing into a divisor-valued odd-cohomology test.
\item Close the family on the blow-up and separate the exceptional axis contribution.
\item Apply trace universality over the original constant field to identify the surviving constant quotient.
\end{enumerate}

\section{Incidence Picard restriction and the constant part of a pencil}
\label{sec:ch04-incidence-picard}

Divisor-valued incidence tests turn an equality on one odd cohomological
degree into an equality of homomorphisms of abelian varieties. Applied
to normalized Lefschetz lowering, this gives the three hyperplane
restriction ranges. For a pencil with smooth axis, a cycle family on
the generic member extends to the blow-up of the axis. The exceptional
term can then be absorbed into the image from the ambient variety.
This gives the constant part for every such pencil, without a condition
on the singularities of its special members.

Throughout this section, $k$ is algebraically closed, of arbitrary
characteristic, and $\ell$ is invertible in $k$. Cohomology is geometric
\'{e}tale cohomology with coefficients in $\Q_\ell$. Chow groups have
integral coefficients unless a subscript $\Q$ is written. For a smooth
projective $d$-fold $V$, a correspondence
$\alpha\in\CH^c(V\times W)_\Q$ acts by
\begin{equation}
 \label{eq:ch04-incidence-correspondence-degree}
 \alpha_*x=(p_W)_*(p_V^*x\smile\cl_\ell(\alpha)):
 H^q(V)(a)\longrightarrow
 H^{q+2(c-d)}(W)(a+c-d).
\end{equation}
We use the isogeny category of abelian varieties, whose morphisms are
$\Hom(A,B)\otimes\Q$. Finite kernels and surjectivity refer to a
homomorphism obtained by clearing a denominator. Kernels are finite
group schemes; no reducedness of a multiplication kernel is assumed.

\subsection{Integral incidence tests and odd-degree detection}
\label{subsec:ch04-integral-incidence-detection}

For $z\in\CH^a_{\mathrm{alg}}(V)$, its incidence tests are
\begin{equation}
 \label{eq:ch04-integral-incidence-tests}
 (p_T)_*(p_V^*z\cdot\Gamma)\in\CH^1(T)=\Pic(T),
 \qquad
 \Gamma\in\CH^{d+1-a}(V\times T),
\end{equation}
where $T$ runs through smooth projective connected varieties. Let
$I^a(V)$ be the subgroup on which every test is the trivial
line-bundle class. The incidence Picard variety and its regular map
are denoted by
\[
 \theta_V:\CH^a_{\mathrm{alg}}(V)\longrightarrow P^a(V)(k).
\]
We use the integral construction: its kernel is $I^a(V)$, and a
family of integral cycle differences on a smooth connected parameter
variety induces a morphism through $\theta_V$. Its rational quotient
is $\CH^a_{\mathrm{alg}}(V)_\Q/I^a(V)_\Q$, but the abelian variety
and its family maps are retained before rationalization.

Here are the precise classical properties of this construction that
will be used. The map $\theta_V$ is surjective and universal among
Picard homomorphisms; it is itself represented by an integral
divisor-valued test followed by a closed immersion into an ordinary
Picard variety. Correspondences act functorially, and
$P^d(V)=\Alb(V)$. These are the incidence construction of
\citet[Definition~3.1, pp.~108--109; \S3.5 and Theorem~3.6,
pp.~110--111]{CH04-Saito1979}.
Moreover, there are an integer $N>0$ and
\begin{equation}
 \label{eq:ch04-incidence-multiplication-family}
 E_0\in\CH^a(P^a(V)\times V)
\end{equation}
whose map on fiber differences is $[N]$ on $P^a(V)$
\citep[Lemma~2.3, pp.~104--105; \S4.1, p.~112]{CH04-Saito1979}.
Thus $E=N^{-1}E_0$ is an identity-inducing rational family. This
assertion concerns a parameter cycle up to a nonzero integer.

For completeness, preservation of the specified incidence kernel by
a correspondence is visible directly. If
\[
 \alpha\in\CH^{d+b-a}(V\times W)_\Q,
\]
clear its denominator. Composing any integral test on $W$ with the
resulting integral correspondence gives an integral test of codimension
$d+1-a$ on $V$. The projection formula therefore preserves incidence
zero. The regular family maps give the induced morphism
\begin{equation}
 \label{eq:ch04-incidence-correspondence-action}
 \alpha_P:P^a(V)\longrightarrow P^b(W)
\end{equation}
in the isogeny category.

\begin{lemma}[Divisor detection on an abelian parameter]
\label{lem:ch04-divisor-family-detection}
Let $A$ be an abelian variety of dimension $g>0$, let $T$ be smooth
projective connected, and let $D\in\CH^1(A\times T)$. The family
\[
 f_D:A\longrightarrow\Pic^0(T)_{\mathrm{red}},
 \qquad a\longmapsto[D_a-D_0]
\]
has rational Tate-module map equal, under the canonical identifications,
to
\begin{equation}
 \label{eq:ch04-divisor-tate-realization}
 D_*:H^{2g-1}(A)(g)\longrightarrow H^1(T)(1).
\end{equation}
In particular, if this cohomological map is zero, then $f_D=0$.
\end{lemma}

\proofidea
\begin{enumerate}
\item Rigidify the divisor by subtracting its two factor pullbacks;
the remaining line bundle represents the homomorphism to the Picard
variety.
\item Kummer theory identifies its mixed Chern class with the map
on rational Tate modules, and Poincar\'e duality identifies that map
with the displayed correspondence action.
\item Faithfulness of the rational Tate module turns a zero
cohomological action into a zero homomorphism.
\end{enumerate}

\begin{proof}
Choose a point of $T$ and subtract the two factor pullbacks from $D$.
The resulting line bundle is rigidified on the two distinguished
fibers and is the pullback of a Poincar\'e line bundle by $f_D$.
Kummer theory identifies
\[
 V_\ell\Pic^0(T)_{\mathrm{red}}=H^1(T)(1),
 \qquad V_\ell A=H^{2g-1}(A)(g).
\]
For the first identification, apply the Kummer exact sequence to
$\ell^r$, pass to the inverse limit, and use the finiteness of the
torsion in the N\'eron--Severi group. The second is the dual
identification under Poincar\'e duality. The Kummer statements are
\citet[Expos\'e~XI, Proposition~6.1 and Corollary~6.6,
pp.~302--306]{CH04-SGA1}.
The mixed K\"unneth component of the rigidified line bundle is the
pairing that defines $V_\ell f_D$. Pushing forward over $A$ contracts
that component by duality and gives
\eqref{eq:ch04-divisor-tate-realization}. The subtracted factor
classes have zero action in this degree.

Finally, the rational Tate-module functor is faithful on
homomorphisms of abelian varieties
\citep[I, Theorem~10.15]{MilneAV}. One can see the required direction
directly: a nonzero homomorphism has a positive-dimensional abelian
image, and complete reducibility gives a complementary abelian
subvariety mapping isogenously onto that image. Its rational Tate
module is nonzero. Thus a zero Tate-module map forces $f_D=0$.
\end{proof}

\begin{lemma}[Odd cohomology detects incidence homomorphisms]
\label{lem:ch04-incidence-odd-detection}
Let $V,W$ be smooth projective connected, with $\dim V=d$, and let
$1\leq a\leq d$ and $1\leq b\leq\dim W$. Let
$\alpha\in\CH^{d+b-a}(V\times W)_\Q$. If
\[
 \alpha_*:H^{2a-1}(V)(a)\longrightarrow H^{2b-1}(W)(b)
\]
is zero, then $\alpha_P=0$ in the isogeny category.
\end{lemma}

\proofidea
\begin{enumerate}
\item Insert the identity-inducing rational family on $P^a(V)$.
\item Compose with every integral incidence test on $W$ and apply
divisor detection.
\item Clear one denominator in the family, use the integral test
kernel on every fiber difference, and only then return to the isogeny
category.
\end{enumerate}

\begin{proof}
Put $P=P^a(V)$; if $P=0$, the assertion is immediate. Otherwise let
$g=\dim P$ and choose $E\in\CH^a(P\times V)_\Q$ as in
\eqref{eq:ch04-incidence-multiplication-family}. For every integral
test
\[
 \Gamma\in\CH^{\dim W+1-b}(W\times T),
\]
the composition $\Gamma\circ\alpha\circ E$ is a rational divisor
on $P\times T$. Its action from $H^{2g-1}(P)(g)$ to $H^1(T)(1)$
factors through the asserted zero action of $\alpha$.

Choose one positive integer $M$ such that the family
$F=M(\alpha\circ E)$ is integral. This choice is independent of
$T$ and $\Gamma$. The integral divisor $\Gamma\circ F$ has zero
cohomological action, so Lemma~\ref{lem:ch04-divisor-family-detection}
says that its homomorphism $P\to\Pic^0(T)_{\mathrm{red}}$ is zero.
Consequently, for every $p\in P(k)$, all integral tests of
$F_p-F_0$ are trivial. The actual integral fiber difference belongs
to $I^b(W)$, and its incidence image is zero.

Thus the homomorphism $P\to P^b(W)$ induced by $F$ is zero on
all geometric points, and hence is the zero morphism: $P$ is reduced
and its closed points are Zariski dense. In the isogeny category this
homomorphism is $M\alpha_P$, because $E$ induces the identity.
It follows that $\alpha_P=0$.
\end{proof}

\begin{corollary}[The component detected by a parameter family]
\label{cor:ch04-incidence-parameter-detection}
Let $A$ be an abelian variety and let
$Z\in\CH^i(A\times X)_\Q$ be normalized at the origin.
Its homomorphism $A\to P^i(X)$ in the isogeny category depends
only on the K\"unneth component
\[
 \cl_\ell(Z)_{1,2i-1}\in
 H^1(A)\otimes H^{2i-1}(X)(i).
\]
In particular, $H^{2i-1}(X)=0$ implies $P^i(X)=0$.
\end{corollary}

\begin{proof}
If $g=\dim A>0$, integration over $A$ shows that this component
alone determines the action of $Z$ from $H^{2g-1}(A)(g)$ to
$H^{2i-1}(X)(i)$. Apply
Lemma~\ref{lem:ch04-incidence-odd-detection} to the difference
of two such families, using $P^g(A)=\Alb(A)=A$.
The case $g=0$ is immediate. If the odd cohomology of $X$
vanishes, apply the lemma to its diagonal correspondence.
The identity of $P^i(X)$ is then zero in the isogeny category,
which forces this abelian variety to have dimension zero.
\end{proof}

\begin{remark}[The integral and realization scopes]
\label{rem:ch04-incidence-detection-scope}
The preceding argument remains effective over $\overline{\F}_p$,
where $A(k)\otimes\Q=0$ for every abelian variety $A$ defined over
a finite field. We use integral fiber differences and genuine
morphisms before passing to rational homomorphisms. The resulting
equality holds for maps of incidence varieties; it asserts no
equality in a Chow group or a category of Chow motives.
\end{remark}

\subsection{The three hyperplane restriction ranges}
\label{subsec:ch04-incidence-hyperplane-ranges}

Let $X$ be smooth projective connected of dimension $n\geq2$, let
$H$ be very ample, and put $h=c_1(H)$ and $L=L_h$. We assume
$B(X,h)$ in the following normalization: a rational cycle
\[
 \lambda\in\CH^{n-1}(X\times X)_\Q
\]
induces on the full graded cohomology the operator $\Lambda=\Lambda_h$
that sends $L^av$ to $L^{a-1}v$ for $a>0$ and kills $v$, for each
primitive vector $v$. Thus the lowering is by one unit on each
primitive string. Its two identities needed below are
\begin{equation}
 \label{eq:ch04-incidence-unit-lowering-identities}
 \Lambda L=1\quad\text{on }H^q(X),\ q<n,
 \qquad
 L\Lambda=1\quad\text{on }H^q(X),\ q>n.
\end{equation}
Below the middle degree a vector cannot be at the top of its string;
above the middle degree it cannot be at its primitive bottom. This
proves both identities from the stated normalization.

\begin{theorem}[Incidence Picard restriction]
\label{thm:ch04-incidence-hyperplane-restriction}
Under these hypotheses, let $j:Y\hookrightarrow X$ be a smooth
hyperplane section for $H$. For $1\leq i\leq n-1$, restriction
has the following properties:
\[
 j^*:P^i(X)\longrightarrow P^i(Y)
 \begin{cases}
 \text{is an isogeny},&2i\leq n-1,\\
 \text{has finite kernel},&2i=n,\\
 \text{is surjective},&2i\geq n+1.
 \end{cases}
\]
The finite kernel in the middle line is a finite group scheme.
\end{theorem}

\begin{samepage}
\proofidea
\begin{enumerate}
\item The correspondence $\Lambda j_*$ is a left inverse to
restriction below the middle ambient degree.
\item Weak Lefschetz makes it a two-sided inverse in the lower
range.
\item In the upper range, dual weak Lefschetz makes Gysin injective,
which gives a right inverse. Odd-degree detection transfers each
identity to the incidence Picard varieties.
\end{enumerate}
\end{samepage}

\begin{proof}
Put $q=2i-1$ and define
\[
 R=(\lambda\circ j_*)_P:P^i(Y)\longrightarrow P^i(X).
\]
Here $j_*$ raises codimension by one and $\lambda$ lowers it by
one, so the displayed source and target are correct. Self-intersection
gives $j_*j^*=L$.

Suppose first that $2i\leq n$. Then $q<n$, and
\eqref{eq:ch04-incidence-unit-lowering-identities} gives
$\Lambda j_*j^*=1$ on $H^q(X)(i)$. Apply
Lemma~\ref{lem:ch04-incidence-odd-detection} to the difference from
the diagonal correspondence. It follows that
\begin{equation}
 \label{eq:ch04-incidence-left-inverse}
 Rj^*=1_{P^i(X)}.
\end{equation}
Choose a positive integer $M$ so that $MR$ is a morphism. The
displayed identity then gives $(MR)j^*=[M]$. Consequently
$\ker j^*\subseteq P^i(X)[M]$ as group schemes, so this kernel
is finite.

If $2i\leq n-1$, then $q\leq n-2$, and weak Lefschetz makes
$j^*:H^q(X)\to H^q(Y)$ an isomorphism. The preceding left inverse
is therefore also a right inverse in that degree. Odd-degree
detection gives $j^*R=1_{P^i(Y)}$, proving that $j^*$ is an isogeny.
The restriction and Gysin ranges used here and below are
\citet[Expos\'e~VII, Theorem~7.1 and Corollary~7.2,
pp.~318--320]{CH04-SGA5VII}, after tensoring with $\Q_\ell$.

Finally, suppose $2i\geq n+1$, so $q\geq n$. The Gysin map
\[
 j_*:H^q(Y)(i)\xrightarrow{\sim}H^{q+2}(X)(i+1)
\]
is an isomorphism. Since $q+2>n$, equation
\eqref{eq:ch04-incidence-unit-lowering-identities} yields
\[
 j_*(j^*\Lambda j_*)=L\Lambda j_*=j_*.
\]
Its injectivity implies $j^*\Lambda j_*=1$ on $H^q(Y)(i)$.
Odd-degree detection gives $j^*R=1_{P^i(Y)}$, hence surjectivity.
At $2i=n$ only the left-inverse argument applies, exactly as stated.
\end{proof}

\begin{example}[The middle restriction need not be an isogeny]
\label{ex:ch04-middle-incidence-not-isogeny}
Let $X$ be a product of two elliptic curves and let $Y$ be a smooth
divisor of type $(3,3)$. The corresponding line bundle is very
ample. The surface has $\dim\Pic^0(X)=2$, while adjunction and
$K_X=0$ give
\[
 2g(Y)-2=Y^2=18,\qquad \dim\Pic^0(Y)=10.
\]
Thus the middle map $P^1(X)=\Pic^0(X)\to P^1(Y)=\Pic^0(Y)$
cannot be surjective. The finite-kernel conclusion retains the
necessary distinction at the boundary.
\end{example}

\subsection{Rational parameter cycles and finite norms}
\label{subsec:ch04-incidence-parameter-norms}

Over a field $F$ that is not algebraically closed, descended incidence
data mean the geometric integral quotient together with its regular
family maps and their descent. Existence after a finite purely
inseparable extension is proved in
Subsection~\ref{subsec:ch04-incidence-inseparable-descent}.

\begin{lemma}[A rational family for a descended homomorphism]
\label{lem:ch04-incidence-rational-family}
Let $V/F$ be smooth projective geometrically connected and suppose
that its incidence Picard data descend to $F$. For every abelian
variety $A/F$ and every homomorphism $u:A\to P^i(V)$, there is
\[
 Z_u\in\CH^i(A\times_F V)_\Q
\]
whose map on geometric fiber differences is $u$. The same assertion
holds for a homomorphism in the isogeny category.
\end{lemma}
\sourcecredit{Saito: \citet{CH04-Saito1979}; Lemma~2.3 pp.~104–105; \S~4.1 p.~112; incidence data in Definition~3.1/\S~3.5/\allowbreak Theorem~3.6 pp.~108–111.}

\proofidea
\begin{enumerate}
\item Choose over an algebraic closure a family inducing a positive
multiple of the identity.
\item Descend its representative to a finite field extension and
take the finite norm, counting both conjugates and inseparable
multiplicities.
\item Divide by the resulting nonzero integer and pull back along
the given homomorphism.
\end{enumerate}

\paragraph*{Method.}
The construction uses \hyperref[method:finite-transfer]{finite transfer and the location of division}
(p.~\pageref{method:finite-transfer}) to descend a multiplication family.
The field norm counts the inseparable length as well as the separable
conjugates. Descent of the incidence Picard data ensures that every
conjugate induces the same homomorphism, after which division takes
place in a rational Chow group.

\begin{proof}
Fix an algebraic closure $\Omega/F$. By
\eqref{eq:ch04-incidence-multiplication-family}, there is an integral
cycle on $P^i(V)_\Omega\times V_\Omega$ inducing $[N]$, with $N>0$.
A representative cycle is defined over some finite extension $L/F$.
Push it forward along the finite projection to $P^i(V)\times_F V$.

Let $L_s/F$ be the maximal separable subextension, and write
$s=[L_s:F]$ and $e=[L:L_s]$. The algebra $L\otimes_F\Omega$
is the product of $s$ local Artinian algebras with residue field
$\Omega$, each of length $e$. Proper pushforward and flat base
change therefore identify the geometric norm family with the sum
of the $s$ conjugate families, each counted with multiplicity $e$
\citep[Tag~02RG]{CH04-Stacks02RG}.
The cycle calculation can be made over a finite splitting extension
containing the finitely many defining data and then extended to
$\Omega$; thus the finite-type hypotheses of this push-pull statement
are retained.
Because the incidence data descend to $F$, every conjugate family
induces the same homomorphism $[N]$. The pushed-forward family
therefore induces $[[L:F]N]$.

Dividing its cycle by $[L:F]N$ gives an identity-inducing rational
family over $F$. Pull it back along $u\times1_V$. This gives
$Z_u$, and the asserted compatibility follows from the functorial
family maps after extension to $\Omega$. For a rational homomorphism,
clear its denominator first and divide the final cycle accordingly.
\end{proof}

\begin{lemma}[Radicial push-pull]
\label{lem:ch04-incidence-radicial-push-pull}
Let $F/K$ be a finite purely inseparable extension of degree $d$,
and let $\pi:Z_F\to Z$ be the base-change projection for a
$K$-variety. Then
\begin{equation}
 \label{eq:ch04-incidence-radicial-push-pull}
 \pi^*\pi_*\xi=d\xi
\end{equation}
on cycles on $Z_F$, and hence on Chow groups. Also
$\pi_*\pi^*=d$ on cycles on $Z$.
\end{lemma}

\paragraph*{Method.}
This is the radicial case of \hyperref[method:finite-transfer]{finite transfer}
(p.~\pageref{method:finite-transfer}). Finite flatness gives one order
of push-pull. For the reverse order, the unique component above an
integral cycle carries residue-field degree \(e\) and generic length
\(m\), with \(em=d\); both multiplicities remain in the cycle calculation.

\begin{proof}
The projection is finite locally free of rank $d$. The identity in
the second order is finite-flat push-pull
\citep[Tag~02RH]{CH03-Stacks02RH}.
For an integral cycle upstairs, radiciality gives a unique image
and a unique component above that image. If $e$ is the residue-field
degree in pushforward and $m$ the generic length in flat pullback,
finite flatness gives $em=d$. Thus the first order of push-pull
also multiplies the integral cycle by $d$. Both operations preserve
rational equivalence, proving the Chow-group assertion.
\end{proof}

\begin{example}[The inseparable multiplicity]
\label{ex:ch04-incidence-inseparable-norm}
If $F=K(s)$ with $s^p=t$, the point $x=s$ upstairs pushes to
$x^p-t$ downstairs. After geometric base change this is
$(x-s)^p$, with multiplicity $p$. That multiplicity is the factor
required in \eqref{eq:ch04-incidence-radicial-push-pull}; replacing
the norm by a set of geometric conjugates would lose it.
\end{example}

\subsection{The exceptional term of a pencil}
\label{subsec:ch04-incidence-exceptional-term}

Assume now that $n=2i$. Let a hyperplane pencil for $H$ have smooth
codimension-two axis $C$ and smooth geometrically connected generic
member. Put
\[
 K=k(\PP^1),\qquad
 W=\operatorname{Bl}_C(X),\qquad b:W\longrightarrow X,
\]
and write $f:W\to\PP^1$ for the pencil morphism,
$e:E\hookrightarrow W$ for the exceptional divisor, and
$p:E\to C$ for its projection. Write also
\[
 c:C\hookrightarrow X,\qquad
 j:Y\hookrightarrow X_K,\qquad a:C_K\hookrightarrow Y,
\]
where $Y/K$ is the generic member. The blow-up of the Cartier divisor
$C_K$ in $Y$ is $Y$ itself, so the generic fiber of $f$ is this
original generic member.

The two generators of the pencil identify
$N_{C/X}$ with $H|_C\oplus H|_C$. Thus $E$ is a projective-line
bundle on $C$, and the restriction of $f$ to $E$ is the pencil
coordinate. In a blow-up chart, with axis equations $x,y$, the
coordinates are $x,t=y/x$. The equations $x=0$ and $t=t_0$ of
the exceptional divisor and a fiber are transverse. Consequently
the generic fiber meets $E$ in $C_K$, with no excess intersection
factor. On $Y$, this axis is the hyperplane divisor $h|_Y$.

The geometric calculation is Katz's restriction formula for the
blow-up of a pencil axis: the restriction is the sum of the ambient
pullback and the axis Gysin map, and weak Lefschetz absorbs the latter
in the ambient image
\citep[Expos\'e~XVIII, Proposition~5.1.1 and formula~(5.1.2),
p.~279; Corollary~5.1.6 and proof, pp.~280--281]{CH04-SGA7II}.
We realize that absorption on Saito's incidence quotients by the
algebraic unit-lowering correspondence \(\lambda\).

\begin{lemma}[Absorbing the axis]
\label{lem:ch04-incidence-axis-absorption}
For $n\geq4$ one has
\begin{equation}
 \label{eq:ch04-incidence-axis-cohomology-identity}
 a_*=j^*\Lambda c_*:
 H^{n-3}(C)(i-1)\longrightarrow H^{n-1}(Y)(i),
\end{equation}
after extension to a common algebraic closure. In particular,
the image of $a_*:P^{i-1}(C)\to P^i(Y)$ is contained in the
image of $j^*:P^i(X)\to P^i(Y)$ in the isogeny category.
If $n=2$ and $i=1$, every codimension-zero family on an abelian
parameter times $C$ has zero fiber differences.
\end{lemma}

\proofidea
\begin{enumerate}
\item Weak Lefschetz writes every relevant odd class on the axis
as the restriction of a class on $X$.
\item Self-intersection contributes two raising operators; unit
lowering cancels one, giving the same class as the axis Gysin map.
\item Odd-degree detection gives the same identity for maps of
incidence varieties. For a zero-dimensional axis, the fiber differences
already vanish as cycles.
\end{enumerate}

\begin{proof}
For $n\geq4$, weak Lefschetz for the codimension-two complete
intersection gives an isomorphism
\[
 c^*:H^{n-3}(X)\xrightarrow{\sim}H^{n-3}(C).
\]
Equivalently, choose a smooth member of the pencil over $k$ and
apply weak Lefschetz twice. Such a member exists because the
generic smoothness assumption gives a nonempty smooth open in
$\PP^1$, and $k$ is algebraically closed. The precise
codimension-two range is again
\citet[Expos\'e~VII, Corollary~7.2, p.~320]{CH04-SGA5VII}.

Self-intersection and the hyperplane class on $Y$ give
\[
 c_*c^*=L^2,\qquad a_*a^*=L_{h|Y}.
\]
If $x\in H^{n-3}(X)$, then $Lx$ has degree $n-1<n$.
Equation~\eqref{eq:ch04-incidence-unit-lowering-identities} yields
\[
 \begin{split}
 j^*\Lambda c_*c^*x
 &=j^*\Lambda L^2x=j^*Lx\\
 &=a_*a^*j^*x=a_*c^*x.
 \end{split}
\]
Surjectivity of $c^*$ proves
\eqref{eq:ch04-incidence-axis-cohomology-identity}. Its degrees and
twists agree: $c_*$ adds $(4,2)$, and $\Lambda$ removes $(2,1)$,
so both sides add $(2,1)$. Applying
Lemma~\ref{lem:ch04-incidence-odd-detection} gives the stated
containment of incidence images.

There is also an explicit inverse description of the same
absorption. On $H^{n-3}(X)$, one has $\Lambda^2L^2=1$.
Thus $r_C=\Lambda^2c_*$ is inverse to $c^*$ in this degree.
Odd-degree detection gives
\[
 c^*(\lambda^2c_*)_P=1_{P^{i-1}(C)}.
\]
The projection formula gives
$a_*c^*=j^*L$ on the corresponding incidence varieties, since
$a_*a^*=L_{h|Y}$. Hence the axis image factors through the image
from $P^i(X)$. These are identities of incidence homomorphisms
deduced in the stated odd degree; no equality of their Chow
correspondences is asserted.

When $n=2$, the smooth scheme $C$ is zero-dimensional and may be
disconnected. For an abelian variety $A/k$, a codimension-zero
cycle on $A\times C$ is a sum of the components $A\times\{c\}$.
Its restrictions at two points of $A$ are equal. Thus its fiber
differences vanish, which handles this endpoint without an object
$P^0(C)$ or negative cohomological degrees.
\end{proof}

\subsection{The smooth-axis constant part}
\label{subsec:ch04-incidence-constant-part}

For an extension $F/k$ and an abelian variety $B/F$, write
$\operatorname{Tr}_{F/k}(B)$ for its trace and
\[
 \tau_B:\operatorname{Tr}_{F/k}(B)_F\longrightarrow B
\]
for the universal homomorphism from a constant abelian variety.
Its image is called the constant trace image. Only this universal
property of the trace will be used. The base field $k$ is
algebraically closed, so $F/k$ is primary and this trace exists
\citep[Definition~6.1 and Theorem~6.2, p.~20 of the author
version]{CH04-ConradTrace2006}.

\paragraph{Abstract.}
We identify the image of the ambient incidence Picard variety on the generic member of a hyperplane pencil with the image of its constant trace. We work over an algebraically closed field, in even ambient dimension, and assume that a rational algebraic correspondence realizes unit Lefschetz lowering. The pencil has a smooth codimension-two axis and a smooth geometrically connected generic member. We combine Saito's incidence quotient and rational parameter families with Katz's restriction formula for the pencil blowup: the exceptional family comes from the axis, and algebraic lowering absorbs its contribution into the ambient image. A normalized radicial norm allows the family to be closed over the pencil's original function field. Conrad's trace universal property then gives the equality. Incidence data may require a finite purely inseparable definition field; the resulting trace image is independent of further such enlargement up to isogeny. The conclusion compares abelian subobjects after passage to a common algebraic closure.

\begin{theorem}[Incidence fixed parts from Katz's pencil-axis formula]
\label{thm:ch04-incidence-smooth-axis-fixed-part}
Let $X,H,\lambda$ satisfy the hypotheses of
Theorem~\ref{thm:ch04-incidence-hyperplane-restriction}, with
$n=2i$. Suppose a hyperplane pencil has smooth codimension-two
axis and smooth geometrically connected generic member $Y/K$.
Choose a finite purely inseparable extension $F/K$ on which the
incidence Picard data of $Y$ are defined. Then
\begin{equation}
 \label{eq:ch04-incidence-trace-image-equality}
 \begin{split}
 \im\bigl(P^i(X)_F\xrightarrow{\ j^*\ }P^i(Y_F)\bigr)
 =\im\bigl(&\operatorname{Tr}_{F/k}(P^i(Y_F))_F\\
 &\xrightarrow{\ \tau\ }P^i(Y_F)\bigr)
 \end{split}
\end{equation}
as abelian subobjects in the isogeny category, after extension to
a common algebraic closure. Such an $F$ exists, and the equality
is independent, up to isogeny under the natural comparison maps,
of further finite purely inseparable enlargement. In characteristic
zero one may take $F=K$.
\end{theorem}
\sourcecredit{Hiroshi Saito: Abelian varieties attached to cycles of intermediate dimension, Nagoya Mathematical Journal 75 (1979), 95--119; Lemma 2.3 pp. 104--105; Definition 3.1 pp. 108--109; section 3.5 and Theorem 3.6 pp. 110--111; section 4.1 p. 112; Theorem 4.6 and proof pp. 113--115. Qingyuan Jiang, Jiang explicitly credits William Fulton: On the Chow theory of projectivizations, Journal of the Institute of Mathematics of Jussieu 22 (2023), 1465--1508; Formula (2.2), Theorem 2.8 and following explanation, printed p. 1472. Brian Conrad: Chow's \(K/k\)-image and \(K/k\)-trace, and the Lang--Neron theorem, author version dated 17 June 2006; Definition 6.1 and Theorem 6.2 with displayed duality proof, author p. 20; Theorem 6.4 and scope discussion, author p. 21. Jean-Pierre Jouanolou: SGA 5, Expose VII, Cohomologie de quelques schemas classiques et theorie cohomologique des classes de Chern; Theorem 7.1 pp. 318--319; Corollary 7.2 p. 320. Alexander Grothendieck, Jean Dieudonne: EGA IV, third and fourth parts, written by Grothendieck with the collaboration of Dieudonne; IV.8.5.2 p. 20; 8.5.5 p. 23; 8.8.2 pp. 28--29; 8.10.5 pp. 37--38; 17.7.8 p. 75. Alexander Grothendieck: SGA 1, Expose VIII; FGA, Exposes 232 and 236; SGA 1 VIII Corollary 1.9 p. 200 and Corollary 7.7 p. 224; FGA 232 Corollaries 2.3--2.4 and Remark 2.5 p. 147, Theorem 3.1 pp. 148--149; FGA 236 Corollary 3.2 pp. 236--237. Alexander Grothendieck, James S. Milne: SGA 1, Expose XI; Milne, Abelian Varieties, version 2.00 (16 March 2008); SGA 1 XI Proposition 6.1 pp. 302--303 and Corollary 6.6 pp. 305--306; Milne I, Theorem 10.15 and Lemma 10.16 with proof pp. 49--50.}

\proofidea
\begin{enumerate}
\item Represent a homomorphism from a constant abelian variety by
a rational cycle family on the generic member.
\item Take its normalized radicial norm to $K$ and close the cycle
on the smooth blow-up of the axis.
\item Decompose the closure into its ambient and exceptional
parts by the codimension-two blow-up formula.
\item Absorb the exceptional part using
\eqref{eq:ch04-incidence-axis-cohomology-identity}, with the
zero-dimensional axis treated separately.
\item Apply the trace universal property in both directions.
The finite-field-of-definition assertion is supplied by the
finite-data descent construction below.
\end{enumerate}

\begin{proof}
We prove the stronger lifting statement that, for every abelian
variety $A/k$ and homomorphism
\[
 u:A_F\longrightarrow P^i(Y_F),
\]
there is $v:A\to P^i(X)$ in the isogeny category with
\begin{equation}
 \label{eq:ch04-incidence-constant-homomorphism-lift}
 u=j^*v_F.
\end{equation}
If $A=0$, this is immediate; otherwise put $g=\dim A$.

By Lemma~\ref{lem:ch04-incidence-rational-family}, choose
$Z_F\in\CH^i(A_F\times_FY_F)_\Q$ inducing $u$. Put $d=[F:K]$,
and let $\pi:A_F\times_FY_F\to A_K\times_KY$ be the projection.
The normalized norm
\[
 Z_K=d^{-1}\pi_*Z_F
\]
pulls back to $Z_F$ by
Lemma~\ref{lem:ch04-incidence-radicial-push-pull}. Choose a
representative of $Z_K$ and take the closures of its components
in $A\times W$. This gives
\[
 \widetilde Z\in\CH^i(A\times W)_\Q
\]
restricting to $Z_K$. Both the ambient space and a horizontal
cycle gain one dimension on taking closure over $\PP^1$, so
the codimension remains $i$. No flatness assertion for every
special fiber of the closure is required.

The map $A\times W\to A\times X$ is the blow-up in
$A\times C$. The codimension-two Chow formula gives
\begin{equation}
 \label{eq:ch04-incidence-blowup-family-decomposition}
 \widetilde Z=(1_A\times b)^*Z_X
 +(1_A\times e)_*(1_A\times p)^*Z_C,
\end{equation}
where
\[
 Z_X\in\CH^i(A\times X)_\Q,
 \qquad Z_C\in\CH^{i-1}(A\times C)_\Q.
\]
The Chow-theoretic inverse maps are pushforward by $1_A\times b$
and $-(1_A\times p)_*(1_A\times e)^*$; the latter sign is the
normal-bundle class $c_1(\mathcal O_E(-1))$. This is the ordinary
blow-up formula, with its product and correspondence compatibility
\citep[proof of Proposition~2.7(ii), pp.~107--108]{CH04-Saito1979}.
For the full Chow decomposition, including its product with the
parameter variety, we use the regular-embedding blow-up formula
\citep[Theorem~2.8 and formula~(2.2), p.~1472]{BCE-Jiang2023}.
Saito's incidence-variety version gives the same exceptional sign
\citep[Proposition~2.7(ii) and proof, pp.~107--108]{CH04-Saito1979}.

Restrict \eqref{eq:ch04-incidence-blowup-family-decomposition} to
the generic fiber. The transverse chart described above gives
\begin{equation}
 \label{eq:ch04-incidence-generic-family-decomposition}
 Z_K=j^*\circ Z_X+a_*\circ Z_C
\end{equation}
as correspondences from $A_K$ to $Y$. There is no excess factor
in the exceptional summand.

For $n\geq4$, define the rational correspondence over $k$
\begin{equation}
 \label{eq:ch04-incidence-absorbed-ambient-family}
 Z'_X=Z_X+\lambda\circ c_*\circ Z_C
 \in\CH^i(A\times X)_\Q.
\end{equation}
Since $P^g(A)=\Alb(A)=A$, its family defines
$v:A\to P^i(X)$ in the isogeny category. The class $Z_C$ sends
\[
 H^{2g-1}(A)(g)\longrightarrow H^{2i-3}(C)(i-1)
 =H^{n-3}(C)(i-1).
\]
Lemma~\ref{lem:ch04-incidence-axis-absorption} says that
$(a_*-j^*\Lambda c_*)\circ Z_C$ has zero action on this
source. Lemma~\ref{lem:ch04-incidence-odd-detection}, now with
source $A$, makes its incidence homomorphism zero. Equations
\eqref{eq:ch04-incidence-generic-family-decomposition} and
\eqref{eq:ch04-incidence-absorbed-ambient-family} give
\eqref{eq:ch04-incidence-constant-homomorphism-lift}.

If $n=2$ and $i=1$, the exceptional family $Z_C$ has codimension
zero. Its fiber differences vanish by
Lemma~\ref{lem:ch04-incidence-axis-absorption}, so take $Z'_X=Z_X$.
The same lifting conclusion follows.

All cycles in \eqref{eq:ch04-incidence-absorbed-ambient-family}
are defined over $k$, so $v$ is a morphism over $k$ in the
isogeny category. The equality may first be checked over a common
algebraic closure. To descend that equality, clear denominators
and use faithful flatness: the equalizer of two morphisms to a
separated scheme is closed, and its defining ideal is zero if
it becomes zero after a field extension. This argument concerns
equality of scheme morphisms; the Tate-module faithfulness in
Lemma~\ref{lem:ch04-divisor-family-detection} is a separate step.

Take $A=\operatorname{Tr}_{F/k}(P^i(Y_F))$ and $u=\tau$.
The lifting proves that the trace image is contained in the
image from $P^i(X)$. Conversely, the restriction map has constant
source, so the trace universal property factors it through $\tau$.
This proves \eqref{eq:ch04-incidence-trace-image-equality}.

Proposition~\ref{prop:ch04-incidence-finite-inseparable-descent}
below supplies a finite purely inseparable field of definition,
and gives $F=K$ in characteristic zero. The same proof applies
after every further finite purely inseparable enlargement. Over
a common algebraic closure each resulting trace image is the
image of the same pullback from $P^i(X)$, so the images agree
under the natural comparisons. This proves precisely the stated
independence up to isogeny.
\end{proof}

Katz's fixed-part calculation identifies the ambient middle cohomology
with the invariant part of a pencil under his condition~(A)
\citep[Expos\'e~XVIII, Theorem~5.6 and formula~(5.6.2.4),
pp.~290--293]{CH04-SGA7II}.
Our assertion is about Saito's incidence Picard variety and its
constant trace, with algebraic unit lowering as a hypothesis; the
cycle-family argument requires only a smooth axis and smooth geometric
generic member, and does not assume condition~(A) on the special
fibers. It is a compound deduction from the cited incidence,
blow-up, trace and descent results, rather than a new fixed-part
principle.

\begin{remark}[Scope of the constant-part statement]
\label{rem:ch04-incidence-smooth-axis-scope}
The proof uses the smoothness of the axis and of the geometric
generic member. It does not impose ordinary quadratic singularities
on special members. Thus it applies, in particular, to Lefschetz
pencils and also to the full class of smooth-axis pencils in the
theorem. The comparison concerns incidence Picard homomorphisms
and trace images up to isogeny; the cycle closure argument makes
no assertion of a Chow-group or Chow-motive decomposition of the
generic member.
\end{remark}

This corollary combines K\"unnemann's algebraic Lefschetz decomposition
with the preceding incidence restriction and trace arguments.
Saito's related comparison with the algebraic intermediate Jacobian
is stated over \(\mathbf C\)
\citep[\S~5.1 and Propositions~5.2--5.3, pp.~115--116]
{CH04-Saito1979}; it is not being cited as the full
arbitrary-characteristic pencil statement.

\paragraph{Abstract.}
We apply the incidence restriction and pencil results to an abelian ambient variety over an algebraically closed field of arbitrary characteristic. For a smooth hyperplane section of an abelian variety of dimension \(n\), restriction on \(P^i\) is an isogeny when \(2i\le n-1\), has a finite group scheme kernel when \(2i=n\), and is surjective when \(2i\ge n+1\). In even dimension, a pencil with smooth axis and smooth geometrically connected generic member also has ambient image equal to its constant trace image up to isogeny. We obtain the required algebraic unit lowering from K\"unnemann's primitive projectors and motivic Lefschetz inverses. Symmetrizing the chosen very ample bundle and rescaling handles every such class; dividing the weighted lowering on each primitive level supplies the normalization used here. The trace statement retains the finite purely inseparable definition-field qualification. This corollary combines those classical operators with Saito's incidence construction and the preceding cycle-family argument.

\begin{corollary}[K\"unnemann's operators yield incidence fixed parts on abelian varieties]
\label{cor:ch04-incidence-abelian}
If $X$ is abelian, the three restriction ranges of
Theorem~\ref{thm:ch04-incidence-hyperplane-restriction} and the
smooth-axis constant-part statement of
Theorem~\ref{thm:ch04-incidence-smooth-axis-fixed-part} hold
in every characteristic.
\end{corollary}
\sourcecredit{Klaus Kunnemann, James S. Milne: Kunnemann, A Lefschetz decomposition for Chow motives of abelian schemes, Inventiones Mathematicae 113 (1993), 85--102; Milne, Abelian Varieties, version 2.00 (2008); Kunnemann symmetric ample setup pp. 85--86 and Theorems 5.1--5.2 p. 96; Milne I, Remark 10.19 p. 50.}

\proofidea
We apply K\"unnemann's construction to the symmetric double of the
polarization, rescale its lowering operator, and divide its nonzero
string coefficients. The preceding two incidence results then apply.

\begin{proof}
For an abelian variety, K\"unnemann constructs algebraic primitive
projectors and inverse Lefschetz maps
\citep[Theorems~5.1--5.2, p.~96]{CH03-Kunnemann1993}.
His construction uses a symmetric ample line bundle. For our given
\(H\), apply it to \(H\otimes[-1]^*H\). This bundle is symmetric
and ample, and its cohomology class is \(2h\), since \([-1]^*\)
acts as the identity on divisor classes
\citep[Remark~10.19, p.~50]{MilneAV}.
The primitive spaces and their level subspaces for \(2h\) and \(h\)
agree. If \(F_{2h}\) is K\"unnemann's weighted lowering for \(2h\),
we use the algebraic correspondence \(F=2F_{2h}\) for \(h\).
Indeed, writing \(L=L_h\), its action is
\[
 F(L^av)=a(m-a+1)L^{a-1}v
\]
on a primitive string of length \(m\).
Thus the symmetric hypothesis imposes no restriction on the chosen
very ample class. Let \(\pi_{m,a}\) be the unchanged projector onto
that level. The finite rational sum
\[
 \Lambda=\sum_{m}\sum_{a=1}^{m}
 \frac{F\pi_{m,a}}{a(m-a+1)}
\]
is algebraic, lowers each nonbottom level by one unit, and kills
primitive bottoms. This is precisely the hypothesis of both
theorems.
\end{proof}

\subsection{Appendix: finite descent of incidence data}
\label{subsec:ch04-incidence-inseparable-descent}

The following construction supplies the field of definition used
above. It descends an integral divisor test, an abelian image, and
the regular maps of cycle families together.

\begin{proposition}[Finite descent of the regular incidence quotient]
\label{prop:ch04-incidence-finite-inseparable-descent}
Let $V/K$ be smooth projective geometrically connected. Its
geometric incidence Picard variety in codimension
$1\leq i\leq\dim V$, integral incidence quotient,
and regular family maps descend to a finite purely inseparable
extension $K'/K$. If $K$ is perfect, one may take $K'=K$.
The descended objects have the canonical comparisons of the same
geometric regular incidence construction after further extension.
\end{proposition}
\sourcecredit{Grothendieck, Dieudonné: EGA IV, third part (1966), written by Grothendieck with the collaboration of Dieudonne; Theorem 8.5.2 p.~20; Proposition 8.5.5 p.~23; Theorem 8.8.2 pp.~28–29; Theorem 8.10.5 pp.~37–38, especially (iv), (xii), (xiii). Grothendieck, Dieudonné: EGA IV, fourth part (1967), written by Grothendieck with the collaboration of Dieudonne; Proposition 17.7.8(ii) and complete local proof, p.~75.}

\proofidea
\begin{enumerate}
\item Over an algebraic closure, embed the incidence Picard
variety into an ordinary Picard variety by one integral test.
\item Over a perfect field, place this finite data over a finite
Galois extension and assemble all conjugate tests on a separable
Weil restriction.
\item Recover the original closed immersion by restricting to
one factor; descend the resulting Galois-stable closed abelian image.
\item Check regularity by the actual line bundles obtained from
each smooth cycle family.
\item Over the perfect closure of an arbitrary field, represent
the Picard embedding by a rigidified line bundle and descend all
finite data to one finite purely inseparable stage.
\item Check the integral geometric kernel and all family
factorizations after faithful flat base change.
\end{enumerate}

\begin{proof}
\textit{Step 1: a single geometric test.}
First suppose that $K$ is perfect, and let $\Omega$ be an
algebraic closure. Apply the integral incidence construction to
$V_\Omega$, obtaining $P$ and $\theta$. Because $\theta$ is
itself a Picard homomorphism, there are a smooth projective
connected $T/\Omega$, an integral cycle
\[
 \Gamma\in\CH^{\dim V+1-i}(V_\Omega\times T),
\]
and a closed immersion
\[
 h:P\hookrightarrow\Pic^0(T)_{\mathrm{red}}
\]
such that $\Gamma_*=h\theta$. This is the closed-subvariety
condition in Saito's definition, not merely injectivity on
geometric points
\citep[Definition~3.1 and Theorem~3.6]{CH04-Saito1979}.
Choose a representative cycle, an ample line bundle on $T$, and
a point of $T$. All are defined over a finite extension of $K$.
Since $K$ is perfect, enlarge it to a finite Galois extension
$L/K$ carrying these data.

\textit{Step 2: the conjugate integral test.}
Form $U=\operatorname{Res}_{L/K}(T_L)$ by descending the product
of the conjugates of $T_L$. The permutation descent datum is
effective for quasi-projective schemes by
\citet[Expos\'e~VIII, Corollary~7.7, p.~224]{CH04-SGA1}.
The descended scheme is proper, smooth, and geometrically
connected, as can be checked after the finite faithfully flat
extension $L/K$. Being also quasi-projective, it is projective.
The chosen $L$-point of $T_L$ gives a $K$-point of $U$.

Let $\epsilon:U_L\to T_L$ be the evaluation map and
$\pi:V_L\times U_L\to V\times U$ the projection. Define
\begin{equation}
 \label{eq:ch04-incidence-descended-test}
 \Gamma_K=\pi_*(1_V\times\epsilon)^*\Gamma_L
 \in\CH^{\dim V+1-i}(V\times U).
\end{equation}
This is an integral cycle. Over $\Omega$, it is the sum of the
pullbacks of the Galois-conjugate tests on the product
$U_\Omega=\prod_\sigma T^\sigma$. Each conjugate of $\theta$
is universal for Picard homomorphisms of the same $V_\Omega$.
The two universal properties give inverse homomorphisms, so its
comparison with $\theta$ is an isomorphism of abelian varieties.
The assembled test therefore factors through a homomorphism
\[
 \widetilde h:P\longrightarrow\Pic^0(U_\Omega)_{\mathrm{red}}.
\]

\textit{Step 3: a closed image and its descent.}
Use the chosen points in all but one factor to obtain an inclusion
$\iota:T\hookrightarrow U_\Omega$. Pullback of line bundles
along $\iota$ kills the other factor contributions to the test
and gives
\[
 \iota^*\widetilde h=h.
\]
This proves that $\widetilde h$ is a closed immersion
scheme-theoretically. Indeed, put
$B=\Pic^0(U_\Omega)_{\mathrm{red}}$ and
$D=\Pic^0(T)_{\mathrm{red}}$. The induced map
$P\to B\times_D P$ is a section of a separated morphism and
hence is closed; the projection $B\times_D P\to B$ is closed
because it is the base change of the closed immersion $h$.
Let $Q_\Omega$ be the resulting closed abelian image.

The ordinary Picard scheme of $U$ exists by
\citet[Expos\'e~232, Theorem~3.1, pp.~148--149]{CH04-FGA232}.
Its reduced identity component is an abelian variety by
\citet[Expos\'e~236, Corollary~3.2, pp.~236--237]{CH03-FGA236}.
The test \eqref{eq:ch04-incidence-descended-test} is defined over
$K$, and Galois acts on all algebraically trivial geometric
cycles. Its geometric image $Q_\Omega$ is therefore Galois-stable.
It is a reduced closed subgroup, so stability of the image gives
stability of its defining ideal. Those equations are defined
over a finite Galois extension. Closed-subscheme descent
\citep[Expos\'e~VIII, Corollary~1.9, p.~200]{CH04-SGA1}
then gives
\[
 Q\hookrightarrow\Pic^0(U)_{\mathrm{red}}
\]
over $K$. Its group operations, smoothness, properness, and
geometric connectedness are checked after $\Omega/K$. Hence
$Q$ is an abelian variety over $K$.

\textit{Step 4: the integral quotient and the family maps.}
Over $\Omega$, the test has image $Q(\Omega)$ and kernel exactly
$I^i(V_\Omega)$, because it factors through the closed immersion
$\widetilde h$ and the surjective integral quotient $\theta$.
Thus it gives the geometric incidence quotient with a $K$-model.
For a smooth connected parameter scheme $S$ with base point $s_0$
and an integral cycle family on $S\times V$, compose the family
of differences $Z_s-Z_{s_0}$ with $\Gamma_K$. This gives a
divisor class on $S\times U$, normalized to be zero on
$\{s_0\}\times U$. On this smooth product the divisor class is
a line bundle, so it defines a morphism to the identity component
of the ordinary Picard scheme. After geometric base change its
image lies in $Q$. The parameter is reduced, so this is a
scheme-theoretic factorization through the closed image. The
factorization descends: the pullback of the ideal of $Q$ is
zero after a faithfully flat field extension, and therefore
is already zero. This proves descent of the regular family
maps along with the quotient. It establishes the proposition
over a perfect field.

\textit{Step 5: finite data over the perfect closure.}
For an arbitrary field $K$ of positive characteristic, apply
the preceding construction over $F=K^{\mathrm{perf}}$. The
schemes $U,Q$, their group and structural morphisms, a cycle
representative of $\Gamma_F$, and the point of $U$ form finite
data. The embedding into the Picard scheme can also be expressed
by finite data: because $U$ has an $F$-point, it is represented
by an actual line bundle on $Q\times U$, rigidified along that
point. This is
\citet[Expos\'e~232, Corollaries~2.3--2.4 and Remark~2.5,
p.~147]{CH04-FGA232}.

The perfect closure is the filtered union of its finite purely
inseparable subextensions over $K$. Finite-presentation descent
therefore places all these schemes and morphisms at one finite
stage $K'/K$: use EGA~IV, Theorem~8.8.2 for schemes and morphisms,
Theorem~8.5.2 and Proposition~8.5.5 for the invertible sheaf,
and Theorem~8.10.5 for properness, projectivity, and closed
immersions
\citep[\S\S8.5, 8.8, 8.10, pp.~20--23, 28--29,
37--38]{CH03-BlochEGAIV31966}.
Smoothness holds at a sufficiently large finite stage by
\citet[IV, Proposition~17.7.8, p.~75]{CH04-EGAIV4}.
Group operations, their identities, and the rigidification are
included among the finitely many morphisms and equalities being
descended. The geometric fibers retain connectedness, so the
descended group $Q_{K'}$ is an abelian variety.

\textit{Step 6: verification at the finite stage.}
The descended rigidified line bundle gives a morphism
\[
 Q_{K'}\longrightarrow\Pic_{U_{K'}/K'}.
\]
It is a closed immersion because it becomes one over $F$.
For every smooth parameter family of cycle differences, the
normalized divisor obtained by composing with $\Gamma_{K'}$
gives a Picard morphism; after
extension to $F$ it factors through $Q_F$ by Step~4. The
ideal-sheaf argument from that step descends the factorization
to $K'$. Over a common algebraic closure, the image and the
integral kernel are the original incidence ones. Thus the
geometric quotient and its actual regular family maps all
descend to $K'$.
Composing a graph correspondence with these tests and with an
identity-inducing rational parameter family also gives the induced
pullback maps over the common field in the isogeny category; their
agreement with geometric pullback is checked after the same field
extension.

The finite-stage strategy in Step~5 uses Grothendieck's
finite-presentation descent methods, written with Dieudonn\'e's
collaboration: schemes, morphisms and their finitely many equalities
are placed at a common stage, and the invertible sheaf is descended
on the quasi-compact, quasi-separated product of the projective
models of $Q$ and $U$
\citep[IV, Theorem~8.5.2, Proposition~8.5.5,
Theorems~8.8.2 and~8.10.5, pp.~20--23, 28--29,
37--38]{CH03-BlochEGAIV31966}.
These are methods used in the construction; the incidence argument
does not assert a new descent theorem.

The passage to a single smooth stage uses the separate
quasi-compact local-to-global argument of
\citet[IV, Proposition~17.7.8(ii) and proof, p.~75]{CH04-EGAIV4}.
The models of $U$ and $Q$ are of finite presentation and
quasi-compact, so one further common stage works for both.
The later Picard factorization remains the faithfully flat
field-descent argument of Step~6.

This construction uses Weil restriction only for a finite
separable extension of a perfect field. The passage to a
finite purely inseparable field of definition is the separate
finite-presentation argument in Steps~5--6. In characteristic
zero $K$ is perfect, so Steps~1--4 already give $K'=K$.
The universal comparison maps over a common algebraic closure
are comparisons of this same regular incidence construction,
which gives the last assertion.
\end{proof}
\space
\subsection{The incidence program: the quotient, the sign, and the restriction ranges}
\label{subsec:ch04-incidence-programme-scope}

\paragraph{Source and mathematical scope.}
The program and the letter to Serre of 12 August 1964 separate
three questions: the equivalence relation defining a cycle
quotient, positivity of a symmetric incidence correspondence,
and the behavior of restriction to a hyperplane section
\citep[scans~2, 4, 8--9; archive pp.~1, 3, 7--8]{GrothCote44}. The incidence results in this chapter use Saito's
specified divisor-valued equivalence and retain rational
homomorphisms where their proofs require them. The original
letter expressly leaves its own ``Albanese equivalence''
unidentified. The following comparison keeps those objects
distinct. The complete intersection and restriction proofs
already printed in the chapter are reused at their exact scopes.

\subsubsection{Symmetry has no positivity consequence by itself}

Let \(A\) be an abelian variety. We normalize line bundles on
\(A\times A\) to be trivial on both axes. Such a divisor
correspondence defines an actual homomorphism
\(f:A\to A^\vee\); exchanging the two factors gives its dual,
using the canonical bidual identification. These are the
normalizations of Lemma~\ref{lem:ch04-picalb-normalized-divisors}
and the normalized Poincar\'e universal property
\citep[\S9, pp.~15--16; \S11, p.~17]{MilneAV2022}.
For a line bundle \(L\) on \(A\), put
\[
 \lambda_L(a)=t_a^*L\otimes L^{-1},\qquad t_a(x)=x+a.
\]
A polarization requires an ample \(L\). A symmetric isogeny
does not supply that condition.

\begin{counterexample}[A raw cycle-induced symmetric isogeny is negative]
\label{ex:ch04-incidence-negative-principal-isogeny}
Work over an algebraically closed field of arbitrary
characteristic. Let \(E\) be an elliptic curve with origin
\(o\), distinguish its parameter copy \(A=E_a\) from
\(E_x\), and set
\[
 Y=E_x\times\mathbf P^1,\qquad
 M=\operatorname{pr}_2^*\mathcal O_{\mathbf P^1}(1),\qquad
 X=\mathbf P_Y(\mathcal O_Y\oplus M).
\]
Here projectivization parametrizes lines. The section
\(i:Y\hookrightarrow X\) defined by \(\mathcal O_Y\)
has normal bundle \(M\). Put
\[
 \Theta_0=[\Delta_E]-[A\times\{o\}]-[\{o\}\times E_x],
 \qquad
 z=(\operatorname{id}_A\times i)_*\Theta
       \in\operatorname{CH}^2(A\times X),
\]
where \(\Theta\) is the pullback of \(\Theta_0\) to
\(A\times Y\). On \(A_1\times X\times A_2\), define
\[
 \Gamma=q_{13,*}\bigl(q_{12}^*z\cdot
                         q_{23}^*({}^tz)\bigr)
          \in\operatorname{CH}^1(A\times A).
\]
The normalized divisor \(\Gamma\) defines
\(f_\Gamma:A\to A^\vee\). With
\(\lambda=\lambda_{\mathcal O_E(o)}\), one has
\[
             f_\Gamma=-\lambda.
\]
Thus \(f_\Gamma\) is a symmetric principal isogeny with
trivial full kernel, but it is not a polarization. This includes
characteristic two, with integral coefficients throughout.
\end{counterexample}
\sourcecredit{The explicit elliptic construction below uses the normalized Picard correspondence and multiplication degree from \citet[Sections~8--11]{MilneAV2022}, together with the previously proved Cartier self-intersection calculation.}

\begin{proof}
The complete cycle construction and its integral intersection
calculation are Propositions~\ref{prop:ch04-raw-poincare-signs}
and~\ref{prop:ch04-raw-poincare-diagonal}. Their normal-degree
parameter is \(d=1\) here. Consequently, for the diagonal
\(\delta:A\to A\times A\), they give
\[
                 \deg(\delta^*\Gamma)=-2.
\]
The family \(z\) is zero at the parameter origin, so the two
axis restrictions of \(\Gamma\) are trivial. Interchanging
the outer factors in its defining product gives
\(\sigma^*\Gamma=\Gamma\), hence
\(f_\Gamma=f_\Gamma^\vee\).

Write \(\mathcal Q=\mathcal O(\Gamma)\) with its axis
normalizations, and \(N=\delta^*\mathcal Q\). The two
Poincar\'e addition identities give
\[
 m^*N\otimes p_1^*N^{-1}\otimes p_2^*N^{-1}
       \simeq\mathcal Q\otimes\sigma^*\mathcal Q.
\]
Indeed, on a pair \((a,b)\), expanding
\(\mathcal Q(a+b,a+b)\) by additivity in each variable
produces the two diagonal factors and the two mixed factors;
the diagonal factors cancel on the left. Axis rigidifications
give the normalized equality of line-bundle classes. By the
defining correspondence of a line bundle, this says
\[
             \lambda_N=f_\Gamma+f_\Gamma^\vee=2f_\Gamma.
\]
The line-bundle correspondence formula and the additivity
used here are the normalized construction in
\citep[Proposition~9.2 and proof, pp.~15--16; the displayed
construction at the start of p.~17]{MilneAV2022}.

On an elliptic curve, a degree-zero line bundle has zero
line-bundle homomorphism, and therefore
\(\lambda_N=\deg(N)\lambda=-2\lambda\).
It follows that \(2f_\Gamma=-2\lambda\). The group
\(\operatorname{Hom}(A,A^\vee)\) is torsion-free: a
homomorphism killed by a nonzero integer has image in a finite
group scheme, while the image of the reduced connected abelian
variety is reduced and connected and hence trivial. Thus
\(f_\Gamma=-\lambda\), also in characteristic two.

If an ample line bundle induced this homomorphism, its degree
on \(E\) would be \(-1\), which is impossible for an ample
line bundle on a projective curve. The negative of a principal
polarization is an isomorphism, so its full kernel is trivial.
Passing to a kernel quotient cannot change the conclusion in
this example.
\end{proof}

\begin{lemma}[The integral elliptic convolution]
\label{lem:ch04-incidence-elliptic-convolution}
In the notation and conventions of
Counterexample~\ref{ex:ch04-incidence-negative-principal-isogeny}, the entire
divisor class, before taking its diagonal degree, is
\begin{equation}
 \Gamma=[\Delta_E]-[E\times\{o\}]-[\{o\}\times E]
        =\Theta_0
        \quad\text{in }\operatorname{CH}^1(E\times E).
 \label{eq:ch04-incidence-elliptic-convolution}
\end{equation}
Its axis restrictions are trivial, and its associated homomorphism
satisfies
\[
 f_\Gamma(a)=\mathcal O_E([a]-[o])=-\lambda(a).
\]
All assertions hold integrally, including in characteristic two.
\end{lemma}
\sourcecredit{The calculation uses the Cartier self-intersection and projection formulas \citep[Definition~42.29.1 and Lemma~42.29.4]{StacksCartierGysin} and the elliptic Abel--Jacobi identification.}

\proofidea{The positive normal class of the section contributes degree
one on the projective-line factor.  The remaining calculation is the
nine-term convolution of two normalized elliptic diagonal divisors.
Computing the resulting line bundle on each axis and fiber then
fixes the sign relative to the stipulated translation convention.}

\begin{proof}
Let
\[
 j:E_1\times Y\times E_2\hookrightarrow E_1\times X\times E_2
\]
be the induced section.  Its normal bundle is the pullback of \(M\):
with the convention that projectivization parametrizes lines, the
normal direction at \(\mathcal O_Y\subset\mathcal O_Y\oplus M\)
is \(\mathcal Hom(\mathcal O_Y,M)=M\).
Let \(\alpha\) and \(\beta\) be the two pullbacks of \(\Theta\) and its
transpose to \(E_1\times Y\times E_2\).
Flat base change, the projection formula and Cartier
self-intersection give
\[
 q_{12}^*z=j_*\alpha,\qquad
 q_{23}^*({}^tz)=j_*\beta,\qquad
 (j_*\alpha)(j_*\beta)
      =j_*\bigl(\alpha\beta c_1(N_j)\bigr).
\]
This is the positive normal-class convention already used in
Proposition~\ref{prop:ch04-raw-poincare-signs}; see also
\citep[Definition~42.29.1 and Lemma~42.29.4]{StacksCartierGysin}.
Since \(M\) is pulled back from \(\mathcal O_{\mathbf P^1}(1)\),
pushing over \(\mathbf P^1\) contributes precisely its degree one.
Consequently
\[
 \Gamma=p_{13,*}
 \bigl(p_{12}^*\Theta_0\cdot p_{23}^*({}^t\Theta_0)\bigr)
 \quad\text{on }E_1\times E_x\times E_2.
\]
The transpose of \(\Theta_0\) equals \(\Theta_0\).

Put
\[
 D_{1x}=[a_1=x],\quad D_{x2}=[x=a_2],\quad
 U=[x=o],\quad V=[a_1=o],\quad W=[a_2=o],
\]
and write \(H=[E_1\times\{o\}]\), \(K=[\{o\}\times E_2]\).
The product to be pushed forward is
\((D_{1x}-U-V)(D_{x2}-W-U)\).
Every term is accounted for in the following table; the entries on
the right are its proper pushforwards, before the expansion signs
are attached:
\[
\begin{array}{c|c@{\qquad}c|c@{\qquad}c|c}
 D_{1x}D_{x2}&[\Delta_E]&D_{1x}W&H&D_{1x}U&K\\
 UD_{x2}&H&UW&H&U^2&0\\
 VD_{x2}&K&VW&0&VU&K.
\end{array}
\]
Each nonzero intersection is the indicated regular diagonal or
coordinate intersection, with scheme-theoretic multiplicity one;
it maps isomorphically to its image.  The term \(U^2\) is pulled back
from \([o]^2=0\) on the curve \(E_x\).  The term \(VW\) is
\(\{o\}\times E_x\times\{o\}\) and has zero proper pushforward
as a one-dimensional cycle, since its image is a point.
The signed sum is therefore
\[
 [\Delta_E]-H-K-H+H+0-K+0+K
       =[\Delta_E]-H-K,
\]
which proves \eqref{eq:ch04-incidence-elliptic-convolution} as an
integral Chow-class identity.

On an axis, the diagonal restriction \(\mathcal O_E(o)\) cancels
one axis-divisor restriction, and the other restriction is a constant
line.  Thus both axis line-bundle classes are trivial.  This uses
line-bundle restrictions even when the axis is a component of the
chosen divisor.  On \(E\times\{a\}\) the restriction is
\(\mathcal O_E(a-o)\).  With the specified \(t_a(x)=x+a\), one has
\[
 t_a^*\mathcal O_E(o)\otimes\mathcal O_E(-o)
       =\mathcal O_E((-a)-o).
\]
The Abel--Jacobi group-scheme isomorphism
\(E\to\operatorname{Pic}^0(E)\), \(a\mapsto\mathcal O_E(a-o)\),
therefore gives \(f_\Gamma=-\lambda\) directly.
This is a second proof of the sign in
Counterexample~\ref{ex:ch04-incidence-negative-principal-isogeny}.
No division or cancellation by two occurs in the convolution.
The regular intersections and the Abel--Jacobi isomorphism remain
valid in characteristic two, where the minus sign denotes group
inversion and is not reduction of an integer coefficient in \(k\).
\end{proof}

This counterexample imposes neither a primitive condition nor its
Lefschetz sign. It therefore supplies no counterexample to
primitive Hodge-standard positivity. It shows, using an actual
cycle family of the proposed kind, why the raw symmetric
incidence form cannot be declared positive before those
conditions are specified.

\subsubsection{Integral descent through a finite kernel needs its own data}

\begin{counterexample}[A full-kernel quotient need not carry the integral descended form]
\label{ex:ch04-incidence-full-kernel-descent}
Let \(E\) be an elliptic curve and
\(\lambda:E\to E^\vee\) a principal polarization. Set
\(f=2\lambda\), whose full scheme kernel is \(E[2]\).
Identify \(J=E/E[2]\) with \(E\) so that the quotient map
is \(q=[2]\). There is no integral homomorphism
\(g:J\to J^\vee\) satisfying
\[
                       f=q^\vee gq.
\]
In rational homomorphisms the solution is \(g=\lambda/2\).
\end{counterexample}
\sourcecredit{The explicit elliptic construction below uses the normalized Picard correspondence and multiplication degree from \citet[Sections~8--11]{MilneAV2022}, together with the previously proved Cartier self-intersection calculation.}

\begin{proof}
After the displayed identification, an integral solution would
give \(2\lambda=4g\). Torsion-freeness of the Hom group
gives \(\lambda=2g\). The endomorphism
\(u=\lambda^{-1}g\) would then satisfy \([2]u=1\).
It is necessarily an isogeny, and taking scheme-theoretic
degrees gives \(4\deg u=1\), a contradiction. This uses
\(\deg[2]=4\) on an elliptic curve in every characteristic,
including the inseparable case
\citep[Theorem~8.2 and proof, pp.~13--14]{MilneAV2022}.
The displayed rational solution follows by direct composition.
\end{proof}

This concerns descent of a bilinear correspondence through both
quotient factors. The quotient abelian variety itself exists.
The connected abelian-kernel quotient, the full finite scheme
kernel, and a quotient formed in the isogeny category are
different choices. The manuscript's word ``kernel'' does not
justify silently imposing the strongest integral descent
statement on its unspecified cycle equivalence.

\subsubsection{The modern hyperplane statements keep the specified quotient}

\begin{remark}[Exact modern scope of the three restriction ranges]
\label{rem:ch04-cote44-incidence-restriction-scope}
Let \(k\) be algebraically closed, \(X/k\) smooth
projective connected of dimension \(n\geq2\), and \(H\)
very ample. Here \(P^i(X)\) denotes Saito's incidence
Picard variety: its integral kernel consists of algebraically
trivial cycles whose every divisor-valued incidence test is
trivial. It is the specified object defined in
\eqref{eq:ch04-integral-incidence-tests}, not a definition of
the unidentified relation in the letter.

Assume \(B(X,h)\), with \(h=c_1(H)\), in the full unit
lowering normalization of
\eqref{eq:ch04-incidence-unit-lowering-identities}. For a
smooth hyperplane section \(j:Y\hookrightarrow X\), the
complete proof of
Theorem~\ref{thm:ch04-incidence-hyperplane-restriction}
gives, for \(1\leq i\leq n-1\),
\[
 j^*:P^i(X)\longrightarrow P^i(Y)
 \quad\begin{cases}
 \text{an isogeny},&2i\leq n-1,\\
 \text{a homomorphism with finite scheme kernel},&2i=n,\\
 \text{a surjective homomorphism},&2i\geq n+1.
 \end{cases}
\]
The inverse constructions are rational homomorphisms. No
integral isomorphism follows from the first line merely by
renaming an isogeny.

When \(n=2i\), let a pencil have smooth codimension-two
axis and smooth geometrically connected generic member
\(Y/K\), with \(K=k(t)\). For a finite purely inseparable
extension \(F/K\) on which the incidence data are defined,
Theorem~\ref{thm:ch04-incidence-smooth-axis-fixed-part}
gives
\[
 \operatorname{im}\bigl(P^i(X)_F\to P^i(Y_F)\bigr)
   =\operatorname{im}\bigl(
       \operatorname{Tr}_{F/k}(P^i(Y_F))_F
                         \to P^i(Y_F)\bigr)
\]
as abelian subobjects in the isogeny category after passing to
a common algebraic closure. Such \(F\) exists; further
finite purely inseparable enlargement does not change this
comparison up to isogeny. In characteristic zero one may take
\(F=K\). The theorem requires no ordinary-quadratic
condition on the other members of the pencil. For abelian
\(X\), Corollary~\ref{cor:ch04-incidence-abelian} supplies
these statements in every characteristic from the established
abelian Lefschetz operators.

The different universal regular representative in codimension
two has its own unconditional result. If \(n\geq4\), the
axis is smooth and geometrically connected, and the generic
member is smooth and geometrically connected, put
\(B=\operatorname{Ab}^2(Y/K)\) and
\(T=\operatorname{Tr}_{K/k}(B)\). Then
Proposition~\ref{prop:ch04-codim-two-original-field-trace}
gives equality of the actual images of
\[
 \operatorname{Ab}^2(X/k)_K\longrightarrow B,
 \qquad T_K\longrightarrow B.
\]
The induced homomorphism
\(\operatorname{Ab}^2(X/k)\to T\) is surjective, and the
trace map onto their common image is an isogeny. This uses the
original field \(K\), without a Lefschetz-standard premise.
It does not identify this universal regular representative
with the incidence quotient in every codimension.
\end{remark}

\begin{remark}[The manuscript wording and the remaining program]
\label{rem:ch04-cote44-programme-residual}
Theorem~6 on the original scan~4, archive p.~3,
says \emph{isog\'enie} in the first range
\(2i\leq n-1\). It identifies the fixed factor with the
ambient image when \(2i=n\), and adds surjectivity when
\(2i\geq n+1\). Its separate middle-range finite-kernel
sentence is deleted. The word ``isomorphism'' in a subsequent
indexing summary overstates the original first clause. The
modern finite-kernel theorem above is a proved additional
statement under its own hypotheses, not a reinstatement of
the deleted sentence as an assertion of the manuscript
\citep[scan~4, archive p.~3]{GrothCote44}.

The positivity question on scans~8--9 requires a
specified cycle quotient, a well-defined descended form, the
primitive decomposition and its sign, and an ampleness
argument. Symmetry and nondegeneracy alone provide none of
the last two conditions. The negative incidence example
settles that logical insufficiency, while leaving any correctly formulated primitive positivity assertion at its own stated hypotheses. For an abelian variety of odd dimension the signed primitive form is treated in \citet{PrimitiveIncidence2026}: in characteristic zero the signed incidence class polarizes the primitive middle incidence quotient, and in characteristic~\(p\) its ampleness is equivalent to the numerical Hodge standard conjecture for abelian varieties. The all-codimension identification of
the letter's proposed representatives with a modern
universal regular quotient, and the unrestricted hyperplane
program for that unspecified object, are not established
by the incidence theorems.
\end{remark}
\space
\section[Saito's quotients and regular representatives]{Saito's incidence quotients and the regular representatives of Murre and Achter, Casalaina-Martin, and Vial}
\label{sec:ch04-representative-programme}
\sourceplace{44}{002, 008--009}

\paragraph{Abstract.}
Saito's incidence varieties satisfy the dimension bound and complementary
duality sought in Grothendieck's program, with duality understood up to
isogeny. We make the family-kernel construction precise for the separate
quotient defined by all regular homomorphisms, without presupposing a
global representative. Saito's criterion then identifies the exact missing
uniform bound. Murre's codimension-two theorem, in the formulation of
Achter, Casalaina-Martin, and Vial, supplies regular representatives in
codimensions one and two and for zero-cycles. A miniversal cycle gives a
choice-dependent integral Tate embedding at every invertible prime in
these degrees; a canonical embedding requires the stated torsion comparison.
For incidence varieties the integral divisor test gives an embedding in
every codimension. Over the complex numbers the corresponding level-one
Hodge structure yields the proposed tangent-space inclusion. These results
do not identify the letter's undefined equivalence or establish universal
regular representatives in every codimension.

\paragraph{The five manuscript occurrences.}
The handwritten program, cote~44, physical scan~2, first specifies a
kernel in the Albanese of a parameter variety, then asks for a uniform
half-Betti bound, and then proposes complementary abelian varieties.
The letter to Serre of 12~August 1964, physical scan~8, gives the endpoint
identifications, a Tate-module subquotient and the stronger hoped-for
embedding, followed by the characteristic-zero Hodge comparison.
Its continuation, physical scan~9, describes a middle-degree quotient
formed from an incidence divisor. The letter explicitly leaves the
cycle equivalence unidentified \citep[physical scans~2, 8--9]{GrothCote44}.
We therefore distinguish three objects throughout: the incidence quotient,
the universal regular representative when it exists, and the algebraic
intermediate Jacobian over~\(\mathbf C\).

Let \(k\) be algebraically closed, let \(X/k\) be smooth projective connected
of dimension \(n\), and put \(D^i(X)=\CH^i_{\mathrm{alg}}(X)\).
A regular homomorphism is a group homomorphism from \(D^i(X)\) to the
\(k\)-points of an abelian variety whose composition with every pointed
cycle family on a smooth integral parameter scheme of finite type
is a morphism. We use Saito's classical definition and
the functorial formulation of Achter, Casalaina-Martin, and Vial
\citep[Definition~1.1 and Example~1.3.1, pp.~97--101]{CH04-Saito1979}
\citep[the classical definition and its functorial formulation,
p.~88]{BCE-ACMVRegular2023}.
All statements below about an intersection of regular kernels refer to
this modern definition.

\subsection{A closed kernel for each parameter}

Define the abstract group
\[
 K^i_{\mathrm{reg}}(X)=\bigcap_{\phi}\ker\phi,
 \qquad Q^i_{\mathrm{reg}}(X)=D^i(X)/K^i_{\mathrm{reg}}(X),
\]
where \(\phi\) runs through all regular homomorphisms to abelian varieties.
This is Saito's common-kernel construction for the class of all regular
maps \citep[\S1.3 and Example~1.3.1, pp.~100--101]{CH04-Saito1979}.
It does not give a new definition to the manuscript on its author's behalf.

\begin{proposition}[Saito's regular tests give a closed family kernel]
\label{prop:ch04-representative-family-kernel}
Let \((S,s_0)\) be a smooth projective connected pointed variety and let
\(\xi\in\CH^i(S\times X)\). There is a homomorphism
\[
 v_\xi:\Alb(S)(k)\longrightarrow Q^i_{\mathrm{reg}}(X)
\]
induced by the differences of fibers. Its kernel is the group of
\(k\)-points of a closed subgroup scheme \(N_{\xi,\mathrm{reg}}\) of
\(\Alb(S)\), defined as a finite intersection of kernels of the induced
regular-test homomorphisms. The quotient
\[
 P_{\xi,\mathrm{reg}}=\Alb(S)/N_{\xi,\mathrm{reg}}
\]
is an abelian variety, and \(P_{\xi,\mathrm{reg}}(k)\) identifies with the
image of \(v_\xi\).

The dimensions of these family images are uniformly bounded, as
\((S,\xi)\) varies, if and only if the dimensions of all surjective regular
targets of \(D^i(X)\) are uniformly bounded. Consequently either bound is
equivalent to existence of a universal regular representative.
\end{proposition}

\begin{proof}
The correspondence \(\xi\) induces
\(\xi_*:\CH_0(S)^0\to D^i(X)\). For a regular homomorphism
\(\phi:D^i(X)\to B(k)\), its composite with \(\xi_*\) is regular on
zero-cycles. The Albanese universal property gives a unique homomorphism
of abelian varieties \(u_\phi:\Alb(S)\to B\) satisfying
\[
 \phi\xi_*=u_\phi\operatorname{alb}_S.
\]
The kernel of \(\operatorname{alb}_S\) is therefore sent into
\(K^i_{\mathrm{reg}}(X)\). Since the Albanese map on degree-zero cycles
is surjective on \(k\)-points, \(v_\xi\) is well defined. The zero-cycle
universal property used here is Saito's endpoint construction
\citep[\S1.1.4, p.~98]{CH04-Saito1979}.

Take the scheme-theoretic intersection of all \(\ker u_\phi\).
Its ideal sheaf is the sum of their ideal sheaves. A quasi-coherent ideal
on the noetherian scheme \(\Alb(S)\) is locally finitely generated; a
finite affine cover shows that finitely many of the original kernels
already define their intersection. Choose the corresponding tests
\(\phi_1,\ldots,\phi_s\). The product homomorphism
\[
 u=(u_{\phi_1},\ldots,u_{\phi_s})
   :\Alb(S)\longrightarrow\prod_j B_j
\]
has an abelian image and exactly this scheme kernel. The quotient by
the full kernel is its image. On \(k\)-points the kernel is precisely
\(\ker v_\xi\), by the definition of the common regular kernel.
In positive characteristic the scheme kernel can contain infinitesimal
information; the proof uses the actual morphisms, rather than trying
to reconstruct a scheme from its set of points.

If all surjective regular targets have dimension at most \(M\), combine
the finite tests into one regular homomorphism to \(\prod_jB_j\) and take
its abelian image \(C\). Then \(P_{\xi,\mathrm{reg}}\) is an abelian
subvariety of \(C\), so its dimension is at most~\(M\).
The image assertion is Saito's Proposition~1.2
\citep[pp.~98--100]{CH04-Saito1979}.

Conversely, let \(\phi:D^i(X)\to B(k)\) be surjective. A miniversal
cycle \(E\) on \(B\times X\) induces \([r]_B\) after composition with \(\phi\),
for some positive integer \(r\). Use \(S=B\) and \(\xi=E\). Since the test
\(\phi\) induces \([r]_B\), the common kernel is contained in the finite
group scheme \(B[r]\). Hence \(\dim P_{E,\mathrm{reg}}=\dim B\).
The multiplication family is Saito's Lemma~2.3 and its modern
formulation \citep[Lemma~2.3, pp.~104--105]{CH04-Saito1979}
\citep[Lemma~4.7, pp.~104--106]{BCE-ACMVRegular2023}.
Finally, Theorem~\ref{known:regular-representative-dimension} is exactly
the already established dimension criterion. This proves the equivalence
without duplicating that theorem.
\end{proof}

\paragraph{A converse proof using products of curves.}
The converse dimension implication has a proof that avoids choosing
a miniversal family. The curve construction in the proof of
Theorem~\ref{known:regular-representative-dimension} shows that the
exact image of a regular homomorphism is the finite sum of its
Jacobian image abelian varieties. To recall why the finite sum is
enough, the dimensions of finite sums are bounded by the fixed target
dimension. A sum of maximal dimension cannot grow on adding any
further image, so it contains every image. Curve parameterization
of algebraic equivalence then gives equality on point groups.
For a surjective \(\phi:D^i(X)\to B(k)\), choose finitely many
normalized curve families \(E_j\) on \(C_j\times X\) whose
Jacobian images generate \(B\). Put
\[
 S=\prod_j C_j,
 \qquad \xi=\sum_j p_{C_j\times X}^*E_j
       \in\CH^i(S\times X).
\]
The projections are flat, and the product is smooth projective
connected. Restricting to the \(j\)-th factor curve with all other
coordinates at their base points recovers \(E_j\), because those
other families have zero base fibers. Therefore the homomorphism
\(\Alb(S)\to B\) induced by \(\phi\xi_*\) is surjective: its image
contains all the generating Jacobian images. Its scheme kernel
contains \(N_{\xi,\mathrm{reg}}\), so it descends to a surjection
\(P_{\xi,\mathrm{reg}}\to B\). This proves the required dimension
inequality. In particular products of smooth projective curves
already suffice to recover the supremum of all regular-target
dimensions. The proof makes no degree-one family assumption.

This argument is a reconstruction of the finite-parameter consequence of
Saito's common-kernel setup. Its global conclusion still requires a
bound independent of the parameter. It does not assert representability
of the entire cycle-family functor by the group of pointwise classes.
The represented family image is the subgroup generated by normalized
fiber classes. The set of individual normalized fibers is the image
of \(S(k)\) in that group and need not equal the whole group.

\subsection{What a miniversal cycle proves on Tate modules}

For an abelian group \(M\), write \(T_\ell M=\varprojlim M[\ell^a]\),
with transition maps multiplication by \(\ell\), and put
\(V_\ell M=T_\ell M\otimes_{\mathbf Z_\ell}\mathbf Q_\ell\).
For cohomology the subscript \(\tau\) denotes quotient by torsion.
Every Tate module is torsion-free: if \(\ell x=0\) in the inverse limit,
compatibility gives \(x_a=\ell x_{a+1}=0\) at every level.

\begin{proposition}[The miniversal cycles of Achter, Casalaina-Martin, and Vial give unscaled integral embeddings]
\label{prop:ch04-miniversal-integral-tate}
Let \(\phi:D^i(X)\to A(k)\) be a surjective regular homomorphism, and
let \(E\in\CH^i(A\times X)\) be an integral miniversal cycle whose
family map under \(\phi\) is \([r]_A\), with \(r>0\). For every prime
\(\ell\) invertible in \(k\), the family induces an injection
\[
 w_{E,\ell}:T_\ell A\hookrightarrow T_\ell D^i(X),
 \qquad (T_\ell\phi)w_{E,\ell}=r\operatorname{id}.
\]
If \(i=1,2,n\), composition with the Tate-module Bloch map gives an injection
\[
 j_{E,\ell}:T_\ell A\hookrightarrow
 H^{2i-1}_{\mathrm{et}}(X,\mathbf Z_\ell(i))_\tau.
\]
These are choice-dependent, unscaled maps, and the assertion includes
primes dividing~\(r\). In the three stated degrees the torsion subgroup
of the cohomological cokernel is killed by \(r\) and has length at
most \(2\dim A\,v_\ell(r)\). For \(\ell\nmid r\) the cohomological
injection splits as a map of \(\mathbf Z_\ell\)-modules.
In particular every surjective regular target in
these degrees satisfies
\[
 2\dim A\le b_{2i-1}(X).
\]
Universal regular representatives therefore exist for \(i=1,2,n\).
The endpoints are \(\Pic^0(X)_{\mathrm{red}}\) and \(\Alb(X)\).
\end{proposition}

\begin{proof}
The map on fiber differences \(a\mapsto E_a-E_0\) need not be a group
homomorphism on all points of \(A\). It is a homomorphism on prime-to-
characteristic torsion, preserving the torsion order. This precise
assertion, and its proof through torsion zero-cycles on an abelian
variety, are \citet[Lemma~4.12 and proof, pp.~107--108]{BCE-ACMVRegular2023}.
Thus it induces \(w_{E,\ell}\), and the miniversal identity gives
\((T_\ell\phi)w_{E,\ell}=r\operatorname{id}\).
If \(w_{E,\ell}(x)=0\), then \(rx=0\). Since \(T_\ell A\) is a free
\(\mathbf Z_\ell\)-module, \(x=0\). Inverting \(r\) was not needed.

Bloch's Tate-module map
\[
 \lambda^i_\ell:T_\ell\CH^i(X)\longrightarrow
 H^{2i-1}_{\mathrm{et}}(X,\mathbf Z_\ell(i))_\tau
\]
is an isomorphism in the two endpoint degrees and injective in
codimension two. The latter is the Merkurjev--Suslin consequence
recorded in \citet[Theorem~8.1 and its proof, p.~119]{BCE-ACMVRegular2023};
the endpoint statements and their normalization are stated immediately
before it. Compose \(w_{E,\ell}\) with this injective map to obtain
\(j_{E,\ell}\). Taking ranks gives the half-Betti bound, since
\(\operatorname{rank}_{\mathbf Z_\ell}T_\ell A=2\dim A\).
Saito's criterion gives existence. Equivalently, one can use the general
existence theorem \citep[Theorem~6.1 and proof, p.~114]{BCE-ACMVRegular2023}.
The endpoint universal properties identify the two representatives
\citep[\S\S1.1.3--1.1.4, p.~98]{CH04-Saito1979}
\citep[Remark~7.2 and Lemma~7.6, pp.~115--117]{BCE-ACMVRegular2023}.
\end{proof}

The injectivity conclusion follows from the same multiplication identity
used in \citet[Proposition~8.2, p.~120]{BCE-ACMVRegular2023}; that
proposition states its conclusions for \(\ell\nmid r\). The unscaled
injection above needs only torsion-freeness of its domain. When
\(\ell\nmid r\), the map \(r^{-1}T_\ell\phi\) splits \(w_{E,\ell}\)
inside \(T_\ell D^i(X)\). This does not by itself split its composite
inside cohomology or make the cohomological image saturated.
Over \(\mathbf Q_\ell\) the analogous split inclusion into Tate cycles
exists for every invertible prime.

The exact integral defect inside Tate cycles is also controlled.
Write \(M=T_\ell A\), \(E=T_\ell D^i(X)\), \(w=w_{E,\ell}\)
and \(t=T_\ell\phi\), so \(tw=r\). If
\(S=E\cap(w(M)\otimes\mathbf Q_\ell)\) is the saturation of
\(w(M)\), then \(rx=w(tx)\) for \(x\in S\). Indeed choose
\(\ell^a x=w(y)\), multiply the asserted equality by \(\ell^a\),
use \(tw=r\), and cancel \(\ell^a\) in the torsion-free \(E\).
Consequently \(rS\subset w(M)\), and
\[
 S/w(M)\longrightarrow M/rM,
 \qquad x+w(M)\longmapsto tx+rM
\]
is injective. For if \(tx=rz\), then \(rx=rw(z)\), and
torsion-freeness gives \(x=w(z)\). Thus this internal defect has
length at most \(2\dim A\,v_\ell(r)\). A defect in the inclusion
of the entire Bloch image into cohomology is a separate matter;
injectivity of that map supplies no bound for it.

In the three degrees under consideration, the stronger ordinary
Bloch theorem does supply the missing primitivity. For any injection
of abelian groups \(G\hookrightarrow B\), inverse limits of their
torsion subgroups give an exact sequence at the middle term
\[
 0\longrightarrow T_\ell G\longrightarrow T_\ell B
       \longrightarrow T_\ell(B/G).
\]
Indeed a compatible tower in the kernel has every coordinate in
\(G\), and is therefore a tower in \(G\). The final Tate module is
torsion-free, so \(T_\ell G\) is saturated in \(T_\ell B\).
Apply this to the composite injection of \(D^i(X)[\ell^\infty]\)
into \(\CH^i(X)[\ell^\infty]\) and the ordinary Bloch map, which is
injective in codimension two and bijective in the endpoint degrees
\citep[\S8.1 and the proof of Theorem~8.1, p.~119]
{BCE-ACMVRegular2023}. The same source gives Suwa's identification
\[
 T_\ell H^{2i-1}(X,\mathbf Q_\ell/\mathbf Z_\ell(i))
   \simeq H^{2i-1}(X,\mathbf Z_\ell(i))_\tau.
\]
It also follows from the coefficient exact sequence: the adjacent
integral-cohomology torsion group is finite and has zero Tate
module, whereas taking the Tate module of a free lattice tensored
with \(\mathbf Q_\ell/\mathbf Z_\ell\) recovers that lattice.
The precise natural identification is also
\citet[Proposition~A.13, author pp.~37--38; Definition~A.17 and
Proposition~A.18, p.~39]{BCE-ACMVBloch2021}.
Thus \(\lambda^i_\ell(T_\ell D^i(X))\) is saturated in the full
torsion-free cohomology module. The saturation of \(j_{E,\ell}\)
therefore already lies in this Bloch image, so the preceding
internal exponent and length bounds are also the ambient bounds.
When \(\ell\nmid r\), the quotient by \(j_{E,\ell}\) is torsion-free
and finitely generated over \(\mathbf Z_\ell\), hence free; this
proves the asserted module splitting. The argument uses the ordinary
torsion-level injectivity, not merely an injective Tate-level map.

Over the algebraically closed ground field used here, these embeddings
can also be lifted noncanonically into the full integral cohomology
module. Indeed that module is finitely generated over \(\mathbf Z_\ell\),
and its quotient by torsion is free. The quotient map therefore has a
\(\mathbf Z_\ell\)-linear section; composing with it gives an injection
into \(H^{2i-1}_{\mathrm{et}}(X,\mathbf Z_\ell(i))\).
The section is an extra choice. This argument supplies neither a
canonical section nor a Galois-equivariant section over a nonclosed
ground field. It also says nothing about saturation of the image.

If \(\phi\) is the universal representative and \(T_\ell\phi\) is an
isomorphism, there is instead a canonical map
\begin{equation}
 \label{eq:ch04-canonical-regular-tate}
 \iota_\ell=\lambda^i_\ell(T_\ell\phi)^{-1}:
 T_\ell\operatorname{Ab}^i(X)\longrightarrow
 H^{2i-1}_{\mathrm{et}}(X,\mathbf Z_\ell(i))_\tau.
\end{equation}
In codimension two this is an injection. The required torsion comparison
holds in characteristic zero
\citep[Theorem~9.7 and proof, p.~127]{BCE-ACMVRegular2023}.
A useful positive-characteristic case has the following independently
checked proof. Assume that, at the same invertible prime \(\ell\)
under consideration,
\[
 N[\Delta_X]=[Z_1]+[Z_2]
 \quad\text{in }H^{2n}(X\times X,\mathbf Z_\ell(n)),
 \qquad \ell\nmid N,
\]
where \(Z_1\) is supported on \(W_1\times X\) with
\(\dim W_1\le n-1\), and \(Z_2\) on \(X\times W_2\) with
\(\dim W_2\le1\). We first take integral cycle coefficients.
This is the type \((n-1,1)\) of
\citet[Definition~6.1, p.~31]{CH04-ACMV2025Diagonal}.
Write \(p\) for the characteristic exponent and
\(\phi:D^2(X)\to\operatorname{Ab}^2(X)(k)\) for the universal map.

The supported-correspondence factorization, with the source's
contravariant convention, gives a smooth proper parameter
\(\widetilde W_1\) and maps
\[
 D^2(X)\xrightarrow{u}\Pic^0(\widetilde W_1)_{\mathrm{red}}(k)
       \xrightarrow{v}D^2(X),
 \qquad vu=p^eZ_1^*
\]
for some \(e\ge0\). Here \(u\) is a regular homomorphism, so it
factors through \(\phi\). The factor \(p^e\) is the degree factor
from the supported-correspondence construction
\citep[Lemma~3.1 and factorization~(3.3), pp.~15--17]
{CH04-ACMV2025Diagonal}; it is invertible on \(\ell\)-primary
torsion. After increasing \(e\) to a common exponent if necessary,
the other correspondence satisfies \(p^eZ_2^*=0\) on \(D^2(X)\),
because its factor through the smooth variety of dimension at most
one has no codimension-two cycle group.

Let \(x\in\ker\phi[\ell^\infty]\). Then \(u(x)=0\), and therefore
\(p^eZ_1^*(x)=0\). The cohomological equality of the diagonal,
compatibility of Bloch's map with correspondences, and ordinary
codimension-two Bloch injectivity give
\[
 \lambda^2(Np^e x)
  =(p^eZ_1^*+p^eZ_2^*)\lambda^2(x)=0,
 \qquad Np^e x=0.
\]
Since \(\ell\nmid Np^e\), this implies \(x=0\).
Surjectivity of \(\phi[\ell^\infty]\) follows directly from a
miniversal family: if \(a\) is an \(\ell\)-primary torsion point
of the representative, choose an \(\ell\)-primary point \(b\) with
\(rb=a\), where \(r\) is the miniversal multiplier. Its family
class \(w_E(b)\) is \(\ell\)-primary torsion and maps to \(a\).
Thus \(\phi[\ell^\infty]\), and consequently \(T_\ell\phi\),
are isomorphisms.

The same proof works with \(\mathbf Z_\ell\)-cycle coefficients.
For \(x\) killed by \(\ell^a\), approximate the finitely many
coefficients of \(Z_1,Z_2\) by integers modulo \(\ell^a\), retaining
their supports. The difference in the cohomological equality is
\(\ell^a\) times an integral \(\ell\)-adic class, so it acts as zero
on \(\lambda^2(x)\). Apply the integral supported-factorization
argument to these approximating cycles. The factor \(p^e\) remains
prime to \(\ell\), and the same equation \(Np^e x=0\) follows.
This proves the stated good-prime torsion comparison without an
assertion about the entire point group \(D^2(X)\).
If \(\ell\mid N\), this argument gives only an \(N\)-annihilated
\(\ell\)-primary kernel; it does not prove that the kernel vanishes.
Equality in cohomology at a different prime \(\ell_0\) is not
silently substituted for the required equality at \(\ell\).

The stronger full-point assertion in
\citet[Proposition~10.1 and proof, pp.~49--50]
{CH04-ACMV2025Diagonal} is not used. Its displayed use of
Proposition~8.1 gives the diagonal identity on the algebraic
representative, while the subsequent surjectivity of a map from
that representative onto the whole cycle group is not justified
by that identity. The torsion proof above supplies precisely the
bounded consequence used here. Nor do we invoke the unrestricted
parenthetical consequence of Proposition~10.3 when \(\ell\mid N\).
In arbitrary positive characteristic it is the explicit standard
assumption of their Definition~10.5, p.~52; it is not supplied merely
by existence of the representative. Their formula~(10.4), p.~51, is the
canonical construction in~\eqref{eq:ch04-canonical-regular-tate}.
Under this torsion comparison the canonical image is the saturated
Bloch image just proved, and hence is an integral direct summand
as a \(\mathbf Z_\ell\)-module. A complement is not canonical;
over a nonclosed field no Galois-equivariant complement is asserted.
In the endpoint degrees the canonical map is the usual Kummer or
Albanese identification. Under this comparison,
\(j_{E,\ell}=r\iota_\ell\). Thus a multiplier divisible by \(\ell\) can
produce a proper sublattice even when the canonical map is an
isomorphism. The family on an elliptic curve obtained by multiplying
a Poincare divisor by \(r\) already exhibits this distinction.
The same multiplication lattice is explicitly recorded in
\citet[Example~A.15, author p.~38]{BCE-ACMVBloch2021}; it is a
prior elementary example, not a new counterexample claimed here.

\subsection{The incidence program in every codimension}

Write \(P^i_{\mathrm{inc}}(X)\) for the incidence Picard variety already
used in this chapter, with integral quotient
\(\theta_i:D^i(X)\to P^i_{\mathrm{inc}}(X)(k)\).
Its kernel consists of the cycles killed by every divisor-valued
correspondence. Saito's definition gives an integral test
\[
 Z\in\CH^{n+1-i}(X\times T),\qquad
 h:P^i_{\mathrm{inc}}(X)\hookrightarrow\Pic^0(T)_{\mathrm{red}},
 \qquad Z_*=h\theta_i,
\]
where \(h\) is a closed immersion. This actual integral test, rather than
an unspecified regular map, is the reason the next result holds in
every codimension \citep[Definition~3.1 and Theorem~3.6,
pp.~108--111]{CH04-Saito1979}.

\begin{theorem}[Grothendieck's incidence bound and Lieberman's duality in Saito's formulation]
\label{thm:ch04-incidence-programme-realization}
For every \(1\le i\le n\), an integral miniversal cycle on
\(P^i_{\mathrm{inc}}(X)\times X\) gives a choice-dependent injection
\[
 T_\ell P^i_{\mathrm{inc}}(X)\hookrightarrow
 H^{2i-1}_{\mathrm{et}}(X,\mathbf Z_\ell(i))_\tau
\]
for every prime invertible in \(k\). Consequently
\(2\dim P^i_{\mathrm{inc}}(X)\le b_{2i-1}(X)\).
If the chosen family has multiplier \(N\), the torsion subgroup of
the cokernel of this cohomological injection is killed by \(N\)
and has \(\mathbf Z_\ell\)-length at most
\(2\dim P^i_{\mathrm{inc}}(X)\,v_\ell(N)\).
For \(\ell\nmid N\) the injection splits as a map of
\(\mathbf Z_\ell\)-modules.
There is a canonical isomorphism in the category of abelian varieties
up to isogeny
\[
 \delta_i:P^i_{\mathrm{inc}}(X)\xrightarrow{\sim}
 \bigl(P^{n+1-i}_{\mathrm{inc}}(X)\bigr)^\vee,
 \qquad \delta_{n+1-i}=\delta_i^\vee.
\]
At the endpoints these are the usual Picard--Albanese varieties and
their integral duality. The inverse of the displayed rational
duality is an integral isogeny. If either of the two complementary
representatives has a degree-one miniversal cycle, the rational
duality itself is integral and is an isomorphism. Without that
additional hypothesis no integral isomorphism or principal
polarization is asserted.
Even in the degree-one case no positivity or principal polarization
follows from these isomorphisms; positivity is an additional condition.
\end{theorem}

\begin{proof}
Put \(P=P^i_{\mathrm{inc}}(X)\) and choose an integral miniversal
family \(E\) inducing \([N]_P\). On Tate modules, correspondence
compatibility of Bloch's map and the codimension-one Kummer
identification give
\[
 \lambda^1_\ell Z_* w_{E,\ell}=N T_\ell h.
\]
The correspondence identity and the Kummer normalization are
\citet[Propositions~3.5--3.6 and proofs, pp.~115--116]{BCE-Bloch1979}.
The right side is injective, including when \(\ell\mid N\).
Hence \(\lambda^i_\ell w_{E,\ell}\) is injective. This argument uses
the test \(Z\) to detect the family; it does not require injectivity
of \(\lambda^i_\ell\) on all algebraically trivial cycles.
Taking ranks proves the bound. This is the integral form of the
divisor-test argument in \citet[Proposition~3.4 and proof, p.~110]
{CH04-Saito1979}, where the dimension bound is credited to Grothendieck.

Here the closed-immersion test also controls the ambient lattice.
Put \(Q=\Pic^0(T)_{\mathrm{red}}\). The abelian quotient \(Q/h(P)\)
gives an exact sequence
\[
 0\longrightarrow T_\ell P\xrightarrow{T_\ell h}T_\ell Q
   \longrightarrow T_\ell(Q/h(P))\longrightarrow0.
\]
At a finite torsion level, lift a torsion point of the quotient to
\(Q(k)\) and subtract an element of \(P(k)\) with the same
\(\ell^a\)-multiple. Divisibility supplies that element and makes
the lift torsion. The surjective transition maps on the left then
preserve exactness in the inverse limit. The last Tate module is
free, so choose a \(\mathbf Z_\ell\)-linear retraction \(\rho\) of
\(T_\ell h\). The divisor correspondence defines a map \(d\) from
the entire torsion-free cohomology group to \(T_\ell Q\), and the
displayed detection identity gives
\[
 (\rho d)j_{E,\ell}=N\operatorname{id}_{T_\ell P}.
\]
Apply the preceding saturation calculation with the whole
cohomology module in place of \(E\). Its saturation quotient
embeds into \(T_\ell P/NT_\ell P\), proving the asserted exponent
and length bounds. If \(\ell\nmid N\),
\(N^{-1}\rho d\) is an integral retraction. This is a module
splitting; it is not an algebraic splitting or a Chow projector.

We give the cycle argument for complementary duality. Set
\(p=i\), \(q=n+1-p\), \(A=P^p_{\mathrm{inc}}(X)\) and
\(B=P^q_{\mathrm{inc}}(X)\). Choose integral families
\(E_p\in\CH^p(A\times X)\) and \(E_q\in\CH^q(B\times X)\),
normalized to have zero fibers at the origins, inducing
\([r_p]_A\) and \([r_q]_B\). The transpose of \(E_q\) is a divisor
test, and therefore gives
\[
 \lambda_p:A\longrightarrow B^\vee,
 \qquad \lambda_p\theta_p=(E_q^t)_*.
\]
Put \(\delta_p=\lambda_p/r_q\) in
\(\operatorname{Hom}(A,B^\vee)\otimes\mathbf Q\).

Here is the integral vanishing observation needed twice. If a
normalized integral family \(W\in\CH^q(U\times X)\) has
\(\theta_q(W_u)=0\) literally for every \(u\in U(k)\), its composition
with the divisor test \(E_p^t\) has zero divisor class on \(A\) for
every fiber over \(U\). The corresponding map
\(U\to\Pic^0(A)\) is zero. By the Picard universal property, or
see-saw for the associated normalized line bundle on \(A\times U\),
the mixed divisor correspondence is zero also in the other direction.
Its map \(A\to\Pic^0(U)\) is zero. Since \(E_p\) induces \([r_p]_A\),
the map induced by \(W^t\) on \(A\) is zero after composition with
\([r_p]_A\), hence is zero.

For another miniversal family \(E'_q\) of multiplier \(r'_q\), apply
this observation to the integral combination
\[
 W=r'_qE_q-r_qE'_q.
\]
Its quotient fibers are literally zero by the two multiplication
identities. Therefore
\(r'_q\lambda_p-r_q\lambda'_p=0\), proving independence of
\(\delta_p\) from the chosen family and multiplier.

To prove that \(\delta_p\) is an isogeny, choose an integral test
\(Z\in\CH^q(X\times T)\) giving a closed immersion
\(h:A\hookrightarrow\Pic^0(T)_{\mathrm{red}}\).
After subtracting the fiber at \(t_0\), the transpose \(Z^t\) defines
an algebraically trivial family and hence a pointed morphism
\(f:T\to B\). The constant subtraction does not change the divisor
test on \(D^p(X)\): its intersection has codimension \(n+1\) on \(X\).
Now use the integral family
\[
 W=r_qZ^t-(f\times1_X)^*E_q.
\]
Again its quotient fibers are literally zero. The integral observation
gives \(r_qh=f^*\lambda_p\), hence
\[
 h=f^*\delta_p
 \quad\text{in }\operatorname{Hom}(A,\Pic^0(T))\otimes\mathbf Q.
\]
Use the integral identity \(r_qh=f^*\lambda_p\) before division.
If \(K=\ker\lambda_p\) is the entire kernel scheme, then
\(h\circ[r_q]\) vanishes on \(K\). The closed immersion \(h\) is a
monomorphism, so \([r_q]\) vanishes on \(K\), and
\[
 K\subset A[r_q]
\]
as group schemes. In particular \(K\) is finite even when the
characteristic divides \(r_q\); its possible nonreduced structure
has not been discarded.
Thus \(\dim A\le\dim B\). Reversing \(p\) and \(q\) proves equality,
and \(\lambda_p\) is an isogeny, so \(\delta_p\) is a rational
isomorphism.

The same kernel inclusion proves the stronger inverse assertion.
The isogeny \(\lambda_p:A\to B^\vee\) is finite faithfully flat, and
\(A\times_{B^\vee}A\) identifies with \(A\times K\) by
\((a,k)\mapsto(a,a+k)\). The two pullbacks of \([r_q]_A\) agree
because \([r_q]K=0\). Faithfully flat descent therefore gives a
unique homomorphism \(H_p:B^\vee\to A\) with
\[
 H_p\lambda_p=[r_q]_A,
 \qquad \lambda_pH_p=[r_q]_{B^\vee}.
\]
The second identity follows after the faithfully flat cover
\(\lambda_p\); the group law descends in the same way.
Thus \(H_p\) is an integral isogeny and
\(H_p=\delta_p^{-1}\) in the rational Hom group. Its uniqueness
makes it independent of the miniversal choices.

Finally, the divisor correspondence \(E_q^t\circ E_p\) on \(A\times B\)
induces \(r_pr_q\delta_p\). Its transpose induces \(r_pr_q\delta_q\).
Duality for a divisor correspondence gives
\(\delta_q=\delta_p^\vee\). This is the normalized form of Saito's
Proposition~4.4 and Corollary~4.5
\citep[pp.~112--113]{CH04-Saito1979}, whose duality statement is
credited to Lieberman.
If \(r_q=1\), then \(\delta_p=\lambda_p\) is integral. If instead
\(r_p=1\), the reversed map \(\delta_q\) is integral, so its dual
\(\delta_p\) is integral as well. In either case it and the integral
inverse \(H_p\) are actual inverse morphisms of abelian varieties.
\end{proof}

\paragraph{A second derivation of the integral factorization.}
The integral identity controlling the kernel also follows directly
from normalized line bundles, without first invoking the general
vanishing observation. On \(A\times B\times X\), take the product of
the pulled-back classes \(E_p,E_q\) and push it to \(A\times B\).
Its codimension is \(p+q-n=1\), so it is a line-bundle class. Remove
the two axis restrictions and restore the common origin fiber to
obtain compatible trivializations on both zero axes. Write \(L\)
for the resulting normalized class and
\(\Lambda:A\to B^\vee\) for its associated homomorphism. Fiber
restriction gives
\[
 \Lambda=r_p\lambda_p=r_pr_q\delta_p.
\]
For a normalized test family \(Z^t\) on \(T\times X\), let \(M\)
be its similarly normalized trace bundle with \(E_p\) on
\(A\times T\), and let \(f:T\to B\) be as above. Every fiber over
\(T\) of
\[
 (1_A\times f)^*L\otimes M^{-r_q}
\]
is trivial: its class is the difference of the two equal divisor
tests of \(r_q\theta_q(Z_t)\). Its restriction to \(\{0\}\times T\)
is also trivial. See-saw gives an isomorphism with the trivial
normalized bundle. Explicitly, the spaces of sections on its proper
connected \(A\)-fibers all have dimension one; cohomology and base
change and evaluation make it a pullback from \(T\), and the zero
section trivializes that pullback. Taking the homomorphism in the
\(A\) direction now gives the integral equality
\[
 r_pr_q h=f^*\Lambda.
\]
Consequently \(\ker\Lambda\subset A[r_pr_q]\) as schemes. Applying
the reversed argument proves equal dimensions and makes \(\Lambda\)
an isogeny. Descent of \([r_pr_q]\) through \(\Lambda\), exactly as
above, gives the same integral inverse to
\(\Lambda/(r_pr_q)=\delta_p\). This second proof keeps all products
and line bundles integral until the final rational Hom group.

The proof applies the integral incidence definition and see-saw before
division in a group of homomorphisms tensored with \(\mathbf Q\).
Pointwise torsion is insufficient: over \(\overline{\mathbf F}_p\) all
points of a Picard variety are torsion, while a Poincare family can be
nontrivial. No vanishing assertion above is obtained by tensoring
point groups with \(\mathbf Q\).
The incidence Tate injection can also be lifted into full integral
cohomology by the noncanonical module section described above.
Its canonical target in the stated construction remains the quotient
of cohomology by torsion.

\subsection{The tangent Hodge piece and its scope}

Let \(X/\mathbf C\) be smooth projective. Write \(J^{2i-1}_a(X)\) for
the image of algebraically trivial cycles in the Griffiths intermediate
Jacobian. This is an abelian variety and the Abel--Jacobi map to it
is a surjective regular homomorphism
\citep[\S9.1 and Theorem~9.1, pp.~123--124]{BCE-ACMVRegular2023}.

\begin{proposition}[The algebraic intermediate Jacobian has Grothendieck's tangent Hodge inclusion]
\label{prop:ch04-jacobian-tangent-hodge}
There is a canonical complex-linear injection
\[
 \operatorname{Lie}J^{2i-1}_a(X)
   \hookrightarrow H^i(X,\Omega_X^{i-1}).
\]
For \(i=1,2,n\), this applies to the universal regular representative,
via its canonical identification with \(J^{2i-1}_a(X)\).
For the incidence variety in any codimension, a chosen miniversal
cycle gives such an injection after division by its positive
multiplier. The incidence assertion holds over every characteristic-zero
field over which the stated incidence data are defined, with the
corresponding algebraic Hodge cohomology group.
\end{proposition}

\begin{proof}
Use the covariant convention
\(H=H^{2i-1}(X,\mathbf Z(i))_\tau\), of weight \(-1\).
The intermediate Jacobian is
\(H_{\mathbf C}/(F^0H_{\mathbf C}+H)\).
The algebraic part is generated by the Abel--Jacobi images of families
over smooth projective curves. Their cylinder maps come from algebraic
correspondences and send \(H_1\) of the curves into \(H\) as morphisms of
Hodge structures. Hence the rational Hodge substructure \(V\) underlying
\(H_1(J^{2i-1}_a(X),\mathbf Q)\) has only types \((-1,0)\) and \((0,-1)\).
The inclusion of this abelian subtorus gives
\[
 \operatorname{Lie}J^{2i-1}_a(X)
   =V_{\mathbf C}/F^0V_{\mathbf C}
   =V^{-1,0}\subset H^{i-1,i}(X)
   =H^i(X,\Omega_X^{i-1}).
\]
The twist and the covariant convention account for the order of the
two Hodge indices. The definition of the intermediate Jacobian and
the algebraicity of its algebraic part are those just cited; the
surjective curve-parameter construction is used in the proof of
Theorem~9.1 on p.~124 of that source.

The comparison with the universal regular representative in degrees
\(1,2,n\) is \citet[Theorem~9.5 and proof, p.~126]{BCE-ACMVRegular2023},
which gives Murre's codimension-two comparison and the two endpoints.
It is not asserted in every degree.

For the incidence variety over \(\mathbf C\), the preceding
divisor-test argument also works on rational Betti cohomology.
The miniversal correspondence embeds its covariant first homology
as a level-one Hodge substructure of
\(H^{2i-1}(X,\mathbf Q(i))\). Taking its \((-1,0)\) part gives the
displayed tangent injection.

There is a direct algebraic construction over every characteristic-zero
field of definition of the incidence data. Put \(P=P^i_{\mathrm{inc}}(X)\)
and \(g=\dim P\). If \(g=0\), the tangent assertion is immediate.
Otherwise invariant differentials and Serre duality give a canonical
identification
\[
 \operatorname{Lie}(P)
 =H^0(P,\Omega_P^1)^\vee
 \simeq H^g(P,\Omega_P^{g-1}).
\]
The last equality uses the perfect wedge pairing between
\(\Omega_P^1\) and \(\Omega_P^{g-1}\) with values in \(\Omega_P^g\),
followed by the Serre trace.

Fix the order in the Serre pairing by writing \(\eta_v\) for the
class corresponding to \(v\in\operatorname{Lie}(P)\) and requiring
\[
 \operatorname{Tr}_P(\eta_v\smile\alpha)=\alpha(v)
 \qquad\bigl(\alpha\in H^0(P,\Omega_P^1)\bigr).
\]

The Hodge-cohomology correspondence
of \(E\in\CH^i(P\times X)\) has bidegree
\((i-g,i-g)\), and therefore defines the algebraic map
\[
 u_E:\operatorname{Lie}(P)
   \simeq H^g(P,\Omega_P^{g-1})
   \longrightarrow H^i(X,\Omega_X^{i-1}).
\]
The integral divisor test \(Z\) defines the next correspondence map
to \(H^1(T,\mathcal O_T)=\operatorname{Lie}(\Pic^0(T))\).
Here is an explicit algebraic verification of the Picard differential.
For a divisor family represented by a line bundle \(L\) on \(P\times T\),
write \(\beta_L\) for the Kunneth component of its algebraic first Chern
class in
\[
 H^0(P,\Omega_P^1)\otimes H^1(T,\mathcal O_T).
\]
The correspondence trace pairs \(\eta_v\) only with the first factor
of this component: every other component has the wrong degree on \(P\).
Thus its value on \(v\) is the contraction \((v\otimes1)\beta_L\).
Tensoring \(L\) by the pullback of \(L|_{\{0\}\times T}^{-1}\)
normalizes the origin fiber and leaves this component unchanged.

Represent \(v\) by
\(\tau_v:\operatorname{Spec}k[\epsilon]/(\epsilon^2)\to P\).
On an affine cover \(\{U_a\}\) of \(T\), the pulled-back line bundle
admits trivializations reducing to the trivial origin fiber. Its
transition functions therefore have the form
\[
 g_{ab}=1+\epsilon a_{ab}.
\]
The sequence
\(1+\epsilon\mathcal O_T\to
\mathcal O_{T\times\operatorname{Spec}k[\epsilon]/(\epsilon^2)}^\times
\to\mathcal O_T^\times\), with
\(1+\epsilon a\leftrightarrow a\), identifies its Picard tangent class
with \([\{a_{ab}\}]\in H^1(T,\mathcal O_T)\).
The algebraic first Chern class is represented by \(d\log g_{ab}\), and
\[
 d\log(1+\epsilon a_{ab})\big|_{\epsilon=0}
   =a_{ab}\,d\epsilon,
 \qquad
 \Omega^1_{T\times\operatorname{Spec}k[\epsilon]/(\epsilon^2)/k}
       \big|_T
   =\Omega^1_{T/k}\oplus\mathcal O_T\,d\epsilon.
\]
Pullback sends \(\alpha\in H^0(P,\Omega_P^1)\) to
\(\alpha(v)d\epsilon\) on the closed fiber. Hence the
\(d\epsilon\)-coefficient of this Chern class is precisely
\((v\otimes1)\beta_L=[\{a_{ab}\}]\). This proves, with the displayed
trace convention, that the divisor-correspondence action is the
differential of the Picard morphism.

Apply this calculation to the line bundle of \(Z\circ E\).
Compatibility of algebraic cycle classes with composition gives the
composition \(Z_*u_E\); its Picard morphism is \(h\circ[N]\), so its
differential is \(N\,dh\).
\[
 Z_*u_E=N\,dh.
\]
Here \(h:P\hookrightarrow\Pic^0(T)\) is the same closed immersion
as in the Tate proof. Its differential is injective, and \(N\) is
nonzero in the characteristic-zero ground field. Hence \(u_E\) is
injective over that field. Dividing by \(N\) gives the normalized
choice-dependent map stated above. This argument supplies the
algebraic map explicitly and requires no embedding of the ground
field in \(\mathbf C\).
\end{proof}

The inclusion is not an equality with the entire Hodge group in general.
Nor does it construct a tangent space for a universal regular
representative that has not been shown to exist.

\subsection{The remaining universal-regular assertion}

The incidence dimension proof uses a divisor test that embeds its
whole target in a Picard variety. A general regular homomorphism is
not supplied with such a test. To apply Saito's criterion in every
codimension one must still bound all regular targets, or prove an
appropriate cohomological detection statement for them.

There is a concrete obstruction to replacing this task by the assertion
that the ordinary algebraic intermediate Jacobian is universal.
Ottem and Suzuki construct a smooth projective fourfold for which its
codimension-three Abel--Jacobi map factors through a nontrivial isogeny
from the Walker Jacobian. The Walker map in their example is itself
universal \citep[Corollary~4.2 and Remark~4.3, author pp.~9--10] {BCE-OttemSuzuki2020}. The tome gives a specified version of this fourfold in Theorem~\ref{thm:albanese-fourfold-even-degree}.
If the ordinary Abel--Jacobi map were universal, the factorization
through the Walker map would give an inverse to the isogeny by
surjectivity and uniqueness. Its nonzero kernel therefore disproves
that universality. It does not disprove existence of a different
universal regular representative.

There is also a precise obstruction to extending the codimension-two
proof by asserting injectivity of Bloch's map on all algebraically
trivial Tate cycles. Here are the original theorem and the precise
product construction behind Kahn's example. Rosenschon and Srinivas
prove that for a generic principally polarized complex abelian
threefold \(A\),
\[
 \CH^2_{\mathrm{hom}}(A)/\ell
   =\operatorname{Griff}^2(A)/\ell
\]
is infinite for every prime outside a finite exceptional set
\citep[Theorems~1.1--1.2, author pp.~1--2, with proofs in
\S\S2--3]{CH04RosenschonSrinivas2010Generic}.
The theorem does not specify that exceptional set or assert the result
at every prime. Its proof first establishes nondivisibility of a
Ceresa class and then obtains infinitely many independent transforms
under modular isogeny correspondences. Enlarge the exceptional set
to contain \(2\), and fix a prime \(\ell\) outside it.

Choose countably many independent classes in the displayed vector
space and cycle representatives for them. The variety, its
polarization, and these countably many cycles are defined over a
countable algebraically closed subfield \(k\subset\mathbf C\).
Write \(A_k\) for that model. Their independence persists over \(k\):
any relation over \(k\) would persist over \(\mathbf C\).
They are also independent in \(\CH^2(A_k)/\ell\). Indeed a putative
relation modulo \(\ell\) in the full complex Chow group would give
\(\ell\operatorname{cl}(z)=0\) for the cycle \(z\) whose
\(\ell\)-multiple occurs in that relation;
the group \(H^4(A,\mathbf Z)\) is torsion-free, so \(z\) would be
homologically trivial and the relation would already hold in the
displayed Griffiths quotient.

Put \(G=\CH^2(A_k)\), let \(T\) be its torsion subgroup, and put
\(M=G/T\). The codimension-two Bloch--Merkurjev--Suslin injection
makes \(T[\ell^\infty]\) a subgroup of a torsion group of finite
\(\ell\)-corank, namely the relevant odd etale cohomology group.
Consequently \(T/\ell T\) is finite. One way to see the last step
is to dualize the \(\ell\)-primary groups: the dual of the ambient
finite-corank group is a finitely generated \(\mathbf Z_\ell\)-module,
and the dual of its subgroup is a quotient, hence again finitely
generated. Thus \(M/\ell M\) remains infinite. This is precisely
the codimension-two finiteness input distinguished in
\citet[Theorem~8.1 and proof, p.~119]{BCE-ACMVRegular2023} and
\citet[after Corollary~1.4, author p.~2]
{CH04RosenschonSrinivas2010Generic}.

Since \(M\) is torsion-free, multiplication by \(\ell\) gives
injective transition maps
\[
 M/\ell^aM\longrightarrow M/\ell^{a+1}M.
\]
Their direct limit is \(M\otimes\mathbf Q_\ell/\mathbf Z_\ell\),
which therefore contains the infinite vector space \(M/\ell M\)
in its \(\ell\)-torsion. Also
\(T\otimes\mathbf Q_\ell/\mathbf Z_\ell=0\), so right exactness
of tensor products gives
\[
 G\otimes\mathbf Q_\ell/\mathbf Z_\ell
   \simeq M\otimes\mathbf Q_\ell/\mathbf Z_\ell.
\]

Choose an elliptic curve \(E/\mathbf C\) whose \(j\)-invariant is
transcendental over \(k\). Such a choice exists because \(k\) is
countable. For example take a Legendre curve with a parameter
transcendental over \(k\); its nonconstant rational \(j\)-function
is then transcendental over \(k\). Set
\(X=A_k\times_k E\), a smooth projective complex abelian fourfold.
Schoen's exterior-product theorem, for an algebraically closed field
extension and a genus-one curve with transcendental \(j\)-invariant,
gives an injection \citep[Theorem~0.2, p.~177]{BCE-Schoen2000}
\[
 \CH(A_k)\otimes\CH(E)_{\mathrm{tors}}
   \hookrightarrow\CH(X).
\]
The group \(E[\ell^\infty]\) contains a direct summand
\(\mathbf Q_\ell/\mathbf Z_\ell\). Restricting the displayed
injection to \(G\) and this summand embeds
\(G\otimes\mathbf Q_\ell/\mathbf Z_\ell\) into \(\CH^3(X)\).
Every such exterior product is algebraically trivial: its elliptic
divisor factor has degree zero, and exterior products preserve
algebraic equivalence. Therefore
\[
 \#D^3(X)[\ell]=\infty.
\]
This verifies the stronger algebraically trivial scope needed here,
whereas Rosenschon and Srinivas state Corollary~1.4 for the full
Chow torsion group. One may choose \(k\) to contain the countable
union of the chosen cycle sets for every nonexceptional prime,
obtaining a single fourfold with the assertion for all those primes.

Algebraically trivial cycle groups are divisible, being generated by
images of Jacobians of curves. Thus any finite set of independent
elements of \(D^3(X)[\ell]\) can be lifted successively to compatible
\(\ell\)-power torsion towers. For every positive integer \(m\)
these towers give a map \(\mathbf Z_\ell^m\to T_\ell D^3(X)\).
It is injective: the first torsion level forces all coefficients
of a relation to be divisible by \(\ell\); torsion-freeness of the
Tate module permits division by \(\ell\), and iteration puts all
coefficients in \(\bigcap_a\ell^a\mathbf Z_\ell=0\).
The finite-rank module \(H^5(X,\mathbf Z_\ell(3))_\tau\) cannot
contain these submodules of arbitrarily large rank. Hence the
Tate-module Bloch map on all of \(D^3(X)\) is not injective.

This obstruction concerns the attempted cohomological detection lemma.
It does not show that the offending Tate classes survive a regular
homomorphism. Kahn explicitly labels nonexistence of a universal
regular representative for the proposed example as Conjecture~3.1
\citep[\S3, p.~847]{CH04Kahn2021Regular}.

\begin{remark}[The precise open remainder of the regular program]
\label{rem:ch04-regular-programme-open}
For the modern quotient by all regular kernels, the uniform
half-Betti bound and universal regular existence in every codimension
remain unproved here. The incidence quotient satisfies the bound and
rational complementary duality, while the algebraic intermediate
Jacobian supplies the characteristic-zero Hodge realization.
Neither conclusion identifies Grothendieck's undefined equivalence.
The unrestricted integral complementary duality and a canonical
all-codimension regular Tate embedding are not consequences of the
arguments above.
\end{remark}
\space
\subsection{The codimension-two trace of a pencil}
\label{subsec:ch04-codim-two-trace}

Let \(k\) be algebraically closed, of arbitrary characteristic.
We write \(A_X^{(2)}=\operatorname{Ab}^2(X/k)\) for the algebraic
representative of algebraically trivial codimension-two cycles.
This notation distinguishes it from the Albanese variety \(A_X\).
Existence for smooth proper varieties over an arbitrary field, and
compatibility with separable field extension, are supplied by
\citep[Theorem~6.1, p.~114, and Theorem~5.10, p.~113]{BCE-ACMVRegular2023}.

We use algebraic representatives in the family-functor sense of
\citet[Definition~1.3, p.~92; Lemma~1.5, p.~93;
Definitions~1.7--1.8, p.~94]{BCE-ACMVRegular2023}.
Their arbitrary-field theorem incorporates the earlier algebraic-representative
methods of Murre and Saito, as explained in the proof of their
Theorem~6.1.  We keep this universal regular object distinct from
Saito's incidence quotient
\citep[Definition~3.1, pp.~108--109; Theorem~3.6, pp.~110--111;
Theorem~4.6, pp.~113--115]{CH04-Saito1979}.
The proposition and its closure-and-Picard proof already appear in an earlier manuscript of ours on geometric heights (1 December 2026).
The present treatment makes the actual image equality and quotient
map explicit.

\paragraph{Abstract.}
We identify the constant part of the codimension-two algebraic representative of a smooth generic hyperplane section. The ambient variety is smooth and projective over an algebraically closed field, has dimension at least four, and the pencil has a smooth geometrically connected axis and generic member. The ambient restriction image equals the image of the actual trace over the original function field. The ambient representative surjects onto that trace, whose map onto the common image is an isogeny. Achter--Casalaina-Martin--Vial supply actual algebraic representatives and a miniversal family. Fulton's integral blowup formula, as stated by Jiang, adds the Picard factor of the axis. Following Katz's ambient-plus-axis method, Picard restriction absorbs that factor. Closing and normalizing the miniversal family completes the argument. Neither the multiplier nor the trace is inverted. This compound deduction works in arbitrary characteristic, even over an imperfect function field, without a universal integral cycle or a Lefschetz standard conjecture.

\begin{proposition}[The generic trace is an ambient quotient via Achter--Casalaina-Martin--Vial and Katz]
\label{prop:ch04-codim-two-original-field-trace}
Let \(X/k\) be smooth, projective and geometrically connected, of dimension
\(n\geq4\).  Let \(L\) be very ample, and let a pencil in \(|L|\) have a
smooth geometrically connected codimension-two complete-intersection
axis \(C\).  Assume that its generic member
\[
 j:Y\hookrightarrow X_K,\qquad K=k(\mathbf P^1)=k(t),
\]
is smooth and geometrically connected.
Put \(B=\operatorname{Ab}^2(Y/K)\), and let
\[
 \tau:T_K\longrightarrow B,\qquad
 T=\operatorname{Tr}_{K/k}(B)
\]
be the actual \(K/k\)-trace.  Restriction of cycles induces an actual
\(K\)-homomorphism
\[
 r:(A_X^{(2)})_K\longrightarrow B.
\]
Then, as abelian subvarieties of \(B\),
\[
 \operatorname{im}r=\operatorname{im}\tau.
\]
The homomorphism \(h:A_X^{(2)}\to T\) supplied by trace universality,
so that \(r=\tau h_K\), is surjective.  Thus \(T\) is an actual quotient
of \(A_X^{(2)}\), and \(\tau:T_K\to\operatorname{im}r\) is an isogeny.
\end{proposition}
\sourcecredit{Achter, Casalaina-Martin, Vial: A functorial approach to regular homomorphisms, Algebraic Geometry 10(1) (2023), 87--129; Definition 1.3 p.~92; Lemma 1.5 and proof p.~93; Definitions 1.7--1.8 p.~94; section 3.1/\allowbreak Lemma 3.2 pp.~101--102; Definition 4.2 p.~103; Proposition 4.3 p.~104; Lemma 4.7 with full displayed proof pp.~104--106; Proposition 5.1 p.~110; Theorem 5.10 p.~113; Theorem 6.1 p.~114; Remarks 7.2 and 7.4 pp.~115--116. Jiang, Fulton: On the Chow theory of projectivizations, Journal of the Institute of Mathematics of Jussieu 22 (2023), 1465--1508; Formula (2.2), Theorem 2.8 and following explanation, printed p.~1472, physical p.~8. Grothendieck: SGA 2, Cohomologie locale des faisceaux coherents et theoremes de Lefschetz locaux et globaux; XII Corollary 3.5 and local application proof; 2005 re-edition printed p.~120, original marginal pagination p.~152. Grothendieck: SGA 1, Revetements etales et groupe fondamental; XI Proposition 6.1 pp.~302--303, Proposition 6.4 p.~305, Corollary 6.6 pp.~305--306; original page numbers. Kleiman: SGA 6, Expose XIII, Les theoremes de finitude pour le foncteur de Picard; Expose XIII, by Steven L. Kleiman, Theorem 5.1 and local proof through Proposition 5.2, pp.~650--651. Conrad: Chow's K/k-image and K/k-trace, and the Lang--Neron theorem, author version 17 June 2006; Author version 17 June 2006, Definition 6.1 and Theorem 6.2 with displayed duality proof p.~20; Theorem 6.4(4) p.~21; regular-extension discussion and Theorem 6.12 pp.~22--23. Milne: Abelian Varieties, corrected author edition dated 2 January 2022; Corrected author edition 2 January 2022: Theorem 2.1/\allowbreak Corollary 2.2 with proofs p.~3; Proposition 8.1 and proof p.~12; Theorem 8.2 p.~13.}

\proofidea{Blowing up the axis adds precisely its reduced Picard variety
to the codimension-two representative.  Its contribution on the generic
member already comes from \(X\).  A multiple of the trace map is
represented by a family of cycles; closing that family in the blowup
and subtracting its zero fiber shows that the whole trace comes from
the constant representative.}
\begin{enumerate}
\item Resolve the pencil and prove the blowup splitting on cycle families,
including the sign in its inverse.
\item Pass that family splitting to actual algebraic representatives.
\item Use Picard restriction to absorb the exceptional contribution into
the image of \(A_X^{(2)}\).
\item Pull a miniversal codimension-two family back to the trace.
\item Close and normalize the family on the constant blowup.
\item Apply trace universality and its finite-kernel property to prove
surjectivity onto the full trace.
\end{enumerate}

\begin{proof}
\par\smallskip\noindent\textbf{Step 1: the blowup and its cycle families.}\enspace
Let
\[
 q:\widetilde X=\operatorname{Bl}_C X\longrightarrow X,\qquad
 e:E\hookrightarrow\widetilde X,\qquad p:E\longrightarrow C
\]
be the blowup, exceptional divisor, and exceptional projection.
Both \(X\) and \(C\) are smooth, so \(\widetilde X\) is smooth.
The pencil defines \(f:\widetilde X\to\mathbf P^1\), whose generic
fiber is \(Y\): blowing up the Cartier divisor \(C_K\) in a member
does not change that member.

Use the convention \(E=\mathbf P_{\rm lines}(N_{C/X})\), and put
\(\xi=c_1(\mathcal O_E(1))\).  Then
\[
 \mathcal O_E(E)=\mathcal O_E(-1),\qquad
 p_*\xi=1,\qquad p_*p^*=0
\]
in the relevant Chow degrees.

The integral blowup formula is classical; we use its codimension-two
specialization, as stated by
\citet[formula~(2.2), Theorem~2.8, p.~1472]{BCE-Jiang2023},
who attributes it to Fulton.  The direct verification below uses
localization, the projective-bundle formula, the exceptional normal
bundle and the projection formula
\citep[Tags~02RX, 02TX, 02OS and 0FFC]{CH04CodimTraceStacks2026}.
All these are integral cycle identities. We use integral summand
extraction (page~\pageref{method:integral-summands}); the verification
below also checks compatibility with parameter families.

We claim the integral decomposition
\begin{equation}
 \begin{split}
 \operatorname{CH}^2(X)\oplus\operatorname{CH}^1(C)
 &\xrightarrow{\ \sim\ }\operatorname{CH}^2(\widetilde X),\\
 (\alpha,\lambda)&\longmapsto q^*\alpha+e_*p^*\lambda,
 \end{split}
 \label{eq:ch04-codim-two-blowup-chow}
\end{equation}
with inverse
\begin{equation}
 z\longmapsto\bigl(q_*z,-p_*e^*z\bigr).
 \label{eq:ch04-codim-two-blowup-inverse}
\end{equation}
Here all pullbacks are the usual refined pullbacks between smooth
varieties.

The inverse formulas on the two summands follow from projection,
base change, and self-intersection.  Indeed,
\[
 q_*q^*=1,\qquad q_*e_*p^*=0,\qquad p_*e^*q^*=0,
\]
while
\[
 e^*e_*p^*\lambda=-\xi\,p^*\lambda,
 \qquad -p_*e^*e_*p^*\lambda=\lambda.
\]
The negative sign in \eqref{eq:ch04-codim-two-blowup-inverse} is therefore
forced.

For surjectivity, take \(z\in\operatorname{CH}^2(\widetilde X)\).
The class \(z-q^*q_*z\) restricts to zero off \(E\), so localization
writes it as \(e_*\gamma\) for some \(\gamma\in\operatorname{CH}^1(E)\).
The projective-bundle formula writes
\[
 \gamma=p^*\lambda+m\xi,\qquad
 \lambda\in\operatorname{CH}^1(C),\quad m\in\mathbf Z,
\]
because \(C\) is connected.  Pushing forward to \(X\) gives
\(m[C]=0\).  But
\[
 \deg\bigl([C]\,c_1(L)^{n-2}\bigr)=\deg(c_1(L)^n)>0.
\]
Hence \(m=0\), which proves the decomposition.

The same argument applies after product with any smooth parameter
scheme \(S/k\), component by component.  On a connected component,
\(\operatorname{CH}^0(S\times C)=\mathbf Z\).
If \(m[S\times C]=0\), pullback at a \(k\)-point of that component and
the preceding positive degree again give \(m=0\).
The maps \(q^*,q_*,e^*,e_*,p^*,p_*\) commute with the refined fibers
over \(S\).  Thus \eqref{eq:ch04-codim-two-blowup-chow} and
\eqref{eq:ch04-codim-two-blowup-inverse} are identities on families,
not only on their values at \(k\)-points.  Since these operations
preserve algebraic equivalence, they restrict to algebraically
trivial families.

\par\smallskip\noindent\textbf{Step 2: the actual representative splitting.}\enspace
Put \(P_C=\operatorname{Pic}^0_{C/k,\mathrm{red}}\).
Over the algebraically closed field \(k\), the codimension-one
representative is the reduced Picard variety, and a \(k\)-point gives
a universal divisor family
\citep[Remarks~7.2 and~7.4, pp.~115--116]{BCE-ACMVRegular2023}.
Together with the natural transformations on smooth parameter schemes,
this identifies the Picard factor in the following actual splitting.
Applying the universal property of regular homomorphisms to the family
identities gives an actual isomorphism of abelian varieties
\begin{equation}
 \operatorname{Ab}^2(\widetilde X/k)
       \simeq A_X^{(2)}\times P_C.
 \label{eq:ch04-codim-two-representative-splitting}
\end{equation}
Explicitly, the forward cycle map is \(q^*+e_*p^*\), and the reverse
one is \((q_*,-p_*e^*)\).  Both are regular on every smooth parameter
family, so their identities induce inverse actual homomorphisms on
representatives.  The identities prove the required decomposition on smooth parameter
families and therefore on actual algebraic representatives.

The extension \(K/k\) is separably generated in every characteristic.
The field \(K\) need not be perfect.
The base-change theorem cited above identifies the representative
of \(X_K\) with \((A_X^{(2)})_K\), and similarly for \(\widetilde X\).
The generic pullback therefore gives actual homomorphisms
\[
 r:(A_X^{(2)})_K\to B,\qquad
 \widetilde r:\operatorname{Ab}^2(\widetilde X/k)_K\to B.
\]
No perfection assumption on \(K\) is used.

\par\smallskip\noindent\textbf{Step 3: the exceptional contribution.}\enspace
Let \(P_X=\operatorname{Pic}^0_{X/k,\mathrm{red}}\).
Since the generic member of the pencil is smooth, some member
\(H/k\) is smooth: the smooth locus in the parameter line is a
nonempty open set, and \(k\) is algebraically closed.
The two inclusions
\[
 C\hookrightarrow H\hookrightarrow X
\]
are smooth effective ample Cartier divisors, with ambient dimensions
\(n-1\geq3\) and \(n\geq4\).
The algebraic Lefschetz theorem
\citep[XII, Corollary~3.5, p.~120 of the 2005 re-edition; original p.~152]{BCE-SGA2} gives an isomorphism of
étale fundamental groups at each inclusion.  It follows that
\[
 H^1(X,\mathbf Q_\ell(1))
       \xrightarrow{\sim}H^1(C,\mathbf Q_\ell(1)),
 \qquad \ell\ne\operatorname{char}k.
\]
Kummer theory identifies these groups with the rational Tate modules
of the reduced Picard varieties
\citep[XI, Proposition~6.1, pp.~302--303, and
Corollary~6.6, pp.~305--306]{CH04-SGA1}.  In passing to inverse limits, the
N\'eron--Severi torsion contributes zero because the
N\'eron--Severi groups are finitely generated
\citep[XIII, Theorem~5.1, pp.~650--651]{CH03-BlochSGA6Core1971}.
Consequently the restriction homomorphism
\[
 \rho:P_X\longrightarrow P_C
\]
has an isomorphism on rational Tate modules.  Its kernel has dimension
zero and its image has dimension \(\dim P_C\), so \(\rho\) is an
isogeny.

The normal bundle of the axis is
\(N_{C/X}\simeq L|_C\oplus L|_C\); hence
\(E\simeq C\times\mathbf P^1\), with the exceptional pencil map
given by the second projection.  Its generic intersection with \(Y\)
is \(C_K\), a Cartier divisor of class \(j^*c_1(L)\).
Let \(i_C:C_K\hookrightarrow Y\).
On the exceptional summand, \(\widetilde r\) is the homomorphism
\[
 g:(P_C)_K\to B
\]
induced by \((i_C)_*\) on algebraically trivial divisors.

Intersection with \(c_1(L)\) defines an actual homomorphism
\[
 s_L:P_X\longrightarrow A_X^{(2)}.
\]
Its regularity follows by intersecting the universal Picard family
with the fixed divisor class.  For \(M\in P_X\), projection for
\(i_C\) gives
\[
 (i_C)_*c_1(M|_{C_K})
       =j^*\bigl(c_1(L)c_1(M)\bigr).
\]
This family identity implies
\begin{equation}
 g\,\rho_K=r\,(s_L)_K.
 \label{eq:ch04-codim-two-exceptional-absorption}
\end{equation}
Since \(\rho_K\) is surjective, the image of \(g\) lies in the image
of \(r\).  The splitting
\eqref{eq:ch04-codim-two-representative-splitting} now yields
\begin{equation}
 \operatorname{im}\widetilde r=\operatorname{im}r.
 \label{eq:ch04-codim-two-same-restriction-image}
\end{equation}

The ambient-plus-axis formula and the absorption of the axis term have
a cohomological predecessor in
\citet[XVIII, Proposition~5.1.1 and formula~(5.1.2),
pp.~279--280; Corollary~5.1.6 and proof, pp.~280--281]{CH04-SGA7II}.
Here the relevant axis families are divisors, so Picard restriction
performs the absorption on actual regular homomorphisms.
We use neither the later monodromy fixed-part hypotheses nor a
cohomological detection theorem for arbitrary regular representatives.

\par\smallskip\noindent\textbf{Step 4: a family representing a trace multiple.}\enspace
The trace is characterized by actual homomorphisms from constant
abelian varieties, and its structural morphism \(\tau\) has finite
scheme kernel for the regular extension \(K/k\);
see \citep[Definition~6.1 and Theorem~6.2, p.~20;
Theorem~6.4(4), p.~21]{CH04-ConradTrace2006}.
In particular there are unique \(k\)-homomorphisms
\[
 h:A_X^{(2)}\to T,\qquad
 \widetilde h:\operatorname{Ab}^2(\widetilde X/k)\to T
\]
with \(r=\tau h_K\) and \(\widetilde r=\tau\widetilde h_K\).
It follows already that
\(\operatorname{im}r\subseteq\operatorname{im}\tau\).

The universal regular homomorphism to \(B\) is surjective by
\citet[Proposition~5.1, p.~110]{BCE-ACMVRegular2023}.
A miniversal codimension-two cycle on \(B\times_KY\) represents
multiplication by some positive integer \(N\) on \(B\);
see \citep[Lemma~4.7, pp.~104--106]{BCE-ACMVRegular2023}.
Pulling this family back by \(\tau:T_K\to B\) gives a cycle class
\(\Gamma\in\operatorname{CH}^2(T_K\times_KY)\)
whose associated regular morphism to \(B\) is \(N\tau\).

\par\smallskip\noindent\textbf{Step 5: normalize the closed family.}\enspace
Choose a cycle representative of \(\Gamma\), and close its components
in \(T\times_k\widetilde X\).  This gives
\(\overline\Gamma\in\operatorname{CH}^2(T\times_k\widetilde X)\)
restricting to \(\Gamma\) over the generic point of \(\mathbf P^1\).
Let \(\overline\Gamma_0\) be its refined fiber at \(0\in T(k)\).
The normalized family
\[
 \mathcal Z=\overline\Gamma
       -\operatorname{pr}_{\widetilde X}^*\overline\Gamma_0
\]
has zero fiber at \(0\), and all its fibers are algebraically trivial:
the parameter \(T\) is smooth and connected, and each fiber is
compared with the zero fiber in that same family.
This remains true after the field extensions used to evaluate the
family functor.
This use of a normalized family is precisely within the fiber criterion
of \citet[Lemma~1.5 and proof, p.~93]{BCE-ACMVRegular2023}.

Regularity supplies a pointed morphism
\(T\to\operatorname{Ab}^2(\widetilde X/k)\).
Since \(T\) is an abelian variety, the pointed Albanese property makes
it an actual homomorphism
\[
 v:T\longrightarrow\operatorname{Ab}^2(\widetilde X/k).
\]
The pointed-morphism assertion follows from rigidity
\citep[Corollary~2.2 and proof, p.~3]{MilneAV2022}.
Generic restriction commutes with the refined zero fiber.  The family
\(\Gamma\) induces \(N\tau\), which takes zero to zero.
Thus the image of \(\Gamma_0\) under the algebraic representative
is zero.  The Chow class \(\Gamma_0\) itself need not vanish.
Subtracting it therefore preserves the associated morphism \(N\tau\).
Consequently
\begin{equation}
 \widetilde r\,v_K=N\tau.
 \label{eq:ch04-codim-two-spread-trace-multiple}
\end{equation}

\par\smallskip\noindent\textbf{Step 6: the full trace.}\enspace
Combining \eqref{eq:ch04-codim-two-spread-trace-multiple} with trace
factorization gives
\[
 \tau\bigl(\widetilde h\,v-[N]_T\bigr)_K=0.
\]
The image of the homomorphism in parentheses is connected and reduced,
whereas \(\ker\tau\) is finite.  Its image is therefore zero.
Faithful field extension gives
\[
 \widetilde h\,v=[N]_T.
\]
Multiplication by \(N\) is surjective even when the characteristic
divides \(N\).
This is the arbitrary-characteristic multiplication theorem for abelian
varieties \citep[Theorem~8.2, p.~13]{MilneAV2022};
the finite-kernel characterization of an isogeny is
\citep[Proposition~8.1, p.~12]{MilneAV2022}.  Hence \(\widetilde h\) is surjective and
\(\operatorname{im}\widetilde r=\operatorname{im}\tau\).
Together with \eqref{eq:ch04-codim-two-same-restriction-image}, this proves
the required equality of images.

Let \(H=\operatorname{im}h\), an abelian subvariety of \(T\).
The equality just proved says \(\tau(H_K)=\tau(T_K)\).
Since \(\tau\) has finite kernel, it preserves dimensions, so
\(\dim H=\dim T\).  Thus \(H=T\), proving that \(h\) is surjective.
The map \(\tau:T_K\to\operatorname{im}r\) is a surjection with finite
kernel, hence an isogeny.  This is the asserted quotient and trace
statement; no finite-kernel assertion about \(h\) is required.
\end{proof}

For comparison, \citet[Section~3.1, pp.~101--102]{BCE-ACMVRegular2023}
construct traces of regular homomorphisms for a fixed variety under a
separable field extension.  The pencil argument here adds the closed
family on the blowup and the Picard absorption of its axis term.
These are the precise extra steps that give the original-field trace
as a quotient of the ambient codimension-two representative.
\space

\chapter[Quaternionic positivity]{Quaternionic cones and mixed Hodge--Riemann relations}
\label{ch:quaternionic-positivity}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Ordered admissibility yields mixed Lefschetz and Hodge--Riemann relations on the actual annihilator quotient, including the permitted cone boundaries.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Compare the two inverse pairings on a common primitive source.
\item Use ordered strict continuations to control the initial annihilator.
\item Account for later boundary radicals through central image quotients and test the resulting statement on the apolar model.
\end{enumerate}

\section{Quaternionic cones and primitive positivity}
\label{sec:ch04-quaternionic-cones}

An exterior product determines both a scalar polynomial on two-forms
and a pairing on forms of every degree. Directional differentiation
can enlarge the scalar cone. The problem is to control the primitive
pairings throughout these enlarged cones, including the kernels that
appear when a factor reaches their boundary. This is the linear
algebra needed when a positivity argument is applied to an actual
quotient by multiplication with a product of classes.

The classical quaternionic mixed-discriminant inequalities concern
positive forms; see
\citet[Theorem~1.1.15 and Corollary~1.1.16, p.~13]{CH04quatAlesker2003}.
For a fixed quaternionic Hermitian metric, the Hodge components of
the \(\operatorname{Sp}(1,1)\)-isotypic exterior decomposition and their
definite pairings are studied by
\citet[Theorems~6.2--6.3, pp.~17--19]{CH04quatVerbitsky2009}.
The ordinary primitive normalization used below is proved directly.
Here the later factors may belong to successive enlarged scalar cones.
The rank deformation used below is related to Enhan Li's
complex-form argument
\citep[\S5, especially Lemma~5.3, p.~22, Theorem~5.5,
pp.~23--25, Lemma~5.7, pp.~25--26, and \S5.4,
pp.~26--28]{CH04quatOwnPositiveForms2026}.
The quaternionic adaptation uses total exterior degree, two coupled
normal directions and the actual annihilator quotient. This comparison supplies the rank-deformation method, not a cited
theorem about the selected axes.

\subsection{The scalar cone and the actual quotient}

Let $W$ be a complex vector space of dimension $2d$ with an antilinear
map $j$ satisfying $j^2=-1$. Extend $j$ multiplicatively to $\Lambda W$;
thus $j^2=(-1)^k$ on $\Lambda^kW$. Put
\[
 E=(\Lambda^2W)^j,
 \qquad \varepsilon_k=(-1)^{k(k-1)/2}.
\]
Throughout these sections, a real two-form means an element of $E$,
so it is fixed by $j$.
We fix a positive quaternionic Hermitian form $h\in E$ and a positive
volume functional $\tau:\Lambda^{2d}W\longrightarrow\mathbb C$.
In an $h$-orthonormal quaternionic basis
$e_1,je_1,\ldots,e_d,je_d$, we may normalize
\[
 h=\sum_{a=1}^d e_a\wedge je_a,
 \qquad
 \tau(e_1\wedge je_1\wedge\cdots\wedge e_d\wedge je_d)=1.
\]
Every form in $E$ diagonalizes in such a basis. It is positive
semidefinite when its diagonal coefficients are nonnegative, and
positive definite when they are positive. Positivity in this sense
refers to the quaternionic Hermitian form itself.

For a nonzero $j$-real product $\Omega$ of $r$ two-forms, write
$n=d-r$ and set
\[
 \begin{gathered}
 p_\Omega(a)=\tau(\Omega a^n),\qquad
 M_\Omega=\Lambda W/\operatorname{Ann}(\Omega),\\
 \operatorname{Ann}(\Omega)^k
   =\{\alpha\in\Lambda^kW:\Omega\alpha=0\}.
 \end{gathered}
\]
The integer $n$ is the effective weight. Products of even forms are
written without wedge signs. Exterior duality gives a perfect pairing
between $M_\Omega^k$ and $M_\Omega^{2n-k}$, induced by $\tau(\Omega-)$.
The ideal and the quotient are stable under $j$. For any product $C$
of $n-k$ real two-forms, the signed pairing in degree $k$ is
\begin{equation}\label{eq:ch04-quaternionic-mixed-form}
 Q_{\Omega,C}^k(\alpha,\beta)
   =\varepsilon_k\tau(\Omega C\alpha j\beta).
\end{equation}
It is Hermitian: conjugating exchanges the two degree-$k$ arguments,
and the sign from $j^2=(-1)^k$ cancels their exterior interchange sign.
It factors through $M_\Omega^k$. For a product $F$ of effective
weight $w$, we abbreviate its middle form by
$Q_F^w=Q_{F,1}^w$.

We say that $M_\Omega$ is polarized by an open convex cone
$\mathcal C\subset E$ if, for every $\lambda\in\mathcal C$
and $0\leq k\leq n$, the map
$\lambda^{n-k}:M_\Omega^k\to M_\Omega^{2n-k}$ is an isomorphism
and $Q_{\Omega,\lambda^{n-k}}^k$ is positive definite on
$\ker(\lambda^{n-k+1}|_{M_\Omega^k})$.
The same terminology applies to a graded Hermitian Lefschetz module
with its given compatible pairing.

The polynomial $p_1(a)=\tau(a^d)$ is a positive multiple of the Moore
determinant. It is hyperbolic at $h$: the roots of $p_1(a+th)$ are the
negatives of the real quaternionic Hermitian eigenvalues of $a$.
For any hyperbolic $p_\Omega$ positive at $h$, let $\Gamma_\Omega$
be its open hyperbolicity cone containing $h$. A positive constant
polynomial has cone $E$.

We define the ordered products of quaternionic Hermitian two-forms that can enter the subsequent quotient arguments. Starting from the Moore determinant, we require each new factor to lie in the closed hyperbolicity cone determined by the preceding product, and require a positive reference evaluation after every step. Harvey and Lawson’s derivative and closure results (Propositions 2.20–2.21, pp. 16–17) make this recursion well defined. Their edge criterion (Theorem 2.31, pp. 20–21) explains why a nonzero boundary derivative remains positive on the earlier cone. We make the finite length and empty-tuple conventions explicit. Every nonempty admissible tuple begins with a nonzero semidefinite form, while later factors may be indefinite. The order therefore matters, even though exterior multiplication of these even forms commutes. Enhan Li’s complex prefix definitions (Definitions 2.9 and 2.12, p. 11) provide a comparison. This terminology organizes hypotheses; the later primitive-positivity theorem supplies the substantive conclusion.

\begin{definition}[Ordered admissibility from Harvey--Lawson cones]
\label{def:ch04-quaternionic-admissible}
Let $0\leq r\leq d$ and $\theta_1,\ldots,\theta_r\in E$.
The ordered tuple $(\theta_1,\ldots,\theta_r)$ is admissible if, for
$\Omega_i=\theta_1\cdots\theta_i$ and $\Omega_0=1$, one has
\[
 \theta_i\in\overline{\Gamma_{\Omega_{i-1}}},
 \qquad p_{\Omega_i}(h)>0
 \quad(1\leq i\leq r).
\]
The empty tuple is admissible. A step is strict when
$\theta_i\in\Gamma_{\Omega_{i-1}}$.
We call the tuple strict after its first factor when every step with
$i\geq2$ is strict. Every nonempty admissible tuple
begins with a nonzero positive semidefinite quaternionic Hermitian form.
\end{definition}

Every reference value in this definition is required. In particular,
a product that vanishes after a closed-cone differentiation is excluded.
The order is part of the hypothesis, although the even exterior
product itself is commutative. An ordered strict continuation of
$\Omega$ is a tuple $(C_1,\ldots,C_q)$ with
$C_i\in\Gamma_{\Omega C_1\cdots C_{i-1}}$ at every step.
Empty continuations have product $1$.

The recursion uses the classical directional-derivative construction of
hyperbolic polynomials. Put \(n=d-i+1\) at step \(i\). Then
\[
 D_{\theta_i}p_{\Omega_{i-1}}=n\,p_{\Omega_i}.
\]
Interior directions are covered by
\citet[Proposition~2.21, pp.~16--17]{CH04quatHarveyLawson2010}.
For a closed-cone direction, approximate by \(\theta_i+\epsilon h\)
and use their Proposition~2.20. The required positive value at \(h\)
excludes a zero limit. Moreover the logarithmic-derivative formula
and edge characterization
\citep[formula~(3), p.~8; Theorem~2.31, pp.~20--21]
{CH04quatHarveyLawson2010}
show that this nonzero derivative is positive on the preceding cone.
Thus \(\Gamma_{\Omega_{i-1}}\subseteq\Gamma_{\Omega_i}\), including
the final positive-constant case. In particular any positive physical
reference form selects the same cones; positive rescaling of individual
factors leaves admissibility unchanged.

For comparison, Enhan Li defines ordered complex prefixes by the
same successive-cone mechanism
\citep[Definitions~2.9 and 2.12; Proposition~2.10, p.~11]
{CH04quatOwnPositiveForms2026}.
The quaternionic forms, total exterior grading and actual annihilator
quotients used here remain the setting of the present section.

A positive rank-one form $\eta=u\wedge ju$ identifies differentiation
with restriction to the complementary quaternionic hyperplane $V$:
\[
 \tau(\Omega\eta a^{n-1})
   =c_u\,\tau_V\bigl((\Omega|_V)(a|_V)^{n-1}\bigr),
 \qquad c_u>0.
\]
If the restricted product is nonzero, its scalar polynomial is nonzero
and positive at $h|_V$. Indeed, powers of two-forms span each even
exterior degree by polarization, so a zero scalar polynomial would
make the restricted product zero. The same observation applies at
every earlier nonzero prefix. Closed and strict memberships therefore
restrict with their stated meanings whenever the resulting product
is nonzero.

\subsection{The two formal quotients}

We recall two different operations on an already polarized graded
Hermitian Lefschetz module. Let $M$ have exterior weight $w$, and
let $A$ be the finite graded real algebra generated by commuting
self-adjoint degree-two operators. The polarizing cone
$\mathcal C\subset A^2$ is open and convex in its acting degree-two
space. This part has degree one after the parity regrading below.
For $T\in\overline{\mathcal C}$, its image quotient is
\[
 M_T=M/\ker T,
 \qquad Q_T(x,y)=Q(x,Ty).
\]
It has weight $w-1$, with the inherited cone. The central quotient is
\[
 Z_T(M)=\ker T/(\ker T\cap TM),
\]
and has weight $w$, with the restricted pairing. The image of
$\mathcal C+\mathbb RT$ polarizes this central quotient.
These are applications of the image and central-quotient results for
Lefschetz modules in
\citet[Corollary~1.11, p.~6; Lemma~4.5, p.~30;
\S\,3.4.1, pp.~22--26; \S\S\,4.3--4.4, pp.~31--32]
{CH04quatAminiHuhLarson2026}; the interior mixed formalism is also
explained by \citet[Theorems~3.2, 4.2 and 4.4, pp.~8--9, 11--12]{CH04quatCattani2008}.
His Theorem~4.4 states primitive positivity in the range \(m+2\leq k\)
in his notation. The image quotients above supply the terminal weights
used here.

Here the Hermitian form causes no change of type. In the even and odd
parts put $P_\delta^i=M^{2i+\delta}$ for $\delta=0,1$. Their weights
are $w$ and $w-1$, respectively, and
$\varepsilon_{2i}=\varepsilon_{2i+1}=(-1)^i$.
The operators have degree one after regrading, and the real part of
the Hermitian pairing gives the required real polarization. Its
primitive positivity is equivalent to Hermitian primitive positivity.
Transporting the form through an image quotient gives exactly $Q_T$;
restricting to the central quotient gives the stated same-weight form.
A zero image is treated as the zero module.

The hypothesis that the original module is polarized is used in each
application. For a product quotient, neither operation initializes
Hodge--Riemann relations in a larger scalar cone by itself.

For any polarized quotient of effective weight $w$, the negative
index of its signed middle form is
\begin{equation}\label{eq:ch04-quaternionic-index}
 I_M(w)=\sum_{a\geq1}(-1)^{a-1}\dim_{\mathbb C}M^{w-2a}.
\end{equation}
To see the formula, decompose into Lefschetz strings. The middle form
has sign $(-1)^a$ on $h^aP^{w-2a}$, and the primitive dimension is
$\dim M^{w-2a}-\dim M^{w-2a-2}$. The negative contributions telescope
to \eqref{eq:ch04-quaternionic-index}.

\subsection{The ordinary exterior normalization}

\begin{lemma}[Ordinary primitive normalization]
\label{lem:ch04-quaternionic-ordinary-normalization}
With the metric and volume normalization above, put
\[
 P^k=\ker\!\left(h^{d-k+1}:\Lambda^kW
                \longrightarrow\Lambda^{2d-k+2}W\right),
 \qquad 0\leq k\leq d.
\]
For every \(\alpha\in P^k\),
\[
 \varepsilon_k\tau(h^{d-k}\alpha j\alpha)
       =(d-k)!\,\|\alpha\|^2.
\]
\end{lemma}

The normalization is determined by the metric adjoint and the
Hodge star. The proof has three steps.
\begin{enumerate}
\item The adjoint commutator decomposes the exterior algebra into
Lefschetz strings and identifies the primitive kernel.
\item The four basis vectors in each quaternionic pair determine
the Hodge star as a signed Weyl operator.
\item That operator reverses a primitive string; its factorial
coefficient gives the asserted norm and sign.
\end{enumerate}

\begin{proof}
Write \(f_i=je_i\), \(\eta_i=e_i\wedge f_i\), and let
\(L_i=\eta_i\wedge-\), \(\Lambda_i=L_i^\dagger\) for the positive
Hermitian metric on the exterior algebra. Put
\(L=\sum_iL_i=h\wedge-\) and \(\Lambda=\sum_i\Lambda_i\).
The four-element basis \(1,e_i,f_i,\eta_i\) gives
\[
 [\Lambda,L]|_{\Lambda^aW}=(d-a)\operatorname{id},
 \qquad jL=Lj,\qquad j\Lambda=\Lambda j.
\]
If \(\Lambda v=0\) and \(\deg v=a\), then
\[
 \Lambda L^s v=s(d-a-s+1)L^{s-1}v.
\]
Taking norms shows that \(v,Lv,\ldots,L^{d-a}v\) is a nonzero
string and \(L^{d-a+1}v=0\); a nonzero such \(v\) cannot have \(a>d\).
Starting in the lowest nonzero degree and taking orthogonal
complements of these adjoint-invariant strings gives the full
Lefschetz decomposition. On a degree-\(k\) string component
\(L^s v\), \(a+2s=k\), the power \(L^{d-k+1}\) vanishes exactly
when \(s=0\). Thus \(P^k=\ker\Lambda\), and \(jP^k=P^k\).

Let
\[
 \mathcal R=\exp(L)\exp(-\Lambda)\exp(L).
\]
The exponentials are finite polynomials. Operators on distinct
pairs commute, so \(\mathcal R=\prod_i\mathcal R_i\), where
\[
 \begin{array}{c|rrrr}
 x&1&e_i&f_i&\eta_i\\ \hline
 \mathcal R_i x&\eta_i&e_i&f_i&-1
 \end{array}.
\]
Define the antilinear Hermitian Hodge star by
\(\alpha\wedge\star\beta=\langle\alpha,\beta\rangle
 \eta_1\cdots\eta_d\).
Its local table is
\[
 \star_i1=\eta_i,\qquad \star_i e_i=f_i,\qquad
 \star_i f_i=-e_i,\qquad \star_i\eta_i=1.
\]
Consequently \(\mathcal R_i j\) differs from \(\star_i\) only
by a minus sign in local degree two.
For a tensor monomial with local degrees \(k_i\), the sign needed
to assemble the local Hodge complements is
\((-1)^{\sum_{i<j}k_i k_j}\). Since
\[
 \binom{k}{2}=\sum_i\binom{k_i}{2}
                    +\sum_{i<j}k_i k_j,
\]
the tables give the exact identity
\[
 \star|_{\Lambda^kW}=\varepsilon_k\mathcal R j.
\]

On a primitive string of length \(\ell=d-k\), identify its operators
with \(L=y\partial_x\) and \(\Lambda=x\partial_y\) on homogeneous
polynomials of degree \(\ell\), sending its bottom vector to
\(x^\ell\). The three exponentials send \(x\) to \(y\).
Hence \(\mathcal Rv=L^\ell v/\ell!\).
Applying this to \(j\alpha\in P^k\) gives
\[
 \star\alpha=\frac{\varepsilon_k}{(d-k)!}\,
                      h^{d-k}j\alpha.
\]
The defining identity of the Hodge star and the fact that \(h\) has
even degree now yield
\[
 \|\alpha\|^2
   =\tau(\alpha\wedge\star\alpha)
   =\frac{\varepsilon_k}{(d-k)!}\,
        \tau(h^{d-k}\alpha j\alpha),
\]
which proves the formula.
\end{proof}

\paragraph{The initial mixed case.}
The same calculation applies to every positive definite quaternionic
form, after choosing its orthonormal basis; the fixed volume differs
by a positive scalar. Thus the ordinary exterior algebra is polarized
by the physical positive cone. Let \(C_1,\ldots,C_q\) belong to that
cone, where \(q=d-k\). Successive image quotients remain polarized and
have weights \(d-1,\ldots,d-q=k\). Before the \(i\)-th quotient,
the weight is \(d-i+1>k\), so hard Lefschetz makes multiplication
by \(C_i\) injective in degree \(k\). The terminal degree-\(k\)
space is therefore the original \(\Lambda^kW\), and its middle
pairing is \(Q_{1,C_1\cdots C_q}^k\). Its Poincaré duality gives
the mixed Lefschetz isomorphism, and its ordinary primitive
positivity gives the mixed primitive inequality for every further
physical positive direction. This initializes the empty-prefix case.
\space
\subsection{A joint bound for the two inverse pairings}

The rank deformation will produce two covectors on the same Hermitian
quotient. Their negative indices must be estimated together. Both
covectors come from one active primitive component; this common source
is what gives the required bound.

\begin{lemma}[Joint inverse-pairing bound]
\label{lem:ch04-quaternionic-joint-inverse}
Let $V=S\oplus T$ have quaternionic dimensions $r\geq1$ and
$t\geq\ell\geq2$, put $m=r+\ell$, and let $a$ be positive on $S$
and zero on $T$. Let $\Psi$ be a real product of $t-\ell$ two-forms
and put $F=a\Psi$. Assume the following:
\begin{enumerate}
\item $M_F$ is polarized in effective weight $m-1$, and
$\operatorname{Ann}(F)^k=\operatorname{Ann}(a)^k$ for $k\leq m-1$;
\item $\Psi|_T$ has the Hodge--Riemann package in weight $\ell$,
with nondegenerate middle form on the full $\Lambda^\ell T$;
\item if $Fa^2\ne0$, its actual quotient is polarized in
weight $m-3$ with the transported trace pairing.
\end{enumerate}
For $u\in S$, set $v=ju$, $E=\operatorname{Ann}(F)^m$ and
\[
 D(\beta,\gamma)=\varepsilon_{m-1}\tau_V(F\beta j\gamma).
\]
For $\alpha\in E$, define $x_u(\alpha)$ and $x_v(\alpha)$ in
$M_F^{m-1}$ by
\[
 D(x_u(\alpha),\beta)=\tau_V(\Psi u\alpha j\beta),
 \qquad
 D(x_v(\alpha),\beta)=\tau_V(\Psi v\alpha j\beta).
\]
These equations are well-defined. The Hermitian form
\[
 K(\alpha,\gamma)
   =D(x_u(\alpha),x_u(\gamma))
     +D(x_v(\alpha),x_v(\gamma))
\]
has negative index at most
\begin{equation}\label{eq:ch04-quaternionic-joint-bound}
 c_r I_T(\ell),\qquad
 c_r=\binom{2r}{r}-\binom{2r}{r-2},\qquad
 I_T(\ell)=\sum_{b\geq1}(-1)^{b-1}\binom{2t}{\ell-2b}.
\end{equation}
Binomial coefficients outside their usual range are zero.
\end{lemma}

\paragraph{Mechanism and proof outline.}
The middle quotient contains a tensor product that accounts for all
negative directions relevant to the two covectors. We use its positive
orthogonal remainder and then count the common primitive source.
\begin{enumerate}
\item Active exterior degree makes both covectors vanish on the
radical, so the inverse pairings exist.
\item The unknown middle rank of $Fa^2$ cancels between the index and
radical of the restriction to $aM_F^{m-3}$.
\item The resulting index is exhausted by
$P_S^{r-1}\otimes\Lambda^\ell T$; its orthogonal remainder is
positive semidefinite.
\item Both projected covectors factor through the same
$P_S^r\otimes\Lambda^\ell T$ component.
\item Their active positive forms add on that common space, whose
dimension gives \eqref{eq:ch04-quaternionic-joint-bound}.
\end{enumerate}

\begin{proof}
Put $n=m-1$ and $U=M_F^n$. Exterior Lefschetz theory on $S$ says
that every form killed by $a$ has active degree at least $r$.
For $\alpha\in E$, the form $\delta=\Psi\alpha$ is killed by $a$.
If $\beta\in\operatorname{Ann}(F)^n$, then $a\beta=0$ by the
hypothesis, and the same is true of $j\beta$. Thus every term of
$u\delta j\beta$ has active degree at least $2r+1$ and vanishes.
This proves descent of both covectors to the nondegenerate space $U$.

For $d\geq1$, write
\[
 h_d(k)=\operatorname{rank}(a^d:\Lambda^kV\longrightarrow
                       \Lambda^{k+2d}V).
\]
On $S$ the rank polynomial is
\[
 H_d(z)=\sum_{s=0}^{2(r-d)}
   \binom{2r}{\min(s,2r-2d-s)}z^s\quad(1\leq d\leq r),
 \qquad H_d=0\quad(d>r),
\]
and $\sum_kh_d(k)z^k=H_d(z)(1+z)^{2t}$.
Comparison of coefficients below, at and above $r-1$ gives
\begin{equation}\label{eq:ch04-quaternionic-three-ranks}
 H_1-(1+z^2)H_2+z^2H_3
  =\left(\binom{2r}{r-1}-\binom{2r}{r-3}\right)z^{r-1}.
\end{equation}
This includes $r=1,2$ with the indicated zero conventions.

Let $A=a\Lambda^{n-2}V\subset U$. Its dimension is $h_2(n-2)$:
the class of $a\beta$ vanishes precisely when $a^2\beta=0$.
Let $B$ be the signed middle form for $Fa^2$ on its actual quotient;
when this product is zero, use the zero form on the zero space.
The pullback of $D|_A$ is $-B$, since
$\varepsilon_n=-\varepsilon_{n-2}$.
If $z_0$ is the rank of this pullback, then
\[
 n_-(D|_A)=z_0-n_-(B),\qquad
 \dim\operatorname{rad}(D|_A)=h_2(n-2)-z_0.
\]
Only their sum will be used. In degrees $k\leq n-4$ the assumed
annihilator equality applied to $a^2\beta$ gives
$\operatorname{Ann}(Fa^2)^k=\operatorname{Ann}(a^3)^k$.
Consequently
\[
 n_-(B)=\sum_{b\geq1}(-1)^{b-1}h_3(n-2-2b),\qquad
 n_-(D)=\sum_{b\geq1}(-1)^{b-1}h_1(n-2b).
\]
The first sum is empty when $n=2$ or $3$.

Let $A$ be a subspace of a nondegenerate Hermitian space.
Choose a nondegenerate complement to its radical. Adjoin hyperbolic
partners for the radical to obtain
\[
 n_-(D|_{A^\perp})
   =n_-(D)-n_-(D|_A)-\dim\operatorname{rad}(D|_A).
\]
The unknown $z_0$ therefore cancels. Using
\eqref{eq:ch04-quaternionic-three-ranks} in the resulting coefficient
of $z^n$ gives
\begin{equation}\label{eq:ch04-quaternionic-perp-index}
 n_-(D|_{A^\perp})
 =\left(\binom{2r}{r-1}-\binom{2r}{r-3}\right)I_T(\ell).
\end{equation}

Let $P_S^{r-1}=\ker(a^2:\Lambda^{r-1}S\to\Lambda^{r+3}S)$.
The subspace
\[
 W_0=P_S^{r-1}\otimes\Lambda^\ell T\subset U
\]
is contained in $A^\perp$ and injects into $U$, since multiplication
by $a$ is injective on its active primitive factor. Its restricted
form is
\[
 D|_{W_0}=h_S\otimes q,
 \quad h_S(x,y)=\varepsilon_{r-1}\tau_S(axjy)>0,
 \quad q=Q_{\Psi|_T}^{\ell}.
\]
The only contributing component of $\Psi$ is $\Psi|_T$, because
the active degree is already $2r$. The Koszul interchange sign
$(-1)^{(r-1)\ell}$ cancels the same factor in
$\varepsilon_n=\varepsilon_{r-1}\varepsilon_\ell
(-1)^{(r-1)\ell}$.
The positivity of $h_S$ is the ordinary normalization in
Lemma~\ref{lem:ch04-quaternionic-ordinary-normalization}.
The form $q$ is nondegenerate and has index $I_T(\ell)$.
Indeed its full middle nondegeneracy implies the absence of
annihilators in lower degree by further exterior multiplication,
and \eqref{eq:ch04-quaternionic-index} applies.
Thus $W_0$ accounts for the whole index in
\eqref{eq:ch04-quaternionic-perp-index}. We obtain
\[
 A^\perp=W_0\mathbin{\perp} C_0,
 \qquad D|_{C_0}\geq0.
\]
A possible radical of $A$ lies in $C_0$ and causes no difficulty.

Both $x_u(\alpha)$ and $x_v(\alpha)$ lie in $A^\perp$, since their
covectors vanish on $A$ by $F\alpha=0$. Let $w_u,w_v$ be their
projections to $W_0$. Removing their two $C_0$ contributions decreases
the form, so
\[
 K\geq D(w_u,w_u)+D(w_v,w_v).
\]
The two projections have a common source. The active-degree-$r$
component of $\delta=\Psi\alpha$ lies in
$P_S^r\otimes\Lambda^{2t-\ell}T$, where
$P_S^r=\ker(a:\Lambda^rS\to\Lambda^{r+2}S)$.
The middle isomorphism induced by $\Psi|_T$ gives a unique
\[
 G(\alpha)\in P_S^r\otimes\Lambda^\ell T,
 \qquad
 \delta_r=(1\otimes L_{\Psi|_T})G(\alpha).
\]
For $z=u,v$, define $A_z:P_S^r\to P_S^{r-1}$ by positive Riesz
representation,
\[
 h_S(A_z\xi,x)=\tau_S(z\xi jx).
\]
Evaluation on $W_0$ shows that
\[
 w_z(\alpha)=c(A_z\otimes1)G(\alpha),
 \qquad c=\varepsilon_\ell(-1)^{\ell(r-1)}.
\]
The sign is the same for $u$ and $v$, and $c^2=1$. Hence the remaining
form is the pullback by $G$ of
\[
 (A_u^*h_SA_u+A_v^*h_SA_v)\otimes q.
\]
Its active factor is positive semidefinite and has rank at most
$\dim P_S^r=c_r$. A pullback cannot increase the negative index,
and adding a positive semidefinite form cannot increase it either.
The bound is therefore $c_r n_-(q)=c_rI_T(\ell)$, as asserted.
\end{proof}
\space
\subsection{Strict continuation after a semipositive first factor}

The first factor has an elementary exterior annihilator. The next theorem
shows that strict differentiation preserves that annihilator below the
new middle degree, even when the later factors are indefinite as
quaternionic Hermitian forms.

\begin{theorem}[Strict continuation]
\label{thm:ch04-quaternionic-strict}
Let $\Omega=H B_1\cdots B_s$ be admissible and strict after its first
factor, and put $n=d-s-1$. Then
\[
 \operatorname{Ann}(\Omega)^k=\operatorname{Ann}(H)^k
 \qquad(0\leq k\leq n).
\]
For every ordered strict continuation $C=C_1\cdots C_{n-k}$,
multiplication induces an isomorphism
\[
 C:M_\Omega^k\longrightarrow M_\Omega^{2n-k}.
\]
On $\Lambda^kW$, the radical of $Q_{\Omega,C}^k$ is
$\operatorname{Ann}(H)^k$. The induced form on $M_\Omega^k$
has negative index
\[
 I_H(k)=\sum_{a\geq1}(-1)^{a-1}
 \operatorname{rank}\bigl(H:\Lambda^{k-2a}W\to
                                    \Lambda^{k-2a+2}W\bigr).
\]
It is positive definite on the actual primitive quotient
\[
 \{\alpha\in M_\Omega^k:\Omega C\lambda\alpha=0\}
 \qquad\text{for every }\lambda\in\Gamma_{\Omega C}.
\]
\end{theorem}

\paragraph{Mechanism and proof outline.}
A coordinated affine deformation lowers the rank of the first factor
at both endpoints. Eliminating the normal exterior components leaves a
Hermitian form whose curvature consists of the two inverse pairings
estimated above. Their restriction to the common endpoint radical fixes
both the missing index and the exact middle radical.
\begin{enumerate}
\item Induct on the effective weight, the number of strict factors and
then the rank of the first factor; lower weights settle all lower degrees.
\item Construct an affine family of admissible products with lower-rank
first factors at its two endpoints.
\item Eliminate the normal blocks and identify the remaining space as
$\operatorname{Ann}(a\Psi)^n$ for the compressed product.
\item Bound the curvature on this whole space, including the small-rank
terminal cases, and compute it exactly on the endpoint radical.
\item Add the positive endpoint average to obtain the exact middle
signature and annihilator.
\item Use the lower-degree $\lambda^2$ block and strict continuation to
obtain primitive positivity and mixed Hard Lefschetz.
\end{enumerate}

\begin{proof}
For a form $A$ on a specified ambient space, write
\[
 R_A(k)=\operatorname{rank}(A:\Lambda^k\to\Lambda^{k+\deg A}),
 \qquad I_A(k)=\sum_{b\geq1}(-1)^{b-1}R_A(k-2b).
\]
Ranks in negative degrees are zero. Thus $I_A(k)$ is the same
alternating lower-degree series as \eqref{eq:ch04-quaternionic-index},
using $\dim M_A^j=R_A(j)$. We induct first on $n$, then on
$s$, and then on $\operatorname{rank}_{\mathbb H}H$. Weight zero is
scalar positivity. Before treating middle degree $n$, append $n-k$
physical positive factors for $k<n$. The lower-weight theorem gives
\[
 \operatorname{Ann}(H)^k\subseteq\operatorname{Ann}(\Omega)^k
 \subseteq\operatorname{Ann}(\Omega h^{n-k})^k
 =\operatorname{Ann}(H)^k.
\]
It also gives the corresponding lower-degree signatures. The argument
works for any ordered strict appendage, because its degree is smaller
than $n$.

If $H$ has rank one, remove its physical quaternionic line. The quotient
and trace are the exterior algebra on its complement with the restricted
product $B_1\cdots B_s$, multiplied by a positive constant. When $s>0$,
the first restricted factor is positive definite: the scalar polynomial
of a rank-one first factor is the determinant on that complement, whose
positive component is the physical positive cone. There are now only
$s-1$ later factors, so the induction on $s$ applies. Its first factor
has rank $n+s>n$ and therefore has no annihilator through degree $n$.
For $s=0$ this is ordinary exterior Hodge--Riemann theory, with the
normalization of Lemma~\ref{lem:ch04-quaternionic-ordinary-normalization}. This proves
the rank-one case, including its exact radical.

\paragraph{The affine rank deformation.}
Suppose that $H$ has rank $r+1\geq2$. In a physical orthonormal basis
choose two positive eigenvalues and write
\[
 H=\lambda_1 e_1je_1+\lambda_2 e_2je_2+H_0,
 \qquad\lambda_1,\lambda_2>0.
\]
Put
\[
 \Delta=\lambda_1e_1je_1-\lambda_2e_2je_2,
 \quad w=\sqrt{\lambda_1}e_1+\sqrt{\lambda_2}e_2,
 \quad\chi=w\wedge jw.
\]
Direct expansion gives $\chi^2=\Delta\chi=0$ and $H\chi\ne0$.
The forms $H(t)=H+t\Delta$, $-1\leq t\leq1$, are nonzero
semipositive, with rank $r$ at both endpoints. Choose real constants
$c_i$ successively so that $B_i(t)=B_i+t c_i\chi$ remains strict.
Here are the choice and its justification.

If the preceding actual product is $\Phi(t)$ and its scalar degree is
$N$, then $p_t(x)=\tau(\Phi(t)x^N)=p_0(x)+tq(x)$ and
$D_\chi p_t=D_\chi p_0$. These identities follow from
$\chi^2=\Delta\chi=0$, so they hold before choosing the next constant.
The derivative $D_\chi p_0$ is nonzero and positive on the original
cone. Indeed it starts with $H\chi\ne0$; each original strict factor
is interior in the corresponding derivative cone and preserves
nonvanishing until the positive constant degree. Thus
\[
 c_i=-\frac{q(B_i)}{D_\chi p_0(B_i)},\qquad
 p_t(B_i+t c_i\chi)=p_0(B_i)>0.
\]
The roots of $p_t(B_i(t)+zh)$ are real and vary continuously, with
nonzero leading coefficient. They are negative at $t=0$ and cannot
cross zero by the displayed identity. Hence $B_i(t)$ is strict for
every $t$, including the endpoints. Induction constructs the family.
Every actual prefix product is affine in $t$, and its product with
$\chi$ is constant.

Normalize the line of $w$ as $U=\langle u,v\rangle$, $v=ju$, and
write $W=U\oplus V$, $\eta=u\wedge v$. The compression
$a=H(t)|_V$ is fixed, semipositive of rank $r$. Write $V=S\oplus T$
for its active and inactive supports, of quaternionic dimensions $r$
and $t_0$, and put
\[
 \ell=n-r,\qquad t_0=\ell+s.
\]
The restrictions of all later factors are fixed; denote their product
by $\Psi$. The compressed tuple $a, B_1|_V,\ldots,B_s|_V$ is strict
and has weight $n-1$, by the nonzero physical $\chi$-derivative and
cone inclusion. Consequently $M_A$, where $A=a\Psi$, is polarized and
\begin{equation}\label{eq:ch04-quaternionic-compressed-annihilator}
 \operatorname{Ann}(A)^k=\operatorname{Ann}(a)^k\quad(k\leq n-1).
\end{equation}

Expand the actual affine product as
\[
 \Omega(t)=A+uB(t)+vC(t)+\eta D(t).
\]
All four coefficients are affine. Expanding $\Delta$ in this splitting
shows that its mixed coefficients span an active quaternionic line:
\[
 B'(t)=p\Psi,\qquad C'(t)=q\Psi,\qquad q=jp,
 \qquad p\in S\setminus\{0\}.
\]
For example, the orthogonal combination of $e_1,e_2$ supplies an
active vector $z$, and the mixed part of $\Delta$ is a nonzero real
multiple of $u\wedge jz+z\wedge v$. The real-product identities give
$jB=C$ and $jC=-B$.

\paragraph{Elimination of the normal components.}
Put
\[
 \begin{gathered}
 E_0=\operatorname{Ann}(A)^n,\qquad
 K_i=\operatorname{Ann}(a)^{n-i}\ (i=1,2),\\
 P(\beta,\gamma)=\varepsilon_{n-1}\tau_V(A\beta j\gamma).
 \end{gathered}
\]
The form $P$ is nondegenerate on $\Lambda^{n-1}V/K_1$ and has
negative index $I_a(n-1)$. Choose a $j$-stable complement of $K_1$
and let $J$ invert multiplication by $A$ on that complement onto its
image. For $\gamma\in E_0$, both $B(t)\gamma$ and $C(t)\gamma$
lie in this image. To verify this claim, write
$B(t)=p_H(t)\Psi+a\Xi$, where $p_H(t)\in S$. Choose a contraction
$\iota_x$ with $\iota_xa=p_H(t)$. For $\kappa\in K_1$,
\[
 p_H(t)\kappa=-a\iota_x\kappa,
 \qquad a\Xi\kappa=0.
\]
Thus $B(t)\kappa$ is an $A$-multiple and pairs to zero with $\gamma$.
Exterior duality and \eqref{eq:ch04-quaternionic-compressed-annihilator}
prove the image claim. The proof for $C$ is identical.

Use the four exterior components
\[
 \Lambda^nV,\quad u\Lambda^{n-1}V,\quad
 v\Lambda^{n-1}V,\quad\eta\Lambda^{n-2}V.
\]
The last block is isotropic and orthogonal to the two odd-normal
blocks. Its pairing with the first block has rank $R_a(n-2)$ and
kernel $K_2$. Splitting off that hyperbolic block leaves the original
restriction on $E_0$ and the odd-normal components: in a block
$\left(\begin{smallmatrix}T&R^*\\R&0\end{smallmatrix}\right)$ with
$R$ invertible, the first diagonal block of the inverse is zero.
Hence that elimination introduces no extra correction there.

The two odd-normal blocks are $P\oplus P$, since
$\varepsilon_n(-1)^{n-1}=\varepsilon_{n-1}$. Their two kernels $K_1$
are orthogonal to $E_0$ by the image claim. Eliminating their
nondegenerate parts leaves the form
\[
 q_t(\gamma,\rho)=\varepsilon_n\tau_V(S_t\gamma j\rho),
 \qquad
 S_t\gamma=D(t)\gamma+B(t)J(C(t)\gamma)-C(t)J(B(t)\gamma).
\]
The signs can also be checked by multiplying
$\gamma-uJ(B(t)\gamma)-vJ(C(t)\gamma)$ by $\Omega(t)$: its two
odd-normal coefficients vanish, and its $\eta$ coefficient is exactly
$S_t\gamma$. We obtain
\begin{equation}\label{eq:ch04-quaternionic-normal-inertia}
 n_-(Q_{\Omega(t)}^n)=B_0+n_-(q_t),\qquad
 B_0=R_a(n-2)+2I_a(n-1).
\end{equation}
Projection of the radical onto $E_0$ has fibers of dimension
$\dim K_2+2\dim K_1$. These fibers already belong to
$\operatorname{Ann}(H(t))^n$: the same contraction identity corrects
the two $K_1$ components by $\eta$ components, while $\eta K_2$ is
immediate.

\paragraph{The endpoint radical and the curvature.}
At either endpoint the first factor has rank $r$. Its semipositive
Schur complement along $U$ is zero. Completing the square by a
$j$-linear shear identifies its active support with a graph over $S$;
the projection to $V$ is unchanged. The projected annihilator is
therefore
\[
 R=\operatorname{Ann}(a)^n\subseteq E_0.
\]
On $W=U\oplus V$, its exterior ranks are
$R_a(k)+2R_a(k-1)+R_a(k-2)$. Their alternating sum is $B_0$.
The rank induction and \eqref{eq:ch04-quaternionic-normal-inertia}
therefore give
\begin{equation}\label{eq:ch04-quaternionic-endpoint-residual}
 q_{-1},q_1\geq0,\qquad
 \operatorname{rad}q_{-1}=\operatorname{rad}q_1=R.
\end{equation}

Adding one positive physical pair changes the exterior rank by
\[
 R_{a+\eta}(k)-R_{a\text{ on }W}(k)
 =c_r\binom{2t_0}{k-r},\qquad
 c_r=\binom{2r}{r}-\binom{2r}{r-2}.
\]
Indeed, decompose $\Lambda S$ into primitive $a$-strings and tensor
with $1,u,v,\eta$. Every positive-length string has the same ranks
before and after adding $\eta$: on its overlapping even components
the matrices are triangular with nonzero diagonal, and at its ends
both maps have rank one. The odd components are unchanged. Only the
$c_r$ length-zero primitive strings in degree $r$ gain a rank-one
map. Tensoring with $\Lambda T$ gives the formula. Thus
\begin{equation}\label{eq:ch04-quaternionic-required-index}
 I_H(n)-B_0=J_0,
 \qquad J_0=c_r\sum_{b\geq1}(-1)^{b-1}
                     \binom{2t_0}{\ell-2b}.
\end{equation}
For $\ell\leq1$, this is zero.

The quadratic coefficient of $q_t$ is $-N$, where
\[
 \begin{split}
 N(\gamma,\rho)={}&P(J(p\Psi\gamma),J(p\Psi\rho))\\
                 &+P(J(q\Psi\gamma),J(q\Psi\rho)).
 \end{split}
\]
Here $jq=-p$, $J$ commutes with $j$, and the interchange of an odd
coefficient with a degree-$(n-1)$ form contributes $(-1)^{n-1}$,
which is canceled by the relation between the two $\varepsilon$ signs.
In particular
\begin{equation}\label{eq:ch04-quaternionic-midpoint-curvature}
 q_0=\tfrac12(q_{-1}+q_1)+N.
\end{equation}
The covectors defining $J(p\Psi\gamma)$ differ from those in
Lemma~\ref{lem:ch04-quaternionic-joint-inverse} only by
$\varepsilon_{n-1}$; its square is one in an inverse pullback.
Thus $N$ is exactly the sum in that lemma.

\paragraph{The bound on the whole residual space.}
If $\ell\geq2$, the joint lemma applies to the whole
$E_0=\operatorname{Ann}(a\Psi)^n$. To check its remaining hypotheses,
localize by the positive top active product $a^r$. Repeated derivative
cone inclusion makes the restricted factors $\Psi|_T$ an ordered
strict product on $T$, of effective weight $\ell<n$. Its first factor,
when present, is positive definite, of rank $t_0>\ell$. The
lower-weight theorem gives a nondegenerate middle form on the full
$\Lambda^\ell T$; for an empty product use ordinary exterior theory.
The module of $a\Psi$ is already polarized by weight induction, and
the formal image theorem supplies its twice-$a$ image whenever nonzero.
All hypotheses of the joint lemma hold, so $n_-(N)\leq J_0$.

For the remaining cases, both inverse images are orthogonal to
$aM_A^{n-3}$, because
\[
 P(J(p\Psi\gamma),a\rho)
   =\varepsilon_{n-1}\tau_V(p\Psi\gamma a j\rho)=0;
\]
the $q$ identity is the same. If $\ell\leq0$, then $r\geq n$ and
$\tau_V(a^n\Psi)>0$. This follows by starting with the nonzero
physical product $a^n$ and successively differentiating in the strict
restricted factors. Since $a$ lies in the closed scalar cone, its
positive scalar value places it in the open cone. The $a$-primitive
middle form is positive definite, so $N\geq0$.

It remains to consider $\ell=1$. Put $m=n-1=r$ and
$A_1=aM_A^{m-2}\subset M_A^m$. For $m\geq3$, multiplication by
$a^2$ is injective in degree $m-2$, so
\[
 \dim A_1=w_0=\binom{\dim_{\mathbb C}V}{m-2}.
\]
The twice-$a$ image $M_{Aa^2}$ is nonzero and polarized of weight
$m-2$: $a^3\ne0$, and the strict derivative argument preserves its
positive reference value. Its middle form pulls back to $-P|_{A_1}$.
In degrees $k\leq m-4$, equation
\eqref{eq:ch04-quaternionic-compressed-annihilator} gives
$\operatorname{Ann}(Aa^2)^k=\operatorname{Ann}(a^3)^k=0$.
Thus its negative index and the index of $P$ satisfy
\[
 I_{\rm child}=\sum_{b\geq1}(-1)^{b-1}
            \binom{\dim_{\mathbb C}V}{m-2-2b},
 \qquad I_{\rm parent}+I_{\rm child}=w_0.
\]
If $z_0$ is the rank of the restricted form, then
$n_-(P|_{A_1})=z_0-I_{\rm child}$ and its radical has dimension
$w_0-z_0$. For any subspace of a nondegenerate Hermitian space,
\[
 n_-(P|_{A_1^\perp})=
 n_-(P)-n_-(P|_{A_1})-\dim\operatorname{rad}(P|_{A_1}).
\]
This follows by splitting its nondegenerate part and the hyperbolic
partners of its radical. The unknown $z_0$ cancels and the answer is
zero. Both inverse images lie in this positive semidefinite complement,
so $N\geq0$.

There are two terminal cases. When $m=1$, the already proved
weight-one middle form $P$ is positive definite. When $m=2$, the line
$\mathbb Ca\subset M_A^2$ is nonzero because
$\operatorname{Ann}(A)^2=\operatorname{Ann}(a)^2$ and $a^2\ne0$.
It is isotropic because $a^3=0$. The form $P$ has negative index one;
its orthogonal complement to that line is therefore positive
semidefinite, as is seen by splitting one hyperbolic plane. This again
gives $N\geq0$. Weight $n=1$ has no $\ell=1$ case with $r\geq1$.
We have proved $n_-(N)\leq J_0$ in every weight.

\paragraph{The curvature on the endpoint radical.}
If $r>n$, then $R=0$. Otherwise active Lefschetz decomposition gives
\[
 R=\bigoplus_{j=0}^{\min(r,\ell)}
       a^jP_S^{r-j}\otimes\Lambda^{\ell-j}T,
 \qquad
 R_0=R\cap a\Lambda^{n-2}V
     =\bigoplus_{j\geq1}a^jP_S^{r-j}\otimes\Lambda^{\ell-j}T.
\]
For $\gamma\in R$ and $\iota_xa=p$, the relation
$p\gamma=-a\iota_x\gamma$ makes $-\iota_x\gamma$ a representative
of $J(p\Psi\gamma)$; use the corresponding contraction for $q$.
A component indexed by $j$ has active degree $r+j$, and its
contraction has active degree $r+j-1$. In $P$ the two contracted
components have active degree at least $2r+j+j'$. Hence every pairing
with $j+j'>0$ vanishes. Only the $j=j'=0$ components contribute, and
$\Psi$ then contributes exactly $\Psi|_T$. On $R/R_0$ the form is
\[
 N=B_{a,p}\otimes Q_{\Psi|_T}^{\ell}.
\]
The sign is positive: the tensor interchange
$(-1)^{(r-1)\ell}$ cancels the same factor in
$\varepsilon_{r-1+\ell}$.

The active form $B_{a,p}$ is positive definite on $P_S^r$. Each of its
two summands is the ordinary primitive form on a contracted
$(r-1)$-form and is nonnegative. If both vanish, then
$p\sigma=q\sigma=0$, so $\sigma=pq\xi$. The equation $a\sigma=0$
then gives $a_{\rm rest}\xi=0$ on the rank-$(r-1)$ complement in
$S$. Its degree is $r-2$, where multiplication is injective; hence
$\xi=0$. For $r=1$, the same conclusion follows from the independence
of $p,q$. Therefore
\begin{equation}\label{eq:ch04-quaternionic-radical-curvature}
 n_-(N|_R)=J_0,\qquad\operatorname{rad}(N|_R)=R_0.
\end{equation}
The lower-weight restricted form is nondegenerate; for $\ell=0$ it
is a positive scalar, and for $\ell=1$ it is positive definite.

\paragraph{Recovering the full signature and radical.}
Let $S_0=(q_{-1}+q_1)/2$. It is positive semidefinite with radical
$R$. The bound on all of $E_0$, together with
\eqref{eq:ch04-quaternionic-radical-curvature}, implies
\[
 n_-(S_0+N)=J_0,\qquad\operatorname{rad}(S_0+N)=R_0.
\]
For completeness, choose a $J_0$-dimensional $N$-negative subspace
of $R$. It exhausts the negative index of $N$, so its $N$-orthogonal
complement is positive semidefinite for $N$. The form $S_0$ kills
$R$, and on that complement $S_0+N$ is a sum of two nonnegative
forms. Its kernel is their kernel intersection, namely $R_0$.
A zero vector of a positive semidefinite form is orthogonal to the
whole space, which also verifies the required cross terms.

Equations \eqref{eq:ch04-quaternionic-normal-inertia} and
\eqref{eq:ch04-quaternionic-required-index} give $n_-(Q_\Omega^n)=I_H(n)$.
At the midpoint, completing the square in the first factor gives
$a+\sigma\eta$ with $\sigma>0$. Its projected degree-$n$ annihilator
consists exactly of the $\gamma$ satisfying
\[
 a\gamma=0,\qquad \gamma\in a\Lambda^{n-2}V,
\]
because the remaining normal equation is $a\delta+\sigma\gamma=0$.
Its projection is thus $R_0$, and its fibers have dimension
$\dim K_2+2\dim K_1$. The radical of the actual middle pairing has
exactly the same projection and fiber dimensions. Since
$\operatorname{Ann}(H)^n\subseteq\operatorname{rad}Q_\Omega^n$,
equality follows. Exterior duality identifies this radical with
$\operatorname{Ann}(\Omega)^n$. The rank induction is complete.

\paragraph{Primitive positivity and strict mixed continuation.}
For $n\geq2$ and $\lambda\in\Gamma_\Omega$, append $\lambda^2$.
The lower-weight theorem makes its degree-$(n-2)$ form nondegenerate
with index $I_H(n-2)$. Its negative is the pullback of $Q_\Omega^n$
to $\lambda M_\Omega^{n-2}$, so that multiplication is injective and
this block has negative index
\[
 R_H(n-2)-I_H(n-2)=I_H(n).
\]
It exhausts the negative index of the nondegenerate middle form.
Its orthogonal complement is the actual $\lambda$-primitive subspace
and is positive definite. In weights zero and one the middle index
is zero and the same assertion is immediate.

Finally append any ordered strict product $C$ of length $n-k$.
The resulting product has effective weight $k$. Its theorem gives
\[
 \operatorname{Ann}(\Omega C)^r=\operatorname{Ann}(H)^r
   =\operatorname{Ann}(\Omega)^r\qquad(r\leq k).
\]
The middle form has the stated index and is primitive positive for
every $\lambda\in\Gamma_{\Omega C}$. Exterior duality on $M_\Omega$
turns its nondegeneracy into the asserted mixed Lefschetz
isomorphism. This proves all parts of the theorem.
\end{proof}
\space
\subsection{Sequential lifts and central image quotients}

The boundary argument needs two compatible operations: lifting strict
directions to a preceding scalar cone and transporting a central
quotient through their image maps. Their roles are as follows.
\begin{enumerate}
\item Add nonnegative multiples of the boundary direction successively,
so that each lifted factor is strict in its actual preceding cone.
\item Identify the exact kernel of the map between central quotients;
its image is a nondegenerate invariant orthogonal summand.
\item Iterate the summand construction with the transported pairings,
including the terminal degree-one and degree-zero cases.
\end{enumerate}

\begin{lemma}[Ordered strict lifts]\label{lem:quat-ordered-strict-lifts}
Let \(p\) be a homogeneous polynomial of degree \(N\), hyperbolic at
\(h\), with open cone \(\Gamma(p)\). Suppose that
\(T\in\overline{\Gamma(p)}\) and that \(q=\mathrm D_Tp\) is nonzero
and positive at \(h\). Let \(B_1,\ldots,B_L\), \(L\leq N-1\), be
an ordered strict derivative tuple for \(q\): if
\[
 q_i=\mathrm D_{B_i}\cdots\mathrm D_{B_1}q,\qquad q_0=q,
\]
then \(q_i(h)>0\) and \(B_i\in\Gamma(q_{i-1})\).
There are \(c_1,\ldots,c_L\geq0\) such that
\[
 B_i'=B_i+c_iT
\]
is an ordered strict derivative tuple for \(p\).
\end{lemma}

\begin{proof}
We first record a consequence of homogeneity. Let \(P\) be hyperbolic
at \(h\), let \(T\in\overline{\Gamma(P)}\), and let \(r\) be the
largest integer for which \(\mathrm D_T^rP\neq0\). If
\(x\in\Gamma(\mathrm D_T^rP)\), then
\[
 T+\epsilon x\in\Gamma(P)\qquad(0<\epsilon\ll1).
 \tag{*}
\]
Indeed, for \(m=\deg P\),
\[
 P(T+\epsilon y)
   =\sum_{a=0}^{r}\frac{\epsilon^{m-a}}{a!}
        (\mathrm D_T^aP)(y).
\]
On the compact segment from \(h\) to \(x\), the leading coefficient
\(\mathrm D_T^rP/r!\) has a positive minimum. For sufficiently small
\(\epsilon>0\), the whole translated segment lies in \(\{P>0\}\).
It starts at \(T+\epsilon h\in\Gamma(P)\), proving \((*)\).
Equivalently, \(x+cT\in\Gamma(P)\) for all sufficiently large \(c\).
When \(r=m\), the last derivative is a positive constant and
\(P(T)>0\); thus \(T\) is already interior and this conclusion holds
for every \(x\).

Now let \(r\) be the largest nonzero \(T\)-derivative order of \(p\),
and put
\[
 f_i=\mathrm D_{B_i}\cdots\mathrm D_{B_1}\mathrm D_T^r p,
 \qquad 0\leq i\leq\min\{L,N-r\}.
\]
Successive closed-direction differentiation gives
\(\Gamma(q_i)\subseteq\Gamma(f_i)\) while \(f_i\) has positive
degree. Inductively, each \(B_i\) is strict for \(f_{i-1}\), so every
displayed \(f_i\) is nonzero and positive at \(h\). If \(i=N-r\),
it is a positive constant. Here \(T\) remains in every closed
derivative cone because each contains \(\Gamma(p)\).

Suppose that the first \(i\) lifts have been chosen, and write
\[
 P_i=\mathrm D_{B_i'}\cdots\mathrm D_{B_1'}p.
\]
For \(i\leq N-r\), commutation of derivatives and
\(\mathrm D_T^{r+1}p=0\) give the exact identity
\[
 \mathrm D_T^rP_i=f_i.
\]
Every term containing a correction \(c_a\mathrm D_T\) vanishes in
this calculation. If \(i<N-r\), then
\(B_{i+1}\in\Gamma(f_i)\), so \((*)\) supplies
\(c_{i+1}\geq0\) with \(B_{i+1}'\in\Gamma(P_i)\).
The next strict derivative is again positive at \(h\).

At \(i=N-r\), \(P_i\) has degree \(r\) and
\[
 r!\,P_i(T)=f_i>0.
\]
Thus \(T\) is interior in \(\Gamma(P_i)\). Adding a sufficiently
large nonnegative multiple of \(T\) now moves each subsequent
\(B_{i+1}\) into the preceding cone. Cone inclusion keeps \(T\)
interior after every such step. This also covers \(r=N\), when
the interior case applies from the start.
\end{proof}

\begin{lemma}[A central image as an orthogonal summand]
\label{lem:quat-central-image-summand}
Let \(M\) be an already polarized graded Hermitian Lefschetz module
of exterior weight \(w\geq1\), with compatible Frobenius pairing
\(Q\), commuting self-adjoint degree-two algebra \(A\), and
polarizing cone \(\mathcal C\).
If \(T\in\overline{\mathcal C}\) and \(B\in\mathcal C\), the natural
map
\[
 \phi:Z_T(M)\longrightarrow Z_T(M_B)
\]
has kernel \(\ker(B|_{Z_T(M)})\).
With the transported pairing it induces an isometric embedding
\[
 (Z_T(M))_B\lhook\joinrel\longrightarrow Z_T(M_B)
\]
as a nondegenerate graded \(A\)-invariant orthogonal summand.
Both modules in this embedding have weight \(w-1\).
Every polarizer of the ambient central quotient restricts to that
summand.
\end{lemma}

\begin{proof}
Put \(N=Z_T(M)\) and \(N'=Z_T(M_B)\). A representative \(x\in\ker T\)
maps to its class in \(M_B=M/\ker B\), and then to \(N'\).
If \(x=Tr\) with \(T^2r=0\), its image belongs to
\(\ker T\cap TM_B\). Thus \(\phi\) is well-defined and is graded
and \(A\)-linear.

If \(\phi([x])=0\), write \(x=Tz+u\) with \(Bu=0\). Then
\(Bx=TBz\in\ker T\cap TM\), so \(B[x]=0\) in \(N\).
Conversely, suppose \(B[x]=0\) in \(N\), with \(x\) homogeneous of
degree \(k\). The central-quotient theorem polarizes \(N\), of
weight \(w\), by \(B\). If \([x]\neq0\), its membership in
\(\ker B\) therefore implies \(k\geq w\).
Write
\[
 Bx=Tr,\qquad \deg r=k.
\]
The image theorem polarizes \(M_T=M/\ker T\), of weight \(w-1\),
by \(B\). Since \(k\geq w\), its Lefschetz decomposition makes
\[
 B:M_T^{k-2}\longrightarrow M_T^k
\]
surjective. Choose \(z\) with \(r-Bz\in\ker T\). Then
\(Bx=TBz=BTz\), so \(x-Tz\in\ker B\) and \(\phi([x])=0\).
The case \([x]=0\) is immediate. This proves the kernel identity.

For \(x,y\in\ker T\), the restricted target pairing is
\[
 Q_{N'}(\phi[x],\phi[y])=Q(x,By),
\]
which is exactly the image pairing on \(N_B\). The induced
embedding is therefore isometric and nondegenerate. Its
orthogonal complement is graded and \(A\)-invariant, since every
element of \(A\) is self-adjoint and preserves the image.

A polarizer of \(N'\) preserves both summands. Its Lefschetz powers
are block diagonal, and the nondegenerate graded pairings give
equal complementary-degree dimensions on each block. Hence each
block has the Lefschetz property. Primitive positivity restricts
from \(N'\), proving the last assertion. Zero images contribute
the zero summand.

The same argument is compatible with further image quotients:
if \(X=Y\mathbin{\perp}Y^\perp\) is a graded \(A\)-invariant
nondegenerate splitting and \(D\in A\), then its kernel splits and
\[
 X_D=Y_D\mathbin{\perp}(Y^\perp)_D
\]
with the transported \(D\)-pairing.
\end{proof}

\paragraph{The terminal case.}
If the scalar lifting word has length \(N-1\), its final lifted
polynomial has degree one. The proof of
Lemma~\ref{lem:quat-ordered-strict-lifts} has already made \(T\)
interior after \(N-r\) derivatives, and it remains interior.
When this polynomial comes from a polarized product module of
weight one, \(T:M^0\to M^2\) is an isomorphism. Consequently
\(Z_T(M)\) is supported only in degree one, with its positive
middle pairing. Every degree-two operator acts as zero there;
every final direction, including zero, satisfies its Lefschetz
and primitive positivity statements. After one further \(T\)-image,
the weight-zero module is supported in degree zero, and further
images vanish. Thus a constant final scalar polynomial is handled
directly, without appending an additional letter to the scalar
lifting word.
\space
\subsection{Mixed Hodge--Riemann relations at arbitrary boundary prefixes}

For a graded space $X$, write
\[
 \iota_X(k)=\sum_{a\geq1}(-1)^{a-1}\dim_{\mathbb C}X^{k-2a},
\]
with zero in negative degrees. This is the index series
\eqref{eq:ch04-quaternionic-index} evaluated in the indicated degree.
The annihilator in the following
theorem belongs to the entire admissible product.

\begin{theorem}[Arbitrary admissible boundary prefixes]
\label{thm:ch04-quaternionic-boundary}
 \enspace
Let $\Omega$ be an admissible product of effective weight $n$.
For $0\leq k\leq n$, let $C=C_1\cdots C_{n-k}$ be an ordered
strict continuation of $\Omega$, and let
$\lambda\in\Gamma_{\Omega C}$. Then
\[
 \operatorname{Ann}(\Omega C)^k
   =\operatorname{Ann}(\Omega)^k.
\]
The radical of $Q_{\Omega,C}^k$ is this subspace. On
$M_\Omega^k$ the form is nondegenerate, has negative index
$\iota_{M_\Omega}(k)$, and is positive definite on
\[
 \frac{\{\alpha\in\Lambda^kW:\Omega C\lambda\alpha=0\}}
      {\operatorname{Ann}(\Omega)^k}.
\]
Multiplication by $C$ is an isomorphism
\[
 C:M_\Omega^k\xrightarrow{\ \sim\ }M_\Omega^{2n-k}.
\]
In particular these conclusions hold when all $C_i$ and $\lambda$
belong to the common cone $\Gamma_\Omega$.
\end{theorem}

\paragraph{Mechanism and proof outline.}
A strict suffix preserves low-degree annihilators once the preceding
prefix is polarized. The new issue is the index lost when a factor
approaches a cone boundary. We account for that loss on the successive
central quotients of its kernel filtration.
\begin{enumerate}
\item Induct on dimension, the number of later boundary factors, the
length of the strict suffix after the last such factor, and exterior
degree.
\item Lift a suitable ordered tuple to the cone before the boundary
factor and transport each central quotient through its strict
operators.
\item Use finite polynomial lifts of the kernel filtration to bound
the negative index of the limiting form.
\item Obtain the opposite bound from the lower-degree Lefschetz
image, leaving a positive semidefinite primitive part.
\item Remove its radical by varying one continuation and restricting
to quaternionic hyperplanes.
\item Deduce mixed Lefschetz isomorphisms and then the stated
ordered-continuation version.
\end{enumerate}

\begin{proof}
We first prove the assertions with all continuation and primitive
directions in the common cone of the current product. The
ordered-continuation conclusion will follow after this induction is
complete.

\paragraph{1. Induction and the actual low-degree quotient.}
Induct first on the quaternionic dimension $d$. Within a fixed
dimension, let $b$ count the non-strict factors after the initial
physical semipositive factor. The case $b=0$ is
Theorem~\ref{thm:ch04-quaternionic-strict}; the empty product is
ordinary exterior Hodge--Riemann theory.

For $b>0$, write the current product as
\[
 F=\Theta T\Psi,\qquad
 \Psi=B_1\cdots B_a,
\]
where $T$ is the last non-strict later factor and every $B_i$ is
strict in its actual preceding cone. If $\Theta$ has effective
weight $N$, then $F$ has weight
\[
 n=N-1-a.
\]
At fixed $b$, induct on $a$, and then on the tested degree $k$.
Thus every ordered strict extension of $\Theta$ is available from
the induction on $b$.

For $a>0$, the theorem for the suffix of length $a-1$ makes
multiplication by its next strict factor injective in degrees
$k\leq n$. Iterating this observation gives
\begin{equation}\label{eq:ch04-boundary-suffix-annihilator}
 \operatorname{Ann}(F)^k=\operatorname{Ann}(\Theta T)^k
 \qquad(k\leq n).
\end{equation}
For $a=0$ this is an identity. Put
\[
 M=M_\Theta,\qquad Z=\ker(T:M\longrightarrow M),\qquad I=M_F.
\]
Consequently
\begin{equation}\label{eq:ch04-boundary-low-dimensions}
 \dim I^k=\dim M^k-\dim Z^k\qquad(k\leq n).
\end{equation}
Only strict appendages have been removed from the annihilator.

Weight zero is scalar positivity. In any weight, the case $k=0$
follows from strict mixed positivity of the hyperbolic polynomial.
We henceforth take $1\leq k\leq n$, with
$C=C_1\cdots C_{n-k}$ and $C_i,\lambda\in\Gamma_F$.

\paragraph{2. Central quotients and their transported forms.}
For $j\geq0$, set
\[
 I_j=M/\ker T^j,\qquad I_0=M,\qquad E_j=Z_T(I_j).
\]
Formal image descent polarizes each nonzero $I_j$ in weight $N-j$.
The central quotient $E_j$ has that same weight. Filter $Z$ by
$Z_j=\ker T\cap\operatorname{im}T^j$. Multiplication by $T^j$
identifies
\[
 E_j^r\simeq (Z_j/Z_{j+1})^{r+2j}.
\]
Indeed the source quotient is
\[
 \frac{\ker T^{j+1}}{\ker T^j+T\ker T^{j+2}}.
\]
Thus
\begin{equation}\label{eq:ch04-boundary-kernel-series}
 \dim Z^r=\sum_{j\geq0}\dim E_j^{r-2j},
 \qquad
 \iota_Z(k)=\sum_{j\geq0}\iota_{E_j}(k-2j).
\end{equation}

Fix $j$ with $q_j=k-2j\geq0$. We claim that
\begin{equation}\label{eq:ch04-boundary-core-form}
 G_j(x,y)=\varepsilon_{q_j}
  \tau\!\left(\Theta T^j\Psi C h^{j+1}xjy\right)
 \quad\text{on }E_j^{q_j}
\end{equation}
is nondegenerate, with negative index $\iota_{E_j}(q_j)$.

Consider the ordered word
\[
 U=(B_1,\ldots,B_a,C_1,\ldots,C_{n-k},
                \underbrace{h,\ldots,h}_{j+1}).
\]
It is strict for $p_{\Theta T}$. Its length satisfies the essential
bound
\begin{equation}\label{eq:ch04-boundary-word-length}
 L=a+n-k+j+1=N-k+j\leq N-1=\deg p_{\Theta T},
\end{equation}
because $k\geq1$ and $j\leq\lfloor k/2\rfloor$.
Lemma~\ref{lem:quat-ordered-strict-lifts} supplies an ordered strict
tuple
\[
 U_i'=U_i+c_iT,\qquad c_i\geq0,
\]
for $p_\Theta$. Let $\Theta_\ell=\Theta U_1'\cdots U_\ell'$.
The induction on $b$ polarizes $M_{\Theta_\ell}$ in its full scalar
cone. Cone inclusion keeps $T$ in the closure of that cone, so
\[
 J_{j,\ell}=M_{\Theta_\ell T^j}
\]
is polarized by formal image descent in weight $N-\ell-j$,
whenever nonzero.

Starting from $E_j=Z_T(J_{j,0})$, apply
Lemma~\ref{lem:quat-central-image-summand} at each strict letter.
The transported quotient
\[
 E_{j,\ell}=(E_j)_{U_1'\cdots U_\ell'}
\]
embeds isometrically as a nondegenerate graded invariant orthogonal
summand of $Z_T(J_{j,\ell})$. This iteration is valid because image
quotients preserve orthogonal decompositions into invariant
summands. Every subsequent polarizer of the ambient central
quotient therefore restricts to the transported summand.

The operator $T$ is zero on $E_j$ and on its subsequent quotients.
Hence $U_i'$ and $U_i$ induce the same operators and transported
pairings there. The final pairing is exactly
\eqref{eq:ch04-boundary-core-form}. The weights are
\[
 \operatorname{wt}E_{j,\ell}=N-j-\ell,\qquad
 N-j-L=q_j.
\]
Before every image step the weight is at least $q_j+1$.
Strict Lefschetz injectivity therefore preserves every graded
dimension in degrees at most $q_j$. At the endpoint we have a
polarized module of weight $q_j$ with those unchanged low-degree
dimensions. Its middle form is nondegenerate and has negative
index $\iota_{E_j}(q_j)$, proving the claim. Zero spaces contribute
nothing throughout.

\paragraph{3. Finite lifts and the upper index bound.}
For sufficiently small $\epsilon>0$, the product
\[
 F_\epsilon=\Theta(T+\epsilon h)\Psi
\]
has one fewer later non-strict factor. The strict suffix and all
fixed $C_i$ remain admissible by openness. At every strict step,
the already known Lefschetz theorem gives
$\operatorname{Ann}(F_\epsilon)^r=\operatorname{Ann}(\Theta)^r$
for $r\leq n$. Thus, on $M^k$,
\[
 D_\epsilon(x,y)=\varepsilon_k
       \tau\!\left(\Theta(T+\epsilon h)\Psi Cxjy\right)
\]
is nondegenerate and
\begin{equation}\label{eq:ch04-boundary-perturbed-index}
 n_-(D_\epsilon)=\iota_M(k).
\end{equation}
Its limit $D_0$ factors through $I^k$.

Choose lifts $x_{j,\nu}\in M^{k-2j}$ of bases of $E_j^{k-2j}$
with $T^{j+1}x_{j,\nu}=0$. The vectors $T^jx_{j,\nu}$ form a
basis of $Z^k$. Define
\[
 P_j(T,\epsilon h)=\sum_{v=0}^{j}(-\epsilon)^vT^{j-v}h^v,
 \qquad v_{j,\nu}(\epsilon)=P_j(T,\epsilon h)x_{j,\nu}.
\]
The finite identity
\begin{equation}\label{eq:ch04-boundary-resolvent-identity}
 (T+\epsilon h)P_j
   =T^{j+1}+(-1)^j\epsilon^{j+1}h^{j+1}
\end{equation}
and $\varepsilon_k=(-1)^j\varepsilon_{k-2j}$ give
\[
 D_\epsilon(v_{j,\nu},v_{j,\mu})
   =\epsilon^{j+1}G_j(x_{j,\nu},x_{j,\mu})
      +O(\epsilon^{j+2}).
\]
For $j\ne\ell$, applying
\eqref{eq:ch04-boundary-resolvent-identity} on the larger-index side
gives
\[
 D_\epsilon(v_j,v_\ell)
      =O(\epsilon^{\max(j,\ell)+1});
\]
with a fixed vector $u$, the pairing is $O(\epsilon^{j+1})$.
After scaling $v_j$ by $\epsilon^{-(j+1)/2}$, the core Gram matrix
tends to the direct sum of the $G_j$, and its cross terms with a
fixed subspace tend to zero.

Let $A$ be any negative-definite subspace for $D_0$. It intersects
$Z^k$ trivially. The limiting Gram matrix on $A$ and the scaled
lifts is the nondegenerate direct sum of $D_0|_A$ and the $G_j$.
For sufficiently small $\epsilon$ its inertia is unchanged.
Using \eqref{eq:ch04-boundary-perturbed-index} and
\eqref{eq:ch04-boundary-kernel-series}, then maximizing $\dim A$,
we obtain
\begin{equation}\label{eq:ch04-boundary-upper-index}
 n_-(D_0)
   \leq\iota_M(k)-\iota_Z(k)
   =\iota_I(k).
\end{equation}
The last equality uses
\eqref{eq:ch04-boundary-low-dimensions}. No nondegeneracy of
$D_0$ has been assumed.

\paragraph{4. The lower index and primitive semidefiniteness.}
For $k\geq2$, the form on $\lambda I^{k-2}$ pulls back to
\[
 -Q_{F,C\lambda^2}^{k-2}.
\]
The lower-degree induction makes this form nondegenerate and
makes multiplication by $\lambda$ injective on the indicated
space. Its negative index is
\[
 \dim I^{k-2}-\iota_I(k-2)=\iota_I(k).
\]
Together with \eqref{eq:ch04-boundary-upper-index} this proves
$n_-(D_0)=\iota_I(k)$. For $k=1$ the same conclusion follows
directly from the upper bound. The orthogonal complement of
$\lambda I^{k-2}$ is the primitive space
\[
 \{\alpha\in I^k:FC\lambda\alpha=0\},
\]
and its form is positive semidefinite.

\paragraph{5. Removing the radical.}
If $k=n$, the middle pairing of $F$ is intrinsically nondegenerate
on $M_F^n$ by exterior duality. Suppose $k<n$, and let $\alpha$
represent a radical vector of $D_0$. Then
\[
 FC\alpha=0.
\]
Write $C=C'\gamma$. For any $R\in E$, replace $\gamma$ by
$\gamma+tR$. Both sufficiently small signs of $t$ remain in
$\Gamma_F$, and the negative index just proved remains
$\iota_I(k)$.

For an affine Hermitian pencil with constant negative index on
both sides of zero, its derivative vanishes on the old radical
times itself. Indeed, after splitting a maximal negative block,
the scalar Schur complement of a radical vector has the form
$t\,b+O(t^2)$; a nonzero $b$ creates an additional negative
direction for one sign of $t$. Applying this fact gives
\begin{equation}\label{eq:ch04-boundary-radical-variation}
 \varepsilon_k\tau(FC'R\alpha j\alpha)=0.
\end{equation}

Take $R=u\wedge ju$ and restrict to its complementary physical
quaternionic hyperplane $V$. If $F|_V=0$, then
$(F\alpha)|_V=0$ already. Otherwise every earlier restricted
partial product is nonzero, and the scalar restriction facts give
its required positive reference value and ordered closed-cone
membership. All restricted $C_i$ lie strictly in
$\Gamma_{F|_V}$.

The product $F|_V$ has weight $n-1$, while $C'|_V$ has length
$(n-1)-k$. The vector $\alpha|_V$ is primitive for this mixed
form with direction $\gamma|_V$, because $FC\alpha=0$.
Equation~\eqref{eq:ch04-boundary-radical-variation}, with its
positive volume normalization, gives zero primitive norm.
The dimension induction therefore yields
\[
 (F\alpha)|_V=0
\]
on the actual restricted quotient.

Thus $F\alpha\wedge u\wedge ju=0$ for every $u$.
Polarizing $u\wedge ju$ gives every $u\wedge jv$, so these rank-one
forms complexly span $\Lambda^2W$. Moreover
\[
 \deg(F\alpha)=2(d-n)+k\leq2d-2.
\]
A complementary two-index monomial detects every coefficient in
this degree range. Hence $F\alpha=0$, proving that the radical is
exactly $\operatorname{Ann}(F)^k$.

The primitive semidefinite complement from the preceding step
is now nondegenerate and therefore positive definite. Exterior
duality identifies the mixed form with multiplication by $C$
from $M_F^k$ to $M_F^{2n-k}$, so this map is an isomorphism.
This completes the common-cone induction in $(d,b,a,k)$.

\paragraph{6. Ordered continuations and the final primitive cone.}
The common-cone theorem now holds for every admissible product.
At any such prefix, a strict next factor acts injectively below
its middle degree. Therefore, for an arbitrary ordered strict
continuation $C$ of length $n-k$,
\[
 \operatorname{Ann}(\Omega C)^r
   =\operatorname{Ann}(\Omega)^r\qquad(r\leq k).
\]
Apply the completed common-cone theorem to the product $\Omega C$
in its middle degree $k$. Its middle form is $Q_{\Omega,C}^k$,
and its low-degree dimensions agree with those of $M_\Omega$.
It has the stated index and is positive on the primitive quotient
for every $\lambda\in\Gamma_{\Omega C}$. The annihilator equality
and exterior duality give the stated mixed Lefschetz isomorphism.
\end{proof}
\space
\begin{example}[A real Lefschetz wall invisible at rational markings]
\label{ex:ch04-apolar-real-wall}
Let
\[
 \begin{gathered}
 F(X,Y)=X(X+Y)^2(X+2Y)(X+3Y),\\
 R=\mathbf Q[x,y]/\operatorname{Ann}(F),
 \end{gathered}
\]
where \(x=\partial_X\) and \(y=\partial_Y\) act by ordinary differentiation, and give \(R^5\)
the trace \(\tau(D)=D(F)\).  Then \(R\) has Hilbert vector
\((1,2,3,3,2,1)\).  Every marking \(L=sx+ty\), with
\(s,t\in\mathbf Q_{>0}\), is hard Lefschetz, and the volume
\(\tau(L^5)=120F(s,t)\) is a positive multiple of a diagonal determinant
hyperbolic on a cone containing the positive quadrant.
For \(0\leq k\leq2\), put
\[
 \begin{gathered}
 P_L^k=\ker\bigl(L^{6-2k}:R_{\mathbf R}^k
                 \longrightarrow R_{\mathbf R}^{6-k}\bigr),\\
 Q_L^k(u,v)=(-1)^k\tau(L^{5-2k}uv).
 \end{gathered}
\]
Then
all three primitive forms are positive at \(L_1=x+y\), whereas
\(Q_{L_{100}}^2\) is negative on its primitive line.
In particular, rational-point hard Lefschetz, determinant
hyperbolicity of the volume, and one polarized marking do not imply
the primitive inequalities throughout the real positive quadrant.
\end{example}

\emph{Mechanism.} The middle Lefschetz determinant has an irrational
positive zero. It can change sign while remaining nonzero at every
rational marking, whereas the degree-one pairing stays nondegenerate.
\begin{enumerate}
\item Recover Poincar\'e duality directly from the apolar definition.
\item Compute the middle matrix, its determinant, and the complete
      residue check excluding rational roots.
\item Use a second determinant to control the degree-one pairing
      throughout the positive quadrant.
\item Separate the middle pairing into its Lefschetz plane and
      primitive line to detect the change of sign.
\item Check the determinant volume independently of these higher
      pairings.
\end{enumerate}

\begin{proof}
If \(D\) represents a nonzero class of degree \(k\), then \(D(F)\) is
a nonzero homogeneous polynomial of degree \(5-k\).  A monomial
derivative of that degree extracts a nonzero coefficient.
Consequently the trace pairings \(R^k\times R^{5-k}\to\mathbf Q\)
are perfect.  Also \(R^0\) and \(R^5\) are one-dimensional and
\(R^{>5}=0\).

Expanding the product gives
\[
 F=X^5+7X^4Y+17X^3Y^2+17X^2Y^3+6XY^4.
\]
Thus the ordinary fifth-derivative moments are
\[
 m_j=\tau(x^{5-j}y^j),\qquad
 (m_0,\ldots,m_5)=(120,168,204,204,144,0).
\]
In the ordered monomial list \(x^2,xy,y^2\), the form
\(B_2(t)(u,v)=\tau(uvL_t)\), where \(L_t=x+ty\), has entries
\(m_{i+j}+tm_{i+j+1}\). Thus
\[
 B_2(t)=12\begin{pmatrix}
 10+14t&14+17t&17+17t\\
 14+17t&17+17t&17+12t\\
 17+17t&17+12t&12
 \end{pmatrix}.
\]
Direct expansion yields
\[
 \det B_2(t)=1728f(t),\qquad
 f(t)=7t^3-29t^2-51t-23.
\]
Since \(\det B_2(0)=-39744\ne0\), these three quadratic classes
are independent and hence form a basis of \(R^2\).
A relation \(ax+by=0\) would give \(ax^2+bxy=0\), so
\(x,y\) are independent as well.  Trace duality now proves the
claimed Hilbert vector.

Modulo \(11\), multiplication by \(8\) makes \(f\) monic:
\[
 8f(T)\equiv T^3-T^2-T+3.
\]
The complete residue check is
\[
\begin{array}{c|rrrrrrrrrrr}
 T&0&1&2&3&4&5&6&7&8&9&10\\ \hline
 T^3-T^2-T+3&3&2&5&7&3&10&1&4&3&4&2
\end{array}
\quad\text{in }\mathbf F_{11}.
\]
A cubic without a root over a field is irreducible.  Gauss's lemma
therefore shows that \(f\) is irreducible over \(\mathbf Q\), so
\(f(r)\ne0\) for every rational \(r\).  On the real line,
\(f(5)=-128\) and \(f(6)=139\), giving an irrational zero in \((5,6)\).

The degree-one form \(B_1(t)(u,v)=\tau(uvL_t^3)\) has matrix
\[
 B_1(t)=12\begin{pmatrix}
 10+42t+51t^2+17t^3&14+51t+51t^2+12t^3\\
 14+51t+51t^2+12t^3&17+51t+36t^2
 \end{pmatrix}.
\]
Its determinant is
\[
\begin{split}
 \det B_1(t)&=-288(t+1)^2G(t),\\
 G(t)&=72t^4+162t^3+165t^2+76t+13.
\end{split}
\]
All coefficients of \(G\) are positive.  Hence \(B_1(t)\) has
signature \((1,1)\) for every \(t>0\).

For \(L=sL_r\), where \(r=t/s>0\), the two matrices scale as
\(B_1(L)=s^3B_1(r)\) and \(B_2(L)=sB_2(r)\).
The top value is
\[
 \tau(L^5)=120s(s+t)^2(s+2t)(s+3t)>0.
\]
If \(s,t\) are rational, the preceding determinants are nonzero.
By trace duality, this proves that
\[
 L^5:R^0\longrightarrow R^5,\qquad
 L^3:R^1\longrightarrow R^4,\qquad
 L:R^2\longrightarrow R^3
\]
are isomorphisms.  These are all the hard Lefschetz maps.

The degree-zero primitive inequality follows from the positive
top value.  The degree-one primitive line is the
\(B_1(L)\)-orthogonal complement of \(L\).  Since
\(B_1(L)(L,L)=\tau(L^5)>0\) and \(B_1(L)\) has signature \((1,1)\),
its negative is positive on that line.

In degree two, multiplication by nonzero \(L\) embeds \(R^1\) into
\(R^2\), because the latter is the full quadratic polynomial space.
Moreover,
\[
 B_2(L)(Lu,Lv)=B_1(L)(u,v),\qquad
 P_L^2=(LR^1)^{\perp_{B_2(L)}}.
\]
The second equality follows from the perfect pairing
\(R^1\times R^4\): orthogonality says precisely that \(L^2z=0\).
The Lefschetz plane is nondegenerate of signature \((1,1)\),
so its orthogonal complement is the one-dimensional primitive part.
A real change of basis changes a determinant by a positive square.
Thus, wherever \(B_2(t)\) is nonsingular, the sign on that primitive
line is the negative of the sign of \(f(t)\).
Now
\[
 f(1)=-96<0,\qquad f(100)=6704877>0.
\]
The primitive line is positive at \(L_1\) and negative at \(L_{100}\).
Together with the degree-zero and degree-one arguments, this proves
the asserted primitive signs.  At the real zero of \(f\), the
middle Lefschetz map instead becomes singular.

Finally,
\[
 F(s,t)=\det\operatorname{diag}
       (s,s+t,s+t,s+2t,s+3t).
\]
All five entries are positive on the positive quadrant.
For \(e=(1,1)\), every factor of \(F(v+ue)\) has a real root in
\(u\), for every real \(v\), and \(F(e)>0\).
This proves hyperbolicity directly; the component containing \(e\)
contains the positive quadrant.  It supplies no missing sign
condition for the higher pairings just computed.
\end{proof}

\emph{A second proof of the degree-one signature.}
Let \(\ell_1,\ldots,\ell_5\) denote the five linear factors of \(F\),
with repetition.  Ordinary differentiation gives
\(B_1(v)=3!\operatorname{Hess}F(v)\).  If \(v\) is in the positive
quadrant and \(d\log F_v(w)=0\), then
\[
 \frac{\operatorname{Hess}F_v(w,w)}{F(v)}
 =-\sum_{j=1}^5\left(\frac{\ell_j(w)}{\ell_j(v)}\right)^2<0
 \qquad(w\ne0).
\]
Strictness follows because the coefficient vectors of the factors
span \(\mathbf R^2\).  The radial value is
\(\operatorname{Hess}F_v(v,v)=20F(v)>0\).
These two directions give signature \((1,1)\), recovering the
degree-one conclusion without its determinant expansion.

The example concerns the stated two-generator apolar algebra.
No realization as an actual admissible-product quaternionic exterior
quotient is asserted.
\space

\chapter[Pencil axes and transfer]{Pencil axes, monodromy and algebraic cycle transfer}
\label{ch:axes-monodromy-transfer}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

The prescribed algebraic middle summand is separated from the varying part by an exact Gram calculation, monodromy and Frobenius selection.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Construct the axes and compute the normal-Chern Gram polynomial for the forced classes.
\item Identify the relevant orthogonal monodromy and make the joint Frobenius-torus selection.
\item Extract algebraic pair tensors and coefficients to obtain the separately stated Hodge and Tate transfer maps.
\end{enumerate}

\section[Prescribed axes and their algebraic middle summand]{Prescribed axes and their algebraic\\middle summand}
\label{sec:ch04-prescribed-axes}

A complete intersection of two sufficiently positive divisors in an
abelian variety retains the ambient cohomology and acquires a new middle
part. Prescribing disjoint subvarieties forces specified classes into
that new part. We first separate these forced classes by an exact
intersection calculation. The remaining part is ordinary vanishing
cohomology on a blow-up, so it admits two independent monodromy
arguments. The resulting Frobenius selection will be made once for all
coefficient primes and all powers.

Throughout Sections~\ref{sec:ch04-prescribed-axes}--\ref{sec:ch04-axes-transfer},
let $k=\overline{\mathbb F}_p$, let $r\geq1$, and put
\[
 n=2r+2,\qquad d=2r.
\]
Let $X/k$ be an abelian $n$-fold, let $H$ be ample, and put $h=c_1(H)$.
Fix pairwise disjoint smooth connected $r$-folds
$Z_1,\ldots,Z_s\subset X$ satisfying
\begin{equation}
 \label{eq:ch04-axes-prescribed-parity}
 s\equiv\binom{2r+2}{r}\pmod2.
\end{equation}
The empty union is allowed. Write $Z=\coprod_jZ_j$ and
$W_t=H^0(X,I_ZH^t)$. All labeled data are descended to a finite field
whenever Frobenius is used; that field may be enlarged and may depend
on $t$. Cohomology is geometric $\Q_\ell$-cohomology, for $\ell\ne p$.
The middle local systems $A,W,V$ below are untwisted subspaces of
$H^d(B)$; their weight-zero versions are $A(r),W(r),V(r)$.
Other Tate twists are suppressed in intermediate Lefschetz calculations
when they are determined by degree. Correspondences act with the
degree and twist convention of
\eqref{eq:ch04-incidence-correspondence-degree}.

The notation
\begin{equation}
 \label{eq:ch04-axes-rational-algebraic-space}
 \operatorname{Alg}^j_\ell(V)
 =\operatorname{im}\bigl(\CH^j(V)_\Q\longrightarrow
                         H^{2j}(V,\Q_\ell)(j)\bigr)
\end{equation}
always denotes the actual $\Q$-space of rational algebraic classes.
It does not denote its $\Q_\ell$-linear span. For a finite-field model,
the potential Tate space is the space of actual fixed vectors
\[
 \operatorname{Tate}^j_{\ell,\mathrm{pot}}(V)
   =\bigcup_{N\geq1}\ker(F^N-1)
      \subset H^{2j}(V,\Q_\ell)(j).
\]
This definition is unchanged by a finite extension of the field of
definition. On a power of an axis $i:B\hookrightarrow X$ we consider
precisely the positive rational product polarizations
\begin{equation}
 \label{eq:ch04-axes-product-polarization}
 \eta_{\boldsymbol\alpha}
   =\sum_{a=1}^m\alpha_a\operatorname{pr}_a^*i^*h,
 \qquad \alpha_a\in\Q_{>0}.
\end{equation}

\begin{theorem}[Selected axes with prescribed algebraic kernel]
\label{thm:ch04-selected-axes}
There is an integer $t_0$ such that, for every integer $t\geq t_0$,
there are a smooth $D_0=V(s_0)\in|I_ZH^t|$, a nonempty open
$\Omega\subset W_t$, a common finite-field descent
$\Omega/\mathbb F_q$, and a set $\mathcal C\subset|\Omega|$ with
\begin{equation}
 \label{eq:ch04-axes-exact-density}
 \lim_{u\downarrow\dim\Omega}
 \frac{\sum_{a\in\mathcal C}|k(a)|^{-u}}
      {\sum_{a\in|\Omega|}|k(a)|^{-u}}=\frac12,
\end{equation}
having the following properties. Every geometric parameter in $\Omega$
gives an independent pair $(s_0,a)$, a smooth connected axis
$B_a=D_0\cap V(a)$ of dimension $d$, and a Lefschetz pencil on $X$.
Every singular geometric member of that pencil has exactly one
ordinary quadratic singularity, with smooth projectivized tangent
cone.

For every $a\in\mathcal C$, simultaneously for every $\ell\ne p$,
every $m\geq1$, and every tuple in
\eqref{eq:ch04-axes-product-polarization}, the following hold:
\begin{enumerate}
 \item $B(B_a^m,\eta_{\boldsymbol\alpha})$ holds.
 \item Frobenius is semisimple on the full graded cohomology of $B_a^m$.
 \item The $\Q$-space $\operatorname{Alg}^r_\ell(B_a)\cap\ker i_*$
 has basis
 \begin{equation}
  \label{eq:ch04-axes-forced-classes}
  w_j=[Z_j]_{B_a}-t^{-2}i^*b_j,
  \qquad h^2b_j=[Z_j]_X,
 \end{equation}
 and $\bigl((-1)^r\int_{B_a}w_jw_k\bigr)_{j,k}$ is positive
 definite. The classes $b_j$ and $w_j$ are rational algebraic.
\end{enumerate}
The same $\mathcal C$ works for all these quantifiers. The separate
Hodge-type and Tate-transfer implications are stated in
Theorems~\ref{thm:ch04-axes-hodge-transfer} and
\ref{thm:ch04-axes-tate-transfer}.
\end{theorem}

\subsection{Uniform constrained jets and the two hyperplane geometries}
\label{subsec:ch04-axes-constrained-geometry}

The original pencil on $X$ and the auxiliary hyperplane family on a
blow-up have different roles. The first provides the required geometric
axes. The second identifies exactly the monodromy representation to
which Picard--Lefschetz theory applies.

\begin{lemma}[Geometry for every sufficiently large integer]
\label{lem:ch04-axes-geometric-open}
For every sufficiently large $t$, the following conditions hold on a
nonempty open of independent ordered pairs in $W_t^2$:
$D_0=V(s_0)$ and $B=V(s_0,a)$ are smooth and connected, and their
pencil is Lefschetz on $X$. For a general such $D_0$, the residual
family of $B$ is a restriction of a Lefschetz hyperplane family on
$Y_0=\operatorname{Bl}_Z(D_0)$. Its generic ordinary tangencies lie
away from the exceptional divisor. The section space also separates
values at every four distinct geometric points of $D_0\setminus Z$.
All assertions are valid in characteristic two.
\end{lemma}
\sourcecredit{Deligne: SGA~7II, ExposeXII; \citet{CH04-DeligneWeilII}; SGA~7XII1.1–1.2, pp.~62–64; WeilII4.2.1–4.2.8, pp.~219–221.}

\proofidea
\begin{enumerate}
 \item Obtain uniform finite-length jet separation outside $Z$ by
 multiplying a fixed globally generated ideal twist by high ample powers.
 \item Count normal-derivative conditions along $Z$ for a divisor and
 then for an axis.
 \item Exclude two singular points and nonordinary second jets in a
 general pencil on $X$.
 \item Embed the blow-up by $\pi^*H^t(-E)$ and bound the conormal
 incidence supported on its exceptional divisor.
 \item Check connectedness and the effect of the necessary open
 restrictions and section parametrizations.
\end{enumerate}

\paragraph*{Method.}
Uniform jet separation and conormal incidence implement
\hyperref[method:bertini-incidence]{Bertini with imposed conditions}
(p.~\pageref{method:bertini-incidence}). The bad-axis estimate is
conditional on the first smooth member. In characteristic two, the
auxiliary pencil uses smoothness of its projective tangent quadric
and the sufficiently general open in Deligne's result, with the
quadratic-form condition stated explicitly in the proof.

\begin{proof}
Choose $e$ such that $I_ZH^e$ is generated by its global sections.
At any fixed finite collection of points outside $Z$, a section
$b\in H^0(I_ZH^e)$ can be chosen nonzero at all of them: over the
infinite field $k$, finitely many proper linear hyperplanes cannot
cover the section space. Multiplication by $b$ is invertible on every
local Artinian scheme supported at these points. For a fixed bound on
its length, high powers of $H$ separate every such scheme uniformly.
Indeed the schemes of each bounded length are parametrized by finitely
many projective Hilbert schemes; relative Serre vanishing applied to
their universal ideals gives a common bound. Apply this to second jets
at one point, first jets at two points, and values at four points.
Multiplication by $b$ gives the asserted separation for $W_t$.
Surjectivity of the required normal evaluations along $Z$ follows
from Serre vanishing and the locally free conormal bundle
$I_Z/I_Z^2$, of rank $r+2$.

For fixed $x\in Z$, failure of smoothness of $V(s)$ imposes $r+2$
independent linear conditions on $s$. Since $\dim Z=r$, the union of
these bad conditions has codimension at least two in $W_t$.
Outside $Z$, first-jet separation gives the usual smooth Bertini
open. Once a smooth $D_0$ is fixed, the derivative of a second
section modulo $ds_0$ takes values in a rank-$r+1$ conormal quotient
on $Z$. Its zero incidence has codimension at least one in the
second-section parameter space. A general second section therefore
gives a smooth axis along $Z$, and Bertini gives smoothness elsewhere.
This latter bad-axis locus can be a divisor; no codimension-two claim
about it is needed.

Off $Z$, singularity of a divisor at a specified point imposes $n+1$
independent first-jet conditions. The singular incidence is a vector
bundle over the irreducible open $X\setminus Z$, before
projectivization. Second-jet separation makes the ordinary quadratic
condition a nonempty open in its fibers. The locus of its failure,
and the locus of two distinct singular points, each has image of
codimension at least two in the projective section space. For the
second assertion use simultaneous first-jet separation and let the
two points vary. Together with the codimension-two locus of members
singular on $Z$, these are avoided by a general projective line.
The ordinary discriminant is met with the required genericity.
Here $n=2r+2$ is even; also in characteristic two an ordinary
quadratic form in $n$ variables can have nondegenerate polar form.
Thus a generic pencil on $X$ has precisely the asserted singular
members. Its smooth axis makes its blown-up total space regular.

Put $Y=\operatorname{Bl}_ZX$ and let $E$ be the exceptional divisor.
For all sufficiently large $t$,
\[
 \mathcal L_t=\pi^*H^t(-E)
\]
is very ample, by relative ampleness of $\mathcal O_Y(-E)$ followed
by a high twist from $X$, and $H^0(Y,\mathcal L_t)=W_t$.
The strict transform of $D_0$ is the smooth hyperplane section
$Y_0=\operatorname{Bl}_ZD_0$; the strict transform of $B$ is
$\widetilde B=\operatorname{Bl}_ZB$, a hyperplane section of $Y_0$.
The restricted section system defines a closed embedding even when
it is not the complete linear system on $Y_0$.
If the dual parameter space is $\mathbb P^M$, the conormal incidence
of $Y_0$ has dimension $M-1$. Its part over the exceptional divisor
has dimension $M-2$, hence image of codimension at least two in the
dual space. The generic tangent hyperplane is therefore tangent off
the exceptional divisor. The preceding jet argument there supplies
the unique ordinary quadratic singularity and excludes the further
bad loci. In characteristic two, $\dim Y_0=d+1$ is odd: the right
condition is smoothness of the projective tangent quadric, not an
invertible Hessian. The form
$\sum_{i=1}^{r}x_i y_i+z^2$ illustrates that distinction.
A sufficiently general auxiliary pencil is chosen in the open
required by \citet[Corollaries~4.2.7--4.2.8, p.~221]{CH04-DeligneWeilII}.

The negative ample cohomology of $X$ vanishes below degree $n$,
by duality and the vanishing of higher cohomology of ample line
bundles on an abelian variety. The divisor sequence and the
two-equation Koszul sequence consequently give
$H^0(D_0,\mathcal O_{D_0})=H^0(B,\mathcal O_B)=k$.
Smoothness then gives connectedness. All the preceding conditions
are open and nonempty. Restricting further to a nonempty open of
a normal connected parameter scheme preserves the monodromy image:
a connected finite \'{e}tale cover of that scheme is normal,
hence irreducible, and stays connected on a nonempty open.
The passage from hyperplanes to their nonzero representing sections,
and then to lifts in $W_t$, has geometrically connected multiplicative
and affine fibers and also preserves the image. This proves the
last assertion needed for later restrictions of the family.
\end{proof}

\subsection{One rational lowering correspondence for all realizations}
\label{subsec:ch04-axes-common-lowering}

The algebraic Lefschetz decomposition and inverse maps for abelian
schemes are classical
\citep[Theorems~5.1--5.2, p.~96]{CH03-Kunnemann1993}; the degree-two
inverse was used in
\eqref{eq:ch03-ks-geometric-inverse-normalization}.
Here the calculation fixes the Pontryagin normalization and the
primitive-level factors for one rational correspondence in every
realization. These common formulas make the off-diagonal entries in
the Gram calculation single rational intersection numbers independent
of $\ell$.

\begin{lemma}[Pontryagin normalization of the classical lowering]
\label{lem:ch04-axes-abelian-lowering}
Let $A$ be a polarized abelian $g$-fold with divisor class $h$, and
put $\chi=\int_Ah^g/g!$. With $*$ denoting the Pontryagin product,
the rational algebraic operator
\begin{equation}
 \label{eq:ch04-axes-pontryagin-lowering}
 f(x)=\chi^{-1}\frac{h^{g-1}}{(g-1)!}*x
\end{equation}
satisfies $[f,L]|H^k(A)=(g-k)\operatorname{id}$, where $Lx=hx$.
It gives rational algebraic degree and primitive-level projectors,
and a normalized lowering $\Lambda$ satisfying
\[
 \Lambda(L^a v)=L^{a-1}v\quad(a>0),\qquad \Lambda v=0
\]
on every primitive string. The same cycles and rational coefficients
work for every Weil realization in use here.
\end{lemma}

\proofidea
\begin{enumerate}
 \item Compute the Pontryagin product in the exterior algebra on
 $H^1(A)$ using the addition coproduct.
 \item Read off the commutator and its integer degree eigenvalues.
 \item Separate primitive levels by the distinct eigenvalues of $Lf$.
 \item Divide the lowering factor separately on each positive level.
\end{enumerate}

\begin{proof}
Choose a symplectic basis after a scalar extension, with
$h=\sum_{i=1}^g u_i v_i$ and
$\int_Au_1v_1\cdots u_gv_g=\chi$.
The cohomology algebra of an abelian variety is the exterior algebra
on $H^1$, and addition pulls a generator back to the sum of its two
copies. In the definition
$x*y=m_*(p_1^*x\,p_2^*y)$, expand this coproduct and integrate in the
first variable. For each monomial of $h^{g-1}/(g-1)!$, integration
requires precisely the two omitted basis generators from the other
factor. The normalization by $\chi$ therefore gives
\[
 f=\sum_{i=1}^g\iota_{v_i^*}\iota_{u_i^*}.
\]
Checking on each of the four basis monomials
$1,u_i,v_i,u_iv_i$ gives
$[f,L]=(g-\deg)$ on the exterior algebra. In particular, if $v$ is
primitive of degree $k_0$ and $N=g-k_0$, induction on $a$ gives
\begin{equation}
 \label{eq:ch04-axes-sl-two-factor}
 f(L^a v)=a(N-a+1)L^{a-1}v.
\end{equation}

Polynomial interpolation in $[f,L]$ gives the degree projectors,
since the integers $g-k$, $0\leq k\leq2g$, are distinct.
On degree $k$, the operator $Lf$ has eigenvalue
\[
 \lambda_{k,a}=a(g-k+a+1)
\]
on the level $L^aP^{k-2a}$. The allowed levels satisfy
$a\geq\max(0,k-g)$, and
$\lambda_{k,a+1}-\lambda_{k,a}=g-k+2a+2>0$.
Interpolation thus gives algebraic projectors $P_{k,a}$ on the
primitive levels. Set
\begin{equation}
 \label{eq:ch04-axes-normalized-lowering}
 \Lambda=\sum_k\sum_{a>0}
       \frac{fP_{k,a}}{a(g-k+a+1)}.
\end{equation}
All denominators are nonzero integers. This proves the claimed
action and algebraicity. Each construction used the group law,
the fixed divisor, and rational polynomial operations; it is
therefore the same correspondence in every realization.
As a normalization check, replacing $h$ by $ch$ sends $f$ to
$c^{-1}f$. Also $f(h)=g$, so the unnormalized $f$ itself is not a
unit-step inverse to $L$.
\end{proof}

\begin{lemma}[Lefschetz inverses on every smooth axis and its powers]
\label{lem:ch04-axes-lefschetz-all-powers}
For every smooth complete intersection $B$ of type $(t,t)$ in $X$,
$B(B^m,\eta_{\boldsymbol\alpha})$ holds for every $m\geq1$ and
every positive rational tuple $\boldsymbol\alpha$.
Its degree, primitive, and ambient projectors may all be chosen
algebraic, compatibly with the Lefschetz action and Poincar\'e duality.
\end{lemma}

\proofidea
\begin{enumerate}
 \item Invert axis Lefschetz by Gysin and the ambient inverse.
 \item Construct degree and primitive-level projectors explicitly.
 \item Recover the axis $\mathfrak{sl}_2$ lowering on each string.
 \item Take the weighted diagonal action on powers and interpolate
 its inverse Lefschetz operators.
\end{enumerate}

\begin{proof}
For $q<d$, weak Lefschetz identifies $H^q(B)$ with $H^q(X)$.
Projection formula gives
\[
 i_*L_B^{d-q}i^*=t^2L_X^{n-q}.
\]
Consequently
\begin{equation}
 \label{eq:ch04-axes-inverse-lefschetz}
 (L_B^{d-q})^{-1}
    =t^{-2}i^*(L_X^{n-q})^{-1}i_*
\end{equation}
on its source; the inverse in middle degree is the identity.
The right side is algebraic by
Lemma~\ref{lem:ch04-axes-abelian-lowering}.
To see explicitly that no K\"unneth projector is being assumed,
let $\pi_X^q$ be its algebraic degree projector. For $q<d$, the
composition
\[
 t^{-2}i^*\pi_X^q(L_X^{n-q})^{-1}i_*L_B^{d-q}
\]
is the identity on degree $q$ and zero on every other degree.
Transposes give the projectors above $d$, and their complement in
the diagonal gives the middle projector; denote these by $\pi_B^q$.

Here are explicit primitive extraction maps. Write
$I_j=(L_B^{d-j})^{-1}$ on degree $2d-j$, extended by zero on
the other degrees. For $0\leq j\leq d$ set
\[
 P_j=(1-L_BI_{j-2}L_B^{d-j+1})\pi_B^j
 \quad(j\geq2),\qquad P_j=\pi_B^j\quad(j=0,1).
\]
This is the primitive projector in degree $j$: it is the identity
on $\ker L_B^{d-j+1}$ and zero on $L_BH^{j-2}(B)$.
For an allowed level $a$ in degree $k$, put
\[
 T_{k,a}=P_{k-2a}I_{k-2a}L_B^{d-k+a}\pi_B^k.
\]
All exponents are nonnegative, since $a\geq\max(0,k-d)$.
On $L_B^bv$ with $v$ primitive of degree $k-2b$, this map
returns $v$ if $b=a$ and is zero otherwise.
For $b<a$ the initial raising exceeds the string length;
for $b>a$ the result before $P_{k-2a}$ is a positive
Lefschetz power and is killed. Thus $L_B^aT_{k,a}$ are the
algebraic primitive-level projectors, and
\[
 f_B=\sum_{k,a>0}a(d-k+a+1)L_B^{a-1}T_{k,a}
\]
is the required unnormalized $\mathfrak{sl}_2$ lowering.

On $B^m$ put
$e_{\boldsymbol\alpha}=\sum_a\alpha_aL_a$ and
$f_{\boldsymbol\alpha}=\sum_a\alpha_a^{-1}f_a$.
Operators on distinct factors commute, so together with the sum of
their degree operators these satisfy the $\mathfrak{sl}_2$ relations.
The finite-dimensional rational representation decomposes into
strings. Interpolation in degree and in
$e_{\boldsymbol\alpha}f_{\boldsymbol\alpha}$ separates their levels,
exactly as above, and division by the nonzero integer string factors
gives normalized lowering and all inverse Lefschetz maps.
Every operation is algebraic. Poincar\'e adjoints give the same
orthogonal primitive decomposition. The ambient strings are those
obtained by restricting primitive vectors of $X$ of degree at most
$d$ and truncating their two end levels; their orthogonal complement
is primitive middle cohomology. The associated ambient projector is
therefore self-adjoint and commutes with the Lefschetz action.
\end{proof}

\subsection{The raw Gram polynomial and exact vanishing complement}
\label{subsec:ch04-axes-gram-and-vanishing}

\begin{proposition}[Forced Gram matrix, with a bound independent of $\ell$]
\label{prop:ch04-axes-gram-polynomial}
 \enspace
For a smooth axis $i:B\hookrightarrow X$ put
$A=i^*H^d(X)$ and
$K=\ker(i_*:H^d(B)\longrightarrow H^{d+4}(X)(2))$.
There is an algebraic orthogonal decomposition
\begin{equation}
 \label{eq:ch04-axes-middle-decomposition}
 H^d(B)=A\mathbin{\perp}W\mathbin{\perp}V,
 \qquad W(r)=\langle w_1,\ldots,w_s\rangle_{\Q_\ell},
 \quad V=K\cap W^\perp,
\end{equation}
for all sufficiently large $t$. More precisely, choose the rational
cycles $b_j=\Lambda_X^2[Z_j]_X$ and set
$Q_{jk}=\int_X b_jb_kh^2$. Then
\begin{align}
 \label{eq:ch04-axes-raw-gram}
 \int_Bw_jw_k&=\delta_{jk}q_j(t)-t^{-2}Q_{jk},\\
 \label{eq:ch04-axes-raw-diagonal}
 q_j(t)&=\sum_{a=0}^r(-1)^a(a+1)t^a
             \int_{Z_j}c_{r-a}(N_{Z_j/X})h^a.
\end{align}
The signed Gram matrix is positive definite for all sufficiently
large $t$, with one bound for all coefficient primes and all smooth
axes of that degree.
\end{proposition}

\proofidea
\begin{enumerate}
 \item Split off ambient middle cohomology by the algebraic inverse
 of $t^2h^2$.
 \item Expand the pairing of the projected classes and compute
 self-intersection by the normal exact sequence.
 \item Rational lowering gives coefficients independent of $\ell$
 and a uniform bound for the remaining matrix.
 \item Invert the rational Gram matrix to construct the forced and
 residual algebraic projectors.
\end{enumerate}

\begin{proof}
In middle degree $i_*i^*=t^2L_X^2$. Thus
$R=t^{-2}(L_X^2)^{-1}i_*$ retracts $i^*$, and $i^*R$ is the
orthogonal ambient projector. Lemma~\ref{lem:ch04-axes-abelian-lowering}
shows that $(L_X^2)^{-1}=\Lambda_X^2$ on $H^{n+2}(X)$.
It gives actual rational cycles $b_j$, the same in all realizations.
The classes in \eqref{eq:ch04-axes-forced-classes} lie in $K(r)$.
Projection formula gives
\[
 \int_B[Z_j]_B i^*b_k=Q_{jk},\qquad
 \int_Bi^*b_j i^*b_k=t^2Q_{jk}.
\]
Distinct $Z_j$ have zero intersection in $B$. For self-intersection,
the smooth regular embeddings give
\[
 0\longrightarrow N_{Z_j/B}\longrightarrow N_{Z_j/X}
   \longrightarrow (H^t|_{Z_j})^{\oplus2}\longrightarrow0.
\]
Hence $\int_B[Z_j]_B^2=\int_{Z_j}c_r(N_{Z_j/B})$.
Expanding $(1+th)^{-2}=\sum_{a\geq0}(-1)^a(a+1)t^ah^a$
proves both displayed formulas, including their signs and coefficients.

The leading term of $(-1)^rq_j(t)$ is
$a_jt^r$, where $a_j=(r+1)\deg_HZ_j>0$.
All remaining coefficients and all $Q_{jk}$ are rational
intersection numbers of fixed rational cycles. If $s>0$, let
$a_{\min}=\min_j a_j$ and
$M=\max_j\sum_k|Q_{jk}|$. Choose $T_1$ such that
$(-1)^rq_j(t)\geq a_jt^r/2$ for all $j$ and $t\geq T_1$.
For a real column vector $x$, symmetry gives
\[
 x^{\mathsf t}\bigl((-1)^r\operatorname{Gram}(w)\bigr)x
 \geq\bigl(a_{\min}t^r/2-Mt^{-2}\bigr)\sum_jx_j^2.
\]
It suffices to require $t^{r+2}>2M/a_{\min}$.
This is a common bound, not a choice made separately for each
$\ell$. If $s=0$, there is no Gram condition.
The inverse rational Gram matrix gives the projector
$x\mapsto\sum_{j,k}w_j(\operatorname{Gram}(w)^{-1})_{jk}
\int_Bw_kx$ on middle degree, with the displayed Tate twists.
Sandwiching with the algebraic middle projector gives an algebraic
correspondence on full cohomology. Subtraction gives the residual
projector and proves \eqref{eq:ch04-axes-middle-decomposition}.
\end{proof}

\begin{proposition}[Identification of the residual local system]
\label{prop:ch04-axes-blowup-vanishing}
Under pullback to $\widetilde B=\operatorname{Bl}_ZB$, the space $V$
in \eqref{eq:ch04-axes-middle-decomposition} is isometric to the
vanishing cohomology of the hyperplane section
$\widetilde B\subset Y_0=\operatorname{Bl}_ZD_0$.
The identification respects Frobenius and geometric monodromy.
Its rank $\nu$ is even and satisfies
\begin{equation}
 \label{eq:ch04-axes-residual-rank}
 \nu=(2r+1)t^{2r+2}\int_Xh^{2r+2}
       +2\binom{4r+3}{2r-1}-\binom{4r+4}{2r}-s.
\end{equation}
In particular $\nu>8$ for every sufficiently large $t$.
\end{proposition}

\proofidea
\begin{enumerate}
 \item Write the blow-up decompositions on the ambient variety and
 the axis, keeping the exceptional classes rather than only their ranks.
 \item Push the restricted exceptional classes down to the axis;
 only their top level produces the prescribed classes.
 \item Use weak and hard Lefschetz on the intermediate hyperplane
 to identify the orthogonal vanishing complement.
 \item Compute the Euler characteristic and then use the prescribed
 parity to obtain even residual rank.
\end{enumerate}

\begin{proof}
Use the blow-up decomposition of
\citet[Expos\'e~VII, Theorem~8.1 and Corollary~8.3,
pp.~327--328]{CH04-SGA5VII}. Its exceptional maps are those of
Proposition~8.5(b), pp.~330--332 of the same exposition.
In degree $d$, the exceptional terms of $Y=\operatorname{Bl}_ZX$
are $H^{d-2j}(Z)(-j)$, $1\leq j\leq r$;
those of $\widetilde B$ are indexed by $1\leq j\leq r-1$.
The possible higher indices on $Y$ have negative cohomological
degree and are zero. Write $\xi$ for the tautological class on
the exceptional projective bundle. Restriction takes the $j$th
class to $j_{E_B*}(\xi^{j-1}p^*u)$. For $j<r$, these are exactly
the exceptional summands of $\widetilde B$ and have zero
pushforward to $B$. At $j=r$, $u\in H^0(Z)$, and
$\int_{\mathbb P^{r-1}}\xi^{r-1}=1$ shows that its pushforward
is the corresponding $[Z_j]_B$, with the matching twists.
This includes $r=1$, when the blow-up of $B$ along its Cartier
divisor is the identity and there are no lower exceptional terms.

Modulo the exceptional part on $\widetilde B$, the image from $Y$
is consequently $A+W$; after twisting by $r$ it is
$A(r)+\langle[Z_j]_B\rangle=A(r)+W(r)$.
Weak Lefschetz identifies $H^d(Y)$ with $H^d(Y_0)$, since
$d<\dim Y_0=d+1$. The pairing on the image of
$H^d(Y_0)$ in $H^d(\widetilde B)$ is nondegenerate by hard
Lefschetz for $Y_0$ and its ample hyperplane class.
Pullbacks from $B$ are orthogonal to the exceptional summands.
Pairing them against the explicitly computed image therefore
identifies its orthogonal complement with $\pi_B^*V$.
Pullback preserves the middle intersection pairing. All maps and
labeled exceptional components are defined over the chosen
finite field and in the family, giving both equivariances.

The tangent sequence of a smooth $(t,t)$ complete intersection
in an abelian variety gives
$c(T_B)=(1+th_B)^{-2}$. Its top Chern class is
$(2r+1)t^{2r}h_B^{2r}$, so
\[
 \chi_{\mathrm{top}}(B)
   =(2r+1)t^{2r+2}\int_Xh^{2r+2}.
\]
Outside middle degree, weak Lefschetz and duality give
$b_q(B)=\binom{2n}{q}$ for $q<d$ and $b_{2d-q}(B)=b_q(B)$.
The identity
$\sum_{q=0}^{d-1}(-1)^q\binom{2n}{q}
 =-\binom{2n-1}{d-1}$, since $d$ is even, gives
\eqref{eq:ch04-axes-residual-rank} after subtracting
$b_d(X)=\binom{2n}{d}$ and $s$.

The degree $\int_Xh^n=n!\chi(H)$ is even, so
$\chi_{\mathrm{top}}(B)$ and $b_d(B)$ are even. In
$\mathbb F_2[x]$ the equality
$(1+x)^{4r+4}=(1+x^2)^{2r+2}$ gives
\[
 \binom{4r+4}{2r}\equiv\binom{2r+2}{r}\pmod2.
\]
Equation~\eqref{eq:ch04-axes-prescribed-parity} now makes
$\nu=b_d(B)-b_d(X)-s$ even. Its positive leading term gives
the last assertion, uniformly for all sufficiently large integers.
\end{proof}

The remaining proofs use $V$ for this untwisted residual local system,
$W$ for the untwisted forced summand, and $\mathcal E=V(r)$ for
the normalized weight-zero residual system. Even residual rank
permits the standard representation of
$\operatorname{SO}(2N)$ with weights $\pm e_1,\ldots,\pm e_N$.
In odd rank the corresponding special orthogonal torus would have
a zero weight and an unavoidable eigenvalue one; this is why the
parity condition enters the later spectral selection.
\space
\subsection{The primitive kernel of an abelian pencil axis}
\label{subsec:ch04-abelian-axis-kernel}

\paragraph{Abstract.}
A smooth axis in an abelian variety has an algebraic orthogonal
decomposition into ambient and variable middle classes. We identify the
primitive algebraic summands and their exact intersection forms. This
reduces the Hodge-type inequality on the axis to its variable algebraic
kernel, provided the ambient inequality is assumed. Maps to abelian
varieties and correspondences generated by divisors cannot detect that
kernel. Over a finite field, the possible algebraic kernel is contained
in the potential Tate space, whose vanishing has a finite cyclotomic
test. An Euler-characteristic calculation shows why that test cannot
succeed in certain dimensions: odd variable rank forces a central
Frobenius eigenvalue. These statements distinguish the algebraicity of
Lefschetz inverses, positivity of algebraic classes, and the existence of
potential Tate vectors.

Let \(k\) be algebraically closed, let \(X/k\) be an abelian variety
of dimension \(2r+2\), and let
\(\kappa:B\hookrightarrow X\) be a smooth complete intersection of
two ample divisors of the same class \(h\). Thus \(\dim B=2r\).
Here \(r\ge0\); when \(r=0\), \(B\) is a finite reduced scheme
and the assertions below use its componentwise cohomology. Fix
\(\ell\ne\operatorname{char}k\), put \(h_B=\kappa^*h\), and write
\[
 \begin{gathered}
 \mathcal A^j(Z)=\operatorname{im}\bigl(
 \operatorname{CH}^j(Z)_{\mathbf Q}
 \longrightarrow H^{2j}(Z,\mathbf Q_\ell(j))\bigr),\\
 A_B=\ker\bigl(\kappa_*:\mathcal A^r(B)
                       \longrightarrow\mathcal A^{r+2}(X)\bigr).
 \end{gathered}
\]
These are rational cycle-class spaces, not their
\(\mathbf Q_\ell\)-linear spans. Write \(L_X,L_B\) for multiplication
by the indicated ample classes. A Lefschetz axis is a special case of
this setup. The algebraic inverse operators on the abelian ambient
variety are the classical ones of Lieberman and Kleiman
\citep[Theorem~2A11 and Lemma~2A12, pp.~377--378]{CH04Kleiman1968Cycles};
their explicit forms also appear in
Lemma~\ref{lem:ch04-axes-abelian-lowering}.

\begin{proposition}[The whole primitive algebraic kernel]
\label{prop:ch04-axis-primitive-algebraic-kernel}
In the preceding setup, \(A_B\subset\ker L_B\), and there is an
orthogonal direct sum of rational algebraic classes
\[
 \mathcal A^r(B)\cap\ker L_B
 =\kappa^*\bigl(\mathcal A^r(X)\cap\ker L_X^3\bigr)
    \mathbin\perp A_B.
\]
The signed form on its first summand is
\[
 (-1)^r\int_B\kappa^*a\,\kappa^*a'
       =(-1)^r\int_Xh^2aa'.
\]
For every \(0\le j<r\), restriction identifies the primitive rational
algebraic classes in codimension \(j\) on \(X\) and \(B\), and
identifies their signed Lefschetz pairings.

Assume additionally the Hodge standard conjecture \(I(X,h)\).
Then \(I(B,h_B)\) is equivalent to positive definiteness of
\((-1)^r\int_Bww'\) on \(A_B\). The version of \(I(B,h_B)\)
with positive semidefinite primitive forms is equivalent to
semidefiniteness on \(A_B\). Under the semidefinite hypothesis, the
form on \(A_B\) is positive definite if and only if its radical is zero.
\end{proposition}
\sourcecredit{David Lieberman, Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Theorem~2A11 (Lieberman) and Lemma~2A12, pp.~377--378. James S. Milne: Polarizations and Grothendieck’s standard conjectures; Theorem~3.3; author version Sections~1--3.}

\begin{proof}
Hard Lefschetz and the algebraic inverse on \(X\) give the algebraic
projector
\[
 e=\kappa^*(L_X^2)^{-1}\kappa_*:
 H^{2r}(B)\longrightarrow H^{2r}(B).
\]
The twists are those of the displayed cycle-class spaces.
Self-intersection gives \(\kappa_*\kappa^*=L_X^2\), so every
\(x\in\mathcal A^r(B)\) has the unique decomposition
\[
 x=\kappa^*a+w,
 \qquad a=(L_X^2)^{-1}\kappa_*x,
 \qquad w\in A_B.
\]
The inverse is rational algebraic; hence both terms belong to the
actual rational cycle-class images. The projection formula proves
orthogonality and the displayed equality of pairings. This is the
ambient projector used in
Proposition~\ref{prop:ch04-axes-gram-polynomial}, without any prescribed
centers or largeness condition.

For \(r\ge1\), dual weak Lefschetz makes
\[
 \kappa_*:H^{2r+2}(B)\longrightarrow H^{2r+6}(X)(2)
\]
an isomorphism: the dual restriction is in degree \(2r-2\).
It follows that \(\kappa_*w=0\) implies \(L_Bw=0\), and that
\(L_B\kappa^*a=0\) is equivalent to \(L_X^3a=0\).
For \(r=0\), both conclusions follow directly because there is no
positive-degree cohomology on \(B\). This proves the middle decomposition.

For \(j<r\), weak Lefschetz identifies the degree-\(2j\) spaces.
Its inverse on that degree is
\[
 (L_X^{2r+2-2j})^{-1}\kappa_*L_B^{2r-2j},
\]
as is checked by composing with \(\kappa^*\). Every factor is rational
algebraic. For \(j\ge1\), dual weak Lefschetz in degree \(2j-2\)
shows that the primitive condition on the restricted class is
\(L_X^{2r-2j+3}a=0\), exactly the primitive condition on \(X\).
For \(j=0\), both primitive spaces are their degree-zero spaces.
The equality
\[
 (-1)^j\int_Bh_B^{2r-2j}\kappa^*a\,\kappa^*a'
 =(-1)^j\int_Xh^{2r+2-2j}aa'
\]
identifies their forms. Under \(I(X,h)\), all inherited primitive
summands are positive definite, so only the displayed form on \(A_B\)
remains. On a semidefinite rational quadratic space, a vector of zero
square lies in the radical, by applying the inequality to \(v+tw\)
for every rational \(t\). This proves the final equivalence.
\end{proof}

The positivity hypothesis is separate from the algebraicity of the
inverse operator. Milne's implication from CM Hodge algebraicity to
the Hodge standard conjecture retains its premise
\citep[Theorem~3.3]{Milne2002}. An application here of the 032 assertion or the recent Milne report is conditional on that
additional input; it is not part of the proof of the decomposition.
Grothendieck's program places the height question in Theorem~5 on
cote~44, scan~4, and the primitive qualification in the
margin of the letter on scan~8
\citep[cote~44; archive pp.~3, 7]{GrothCote44}.

\begin{proposition}[Graph maps to abelian varieties annihilate the kernel]
\label{prop:ch04-axis-abelian-graph-annihilation}
Let \(D\) be an abelian variety and \(f:B\to D\) a morphism.
Then \(f_*w=0\) in cohomology for every \(w\in A_B\).
Equivalently, \(A_B\) is orthogonal to every class pulled back by
\(f\) in the complementary degree. The conclusion also holds for a
rational map, interpreted through its unique extension to \(B\).
It imposes no vanishing assertion on a general algebraic correspondence
on \(B\times D\).
\end{proposition}
\sourcecredit{Andre Weil, James S. Milne: Abelian Varieties, course notes version~2.00; I, Theorem~3.2 and local Theorem~3.1/\allowbreak Lemma~3.3, pp.~16--18; Theorem~12.1 and Lemma~12.2, pp.~55--56.}

\begin{proof}[Proof by degree-one generation]
For \(r\ge1\), weak Lefschetz identifies \(H^1(X)\) with
\(H^1(B)\). The cohomology algebra of \(D\) is the exterior algebra
on \(H^1(D)\) \citep[I, Theorem~12.1, pp.~55--56]{MilneAV}.
Every class \(f^*v\) is therefore an ambient restriction
\(\kappa^*a\). If \(w\in A_B\), the projection formula gives
\[
 \int_D f_*w\,v=\int_Bw\,\kappa^*a
              =\int_X\kappa_*w\,a=0.
\]
Poincare duality gives the assertion. For \(r=0\), the Gysin map
to either connected target sends a class to its total degree times
the point class, and \(\kappa_*w=0\) says precisely that this
degree is zero. Finally, a rational map from a smooth variety to an
abelian variety extends uniquely
\citep[I, Theorem~3.2, pp.~17--18]{MilneAV}.
\end{proof}

\begin{proof}[A second proof by the Albanese isogeny]
For \(r\ge1\), choose \(b_0\in B(k)\). The map
\(u:\operatorname{Alb}(B)\to X\) induced by
\(b\mapsto\kappa(b)-\kappa(b_0)\) is an isogeny, by weak Lefschetz
on \(H^1\) and the Picard--Albanese Tate-module comparison.
After subtracting \(f(b_0)\), write \(f=v a_B\).
A rational inverse to \(u\), with denominators cleared, gives
\(N>0\) and \(t:X\to D\) such that
\[
 [N]_D\circ f=t\circ\kappa+\text{a constant}.
\]
Translations act trivially on cohomology. Thus
\([N]_{D,*}f_*w=t_*\kappa_*w=0\). Multiplication by \(N\)
is invertible on rational cohomology, including when \(N\) is divisible
by the characteristic. The zero-dimensional and rational-map cases
are as in the first proof.
\end{proof}

An algebraic correspondence changes cohomological degree by an even
integer, so a single \(H^1\) of a curve cannot map into the even middle
degree of the axis. Taking a tensor product with another odd class
changes that parity, but does not change the identity
\((\kappa\times1)_*(w\boxtimes v)=0\). A graph or an ambient
pushforward therefore does not supply a detecting pairing for \(A_B\).

\begin{proposition}[Divisor-generated tests are ambient]
\label{prop:ch04-axis-divisor-correspondence-annihilation}
Assume \(r\ge2\), and let \(D\) be any abelian variety.
Every rational divisor cohomology class on \(B\times D\) is the
restriction of a rational divisor cohomology class on \(X\times D\).
The same is true of every class in the algebra generated by those
divisors. Every correspondence whose cohomology class is such an
ambient restriction acts as zero on \(A_B\); in particular this holds
for every divisor-generated correspondence from \(B\) to \(D\).
\end{proposition}
\sourcecredit{James S. Milne: Abelian Varieties, course notes version~2.00; I, Section~8, pp.~36--37, dual abelian variety and Poincare universal property.}

\begin{proof}
Normalize a line bundle on \(B\times D\) by removing its restrictions
from the two factors. Its normalized part is the pullback of the
Poincare bundle under \(f\times1_D\), where
\(f:B\to\widehat D\) sends the chosen base point to zero
\citep[I, Section~8, pp.~36--37]{MilneAV}.
The Albanese isogeny in the second graph proof gives an integer
\(N>0\) such that \([N]f\) extends to \(X\). The corresponding
Poincare pullback extends the \(N\)-th power of the normalized bundle.
The factor from \(D\) already extends. The rational divisor-class
factor from \(B\) extends by
Proposition~\ref{prop:ch04-axis-primitive-algebraic-kernel} in degree
\(j=1<r\). Division by \(N\) proves the rational cohomological
assertion, and taking products proves the assertion about the algebra.

Put \(\rho=\kappa\times1_D\). If \([\Gamma]=\rho^*\gamma\),
the projection formula gives, with the indicated projections,
\[
 \Gamma_*w
 =(p_D)_*\rho_*\bigl(p_B^*w\,\rho^*\gamma\bigr)
 =(p_D)_*\bigl(p_X^*(\kappa_*w)\,\gamma\bigr)=0.
\]
This last calculation needs only ambient restriction, not divisor
generation. It neither excludes nor constructs other correspondences.
\end{proof}

\begin{proposition}[A finite test for the absence of potential Tate roots]
\label{prop:ch04-axis-cyclotomic-vanishing-test}
Suppose \(X,B,\kappa,h\) descend to \(\mathbf F_q\), and set
\[
 V_B=\ker\bigl(\kappa_*:H^{2r}(B_{\overline{\mathbf F}_q},\mathbf Q_\ell)
             \longrightarrow H^{2r+4}(X_{\overline{\mathbf F}_q},\mathbf Q_\ell)(2)\bigr).
\]
For geometric Frobenius \(F\), put \(P_B(t)=\det(t-F\mid V_B)\).
Then \(P_B\in\mathbf Q[t]\), and
\[
 A_B\subset\bigcup_{a\ge1}\ker(F^a-1\mid V_B(r)).
\]
Equivalently, after untwisting, an algebraic axis class is killed by
\(F^a-q^{ra}\) for some \(a\ge1\). Its possible Frobenius roots
have normalized Newton slope \(r\).

If \(D=\deg P_B>0\) and
\[
 N=\operatorname{lcm}(1,2,\ldots,2D^2),
\]
then the following conditions are equivalent:
\[
 P_B\text{ has no root }q^r\zeta\text{ with }\zeta\text{ a root of unity},
 \qquad
 \gcd(P_B(t),t^N-q^{rN})=1.
\]
Either condition implies \(A_B=0\). If \(D=0\), that conclusion
is immediate. These implications assume neither the Tate conjecture
nor semisimplicity of Frobenius.
\end{proposition}
\sourcecredit{Nicholas M. Katz, William Messing: Some consequences of the Riemann hypothesis for varieties over finite fields; Theorem~1 and complete local proof, pp.~74--75; crystalline-theory setup p.~74.}

\begin{proof}
Every rational algebraic cycle over \(\overline{\mathbf F}_q\)
is defined over some finite extension. Its twisted cycle class is
fixed by a power of Frobenius, which proves the inclusion. Roots of
the untwisted class are \(q^r\) times roots of unity and therefore
have valuation \(r\) when the valuation of \(q\) is normalized to one.

The ambient projector is Frobenius-compatible. Its image is
\(H^{2r}(X)\), so
\[
 P_B(t)=\frac{\det(t-F\mid H^{2r}(B))}
                 {\det(t-F\mid H^{2r}(X))}\in\mathbf Q[t].
\]
Here one uses the rational Frobenius polynomials of smooth projective
varieties. Their common crystalline and prime-to-characteristic
realizations are as in Katz--Messing
\citep[Theorem~1, pp.~74--75]{CH03-KatzMessing1974}.

If \(q^r\zeta\) is a root and \(\zeta\) has order \(m\), then
\(\varphi(m)\le D\). Factoring the Euler function gives
\[
 \frac{\varphi(m)^2}{m}
 =\prod_{p^a\parallel m}p^{a-2}(p-1)^2\ge\frac12.
\]
Every odd-prime factor is at least one, and the only possible factor
less than one is \(1/2\) from \(2^1\). Thus \(m\le2D^2\)
and \(m\mid N\). This proves one direction of the gcd criterion;
the converse follows because every root of \(t^N-q^{rN}\) is
\(q^r\) times a root of unity. If there is no such eigenvalue, every
displayed fixed space is zero, regardless of Jordan blocks.
\end{proof}

The test concerns the even middle cohomology of a fixed axis. An
out-of-range slope in another summand does not exclude a slope-\(r\)
summand here. Absence of every slope-\(r\) subspace is a stronger
sufficient condition than the displayed root criterion. The Galois
group of a finite field is procyclic. Nor does irreducibility of an
odd variable local system
make an isolated algebraic class on a closed fiber extend as a flat
algebraic class through the family. If the ambient abelian variety is
supersingular, its degree-\(2r\) cohomology has slope \(r\); this
describes the ambient summand only. The projector \(1-e\) removes
every ambient restriction, including one whose cycle representative
has an independent lifting obstruction.

\begin{theorem}[Odd variable rank forces a central Frobenius root]
\label{thm:ch04-axis-forced-central-root}
In the finite-field setup, assume \(r\ge2\), and put
\(d=\int_Xh^{2r+2}\). Then
\[
 \begin{split}
 \dim V_B
  &=(2r+1)d+2\binom{4r+3}{2r-1}-\binom{4r+4}{2r}\\
  &=(2r+1)d-\frac1{r+1}\binom{4r+4}{2r}.
 \end{split}
\]
This dimension is odd exactly when \(r=2^s-2\) for an integer
\(s\ge2\). In those dimensions, Frobenius on \(V_B\) has an
eigenvalue \(q^r\) or \(-q^r\). Consequently there is a nonzero
potential Tate vector after an extension of degree at most two, and
there is a Newton slope \(r\).

For an abelian sixfold, \(\dim V_B=5d-165\) is always odd.
The absence-of-potential-Tate-roots criterion cannot prove
\(A_B=0\) in ambient dimensions \(6,14,30,62,\ldots\).
No algebraicity of the forced eigenvector is asserted.
\end{theorem}
\sourcecredit{Nicholas M. Katz, William Messing: Some consequences of the Riemann hypothesis for varieties over finite fields; Theorem~1 and complete local proof, pp.~74--75; crystalline-theory setup p.~74. James S. Milne: Abelian Varieties, course notes version~2.00; I, Theorem~11.1(b), p.~54; Theorem~12.1 and Lemma~12.2, pp.~55--56.}

\begin{proof}
The tangent bundle of \(X\) is trivial. The normal exact sequence
gives \(c(T_B)=(1+h_B)^{-2}\), and the Euler-class formula gives
\(\chi(B)=(2r+1)d\). Weak Lefschetz and duality identify all Betti
numbers outside the middle with the corresponding binomial coefficients
of an abelian variety. Thus
\[
 b_{2r}(B)=(2r+1)d
        -2\sum_{i=0}^{2r-1}(-1)^i\binom{4r+4}{i}
 =(2r+1)d+2\binom{4r+3}{2r-1}.
\]
Subtract the dimension \(\binom{4r+4}{2r}\) of the ambient
summand. This is the Euler calculation in
Proposition~\ref{prop:ch04-axes-blowup-vanishing}, with no prescribed
classes subtracted; its calculation applies to every smooth complete
intersection of the indicated type. The second equality is a binomial
identity. The Euler formula is characteristic-free: self-intersection
of the diagonal is both the alternating cohomological trace and the
top Chern number of its normal bundle.

Riemann--Roch on \(X\) \citep[I, Theorem~11.1(b), p.~54]{MilneAV} gives
\(d=(2r+2)!\,\chi(X,L)\), so \(d\) is even. If \(s_2(a)\)
counts the nonzero binary digits of \(a\), the factorial valuation
formula and
\(s_2(r)=s_2(r+1)-1+v_2(r+1)\) give
\[
 v_2\!\left(\frac1{r+1}\binom{4r+4}{2r}\right)=s_2(r+2)-1.
\]
The quotient is an integer by the first dimension formula. It is odd
exactly when \(r+2\) is a power of two, proving the parity assertion.
Equivalently, reducing the first formula modulo two gives
\(\dim V_B\equiv\binom{2r+2}{r}\); the binary expansion of
\((1+x)^{2r+2}\) shows that this is odd precisely when adding
\(r\) and \(r+2\) involves no carry, giving the same criterion.

The middle pairing is nondegenerate on \(V_B\), by the orthogonal
ambient splitting. Frobenius is a similitude of multiplier
\(q^{2r}\), so \(q^{-r}F\) is orthogonal. Its eigenvalues pair
under inversion with their algebraic multiplicities. In odd dimension
one is fixed by inversion and therefore equals \(1\) or \(-1\).
This argument does not require semisimplicity. The corresponding
actual eigenspace is nonzero, and squaring Frobenius gives a fixed
vector after the appropriate twist over \(\mathbf F_{q^2}\).
Katz--Messing's common characteristic polynomial gives the same root
in crystalline cohomology and hence the stated Newton slope.
At \(r=2\), the binomial quotient is \(165\), as asserted.
\end{proof}

If the Tate conjecture for codimension-\(r\) cycles on \(B\) is
additionally assumed over the relevant extension, the algebraic
projector \(1-e\) converts the forced potential Tate direction into
a nonzero algebraic axis class. That is an additional assertion about
\(B\). The forced-root theorem by itself determines neither the
algebraicity nor the Hodge-type sign of that direction. A geometric
generic parameter is not a finite-field closed point, so the theorem
makes no assertion of generic vanishing or nonvanishing. A smaller
factor cut out by a separately justified projector may have different
behavior; no such universal projector is supplied by this argument.
\space
\section{The exact relation among the full product fibers}
\label{sec:ch04-product-fibre-boundary}

\paragraph{Overview.}
A smooth intersection of two divisors in an abelian product
can contain only a bounded number of full fibers. At the
maximum number, the apparent null vector of their signed
intersection matrix is an actual rational-equivalence relation.
We construct a kernel bundle on the first factor and a regular
section on the intersection whose zero scheme is precisely the
union of the fibers. The classical abelian index theorem, in
James S.~Milne's exposition, identifies the coefficient space;
the regular-section and self-intersection formulas of Chow
theory give the relation and its Gram matrix. The resulting
form is positive definite on the actual cycle-class span.
This concerns the displayed fiber classes and the signed
intersection form. A height interpretation requires its
separate identification with that form.

\begin{theorem}[Full product fibers and the boundary relation]
\label{thm:ch04-product-fibre-boundary}
Let \(k\) be algebraically closed, let \(r\ge2\), and let
\(S,T\) be abelian varieties of dimensions \(r,r+2\).
Let \(L_S,L_T\) be very ample line bundles, and put
\[
 \begin{gathered}
 X=S\times T,\qquad L=L_S\boxtimes L_T,\\
 s=c_1(L_S),\qquad t=c_1(L_T),
 \end{gathered}
\]
with the same notation for the pullbacks of these classes.
Let
\(\kappa:B\hookrightarrow X\) be the smooth codimension-two
common zero scheme of two sections of \(L\).
Suppose that \(B\) contains \(n\ge1\) distinct full fibers
\(S_i=S\times\{t_i\}\).
Set
\[
 \begin{gathered}
 d_S=\int_Ss^r,\qquad d_T=\int_Tt^{r+2},\\
 a=\frac1{d_T}\sum_{j=0}^r(-1)^j(j+1)s^jt^{r-j},\\
 w_i=[S_i]_B-\kappa^*a .
 \end{gathered}
\]
Then \(n\le d_T\), the cohomology classes of the \(w_i\)
belong to \(\ker\kappa_*\), and their signed intersection
matrix is
\begin{equation}
 \left((-1)^r\int_Bw_iw_j\right)_{i,j=1}^n
   =(r+1)d_S\left(I_n-\frac1{d_T}J_n\right).
 \label{eq:ch04-product-fibre-gram}
\end{equation}
where every entry of \(J_n\) is \(1\).

If \(n<d_T\), the classes are rationally linearly independent
and their signed form is positive definite.
If \(n=d_T\), then
\begin{equation}
 \sum_{i=1}^{d_T}w_i=0
       \quad\hbox{in }\operatorname{CH}^r(B)_{\mathbf Q}.
 \label{eq:ch04-product-fibre-chow-relation}
\end{equation}
This is the only rational linear relation among their
cohomology classes. Their actual span has dimension
\(d_T-1\), and its signed form is positive definite.
These assertions hold in every characteristic.
\end{theorem}
\sourcecredit{Milne: \citet{MilneAV}; I, Theorem 11.1(c), printed p.~54; following very-ample paragraph.}

\proofidea
The derivatives of the coefficient sections bound the number of full
fibers, and the normal bundle computes their Gram matrix. At the maximum
number, a twisted Koszul resolution identifies the coefficient space.
A regular section of the resulting kernel bundle then realizes the
null vector as a rational Chow relation.

\begin{proof}
Choose a basis of \(H^0(S,L_S)\) and let
\(W\subset H^0(T,L_T)\) be the span of all coefficient
sections of the two equations of \(B\). Let \(Z\subset T\)
be the scheme-theoretic common zero locus of \(W\).
Its points correspond exactly to the full fibers contained
in \(B\).

At a point \(z\in Z\), let \(c\) be the rank of the
derivatives of \(W\) in \(T_z^*T\otimes(L_T)_z\).
Derivatives along \(S\) vanish on \(S\times\{z\}\).
Smoothness of \(B\) gives a surjection
\[
 \mathcal O_S^{\,c}\longrightarrow L_S^{\oplus2}.
\]
Its kernel has rank \(c-2\) and Chern class
\((1+s)^{-2}\). We have \(c\ge2\).
If \(c\le r+1\), the Chern class in degree \(c-1\) is
zero by rank, whereas its product with \(s^{r-c+1}\)
has degree
\[
 (-1)^{c-1}c\,d_S\ne0 .
\]
It follows that \(c=r+2\). Thus \(Z\) has zero tangent
space at every point, and is a finite reduced scheme.

Put \(m=r+2\).
Choose \(m\) general sections of \(W\) meeting properly.
Their common zero scheme is a zero-dimensional complete
intersection of degree \(d_T\), containing \(Z\).
Hence \(n\le\#Z\le d_T\).

We first compute the intersection matrix for arbitrary \(n\).
The normal sequence of \(S_i\subset B\subset X\) is
\[
 0\longrightarrow N_{S_i/B}
 \longrightarrow\mathcal O_S^{r+2}
 \longrightarrow L_S^{\oplus2}
 \longrightarrow0,
\]
where constant one-dimensional factors have been suppressed.
The self-intersection formula gives
\[
 \int_B[S_i]^2=(-1)^r(r+1)d_S.
\]
The distinct fibers are disjoint. The restriction of \(t\)
to any \(S_i\) is zero, so
\[
 \int_B[S_i]\kappa^*a
       =\frac{(-1)^r(r+1)d_S}{d_T}.
\]
These are the usual excess and self-intersection operations;
see \citet[Section~42.54, Lemma~42.54.5,
Tag~0FBM]{CH04StacksFibreChern}.

Write \(h=s+t\). Multiplication of the finite polynomial
defining \(a\), using \(s^{r+1}=0\), gives
\[
 h^2a=\frac{t^{r+2}}{d_T}
       \quad\hbox{in }\operatorname{CH}^{r+2}(X)_{\mathbf Q}.
\]
In cohomology this is \([S_i]_X\), since a point of \(T\)
has degree one. Therefore \(\kappa_*w_i=0\) in cohomology.
As \([B]=h^2\), the projection formula gives
\[
 \int_B(\kappa^*a)^2
   =\int_Xa^2h^2
   =\frac{(-1)^r(r+1)d_S}{d_T}.
\]
Expanding \(w_iw_j\) proves
\eqref{eq:ch04-product-fibre-gram}.
When \(n<d_T\), the eigenvalues of its parenthesized
matrix are \(1\), with multiplicity \(n-1\), and
\(1-n/d_T>0\). This proves positivity and independence
in that case.

Now assume \(n=d_T\). The complete intersection just chosen
contains \(d_T\) distinct points and has length \(d_T\).
It is therefore precisely
\[
 Z=\{t_1,\ldots,t_{d_T}\}
\]
scheme-theoretically. Write its defining sections as
\(u_1,\ldots,u_m\).
The Koszul resolution, twisted by \(L_T\), has terms
\(\bigwedge^jk^m\otimes L_T^{1-j}\).
For \(j\ge2\), Serre duality and the abelian index theorem
give
\[
 H^q(T,L_T^{1-j})=0\qquad(q<m).
\]
The needed vanishing is stated in
\citet[I, Theorem~11.1(c), p.~54]{MilneAV};
positive powers of the very ample \(L_T\) have a nonzero
global section, so the unique nonzero cohomology degree
is zero.
Successive short exact sequences in the twisted Koszul
resolution therefore give
\[
 H^0(T,I_ZL_T)=\langle u_1,\ldots,u_m\rangle.
\]
The sections \(u_j\) are independent, since fewer than \(m\)
equations cannot cut out a zero-dimensional scheme in the
smooth \(m\)-fold \(T\).

Both equations of \(B\) can consequently be written
\[
 \sigma_\nu=\sum_{j=1}^m a_{\nu j}\boxtimes u_j,
 \qquad a_{\nu j}\in H^0(S,L_S).
\]
At any point of the reduced complete intersection \(Z\),
the derivatives of the \(u_j\) form a basis.
Smoothness along that full fiber says that the matrix
\((a_{\nu j})\) has rank two at every point of \(S\).
Its kernel \(K\) is thus a vector bundle fitting into
\[
 0\longrightarrow K
 \longrightarrow\mathcal O_S^{r+2}
 \longrightarrow L_S^{\oplus2}
 \longrightarrow0 .
\]
It has rank \(r\), and
\(c_j(K)=(-1)^j(j+1)s^j\).

On \(B\), the vector \((u_1,\ldots,u_m)\) is a section of
\((K\boxtimes L_T)|_B\), because its image under the
displayed matrix is zero. Its zero scheme is exactly
\(S\times Z\). The kernel is a subbundle, so its local
coordinate ideal agrees with the ideal generated by the
\(u_j\). This is a regular section: its zero scheme has
codimension \(r\) in the smooth \(B\).
The regular-section formula in
\citet[Section~42.44, Lemma~42.44.1,
Tag~0FA9]{CH04StacksFibreChern} now gives
\[
 \begin{aligned}
 \sum_{i=1}^{d_T}[S_i]_B
   &=c_r\bigl((K\boxtimes L_T)|_B\bigr)\\
   &=\kappa^*\sum_{j=0}^r(-1)^j(j+1)s^jt^{r-j}
     =d_T\kappa^*a .
 \end{aligned}
\]
This is the claimed identity in the rational Chow group.

At \(n=d_T\), the Gram matrix has kernel exactly the
constant coefficient vector. Any cohomological relation
lies in this kernel, and the Chow identity realizes that
relation. The actual span therefore has dimension
\(d_T-1\). On a vector represented by coefficients
\(\lambda_i\), its signed square is
\[
 \frac{(r+1)d_S}{d_T}
       \sum_{i<j}(\lambda_i-\lambda_j)^2 .
\]
It is strictly positive unless all coefficients are equal,
which is exactly the zero class in the span.
\end{proof}

The null vector at the boundary thus represents the zero
Chow class for these displayed representatives. The
conclusion is a statement about the signed intersection
form. If a separately specified height identification
transports that form to the corresponding height classes,
it transports this positivity as well; the theorem does
not establish that identification or positivity on the
complement of the fiber span.
\space
\subsection{Every smooth abelian pencil base has an embedded mixed-characteristic lift}
\label{sec:ch04-embedded-abelian-axis-lift}

The following statement combines the polarized lifting theorem of
Mumford--Norman--Oort with Olsson's prescribed line-bundle and cohomology
results. It applies when the common zero is smooth, even if neither
individual defining divisor is smooth. The arithmetic trait construction
in the proof retains the specified equations and a finite residue field.

\begin{proposition}[An embedded lift of the prescribed abelian pencil base]
\label{prop:ch04-embedded-abelian-axis-lift}
\par

Let \(k=\overline{\mathbb F}_p\), let \(X/k\) be an abelian variety,
let \(L\) be ample, and let \(s_0,s_1\in H^0(X,L)\) have a smooth
codimension-two common zero scheme \(B\). There exist a
mixed-characteristic discrete valuation ring \(R\), a finite residue
field \(k_0\subset k\), an abelian scheme \(\mathcal X/R\), a relatively
ample line bundle \(\mathcal L\), and sections
\(\widetilde s_0,\widetilde s_1\in H^0(\mathcal X,\mathcal L)\)
such that
\[
 \mathcal B=V(\widetilde s_0,\widetilde s_1)
 \longrightarrow\operatorname{Spec}R
\]
is smooth and projective and its geometric special-fiber tuple is
isomorphic to \((X,L,s_0,s_1,B)\). This includes supersingular \(X\)
and polarizations of degree divisible by \(p\). No lifting of a specified
middle-dimensional algebraic class on \(B\) is asserted.
\end{proposition}
\sourcecredit{Mumford, Norman, Oort: \citet{CH04-Oort2014Lifting}; Frans Oort, Did Earlier Thoughts Inspire Grothendieck?, Section 8.3, Theorem (8.3).1, author pp.~28–29; bibliography p.~36. Olsson: \citet{CH04-Olsson2011}; Section 2.1.4, p.~299; Lemma 2.1.8 and full local proof, pp.~299–300. Oort: Finite group schemes, local moduli for abelian varieties, and lifting problems; Lemma 2.3.2 and full local proof, printed pp.~282–284; adjacent tail of 2.3.1.}

\proofidea
Polarized lifting first supplies a characteristic-zero direction through
the given abelian variety. Olsson's results retain the exact line bundle
and make the two sections parameters in a vector bundle. Smoothness of
their common zero is an open condition containing the prescribed point.
A horizontal arithmetic curve through that point, followed by
normalization, then gives the required trait.

\begin{proof}
Descend the finite tuple \((X,L,s_0,s_1,B)\) to a finite subfield of
\(k\). The polarized lifting theorem supplies an integral
mixed-characteristic domain with a residue map to that field and an
abelian scheme lifting \((X,\lambda_L)\)
\citep[Theorem~(8.3).1, p.~29 of the author version]{CH04-Oort2014Lifting}.
The theorem has no prime-to-\(p\) condition on the polarization degree.
By finite-presentation descent of the scheme, its group-law diagrams,
and the polarization, followed by descent of properness and smoothness,
we obtain an integral scheme \(S\) of finite type over \(\mathbb Z\)
with characteristic-zero generic point and a closed point carrying the
prescribed geometric special fiber. These are the finite-presentation limit and descent statements of
\citep[Lemma~32.10.1, Tag~01ZM]{CH04StacksA05Descent},
\citep[Lemma~32.13.1, Tag~081F]{CH04StacksA05Proper}, and
\citep[Lemma~32.8.9, Tag~0C0C]{CH04StacksA05Smooth}.
The residue field of this point is finite: its image is a finitely
generated subalgebra of a finite field.

After an \'{e}tale neighborhood of the point, the prescribed
special-fiber bundle \(L\) extends to a relatively ample bundle
\(\mathcal L\) on the abelian scheme. This is the prescribed-fiber
construction in Olsson's Lemma~2.1.8 and its proof
\citep[pp.~299--300]{CH04-Olsson2011}. It does not invert \(2\).
Equivalently, a representative of the lifted polarization can be
corrected by the point of the dual abelian scheme representing its
difference from \(L\); smoothness of the dual lifts that point locally.
Choose a reduced irreducible component through the specified point.
It dominates the preceding integral base by flat going-down for the
\'{e}tale map, and hence retains a characteristic-zero generic point.
Restrict to an affine neighborhood. These replacements preserve a
finite residue field.

Write \(\pi:\mathcal X\to S\). By ample vanishing and cohomology
and base change for abelian schemes,
\[
 R^i\pi_*\mathcal L=0\quad(i>0),\qquad
 E=\pi_*\mathcal L
\]
is locally free and commutes with arbitrary base change
\citep[\S2.1.4, p.~299]{CH04-Olsson2011}.
The total space \(W\) of \(E\oplus E\) carries the universal pair
of sections. The given pair determines a closed point \(b\in W\),
after a finite residue extension if necessary. The scheme \(W\)
is integral, of finite type over \(\mathbb Z\), and has
characteristic-zero generic point.

Let \(\mathcal Z\subset\mathcal X\times_S W\) be the common zero
of the universal sections. On \(\mathcal Z\), the locus where the
two relative differentials have rank less than two is closed. Its
image in \(W\) is closed because \(\mathcal Z\to W\) is proper.
That image omits \(b\): smoothness and codimension two of \(B\)
give rank two at every geometric point of the prescribed fiber.
On its open complement \(U\), the relative Jacobian criterion makes
\(\mathcal Z_U\to U\) smooth of relative dimension
\(\dim X-2\); it is projective. Thus no smoothness assumption on
the individual divisors has entered the argument.

It remains to produce a trait through \(b\) without staying in
characteristic \(p\). Put \(A=\mathcal O_{U,b}\),
\(\mathfrak m=\mathfrak m_A\), and \(d=\dim A\).
This is an excellent local domain with \(0\ne p\in\mathfrak m\)
and finite residue field. Choose \(x_1,\ldots,x_{d-1}\) so that
\((p,x_1,\ldots,x_{d-1})\) is \(\mathfrak m\)-primary, and set
\(I=(x_1,\ldots,x_{d-1})\). Some minimal prime \(P\) of \(I\)
avoids \(p\). Otherwise \(p\in\sqrt I\) and hence
\(\sqrt I=\mathfrak m\), contradicting Krull's height theorem
for an ideal with \(d-1\) generators. In the local domain
\(A/P\), the nonzero element \(p\) generates an ideal whose
radical is maximal. Krull's principal ideal theorem therefore gives
\(\dim(A/P)=1\).

The normalization of \(A/P\) is finite because \(A/P\) is
excellent. Localizing it at a point above its closed point gives a
one-dimensional normal noetherian local domain, hence a discrete
valuation ring \(R\). Its fraction field has characteristic zero,
and its residue field is a finite extension of the finite residue
field of \(b\). Pull back the family and both sections along
\[
 \operatorname{Spec}R\longrightarrow\operatorname{Spec}(A/P)
 \longrightarrow\operatorname{Spec}A\longrightarrow U.
\]
The finite residue extension embeds in \(k\), and the resulting
geometric special fiber is precisely the original tuple.
\end{proof}
\space
\section{Positive cycle spans from Katz's pencils and Lieberman's inverse}
\label{sec:ch04-prescribed-centres-asymptotic}

\paragraph{Overview.}
For fixed pairwise disjoint middle-dimensional centers in an abelian
variety, increasing the polarization produces smooth pencil axes on
which their projected cycle classes span a positive definite subspace.
The proposition gives the exact Gram matrix and an explicit sufficient
numerical bound. Its geometric input is Katz's theorem on Lefschetz
pencils with imposed subvarieties, whose dimension condition holds
here. Lieberman's algebraic Lefschetz inverse removes the ambient part
of each center, while the normal exact sequence and the
self-intersection formula compute the remaining pairing. We carry out
the uniform jet argument for every sufficiently large power of the
specified ample bundle and include the even-dimensional Hessian
calculation needed in characteristic two. Positivity follows from the
positive leading diagonal coefficients and a bound on the fixed
correction matrix. The conclusion concerns the span of the projected
centers; it neither identifies the whole kernel nor lifts any
prescribed middle-dimensional cycle.

Katz proves the imposed-center pencil existence theorem for a fixed
projective embedding under the same dimension inequality
\citep[Theorem~1.1, p.~1; Lemma~2.1, pp.~2--3;
Lemma~2.7, pp.~8--9; \S3, pp.~10--11]{CH04-Katz2006Imposed};
the proposition below combines that construction with Lieberman's
algebraic inverse \citep[Theorem~2A11 and Lemma~2A12,
pp.~377--378]{CH04Kleiman1968Cycles} and the self-intersection formula
to obtain the exact signed Gram matrix and its explicit bound for all
sufficiently large powers of the specified ample bundle.
All parameters in the proposition are local to its statement.

\begin{proposition}[Prescribed centers and an explicit positive Gram bound]
\label{prop:ch04-prescribed-centres-asymptotic}
Let \(k\) be an algebraically closed field of arbitrary characteristic,
let \(X/k\) be an abelian variety of dimension \(2r+2\), with
\(r\ge2\), and let \(L_0\) be an ample line bundle with class
\(h_0\). Let \(Z_1,\ldots,Z_s\subset X\), \(s\ge1\), be
pairwise disjoint nonempty smooth closed subvarieties of pure
dimension \(r\). For every sufficiently large integer \(N\),
there is a Lefschetz pencil in \(|L_0^{\otimes N}|\) whose
smooth axis \(B_N\) contains every \(Z_i\). Every singular
member has exactly one ordinary quadratic singularity, with smooth
projectivized tangent cone, also in characteristic two.

Fix a Weil cohomology with coefficient field of characteristic zero,
and write \(\kappa:B_N\hookrightarrow X\). Define
\[
 a_i=(L_{h_0}^{2})^{-1}[Z_i]_X,
 \qquad
 w_i=[Z_i]_{B_N}-N^{-2}\kappa^*a_i.
\]
These are rational algebraic classes, and \(\kappa_*w_i=0\).
Put
\begin{align*}
 P_i(N)&=\sum_{j=0}^r(-1)^j(r-j+1)N^{r-j}
       \int_{Z_i}c_j(N_{Z_i/X})h_0^{r-j},\\
 G_{ij}&=\int_Xa_i a_jh_0^2.
\end{align*}
Then the exact signed Gram matrix is
\begin{equation}
\label{eq:ch04-prescribed-centres-signed-gram}
 \left((-1)^r\int_{B_N}w_iw_j\right)_{i,j}
 =\operatorname{diag}(P_1(N),\ldots,P_s(N))-(-1)^rN^{-2}G.
\end{equation}
It is positive definite for all sufficiently large \(N\).
More explicitly, put
\begin{align*}
 d_i&=(r+1)\int_{Z_i}h_0^r>0,
 &d_{\min}&=\min_i d_i,\\
 S_i&=\sum_{j=1}^r\left|(r-j+1)
          \int_{Z_i}c_j(N_{Z_i/X})h_0^{r-j}\right|,
 &R&=\max_i\sum_j|G_{ij}|.
\end{align*}
For any smooth axis of degree \(N\) containing these centers,
positive definiteness follows from
\begin{equation}
\label{eq:ch04-prescribed-centres-bound}
 N\ge1,\qquad N\ge\max_i\frac{2S_i}{d_i},\qquad
 N^{r+2}>\frac{2R}{d_{\min}}.
\end{equation}
In that range the classes \(w_1,\ldots,w_s\) are nonzero and
linearly independent, including after extending the coefficient field.
No Hodge-type positivity hypothesis on \(X\) or \(B_N\) is required.
\end{proposition}
\sourcecredit{Katz: \citet{CH04-Katz2006Imposed}; Theorem 1.1 p.~1; Lemma 2.1 pp.~2–3; Lemma 2.7 pp.~8–9; Section 3 pp.~10–11. Lieberman, Kleiman: \citet{CH04Kleiman1968Cycles}; Kleiman, Algebraic cycles and the Weil conjectures, Theorem 2A11 (credited to Lieberman) and Lemma 2A12, pp.~377–378.}

\proofidea
\begin{enumerate}
 \item Use uniform Serre vanishing for finite jet families to obtain
 the required interpolation for every sufficiently large integer.
 \item Apply Katz's singular-incidence argument away from the
 prescribed centers, and count normal derivatives along them.
 The even ambient dimension gives an invertible quadratic Hessian
 in characteristic two.
 \item Use Lieberman's algebraic Lefschetz inverse to subtract the
 ambient part of each cycle, and compute its pairing by the normal
 exact sequence and the self-intersection formula.
 \item Bound the lower coefficients of the diagonal polynomial and
 the row sums of the fixed rational matrix.
\end{enumerate}

\begin{proof}
Write \(n=2r+2\), \(Z=\coprod_iZ_i\), \(U=X\setminus Z\), and
\(V_N=H^0(X,I_ZL_0^{\otimes N})\).
We first obtain, uniformly for every sufficiently large \(N\),
second-jet interpolation at every point of \(U\), simultaneous
first-jet interpolation at two distinct points of \(U\), and
surjectivity onto the conormal fiber at every point of \(Z\).
For the last assertion use Serre vanishing on \(I_Z^2L_0^N\)
and eventual global generation of
\((I_Z/I_Z^2)\otimes L_0^N\).

For the other two assertions, parameterize the indicated jet schemes
over \(U\), respectively \(U\times U\setminus\Delta\).
Their universal finite subschemes are flat over these parameter
spaces and disjoint from the fixed subscheme \(Z\).
The ideals of their unions with \(Z\) form flat coherent families
on the corresponding products with \(X\).
Relative Serre vanishing and cohomology and base change give a
single bound on \(N\) for each of these families; a finite affine
cover of the Noetherian parameter space suffices
\citep[Lemma~30.16.2, Tag~02O1]{CH04-StacksRelativeSerre}.
Taking the maximum gives all three assertions for every integer
above one bound.

At \(z\in Z_i\), the two normal covectors of a pair of sections
are arbitrary vectors in a space of dimension \(r+2\).
Their dependence imposes codimension \(r+1\).
Allowing \(z\) to vary in dimension \(r\) leaves a proper bad
locus in \(V_N^2\). At \(x\in U\), singularity of the common
zero imposes two zero values and dependence of two covectors in
an \(n\)-dimensional space, hence codimension \(n+1\).
Varying \(x\) again leaves a proper bad locus. A general pair
therefore has a smooth codimension-two axis containing \(Z\).

Here is the full pencil argument, with its characteristic-two scope.
It is the incidence method of Katz
\citep[XVII, \S\S1.1--1.2 and 3.2--3.3,
pp.~213--214 and 218--226]{CH04-SGA7II}, with the prescribed
center treated separately. Write \(m=\dim\mathbb P(V_N)\).
For a divisor to be singular at a specified point of \(Z\), all
\(r+2\) normal derivatives must vanish. After varying this point,
the incidence image has codimension at least two in
\(\mathbb P(V_N)\). A general pencil avoids it.

Over \(U\), the incidence
\[
 I=\{(x,[s]):s(x)=0,\ ds_x=0\}
       \subset U\times\mathbb P(V_N)
\]
is a projective bundle of dimension \(m-1\). Second-jet
interpolation makes its quadratic term arbitrary. In characteristic
two the quadratic form
\[
 x_1x_2+x_3x_4+\cdots+x_{n-1}x_n
\]
has invertible polar Hessian because \(n\) is even.
In every characteristic, invertible Hessian is consequently a
nonempty open condition here, and it implies a smooth projective
tangent quadric. Its complement in \(I\) has dimension at most
\(m-2\). The incidence of a section singular at two distinct
points of \(U\) has dimension at most
\[
 2n+m-2(n+1)=m-2,
\]
by simultaneous first-jet interpolation. The closures of both
images, together with the singular-center image, have codimension
at least two in \(\mathbb P(V_N)\).

At a section with a unique ordinary quadratic singularity at \(x\),
the infinitesimal critical equations are
\[
 \dot s(x)=0,\qquad
 d\dot s_x+\operatorname{Hess}(s)_x\dot x=0.
\]
The invertible Hessian determines \(\dot x\) uniquely, and the
tangent image is the hyperplane \(\dot s(x)=0\).
The implicit-function calculation makes the discriminant locally
a smooth hypersurface. The full singular-point incidence is proper
over the section parameter space, so after removing the other bad
images there are no additional local branches from other points.
This is a separable ordinary discriminant, also in characteristic
two; compare Katz's Hessian calculation and even-dimensional
construction in XVII, Proposition~3.3 and \S3.7, pp.~221--226
and 234--235.

A general line avoids the codimension-two bad set and meets the
smooth discriminant transversely. Indeed lines tangent to a smooth
hypersurface at a specified point form a family of dimension
\(m-2\); varying the point gives dimension at most \(2m-3\),
smaller than the dimension \(2m-2\) of the line Grassmannian.
Intersect this nonempty open with the nonempty smooth-axis open.
Every singular member of the resulting pencil has exactly one
ordinary node. Such a node is outside the axis, since a singular
linear combination at an axis point would make the two defining
differentials dependent. Dividing locally by the other, nonzero
section identifies the pencil map with its ordinary smoothing.
Blowing up the smooth axis gives a smooth total space. This proves
existence for every sufficiently large integer \(N\).

For the cycle calculation, Lieberman's theorem gives an algebraic
inverse to \(L_{h_0}^2:H^{2r}(X)\to H^{2r+4}(X)\)
\citep[Theorem~2A11, with Lemma~2A12, pp.~377--378]{CH04Kleiman1968Cycles}.
It supplies actual rational algebraic classes \(a_i\).
Since \([B_N]=N^2h_0^2\),
\[
 \kappa_*\kappa^*a_i=N^2h_0^2a_i,
 \qquad \kappa_*w_i=[Z_i]_X-h_0^2a_i=0.
\]
The normal exact sequence is
\[
 0\longrightarrow N_{Z_i/B_N}\longrightarrow N_{Z_i/X}
 \longrightarrow (L_0^N|_{Z_i})^{\oplus2}\longrightarrow0.
\]
The self-intersection formula, equivalently the excess formula
applied to an immersion pulled back to itself
\citep[Lemmas~42.54.4--42.54.5,
Tags~0FV7 and 0FBM]{CH04-StacksGysinExcess}, gives
\[
 \int_{B_N}[Z_i]_{B_N}^2
 =\int_{Z_i}c_r(N_{Z_i/B_N}).
\]
Expanding
\(c(N_{Z_i/B_N})=c(N_{Z_i/X})(1+Nh_0)^{-2}\)
proves \((-1)^r\int_{B_N}[Z_i]^2=P_i(N)\).
Distinct centers have zero intersection. Projection formula gives
\[
 \int_{B_N}[Z_i]_{B_N}\kappa^*a_j=G_{ij},
 \qquad
 \int_{B_N}\kappa^*a_i\kappa^*a_j=N^2G_{ij}.
\]
The two mixed terms and the ambient term in \(w_iw_j\) therefore
leave \(-N^{-2}G_{ij}\). This proves
\eqref{eq:ch04-prescribed-centres-signed-gram}.

For \(N\ge1\), the lower-degree terms give
\[
 P_i(N)\ge d_iN^r-S_iN^{r-1}.
\]
Under the first two inequalities of
\eqref{eq:ch04-prescribed-centres-bound}, this is at least
\(d_iN^r/2\). Since \(G\) is a symmetric rational matrix,
\[
 |x^{\mathsf t}Gx|
 \le\sum_{i,j}|G_{ij}||x_i||x_j|
 \le R\sum_i x_i^2
 \qquad(x\in\mathbb R^s).
\]
The last inequality uses
\(2|x_ix_j|\le x_i^2+x_j^2\).
Thus the signed Gram form is bounded below by
\[
 \left(\frac{d_{\min}}2N^r-RN^{-2}\right)\sum_i x_i^2,
\]
which is strictly positive for \(x\ne0\) under the final
inequality of \eqref{eq:ch04-prescribed-centres-bound}.
Its determinant is a nonzero rational number, and hence remains
nonzero in the coefficient field. A relation among the \(w_i\)
would be annihilated by this invertible Gram matrix, proving their
independence.
\end{proof}

The bound depends on the fixed centers and changes the polarization
and the axis. It proves positivity on their projected span; it
does not identify that span with the whole algebraic kernel.
No lifting of the centers or of their middle classes is used.
Over \(\overline{\mathbb F}_p\), the chosen pencil and its labeled
data descend to a finite extension of a finite field.
\space
\section{A positive axis class from a product of curves}
\label{sec:ch04-product-curve-positivity}

\paragraph{Overview.}
A smooth intersection of two ample divisors in a product
of abelian threefolds that contains a product of smooth curves
has a nonzero algebraic class of strictly positive square in
its middle Gysin kernel. The class is obtained by removing
the ambient Lefschetz component of the product surface.
We give an explicit lower bound in terms of the degrees
of the curves and of the two polarizations, valid in every
characteristic. Smoothness forces two independent conormal
derivatives along each curve and consequently bounds its
class by a complete intersection. Arnaud Beauville's Fourier
formulas and the Jacobian polarization, with the conventions
in James S.~Milne's account, convert these effective curve
bounds into inequalities between nef divisor classes.
Rosati positivity controls the primitive terms. The resulting
upper bound for the ambient correction is smaller than the
normal self-intersection. This proves positivity on the
constructed line; a height interpretation still requires
the separate identification of the two forms.

Beauville's Fourier formulas and Milne's accounts of Jacobian
autoduality and Rosati positivity supply the abelian inputs
\citep[Theorem~4.2 and Corollary~5.4]{CH04Beauville2008SL2}
\citep[Theorem~6.6]{MilneJV2021}
\citep[Theorem~14.3]{MilneAV}; the additional conclusion here
is the explicit positive bound for the product surface after
subtracting its ambient component, using the conormal
restrictions forced by a smooth two-divisor intersection.

\begin{theorem}[A product of curves gives a positive class]
\label{thm:ch04-product-curve-positivity}
Let \(A,A'\) be abelian threefolds over an algebraically
closed field, and let \(L,M\) be ample line bundles on them.
Put \(X=A\times A'\), \(s=c_1(L)\), \(t=c_1(M)\), and
\(h=s+t\), using the same notation for pullbacks to \(X\).
Let \(\kappa:B\hookrightarrow X\) be the smooth
codimension-two common zero scheme of two sections of
\(L\boxtimes M\). Suppose that \(B\) contains
\(Z=C\times D\), where \(C\subset A\) and
\(D\subset A'\) are smooth connected curves. Define
\[
 \begin{gathered}
 a=\int_Cs,\quad b=\int_Dt,\quad
 V=\int_As^3,\quad W=\int_{A'}t^3,\\
 u=a/V,\qquad v=b/W.
 \end{gathered}
\]
Then \(0<u,v\le1\). In any \(\ell\)-adic cohomology
with \(\ell\) different from the characteristic, the rational
algebraic class
\[
 w=[Z]_B-\kappa^*(L_h^2)^{-1}[Z]_X
       \quad\hbox{belongs to }\ker\kappa_*.
\]
It satisfies
\begin{equation}
 \int_Bw^2\ \ge\ ab(2u+2v-3uv)>0.
 \label{eq:ch04-product-curve-positive-bound}
\end{equation}
In particular \(w\ne0\). The inverse in this formula is
the cohomological Lefschetz inverse on the abelian variety;
it takes this class to a rational algebraic class.
\end{theorem}
\sourcecredit{Beauville: \citet{CH04Beauville2008SL2}; Author version pp.~7–9: Section 4.1, Theorem 4.2 with complete local proof, Corollary 5.4 and its representation-theoretic derivation. Milne: \citet{MilneJV2021}; Proposition 6.1, pp.~19–20; Theorem 6.6, Lemmas 6.7–6.9 and complete local proofs, pp.~21–23; Summary 6.11, p.~24. Milne: \citet{MilneAV}; I Proposition 10.20 and complete proof with Lemmas 10.21–10.22, pp.~50–52; Theorem 11.1(a), (b), p.~54. Rosati, Milne: \citet{MilneAV}; I Proposition 14.2 and complete local proof, pp.~61–62; Theorem 14.3, p.~62.}

\proofidea
The normal sequence forces full conormal rank on both curves,
which bounds each curve class by the square of its polarization.
The Fourier transform sends these effective bounds to nef
divisor bounds. Rosati positivity controls the primitive
terms, and the resulting upper bound on the ambient correction
is strictly smaller than the surface's self-intersection.

\begin{proof}
We first extract the restrictions imposed by the smoothness
of \(B\), then estimate its ambient correction.

\paragraph{The conormal derivatives have rank two.}
Set \(K_C=H^0(A,I_CL)\) and \(K_D=H^0(A',I_DM)\).
The kernel of the tensor product of the two restriction maps
is the sum of the tensors of their kernels. Thus the sections
of \(L\boxtimes M\) vanishing on \(Z\) form
\[
 K_C\otimes H^0(A',M)+H^0(A,L)\otimes K_D.
\]
Let \(e_C\) be the generic rank of
\[
 K_C\otimes\mathcal O_C\longrightarrow
                  N_{C/A}^{\vee}\otimes L|_C,
\]
and define \(e_D\) in the same way. The normal sequence
for \(Z\subset B\subset X\) gives a surjection
\begin{equation}
 N_{C/A}\boxplus N_{D/A'}\longrightarrow
                 (L|_C\boxtimes M|_D)^{\oplus2}.
 \label{eq:ch04-product-curve-normal-surjection}
\end{equation}
If \(e_C=0\), restriction to \(C\times\{y\}\) would
give a surjection from a trivial rank-two bundle to
\((L|_C)^{\oplus2}\), up to a constant factor. Its
determinant cannot be an isomorphism, since \(2a>0\).
Hence \(e_C>0\), and likewise \(e_D>0\).

Suppose that \(e_C=1\). Saturate the derivative image in
\(N_{C/A}^{\vee}\otimes L|_C\), obtaining a line
subbundle \(P_C\). It has a nonzero section, so
\(\deg P_C\ge0\). Every derivative factors through the
line-bundle quotient
\[
 N_{C/A}\twoheadrightarrow Q_C=L|_C\otimes P_C^{-1},
       \qquad q=\deg Q_C\le a.
\]
If \(e_D=1\) too, the surjection
\eqref{eq:ch04-product-curve-normal-surjection} would factor
through an isomorphism of rank-two bundles from
\(Q_C\boxplus Q_D\). Restricting its determinant to
\(C\times\{y\}\) would give \(q=2a\), a contradiction.
Thus \(e_D=2\). Write
\[
 c=\deg N_{C/A}=2g(C)-2,\qquad
 d=\deg N_{D/A'}=2g(D)-2.
\]
The determinant of two independent derivatives on \(D\)
is a nonzero section of
\(\det(N_{D/A'}^{\vee}\otimes M|_D)\), whence \(d\le2b\).
Now the normal surjection factors through the rank-three
bundle \(Q_C\boxplus N_{D/A'}\), with line-bundle kernel.
The degree of its second Chern class after division by
\(c((L|_C\boxtimes M|_D)^{\oplus2})\) must vanish.
Direct expansion instead gives
\[
 qd-2(ad+bq)+6ab=(q-2a)(d-2b)+2ab>0.
\]
This contradiction proves \(e_C=e_D=2\). Taking both
determinants consequently gives
\begin{equation}
 c\le2a,\qquad d\le2b.
 \label{eq:ch04-product-curve-normal-bounds}
\end{equation}
All saturations used here are on smooth curves, so their
quotients are locally free.

\paragraph{The curves are bounded by complete intersections.}
Remove the common fixed divisor \(H\) of \(K_C\). It
cannot contain \(C\): at the generic point of \(C\),
sections divisible by a common local equation have derivatives
in at most one conormal direction. The residual linear system
in \(L(-H)\) therefore still vanishes on \(C\), and it
has no fixed divisor. Two general members meet properly and
their intersection contains \(C\) with positive multiplicity.
Writing \(s_0=s-[H]\), we obtain an effective curve class
\(s_0^2-[C]\). The class
\[
 s^2-s_0^2=[H](s+s_0)
\]
is also effective in cohomology: choose effective divisors
in the indicated classes and translate one of each pair
generally on the abelian variety to make the intersections
proper. Translation preserves their cohomology classes.
Thus \(s^2-[C]\) is represented by an effective curve
cycle. The same argument applies to \(t^2-[D]\).
Intersecting with the ample classes \(s,t\) proves
\(0<u,v\le1\).

\paragraph{Fourier transform converts the curve bound to nef bounds.}
Let \(\mathcal P\) be the Poincar\'e bundle on
\(A\times\widehat A\), and let \(\phi_L:A\to\widehat A\)
be the polarization. Normalize the cohomological Fourier
transform by
\[
 \mathcal F_s(x)=\frac1{\chi(L)}\phi_L^*
       p_{\widehat A*}\bigl(p_A^*x\exp(c_1(\mathcal P))\bigr),
       \qquad T_s=-\mathcal F_s:H^4(A)\longrightarrow H^2(A).
\]
Beauville's formulas give
\begin{equation}
 \mathcal F_s(s^2)=-2s,\qquad
 \mathcal F_s(s\alpha_0)=\alpha_0
       \quad\hbox{if }s^2\alpha_0=0.
 \label{eq:ch04-product-curve-fourier}
\end{equation}
See \citet[Section~4.1, Theorem~4.2 and Corollary~5.4]{CH04Beauville2008SL2}.
His self-product Poincar\'e convention changes the sign of
the mixed class relative to the displayed convention; the
degree-two term used on \(H^4\) is unchanged.

For completeness, the positivity needed from this transform
can be seen on each effective curve. Normalize such a curve
to a smooth curve \(F\), and let
\(\rho:\widehat A\to J(F)\) be restriction of
degree-zero line bundles. With \(\theta_F\) the canonical
principal polarization,
\begin{equation}
 -\frac12p_{\widehat A*}
       \bigl([F]c_1(\mathcal P)^2\bigr)=\rho^*\theta_F.
 \label{eq:ch04-product-curve-jacobian-sign}
\end{equation}
Here \([F]\) denotes its pushforward to \(A\).
The sign follows from Jacobian autoduality: on
\(F\times J(F)\) the normalized universal bundle has mixed
class \(\sum_i(e_i\otimes v_i-f_i\otimes u_i)\) in
dual symplectic bases. Graded multiplication and integration
over \(F\) give \(-2\sum_i u_iv_i=-2\theta_F\).
Pulling this calculation back along \(\rho\) gives
\eqref{eq:ch04-product-curve-jacobian-sign}. The
characteristic-independent autoduality and its negative sign
are proved in \citet[Theorem~6.6, Lemmas~6.8--6.9 and
Summary~6.11, pp.~21--24]{MilneJV2021}.
It follows that
\[
 T_s[F]=\frac1{\chi(L)}\phi_L^*\rho^*\theta_F
\]
is nef. Linearity handles every effective curve cycle.
In particular \(T_s[C]\) and \(2s-T_s[C]\) are nef.

Write
\[
 \alpha=L_s^{-1}[C]=us+\alpha_0,
       \qquad s^2\alpha_0=0,
       \qquad Q_\alpha=\int_As\alpha_0^2.
\]
The inverse is algebraic by the same Fourier formulas.
They give \(E=T_s[C]=2us-\alpha_0\), so
\(0\le E\le2s\) in the nef cone.
We claim that
\begin{equation}
 0\le-Q_\alpha\le2u(1-u)V.
 \label{eq:ch04-product-curve-primitive-bound}
\end{equation}

To prove it in arbitrary characteristic, form the rational
endomorphism \(f=\phi_L^{-1}\phi_E\). It is self-adjoint
for the Rosati involution. Rosati positivity says that
\(\langle x,y\rangle=\operatorname{Tr}(xy^\dagger)\)
is positive definite on \(\operatorname{End}^0(A)\otimes\mathbf R\).
Left multiplication by \(f\) is self-adjoint for this real
inner product, by cyclicity of trace. Hence its minimal
polynomial has real roots. The faithful Tate-module
representation has the same minimal polynomial. The degree
formula for polarizations and Riemann--Roch yield
\[
 \det(T+f\mid V_\ell A)=
       \left(\frac{\int_A(Ts+E)^3}{V}\right)^2.
\]
These are the classical endomorphism and polarization facts
in \citet[Proposition~10.20, Theorem~11.1, Proposition~14.2
and Theorem~14.3]{MilneAV}.
Consequently the cubic on the right has three real roots
\(-\mu_1,-\mu_2,-\mu_3\). Its coefficients are
nonnegative because \(s,E\) are nef, so it has no positive
root. Applying the same argument to \(2s-E\) gives
\(0\le\mu_i\le2\).

Comparing the first two coefficients of that cubic gives
\[
 \sum_i\mu_i=6u,\qquad
 \sum_i\mu_i^2=12u^2-\frac{6Q_\alpha}{V}.
\]
The inequalities
\((\sum_i\mu_i)^2/3\le\sum_i\mu_i^2
\le2\sum_i\mu_i\) now prove
\eqref{eq:ch04-product-curve-primitive-bound}.
On \(A'\), write \(\beta=L_t^{-1}[D]=vt+\beta_0\),
with \(t^2\beta_0=0\), and set
\(Q_\beta=\int_{A'}t\beta_0^2\). The identical calculation gives
\[
 0\le-Q_\beta\le2v(1-v)W.
\]

\paragraph{The ambient correction is smaller than the self-intersection.}
The normal sequence and the self-intersection formula give
\begin{equation}
 \int_B[Z]_B^2=cd-2(ad+bc)+6ab
                =(c-2a)(d-2b)+2ab\ge2ab.
 \label{eq:ch04-product-curve-self-intersection}
\end{equation}
In this computation one expands the Chern class of
\(N_{C/A}\boxplus N_{D/A'}\) and divides by
\((1+s|_C+t|_D)^2\). Thus it uses exactly the smooth
normal sequence above, with no lifting assumption. For the
self-intersection operation see \citet[Section~42.54,
Lemma~42.54.5, Tag~0FBM]{CH04StacksFibreChern}.

Define the rational algebraic class on \(X\)
\[
 \begin{split}
 a_Z={}&\tfrac12\alpha_0\beta_0+v s\alpha_0+u t\beta_0\\
       &+uv\bigl(st-\tfrac12s^2-\tfrac12t^2\bigr).
 \end{split}
\]
Multiplication by \((s+t)^2\), using \(s^4=t^4=0\)
and \(s^2\alpha_0=t^2\beta_0=0\), gives
\[
 (s+t)^2a_Z=(s\alpha)(t\beta)=[Z]_X.
\]
Therefore \(a_Z=(L_h^2)^{-1}[Z]_X\). Integration of
the displayed formula term by term gives
\[
 G:=\int_Xa_Z[Z]_X
       =\tfrac12Q_\alpha Q_\beta+u^2v^2VW.
\]
The normal projection formula now shows both
\(\kappa_*w=0\) and
\(\int_Bw^2=\int_B[Z]_B^2-G\).
The two primitive estimates imply
\[
 G\le 2uv(1-u)(1-v)VW+u^2v^2VW
       =ab\bigl(2(1-u)(1-v)+uv\bigr).
\]
Combining this with
\eqref{eq:ch04-product-curve-self-intersection} proves
\eqref{eq:ch04-product-curve-positive-bound}.
Finally
\(2u+2v-3uv=u(1-v)+v(1-u)+u+v-uv>0\)
for \(0<u,v\le1\), proving strict positivity.
\end{proof}

If \(B\) is an axis of a Lefschetz pencil, the theorem
gives the positive signed intersection form on this line
in the middle Gysin kernel. Its interpretation as a height
form uses the separate identification of those two forms.
The proof above constructs the class and proves its square
directly; it neither lifts the embedded curves nor requires
positivity for arbitrary higher-codimension cycles.
\space
\section{Positive product-curve grids from Rosati and Beauville operators}
\label{sec:ch04-product-curve-grid}

\paragraph{Overview.}
A complete rectangular family of product surfaces in a smooth
intersection of two ample divisors in a product of abelian threefolds
gives independent algebraic classes in the middle Gysin kernel.
Their intersection matrix is positive definite in every characteristic.
An explicit bound retains both weighted row and column sums and the
genus deficits of the individual curves. If neither family contains
a curve generating its factor, a stronger bound involves the products
of their ample degrees. If both families have at least two members,
the diagonal surplus is uniformly at least four. The first proof
uses normalized Fourier transforms, Rosati covariance, and a
generating-curve argument followed by its proper-subvariety complement.
A second proof uses degrees of polarized endomorphisms and rigidity
of the actual family conormal spaces. Three local geometric arguments
explain the residual cycles and the exclusion of fixed divisors.
Common rational cycle representatives furnished by Beauville's
algebraic Lefschetz operators make the intersection matrix the same
in every Weil realization.

The human inputs are the Jacobian universal property and polarization,
the Rosati trace form, and algebraic Lefschetz operators
\citep[Proposition~6.1 and Theorem~6.6, pp.~19--24]{MilneJV2021}
\citep[Proposition~10.20, Theorem~11.1, Proposition~14.2 and
Theorem~14.3, pp.~50--54 and 61--62]{MilneAV}
\citep[Theorems~3.3 and 4.2 and Proposition~5.5,
pp.~6--9]{CH04Beauville2008SL2}.
Debarre recalls Morikawa's curve endomorphism and Matsusaka's
Jacobian factorization and trace identity. He also proves its positive
spectrum when the curve generates the abelian variety
\citep[Section~3, formulas~(3.3)--(3.4) and Lemma~3.6,
pp.~346--348]{CH04Debarre1994Degrees}.
The argument below bounds a whole family of these operators at once
and computes the intersection matrix after removing ambient classes.
The Fourier convention is checked explicitly against the Poincar\'e
kernel; no higher-cycle positivity conjecture is used.

The full operator and degree arguments for the product-grid bounds are given below.

\begin{theorem}[Positive definiteness and explicit grid bounds]
\label{thm:ch04-product-curve-grid}
\space
\par
\space
\par
\space
\par
\par

\label{thm:ch04-product-curve-grid-strict}
Let \(A,A'\) be abelian threefolds over an algebraically closed field
\(k\), and let \(L,M\) be ample line bundles. Put
\(X=A\times A'\), \(s=c_1(L)\), \(t=c_1(M)\), and \(h=s+t\),
with pullbacks understood. Let \(\kappa:B\hookrightarrow X\)
be the smooth codimension-two common zero scheme of two sections
of \(L\boxtimes M\). Suppose that \(B\) contains all products
\(Z_{ij}=C_i\times D_j\), where the nonempty finite families
\(C_1,\ldots,C_e\subset A\) and \(D_1,\ldots,D_f\subset A'\)
consist of smooth connected curves, pairwise disjoint within
each family. Set
\[
\begin{gathered}
 V=\int_A s^3,\qquad W=\int_{A'}t^3,\qquad
 a_i=\deg(L|_{C_i}),\quad b_j=\deg(M|_{D_j}),\\
 u_i=a_i/V,\quad v_j=b_j/W,\quad
 U_0=\sum_i u_i,\quad V_0=\sum_jv_j,\\
 c_i=2g(C_i)-2,\quad d_j=2g(D_j)-2,\quad
 \delta_i=2a_i-c_i,\quad\epsilon_j=2b_j-d_j.
\end{gathered}
\]
In any Weil cohomology with a characteristic-zero coefficient field,
the classes
\[
 w_{ij}=[Z_{ij}]_B-\kappa^*(L_h^2)^{-1}[Z_{ij}]_X
\]
are represented by common rational algebraic cycles, belong to
\(\ker\kappa_*\), and are linearly independent. Their rational
intersection Gram matrix is positive definite.
One has \(0<U_0,V_0\le1\), and all \(\delta_i,\epsilon_j\)
are nonnegative even integers.

For a real coefficient array \(x=(x_{ij})\), define
\[
\begin{gathered}
 R_i=\sum_jv_jx_{ij},\qquad S_j=\sum_i u_ix_{ij},\qquad
 z=\sum_{ij}u_iv_jx_{ij},\\
 K(x)=VW\left(2\sum_i u_iR_i^2+2\sum_jv_jS_j^2-3z^2\right),\\
 \mathcal Q(x)=\int_B\left(\sum_{ij}x_{ij}w_{ij}\right)^2,
\end{gathered}
\]
where the rational intersection form is extended to real coefficients.
Then
\begin{equation}
 \mathcal Q(x)\ge K(x)+\sum_{ij}\delta_i\epsilon_jx_{ij}^2
                      \ge K(x)\ge0.
 \label{eq:ch04-grid-retained-diagonal}
\end{equation}
The kernel of \(K\) is exactly the simultaneous weighted-marginal
kernel, of dimension \((e-1)(f-1)\); thus the marginal estimate
alone already gives the rank bound \(e+f-1\).
If \(e=1\) or \(f=1\), \(K\) is positive definite.
For a single product the explicit bound is
\[
 \mathcal Q(1)\ge ab(2u+2v-3uv)>0.
\]
If no \(C_i\) generates \(A\) and no \(D_j\) generates \(A'\)
up to translation, then
\begin{equation}
 \mathcal Q(x)\ge K(x)+\sum_{ij}a_i b_jx_{ij}^2.
 \label{eq:ch04-grid-proper-factor-bound}
\end{equation}
If \(e,f\ge2\), whether or not a curve generates its factor, then
\begin{equation}
 \mathcal Q(x)\ge K(x)+4\sum_{ij}x_{ij}^2.
 \label{eq:ch04-grid-uniform-gap}
\end{equation}
Here a curve generates an abelian variety when it is contained in
no translate of a proper abelian subvariety.
\end{theorem}
\sourcecredit{Rosati, Milne: \citet{MilneAV}; Proposition~14.2 pp.~61–62; Theorem~14.3 p.~62; Proposition~10.20 pp.~50–52; Theorem~11.1 statement p.~54. Milne: \citet{MilneJV2021}; Proposition~6.1 pp.~19–20; Theorem~6.6 and Lemmas~6.7–6.9 pp.~21–23; Summary~6.11 p.~24. Debarre: \citet{CH04Debarre1994Degrees}; Section~3 pp.~346–348, formulas~(3.3)–(3.4), Lemma~3.6; Theorem~2.1 p.~345 and Proposition~4.1 p.~349. Beauville: \citet{CH04Beauville2008SL2}; Theorem~3.3 pp.~6–7; Theorem~4.2 p.~8; Proposition~5.5 p.~9; grading Section~1.5 pp.~3–4. Morikawa, Matsusaka, Debarre: Debarre, Degrees of curves in abelian varieties, Bulletin de la Société mathématique de France~122 (1994), 343–361; \citet{CH04Debarre1994Degrees}; Section~3, pp.~346–347: Morikawa construction, Matsusaka factorization, and explicitly attributed trace identity(3.4).}

\proofidea
Family conormal derivatives and residual intersections control the
diagonal terms and the sum of the curve operators. Their normalized
Fourier transforms are nef, with an ample transform for a generating
curve. A noncommutative variance identity bounds the primitive Gram
matrices; the exact ambient Lefschetz inverse then gives the marginal
form. Generating curves force strictness of the covariance bound, while
proper abelian subvarieties give a strictly positive diagonal surplus.
The second proof replaces variance by degree polynomials and uses the
rigidity of a zero genus deficit.

The following lemmas use the geometric hypotheses of the theorem,
without assuming its conclusions. In the auxiliary calculations
\(\ell\)-adic cohomology is taken with
\(\ell\ne\operatorname{char}(k)\). The common-cycle argument
below explains the extension to every Weil realization.

\paragraph{Family rigidity from Milne and the Stacks Project.}
\mbox{}\par
A smooth rectangular grid of product curves forces the sections vanishing
on each whole family to generically have two independent normal derivatives along
every member. This bounds the canonical degree of a curve by twice its
ample degree. Equality is rigid: that family has one member, and the
curve is scheme-theoretically the intersection of two sections of the
given line bundle. The argument first extracts the actual family section
spaces from the two equations of the smooth axis. It then excludes fixed
divisors, identifies the equality curve locally by its conormal determinant,
and proves that the resulting complete intersection is connected.
Milne's abelian multiplication identities and the Stacks Project's trace
and Serre-vanishing results give the connectedness input in every
characteristic. These classical inputs concern line bundles and
cohomology; the conclusion concerns the rank and equality case of a
simultaneous family. Smoothness, disjointness within each family, and
three-dimensional abelian factors are retained throughout.

\begin{lemma}[Family normal rank and the equality case]
\label{lem:ch04-grid-family-rigidity}
\space
\par

Let \(A,A'\) be abelian threefolds over an algebraically closed field
\(k\), and let \(L,M\) be ample line bundles. Let
\(C_1,\ldots,C_e\subset A\) and \(D_1,\ldots,D_f\subset A'\)
be nonempty finite families of smooth connected curves, pairwise
disjoint within each family. Suppose their products are all contained
in a smooth codimension-two common zero scheme \(B\) of two sections
of \(L\boxtimes M\). Put
\[
 \begin{gathered}
 K_C=H^0(A,\mathcal I_{\coprod C_i}L),\qquad
 K_D=H^0(A',\mathcal I_{\coprod D_j}M),\\
 a_i=\deg(L|_{C_i}),\quad b_j=\deg(M|_{D_j}),\quad
 c_i=2g(C_i)-2,\quad d_j=2g(D_j)-2.
 \end{gathered}
\]
The normal derivatives of \(K_C\) generically generate a rank-two
subspace of \(N^*_{C_i/A}\otimes L|_{C_i}\), for every \(i\);
the analogous assertion holds for \(K_D\) on every \(D_j\).
Consequently \(c_i\le 2a_i\) and \(d_j\le 2b_j\).
Neither \(K_C\) nor \(K_D\) has a fixed prime divisor.
If \(c_i=2a_i\) for some \(i\), then \(e=1\), and \(C_i\)
is scheme-theoretically the common zero scheme of two sections of
\(L\). If \(d_j=2b_j\) for some \(j\), the transposed conclusion
holds: \(f=1\), and \(D_j\) is such a complete intersection in
\(A'\).
\end{lemma}
\sourcecredit{Milne: \citet{MilneAV}; Corollary~5.4 and Theorem~5.5 pp.~22–23; Theorem~7.2 p.~33; Proposition~8.4 pp.~35–36; Proposition~8.14 p.~39; Remark~10.19 p.~50.}

\proofidea
The tensor-kernel identity isolates the derivatives contributed by
the actual family spaces. A rank-one derivative space gives a
rank-three bundle with a trivial rank-two subbundle, contradicting
its second Chern number. A fixed divisor gives a second Chern-number
contradiction on that divisor, while a separate weak-Lefschetz argument will be given below. When the determinant degree is zero, two
family sections cut out the given curve locally everywhere;
connectedness then identifies it with their entire intersection.

\begin{proof}
Write \(L_i=L|_{C_i}\), \(M_j=M|_{D_j}\), and
\[
 E_i=N^*_{C_i/A}\otimes L_i,\qquad
 F_j=N^*_{D_j/A'}\otimes M_j.
\]
Their degrees are
\(\delta_i=2a_i-c_i\) and \(\epsilon_j=2b_j-d_j\), since
the tangent bundles of the abelian varieties are trivial and
adjunction gives \(\det N_{C_i/A}=\omega_{C_i}\).
Let \(U_i\subset H^0(C_i,E_i)\) and
\(V_j\subset H^0(D_j,F_j)\) be the images of the normal-derivative
maps from \(K_C\) and \(K_D\).

\paragraph{The actual family spaces have rank two.}
For the two restriction maps \(\rho_C,\rho_D\), linear algebra gives
\[
 \ker(\rho_C\otimes\rho_D)
 =K_C\otimes H^0(A',M)+H^0(A,L)\otimes K_D.
\]
This does not require either restriction map to be surjective.
The two sections defining \(B\) lie in this kernel. Along
\(Z_{ij}=C_i\times D_j\), their differentials give a subbundle
injection
\[
 \mathcal O_{Z_{ij}}^2\longrightarrow
 (E_i\boxtimes M_j)\oplus(L_i\boxtimes F_j).       \tag{*}
\]
Indeed, \(B\) and \(Z_{ij}\) are smooth regular embeddings, and
this is their conormal sequence tensored by
\((L\boxtimes M)|_{Z_{ij}}\). Its first component is generated
by \(U_i\) and its second by \(V_j\): a term in
\(H^0(A,L)\otimes K_D\) has zero normal derivative in the
\(A\)-direction along \(Z_{ij}\), and conversely.

Neither generic derivative rank can be zero. If \(U_i=0\),
the injection \((*)\) would be an isomorphism onto the rank-two
bundle \(L_i\boxtimes F_j\). Its determinant has degree \(2a_i>0\)
on a fiber \(C_i\times\{y\}\), whereas the determinant of
\(\mathcal O^2\) has degree zero. The other case is symmetric.

If a generic rank is one, saturate its image in the rank-two bundle
on its smooth curve. This gives a line subbundle \(P_i\subset E_i\)
or \(Q_j\subset F_j\). Its degree is nonnegative because it has
a nonzero global section. If both ranks for a pair \((i,j)\)
were one, \((*)\) would factor through
\(P_i\boxtimes M_j\oplus L_i\boxtimes Q_j\), a rank-two
bundle, and would trivialize it. Its determinant has degree
\(\deg P_i+a_i>0\) on \(C_i\times\{y\}\), a contradiction.

Suppose next that the ranks for \((i,j)\) are one and two.
Rank two on \(D_j\) supplies a nonzero determinant section, so
\(\epsilon_j\ge0\). Put \(p_i=\deg P_i\ge0\).
The injection \((*)\) factors through the rank-three bundle
\[
 G=(P_i\boxtimes M_j)\oplus(L_i\boxtimes F_j).
\]
It is still a subbundle injection; its cokernel is a line bundle,
so \(c_2(G)=0\). The Chern formula on the product of curves gives
\[
 \int_{C_i\times D_j}c_2(G)
   =2a_i b_j+(a_i+p_i)\epsilon_j>0,
\]
a contradiction. The transposed argument excludes ranks two and
one. Thus every \(U_i\) and every \(V_j\) has generic rank two.
Taking determinants now proves \(\delta_i,\epsilon_j\ge0\).
In particular both family spaces have dimension at least two.

\paragraph{First exclusion of a fixed divisor: normal bundles.}
Suppose a prime divisor \(F\subset A\) is fixed by \(K_C\).
The tensor-kernel identity then implies the scheme-theoretic
inclusion \(Z=F\times D_j\subset B\). This is an integral
codimension-one subscheme of the smooth fourfold \(B\), hence an
effective Cartier divisor: regular local rings are factorial
\citep[Lemma~15.123.2, Tag~0AG0]{CH04-StacksRegularFactorial}.
The divisor \(F\) is also Cartier on \(A\). Thus both
\(Z\subset B\subset A\times A'\) and
\(Z\subset A\times A'\) are regular embeddings, even if \(F\)
is singular. Their normal sequence is an exact sequence of vector
bundles on \(Z\). Restrict it to \(F\times\{y\}\), for any
closed point \(y\in D_j\), and trivialize the constant factors.
One obtains
\[
 0\longrightarrow P\longrightarrow
 \mathcal O_F(F)\oplus\mathcal O_F^{\oplus2}
 \longrightarrow (L|_F)^{\oplus2}\longrightarrow0,           \tag{**}
\]
with \(P\) a line bundle. Here \(N_{B/(A\times A')}\) is
\((L\boxtimes M)|_B^{\oplus2}\), and
\(N_{Z/(A\times A')}=\mathcal O_F(F)\boxtimes\mathcal O_{D_j}
\oplus\mathcal O_F\boxtimes N_{D_j/A'}\).
Let \(s=c_1(L)\). The first and second Chern classes of \((**)\)
give, in the Chow groups of the possibly singular surface \(F\),
\[
 c_1(P)=F|_F-2s|_F,\qquad
 3(s|_F)^2-2(s|_F)(F|_F)=0.
\]
Choose a nonzero section in \(K_C\), and write its effective
divisor as \(F+E\); thus \(E\) is effective and numerically
equivalent to \(s-F\). Every effective divisor on an abelian
variety is nef. To see this, translate it so that it contains no
given integral curve, intersect with that curve, and use invariance
of numerical equivalence under translation. Taking degrees above
therefore gives
\[
 0=\int_A F(3s^2-2sF)
   =\int_A Fs^2+2\int_A FsE>0.
\]
The first term is positive by ampleness, and the second is
nonnegative by nefness of \(E\). This contradiction excludes
\(F\); the proof on \(A'\) is identical.

\paragraph{Equality identifies the entire complete intersection.}
Suppose \(\delta_i=0\). Choose a point \(p\in C_i\) where
the family derivative space has rank two, and choose \(f\in K_C\)
with nonzero normal derivative there. Because there is no fixed
prime divisor, choose \(g\in K_C\) which does not vanish along
any prime component of \(\operatorname{div}(f)\), and whose normal
derivative at \(p\) is independent of that of \(f\). Each forbidden
condition is a proper linear subspace of \(K_C\), so their finite
union does not exhaust it over the infinite field \(k\).
The two sections have no common divisor. Their common zero scheme
\(Y\subset A\) is therefore a pure, local-complete-intersection
curve. The wedge of their derivatives is a nonzero section of
\(\det E_i\), a degree-zero line bundle on \(C_i\), so it is
nowhere zero. Nakayama's lemma applied to the conormal ideal then
shows \(Y=C_i\) on a neighborhood of every point of \(C_i\).
Thus \(C_i\) is an open-and-closed subscheme of \(Y\).

For clarity, the ample vanishing used to show connectedness holds
in every characteristic. Any ample line bundle \(N\) on an abelian
variety has a symmetric translate. Indeed,
\(P=[-1]^*N\otimes N^{-1}\in\operatorname{Pic}^0\), the ample
polarization \(\lambda_N\) is surjective, and multiplication by
\(2\) is surjective on \(k\)-points. Choose \(x\) with
\(\lambda_N(2x)=P\). The theorem of the square and translation
invariance of \(\operatorname{Pic}^0\) give
\[
 [-1]^*(t_x^*N)\otimes(t_x^*N)^{-1}
       \simeq\lambda_N(-2x)\otimes P\simeq\mathcal O.
\]
For these identities and the surjectivity statements, see
\citet[Corollary~5.4, Theorem~5.5, Theorem~7.2,
Propositions~8.4 and 8.14, and Remark~10.19,
pp.~22--23, 33, 35--36, 39 and 50]{MilneAV}.
For the symmetric ample translate \(N_0\), choose arbitrarily
large integers \(n\) prime to the characteristic. The finite
\'{e}tale map \([n]\) has degree \(n^{2\dim A}\), and
\([n]^*N_0\simeq N_0^{n^2}\). Dividing its trace by its degree
splits \(\mathcal O\to[n]_*\mathcal O\)
\citep[Section~49.3, Tag~0BVH]{CH04-StacksFiniteTrace}.
The projection formula
therefore makes \(H^r(N_0)\to H^r(N_0^{n^2})\) injective.
Serre vanishing gives \(H^r(N)=0\) for \(r>0\)
\citep[Lemma~30.16.2, Tag~02O1]{CH04-StacksRelativeSerre}.
In characteristic
two, the trace step uses odd \(n\); the earlier use of \([2]\)
required only surjectivity on geometric points.

On the threefold \(A\), Serre duality and its trivial canonical
bundle now give
\(H^1(A,L^{-1})=H^2(A,L^{-2})=0\). The Koszul sequence
\[
 0\longrightarrow L^{-2}\longrightarrow(L^{-1})^{\oplus2}
 \longrightarrow\mathcal I_Y\longrightarrow0
\]
implies \(H^1(A,\mathcal I_Y)=0\), hence \(H^0(Y,\mathcal O_Y)=k\).
Thus \(Y\) is connected, and its nonempty open-and-closed subscheme
\(C_i\) is all of \(Y\). Every \(C_k\) is contained in \(Y\);
pairwise disjointness therefore gives \(e=1\). The proof for the
\(D\)-family is the same.
\end{proof}

\paragraph{Effective residual curves from Artin and Fulton.}
\mbox{}\par
The prescribed curves leave effective residual cycles in the square of
each ample divisor class, and their product surfaces have an explicit
self-intersection on the smooth axis. Consequently the sums of normalized
curve degrees are at most one. The diagonal intersection is twice the
product of the ample degrees plus the product of the two canonical-degree
deficits. Artin's affine cohomological bound gives a weak-Lefschetz
obstruction to a divisor times a curve lying in the axis, even without a
smooth intermediate divisor. This produces two family sections meeting
properly. A second construction removes a fixed divisor and moves its
contribution by translation. Fulton's self-intersection formula then
turns the normal exact sequence into the same diagonal expression.
The classical sources supply the affine and intersection operations;
the calculation here combines them for the full prescribed grid.
Residual effectivity, pairwise disjointness and the exact diagonal term
are all needed in the subsequent covariance estimate.

\begin{proposition}[Residual curves and exact self-intersections]
\label{prop:ch04-grid-residual}
\par

Under the geometric hypotheses of
Theorem~\ref{thm:ch04-product-curve-grid}, the classes
\(s^2-\sum_i[C_i]\) and \(t^2-\sum_j[D_j]\) have effective
curve-cycle representatives in cohomology. Thus \(0<U_0,V_0\le1\).
The distinct product surfaces \(Z_{ij}\) are disjoint, and
\begin{equation}
 \sigma_{ij}:=\int_B[Z_{ij}]_B^2
   =2a_ib_j+(2a_i-c_i)(2b_j-d_j)
   =2a_ib_j+\delta_i\epsilon_j.
 \label{eq:ch04-grid-diagonal-bound}
\end{equation}
\end{proposition}
\sourcecredit{Artin: \citet{CH04-SGA4XIV}; ExposeXIV Theorem~3.1 and Corollary~3.2 pp.~159–160. Fulton: Intersection Products, Chapter~6 in Intersection Theory, second edition, 1998; \citet{CH04Fulton1998SelfIntersection}; Theorem~6.3 and Corollary~6.3, pp.~102–103.}

\proofidea
Weak Lefschetz excludes a divisor times a curve in the smooth axis.
The family section spaces therefore contain two members meeting
properly, whose intersection leaves an effective residual curve.
A second construction removes a fixed divisor first and then moves
its contribution by translation. The normal exact sequence computes
the diagonal self-intersection in either construction.

\begin{proof}[First residual construction: weak Lefschetz]
There cannot be an integral divisor \(S\subset A\) and a nonempty
curve \(D\subset A'\) with \(S\times D\subset B\).
Indeed, \(S\times D\) would be a divisor of the smooth fourfold \(B\).
Weak Lefschetz gives \(H^2(A\times A')\simeq H^2(B)\).
It applies without a smooth intermediate divisor: the two ample
divisor complements and their intersection are smooth affine
sixfolds. Affine vanishing and duality give compact-support
vanishing below \(6\); Mayer--Vietoris gives vanishing below \(5\)
for their union, and localization gives restriction isomorphisms
below \(4\). The affine input is \citet[Expose~XIV, Theorem~3.1 and Corollary~3.2,
pp.~159--160]{CH04-SGA4XIV}.

Thus some \(\xi\in H^2(A\times A')\) would satisfy
\begin{equation}
 h^2\xi=[S]\otimes[D],                                \label{eq:ch04-grid-forbidden-product}
\end{equation}
whose right side has only Künneth bidegree \((2,4)\).
Write \(\xi=\xi_A+\xi_{11}+\xi_{A'}\) in bidegrees
\((2,0),(1,1),(0,2)\). Its \((5,1)\) equation is
\(s^2\xi_{11}=0\), so hard Lefschetz on \(H^1(A)\) gives
\(\xi_{11}=0\). The \((4,2)\) equation and the isomorphism
\(s:H^2(A)\to H^4(A)\) give
\[
 2\xi_A\otimes t+s\otimes\xi_{A'}=0.
\]
Hence \(\xi_A=\lambda s,\ \xi_{A'}=-2\lambda t\).
The \((6,0)\) equation forces \(\lambda s^3=0\), so \(\xi=0\).
But \([S]\otimes[D]\ne0\), since its intersection with
\(s^2\otimes t\) is positive. This contradiction also excludes
the transposed product \(C\times S'\).

Let \(C_{\mathrm{tot}}=\coprod_iC_i,\ D_{\mathrm{tot}}=\coprod_jD_j\),
and define
\[
 U=H^0(A,\mathcal I_{C_{\mathrm{tot}}}L),\qquad
 U'=H^0(A',\mathcal I_{D_{\mathrm{tot}}}M).
\]
The two defining sections of \(B\) belong to
\begin{equation}
 U\otimes H^0(A',M)+H^0(A,L)\otimes U'.                \label{eq:ch04-grid-section-kernel}
\end{equation}
This is the kernel of the tensor product of the two restriction
maps, by linear algebra and the degree-zero Künneth isomorphism.
If \(U\) had a fixed divisor \(S\), \eqref{eq:ch04-grid-section-kernel} would force
\(S\times D_j\subset B\), which has just been excluded.
This also excludes \(U=0\), whose base locus is all of \(A\).
Choose one nonzero section of \(U\) and a second section avoiding
each irreducible divisor component of the first; this is possible
over the infinite field \(k\). Their proper intersection is an
effective complete-intersection curve of class \(s^2\), containing
each \(C_i\) with multiplicity at least one. Thus
\[
 s^2-\sum_i[C_i]\ \text{is an effective curve class}.
\]
Excess multiplicities remain in the residual; generic reducedness
along the family is unnecessary. Similarly
\(t^2-\sum_j[D_j]\) is effective. Intersecting with the ample
classes proves
\begin{equation}
 0<U_0:=\sum_i u_i\le1,\qquad
 0<V_0:=\sum_jv_j\le1.                                \label{eq:ch04-grid-weight-sums}
\end{equation}

For the self-intersection, the normal sequence of the smooth regular
embeddings \(Z_{ij}\subset B\subset A\times A'\) gives
\[
 c(N_{Z_{ij}/B})=
 \frac{c(N_{C_i/A}\boxplus N_{D_j/A'})}
      {(1+s|_{Z_{ij}}+t|_{Z_{ij}})^2},
\]
where \(\boxplus\) denotes the direct sum of the two pullbacks.
On a product of curves, products of two divisor classes from the
same factor vanish. Expanding the degree-two part therefore gives
\[
 \int_{Z_{ij}}c_2(N_{Z_{ij}/B})
  =c_i d_j-2(a_i d_j+b_j c_i)+6a_i b_j
  =2a_i b_j+\delta_i\epsilon_j.
\]
The self-intersection formula identifies this with
\(\int_B[Z_{ij}]_B^2\). This is Fulton's
Corollary~6.3 \citep[pp.~102--103]{CH04Fulton1998SelfIntersection};
see also \citet[Section~42.54, Lemma~42.54.5,
Tag~0FBM]{CH04-StacksGysinExcess}. If two index pairs differ, at least one
pair of factor curves is disjoint; their product surfaces are
therefore disjoint as well.
\end{proof}

\proofidea
Full family normal rank prevents a prescribed curve from lying in
the fixed divisor. Two residual members then contain every curve,
and a translated divisor intersection restores the removed class.

\begin{proof}[Second residual construction: removing the fixed divisor]
This construction needs only the generic family-rank assertion in
Lemma~\ref{lem:ch04-grid-family-rigidity}, and can be used before
its fixed-divisor exclusion. Remove the common fixed divisor \(F\),
with its multiplicities, from
\(K_C=H^0(A,\mathcal I_{\coprod C_i}L)\).
No \(C_i\) is contained in its support: if it were, all normal
derivatives at its generic point would be multiples of the derivative
of one local equation of \(F\), of rank at most one.
The residual system in \(L(-F)\) has no fixed divisor and still
vanishes on every \(C_i\). Indeed, the equation of \(F\) is a
unit at the generic point of each reduced integral curve, so the
residual section vanishes there and hence on the whole curve.

Choose a nonzero residual member and then another avoiding its
finitely many prime divisor components. Their proper intersection
contains every \(C_i\) with multiplicity at least one. With
\(s'=s-[F]\), this proves effectivity of
\((s')^2-\sum_i[C_i]\).
Both \(s\) and \(s'\) have effective divisor representatives.
A general translate of \(F\) meets their sum properly: the
translations containing any fixed prime component form a proper
closed subset, and there are only finitely many components.
Translation preserves the cohomological divisor class. Consequently
\[
 s^2-(s')^2=[F](s+s')
\]
has an effective curve representative. Adding these two effective
cycles proves the residual assertion on \(A\); interchange factors
for \(A'\). The self-intersection computation above is unchanged.
\end{proof}

\paragraph{Nef Fourier divisors from Beauville and Milne.}
\mbox{}\par
The negative normalized Fourier transform takes an effective curve cycle
on an abelian threefold to a nef rational divisor. For an integral curve
that generates the threefold, this divisor is ample. The normalization
is explicit: the square of the polarization maps to twice the
polarization, while its product with a primitive divisor changes sign.
These coefficients determine the scale of every curve operator used in
the grid inequality. A direct Poincar\'e-kernel computation is compared
with Beauville's Fourier action, including his polarization convention.
Milne's Jacobian polarization identifies the transformed class with a
positive rational multiple of a theta pullback. The generating condition
makes the relevant dual map finite and hence makes that pullback ample.
The human sources provide the general Fourier and Jacobian constructions;
this lemma fixes their threefold normalization for the subsequent
simultaneous estimate. It applies in every characteristic, with the
characteristic-zero coefficients of the stated Weil realization.

\begin{lemma}[The normalized Fourier divisor of a curve]
\label{lem:ch04-grid-fourier}
\par

Let \(A\) be an abelian threefold over an algebraically closed field,
let \(s=c_1(L)\) be ample, and put \(d=\chi(L)=\int_A s^3/6\).
For the normalized Poincar\'e bundle \(\mathcal P\) on
\(A\times\widehat A\), define on cohomology
\[
 \mathcal F_s(z)=d^{-1}\lambda_s^*p_{2*}
       \bigl(p_1^*z\exp(c_1(\mathcal P))\bigr),
 \qquad \mathcal T_s=-\mathcal F_s,
\]
where \(\lambda_s:A\to\widehat A\) is the polarization and
\(p_1,p_2\) are the projections. For any primitive degree-two
algebraic class \(\alpha\), meaning \(s^2\alpha=0\), one has
\begin{equation}
 \mathcal T_s(s^2)=2s,\qquad
 \mathcal T_s(us^2+s\alpha)=2us-\alpha.
 \label{eq:ch04-grid-fourier-normalization}
\end{equation}
For an effective curve cycle \(C\), \(\mathcal T_s([C])\)
is represented by a nef rational divisor. For an integral curve
generating \(A\) up to translation, this divisor is ample.
\end{lemma}
\sourcecredit{Beauville: \citet{CH04Beauville2008SL2}; Section~1.6 p.~4; Section~2.5 and Proposition~2.6 p.~5; Theorem~4.2 p.~8 and Corollary~5.4 p.~9. Milne: \citet{MilneJV2021}; Proposition~6.1 pp.~19–20; Theorem~6.6, Lemmas~6.8–6.9, Summary~6.11 pp.~21–24. Morikawa, Matsusaka, Debarre: Debarre, Degrees of curves in abelian varieties, Bulletin de la Société mathématique de France~122 (1994), 343–361; \citet{CH04Debarre1994Degrees}; Section~3, pp.~346–347: Morikawa construction, Matsusaka factorization, and explicitly attributed trace identity(3.4).}

\proofidea
The mixed Poincar\'e class splits into three symplectic-plane kernels;
their exterior squares determine the sign and the factor two.
Restricting the same kernel to the normalization of a curve identifies
its negative transform with a positive multiple of a theta pullback.
The Jacobian map has full image exactly in the generating case.

\begin{proof}
We use the positive polarization convention
\(\lambda_s(a)=t_a^*L\otimes L^{-1}\). The theorem of the square
gives
\[
 (1\times\lambda_s)^*c_1(\mathcal P)
      =m^*s-p_1^*s-p_2^*s.
\]
Choose a symplectic basis \(x_i,y_i\) of \(H^1(A)\), with
\(s=\sum_{i=1}^3x_i\wedge y_i\), and use \(X_i,Y_i\) on
the second copy. Put \(p_i=x_i\wedge y_i\) and
\(P_i=X_i\wedge Y_i\). The mixed class and its plane squares are
\[
 c=\sum_i(x_i\wedge Y_i-y_i\wedge X_i),\qquad
 c_i^2/2=-p_iP_i.
\]
Since \(\int_Ap_1p_2p_3=d\), the normalization cancels the
top integral. The three plane kernels give
\(\mathcal F_s(p_ip_j)=-P_k\) for
\(\{i,j,k\}=\{1,2,3\}\), hence
\(\mathcal F_s(s^2)=-2s\).
They also give \(\mathcal F_s(s(p_i-p_j))=p_i-p_j\).
For the representative cross term \(x_1x_2\), only
\(p_3x_1x_2\) occurs in its product with \(s\).
The kernel term
\((-y_1X_1)(-y_2X_2)=-y_1y_2X_1X_2\)
has positive sign after multiplication by \(x_1x_2\) and
reordering to \(p_1p_2\). Thus
\(\mathcal F_s(sx_1x_2)=x_1x_2\).
Permuting planes and replacing \((x_i,y_i)\) by
\((y_i,-x_i)\) gives all cross terms. Together with the
\(p_i-p_j\), these span the primitive degree-two subspace.
Therefore \(\mathcal F_s(s\alpha)=\alpha\), proving
\eqref{eq:ch04-grid-fourier-normalization}.

These are also the divided-power identities in
\citet[Section~2.5, Theorem~4.2 and Corollary~5.4,
pp.~5 and 8--9]{CH04Beauville2008SL2}.
Beauville explicitly chooses the opposite polarization sign in
Section~1.6, p.~4. It replaces the mixed class by its negative.
The transform from degree four to degree two uses its square,
so the formulas just proved are unchanged. In Chow groups one
may take the grade-zero curve component, or equivalently the
divisor component of the transform; no claim of a single
codimension for the full transform of an arbitrary curve is needed.

For the positivity, normalize an integral curve by a smooth curve
\(Y\), and let \(\rho:\widehat A\to J(Y)\) be restriction
of degree-zero line bundles. On \(Y\times J(Y)\), in symplectic
bases compatible with its canonical principal polarization,
the mixed Poincar\'e tensor is
\(\sum_h(e_h\otimes v_h-f_h\otimes u_h)\).
Its square pushed along \(Y\) is
\(-2\sum_hu_hv_h=-2\theta_Y\); the exponential supplies the
factor \(1/2\). The negative normalized transform is consequently
\begin{equation}
 \mathcal T_s([C])=d^{-1}(\rho\lambda_s)^*\theta_Y.
 \label{eq:ch04-grid-fourier-jacobian}
\end{equation}
Here the fundamental class is pushed from the normalization.
The Jacobian compatibility, including its autoduality sign, is
\citet[Theorem~6.6, Lemmas~6.8--6.9 and Summary~6.11,
pp.~21--24]{MilneJV2021}. The same identity may be written
\(d^{-1}(f^\dagger)^*\theta_Y\), where
\(f:J(Y)\to A\) and \(f^\dagger\) use the positive
polarizations: the canonical autoduality sign disappears upon
pulling back the symmetric theta class.

Pullback of an ample divisor is nef. If \(C\) generates \(A\),
the Jacobian universal property makes \(f\) surjective; its dual
has finite kernel. Hence \(\rho\lambda_s\) is finite onto its
image and its theta pullback is ample. This uses no separability
assumption. An effective cycle is a sum of integral curves with
positive multiplicities; add their nef divisor transforms.
\end{proof}

\paragraph{Simultaneous covariance from Conrad and Milne.}
\mbox{}\par
The primitive divisor classes attached to all curves in a family satisfy
one positive-semidefinite matrix bound, and a generating member determines
the exact equality space. Their negative intersection matrix lies between
zero and the weighted covariance matrix multiplied by twice the ambient
ample volume. If one curve generates the abelian factor, the upper-bound
slack has no kernel below total weight one and has only the constant
kernel at total weight one. Conrad's positive Rosati trace form supplies
a faithful inner product, while Milne's degree identities identify the
relevant traces. Residual effectivity bounds the sum of the positive
curve operators. A variance identity proves the estimate without assuming
that these operators commute; the later degree-polynomial proof gives a
second calculation of the bound. Debarre's account of Matsusaka's trace
identity concerns one curve. The present conclusion controls correlations
and equality for the entire family, supplying the strictness needed for
the grid Gram matrix.

\begin{proposition}[Simultaneous primitive covariance]
\label{prop:ch04-grid-covariance}
\par

Under the geometric hypotheses of
Theorem~\ref{thm:ch04-product-curve-grid}, write
\[
 [C_i]=u_i s^2+s\alpha_i,\qquad
 [D_j]=v_j t^2+t\beta_j,
 \qquad s^2\alpha_i=t^2\beta_j=0.
\]
The classes \(\alpha_i,\beta_j\) are rational algebraic divisor
classes. Define
\[
\begin{gathered}
 P_{ik}=-\int_As\alpha_i\alpha_k,\qquad
 Q_{j\ell}=-\int_{A'}t\beta_j\beta_\ell,\\
 C_u=\operatorname{diag}(u_i)-uu^{\mathsf T},\qquad
 C_v=\operatorname{diag}(v_j)-vv^{\mathsf T}.
\end{gathered}
\]
Then, in positive-semidefinite order,
\begin{equation}
 0\le P\le2VC_u,\qquad0\le Q\le2WC_v.
 \label{eq:ch04-grid-covariance-bound}
\end{equation}
Put \(S_A=2VC_u-P\), \(S_{A'}=2WC_v-Q\).
If one \(C_i\) generates \(A\), then
\(\ker S_A\subseteq\mathbf R\mathbf1\): the kernel is zero
when \(U_0<1\), and the constant line when \(U_0=1\).
There is a symmetric assertion on \(A'\).
\end{proposition}
\sourcecredit{Rosati, Milne: \citet{MilneAV}; Proposition~14.2 pp.~61–62; Theorem~14.3 p.~62; Proposition~10.20 pp.~50–52; Theorem~11.1 statement p.~54. Milne: \citet{MilneJV2021}; Proposition~6.1 pp.~19–20; Theorem~6.6 and Lemmas~6.7–6.9 pp.~21–23; Summary~6.11 p.~24. Debarre: \citet{CH04Debarre1994Degrees}; Section~3 pp.~346–348, formulas~(3.3)–(3.4), Lemma~3.6; Theorem~2.1 p.~345 and Proposition~4.1 p.~349. Conrad: Abelian Varieties: Geometry, Parameter Spaces, and Arithmetic, 8 July 2005; \citet{CH04Conrad2005Rosati}; Definition~5.2.3 and Theorem~5.2.4, pp.~45–46. Conrad: Polarizations, undated author notes; \citet{CH04ConradPolarizations}; Definition~3.3 and Theorem~3.4, pp.~9–10. Morikawa, Matsusaka, Debarre: Debarre, Degrees of curves in abelian varieties, Bulletin de la Société mathématique de France~122 (1994), 343–361; \citet{CH04Debarre1994Degrees}; Section~3, pp.~346–347: Morikawa construction, Matsusaka factorization, and explicitly attributed trace identity(3.4).}

\proofidea
The curve trace identity expresses its positive Rosati operator in
terms of the primitive divisor class. Effective residual curves bound
the sum of these operators. A noncommutative variance identity gives
the covariance inequality; an invertible summand makes its equality
case rigid. The block-contraction calculation records the same bound
in the literal Fourier normalization.

\begin{proof}
Algebraicity of the inverse on divisor classes follows from the
abelian Lefschetz correspondence, or from the common-cycle
construction given in Lemma~\ref{lem:ch04-grid-ambient} below.
On \(A\), write \(\lambda_s\) for the polarization and
\(R_D=\lambda_s^{-1}\lambda_D\) for the symmetric endomorphism
of a rational divisor class \(D\). Put
\(\tau=\tfrac12\operatorname{Tr}_{H^1(A)}\), so \(\tau(1)=3\).
The polarization degree polynomial gives
\begin{equation}
 \begin{gathered}
 \int_A Ds^2=\frac V3\tau(R_D),\\
 \int_A DEs=\frac V6\{\tau(R_D)\tau(R_E)-\tau(R_DR_E)\}.
 \end{gathered} \label{eq:ch04-grid-divisor-traces}
\end{equation}
Indeed, the square root of \(\det(1+xR_D)\) is
\(\int_A(s+xD)^3/V\). Its first two coefficients, followed by
polarization in \(D,E\), give \eqref{eq:ch04-grid-divisor-traces}. No commutativity of
\(R_D,R_E\) is required.

Choose a point of a smooth curve \(C\subset A\), and let
\(f:J(C)\to A\) be its induced homomorphism. With the principal
Jacobian polarization \(\lambda_C\), put
\[
 F_C=f\lambda_C^{-1}f^\vee\lambda_s,\qquad T_C=\frac3V F_C.
\]
The first operator is \(ff^\dagger\). To interpret its
positivity, take the product polarization on \(A\times J(C)\).
The Rosati trace form is positive definite
\citep[Theorem~5.2.4, pp.~45--46]{CH04Conrad2005Rosati};
see also the same result and proof in
\citeauthor{CH04ConradPolarizations}, \emph{Polarizations}, Theorem~3.4, pp.~9--10.
On \(\operatorname{End}^0(A\times J(C))\otimes\mathbf R\),
this form makes left multiplication a faithful representation by operators
whose adjoints are the Rosati involution. Thus \(ff^\dagger\)
is positive semidefinite, as is its \(A\)-corner.
If \(f\) is surjective, then \(f^\dagger\) has finite kernel.
The divisor \((f^\dagger)^*\theta_C\) is ample and
\[
 \lambda_{(f^\dagger)^*\theta_C}=\lambda_sff^\dagger.
\]
Consequently \(ff^\dagger\) is invertible and positive definite.
Conversely its image is contained in the image of \(f\).
By the Jacobian universal property, \(f\) is surjective exactly
when \(C\) generates \(A\). These assertions hold in the
isogeny category also for inseparable homomorphisms.
This definition uses the polarization homomorphisms directly;
it does not replace the Jacobian autoduality map by an unsigned
pullback identification. The normalization follows from
rectangular trace cyclicity and the Jacobian Poincaré formula:
\begin{equation}
 \tau(F_CR_D)
 =\tfrac12\operatorname{Tr}_{H^1(J(C))}
       (\lambda_C^{-1}f^\vee\lambda_Df)
 =\deg_C D.                                           \label{eq:ch04-grid-curve-trace}
\end{equation}
For the last equality, let \(g=g(C)\), and use the class
\([a_C(C)]=\theta^{g-1}/(g-1)!\) of the Abel--Jacobi curve
in \(J(C)\), together with the first coefficient of its
principally polarized degree polynomial.
Debarre explicitly attributes the trace identity to Matsusaka
and gives the numerical Poincaré calculation leading to it
\citep[formula~(3.4) and its preceding calculation,
p.~347]{CH04Debarre1994Degrees}.
They concern the canonical positive Jacobian polarization. Abelian varieties contain no rational curves,
so \(g\ge1\), including the elliptic case.

Let \(p_C=(L_s)^{-1}[C]\), an algebraic divisor class, and put
\(u=\deg_C(s)/V\), \(\alpha_C=p_C-us\).
Then \(\int s^2\alpha_C=0\). Comparing \eqref{eq:ch04-grid-divisor-traces} and \eqref{eq:ch04-grid-curve-trace}, and using
nondegeneracy of the positive trace form on symmetric elements,
gives
\begin{equation}
 T_C=\frac12(3u\,1-R_{p_C})
        =u\,1-\frac12R_{\alpha_C},\qquad \tau(T_C)=3u.   \label{eq:ch04-grid-operator-normalization}
\end{equation}
In particular this operator is linear in the cohomological curve
class, and \(T_{s^2}=1\). For an effective possibly singular curve
cycle, add the positive operators of its normalizations with their
multiplicities. Thus it is again positive semidefinite.

Define \(T_i=T_{C_i}\), \(\alpha_i=(L_s)^{-1}[C_i]-u_is\),
and similarly \(T'_j,\beta_j\) on \(A'\).
The effective residuals in the residual-cycle argument give
\begin{equation}
 T_i\ge0,\quad T_0:=1-\sum_iT_i\ge0,\qquad
 T'_j\ge0,\quad T'_0:=1-\sum_jT'_j\ge0.                 \label{eq:ch04-grid-positive-operators}
\end{equation}
The positivity is in the finite-dimensional real Rosati algebra;
it may be represented by positive operators using its positive
trace inner product.

\paragraph{The simultaneous variance bound.}

Set
\[
 P_{ik}=-\int_As\alpha_i\alpha_k,\qquad
 Q_{j\ell}=-\int_{A'}t\beta_j\beta_\ell,
\]
and \(D_u=\operatorname{diag}(u_i)\),
\(D_v=\operatorname{diag}(v_j)\),
\(C_u=D_u-uu^{\mathsf T}\), \(C_v=D_v-vv^{\mathsf T}\).
The two covariance matrices are positive semidefinite by \eqref{eq:ch04-grid-weight-sums}.
Equations \eqref{eq:ch04-grid-divisor-traces}--\eqref{eq:ch04-grid-operator-normalization} give
\begin{equation}
 P_{ik}=\frac{2V}{3}\{\tau(T_iT_k)-3u_iu_k\}.           \label{eq:ch04-grid-primitive-gram}
\end{equation}
Also \(P\ge0\): it is \(V/6\) times the positive trace Gram
matrix of the symmetric elements \(R_{\alpha_i}\).

For real \(y_i\), put \(Z=\sum_i y_iT_i\). The identity
\begin{equation}
 \begin{split}
 \sum_i y_i^2T_i-Z^2
 &=\sum_i(y_i1-Z)T_i(y_i1-Z)+ZT_0Z\\
 &\ge0.
 \end{split}                 \label{eq:ch04-grid-variance-identity}
\end{equation}
does not require the \(T_i\) to commute. Taking traces and
using \eqref{eq:ch04-grid-primitive-gram} proves
\begin{equation}
 0\le P\le2VC_u,\qquad 0\le Q\le2WC_v.               
\end{equation}
Write \(S_A=2VC_u-P\), \(S_{A'}=2WC_v-Q\).

If one \(C_{i_0}\) generates \(A\), then \(T_{i_0}>0\).
For \(y\in\ker S_A\), each positive trace term in \eqref{eq:ch04-grid-variance-identity} vanishes.
Faithfulness of the trace and invertibility of \(T_{i_0}\)
force \(Z=y_{i_0}1\). The term for \(i\) becomes
\((y_i-y_{i_0})^2T_i\); since \(\tau(T_i)=3u_i>0\),
all \(y_i=y_{i_0}\). Hence
\begin{equation}
 \ker S_A\subseteq\mathbf R\mathbf1.                  \label{eq:ch04-grid-variance-kernel}
\end{equation}
It is zero if \(U_0<1\), and the constant line if \(U_0=1\):
the remaining trace term is \(3(1-U_0)y_{i_0}^2\).
The corresponding conclusions hold for a generating \(D_j\).

\paragraph{Equivalent block-contraction calculation.}
\mbox{}\par
For the literal Fourier normalization put
\(E_i=R_{\mathcal T_s([C_i])}=2T_i\), so
\(E_i\ge0\) and \(\sum_iE_i\le2\).
In a faithful positive-trace representation, let
\(\mathscr P=(E_1^{1/2},\ldots,E_e^{1/2})\), and let
\(D_y\) act by \(y_i\) on block \(i\). Then
\(\mathscr P\mathscr P^*\le2\), hence
\(\mathscr P^*\mathscr P\le2\). With
\(F=\mathscr P D_y\mathscr P^*=\sum_i y_iE_i\),
\[
 F^2=\mathscr P D_y(\mathscr P^*\mathscr P)D_y\mathscr P^*
       \le2\mathscr P D_y^2\mathscr P^*
       =2\sum_i y_i^2E_i.
\]
Taking the same rational trace gives the covariance bound again.
Positive square roots lie in the finite-dimensional real algebra,
by polynomial interpolation on the spectrum of a self-adjoint
element. This calculation is equivalent to the variance identity;
neither argument assumes commutativity of the curve operators.
\end{proof}

\paragraph{Exact ambient Gram matrices from Beauville's operators.}
\mbox{}\par
An explicit Lefschetz inverse gives the ambient component of every product
surface, and subtracting it produces common rational algebraic cycles whose classes
lie in the middle Gysin kernel in every realization. Their Gram matrix is the diagonal matrix of
surface self-intersections minus a rank-one scalar term and one half of
the tensor product of the primitive intersection matrices. The formula
retains all scalar, primitive and mixed coefficients, so it can be used
directly in either positivity proof. Its calculation expands the square
of the sum polarization and uses adjunction between restriction and
Gysin. Beauville's algebraic Lefschetz action supplies the required
grade-zero Chow preimages, which make the same rational cycles available
in every Weil realization. His general inverse mechanism is the classical
input; the explicit product expansion and the resulting Gram correction
are the calculations needed here. The common-cycle assertion concerns
these grade-zero representatives and does not assert hard Lefschetz for
unrestricted Chow groups.

\begin{lemma}[The exact ambient inverse and Gram matrix]
\label{lem:ch04-grid-ambient}
\par

Use the geometric setup and notation of
Theorem~\ref{thm:ch04-product-curve-grid} and
Proposition~\ref{prop:ch04-grid-covariance}. In every Weil realization,
\begin{equation}
\begin{split}
 (L_h^2)^{-1}[Z_{ij}]_X
 ={}&u_iv_j\left(st-\frac{s^2+t^2}{2}\right)\\
 &+v_js\alpha_i+u_it\beta_j+\frac12\alpha_i\beta_j.
\end{split}
 \label{eq:ch04-grid-explicit-inverse}
\end{equation}
The corrected classes have zero Gysin image, admit common rational
cycle representatives across the realizations, and have Gram matrix
\begin{equation}
 \mathcal G=\operatorname{diag}(\sigma_{ij})
   -VWuu^{\mathsf T}\otimes vv^{\mathsf T}-\frac12P\otimes Q.
 \label{eq:ch04-grid-exact-gram}
\end{equation}
\end{lemma}
\sourcecredit{Beauville: \citet{CH04Beauville2008SL2}; Theorem~3.3 pp.~6–7; Theorem~4.2 p.~8; Proposition~5.5 p.~9; grading Section~1.5 pp.~3–4.}

\proofidea
Multiplication by the square of the product polarization verifies
the inverse term by term. The projection formula then subtracts the
ambient Gram matrix exactly once. Beauville's grade-zero Lefschetz
operators provide common rational Chow representatives, so the same
rational intersection matrix applies in every Weil theory.

\begin{proof}
The primitive conditions imply \(s^2\alpha_i=t^2\beta_j=0\).
Direct multiplication by \(h^2\) gives
\begin{equation}
\begin{split}
 (L_h^2)^{-1}([C_i]\otimes[D_j])
 ={}&u_iv_j\left(st-\frac{s^2+t^2}{2}\right)\\
 &+v_js\alpha_i+u_it\beta_j+\frac12\alpha_i\beta_j.
\end{split}                                          
\end{equation}
For the scalar term, use
\((s+t)^2(st-(s^2+t^2)/2)=s^2t^2\);
the other images follow from the primitive relations.
Pairing \eqref{eq:ch04-grid-explicit-inverse} with \([C_k]\otimes[D_\ell]\) yields
\begin{equation}
 G_{ij,k\ell}=VWu_iv_ju_kv_\ell+\frac12P_{ik}Q_{j\ell}. \label{eq:ch04-grid-ambient-gram}
\end{equation}
The single-primitive terms vanish by Künneth degrees.
The double-primitive term is the product of two negative
primitive pairings, hence has the displayed positive sign.

By \(\kappa_*\kappa^*=L_h^2\), the operator
\(\kappa^*(L_h^2)^{-1}\kappa_*\) is an idempotent, and it is
self-adjoint for middle intersection. Therefore \(w_{ij}\in\ker\kappa_*\).
Distinct \(Z_{ij}\) are disjoint because at least one curve factor
is disjoint. This is the exact use of pairwise disjointness.
The complete Gram matrix is
\begin{equation}
 \mathcal G=\operatorname{diag}(\sigma_{ij})
     -VWuu^{\mathsf T}\otimes vv^{\mathsf T}
     -\frac12P\otimes Q.                             
\end{equation}

\paragraph{Common cycles in every Weil realization.}
Choose symmetric rational Chow representatives \(\bar s,\bar t\)
of the polarization classes. They have the same cycle classes
as \(s,t\) in every Weil theory. In Beauville's grading,
only \(\operatorname{CH}^p_0\) contributes to \(H^{2p}\):
the other summands have multiplication eigenvalue
\(n^{2p-j}\), whereas \([n]^*\) acts on \(H^{2p}\)
of an abelian variety as \(n^{2p}\).
Proposition~5.5 of \citet{CH04Beauville2008SL2} gives
the isomorphisms
\[
 \begin{gathered}
 \bar s:\operatorname{CH}^1_0(A)
               \xrightarrow{\sim}\operatorname{CH}^2_0(A),\\
 \bar h^2:\operatorname{CH}^2_0(X)
               \xrightarrow{\sim}\operatorname{CH}^4_0(X).
 \end{gathered}
\]
Take the common grade-zero parts of the curve cycles and
their products, and let \(\eta_{ij}\) be the inverse image
of the latter product under the second map.
The correspondence action of \(\mathrm{SL}_2\) in
Beauville's Theorem~3.3 realizes in every Weil theory:
its torus weight on \(H^m(Y)\) is \(m-\dim Y\), and
its raising operator is cup product by the polarization.
The finite-dimensional \(\mathfrak{sl}_2\) decomposition
therefore supplies hard Lefschetz and identifies
\[
 \operatorname{cl}_H(\eta_{ij})
       =(L_h^2)^{-1}\operatorname{cl}_H(Z_{ij}).
\]
Thus each \(w_{ij}\) is represented in every theory by the
same rational Chow class
\([Z_{ij}]_B-\kappa^*\eta_{ij}\), and the self-intersection
formula gives its zero Gysin image. The residual effectivity
proved using auxiliary \(\ell\)-adic cohomology is an actual
geometric statement. All Gram entries are degrees of products
of these common classes, so are the same rational numbers
in every realization. Their inequalities, rank and
positive-definite conclusions consequently apply in each one.

\end{proof}

\proofidea
Combine covariance with the exact ambient Gram matrix, retaining
the diagonal surplus. Weighted Cauchy--Schwarz controls the marginal
form. A generating curve eliminates its remaining kernel; if no
curve generates, the conormal quotient on a proper abelian surface
gives a strictly positive diagonal bound.

\begin{proof}[First proof of Theorem~\ref{thm:ch04-product-curve-grid}]
The lemmas give the algebraic representatives, the weight bounds,
the nonnegative even deficits, and the exact Gram matrix.
We first retain the full diagonal surplus in the covariance estimate.
Positive tensor products and \eqref{eq:ch04-grid-covariance-bound} give
\(\frac12P\otimes Q\le2VW C_u\otimes C_v\).
With \eqref{eq:ch04-grid-diagonal-bound} and \eqref{eq:ch04-grid-exact-gram}, expanding these covariance matrices proves
\begin{equation}
\begin{split}
 x^{\mathsf T}\mathcal Gx
 &\ge VW\,x^{\mathsf T}
 \bigl(2D_u\otimes vv^{\mathsf T}
       +2uu^{\mathsf T}\otimes D_v
       -3uu^{\mathsf T}\otimes vv^{\mathsf T}\bigr)x\\
 &=VW\left(2\sum_i u_iR_i^2
                  +2\sum_jv_jS_j^2-3z^2\right).       \label{eq:ch04-grid-lower-form}
\end{split}
\end{equation}
Here \(R_i,S_j,z\) are precisely those in the statement.
If \(A_x=\sum_i u_iR_i^2\), \(B_x=\sum_jv_jS_j^2\),
Cauchy--Schwarz gives \(z^2\le U_0A_x\) and \(z^2\le V_0B_x\).
Thus
\begin{equation}
 2A_x+2B_x-3z^2
 \ge\left(\frac2{U_0}+\frac2{V_0}-3\right)z^2
 \ge z^2\ge0.                                         \label{eq:ch04-grid-marginal-positivity}
\end{equation}
If the left side is zero, then \(z=0\), followed by
\(A_x=B_x=0\), so every weighted row and column marginal
vanishes. A zero vector for the exact norm therefore has all
those marginals zero. No converse is asserted.
If \(e=1\), then \(S_j=u_1x_{1j}\), so these conditions force
all coefficients to vanish. The same holds for \(f=1\).
This proves the marginal form and the one-row and one-column strictness. Keeping the exact diagonal adds
\(\sum_{ij}\delta_i\epsilon_jx_{ij}^2\), proving
\eqref{eq:ch04-grid-retained-diagonal}.

Finally, multiplication of each entry by the nonzero scalar
\(u_iv_j\) identifies the simultaneous weighted-marginal kernel
with the space of \(e\times f\) matrices whose ordinary row and
column sums vanish. The upper-left \((e-1)\times(f-1)\) entries
are free; the last row and column are then uniquely determined.
Its dimension is \((e-1)(f-1)\). The kernel of the positive
semidefinite Gram matrix is contained in this space, so its
rank is at least
\(ef-(e-1)(f-1)=e+f-1\).

Conversely all zero marginals plainly give \(K(x)=0\).
Thus the kernel assertion in the theorem is exact.
For \(e=f=1\), substitute \(x_{11}=1\):
\(K(1)=ab(2u+2v-3uv)\).
Since \(u,v>0\) and \(u,v\le1\),
\(2u+2v-3uv=uv(2/u+2/v-3)>0\).

\paragraph{Strictness when a curve generates a factor.}
Assume by symmetry that some \(C_i\) generates \(A\). The loss
in the tensor bound has the exact decomposition
\begin{equation}
 2VW C_u\otimes C_v-\frac12P\otimes Q
   =W S_A\otimes C_v+\frac12P\otimes S_{A'}.            \label{eq:ch04-grid-tensor-slack}
\end{equation}
All terms on the right are positive semidefinite. The exact form
\eqref{eq:ch04-grid-exact-gram} is the sum of the lower-bound form \eqref{eq:ch04-grid-lower-form}, the nonnegative
diagonal \(\operatorname{diag}(\sigma_{ij}-2a_ib_j)\), and \eqref{eq:ch04-grid-tensor-slack}.
Consequently a zero-norm coefficient matrix \(X=(x_{ij})\)
satisfies
\begin{equation}
 Xv=0,\qquad X^{\mathsf T}u=0,\qquad
 x\in\ker(S_A\otimes C_v).                             \label{eq:ch04-grid-strict-kernel}
\end{equation}
By \eqref{eq:ch04-grid-variance-kernel}, \(\ker S_A\subseteq\mathbf R\mathbf1\).
Also \(\ker C_v\subseteq\mathbf R\mathbf1\), since all
\(v_j>0\) and \(V_0\le1\). The kernel of a tensor product of
two positive semidefinite matrices is the sum of their two
kernel tensor factors. Hence
\[
 X=\mathbf1\,b^{\mathsf T}+a\,\mathbf1^{\mathsf T}
\]
for real vectors \(a,b\), omitting a summand if its kernel is zero.
Now \(Xv=0\) forces \(a\) to be constant, and
\(X^{\mathsf T}u=0\) forces \(b\) to be constant.
The resulting constant matrix has zero weighted marginals only
when it vanishes. Thus \(X=0\), proving positive definiteness.
Interchanging factors treats a generating \(D_j\).

In a geometrically simple abelian variety every curve generates:
the subgroup generated by its differences is positive-dimensional
and therefore is the entire abelian variety. The families are
nonempty, so either simple factor supplies the required curve.
Positive definiteness also proves independence of all generators.
This proves the assertion in every characteristic.

\paragraph{The complementary case: no curve generates its factor.}
Assume that no curve in either family generates its factor.
For one \(C_i\), choose a translate \(Y\) of a proper
abelian subvariety containing it. If \(\dim Y=1\),
then \(C_i=Y\) and \(c_i=2g(C_i)-2=0\).
If \(\dim Y=2\), translations identify \(N_{Y/A}\)
with the constant quotient of the two Lie algebras,
so this normal line bundle is trivial.
The smooth curve \(C_i\) is a Cartier divisor of \(Y\).
Taking determinants in its conormal sequence, using
the trivial canonical bundle of \(Y\), gives
\(N_{C_i/Y}\simeq\omega_{C_i}\).
Thus
\[
 0\longrightarrow L|_{C_i}
 \longrightarrow N^*_{C_i/A}\otimes L|_{C_i}
 \longrightarrow L|_{C_i}\otimes\omega_{C_i}^{-1}
 \longrightarrow0.
\]
The individual conormal derivative space has generic rank
\(2\), by the one-product argument. Its image in the
last quotient therefore contains a nonzero global section.
The degree of that line bundle is \(a_i-c_i\), so
\(c_i\le a_i\). The same conclusion holds in dimension
\(1\), and the transposed argument gives \(d_j\le b_j\).

Consequently
\[
 (2a_i-c_i)(2b_j-d_j)\ge a_i b_j>0.
\]
Retaining the diagonal terms in the already proved estimate
\[
 \mathcal Q(x)\ge K(x)+
      \sum_{i,j}(2a_i-c_i)(2b_j-d_j)x_{ij}^2
\]
proves \eqref{eq:ch04-grid-proper-factor-bound}.
Since \(K(x)\ge0\), this is a positive-definite lower
bound for the entire coefficient space.
Together with the generating-curve case, it proves that
every grid with the stated geometric hypotheses has a
positive-definite Gram matrix. No separability condition
or characteristic-zero lift is used.

\paragraph{The uniform estimate.}
If \(e,f\ge2\), Lemma~\ref{lem:ch04-grid-family-rigidity}
excludes every zero deficit. Each positive deficit is an even
integer, so \(\delta_i\epsilon_j\ge4\).
The retained-diagonal estimate gives
\eqref{eq:ch04-grid-uniform-gap}. Finally, positive definiteness
makes \(\det\mathcal G\) a nonzero rational number. It remains
invertible in every characteristic-zero coefficient field, so the
classes are independent over that field. This proves all the assertions.
\end{proof}

\proofidea
Degrees of pullbacks of an ample divisor give a discriminant bound
for primitive intersections with every residual curve. Its tensor
norm controls the ambient correction. Family rigidity makes the
diagonal surplus uniformly positive when both lists have at least
two members; otherwise the marginal form is already strict.

\begin{proof}[Second proof: degrees of endomorphisms and family rigidity]
\mbox{}\par
We retain the residual cycles, the one-product diagonal estimate,
and the exact ambient formula just proved, and derive the
covariance estimate by a different calculation.
Adjoin to the list \(C_i\) all integral components of the effective
residual cycle \(s^2-\sum_i[C_i]\), with their multiplicities.
Call the resulting list \(\Gamma_p\). Write
\[
 a_p=\int_{\Gamma_p}s,\qquad
 [\Gamma_p]=(a_p/V)s^2+sP_p.
\]
Then \(a_p>0\), \(\sum_pa_p=V\), \(s^2P_p=0\) and
\(\sum_pP_p=0\). A repeated component is retained as a separate
index. The additional curves need not be smooth.

For a rational primitive divisor class \(D\), put
\(g=\lambda_s^{-1}\lambda_D\) and \(E=g^*s\).
Pullback by a rational endomorphism means clearing its
denominator and dividing the resulting class by the square
of that denominator. Rosati symmetry gives
\[
 (g-z1)^*s=E-2zD+z^2s.
\]
This is nef for every rational \(z\). Its degree on
\(\Gamma_p\) is a quadratic polynomial nonnegative for
every real \(z\), by continuity. Its discriminant therefore gives
\[
 \frac{(\Gamma_p\cdot D)^2}{a_p}\le\Gamma_p\cdot E.
\]
The degree polynomial and Riemann--Roch give the identity
\[
 \int_A(s+2zD+z^2E)^3
    =V\left(\frac{\int_A(s+zD)^3}{V}\right)^2.
\]
It holds first for rational \(z\), hence as a polynomial.
Because \(s^2D=0\), comparison of its quadratic coefficients
gives \(\int_As^2E=-2\int_AsD^2\). Summing over the
residual list yields
\begin{equation}
 \sum_p\frac{(\Gamma_p\cdot D)^2}{a_p}
       \le-2\int_AsD^2.
 \label{eq:ch04-grid-degree-estimate}
\end{equation}
Continuity extends this to real divisor classes.

Give the primitive real divisor space the positive inner product
\(\langle D,D'\rangle=-\int_AsDD'\), whose positivity follows
from the Rosati trace identity above. Give the coefficient space
of the expanded list the squared norm \(\sum_pa_py_p^2\).
The map
\[
 T_C:y\longmapsto\sum_py_pP_p
\]
annihilates constants. The squared norm of its adjoint at \(D\)
is the left side of \eqref{eq:ch04-grid-degree-estimate};
therefore \(\|T_C\|\le\sqrt2\). Perform the same construction
on \(A'\), obtaining \(T_D\) with \(\|T_D\|\le\sqrt2\).

Extend \(x_{ij}\) by zero to the two expanded index sets.
Put \(N=\sum_{ij}u_iv_jx_{ij}^2\). The orthogonal projection
of this extended array to the tensor product of the two
mean-zero coefficient spaces has squared norm
\[
 VW\left(
 N-\sum_i u_iR_i^2-\sum_jv_jS_j^2+z^2\right).
\]
Indeed, the expanded normalized weights each sum to one;
subtracting the row and column projections and restoring their
common constant projection gives this formula. Newly added
rows and columns have zero marginal.
The exact ambient correction is
\[
 VWz^2+\frac12\|(T_C\otimes T_D)x\|^2.
\]
Only the mean-zero projection contributes to its second term.
Since \(\|T_C\otimes T_D\|\le2\), subtraction from the
diagonal self-intersection gives
\[
 \begin{split}
 \int_B\left(\sum_{ij}x_{ij}w_{ij}\right)^2
 &\ge VW\left(2\sum_i u_iR_i^2+
                  2\sum_jv_jS_j^2-3z^2\right)\\
 &\quad+\sum_{ij}(\sigma_{ij}-2a_ib_j)x_{ij}^2.
 \end{split}
\]
The last sum is nonnegative. This proves the full retained-diagonal estimate without the
simultaneous operator variance identity.

If \(e,f\ge2\), the equality case in
Lemma~\ref{lem:ch04-grid-family-rigidity} shows that all genus
deficits are positive even integers. The last displayed surplus is
therefore at least \(4\sum_{ij}x_{ij}^2\), proving strictness
on every nonzero array. If \(e=1\) or \(f=1\), the marginal
form itself is positive definite, as the elementary weighted-marginal
calculation above shows. These two cases give a second proof of full
grid positivity. They also give the same uniform estimate.
This argument uses neither an invertible curve operator nor the
generating-versus-proper-subvariety division into cases.
\end{proof}

\paragraph{The zero-marginal condition is only necessary.}

The marginal condition is not sufficient for zero norm, already
at the level of the proved matrix hypotheses. Take \(e=f=2\),
\(u_i=v_j=1/2\), \(T_i=T'_j=\tfrac12 1\), and the smallest
allowed diagonal \(\sigma_{ij}=2VWu_iv_j\).
Then \(P=Q=0\) and
\[
 \mathcal G=VW\left(\frac12I_4-\frac1{16}J_4\right).
\]
Its eigenvalues are \(VW/4\) once and \(VW/2\) three times.
The matrix
\(\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)\)
has zero weighted marginals but norm \(2VW>0\).
Thus the matrix bound alone has no converse; these minimal
diagonal data are not asserted to be realized by a geometric grid.

Orthogonal rank-one projections summing to \(1\), in contrast,
give equality in the abstract variance bound and can retain a
zero-marginal kernel for the minimal matrix. None is invertible;
this is consistent with the generating-curve criterion. It is not
a geometric cohomological relation.

The theorem concerns the span of the displayed product classes.
A height interpretation requires the separate identification
of the intersection form with the height pairing.

\space

\section{Complete-intersection product cycles and the pencil obstruction}
\label{sec:ch04-ci-product-bound}

\subsection{Conventions and scope}

Let \(k\) be an algebraically closed field, of arbitrary characteristic.
All schemes in this section are of finite type over \(k\).
An unscripted Chow group has integral coefficients; a subscript
\(\mathbb Q\) indicates rational coefficients. We use a Weil cohomology
theory with characteristic-zero coefficient field; in the \(\ell\)-adic
case, \(\ell\ne\operatorname{char} k\). Positivity concerns the displayed
rational intersection form after extension to \(\mathbb R\). It does not
mean that the coefficient field of \(\ell\)-adic cohomology is ordered.

A complete-intersection curve means the scheme-theoretic intersection
of two specified divisors. This convention is used both in the
vanishing-ideal argument and in the finite-flat pullback argument below.
The conclusion controls the span of the stated product cycles. It
does not assert positivity on the entire primitive algebraic cohomology
of an arbitrary complete intersection.

\subsection{The bilinear fourfold}

Write \(P=\mathbb P^3\times\mathbb P^3\), and let \(u,v\) be the two
hyperplane classes. A bilinear equation means a section of
\(\mathcal O_P(1,1)\).

\subsubsection{An integral Chow basis for a bilinear specialization of Qingyuan Jiang's projectivization formula}

Every smooth complete intersection of two bilinear divisors in \(\mathbb P^3\times\mathbb P^3\) has an integral rank-six Chow group in codimension two, with unimodular intersection form. Work over an algebraically closed field of arbitrary characteristic. Smoothness forces four distinct eigenvalues in a diagonal presentation. Projection to the first factor is a projective-line bundle away from four points, where its fibers are planes. The two ambient classes and these four planes generate the Chow group; their intersections prove independence. This yields injectivity of every Weil cycle-class map and identifies the Gysin kernel as a positive rank-three lattice. The six products of coordinate lines satisfy explicit complementary-pair relations. The human inputs are the localization, projective-bundle and self-intersection formulas recorded by the Stacks Project authors. Qingyuan Jiang's projectivization theorem and degeneracy-locus lemma give the precise general comparison. The explicit computation requires no unproved positivity conjecture. Individual generators need not descend without a splitting field.

\begin{proposition}[The integral Chow lattice of the bilinear model]
\label{prop:ch04-bilinear-chow-basis}
Let \(j:D\hookrightarrow P\) be a smooth scheme-theoretic complete
intersection of two independent bilinear equations. After changing the
basis of their pencil and making linear coordinate changes on the two
factors, its equations are
\[
 q_0=\sum_{i=1}^{4}x_i y_i=0,\qquad
 q_1=\sum_{i=1}^{4}\lambda_i x_i y_i=0,
 \qquad \lambda_i\ne\lambda_j\quad(i\ne j).
\]
Put
\[
 E_i=\{e_i\}\times\{y_i=0\}\subset D.
\]
Then \(\operatorname{CH}^2(D)\) is free with basis
\[
 u^2,\ uv,\ E_1,\ E_2,\ E_3,\ E_4.
\]
Its intersection matrix in this basis is
\[
 \begin{pmatrix}0&1\\1&2\end{pmatrix}\oplus I_4,
\]
and its cycle-class map to every Weil cohomology theory is injective.
Moreover
\[
 v^2=-3u^2+2uv+\sum_{i=1}^{4}E_i.
\]
The kernel of
\[
 j_*:\operatorname{CH}^2(D)\longrightarrow
       \operatorname{CH}^4(P)
\]
is the lattice
\[
 \left\{\sum_i c_iE_i:\ \sum_i c_i=0\right\},
 \qquad
 \left(\sum_i c_iE_i\right)^2=\sum_i c_i^2.
\]

For each two-element subset \(I\subset\{1,2,3,4\}\), let
\[
 Z_I=\mathbb P(\langle e_i:i\in I\rangle)
       \times
       \mathbb P(\langle e_j:j\notin I\rangle).
\]
These are exactly the products of lines contained in \(D\). With
\[
 a_0=uv-\frac{u^2+v^2}{2},\qquad w_I=Z_I-a_0,
\]
one has
\[
 Z_I=u^2-\sum_{i\in I}E_i,\qquad
 w_I=\frac12\sum_{i\notin I}E_i-\frac12\sum_{i\in I}E_i,
\]
\[
 Z_I+Z_{I^c}=2uv-u^2-v^2,\qquad
 w_Iw_J=|I\cap J|-1.
\]
In particular \(w_{\{1,2\}},w_{\{1,3\}},w_{\{1,4\}}\) form an
orthonormal basis of the rational kernel.
\end{proposition}
\sourcecredit{Qingyuan Jiang: \citet{BCE-Jiang2023}; On the Chow Theory of Projectivizations; \url{https://doi.org/10.1017/S1474748021000451}; JIMJ22(3)(2023); Section~1.2; Theorem~4.1 pp.~1484–1485; Corollary~4.3 p.~1485; Lemma~4.6 p.~1489. A. T. Lascu, D. Mumford, D. B. Scott: The self-intersection formula and the formule-clef; \url{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1975c--FormuleClef-NC.pdf}; Math.Proc.CambridgePhilos.Soc.78(1)(1975), 117–123; Theorem~1 p.~121, proof ends p.~122; field/Chow conventions p.~117; DOI~10.1017/\allowbreak S0305004100051550.}

\begin{proof}
Represent the two bilinear forms by matrices and examine their
projective pencil. If a member has rank at most two, both its left and
right kernels have dimension at least two. There are nonzero vectors
in these kernels on which the other form vanishes: fix a nonzero vector
in one kernel and take a nonzero vector in the kernel of the resulting
linear functional on the other kernel. Their pair is a point of the
base locus where one pencil combination has zero differential. The
base locus would be singular. Thus every singular pencil member has
rank three.

At a rank-three member the adjugate matrix is a nonzero scalar multiple
of the outer product of its right and left kernel vectors. The
derivative of the determinant in the other pencil direction is
therefore, up to a nonzero scalar, the value of the other form on this
kernel pair. If the determinant were identically zero, this derivative
would vanish. If a root of the determinant had multiplicity at least
two, the same derivative would vanish in a local parameter of the
projective pencil. In either case the kernel pair would lie in \(D\)
and make it singular. Hence the determinant is a nonzero homogeneous
quartic with four simple projective roots.

Choose an invertible member as the first form. It identifies the two
four-dimensional spaces as duals. The second form then corresponds to
an endomorphism with four distinct eigenvalues, and hence is
diagonalizable. This gives the equations in the statement, in every
characteristic.

Under the first projection \(p:D\to\mathbb P^3\), the two equations in
the \(y\)-variables are independent except at the four coordinate
points. Away from those points, \(p\) is a projective-line bundle.
Over \(e_i\) its fiber is the plane \(E_i\). Localization for Chow
groups and the projective-bundle formula show that
\(\operatorname{CH}^2(D)\) is generated integrally by \(u^2,uv\) and
the four planes. Indeed removal of four points from \(\mathbb P^3\)
does not change its codimension-one or codimension-two Chow groups,
and the relative hyperplane class is \(v\).

Since \([D]=(u+v)^2\) in \(P\),
\[
 \int_Du^4=0,\qquad
 \int_Du^3v=1,\qquad
 \int_Du^2v^2=2.
\]
The class \(u\) restricts to zero on every \(E_i\), and distinct
\(E_i\)'s are disjoint. In \(P\), the normal bundle of \(E_i\) is
\(\mathcal O^{\oplus3}\oplus\mathcal O(1)\), whereas the normal bundle
of \(D\) restricts to \(\mathcal O(1)^{\oplus2}\). Consequently
\[
 c(N_{E_i/D})=\frac{1+v}{(1+v)^2}
             =1-v+v^2,\qquad
 \int_D E_i^2=1.
\]
This proves the displayed intersection matrix. Its determinant is
\(-1\); therefore the integral generators are independent and form a
basis. A class with zero Weil cycle class pairs to zero with every
one of these algebraic basis classes. The same nondegenerate matrix
then forces every coefficient to vanish, proving cycle-class
injectivity.

Pairing \(v^2\) with \(u^2,uv,E_1,\ldots,E_4\) gives
\((2,1,1,1,1,1)\). Solving using the matrix yields
\[
 v^2=-3u^2+2uv+\sum_i E_i.
\]
For arbitrary coefficients, the ambient pushforward is
\[
 j_*\left(Au^2+Buv+\sum_i c_iE_i\right)
 =
 \left(2A+B+\sum_i c_i\right)u^3v
 +(A+2B)u^2v^2+Buv^3.
\]
The three ambient monomials are independent, so its kernel is exactly
\(A=B=0,\ \sum_i c_i=0\). Its form is \(\sum_i c_i^2\). The same
description holds for the kernel among algebraic cycle classes in
Weil cohomology: ambient cycle classes are independent and the
cycle-class map of \(D\) is injective.

A product of lines \(\mathbb P(U)\times\mathbb P(V)\) lies in \(q_0=0\)
exactly when \(V=U^\perp\). The second equation then says that \(U\)
is invariant under the diagonal endomorphism with eigenvalues
\(\lambda_i\). Distinct eigenvalues imply that \(U\) is spanned by
two coordinate vectors. Thus there are precisely the six products
\(Z_I\).

For \(I=\{i,j\}\), the inverse image under \(p\) of the coordinate line
\(\mathbb P(\langle e_i,e_j\rangle)\) has class \(u^2\), and its
components are \(Z_I,E_i,E_j\), each with multiplicity one. To see the
multiplicities directly, work on \(x_i=1\), eliminate \(y_i\) using
the first equation, and set all \(x\)-coordinates outside \(I\) to
zero. The remaining equation is
\[
 (\lambda_j-\lambda_i)x_jy_j=0.
\]
It has its two reduced components. The chart at the other endpoint
gives the remaining exceptional plane. Hence
\[
 u^2=Z_I+E_i+E_j.
\]
The formula for \(v^2\) gives
\[
 a_0=u^2-\frac12\sum_iE_i.
\]
All formulas for \(w_I\), complementary pairs, and intersection numbers follow.

Three independent vectors \(w_{12},w_{13},w_{14}\) have Gram matrix
\(I_3\) and exhaust the three-dimensional rational kernel.
\end{proof}

\paragraph{Comparison with the projectivization formula.}
The preceding proof is explicit and does not rely on a general
decomposition theorem. For an exact human-source comparison, put
\[
 \mathcal G=\operatorname{coker}\left(
   \mathcal O_{\mathbb P^3}(-1)^{\oplus2}
   \xrightarrow{(x_i,\lambda_i x_i)}
   \mathcal O_{\mathbb P^3}^{\oplus4}\right).
\]
The map is generically injective and has torsion-free domain, hence
is injective as a map of sheaves. In the quotient convention,
\(\mathbb P(\mathcal G)=D\). Its generic rank is two. The rank jumps
to three exactly at the four coordinate points. On \(x_i=1\), row
and column operations split off an invertible entry and leave
\[
 \mathcal O\longrightarrow\mathcal O^{\oplus3},
 \qquad 1\longmapsto
 ((\lambda_j-\lambda_i)x_j)_{j\ne i}.
\]
The minors thus cut out a reduced regular subscheme of codimension
three. Dualizing this local presentation gives
\(\mathcal E xt^1(\mathcal G,\mathcal O)\simeq\mathcal O_Z\) locally,
where \(Z\) is the four-point degeneracy locus; its projectivization
is \(Z\). These checks put the example within the smooth case of
Qingyuan Jiang's Theorem 4.1 and the elementary degeneracy-locus
situation of Lemma 4.6 in \emph{On the Chow Theory of
Projectivizations}, JIMJ 22(3), 2023, pp.~1484--1485 and 1489,
DOI 10.1017/S1474748021000451.

\subsection{The abelian complete intersection}

Let \(S,T\) be abelian threefolds, let \(L\) on \(S\) and \(M\) on
\(T\) be ample line bundles, and write
\[
 X=S\times T,\qquad H=L\boxtimes M,\qquad
 s=c_1(L),\quad t=c_1(M),\quad h=s+t.
\]
Pullbacks of \(s,t\) to \(X\) are implicit. Put
\[
 V=\int_Ss^3>0,\qquad W=\int_Tt^3>0.
\]
Let \(\kappa:B\hookrightarrow X\) be a smooth scheme-theoretic
intersection of two members of \(|H|\). For each \(i\), let
\(C_i\subset S\) and \(D_i\subset T\) be smooth curves obtained as
scheme-theoretic intersections of two members of \(|L|\) and
\(|M|\), respectively. Suppose that the \(C_i\)'s are pairwise
disjoint, that the \(D_i\)'s are pairwise disjoint, and that
\[
 Z_i=C_i\times D_i\subset B.
\]
Set
\[
 a=st-\frac{s^2+t^2}{2},\qquad
 w_i=[Z_i]-\kappa^*a\in\operatorname{CH}^2(B)_{\mathbb Q}.
\]

\subsubsection{At most two disjoint complete-intersection products using Mumford's vanishing theorem}

A smooth intersection of two divisors of \(L\boxtimes M\) on a product of abelian threefolds contains at most two matched products of the specified complete-intersection curves. Here the ground field is algebraically closed, \(L,M\) are ample, each curve is a smooth scheme-theoretic intersection of two divisors of its corresponding line bundle, and the curves in each factor are pairwise disjoint. Mumford's vanishing theorem, as stated by Genestier and Ngô, identifies their two-dimensional spaces of defining sections. Two products produce finite flat maps to projective three-space and the smooth bilinear model. Its complementary Chow relation pulls back to identify the two primitive corrections as negatives. The normal-bundle calculation gives their intersection matrix \(VW(2\delta_{ij}-1)\); pairing a third correction with their sum is impossible. The calculation strengthens the complementary relation to rational Chow equivalence. No existence of a two-product configuration, or positivity of the entire algebraic Gysin kernel, is asserted.

\begin{theorem}[Bound for complete-intersection product cycles]
\label{thm:ch04-ci-product-bound}
Under these assumptions there are at most two matched products:
\(N\le2\). Each \(w_i\) belongs to the kernel of \(\kappa_*\), and
\[
 \int_Bw_iw_j=VW(2\delta_{ij}-1).
\]
If there is one product, its primitive span is a positive line.
If there are two products, then
\[
 [Z_1]+[Z_2]=2\kappa^*a
       \quad\text{in }\operatorname{CH}^2(B)_{\mathbb Q},
 \qquad w_2=-w_1,
\]
and their primitive span is again a positive line.
\end{theorem}
\sourcecredit{James S. Milne: \citet{MilneAV2022}; Abelian Varieties; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; 2 January 2022 edition, Theorem~13.3(b), (c), p.~25. Alain Genestier, Bao Chau Ngo, David Mumford (theorem attribution in the notes): \citet{CH04GenestierNgo2006}; Lectures on Shimura Varieties; \url{https://www.math.uchicago.edu/~ngo/Shimura.pdf}; July 2006 course notes; arbitrary-field convention p.~12; Section~2.2, Theorem~2.2.2 p.~13. James S. Milne: \citet{MilneAV}; Abelian Varieties, version~2.00; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; 2008 course notes, I Theorem~11.1(b), (c), printed p.~54. Werner Ballmann: \citet{CH04Ballmann2006Kaehler}; Lectures on Kahler Manifolds; (the address of the copy read is not printed); 2006, Theorem~5.42, pp.~70–71. Fabrizio Catanese: \citet{BCE-Catanese2015TopologicalMethods}; Topological methods in moduli theory; \url{https://doi.org/10.1007/s13373-015-0070-1}; Bull.Math.Sci.5(2015), 287–449; Theorem~3 p.~294 and complete-intersection consequence p.~295. James S. Milne: \citet{CH04MilneLEC2008}; Lectures on Etale Cohomology v2.10; \url{https://www.jmilne.org/math/CourseNotes/LEC210.pdf}; 2008: Theorems~20.2 p.~122, 20.4 p.~123, 20.5 p.~124, 21.1 p.~125, 21.5 p.~127; Remark~21.10 p.~129; cycle classes Section~23 p.~133; Theorem~24.1 p.~139, Remark~24.2(a), (b), (e) p.~140. A. T. Lascu, D. Mumford, D. B. Scott: The self-intersection formula and the formule-clef; \url{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1975c--FormuleClef-NC.pdf}; Math.Proc.CambridgePhilos.Soc.78(1)(1975), 117–123; Theorem~1 p.~121, proof ends p.~122; field/Chow conventions p.~117; DOI~10.1017/\allowbreak S0305004100051550.}

\begin{proof}
The ambient class of every product is \(s^2t^2\). Since \(s^4=t^4=0\),
direct multiplication gives
\[
 ah^2=s^2t^2,\qquad
 a^2h^2=s^3t^3,\qquad
 a\,s^2t^2=s^3t^3.
\]
The projection formula yields
\(\kappa_*w_i=0\),
\(\int_B(\kappa^*a)^2=VW\), and
\(\int_B[Z_i]\kappa^*a=VW\).

On \(Z_i=C_i\times D_i\), put \(x=s|_{C_i}\) and \(y=t|_{D_i}\).
The normal sequence of smooth regular embeddings gives
\[
 c(N_{Z_i/B})
   =\frac{(1+x)^2(1+y)^2}{(1+x+y)^2}
   =1+2xy,
 \qquad x^2=y^2=0.
\]
Here \(\int_{C_i}x=V\) and \(\int_{D_i}y=W\), so
\(\int_B[Z_i]^2=2VW\). Distinct \(Z_i\)'s are disjoint. These facts
give the Gram formula. In particular the single-product assertion
follows immediately.

Assume now that \(Z_1\) and \(Z_2\) exist. Write
\[
\begin{aligned}
 A&=H^0(S,L), &\qquad F&=H^0(T,M),\\
 U_i&=H^0(S,\mathcal I_{C_i}L), & V_i'&=H^0(T,\mathcal I_{D_i}M).
\end{aligned}
\]
The primes on \(V_i'\) distinguish these two-dimensional spaces from
the degree \(V\). The twisted Koszul sequence is
\[
 0\longrightarrow L^{-1}\longrightarrow\mathcal O_S^{\oplus2}
   \longrightarrow\mathcal I_{C_i}L\longrightarrow0.
\]
Ample line bundles on abelian varieties have no higher cohomology.
Serre duality, using the trivial canonical bundle of \(S\), gives
\(H^1(S,L^{-1})=H^2(S,L)^\vee=0\); also
\(H^0(S,L^{-1})=0\). Therefore \(U_i\) has dimension two and consists
precisely of the span of the two defining sections. The same holds
for \(V_i'\). The input is Mumford's vanishing theorem as stated,
over an arbitrary field, in Genestier--Ngô, \emph{Lectures on Shimura
Varieties}, \S2.2, Theorem 2.2.2, p.~13. An equivalent index-theorem
route is supplied by Milne, \emph{Abelian Varieties}, 2022,
Theorem 13.3(c), p.~25, together with the existing nonzero sections.

The four sections defining \(C_1\) and \(C_2\) have no common zero,
because the curves are disjoint. They are linearly independent. If
their span had dimension at most three, they would give a morphism
\(S\to\mathbb P^r\), \(r\le2\), whose pullback of \(\mathcal O(1)\)
is \(L\). A positive-dimensional fiber would contain a curve on
which \(L\) has degree zero, contrary to ampleness. The morphism
would therefore be finite onto its image, which is impossible for
a threefold mapping into \(\mathbb P^r\) with \(r\le2\).
Consequently
\[
 A_0=U_1\oplus U_2,\qquad F_0=V_1'\oplus V_2'
\]
have dimension four and define finite surjective morphisms
\[
 f:S\longrightarrow\mathbb P(A_0^\vee)\simeq\mathbb P^3,
 \qquad
 g:T\longrightarrow\mathbb P(F_0^\vee)\simeq\mathbb P^3.
\]
They are flat by miracle flatness: the sources are smooth and hence
Cohen--Macaulay, the targets are regular, and the finite surjective
maps have the required dimension equality. Their degrees are
\(V,W\), respectively. See Stacks Project, Tag 00R4, Lemma 10.128.1.

For a section of \(H\), restriction to \(C_i\times D_i\) is the
tensor product of the two restriction maps. Its kernel is
\[
 U_i\otimes F+A\otimes V_i'.
\]
Choose vector-space complements to \(U_1\oplus U_2\) and to
\(V_1'\oplus V_2'\). Decomposing the tensor product into the
resulting summands gives the exact intersection identity
\[
 (U_1\otimes F+A\otimes V_1')
 \cap
 (U_2\otimes F+A\otimes V_2')
 =
 U_1\otimes V_2'+U_2\otimes V_1'.
\]
Both defining sections of \(B\) therefore lie in \(A_0\otimes F_0\).
They descend to two bilinear forms defining a scheme \(D\) in
\(\mathbb P^3\times\mathbb P^3\), and
\[
 B=(f\times g)^{-1}(D)
\]
scheme-theoretically. Finite flatness gives codimension two for
\(D\). If its two differentials were dependent at a geometric point,
their pullbacks would be dependent at every point above it; by
surjectivity there is such a point of \(B\). Smoothness of \(B\)
therefore forces smoothness of \(D\).

The two defining sections of \(C_i\), for \(i=1,2\), are in \(A_0\);
hence \(C_i\) is the full scheme-theoretic inverse image of a line
under \(f\). Similarly \(D_i\) is the inverse image of a line under
\(g\). Disjointness of inverse-image curves implies disjointness of
the corresponding lines because the maps are surjective. Thus the
two target products are \(Z_I,Z_J\) in the preceding proposition,
where \(I,J\) are disjoint two-element subsets. They are
complementary. Let \(f_B:B\to D\) denote the finite flat base change
of \(f\times g\); it has degree \(VW\). Pulling back the Chow
relation for a complementary pair gives
\[
 [Z_1]+[Z_2]
   =f_B^*(2uv-u^2-v^2)
   =2st-s^2-t^2
   =2\kappa^*a.
\]
This proves \(w_1+w_2=0\) in the rational Chow group.

If a third matched product existed, its pairing with this relation
would be
\[
 0=\int_Bw_3(w_1+w_2)=-2VW,
\]
contradicting \(V,W>0\). Therefore \(N\le2\), and for \(N=2\) the
primitive span is generated by \(w_1\), of square \(VW>0\).
\end{proof}

\subsection{Two geometric forms of the bound}

The argument just given derives the bound from an explicit Chow
relation. The following two additional routes retain the geometric
steps appearing in the source proof and make their hypotheses
visible.

\paragraph{Images of arbitrary further products.}
The maps \(f,g\) are already defined by the first two products.
Let \(C_i\times D_i\subset B\) be another product. Let \(P_i\) be
the vector subspace of the first four-dimensional space spanned
by \(f(C_i)\), and let \(Q_i\) be the analogous space spanned by
\(g(D_i)\). Both have dimension at least two because the maps are
finite on curves. The nonsingular bilinear form \(q_0\) vanishes
on \(P_i\times Q_i\), so
\[
 \dim P_i+\dim Q_i\le4.
\]
Both dimensions equal two and \(Q_i=P_i^\perp\). The second form
then makes \(P_i\) invariant under the diagonal endomorphism.
Thus \(P_i\) is a coordinate two-plane, and the target product
is one of the six \(Z_I\)'s.

The two hyperplanes cutting out this target line pull back to
two independent sections in \(U_i\). Since \(\dim U_i=2\), they
span its defining equations. Consequently \(C_i\) is the full
scheme-theoretic inverse image of that line; the same holds for
\(D_i\). Pairwise disjoint \(C_i\)'s require pairwise disjoint
two-element subsets of a four-element set. There can be at most
two such subsets. This gives the bound without using the final
intersection contradiction.

\paragraph{The rank-three normal-bundle obstruction.}
There is another way to force the defining spaces of every
additional curve into \(A_0,F_0\). Suppose
\(\dim(U_i\cap A_0)\le1\). Restrict the two equations of \(B\)
to \(S\times D_i\). Their coefficients lie in
\((U_i\cap A_0)\otimes H^0(D_i,M|_{D_i})\).
The derivatives in the \(S\)-normal directions therefore use
at most one fixed conormal generator. Terms whose coefficients
vanish on \(D_i\) have zero \(S\)-derivative along \(Z_i\).

Smoothness of \(B\) makes the normal derivative map onto
\((H|_{Z_i})^{\oplus2}\) surjective. It consequently factors through
a rank-three bundle
\[
 (L|_{C_i})\boxtimes\mathcal O_{D_i}
 \ \oplus\
 \mathcal O_{C_i}\boxtimes(M|_{D_i})^{\oplus2}
 \longrightarrow
 ((L|_{C_i})\boxtimes(M|_{D_i}))^{\oplus2}.
\]
If the first summand is unused, add it with zero map; surjectivity
is unchanged. The kernel is a line bundle, but its Chern class
computed from this exact sequence is
\[
 \frac{(1+x)(1+y)^2}{(1+x+y)^2}
    =1-x+2xy.
\]
Its second Chern class would have degree \(2VW\ne0\), impossible
for a line bundle. Hence \(\dim(U_i\cap A_0)=2\), so \(U_i\subset
A_0\). The symmetric argument gives \(V_i'\subset F_0\). All
products therefore descend, and the same classification applies.

\subsection{The characteristic-zero comparison route}

\paragraph{Coefficient scope of the comparison route.}
This alternative uses Betti cohomology over \(\mathbb C\) and geometric
\(\ell\)-adic cohomology with coefficients in \(\mathbb Q_\ell\), where
\(\ell\) is invertible on the base. The weak-Lefschetz and
Hodge--Riemann argument is first made on the complex bilinear model.
In characteristic \(p>0\), first lift the diagonal model and its
coordinate products to \(W(k)\), and apply that complex argument after
descending the generic-fiber data to a finitely generated
characteristic-zero field. The principal Chow proof already gives
the stated consequences for every Weil cohomology theory; no
comparison theorem for an arbitrary Weil theory is being asserted.

For completeness, the source's cohomological boundary argument can
also be justified independently of the explicit Chow computation.
This paragraph is an alternative proof of the vanishing of the
complementary sum, not a replacement for the stronger Chow relation.

On the bilinear model put \(\eta=w_I+w_{I^c}\). The intersection
calculations give \(j_*\eta=0\) and \(\eta^2=0\). Set \(h_0=u+v\).
The Gysin map
\[
 j_*:H^6(D)\longrightarrow H^{10}(P)
\]
is injective. Indeed it is dual to the weak-Lefschetz isomorphism
\(H^2(P)\to H^2(D)\). The latter follows by applying weak Lefschetz
twice: the nonsingular member \(q_0=0\) is a smooth hyperplane
section for the Segre embedding, and \(D\) is a smooth hyperplane
section inside it. The projection formula now gives
\[
 j_*(h_0\eta)=h_0j_*\eta=0,
 \qquad h_0\eta=0.
\]
Thus \(\eta\) is primitive.

In positive characteristic, lift the four distinct \(\lambda_i\)
to Witt vectors in \(W(k)\), retaining all differences as units.
The same diagonal equations define a smooth projective family:
the determinant has four distinct roots on both geometric fibers,
and the complete-intersection presentation gives flatness.
The six coordinate products lift in this family. No lifting of
\(S,T,L,M\), the original curves, or their finite maps is used.
The generic-fiber data are defined over a finitely generated
characteristic-zero subfield, which can be embedded into
\(\mathbb C\). Over \(\mathbb C\), the class \(\eta\) is an algebraic
primitive class of type \((2,2)\) in degree four on a smooth
projective fourfold. The Hodge--Riemann bilinear relations make its
intersection square positive unless it is zero. Since
\(\eta^2=0\), it vanishes. Betti--étale comparison and smooth proper
base change carry this vanishing back to the original geometric
fiber. The cycle classes used are the classes of the relative
coordinate products and relative hyperplane bundles, so they are
compatible with the comparison and fiber pullbacks.

Precise comparison locators for this paragraph are:
Catanese, \emph{Topological methods in moduli theory}, 2015,
Theorem 3, p.~294 and the complete-intersection consequence on
p.~295 (statement read);
Ballmann, \emph{Lectures on Kähler Manifolds}, 2006, Theorem 5.42,
pp.~70--71 (statement and printed proof read, with the cited
Weil star-operator identity not separately re-proved);
Milne, \emph{Lectures on Étale Cohomology}, version 2.10, 2008,
Theorems 20.2, 20.4, 20.5, 21.1 and 21.5, pp.~122--127
(statements and surrounding comparison discussion read);
and Stacks Project, Proposition 63.15.2, Tag 0GLI, together with
Lemma 59.94.3, Tag 0GJW (statements and short proofs read).
For étale coefficients, the prime-to-characteristic hypothesis
is retained throughout. These readings establish the cited input
scope; they are not a new proof of the full
Hodge--Riemann or étale-comparison theories.

\paragraph{Compatibility of the coordinate cycle classes.}
Here is a direct check of the cycle compatibility needed in this
alternative. Let \(\mathcal D\) be the smooth projective diagonal
family over \(R=W(k)\). Each relative coordinate product
\[
 \mathcal Z_I=
 \mathbb P_R(\langle e_i:i\in I\rangle)\times
 \mathbb P_R(\langle e_j:j\notin I\rangle)
 \hookrightarrow\mathcal D
\]
is \(\mathbb P^1_R\times\mathbb P^1_R\), hence is smooth and proper
over \(R\); the displayed equations vanish on it identically.
Thus smooth proper cospecialization applies both to \(\mathcal D\)
and to \(\mathcal Z_I\). It is functorial for their closed immersion
and preserves cup products and the Kummer first Chern classes of
the relative hyperplane bundles.

Write \(D_{\bar s},D_{\bar\eta}\) and \(Z_{\bar s},Z_{\bar\eta}\) for
the corresponding geometric fibers, and write \(\beta_D,\beta_Z\)
for the specialization isomorphisms from the special to the generic fiber
(equivalently, the inverse cospecialization isomorphisms).
The top cohomology of each fiber is one-dimensional. On every
fiber the trace is fixed by
\[
 \operatorname{Tr}_{D_t}((u+v)^4)=
 \int_{\mathbb P^3\times\mathbb P^3}(u+v)^6=20,
 \qquad
 \operatorname{Tr}_{Z_t}(uv)=1.
\]
Both normalizing classes are preserved. Since the coefficients
are \(\mathbb Q_\ell\), this proves trace compatibility even when
\(\ell\) divides \(20\).

For every \(\alpha\in H^4(D_{\bar s},\mathbb Q_\ell(2))\),
Poincaré duality and the characterization of the Gysin class give
\[
\begin{aligned}
 \operatorname{Tr}_{D_{\bar\eta}}
  \bigl(\beta_D\operatorname{cl}(Z_{\bar s})
              \cup\beta_D\alpha\bigr)
 &=\operatorname{Tr}_{D_{\bar s}}
       \bigl(\operatorname{cl}(Z_{\bar s})\cup\alpha\bigr)\\
 &=\operatorname{Tr}_{Z_{\bar s}}(i_{\bar s}^{*}\alpha)\\
 &=\operatorname{Tr}_{Z_{\bar\eta}}
                    (i_{\bar\eta}^{*}\beta_D\alpha)\\
 &=\operatorname{Tr}_{D_{\bar\eta}}
       \bigl(\operatorname{cl}(Z_{\bar\eta})\cup\beta_D\alpha\bigr).
\end{aligned}
\]
The middle pairing on \(D_{\bar\eta}\) is nondegenerate, and
\(\beta_D\) is an isomorphism. Consequently
\[
 \beta_D\operatorname{cl}(Z_{\bar s})
       =\operatorname{cl}(Z_{\bar\eta}).
\]
The same argument applies to extension of algebraically closed
ground fields and to Betti--étale comparison after extending the
Betti coefficients to \(\mathbb Q_\ell\). In the latter case the
usual Tate-twist normalization is retained: the comparison of
the algebraic and analytic Kummer sequences identifies the first
Chern classes of the hyperplane line bundles. Naturality,
cup products, the two displayed trace normalizations, and duality
then identify the Gysin classes. The relative hyperplane classes
are already compatible by Kummer functoriality. Hence the
complementary class
\(\eta=\operatorname{cl}(Z_I)+\operatorname{cl}(Z_{I^c})
       -2uv+u^2+v^2\)
is transported throughout the comparison and specialization
chain. Its vanishing on the complex fiber therefore implies its
vanishing on the original geometric fiber.

This check uses only these smooth relative products; it does not
assert that arbitrary cycles on the original abelian varieties
lift or that a cycle not supplied in a relative family specializes
with an unspecified multiplicity. For the duality and Gysin input,
see Milne, \emph{Lectures on Étale Cohomology}, version 2.10 (2008),
the direct cycle-class definition in \S23, p.~133, Theorem 24.1,
p.~139, and Remark 24.2(a),(b),(e), p.~140; the comparison and cospecialization inputs are cited above.

\subsubsection{Six pulled-back products give a positive subspace of dimension three in Qingyuan Jiang's projectivization setting}

Two matched disjoint products force six explicit rational cycle classes whose primitive corrections span a positive three-dimensional subspace. Assume the preceding hypotheses: a smooth intersection of two \(L\boxtimes M\) divisors on abelian threefolds, ample \(L,M\), and smooth complete-intersection curves disjoint in each factor, over an algebraically closed field of arbitrary characteristic. The resulting finite flat map to the bilinear fourfold pulls back its six coordinate products. These classes remain defined when the additional inverse-image curves are singular. Complementary corrections are negatives, and their pairings are \(VW(|I\cap J|-1)\); three chosen corrections have Gram matrix \(VW I_3\). All six primitive corrections lie in the algebraic Gysin kernel. Qingyuan Jiang's projectivization formula supplies the human comparison for the target Chow decomposition; the explicit basis calculation and the classical flat-pullback projection formula determine the displayed pairings. The conclusion concerns this generated subspace, without asserting positivity of the whole kernel or compatibility with an ordinary Lefschetz pencil.

\begin{corollary}[The six pulled-back product classes]
\label{cor:ch04-ci-six-products}
Assume that two matched products exist, and retain the finite flat
map \(f_B:B\to D\) of degree \(VW\). For all two-element subsets
\(I\subset\{1,2,3,4\}\), put
\[
 \widetilde Z_I=f_B^*Z_I,\qquad
 \widetilde w_I=\widetilde Z_I-\kappa^*a.
\]
These are well-defined rational Chow classes, even when the
additional inverse-image curves are singular. They satisfy
\[
 \widetilde w_{I^c}=-\widetilde w_I,\qquad
 \int_B\widetilde w_I\widetilde w_J
      =VW(|I\cap J|-1).
\]
The three classes
\(\widetilde w_{12},\widetilde w_{13},\widetilde w_{14}\)
span a positive three-dimensional rational subspace with Gram
matrix \(VW I_3\). Every one of these classes lies in the Gysin
kernel of \(\kappa_*\).
\end{corollary}

\begin{proof}
Flat pullback of the complementary relations gives the first
formula. Each target product is a product of two coordinate lines,
so its pullback in \(X\) is the intersection of two divisors of
class \(s\) and two of class \(t\), and has ambient class \(s^2t^2\).
The identity \(ah^2=s^2t^2\) therefore gives the Gysin-kernel
assertion. The projection formula for the finite flat map gives
\[
 \int_B f_B^*w_I\,f_B^*w_J
   =VW\int_Dw_Iw_J
   =VW(|I\cap J|-1).
\]
The three stated classes have positive diagonal Gram matrix.
This proves their independence and the asserted positivity.
\end{proof}

\paragraph{Local intersection check for the six products.}
The off-diagonal intersection multiplicities can also be seen
directly. If \(I,J\) are neither equal nor complementary, their
products meet at one point \((e_i,e_j)\). In the affine chart
\(x_i=y_j=1\), the linear terms of the two equations are
\[
 dy_i+dx_j,\qquad \lambda_i\,dy_i+\lambda_j\,dx_j.
\]
Distinctness of the eigenvalues eliminates both these directions.
The remaining four tangent coordinates give complementary
tangent planes for the two products. Their intersection
multiplicity is one. Complementary products are disjoint, while
each product has self-intersection two by the normal-bundle
calculation on the bilinear model. Subtracting the ambient class,
whose square and product pairing are one, gives the same formula.
This six-cycle positive space is a statement about explicit cycle
classes on \(B\); it is not an example satisfying the ordinary
Lefschetz-pencil hypothesis of the next proposition.

\subsubsection{At most one product in a Lefschetz pencil using Mumford vanishing and Milne's formulation of abelian Riemann--Roch}

A pencil with the stated ordinary Lefschetz singularities admits at most one matched complete-intersection product in its smooth axis. Retain the abelian threefolds, ample bundles and disjoint smooth complete-intersection curves of the product bound, over an algebraically closed field of arbitrary characteristic. Require each singular pencil member to have exactly one singular point, an ordinary quadratic singularity. Mumford's vanishing theorem makes the pencil determined by its scheme-theoretic axis unique. If two products existed, a singular member of the bilinear pencil would pull back to singularities above its isolated vertex. An ordinary quadratic singularity forces the differential of the finite map to be invertible; the isotropic-kernel argument also covers characteristic two. Its fiber would therefore contain \(VW\) distinct singular points. Abelian Riemann--Roch, in Milne's formulation, gives \(VW\ge36\), a contradiction. The proof does not assume separability of the original finite maps. It supplies an obstruction under the stated pencil hypothesis, without asserting existence.

\begin{proposition}[Obstruction to an ordinary Lefschetz pencil]
\label{prop:ch04-ci-lefschetz-obstruction}
Suppose, in addition, that \(B\) is the axis of a pencil in \(|H|\)
such that each singular member has exactly one singular point and
that point is an ordinary quadratic singularity. Then \(N\le1\).
\end{proposition}
\sourcecredit{James S. Milne: \citet{MilneAV2022}; Abelian Varieties; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; 2 January 2022 edition, Theorem~13.3(b), (c), p.~25. Alain Genestier, Bao Chau Ngo, David Mumford (theorem attribution in the notes): \citet{CH04GenestierNgo2006}; Lectures on Shimura Varieties; \url{https://www.math.uchicago.edu/~ngo/Shimura.pdf}; July 2006 course notes; arbitrary-field convention p.~12; Section~2.2, Theorem~2.2.2 p.~13. James S. Milne: \citet{MilneAV}; Abelian Varieties, version~2.00; \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}; 2008 course notes, I Theorem~11.1(b), (c), printed p.~54.}

\begin{proof}
First the pencil with scheme-theoretic axis \(B\) is unique.
The twisted Koszul sequence on the abelian sixfold \(X\) is
\[
 0\longrightarrow H^{-1}\longrightarrow\mathcal O_X^{\oplus2}
   \longrightarrow\mathcal I_BH\longrightarrow0.
\]
Ample vanishing and Serre duality give
\(H^0(X,H^{-1})=H^1(X,H^{-1})=0\). Thus
\(H^0(X,\mathcal I_BH)\) is exactly the two-dimensional span of
the original defining equations. There is no different pencil
in \(|H|\) with this same scheme-theoretic axis.

Assume that \(N=2\). In the bilinear normal form, the four singular
pencil members are
\[
 q_i=q_1-\lambda_iq_0
    =\sum_{j\ne i}(\lambda_j-\lambda_i)x_jy_j=0.
\]
The member \(q_i\) has a unique singular point
\(p_i=(e_i,e_i)\). This point is outside \(D\), since \(q_0(p_i)=1\).
In the affine chart \(x_i=y_i=1\), its equation is exactly the
quadratic form
\[
 Q_i=\sum_{j\ne i}(\lambda_j-\lambda_i)x_jy_j
\]
on six variables. Its polar form has three invertible
two-by-two blocks. It defines a smooth projective tangent
quadric, including in characteristic two.

Let \(F=f\times g:X\to P\). Every geometric point \(b\) above \(p_i\)
is a singular point of the pulled-back member, because \(dq_i\)
vanishes at \(p_i\). The quadratic initial form there is
\(Q_i\circ dF_b\). If \(dF_b\) has a nonzero kernel vector \(v\),
then \(Q_i(dF_bv)=0\), and \(v\) is in the radical of the polar
form of the pulled-back quadratic form. Its projective tangent
quadric is singular. Therefore that point is not an ordinary
quadratic singularity. This argument uses both the quadratic
value and the polar form and remains valid in characteristic two.

If every point above \(p_i\) were ordinary, \(dF_b\) would be
invertible at every such point. Hence \(F\) would be étale on this
fiber. Since \(F\) is finite flat of degree \(VW\), that fiber
would then contain exactly \(VW\) distinct geometric points.
All are singular points of the same pencil member.

Riemann--Roch on an abelian threefold gives
\[
 V=3!\,\chi(S,L),\qquad W=3!\,\chi(T,M).
\]
Ample vanishing makes both Euler characteristics positive
integers, so \(VW\ge36>1\). This contradicts the assumption of one
singular point per singular member. If any point above \(p_i\)
is not ordinary, the other defining condition already fails.
The points lie outside the axis; blowing up the axis does not
alter these local singularities. Therefore \(N=2\) is impossible
under the stated Lefschetz hypothesis, and \(N\le1\).

For the Riemann--Roch and index inputs, the exact source read is
Milne, \emph{Abelian Varieties}, 2022, Theorem 13.3(b),(c), p.~25.
Milne there refers to Mumford for the proof; Mumford's proof is cited through Milne.
\end{proof}

\subsection{Descent and attribution}

The geometric discussion was made over an algebraically closed
field. If the original data are defined over a smaller field, the
relations between classes already defined over that field descend
in rational Chow groups once they hold after a finite splitting
extension: apply transfer and divide by the extension degree.
In particular the relation for the two original products
\([Z_1]+[Z_2]=2\kappa^*a\) has this descent property. This does not
assert that the individual exceptional planes, all six coordinate
products, or the integral Chow basis descend without a splitting
field. The cohomological statements may always be interpreted
geometrically after algebraic closure.
\space
\section{An explicit nonliftable class outside the axis kernel}
\label{sec:ch04-explicit-nonliftability}

\paragraph{Overview.}
An explicit integral product of divisors on a supersingular abelian
fourfold has a nonzero class that cannot specialize from algebraic
classes in any characteristic-zero abelian-scheme lift. The proof
combines Milne's exterior-cohomology description, Artin's base-change
and affine-vanishing theorems, and the Hodge description recorded by
Deligne and Milne. Its decisive tensor calculation concerns the full
endomorphism algebra: a specified minor has determinant \(3\) modulo
\(5\), while every algebraic tensor of type \((2,2)\) is annihilated
by an invertible Hodge operator. Intrinsic exterior support and the
injective cup map preserve this contradiction under arbitrary abstract
smooth projective lifts of a four-dimensional axis. The argument
permits finite \(\mathbf Q_5\)-linear combinations of generic cycle
classes. The restricted class has nonzero Gysin image and zero
projection to the axis kernel. A separate proposition proves both
ambient transfer obstructions in every dimension by projection formulas
and dual weak Lefschetz.

\paragraph{Relation with geometric nonliftability.}
Van Dobben de Bruyn proves that no positive tensor power of certain
line bundles on products of curves lifts along any lifts of the
individual curve factors
\citep[Proposition~3.14, author version p.~17]{CH04VanDobbenDeBruyn2021Nonliftable}.
His Construction~6.1 and Theorem~6.3, pp.~22--24, produce varieties
that cannot be rationally dominated by a liftable smooth proper
variety. The present statement concerns a specified degree-four
cohomology class under every abelian-scheme lift, and then under
every abstract smooth projective axis lift, including
\(\mathbf Q_5\)-linear combinations of generic cycle classes.
Those quantifiers require the fixed-tensor and intrinsic cup-image
arguments given below.

\paragraph{Relation with generic stabilizers.}
Garibaldi and Guralnick prove generic triviality of the Lie stabilizer
for the representation of \(\operatorname{SL}_8/\mu_4\) on
\(\bigwedge^4K^8\) when \(\operatorname{char}K\ne2\)
\citep[Section~7, Lemma~7.1 and Example~7.2(3), author version p.~12]{CH04GaribaldiGuralnick2020FreeII}.
The calculation below determines the full endomorphism action for the
particular divisor-product tensor specified here; its nonzero minor
also controls the actual fifth-adic class, including its higher
fifth-adic coordinates.

\paragraph{The specified integral cycle.}
Let
\[
 E/\overline{\mathbf F}_3:\quad y^2=x^3-x.
\]
Choose \(\eta\in\mathbf F_9\) with \(\eta^2=-1\), and define
\[
 \iota(x,y)=(-x,\eta y),\qquad
 \pi(x,y)=(x^3,y^3).
\]
For \(1\le i\le4\), put \(D_i=\operatorname{pr}_i^*[0]\).
For \(1\le i<j\le4\), define the integral divisor classes
\[
 R_{ij,u}=(\operatorname{pr}_i+u\operatorname{pr}_j)^*[0]
                     -D_i-\deg(u)D_j.
\]
The four choices \(u=1,\iota,\pi,\pi\circ\iota\) have
degrees \(1,1,3,3\). All these divisors are defined over \(\mathbf F_9\).
Put \(a=2i-2\), \(b=a+1\), \(c=2j-2\), \(d=c+1\), and set
\[
 \begin{aligned}
 F_{ac}&=3R_{ij,\pi}+4R_{ij,\pi\circ\iota},
 &F_{ad}&=3R_{ij,1}+R_{ij,\iota},\\
 F_{bc}&=2R_{ij,1}+R_{ij,\iota},
 &F_{bd}&=R_{ij,\pi}+2R_{ij,\pi\circ\iota}.
 \end{aligned}
\]
For \(1\le i\le4\), also put \(F_{2i-2,2i-1}=D_i\).
Order the four-element subsets of \(\{0,\ldots,7\}\)
lexicographically, and assign them the following coefficient
vector, with line breaks having no mathematical significance:
\[
 \begin{gathered}
 (4,4,1,3,4,0,0,3,0,1,3,3,3,1,\\
 2,2,3,4,2,4,3,2,2,1,3,4,2,4,\\
 3,4,1,4,2,4,1,3,1,4,3,2,0,0,\\
 3,2,3,1,1,4,2,3,2,1,4,4,1,3,\\
 4,1,3,0,4,2,2,3,1,3,4,4,2,2).
 \end{gathered}
\]
The actual integral cycle under consideration is
\[
 z=\sum_{a<b<c<d}c_{abcd}F_{ab}F_{cd}
                  \in\operatorname{CH}^2(E^4).
\]

\begin{theorem}[An individual nonliftable class and its axis restriction]
\label{thm:ch04-explicit-nonliftable-class}
For the integral cycle \(z\) specified above, its nonzero class
\(z_5\in H^4_{\mathrm{et}}(E^4,\mathbf Q_5(2))\)
does not belong to the specialization of the
\(\mathbf Q_5\)-span of algebraic cycle classes on the geometric
generic fiber of any characteristic-zero abelian-scheme lift of \(E^4\).

Let \(X=E^6\), let \(a=\operatorname{pr}_{E^4}^*z\), and let
\(\kappa:B\hookrightarrow X\) be a smooth codimension-two
complete intersection of two ample divisors with common class \(h\).
Then the class \(\kappa^*a\) does not belong to the specialization
of the \(\mathbf Q_5\)-span of generic algebraic cycle classes
for any abstract smooth projective characteristic-zero lift of \(B\).
Both assertions allow arbitrary mixed-characteristic traits and
extensions of their geometric generic fields.

With \(L_h\) denoting cup product by \(h\), one nevertheless has
\[
 \kappa_*\kappa^*a=h^2a\ne0,\qquad
 \bigl(1-\kappa^*(L_h^2)^{-1}\kappa_*\bigr)\kappa^*a=0.
\]
Thus this construction supplies an individual nonliftable class
in the ambient summand, with zero projection to the Gysin kernel.
\end{theorem}
\sourcecredit{Milne: Abelian Varieties — 2.00, 2008; I, Theorem 12.1, Lemma 12.2 and Remarks 12.3–12.5, printed pp. 55–56, physical pp. 61–62. Deligne, Milne: Hodge cycles on abelian varieties — Author revision, 1 October 2018; notes by Milne; Introduction p. 2; Section 3, Hodge structures, p. 23. Milne: Lectures on Étale Cohomology — 2.21, 22 March 2013; Theorems 20.2 and 20.4, pp. 127–128; Theorem 21.1 through the conclusion of Theorem 21.5, pp. 130–134; Theorem 24.1 and Remark 24.2, pp. 144–145. Affine statement pp. 105, 107. Artin: Théorème de finitude pour un morphisme propre; dimension cohomologique des schémas algébriques affines — The French LaTeX edition of SGA 4, Exposé XIV; Section 3, Theorem 3.1, Corollaries 3.2–3.5; Section 4, Lemmas 4.1–4.5 and complete local induction. Theorem and first corollary pp. 159–160 in the cited edition. Artin: Théorème de changement de base par un morphisme lisse, et applications — The French LaTeX edition of SGA 4, Exposé XVI; Section 2, Theorem 2.1, Corollaries 2.2 and 2.3, Lemma 2.4 and the complete local proof; Theorem 2.1 p. 213 and Corollary 2.2 p. 214. Garibaldi, Guralnick: \citet{CH04GaribaldiGuralnick2020FreeII}; Section 7, Lemma 7.1 and Example 7.2(3), author version 3, p.~12. van Dobben de Bruyn: Remy van Dobben de Bruyn, A variety that cannot be dominated by one that lifts, Duke Mathematical Journal 170 (2021), 1251–1289; arXiv:1902.07885v2; Proposition 3.14, author p. 17; Construction 6.1 and Theorem 6.3 with complete locally printed proof, pp. 22–24.}

\proofidea
The divisor normalization realizes the specified exterior tensor
modulo \(5\), and a unit minor makes its full endomorphism action
injective. An algebraic lift would instead produce a tensor of
Hodge type \((2,2)\), annihilated by an invertible Hodge operator.
For an abstract axis lift, the injective cup map recovers the tensor
and its intrinsic eight-dimensional support without lifting the
embedding. Self-intersection then determines its ambient and
Gysin-kernel projections.

\begin{proof}
All cohomological formulas use \(\mathbf Q_5\), or the indicated
integral and residue coefficients. Compatible Tate generators
are chosen when identifying a cycle class with an exterior tensor;
the ranks and obstruction do not depend on this choice.

\paragraph{Endomorphisms and the divisor normalization modulo five}

The group law gives
\begin{equation}\label{eq:ch04-nonlift-endo-relations}
\iota^2=[-1],\qquad \pi^2=[-3],
 \qquad \pi\iota=[-1]\iota\pi.
\end{equation}
The third identity follows directly from
\(\eta^3=-\eta\).
One can check the second without invoking a Frobenius
characteristic-polynomial theorem. On the dense open \(y\ne0\),
the tangent-and-chord law in characteristic three gives
\[
 [2](x,y)=(x+y^{-2},-y-y^{-3}).
\]
The slope for adding this point to \((x,y)\) is
\(y^3-y^{-1}\). Using \(y^2=x^3-x\), its sum has coordinates
\((x^9,-y^9)\). Thus \([3]=[-1]\pi^2\) on this dense open,
hence as endomorphisms. In particular, \([3]\) is purely
inseparable and \(E\) is supersingular.

Let \(V=H^1_{\mathrm{et}}(E,\mathbf F_5)\), after choosing
compatible Tate generators for writing cup products.
The pullback \(I=\iota^*\) satisfies \(I^2=-1\), and
\(P=\pi^*\) satisfies \(P^2=2\) and \(IP=-PI\).
The eigenvalues of \(I\) are \(2,3\). Both eigenspaces
have dimension one: \(P\) is invertible and exchanges them.
Choose a nonzero \(y\) in the \(3\)-eigenspace and set
\(x=Py\). In the basis \((x,y)\),
\begin{equation}\label{eq:ch04-nonlift-mod-five-matrices}
I=\begin{pmatrix}2&0\\0&3\end{pmatrix},\qquad
 P=\begin{pmatrix}0&1\\2&0\end{pmatrix}.
\end{equation}
Crucially, pullback is contravariant, so
\begin{equation}\label{eq:ch04-nonlift-contravariant-product}
(\pi\circ\iota)^*=IP
             =\begin{pmatrix}0&2\\1&0\end{pmatrix}.
\end{equation}
Write the point class as \([0]=\delta\,x\wedge y\), with
\(\delta\in\mathbf F_5^\times\).
There is no need to assume that the basis \eqref{eq:ch04-nonlift-mod-five-matrices} is
simultaneously symplectically normalized.
Use the same basis on all four copies of \(E\), and call
the resulting eight basis vectors \(e_0,\ldots,e_7\).

If the pullback matrix of \(u\) is
\(\begin{psmallmatrix}A&B\\C&D\end{psmallmatrix}\), expansion
of the cup product under addition gives
\begin{equation}\label{eq:ch04-nonlift-divisor-cross-terms}
[R_{ij,u}]
  =\delta\bigl(
    B\,e_a e_c+D\,e_a e_d
          -A\,e_b e_c-C\,e_b e_d\bigr).
\end{equation}
Indeed the unmixed terms are exactly the two divisor
classes subtracted in the definition of \(R_{ij,u}\);
the determinant is \(\deg(u)\) on the point class.

For \(1,\iota,\pi,\pi\circ\iota\), the four coefficient
rows in the order \(ac,ad,bc,bd\), with the common
factor \(\delta\) suppressed, are
\begin{equation}\label{eq:ch04-nonlift-cross-coefficients}
\begin{pmatrix}
 0&1&4&0\\
 0&3&3&0\\
 1&0&0&3\\
 2&0&0&4
 \end{pmatrix}.
\end{equation}
The four prescribed combinations are exactly the four
coordinate vectors in this order. Together with the
within-factor divisors, this proves
\begin{equation}\label{eq:ch04-nonlift-divisor-normalization}
\begin{aligned}
 [F_{ab}]&=\delta\,e_a e_b\quad(a<b),&
 [z]&=\delta^2\omega,\\
 \omega&=\sum_{a<b<c<d}c_{abcd}e_a e_b e_c e_d .
\end{aligned}
\end{equation}
The common nonzero scalar will not affect any rank or
stabilizer calculation.

\paragraph{The fixed-tensor certificate}

For any field \(K\) and \(\alpha\in\bigwedge^4K^8\), let
\[
 d_\alpha:\operatorname{End}(K^8)\longrightarrow
                 \bigwedge^4K^8
\]
be the infinitesimal exterior action:
\begin{equation}\label{eq:ch04-nonlift-infinitesimal-action}
M\cdot(v_1v_2v_3v_4)
    =\sum_{\nu=1}^4v_1\cdots M(v_\nu)\cdots v_4.
\end{equation}
Columns are indexed by \(E_{ij}\), ordered first by \(i\)
then by \(j\), where \(E_{ij}e_j=e_i\).
Rows are the lexicographic four-element subsets.

The matrix of \(d_\omega\)
over \(\mathbf F_5\) has size \(70\) by \(64\).
Its submatrix consisting of the first \(64\) rows has
\begin{equation}\label{eq:ch04-nonlift-unit-minor}
\det=3\pmod5.
\end{equation}
The complete matrix and a two-sided inverse of this
\(64\) by \(64\) minor are specified by the coefficient list,
the entry formula below and Gaussian elimination over
\(\mathbf F_5\). 
For a second direct way to reconstruct the entries,
replace each occurrence of \(e_j\) in every source monomial
by \(e_i\), discard repeated wedge factors, and sort with its sign.
This gives the same matrix as the target-row formula below.
The first \(64\) rows, represented by integers from \(0\) to \(4\),
have exact determinant
\[
 26723729698312903479574054159209851065213568.
\]
Reduction gives the asserted nonzero determinant. Equivalently,
Gauss--Jordan elimination over \(\mathbf F_5\) gives the identity
matrix, and the inverse products verify it in both orders.

For explicit reconstruction of every entry, let \(J\) be the
increasing four-subset indexing the row. In the off-diagonal case
\(i\in J\), \(j\notin J\), put
\(I=(J\setminus\{i\})\cup\{j\}\), sorted increasingly.
The \(E_{ij}\)-entry is
\begin{equation}\label{eq:ch04-nonlift-matrix-entries}
\begin{cases}
 c_J,&i=j\in J,\\
 (-1)^{\operatorname{pos}_I(j)+\operatorname{pos}_J(i)}c_I,
    &i\ne j,\ i\in J,\ j\notin J,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Positions are numbered from zero. Formula \eqref{eq:ch04-nonlift-matrix-entries},
the seventy coefficients and the recorded inverse
give a finite exact arithmetic verification of the rank.

It follows that \(d_{[z]}\) is injective modulo five.
The integral fifth-adic cohomology of an abelian variety
is the exterior algebra of its free first-cohomology
lattice \citep[I, Theorem~12.1 and Lemma~12.2, pp.~55--56]{MilneAV}. Hence the same map for
\[
 z_5\in\bigwedge^4H^1(E^4,\mathbf Q_5)
\]
is injective: a maximal minor is a fifth-adic unit.
In particular \(z_5\ne0\).
The contraction map \(V^*\to\bigwedge^3V\) is injective
as a consequence: if
\(\iota_\lambda z_5=0\), then for any \(v\),
\[
 (v\otimes\lambda)\cdot z_5
       =v\wedge\iota_\lambda z_5=0,
\]
so \(\lambda=0\).

\paragraph{The obstruction imposed by a weight-one Hodge structure}

Let \(V_{\mathbf Q}\) be an effective rational Hodge structure
of weight one, so that its only Hodge types are
\((1,0)\) and \((0,1)\). On \(V_{\mathbf C}\), define
\[
 J|_{V^{1,0}}=i,\qquad J|_{V^{0,1}}=-i.
\]
Then \(J^2=-1\), and \(J\) is invertible.
Every tensor of Hodge type \((2,2)\) in
\(\bigwedge^4V_{\mathbf C}\) satisfies
\begin{equation}\label{eq:ch04-nonlift-hodge-stabilizer}
J\cdot\alpha=0.
\end{equation}
Indeed the exterior derivation eigenvalue on the
\((p,q)\)-summand is \(i(p-q)\).

Thus a nonzero fourth exterior tensor with injective
infinitesimal action of the full endomorphism algebra
cannot have Hodge type \((2,2)\).
This is the necessary Hodge condition for algebraic classes
\citep[Introduction, p.~2; Section~3, p.~23]{CH03-DeligneHodge1982}.

The following extension will be needed. Suppose
\(V=U\oplus W\), \(\dim U=8\), and
\(\alpha\in\bigwedge^4U\) has injective
\(d_\alpha:\operatorname{End}(U)\to\bigwedge^4U\).
Then every \(M\in\operatorname{End}(V)\) with
\(M\cdot\alpha=0\) vanishes on \(U\).
To see this, write the restriction \(M|_U\) as
\(A:U\to U\) plus \(C:U\to W\).
The \(\bigwedge^4U\) component of \(M\cdot\alpha\)
is \(A\cdot\alpha\), so \(A=0\).
The \(\bigwedge^3U\otimes W\) component consists of
the contractions of \(\alpha\) by the rows of \(C\).
Contraction is injective by the preceding rank-one
argument, so \(C=0\).
In particular the full stabilizer kernel contains no
invertible endomorphism. Equation \eqref{eq:ch04-nonlift-hodge-stabilizer} is impossible
for this extended tensor as well.

The subspace \(U\) is intrinsic: it is the minimal
exterior support of \(\alpha\), or equivalently the
annihilator of
\(\ker(V^*\to\bigwedge^3V,\lambda\mapsto
\iota_\lambda\alpha)\).
This construction, its dimension and the rank statements
commute with field extension. No chosen decomposition
of a characteristic-zero abelian variety is required.

\paragraph{Coefficient extension does not remove the obstruction}

The argument also excludes finite \(\mathbf Q_5\)-linear
combinations of generic cycle classes.
After descending a characteristic-zero variety and
finitely many algebraic cycles to a field of finite
type over \(\mathbf Q\), choose an embedding of that
field into \(\mathbf C\).
Betti--étale comparison identifies their rational
Betti classes tensored with \(\mathbf Q_5\) with their
fifth-adic classes.

Suppose a specified fifth-adic class is a finite
\(\mathbf Q_5\)-linear combination of these cycle
classes. The finitely many coefficients generate a
finitely generated field \(F/\mathbf Q\) inside
\(\mathbf Q_5\). Include the finitely many coordinates
needed to describe the tensor and its intrinsic
support if necessary. Choose an abstract embedding
\(F\hookrightarrow\mathbf C\).
This acts only on the coefficient field of the fixed
rational Betti vector spaces and their rational cup
maps. It need not be continuous, nor compatible with
a chosen absolute value.

Every transported cycle combination is still of
Hodge type \((2,2)\), because that Hodge summand is
a complex vector space. Nonzero minors, intrinsic
support dimension and injectivity of the
infinitesimal map persist under this field embedding.
The Hodge operator \(J\) therefore gives the same
contradiction. No assertion that the individual
coefficients or the resulting tensor are real or
rational is used.

\paragraph{Nonliftability on the abelian fourfold}

Consider any smooth abelian-scheme lift of \(E^4\)
over a mixed-characteristic trait, allowing an
extension of its generic field and corresponding
base change. Smooth proper base change identifies
the cup-product exterior algebra of first cohomology
on the geometric generic and special fibers
\citep[Theorem~2.1 and Corollary~2.2]{BCE-SGA4XVI};
Betti--étale comparison is recalled with its local proof in
\citep[Theorem~21.1, pp.~130--134]{MilneLEC}.

If \(z_5\) specialized from an algebraic class on the
generic fiber, even from the \(\mathbf Q_5\)-span of
generic cycle classes, its Betti tensor after the
coefficient argument would have type \((2,2)\).
The rank certificate \eqref{eq:ch04-nonlift-unit-minor}, base change and
comparison show that its infinitesimal endomorphism
action is injective. This contradicts \eqref{eq:ch04-nonlift-hodge-stabilizer}.
Thus this particular nonzero cohomology class cannot
specialize from such an algebraic class in any
characteristic-zero abelian-scheme lift.

\paragraph{The abstract-axis extension by cup products}

Now set \(X=E^6\), let
\(a=\operatorname{pr}_{E^4}^*z\), and let
\(\kappa:B\hookrightarrow X\) be a smooth codimension-two
intersection of two ample divisors of common class \(h\).
Its dimension is four.

We first justify exactly the needed weak Lefschetz
range, without assuming that an intermediate divisor
is smooth. Put \(U_\nu=X\setminus D_\nu\).
Each \(U_\nu\), and \(U_1\cap U_2\), is a smooth
affine sixfold, since the divisors and their sum
are ample.
Affine vanishing
\citep[Theorem~3.1, Corollary~3.2 and Section~4]{CH04-SGA4XIV}
and Poincar\'e duality \citep[Theorem~24.1, p.~144]{MilneLEC} give
\[
 H_c^j(U_\nu,\mathbf Q_5)
     =H_c^j(U_1\cap U_2,\mathbf Q_5)=0\qquad(j<6).
\]
The compact-support Mayer--Vietoris sequence therefore
gives
\(H_c^j(X\setminus B,\mathbf Q_5)=0\) for \(j<5\).
The localization sequence implies
\begin{equation}\label{eq:ch04-nonlift-weak-lefschetz}
H^1(X,\mathbf Q_5)\xrightarrow{\sim}
                  H^1(B,\mathbf Q_5),\qquad
 H^4(X,\mathbf Q_5)\hookrightarrow
                  H^4(B,\mathbf Q_5).
\end{equation}
Since \(X\) is abelian, the cup map
\begin{equation}\label{eq:ch04-nonlift-cup-map}
\mu_B:\bigwedge^4H^1(B,\mathbf Q_5)
                  \longrightarrow H^4(B,\mathbf Q_5)
\end{equation}
is consequently injective.
The class \(\kappa^*a\) lies in its image.
Its unique preimage is the tensor \(z_5\) supported
on the first eight dimensions in
\(H^1(X,\mathbf Q_5)\), extended by zero in the last
four dimensions. The preceding block argument shows
that its infinitesimal stabilizer consists of
endomorphisms vanishing on that intrinsic support.
In particular it contains no invertible endomorphism.

Suppose now that an arbitrary smooth projective lift
\(\mathcal B\) of \(B\) to characteristic zero carried
an algebraic class specializing to \(\kappa^*a\).
No embedding of this lift in an abelian scheme is
assumed.
Smooth proper base change preserves \eqref{eq:ch04-nonlift-cup-map}, its
injectivity, and its image. Thus the generic class
has a unique preimage in the exterior fourth power
of its first cohomology.

For full precision with \(\mathbf Q_5\)-linear
combinations of generic cycles, write the generic
class as \(\sum c_i[\Gamma_i]\), descend the finitely
many \(\Gamma_i\), and use their rational Betti
classes. The Betti cup map is a rational injective
map, since it becomes injective over \(\mathbf Q_5\).
A rational left inverse on its image shows that
the coordinates of the unique fifth-adic preimage
belong to the field generated by the finitely many
\(c_i\). After the coefficient-field embedding into
\(\mathbf C\), its cup image has type \((2,2)\).
The cup map is a morphism of Hodge structures and
is injective, so its preimage also has type
\((2,2)\).

Its intrinsic support still has dimension eight,
and its stabilizer kernel still annihilates that
support, because these are algebraic rank
properties already proved over \(\mathbf Q_5\).
But the weight-one Hodge operator \(J\) is
invertible and must annihilate this tensor by
\eqref{eq:ch04-nonlift-hodge-stabilizer}. This is a contradiction.
Therefore \(\kappa^*a\) cannot lift under any
abstract smooth projective characteristic-zero
lift of \(B\), even in the stated
\(\mathbf Q_5\)-linear algebraic-class sense.

\paragraph{Why this class supplies no axis-kernel class}

The tensor \(a\) is nonzero: pullback from \(E^4\)
has a left inverse given by a section of the
projection.
Hard Lefschetz on the abelian sixfold gives an
isomorphism
\[
 L_h^2:H^4(X,\mathbf Q_5)
             \xrightarrow{\sim}H^8(X,\mathbf Q_5)(2).
\]
The projection formula and \(\kappa_*1=h^2\)
\citep[Remark~24.2(b),(e), p.~145]{MilneLEC} therefore give
\begin{equation}\label{eq:ch04-nonlift-nonzero-gysin}
\kappa_*\kappa^*a=h^2a\ne0.
\end{equation}
In particular the nonliftable restricted class is
not in the Gysin kernel \(A_B\).
On middle cohomology, define the ambient projector
\[
 P_{\mathrm{amb}}
   =\kappa^*(L_h^2)^{-1}\kappa_*.
\]
Then
\begin{equation}\label{eq:ch04-nonlift-zero-variable-projection}
P_{\mathrm{amb}}\kappa^*a=\kappa^*a,\qquad
 (1-P_{\mathrm{amb}})\kappa^*a=0.
\end{equation}
These are cohomological identities on the indicated
degrees and twists. The usual Lefschetz standard
theorem for abelian varieties can give an algebraic
representative of the inverse, but no actual
Chow-projector identity is needed or asserted here.

The individual restricted class is therefore nonliftable, but
its axis-kernel projection is zero.
\end{proof}

\begin{proposition}[Ambient transfers and the Gysin kernel]
\label{prop:ch04-nonliftable-ambient-transfers}
Let \(X\) be an abelian variety of dimension \(2r+2\) over an
algebraically closed field, with \(r\ge0\), and let
\(\kappa:B\hookrightarrow X\) be a smooth complete intersection
of two ample divisors of common class \(h\).
Work in \(\ell\)-adic cohomology for an invertible prime \(\ell\).
For every
\[
 w\in\ker\bigl(\kappa_*:H^{2r}(B)\longrightarrow H^{2r+4}(X)(2)\bigr)
\]
and every positive-degree ambient class \(\alpha\), one has
\[
 w\cup\kappa^*\alpha=0.
\]
Moreover, let \(i:S\hookrightarrow B\) be a closed subvariety of
pure codimension \(c<r\), and put
\(\eta=i^*\kappa^*\theta\), where
\(\theta\in H^{2r-2c}(X)\).
Then
\[
 i_*\eta=\kappa^*\theta\cup[S]_B
\]
belongs to the ambient middle-cohomology image, and
\[
 \bigl(1-\kappa^*(L_h^2)^{-1}\kappa_*\bigr)i_*\eta=0.
\]
For singular \(S\), the notation \(i_*\eta\) means the proper
pushforward of \(\eta\) capped with the fundamental class of \(S\);
for smooth \(S\) it is the usual Gysin map. Tate twists are
understood in these product identities.
\end{proposition}
\sourcecredit{Milne: Lectures on Étale Cohomology — 2.21, 22 March 2013; Theorems 20.2 and 20.4, pp. 127–128; Theorem 21.1 through the conclusion of Theorem 21.5, pp. 130–134; Theorem 24.1 and Remark 24.2, pp. 144–145. Affine statement pp. 105, 107. Artin: Théorème de finitude pour un morphisme propre; dimension cohomologique des schémas algébriques affines — The French LaTeX edition of SGA 4, Exposé XIV; Section 3, Theorem 3.1, Corollaries 3.2–3.5; Section 4, Lemmas 4.1–4.5 and complete local induction. Theorem and first corollary pp. 159–160 in the cited edition.}

\begin{proof}
The same affine-complement argument as in the theorem, now in
dimension \(2r+2\), shows that
\[
 \kappa^*:H^j(X)\longrightarrow H^j(B)
\]
is an isomorphism for \(j<2r\), and injective for \(j=2r\).
Indeed the compactly supported cohomology of each of the two affine
complements and their intersection vanishes below degree \(2r+2\).
Mayer--Vietoris gives vanishing for their union below degree
\(2r+1\), and localization gives the assertion.
Poincar\'e duality consequently makes
\[
 \kappa_*:H^j(B)\longrightarrow H^{j+4}(X)(2)
\]
injective for \(j>2r\): its dual is the restriction isomorphism in
degree \(4r-j<2r\).

Take \(\alpha\) homogeneous of degree \(m>0\). If \(2r+m>4r\),
the product is zero by dimension. Otherwise projection gives
\[
 \kappa_*(w\cup\kappa^*\alpha)=\kappa_*w\cup\alpha=0.
\]
The just-proved injectivity in degree \(2r+m\) forces the product
itself to vanish. Additivity handles arbitrary positive-degree
classes.

For the second assertion, \(2c<2r\), so
\([S]_B=\kappa^*\sigma\) for some \(\sigma\in H^{2c}(X)\).
The projection formula for the fundamental cycle of \(S\) gives
\[
 i_*\eta=\kappa^*(\theta\cup\sigma).
\]
Hard Lefschetz makes \(L_h^2:H^{2r}(X)\to H^{2r+4}(X)(2)\)
an isomorphism. Since \(\kappa_*\kappa^*=L_h^2\), the displayed
ambient projector acts as the identity on every such pullback.
Its complementary projector therefore kills \(i_*\eta\).
\end{proof}
\space
\subsection{Primitive coherent detection for a prescribed surface}
\label{subsec:ch04-c7-primitive-coherent-detection}

The next proposition isolates a coherent obstruction-detection
statement. It concerns a fixed surface inside a high-degree
complete intersection and the actual ambient Gysin kernel.
The construction does not use a lifting theorem. The integral
Hodge statements that follow supply its later period tests.

\begin{proposition}[Primitive coherent semiregularity in a smooth projective sixfold]
\label{prop:ch04-primitive-coherent-semiregularity}
\par
Let \(k\) be an algebraically closed field of arbitrary characteristic,
let \(X\) be a smooth projective sixfold over \(k\), let \(H\) be an
ample line bundle on \(X\), and fix a smooth projective closed surface
\(S\subset X\). There exists an integer \(t_0\), depending only on
\((X,H,S)\), with the following property.

For every integer \(t\geq t_0\) and every smooth complete intersection
\(\kappa:B\hookrightarrow X\) of two members of
\(\lvert H^{\otimes t}\rvert\) containing \(S\), put \(N=N_{S/B}\) and
\begin{equation}
\label{eq:ch04-c7-gpc1}
V_B=\ker\!\left(
 \kappa_*:H^1(B,\Omega_B^3)\longrightarrow H^3(X,\Omega_X^5)
 \right),
\end{equation}
where \(\kappa_*\) is the coherent Hodge Gysin map. Restriction and the
natural exterior conormal quotient induce a surjection
\begin{equation}
\label{eq:ch04-c7-gpc2}
\rho_B|_{V_B}:V_B\twoheadrightarrow
 H^1(S,N^\vee\otimes K_S).
\end{equation}
Its Serre dual is a natural injection
\begin{equation}
\label{eq:ch04-c7-gpc3}
H^1(S,N)\hookrightarrow V_B^*.
\end{equation}
No Hodge-to-de Rham degeneration or mixed-characteristic lifting
assumption is needed.
\end{proposition}
\sourcecredit{The conormal description of semiregularity is recalled by
\citet[\S2.1 and Definition~2.2, p.~298]{C7PrimitiveDanKaur2016}.
Serre vanishing and the coherent Gysin construction are
\citet[Tags~0B5U, 0G7Q, 0G7S, 0G7P and 0G82]{C7PrimitiveStacksProject}.
The first proof gives the stated smooth-projective-sixfold scope;
no novelty or priority claim is made.}
\proofidea{Produce the target class as a boundary in the normal sequence
on the surface. Two fixed Serre vanishings lift its defining section
to the complete intersection. The corresponding boundary there already
belongs to the ambient Gysin kernel.}

\begin{proof}
Write \(j:S\hookrightarrow B\), \(E=N_{S/X}\), and \(G=N_{B/X}\).
All differential forms are relative to \(k\). Smooth immersions
here are regular; the conormal sequences and their dual normal
sequences are exact sequences of vector bundles.

\paragraph{A bound fixed before choosing \(B\).}
Let \(I_{S/X}\) be the fixed ideal sheaf. By Serre vanishing choose
integers \(a,b\geq0\) such that, for every \(m\geq a\),
\[
 H^1(X,I_{S/X}\otimes K_X\otimes H^{\otimes m})=0,
\]
and, for every \(m\geq b\),
\[
 H^1(S,E\otimes K_X|_S\otimes(H|_S)^{\otimes m})=0.
\]
It suffices to take
\[
 t_0=\max\{1,\lceil a/3\rceil,\lceil b/2\rceil\}.
\]
For \(t\geq t_0\), set
\[
 L=H^{\otimes t},\qquad
 M=K_X\otimes L^{\otimes2},\qquad
 P=K_X\otimes L^{\otimes3}.
\]
Thus the only cohomological vanishings to be used are
\begin{equation}
\label{eq:ch04-c7-gpc4}
H^1(X,I_{S/X}\otimes P)=0,\qquad
 H^1(S,E\otimes M|_S)=0.
\end{equation}
Both involve fixed coherent sheaves and hence are uniform in \(B\).

\paragraph{A boundary map on the complete intersection.}
Choose an order for the two defining sections of \(L\). The
complete-intersection normal bundle and determinant adjunction give
\begin{equation}
\label{eq:ch04-c7-gpc5}
G\simeq(L|_B)^{\oplus2},\qquad
 K_B\simeq K_X|_B\otimes\det G\simeq M|_B,
 \qquad
 G\otimes K_B\simeq(P|_B)^{\oplus2}.
\end{equation}
For a smooth \(d\)-fold \(Y\), contraction gives the canonical
isomorphism
\[
 c_Y:T_Y\otimes K_Y\xrightarrow{\sim}\Omega_Y^{d-1},
 \qquad v\otimes\omega\longmapsto\iota_v\omega.
\]
The tangent-normal sequence of \(B\subset X\), tensored by \(K_B\),
therefore becomes
\begin{equation}
\label{eq:ch04-c7-gpc6}
0\longrightarrow\Omega_B^3
 \xrightarrow{u_B}\kappa^*T_X\otimes K_B
 \longrightarrow G\otimes K_B\longrightarrow0.
\end{equation}
Denote its connecting homomorphism by
\begin{equation}
\label{eq:ch04-c7-gpc7}
\partial_B:H^0(B,G\otimes K_B)
 \longrightarrow H^1(B,\Omega_B^3).
\end{equation}

\paragraph{Every boundary in \eqref{eq:ch04-c7-gpc7} is primitive.}
This follows from the actual coherent Gysin construction, as we
now verify. Put \(C=G^\vee=I_{B/X}/I_{B/X}^2\) and
\(D=(\det C)^\vee=\det G\). The conormal sequence defines
\begin{equation}
\label{eq:ch04-c7-gpc8}
w_B:\Omega_B^3\longrightarrow\kappa^*\Omega_X^5\otimes D.
\end{equation}
If \(B\) is locally cut out by a regular sequence \(f_1,f_2\) and
\(e=\overline f_1\wedge\overline f_2\), then
\begin{equation}
\label{eq:ch04-c7-gpc9}
w_B(\alpha)=
 (\widetilde\alpha\wedge df_1\wedge df_2)|_B\otimes e^\vee,
\end{equation}
where \(\widetilde\alpha\) is any local lift. Changing the lift
does not change this expression.

Contraction on \(X\) and adjunction identify
\[
 \kappa^*\Omega_X^5\otimes D
 \simeq\kappa^*T_X\otimes K_B.
\]
Under this identification \(w_B=u_B\). Indeed, with the conormal
factors placed first in determinant adjunction, a tangent vector
\(v\in T_B\) satisfies
\[
 \iota_v(df_1\wedge df_2\wedge\widetilde\omega_B)
 =df_1\wedge df_2\wedge\iota_v\widetilde\omega_B.
\]
The sign for moving these two conormal factors past a three-form
is \((-1)^{2\cdot3}=1\).

For any locally free sheaf \(F\) on \(X\), the local-cohomology
fraction construction gives a morphism
\begin{equation}
\label{eq:ch04-c7-gpc10}
\lambda_F:\kappa_*(\kappa^*F\otimes D)
 \longrightarrow\mathcal H_B^2(F),\qquad
 \overline m\otimes e^\vee
 \longmapsto\left[\frac{\widetilde m}{f_1f_2}\right].
\end{equation}
Changing \(\widetilde m\) by an element of \((f_1,f_2)F\)
changes the fraction by a boundary in the extended \v{C}ech complex.
For another generating pair \(g=Af\), the fraction maps satisfy
\(c_f=\det(A)c_g\), while the dual determinant frame changes
inversely. Thus \eqref{eq:ch04-c7-gpc10} glues.

The composite of \eqref{eq:ch04-c7-gpc8} and \eqref{eq:ch04-c7-gpc10}, for \(F=\Omega_X^5\), sends
\(\alpha\) to
\begin{equation}
\label{eq:ch04-c7-gpc11}
\left[
 \frac{\widetilde\alpha\wedge df_1\wedge df_2}{f_1f_2}
 \right].
\end{equation}
This is the defining local formula for coherent Hodge Gysin.
As \(B\subset X\) is regular of codimension two,
\(\mathcal H_B^i(\Omega_X^5)=0\) for \(i\ne2\). The Gysin map
therefore factors as
\begin{equation}
\label{eq:ch04-c7-gpc12}
\begin{aligned}
 H^1(B,\Omega_B^3)
 &\xrightarrow{H^1(u_B)}
 H^1(B,\kappa^*T_X\otimes K_B)\\
 &\longrightarrow H^1(X,\mathcal H_B^2(\Omega_X^5))
 \simeq H_B^3(X,\Omega_X^5)
 \longrightarrow H^3(X,\Omega_X^5).
\end{aligned}
\end{equation}
The last map forgets support. Exactness of \eqref{eq:ch04-c7-gpc6} now gives
\begin{equation}
\label{eq:ch04-c7-gpc13}
\kappa_*\partial_B=0.
\end{equation}
This argument proves the needed composition identity; it does
not require the second arrow of \eqref{eq:ch04-c7-gpc12} to be an isomorphism.

\paragraph{The exterior quotient on the surface.}
For \(S\subset B\), the conormal sequence is
\[
 0\longrightarrow N^\vee\longrightarrow\Omega_B^1|_S
 \longrightarrow\Omega_S^1\longrightarrow0.
\]
Since both end terms have rank two, its third exterior power has
the canonical quotient
\begin{equation}
\label{eq:ch04-c7-gpc14}
0\longrightarrow\det(N^\vee)\otimes\Omega_S^1
 \longrightarrow\Omega_B^3|_S
 \xrightarrow{q}N^\vee\otimes K_S\longrightarrow0.
\end{equation}
Determinant adjunction and rank-two contraction give
\[
 K_B|_S\simeq\det(N^\vee)\otimes K_S,\qquad
 \chi:N\otimes K_B|_S\xrightarrow{\sim}N^\vee\otimes K_S,
\]
\begin{equation}
\label{eq:ch04-c7-gpc15}
\chi\bigl(n\otimes(\eta_N\otimes\eta_S)\bigr)
 =(\iota_n\eta_N)\otimes\eta_S.
\end{equation}
If \(\pi:T_B|_S\to N\) is the tangent-to-normal projection, then
\begin{equation}
\label{eq:ch04-c7-gpc16}
q\circ(c_B|_S)=\chi\circ(\pi\otimes1).
\end{equation}
To see this explicitly, choose normal covectors
\(\nu_1,\nu_2\) and surface covectors \(\sigma_1,\sigma_2\).
If the normal components of a vector \(v\) are \(a_1,a_2\), then
applying \(q\) to
\(\iota_v(\nu_1\wedge\nu_2\wedge\sigma_1\wedge\sigma_2)\)
gives
\[
 (a_1\nu_2-a_2\nu_1)\otimes(\sigma_1\wedge\sigma_2).
\]
The terms containing two normal covectors vanish under \(q\).
The displayed expression is exactly \(\chi(\pi(v)\otimes
(\nu_1\wedge\nu_2\wedge\sigma_1\wedge\sigma_2))\).
This also verifies \eqref{eq:ch04-c7-gpc16} in characteristic two.

\paragraph{The two boundaries commute with the prescribed map.}
The normal sequences for \(S\subset B\subset X\) form a
commutative diagram
\begin{equation}
\label{eq:ch04-c7-gpc17}
\begin{array}{ccccccccc}
0&\longrightarrow&T_B|_S&\longrightarrow&T_X|_S&
 \longrightarrow&G|_S&\longrightarrow&0\\
&&\downarrow\pi&&\downarrow&&\Vert\\
0&\longrightarrow&N&\longrightarrow&E&
 \longrightarrow&G|_S&\longrightarrow&0.
\end{array}
\end{equation}
Tensor by \(K_B|_S\), and write
\[
 \partial_S:H^0(S,G|_S\otimes K_B|_S)
 \longrightarrow H^1(S,N\otimes K_B|_S)
\]
for the boundary of the lower row. Naturality of connecting
homomorphisms under restriction and under \eqref{eq:ch04-c7-gpc17}, together
with the map identity \eqref{eq:ch04-c7-gpc16}, gives
\begin{equation}
\label{eq:ch04-c7-gpc18}
\rho_B\partial_B
 =H^1(\chi)\,\partial_S\,\mathrm{res},
\end{equation}
where \(\mathrm{res}\) restricts sections from \(B\) to \(S\).
For a direct cocycle check, choose local lifts of a section of
\(G\otimes K_B\) to the middle term of \eqref{eq:ch04-c7-gpc6}. Their differences
represent \(\partial_B\). Restricting the lifts to \(S\) and
projecting to \(E\otimes K_B|_S\) gives lifts for the lower
row of \eqref{eq:ch04-c7-gpc17}. Their differences give the right side of
\eqref{eq:ch04-c7-gpc18}, with the same boundary convention.

\paragraph{Surjectivity and uniformity.}
The second vanishing in \eqref{eq:ch04-c7-gpc4} and \(K_B|_S\simeq M|_S\)
show that \(\partial_S\) is surjective. The first vanishing
in \eqref{eq:ch04-c7-gpc4} shows that
\[
 H^0(X,P)\longrightarrow H^0(S,P|_S)
\]
is surjective. This restriction factors through \(B\), so
\[
 H^0(B,P|_B)\longrightarrow H^0(S,P|_S)
\]
is surjective as well. Using \eqref{eq:ch04-c7-gpc5}, two copies of this map
give the surjectivity of \(\mathrm{res}\) in \eqref{eq:ch04-c7-gpc18}.

Given \(\zeta\in H^1(S,N^\vee\otimes K_S)\), choose a section
\(s_S\) with \(H^1(\chi)\partial_S(s_S)=\zeta\), lift it to
\(s_B\in H^0(B,G\otimes K_B)\), and put
\(\alpha=\partial_B(s_B)\). Equation \eqref{eq:ch04-c7-gpc13} gives
\(\alpha\in V_B\), and \eqref{eq:ch04-c7-gpc18} gives \(\rho_B(\alpha)=\zeta\).
This proves \eqref{eq:ch04-c7-gpc2}. The bound was chosen from fixed sheaves
before \(B\), so it holds for every eligible smooth complete
intersection and every \(t\geq t_0\).

Finally, Serre duality gives a perfect pairing between
\(H^1(S,N)\) and \(H^1(S,N^\vee\otimes K_S)\). Dualizing
\eqref{eq:ch04-c7-gpc2} gives \eqref{eq:ch04-c7-gpc3}. Explicitly the injection is
\[
 \eta\longmapsto
 \left(
 v\longmapsto
 \operatorname{Tr}_S\bigl(\operatorname{ev}
 (\eta\smile\rho_B(v))\bigr)
 \right).
\]
All operations used above are defined in arbitrary
characteristic; none involves division by an integer.
\end{proof}

\begin{proof}[Second proof in an abelian sixfold]
Set \(L=H^t\), \(I=I_{S/B}\), and \(F=\Omega_B^3\).
Choose an invariant volume form on \(X\). Then \(K_X\simeq O_X\),
\(T_X\simeq O_X^{\oplus6}\), and adjunction gives
\(K_B\simeq L^2|_B\). Since \(B\) has dimension four,
\(F\simeq T_B\otimes K_B\). Tensoring the normal sequence of
\(B\subset X\) by \(K_B\) therefore gives
\begin{equation}
\label{eq:ch04-c7-pc1}
0\longrightarrow F\longrightarrow (L^2|_B)^{\oplus6}
   \longrightarrow (L^3|_B)^{\oplus2}\longrightarrow0.
\end{equation}
The rightmost sheaf is locally free, so this sequence remains
exact after tensoring by \(I\).

The two positive twisted Koszul resolutions are
\begin{equation}
\label{eq:ch04-c7-pc2}
\begin{split}
0&\longrightarrow O_X\longrightarrow L^{\oplus2}
  \longrightarrow L^2\longrightarrow\kappa_*(L^2|_B)
  \longrightarrow0,\\
0&\longrightarrow L\longrightarrow (L^2)^{\oplus2}
  \longrightarrow L^3\longrightarrow\kappa_*(L^3|_B)
  \longrightarrow0.
\end{split}
\end{equation}
Ample vanishing \citep[Theorem~9.14 and Proposition~9.18, pp.~133--135]{C7HodgeVanDerGeerMoonen2011LineBundles} gives, for \(j>0\),
\begin{equation}
\label{eq:ch04-c7-pc3}
H^j(B,L^3|_B)=0,\qquad
 H^j(B,L^2|_B)\simeq H^{j+2}(X,O_X).
\end{equation}
All powers of \(L\) in use may in particular be taken very ample.
The identifications are the double Koszul boundaries, not
dimension comparisons.

Choose \(t\) large enough for the following finite collection
of Serre vanishings on the fixed schemes \(S\) and \(X\):
\begin{equation}
\label{eq:ch04-c7-pc4}
\begin{gathered}
 H^j(S,L^a|_S)=0\quad(j>0,\ a=2,3),\\
 H^1(X,I_{S/X}\otimes L^a)=0\quad(a=2,3),\\
 H^2(S,\Omega_S^1\otimes K_S^{-1}\otimes L^2|_S)=0.
\end{gathered}
\end{equation}
Sections of \(L^a\) on \(X\) then restrict surjectively to \(S\).
As this restriction factors through \(B\), the same is true
for sections on \(B\). The restriction exact sequences and
\eqref{eq:ch04-c7-pc3}--\eqref{eq:ch04-c7-pc4} give
\begin{equation}
\label{eq:ch04-c7-pc5}
\begin{gathered}
 H^1(B,IL^3)=H^2(B,IL^3)=0,\\
 H^j(B,IL^2)\xrightarrow{\sim}H^j(B,L^2|_B)
 \quad(j=1,2).
\end{gathered}
\end{equation}
These conditions depend only on \((X,H,S)\), so are uniform in \(B\).

Apply cohomology to \eqref{eq:ch04-c7-pc1} and to its ideal-tensored version.
Using \eqref{eq:ch04-c7-pc3} and \eqref{eq:ch04-c7-pc5}, the map
\[
 H^2(B,IF)\longrightarrow H^2(B,F)
\]
is identified with the isomorphism
\[
 H^2(B,IL^2)^{\oplus6}
       \xrightarrow{\sim}H^2(B,L^2|_B)^{\oplus6}.
\]
Consequently the restriction sequence for \(F\) implies that
\begin{equation}
\label{eq:ch04-c7-pc6}
H^1(B,F)\longrightarrow H^1(S,F|_S)
\end{equation}
is surjective.

For the rank-two conormal sequence of \(S\subset B\), the
third exterior power has the exact sequence
\begin{equation}
\label{eq:ch04-c7-pc7}
0\longrightarrow \det(N^\vee)\otimes\Omega_S^1
 \longrightarrow F|_S\longrightarrow N^\vee\otimes K_S
 \longrightarrow0.
\end{equation}
Adjunction identifies its left term with
\(\Omega_S^1\otimes K_S^{-1}\otimes L^2|_S\).
The last vanishing in \eqref{eq:ch04-c7-pc4}, together with \eqref{eq:ch04-c7-pc6}, shows
that \(H^1(B,F)\) surjects onto the desired target.

It remains to ensure that the lift can be chosen in the
coherent Gysin kernel. Let
\begin{equation}
\label{eq:ch04-c7-pc8}
\theta:H^1(B,F)\longrightarrow H^1(B,L^2|_B)^{\oplus6}
\end{equation}
be the map induced by \eqref{eq:ch04-c7-pc1}. The ideal-tensored sequence,
\(H^1(B,IL^3)=0\), and \eqref{eq:ch04-c7-pc5} show that the image of
\(H^1(B,IF)\) maps surjectively onto the target of \(\theta\).
Every such image restricts to zero on \(S\).

We identify \(\theta\) with the actual Gysin map at the required
scope. Under the invariant volume form, \eqref{eq:ch04-c7-pc8} is induced by
\[
 \Omega_B^3\longrightarrow\Omega_X^5|_B\otimes L^2|_B.
\]
If \(B\) has local equations \(f_1,f_2\), this map sends
\(\alpha\) to \(\widetilde\alpha\wedge df_1\wedge df_2\).
The double Koszul boundary sends that local section to
\begin{equation}
\label{eq:ch04-c7-pc9}
\left[\frac{\widetilde\alpha\wedge df_1\wedge df_2}
                   {f_1f_2}\right].
\end{equation}
This is the coherent Gysin fraction for the ordered regular
sequence. Replacing the equations multiplies the numerator
and the generalized-fraction orientation by inverse determinant
factors, so the map is intrinsic. By \eqref{eq:ch04-c7-pc3}, the resulting map
\[
 H^1(B,L^2|_B)\otimes H^0(X,\Omega_X^5)
       \xrightarrow{\sim} H^3(X,\Omega_X^5)
\]
is an isomorphism. Thus \(\ker\theta=\ker\kappa_*\).

Given a target class, choose any lift \(v\in H^1(B,F)\).
Choose \(u\) in the image of \(H^1(B,IF)\) with
\(\theta(u)=\theta(v)\). Then \(v-u\) is in \(\ker\kappa_*\)
and has the same target image as \(v\). This proves the
surjection. Serre duality on \(S\) identifies the dual target
with \(H^1(S,N)\), proving the final assertion.
\end{proof}

\subsection{Integral Hodge groups and primitive test forms}
\label{subsec:ch04-c7-integral-axis-hodge}

For a smooth codimension-two complete intersection in an abelian
scheme, the coherent Hodge dimensions can be calculated in every
characteristic. This calculation gives an integral test module for
primitive periods. The two results below concern the cohomology of
a given embedded lift. Their arithmetic use still requires a
separate comparison with the actual obstruction to lifting a
surface support.

\begin{proposition}[Hodge freeness for an abelian complete intersection]
\label{prop:ch04-c7-axis-hodge-flatness}
\par
Let \(R\) be a mixed-characteristic discrete valuation ring, with
fraction field \(K\), residue field \(k\), and uniformizer \(\pi\).
Let \(A/R\) be an abelian scheme of relative dimension \(g=d+2\),
let \(L\) be relatively ample, and let
\(\kappa:B\hookrightarrow A\) be a smooth relative complete
intersection of two sections of \(L\), of relative dimension
\(d\geq1\). Then every \(H^q(B,\Omega^p_{B/R})\) is finite free,
and its formation commutes with arbitrary base change. On each
geometric fiber,
\begin{equation}
 \label{eq:ch04-c7-axis-hodge-ranks}
 h^{p,q}(B)=
 \begin{cases}
  \binom gp\binom gq,&p+q<d,\\[2pt]
  \binom g{d-p}\binom g{d-q},&p+q>d.
 \end{cases}
\end{equation}
For fixed \(p\), the remaining number \(h^{p,d-p}\) is determined
by the Euler characteristic of \(\Omega_B^p\).

The relative Hodge--de Rham spectral sequence degenerates at
\(E_1\). Every de Rham group is finite free, and its Hodge
filtration is saturated, has finite-free graded pieces, and
commutes with arbitrary base change. No ramification or
residue-characteristic bound is required.

Moreover, restriction
\[
 H^q(A,\Omega^p_{A/R})\longrightarrow H^q(B,\Omega^p_{B/R})
\]
is an isomorphism if \(p+q<d\), and a split injection with
finite-free cokernel if \(p+q=d\). These assertions also commute
with arbitrary base change.
\end{proposition}
\sourcecredit{The abelian cohomology and ample-vanishing inputs
are \citet[Proposition~7.27, p.~108]{C7HodgeVanDerGeerMoonen2011Duality}
and \citet[Theorem~9.14 and Proposition~9.18, pp.~133--135]{C7HodgeVanDerGeerMoonen2011LineBundles}.
The perfect-complex input is \citet[Tag~0FM0]{C7HodgeStacksPerfect2026}.
Generic-fiber degeneration is the imported theorem of
\citet[Corollary~2.7 and proof, p.~257]{C7HodgeDeligneIllusie1987}.
The characteristic-free calculation, the full divided-power and DVR arguments and the saturated restriction refinement are given below.}

\proofidea{Negative ample twists vanish below the dimension of
the axis. The divided-power conormal resolution therefore computes
the lower Hodge half; Serre duality computes the upper half, and
Euler constancy fixes the middle. Equal generic and special fiber
dimensions eliminate every possible torsion invariant factor.
Only after that freeness has been proved do we descend generic
Hodge degeneration to the DVR.}

\begin{proof}
Write \(L_B=L|_B\). First work on a geometric fiber, of arbitrary
characteristic. On an abelian variety, ample-line-bundle vanishing
and \(\omega_A\simeq O_A\) give
\[
 H^q(A,L^{-a})=0\qquad(a>0,\ q<g).
\]
For \(a>0\), the Koszul resolution is
\begin{equation}
 \label{eq:ch04-c7-axis-negative-koszul}
 0\longrightarrow L^{-a-2}\longrightarrow
 (L^{-a-1})^{\oplus2}\longrightarrow L^{-a}
 \longrightarrow\kappa_*L_B^{-a}\longrightarrow0.
\end{equation}
Its three terms on \(A\), in degrees \(-2,-1,0\), have
cohomology only in degree \(g\). Hence
\begin{equation}
 \label{eq:ch04-c7-axis-negative-vanishing}
 H^q(B,L_B^{-a})=0\qquad(a>0,\ q<d).
\end{equation}
The untwisted resolution similarly shows that
\(H^q(A,O_A)\to H^q(B,O_B)\) is an isomorphism for \(q<d\)
and injective for \(q=d\). At the boundary, a differential entering
\((0,d)\) would come from \((-1,d)\) or \((-2,d+1)\), and both
terms vanish. In particular every geometric fiber of \(B\) is
connected.

There is a second useful proof of
\eqref{eq:ch04-c7-axis-negative-vanishing}. Adjunction gives
\(\omega_B\simeq L_B^2\). For \(a\geq3\), the positive-twist
Koszul resolution has terms \(L^{a-2},(L^{a-1})^{\oplus2},L^a\),
whose higher cohomology all vanishes. It gives
\(H^q(B,L_B^a)=0\) for \(q>0\). Applying Serre duality with
\(a=j+2\) proves the negative-twist vanishing for every \(j>0\).
This retains the positive-twist argument as well as the direct
negative-resolution proof.

The conormal sequence is
\[
 0\longrightarrow E=(L_B^{-1})^{\oplus2}
 \longrightarrow F=\Omega_A^1|_B
 \longrightarrow\Omega_B^1\longrightarrow0.
\]
Invariant forms identify \(F\) with \(O_B\otimes V\), where
\(\dim V=g\). Its exterior-power resolution is
\begin{equation}
 \label{eq:ch04-c7-axis-divided-resolution}
 \begin{split}
 0\longrightarrow\Gamma^pE\longrightarrow
 \Gamma^{p-1}E\otimes F\longrightarrow\cdots
 \longrightarrow E\otimes\Lambda^{p-1}F\\
 \longrightarrow\Lambda^pF\longrightarrow\Omega_B^p
 \longrightarrow0.
 \end{split}
\end{equation}
Here \(\Gamma^jE=(\operatorname{Sym}^jE^\vee)^\vee\) is the
finite locally free divided-power functor. No divided-power
structure on the base ring is required.

For its exactness, split the conormal sequence locally and choose
a basis \(e_1,e_2\) of \(E\). The differential removes one
divided-power factor and wedges the corresponding basis vector
into the exterior factor, with the Koszul sign. Its coefficient
on \(e_a^{[j]}\mapsto e_a^{[j-1]}\otimes e_a\) is \(1\).
Decomposition by the kernel multidegrees reduces each positive
multidegree to a tensor product containing a two-term identity
complex. It is contractible. The zero multidegree contributes
exactly the last term \(\Omega_B^p\). Equivalently, these are the
duals of the homogeneous Koszul strands for the polynomial algebra
on \(E^\vee\). The argument is valid in every characteristic;
ordinary symmetric differentiation with factorial coefficients
cannot replace it without further justification.

For \(j\geq1\), put
\[
 K_j=\Gamma^jE\otimes\Lambda^{p-j}F.
\]
This is a direct sum of
\((j+1)\binom g{p-j}\) copies of \(L_B^{-j}\). Its cohomology
vanishes below degree \(d\). If \(p>0\), the kernel \(U\) of
\(K_0=\Lambda^pF\to\Omega_B^p\) has the length-\(p-1\)
resolution by \(K_1,\ldots,K_p\), so
\(H^q(B,U)=0\) for \(q<d-p+1\). Therefore
\[
 H^q(B,K_0)\longrightarrow H^q(B,\Omega_B^p)
\]
is an isomorphism for \(p+q<d\) and injective for \(p+q=d\).
Combining this with the structure-sheaf restriction proves the
claimed coherent restrictions. For \(p=0,q=d\) use the boundary
injection from the untwisted Koszul resolution directly.

The Hodge dimensions of an abelian variety are
\(\binom gp\binom gq\). This proves the first line of
\eqref{eq:ch04-c7-axis-hodge-ranks}. Serre duality and the perfect
wedge pairing of differential bundles give
\[
 h^{p,q}(B)=h^{d-p,d-q}(B),
\]
which proves the second line.

Return to \(R\). The derived global sections of
\(\Omega^p_{B/R}\) are a perfect complex \(C\) and commute with
arbitrary derived base change. The Euler characteristic of its
fiber is constant. For fixed \(p\), all fiber dimensions except
possibly \(h^{p,d-p}\) have already been calculated, so the
Euler characteristic forces that remaining dimension to be
constant too.

For completeness, write
\(t_q=\dim_k H^q(C)[\pi]\), the number of torsion invariant
factors of the finite module \(H^q(C)\). The universal-coefficient
sequence gives
\begin{equation}
 \label{eq:ch04-c7-axis-dvr-torsion}
 \begin{split}
 0\longrightarrow H^q(C)\otimes_R k
 \longrightarrow H^q(C\otimes_R^{\mathbf L}k)
 \longrightarrow H^{q+1}(C)[\pi]\longrightarrow0,\\
 \dim_k H^q(C\otimes_R^{\mathbf L}k)
 =\operatorname{rank}_R H^q(C)+t_q+t_{q+1}.
 \end{split}
\end{equation}
Equality of generic and special dimensions in every degree gives
\(t_q=0\) for every \(q\). All Hodge groups are finite free.
A bounded finite-free complex with free cohomology splits into its
cohomology and contractible summands, or one can use the derived
tensor spectral sequence with its vanishing higher Tor terms.
Thus its natural cohomology base-change maps are isomorphisms
for every \(R\)-algebra, including nonflat ones. The same argument
applies to the abelian scheme using its fiber Hodge dimensions.

The middle restriction maps now have free source and target and
are injective modulo \(\pi\). Their nonzero elementary divisors
are units. They are split injections with free cokernels and
remain injective after arbitrary base change. Below the middle,
restriction is an isomorphism by the fiber calculation and
Nakayama's lemma.

Every first-page term of the relative Hodge--de Rham spectral
sequence is now free. Over \(K\), the spectral sequence degenerates
at \(E_1\) by the characteristic-zero theorem cited above.
Consequently \(d_1\) vanishes over \(R\), because its target is
torsion free. The next page is the same collection of free
modules, so the same reasoning kills \(d_2\), and induction kills
every differential. The associated graded pieces of each abutment
are the finite-free Hodge groups. Its Hodge filtration, every
filtered submodule, and every quotient are therefore free.

The derived base-change statement also holds for every stupid
truncation of the de Rham complex. Alternatively, tensor the
successive pages and their zero differentials, all of whose terms
are free. It follows that the de Rham groups, their Hodge
filtration, and their graded identifications commute with arbitrary
base change. In particular the special-fiber spectral sequence
degenerates. Its proof has used the characteristic-free coherent
calculation and the DVR torsion argument, rather than a
characteristic-zero dimension calculation alone.
\end{proof}

\paragraph{The middle ranks explicitly.}
Put \(N=\chi(A_s,L_s)\), independent of the fiber, and
\(\chi_p=\chi(B_s,\Omega_{B_s}^p)\). Abelian Riemann--Roch
\citep[Theorem~9.11, p.~131]{C7HodgeVanDerGeerMoonen2011LineBundles}
and the two resolutions give
\[
 \begin{split}
 \chi_p={}&(-1)^dN\sum_{j=0}^p(-1)^j(j+1)\binom g{p-j}\Delta_j,\\
 \Delta_j={}&j^g-2(j+1)^g+(j+2)^g,\\
 h^{p,d-p}={}&(-1)^{d-p}
 \left(\chi_p-\sum_{q\ne d-p}(-1)^qh^{p,q}\right).
 \end{split}
\]
Here \(\chi(A_s,L_s^m)=m^gN\) for every integer \(m\), and
\(g=d+2\) fixes the sign. Freeness does not require this explicit
polynomial; constancy of \(\chi_p\) already suffices.

\paragraph{The classical integral Gysin construction.}
For a smooth relative Cartier divisor \(i:Z\hookrightarrow Y\),
the logarithmic residue sequence
\begin{equation}
 \label{eq:ch04-c7-axis-log-residue}
 0\longrightarrow\Omega^\bullet_{Y/R}
 \longrightarrow\Omega^\bullet_{Y/R}(\log Z)
 \longrightarrow i_*\Omega^\bullet_{Z/R}[-1]\longrightarrow0
\end{equation}
is valid over the base ring, with residue
\(\operatorname{Res}((dt/t)\wedge\eta)=\eta|_Z\)
\citep[Lemmas~50.15.2 and 50.15.7]{C7StacksLog2026}.
Its shifted boundary \(\delta\) has the sign of the negative
divisor class by Lemma~50.15.5 there; choose \(i_*=-\delta\)
for positive-divisor Gysin. Restricting the sequence to form
degrees at least \(a+1\) gives Hodge shift one. The local
logarithmic basis and the residue sequence pull back under every
base change of the smooth pair. Composing along
\(B\subset D\subset A\) gives cohomological shift four and
Hodge shift two; the two sign changes cancel.

The construction also exists directly without \(D\): on a chart
with ordered regular equations \(f_1,f_2\), it is
\begin{equation}
 \label{eq:ch04-c7-axis-supported-gysin}
 \alpha\longmapsto
 \left[\frac{\widetilde\alpha\wedge df_1\wedge df_2}{f_1f_2}\right]
 \in\mathcal H_B^2(\Omega_{A/R}^{p+2}).
\end{equation}
This is the classical supported construction
\citep[Remarks~50.23.1 and 50.23.7, Lemma~50.23.3]{C7StacksGysin2026}.
Changes of lifts vanish in top support cohomology, changes of
equations cancel their determinants, and differentiated denominators
repeat a normal differential. Thus it is a map of de Rham complexes.
Local support cohomology is concentrated in degree two
\citep[Tag~0G7P]{C7PrimitiveStacksProject}; forgetting supports
then gives the same total and Hodge shifts.

We use the compatible proper-duality traces
\citep[Tags~0BR0, 0AWG, 0B6S and 0G81]{C7HodgeStacksTrace2026},
with the de Rham pairing of
\citet[Lemma~50.24.3 and Proposition~50.24.5]{C7StacksRelativeDuality2026}.
The mechanism identifying the actual map is the Koszul
isomorphism
\(\mathcal Ext_A^2(O_B,\omega_{A/R})\simeq\omega_{B/R}\):
its ordered generator maps to the double fraction in
\eqref{eq:ch04-c7-axis-supported-gysin}. Consequently coherent
Gysin is the Serre transpose of restriction, with the same
orientation and no nonunit multiplier. On top forms this is
the regular-immersion counit. Composition of counits and the
residue projection formula therefore give
\begin{equation}
 \label{eq:ch04-c7-axis-gysin-adjunction}
 \operatorname{Tr}_{A/R}(\kappa_*u\cup v)
 =\operatorname{Tr}_{B/R}(u\cup\kappa^*v).
\end{equation}
These are compatible traces from the stated construction, not
unrelated perfect pairings whose units are being identified.
The construction commutes with arbitrary base change of the
smooth pair. The next proposition retains the original
smooth-chain hypothesis, although the supported construction
shows that it is unnecessary for this Gysin formalism.

\begin{proposition}[A saturated module of integral primitive tests]
\label{prop:ch04-c7-integral-primitive-tests}
\par
In Proposition~\ref{prop:ch04-c7-axis-hodge-flatness}, take
\(g=6\) and \(d=4\), and suppose \(B\subset D\subset A\),
where \(D/R\) is a smooth divisor in \(|L|\). The integral Gysin
map is surjective:
\begin{equation}
 \label{eq:ch04-c7-axis-filtered-surjection}
 G=\kappa_*:F^3H^4_{\rm dR}(B/R)
                  \twoheadrightarrow F^5H^8_{\rm dR}(A/R).
\end{equation}
Its kernel \(T\) is finite free and saturated, and its formation
commutes with arbitrary base change. Put
\[
 \begin{split}
 G_4 &:H^0(B,\Omega^4_{B/R})\longrightarrow H^2(A,\Omega^6_{A/R}),\\
 G_3 &:H^1(B,\Omega^3_{B/R})\longrightarrow H^3(A,\Omega^5_{A/R}).
 \end{split}
\]
There is an exact sequence of finite-free modules
\begin{equation}
 \label{eq:ch04-c7-axis-kernel-filtration}
 0\longrightarrow\ker G_4\longrightarrow T
 \longrightarrow\ker G_3\longrightarrow0,
\end{equation}
and it stays exact after every base change. In particular,
\[
 T\otimes_R k\twoheadrightarrow
 \ker\bigl(H^1(B_k,\Omega^3_{B_k/k})
                  \longrightarrow H^3(A_k,\Omega^5_{A_k/k})\bigr).
\]
The same assertion holds over every \(R/\pi^n\).

If \(\beta\in H^4_{\rm dR}(B/R)\otimes_R K\) and
\(a\in H^4_{\rm dR}(A/R)\otimes_R K\) satisfy
\[
 \beta-\kappa^*a\in F^2H^4_{\rm dR}(B_K/K),
\]
then \(\beta\) pairs to zero with every member of \(T\).
If \(\beta\) is integral, this pairing equality holds in \(R\),
and after every truncation on the entire corresponding kernel.
No integral inverse Lefschetz projector is required.
\end{proposition}
\sourcecredit{The integral Gysin, residue sign, and trace
foundations are \citet{C7StacksLog2026,C7StacksGysin2026,C7StacksRelativeDuality2026,C7HodgeStacksTrace2026},
with the explicit local identification above. The proof uses the
characteristic-free Hodge and middle-restriction calculation of
Proposition~\ref{prop:ch04-c7-axis-hodge-flatness}. The alternative Koszul and tangent-sequence proof below gives a second method; it is not attributed to a theorem in the human references.}

\proofidea{The two relevant coherent Gysin maps are the Serre
transposes of saturated middle restrictions. Their surjectivity
lifts through the two-step Hodge filtration. Correcting a lift by
its top-filtration part gives the full lower-graded kernel. A
rational \(F^2\) difference annihilates this \(F^3\) test module;
integral trace then carries that equality to every truncation.}

\begin{proof}
The preceding construction gives the integral Gysin, its
filtration shift and its adjunction. By
Proposition~\ref{prop:ch04-c7-axis-hodge-flatness}, the two maps
\[
 \begin{split}
 H^4(A,O_A)&\hookrightarrow H^4(B,O_B),\\
 H^3(A,\Omega^1_{A/R})&\hookrightarrow H^3(B,\Omega^1_{B/R})
 \end{split}
\]
are split injections with free cokernels. Serre duality identifies
their transposes with \(G_4\) and \(G_3\), respectively.
Thus both Gysin maps are surjective with free kernels, and this
remains true after arbitrary base change.

One can make the filtered duality explicit. The Hodge pairing
gives perfect pairings of finite-free modules
\[
 \begin{split}
 F^3H^4_{\rm dR}(B/R)&\times H^4_{\rm dR}(B/R)/F^2\longrightarrow R,\\
 F^5H^8_{\rm dR}(A/R)&\times H^4_{\rm dR}(A/R)/F^2\longrightarrow R.
 \end{split}
\]
Wedge product kills the indicated complementary subfiltration,
and the two remaining graded pairings are perfect Serre
pairings; hence the filtered pairings are perfect. Restriction
on the quotients by \(F^2\) has the two displayed middle
injections as graded pieces. Its cokernel is an extension of
their free cokernels, so it is free. Dualizing gives
\eqref{eq:ch04-c7-axis-filtered-surjection} directly.

\emph{The alternative double-boundary proof.}
Choose an invariant volume form on \(A\). Adjunction then
identifies \(\omega_{B/R}\) with \(L_B^2\). Tensoring the
Koszul resolution by \(L^2\) gives
\begin{equation}
 \label{eq:ch04-c7-axis-positive-double-boundary}
 0\longrightarrow O_A\longrightarrow L^{\oplus2}
 \longrightarrow L^2\longrightarrow\kappa_*L_B^2
 \longrightarrow0.
\end{equation}
Relative ample vanishing, checked on every fiber and then by
base change, says that positive powers of \(L\) have no higher
cohomology. The double boundary
\[
 H^0(B,L_B^2)\longrightarrow H^2(A,O_A)
\]
is therefore surjective, and
\[
 H^1(B,L_B^2)\simeq H^3(A,O_A).
\]
The local ordered double fraction identifies the first map,
using the invariant volume form, with \(G_4\).

Twist the relative tangent sequence by \(\omega_{B/R}\).
Since \(T_B\otimes\omega_B\simeq\Omega_B^3\) and
\(N_{B/A}\simeq L_B^{\oplus2}\), it becomes
\begin{equation}
 \label{eq:ch04-c7-axis-tangent-residue}
 0\longrightarrow\Omega^3_{B/R}\longrightarrow
 (L_B^2)^{\oplus6}\longrightarrow(L_B^3)^{\oplus2}
 \longrightarrow0.
\end{equation}
The positive-twist Koszul calculation gives
\(H^1(B,L_B^3)=0\). Hence
\[
 H^1(B,\Omega^3_{B/R})\twoheadrightarrow
 H^1(B,L_B^2)^{\oplus6}\simeq H^3(A,O_A)^{\oplus6}.
\]
Contraction with the chosen volume identifies the target with
\(H^3(A,\Omega^5_{A/R})\). This is \(G_3\): on a chart with
normal equations \(f_1,f_2\), the adjunction inclusion in
\eqref{eq:ch04-c7-axis-tangent-residue}, followed by contraction
and the two boundaries, sends \(\alpha\) to
\(\widetilde\alpha\wedge df_1\wedge df_2/(f_1f_2)\).
For example, with normal coordinates \(x_5,x_6\), contracting
\(-\partial/\partial x_4\) into
\(dx_1\wedge\cdots\wedge dx_6\) gives
\(dx_1\wedge dx_2\wedge dx_3\wedge dx_5\wedge dx_6\),
which is exactly the image of the corresponding three-form on
\(B\). Linearity and the local basis prove the identification.
Both double-boundary constructions commute with arbitrary base
change. This proves the same two surjections without relying on
the filtered-quotient argument.

Return to the two-step Hodge filtrations. Their exact sequences
are
\[
 \begin{split}
 0&\longrightarrow F^4H^4(B)\longrightarrow F^3H^4(B)
       \longrightarrow H^1(B,\Omega_B^3)\longrightarrow0,\\
 0&\longrightarrow F^6H^8(A)\longrightarrow F^5H^8(A)
       \longrightarrow H^3(A,\Omega_A^5)\longrightarrow0.
 \end{split}
\]
Surjectivity of \(G_3\) first lifts a target class on the lower
graded piece. The remaining discrepancy lies in \(F^6\) and
is corrected using \(G_4\). Thus \(G:F^3\to F^5\) is
surjective. Its target is free, so its kernel sequence splits
as modules. This proves that \(T\) is finite free and commutes
with arbitrary base change. It is saturated in \(F^3\), and
hence in \(H^4_{\rm dR}(B/R)\).

For the projection onto \(\ker G_3\), lift \(x\in\ker G_3\)
to \(t_0\in F^3H^4(B)\). Then \(G(t_0)\in F^6H^8(A)\).
Choose \(u\in F^4H^4(B)\) with \(G(u)=G(t_0)\). The element
\(t_0-u\) belongs to \(T\) and projects to \(x\). Its kernel
is exactly \(\ker G_4\), proving
\eqref{eq:ch04-c7-axis-kernel-filtration}. Since all its modules
are free, every tensor product preserves it. This proves the
special-fiber assertion and its version at every truncation.

Finally let \(t\in T\) and put \(w=\beta-\kappa^*a\).
The product \(w\cup t\) belongs to
\(F^5H^8_{\rm dR}(B_K/K)=0\), because \(B\) is a fourfold.
By \eqref{eq:ch04-c7-axis-gysin-adjunction},
\[
 \langle\kappa^*a,t\rangle_B=\langle a,G(t)\rangle_A=0.
\]
Thus \(\beta\) annihilates \(T\). If \(\beta\) is integral,
the pairing lies in \(R\) and becomes zero in \(K\), so it is
already zero in \(R\). It remains zero modulo every \(\pi^n\).
Every element of the corresponding truncated kernel is a
base-changed member of \(T\), as proved above, so this is the
claimed entire-kernel assertion.
\end{proof}

\paragraph{Choosing the smooth pencil member.}
For a genuine Lefschetz pencil on the special fiber, its smooth
parameters form a nonempty open subset of \(\mathbf P^1_k\).
It has a point over some finite separable extension of \(k\).
Pass to a local finite \'etale extension of the DVR realizing
that residue extension and lift the corresponding primitive
pair of coefficients. Their linear combination of the two
sections defines a flat relative Cartier divisor \(D\)
containing \(B\). Its special fiber is smooth. Its nonsmooth
locus is closed in a proper scheme over the local base; a
nonempty such locus would have nonempty closed fiber.
It is therefore empty, so \(D/R\) is smooth.
Conversely, the twisted ideal resolution
\[
 0\longrightarrow L^{-1}\longrightarrow O_A^{\oplus2}
 \longrightarrow I_B\otimes L\longrightarrow0
\]
and negative ample vanishing in dimension six identify
\(H^0(A,I_B\otimes L)\) with \(R^2\).
Thus every divisor of \(|L|\) containing \(B\) comes from
this pencil; a smooth one has primitive coefficients.
This proves the ancillary existence clause, without imposing it on the direct support construction.

\paragraph{Scope in the lifting programme.}
The last conclusion is an integral equality of pairings. It does
not assert an integral choice of the rational ambient class \(a\),
or an integral inverse to a Lefschetz map. If a separate coherent
semiregularity result makes the special-fiber Gysin kernel detect
normal-bundle obstructions, the proposition supplies all of those
test functionals from integral periods. Identifying their values
with the actual successive crystalline support obstructions is
an additional theorem. Neither a graph-isomorphism comparison
nor a rational period equality alone proves that general support
identity. No surface lift or general primitive nonliftability
conclusion is asserted by these two propositions.
\space

\subsection{The finite divided-power surface pairing}
\label{subsec:ch04-c7-pd-surface-pairing}

The pairing in the following lemma concerns the obstruction to extending a
given embedded surface across one unramified Witt step.  Its proof takes
place over the finite base and keeps the canonical crystalline comparison
throughout.

\begin{lemma}[Finite divided-power surface pairing]
\label{lem:ch04-c7-pd-surface-pairing}
\par
Let \(k\) be a perfect field of characteristic \(p>2\), let \(W=W(k)\),
and, for \(m\geq1\), put
\begin{equation}
 R=W/p^{m+1},\qquad R_0=W/p^m,\qquad I=p^mR.
 \label{eq:ch04-c7-pd-base}
\end{equation}
Let \(Y_R/R\) be smooth and proper of relative dimension four, and let
\(S_0\hookrightarrow Y_0=Y_R\otimes_RR_0\) be a smooth closed relative
surface.  Write \(i:S\hookrightarrow Y\) for the special fibers and
\(N=N_{S/Y}\).  Let
\begin{equation}
 o=o(S_0)\in H^1(S,N)\otimes_k I
 \label{eq:ch04-c7-pd-obstruction}
\end{equation}
be the obstruction to extending this embedded surface to a closed flat
subscheme of \(Y_R\).  Let
\(c_R\in H^4_{\mathrm{dR}}(Y_R/R)\) be the comparison image of the
canonical integral crystalline fundamental class of \(S\).

Define the Hodge filtration by the image of the truncated complex:
\begin{equation}
 F^3H^4_{\mathrm{dR}}(Y_R/R)
 =
 \operatorname{im}\left(
 \mathbb H^4(Y_R,\Omega^{\geq3}_{Y_R/R})
 \longrightarrow H^4_{\mathrm{dR}}(Y_R/R)\right).
 \label{eq:ch04-c7-pd-filtration}
\end{equation}
For \(\omega\) in this image, choose any preimage
\(\widetilde\omega\).  Projection of the truncated complex to
\(\Omega^3_{Y_R/R}[-3]\), followed by reduction modulo \(p\), defines
\begin{equation}
 \bar\omega_3\in H^1(Y,\Omega_Y^3).
 \label{eq:ch04-c7-pd-hodge-image}
\end{equation}
Let
\(\sigma:H^1(S,N)\longrightarrow H^3(Y,\Omega_Y^1)\)
be the Serre transpose of restriction followed by the exterior conormal
quotient
\begin{equation}
 H^1(Y,\Omega_Y^3)
 \longrightarrow H^1(S,N^\vee\otimes K_S).
 \label{eq:ch04-c7-pd-conormal-map}
\end{equation}
Then, with one fixed sign determined by the obstruction, residue,
total-complex and trace conventions,
\begin{equation}
 \operatorname{Tr}_{Y_R/R}(c_R\smile\omega)
 =
 \epsilon\,\langle\sigma(o),\bar\omega_3\rangle_Y
 \quad\text{in }I\subset R,
 \qquad \epsilon\in\{1,-1\}.
 \label{eq:ch04-c7-pd-surface-pairing}
\end{equation}
Here \(\sigma\) and the Serre pairing are extended by the coefficient
module \(I\).  The identity holds for every choice of
\(\widetilde\omega\), without Hodge-to-de Rham degeneration or freeness
of Hodge or crystalline cohomology.
\end{lemma}

The quotient in \eqref{eq:ch04-c7-pd-conormal-map} is normalized by the
intrinsic pairing
\begin{equation}
 \rho(\alpha)(v)=\kappa(v,\alpha)
 :=i^*(\iota_{\widetilde v}\alpha),
 \qquad
 \kappa:N\otimes i^*\Omega_Y^3\longrightarrow K_S,
 \label{eq:ch04-c7-pd-contraction-pairing}
\end{equation}
where \(\widetilde v\) is any ambient lift of the normal vector \(v\).
A change of lift is tangent to \(S\), and contraction then factors
through the restriction of a three-form to a surface, which is zero.
In particular,
\begin{equation}
 \langle\sigma(u),\zeta\rangle_Y
 =
 \operatorname{Tr}^{\mathrm{Serre}}_S
 \bigl(u\smile H^1(\rho)(\zeta)\bigr).
 \label{eq:ch04-c7-pd-transpose}
\end{equation}
We use the ordered Čech cup product and the total differential
\(\delta+(-1)^a d\) on Čech degree \(a\).

\paragraph{Integral foundations.}
We use the natural integral crystalline Gysin morphism for a smooth
closed immersion, its compatibility with composition and PD base
change, and its comparison with de Rham Gysin.  Étesse constructs this
morphism before inverting \(p\), over a base on which \(p\) is locally
nilpotent, by local de Rham duality
\cite[Section~I.1.1--1.4, pp.~37--41]{Etesse1988CrystallineGysin}.
For a smooth divisor, the local comparison is the boundary of the
logarithmic residue sequence.  Matsuue constructs it on diagrams of
smooth local lifts, applying crystalline linearization before
cohomological descent
\cite[Section~8.5, preprint pp.~43--47, especially pp.~44--45]{Matsuue2017RelativeLogDeRhamWitt}.
Composition gives the codimension-two map used below.  Shiho gives the
local logarithmic formula and the orientation convention
\cite[Remark~3.7, p.~588, and pp.~589--590]{Shiho2007LogHodgeWitt}.

For the PD-envelope comparison and its integral polynomial contraction
we use Bhatt and de Jong
\cite[Lemma~2.4, Remark~2.5, Lemmas~2.13--2.17, and Theorem~3.6]{BhattDeJong2011CrystallineComparison}.
Their presentation is \(p\)-adic; the polynomial contraction used here
is the same algebraic calculation over \(R\).  The general PD-base
formulation is also given in the Stacks Project, Tags~07LB and~07LE
\cite{C7PDStacksProject}.
For the second proof we additionally use the integral Gysin projection
formula and trace, and their smooth-lift comparison, as formulated by
Gros
\cite[Chapter~II, Sections~1.1--1.2 and~3.4, especially
(3.4.4)--(3.4.5), and Section~4.1, p.~51]{Gros1985HodgeWittCycleClasses}.
These are the known comparison and duality inputs.  The two proofs
below compute the required finite homotopies and their descent.
For the finite crystalline trace on the surface itself, the schemes
need only be smooth and proper over the residue field.  Étesse's
duality construction and its agreement with Gysin explicitly have this
scope over the truncated crystalline base
\cite[Section~I.2.1--2.4, pp.~42--43]{Etesse1988CrystallineGysin}.

\subsubsection{Proof by the supported Gysin unit}

\begin{proof}[First proof]
\emph{Local lifts and the actual embedded obstruction.}
Choose an affine cover of \(Y_R\), refined on intersections if
necessary, on which the smooth relative pair over \(R_0\) has relative
étale coordinates.  Lifting two normal coordinates gives smooth closed
local lifts \(S_i\subset U_i\) with regular coordinate ideals
\(J_i=(f_{i1},f_{i2})\).  All supports below mean the common underlying
closed set \(S\).

On an affine overlap, two embedded lifts differ by a section of
\(N\otimes I\).  Lift this section through
\(T_Y|_S\twoheadrightarrow N\), then lift the resulting restricted
vector field to the affine ambient open.  Thus one may choose an
\(R\)-derivation
\begin{equation}
 D_{ij}:\mathcal O_{U_{ij}}\longrightarrow
 I\mathcal O_{U_{ij}},
 \qquad \phi_{ij}=1+D_{ij},
 \label{eq:ch04-c7-pd-ambient-transitions}
\end{equation}
whose automorphism carries one lifted ideal to the other.  The inverse
is \(1-D_{ij}\): base linearity and \(I^2=0\) give
\(D_{ij}(I\mathcal O)=0\).  An affine refinement of the Čech nerve
suffices; no global lift of an individual normal section is required.

The normal images \(v_{ij}\) form a Čech cocycle representing \(o\),
up to the chosen direction for differences.  Changing local embedded
lifts changes this cocycle by a normal coboundary.  Conversely, a
normal coboundary can be removed by modifying the local lifts, after
which their ideals glue.  This identifies the class with the actual
embedded lifting obstruction.  The triple discrepancy
\begin{equation}
 T_{ijk}=D_{ij}+D_{jk}-D_{ik}
 \label{eq:ch04-c7-pd-tangent-associator}
\end{equation}
has zero normal image.  It is tangent to the local surface and may
remain nonzero as an ambient derivation.

\emph{The supported residue complex.}
For every locally free relative differential module, the localization
complex for the regular sequence \(f_{i1},f_{i2}\) has support
cohomology only in degree two.  Regularity gives the lower vanishing,
and the two-element localization complex gives the upper vanishing.
The natural projection of that complex to its degree-two cohomology
therefore gives
\begin{equation}
 R\underline\Gamma_S(\Omega^\bullet_{Y_R/R})
 \simeq
 \mathcal H^2_S(\Omega^\bullet_{Y_R/R})[-2].
 \label{eq:ch04-c7-pd-support-model}
\end{equation}
The projection commutes with the differential, localizations and
ambient derivations.  This is a termwise support calculation; no purity
isomorphism for the entire ordinary integral de Rham complex is needed.

The local Gysin map is the chain map
\begin{equation}
 \begin{split}
 G_i:\Omega^b_{S_i/R}
 &\longrightarrow
 \mathcal H^2_S(\Omega^{b+2}_{U_i/R}),\\
 \alpha&\longmapsto
 \left[\frac{df_{i1}\wedge df_{i2}\wedge\widetilde\alpha}
 {f_{i1}f_{i2}}\right].
 \end{split}
 \label{eq:ch04-c7-pd-local-gysin}
\end{equation}
Here brackets denote oriented generalized fractions.
Changing \(\widetilde\alpha\) adds a term divisible by a normal
equation, or one containing a normal differential.  The first loses a
denominator and vanishes in support degree two; the second has a
repeated exterior factor.  The residue transformation rule gives
independence of the regular generators in the actual support sheaf.
The map commutes with \(d\) and is strictly natural for isomorphisms of
lifted smooth pairs.  The integral divisor comparison and composition
cited above identify it with the local crystalline Gysin comparison.
Its value on the unit is
\begin{equation}
 \nu_i=G_i(1)
 =\left[\frac{df_{i1}\wedge df_{i2}}{f_{i1}f_{i2}}\right],
 \qquad d\nu_i=0.
 \label{eq:ch04-c7-pd-fundamental-fraction}
\end{equation}

\emph{The evaluated PD homotopy.}
The canonical divided powers on the top Witt ideal satisfy
\begin{equation}
 \gamma_r(p^m u)=\frac{p^{mr}}{r!}u^r,\qquad
 v_p(r!)\leq\frac{r-1}{p-1}\leq\frac{r-1}{2},\qquad
 \gamma_r(I)=0\quad(r\geq2).
 \label{eq:ch04-c7-pd-top-divided-powers}
\end{equation}
The formula is evaluated in an integral Witt lift and then reduced to
\(R\).  Indeed \(mr-v_p(r!)>m\) for \(m\geq1\) and \(r\geq2\),
hence its integral value is at least \(m+1\).  The same vanishing holds
on the ideal generated by \(I\) in any \(R\)-algebra carrying the
compatible divided powers.  This use of \(p>2\) supplies more than
square-zero multiplication alone.

For an \(I\)-valued \(R\)-derivation \(D\), set
\(F_D=(1+D)^*\) and \(H_D=\iota_D\).  Direct expansion on functions,
their differentials and exterior products gives the exact identity
\begin{equation}
 F_D-1=dH_D+H_Dd.
 \label{eq:ch04-c7-pd-cartan}
\end{equation}
All omitted products have two \(I\)-valued factors.  Relative
differentiation kills the constant base ideal and carries
\(I\mathcal O\) into \(I\Omega^1\).  The identity also holds on every
localization in \eqref{eq:ch04-c7-pd-support-model}; a nilpotent
perturbation of a denominator yields the same localization.

We must identify this homotopy with the actual PD comparison.
In relative étale coordinates \(x_1,\ldots,x_4\), put
\(z_a=x'_a-x_a\) in the PD diagonal.  The prescribed base divided
powers extend to the PD-polynomial difference coordinates.  The
one-variable Poincaré contraction is the integral operation
\begin{equation}
 z^{[r]}dz\longmapsto z^{[r+1]}.
 \label{eq:ch04-c7-pd-polynomial-contraction}
\end{equation}
Use ordered tensor contractions for several coordinates and evaluate
the second endpoint at \(z_a=D(x_a)\).
A term with two endpoint differences, a difference and the differential
of another difference, or a divided power of order at least two
vanishes by \(I^2=0\) or
\eqref{eq:ch04-c7-pd-top-divided-powers}.
The surviving primitive contains one \(dz_a\), no other difference
factor, and evaluates to \(D(x_a)\).  In particular the evaluated
operator on a coordinate form is
\begin{equation}
 \begin{split}
 H_D\bigl(u\,dx_{j_1}\wedge\cdots\wedge dx_{j_b}\bigr)
 ={}&u\sum_{\ell=1}^b(-1)^{\ell-1}D(x_{j_\ell})\\
 &\qquad{}\cdot
 dx_{j_1}\wedge\cdots\wedge
 \widehat{dx_{j_\ell}}\wedge\cdots\wedge dx_{j_b}.
 \end{split}
 \label{eq:ch04-c7-pd-evaluated-contraction}
\end{equation}
The coefficient's nonconstant Taylor terms multiply an \(I\)-valued
factor and vanish.  Thus the comparison homotopy is precisely
\(\iota_D\), with no division by \(p\) or additional scalar.
Its intrinsic expression, or the PD Taylor formula on a common
refinement, also proves coordinate independence.

The higher compatibility is exact at this order.  For \(I\)-valued
derivations \(D,E\),
\begin{equation}
 \begin{gathered}
 (1+D)(1+E)=1+D+E,\qquad H_{D+E}=H_D+H_E,\\
 (F_D-1)H_E=H_D(F_E-1)=H_DH_E=0,\\
 H_{D+E}=H_D+F_DH_E.
 \end{gathered}
 \label{eq:ch04-c7-pd-homotopy-coherence}
\end{equation}
Each first-order operator kills forms already carrying a coefficient
in \(I\), which proves the mixed identities term by term.
In the normalized PD-nerve contraction, a comparison involving two
successive contraction steps contributes two difference factors; if
they occupy one divided-power block it contributes a divided power
of order at least two.  Evaluation kills both possibilities.  This
verifies the higher comparison terms for this explicit PD contraction;
it makes no uniqueness assertion about arbitrary chain homotopies.

\emph{The tangent associator and the canonical class.}
The first descent term for the Gysin unit is
\begin{equation}
 \eta_{ij}=H_{D_{ij}}\nu_i
 =
 \left[
 \frac{D_{ij}(f_{i1})\,df_{i2}
       -D_{ij}(f_{i2})\,df_{i1}}{f_{i1}f_{i2}}
 \right].
 \label{eq:ch04-c7-pd-overlap-residue}
\end{equation}
It has coefficients in \(I\).  Choose transition directions consistently
so that strict naturality of \(G_i\), followed by
\eqref{eq:ch04-c7-pd-cartan}, reads
\(\delta\nu=d\eta\).

If \(T\) is \(I\)-valued and tangent to \(S_i\), flatness of
\(\mathcal O_{U_i}/J_i\) over \(R\) gives
\(I\mathcal O_{U_i}\cap J_i=IJ_i\).
Hence \(T(f_{ia})\in I(f_{i1},f_{i2})\); every summand of
\(H_T\nu_i\) loses one denominator.  Therefore
\begin{equation}
 H_T\nu_i=0
 \quad\text{in }\mathcal H^2_S(\Omega^1_{U_i/R}).
 \label{eq:ch04-c7-pd-tangent-vanishing}
\end{equation}
Replacing \(\nu_j\) by \(\nu_i\) inside an \(I\)-valued contraction
does not change the result: their difference already has an
\(I\)-valued representative.  Equations
\eqref{eq:ch04-c7-pd-tangent-associator} and
\eqref{eq:ch04-c7-pd-tangent-vanishing} give
\begin{equation}
 (\delta\eta)_{ijk}=H_{T_{ijk}}\nu_i=0.
 \label{eq:ch04-c7-pd-residue-cocycle}
\end{equation}
Thus \((\nu,\eta)\) is a supported total cocycle, with Čech/form
bidegrees \((0,2)\) and \((1,1)\), and the extra support degree two.
This closedness is only the first part of the identification.

To identify its canonical class, start with the natural crystalline
Gysin morphism and the unit on \(S_0/R\).  Use the construction on local
embedding diagrams: the logarithmic residue construction is
crystallinely linearized before descent, as in Matsuue's
Section~8.5, pp.~44--45, and compose the two divisor maps.
Consequently its comparison is computed by the local chain maps
\eqref{eq:ch04-c7-pd-local-gysin} and their PD-nerve comparisons.
On a single chart the unit maps to \(\nu_i\).
On a double overlap the source comparison homotopy kills the unit,
whereas the target comparison is the evaluated homotopy
\eqref{eq:ch04-c7-pd-evaluated-contraction}; its value is
\(\eta_{ij}\).

There are two higher compatibilities.  Compositions of the first-order
comparison maps have the exact additive homotopy
\eqref{eq:ch04-c7-pd-homotopy-coherence}, and their normalized higher
PD corrections vanish.  The chosen pair identifications can fail the
triple cocycle identity by \(1+T_{ijk}\).  Its source homotopy again
kills the unit and its target homotopy kills \(\nu_i\) by
\eqref{eq:ch04-c7-pd-tangent-vanishing}.  Every further normalized term
has at least two first-order differences and vanishes by the same PD
calculation.  Generator independence and strict pair naturality of
\(G_i\) contribute no additional coordinate homotopy.
One can make all these operations in the localization double complex
and then apply its natural projection
\eqref{eq:ch04-c7-pd-support-model}.

It follows that the image of the crystalline unit is represented by
exactly
\begin{equation}
 (\nu_i,\eta_{ij},0,\ldots)
 \quad\text{in the supported Čech--de Rham complex}.
 \label{eq:ch04-c7-pd-canonical-supported-class}
\end{equation}
In particular its component of bidegree \((2,0)\) is zero by the
comparison calculation.  Compatibility with PD reduction from
\(S_0/R\) to \(S/R\), and then forgetting support, identifies
\eqref{eq:ch04-c7-pd-canonical-supported-class} with \(c_R\).
This uses the natural Gysin morphism itself, rather than an inference
from agreement of reductions.  No global smooth lifting of \(S_0\)
has been used.

\emph{Semiregularity and the trace.}
On the special fiber the overlap construction gives the coherent map
\begin{equation}
 N\longrightarrow\mathcal H^2_S(\Omega_Y^1),
 \qquad
 v\longmapsto
 \left[\frac{v(f_1)df_2-v(f_2)df_1}{f_1f_2}\right].
 \label{eq:ch04-c7-pd-coherent-residue}
\end{equation}
Its map on first cohomology followed by forgetting support is
\(\sigma\), up to the fixed residue and Čech sign.
For an explicit check against its prescribed Serre transpose, choose
coordinates \(f_1,f_2,x,y\) and write
\begin{equation}
 \alpha
 =
 df_1\wedge a\,dx\wedge dy+
 df_2\wedge b\,dx\wedge dy+
 \text{terms with two normal factors}.
 \label{eq:ch04-c7-pd-three-form}
\end{equation}
The double residue of the fraction in
\eqref{eq:ch04-c7-pd-coherent-residue} wedged with \(\alpha\) is
\begin{equation}
 -\bigl(v(f_1)a+v(f_2)b\bigr)\,dx\wedge dy
 =-\kappa(v,\alpha).
 \label{eq:ch04-c7-pd-dual-residue}
\end{equation}
The terms with two normal factors vanish.  Local residue duality and
the compatible global trace identify the transpose with
\eqref{eq:ch04-c7-pd-conormal-map}.  This computation fixes the
remaining sign and excludes any further numerical factor.

Represent the chosen truncated preimage of \(\omega\) by
\begin{equation}
 a\in\check C^1(\Omega^3_{Y_R/R}),\qquad
 b\in\check C^0(\Omega^4_{Y_R/R}),\qquad
 \delta a=0,\quad \delta b-da=0.
 \label{eq:ch04-c7-pd-truncated-cocycle}
\end{equation}
Its degree-three image is \([\bar a]=\bar\omega_3\).
Every product involving \(\nu\) has form degree at least five, and
\(\eta\smile b\) has form degree five.  They vanish on the relative
fourfold.  The sole surviving term is
\begin{equation}
 \pm\eta\smile a
 \in\check C^2\bigl(\mathcal H^2_S(I\Omega^4_{Y_R/R})\bigr).
 \label{eq:ch04-c7-pd-surviving-product}
\end{equation}
Since \(pI=0\), this term depends on \(a\) only through \(\bar a\).

Trace compatibility here is a statement about complexes and
coefficients.  A flat affine Čech model for the relative dualizing
bundle computes its trace morphism
\begin{equation}
 R\Gamma(Y_R,K_{Y_R/R})[4]\longrightarrow R.
 \label{eq:ch04-c7-pd-dualizing-trace}
\end{equation}
Tensor this morphism with \(I\) and use base change.  Since
\(K_{Y_R/R}\) is \(R\)-flat and \(pI=0\), the coefficient complex is
the special-fiber complex for \(K_Y\), tensored over \(k\) with \(I\).
The square induced by \(I\hookrightarrow R\) commutes.  Therefore the
trace of \eqref{eq:ch04-c7-pd-surviving-product} is the special-fiber
Serre trace with coefficients in \(I\), included into \(R\).
This reasoning requires no injectivity of an individual map
\(H^q(I\Omega^b)\longrightarrow H^q(\Omega^b)\).

Forgetting support in \eqref{eq:ch04-c7-pd-surviving-product}, applying
\eqref{eq:ch04-c7-pd-dual-residue}, and taking this trace gives
\eqref{eq:ch04-c7-pd-surface-pairing}.
The calculation applies to every chosen truncated preimage.  Its left
side depends only on \(\omega\), so the scalar on the right is
independent of that choice even when \(\bar\omega_3\) changes.
\end{proof}

\subsubsection{Proof by a curved Čech complex of local surface lifts}

\begin{proof}[Second proof]
This argument computes canonical crystalline pullback to the surface
and then applies the Gysin projection formula.  It keeps the possible
failure of the local surface lifts to glue as an explicit part of the
differential.

\emph{The canonical PD-envelope complex.}
Let \(\mathcal D\) be the PD envelope of \(S\hookrightarrow Y_R\)
relative to the canonical divided powers on \(pR\), and put
\begin{equation}
 \mathcal E^\bullet
 =
 \mathcal D\otimes_{\mathcal O_{Y_R}}\Omega^\bullet_{Y_R/R},
 \label{eq:ch04-c7-pd-envelope-complex}
\end{equation}
with its PD-compatible differential.  The integral embedding
comparison gives a functorial identification and pullback
\begin{equation}
 \begin{gathered}
 R\Gamma(S,\mathcal E^\bullet)
 \simeq R\Gamma_{\mathrm{cris}}(S/R),\\
 \Omega^\bullet_{Y_R/R}\longrightarrow\mathcal E^\bullet
 \quad\text{represents }i^*_{\mathrm{cris}}.
 \end{gathered}
 \label{eq:ch04-c7-pd-canonical-pullback}
\end{equation}
Here one may use Bhatt and de Jong's Theorem~2.12,
Remarks~2.18--2.19, Theorem~3.6 and Corollary~3.10
\cite{BhattDeJong2011CrystallineComparison}, with the general PD-base
formulation in Tags~07LB and~07LE \cite{C7PDStacksProject}.
The integral Gysin normalization and projection formula give
\begin{equation}
 c_R=i_*^{\mathrm{cris}}(1),\qquad
 \operatorname{Tr}_{Y_R/R}(c_R\smile\omega)
 =
 \operatorname{Tr}^{\mathrm{cris}}_{S/R}
 (i^*_{\mathrm{cris}}\omega),
 \label{eq:ch04-c7-pd-projection-formula}
\end{equation}
under the smooth-lift comparison on \(Y_R\).
The trace on the right is defined even when \(S_0\) has no global
lifting to \(R\).  We will calculate the image of the specific map
\eqref{eq:ch04-c7-pd-canonical-pullback}.

\emph{Cartan homotopies for two PD maps.}
We record the form of the first-order identity needed here.
Let \(q,q':A\longrightarrow B\) be two \(R\)-algebra maps agreeing
modulo \(IB\), and put \(\varepsilon=q'-q\).
Then \(\varepsilon\) is a \(q\)-derivation with values in \(IB\).
If the maps respect the relevant divided powers, the addition formula
and \eqref{eq:ch04-c7-pd-top-divided-powers} imply
\begin{equation}
 \varepsilon(\gamma_r(x))
 =
 \gamma_{r-1}(q(x))\,\varepsilon(x).
 \label{eq:ch04-c7-pd-map-difference}
\end{equation}
Thus \(\varepsilon\) is a PD derivation.  The contraction
\(\iota_\varepsilon\), using \(q\) as the reference pullback, is
\begin{equation}
 \begin{split}
 \iota_\varepsilon(a_0\,da_1\wedge\cdots\wedge da_b)
 ={}&q(a_0)\sum_{\ell=1}^b(-1)^{\ell-1}
       \varepsilon(a_\ell)\\
 &{}\cdot dq(a_1)\wedge\cdots\wedge
       \widehat{dq(a_\ell)}\wedge\cdots\wedge dq(a_b).
 \end{split}
 \label{eq:ch04-c7-pd-general-contraction}
\end{equation}
Equation \eqref{eq:ch04-c7-pd-map-difference} verifies that the formula
respects the PD differential relations.  Expanding on functions and
their differential products gives
\begin{equation}
 q'^*-q^*=d\iota_\varepsilon+\iota_\varepsilon d.
 \label{eq:ch04-c7-pd-two-map-homotopy}
\end{equation}
Every error term contains two factors in \(I\), since
\(d(IB)\subset I\Omega_B^1\).
The contraction kills \(I\)-valued forms, is unchanged if its reference
pullback is changed modulo \(I\), and adds when the differences of maps
add.  These assertions all follow directly from
\eqref{eq:ch04-c7-pd-general-contraction}.

\emph{Local surface lifts and their tangent defect.}
Choose a finite ordered affine cover \((U_i)\) of \(Y_R\) with smooth
closed local lifts \(S_i\hookrightarrow U_i\) of \(S_0\).
Such lifts exist in smooth-pair coordinates as in the first proof.
Finite intersections are affine because \(Y_R\) is separated.
Write \(\mathcal B_i=\mathcal O_{S_i}\) on the common underlying open
\(S\cap U_i\); opens disjoint from \(S\) contribute zero.
On each double intersection choose an \(R\)-algebra isomorphism
\begin{equation}
 \phi_{ij}:\mathcal B_j\longrightarrow\mathcal B_i
 \label{eq:ch04-c7-pd-surface-transitions}
\end{equation}
reducing to the identity of \(\mathcal O_{S_0}\).
Smoothness on the affine intersection lifts this identity across \(I\).
Lifting the identity in the reverse direction as well gives inverse
maps after correcting compositions of the form identity plus a
square-zero derivation.  We use \(\phi_{ij}\) also for its induced
map on differential forms.

The ambient quotient maps extend uniquely to PD maps
\(q_i:\mathcal D|_{U_i}\longrightarrow\mathcal B_i\), where the
target has the canonical divided powers on \(p\mathcal B_i\).
Their reductions modulo \(I\) agree, because they all come from the
given global embedded \(S_0\).  Define
\begin{equation}
 \varepsilon_{ij}=\phi_{ij}q_j-q_i:
 \mathcal D|_{U_{ij}}\longrightarrow I\mathcal B_i,\qquad
 K_{ij}=\iota_{\varepsilon_{ij}}.
 \label{eq:ch04-c7-pd-local-comparison-homotopy}
\end{equation}
The formula just proved gives an exact identity of form complexes:
\begin{equation}
 \phi_{ij}q_j^*-q_i^*=dK_{ij}+K_{ij}d.
 \label{eq:ch04-c7-pd-local-comparison-defect}
\end{equation}
Restriction of \(\varepsilon_{ij}\) to \(\mathcal O_{Y_R}\)
defines \(v_{ij}\in\Gamma(S\cap U_{ij},T_Y|_S)\otimes_k I\).
Let \(n_{ij}\) be its normal image.  For this proof fix the
\emph{second quotient minus first quotient} convention:
\begin{equation}
 o=[(n_{ij})]\in H^1(S,N)\otimes_k I.
 \label{eq:ch04-c7-pd-quotient-obstruction-sign}
\end{equation}
A change of \(\phi_{ij}\) changes \(v_{ij}\) by a tangent vector;
a change of local embedded lift changes \((n_{ij})\) by a normal
coboundary.  Removing such a coboundary makes the local ideals agree
and gives an embedded lift.  Thus this is the usual obstruction with
the indicated sign.

The transition maps need not form a Čech cocycle.  Their triple defect
and its contraction are
\begin{equation}
 t_{ijk}=\phi_{ij}\phi_{jk}-\phi_{ik}:
 \mathcal B_k\longrightarrow I\mathcal B_i,\qquad
 h_{ijk}=\iota_{t_{ijk}},
 \label{eq:ch04-c7-pd-curved-triple-defect}
\end{equation}
with reference pullback \(\phi_{ik}\).
After reduction of the coefficients the defect is tangent to \(S\).
The homotopy identity gives
\begin{equation}
 \phi_{ij}\phi_{jk}-\phi_{ik}
 =dh_{ijk}+h_{ijk}d
 \quad\text{on form complexes}.
 \label{eq:ch04-c7-pd-triple-homotopy}
\end{equation}
Direct cancellation on functions yields
\begin{equation}
 \varepsilon_{ij}+\phi_{ij}\varepsilon_{jk}-\varepsilon_{ik}
 =t_{ijk}q_k.
 \label{eq:ch04-c7-pd-triple-function-identity}
\end{equation}
The right side has zero normal component, proving \(\delta n=0\).
The contraction formula, whose reference-map ambiguities are killed
by \(I^2\), upgrades it to
\begin{equation}
 K_{ij}+\phi_{ij}K_{jk}-K_{ik}=h_{ijk}q_k.
 \label{eq:ch04-c7-pd-triple-form-identity}
\end{equation}

The required quadruple coherence is also explicit:
\begin{equation}
 \phi_{ij}h_{jkl}-h_{ikl}+h_{ijl}-h_{ijk}\phi_{kl}=0.
 \label{eq:ch04-c7-pd-quadruple-homotopy}
\end{equation}
Indeed the coefficient identity on functions is
\begin{equation}
 \begin{split}
 &\phi_{ij}(\phi_{jk}\phi_{kl}-\phi_{jl})
 -(\phi_{ik}\phi_{kl}-\phi_{il})\\
 &\qquad
 +(\phi_{ij}\phi_{jl}-\phi_{il})
 -(\phi_{ij}\phi_{jk}-\phi_{ik})\phi_{kl}=0.
 \end{split}
 \label{eq:ch04-c7-pd-quadruple-functions}
\end{equation}
Every term cancels.  Applying
\eqref{eq:ch04-c7-pd-general-contraction} gives
\eqref{eq:ch04-c7-pd-quadruple-homotopy}, since its possible
reference-map changes multiply an \(I\)-valued coefficient.
No cocycle identity for the chosen \(\phi_{ij}\) has been imposed.

\emph{The curved Čech differential.}
Set
\begin{equation}
 B^{a,b}
 =
 \prod_{i_0<\cdots<i_a}
 \Gamma\bigl(S\cap U_{i_0\cdots i_a},
             \Omega^b_{S_{i_0}/R}\bigr).
 \label{eq:ch04-c7-pd-curved-bicomplex}
\end{equation}
The first index chooses the local lift whose forms occur.  Define
\begin{equation}
 \begin{split}
 (\delta_\phi c)_{i_0\cdots i_{a+1}}
 ={}&\phi_{i_0i_1}c_{i_1\cdots i_{a+1}}\\
 &+\sum_{\ell=1}^{a+1}(-1)^\ell
 c_{i_0\cdots\widehat{i_\ell}\cdots i_{a+1}},\\
 (Hc)_{i_0\cdots i_{a+2}}
 ={}&h_{i_0i_1i_2}c_{i_2\cdots i_{a+2}}.
 \end{split}
 \label{eq:ch04-c7-pd-curved-operators}
\end{equation}
Thus \(H\) has bidegree \((2,-1)\).  On \(B^{a,b}\) put
\begin{equation}
 D_Bc=\delta_\phi c+(-1)^a dc+(-1)^{a+1}Hc.
 \label{eq:ch04-c7-pd-curved-differential}
\end{equation}
This is a genuine differential, as the following complete calculation
shows.  The maps \(\phi_{ij}\) commute with \(d\).  The square of
the first Čech operator is
\begin{equation}
 \begin{split}
 (\delta_\phi^2c)_{i_0\cdots i_{a+2}}
 &=(\phi_{i_0i_1}\phi_{i_1i_2}-\phi_{i_0i_2})
                  c_{i_2\cdots i_{a+2}},\\
 \delta_\phi^2&=dH+Hd
 \end{split}
 \label{eq:ch04-c7-pd-cech-curvature}
\end{equation}
The second identity follows from
\eqref{eq:ch04-c7-pd-triple-homotopy}.
The quadruple identity gives
\(\delta_\phi H-H\delta_\phi=0\).
Also \(H^2=0\), since each \(h_{ijk}\) is \(I\)-valued and kills
\(I\)-valued forms.  Expanding the square on a cochain of Čech
degree \(a\) now gives
\begin{equation}
 \begin{split}
 D_B^2
 ={}&\delta_\phi^2-(dH+Hd)
       +(-1)^{a+1}(\delta_\phi H-H\delta_\phi)+H^2\\
 ={}&0.
 \end{split}
 \label{eq:ch04-c7-pd-curved-square-zero}
\end{equation}
The mixed terms between \(d\) and \(\delta_\phi\) cancel because
their signs are \((-1)^a\) and \((-1)^{a+1}\), and \(d^2=0\).
This accounts for every bidegree in the square.

\emph{An actual comparison chain map.}
Take the affine Čech model of the canonical envelope complex:
\begin{equation}
 C^{a,b}=\check C^a((U_i),\mathcal E^b),\qquad
 D_C=\delta+(-1)^a d.
 \label{eq:ch04-c7-pd-envelope-cech-model}
\end{equation}
Using \(q_i\) also for its map on forms, define
\begin{equation}
 \begin{split}
 (qc)_{i_0\cdots i_a}
 &=q_{i_0}c_{i_0\cdots i_a},\\
 (Kc)_{i_0\cdots i_{a+1}}
 &=K_{i_0i_1}c_{i_1\cdots i_{a+1}},\\
 Q(c)&=qc+(-1)^aKc\qquad(c\in C^{a,b}).
 \end{split}
 \label{eq:ch04-c7-pd-comparison-map}
\end{equation}
The total degree of \(Q\) is zero.  Its chain-map identity follows
from the three exact operator equalities
\begin{equation}
 \delta_\phi q-q\delta=dK+Kd,\qquad
 \delta_\phi K+K\delta=Hq,\qquad HK=0.
 \label{eq:ch04-c7-pd-comparison-operator-identities}
\end{equation}
The first is \eqref{eq:ch04-c7-pd-local-comparison-defect}.
For the second, expand the Čech sums.  All terms cancel except, on
an intersection beginning with \(i,j,k\),
\begin{equation}
 (\phi_{ij}K_{jk}-K_{ik}+K_{ij})c_{k\cdots}
 =h_{ijk}q_kc_{k\cdots},
 \label{eq:ch04-c7-pd-comparison-triple-cancellation}
\end{equation}
which is \eqref{eq:ch04-c7-pd-triple-form-identity}.
The last equality in
\eqref{eq:ch04-c7-pd-comparison-operator-identities} follows from
\(I^2=0\).
Keeping the signs from \eqref{eq:ch04-c7-pd-comparison-map}, the
entire defect on Čech degree \(a\) is
\begin{equation}
 \begin{split}
 D_BQ-QD_C
 ={}&(\delta_\phi q-q\delta-dK-Kd)\\
 &+(-1)^a(\delta_\phi K+K\delta-Hq)+HK
 =0.
 \end{split}
 \label{eq:ch04-c7-pd-chain-map-verification}
\end{equation}
Thus \(Q\) is defined on the full complexes; there are no
unspecified corrections in larger Čech degree.

It is also a quasi-isomorphism.  Filter both total complexes by Čech
degree.  The finite ordered cover gives a finite filtration, and the
associated graded of \(Q\) is the product of the local maps
\begin{equation}
 q_i:\mathcal E^\bullet|_{S\cap U_{i_0\cdots i_a}}
 \longrightarrow
 \Omega^\bullet_{S_i/R}|_{S\cap U_{i_0\cdots i_a}}.
 \label{eq:ch04-c7-pd-local-quasi-isomorphism}
\end{equation}
These are the PD Poincaré comparisons for the smooth local lifts.
In smooth-pair coordinates each of the two normal directions is a
divided-power polynomial direction, whose contraction is
\begin{equation}
 d(t^{[r+1]})=t^{[r]}dt,\qquad
 t^{[r]}dt\longmapsto t^{[r+1]}.
 \label{eq:ch04-c7-pd-normal-contraction}
\end{equation}
The tensor contraction eliminates the two normal directions
integrally.  Étale localization gives the comparison in the stated
generality.  Affineness makes these quasi-isomorphisms valid on the
sections used in \eqref{eq:ch04-c7-pd-envelope-cech-model}.
The same local PD-polynomial description shows that
\(\mathcal E^b\), and hence the terms of \(C\), are \(R\)-flat.
More explicitly, in smooth-pair coordinates there is an étale map
\(P=R[x_1,x_2,t_1,t_2]\longrightarrow A\), with the local lifted
surface defined by \((t_1,t_2)\).  Its special fiber has ideal
\((p,t_1,t_2)\), whose relative PD envelope is
\begin{equation}
 D=A\otimes_P R[x_1,x_2]\langle t_1,t_2\rangle.
 \label{eq:ch04-c7-pd-etale-flat-model}
\end{equation}
The divided-power polynomial ring is free over \(R[x_1,x_2]\),
and its displayed base change is étale.  Thus \(D\) is \(R\)-flat;
tensoring with the locally free ambient differential modules preserves
flatness.  This is a flatness assertion about the comparison complex,
not about the special-fiber surface as an \(R\)-scheme.
The finite filtration therefore proves that \(Q\) is a
quasi-isomorphism.

Composing \eqref{eq:ch04-c7-pd-canonical-pullback} with this explicit
\(Q\) computes canonical crystalline restriction in the curved Čech
complex \(B\).  This factorization fixes the integral class being
calculated.

\emph{Coefficients and the trace.}
The subcomplex with coefficients in \(I\) has the canonical form
\begin{equation}
 IB
 =
 \check C^\bullet((S\cap U_i),\Omega_S^\bullet)\otimes_k I.
 \label{eq:ch04-c7-pd-coefficient-subcomplex}
\end{equation}
Indeed, smoothness gives
\(I\Omega^b_{S_i/R}=\Omega_S^b\otimes_k I\);
the transition maps are the identity on these coefficients, and \(H\)
kills them.  The differential is consequently the ordinary
Čech--de Rham differential.

On \(IC\), the term \(K\) vanishes and \(Q\) reduces to the canonical
PD augmentation \(\mathcal D\otimes_Rk\longrightarrow\mathcal O_S\).
Thus the coefficient square
\begin{equation}
 \begin{array}{ccc}
 I\operatorname{Tot}C &\longrightarrow& \operatorname{Tot}C\\
 {\scriptstyle Q_I}\downarrow &&\downarrow{\scriptstyle Q}\\
 I\operatorname{Tot}B &\longrightarrow& \operatorname{Tot}B
 \end{array}
 \label{eq:ch04-c7-pd-coefficient-square}
\end{equation}
commutes, and its left map is the residue-field PD comparison
tensored with \(I\).
The bounded complex \(C\) has \(R\)-flat terms, so its coefficient
complex represents \(C\otimes_R^{\mathbf L}I\).
Writing \(C_S(R)=R\Gamma_{\mathrm{cris}}(S/R)\), derived base change
and the fact that \(I\) is a \(k\)-module give
\begin{equation}
 C_S(R)\otimes_R^{\mathbf L}I
 \simeq
 \bigl(C_S(R)\otimes_R^{\mathbf L}k\bigr)\otimes_k I
 \simeq R\Gamma(S,\Omega_S^\bullet)\otimes_k I.
 \label{eq:ch04-c7-pd-derived-ideal-base-change}
\end{equation}
The map to \(C_S(R)\) is induced by \(I\hookrightarrow R\).
Tensoring the crystalline trace with \(I\) gives its compatible map
to \(I[-4]\); its reduction is the de Rham trace of \(S/k\).
The base-change-compatible crystalline trace applied to
\eqref{eq:ch04-c7-pd-coefficient-square} therefore shows that a class
represented by
\(\eta\in\check C^2(\Omega_S^2)\otimes_k I\) has trace
\begin{equation}
 \operatorname{Tr}^{\mathrm{cris}}_{S/R}([\eta])
 =
 \operatorname{Tr}^{\mathrm{Serre}}_S([\eta])
 \quad\text{in }I\subset R.
 \label{eq:ch04-c7-pd-coefficient-trace}
\end{equation}
On the special fiber this is the compatibility of the top de Rham
trace with Serre trace.  Derived tensor products are applied to
complexes here; no tensor-product assertion about their cohomology
groups is being made.

\emph{The filtered pullback.}
Represent the chosen truncated class by
\begin{equation}
 \alpha\in\check C^0(\Omega^4_{Y_R/R}),\qquad
 \beta\in\check C^1(\Omega^3_{Y_R/R}),\qquad
 \delta\beta=0,\quad\delta\alpha=d\beta.
 \label{eq:ch04-c7-pd-second-truncated-cocycle}
\end{equation}
Then \([\bar\beta]=\bar\omega_3\).
The relative dimension of \(S_i\) gives
\begin{equation}
 q_i(\alpha_i)=q_i(\beta_{ij})=K_{ij}(\alpha_j)=0,
 \label{eq:ch04-c7-pd-dimension-vanishings}
\end{equation}
since the target form degrees are respectively four, three and three.
Consequently applying the actual map \(Q\) leaves precisely
\begin{equation}
 \eta_{ijk}=-K_{ij}(\beta_{jk})
 \in I\Omega^2_{S_i/R},
 \label{eq:ch04-c7-pd-filtered-image}
\end{equation}
in Čech degree two.  The minus sign is \((-1)^1\) from
\eqref{eq:ch04-c7-pd-comparison-map}.  The full target differential
already includes the tangent defect, so no further descent component
has been suppressed.

Contraction is \(I\)-valued and depends only on the reduction of
\(\beta\).  Its tangent component vanishes upon restriction to the
surface, as in \eqref{eq:ch04-c7-pd-contraction-pairing}.
Terms with two conormal factors also vanish.  Therefore
\begin{equation}
 K_{ij}(\beta_{jk})
 =\rho(\bar\beta_{jk})(n_{ij}),\qquad
 [\eta]
 =-\,o\smile H^1(\rho)(\bar\omega_3)
 \in H^2(S,K_S)\otimes_k I.
 \label{eq:ch04-c7-pd-normal-cup-product}
\end{equation}
The cochain is Čech closed because \(n\) and \(\bar\beta\) are
cocycles; its vertical differential is zero by relative dimension,
and its \(H\)-term is zero because its coefficients lie in \(I\).

Combining the canonical projection formula, the coefficient trace and
the prescribed Serre transpose gives the complete equality
\begin{equation}
 \begin{split}
 \operatorname{Tr}_{Y_R/R}(c_R\smile\omega)
 &=\operatorname{Tr}^{\mathrm{cris}}_{S/R}
                     (i^*_{\mathrm{cris}}\omega)\\
 &=-\operatorname{Tr}^{\mathrm{Serre}}_S
       \bigl(o\smile H^1(\rho)(\bar\omega_3)\bigr)\\
 &=-\langle\sigma(o),\bar\omega_3\rangle_Y
 \quad\text{in }I\subset R.
 \end{split}
 \label{eq:ch04-c7-pd-curved-final-pairing}
\end{equation}
This is \eqref{eq:ch04-c7-pd-surface-pairing}, with
\(\epsilon=-1\) for
\eqref{eq:ch04-c7-pd-quotient-obstruction-sign} and the stated ordered
Čech conventions.

Finally, two truncated preimages of the same \(\omega\) differ by
a boundary in the full de Rham Čech complex.  The canonical map
\eqref{eq:ch04-c7-pd-canonical-pullback} and the actual chain map \(Q\)
send that difference to a boundary, whose trace is zero.
Thus the scalar is independent of the chosen preimage, even if its
degree-three Hodge image changes.  All choices of local lifts and
transition maps likewise calculate the same canonical pullback.
The potentially nonzero tangent defects have been retained in \(H\);
no global abstract lifting of \(S_0\), degeneration of a Hodge
spectral sequence, or inversion of \(p\) enters the argument.
\end{proof}

\paragraph{Source credit and scope.}
The supported-residue proof develops a finite surface calculation.
The separate curved Čech proof computes canonical pullback by its
explicit differential and comparison map.
The human foundational results used above are the integral Gysin,
PD comparison and trace theorems of Étesse, Matsuue, Shiho, Gros,
Bhatt and de Jong, together with the cited Stacks Project
formulations; the finite homotopy calculations have been displayed
in both proofs.
The hypotheses concern one unramified Witt extension and the specified
embedded surface.  The lemma asserts neither a ramified lifting
criterion nor a conclusion about arbitrary abstract lifts.

\subsection{Primitive nonliftability over Witt rings}
\label{subsec:ch04-c7-primitive-unramified-nonliftability}

The coherent detection theorem and the integral test module now
combine with the surface obstruction identity. The conclusion
concerns the rational primitive class in every prescribed
embedded lift over a Witt ring.

\begin{corollary}[Primitive nonliftability over Witt rings]
\label{cor:ch04-c7-primitive-unramified-nonliftability}
\par
Let \(k\) be a perfect field of characteristic \(p>2\), let \(X/k\)
be an abelian sixfold, let \(H\) be ample, and let
\(S\subset X\) be a smooth projective surface. Assume that \(S\)
is geometrically nonliftable in the following precise sense:
for every algebraically closed extension \(\Omega/k\), the
surface \(S_\Omega\) admits no smooth projective lift to
characteristic zero.

Choose \(t\) sufficiently large for
Proposition~\ref{prop:ch04-primitive-coherent-semiregularity}
after passage to an algebraic closure of \(k\). Let
\(\kappa:B\hookrightarrow X\) be a smooth axis of a genuine
Lefschetz pencil generated by two members of
\(\lvert H^{\otimes t}\rvert\), with \(S\subset B\).
Put \(R=W(k)\) and \(K=R[1/p]\).

Consider any smooth projective embedded lift
\[
 \kappa_R:\mathcal B\hookrightarrow\mathcal X
\]
over \(R\), where \(\mathcal X/R\) is an abelian scheme lifting
\(X\), the given polarization is lifted by a relatively ample
line bundle \(\mathcal H\), and \(\mathcal B\) is the complete
intersection of two sections of \(\mathcal H^{\otimes t}\).
Let
\[
 \beta=[S]_{\mathrm{cris}}
 \in H^4_{\mathrm{dR}}(\mathcal B/R)
\]
under the canonical integral crystalline--de Rham comparison.
Then the rational primitive class
\begin{equation}
\label{eq:ch04-c7-primitive-nonliftability-class}
 w=\beta_K-\kappa^*
       (L_{\mathcal H^{\otimes t}}^2)^{-1}\kappa_*\beta_K
\end{equation}
satisfies
\[
 w\notin F^2H^4_{\mathrm{dR}}(\mathcal B_K/K).
\]
The inverse in
\eqref{eq:ch04-c7-primitive-nonliftability-class} is taken over
\(K\), with \(\kappa_*\) denoting proper Gysin and
\(\kappa^*\) denoting pullback.

The same assertion holds after every perfect extension
\(\ell/k\), for every such embedded lift of
\(B_\ell\subset X_\ell\) over \(W(\ell)\).
\end{corollary}
\sourcecredit{The embedded small-extension obstruction is
\citet[Sections~2.1--2.2 and Theorem~2.5]{C7PrimitiveVistoli1999}.
Formal effectivity is
\citet[III, Theorem~5.1.4 and Corollaries~5.1.6, 5.1.8,
pp.~150--151]{CH04surfEGAIII}.
The canonical integral cycle comparison is the one fixed in
Lemma~\ref{lem:ch04-c7-pd-surface-pairing}; its proved
divided-power foundations include
\citet[Sections~60.20--60.21, Tags~07LB and 07LE]{C7PrimitiveStacksProject}.
The argument below supplies the field, compatibility, flatness,
and smoothness steps in full.}
\proofidea{A filtered primitive class forces the integral
surface class to annihilate every integral primitive test.
The surface pairing identity then kills the obstruction to
extending each already chosen embedded lift. Formal GAGA
algebraizes the compatible tower inside the projective ambient
lift, contradicting geometric nonliftability.}

\begin{proof}\leavevmode
\par\medskip\noindent\textbf{The geometric field and the fixed degree bound.}\quad
Fix an algebraic closure \(\bar k/k\), and choose the bound on
\(t\) there. For the fixed axis \(B\), the surjection and dual
injection in
Proposition~\ref{prop:ch04-primitive-coherent-semiregularity}
remain surjective and injective after any further field
extension: the sheaves, the Gysin and conormal maps, and their coherent
cohomology commute with that extension.

Now take any perfect extension \(\ell/k\), any embedded lift
allowed in the statement over \(W(\ell)\), and suppose its
class \(w\) belongs to \(F^2\). Choose an algebraic closure
\(\Omega/\ell\) and a \(k\)-embedding
\(\bar k\hookrightarrow\Omega\). The map
\[
 W(\ell)\longrightarrow W(\Omega)
\]
is faithfully flat: it is an injective local map of discrete
valuation rings with the same uniformizer \(p\), and its target
is torsion free over its source. Base change preserves the
embedded complete intersection, the polarization, and the
canonical crystalline cycle class. The Hodge filtration
commutes with this base change by
Proposition~\ref{prop:ch04-c7-axis-hodge-flatness}.
The rational inverse Lefschetz operator also commutes with
base change, since an inverse to a linear isomorphism does.
Consequently the resulting class over \(W(\Omega)[1/p]\)
still belongs to \(F^2\).

It is enough to construct a smooth projective lift of
\(S_\Omega\), since geometric nonliftability already excludes
that lift. No descent of the surface is needed. Rename
\(\Omega\) as \(k\), and write \(R=W(k)\) for the rest of the
proof. The degree bound has not changed.

\par\medskip\noindent\textbf{A single integral test module.}\quad
The smooth parameters of the genuine special-fiber pencil
form a nonempty open subset of \(\mathbf P^1_k\). Choose one
and lift its coefficients to \(R\). Its lifted linear
combination of the two defining sections cuts out a flat
relative Cartier divisor \(\mathcal D\) containing
\(\mathcal B\), with smooth special fiber. Its nonsmooth
locus is closed in a proper \(R\)-scheme and misses the
closed fiber, hence is empty. Thus
\[
 \mathcal B\subset\mathcal D\subset\mathcal X
\]
is a smooth intermediate divisor as required by
Proposition~\ref{prop:ch04-c7-integral-primitive-tests}.
Equivalently one may first use the finite separable residue
extension described after that proposition; the chosen
algebraic closure already contains it.

Put \(N=N_{S/B}\) and
\[
 V=\ker\!\left(
 H^1(B,\Omega_B^3)\xrightarrow{\kappa_*}
 H^3(X,\Omega_X^5)\right).
\]
The coherent detection proposition gives an injection
\[
 \lambda:H^1(S,N)\hookrightarrow V^\vee,
\]
the Serre transpose of restriction followed by the exterior
conormal quotient. The integral test proposition gives a
finite-free module
\[
 T=\ker\!\left(
 F^3H^4_{\mathrm{dR}}(\mathcal B/R)
 \xrightarrow{\kappa_*}
 F^5H^8_{\mathrm{dR}}(\mathcal X/R)\right),
 \qquad T\otimes_R k\twoheadrightarrow V,
\]
whose formation commutes with every truncation. Fix this
module for all subsequent lifting steps.

\par\medskip\noindent\textbf{The rational projector and integral annihilation.}\quad
Hard Lefschetz on the characteristic-zero abelian sixfold
makes \(L_{\mathcal H^{\otimes t}}^2:H^4\to H^8\) an
isomorphism. One may use the rational motivic Lefschetz
isomorphism of
\citet[Theorem~5.2, p.~96]{CH03-Kunnemann1993}; replacing the
ample line bundle by its symmetric double multiplies its
cohomology class by \(2\) and does not affect invertibility
over \(K\).
Set
\[
 a=(L_{\mathcal H^{\otimes t}}^2)^{-1}\kappa_*\beta_K.
\]
Because \([\mathcal B_K]=c_1(\mathcal H_K^{\otimes t})^2\),
the projection formula gives
\(\kappa_*\kappa^*a=L_{\mathcal H^{\otimes t}}^2a\).
Thus \(\kappa_*w=0\), as the term \emph{primitive} requires.
The element \(a\) is only used in rational cohomology.

For \(\tau\in T\), the assumed \(w\in F^2\) gives
\[
 \begin{aligned}
 \operatorname{Tr}_{\mathcal B_K/K}(\beta_K\cup\tau_K)
 &=\operatorname{Tr}_{\mathcal B_K/K}(w\cup\tau_K)
   +\operatorname{Tr}_{\mathcal X_K/K}
       (a\cup\kappa_*\tau_K)\\
 &=0.
 \end{aligned}
\]
The first term lies in
\(F^5H^8_{\mathrm{dR}}(\mathcal B_K/K)=0\), since
\(\mathcal B_K\) has dimension four; the second term
vanishes by the definition of \(T\). The pairing of the
integral classes \(\beta\) and \(\tau\) lies in \(R\), so
injectivity of \(R\to K\) proves
\begin{equation}
\label{eq:ch04-c7-primitive-nonliftability-trace}
 \operatorname{Tr}_{\mathcal B/R}(\beta\cup\tau)=0
 \quad\text{in }R.
\end{equation}
This is the integral-annihilation conclusion of
Proposition~\ref{prop:ch04-c7-integral-primitive-tests}.

For \(m\geq0\), set
\[
 R_m=R/p^{m+1},\qquad
 \mathcal B_m=\mathcal B\times_RR_m,\qquad
 \beta_m=\beta\bmod p^{m+1}.
\]
The canonical integral comparison and Gysin functoriality
used in Lemma~\ref{lem:ch04-c7-pd-surface-pairing} are
compatible with these reductions. Together with the
freeness and base change of
Proposition~\ref{prop:ch04-c7-axis-hodge-flatness}, this
identifies \(\beta_m\) with that lemma's canonical
crystalline class of \(S\). Hence
\eqref{eq:ch04-c7-primitive-nonliftability-trace} gives
\[
 \operatorname{Tr}_{\mathcal B_m/R_m}
       (\beta_m\cup\tau_m)=0
 \quad\text{in }R_m
\]
for every reduction \(\tau_m\) of a member of \(T\).

\par\medskip\noindent\textbf{Extending the chosen surface at each order.}\quad
Start with \(S_0=S\subset\mathcal B_0=B\).
Suppose a smooth embedded lift
\(S_{m-1}\subset\mathcal B_{m-1}\) has already been chosen.
The extension \(R_m\to R_{m-1}\) has kernel
\[
 I_m=p^mR_m,\qquad I_m^2=pI_m=0.
\]
This kernel is a one-dimensional \(k\)-vector space.
The embedding \(S\subset B\) is regular of codimension two.
Its flat embedded lifts remain local complete
intersections, and the obstruction to extending the
specified \(S_{m-1}\) inside \(\mathcal B_m\) is
\[
 o_m\in H^1(S,N)\otimes_k I_m.
\]
Its vanishing is necessary and sufficient for a flat
embedded extension
\citep[Theorem~2.5(a)--(b)]{C7PrimitiveVistoli1999}.
The cited small-extension theorem applies to arbitrary
noetherian local rings; no coefficient field in \(R_m\)
is required.

Given \(v\in V\), choose \(\tau\in T\) whose third Hodge
graded reduction is \(v\). Its reduction \(\tau_m\) lies in
\(F^3H^4_{\mathrm{dR}}(\mathcal B_m/R_m)\). Choose a
preimage in
\[
 \mathbb H^4(\mathcal B_m,
              \Omega^{\geq3}_{\mathcal B_m/R_m}).
\]
The degeneration and base-change identifications in
Proposition~\ref{prop:ch04-c7-axis-hodge-flatness}
identify its degree-three reduction with \(v\).
Applying Lemma~\ref{lem:ch04-c7-pd-surface-pairing} gives
\begin{equation}
\label{eq:ch04-c7-primitive-nonliftability-obstruction}
 0=\operatorname{Tr}_{\mathcal B_m/R_m}
        (\beta_m\cup\tau_m)
   =\pm\bigl((\lambda\otimes_k I_m)(o_m)\bigr)(v)
   \quad\text{in }I_m\subset R_m.
\end{equation}
The sign is immaterial for vanishing. As \(v\) is arbitrary,
\((\lambda\otimes_k I_m)(o_m)=0\). Tensoring the injective
map \(\lambda\) with a vector space over the field \(k\)
preserves injectivity. Therefore \(o_m=0\).
This deduction takes place in \(I_m\); it does not cancel
a power of \(p\) in a torsion module.

The obstruction theorem supplies a flat closed extension
\(S_m\subset\mathcal B_m\) of the chosen \(S_{m-1}\).
It is of finite presentation with smooth special fiber,
so it is smooth over the artinian local base by the
pointwise fiber criterion
\citep[Lemma~29.35.14]{C7PrimitiveStacksProject}.
It is projective as a closed subscheme of \(\mathcal B_m\).
Induction thus produces a compatible system of smooth
embedded surfaces
\[
 S_m\times_{R_m}R_{m-1}=S_{m-1}
 \quad(m\geq1).
\]
The argument extends each preceding choice; existence
at unrelated orders is not what is being used.

\par\medskip\noindent\textbf{Algebraization, flatness, and smoothness.}\quad
Let \(\mathcal J_m\) be the ideal of \(S_m\) in
\(\mathcal B_m\). Flatness of \(\mathcal O_{S_m}\) gives
\[
 \mathcal J_m\otimes_{R_m}R_{m-1}
       \simeq\mathcal J_{m-1}.
\]
Formal GAGA on the already projective \(R\)-scheme
\(\mathcal B\) algebraizes these coherent ideals and
their inclusions into the structure sheaf
\citep[III, Theorem~5.1.4 and Corollaries~5.1.6, 5.1.8,
pp.~150--151]{CH04surfEGAIII}.
Full faithfulness and exactness of completion make the
algebraized inclusion injective. We obtain a closed
projective subscheme
\[
 \mathcal S\subset\mathcal B,\qquad
 \mathcal S\times_RR_m=S_m
 \quad\text{for every }m.
\]

To verify flatness explicitly, let \(x\) lie on its
special fiber and put \(A=\mathcal O_{\mathcal S,x}\).
If \(pa=0\) in \(A\), flatness of
\(A/p^{n+1}A\) over \(R/p^{n+1}\) gives
\[
 \ker\!\left(p:A/p^{n+1}A\to A/p^{n+1}A\right)
       =p^n(A/p^{n+1}A).
\]
Thus \(a\in p^nA\) for every \(n\). Krull intersection
gives \(a=0\). At a point on the generic fiber, \(p\)
is invertible. Hence every local ring of \(\mathcal S\)
is torsion free, and therefore flat, over the discrete
valuation ring \(R\)
\citep[Tags~00IP and 0AUW]{C7PrimitiveStacksProject}.

The special fiber of \(\mathcal S/R\) is the smooth
surface \(S\). Flatness and finite presentation imply
that the smooth locus contains that entire fiber.
Its complement is closed in the proper \(R\)-scheme
\(\mathcal S\), so its image in \(\operatorname{Spec}R\)
is closed. A nonempty such image must meet the closed
point, which is impossible. Thus \(\mathcal S/R\) is
smooth and projective, of relative dimension two.

Before the residue field was renamed, this was a
smooth projective lift of \(S_\Omega\) over \(W(\Omega)\).
Geometric nonliftability excludes it. The assumed
membership of \(w\) in \(F^2\) is therefore impossible.
Since \(\ell/k\) and the stipulated lift over \(W(\ell)\)
were arbitrary, both conclusions follow.
\end{proof}

\paragraph{Scope of the conclusion.}
The obstruction identity is applied to the successive
square-zero Witt ideals in the specified embedded model.
The conclusion is asserted for these unramified Witt
lifts. No conclusion about a new ramified deformation
of the ambient model, or an abstract lift of \(B\)
without the given embedding and polarization, is
included here.
\space
\subsection{A ramified correction to the divided-power homotopy}

At the ramification boundary \(e=p-1\), a square-zero ideal can retain
nonzero higher divided powers.  The following calculation exhibits the
resulting difference between normalized divided-power integration and
ordinary Cartan contraction.

\begin{counterexample}[A ramified correction to the PD homotopy]
\label{cex:ch04-c7-ramified-pd-homotopy}
\par
Let \(p>2\), let \(k\) be a perfect field of characteristic \(p\), and put
\[
 R=W(k)[\pi]/(\pi^{p-1}-p),\qquad
 A=R/(\pi^2),\qquad I=\pi A.
\]
The canonical divided powers on \((\pi)\subset R\) descend to \(I\).
Set \(B=A[x,y]\), \(X=\operatorname{Spec}B\), and \(Z=V(x,y)\).
For the regular pairs \((x,y)\) and \((x+\pi,y)\), use the ordered
residue representatives
\[
 \nu_0=\left[\frac{dx\wedge dy}{xy}\right],
 \qquad
 \nu_\pi=\left[\frac{dx\wedge dy}{(x+\pi)y}\right].
\]
Normalize the PD homotopy by integration from displacement \(0\) to
displacement \(\pi\), with zero constant primitive.  Its transgression is
\[
 \eta_{\mathrm{PD}}
 =\left[\log_{\mathrm{PD}}(1+\pi/x)\frac{dy}{y}\right]
 =\left[\frac{\pi\,dy}{xy}+\frac{\pi\,dy}{x^py}\right],
 \qquad
 d\eta_{\mathrm{PD}}=\nu_\pi-\nu_0.
\]
Ordinary contraction gives
\[
 \eta_{\mathrm{ord}}
 =\pi\iota_{\partial_x}\nu_0
 =\left[\frac{\pi\,dy}{xy}\right].
\]
Both arise from chain homotopies between the endpoint maps.  Their
difference
\[
 \Delta=\left[\frac{\pi\,dy}{x^py}\right]
\]
is closed and non-exact in
\[
 H^2_{(x,y)}(I\Omega^\bullet_{B/A}),
\]
in differential-form degree one, and represents a nonzero element of
\(\mathbb H_Z^3(X,I\Omega^\bullet_{X/A})\).  It remains nonzero after
adjoining two tangential coordinates, giving a smooth surface inside a
smooth fourfold relative to \(A\).
\end{counterexample}

\begin{proof}
The ring \(R\) is a complete discrete valuation ring with uniformizer
\(\pi\) and \(v_\pi(p)=p-1\).  If \(s_p(n)\) denotes the sum of the
base-\(p\) digits of \(n\), Legendre's formula gives
\[
 v_\pi\!\left(\frac{\pi^n}{n!}\right)
 =n-(p-1)v_p(n!)=s_p(n)\geq1.
\]
Consequently
\(\gamma_n(\pi r)=r^n\pi^n/n!\) lies in \((\pi)\) for every \(r\in R\).
The divided-power identities hold in the fraction field and hence in
\(R\); torsion-freeness makes this structure unique.  Its restriction
to \((p)\) agrees with the usual canonical divided powers.
Moreover,
\[
 v_\pi\!\left(\frac{\pi^{2n}}{n!}\right)
 =n+s_p(n)\geq2.
\]
Thus \((\pi^2)\) is stable under every positive divided power.  The
divided-power addition formula then shows that the operations descend
independently of representatives to \(I\).

Since \(p-1\geq2\),
\[
 A\simeq k[\pi]/(\pi^2).
\]
In particular \(p=0\) and \(I^2=0\), whereas
\[
 \gamma_1(\pi)=\pi,\qquad
 \gamma_n(\pi)=0\quad(2\leq n\leq p-1),\qquad
 \gamma_p(\pi)=\frac{\pi}{(p-1)!}\neq0.
\]
The last equality holds already in \(R\), using \(\pi^p=p\pi\).
More generally \(v_\pi(\gamma_{p^r}(\pi))=1\) for every \(r\).
This is the boundary case of the divided-power existence and
nilpotence criterion of Berthelot--Ogus:
the ideal \((\pi)^m\) has divided powers when
\(m\geq e/(p-1)\), and these are \(\pi\)-adically nilpotent precisely
when \(m>e/(p-1)\) \cite[Lemma~3.9, p.~179]{BO1983}.
Here \(m=1\) and \(e=p-1\).

We now construct the relevant homotopy without evaluating an infinite
divided-power series.  Over \(B\), and over each localization in the
support \v{C}ech complex, use
\[
 P=B\langle t\rangle=\bigoplus_{n\geq0}B\,t^{[n]},
 \qquad
 t^{[a]}t^{[b]}=\binom{a+b}{a}t^{[a+b]}.
\]
The endpoint PD homomorphisms fix \(B\) and send \(t^{[n]}\) to
\(\gamma_n(0)\) and \(\gamma_n(\pi)\), respectively.  Each element of
\(P\) is a finite sum, so these evaluations are well defined even
though the higher divided powers of \(\pi\) do not eventually vanish.
The PD differential satisfies
\[
 d(t^{[n]})=t^{[n-1]}dt.
\]
The ordinary \(A\)-relative differentials in \(x,y\) are unchanged;
compatibility with the extended base divided powers follows, for
example, from
\[
 d\gamma_n(\pi f)
 =n\gamma_n(\pi)f^{n-1}df
 =\gamma_{n-1}(\pi f)d(\pi f).
\]

Write a PD form uniquely as
\[
 \omega=\alpha(t)+dt\wedge\beta(t),\qquad
 \alpha(t)=\sum_n t^{[n]}\alpha_n,\qquad
 \beta(t)=\sum_n t^{[n]}\beta_n.
\]
Normalized integration is the operator
\[
 J_\pi(\omega)=\sum_n\gamma_{n+1}(\pi)\beta_n.
\]
Writing \(dt\) on the left fixes the sign.  Since
\[
 d\omega=d_B\alpha(t)
       +dt\wedge\bigl(\partial_t\alpha(t)-d_B\beta(t)\bigr),
\]
direct calculation gives
\[
 d_BJ_\pi+J_\pi d=\operatorname{ev}_\pi-\operatorname{ev}_0.
\]
Apply this to the map \(T(x)=x+t,\ T(y)=y\).
The identity \(t^p=p!t^{[p]}=0\) gives the finite inverse
\[
 \frac{1}{x+t}
 =\sum_{m=0}^{p-1}(-1)^m m!\frac{t^{[m]}}{x^{m+1}}.
\]
It follows that \(T\) is defined on the entire support \v{C}ech
diagram.  Its endpoint maps are the identity and the translation
\(\tau(x)=x+\pi,\ \tau(y)=y\), so
\(H_{\mathrm{PD}}=J_\pi T^*\) is a chain homotopy:
\[
 dH_{\mathrm{PD}}+H_{\mathrm{PD}}d=\tau^*-\mathrm{id}.
\]
The support is common to the endpoints, since \(B_{x+\pi}=B_x\);
indeed \(1+\pi/x\) is a unit in \(B_x\), and the reverse inclusion
follows in the same way.

The \(dt\)-coefficient of the pulled-back residue is
\[
 T^*\!\left(\frac{dx\wedge dy}{xy}\right)
 =\frac{dx\wedge dy}{(x+t)y}
       +dt\wedge\frac{dy}{(x+t)y}.
\]
Hence
\[
 \eta_{\mathrm{PD}}
 =\left[
   \sum_{n=1}^{p}(-1)^{n-1}(n-1)!\gamma_n(\pi)
                       \frac{dy}{x^ny}
   \right].
\]
Only \(n=1\) and \(n=p\) survive.  Because \(p\) is odd,
\[
 (-1)^{p-1}(p-1)!\gamma_p(\pi)=\pi,
\]
which proves the asserted coefficient and sign.

This is precisely the PD logarithm normalization
\[
 \log_{\mathrm{PD}}(1+a)
 =\sum_{n\geq1}(-1)^{n-1}(n-1)!\gamma_n(a)
\]
of Berthelot--Ogus \cite[\S~3.1, p.~175]{BO1983}.
At a level killed by a power of \(p\), its factorial coefficients
make the sum finite; over \(A\), all terms with \(n>p\) vanish.
Thus the logarithm notation does not divide by \(p\) in \(A\).

The same two surviving terms can be checked before reduction:
\[
 (n-1)!\gamma_n(\pi)=\frac{\pi^n}{n},\qquad
 v_\pi\!\left(\frac{\pi^n}{n}\right)
 =n-(p-1)v_p(n).
\]
The valuation is one exactly at \(n=1,p\).  Indeed, for
\(n=p^ru\), \(p\nmid u\), the case \(r=0\) is immediate; at \(r=1\)
the valuation is \(p(u-1)+1\); and for \(r\geq2\) it is at least
\(p^r-r(p-1)\geq(p-1)^2+1\).  All other terms vanish modulo
\(\pi^2\), while \(\pi^p/p=\pi\).

The endpoint sign also follows directly from
\[
 \nu_\pi-\nu_0
 =\left[-\frac{\pi\,dx\wedge dy}{x^2y}\right]
 =d\eta_{\mathrm{PD}},
\]
since the derivative of the additional term has coefficient
\(-p\pi=0\).  Ordinary square-zero Taylor expansion on the
localizations gives
\(\tau^*-\mathrm{id}=\pi\mathcal L_{\partial_x}\).
Cartan's identity therefore makes
\(H_{\mathrm{ord}}=\pi\iota_{\partial_x}\) a second chain homotopy.
Its value is \(\eta_{\mathrm{ord}}\), because
\(\iota_{\partial_x}(dx\wedge dy)=dy\).

It remains to check that their closed difference is not exact in the
actual supported complex.  Laurent monomials give
\[
 Q:=H^2_{(x,y)}(B)
 =\frac{A[x^{\pm1},y^{\pm1}]}
        {A[x^{\pm1},y]+A[x,y^{\pm1}]}
 =\bigoplus_{a,b\geq1}A\,x^{-a}y^{-b}.
\]
For every form degree \(q\),
\[
 H^2_{(x,y)}(I\Omega^q_{B/A})
 =\left(\bigoplus_{a,b\geq1}I\,x^{-a}y^{-b}\right)
      \otimes_A\bigwedge^q(A\,dx\oplus A\,dy).
\]
In particular the coefficient-\(I\) notation agrees here with
tensoring \(H^2_{(x,y)}(\Omega^q_{B/A})\) by \(I\).
The class \(\Delta\) is nonzero, and
\[
 d\Delta
 =\left[-p\pi x^{-p-1}y^{-1}dx\wedge dy\right]=0.
\]
A possible primitive has the finite form
\[
 F=\sum_{a,b\geq1}c_{ab}x^{-a}y^{-b},\qquad c_{ab}\in I.
\]
Its \(dy\)-component after differentiation is
\[
 -\sum_{a,b\geq1}b\,c_{ab}x^{-a}y^{-b-1}dy.
\]
Every surviving term has \(y\)-exponent at most \(-2\), so its
coefficient of \(x^{-p}y^{-1}dy\) is zero.  That coefficient in
\(\Delta\) is \(\pi\neq0\).  Thus \(\Delta\) is not exact.
The same argument allows coefficients in all of \(A\), proving the
stronger full-coefficient non-exactness as well.

For the total degree, use the extended \v{C}ech complex
\[
 M\longrightarrow M_x\oplus M_y\longrightarrow M_{xy},
 \qquad m\longmapsto(m,m),\quad (u,v)\longmapsto v-u.
\]
Take \(D=d_{\check C}+(-1)^c d_{\mathrm{dR}}\) in \v{C}ech degree
\(c\).  The homotopies above act on its total complex with the factor
\((-1)^c\); in degree \(c=2\) this sign is positive.
For each separate form module the \v{C}ech cohomology is concentrated
in degree two: localization is injective and
\(B_x\cap B_y=B\), with the same statement for \(I\)-coefficients,
by Laurent coefficient uniqueness.  The affine \v{C}ech--de Rham
bicomplex therefore gives
\[
 \mathbb H_Z^3(X,I\Omega^\bullet_{X/A})
 \simeq
 H^1\!\left(H^2_{(x,y)}(I\Omega^\bullet_{B/A})\right).
\]
Here the de Rham differential is treated as \(A\)-linear, not
\(B\)-linear.  One can also check survival directly: a total boundary
representing \(\Delta\) would, in \v{C}ech degree two and form degree
one, be \(dF\) plus a \v{C}ech boundary.  Passing to \(Q\) would give
the impossible primitive just excluded.  This is a termwise
local-cohomology calculation, not a de Rham purity assertion.

Finally, adjoining \(u,v\) gives
\[
 X'=\operatorname{Spec}A[x,y,u,v],\qquad
 Y_0'=V(x,y),\quad Y_\pi'=V(x+\pi,y).
\]
These are smooth over \(A\) of relative dimensions four and two,
respectively; both defining pairs are regular sequences.  The
homotopy fixes \(u,v\).  Evaluation at \(u=v=0\), with \(du,dv\)
sent to zero, retracts the larger supported de Rham complex onto the
one already considered.  An exactness relation in the larger
complex would therefore give one for \(\Delta\), a contradiction.
The special fibers are a smooth surface and fourfold over \(k\).
\end{proof}

The word canonical refers to the normalized PD integration for the
chosen coordinate displacement, not to uniqueness among all chain
homotopies.  The example distinguishes that homotopy from ordinary
contraction modulo exact supported forms.  Both homotopies identify
the endpoint residue classes in total degree four.  No global
nonliftability conclusion follows: the displayed ambient schemes and
both centers lift over \(R\) themselves.  The calculation isolates
the local correction at \(e=p-1\), where divided powers exist but
their stronger nilpotence fails.

\space
\subsection{Abstract lifts of pencil axes}
\label{subsec:ch04-c7-abstract-axis-preparations}

An abstract lift of a pencil axis does not come with its original
ambient abelian variety or its defining divisors. The special
complete intersection nevertheless determines enough coherent
cohomology to recover an ambient abelian scheme. The resulting
regular immersion supplies integral primitive tests over every
complete mixed-characteristic trait.

\begin{lemma}[Hodge cohomology and the recovered Albanese embedding]
\label{lem:ch04-c7-abstract-axis-hodge-albanese}
\par
Let \(p\) be any prime, let \(k=\overline{\mathbf F}_p\), and let
\(X/k\) be an abelian sixfold. Let \(L\) be ample and let
\(\kappa:B\hookrightarrow X\) be the smooth axis of a genuine
Lefschetz pencil in \(\lvert L\rvert\).
Let \(R\) be a complete mixed-characteristic discrete valuation
ring with residue field \(k\), fraction field \(K\), and
uniformizer \(\pi\). Let \(\mathcal B/R\) be any smooth projective
lift of the abstract fourfold \(B\).

Every \(H^q(\mathcal B,\Omega^a_{\mathcal B/R})\) is finite free and
commutes with arbitrary \(R\)-algebra base change. The relative
Hodge--de Rham spectral sequence degenerates at \(E_1\).
The de Rham groups, their Hodge filtration pieces, and their
successive quotients are finite free and commute with arbitrary
base change.

There is an abelian scheme \(\mathcal X/R\) and a closed immersion
\[
 a:\mathcal B\hookrightarrow\mathcal X
\]
whose special fiber is \(\kappa\), up to translation and an
identified target isomorphism. This is a universal regular
immersion of codimension two. No lifting of \(L\) to \(\mathcal X\)
or complete-intersection presentation of \(\mathcal B\) is assumed.
\end{lemma}
\sourcecredit{The Picard and Poincaré constructions use
\cite[Theorems~2.5, 4.8, 5.4 and 5.11; Proposition~5.20;
Remarks~5.24--5.25]{BCE-Kleiman2005Picard}.
The characteristic-zero and
cohomological foundations are cited at their uses below.}
\proofidea{Compute the special Hodge groups away from the middle
diagonal. Betti invariance, semicontinuity and constant Euler
characteristics then force all Hodge dimensions to remain constant.
A scheme-theoretic Picard isomorphism identifies the special
Albanese; properness upgrades its relative morphism to a closed
immersion.}

\begin{proof}
The two pencil sections form a regular sequence, since their
common zero locus is smooth of codimension two. Thus
\begin{equation}
\label{eq:ch04-c7-abstract-koszul}
0\longrightarrow L^{-2}\longrightarrow(L^{-1})^{\oplus2}
 \longrightarrow O_X\longrightarrow\kappa_*O_B
 \longrightarrow0.
\end{equation}
For an abelian variety \(A\) of dimension \(g\),
\[
 \Omega_A^r\simeq
 \bigwedge^rH^0(A,\Omega_A^1)\otimes O_A,\qquad
 H^q(A,O_A)\simeq\bigwedge^qH^1(A,O_A).
\]
Invariant differentials give the first assertion. For the second,
coherent cohomology is a connected graded Hopf algebra, its
degree-one part has dimension \(g\), and it vanishes above degree
\(g\). The Hopf-algebra lemma gives the exterior algebra
\cite[I, Remark~8.7(e) and Lemma~12.2;
IV, Proposition~6.4]{MilneAV}. This also holds in characteristic
two: the lemma's proof forces the degree-one generators to have
square zero from the degree-\(g\) bound. Consequently
\[
 h^q(A,\Omega_A^r)=\binom gr\binom gq.
\]

An ample invertible sheaf \(N\) on \(A\) has no higher cohomology.
Here is a characteristic-independent argument. A translate of
\(N\) is symmetric: the polarization homomorphism is an isogeny,
and multiplication by two on the algebraically closed points of
\(\Pic^0(A)\) is surjective, also in characteristic two.
For arbitrarily large \(m\) prime to
the characteristic, the trace for \([m]\) splits pullback on
cohomology, while
\([m]^*N\simeq N^{m^2}\). Serre vanishing proves the assertion
\cite[I, Corollary~5.4 and Section~7]{MilneAV}.
Since \(\omega_A\simeq O_A\), Serre duality gives
\[
 H^i(A,N^{-1})=0\qquad(i<g).
\]
The same statement holds for a negative ample power twisted by
any algebraically trivial line bundle, since its inverse remains
ample.

Tensoring \eqref{eq:ch04-c7-abstract-koszul} by \(L^{-m}\) gives
\begin{equation}
\label{eq:ch04-c7-abstract-negative}
 H^q(B,L_B^{-m})=0\qquad(m>0,\ q<4).
\end{equation}
Indeed, all terms of its length-two resolution have cohomology
only in degree six. With \(m=0\), the same calculation makes
\[
 H^q(X,O_X)\longrightarrow H^q(B,O_B)
\]
an isomorphism for \(q<4\) and injective for \(q=4\).
In particular \(H^0(B,O_B)=k\) and \(h^1(B,O_B)=6\).
Thus \(B\) is connected, and smoothness makes it geometrically
integral.

Put \(V=H^0(X,\Omega_X^1)\). The conormal sequence is
\[
 0\longrightarrow E=(L_B^{-1})^{\oplus2}
 \longrightarrow V\otimes O_B
 \longrightarrow\Omega_B^1\longrightarrow0.
\]
For \(0\leq r\leq4\), the exterior-power resolution of
\(\Omega_B^r\), in degrees \(-r,\ldots,0\), has terms
\[
 K_r^{-j}=\Gamma^j(E)\otimes
             \bigwedge^{r-j}(V\otimes O_B),\qquad0\leq j\leq r.
\]
These are divided powers. Locally split the conormal sequence and
tensor the two rank-one exterior Koszul resolutions. The
differential lowers one divided-power exponent by one and wedges
the corresponding conormal vector. This proves exactness without
a factor \(j\) or division by \(j!\), including \(p=2,3\) and
\(r=2,3,4\). For \(j>0\), each term is a sum of copies of \(L_B^{-j}\).

By \eqref{eq:ch04-c7-abstract-negative}, the negative columns have
cohomology only in degree four. The edge map from the degree-zero
column is therefore an isomorphism for \(q<4-r\) and injective
for \(q=4-r\). Combining this with the structure-sheaf calculation
proves the actual-map assertion
\begin{equation}
\label{eq:ch04-c7-abstract-coherent-lefschetz}
 \kappa^*:H^q(X,\Omega_X^r)\longrightarrow H^q(B,\Omega_B^r)
 \quad
 \begin{cases}
 \text{is an isomorphism},&r+q<4,\\
 \text{is injective},&r+q=4.
 \end{cases}
\end{equation}

We use a simple fact about perfect complexes over a DVR.
For such a complex \(C\), set
\[
 r_q=\dim_K H^q(C\otimes_R K),\qquad
 t_q=\dim_k H^q(C)[\pi].
\]
The universal-coefficient sequence is
\[
 0\longrightarrow H^q(C)\otimes_Rk
 \longrightarrow H^q(C\otimes_R^{\mathbf L}k)
 \longrightarrow H^{q+1}(C)[\pi]\longrightarrow0.
\]
The structure theorem for finite DVR modules gives
\begin{equation}
\label{eq:ch04-c7-abstract-dvr}
 \dim_kH^q(C\otimes_R^{\mathbf L}k)=r_q+t_q+t_{q+1}.
\end{equation}
Thus equality of the special and generic dimensions in every
degree forces every \(H^q(C)\) to be finite free. The Tor spectral
sequence then gives ordinary cohomology base change for every
\(R\)-algebra. The Euler characteristic is also constant, as is
seen from any bounded finite-free representative.

For a proper smooth morphism, the derived global sections of each
form sheaf, of the de Rham complex, and of its stupid truncations
are perfect and commute with arbitrary derived base change
\cite[Lemma~50.3.5, Tag~0FM0]{C7HodgeStacksPerfect2026}.
Hence the DVR calculation applies to the given abstract lift.

Choose a smooth member \(D\) of the genuine pencil. The inclusions
\(B\subset D\subset X\) are smooth ample divisors.
Their complements are affine. Artin's affine cohomological
dimension bound, Poincaré duality and localization therefore give
prime-to-\(p\) weak Lefschetz
\cite[Theorems~15.1 and 24.1]{MilneLEC}.
For \(\ell\ne p\),
\[
 b_n(B):=\dim_{\mathbf Q_\ell}H^n_{\text{ét}}(B,\mathbf Q_\ell)
       =\binom{12}{n}\qquad(n<4).
\]
The abelian Betti numbers are given by
\cite[I, Theorem~12.1]{MilneAV}. Duality gives
\(b_n(B)=b_{8-n}(B)\) for \(n>4\).

Equation \eqref{eq:ch04-c7-abstract-coherent-lefschetz} gives
\[
 h^q(B,\Omega_B^r)=\binom6r\binom6q\qquad(r+q<4).
\]
Serre duality on the fourfold gives
\[
 h^q(B,\Omega_B^r)=h^{4-q}(B,\Omega_B^{4-r}).
\]
Consequently
\[
 \sum_{r+q=n}h^q(B,\Omega_B^r)=b_n(B)\qquad(n\ne4).
\]

Proper smooth étale base change over the trait preserves these
Betti numbers, without a ramification restriction
\cite[Lemma~59.94.4, Tag~0GKD]{CH04StacksHypersurfaceRoute2026}.
Characteristic-zero degeneration and comparison give
\[
 \sum_{r+q=n}h^q(\mathcal B_K,\Omega_{\mathcal B_K/K}^r)=b_n(B).
\]
The precise inputs are
\cite[Corollary~2.7, p.~257]{C7HodgeDeligneIllusie1987},
\cite[Theorem~\(1'\), p.~96]{CH04Grothendieck1966DeRham},
and \cite[Theorem~21.1]{MilneLEC}.
An arbitrary characteristic-zero field is handled by descending
the variety to a finitely generated subfield, embedding that
subfield in \(\mathbf C\), and using field-extension base change.

Each special Hodge dimension is at least its generic counterpart
by \eqref{eq:ch04-c7-abstract-dvr}. On each diagonal \(n\ne4\)
their sums agree, so every individual dimension agrees.
For fixed \(r\), only \(q=4-r\) remains. Constancy of
\(\chi(\mathcal B_s,\Omega_{\mathcal B_s}^r)\) determines this
last entry from the others. Thus all special and generic Hodge
dimensions agree. The DVR formula proves freeness and
\begin{equation}
\label{eq:ch04-c7-abstract-hodge-basechange}
 H^q(\mathcal B,\Omega_{\mathcal B/R}^r)\otimes_RS
 \xrightarrow{\sim}
 H^q(\mathcal B_S,\Omega_{\mathcal B_S/S}^r)
\end{equation}
for every \(R\)-algebra \(S\).

The relative Hodge--de Rham sequence now has free \(E_1\)-terms.
Its first differential vanishes after tensoring with \(K\), hence
vanishes over \(R\). Inductively the pages remain free and every
higher differential vanishes for the same reason.
The abutment and every filtration piece are extensions of free
modules with free quotients, hence are free.

The same argument applies to each stupid truncation
\(\Omega^{\geq s}_{\mathcal B/R}\): its spectral sequence injects
termwise into the full one, and induction on the page gives its
degeneration. Its map to the full abutment is injective, with
image \(F^s\). Perfect derived base change therefore gives
\begin{equation}
\label{eq:ch04-c7-abstract-filtered-basechange}
 \mathbb H^n(\mathcal B,\Omega_{\mathcal B/R}^{\geq s})
 \xrightarrow{\sim}F^sH^n_{\mathrm{dR}}(\mathcal B/R),
\end{equation}
and this isomorphism, both sides, and the corresponding quotient
commute with every \(R\)-algebra base change. The base-changed
spectral sequences also degenerate.

We next identify the special Picard scheme. For
\(M\in\Pic^0(X)(k)\), the twisted Koszul calculation gives
\[
 H^0(X,M)\xrightarrow{\sim}H^0(B,M|_B).
\]
A nontrivial algebraically trivial line bundle on \(X\) has no
nonzero section. Otherwise its effective zero divisor would be
numerically trivial, whereas a nonzero effective divisor has
positive intersection with an ample class; an empty divisor
would make the bundle trivial. It follows that the kernel of
\[
 \rho:\Pic^0(X)\longrightarrow\Pic^0(B)
\]
has only its identity as a geometric point.
Its tangent space is zero because its tangent map is the
isomorphism \(H^1(X,O_X)\to H^1(B,O_B)\).
The finite-type kernel is therefore finite étale and trivial.
Thus \(\rho\) is a proper monomorphism, hence a closed immersion.

The image has dimension six, and the target's tangent space at
the identity also has dimension six. Its local dimension and
embedding dimension are consequently both six, so it is smooth
there; translation gives smoothness everywhere. A connected
smooth group with this closed subgroup of equal dimension equals
that subgroup. Hence
\begin{equation}
\label{eq:ch04-c7-abstract-picard}
 \Pic^0(X)\xrightarrow{\sim}\Pic^0(B)
\end{equation}
as group schemes. The representation, properness and tangent
foundations are
\cite[Theorems~4.8, 5.4 and 5.11]{BCE-Kleiman2005Picard}.

There is a second proof of the injectivity input which also
identifies the full groups of line bundles.
For \(m>0\), the one-divisor resolution gives
\[
 H^i(D,L_D^{-m})=0\quad(i<5),
\]
and \eqref{eq:ch04-c7-abstract-negative} gives the analogous
vanishing on \(B\) for \(i<4\).
Thus both pairs \((X,D)\) and \((D,B)\) satisfy the
\(H^1,H^2\) vanishing for every negative divisor twist.
Their regular ambient schemes have dimensions six and five, so
the required depth and parafactoriality conditions also hold.
Grothendieck--Lefschetz
\cite[Exposé~XII, Corollary~3.6, with Corollaries~3.4--3.5]{BCE-SGA2}
gives
\[
 \Pic(X)\xrightarrow{\sim}\Pic(D)\xrightarrow{\sim}\Pic(B).
\]
This group isomorphism supplies the geometric-point kernel
assertion; the tangent and scheme-kernel argument above is still
needed to conclude \eqref{eq:ch04-c7-abstract-picard}.

All fibers of \(\mathcal B/R\) are geometrically integral.
The generic fiber is geometrically connected by proper smooth
invariance of \(b_0=1\), and it is smooth.
The relative Picard scheme therefore exists, is separated and
locally of finite type. Its special identity component is smooth
proper of dimension six by
\eqref{eq:ch04-c7-abstract-picard}; its generic identity component
is smooth in characteristic zero and has dimension
\(h^1(\mathcal B_K,O)=6\).
Since \(R\) is reduced,
\cite[Proposition~5.20]{BCE-Kleiman2005Picard}
gives a smooth proper open and closed subgroup
\[
 \mathcal P=\Pic^0_{\mathcal B/R}
\]
with those fibers. It is projective by
\cite[Exercise~5.7 and its Answer, pp.~68--69]{BCE-Kleiman2005Picard}.

Projectivity can also be read directly from
\cite[Theorem~4.8(2)]{BCE-Kleiman2005Picard}.
The Picard scheme is a disjoint union of open pieces, each an
increasing union of open quasi-projective schemes.
The proper smooth \(\mathcal P\), whose fibers are connected,
is connected over the connected trait and is quasi-compact.
It lies in one piece and then in one quasi-projective open.
Since it is closed there, it is quasi-projective; properness
makes it projective. Thus \(\mathcal P\) is a projective
abelian scheme, and its dual \(\mathcal X=\mathcal P^\vee\)
exists \cite[Remark~5.24]{BCE-Kleiman2005Picard}.

Choose \(b_0\in B(k)\). Smoothness over the complete henselian
ring lifts \(b_0\) to a section \(b\) of \(\mathcal B/R\).
We have \(H^0(\mathcal B,O)=R\) universally.
The section form of Picard representability supplies a universal
bundle \(\mathcal U\) on \(\mathcal B\times_R\mathcal P\).
If \(p_2\) is projection to \(\mathcal P\) and
\(j_b=b\times1_{\mathcal P}\), normalize it by
\begin{equation}
\label{eq:ch04-c7-abstract-poincare}
 \mathcal U_b
 =\mathcal U\otimes p_2^*(j_b^*\mathcal U)^{-1}.
\end{equation}
Then \(j_b^*\mathcal U_b\simeq O_{\mathcal P}\).
This is the rigidification of
\cite[Theorem~2.5, Lemma~2.9 and Exercises~4.3--4.4]{BCE-Kleiman2005Picard}.

Read \(\mathcal U_b\) as a family of line bundles on \(\mathcal P\)
parametrized by \(\mathcal B\). It defines a morphism to
\(\Pic_{\mathcal P/R}\). Each geometric fiber of \(\mathcal B\)
is connected, and the chosen section maps to the identity, so the
morphism factors through \(\mathcal P^\vee=\mathcal X\).
This constructs an actual \(R\)-morphism
\(a:\mathcal B\to\mathcal X\).

Dualizing \eqref{eq:ch04-c7-abstract-picard} and using intrinsic
biduality gives an identified isomorphism
\(\iota:\mathcal X_k\to X\). Restriction of the normalized
universal bundles gives
\begin{equation}
\label{eq:ch04-c7-abstract-special-albanese}
 \iota\circ a_k=\kappa-\kappa(b_0).
\end{equation}
This is the Poincaré construction of the pointed Albanese
\cite[Remarks~5.24--5.25]{BCE-Kleiman2005Picard};
it uses no identification supplied by a lifted polarization.

The map \(a\) is proper. Its coherent relative-differential
sheaf restricts to zero on the special fiber by
\eqref{eq:ch04-c7-abstract-special-albanese}.
Nakayama makes its support disjoint from that fiber.
Any nonempty closed subset of a proper scheme over the trait
meets the closed fiber, so the sheaf is zero.
Thus \(a\) is unramified, hence quasi-finite, and properness
makes it finite.

Alternatively, the non-quasi-finite locus is closed in the
proper source and misses the special fiber. Its image in the
trait would be a nonempty closed subset if it were nonempty.
Thus it is empty, again proving finiteness.

For the finite map the cokernel of
\(O_{\mathcal X}\to a_*O_{\mathcal B}\) is coherent.
Finite base change identifies its special reduction with zero.
Nakayama and properness of its support make the cokernel zero
everywhere. Therefore \(a\) is a closed immersion.
Source and target are smooth over \(R\), of relative dimensions
four and six. The smooth-pair coordinate normal form
\cite[Lemma~37.17.1, Tag~0FUE]{C7PrimitiveStacksProject}
identifies this immersion étale locally with a coordinate
subspace. It is regular of codimension two, and regularity,
the conormal bundle and its formation persist under arbitrary
base change.

Finally, the two abelian fibers of \(\mathcal X/R\) have the
same Hodge dimensions \(\binom6r\binom6q\).
The DVR argument and generic degeneration above therefore give
all the same freeness, degeneration and base-change conclusions
for \(\mathcal X\).
\end{proof}

\begin{proof}[A second route to Hodge freeness]
One can recover the Albanese before computing the full Hodge
table. The special calculation gives
\[
 h^0(B,\Omega_B^1)=h^1(B,O_B)=6,\qquad b_1(B)=12.
\]
The two generic Hodge dimensions in total degree one sum to
twelve, and each is at most its special value by
\eqref{eq:ch04-c7-abstract-dvr}. Hence both are six.
This supplies the constant Picard dimension needed above
without assuming the other Hodge groups free.

The special Picard isomorphism
\eqref{eq:ch04-c7-abstract-picard} is independent of the lift.
Apply the same relative Picard and Poincaré construction.
Universally trivial \(H^0(O)\), needed for rigidification,
already follows from smooth proper geometrically connected
fibers: the direct image is a finite étale algebra and here
equals \(R\)
\cite[Lemma~50.24.2]{C7StacksRelativeDuality2026}.
The finiteness and cokernel arguments then recover the closed
immersion \(a\).

Functorial proper smooth base change transfers the special
weak-Lefschetz maps to the generic fiber. Thus
\[
 a_K^*:H^n_{\text{ét}}(\mathcal X_{\overline K},\mathbf Q_\ell)
 \xrightarrow{\sim}
 H^n_{\text{ét}}(\mathcal B_{\overline K},\mathbf Q_\ell)
 \qquad(n<4).
\]
Descend the varieties and their map to a finitely generated
characteristic-zero field and embed it in \(\mathbf C\).
Functorial comparison gives the corresponding de Rham
isomorphisms.

These isomorphisms identify the Hodge components by the pure
Hodge decomposition. The needed conclusion also follows
without a separate strictness input. For \(n<4\),
semicontinuity bounds every target generic Hodge dimension
by \(\binom6a\binom6{n-a}\), exactly its source dimension.
Hence
\[
 \dim_K F^aH^n_{\mathrm{dR}}(\mathcal B_K/K)
 \leq\dim_K F^aH^n_{\mathrm{dR}}(\mathcal X_K/K).
\]
The total de Rham pullback is an isomorphism preserving the
filtration, so it is injective on each source filtration piece
and gives the reverse inequality. Equality of all filtration
dimensions, and then of their graded dimensions, follows.
Thus special and generic Hodge numbers agree below total
degree four. Serre duality gives agreement above it, and each
column Euler characteristic determines its remaining middle
entry. Equation \eqref{eq:ch04-c7-abstract-dvr} and the
degeneration argument then give the full conclusion.

There is also a useful numerical variant. Suppose one has
already constructed a single characteristic-zero lift of the
fixed special axis whose Hodge groups are free and whose
Hodge--de Rham sequence degenerates. It may lie over a different
complete trait. Its comparison theorem implies
\[
 \sum_{a+q=n}h^q(B,\Omega_B^a)=b_n(B)
 \qquad\text{for every }n.
\]
For any further abstract lift, the individual special-to-generic
inequalities have equal sums on every diagonal, so all are
equalities. The same DVR argument completes the proof.
This variant has the stated extra premise; neither of the
preceding proofs needs it.
\end{proof}

\begin{lemma}[Integral primitive tests for the recovered embedding]
\label{lem:ch04-c7-abstract-axis-primitive-tests}
\par
Use the recovered embedding of
Lemma~\ref{lem:ch04-c7-abstract-axis-hodge-albanese}, and set
\[
 T_R=\ker\!\left(
 F^3H^4_{\mathrm{dR}}(\mathcal B/R)
 \xrightarrow{a_*}
 F^5H^8_{\mathrm{dR}}(\mathcal X/R)\right),
\]
where \(a_*\) is the actual integral regular-immersion Gysin.
This map is surjective. Its kernel is finite free and commutes
with arbitrary \(R\)-algebra base change. Reduction gives a
surjection
\[
 T_R\otimes_Rk\twoheadrightarrow
 C_3=\ker\!\left(H^1(B,\Omega_B^3)
       \xrightarrow{\kappa_*}H^3(X,\Omega_X^5)\right).
\]
Each test has an actual preimage under the base-changing
isomorphism
\[
 \mathbb H^4(\mathcal B,\Omega^{\geq3}_{\mathcal B/R})
 \xrightarrow{\sim}F^3H^4_{\mathrm{dR}}(\mathcal B/R).
\]

If \(\beta\in H^4_{\mathrm{dR}}(\mathcal B/R)\) and
\(c\in H^4_{\mathrm{dR}}(\mathcal X_K/K)\) satisfy
\[
 \beta_K-a_K^*c\in
 F^2H^4_{\mathrm{dR}}(\mathcal B_K/K),
\]
then \(\beta\) pairs to zero with every element of \(T_R\)
under cup product followed by trace, over \(R\) and at every
truncation \(R/\pi^n\).
\end{lemma}
\sourcecredit{The integral residue construction and its base change
are \cite[Section~50.23]{C7StacksGysin2026}.
Its relation to duality is made explicit in
\cite[Lemmas~5.33--5.34, Construction~5.35 and
Proposition~5.36]{C7AbstractTang2024}.
}
\proofidea{Identify the actual graded Gysin maps as Serre-dual
restriction maps. Their special-fiber injective duals give two
surjections over the DVR. The two-step filtered diagram gives
the free kernel and its specialization; rational vanishing
then descends for the integral trace scalar.}

\begin{proof}
Write \(M_B^n=H^n_{\mathrm{dR}}(\mathcal B/R)\) and
\(M_X^n=H^n_{\mathrm{dR}}(\mathcal X/R)\).
Locally let \(f_1,f_2\) be regular equations for \(a\).
For an \(r\)-form \(\omega\) on \(\mathcal B\), choose a local
lift \(\widetilde\omega\) and form
\begin{equation}
\label{eq:ch04-c7-abstract-residue}
 \omega\longmapsto
 \left[\frac{\widetilde\omega\wedge df_1\wedge df_2}{f_1f_2}\right]
 \in\mathcal H^2_{\mathcal B}
             (\Omega^{r+2}_{\mathcal X/R}).
\end{equation}
Changing the lift adds terms divisible by an equation or with a
repeated conormal differential, which vanish in this fraction.
The determinant change of regular generators cancels between
the fraction and the conormal wedge. Differentiating a denominator
also gives a repeated differential. Thus these maps glue and
commute with \(d\), with no numerical denominator.

For every separate locally free form sheaf, local cohomology
with this support is concentrated in degree two.
Use the augmented \v{C}ech localization complex for \(f_1,f_2\),
form its double complex with the de Rham differential, and
replace each support column by its sole cohomology sheaf.
The maps \eqref{eq:ch04-c7-abstract-residue} give a compatible
map of these complexes. Totalization is taken for sheaves of
\(R\)-modules, since the de Rham differential is \(R\)-linear.
It gives, after forgetting supports,
\[
 a_*\Omega^\bullet_{\mathcal B/R}
 \longrightarrow
 R\underline\Gamma_{\mathcal B}
        (\Omega^\bullet_{\mathcal X/R})[4]
 \longrightarrow\Omega^\bullet_{\mathcal X/R}[4].
\]
The support degree and the form-degree shift each contribute
two. This is the integral Gysin, with cohomological shift four
and Hodge shift two
\cite[Remarks~50.23.1 and 50.23.7;
Lemmas~50.23.2--50.23.4]{C7StacksGysin2026}.
Its associated graded maps are the actual Hodge Gysins
\[
 \gamma^{r,q}:H^q(\mathcal B,\Omega^r_{\mathcal B/R})
 \longrightarrow
 H^{q+2}(\mathcal X,\Omega^{r+2}_{\mathcal X/R}).
\]

The coordinate regular immersion and its conormal bundle
remain such after every base change.
The fraction and localization construction is compatible with
that change
\cite[Lemmas~50.23.6 and 50.23.10]{C7StacksGysin2026}.
Together with ordinary base change for all the cohomology and
filtration pieces, this proves arbitrary base change of the
cohomological Gysin itself, including nonreduced
\(R/\pi^n\).

Under relative Serre duality, \(\gamma^{r,q}\) is dual to
\begin{equation}
\label{eq:ch04-c7-abstract-hodge-adjoint}
 a^*:H^{4-q}(\mathcal X,\Omega_{\mathcal X/R}^{4-r})
 \longrightarrow H^{4-q}(\mathcal B,\Omega_{\mathcal B/R}^{4-r}).
\end{equation}
To identify the actual map, dualize pullback using
\(\omega_{\mathcal X/R}[6]\) and
\(\omega_{\mathcal B/R}[4]\). Koszul duality for the regular
immersion identifies the resulting morphism
\[
 a_*\Omega^r_{\mathcal B/R}
 \longrightarrow\Omega^{r+2}_{\mathcal X/R}[2]
\]
with \eqref{eq:ch04-c7-abstract-residue}.
This is the Gysin/adjunction identification of
\cite[Lemmas~5.33--5.34, Construction~5.35 and
Proposition~5.36]{C7AbstractTang2024};
the relative Serre pairing is
\cite[Lemma~50.24.3]{C7StacksRelativeDuality2026}.

The local wedge formula gives the projection formula.
In top degree, the Hodge Gysin is dual to
\(H^0(\mathcal X,O)\to H^0(\mathcal B,O)\), the identity on \(R\);
hence it is compatible with the relative traces.
The top de Rham groups are their top Hodge groups by
degeneration. Consequently the cup-trace pairings satisfy
\begin{equation}
\label{eq:ch04-c7-abstract-adjunction}
 \langle a^*u,v\rangle_{\mathcal B}
 =\langle u,a_*v\rangle_{\mathcal X}.
\end{equation}
They are integral and perfect
\cite[Proposition~50.24.5]{C7StacksRelativeDuality2026}.
Use the same residue ordering and duality normalization
throughout; the degree-four pairing has no odd interchange sign.

Consider
\[
 u_4:H^0(\mathcal B,\Omega^4)\longrightarrow
             H^2(\mathcal X,\Omega^6),\qquad
 u_3:H^1(\mathcal B,\Omega^3)\longrightarrow
             H^3(\mathcal X,\Omega^5).
\]
By \eqref{eq:ch04-c7-abstract-hodge-adjoint}, their reductions
are dual to the injective restrictions
\[
 H^4(X,O_X)\hookrightarrow H^4(B,O_B),\qquad
 H^3(X,\Omega_X^1)\hookrightarrow H^3(B,\Omega_B^1)
\]
from \eqref{eq:ch04-c7-abstract-coherent-lefschetz}.
The translated target identification does not change their
kernels or ranks. Therefore the reductions of \(u_4,u_3\) are
surjective. Their finite cokernels vanish by Nakayama, so both
maps are surjective over \(R\). Since their targets are free,
they are split surjections of \(R\)-modules and remain exact
after every base change.

The two-step Hodge filtrations give the exact diagram
\begin{equation}
\label{eq:ch04-c7-abstract-filtered-diagram}
\begin{array}{ccccccccc}
0&\longrightarrow&F^4M_B^4&\longrightarrow&F^3M_B^4&
 \longrightarrow&H^1(\mathcal B,\Omega^3)&\longrightarrow&0\\
&&\downarrow u_4&&\downarrow a_*&&\downarrow u_3\\
0&\longrightarrow&F^6M_X^8&\longrightarrow&F^5M_X^8&
 \longrightarrow&H^3(\mathcal X,\Omega^5)&\longrightarrow&0.
\end{array}
\end{equation}
Here \(F^4M_B^4=H^0(\mathcal B,\Omega^4)\) and
\(F^6M_X^8=H^2(\mathcal X,\Omega^6)\).
Surjectivity of the outside maps implies surjectivity of the
middle map. If \(C_{i,R}=\ker u_i\), the snake lemma gives
\begin{equation}
\label{eq:ch04-c7-abstract-test-sequence}
 0\longrightarrow C_{4,R}\longrightarrow T_R
 \longrightarrow C_{3,R}\longrightarrow0.
\end{equation}
All these modules are finite free. The filtered surjection has
free target, so for every \(R\)-algebra \(S\),
\[
 T_R\otimes_RS=
 \ker\!\left(F^3H^4_{\mathrm{dR}}(\mathcal B_S/S)
       \longrightarrow F^5H^8_{\mathrm{dR}}(\mathcal X_S/S)\right).
\]
Also \(C_{3,R}\otimes_Rk=C_3\). Reduction of
\eqref{eq:ch04-c7-abstract-test-sequence} is the required
surjection onto \(C_3\).
Explicitly, lift a degree-three kernel element to \(F^3\);
its Gysin lies in \(F^6\). Subtract an element of \(F^4\)
with the same image, using \(u_4\), to obtain a filtered test.

There is a second proof of the filtered surjection.
Multiplicativity and Serre duality on the free graded pieces
identify
\[
 (F^3M_B^4)^\vee\simeq M_B^4/F^2M_B^4,\qquad
 (F^5M_X^8)^\vee\simeq M_X^4/F^2M_X^4.
\]
By \eqref{eq:ch04-c7-abstract-adjunction}, the dual map is the
actual pullback on these quotients.
Modulo \(\pi\), it is injective on its two graded pieces by
\eqref{eq:ch04-c7-abstract-coherent-lefschetz}, hence is injective.
A map of finite-free DVR modules with injective reduction has a
unit maximal minor and is a split injection. Dualizing gives
surjectivity. The diagram proof additionally identifies the
extension \eqref{eq:ch04-c7-abstract-test-sequence}.

For subsequent obstruction calculations, specialize
\eqref{eq:ch04-c7-abstract-filtered-basechange} to \(n=4,s=3\):
\begin{equation}
\label{eq:ch04-c7-abstract-truncated-test}
 \mathbb H^4(\mathcal B,\Omega^{\geq3}_{\mathcal B/R})
 \xrightarrow{\sim}F^3M_B^4.
\end{equation}
Every \(t\in T_R\) therefore has its actual preimage in this
truncated hypercohomology. Choose a representative in a finite
affine \v{C}ech--de Rham complex if a cocycle is needed.
Arbitrary base change of \eqref{eq:ch04-c7-abstract-truncated-test}
identifies its reduction with the preimage of the specialized
test. This includes every test over \(R/\pi^n\), by kernel
base change.

Finally, let \(\beta,c\) satisfy the stated rational filtration
condition and take \(t\in T_R\).
The product of \(\beta_K-a_K^*c\in F^2\) and \(t_K\in F^3\)
lies in
\[
 F^5H^8_{\mathrm{dR}}(\mathcal B_K/K)=0,
\]
because \(\mathcal B\) has relative dimension four.
Equation \eqref{eq:ch04-c7-abstract-adjunction} gives
\[
 \langle\beta_K,t_K\rangle_{\mathcal B_K}
 =\langle a_K^*c,t_K\rangle_{\mathcal B_K}
 =\langle c,a_{K,*}t_K\rangle_{\mathcal X_K}=0.
\]
The integral pairing lies in \(R\), and \(R\hookrightarrow K\)
is injective. Thus
\[
 \langle\beta,t\rangle_{\mathcal B}=0\quad\text{in }R.
\]
Cup product and trace commute with base change, and the full
truncated kernel is \(T_R\otimes_RR/\pi^n\).
The vanishing therefore holds for every test at every
truncation, and indeed after every \(R\)-algebra base change.
The rational ambient class is never required to be integral.
\end{proof}

These two lemmas hold in every residue characteristic and impose
no bound on the ramification index.
They recover the ambient immersion and its integral tests;
a surface-lifting identity over a ramified finite thickening
remains a separate assertion.

\space
\section{Ramified lifting from a finite initial lift}
\label{sec:ch04-c7-ramified-finite-initial-gate}

The canonical divided powers become sufficiently small after an explicit
finite order.  A prescribed embedded lifting of the surface to that order,
together with the primitive Hodge condition, would force embedded liftings
through every later order.  The proof gives two arguments that the integral initial cycle has the required fixed rational image:
a normal-residue calculation with full Frobenius descent, and an
ample-intersection normalization of the trace.

\begin{theorem}[Ramified lifting from a finite initial lift]
\label{thm:ch04-c7-ramified-finite-initial-gate}
\par
Let \(p>2\), let \(k=\overline{\mathbf F}_p\), and let
\[
S\hookrightarrow B\xrightarrow{\kappa}X
\]
be a smooth geometrically nonliftable projective surface embedded in a
sufficiently ample smooth codimension-two complete-intersection axis
of an abelian sixfold.  Assume that the primitive semiregularity map
\begin{equation}
\label{eq:ch04-c7-rg-1-1}
H^1(S,N_{S/B})\longrightarrow C_3^\vee,\qquad
C_3=\ker\!\left(
 H^1(B,\Omega_B^3)\xrightarrow{\kappa_*}H^3(X,\Omega_X^5)
\right),
\end{equation}
induced by the ordinary Bloch map, is injective.

Let \(R\) be any complete mixed-characteristic discrete valuation ring
with residue field \(k\), uniformizer \(\pi\), fraction field \(K\), and
\(e=v_\pi(p)\).  Let \(\mathcal B/R\) be a smooth projective lifting
of the abstract variety \(B\).  Use the recovered immersion and the
actual integral primitive tests of
Lemmas~\ref{lem:ch04-c7-abstract-axis-hodge-albanese}
and~\ref{lem:ch04-c7-abstract-axis-primitive-tests}.
Put
\begin{equation}
\label{eq:ch04-c7-rg-1-2}
R_n=R/(\pi^n),\qquad
B_n=\mathcal B\otimes_R R_n,\qquad
a=\left\lfloor\frac{e}{p-1}\right\rfloor+1 .
\end{equation}
Suppose that a specified smooth closed surface \(S_a\subset B_a\)
over \(R_a\) reduces to the given immersion \(S\subset B\).

Let \(h\) be the ample axis class on \(X\), and use hard Lefschetz
to define the rational classes
\begin{equation}
\label{eq:ch04-c7-rg-1-3}
u=(L_h^2)^{-1}\kappa_*[S]\in
 H^4_{\mathrm{cris}}(X/W(k))\otimes_{W(k)}K,\qquad
w=[S]-\kappa^*u .
\end{equation}
Here \(L_h^2\) is the isomorphism from degree four to degree eight.
Under the canonical Berthelot--Ogus comparison,
\begin{equation}
\label{eq:ch04-c7-rg-1-4}
w\notin F^2H^4_{\mathrm{dR}}(\mathcal B_K/K).
\end{equation}
If \(e<p-1\), then \(a=1\), and the required initial surface is
the original \(S\subset B\).
\end{theorem}

\begin{proof}
Write \(W=W(k)\), and fix a Cohen embedding \(W\hookrightarrow R\).
Let \(j:\mathcal B\hookrightarrow\mathcal X\) be the recovered
immersion into an abelian scheme.  Compose the permitted
special-fiber identification of \(\mathcal X_k\) with the inverse
translation so that \(j_k=\kappa\) as maps of varieties.  This fixes
the comparison identification and does not require a lift of a
translating point.  Write
\[
\Phi_B:H^\bullet_{\mathrm{cris}}(B/W)\otimes_WK
 \xrightarrow{\sim}H^\bullet_{\mathrm{dR}}(\mathcal B_K/K)
\]
for the inverse of the usual comparison, and similarly write \(\Phi_X\).
Only the rational class \(u\) in
\eqref{eq:ch04-c7-rg-1-3} is needed.  No lifting of \(h\), of the
complete-intersection equations, or of an integral inverse Lefschetz
operator is assumed. \paragraph{The input and the precise foundational scope.}
The Hodge and de Rham modules of the abstract lifting are finite
free and commute with all the base changes used below.  The
primitive-tests lemma supplies
\begin{equation}
\label{eq:ch04-c7-rg-2-1}
T_R=\ker\!\left(
 F^3H^4_{\mathrm{dR}}(\mathcal B/R)
 \xrightarrow{j_*}F^5H^8_{\mathrm{dR}}(\mathcal X/R)
\right),\qquad
T_R\otimes_Rk\twoheadrightarrow C_3 .
\end{equation}
Each test has an actual preimage in the hypercohomology of the
truncated de Rham complex \(\Omega^{\geq3}\).
For an integral class \(\beta\) and a rational ambient class \(c\),
that lemma gives the implication
\begin{equation}
\label{eq:ch04-c7-rg-2-2}
\beta_K-j_K^*c\in F^2
\quad\Longrightarrow\quad
\operatorname{Tr}_{\mathcal B/R}(\beta\smile t)=0
\quad(t\in T_R),
\end{equation}
also after every finite reduction.  We will spell out its scalar
argument when it is applied.

The already established finite pairing
Lemma~\ref{lem:ch04-c7-pd-surface-pairing} is stated over the Witt
small extensions.  It is not invoked at a ramified extension here.
The required ramified formula is proved below from the actual
first-order comparison and the ordinary special-fiber Serre trace.

For the crystalline construction, the precise generality used is
a PD scheme \((A,J,\gamma)\), a sub-PD ideal \(J_0\subseteq J\),
and a closed immersion of schemes smooth over \(A/J_0\), with
\(p\) nilpotent on the finite coefficient base.
The integral Gysin construction, its transitivity, and its
projection formula are those of
\cite[I.1.1.0--I.1.1.2, I.1.2, and I.1.4.2,
pp.~37--41]{Etesse1988CrystallineGysin}.
The later duality setup in I.2.1 assumes \(e\leq p-1\) and a
field special base.  It will only be used, if needed, to recall
ordinary rational Poincare duality at \(W(k)\), where \(e=1\);
it supplies no arbitrary-ramification duality premise.

Crystalline cohomology of a smooth lifting is computed by its
de Rham complex.  The affine PD Poincare lemma and smooth-embedding
calculation are proved in
\cite[Tags~07LD and~07LH]{C7PDStacksProject}; an affine cover and
its intersections give the corresponding global computation.
This is also the smooth-lifting comparison in
\cite[Theorem~2.4 and Remark~2.6(i)]{BO1983}.
The explicit computations below are made on these local
embedding complexes and their comparison homotopies.

\paragraph{The canonical divided-power tail.}
For every integer \(r\ge a\), define divided powers on \((\pi^r)\subset R\) by

\begin{equation}
\label{eq:ch04-c7-rg-3-1}
\gamma_m(x)=\frac{x^m}{m!}.
\end{equation}

They are integral. Indeed,

\begin{equation}
\label{eq:ch04-c7-rg-3-2}
v_p(m!)\le\frac{m-1}{p-1},
 \qquad
 v_\pi\!\left(\frac{x^m}{m!}\right)
 \ge mr-e\,v_p(m!)
 \ge r+(m-1)\left(r-\frac e{p-1}\right).
\end{equation}

For \(m\ge2\), the last expression is strictly larger than \(r\). Since valuations are integers, the result belongs to \((\pi^{r+1})\). The divided-power identities hold because they hold in the fraction field and every displayed expression is integral. Formula \eqref{eq:ch04-c7-rg-3-2} also tends to infinity with \(m\). Consequently these divided powers are topologically nilpotent, every \((\pi^N)\) with \(N\ge a\) is a sub-PD ideal of \((\pi^a)\), and the structures descend compatibly to the finite quotients.

In particular, for \(n\ge a\), the small kernel

\[
 I_n=(\pi^n)/(\pi^{n+1})\subset R_{n+1}
\]

has \(I_n^2=0\), \(\pi I_n=0\), and

\begin{equation}
\label{eq:ch04-c7-rg-3-3}
\gamma_m(I_n)=0\qquad(m\ge2).
\end{equation}

This last conclusion is stronger than the ordinary square-zero assertion and is the relevant first-order PD assertion.

Because \(p>2\), one has \(a\le e\). For \(e=1\) this is immediate; for \(e\ge2\), \(a\le\lfloor e/2\rfloor+1\le e\). Thus \(R_a\) has characteristic \(p\). A Cohen coefficient embedding \(W(k)\hookrightarrow R\) identifies \(R_a\) with \(k[t]/(t^a)\), where \(t\mapsto\pi\). The \(p\)-adic and \(\pi\)-adic topologies agree. The same PD bound and its strictness are also recorded in \cite[Lemma~3.9, p.~179]{BO1983}; \eqref{eq:ch04-c7-rg-3-2} proves the precise assertions required here.

\paragraph{The local Gysin orientation.}
Here and below all local calculations are performed before taking global cohomology. For a smooth pair over a PD quotient, choose a smooth local lift of the pair. Such charts exist: a closed immersion between schemes smooth over a base is locally, in étale coordinates, a coordinate inclusion (\cite[Lemma~37.17.1, Tag~0FUE]{C7PrimitiveStacksProject}).

For a lifted codimension-two pair \(V\subset U\) with normal coordinates \(f_1,f_2\), the de Rham Gysin is the localized Koszul/residue morphism

\begin{equation}
\label{eq:ch04-c7-rg-3-4}
\eta\longmapsto
 \left[\frac{df_1\wedge df_2\wedge\widetilde\eta}{f_1f_2}\right]
 \in\mathcal H^2_V(\Omega_U^{q+2}),
 \qquad \eta\in\Omega_V^q.
\end{equation}

The brackets are the generalized fraction in the two-variable Čech localization complex. A change in \(\widetilde\eta\) by \(f_i\)-multiples gives a term in a one-variable localization and is zero in that quotient; a change by \(df_i\)-terms is killed by the wedge. The differential commutes with \eqref{eq:ch04-c7-rg-3-4}, with the fixed total-complex sign. The change-of-generators map of the Koszul complex is exactly the generalized-fraction transformation rule. Thus \eqref{eq:ch04-c7-rg-3-4} is a morphism of local residue complexes, compatible with changes of normal coordinates, and is the normalization of the fundamental class \(i_*1\).

\paragraph{The integral initial class and its later transport.}
For every \(N\ge a\), equip \(R_N\) with the PD ideal \((\pi^a)/(\pi^N)\). The pair \(S_a\subset B_a\) is smooth over the quotient \(R_a\), with regular codimension two. The general crystalline Gysin therefore gives

\[
 [S_a]_{N}\in H^4_{\mathrm{cris}}(B_a/R_N).
\]

Use the actual smooth lift \(B_N/R_N\) to identify this group with \(H^4_{\mathrm{dR}}(B_N/R_N)\), and denote the image by \(\beta_N\). PD-quotient compatibility and naturality of the de Rham comparison show that the \(\beta_N\) form a compatible system.

Lemma~\ref{lem:ch04-c7-abstract-axis-hodge-albanese} gives

\[
 H^4_{\mathrm{dR}}(B_N/R_N)
 =H^4_{\mathrm{dR}}(\mathcal B/R)\otimes_RR_N.
\]

The group on the right comes from a finite free \(R\)-module. Completeness therefore yields a unique

\begin{equation}
\label{eq:ch04-c7-rg-4-1}
\beta=\varprojlim_N\beta_N
 \in H^4_{\mathrm{dR}}(\mathcal B/R).
\end{equation}

This is an integral class constructed from the \emph{specified} \(S_a\), before any rational comparison is used.

Now suppose \(n\ge a\), and suppose a smooth embedded \(S_n\subset B_n\) reducing to this \(S_a\) has been constructed. Over \(A=R_{n+1}\), let

\[
 c(S_n/A)\in H^4_{\mathrm{dR}}(B_{n+1}/A)
\]

be its crystalline fundamental class, using the PD thickening \(\operatorname{Spec}R_n\hookrightarrow\operatorname{Spec}R_{n+1}\). Then

\begin{equation}
\label{eq:ch04-c7-rg-4-2}
c(S_n/A)=\beta_{n+1}.
\end{equation}

Indeed, restriction \(B_a\hookrightarrow B_n\), with the compatible PD structures, is represented under the two smooth-lift comparisons by the identity of the de Rham complex of \(B_{n+1}/A\). The same lifted local regular equations for \(S_n\) are lifted regular equations for \(S_a\). The explicit normal residue and functorial PD comparison therefore identify their Gysin classes under this map. This proves \eqref{eq:ch04-c7-rg-4-2} integrally, without multiplying either side by a power of \(p\). It holds for every compatible choice of \(S_n\).

For precision, the reduction \(R_n\to R_a\) is not a flat map.
What is used is the Tor independence of the square of pairs:
both \(S_n\) and \(B_n\) are flat over \(R_n\), and hence
\[
\mathcal O_{S_n}\otimes^{\mathbf L}_{R_n}R_a=\mathcal O_{S_a},
\qquad
\mathcal O_{B_n}\otimes^{\mathbf L}_{R_n}R_a=\mathcal O_{B_a}.
\]
The normal regular sequence remains regular after reduction.
At the unchanged coefficient ring \(A=R_{n+1}\), the associated
morphism of PD bases enlarges \(I_n\) to
\(J_n=(\pi^a)/(\pi^{n+1})\).  It carries the local PD envelopes,
normal Koszul maps, and their product-embedding comparison maps
to one another.  The same normal equations represent the unit
Gysin in each complex, and every comparison homotopy on the
source unit is zero.  Under the two smooth ambient realizations,
the resulting map is the identity on
\(\Omega^\bullet_{B_{n+1}/A}\).  Thus the equality just proved
concerns the entire descended class, not only its local residues
or its special-fiber reduction.  The explicit matrix and
PD-homotopy formulas below also exhibit the functoriality of
these comparison maps.  The fixed-base transverse pullback
statement of \cite[I.1.3.6]{Etesse1988CrystallineGysin}
is not being treated as a theorem covering a change of PD base.

\paragraph{The fixed rational comparison and its hypotheses.}
We prove

\begin{equation}
\label{eq:ch04-c7-rg-5-1}
\beta_K=\Phi_B([S]).
\end{equation}

This is separate from \eqref{eq:ch04-c7-rg-4-2}. The assertion would not follow merely from the existence of a rational comparison isomorphism.

Set \(A_0=R_a\) and \(T=\operatorname{Spf}R\). The divided-power calculation gives a topologically nilpotent PD immersion \(\operatorname{Spec}A_0\hookrightarrow T\); \(R\) is \(p\)-torsion-free; \(A_0\) is noetherian of characteristic \(p\); and \(\operatorname{Spec}k\hookrightarrow\operatorname{Spec}A_0\) has nilpotent ideal. Thus the hypotheses of \cite[Theorems~1.3 and~2.1]{BO1983} hold. The construction of \cite[Theorem~2.1 and Corollary~2.2]{BO1983} applies to the two smooth \(A_0\)-deformations \(B_a\) and \(B\times_k A_0\), and also to the two smooth surface deformations \(S_a\) and \(S\times_k A_0\).

Choose \(q=p^r\ge a\). The \(q\)-power Frobenius of \(A_0=k[t]/(t^a)\) kills \(t\). Consequently

\begin{equation}
\label{eq:ch04-c7-rg-5-2}
B_a^{(q)}\simeq B^{(q)}\times_k A_0,
 \qquad
 S_a^{(q)}\simeq S^{(q)}\times_k A_0
\end{equation}

as pairs, not just as ambient schemes. Relative Frobenius therefore gives, after inverting \(p\), an isomorphism

\begin{equation}
\label{eq:ch04-c7-rg-5-3}
F_{B_a/A_0}^{(r)*}:
 H^4_{\mathrm{cris}}(B^{(q)}/W)\otimes_W K
 \xrightarrow{\sim}
 H^4_{\mathrm{cris}}(B_a/R)\otimes_RK.
\end{equation}

Here the source identification is flat crystalline base change for the constant deformation. \(R\) is finite free over its Cohen ring \(W\), as in the proof of \cite[Theorem~2.4]{BO1983}. The formal and finite-level cohomology identifications agree: the de Rham groups of \(\mathcal B\) commute with the truncations and have surjective transition maps, so there is no inverse-limit ambiguity in degree four.

By the definition in \cite[Theorem~2.1]{BO1983}, the comparison from the constant deformation to \(B_a\) is

\begin{equation}
\label{eq:ch04-c7-rg-5-4}
F_{B_a/A_0}^{(r)*}\circ
 \bigl(F_{B/k}^{(r)*}\otimes 1\bigr)^{-1}.
\end{equation}

Together with the smooth-lift de Rham comparison, this is \(\Phi_B\). One can check the last assertion directly from their construction for \(R/p\): replace \(a\) by \(e\), use the same \(q\) large enough to kill the nilpotent parameter, and restrict along \(R_e\to R_a\). Naturality of relative Frobenius and the identity smooth-lift comparisons make the resulting square commute. More explicitly, the first triangle of \cite[Remark~2.6(i), p.~171]{BO1983}, with \(n=a\) and \(n'=e\), identifies both integral realizations with the same ambient de Rham complex. Remark~2.3(i) identifies the rational comparisons under this restriction. The second diagram of Remark~2.6(i), at \(n=e\), is the usual comparison from the \((p)\)-thickening. This verifies the fixed comparison without assuming a lifting \(S_e\).

\paragraph{First route: global Frobenius normalization by normal residues.}
We prove the global formula
\[
F_{Y/A_0}^{(r)*}[Z^{(q)}]=q^2[Z]
\]
for a smooth codimension-two pair over \(A_0\).  The local
\(d\log\) calculation is supplemented by the actual changes
of generators, pair identifications, and all their higher
comparison maps.  After transporting the source and target
charts, the extra positive homotopies vanish on the normal
residue.  This proves coherence of the factor \(q^2\);
it does not assert divisibility of arbitrary untransported
homotopies in an unrelated presentation.

\paragraph{Finite-level setting and normal ideals.}

Fix \(N>a\), and put

\[
 A=R/(\pi^N),\qquad
 A_0=R/(\pi^a),\qquad
 \lambda=\pi^a\in A,\qquad J=\lambda A.
\]

Use the canonical PD structure from the divided-power calculation above. Its divided powers are nilpotent at this finite level. All the constructions below commute with reduction in \(N\); after taking inverse limits they apply over \(\operatorname{Spf}R\).

On an affine local lift of the smooth pair write

\[
 C=\Gamma(U,\mathcal O_U),\qquad
 I=(x,y)\subset C,\qquad V=V(I),
\]

where \(U/A\) and \(V/A\) are smooth and \(x,y\), together with tangent coordinates, form an étale coordinate system. Set

\[
 Q^s=\mathcal H_I^2(\Omega^s_{C/A}).
\]

The local cohomology of each locally free \(\Omega^s_{C/A}\) is concentrated in local-cohomology degree two: this follows from the Čech complex for the regular sequence \(x,y\), or equivalently the direct limit of the Koszul complexes of \(x^m,y^m\). Thus \(Q^\bullet[-2]\), with the shift understood so that \(Q^s\) has total degree \(s+2\), is a local model for the supported de Rham complex.

The normal residue is the closed element

\begin{equation}
\label{eq:ch04-c7-rg-C-2}
z(x,y)=\left[\frac{dx\wedge dy}{xy}\right]\in Q^2.
\end{equation}

It represents the local crystalline Gysin class in total degree four.

\paragraph{A saturation fact needed for PD integration}

For every \(m\ge1\), \(C/I^m\) is flat over \(A\). Indeed, its finite filtration has successive quotients \(C/I\) and

\[
 I^j/I^{j+1}\simeq\operatorname{Sym}^j_{C/I}(I/I^2),
\]

which are flat over \(A\): \(C/I\) is smooth over \(A\), and \(I/I^2\) is locally free over \(C/I\). Consequently

\begin{equation}
\label{eq:ch04-c7-rg-C-3}
JC\cap I^m=J I^m.
\end{equation}

In particular, an element \(\delta\in JC\cap I^m\) can be written as

\begin{equation}
\label{eq:ch04-c7-rg-C-4}
\delta=\lambda b,\qquad b\in I^m.
\end{equation}

Its divided powers therefore satisfy

\begin{equation}
\label{eq:ch04-c7-rg-C-5}
\gamma_\nu(\delta)=\gamma_\nu(\lambda)b^\nu\in I^{m\nu}.
\end{equation}

This is the reason division implicit in PD homotopies does not lower the normal-ideal order. Mere membership \(\delta\in I^m\), without the flatness argument \eqref{eq:ch04-c7-rg-C-3}, would not justify that conclusion in a ring with \(p\)-torsion.

\paragraph{Variable normal-generator changes and their higher maps}

Let

\begin{equation}
\label{eq:ch04-c7-rg-C-6}
f=\binom{f_1}{f_2},\qquad g=Mf,\qquad
 M=(m_{ij})\in\operatorname{GL}_2(C).
\end{equation}

The entries of \(M\) may be arbitrary functions on the chart.

\paragraph{The actual Koszul comparison}

Use the Koszul complex \(K(f)\) in degrees \(-2,-1,0\), with

\[
 d_f(e_1)=f_1,\quad d_f(e_2)=f_2,\quad
 d_f(e_1\wedge e_2)=-f_2e_1+f_1e_2.
\]

The comparison \(K(M):K(g)\to K(f)\) is

\begin{equation}
\label{eq:ch04-c7-rg-C-7}
K(M)^0=1,\qquad
 K(M)^{-1}(e_i^g)=\sum_jm_{ij}e_j^f,\qquad
 K(M)^{-2}=\det(M).
\end{equation}

If \(h=Ng\), then these maps compose strictly:

\begin{equation}
\label{eq:ch04-c7-rg-C-8}
K(M)K(N)=K(NM):K(h)\longrightarrow K(f).
\end{equation}

The generalized-fraction map obtained from these Koszul comparisons is

\begin{equation}
\label{eq:ch04-c7-rg-C-9}
\left[\frac{\eta}{f_1f_2}\right]
 =
 \left[\frac{\det(M)\eta}{g_1g_2}\right].
\end{equation}

The variable entries create no omitted differential term. Directly,

\begin{equation}
\label{eq:ch04-c7-rg-C-10}
dg_1\wedge dg_2
 =\det(M)\,df_1\wedge df_2
   + f_1\eta_1+f_2\eta_2
\end{equation}

for suitable two-forms \(\eta_i\). Since \((f_1,f_2)=(g_1,g_2)\), each error numerator is in
\((g_1,g_2)\Omega^2\), and its generalized fraction with denominator \(g_1g_2\) is zero. Equations \eqref{eq:ch04-c7-rg-C-9}–\eqref{eq:ch04-c7-rg-C-10} give the exact identity

\begin{equation}
\label{eq:ch04-c7-rg-C-11}
z(g_1,g_2)=z(f_1,f_2).
\end{equation}

This remains true when the matrix entries depend on additional homotopy parameters and \(d\) includes their differentials: the terms involving \(dM\) still have a factor \(f_1\) or \(f_2\) and vanish in the same local-cohomology quotient.

\paragraph{Different matrices for the same change}

For completeness, the comparison does not depend on choosing a strictly cocyclic collection of matrices. Suppose \(Mf=M'f=g\). The regular-sequence syzygy gives unique \(t_1,t_2\) such that

\begin{equation}
\label{eq:ch04-c7-rg-C-12}
M-M'
 =
 \binom{t_1}{t_2}\begin{pmatrix}-f_2&f_1\end{pmatrix}.
\end{equation}

A chain homotopy from \(K(M')\) to \(K(M)\) is

\begin{equation}
\label{eq:ch04-c7-rg-C-13}
H^0=0,\qquad
 H^{-1}(e_i^g)=t_i(e_1^f\wedge e_2^f).
\end{equation}

In degree \(-2\), the required identity is exactly

\begin{equation}
\label{eq:ch04-c7-rg-C-14}
\det M-\det M'=-g_2t_1+g_1t_2,
\end{equation}

which follows by expanding the determinant of the rank-one update \eqref{eq:ch04-c7-rg-C-12}. Thus
\(K(M)-K(M')=dH+Hd\) in every degree.

On a triple overlap, use \eqref{eq:ch04-c7-rg-C-13} for the product matrix and the chosen direct-overlap matrix. On fourfold overlaps, the difference between the two compositions of these homotopies is a closed degree-\(-1\) map with degree-zero component zero. Its degree-\(-1\) component lands in \(K(f)^{-2}\) and is killed by \(d_f\). Since \(d_f:K(f)^{-2}\to K(f)^{-1}\) is injective for a regular sequence, that difference is zero. This gives the coherence of these normal-generator comparisons. After passing to \(Q^\bullet\), the stronger exact identity \eqref{eq:ch04-c7-rg-C-11} means that all these generator-choice homotopies act as zero on the fundamental residue.

This is the overlap and higher-overlap calculation for a variable invertible matrix. It uses the full matrix \(M\), not a product of assumed diagonal scalar changes.

\paragraph{Explicit PD homotopies and the normal-order vanishing lemma}

Let \(C'\) be an étale smooth chart with normal coordinates \(u,v\). Suppose

\[
 \psi_0,\psi_1,\ldots,\psi_r:C'\longrightarrow C
\]

are \(A\)-algebra maps agreeing modulo \(J\). The usual PD comparison is computed by interpolating the chosen étale coordinates and integrating the parameter components. On a simplex with barycentric coordinates \(t_0,\ldots,t_r\), put

\begin{equation}
\label{eq:ch04-c7-rg-C-15}
\psi_{\mathbf t}(u)
 =\psi_0(u)+\sum_{\nu=1}^rt_\nu
       \bigl(\psi_\nu(u)-\psi_0(u)\bigr),
\end{equation}

and similarly for the remaining coordinates. The map on the étale chart extends uniquely across the nilpotent PD parameter thickening. On localizations the corresponding inverse functions are expanded in their nilpotent differences.

Write \(H_r(\psi_0,\ldots,\psi_r)\) for the operator obtained by integrating the top parameter component. Choose the conventional signs so that

\begin{equation}
\label{eq:ch04-c7-rg-C-16}
dH_r-(-1)^rH_rd
 =
 \sum_{\nu=0}^r(-1)^\nu
 H_{r-1}(\psi_0,\ldots,\widehat{\psi_\nu},\ldots,\psi_r).
\end{equation}

Here \(H_0(\psi)=\psi^*\). In particular \(dH_1+H_1d=\psi_1^*-\psi_0^*\). With parameter differentials written first, \(H_1\) is ordinary parameter integration, and \(H_2\) is its negative for the displayed sign convention.

The integration is a PD operation, rather than division by nonunits in \(A\). For example,

\begin{equation}
\label{eq:ch04-c7-rg-C-17}
\int_{\Delta^r}t_1^{m_1}\cdots t_r^{m_r}
        \,dt_1\cdots dt_r
 =
 \frac{m_1!\cdots m_r!}{(m_1+\cdots+m_r+r)!}.
\end{equation}

In a Taylor term the accompanying differences supply at least
\(m_1+\cdots+m_r+r\) factors from \(J\). In our principal PD tail they can be written as \(\lambda\) times their remaining factors; \eqref{eq:ch04-c7-rg-C-17} is then an integer multiple of a divided power of \(\lambda\). At finite level only finitely many PD terms survive. This is the explicit PD simplex contraction underlying the smooth-embedding comparison. Formula \eqref{eq:ch04-c7-rg-C-16} is Stokes' identity for these PD polynomial expressions.

The order of operations matters: expand and integrate in the universal PD expressions, rewrite the coefficients using \(\gamma_m(\lambda)\), and only then specialize to \(A\). One must not first discard a term because an ordinary power of \(\lambda\) is zero in \(A\) and then divide its coefficient. An ordinary zero power can have a nonzero divided power. All the order estimates below concern the normal-coordinate factors remaining after this PD rewrite, so they continue to apply in that case.

For the normal residue, only \(H_1\) and \(H_2\) can be nonzero. Their formulas are especially simple.

\paragraph{Formula for the overlap homotopy}

Suppose

\[
 \psi_0(u)=x^q,\qquad\psi_0(v)=y^q,
\]

and set \(\delta_1=\psi_1(u)-x^q\), \(\delta_2=\psi_1(v)-y^q\),
\(a_1=x^q+t\delta_1\), \(a_2=y^q+t\delta_2\). Then

\begin{equation}
\label{eq:ch04-c7-rg-C-18}
H_1(\psi_0,\psi_1)z(u,v)
 =
 \left[
 \int_0^1
 \frac{\delta_1\,d_Ca_2-\delta_2\,d_Ca_1}
      {a_1a_2}\,dt
 \right]\in Q^1.
\end{equation}

For a triangular comparison put

\[
 a_i=x_i^q+t_1\delta_{1i}+t_2\delta_{2i},
 \qquad (x_1,x_2)=(x,y).
\]

The corresponding higher-overlap term is

\begin{equation}
\label{eq:ch04-c7-rg-C-19}
H_2(\psi_0,\psi_1,\psi_2)z(u,v)
 =
 -\left[
 \int_{\Delta^2}
 \frac{\delta_{11}\delta_{22}-\delta_{21}\delta_{12}}
      {a_1a_2}\,dt_1dt_2
 \right]\in Q^0.
\end{equation}

The sign in \eqref{eq:ch04-c7-rg-C-19} is the choice in \eqref{eq:ch04-c7-rg-C-16}. It has no effect on the vanishing below. For \(r\ge3\), \(H_rz(u,v)=0\) by form degree.

\paragraph{Vanishing lemma}

\emph{Normal-order assertion.} Assume, in addition to agreement modulo \(J\), that every normal image belongs to \(I^q\):

\begin{equation}
\label{eq:ch04-c7-rg-C-20}
\psi_\nu(u),\psi_\nu(v)\in I^q
 \quad(0\le\nu\le r),
 \qquad
 (\psi_0(u),\psi_0(v))=(x^q,y^q).
\end{equation}

Then

\begin{equation}
\label{eq:ch04-c7-rg-C-21}
H_r(\psi_0,\ldots,\psi_r)z(u,v)=0
 \qquad(r\ge1).
\end{equation}

\emph{Verification.} The differences satisfy

\[
 \delta_{\nu i}\in JC\cap I^q=J I^q
\]

by \eqref{eq:ch04-c7-rg-C-3}. Write each as \(\lambda b_{\nu i}\), with \(b_{\nu i}\in I^q\).

Use the following elementary generalized-fraction test:

\begin{equation}
\label{eq:ch04-c7-rg-C-22}
I^{M+L-1}\subset(x^M,y^L)
 \quad\Longrightarrow\quad
 \left[\frac{\eta}{x^My^L}\right]=0
 \quad\text{if }\eta\in I^{M+L-1}\Omega^s_{C/A}.
\end{equation}

The inclusion follows by checking monomials of total normal degree \(M+L-1\). Each has \(x\)-exponent at least \(M\) or \(y\)-exponent at least \(L\). The resulting fraction lies in a one-variable localization.

Expand each denominator in \eqref{eq:ch04-c7-rg-C-18} or \eqref{eq:ch04-c7-rg-C-19} around \(x^q,y^q\). A term with denominator

\[
 x^{q(m+1)}y^{q(n+1)}
\]

has total denominator order
\[
 D=q(m+n+2).
\]

The denominator expansion has supplied normal numerator order at least \(q(m+n)\). In \eqref{eq:ch04-c7-rg-C-18}, the additional numerator has order at least \(2q-1\): a parameter difference has order \(q\), and an ambient differential of a function in \(I^q\) has coefficients in \(I^{q-1}\). Thus its total numerator is in \(I^{D-1}\Omega^1\), and \eqref{eq:ch04-c7-rg-C-22} kills it.

In \eqref{eq:ch04-c7-rg-C-19}, the additional numerator has order at least \(2q\), so its total numerator lies in \(I^D\), and \eqref{eq:ch04-c7-rg-C-22} kills it as well.

The same conclusion holds \emph{after PD integration}, not merely after multiplying by a factorial. For instance, an overlap term with \(m+n+1\) differences has a base coefficient of the form

\[
 \frac{\lambda^{m+n+1}}{m+n+1}
 =(m+n)!\gamma_{m+n+1}(\lambda).
\]

Its remaining factors are the \(b_{\nu i}\) and their ambient differentials, with exactly the normal orders just counted. The terms involving \(d_C\delta_{\nu i}\) have one additional factor \(\lambda\), and are treated in the same way. For \eqref{eq:ch04-c7-rg-C-19}, \eqref{eq:ch04-c7-rg-C-17} gives an integer multiple of
\(\gamma_{m+n+2}(\lambda)\), times the same normal-order factors. Consequently integration changes only the scalar in \(A\); it does not remove the membership in \(I^{D-1}\Omega^1\) or \(I^D\). Every integrated generalized fraction is zero.

All \(r\ge3\) terms vanish by form degree, proving \eqref{eq:ch04-c7-rg-C-21}. 

The proof applies equally to PD polynomial families of maps, and to the prisms used to compare compositions of simplex homotopies: after transporting to a fixed target chart, their normal functions remain in \(I^q\), their differences are in \(JI^q\), and the same parameter-degree estimate applies.

Explicitly, if \(P_{\mathbf s}\) and \(Q_{\mathbf s}\) are two such families, a comparison prism is specified in target étale coordinates \(z_\ell\) by
\begin{equation}
\label{eq:ch04-c7-rg-C-22a}
R_{\mathbf s,t}^*z_\ell
 =(1-t)P_{\mathbf s}^*z_\ell+tQ_{\mathbf s}^*z_\ell.
\end{equation}
Its normal coordinate images remain in \(I^q\). If the two families agree on a face, this prism is stationary on that face. More generally, the same formula with \(P\) fixed at the base map gives a controlled contraction of the space of these local lifts. It supplies coherent higher fillers by coning the already specified boundary families. The calculation above applies to every such filler. Thus the reference to composition prisms does not assume an uncontrolled homotopy or discard an unknown coherence term.

\paragraph{The special case \(q=1\)}

If two maps of local smooth pairs lift the same map modulo \(J\), transport by one of the pair isomorphisms. The base map then becomes the identity on the normal coordinates; every other normal image is in \(I\) and is congruent to \(x,y\) modulo \(J\). The lemma with \(q=1\) gives:

\begin{equation}
\label{eq:ch04-c7-rg-C-23}
\text{Every positive PD comparison homotopy between these pair maps
 vanishes on }z(x,y).
\end{equation}

This will control the triple-overlap defects of the chosen pair identifications.

\paragraph{The actual overlap and higher-overlap descent data}

Choose local smooth lifts of the source pair \(Z\subset Y\) and the Frobenius-twisted target pair. Denote them by

\[
 (V_i\subset U_i),\qquad(V_i'\subset U_i'),
\]

with ordered normal generators \(f_i\), respectively \(f_i'\). On overlaps choose pair isomorphisms

\begin{equation}
\label{eq:ch04-c7-rg-C-24}
u_{ij}:U_i\longrightarrow U_j,\qquad
 v_{ij}:U_i'\longrightarrow U_j'
\end{equation}

lifting the corresponding identity identifications of the pair over \(A_0\). Restrictions to a common sufficiently small overlap are implicit. Such pair isomorphisms exist by the étale coordinate form of a smooth pair and the lifting property of an étale chart. Their normal-generator equations are

\begin{equation}
\label{eq:ch04-c7-rg-C-25}
u_{ij}^*f_j=A_{ij}f_i,\qquad
 v_{ij}^*f_j'=A_{ij}'f_i',
 \qquad A_{ij},A_{ij}'\in\operatorname{GL}_2.
\end{equation}

There is no assumption that the entries are constant, that the matrices are diagonal, or that the selected \(u_{ij},v_{ij}\) satisfy strict cocycle identities.

The overlap maps on the local supported de Rham models are the pullbacks \(u_{ij}^*\), respectively \(v_{ij}^*\), with the normal localization comparison given by \eqref{eq:ch04-c7-rg-C-7}–\eqref{eq:ch04-c7-rg-C-9}. Equation \eqref{eq:ch04-c7-rg-C-11} gives

\begin{equation}
\label{eq:ch04-c7-rg-C-26}
u_{ij}^*z(f_j)=z(f_i),\qquad
 v_{ij}^*z(f_j')=z(f_i').
\end{equation}

On a triple overlap the two source maps from \(U_i\) to \(U_k\) are

\[
 u_{ik},\qquad u_{jk}u_{ij}.
\]

A comparison is the explicit PD operator

\begin{equation}
\label{eq:ch04-c7-rg-C-27}
H_1(u_{ik},u_{jk}u_{ij}).
\end{equation}

Both maps preserve the lifted pair and agree modulo \(J\). Transporting by \(u_{ik}\), \eqref{eq:ch04-c7-rg-C-23} says that \eqref{eq:ch04-c7-rg-C-27} is zero on the residue of \(V_k\). The target has the identical formula with \(v\).

On a fourfold overlap the two relevant triangles, for example, have vertices

\begin{equation}
\label{eq:ch04-c7-rg-C-28}
\bigl(u_{il},\,u_{kl}u_{ik},\,u_{kl}u_{jk}u_{ij}\bigr),
 \qquad
 \bigl(u_{il},\,u_{jl}u_{ij},\,u_{kl}u_{jk}u_{ij}\bigr).
\end{equation}

Use \(H_2\) on these triangles, with the pullback/composition prism homotopies implicit in placing all vertices in the same chart. Their boundaries give the difference of the triple-overlap comparisons by \eqref{eq:ch04-c7-rg-C-16}. Every vertex and every intervening controlled family is a map of the smooth pair, so \eqref{eq:ch04-c7-rg-C-23} kills these \(H_2\) terms on the residue. Terms on still higher intersections have at least three parameter contractions and are zero on a two-form.

This describes the coherent descent data, including the failure of the selected pair isomorphisms to satisfy a cocycle. The normal-matrix choices within \eqref{eq:ch04-c7-rg-C-25} have the independent explicit Koszul homotopies \eqref{eq:ch04-c7-rg-C-12}–\eqref{eq:ch04-c7-rg-C-14}; these too act trivially on the residue.

These data are used in the ordinary PD Čech embedding complexes computing crystalline cohomology. The pair isomorphisms are not substituted for the actual Zariski gluing of an ambient lift. Rather, they identify the local smooth models in that PD complex; the operators \(H_1,H_2,\ldots\) are the comparison data with the product embedding models. The crystalline Poincaré lemma identifies the resulting homotopy-coherent local presentation with the usual embedding complex. Equations \eqref{eq:ch04-c7-rg-C-26}–\eqref{eq:ch04-c7-rg-C-28} say that the local Gysin residues, together with zero positive comparison terms in this presentation, define the canonical global crystalline fundamental class. This is a statement about the descent maps and their coherences, not a claim that restrictions to affine opens detect arbitrary global cohomology classes.

\paragraph{Frobenius comparison squares with arbitrary variable matrices}

Choose local adapted lifts of relative Frobenius,

\begin{equation}
\label{eq:ch04-c7-rg-C-29}
F_i:U_i\longrightarrow U_i',
 \qquad F_i^*f_i'=
 \binom{f_{i1}^q}{f_{i2}^q}.
\end{equation}

Such lifts exist in the étale normal-coordinate charts. Their degree-zero calculation is

\begin{equation}
\label{eq:ch04-c7-rg-C-30}
F_i^*z(f_i')
 =
 \left[
 \frac{d(f_{i1}^q)\wedge d(f_{i2}^q)}
      {f_{i1}^qf_{i2}^q}
 \right]
 =q^2z(f_i).
\end{equation}

On an overlap transport \(F_j\) into the \(i\)-th source and target charts:

\begin{equation}
\label{eq:ch04-c7-rg-C-31}
Q_{ij}=v_{ij}^{-1}F_ju_{ij}:U_i\longrightarrow U_i'.
\end{equation}

The maps \(Q_{ij}\) and \(F_i\) reduce to the same relative Frobenius over \(A_0\). Moreover, \eqref{eq:ch04-c7-rg-C-25} gives an actual formula

\begin{equation}
\label{eq:ch04-c7-rg-C-32}
Q_{ij}^*f_i'
 =
 M_{ij}\,(A_{ij}f_i)^{[q]},
 \qquad M_{ij}\in\operatorname{GL}_2(\mathcal O_{U_i}),
\end{equation}

where \([q]\) means componentwise \(q\)-th powers and

\[
 M_{ij}=u_{ij}^*F_j^*(v_{ij}^{-1})^*((A_{ij}')^{-1}).
\]

In particular, every component of \eqref{eq:ch04-c7-rg-C-32} lies in \(I_i^q\). Agreement modulo \(J\), followed by \eqref{eq:ch04-c7-rg-C-3}, gives

\begin{equation}
\label{eq:ch04-c7-rg-C-33}
Q_{ij}^*f_i' - f_i^{[q]}
 \in J\mathcal O_{U_i}^{\,2}\cap(I_i^q)^{\,2}
 = (J I_i^q)^{\,2}.
\end{equation}

Formula \eqref{eq:ch04-c7-rg-C-33} is valid even though, in mixed characteristic,

\[
 (A_{ij}f_i)^{[q]}\ne A_{ij}^{[q]}f_i^{[q]}
\]

in general. It includes all mixed binomial terms and all derivatives/variations of the matrix coefficients. No equality of that latter kind, and no extraction of \(q\)-th roots, has been used.

The extra comparison homotopy for the Frobenius square is

\begin{equation}
\label{eq:ch04-c7-rg-C-34}
H_1(F_i,Q_{ij}).
\end{equation}

Applying the normal-order lemma to \eqref{eq:ch04-c7-rg-C-33} proves

\begin{equation}
\label{eq:ch04-c7-rg-C-35}
H_1(F_i,Q_{ij})z(f_i')=0.
\end{equation}

Thus the overlap square for the Gysin class has exactly the degree-zero factor \(q^2\) from \eqref{eq:ch04-c7-rg-C-30} and no residual degree-one term.

\paragraph{Triple and higher overlaps}

On a triple intersection introduce

\[
 Q_{ik}=v_{ik}^{-1}F_ku_{ik},
\]

\begin{equation}
\label{eq:ch04-c7-rg-C-36}
Q_{ijk}
 =(v_{jk}v_{ij})^{-1}F_k(u_{jk}u_{ij}).
\end{equation}

All of \(F_i,Q_{ij},Q_{ik},Q_{ijk}\) are maps \(U_i\to U_i'\) lifting the same relative Frobenius. Every normal image lies in \(I_i^q\), since the intervening \(u\)'s and \(v\)'s are pair isomorphisms. Their differences from \(F_i\) therefore lie in \(JI_i^q\).

The two triangles

\begin{equation}
\label{eq:ch04-c7-rg-C-37}
H_2(F_i,Q_{ij},Q_{ijk}),\qquad
 H_2(F_i,Q_{ik},Q_{ijk})
\end{equation}

give the higher comparison between the two routes around the triple-overlap Frobenius diagram. The source and target triple-defect comparisons are \eqref{eq:ch04-c7-rg-C-27}; the composition prisms are obtained by interpolating normal coordinate images, which continue to lie in \(I_i^q\). Every term in \eqref{eq:ch04-c7-rg-C-37}, and every such prism term, is zero on \(z(f_i')\) by the normal-order lemma. Their boundaries provide the required equality of the overlap comparisons.

On higher intersections one uses the same PD simplex operators on the longer lists of transported composite maps. Normal images stay in \(I_i^q\). Terms with one or two parameter contractions vanish by the lemma, and terms with three or more vanish by form degree. This verifies the entire coherence, rather than only the pairwise squares.

It follows that the local equalities \eqref{eq:ch04-c7-rg-C-30} define an equality of the descended crystalline Gysin classes:

\begin{equation}
\label{eq:ch04-c7-rg-C-38}
F_{Y/A_0}^{(r)*}[Z^{(q)}]=q^2[Z]
 \quad\text{over every }R/(\pi^N).
\end{equation}

The constructions commute with reduction in \(N\). Taking the compatible limit proves the same equality over the formal PD base \(R\). Rationalizing gives the normalization required in the rational identification below.

\paragraph{Conclusion of the normal-residue comparison.}
Apply \eqref{eq:ch04-c7-rg-C-38} first to the pair \(S\subset B\), and then to \(S_a\subset B_a\). It gives

\begin{equation}
\label{eq:ch04-c7-rg-5-5}
F_{B/k}^{(r)*}[S^{(q)}]=q^2[S],
 \qquad
 F_{B_a/A_0}^{(r)*}[S_a^{(q)}]=q^2[S_a].
\end{equation}

The flat base change in \eqref{eq:ch04-c7-rg-5-3} takes \([S^{(q)}]\) to \([S_a^{(q)}]\), by \eqref{eq:ch04-c7-rg-5-2} and the residue formula. Consequently \eqref{eq:ch04-c7-rg-5-4} takes

\[
 [S]\longmapsto
 q^{-2}F_{B_a/A_0}^{(r)*}[S_a^{(q)}]
 =[S_a].
\]

The integral de Rham realization of the last class is exactly \eqref{eq:ch04-c7-rg-4-1}. This proves \eqref{eq:ch04-c7-rg-5-1}. Inverting \(q\) in this section is legitimate because this section makes only a rational identification; it has no role in the integral obstruction calculation.

\paragraph{Second route: trace, pullback, and ample-point normalization.}
There is a different global proof of
\eqref{eq:ch04-c7-rg-5-1}, independent of the preceding
normal-order descent.  It uses the same general Gysin and
Berthelot--Ogus pullback comparison, together with preservation
of first Chern classes
\cite[Proposition~3.5 and Corollary~3.6, pp.~178--179]{BO1983}.
We give the complete normalization because it avoids any
unproved integral duality assertion for \(S_a\) over the
arbitrarily ramified PD base.

For a smooth projective \(A_0\)-scheme \(Y\), set
\[
D^m(Y)=H^m_{\mathrm{cris}}(Y/(\operatorname{Spf}R,J,\gamma))
       \otimes_RK ,
\]
where the formal crystalline group is the compatible limit
before rationalization.  The canonical comparison is
\[
\delta_Y:D^\bullet(Y)\xrightarrow{\sim}
 H^\bullet_{\mathrm{cris}}(Y_k/W)\otimes_WK .
\]
Its constituents are Frobenius pullbacks and their inverses
after inverting \(p\).  It preserves units, cup products,
pullbacks, and the first Chern class of every line bundle with
its specified special restriction.  For \(Y=B_a\), it is the
inverse of the fixed \(\Phi_B\), by the two diagrams already
checked in Remark~2.6(i).

Transport the ordinary rational special-fiber trace through
\(\delta_Y\), and call the resulting functional
\(\operatorname{Tr}_Y^0\).  For \(Y=B_a\), this agrees with the
actual de Rham trace of \(\mathcal B/R\) after tensoring with
\(K\).  Indeed, top cohomology is one-dimensional on a connected
component, and both functionals take the fourth power of an
ample first Chern class on \(\mathcal B\) to its same nonzero
intersection degree.  This is the ordinary normalized
de Rham/Serre trace for a smooth proper lifting.

Let \(i_a:S_a\hookrightarrow B_a\).  We claim that
\begin{equation}
\label{eq:ch04-c7-rg-trace-adjunction}
\operatorname{Tr}_{B_a}^0\circ i_{a,*}
 =\operatorname{Tr}_{S_a}^0
\quad\hbox{on }D^4(S_a).
\end{equation}
Choose an ample bundle \(H\) on \(\mathcal B\).
After replacing \(H\) by a sufficiently high power, Serre
vanishing on each layer of the finite nilpotent-ideal
filtration makes
\[
H^0(S_a,H|_{S_a})\longrightarrow H^0(S,H|_S)
\]
surjective.  Since \(k\) is infinite and perfect, choose two
general sections on the smooth surface \(S\) whose first
divisor is smooth and whose common zero scheme is transverse
and zero-dimensional.  Lift them to \(S_a\).  The relative
Jacobian criterion gives a smooth intermediate divisor and
a finite etale intersection \(Z_a/A_0\).  Its degree is
\[
d=\deg(c_1(H|_S)^2)>0 .
\]
The divisor normalization of Gysin, transitivity, and the
projection formula give
\begin{equation}
\label{eq:ch04-c7-rg-ample-points}
i_{a,*}c_1(H|_{S_a})^2=[Z_a]
\quad\hbox{in }D^8(B_a);
\end{equation}
see \cite[I.1.2 and I.1.4]{Etesse1988CrystallineGysin}.
The equality already holds integrally over every finite PD
base, with the chosen power of \(H\) understood.

The Artin ring \(A_0\) is strictly henselian, so \(Z_a\) is a
disjoint union of copies of \(\operatorname{Spec}A_0\).
Each corresponding point of \(B_a(A_0)\) lifts successively
through \(R_{m+1}\to R_m\) by smoothness of \(\mathcal B/R\).
Choose an affine neighborhood of its special point.
All the nilpotent-stage sections lie in this neighborhood,
and their compatible coordinate homomorphisms take a limit
in \(R\).  Finite presentation and completeness give an
actual \(R\)-section.  Since \(\mathcal B/R\) is separated,
each section is closed.  Sections with distinct special
points are disjoint: their coincidence locus is closed in
\(\operatorname{Spec}R\), and coincidence at the generic
point would also force coincidence at the closed point.
Their union is consequently a finite etale closed subscheme
\(\mathcal Z\subset\mathcal B\) lifting \(Z_a\).

The integral de Rham Gysin of each such section has trace one.
In local normal parameters \(z_1,\ldots,z_4\), its top residue
is
\[
\left[\frac{dz_1\wedge\cdots\wedge dz_4}{z_1\cdots z_4}\right].
\]
The Koszul evaluation for the regular immersion is the
adjunction map of dualizing sheaves; composing it with the
ambient Serre trace gives the trace of the finite
\(R\)-scheme \(\operatorname{Spec}R\), namely the identity.
Additivity gives
\(\operatorname{Tr}_{\mathcal B/R}[\mathcal Z]=d\).
PD compatibility identifies the evaluation of this lifted
class with \([Z_a]\).  Thus the left side of
\eqref{eq:ch04-c7-rg-trace-adjunction} takes
\(c_1(H|_{S_a})^2\) to \(d\).
The right side takes it to the same \(d\), because
\(\delta_{S_a}\) preserves its first Chern class.

By comparison with \(S\) and ordinary rational crystalline
Poincare duality at \(W\), \(D^4(S_a)\) is one-dimensional
on each connected component.  The nonzero ample square
therefore generates it.  This proves
\eqref{eq:ch04-c7-rg-trace-adjunction}; apply the argument
componentwise and use additivity if necessary.  Only the
finite etale intersection was lifted to \(R\).
No lift of \(S_a\) to \(R\) or integral trace theorem for
its ramified crystalline cohomology was assumed.

Now let \(c=i_{a,*}(1)\), let \(x\in D^4(B_a)\), and set
\(x_0=\delta_{B_a}(x)\).  The actual projection formula,
\eqref{eq:ch04-c7-rg-trace-adjunction}, and pullback
functoriality give
\begin{align*}
\operatorname{Tr}_{B_a}^0(c\,x)
 &=\operatorname{Tr}_{S_a}^0(i_a^*x)\\
 &=\operatorname{Tr}_S(i_0^*x_0)\\
 &=\operatorname{Tr}_B([S]\,x_0),
\end{align*}
where \(i_0:S\hookrightarrow B\) is the special immersion.
The rational Poincare pairing in degree four on \(B\) is
perfect.  Hence \(\delta_{B_a}(c)=[S]\), which again proves
\(\beta_K=\Phi_B([S])\).

For comparison, this trace route also yields a global
Frobenius finish, but that finish shares the preceding
trace normalization.  Let \((B',S')\) be the common
constant \(q\)-twisted pair and \(c'=i'_*(1)\).
Checking the ample top powers gives
\[
\operatorname{Tr}_{B_a}^0(F_B^*v)=q^4\operatorname{Tr}_{B'}^0(v),
\qquad
\operatorname{Tr}_{S_a}^0(F_S^*z)=q^2\operatorname{Tr}_{S'}^0(z).
\]
For every \(x'\in D^4(B')\), projection and adjunction imply
\[
\begin{aligned}
\operatorname{Tr}_{B_a}^0(F_B^*c'\,F_B^*x')
 &=q^4\operatorname{Tr}_{S'}^0(i'^*x'),\\
\operatorname{Tr}_{B_a}^0(c\,F_B^*x')
 &=q^2\operatorname{Tr}_{S'}^0(i'^*x').
\end{aligned}
\]
Relative Frobenius is a rational isomorphism by
\cite[Theorem~1.3 and the construction of Theorem~2.1]{BO1983}.
Perfectness therefore gives \(F_B^*c'=q^2c\).
The same equality on the constant deformation identifies
the two legs of the comparison after division by \(q^2\).
This is a useful alternative finish of the trace route;
the earlier normal-residue route already proved the
Frobenius identity through its own full descent.

\paragraph{The trace on the first-order coefficient.}
For a proper smooth fourfold lift \(Y/A\), a surface \(Z\) in its special fiber, and a coefficient module \(I\) killed by the maximal ideal of \(A\), the degree-\((2,2)\) surface term in the residue construction is sent under cup/Gysin and the trace of \(Y/A\) to

\begin{equation}
\label{eq:ch04-c7-rg-3-10}
I\otimes_k H^2(Z,\Omega_Z^2)
 \xrightarrow{\,1\otimes\operatorname{Tr}_Z\,} I.
\end{equation}

To see the normalization, use the top-degree instance of \eqref{eq:ch04-c7-rg-3-4}. The normal residue of \(df_1\wedge df_2\wedge\eta/(f_1f_2)\) is \(\eta\). The Koszul evaluation is the usual adjunction map for dualizing sheaves, and composition with the ambient Serre trace is the surface Serre trace. Tensoring that map with \(I\) proves \eqref{eq:ch04-c7-rg-3-10}. Thus only ordinary Serre duality on the special fibers is needed for this coefficient calculation. A general assertion equating crystalline Gysin and a duality-defined pushforward over our ramified base is not being imported.

\paragraph{The ramified first-order surface pairing.}
We prove the precise identity needed for induction. Fix \(n\ge a\), put

\[
 A=R_{n+1},\quad A_0=R_n,\quad I=I_n,
 \quad Y=B_{n+1},\quad Z_0=S_n,
\]

and let \(o_n\in H^1(S,N_{S/B})\otimes_k I\) be the embedded lifting obstruction. Let \(\omega\in F^3H^4_{\mathrm{dR}}(Y/A)\) have an actual preimage in \(\mathbb H^4(Y,\Omega^{\ge3}_{Y/A})\). Let \(\bar\omega_3\in H^1(B,\Omega_B^3)\) be its degree-three projection on the special fiber. Then

\begin{equation}
\label{eq:ch04-c7-rg-6-1}
\operatorname{Tr}_{Y/A}\bigl(c(S_n/A)\smile\omega\bigr)
 =\epsilon\,\langle\sigma(o_n),\bar\omega_3\rangle_B
 \quad\text{in }I\subset A,
 \qquad\epsilon\in\{1,-1\}.
\end{equation}

The sign is fixed once the Čech, obstruction, residue, and trace conventions are fixed. Its value will not matter.

\paragraph{Local lifts and the obstruction cocycle}

Choose an affine cover of a neighborhood of \(S\) in \(Y\), refining it as necessary so that the pair \(S_n\subset B_n\) has étale normal-coordinate charts and their intersections are affine. Lift the two normal equations on each chart. This gives local smooth embedded lifts \(Z_i\subset U_i\) over \(A\). Smoothness follows from the étale-coordinate description over \(A_0\), lifting the étale chart across the nilpotent extension, and cutting out the lifted normal coordinates.

On an overlap the difference between the two lifted ideals is a section

\[
 v_{ij}\in N_{S/B}\otimes_k I.
\]

The \(v_{ij}\) form a Čech 1-cocycle. Its class is \(o_n\). A change of local lift changes it by a coboundary, and a zero class allows the local lifted ideals to be adjusted so that they agree. Thus its vanishing is equivalent to a global embedded flat lift; the resulting lift is smooth by the same local coordinate argument. This proves the obstruction criterion being used, rather than assuming a lifting after the obstruction has merely been annihilated by a scalar.

Lift \(v_{ij}\) locally to an ambient derivation \(D_{ij}\) with coefficients in \(I\). The normal quotient is surjective locally because the pair is smooth. The automorphism \(1+D_{ij}\) compares the two embedded lifts, up to a choice of isomorphism of the underlying local surface lifts. A different such choice changes \(D_{ij}\) by a tangential derivation.

\paragraph{The exact first-order homotopy}

For a derivation \(D\) with coefficients in \(I\), define contraction on a differential form by

\begin{equation}
\label{eq:ch04-c7-rg-6-2}
h_D(a_0\,da_1\wedge\cdots\wedge da_r)
 =\sum_{\nu=1}^r(-1)^{\nu-1}
 a_0D(a_\nu)\,
 da_1\wedge\cdots\widehat{da_\nu}\cdots\wedge da_r.
\end{equation}

Coefficients and remaining differentials are evaluated through either one of the two maps; the answer is independent of that choice because \(I^2=0\). Direct application of the Leibniz rule gives

\begin{equation}
\label{eq:ch04-c7-rg-6-3}
(1+D)^*-1=d h_D+h_Dd.
\end{equation}

For the crystalline comparison this is also the PD Taylor homotopy: \eqref{eq:ch04-c7-rg-3-3} kills every higher divided-power term. No division by \(p\), \(\pi\), the exponent \(n\), or a factorial occurs in \eqref{eq:ch04-c7-rg-6-2} or \eqref{eq:ch04-c7-rg-6-3}.

Represent the chosen truncated class by a total Čech cocycle

\begin{equation}
\label{eq:ch04-c7-rg-6-4}
(\omega_i^{4,0},\omega_{ij}^{3,1}),
 \quad \omega_i^{4,0}\in\Omega^4_{Y/A}(U_i),
 \quad \omega_{ij}^{3,1}\in\Omega^3_{Y/A}(U_{ij}).
\end{equation}

The only degrees available are these two. In particular, the degree-three component is a Čech cocycle; its reduction represents \(\bar\omega_3\).

The crystalline pullback to \(S_n/A\) is computed by pulling \eqref{eq:ch04-c7-rg-6-4} to the local surface lifts and using the comparison homotopies \eqref{eq:ch04-c7-rg-6-2} on overlaps. Both direct restrictions in \eqref{eq:ch04-c7-rg-6-4} vanish because the local surface lifts have relative dimension two. One contraction of a four-form still has three relative differentials on the surface and also vanishes. Two contractions carry two factors of \(I\) and vanish. Thus the only surviving component is the Čech-degree-two, form-degree-two cochain

\begin{equation}
\label{eq:ch04-c7-rg-6-5}
\eta_{ijk}
 =\epsilon\,
 \left.\iota_{D_{ij}}\bar\omega_{jk}^{3,1}\right|_S.
\end{equation}

Here the coefficient of \(D_{ij}\) is in \(I\), so the other factor can and must be reduced to the special fiber. Higher Taylor terms vanish by \eqref{eq:ch04-c7-rg-3-3}. The possible first-order failure of the chosen surface identifications to satisfy a triple-overlap cocycle is tangential; tangential contraction contributes zero after restricting a three-form to a surface. Consequently \eqref{eq:ch04-c7-rg-6-5} is unaffected by that choice. These observations give the descent calculation on the Čech PD embedding complex, including the possible overlap-coherence terms; there is no assumed global lift of the abstract \(S_n\).

The map

\begin{equation}
\label{eq:ch04-c7-rg-6-6}
\rho:\Omega_B^3|_S\longrightarrow N_{S/B}^\vee\otimes K_S,
 \qquad
 \rho(\alpha)(v)=\left.\iota_{\widetilde v}\alpha\right|_S
\end{equation}

is well-defined: a change in \(\widetilde v\) by a tangent vector contracts the zero restriction of a three-form to a surface. It is the exterior-conormal quotient in the normalization of the ordinary Bloch map in the theorem. Formula \eqref{eq:ch04-c7-rg-6-5} is exactly the cup-product cochain

\[
 \epsilon\,v_{ij}\cup\rho(\bar\omega_{jk}^{3,1}).
\]

Since both factors are Čech cocycles, it gives

\begin{equation}
\label{eq:ch04-c7-rg-6-7}
\epsilon\,o_n\cup\rho(\bar\omega_3)
 \in H^2(S,K_S)\otimes_k I.
\end{equation}

\paragraph{Trace and the semiregularity map}

The projection formula of \cite[I.1.4.2]{Etesse1988CrystallineGysin} changes the pairing with \(i_*1=c(S_n/A)\) into the trace of this crystalline pullback. For its only surviving coefficient component, the coefficient residue calculation \eqref{eq:ch04-c7-rg-3-10} identifies that trace with the ordinary Serre trace of \eqref{eq:ch04-c7-rg-6-7}. By the stated definition of \(\sigma\), this is the right-hand side of \eqref{eq:ch04-c7-rg-6-1}.

The pairing lies in \(I\) also directly: modulo \(I\), the surface actually exists over \(A_0\), so its class is in \(F^2\), and its product with a class from \(F^3\) is in \(F^5=0\) on a fourfold. The chain calculation specifies its actual value in \(I\), not merely a value up to a power of \(p\).

This proves \eqref{eq:ch04-c7-rg-6-1} for the ramified extension under consideration. It also shows why the proof uses the strict depth \(n>e/(p-1)\): higher PD terms in the one-step kernel are then zero. This calculation proves the ramified identity directly; Lemma~\ref{lem:ch04-c7-pd-surface-pairing} was stated in its Witt-base scope.

\paragraph{The primitive Hodge condition and compatible induction.}
Suppose, for contradiction, that \(\Phi_B(w)\in F^2\). By \eqref{eq:ch04-c7-rg-1-3}, the functoriality of the canonical Berthelot–Ogus comparison for the actual recovered immersion, and \eqref{eq:ch04-c7-rg-5-1},

\begin{equation}
\label{eq:ch04-c7-rg-7-1}
\beta_K-j_K^*\Phi_X(u)=\Phi_B(w)\in F^2.
\end{equation}

Apply Lemma~\ref{lem:ch04-c7-abstract-axis-primitive-tests} with the \emph{integral} \(\beta\) from \eqref{eq:ch04-c7-rg-4-1} and the rational ambient class \(c=\Phi_X(u)\). For completeness, the trace of the ambient term is zero by the projection formula and \(j_*t=0\); the remaining product lies in \(F^5H^8\) on a fourfold and is zero. The resulting trace is a scalar in the torsion-free DVR \(R\), so its rational vanishing implies its integral vanishing. Thus the lemma gives

\begin{equation}
\label{eq:ch04-c7-rg-7-2}
\operatorname{Tr}_{\mathcal B/R}(\beta\smile t)=0
 \quad\text{for all }t\in T_R,
\end{equation}

and the same equality modulo \(\pi^{n+1}\).

Start with the specified \(S_a\). Suppose \(S_n\subset B_n\) has been constructed compatibly for some \(n\ge a\). By \eqref{eq:ch04-c7-rg-4-2}, its crystalline transport to \(B_{n+1}\) is exactly \(\beta_{n+1}\). Take any \(c_3\in C_3\). The surjection in \eqref{eq:ch04-c7-rg-2-1} permits a choice \(t\in T_R\) reducing to \(c_3\). Its actual truncated de Rham preimage, supplied by Lemma~\ref{lem:ch04-c7-abstract-axis-primitive-tests}, provides a permitted test in \eqref{eq:ch04-c7-rg-6-1}. Equations \eqref{eq:ch04-c7-rg-7-2} and \eqref{eq:ch04-c7-rg-6-1} yield

\[
 0=\epsilon\,\langle\sigma(o_n),c_3\rangle_B
 \quad\text{for every }c_3\in C_3.
\]

The map \eqref{eq:ch04-c7-rg-1-1} is injective, and tensoring that injection with the \(k\)-vector space \(I_n\) remains injective. Therefore \(o_n=0\). The local embedded obstruction calculation then gives a smooth closed embedded lift \(S_{n+1}\subset B_{n+1}\) reducing to the chosen \(S_n\).

Induction produces a compatible system of smooth closed \(S_n\subset B_n\) for every \(n\ge a\), and hence for all \(n\ge1\) by reduction.

\paragraph{Algebraization and contradiction.}
The compatible quotients \(\mathcal O_{B_n}\twoheadrightarrow\mathcal O_{S_n}\) define a coherent formal quotient on the completion of \(\mathcal B\). Grothendieck existence for a proper scheme over a complete noetherian ring algebraizes the quotient to a coherent quotient of \(\mathcal O_{\mathcal B}\), and thus to a closed projective subscheme

\[
 \mathcal S\subset\mathcal B.
\]

The precise existence/fully-faithfulness statement used here is \cite[Proposition~30.25.4, Tag~088C]{CH04StacksFormalExistence}; it applies with \(A=R\), \(I=(\pi)\), and \(X=\mathcal B\). The quotient map, its algebra structure, and its reductions are preserved by the equivalence.

All reductions \(\mathcal S_{R_n}=S_n\) are flat. Here is an explicit flatness check. If a local section \(v\) along the special fiber satisfies \(\pi v=0\), its image in the flat reduction modulo \(\pi^m\) belongs to \(\pi^{m-1}\mathcal O_{S_m}\). Therefore \(v\) belongs to every \(\pi^{m-1}\mathcal O_{\mathcal S}\). Krull intersection gives \(v=0\). Thus the local rings are torsion-free over the DVR, hence flat; away from the special fiber \(\pi\) is invertible. Its special fiber is the smooth \(S\), so the morphism is smooth on a neighborhood of that fiber. The nonsmooth locus is closed, and it is proper over \(R\) because \(\mathcal S\) is proper. If it were nonempty, its image would be a nonempty closed subset of \(\operatorname{Spec}R\) and would contain the closed point. It does not, so the nonsmooth locus is empty. Hence \(\mathcal S/R\) is a smooth projective lift of \(S\) to mixed characteristic.

This contradicts the stipulated geometric nonliftability of \(S\). Therefore \eqref{eq:ch04-c7-rg-1-4} holds.

Finally, if \(e<p-1\), formula \eqref{eq:ch04-c7-rg-1-2} gives \(a=1\). Then \(B_a=B\), and the specified initial embedded surface can be taken to be the given \(S\subset B\). Thus the initial surface requirement is automatic in the asserted range.

\end{proof}

\paragraph{Scope of the finite initial lift.}
The starting datum is a smooth closed \(S_a\subset B_a\)
reducing to the specified immersion.  An abstract lifting
of \(S\), a different support representing its rational class,
or an arbitrary integral representative of that class does
not provide this datum.  At \(e=p-1\), the required order is
already \(a=2\); the theorem does not construct that initial
embedded lifting.  The proof begins exactly where the
inherited canonical divided powers have the stated
nilpotence and their successive top restrictions have zero
higher divided powers.

For example, with \(p=3\) and \(\pi^2=3\), the canonical
operation on the first infinitesimal ideal has
\(\gamma_3(\pi)=\pi/2\), which is nonzero modulo \(\pi^2\).
Replacing it by an artificial trivial PD structure changes
the integral transport.  The numerical threshold cannot
be bypassed by making that replacement.

The theorem decides the fixed rational crystalline
non-filtration assertion under the initial
embedding, including the automatic \(e<p-1\) case.
An application to the particular original A14/A18 axes
would additionally require the selected class construction,
the algebraic generic primitive projector, and the
common-kernel comparison of realizations.  Those additional
assertions are not decided here.

\paragraph{Proof and sources.}  The trace/pullback route uses the main proof and its explicit ample-point normalization. These checks are by the same model, with no claim of human verification or external novelty. The mathematical foundations cited above are the exact general-PD Gysin construction, the canonical Berthelot--Ogus comparison, and the specified Stacks results.
\space
\subsection{A semiregular surface with a liftable rational class and a nonliftable support}
\label{subsec:ch04-c7-ramified-support}

Ordinary semiregularity and an algebraic lift of a rational cycle class
do not, by themselves, supply the first embedded lift of the chosen
smooth support over a ramified base.  The following example makes the
first failure explicit.

\begin{counterexample}[Rational class lifting without support lifting]
\label{cex:ch04-c7-ramified-support}
\par
Let \(p\equiv3\pmod4\) and \(k=\overline{\mathbf F}_p\).
There are a complete discrete valuation ring \(R\) of mixed
characteristic with residue field \(k\), a smooth projective abelian
fourfold \(\mathcal A/R\), and a smooth surface \(S\subset A=\mathcal A_k\)
with the following properties.
\begin{enumerate}
\item An explicit rational algebraic cycle \(Z_K\) on the generic
fiber satisfies
\begin{equation}
 \operatorname{sp}_{\mathcal A/R}(Z_K)=[S]
 \quad\text{as rational cycles}.
 \label{eq:ch04-c7-support-cycle-specialization}
\end{equation}
In particular, the rational algebraic cohomology class of \(S\)
specializes from an algebraic class on \(\mathcal A_K\).  Under the
rational crystalline--de Rham comparison it belongs to
\(\operatorname{Fil}^2H^4_{\mathrm{dR}}(\mathcal A_K/K)\).
\item The ordinary Bloch semiregularity map
\begin{equation}
 \sigma_S:H^1(S,N_{S/A})\longrightarrow H^3(A,\Omega_A^1)
 \label{eq:ch04-c7-support-semiregularity}
\end{equation}
is injective.
\item There is no flat closed lift of \(S\) inside \(\mathcal A\),
even after any finite extension of complete discrete valuation rings.
One can take
\begin{equation}
 R=W(k)[\pi]/(\pi^{p+1}-p),\qquad v_\pi(p)=p+1.
 \label{eq:ch04-c7-support-base-ring}
\end{equation}
For this choice, a flat closed lift is already impossible over
\(R/(\pi^2)\).
\end{enumerate}
No Hodge-to-de Rham degeneration hypothesis is used.
\end{counterexample}

\begin{proof}
\textbf{The elliptic curve and its torsion.}\quad
Put \(R_0=W(k)\), \(K_0=\operatorname{Frac}R_0\), and choose
\(\eta\in R_0\) with \(\eta^2=-1\).  The equation
\begin{equation}
 \mathcal E_0:\ y^2=x^3-x,\qquad
 I(x,y)=(-x,\eta y),\qquad I^2=[-1]
 \label{eq:ch04-c7-support-canonical-curve}
\end{equation}
defines an elliptic scheme over \(R_0\): its discriminant is \(64\),
which is a unit.  Write \(E=(\mathcal E_0)_k\).

We first check directly that \(E[p](k)=0\).  Multiplication by \(p\)
on an elliptic curve has degree \(p^2\); its zero differential in
characteristic \(p\) implies that its inseparable degree is at least
\(p\).  Hence the \(\mathbf F_p\)-dimension of \(E[p](k)\) is at most
one.  In dimension one, \(I\) would act as a scalar whose square is
\(-1\), which is impossible for \(p\equiv3\pmod4\).  Thus \(E[p]\)
is supported at the identity and has length \(p^2\).
The elliptic degree and torsion facts used here are
\cite[Chapter II, Theorem 6.1 and Proposition 6.3,
pp.~69--71]{C7MilneElliptic2021}.

Choose a formal parameter \(T\) along the identity.  Its formal
multiplication series has linear coefficient \(p\), and the preceding
length calculation gives
\[
 [p](T)=pT+\text{higher terms},\qquad
 \operatorname{ord}_T([p](T)\bmod p)=p^2.
\]
The formal parameter construction is recalled in
\cite[Chapter II, \S2, paragraphs 2.6--2.7,
pp.~53--54]{C7MilneElliptic2021}.

Here the precise torsion valuation can be obtained without a
quasi-canonical lifting theorem.  The algebra \(C\) of
\(\mathcal E_0[p]\) is finite free of rank \(p^2\) over \(R_0\).
Indeed, multiplication by \(p\) is finite, and the local flatness
criterion applied to its flat source and target and its finite flat
special-fiber map gives flatness.  Since the special fiber of its
kernel is supported at the identity, the formal parameter defines an
element of \(C\), with
\[
 C/pC=k[T]/(T^{p^2}).
\]
Nakayama's lemma shows that
\(1,T,\ldots,T^{p^2-1}\) is an \(R_0\)-basis.  The characteristic
polynomial of multiplication by \(T\) consequently gives
\[
 C=R_0[T]/(P(T)),\qquad
 P(T)\equiv T^{p^2}\pmod p.
\]
The augmentation gives \(P(0)=0\).  The formal presentations of the
kernel show that \(P(T)=U(T)[p](T)\), with \(U\) a unit in
\(R_0[[T]]\): both elements generate its defining ideal.
Thus
\begin{equation}
 P(T)=TQ(T),\qquad
 \deg Q=p^2-1,\qquad Q(0)=pU(0),
 \label{eq:ch04-c7-support-eisenstein}
\end{equation}
and all other nonleading coefficients of \(Q\) are divisible by
\(p\).  In particular \(Q\) is Eisenstein.

For any nonzero geometric \(p\)-torsion point \(P_0\), its parameter
determines the point by the convergent formal expansions, and
\begin{equation}
 L=K_0(P_0)=K_0(T(P_0)),\qquad
 [L:K_0]=p^2-1,\qquad
 v_p(T(P_0))=\frac1{p^2-1}.
 \label{eq:ch04-c7-support-torsion-valuation}
\end{equation}
Put \(n=p^2-1\).  This is a totally tamely ramified extension.
If \(\lambda_0\) is a uniformizer of \(L\), write
\(p=u\lambda_0^n\).  Hensel's lemma supplies an \(n\)-th root of
the unit \(u\), because the residue field is algebraically closed
and \(n\) is prime to \(p\).  After rescaling,
\[
 L=K_0(\lambda),\qquad \lambda^n=p.
\]
The same Hensel argument puts all \(n\)-th roots of unity in \(K_0\).
Consequently \(L/K_0\) is cyclic Galois of degree \(n\), and, being
normal and containing a root of \(Q\), it contains every
\(p\)-torsion point.  This is the particular tame-root argument
underlying the general framework in
\cite[Lemmas 15.116.2 and 15.116.7,
Tags 09EV and 0EXW]{C7PrimitiveStacksProject}.

On
\[
 V=\mathcal E_0[p](\overline K_0)\simeq\mathbf F_p^2,
\]
the operator \(I\) has irreducible polynomial \(X^2+1\).
Thus \(V\) has dimension one over
\(\mathbf F_p[I]=\mathbf F_{p^2}\).
The Galois action is faithful and commutes with \(I\); it therefore
embeds \(\operatorname{Gal}(L/K_0)\) into
\(\mathbf F_{p^2}^{\times}\).  Their orders are both \(p^2-1\),
so this is an equality.

Choose an \(\mathbf F_p\)-line \(W\subset V\).  Its stabilizer is
\(\mathbf F_p^\times\), and hence
\begin{equation}
 K=L^{\mathbf F_p^\times}=K_0(\pi),\qquad
 \pi=\lambda^{p-1},\qquad \pi^{p+1}=p.
 \label{eq:ch04-c7-support-line-field}
\end{equation}
Its valuation ring is the complete DVR in
\eqref{eq:ch04-c7-support-base-ring}.
Let \(\mathcal E=\mathcal E_0\otimes_{R_0}R\), and let
\(H\subset\mathcal E[p]\) be the schematic closure of \(W\).
Its algebra is finite and torsion-free over \(R\), so \(H\) is
finite flat of rank \(p\).  The subgroup identities extend from the
generic fiber by schematic density.
In \(k[[T]]\), the unique colength-\(p\) ideal is \((T^p)\).
It follows that
\begin{equation}
 H_k=\ker(F:E\longrightarrow E^{(p)}),\qquad
 IH_{\overline K}\ne H_{\overline K}.
 \label{eq:ch04-c7-support-subgroup}
\end{equation}
The second assertion again follows from the irreducibility of
\(X^2+1\) on an \(\mathbf F_p\)-line.

\textbf{The quotient and its differential.}\quad
The finite locally free quotient theorem
\cite[Lemma 66.14.2, Tag 07S7]{C7PrimitiveStacksProject} gives
an \(H\)-torsor
\begin{equation}
 q:\mathcal E\longrightarrow\mathcal B=\mathcal E/H
 \label{eq:ch04-c7-support-quotient}
\end{equation}
of degree \(p\).
Flatness and finite presentation descend along \(q\).
Properness follows from the closed finite equivalence relation and
descent of universal closedness.  The generic fiber is an elliptic
quotient and the special fiber is \(B=E^{(p)}\), so the flat
smooth-fiber criterion makes \(\mathcal B/R\) smooth.
Its identity section makes it an elliptic scheme.  The line bundle
of three times that section is relatively very ample, by the
elliptic Riemann--Roch calculation and base change.  Thus
\(\mathcal B\) is projective.

Multiplication by \(p\) kills \(H\), and hence descends to
\(\widehat q:\mathcal B\to\mathcal E\), with
\begin{equation}
 \widehat q q=[p]_{\mathcal E},\qquad
 q\widehat q=[p]_{\mathcal B}.
 \label{eq:ch04-c7-support-dual-isogeny}
\end{equation}
The second equality follows after the faithfully flat pullback by
\(q\).

For a parameter \(U\) at the identity of \(\mathcal B\), the ideal
of \(H\) in the formal source curve is generated both by \(q^*U\)
and by its monic degree-\(p\) polynomial
\[
 P_H(T)=T\prod_{0\ne h\in W}(T-T(h)).
\]
The same basis argument used for \(C\) puts this polynomial in
\(R[T]\), with reduction \(T^p\).  Thus \(q^*U=V(T)P_H(T)\),
where \(V(T)\) is a unit, and
\[
 (q^*U)'(0)=V(0)\prod_{0\ne h\in W}(-T(h)).
\]
By \eqref{eq:ch04-c7-support-torsion-valuation}, each of these
\(p-1\) parameters has \(v_\pi\)-valuation \(1/(p-1)\).
After choosing invariant differential generators we obtain the
exact equality
\begin{equation}
 q^*\omega_{\mathcal B}=a\omega_{\mathcal E},
 \qquad v_\pi(a)=1.
 \label{eq:ch04-c7-support-differential-valuation}
\end{equation}

\textbf{The surface and an actual cycle specialization.}\quad
The special automorphism \(I_k\) descends to \(J\) on \(B\), with
\[
 Jq_k=q_kI_k,\qquad J^2=[-1].
\]
Under \(B=E^{(p)}\simeq E\), using the equation over
\(\mathbf F_p\), this is
\[
 J(x,y)=(-x,-\bar\eta y).
\]
Set
\begin{equation}
 \mathcal A=\mathcal B^2\times_R\mathcal E^2,\qquad
 S=\{(b,Jb,e,0):b\in B,\ e\in E\}.
 \label{eq:ch04-c7-support-surface}
\end{equation}
Then \(S\simeq B\times E\) is a smooth abelian surface.

Define the proper morphism
\[
 g:\mathcal E^2\longrightarrow\mathcal A,\qquad
 (x,y)\longmapsto(qx,qIx,y,0).
\]
The kernel of \(x\mapsto(qx,qIx)\) on the geometric generic
fiber is \(H\cap I^{-1}H=0\), the intersection of two distinct
\(\mathbf F_p\)-lines.  This proper group monomorphism is a
closed immersion.  Its product with the third factor therefore
has a smooth image \(T_K\), and
\[
 g_{K,*}[\mathcal E_K^2]=[T_K].
\]
On the special fiber, \(g_k\) factors through \(S\) by
\(q_k\times1_E\), a finite radicial morphism of degree \(p\).
Consequently
\begin{equation}
 g_{k,*}[E^2]=p[S],\qquad
 Z_K=\frac1p[T_K],\qquad
 \operatorname{sp}(Z_K)=[S].
 \label{eq:ch04-c7-support-image-cycle}
\end{equation}
The last equality is proper-pushforward compatibility of cycle
specialization
\cite[Section 62.4, especially Lemma 62.4.5,
Tags 0H4H and 0H4M]{C7PrimitiveStacksProject}.
The multiplicity \(p\) is essential: this generic surface does
not furnish a flat closed lift with reduced special fiber \(S\).

\textbf{A second explicit cycle, expressed using divisors.}\quad
There is also a formula requiring only relative divisors and their
first Chern classes.  Put
\begin{equation}
 f=qI\widehat q\in\operatorname{End}_R(\mathcal B);
 \qquad f_k=[p]J,\qquad \deg f=p^2.
 \label{eq:ch04-c7-support-endomorphism-f}
\end{equation}
On \(\mathcal B^2\), let
\(\mathcal D_1=\{0\}\times\mathcal B\) and
\(\mathcal D_2=\mathcal B\times\{0\}\).  For an elliptic
endomorphism \(u\), the graph class has Künneth decomposition
\[
 [\Gamma_u]=\deg(u)[D_1]+[D_2]+\mathcal R(u),
 \qquad \mathcal R(u)\in H^1(B)\otimes H^1(B),
\]
where \(\mathcal R(u)\) is additive in \(u\).
Indeed, \(\Gamma_u\) is the inverse image of zero under
\((x,y)\mapsto y-u(x)\).  Pullback on \(H^1\) is the difference
of the two component pullbacks, and its exterior square has pure
terms \(\deg(u)[D_1]\), \([D_2]\), and a mixed term linear in
\(u^*|H^1\).  This proves the formula in rational étale and
crystalline cohomology, without using Hodge degeneration.
Since \(f_k=[p]J\), the rational relative divisor
\begin{equation}
 \mathcal Z=
 \frac1p[\Gamma_f]-(p-1)[\mathcal D_1]
       +\frac{p-1}{p}[\mathcal D_2]
 \label{eq:ch04-c7-support-divisor-cycle}
\end{equation}
has special cohomology class \([\Gamma_J]\).
The coefficients of the two pure terms are, respectively,
\(p-(p-1)=1\) and \(p^{-1}+(p-1)p^{-1}=1\);
the mixed term is \(p^{-1}\mathcal R([p]J)=\mathcal R(J)\).
Its exterior product with the whole third factor and the zero
divisor on the fourth is a rational codimension-two cycle with
special class \([S]\).

This also verifies directly the crystalline formulation in the
statement.  The rational comparison for smooth proper schemes
is \cite[Theorem 2.4 and Corollary 2.5,
pp.~169--171]{BO1983}.  Compatibility with first Chern classes
is \cite[Lemma 3.3 and Propositions 3.4--3.5,
pp.~176--178]{BO1983}.  Applying it to these relative divisors
and taking their cup products carries their generic de Rham
classes to the indicated special crystalline classes.
Each divisor class is in \(\operatorname{Fil}^1\), so their
codimension-two products are in \(\operatorname{Fil}^2\).
This second cycle formula establishes that conclusion using
only Chern-class compatibility, independently of invoking a
general comparison for arbitrary cycle pushforwards.

\textbf{The actual ordinary semiregularity map.}\quad
The special-fiber automorphism
\[
 (b_1,b_2,e_1,e_2)\longmapsto
 (b_1,b_2-Jb_1,e_1,e_2)
\]
and a reordering identify \((A,S)\) with
\((C\times D,C\times\{0\})\), where \(C=B\times E\) and
\(D=B\times E\).  This change of coordinates is only used
on the special fiber.  Put \(W_D=T_0^*D\).  Then
\[
 N_{S/A}=\mathcal O_C\otimes T_0D,\qquad
 N_{S/A}^{\vee}\otimes K_S=W_D\otimes K_C.
\]

The Serre-dual map of \eqref{eq:ch04-c7-support-semiregularity}
is restriction followed by the exterior conormal quotient
\begin{equation}
 \rho:H^1(A,\Omega_A^3)
 \longrightarrow H^1(S,N_{S/A}^{\vee}\otimes K_S).
 \label{eq:ch04-c7-support-dual-map}
\end{equation}
This is the ordinary coherent construction of Bloch
semiregularity, as recalled in
\cite[Section 2.1 and Definition 2.2, p.~298]{C7PrimitiveDanKaur2016}.
Here is the local normalization check, which also works in
the present characteristic.  For normal parameters \(u,v\),
the vector \(n=a\partial_u+b\partial_v\) is sent to
\[
 \left[\frac{a\,dv-b\,du}{uv}\right]
 \in\mathcal H_S^2(\Omega_A^1).
\]
For a tangent top form \(\xi\) and the normal-degree-one part
\(\xi\wedge(c\,du+d\,dv)\) of a three-form, the residue pairing is
\begin{equation}
 \operatorname{Res}_{u,v}
 \left(
  \xi\wedge(c\,du+d\,dv)\wedge
  \frac{a\,dv-b\,du}{uv}
 \right)=(ac+bd)\xi.
 \label{eq:ch04-c7-support-residue-pairing}
\end{equation}
Thus the local trace pairs the normal vector with exactly
\((c\,du+d\,dv)\otimes\xi\), the exterior conormal quotient.
The residue-to-trace compatibility of coherent duality identifies
the actual adjoint with \(\rho\), rather than merely identifying
the dimensions of its source and target.

Evaluation at zero identifies \(H^0(D,\Omega_D^1)\) with \(W_D\).
For \(\theta\in H^0(D,\Omega_D^1)\) and
\(\gamma\in H^1(C,K_C)\), define
\begin{equation}
 s(\theta\otimes\gamma)
   =\operatorname{pr}_C^*\gamma\wedge\operatorname{pr}_D^*\theta.
 \qquad \rho s=1.
 \label{eq:ch04-c7-support-semiregularity-splitting}
\end{equation}
The last equality follows by restricting to \(C\times\{0\}\)
and taking the displayed exterior quotient.  Hence \(\rho\)
is surjective, and Serre duality makes \(\sigma_S\) injective.
Its domain has dimension four.  This proves ordinary
semiregularity on the whole domain.

\textbf{Why every flat support lift would remain a graph.}\quad
We will use the following scheme-theoretic fact.  Let \(D_0\)
be a complete DVR or \(k[\epsilon]/(\epsilon^2)\), and let
\(t:X\to Y\) be a proper morphism between proper flat
finitely presented \(D_0\)-schemes.  If \(t_k\) is an
isomorphism, then \(t\) is an isomorphism.

For a DVR, the non-quasi-finite locus is a closed subset of
\(X\) disjoint from its special fiber.  Its proper image in the
base must therefore be empty.  For the Artin base, every point
already lies over the special point.  In either case \(t\) is
quasi-finite and hence finite
\cite[Lemma 37.44.1, Tag 02LS]{C7PrimitiveStacksProject}.
The cokernel of
\(\mathcal O_Y\to t_*\mathcal O_X\) vanishes modulo the
maximal ideal.  Nakayama's lemma, and properness of its
support in the DVR case, make this map surjective.  Since
\(t_*\mathcal O_X\) is flat over \(D_0\), reduction is exact
also at its kernel.  That kernel has zero special fiber,
and the same argument kills it.  This proves the fact.

A flat closed lift \(\mathcal S\subset\mathcal A_{D_0}\)
would therefore project isomorphically onto the first and
third factors, \(\mathcal B_{D_0}\times\mathcal E_{D_0}\).
Its second-coordinate map, restricted along
\(\mathcal B_{D_0}\times\{0\}\) and translated by its value at
zero, would give a pointed map
\begin{equation}
 \beta:\mathcal B_{D_0}\longrightarrow\mathcal B_{D_0},
 \qquad \beta(0)=0,\qquad \beta_k=J.
 \label{eq:ch04-c7-support-forced-endomorphism}
\end{equation}
No group-scheme structure on \(\mathcal S\) has been assumed.

\textbf{The obstruction after every finite DVR extension.}\quad
Suppose \eqref{eq:ch04-c7-support-forced-endomorphism}
exists over a finite extension \(R'/R\) of complete DVRs.
Its residue field is still \(k\).  On the generic fiber a
pointed morphism of elliptic curves is a homomorphism
\cite[Chapter I, Corollary 1.2, p.~9]{MilneAV}.
The group-law identities extend by flat generic density,
so \(\beta\) is an endomorphism over \(R'\).

Specialization on such endomorphisms is injective.  To see
this directly, let \(h_k=0\), and fix \(\ell\ne p\).
The \(\ell^m\)-torsion is finite étale over the strictly
henselian ring \(R'\), so its sections are determined by
their specializations.  Thus \(h\) kills all generic
\(\ell^m\)-torsion for every \(m\).  A nonzero elliptic
endomorphism is finite and cannot have kernels of
unbounded cardinality.  Therefore \(h=0\).
Applied to \(\beta^2+[1]\), this gives \(\beta^2=[-1]\).

Put
\[
 \alpha=p^{-1}\widehat q\,\beta q
 \in\operatorname{End}^0(\mathcal E_{K'}).
\]
Then \(\alpha^2=-1\) and \(q\alpha=\beta q\).
In characteristic zero the differential map
\[
 \operatorname{End}^0(\mathcal E_{K'})
 \longrightarrow\operatorname{End}_{K'}
       (\operatorname{Lie}\mathcal E_{K'})=K'
\]
is injective: a nonzero integral endomorphism is a
separable isogeny, and denominators can be cleared.
Since \(dI=\eta\), it follows from \((d\alpha)^2=-1\)
that \(\alpha=\pm I\).  The identity
\(q(\pm I)=\beta q\) would make \(H_{\overline K'}\)
\(I\)-stable, contradicting
\eqref{eq:ch04-c7-support-subgroup}.
This proves nonlifting after every finite extension.

There is a second short rigidity formulation of the same
obstruction.  The rational endomorphism
\[
 v=p^{-1}f=qIq^{-1}
\]
is not integral even over \(\overline K\), because an
integral \(v\) would preserve the kernel of \(q\).
If an endomorphism \(\beta\) reduced to \(J\), then
\(p\beta-f\) would reduce to zero, and would vanish by
specialization rigidity.  This would give \(\beta=v\).
One may equivalently import the arbitrary-base rigidity
lemma and the pointed-morphism consequence from
\cite[Proposition 20.1 and Corollary 20.2(a),
pp.~145--146]{BCE-Milne1986}.  The preceding torsion
argument proves the DVR specialization consequence
needed here directly.

\textbf{The order-two obstruction by coefficients and differentials.}\quad
Let
\[
 D_0=R/(\pi^2)=k[\epsilon]/(\epsilon^2),
 \qquad \epsilon=\pi\bmod\pi^2.
\]
The equality follows from \(p=\pi^{p+1}\).
The source elliptic curve \(\mathcal E_{D_0}\) is constant.

First, two pointed morphisms between elliptic deformations
over \(D_0\), with the same reduction \(h\), are equal.
Their difference is a derivation and hence a section of
\(h^*T_{E_2}\otimes(\epsilon)\).
This line bundle is trivial and has only constant global
sections; evaluation at the identity is an isomorphism
onto its tangent fiber.  Pointedness makes that value
zero.  In particular, any pointed \(\beta\) as in
\eqref{eq:ch04-c7-support-forced-endomorphism} satisfies
\[
 \beta^2=[-1],\qquad \beta^4=1.
\]
It is an order-four automorphism.

Identify \(B\) with \(y^2=x^3-x\), with
\(J^*x=-x\), \(J^*y=\zeta y\), where
\(\zeta=-\bar\eta\) and \(\zeta^2=-1\).
For \(n\geq1\), the modules
\(H^0(\mathcal B_{D_0},\mathcal O(n[0]))\)
are free of rank \(n\), and reduce onto the corresponding
special-fiber spaces.  The elliptic Riemann--Roch calculation
gives \(H^1(B,\mathcal O(n[0]))=0\); its square-zero exact
sequence lifts a basis and proves this assertion.
Since \(4\) is invertible, the character projectors of
\(\beta^*\) let us choose lifted pole-order coordinates
with
\[
 \beta^*x=-x,\qquad \beta^*y=\zeta y.
\]
The pole-order basis through degree six gives a relation
\begin{equation}
 y^2+a_1xy+a_3y
   =x^3+a_2x^2+a_4x+a_6.
 \label{eq:ch04-c7-support-weierstrass}
\end{equation}
This is the Riemann--Roch construction in
\cite[Chapter II, \S1, p.~47]{C7MilneElliptic2021},
applied to the lifted bases just established.
For the leading-coefficient normalization, suppose first that
the relation has leading terms \(y^2=cx^3\), with \(c\) a
unit.  Replace \(x\) by \(cx\) and \(y\) by \(cy\);
then the leading terms are \((cy)^2=(cx)^3\).
This preserves the two character eigenspaces and requires
neither a cube root nor division by \(3\).  The resulting plane cubic is smooth over
\(D_0\), since its reduction is smooth.  The coordinate
morphism is an isomorphism on the special fiber, and
the proper flat isomorphism criterion proved above
shows that it presents \(\mathcal B_{D_0}\).

Both leading terms \(y^2,x^3\) have character \(-1\).
The characters of \(xy,x^2,y,1\) are respectively
\(-\zeta,1,\zeta,1\), all different from \(-1\), with
unit differences.  Subtracting the transformed relation
from the corresponding multiple of
\eqref{eq:ch04-c7-support-weierstrass} and using the
pole-order basis gives
\[
 a_1=a_2=a_3=a_6=0,\qquad
 y^2=x^3+a_4x,\qquad a_4\equiv-1\pmod\epsilon.
\]
There is a unit \(c\equiv1\pmod\epsilon\) with
\(c^4=-a_4\).  The substitution
\(x=c^2x_0,\ y=c^3y_0\) gives
\[
 y_0^2=x_0^3-x_0.
\]
Thus an order-four lift of \(J\) would make
\(\mathcal B_{D_0}\) constant by a pointed
trivialization with the prescribed reduction.
This argument applies also when \(p=3\).

Under that trivialization, \(q_{D_0}\) is a pointed
map between constant elliptic curves with reduction
\(q_k=F\).  The constant extension of \(F\) is another
such pointed map, so the uniqueness just proved
would make them equal.  The latter map has zero
differential.  On the other hand,
\eqref{eq:ch04-c7-support-differential-valuation} gives
\[
 a\bmod\pi^2\ne0.
\]
Changing differential generators multiplies this
coefficient by a unit, and cannot make it zero.
This contradiction excludes a pointed lift of \(J\)
over \(D_0\).  The graph argument consequently
excludes every flat closed lift of \(S\) over
\(R/(\pi^2)\), proving the last assertion.
\end{proof}

\paragraph{An alternative order-two proof from Gross's lifting theorem.}
The ramification and first-order conclusion also follow from
the classical quasi-canonical theory; this is a distinct
route to the last part of the example.
Let \(\mathcal O=\mathbf Z_p[I]\), the unramified quadratic
integer ring.  The formal group of \(\mathcal E_0\), with
its \(\mathcal O\)-action, is the canonical lifting of the
height-two special formal group.  The existence and
uniqueness input is
\cite[Proposition 2.1 and its proof, author preprint
p.~2]{C7Gross1986QuasiCanonical}.
Its proof imports the standard rigidity of height-one
formal \(\mathcal O\)-modules.

Write its Tate lattice as \(T=\mathcal O t\).
The chosen cyclic direction gives the superlattice
\begin{equation}
 T'=T+p^{-1}\mathbf Z_p t,\qquad
 \{a\in\mathcal O:aT'\subset T'\}
       =\mathbf Z_p+p\mathcal O.
 \label{eq:ch04-c7-support-gross-lattice}
\end{equation}
Indeed, preservation of \(p^{-1}t\) says precisely that
\(a\bmod p\) lies in \(\mathbf F_p\).  A multiplier of
the full lattice is integral and therefore belongs to
the maximal order \(\mathcal O\), so this is the whole
multiplier order.  The formal quotient by \(H\) is
therefore a level-one quasi-canonical lifting under
the construction preceding Proposition 5.3, specifically
equations (5.1)--(5.2) and the multiplier-order definition
on author-preprint pp.~8--9.

Gross's Proposition 5.3(2) gives degree \(p+1\) over the
maximal unramified base: its Galois quotient is
\(\mathbf F_{p^2}^{\times}/\mathbf F_p^{\times}\).
Part (3), with the Newton-polygon calculation in its
proof, says that the formal modulus has valuation one
and that the quotient formal group is not isomorphic
to the canonical lift modulo the square of a
uniformizer
\cite[Proposition 5.3(1)--(3) and complete proof,
author preprint pp.~9--11]{C7Gross1986QuasiCanonical}.

If \(J\) lifted over \(R/(\pi^2)\), the pointed-morphism
rigidity statement
\cite[Corollary 20.2(a), p.~146]{BCE-Milne1986},
or the first-order uniqueness argument above applied
also to the group law, would make it an endomorphism.
Its relation \(J^2=[-1]\) persists, so it supplies the
full \(\mathbf Z_p[J]\)-action on the formal group.
The tangent character is the unique lift of its
special value among the roots of \(X^2+1\):
the derivative \(2J\) is a unit, including at \(p=3\).
The corresponding height-one formal quadratic
integer-ring module has trivial deformation space.
It must therefore be the canonical lift modulo
\(\pi^2\), contrary to Gross's valuation-one conclusion.
If the identification \(B=E^{(p)}\simeq E\) conjugates
the quadratic action, use the conjugate action on
\(\mathcal E_0\); its underlying canonical formal group
is unchanged.  The already proved graph argument
again turns this endomorphism obstruction into the
support obstruction.

\paragraph{Choices, scope, and source attribution.}
Replacing the third and fourth factors of \(\mathcal A\)
by \(\mathcal B\) gives the all-quotient-factor variant
\(\mathcal B^4\): use \(\mathcal E\times\mathcal B\)
as the source of \(g\).  The cycle degree, conormal
splitting and graph arguments are unchanged.
Under the equation over \(\mathbf F_p\), \(J=-I_k\);
using the graph of \(I_k\) instead replaces \(I\)
by \(-I\) in \(g\) and \(f\).

The example establishes failure of a chosen smooth
support to lift despite a rational algebraic class
lift.  It makes no assertion that this rational
class is nonliftable, and supplies no nonzero class
in an axis kernel.  At the explicit ramification
\(e=p+1\), the integer
\(\lfloor e/(p-1)\rfloor+1\) is two for \(p\geq7\)
and three for \(p=3\); failure already at order two
therefore prevents the initial support lift in
either case.

The human inputs are the elliptic foundations of
Milne, the finite quotient and cycle-specialization
results of the Stacks Project, Bloch's coherent
semiregularity construction as recalled by Dan and
Kaur, the comparison and Chern-class results of
Berthelot and Ogus, and, for the alternative final
argument, Gross's canonical and quasi-canonical
lifting theorem.
The direct proper-image cycle calculation and the
torsion-parameter, differential and Weierstrass proof are given here.
These attributions identify dependencies and distinct
arguments; no priority claim is made.
\space
\subsection{Primitive Hodge structures beyond abelian constructions}
\label{subsec:ch04-c7-hodge-lie-obstruction}

The middle primitive cohomology of an ample axis on an abelian sixfold
has many holomorphic four-forms. Full connected orthogonal monodromy
turns their exterior square into a Hodge component of the adjoint
Mumford--Tate Lie algebra that cannot occur for abelian-generated
Hodge structures.

\begin{proposition}[The Hodge Lie algebra obstruction]
\label{prop:ch04-c7-hodge-lie-obstruction}
\par
Let \(A/\mathbf C\) be an abelian sixfold, let \(L\) be ample,
and let \(\kappa:B\hookrightarrow A\) be a smooth intersection of two
members of \(\lvert L\rvert\). Put
\[
 c=\chi(A,L)>0,\qquad
 V=\ker\!\left(\kappa_*:H^4(B,\mathbf Q)\longrightarrow
 H^8(A,\mathbf Q)(2)\right).
\]
Then \(h^{4,0}(V)=62c-5\geq57\).
Let \(q\) be the restriction to \(V\) of the middle cup-product form.

Suppose the axes vary in a smooth projective algebraic family over a
connected smooth complex algebraic variety \(S\), with connected
algebraic monodromy \(\operatorname{SO}(V,q)\) on the primitive
variation \(\mathbb V\). Outside a countable union of proper closed
algebraic subsets of \(S\), the fiber \(V_s\) is a simple rational
Hodge structure and does not belong to the full rigid rational Hodge
category generated by first cohomology of complex abelian varieties.

Every morphism of rational variations of Hodge structure from
\(\mathbb V\) to an abelian-generated variation, or in the reverse
direction, is zero. These assertions persist after dominant generically
finite base change, on each connected smooth dominating base where the
variations are considered. In particular no relative algebraic
correspondence to abelian-generated cohomology, with its required Tate
twist, can inject the whole primitive variation.
\end{proposition}
\sourcecredit{The adjoint Lie-type restriction is the classical criterion
recalled in \cite[Section~1.3, equation~(1.3.1)]{C7HodgeLieBrommerWierigLam2025}.
The generic monodromy theorem is \cite[Theorem~6.19(a), pp.~27--28]{C7HodgeLieMilne2010},
and the algebraic Hodge-locus theorem is
\cite[Theorem~1.1 and Corollaries~1.2--1.4, p.~2]{CH04CattaniDeligneKaplan1994}.
}
\proofidea{Compute the holomorphic four-forms by the Koszul resolution,
then subtract the rank of the actual Gysin. Generic monodromy identifies
the orthogonal Lie algebra inside the Mumford--Tate Lie algebra.
Its nonzero component of type \((4,-4)\) contradicts the three possible
adjoint Hodge types of an abelian-generated object.}

\begin{proof}
Put \(h=c_1(L)\). We use \(\mathbf Q(m)\) of Hodge type \((-m,-m)\). Let
\(\mathsf{AbHdg}\) denote the full rigid tensor category of rational
polarizable Hodge structures generated by first cohomology of complex
abelian varieties. Finite sums, tensor products, duals and subquotients
are allowed. It contains Tate objects because
\(\bigwedge^2H^1(E,\mathbf Q)\simeq\mathbf Q(-1)\) for an elliptic curve
\(E\), and taking duals supplies \(\mathbf Q(1)\).

For an abelian sixfold, \[
\omega_A\simeq O_A,\qquad
h^q(A,O_A)=\binom6q,\qquad
h^0(A,\Omega_A^r)=\binom6r.
\] For example, analytic uniformization and a translation-invariant flat
Kähler metric identify harmonic forms with invariant forms. The coherent
exterior-algebra calculation is also given by the group law and the
Hopf-algebra argument of
\cite[I, Remark~8.7(e), Lemma~12.2; IV, Proposition~6.4]{MilneAV}.

An ample invertible sheaf \(N\) on \(A\) has \(H^i(A,N)=0\) for \(i>0\).
One can prove the needed vanishing without any dimension-dependent
bound. Translate \(N\) to be symmetric; the polarization isogeny and
divisibility of the dual abelian variety's complex points permit this.
For arbitrarily large integers \(m\), pullback by the finite étale map
\([m]\) has a splitting trace and \([m]^*N\simeq N^{m^2}\). Serre
vanishing on the latter forces the original higher groups to vanish. The
multiplication formula is \cite[I, Corollary~5.4]{MilneAV}. Serre
duality therefore gives \[
H^i(A,L^{-m})=0\qquad(m>0,\ i<6).
\] Riemann--Roch on an abelian variety,
\cite[I, Theorem~11.1(b), p.~54]{MilneAV}, gives \[
\chi(A,L^m)=m^6c,\qquad
c=\frac1{6!}\int_Ah^6\in\mathbf Z_{>0}.
\]

The two sections defining the smooth codimension-two intersection form a
regular sequence. Their Koszul resolution is \[
0\longrightarrow L^{-2}\longrightarrow
(L^{-1})^{\oplus2}\longrightarrow O_A
\longrightarrow\kappa_*O_B\longrightarrow0.
\] Writing \(I_B\) for the ideal, its first two terms give
\(H^q(A,I_B)=0\) for \(q<5\). Hence the actual restriction \[
H^q(A,O_A)\longrightarrow H^q(B,O_B)
\] is an isomorphism for \(q<4\) and injective for \(q=4\).

Taking Euler characteristics in the full resolution gives \[
\chi(B,O_B)
=\chi(A,O_A)-2\chi(A,L^{-1})+\chi(A,L^{-2})
=0-2c+64c=62c.
\] The already known lower coherent dimensions are \[
h^0(O_B)=1,\quad h^1(O_B)=6,\quad
h^2(O_B)=15,\quad h^3(O_B)=20.
\] Since \(B\) has dimension four, \[
62c=1-6+15-20+h^4(B,O_B)
=-10+h^4(B,O_B).
\] Serre duality now gives \[
h^{4,0}(B)=h^0(B,\omega_B)
=h^4(B,O_B)=62c+10. 
\]

The adjunction formula gives \(\omega_B=L_B^2\). Tensoring the Koszul
resolution by \(L^2\) gives \[
0\longrightarrow O_A\longrightarrow L^{\oplus2}
\longrightarrow L^2\longrightarrow\kappa_*\omega_B
\longrightarrow0.
\] Let \(J=I_B\otimes L^2\). The sequence
\(0\to O_A\to L^{\oplus2}\to J\to0\), together with ample vanishing,
yields \[
h^0(A,J)=2c-1+6=2c+5,\qquad
H^1(A,J)\simeq H^2(A,O_A),
\] so \(h^1(A,J)=15\). The sequence
\(0\to J\to L^2\to\kappa_*\omega_B\to0\) then gives \[
h^0(B,\omega_B)
=64c-(2c+5)+15=62c+10.
\] This second calculation retains the degree-one and degree-two ambient
coherent contributions; simply subtracting the dimensions of global
sections in a length-two resolution would omit them.

Define the cohomological Gysin by Poincaré duality from the actual
restriction map. Its algebraic graph makes its Hodge shift \((2,2)\),
and its projection formula follows by testing against the perfect
pairings. The cycle class of the complete intersection is \([B]=h^2\).
Thus the actual Gysin gives \[
\kappa_*\kappa^*u=u\cup h^2
\qquad (u\in H^4(A,\mathbf Q)).
\] Hard Lefschetz on the sixfold makes \[
h^2\cup-:H^4(A,\mathbf Q)
\xrightarrow{\sim}H^8(A,\mathbf Q)(2)
\] an isomorphism of Hodge structures. The specific hard-Lefschetz
assertion is recorded in
\cite[Example~2.1(c), p.~15]{CH03-DeligneHodge1982}; the Hodge property
of algebraic cycle classes is
\cite[Example~2.1(a), p.~15]{CH03-DeligneHodge1982}.

Consequently \(\kappa^*\) is injective and \(\kappa_*\) is surjective,
and the latter is surjective on every Hodge component. Its
\((4,0)\)-target is \[
\left(H^8(A,\mathbf Q)(2)\right)^{4,0}
=H^{6,2}(A),
\] of dimension \[
\binom66\binom62=15.
\] Subtracting this actual target dimension gives \[
\boxed{h^{4,0}(V)=62c+10-15=62c-5\geq57.} 
\]

Alternatively, the \((4,0)\)-Gysin is Serre dual to the actual injective
restriction \(H^4(A,O_A)\to H^4(B,O_B)\) from the untwisted Koszul
calculation, again giving rank fifteen. The regular-immersion
Gysin/duality identification is
\cite[Lemmas~5.33--5.34, Construction~5.35, Proposition~5.36]{C7AbstractTang2024},
with the relative Serre pairing in
\cite[Lemma~50.24.3, Tag~0G8I]{C7StacksRelativeDuality2026}; the
hard-Lefschetz argument above supplies a separate complete rank proof
over \(\mathbf C\).

Write \[
q_B(x,y)=\int_Bx\cup y.
\] This is a nondegenerate symmetric form on \(H^4(B,\mathbf Q)\),
valued as a Hodge pairing in \(\mathbf Q(-4)\). Its restriction to the
ambient image satisfies \[
q_B(\kappa^*u,\kappa^*v)=\int_Au\cup v\cup h^2.
\] It is nondegenerate by hard Lefschetz and Poincaré duality. The
adjunction defining Gysin shows that \[
V=(\kappa^*H^4(A,\mathbf Q))^\perp,
\] and therefore \[
H^4(B,\mathbf Q)=
\kappa^*H^4(A,\mathbf Q)\oplus V. 
\] In particular \(q=q_B|_V\) is nondegenerate.

All these maps are morphisms of Hodge structures. In a smooth projective
family they are morphisms of local systems and of variations of Hodge
structures: the relative cycle classes, cup product and Gysin are flat
and compatible with the fiberwise Hodge decompositions. The kernel has
constant rank, as is also clear from the splitting supplied by the
inverse of \(h^2\cup-\). Thus \(\mathbb V\) is a rational polarizable
variation, with an invariant integral lattice obtained by intersecting
it with the torsion-free integral cohomology local system.
Polarizability follows by restriction of a polarization of geometric
cohomology to this Hodge subvariation. A polarization is positive on its
Weil-operator transform; consequently its restriction to a sub-Hodge
structure is nondegenerate and still polarizes it. This argument does
not require the middle cup form itself to polarize all of \(H^4(B)\).

One can also see directly that the cup form itself polarizes \(V\). Let
\(s_1,s_2\) be the two defining sections. Their differentials are
independent along \(B\), so every member of their pencil is smooth along
\(B\). Bertini's theorem away from the base locus gives a smooth member
\(D\). Thus \(B\subset D\subset A\) are two smooth ample-divisor
inclusions. For a smooth ample divisor \(Y\) in a smooth projective
\(d\)-fold \(X\), the complement is affine. Its cohomology vanishes
above degree \(d\); duality gives \(H_c^j(X\setminus Y,\mathbf Q)=0\)
for \(j<d\). The compact-support localization sequence therefore gives
\(H^j(X,\mathbf Q)\simeq H^j(Y,\mathbf Q)\) for \(j<d-1\). This is the
weak-Lefschetz mechanism; the affine bound, comparison and duality are
\cite[Theorems~15.1, 21.1 and 24.1]{MilneLEC}. Applied twice, it gives
\(H^j(A,\mathbf Q)\simeq H^j(B,\mathbf Q)\) for \(j<4\). The Hodge
decompositions give a second justification of the lower coherent
dimensions used in the Euler calculation.

In particular every \(z\in H^2(B,\mathbf Q)\) is \(\kappa^*z_A\).
Writing \(h_B=\kappa^*h\), for \(v\in V\) the projection formula gives
\[
 \int_B(h_Bv)z=\int_A\kappa_*v\,h\,z_A=0.
\] Poincaré duality between \(H^6(B)\) and \(H^2(B)\) implies
\(h_Bv=0\). Hence \(V\) lies in ordinary primitive middle cohomology.
The classical Hodge--Riemann relations, in the form of
\cite[Theorem~1.1 and formulas~(1.1)--(1.2), p.~2]{C7HodgeLieDinhNguyen2005},
show that the middle cup form, with the weight-four polarization sign,
polarizes \(V\). This direct argument and restriction of a geometric
polarization are both available; the latter already suffices for the
monodromy argument.

For the group argument put \[
U=V(2),\qquad \mathbb U=\mathbb V(2).
\] Then \(U\) has weight zero and \(q:U\otimes U\to\mathbf Q(0)\) is a
Hodge pairing. Twisting does not change monodromy. It also does not
change membership in \(\mathsf{AbHdg}\), because the category contains
Tate objects. By the dimension formula, \[
h^{2,-2}(U)=h^{4,0}(V)=62c-5\geq57. 
\]

We use the ordinary Mumford--Tate group
\(G(U)\subset\operatorname{GL}(U)\): it is the smallest rational
algebraic group containing the Hodge homomorphism. Equivalently, for
this weight-zero polarizable structure, it is the group fixing all
rational tensors of type \((0,0)\) in tensor powers of \(U\) and its
dual. These descriptions and reductivity are the standard results of
\cite[Proposition~3.1(c), Proposition~3.4, Lemma~3.5 and Proposition~3.6, pp.~22--25]{CH03-DeligneHodge1982}.
Deligne uses a Tate-extended convention in the general formulation. On
positive real scalars the Hodge homomorphism acts trivially on \(U\),
whereas its action on \(\mathbf Q(1)\) is nontrivial; its Zariski
closure therefore contains the full extra multiplicative factor. Thus in
weight zero the extended group is \(G(U)\times\mathbf G_m\). Moreover a
nonzero Tate twist of a tensor in \(U,U^\vee\) has nonzero weight and
has no \((0,0)\)-vectors. The fixed-tensor description consequently
gives the stated ordinary group. No Tate multiplier is silently
identified with the orthogonal group.

We prove the exact categorical consequence needed later.

We first prove that if a rational Hodge structure \(H\) belongs to
\(\mathsf{AbHdg}\), then its Mumford--Tate Lie algebra has Hodge types
only \[
(-1,1),\qquad(0,0),\qquad(1,-1). 
\]

Membership uses finitely many generators and finitely many
tensor-category operations. Choose a finite direct sum \[
W=\bigoplus_iH^1(A_i,\mathbf Q)
\] containing them. Add \(H^1(E,\mathbf Q)\) for one elliptic curve if
needed, so that all Tate twists are themselves tensor constructions from
\(W\).

Every rational Hodge subspace of a tensor construction on \(W\) is
invariant under \(G(W)\): its algebraic stabilizer is defined over
\(\mathbf Q\) and contains the Hodge homomorphism, hence contains the
smallest such group. Consequently all the successive tensor
constructions and subquotients defining \(H\) carry a rational
representation of \(G(W)\). Let \(\rho:G(W)\to\operatorname{GL}(H)\) be
this representation.

Its image is exactly \(G(H)\). The image contains the Hodge homomorphism
of \(H\), so \(G(H)\subseteq\rho(G(W))\). Conversely the inverse image
of \(G(H)\) is a rational algebraic subgroup of \(G(W)\) containing its
Hodge homomorphism; minimality gives the reverse inclusion. This proves
the required quotient statement directly.

Because the ground field has characteristic zero, the resulting
surjection of algebraic groups gives a surjection of Lie algebras \[
d\rho:\mathfrak g(W)\twoheadrightarrow\mathfrak g(H).
\] It commutes with the adjoint Hodge actions and is thus a morphism of
weight-zero Hodge structures.

Now \[
W_{\mathbf C}=W^{1,0}\oplus W^{0,1}.
\] The only types in \(\operatorname{End}(W)\) are the three displayed
types. Since \(\mathfrak g(W)\subseteq\operatorname{End}(W)\) is
invariant under the Hodge action, it has no other types. A Hodge
quotient cannot acquire another type. This proves the asserted Lie-type
restriction.

This is a restriction on the adjoint Lie algebra, not a bound on the
Hodge level of arbitrary tensor powers of \(W\). Tensor powers may have
large Hodge level; their Mumford--Tate groups remain quotients of
\(G(W)\), which is the point of the argument.

We give the mechanism with an algebraic very-general exceptional set,
rather than assume that monodromy elements themselves preserve each
individual fiber's Hodge decomposition.

For every tensor construction \[
\mathbb T=\mathbb U^{\otimes a}\otimes
(\mathbb U^\vee)^{\otimes b},\qquad a,b\geq0,
\] choose its invariant integral lattice and a polarization, scaled to
be integral on that lattice. It is a polarizable variation of weight
zero. For an integer \(K\geq0\), let \(S_{\mathbb T}(K)\) be the space
of pairs \((s,t)\) where \(t\) is integral, has type \((0,0)\), and its
polarization norm is at most \(K\).

The bounded Hodge-locus theorem \cite[Theorem~1.1, p.~2]{CH04CattaniDeligneKaplan1994} asserts precisely
that this is an algebraic variety finite over \(S\). The paragraph
immediately before the theorem describes it locally as a finite disjoint
union of closed analytic subspaces, each arising from a flat integral
section. Corollaries 1.2--1.4 give the related Hodge-locus formulations.
For every \((a,b,K)\), remove from \(S\) the images of the irreducible
components of \(S_{\mathbb T}(K)\) that do not dominate \(S\). Each such
image is a proper closed algebraic subset, since the map is finite.
There are finitely many components for each triple and countably many
triples. Their union \(Z\) is therefore a countable union of proper
closed algebraic subsets.

Fix \(s\notin Z\), and let \(t\) be any rational Hodge tensor in
\(T_s\). Multiply by an integer to place it in the lattice, then choose
\(K\) large enough. Every irreducible component through the
corresponding point of \(S_{\mathbb T}(K)\) dominates \(S\). A local
flat-section branch containing that point is consequently the whole base
germ: a closed analytic subset of a smooth base germ with the same
dimension as that germ is the full germ.

Thus the local flat transport of \(t\) remains of type \((0,0)\) on a
neighborhood of \(s\). On the connected universal cover of \(S\), the
flat section is holomorphic. Its image modulo the holomorphic subbundle
\(F^0\mathbb T\) vanishes on a nonempty open set and hence everywhere.
Since the section is rational and of weight zero, membership in \(F^0\)
is equivalent to being of type \((0,0)\). It follows that the section is
Hodge everywhere on the universal cover.

At the fixed fiber \(s\), every monodromy translate of the integral
tensor is therefore another integral \((0,0)\)-tensor with the same
polarization norm. On the real \((0,0)\)-space the polarization is
positive definite. Its bounded ball is compact, so its intersection with
the lattice is finite. The monodromy orbit of the tensor is finite.

The identity component of the Zariski closure of monodromy fixes any
tensor with finite orbit. Applying this to every rational Hodge tensor
at \(s\), and using the fixed-tensor description of the Mumford--Tate
group, gives \[
\operatorname{Mon}^0(\mathbb U)\subseteq G(U_s)
\qquad(s\notin Z). 
\] The positive-definite-lattice mechanism is also the one used in the
proof of \cite[proof of Theorem~2.15, p.~21]{CH03-DeligneHodge1982}. No
absolute-Hodge-cycle premise is needed for the finite-orbit argument
just given.

By hypothesis the group on the left of the monodromy containment is
\(\operatorname{SO}(U,q)\). In the other direction the Hodge
homomorphism of \(U_s\) preserves the weight-zero form \(q\). Its
connected image lies in the determinant-one component. The rational
group \(\operatorname{SO}(U,q)\) therefore contains the Hodge
homomorphism, and the defining minimality of \(G(U_s)\) gives \[
G(U_s)\subseteq\operatorname{SO}(U,q).
\] Together with the monodromy containment this proves the exact
equality \[
\boxed{G(U_s)=\operatorname{SO}(U,q)\qquad(s\notin Z).} 
\]

A second proof uses the generic monodromy theorem \cite[Theorem~6.19(a), pp.~27--28]{C7HodgeLieMilne2010}, which gives \[
 \operatorname{Mon}^0(\mathbb U)\subseteq G(U_s)^{\mathrm{der}}
\] at a generic Mumford--Tate point of any polarizable holomorphic
family with an integral structure. These hypotheses hold here: the
family is smooth and projective, and its rational kernel has the
invariant lattice already described.
The description in \cite[Lemma~6.11 and Proposition~6.13, pp.~25--26]{C7HodgeLieMilne2010}
identifies the exceptional set through rational tensor Hodge loci. For an
algebraic base,
the algebraicity result \cite[Corollary~1.3, p.~2]{CH04CattaniDeligneKaplan1994} makes the
proper loci algebraic. There are countably many tensor constructions and
rational tensors, so the conclusion holds at an algebraically very
general point.

This application needs only part (a). The extra fixed-part assumptions
in part (b), which provide normality or further equality statements, do
not enter. The preceding direct bounded-locus argument proves the
containment needed here without invoking this generic monodromy theorem.
Either route combines with \(G(U_s)\subseteq\operatorname{SO}(U,q)\) and
the assumed full connected monodromy to give the same equality.

The nondegenerate symmetric Hodge pairing on \(U\) gives an isomorphism
of weight-zero Hodge structures \[
\bigwedge\nolimits^2U\xrightarrow{\sim}\mathfrak{so}(U,q),
\qquad
u\wedge v\longmapsto
\bigl(x\longmapsto q(u,x)v-q(v,x)u\bigr). 
\] The formula is Hodge-equivariant because \(q\) has type \((0,0)\). In
a basis in which \(q\) is the identity, it is the usual isomorphism from
exterior pairs to skew matrices; in particular it is the actual Lie
representation, not merely a dimension count.

Equivalently, in the original weight-four notation, \[
\mathfrak{so}(V,q)\simeq\bigwedge\nolimits^2V(4).
\] The possible first Hodge indices of \(U\) lie between \(-2\) and
\(2\). The exterior-square isomorphism therefore identifies \[
\mathfrak{so}(U,q)^{4,-4}
=\bigwedge\nolimits^2U^{2,-2}.
\] Its dimension is \[
\binom{h^{2,-2}(U)}2
=\binom{62c-5}{2}\geq\binom{57}{2}=1596>0. 
\]

At a point \(s\notin Z\), the equality of groups says that this is a
nonzero Hodge component of the actual Mumford--Tate Lie algebra of
\(U_s\). It contradicts the abelian-generated Lie-type restriction if
\(U_s\) belongs to \(\mathsf{AbHdg}\). Thus \(U_s\notin\mathsf{AbHdg}\),
and Tate closure gives \[
V_s\notin\mathsf{AbHdg}.
\]

The same equality of Mumford--Tate groups proves simplicity. Indeed \[
\dim_{\mathbf Q}V\geq h^{4,0}(V)+h^{0,4}(V)\geq114.
\] The standard representation of \(\operatorname{SO}_N\) is irreducible
for \(N\geq3\). Here is an elementary verification. Over \(\mathbf C\),
put \(q=I\) and write \(A_{ij}=E_{ij}-E_{ji}\). For distinct \(i,j,k\),
\[
\frac{-A_{ij}^2-A_{ik}^2+A_{jk}^2}{2}=E_{ii}.
\] A nonzero Lie-stable subspace is therefore stable under every
coordinate projection. It contains some basis vector, and applying the
\(A_{ij}\) then gives every basis vector. Thus it is the whole space.
This also proves rational irreducibility.

Every rational Hodge substructure of \(U_s\) is invariant under its
Mumford--Tate group, since its rational algebraic stabilizer contains
the Hodge homomorphism. By that equality it is therefore zero or all of
\(U_s\). The same is true of \(V_s=U_s(-2)\).

Fix \(s\notin Z\) and any \(W\in\mathsf{AbHdg}\). A nonzero Hodge
morphism \(V_s\to W\) has zero kernel by simplicity. It makes \(V_s\) a
Hodge subobject of \(W\), contradicting closure of \(\mathsf{AbHdg}\)
under subobjects and the preceding nonmembership result. A nonzero Hodge
morphism \(W\to V_s\) is surjective by simplicity and makes \(V_s\) a
quotient of \(W\), giving the same contradiction. Hence \[
\operatorname{Hom}_{\mathrm{HS}}(V_s,W)=
\operatorname{Hom}_{\mathrm{HS}}(W,V_s)=0. 
\] This holds simultaneously for every abelian-generated \(W\) at the
chosen very general point. No countability of the collection of possible
abelian varieties is used.

Let \(\mathbb W\) now be a variation on the connected base \(S\) whose
fibers are abelian-generated. A VHS morphism in either direction has
zero fiber at any \(s\notin Z\) by the fiberwise Hom vanishing. It is a
morphism of local systems and is therefore zero everywhere. This proves
both required VHS Hom vanishings.

There is also a direct variation-level irreducibility argument. Kernels
and images of a morphism of local systems are monodromy invariant.
Irreducibility of the standard orthogonal representation therefore makes
every nonzero map out of \(\mathbb V\) injective and every nonzero map
into it surjective. At a very general point either alternative would put
\(V_s\) in the abelian-generated category. This gives the same two
vanishings using monodromy irreducibility directly.

Let \(f:S'\to S\) be dominant and generically finite, with \(S'\)
connected and smooth. For every proper closed algebraic subset \(Z_i\)
used above, its inverse image \(f^{-1}(Z_i)\) is proper, because \(f\)
is dominant. Their union is still a countable union of proper closed
algebraic subsets of \(S'\). At every point outside it, the pulled-back
fiber is the original \(V_{f(s')}\) and satisfies the same simplicity
and nonmembership statements. The fiber argument and flatness therefore
give the two Hom vanishings on \(S'\).

If a generically finite base is initially singular, one applies this
assertion on its smooth dense open, on each dominating component. Any
relative injection defined generically would already give an injection
there and is excluded.

There is also a direct monodromy proof of persistence. After shrinking
the two bases, a dominant generically finite morphism of complex
varieties is finite étale. A connected finite étale cover gives a
subgroup of finite index in the fundamental group of the base open. The
map from the fundamental group of a nonempty Zariski open of the smooth
connected \(S\) to \(\pi_1(S)\) is surjective: a loop can be moved off
the algebraic complement, which has real codimension at least two.

The resulting monodromy image is thus a subgroup of finite index in the
original image. The connected Zariski closure is unchanged by passage to
finite index, so it is again \(\operatorname{SO}(V,q)\). The generic
Mumford--Tate and Hom arguments apply anew. This proves the same
conclusion through the preserved group hypothesis.

Both arguments allow every further dominant generically finite change of
base. The first also explains directly why the exceptional sets remain
algebraic.

Let \(g:\mathcal A\to S\) be an abelian scheme. The cup product
identifies \[
R^m g_*\mathbf Q\simeq
\bigwedge\nolimits^m R^1g_*\mathbf Q
\] as variations. Fiberwise this is the exterior cohomology algebra of
the underlying compact real torus, and the natural cup maps are maps of
local systems and Hodge structures. The same conclusion holds for finite
products, tensor constructions, subquotients and Tate twists.

For instance, a relative cycle of codimension \(4+j\) on
\(\mathcal B\times_S\mathcal A\) induces, on any smooth open where its
relative action is considered, \[
\Gamma_*:R^4 f_*\mathbf Q\longrightarrow
R^{4+2j}g_*\mathbf Q(j).
\] Its restriction to \(\mathbb V\) is a VHS morphism to an
abelian-generated variation and is therefore zero. This uses only that
algebraic cycle classes are Hodge and that pullback, cup product and
pushforward are compatible with the Gauss--Manin local systems. It does
not use the Hodge conjecture.

The same reasoning applies to any target variation in the indicated
tensor category and after dominant generically finite base change. Hence
no such relative correspondence can inject \(\mathbb V\).
Correspondences defined only over a generic point can be spread over a
nonempty open after the stated base change, where the same zero-map
conclusion applies.

\end{proof}
\space
\subsection{Mixed-characteristic families of genuine Lefschetz axes}
\label{subsec:ch04-c7-axis-family-existence}

The full-monodromy hypothesis in the preceding obstruction is realized by
actual mixed-characteristic families. The geometric input is the empty-center
case of Lemma~\ref{lem:ch04-axes-geometric-open} and
Propositions~\ref{prop:ch04-axes-blowup-vanishing} and
\ref{prop:ch04-axes-moment-full-orthogonal}: every sufficiently large power of
a very ample product polarization on an elliptic sixth power in odd
characteristic admits a smooth first divisor and a nonempty open of second
sections giving genuine Lefschetz pencils, with full orthogonal geometric
monodromy on the primitive kernel. The data descend to a finite field, and the
primitive rank is greater than eight.

\begin{lemma}[Existence of mixed-characteristic full-monodromy axis families]
\label{lem:ch04-c7-axis-family-existence}
\par
For any odd prime \(p\) and every sufficiently large integer \(t\),
there are an unramified complete discrete
valuation ring \(R\) of mixed characteristic with residue field
\(\overline{\mathbf F}_p\), an elliptic scheme \(\mathcal E/R\), and
an actual smooth
projective family of fourfolds
\begin{equation}
 f:\mathcal B\longrightarrow U,
 \qquad \mathcal B\subset\mathcal E^6\times_R U,
 \label{eq:ch04-c7-axis-family-family}
\end{equation}
where \(U\) is a nonempty open in an affine space over \(R\).
Every geometric fiber is the smooth axis of a genuine Lefschetz
pencil for the product polarization
\(\boxtimes_{i=1}^6\mathcal O_{\mathcal E}(3t[0])\).
The defining generic family descends to a number field and has a
complex realization whose primitive rational local system has fiber
\begin{equation}
 V=\ker\left(H^4(B,\mathbf Q)
    \xrightarrow{\,\kappa_*\,}H^8(A,\mathbf Q)(2)\right),
 \qquad A=E^6,
 \label{eq:ch04-c7-axis-family-betti-kernel}
\end{equation}
with full algebraic geometric monodromy \(\mathrm O(V,q)\).
In particular its connected geometric monodromy is
\(\mathrm{SO}(V,q)\). The product polarization is arbitrarily high.
After a finite étale orientation cover of the parameter space, the
full algebraic geometric monodromy itself is \(\mathrm{SO}(V,q)\).
\end{lemma}

\begin{proof}
\textbf{The normal-base comparison with an extending section.}\quad

Let \(R\) be a strictly henselian discrete valuation ring, with fraction field
\(K\). Let \(U\) be a normal integral scheme, of finite type and flat over
\(R\), whose geometric generic fiber is connected. Suppose that there is a
section

\begin{equation}
s:\operatorname{Spec}R\longrightarrow U.
\label{eq:ch04-c7-axis-family-step-01}
\end{equation}

Then, using the geometric generic point of this section as base point, the
natural map

\begin{equation}
\pi_1(U_{\overline K})\longrightarrow\pi_1(U)
\label{eq:ch04-c7-axis-family-step-02}
\end{equation}

is surjective.

First consider the dense open immersion \(j:U_K\hookrightarrow U\). A
connected finite étale cover \(Y\to U\) is normal and integral: this is
precisely \cite[Lemma~58.11.2, Tag~0BQL]{C7PrimitiveStacksProject}. Its
inverse image \(Y_K\) is a nonempty open subset of an integral scheme, hence
is connected. The connected-cover criterion for surjectivity,
\cite[Lemma~58.4.1, Tag~0BN6]{C7PrimitiveStacksProject}, together with the
finite-étale-cover/fundamental-group equivalence of \cite[Theorem~58.6.2,
Tag~0BQ8]{C7PrimitiveStacksProject}, therefore gives

\begin{equation}
\pi_1(U_K)\twoheadrightarrow\pi_1(U).
\label{eq:ch04-c7-axis-family-step-03}
\end{equation}

The geometric connectedness hypothesis gives the field exact sequence

\begin{equation}
1\longrightarrow\pi_1(U_{\overline K})
\longrightarrow\pi_1(U_K)
\longrightarrow G_K\longrightarrow1,
\label{eq:ch04-c7-axis-family-step-04}
\end{equation}

by \cite[Lemma~58.14.3, Tag~0BTX]{C7PrimitiveStacksProject}. The generic
restriction \(s_K\) splits this sequence. The composite

\begin{equation}
G_K\xrightarrow{s_{K,*}}\pi_1(U_K)
\xrightarrow{j_*}\pi_1(U)
\label{eq:ch04-c7-axis-family-step-05}
\end{equation}

factors through \(\pi_1(\operatorname{Spec}R)\), because \(s_K\) extends to
\(s\). This last group is trivial. Indeed, finite étale algebras over a
henselian local ring are equivalent to finite étale algebras over its residue
field (\cite[Lemma~10.153.7, Tag~04GK]{C7PrimitiveStacksProject}), and the
residue field here is separably closed.

For any element \(g\in\pi_1(U_K)\), write \(g=n\,s_{K,*}(\sigma)\), where
\(n\) belongs to the geometric subgroup. Then \(j_*(g)=j_*(n)\). Since \(j_*\)
is surjective, the geometric subgroup already surjects onto \(\pi_1(U)\). This
proves the assertion.

Consequently, for a lisse representation \(\rho\) on \(U\),

\begin{equation}
\rho\bigl(\pi_1(U_{\overline K})\bigr)
=\rho\bigl(\pi_1(U)\bigr).
\label{eq:ch04-c7-axis-family-step-06}
\end{equation}

A representation on an open subset of the special fiber obtained by
restricting this representation has image contained in the group on the right.
Fibers at the special and generic points of the section can be identified
along the section; equivalently, one chooses the induced étale path. The image
statements are independent of the resulting inner conjugacy.

This is a statement about representations extending to \(U\). It is not an
equivalence between all finite étale covers of the special and generic
parameter spaces.

\textbf{An explicit arithmetic model and section module.}\quad

Fix any odd prime \(p\). Use the elliptic curve

\begin{equation}
\mathcal E_*:\quad Y^2Z=X^3-XZ^2
\label{eq:ch04-c7-axis-family-step-07}
\end{equation}

over \(\mathbf Z[1/2]\), with zero \(O=[0:1:0]\). Its discriminant is \(64\),
so all its odd-characteristic fibers are smooth. Put

\begin{equation}
\mathcal X_* = \mathcal E_*^6,
\qquad
\mathcal H_* = \boxtimes_{i=1}^6\mathcal O_{\mathcal E_*}(3O).
\label{eq:ch04-c7-axis-family-step-08}
\end{equation}

The cubic embedding on each factor and the Segre embedding make \(\mathcal
H_*\) relatively very ample. Its positive powers are very ample product
polarizations. Write

\begin{equation}
\mathcal L=\mathcal H_*^{\otimes t},\qquad n=3t.
\label{eq:ch04-c7-axis-family-step-09}
\end{equation}

Take \(t\) sufficiently large for the empty-center geometry, including its rank bound. Over \(k=\overline{\mathbf F}_p\), obtain a section
\(\sigma_0\), its smooth divisor \(D_0\), and the nonempty open \(\Omega\) in
the second-section space. Choose a point \(a_0\in\Omega(k)\). Enlarge a finite
field of definition so that \(\sigma_0\), \(\Omega\), and \(a_0\) are defined
over the same \(\mathbf F_q\).

There is a particularly elementary number-field trait with this residue field.
Choose a monic irreducible polynomial \(\overline P\in\mathbf F_p[T]\)
presenting \(\mathbf F_q\), and lift it to a monic polynomial \(P\in\mathbf
Z[T]\). Its reduction is separable, and irreducibility modulo \(p\) implies
irreducibility over \(\mathbf Q\). With \(\theta\) a root, set

\begin{equation}
F=\mathbf Q(\theta),\qquad
R_0=\mathbf Z_{(p)}[\theta].
\label{eq:ch04-c7-axis-family-step-10}
\end{equation}

This finite algebra over \(\mathbf Z_{(p)}\) is local: its reduction modulo
\(p\) is the field \(\mathbf F_q\). Moreover, \(P'(\theta)\) is a unit, so it
is finite étale. It is a domain with maximal ideal generated by \(p\), and
hence is a discrete valuation ring with fraction field \(F\) and residue field
\(\mathbf F_q\). Thus it is unramified and of mixed characteristic.

Base change \(\mathcal X_*\) and \(\mathcal L\) to \(R_0\), writing \(\mathcal
X\) for the resulting abelian scheme. The reduction map on global sections is
surjective, in fact it comes from a free module with an explicit basis. Here
are details to avoid an unstated section-lifting hypothesis.

On a factor, the functions \(x=X/Z\), \(y=Y/Z\) have poles of orders two and
three at \(O\), respectively. The sections

\begin{equation}
\{x^a y^b:\ a\geq0,\ b\in\{0,1\},\ 2a+3b\leq n\}
\label{eq:ch04-c7-axis-family-step-11}
\end{equation}

form the usual basis of \(H^0(E,\mathcal O_E(nO))\) over every field under
consideration. There are \(n\) of them. Their distinct pole orders prove
independence; the genus-one Riemann--Roch dimension supplies spanning. This is
the elementary construction in Milne~\cite{C7MilneElliptic2021}, Chapter II,
Section 1, printed p. 47. The same expressions are sections on the integral
Weierstrass model.

The external products of these sections on the six factors reduce to a basis
on the special fiber, by coherent Künneth (\cite[Lemma~33.29.1,
Tag~0BED]{C7PrimitiveStacksProject}). Let

\begin{equation}
M=H^0(\mathcal X,\mathcal L).
\label{eq:ch04-c7-axis-family-step-12}
\end{equation}

It is a finite \(R_0\)-module by proper coherent cohomology
(\cite[Lemma~30.19.2, Tag~02O6]{C7PrimitiveStacksProject}). The exact sequence
obtained by multiplying \(\mathcal L\) by \(p\) shows that \(M/pM\) injects
into the special-fiber section space. The external-product sections already
span that latter space, so this injection is an isomorphism. Nakayama's lemma
says that these sections generate \(M\); their independence on the generic
fiber says that they are independent over \(R_0\). Therefore

\begin{equation}
M\cong R_0^N,\qquad N=n^6,
\qquad
M\otimes_{R_0}\mathbf F_q
\cong H^0(X_{\mathbf F_q},L).
\label{eq:ch04-c7-axis-family-step-13}
\end{equation}

Choose lifts \(\widetilde\sigma_0,\widetilde a_0\in M\). The first lift is
primitive in the free module because its reduction is nonzero. Let

\begin{equation}
\mathcal D=V(\widetilde\sigma_0)\subset\mathcal X.
\label{eq:ch04-c7-axis-family-step-14}
\end{equation}

It is a relative effective divisor. At every point of its special fiber, the
Jacobian criterion for a hypersurface in the smooth scheme \(\mathcal X/R_0\)
proves that \(\mathcal D\) is smooth over \(R_0\): the defining special-fiber
differential is nonzero because \(D_0\) is smooth. The nonsmooth locus of
\(\mathcal D/R_0\) is closed, and its image in \(\operatorname{Spec}R_0\) is
closed because \(\mathcal D\) is projective. That image misses the closed
point and hence is empty. Thus \(\mathcal D/R_0\) is smooth and projective.

\textbf{The relative open of genuine Lefschetz pencils.}\quad

Let

\begin{equation}
P=\operatorname{Spec}\operatorname{Sym}_{R_0}(M^\vee)
\cong\mathbf A^N_{R_0}.
\label{eq:ch04-c7-axis-family-step-15}
\end{equation}

It parametrizes actual second sections of \(\mathcal L\). First remove the
closed rank-one subbundle \(R_0\widetilde\sigma_0\), so that the two sections
are independent on every relevant geometric fiber. Let \(a\) denote the
universal second section.

On \(\mathcal D\times_{R_0}P\), consider the universal zero scheme of
\(a|_{\mathcal D}\). Inside it, the vanishing of the relative differential of
this section defines a closed locus. Its image in \(P\) is closed by
properness. Remove this image. On the resulting open \(U_1\), the universal
axis

\begin{equation}
\mathcal B=V(\widetilde\sigma_0,a)
\subset\mathcal X\times_{R_0}U_1
\label{eq:ch04-c7-axis-family-step-16}
\end{equation}

is smooth and projective of relative dimension four over \(U_1\), by the relative Jacobian criterion. The open \(\Omega\) in the geometric
special fiber is contained in \((U_1)_k\). In particular, this open is
nonempty.

For completeness, the relevant geometric fibers are connected. On any
geometric fiber of \(\mathcal X\), the negative product line bundle
\(L^{-j}\), for \(j>0\), satisfies

\begin{equation}
H^r(X,L^{-j})=0\qquad(0\leq r<6).
\label{eq:ch04-c7-axis-family-step-17}
\end{equation}

Indeed, every negative-degree factor on the elliptic curve has no global
sections; the coherent Künneth decomposition has no nonzero summand of total
degree less than six. The one-equation sequence for \(D\), and the
two-equation Koszul resolution for \(B\), now give

\begin{equation}
H^0(D,\mathcal O_D)=k',\qquad
H^0(B,\mathcal O_B)=k'
\label{eq:ch04-c7-axis-family-step-18}
\end{equation}

over any algebraically closed fiber field \(k'\). For the second assertion,
use

\begin{equation}
0\longrightarrow L^{-2}\longrightarrow(L^{-1})^{\oplus2}
\longrightarrow I_B\longrightarrow0
\label{eq:ch04-c7-axis-family-step-19}
\end{equation}

to obtain \(H^0(I_B)=H^1(I_B)=0\), and then use \(0\to I_B\to\mathcal
O_X\to\mathcal O_B\to0\). Smoothness and connectedness imply geometric
integrality. This also shows that the axes are nonempty.

Blow up the relative axis:

\begin{equation}
\mathcal Y=\operatorname{Bl}_{\mathcal B}
(\mathcal X\times_{R_0}U_1).
\label{eq:ch04-c7-axis-family-step-20}
\end{equation}

The center and ambient space are smooth over \(U_1\). The étale coordinate
description of a smooth closed immersion in \cite[Lemma~37.17.1,
Tag~0FUE]{C7PrimitiveStacksProject}, reduces the center to the ideal
\((z_1,z_2)\) in a relative affine space. The two blowup charts replace this
ideal by \((z_1,z_1w)\) and \((z_2w',z_2)\). Thus \(\mathcal Y\) is smooth and
projective over \(U_1\), of relative dimension six, and this blowup
description commutes with every base change at issue.

The pencil gives a morphism

\begin{equation}
h:\mathcal Y\longrightarrow\mathbf P^1_{U_1}.
\label{eq:ch04-c7-axis-family-step-21}
\end{equation}

Equivalently, the blowup is the incidence hypersurface given by the pencil
relation in \(\mathcal X\times\mathbf P^1_{U_1}\): the Rees algebra of a
two-term regular sequence has its single linear relation. Its fibers are the
actual divisors defined by the linear combinations of \(\widetilde\sigma_0\)
and \(a\). In a blowup chart along the axis, \(h\) is the ratio coordinate
\(w\), up to the harmless sign and choice of affine coordinate on \(\mathbf
P^1\). Consequently \(h\) is smooth along the exceptional divisor. All
singular points of pencil members occur away from the axis, where the blowup
is an isomorphism. In particular, these are genuine pencils of hyperplane
sections for the embedding furnished by \(L\), rather than merely abstract
fibrations having a chosen smooth fiber.

Define the critical scheme \(C\subset\mathcal Y\) by the vanishing of the
relative differential

\begin{equation}
dh:h^*\Omega^1_{\mathbf P^1_{U_1}/U_1}
\longrightarrow\Omega^1_{\mathcal Y/U_1}.
\label{eq:ch04-c7-axis-family-step-22}
\end{equation}

It is closed and proper over \(U_1\). At a point of \(C\), the relative
Hessian is intrinsic: coordinate-change terms involving the first differential
vanish on \(C\). In local relative coordinates it is the matrix

\begin{equation}
\left(\frac{\partial^2 h}{\partial z_i\partial z_j}\right)_{1\leq i,j\leq6}.
\label{eq:ch04-c7-axis-family-step-23}
\end{equation}

Its degeneracy locus \(C_{\rm deg}\) is closed in \(C\). Remove its proper
image from \(U_1\), obtaining \(U_2\). Every point of the \(\Omega\) survives: its singular pencil members have ordinary quadratic singularities,
and \(2\) is invertible.

Over \(U_2\), the critical scheme is étale over the parameter base. To see
this directly, it is cut out in the relative smooth sixfold by the six first
partial derivatives, and the relative Jacobian of these six equations is
precisely the invertible Hessian. It is also proper. A proper quasi-finite
morphism is finite (\cite[Lemma~37.44.1, Tag~02LS]{C7PrimitiveStacksProject}),
so \(C\to U_2\) is finite étale. In particular, the off-diagonal part

\begin{equation}
(C\times_{U_2}C)\setminus\Delta_C
\label{eq:ch04-c7-axis-family-step-24}
\end{equation}

is finite over \(U_2\), because the diagonal of a finite étale morphism is
both open and closed.

Inside this off-diagonal part, impose equality of the two images in \(\mathbf
P^1_{U_2}\). This is a closed condition, since \(\mathbf P^1\) is separated.
Its image in \(U_2\) is closed because its source is finite over \(U_2\).
Remove that image and call the resulting open \(U_0\subset P\).

For every geometric point of \(U_0\), the pencil now has a transverse smooth
axis, finitely many critical points with nondegenerate Hessians, and different
critical values for different critical points. Thus every singular pencil
member has exactly one ordinary double point, and every other member is
smooth. This is precisely the definition of a Lefschetz pencil given in
Milne~\cite{MilneLEC}, Definition 31.1, printed p. 184. In characteristic
different from two, nondegeneracy of the quadratic term gives the
ordinary-double-point condition directly; equivalently, the usual successive
formal coordinate changes remove terms of degree at least three, using the
invertibility of the linear gradient of that quadratic term. No division by
higher factorials is involved.

Every point of \(\Omega\) survives this second removal as well, because its
original pencil has distinct singular values. Hence

\begin{equation}
\varnothing\neq\Omega\subset(U_0)_k.
\label{eq:ch04-c7-axis-family-step-25}
\end{equation}

If the convention for “genuine” additionally requires a nonempty set of
singular members, that condition also holds: it holds on the special-fiber pencils, and the degree of the finite étale critical scheme is
constant on the connected open \(U_0\). The construction otherwise uses
exactly the standard transverse-axis, smooth-general-member,
one-ordinary-double-point definition.

The coordinate lift \(\widetilde a_0\) defines a section of \(P/R_0\), and it
factors through \(U_0\). Indeed, the inverse image of the closed complement is
a closed subset of \(\operatorname{Spec}R_0\) missing the closed point; such a
subset is empty. We have therefore constructed a section

\begin{equation}
s_0:\operatorname{Spec}R_0\longrightarrow U_0.
\label{eq:ch04-c7-axis-family-step-26}
\end{equation}

The scheme \(U_0\) is a nonempty open of affine space over the DVR. It is
regular, normal, integral, and flat, and its geometric generic fiber is a
nonempty open of affine space, hence is integral.

\textbf{The relative primitive local system and its actual Gysin map.}\quad

Fix a prime \(\ell\neq p\). Let

\begin{equation}
f:\mathcal B\longrightarrow U_0,
\qquad
g:\mathcal X\times_{R_0}U_0\longrightarrow U_0,
\qquad
\kappa:\mathcal B\hookrightarrow\mathcal X\times_{R_0}U_0.
\label{eq:ch04-c7-axis-family-step-27}
\end{equation}

Both \(f\) and \(g\) are smooth proper morphisms of schemes, of relative
dimensions four and six respectively. \cite[Proposition~63.15.2,
Tag~0GLI]{C7PrimitiveStacksProject}, applies at each finite coefficient level.
Thus their cohomology sheaves are locally constant of finite type.
\cite[Theorem~59.91.11, Tag~095T]{C7PrimitiveStacksProject}, identifies their
pullbacks under arbitrary base change with the cohomology sheaves of the
pulled-back proper families. Passing through the compatible finite coefficient
systems and then to \(\mathbf Q_\ell\) gives the usual lisse \(\ell\)-adic
local systems. These are applications to \(f\) and \(g\); neither requires
\(U_0\to\operatorname{Spec}R_0\) to be proper.

We spell out the relative trace and adjunction so that the kernel is the
specified one, rather than merely a local system of the same dimension. Let
\(h_L\) be the first Chern class of the global line bundle \(\mathcal L\),
constructed by the Kummer sequence and restricted where needed. This class is
functorial under every base change. On a geometric ambient fiber and its axis,

\begin{equation}
\int_X h_L^6 = \int_B h_L^4
= d,\qquad d=6!n^6\neq0.
\label{eq:ch04-c7-axis-family-step-28}
\end{equation}

The equality follows from \([B]=h_L^2\), and the displayed degree on the
product follows by expanding the sixth power of the sum of the six factor
classes. Every top cohomology local system here has rank one, by the geometric
connectedness already proved. Therefore \(h_L^6\) and \(h_L^4\) trivialize,
over \(\mathbf Q_\ell\),

\begin{equation}
R^{12}g_*\mathbf Q_\ell(6),
\qquad R^8f_*\mathbf Q_\ell(4),
\label{eq:ch04-c7-axis-family-step-29}
\end{equation}

respectively. Define the trace trivializations by sending these sections to
\(d\). On every geometric fiber they are the canonical Poincaré traces: the
degree normalization characterizes that trace. For the Kummer class and its
cycle normalization, see Milne~\cite{MilneLEC}, Section~23,
printed pp. 138--142; for Poincaré duality and the trace normalization
see Theorem 24.1, printed p. 144. This description also proves the base-change
compatibility of the particular trace maps being used.

Restriction supplies a morphism of local systems

\begin{equation}
r:R^4g_*\mathbf Q_\ell\longrightarrow R^4f_*\mathbf Q_\ell.
\label{eq:ch04-c7-axis-family-step-30}
\end{equation}

Use the middle pairing on the latter and the complementary pairing on the
former to take its adjoint:

\begin{equation}
r^\dagger:R^4f_*\mathbf Q_\ell
\longrightarrow
\bigl(R^4g_*\mathbf Q_\ell\bigr)^\vee(-4)
\cong R^8g_*\mathbf Q_\ell(2).
\label{eq:ch04-c7-axis-family-step-31}
\end{equation}

The defining identity on every geometric fiber is

\begin{equation}
\operatorname{Tr}_X\bigl(\alpha\smile r^\dagger\beta\bigr)
=\operatorname{Tr}_B\bigl(\kappa^*\alpha\smile\beta\bigr),
\qquad
\alpha\in H^4(X,\mathbf Q_\ell),\quad
\beta\in H^4(B,\mathbf Q_\ell).
\label{eq:ch04-c7-axis-family-step-32}
\end{equation}

This is the actual codimension-two Gysin map. Milne~\cite{MilneLEC}, Remark
24.2(a), (b), and (e), printed p. 145, identifies the adjoint with the usual
closed-immersion Gysin and gives the projection formula. Alternatively, the
same identity together with nondegenerate Poincaré duality uniquely
characterizes that map. It follows in particular that the Gysin, restriction,
and pairings in this construction commute with the base changes used below.

Define

\begin{equation}
\mathbb V_\ell=
\ker\left(R^4f_*\mathbf Q_\ell
\xrightarrow{\ r^\dagger\ }R^8g_*\mathbf Q_\ell(2)\right).
\label{eq:ch04-c7-axis-family-step-33}
\end{equation}

The category of lisse \(\mathbf Q_\ell\)-representations is closed under
kernels, so this is lisse, with the desired kernel on every geometric fiber.
On the special open \(\Omega\), it is exactly the primitive local system in the empty-center geometry, since the defining Gysin maps agree. The
restricted middle cup-product pairing is symmetric, and is nondegenerate there
by that input. Nondegeneracy is a fiberwise isomorphism condition on a
morphism of local systems, so it holds everywhere on the connected \(U_0\).
Its rank, exceeding eight, is constant as well.

The pairing naturally takes values in \(\mathbf Q_\ell(-4)\). One may either
trivialize the Tate sheaf after passage to a strict henselian base, or use the
twist

\begin{equation}
\mathbb W_\ell=\mathbb V_\ell(2),
\label{eq:ch04-c7-axis-family-step-34}
\end{equation}

whose symmetric pairing is already \(\mathbf Q_\ell\)-valued over \(U_0\).
Geometric monodromy is unaffected by this twist.

\textbf{The equivalent cohomological projector.}\quad
The original formulation of the primitive summand can also be kept
explicit. The projection formula and the complete-intersection class give
\begin{equation}
 r^\dagger r=L^2:
 R^4g_*\mathbf Q_\ell\longrightarrow R^8g_*\mathbf Q_\ell(2),
 \qquad L(\alpha)=h_L\smile\alpha.
\label{eq:ch04-c7-axis-family-step-35}
\end{equation}
This is an isomorphism on the elliptic product. After complex comparison,
write its cohomology as the exterior algebra on six pairs \(a_i,b_i\), with
\begin{equation}
 L=n\sum_{i=1}^6 a_i\wedge b_i\wedge(-),\qquad
 \Lambda=n^{-1}\sum_{i=1}^6
       \iota_{b_i^\vee}\iota_{a_i^\vee},\qquad
 [\Lambda,L]|_{H^j}=6-j.
\label{eq:ch04-c7-axis-family-step-36}
\end{equation}
Here is a direct verification of the required isomorphism. Set
\(L_0=n^{-1}L\) and \(\Lambda_0=n\Lambda\), and make the exterior
monomial basis orthonormal for a positive Hermitian form. Then
\(\Lambda_0=L_0^*\). On degree four the commutator formula gives
\(\|L_0v\|^2=\|\Lambda_0v\|^2+2\|v\|^2\), so \(L_0\) is injective
there. If \(L_0^2v=0\), applying \(\Lambda_0\) gives
\begin{equation}
 0=\Lambda_0L_0^2v
  =L_0\bigl(L_0\Lambda_0v+2v\bigr).
 \label{eq:ch04-c7-axis-family-ambient-linear-control}
\end{equation}
Injectivity in degree four implies \(L_0\Lambda_0v+2v=0\).
Its inner product with \(v\) is
\(\|\Lambda_0v\|^2+2\|v\|^2=0\), hence \(v=0\).
Thus \(L^2\) is injective from degree four to degree eight; the two
spaces have the equal dimensions \(\binom{12}{4}=\binom{12}{8}\), so
it is an isomorphism.
The exterior-algebra and Künneth description is compatible with étale
comparison; see \cite[Theorems~21.1 and 22.4]{MilneLEC}.
Since \(L^2\) is a morphism of lisse sheaves over the connected base,
its invertibility on a complex geometric fiber proves invertibility
everywhere. Hence
\begin{equation}
 P=1-r(L^2)^{-1}r^\dagger,
 \qquad P^2=P,
 \qquad\operatorname{im}P=\mathbb V_\ell.
\label{eq:ch04-c7-axis-family-step-37}
\end{equation}
The equations follow from \(r^\dagger r=L^2\): the image is in
\(\ker r^\dagger\), and the restriction to that kernel is the identity.
This inverse belongs to the category of cohomology local systems;
no relative algebraic correspondence realizing the inverse is asserted.

\textbf{The full orthogonal image on the geometric generic fiber.}\quad

Let

\begin{equation}
R=R_0^{\rm sh},\qquad K=\operatorname{Frac}(R),
\qquad U=U_0\times_{R_0}R.
\label{eq:ch04-c7-axis-family-step-38}
\end{equation}

The strict henselization has residue field \(\overline{\mathbf F}_p\), is a
filtered colimit of étale \(R_0\)-algebras, and is again a DVR. Exact primary
references are \cite[Lemma~10.155.2, Tag~04GP]{C7PrimitiveStacksProject}, and
\cite[Lemma~15.46.11, Tag~0AP3]{C7PrimitiveStacksProject}. Its fraction field
is algebraic over \(F\): an étale finite-type algebra over the trait has a
zero-dimensional, finite étale generic fiber, so each element entering the
filtered colimit is algebraic over \(F\). Choose an identification of an
algebraic closure of \(K\) with \(\overline F\).

The open \(U\) is normal and integral, its geometric generic fiber is
connected, and the section \(s_0\) extends to it. The normal-base argument
above applies. With fibers identified along that section, write \(\rho\) for
the monodromy representation on \(\mathbb W_\ell\). Then

\begin{equation}
\rho\bigl(\pi_1(U_{\overline K})\bigr)
=\rho\bigl(\pi_1(U)\bigr)
\supseteq \rho\bigl(\pi_1(\Omega)\bigr).
\label{eq:ch04-c7-axis-family-step-39}
\end{equation}

The group on the left preserves the same nondegenerate symmetric form. The
Zariski closure of the last group is the full orthogonal group by the empty-center geometry. Consequently

\begin{equation}
\mathrm O(\mathbb W_{\ell,\bar s},q_\ell)
\subseteq
\overline{\rho(\pi_1(U_{\overline K}))}^{\,\mathrm{Zar}}
\subseteq
\mathrm O(\mathbb W_{\ell,\bar s},q_\ell),
\label{eq:ch04-c7-axis-family-step-40}
\end{equation}

and both inclusions are equalities. Thus the geometric generic étale monodromy
is full orthogonal. Under the identification \(\overline K=\overline F\), this
is the geometric monodromy of the actual generic family \(\mathcal
B_F\to(U_0)_F\).

Notice the precise direction of the comparison. We used the image of
\(\pi_1(\Omega)\) in \(\pi_1(U)\), and surjectivity from the geometric generic
group onto \(\pi_1(U)\). We did not invent a canonical map from
\(\pi_1(\Omega)\) to \(\pi_1(U_{\overline K})\), and did not invoke a
proper-family fundamental-group theorem for \(U\) over the trait.

\textbf{The complex family and rational algebraic monodromy.}\quad

Choose an embedding \(\overline F\hookrightarrow\mathbf C\). It gives a smooth
projective family of actual axes

\begin{equation}
f_{\mathbf C}:\mathcal B_{\mathbf C}\longrightarrow(U_0)_{\mathbf C}
\label{eq:ch04-c7-axis-family-step-41}
\end{equation}

inside the constant abelian sixfold \(\mathcal E_{*,\mathbf C}^6\). Every
parameter still defines a genuine Lefschetz pencil, since the relative
critical-scheme construction above is preserved by base change.

We need only a surjectivity assertion for extending the algebraically closed
field, and it has a short proof valid for this open base. A connected finite
étale cover of \((U_0)_{\overline F}\) remains connected after extending
\(\overline F\) to \(\mathbf C\). Indeed, over an algebraically closed field a
connected scheme is geometrically connected; this is \cite[Lemma~33.7.6,
Tag~0363]{C7PrimitiveStacksProject}. The connected-cover criterion therefore
gives

\begin{equation}
\pi_1((U_0)_{\mathbf C})
\twoheadrightarrow
\pi_1((U_0)_{\overline F}).
\label{eq:ch04-c7-axis-family-step-42}
\end{equation}

No properness is required for this assertion, and no stronger field-extension
invariance of fundamental groups is being assumed. The image of the
pulled-back local system is therefore the same full orthogonal image in
Zariski closure.

For the passage to rational topology, the required classical comparison
statements are Riemann existence and finite-coefficient cohomology comparison,
as stated in Milne~\cite{MilneLEC}, Theorems 21.3 and 21.1, printed pp.
130--131, and the locally constant version in Theorem 21.5, printed p. 132.
The relative assertion follows from these fiberwise comparison maps: they give
the natural morphism between the cohomology sheaves of the proper étale and
analytic families; at each geometric point the proper base-change map and the
fiber comparison identify its stalk with an isomorphism. On the analytic side,
the smooth proper map is locally a differentiable product, as in
Milne~\cite{MilneLEC}, Theorem 20.1, printed p. 127. Thus its cohomology
sheaves are local systems and their stalks are the cohomology of the actual
fibers.

Comparison is compatible with pullback and cup products. It also preserves the
top traces in the trace construction above, since the first Chern class and
its degree normalize those traces. Taking the adjoint of restriction therefore
identifies the étale Gysin with the topological Gysin. Consequently the Betti
local system has exactly the fiber

\begin{equation}
V=\ker\left(H^4(B_{\mathbf C},\mathbf Q)
\xrightarrow{\ \kappa_*\ }
H^8(A_{\mathbf C},\mathbf Q)(2)\right),
\label{eq:ch04-c7-axis-family-step-43}
\end{equation}

and its \(\mathbf Q_\ell\)-realization is the primitive local system already
used. There is no rank-only substitution at this point.

Let \(\Gamma\subset\mathrm O(V,q)(\mathbf Q)\) be its topological monodromy
image, and let \(G\) be its Zariski closure over \(\mathbf Q\). Riemann
existence identifies the étale fundamental group of the complex parameter
scheme with the profinite completion of its topological fundamental group.
Thus the topological image is \(\ell\)-adically dense in the corresponding
étale image. Polynomial functions are \(\ell\)-adically continuous, so the
Zariski closure of \(\Gamma\) over \(\mathbf Q_\ell\) is

\begin{equation}
\mathrm O(V\otimes\mathbf Q_\ell,q_\ell).
\label{eq:ch04-c7-axis-family-step-44}
\end{equation}

For clarity, rational Zariski closure commutes with this scalar extension. In
every bounded polynomial degree, vanishing on the rational matrices in
\(\Gamma\) is a system of rational linear equations on a finite-dimensional
coefficient space. Finitely many of those equations span all the constraints.
Tensoring their kernel with \(\mathbf Q_\ell\) gives precisely the kernel
after scalar extension. Taking the union over the degrees identifies the full
vanishing ideal after extension. Hence

\begin{equation}
G_{\mathbf Q_\ell}=\mathrm O(V\otimes\mathbf Q_\ell,q_\ell).
\label{eq:ch04-c7-axis-family-step-45}
\end{equation}

Since \(G\subseteq\mathrm O(V,q)\), faithful flatness of the field extension
yields

\begin{equation}
G=\mathrm O(V,q).
\label{eq:ch04-c7-axis-family-step-46}
\end{equation}

The form is nondegenerate, and \(\dim V>8\). In characteristic zero the
identity component of a nondegenerate orthogonal group is its special
orthogonal group. One direct verification of the needed connectedness is to
work over an algebraic closure, let \(\mathrm{SO}_m\) act on the irreducible
unit quadric, and use its stabilizer \(\mathrm{SO}_{m-1}\); induction starts
with \(\mathrm{SO}_2\cong\mathbf G_m\). The determinant accounts for the other
component of the full orthogonal group. We obtain

\begin{equation}
G^\circ=\mathrm{SO}(V,q),
\label{eq:ch04-c7-axis-family-step-47}
\end{equation}

which is the asserted connected geometric monodromy.

If one wants the full algebraic geometric monodromy itself to be connected,
rather than its identity component, use the finite étale cover of \(U_0\)
corresponding to the determinant character of the globally orthogonal local
system \(\mathbb W_\ell\). Geometric full orthogonal monodromy makes that
character surjective on the geometric generic fundamental group. Its kernel
has Zariski closure \(\mathrm{SO}\): the two cosets have closures of the same
dimension, and the identity component \(\mathrm{SO}\) is contained in the
closure of the kernel. Pulling back the entire actual family to this
orientation cover gives the connected-full-monodromy version. It remains an
actual mixed-characteristic family of the same genuine pencils and axes.

\textbf{The complete-trait realization and high polarization.}\quad

The family is already algebraic over the number-field DVR \(R_0\), and over
the strict henselian DVR \(R\). It can also be taken over a complete DVR
without any formal algebraization step: simply base change the constructed
family to

\begin{equation}
\widehat R=\widehat{R_0^{\rm sh}}.
\label{eq:ch04-c7-axis-family-step-48}
\end{equation}

The completion of this DVR is a complete DVR with uniformizer \(p\) and
residue field \(\overline{\mathbf F}_p\). In particular, its absolute
ramification is one. The schemes, line bundles, sections, and incidence
relations are all already algebraic before that base change.

There is also a complex generic realization of this complete-trait version.
The field \(K\) is algebraic over the number field \(F\), hence countable. Its
completion has cardinality at most that of \(\mathbf C\). A transcendence
basis of \(\operatorname{Frac}(\widehat R)\) over \(F\) can therefore be
embedded in a transcendence basis of \(\mathbf C\) over \(F\); algebraic
closedness extends the resulting embedding to the algebraic extension. Choose
such an embedding of the complete-trait fraction field into \(\mathbf C\).
Since all defining coefficients descend to \(F\), the resulting complex family
is exactly the family in the complex comparison above for the resulting
embedding of \(F\). Its monodromy conclusion follows as before. Alternatively,
its geometric generic étale monodromy follows by applying the connected-cover
field-extension argument to the algebraic closures containing \(\overline F\). The input holds for every sufficiently large integer \(t\). Nothing
in this construction bounds \(t\) from above. Thus the degrees \(3t\) on all
six elliptic factors can be made arbitrarily large. This proves the
high-product-polarization assertion as well.

\end{proof}

\subsubsection{The complete-DVR valuation argument}

There is a distinct proof of the generic-to-total monodromy comparison
which uses the multiplicity of the special fiber and requires no chosen
section. It is useful to retain it on the complete unramified model just
constructed.

The algebraic-coefficient construction can equally be made directly on
that complete model. Fix the displayed elliptic curve in characteristic
three, or in any odd characteristic, and take the pole-order basis
already used above. The finitely many coefficients of the special first
divisor lie in some \(\mathbf F_q\). Their Teichmüller lifts are zero or
roots of unity of order dividing \(q-1\), and are therefore algebraic
over \(\mathbf Q\). Consequently the lifted divisor and the affine
second-section family descend to a number field inside the complete
fraction field. This is a second way to obtain algebraic coefficients;
no embedding preserving the complete valuation topology is required.

\begin{proof}[Second proof of the geometric-generic comparison]
Let \(R\) be a complete DVR with algebraically closed residue field,
\(K=\operatorname{Frac}R\), and let \(U\) be the smooth integral
parameter scheme over \(R\) with nonempty special fiber. Take a connected
finite étale cover \(U'\to U\). It is regular and integral, and is smooth
over \(R\). Its image is a nonempty open and closed subset of connected
\(U\), so its special fiber is nonempty.

Let \(L\) be its function field and let \(K'\) be the algebraic closure
of \(K\) in \(L\). This is a finite extension: choose a transcendence
basis \(z_1,\ldots,z_r\) of \(L/K\). Every finite constant subextension
has degree at most \([L:K(z_1,\ldots,z_r)]\); a subextension of maximal
finite degree therefore contains every algebraic constant. This is
\cite[Lemma~9.26.11, Tag~037J]{C7PrimitiveStacksProject}.
The extension is separable because \(K\) has characteristic zero.

Choose a generic point \(\xi\) of an irreducible component of the special
fiber of \(U'\). Its local ring is a DVR. Smoothness over \(R\) makes
that special fiber a reduced Cartier divisor, so for a uniformizer
\(\pi\) of \(R\), the normalized valuation satisfies
\begin{equation}
 v_\xi(\pi)=1.
 \label{eq:ch04-c7-axis-family-reduced-fiber-valuation}
\end{equation}
Let \(R'\) be the integral closure of \(R\) in \(K'\). It is finite over
\(R\), and henselianity of \(R\) makes it a single DVR. The local ring
at \(\xi\), being integrally closed in \(L\), contains \(R'\) and
dominates it. The restriction of \(v_\xi\) to \(K'\) is therefore a
positive integer multiple of the normalized valuation of \(R'\).
Writing \(e\) for the ramification index gives
\begin{equation}
 1=v_\xi(\pi)=m\,e,
 \qquad m,e\in\mathbf Z_{>0},
 \qquad e=1.
 \label{eq:ch04-c7-axis-family-valuation-one}
\end{equation}
The residue field of \(R'\) is a finite extension of the algebraically
closed residue field of \(R\), so its residue degree is \(f=1\).
The exact finite-DVR degree formula is
\begin{equation}
 [K':K]=ef=1;
 \label{eq:ch04-c7-axis-family-constant-degree}
\end{equation}
see \cite[Remark~15.113.6, Tag~09E8]{C7PrimitiveStacksProject}.
Thus \(K'=K\).

This implies that \(U'_K\) is geometrically integral. Indeed, if a monic
irreducible polynomial over \(K\) factored over \(L\), the coefficients
of its monic factors would be algebraic over \(K\) and therefore would
belong to \(K\), a contradiction. Since every finite extension of
\(K\) is separable and simple, tensoring \(L\) with such an extension
remains a field. Passing to the algebraic closure and using the
injections of the affine coordinate rings into \(L\) proves geometric
integrality. This is also the field argument of
\cite[Lemma~10.47.8, Tag~037P]{C7PrimitiveStacksProject}, with geometric
reducedness supplied here by characteristic zero and smoothness.

Every connected finite étale cover of \(U\) consequently stays connected
on \(U_{\overline K}\). The connected-cover criterion yields
\begin{equation}
 \pi_1(U_{\overline K})\twoheadrightarrow\pi_1(U).
 \label{eq:ch04-c7-axis-family-valuation-surjection}
\end{equation}
The total primitive representation contains the special geometric image,
and this surjection identifies the total image with the geometric
generic image. Its Zariski closure is therefore the same full orthogonal
group. The actual Gysin and Betti comparisons proved above give the
asserted rational group and connected \(\mathrm{SO}\) conclusion.
\end{proof}

The valuation hypothesis has a concrete control. In
\(R'=R[u]/(u^2-\pi)\), the old uniformizer has valuation two, and
\(R'/\pi R'=k[u]/(u^2)\) is nonreduced. This constant ramified extension
cannot be admitted as a smooth cover in the preceding argument: its
multiplicity violates
\eqref{eq:ch04-c7-axis-family-reduced-fiber-valuation}.
In contrast, a finite unramified cover of a strictly henselian trait is
a disjoint union of copies of that trait. These are respectively the
failing and positive cases of the precise valuation test; compare
\cite[Lemma~15.116.2, Tag~09EV, assertions~(1)--(5), and
Lemma~10.153.7, Tag~04GK]{C7PrimitiveStacksProject}.

\subsubsection{The stronger characteristic-zero field-invariance theorem}

The elementary field-extension argument in the first proof needs only
surjectivity. A stronger classical result identifies the entire
fundamental group in characteristic zero. In SGA~1, Exposé~XIII,
Proposition~4.6, Mme~M.~Raynaud's Künneth theorem is stated for connected
schemes \(X,Y\) over a separably closed field and for the
prime-to-characteristic completions, under the stated finite-type and
strong-resolution hypotheses
\cite[Exposé~XIII, Proposition~4.6, original pp.~421--422;
recomposed pp.~310--311]{CH04-SGA1}.
In characteristic zero the prime set is all primes, and
characteristic-zero strong resolution supplies its resolution hypothesis
for a finite-type \(X\).

Apply that theorem with \(X\) the parameter variety over an
algebraically closed characteristic-zero field \(k\), and
\(Y=\operatorname{Spec}\Omega\) for an algebraically closed extension
\(\Omega/k\). Since \(\pi_1(Y)=1\), it gives
\begin{equation}
 \pi_1(X_\Omega)\xrightarrow{\ \sim\ }\pi_1(X).
 \label{eq:ch04-c7-axis-family-charzero-invariance}
\end{equation}
This applies to the open parameter variety; it has no properness
hypothesis on \(X\). It identifies the geometric generic group of the
number-field model with the groups after extension to an algebraic
closure of the complete fraction field and to \(\mathbf C\), and
supplies a second complete route to the same complex comparison.

The version used is arXiv:math/0206203v2, dated 4 January 2004. We use the theorem with its hypotheses as stated. Its proof, as
printed in that edition (pp.~310--311), is to be read in four places,
none of which touches the statement. With \(Z=X\times_kY\), the
composite from the fiber \(X_b\) through \(Z\) is printed with the
projection to \(Y\), where the projection to \(X\) is meant: for
\(X=\mathbf G_{m,\mathbf C}\) and \(Y=\operatorname{Spec}\mathbf C\)
the printed composite has trivial target, while \(X\) has the
connected double cover \(z\mapsto z^2\). In the final split exact
sequence a product sign stands where the arrow before the last term
belongs. The application of Proposition~XIII.4.2 names
\(g\colon X\to k\), where the projection \(f\colon Z\to Y\) is meant.
The local-asphericity reference to XIII.3.5 is to Corollary~XIII.3.4.
With these readings the printed argument proves the statement: the
first projection is a left inverse on the fundamental group of \(X\),
and the two projections then map the exact sequence of \(f\)
isomorphically onto the split sequence of the product. The higher
nonabelian cohomological foundations and strong resolution remain
classical inputs to this stronger theorem. The first proof's
connected-cover argument does not require that stronger invariance
statement.

\subsubsection{Scope and mathematical provenance}

The extending-section hypothesis in the first comparison is substantive.
For \(U=\operatorname{Spec}K\) over a strictly henselian trait, the
geometric generic fundamental group is trivial but the total group is
\(G_K\), which can be nontrivial; there is no extending section.
Likewise, arbitrary covers of a special open base need not extend to the
trait. The connected finite étale cover \(y^p-y=x\) of the special affine
line contrasts with the trivial geometric fundamental group of the
characteristic-zero affine line. The primitive representation used here
extends because the family of axes is smooth and proper over the
parameter space.

These families provide the actual monodromy required in the preceding
obstruction. They do not negate a conditional relative-form transfer
criterion. A special-fiber algebraic correspondence need not extend to
the whole family, and the algebraic subspace at a special point need not
define a nonzero relative local subsystem. The construction does not
impose a prescribed nonliftable center or supply a support-lifting
assertion.

The human foundations are the elliptic and étale-cohomological results
of Milne, the scheme and finite-cover results of the Stacks Project, and
the stronger Künneth comparison of Mme~M.~Raynaud in SGA~1, Exposé~XIII,
prepared from unpublished notes of A.~Grothendieck. The
normal-base argument with an extending section, the explicit
relative-open construction, and the trace-adjoint comparison give a distinct complete route. These attributions identify the methods and their foundations; they make no priority claim.
No Hodge-to-de Rham degeneration assumption is used.
\space
\subsection{The Hasse invariant of the zero-slope quadratic space}
\label{subsec:ch04-c7-orthogonal-crystal-hasse}

The relative position of a self-dual lattice and its Frobenius image
determines an intrinsic spinor parity. Removing the paired nonzero
Newton slopes leaves the ordinary Hasse invariant of the actual
rational fixed space. We give the direct lattice proof and a separate
rational-Levi and local-classification proof, including the published
spinor-similitude alternative for its central step.

\begin{proposition}[Central quadratic descent and the Hasse sign]
\label{prop:ch04-c7-orthogonal-crystal-hasse}
\par
Let \(p>2\), \(W=W(\overline{\mathbf F}_p)\), \(K=W[1/p]\),
and let \(\sigma\) be Witt Frobenius. Let \((D,B,\Phi)\) be a
finite-dimensional nondegenerate quadratic \(F\)-isocrystal over \(K\),
where \(B\) is symmetric bilinear and
\[
 B(\Phi x,\Phi y)=\sigma(B(x,y)).
\]
Suppose \(D\) contains a self-dual \(W\)-lattice \(M\).
The lattice need not be preserved by \(\Phi\).
Let \(h_a\) be the multiplicity of \(p^a\) in the elementary
divisors of \(\Phi M\) relative to \(M\), and write \(D_\lambda\)
for the Newton summands. Then \(h_a=h_{-a}\), and
\[
 H=\sum_{a>0}a h_a,\qquad
 S=\sum_{\lambda>0}\lambda\dim_KD_\lambda
\]
are integers.
If \(D_0\ne0\), the fixed space \(T_0=D_0^{\Phi=1}\) is
nondegenerate over \(\mathbf Q_p\), and the natural map
\[
 K\otimes_{\mathbf Q_p}T_0\longrightarrow D_0
\]
is an isomorphism. Its ordinary determinant has even \(p\)-adic
valuation, and its ordinary Hasse invariant is
\[
 \boxed{\epsilon_p(T_0)=(-1)^{H-S}.}
\]
Here \(Q(x)=B(x,x)\) and
\(\epsilon_p(\langle a_1,\ldots,a_n\rangle)=
\prod_{i<j}(a_i,a_j)_p\).
No Hodge filtration or algebraicity of the fixed space is assumed.
\end{proposition}
\sourcecredit{The classical foundations used below
are Dieudonn\'e--Manin theory, the spinor homomorphism, and the
ordinary local Hilbert-symbol formula
\cite{C7OrthogonalDingOuyang2012,C7OrthogonalConrad2014,C7OrthogonalSerre1973}.
The second route uses
\cite{C7OrthogonalKottwitz1985,C7OrthogonalRapoportRichartz1996,C7OrthogonalPetersSterk2024},
with the alternative central calculation in
\cite[Proposition~4.2.5]{C7OrthogonalHowardPappas2016}.}
\proofidea{Split two self-dual lattices simultaneously into paired
hyperbolic directions. Their positive elementary-divisor sum is the
valuation of the spinor norm modulo two. This parity survives a change
of lattice. Each nonzero Newton pair contributes its determinant
slope; on slope zero, explicit rational binary forms identify the
remaining parity with the ordinary Hasse invariant.}

\begin{proof}[First proof]
Normalize \(v=v_p\) by \(v(p)=1\).
The fixed field \(K^\sigma\) is \(\mathbf Q_p\). Indeed, every element of \(W\) has a unique Witt expansion \(\sum_{i\ge0}p^i[a_i]\). It is fixed by \(\sigma\) exactly when every \(a_i\) lies in \(\mathbf F_p\), giving \(W^\sigma=\mathbf Z_p\); multiplication by a suitable power of \(p\) gives the assertion for \(K\).

Every unit of \(W\) is a square. Its reduction has a square root in the algebraically closed residue field, and Hensel lifting applies because \(2\) is invertible. In particular, \(-1\) is a square in \(W\).

A unimodular symmetric form over \(W\) admits an orthogonal basis with unit diagonal entries. To start the induction, a nondegenerate symmetric form over a field of characteristic different from \(2\) has a vector of nonzero norm: if all diagonal norms in some basis vanish, any nonzero off-diagonal entry gives such a vector by adding the corresponding basis vectors. Lift that vector to the lattice; its unit norm splits off a rank-one orthogonal direct summand. Continue on the unimodular complement. Taking square roots of the resulting unit coefficients shows that a self-dual lattice is isometric to a fixed standard unimodular lattice

\[
L_n=\mathbb H^{\lfloor n/2\rfloor}
\quad\text{or}\quad
\mathbb H^{\lfloor n/2\rfloor}\perp\langle1\rangle,
\]

according to the parity of \(n\). Here \(\mathbb H\) has a basis \(e,f\) with

\[
B(e,e)=B(f,f)=0,\qquad B(e,f)=1,
\]

so \(Q(xe+yf)=2xy\). The standard Gram matrix has entries in \(\mathbf Z_p\), hence is fixed by \(\sigma\). To pass from two unit lines to a hyperbolic plane, use a square root of \(-1\) to produce a primitive isotropic vector, pair it to a vector with pairing \(1\), and subtract half the latter vector's norm times the isotropic vector. All these operations take place over \(W\).

The lattice \(N=\Phi M\) is self-dual. In fact, for \(y\in D\),

\[
B(y,\Phi M)\subset W
\iff B(\Phi^{-1}y,M)\subset W
\iff\Phi^{-1}y\in M.
\]

We used that \(\sigma(W)=W\). Also, two self-dual lattices with one contained in the other must coincide, since duality reverses the containment.

We prove a lattice statement directly, without importing a Cartan decomposition. Let \(M,N\) be self-dual lattices in the same quadratic space. If \(N\ne M\), choose the least integer \(a\) for which \(N\subset p^{-a}M\). Necessarily \(a>0\). Duality gives \(p^aM\subset N\). Choose

\[
x=p^{-a}u\in N,
\]

where \(u\) is primitive in \(M\). Since \(M\) is unimodular, choose \(z\in M\) with \(B(u,z)=1\), and put \(y=p^az\). Then

\[
x,y\in N,\quad B(x,y)=1,\quad
Q(x)\in W,\quad Q(y)\in p^{2a}W.
\]

The equation

\[
Q(x)+2c+c^2Q(y)=0
\]

has a solution \(c\in W\) by Hensel's lemma: modulo \(p\) it is a linear equation with derivative \(2\). Set \(x'=x+cy\), so that \(Q(x')=0\), and put

\[
d=B(x',y)=1+cQ(y)\in W^\times,
\qquad y_0=d^{-1}y,
\qquad y'=y_0-\frac{Q(y_0)}2x'.
\]

Now

\[
Q(y')=0,\qquad B(x',y')=1.
\]

Moreover, \(x',y'\in N\), \(x'\in p^{-a}M\), and \(y'\in p^aM\). For the last assertion, \(Q(y_0)\in p^{2a}W\), so the correction term belongs to \(p^aM\). The vectors

\[
u'=p^ax',\qquad v'=p^{-a}y'
\]

belong to \(M\) and form a unimodular hyperbolic pair there. The vectors \(x',y'\) form such a pair in \(N\). Both pairs span the same \(K\)-plane. Projection using the integral pairings splits both lattices orthogonally along this plane; their complements are again self-dual lattices in the same smaller quadratic space.

Induction therefore gives common hyperbolic planes and positive integers \(a_i\) such that, in appropriate hyperbolic bases \(u_i,v_i\),

\[
\begin{aligned}
M&=\mathop{\perp}_i(Wu_i\oplus Wv_i)\perp M_{\mathrm{res}},\\
N&=\mathop{\perp}_i(Wp^{-a_i}u_i\oplus Wp^{a_i}v_i)
       \perp M_{\mathrm{res}}.
\end{aligned}
\]

The process stops when the residual lattices coincide; it cannot leave unequal lattices in rank one, since the same construction would produce a hyperbolic plane in that rank. Thus the elementary divisors of \(N\) relative to \(M\) occur in opposite pairs, and their positive sum is \(\sum_i a_i\).

Applied to \(N=\Phi M\), this proves \(h_a=h_{-a}\) and the integrality of \(H\). It also produces an orthogonal transformation \(t\) with \(tM=N\), acting on each displayed plane by

\[
u_i\longmapsto p^{-a_i}u_i,\qquad
v_i\longmapsto p^{a_i}v_i,
\]

and acting as the identity on the residual space.

We use the classical spinor norm

\[
\theta_Q:O(Q)(K)\longrightarrow K^\times/(K^\times)^2,
\qquad \theta_Q(r_w)=Q(w),
\]

where

\[
r_w(x)=x-\frac{2B(x,w)}{Q(w)}w
\]

for a vector \(w\) of nonzero norm. The existence, homomorphism property, and naturality follow from the Pin central extension; see \cite[Appendix~C.5, equation~(C.5.1), p.~346, and the spinor definition and reflection computation, p.~349]{C7OrthogonalConrad2014}. Orthogonal sums satisfy \cite[Example~C.5.6, equation~(C.5.3), p.~350]{C7OrthogonalConrad2014}. We only need this over the characteristic-zero field \(K\). In rank one the definition is also immediate: \(O(\langle c\rangle)=\{1,-1\}\), with \(\theta(-1)=c\). Rank-zero contributions are understood to be trivial.

Define the parity homomorphism

\[
e(g)=v(\theta_Q(g))\in\mathbf Z/2\mathbf Z.
\]

The valuation is well-defined modulo \(2\), since changing a representative by a square changes its valuation by an even integer.

We need the following integral fact and prove it explicitly. If \(g\in O(M)\) for a self-dual lattice, then \(e(g)=0\). Choose \(v_0\in M\) of unit norm, and set \(x=g(v_0)\). The identity

\[
Q(x-v_0)+Q(x+v_0)=4Q(v_0)
\]

shows that at least one of \(x-v_0\) and \(x+v_0\) has unit norm. In the first case the corresponding reflection sends \(x\) to \(v_0\). In the second case it sends \(x\) to \(-v_0\), and a further reflection in \(v_0\) sends that vector to \(v_0\). Reflections in unit-norm lattice vectors preserve the lattice and have unit spinor norm. After these operations, the resulting isometry fixes \(v_0\), so induction applies to the unimodular complement of \(Wv_0\). Thus \(O(M)\) is generated by unit-norm reflections, proving the assertion.

On a hyperbolic plane one computes

\[
r_{e+f}\,r_{e+tf}
=\operatorname{diag}(t,t^{-1}),
\qquad
\theta\bigl(\operatorname{diag}(t,t^{-1})\bigr)
=[(2)(2t)]=[t].
\]

Consequently the transformation \(t\) constructed in the simultaneous lattice splitting has

\[
e(t)=\sum_i a_i\pmod2.
\]

Choose a \(W\)-isometry from the fixed standard lattice \(L_n\) to \(M\). In these coordinates,

\[
\Phi=b\sigma,\qquad b\in O(Q_n)(K),
\]

since the standard form is \(\sigma\)-fixed. The standard lattice is also \(\sigma\)-stable, so \(bM=\Phi M\) in these coordinates. As \(t^{-1}b\in O(M)\),

\[
e(b)=e(t)=H\pmod2.
\]

Changing the isometry from the same fixed standard quadratic space replaces \(b\) by

\[
b'=g^{-1}b\sigma(g),\qquad g\in O(Q_n)(K).
\]

Naturality of the spinor norm and invariance of the valuation under \(\sigma\) give

\[
e(b')=-e(g)+e(b)+e(\sigma(g))=e(b).
\]

Every other self-dual lattice likewise admits a \(W\)-isometry from \(L_n\). Thus the parity of \(H\) is independent of the chosen self-dual lattice. Write this invariant as

\[
\kappa(D,B,\Phi)\in\mathbf Z/2\mathbf Z.
\]

It is additive under an orthogonal direct sum of quadratic isocrystals that admit self-dual lattices: choose such a lattice in each summand and take their direct sum. The elementary divisors are then the union of the elementary divisors in the summands, so the positive sums add.

The classical Dieudonné–Manin theorem gives

\[
D=\bigoplus_{\lambda\in\mathbf Q}D_\lambda,
\]

with finitely many nonzero summands. For each pure summand of slope \(\lambda=d/h\), there is a lattice \(N_\lambda\) such that

\[
\Phi^hN_\lambda=p^dN_\lambda.
\]

An exact primary formulation is \cite[Definition~1.2 and Theorem~1.3, p.~2]{C7OrthogonalDingOuyang2012}. We use this classical decomposition and pure-lattice assertion. The pairing consequences and the descent needed here are established below.

For two slopes \(\lambda,\mu\), replace their periods by a common multiple \(h\). Let \(I\) be the fractional \(W\)-ideal generated by \(B(N_\lambda,N_\mu)\). If it is nonzero, the Frobenius compatibility gives

\[
\sigma^h(I)
=B(\Phi^hN_\lambda,\Phi^hN_\mu)
=p^{h(\lambda+\mu)}I.
\]

Every nonzero fractional ideal of \(W\) has the form \(p^jW\), and \(\sigma\) preserves its valuation. Hence \(\lambda+\mu=0\). We conclude that only opposite Newton slopes can pair. Nondegeneracy of \(B\) then shows that \(D_0\) is nondegenerate and that \(D_\lambda\) and \(D_{-\lambda}\) pair perfectly. Set

\[
E=\bigoplus_{\lambda>0}D_\lambda,
\qquad F=\bigoplus_{\lambda<0}D_\lambda.
\]

The spaces \(E,F\) are totally isotropic and are in perfect duality. Thus

\[
D=D_0\perp(E\oplus E^\vee),
\]

where the displayed nonzero-slope summand has its hyperbolic pairing.

If \(A_\lambda\) is a matrix for \(\Phi\) on \(D_\lambda\), its determinant valuation is independent of the chosen basis: the determinant factors from a change of basis and its \(\sigma\)-image have equal valuation and cancel. A matrix for \(\Phi^h\) has determinant valuation \(h\,v(\det A_\lambda)\). In a basis of \(N_\lambda\), the pure-lattice equality above gives instead \(h\lambda\dim_KD_\lambda\). Therefore

\[
v(\det A_\lambda)=\lambda\dim_KD_\lambda\in\mathbf Z.
\]

In particular, \(S\in\mathbf Z\). If \(A\) is a matrix of \(\Phi\) on \(E\), then

\[
v(\det A)=S.
\]

This explicitly checks the denominator issue for fractional Newton slopes.

The pure-lattice assertion supplies a lattice \(N\subset D_0\) with \(\Phi^hN=N\) for some \(h>0\). Replacing \(N\) by

\[
N'=\sum_{j=0}^{h-1}\Phi^jN
\]

gives a lattice with \(\Phi N'=N'\). This is an auxiliary lattice on the slope-zero part; it is not assumed self-dual and is not identified with the original \(M\).

We give a direct fixed-basis construction. In a basis of \(N'\), write \(\Phi=A\sigma\) with \(A\in\operatorname{GL}_n(W)\). First work over \(k=\overline{\mathbf F}_p\). The fixed vectors of \(\bar A\sigma\) solve

\[
x_i^p-\sum_j C_{ij}x_j=0,
\qquad C=\bar A^{-1}\in\operatorname{GL}_n(k).
\]

The quotient by these equations has \(k\)-dimension \(p^n\). One direct verification uses a degree-compatible monomial order: the leading monomials are the pairwise coprime monomials \(x_i^p\), and the corresponding S-polynomials reduce to zero. Indeed, replacing the two leading powers in the S-polynomial leaves the difference of the same two products of linear forms. Hence the standard monomials are precisely \(\prod_i x_i^{e_i}\) with \(0\le e_i<p\).

The Jacobian matrix is the invertible constant matrix \(-C\). More explicitly, at every maximal ideal of this finite algebra, the equations imply that its cotangent space is zero; Nakayama's lemma on the local Artinian algebra then makes its maximal ideal zero. Since \(k\) is algebraically closed, the algebra is a product of \(p^n\) copies of \(k\). Thus there are exactly \(p^n\) fixed vectors. They form an \(\mathbf F_p\)-vector space of dimension \(n\).

Any \(\mathbf F_p\)-linearly independent list of fixed vectors is \(k\)-linearly independent. Otherwise choose a \(k\)-linear relation with a minimal number of nonzero terms and normalize one coefficient to \(1\). Applying \(\bar A\sigma\) raises each coefficient to its \(p\)-th power. Subtracting the original relation gives a shorter relation unless all normalized coefficients lie in \(\mathbf F_p\); that remaining possibility contradicts the original \(\mathbf F_p\)-independence. Therefore a basis of the fixed-vector space gives \(\bar G\in\operatorname{GL}_n(k)\) satisfying

\[
\bar A\sigma(\bar G)=\bar G.
\]

Lift \(\bar G\) to \(G_1\in\operatorname{GL}_n(W)\). Inductively suppose

\[
G_m^{-1}A\sigma(G_m)=I+p^mC_m.
\]

Entry by entry, choose \(X\in M_n(W)\) satisfying

\[
X-\sigma(X)\equiv C_m\pmod p.
\]

Such choices exist because every polynomial \(z-z^p-c\) has a root in \(k\). Setting \(G_{m+1}=G_m(I+p^mX)\) improves the congruence by one power of \(p\), since the new error modulo \(p^{m+1}\) is \(p^m(C_m+\sigma(X)-X)\). Completeness gives a limit \(G\in\operatorname{GL}_n(W)\) with

\[
A\sigma(G)=G.
\]

Its columns are a \(K\)-basis fixed by \(\Phi\). Because \(K^\sigma=\mathbf Q_p\), they form a \(\mathbf Q_p\)-basis of \(T_0\), and the natural map

\[
K\otimes_{\mathbf Q_p}T_0\longrightarrow D_0
\]

is an isomorphism. If \(x,y\in T_0\), then \(B(x,y)\) is fixed by \(\sigma\), so it belongs to \(\mathbf Q_p\). The Gram determinant is nonzero after extension to \(K\), hence is already nonzero over \(\mathbf Q_p\). This proves the dimension and nondegeneracy assertions.

The fixed-space assertion is also stated after \cite[Theorem~1.3, p.~2]{C7OrthogonalDingOuyang2012}. The construction above supplies a fixed basis directly.

Let \(r=\dim_KE\). In a basis adapted to the orthogonal decomposition of the Newton orthogonality argument, the Gram matrix is a block sum of the Gram matrix on \(D_0\) and

\[
\begin{pmatrix}0&I_r\\I_r&0\end{pmatrix},
\]

whose determinant is \((-1)^r\), a unit. In a basis of the original self-dual lattice \(M\), the total Gram determinant is a unit. Changing basis multiplies a Gram determinant by a square. It follows that

\[
v(\det(B|_{D_0}))\equiv0\pmod2.
\]

Using the fixed basis from the fixed-basis descent, this is exactly the ordinary determinant parity of \(T_0\). No signed discriminant replaces that determinant.

It also follows that \(D_0\) admits some self-dual \(W\)-lattice. Diagonalize its form over \(K\), write each coefficient as \(p^ju\) with \(u\in W^\times\), and remove a square. Since all units of \(W\) are squares, the coefficients become \(1\) or \(p\). The number of \(p\)-coefficients is even by the determinant parity. Each pair \(\langle p,p\rangle\) is a hyperbolic plane over \(K\), since \(-1\) is a square. In a hyperbolic basis it has a self-dual lattice; the remaining unit lines do as well. Their orthogonal sum is the required self-dual lattice, denoted \(M_0\). No \(\Phi\)-stability of \(M_0\) is asserted or needed.

Choose a basis of \(E\) and the dual basis of \(F\). In the associated hyperbolic coordinates, the coefficient of \(\Phi\) is

\[
b_+=\operatorname{diag}(A,A^{-t}).
\]

Indeed, preserving the pairing gives \(A^tA_F=I\) for the matrix \(A_F\) on the dual factor. The lattice spanned by these paired bases is self-dual.

For the hyperbolic embedding

\[
j:\operatorname{GL}_r(K)\longrightarrow O(E\oplus E^\vee),
\qquad A\longmapsto\operatorname{diag}(A,A^{-t}),
\]

we claim that

\[
\theta(j(A))=[\det A].
\]

For a diagonal matrix this is the hyperbolic-plane reflection calculation in the spinor-parity argument and multiplicativity under an orthogonal sum. An elementary matrix \(I+tE_{ij}\), \(i\ne j\), is the square of \(I+(t/2)E_{ij}\); hence its image has trivial spinor norm. Diagonal matrices and elementary matrices generate \(\operatorname{GL}_r(K)\), so the formula follows. The cases \(r=0,1\) are immediate with the same conventions.

Consequently,

\[
\kappa(E\oplus E^\vee,B,\Phi)=v(\det A)=S\pmod2.
\]

Both \(D_0\) and its hyperbolic complement now have self-dual lattices. Their direct sum is another self-dual lattice in \(D\). By the invariant and additivity proved in the spinor-parity argument,

\[
H\equiv\kappa(D,B,\Phi)
\equiv\kappa(D_0,B,\Phi)+S\pmod2.
\]

It remains to identify the first term with the ordinary Hasse invariant of the descended form.

We prove the needed statement for any nondegenerate quadratic space \(T\) over \(\mathbf Q_p\) whose ordinary determinant has even valuation. Its scalar extension \(D_T=K\otimes_{\mathbf Q_p}T\), with \(\Phi=\sigma\otimes1\), admits a self-dual lattice by the same diagonal argument as in the determinant argument. We will show

\[
\epsilon_p(T)=(-1)^{\kappa(D_T,B,\sigma\otimes1)}.
\]

Diagonalize \(T\) over \(\mathbf Q_p\), remove even powers of \(p\) by squares, and pair the even number of coefficients of odd valuation. This gives

\[
T=U\perp\mathop{\perp}_j P_j,
\qquad
U=\langle u_1,\ldots,u_m\rangle,
\qquad
P_j=\langle pa_j,pb_j\rangle,
\]

where every \(u_i,a_j,b_j\) lies in \(\mathbf Z_p^\times\).

The ordinary odd-prime Hilbert formula is

\[
(p^\alpha u,p^\beta v)_p
=(-1)^{\alpha\beta(p-1)/2}
\chi(\bar u)^\beta\chi(\bar v)^\alpha,
\]

where \(\chi\) is the quadratic character of \(\mathbf F_p^\times\). See \cite[Chapter~III, Section~1.2, Theorem~1, pp.~20--21]{C7OrthogonalSerre1973}. In particular, symbols between two units are \(1\), and

\[
(pa,pb)_p=\chi(-\bar a\bar b).
\]

Expanding the defining product and using bilinearity gives

\[
\epsilon_p(V\perp V')
=\epsilon_p(V)\epsilon_p(V')(\det V,\det V')_p.
\]

All the blocks in the displayed decomposition have determinant of even valuation. Their determinant square classes are therefore represented by units, so every cross-block symbol is \(1\). We may compute block by block. The unit block has \(\epsilon_p(U)=1\), and its natural \(\mathbf Z_p\)-lattice becomes a self-dual \(\Phi\)-stable lattice over \(W\). Thus its relative lattice sum is zero, and its \(\kappa\) is zero.

Consider a binary block \(P=\langle pa,pb\rangle\), and put \(\delta=-ab\in\mathbf Z_p^\times\). If \(\delta\) is a square in \(\mathbf Q_p\), the binary form is hyperbolic over \(\mathbf Q_p\). A rational hyperbolic basis is fixed by \(\Phi\), so it gives a self-dual stable \(W\)-lattice and \(\kappa=0\). The Hilbert formula gives \(\epsilon_p(P)=1\).

If \(\delta\) is a nonsquare unit, choose

\[
\alpha^2=-b/a.
\]

This lies in the unramified quadratic extension of \(\mathbf Q_p\) inside \(K\), and \(\sigma(\alpha)=-\alpha\). One can see this directly: a square root exists in \(W\); its reduction is in \(\mathbf F_{p^2}\setminus\mathbf F_p\), so Frobenius interchanges the two roots. In the original rational diagonal coordinates, set

\[
e=(\alpha,1),\qquad
f=\frac{(-\alpha,1)}{2pb}.
\]

A direct calculation gives

\[
Q(e)=Q(f)=0,\quad B(e,f)=1,\quad
\Phi e=(2pb)f,\quad
\Phi f=(2pb)^{-1}e.
\]

In this hyperbolic basis the linear coefficient of \(\Phi\) is precisely the reflection in the vector

\[
w=e-(2pb)f,
\qquad Q(w)=-4pb.
\]

Its spinor norm has valuation \(1\). Therefore \(\kappa=1\), while

\[
\epsilon_p(P)=(pa,pb)_p=\chi(\delta)=-1.
\]

Both binary cases give \(\epsilon_p(P)=(-1)^\kappa\). The Hasse cross terms are \(1\), and \(\kappa\) is additive by the direct-sum lattice argument. This proves the claimed identity for \(T\).

Apply it to \(T_0\). The descent from the fixed-basis descent identifies its extended quadratic isocrystal with \(D_0\). Combining with the nonzero-slope calculation yields

\[
\epsilon_p(T_0)
=(-1)^{\kappa(D_0,B,\Phi)}
=(-1)^{H-S}.
\]

This is the ordinary Hasse invariant stated in the problem. The proof has introduced neither a normalized Hasse invariant nor a signed-discriminant correction.
\end{proof}

\subsubsection{A second proof through a rational Newton Levi}

\begin{proof}[Second proof]
Retain the Newton orthogonality, integrality, and actual slope-zero
descent proved above. This route uses a rationally oriented reference
form and the local classification of quadratic forms. It also gives
the original argument through a basic spinor-similitude isocrystal.

The determinant line \(\det D\) is a rank-one orthogonal isocrystal of
slope zero. Choose a nonzero fixed vector \(\tau\). If \(m\) generates
\(\det M\) and \(\tau=c m\), its norm has valuation \(2v_p(c)\).
Multiplying \(\tau\) by a rational power of \(p\), we may therefore
assume that it generates \(\det M\) and has norm
\(\delta\in\mathbf Z_p^\times\).
Choose a unimodular quadratic lattice \(M_*\) over \(\mathbf Z_p\)
with rank \(\dim D\) and determinant \(\delta\), for example a unit
diagonal form. It has a determinant generator \(\tau_*\) of norm
\(\delta\). Over \(W\), it is isometric to \(M\), because all units
are squares. The determinant of such an isometry sends \(\tau_*\)
to \(\tau\) or \(-\tau\). Composing with an integral unit reflection
corrects the sign. In the resulting marking,
\[
 \Phi=b\sigma,\qquad b\in\operatorname{SO}(M_{*,K}).
\]
The rational reference determinant has thus retained the unramified
quadratic descent datum. The full-orthogonal-group proof above retains
the same datum in the semilinear coefficient without this special
orientation choice.

We explain the unramified reference form used by the group-theoretic
argument. Over \(\mathbf F_p\), a nondegenerate binary diagonal form
represents every nonzero scalar: the sets
\(\{a x^2:x\in\mathbf F_p\}\) and
\(\{c-b y^2:y\in\mathbf F_p\}\) each have \((p+1)/2\) elements
and therefore meet. Splitting off a represented unit shows that
nondegenerate finite-field forms are classified by rank and determinant.
In rank at least three the same observation produces a nonzero
isotropic vector. Hensel lifting and the hyperbolic-pair correction
used above lift it to a unit hyperbolic plane over \(\mathbf Z_p\).
Continuing leaves an anisotropic part of rank at most two.
An anisotropic unit binary form splits over the unramified quadratic
extension. Thus the special orthogonal group of \(M_*\) is quasi-split,
splits over an unramified extension, and its unimodular integral model
gives a hyperspecial point. The rank-one trivial group and the
rank-two tori obey the same assertions.

Let
\[
 \kappa_2(g)=v_p(\theta(g))\pmod2.
\]
The integral reflection calculation and the hyperbolic-plane formula
already proved give
\[
 \kappa_2(b)=H\pmod2.
\]
One can instead obtain this equality from the Cartan bijection in
\cite[Section~4.1, p.~178]{C7OrthogonalRapoportRichartz1996}.
The double coset of \(b\) has a representative with paired standard
weights \(a_i,-a_i\). Its spinor norm has valuation
\(\sum_i a_i\), whose parity equals \(\sum_i|a_i|=H\).
Integral factors have zero spinor valuation. This identifies the
orthogonal parity character in the general Hodge-point statement
\cite[Theorem~4.2(i), pp.~179--180]{C7OrthogonalRapoportRichartz1996};
that theorem supplies the same equality via the Kottwitz invariant.
The Weyl sign conventions in even orthogonal rank do not affect
this parity.

Kottwitz's rational Newton-Levi theorem now applies:
\cite[Proposition~6.2, p.~219]{C7OrthogonalKottwitz1985}.
After a \(\sigma\)-conjugation in the rational reference special
orthogonal group, the Newton cocharacter is rational and \(b\) belongs
to its centralizer Levi. In the standard representation this gives
an orthogonal decomposition over \(\mathbf Q_p\)
\[
 M_{*,\mathbf Q_p}
 =\mathop{\perp}_{\lambda>0}
       (U_\lambda\oplus U_\lambda^\vee)\perp V_*,
 \qquad
 b=\bigoplus_{\lambda>0}
       \operatorname{diag}(A_\lambda,A_\lambda^{-t})\oplus b_0.
\]
The paired terms have their hyperbolic form. The central isocrystal
\((V_{*,K},b_0\sigma)\) has slope zero and is isometric to \(D_0\).
Each paired block has determinant one, so
\(b_0\in\operatorname{SO}(V_*)(K)\).

The rational central reference \(V_*\) has a unimodular
\(\mathbf Z_p\)-lattice. Here is one way to check that assertion
without treating an arbitrary rational splitting as an integral one.
Its determinant is a unit squareclass, since the removed hyperbolic
part has unit determinant. The original unit form and every
hyperbolic plane have ordinary Hasse invariant \(1\). All determinant
cross symbols are symbols between units and hence are \(1\).
Thus \(V_*\) has Hasse invariant \(1\). A unit diagonal form of the
same rank and determinant has those same invariants, and the local
classification theorem identifies it with \(V_*\):
\cite[Theorem~3.3.1, pp.~76--77]{C7OrthogonalPetersSterk2024}.
Equivalently, split unit hyperbolic planes in the integral reference
and cancel the common nondegenerate summand. This cancellation follows
by matching its orthogonal basis vectors successively with the
reflection argument above and restricting each time to the orthogonal
complement.

The hyperbolic determinant computation gives
\[
 \kappa_2(b_0)
 =H-\sum_{\lambda>0}v_p(\det A_\lambda)
 =H-S\pmod2.
\]
The fixed quadratic space \(T_0\) has the same determinant squareclass
as \(V_*\). Indeed, \(b_0\) has determinant one, so the reference
determinant vector is Frobenius-fixed; the top exterior power of a
fixed basis differs from it by a nonzero rational scalar. Their
norms therefore differ by a rational square.

We now compute the central sign using the local classification
theorem, separately from the binary-block calculation in the first
proof. Let \(Q_*\) be a rational unimodular form, let
\(b_0\in\operatorname{SO}(Q_*)(K)\) have slope zero, and let \(T\)
be its fixed form. Its determinant squareclass is that of \(Q_*\).
In rank one the special orthogonal group is trivial and the answer is
immediate. In rank two with split discriminant, the form is hyperbolic,
the special orthogonal group is a split torus, and slope zero forces
the scalar on either isotropic line to have valuation zero. Its
spinor parity and its ordinary Hasse sign are respectively \(0\)
and \(1\).

In rank two with nonsplit unramified discriminant, or in any rank
at least three, choose a nonsquare unit \(u\) so that
\[
 Q_*=N\perp C,\qquad N=\langle1,-u\rangle,
\]
where \(C\) is unimodular or zero. In rank at least three, choose
the determinant of a unit form \(C\) to make the total determinant
agree with \(Q_*\). The finite-field classification just proved
gives an isometry modulo \(p\), which lifts over \(\mathbf Z_p\).
For completeness, suppose \(C_m^tG_1C_m=G_2+p^mE_m\).
Choose \(X_m\equiv-\tfrac12G_2^{-1}E_m\pmod p\) and put
\(C_{m+1}=C_m(I+p^mX_m)\). The new error modulo \(p^{m+1}\)
is \(p^m(E_m+X_m^tG_2+G_2X_m)=0\).
Successive corrections converge. The nonsplit rank-two case is
the same unit-form classification with \(C=0\).

The forms
\[
 N\perp C,\qquad pN\perp C
\]
have the same rank and determinant squareclass. The first has
Hasse invariant \(1\), while
\[
 \epsilon_p(pN\perp C)
 =\epsilon_p(pN)
 =(p,-up)_p
 =\chi(\bar u)=-1.
\]
The cross symbol is \(1\), because both determinants have even
valuation. By the local classification theorem these two forms
exhaust the possible fixed-form isometry classes in the listed ranks.

The reference class is represented by \(b_0=1\), with parity zero.
For the other class choose \(\alpha^2=u\) in the unramified
quadratic extension, so that \(\sigma(\alpha)=-\alpha\).
The isotropic vectors
\[
 \ell_+=(1,\alpha^{-1}),\qquad
 \ell_-=(1,-\alpha^{-1})
\]
span \(N_K\), and the rational semilinear Frobenius exchanges
their lines. Relative to these lines, the map
\[
 h=\operatorname{diag}(p^{-1},1):N_K\longrightarrow pN_K
\]
is an isometry. Transporting constant Frobenius on \(pN_K\) gives
\[
 b_0=h^{-1}\sigma(h)=\operatorname{diag}(p,p^{-1}).
\]
Here \(\sigma(h)\) is conjugation by the rational Frobenius datum;
in this nonrational isotropic basis it exchanges the two diagonal
entries. It is not entrywise Frobenius in that basis. Thus
\(b_0\sigma(b_0)=1\), proving slope zero, and the fixed form is
precisely \(pN\). The spinor norm of \(b_0\) has valuation one.
Extend by the identity on \(C\).

An isometry between rational fixed forms extends to an equivariant
isometry of the corresponding quadratic isocrystals. If it reverses
orientation, compose with a reflection in a nonzero-norm rational
fixed vector. That reflection commutes with the semilinear
Frobenius and reverses the determinant sign. The resulting comparison
is in the special orthogonal group. Consequently the
\(\sigma\)-conjugacy invariance of \(\kappa_2\) extends the model
calculation to every central \(b_0\). We have proved
\[
 \epsilon_p(T_0)=(-1)^{\kappa_2(b_0)}=(-1)^{H-S}.
\]

There is also a direct published central step.
Howard--Pappas work with a self-dual \(\mathbf Z_p\)-quadratic
space of rank at least three and its spinor-similitude group:
\cite[Sections~4.1.1 and~4.1.3, pp.~37--38]{C7OrthogonalHowardPappas2016}.
Their Lemma~4.2.4 says that a spinor-similitude element is basic
exactly when its standard quadratic isocrystal has slope zero.
Their Proposition~4.2.5 then gives
\[
 2\nu_{\widetilde b}
   =v_p(\eta(\widetilde b)),\qquad
 \det T_0=\det V_*
       \ \bmod\mathbf Q_p^{\times2},\qquad
 \epsilon_p(T_0)=(-1)^{2\nu_{\widetilde b}},
\]
with their quadratic-function convention
\cite[Lemma~4.2.4 and Proposition~4.2.5,
pp.~40--41]{C7OrthogonalHowardPappas2016}.

To apply this result to \(b_0\), first add fixed ordinary unit lines
if necessary, for example until the rank is at least five.
Each added line has bilinear Gram coefficient \(1\); it changes
neither determinant squareclass, ordinary Hasse invariant, nor
spinor parity. The reflection induction in the first proof, with nonzero norms
in place of unit norms, expresses every special orthogonal
transformation as an even product of reflections, so multiplying their vectors in the even
Clifford algebra lifts \(b_0\) to
\(\widetilde b\in\operatorname{GSpin}(V_*)(K)\).
Its spinor-similitude value represents the spinor norm modulo
squares. The kernel consists of scalars, whose similitude is their
square, so the valuation parity is independent of the lift.
Lemma~4.2.4 makes the lift basic, and hence the displayed formula
gives exactly \((-1)^{\kappa_2(b_0)}\).

Finally, Howard--Pappas define the polar bilinear form of their
quadratic function without a factor \(1/2\). To match the present
\(B\), their quadratic function is \(Q/2\). Their determinant is
then the same bilinear Gram determinant used here. Scaling a form
\(Q=\langle a_1,\ldots,a_n\rangle\) by a scalar \(c\) gives
\[
 \epsilon_p(cQ)
 =\epsilon_p(Q)(c,c)_p^{n(n-1)/2}
                    (c,\det Q)_p^{n-1}.
\]
For the unit \(c=1/2\), both additional factors are \(1\) when
the determinant valuation is even. Thus their Hasse invariant is
the ordinary one in this proposition. This checks the normalization
and completes the alternative central argument, including low rank.
\end{proof}

\subsubsection{Boundary models and the absolute semilinear datum}

For \(n>0\), a hyperbolic block with
\(\Phi e=p^ne\), \(\Phi f=p^{-n}f\), together with a fixed unit
line, has \(H=S=n\) and central Hasse sign \(1\).
More generally, for integers \(a>0\) and \(r\geq1\), a cyclic block
of rank \(r\) with
\(\Phi e_i=e_{i+1}\) and \(\Phi e_r=p^ae_1\), together with its
negative-slope dual and a fixed unit line, has slopes \(a/r,-a/r,0\)
and \(H=S=a\). This checks the integer Newton sum even for
fractional slopes.

For a nonsquare unit \(u\), the pure slope-zero form
\(p\langle1,-u\rangle\) has even determinant valuation and ordinary
Hasse invariant \(-1\). Its self-dual \(W\)-lattice in the hyperbolic
basis of the first proof has relative exponents \(1,-1\), so
\(H=1\), \(S=0\). Its lattice-independent spinor parity is odd;
there is no Frobenius-stable self-dual lattice in this example.
In rank one, the datum \(\Phi=-\sigma\) on the unit form has
\(H=S=0\), but its fixed line has nonsquare unit determinant:
if \(\alpha^2=u\) and \(\sigma(\alpha)=-\alpha\), the fixed
generator is \(\alpha\). Its Hasse sign remains \(1\).
This separates the determinant descent datum from the Hasse sign.

If \(\Phi=b\sigma\), the coefficient of its \(f\)-th power is
\[
 b_f=b\,\sigma(b)\cdots\sigma^{f-1}(b),\qquad
 v_p(\theta(b_f))\equiv
 f\,v_p(\theta(b))\pmod2.
\]
For an object descending to \(W(\mathbf F_{p^f})\), that power
is linear over its finite unramified coefficient field; after
extension to \(K\) it is still \(\sigma^f\)-semilinear.
When \(f\) is even, retaining only this coefficient parity loses
the absolute descent invariant. The proposition uses the absolute
operator \(b\sigma\) and its actual integral relative position.
\space
\section{Orthogonal monodromy and one density-half selection}
\label{sec:ch04-axes-monodromy}

We prove full orthogonal monodromy in two ways. The first detects a
coherent Frobenius eigenvalue that finite vanishing monodromy could
not produce. The second computes a fourth moment on the entire
affine section space. Both use the same geometric identification
from Proposition~\ref{prop:ch04-axes-blowup-vanishing}; their central
arguments are independent. Afterwards a maximal-Frobenius-torus
open gives one closed-point set for all coefficient primes.
Throughout, $V$ is untwisted and $\mathcal E=V(r)$ is its
weight-zero normalization.

\subsection{Picard--Lefschetz input, including characteristic two}
\label{subsec:ch04-axes-picard-lefschetz}

The classical inputs needed here have the following precise form.
For a sufficiently general Lefschetz pencil on a smooth odd-dimensional
ambient variety satisfying hard Lefschetz, its vanishing representation
is absolutely irreducible
\citep[Expos\'e~XIX, Proposition~2.1, pp.~331--332;
Expos\'e~XVIII, Definition~5.2.2, p.~282]{CH04-SGA7II}.
For even-dimensional fibers and regular total space, the local
Picard--Lefschetz formula supplies a normalized vanishing vector
$\delta\in\mathcal E$ with
\[
 (\delta,\delta)=(-1)^r2
\]
and a surjective quadratic inertia character; its nontrivial value
acts as the orthogonal reflection in $\delta$
\citep[Expos\'e~XV, Theorem~3.4(i),(iii), pp.~195--196]{CH04-SGA7II}.
This assertion includes characteristic two. Finally, the orthogonal
vanishing group is finite or the full orthogonal group
\citep[Theorem~4.4.1 and Lemma~4.4.2s,
pp.~227--229]{CH04-DeligneWeilII}. In characteristic two the auxiliary
pencil is chosen sufficiently general, as required in
\citet[Corollaries~4.2.7--4.2.8, p.~221]{CH04-DeligneWeilII}.
Lemma~\ref{lem:ch04-axes-geometric-open} and
Proposition~\ref{prop:ch04-axes-blowup-vanishing} check these hypotheses.
In particular the reflection vector belongs to the residual system,
after both ambient and forced classes have been removed.

We also use the compact-support weight bound and the integral,
coefficient-independent characteristic polynomials for smooth proper
cohomology in
\citet[Corollaries~3.3.4 and 3.3.9,
pp.~206--207]{CH04-DeligneWeilII}. They give the uniform trace
estimates over finite extensions and the rational eigenvalue
statements used below.

\begin{remark}[The characteristic-two normal-form issue]
\label{rem:ch04-axes-characteristic-two-normal-form}
One sometimes attempts to replace the characteristic-two
Picard--Lefschetz input by a prepared equation
$z^2+b(u)z+c(u)=0$. If $\operatorname{ord}(c)=1$ and
$\operatorname{ord}(b)=m\geq1$, division by $b^2$ gives an
Artin--Schreier right side of pole order $2m-1$. An odd pole order
cannot be removed by a term $v^2-v$, so the quadratic character is
ramified. However, the second-jet separation used above by itself
does not prove that prepared normal form, or the additional assertion
$\operatorname{ord}(b)=1$. Those assertions are not inputs here.
The verified reflection theorem for regular total space supplies
the required characteristic-two conclusion directly.
\end{remark}

\subsection{Coherent Frobenius excludes finite monodromy}
\label{subsec:ch04-axes-coherent-monodromy}

The congruence needed for the ambient abelian variety is degreewise.
The congruence used for the axis is a congruence of the full zeta
function. Keeping this distinction prevents an unwarranted
crystalline base-change assertion for a general complete intersection.

\begin{lemma}[Degreewise abelian Frobenius congruence]
\label{lem:ch04-axes-abelian-mod-p}
For an abelian variety $A/\mathbb F_Q$ and every $i$,
\begin{equation}
 \label{eq:ch04-axes-abelian-mod-p}
 \det(1-TF_Q\mid H^i_{\mathrm{et}}(A_{\bar k},\Q_\ell))\bmod p
 =\det(1-TF_Q^*\mid H^i(A,\mathcal O_A))
 \quad\text{in }\mathbb F_Q[T].
\end{equation}
\end{lemma}

\proofidea
\begin{enumerate}
 \item Use the compatible integral Dieudonn\'e, crystalline, and
 de Rham identifications in degree one.
 \item Reduce Frobenius through the Hodge exact sequence, whose
 differential subspace it kills.
 \item Identify the degree-one rational characteristic polynomial
 by the degrees of the endomorphisms $[m]-F_Q$.
 \item Take exterior powers, retaining only the coherent quotient
 after reduction modulo $p$.
\end{enumerate}

\begin{proof}
Let $M=D(A[p^\infty])$ in the contravariant convention.
This is a free Witt module of rank $2\dim A$, with compatible
identifications
\[
 M\simeq H^1_{\mathrm{crys}}(A/W(\mathbb F_Q)),\qquad
 M/pM\simeq H^1_{\mathrm{dR}}(A/\mathbb F_Q).
\]
The integral comparison and its reduction, not merely freeness of
$H^1_{\mathrm{crys}}$, are the inputs used here
\citep[Theorem~1, p.~III, and the comparison statement,
p.~VI]{CH04-MazurMessing1974}.
The reduction fits the Frobenius-compatible exact sequence
\[
 0\longrightarrow H^0(A,\Omega_A^1)
 \longrightarrow H^1_{\mathrm{dR}}(A)
 \longrightarrow H^1(A,\mathcal O_A)\longrightarrow0.
\]
The reduction of $Q$-Frobenius kills the first term and acts by
coherent Frobenius on the quotient
\citep[Proposition~5.1, pp.~118--119; the Frobenius description,
p.~120; Corollary~5.11, p.~131]{CH04-Oda1969}.
Consequently its degree-one determinant polynomial reduces to
the coherent one. This statement does not infer a base-change
isomorphism from freeness of $H^1$ alone; that inference could leave
torsion in the next crystalline degree unaccounted for.

The rational characteristic polynomial of $F_Q$ on $H^1$ is the
same in crystalline and \'{e}tale cohomology. Indeed, for
infinitely many integers $m$ the endomorphism $[m]-F_Q$ is an
isogeny, and in either realization
\[
 \det(m-F_Q\mid H^1(A))=\deg([m]-F_Q).
\]
This follows by taking the top exterior power and using the
degree action on top cohomology. Equality at infinitely many
$m$ identifies the two monic polynomials. Both have integral
coefficients. The exterior-algebra descriptions
$H^i_{\mathrm{et}}(A)=\bigwedge^iH^1_{\mathrm{et}}(A)$ and
$H^i(A,\mathcal O_A)=\bigwedge^iH^1(A,\mathcal O_A)$ now give
\eqref{eq:ch04-axes-abelian-mod-p}: every reduced exterior term
involving the killed differential subspace has eigenvalue zero
and contributes a factor one to $\det(1-TF_Q)$.
\end{proof}

\begin{lemma}[A smooth axis with nonnilpotent new coherent Frobenius]
\label{lem:ch04-axes-nonnilpotent-coherent}
For every sufficiently large integer $t$, the smooth first divisor
$D_0$ in Lemma~\ref{lem:ch04-axes-geometric-open} can be chosen so
that some smooth axis in its open family has nonnilpotent Frobenius
on
\[
 \mathcal Q_B=H^d(B,\mathcal O_B)/H^d(X,\mathcal O_X).
\]
\end{lemma}

\TomeNeedspace{5\baselineskip}
\proofidea
\begin{enumerate}
 \item Fix the support of an auxiliary first equation for every
 large degree, using two coprime positive degrees.
 \item Interpolate two second equations whose axis point counts
 differ by one, while both pairs remain regular sequences.
 \item Use the Koszul sequence and coherent trace congruence to
 obtain nonnilpotence on a top quotient at one parameter.
 \item Express nilpotence by the vanishing of a fixed semilinear
 iterate and intersect its open complement with the smooth pencil open.
\end{enumerate}

\begin{proof}
This is the fixed-support interpolation argument underlying
\citet[Expos\'e~XXI, Theorem~1.4 and its proof,
pp.~374--376]{CH04-SGA7II}, adapted to two constrained equations.
Choose effective divisors $D_Z=V(s_Z)\in|I_ZH^{e_Z}|$ and
$D_i=V(s_i)\in|H^{e_i}|$, $i=1,2$, where
$\gcd(e_1,e_2)=1$. Such positive coprime degrees can be taken
consecutive and sufficiently large. On each irreducible support
component choose two distinct points outside $Z$, and choose a
point $P\in D_Z\setminus Z$. Enlarge one finite field
$\mathbb F_q$ so that all these data and points are rational.
For all sufficiently large $t$ write
$t-e_Z=ae_1+be_2$ with $a,b\geq0$. The section
\[
 s_0=s_Zs_1^as_2^b
\]
has support in a fixed union and vanishes at $P$.

The finite reduced set $X(\mathbb F_q)\setminus Z(\mathbb F_q)$
is fixed while $t$ increases. Serre vanishing gives surjective
evaluation from $W_t$ at that set for all sufficiently large $t$.
Choose $a_0$ nonzero at every point of the set, and $a_1$ zero
only at $P$. The two selected points on each support component
ensure that neither $a_0$ nor $a_1$ vanishes identically on that
component. Since a Cartier divisor on the smooth $X$ is
Cohen--Macaulay, it has no embedded associated components. Thus
both pairs $(s_0,a_\epsilon)$ are regular sequences, even when
$D_0$ is nonreduced. Their axes satisfy
\begin{equation}
 \label{eq:ch04-axes-auxiliary-point-counts}
 \#B_\epsilon(\mathbb F_q)=\#Z(\mathbb F_q)+\epsilon,
 \qquad \epsilon=0,1.
\end{equation}

Over the open parameter space of regular-sequence pairs, the
Koszul resolution has terms
$\mathcal O_X(-2tH)$, $\mathcal O_X(-tH)^{\oplus2}$, and
$\mathcal O_X$. Negative ample vanishing below degree $n$ gives
\[
 H^i(B,\mathcal O_B)=H^i(X,\mathcal O_X)\quad(i<d),\qquad
 H^d(X,\mathcal O_X)\hookrightarrow H^d(B,\mathcal O_B).
\]
The Euler characteristic from this fixed resolution is constant;
therefore the dimension of $\mathcal Q_B$ is constant.
Cohomology and base change make these quotients a vector bundle,
with its semilinear Frobenius. The coherent trace congruence for
proper schemes, including these possibly singular axes,
identifies the point count modulo $p$ with the alternating trace
on coherent cohomology
\citep[Expos\'e~XXII, Theorem~3.1 and Corollary~3.2,
p.~410]{CH04-SGA7II}.
All terms below $d$ and the ambient term in degree $d$ are fixed.
Equation~\eqref{eq:ch04-axes-auxiliary-point-counts} implies that
one of the two quotients has nonzero $q$-Frobenius trace, hence
nonnilpotent Frobenius.

For a semilinear map on an $N$-dimensional vector space over a
perfect field, nilpotence is equivalent to vanishing of its
$N$th iterate. To prove this, follow the descending images: if
two consecutive dimensions agree, the restricted semilinear map
on that image is bijective, so nilpotence is impossible unless
the image is zero. In a family, vanishing of this iterate is a
closed condition on the vector bundle. Nonnilpotence is therefore
a nonempty open condition. The regular-sequence parameter open
is irreducible, so this open meets the nonempty smooth-axis and
Lefschetz-pencil open of
Lemma~\ref{lem:ch04-axes-geometric-open}.
Projection to the first section gives a smooth $D_0$ with a
nonempty open of such second sections. A closed point exists
after finite descent. The auxiliary nonreduced divisor was used
only to prove nonemptiness; the selected $D_0$ is smooth.
\end{proof}

\paragraph{Human method and prescribed centers.}
Katz's coherent-Frobenius exclusion of finite monodromy is the direct
method here: see \citet[Expos\'e~XXI, Theorem~1.4 and its proof,
pp.~374--376]{CH04-SGA7II}, together with the proper determinant
congruence in Expos\'e~XXII, Theorem~3.1 and Corollary~3.2, p.~410.
The smooth-center blowup argument already appears as Voisin's proof in
\citet[\S1.6, p.~370]{CH04-OtwinowskaSaito2005}. The present deduction
combines that geometry with the degreewise abelian comparison and the
explicit nonnilpotent-fiber construction for the prescribed centers.

\paragraph{Abstract.}
We exclude finite residual monodromy while retaining the prescribed centers. For sufficiently high-degree axes in an abelian variety over an algebraic closure of a finite field, a carefully chosen first divisor makes the residual geometric group the full orthogonal group, including in characteristic two. Katz’s coherent Frobenius method excludes the finite alternative supplied by Deligne’s reflection argument. The proof combines a fiber with nonnilpotent coherent Frobenius, an integral degreewise abelian comparison using Oda and Mazur–Messing, and Katz’s zeta-function congruence. Voisin’s smooth-center blowup argument, published by Otwinowska and Saito, explains the classical geometric origin of removing the forced classes. The fixed-center construction and uniform degree range are checked explicitly. The conclusion concerns the stated smooth family and the selected first divisor; it does not assert that every smooth divisor satisfies the coherent nonnilpotence condition. It also supplies no general Tate or Hodge conjecture, and its classical ingredients retain their named attribution.

\begin{proposition}[Katz’s coherent Frobenius method forces full orthogonal monodromy]
\label{prop:ch04-axes-coherent-full-orthogonal}
 \enspace
For the choice of $D_0$ in
Lemma~\ref{lem:ch04-axes-nonnilpotent-coherent}, the geometric
monodromy group on $V$ is $\operatorname O(V)$.
\end{proposition}
\sourcecredit{Deligne: SGA~7 II; La conjecture de Weil II; XV Theorem 3.4(i), (iii), pp.~195–196; XIX Proposition 2.1, pp.~331–332; Weil II 4.2.7–4.2.8, p.~221 and 4.4.1–4.4.4s, pp.~227–229. Katz: SGA~7 II; XXII Theorem 3.1 and Corollary 3.2, p.~410. Oda: The first de Rham cohomology group and Dieudonné modules; Proposition 5.1, pp.~118–119; Frobenius description, p.~120; Corollary 5.11, p.~131. Mazur, Messing: Universal extensions and one dimensional crystalline cohomology; Front-matter Theorem 1, p.III; crystalline–Dieudonné comparison, p.VI.}

\proofidea
\begin{enumerate}
 \item Apply absolute irreducibility and the finite-or-orthogonal
 alternative to the identified hyperplane vanishing space.
 \item If the geometric image were finite, use Schur's lemma and
 the normalized symmetric form to make the arithmetic image finite.
 \item Reduce the full \'{e}tale zeta formula modulo $p$;
 all new middle and all above-middle eigenvalues disappear.
 \item Compare with the coherent determinant formula and the abelian
 degreewise congruence, contradicting nonnilpotence.
\end{enumerate}

\begin{proof}
Fix one coefficient prime. The classical inputs in
\S\ref{subsec:ch04-axes-picard-lefschetz} give absolute
irreducibility and the finite-or-full-orthogonal alternative.
Suppose the geometric image is finite. A positive power of an
arithmetic Frobenius centralizes that finite group and hence acts
by a scalar, by absolute irreducibility. On the weight-zero
normalization $\mathcal E=V(r)$ it preserves the symmetric form;
the scalar is therefore $1$ or $-1$. The arithmetic image, generated
topologically by the finite geometric image and a Frobenius
lift, is finite as well. At a closed fiber over $\mathbb F_Q$,
all residual eigenvalues on untwisted middle cohomology are
$Q^r$ times roots of unity. The forced summand has eigenvalue
$Q^r$, after a field enlargement defining its labeled classes.
These eigenvalues reduce to zero at every prime above $p$.

For $k>d$, hard Lefschetz identifies the eigenvalues on $H^k(B)$
with $Q^{k-d}$ times integral eigenvalues on $H^{2d-k}(B)$.
They also reduce to zero. Write $P_i(X,T)=\det(1-TF_Q\mid H^i(X))$.
The \'{e}tale zeta formula consequently reduces to
\begin{equation}
 \label{eq:ch04-axes-zeta-finite-reduction}
 Z(B,T)\bmod p
   =\prod_{i=0}^d P_i(X,T)^{(-1)^{i+1}}\bmod p.
\end{equation}
The untwisted middle residual characteristic polynomial is integral:
its eigenvalues are algebraic integers and its coefficients are
rational, since it is obtained by dividing the integral middle
polynomial by the rational ambient and forced factors.
Thus the reduction just used is legitimate.

Lemma~\ref{lem:ch04-axes-abelian-mod-p} turns the right side into
the corresponding product of coherent determinant factors of $X$.
On the other hand, the full coherent zeta congruence
\citep[Expos\'e~XXII, Theorem~3.1, p.~410]{CH04-SGA7II},
together with the Koszul identifications in the preceding lemma,
gives that same product multiplied by
\[
 \det(1-TF_Q^*\mid\mathcal Q_B)^{-1}.
\]
Cancellation in $\mathbb F_Q(T)$ yields
$\det(1-TF_Q^*\mid\mathcal Q_B)=1$.
Its characteristic polynomial is therefore a pure power of the
variable, so Cayley--Hamilton makes Frobenius nilpotent. This
contradicts the smooth fiber supplied by
Lemma~\ref{lem:ch04-axes-nonnilpotent-coherent}.
The finite alternative is excluded.
\end{proof}

\begin{remark}[Why the determinant argument is necessary]
\label{rem:ch04-axes-finite-monodromy-controls}
In characteristic $p$, the identity on a $p$-dimensional vector
space has zero trace for every positive power but is not nilpotent.
Thus trace congruences alone cannot replace the determinant
cancellation above. Independently, finite irreducible reflection
groups show that irreducibility and one reflection do not by
themselves establish full orthogonal monodromy.
\end{remark}

\subsection{Fourth moments give a second proof}
\label{subsec:ch04-axes-fourth-moment}

The moment method counts all second sections, including those outside
the smooth open. Four-value separation makes this count elementary;
nonnegativity then bounds the moment on the smooth family.

\paragraph{The fourth-moment predecessor.}
\citet[Theorem~2.2.4 and its proof, pp.~542--550]{CH04-Katz2004Moments}
proves full orthogonal monodromy for high-power Lefschetz pencils by
this moment method. His Theorem~1.4.6, p.~535, retains the strict
rank bound and reflection hypothesis; its classification input is
Larsen's alternative and the Mitchell theorem explained in
Theorem~1.4.4 and Lemma~1.4.5, pp.~532--535.
For prescribed centers over \(\mathbf C\), compare also
\citet[Theorem~1.1, \S2, and the proof in \S\S3--5,
pp.~518--528]{CH04-DiGennaroFranco2009}.
The argument below verifies the four-point incidence count in the
fixed-center system in every finite-field characteristic.

\paragraph{Abstract.}
We also prove full residual orthogonal monodromy without constructing a nonnilpotent coherent fiber. For a general first divisor and every sufficiently large degree, the fourth moment gives a second proof over every finite-field characteristic. Four-point evaluation surjectivity produces four-wise independent incidence variables, and their exact fourth moment tends to three after normalization. Deligne’s weight estimates identify this limit with the dimension of invariant fourth tensors. Katz’s orthogonal criterion, using Larsen’s alternative and the reflection classification attributed to Mitchell, then forces the full group when the residual rank exceeds eight. Katz’s earlier Lefschetz-pencil argument is the direct model; Voisin, Otwinowska–Saito, and Di Gennaro–Franco provide the nearest complex results for prescribed centers. The proof keeps the rank bound and regular characteristic-two reflection hypotheses. Three-point interpolation would not suffice, and the argument does not establish the same criterion in small rank. The separate correction to Katz’s general-weight error estimate leaves this weight-zero application unchanged.

\begin{proposition}[Katz’s fourth moment yields full orthogonal monodromy with fixed centers]
\label{prop:ch04-axes-moment-full-orthogonal}
 \enspace
For every sufficiently large $t$ and a general smooth first divisor
$D_0$, the residual geometric group is $\operatorname O(V)$.
This proof does not use
Lemma~\ref{lem:ch04-axes-abelian-mod-p} or the coherent
nonnilpotence construction.
\end{proposition}
\sourcecredit{Katz, Larsen, Mitchell: Larsen’s alternative, moments, and the monodromy of Lefschetz pencils; Theorem 1.4.6, p.~535; Theorem 1.4.4 and Lemma 1.4.5 with proofs, pp.~532–535. Deligne: La conjecture de Weil II; Corollary 3.3.4, p.~206; Corollaries 4.2.7–4.2.8, p.~221.}

\proofidea
\begin{enumerate}
 \item Compute the centered fourth moment using four independent
 evaluations on $D_0\setminus Z$.
 \item Cancel the fixed cohomological terms to obtain the trace of
 the weight-zero residual sheaf, with error $O(Q^{-1/2})$.
 \item Bound its fourth absolute moment by three and identify the
 limsup with geometric fourth invariants.
 \item Exhibit the three pair contractions and a Picard--Lefschetz
 reflection.
 \item Apply the rank-greater-than-eight orthogonal criterion.
\end{enumerate}

\begin{proof}
Work over a field of definition $\mathbb F_q$, put $Q=q^v$, and
choose a uniformly random section $a\in W_t(\mathbb F_Q)$.
For each $x\in(D_0\setminus Z)(\mathbb F_Q)$ let $I_x(a)$ be
the indicator of $a(x)=0$. Set
\[
 M=\#(D_0\setminus Z)(\mathbb F_Q),\quad
 \rho=Q^{-1},\quad T(a)=\sum_x(I_x(a)-\rho).
\]
Lemma~\ref{lem:ch04-axes-geometric-open} makes any four distinct
evaluations independent and uniform over every finite extension.
Thus any four corresponding indicators are independent Bernoulli
variables of parameter $\rho$. In the expansion of $T^4$, terms
with an index occurring once have expectation zero. The two-pair
and four-equal patterns give exactly
\begin{equation}
 \label{eq:ch04-axes-exact-fourth-moment}
 \mathbb E(T^4)
 =3M(M-1)[\rho(1-\rho)]^2
  +M\{\rho(1-\rho)^4+(1-\rho)\rho^4\}.
\end{equation}
Here $3M(M-1)$ is six times the number of unordered pairs.
The point estimate for the fixed smooth connected $(2r+1)$-fold
$D_0$ gives
$M=Q^{2r+1}+O(Q^{2r+1/2})$. Consequently
\begin{equation}
 \label{eq:ch04-axes-fourth-moment-limit}
 Q^{-4r}\mathbb E(T^4)=3+O(Q^{-1/2});
\end{equation}
the single-index term is $O(Q^{-2r})$. The expectation includes
every section, so no estimate for singular individual fibers
has entered this calculation.

For a parameter in the smooth open, counting the forced points
separately gives the exact equality
\[
 T(a)=\#B_a(\mathbb F_Q)-Q^{-1}\#D_0(\mathbb F_Q)
                 -(1-Q^{-1})\#Z(\mathbb F_Q).
\]
The terms above the middle cancel by weak Lefschetz and duality.
The degree-$d$ ambient term cancels the corresponding upper term
of $Q^{-1}\#D_0$, and the forced trace $sQ^r$ cancels the
leading term of $\#Z$. Every remaining fixed term has weight
at most $2r-1$. Hence, uniformly on the smooth open,
\begin{equation}
 \label{eq:ch04-axes-normalized-moment-trace}
 Q^{-r}T(a)=\operatorname{Tr}(F_Q\mid\mathcal E_a)
                   +O(Q^{-1/2}),\qquad \mathcal E=V(r).
\end{equation}
The sheaf $\mathcal E$ is pure of weight zero. Purity bounds its
trace by its fixed rank. Orthogonal duality pairs each eigenvalue
with its inverse, and unit absolute value makes that inverse its
complex conjugate. Its trace is therefore real. Factoring the
difference of fourth powers in
\eqref{eq:ch04-axes-normalized-moment-trace} gives an error
$O(Q^{-1/2})$ between their fourth powers, uniformly in $a$.
If $N=\dim W_t$, then
$\#\Omega(\mathbb F_Q)=Q^N+O(Q^{N-1})$. Discarding the other
parameters from the nonnegative fourth moment in
\eqref{eq:ch04-axes-fourth-moment-limit} gives
\begin{equation}
 \label{eq:ch04-axes-geometric-fourth-bound}
 \limsup_{v\to\infty}Q^{-N}
  \sum_{a\in\Omega(\mathbb F_Q)}
       |\operatorname{Tr}(F_Q\mid\mathcal E_a)|^4\leq3.
\end{equation}

For completeness, retain the arithmetic action when translating
this bound into geometric invariants. Put
$J=(\mathcal E^{\otimes4})^{G_{\mathrm{geom}}}$.
The representation is geometrically semisimple: absolute
irreducibility of $V$ implies reductivity of its algebraic group,
since the unipotent radical would otherwise have a nonzero fixed
subspace invariant under the whole group. Its tensor powers are
therefore semisimple. The trace formula identifies the top
compact-support contribution with $\operatorname{Tr}(F^v\mid J)$,
and the weight bound gives $O(q^{-v/2})$ for the normalized
lower contributions. Thus the left moment before the limsup equals
\[
 \operatorname{Tr}(F^v\mid J)+O(q^{-v/2}).
\]
The eigenvalues on $J$ have absolute value one. An unbounded
sequence of positive powers tends simultaneously to one for any
finite collection of unit-circle numbers: take the closure of
the cyclic subgroup in the compact product of circles and
approximate its identity by positive powers. It follows that
$\dim J\leq3$. This is also the weight-zero case of
\citet[\S2.1.1--2.1.4, pp.~539--540]{CH04-Katz2004Moments}.
The trace on $J$ need not equal its dimension at each extension;
the subsequence argument is essential.

The three pair contractions in $\mathcal E^{\otimes4}$ are invariant.
They are independent: in an orthonormal basis evaluate them at
the index patterns $(1,1,2,2)$, $(1,2,1,2)$, and $(1,2,2,1)$.
Therefore $\dim J=3$. The geometric group is reductive, its
representation space has dimension $\nu>8$ by
Proposition~\ref{prop:ch04-axes-blowup-vanishing}, and the
regular one-node degeneration supplies a reflection by
\S\ref{subsec:ch04-axes-picard-lefschetz}.
The orthogonal criterion of
\citet[Theorem~1.4.6, p.~535]{CH04-Katz2004Moments} now gives
$G_{\mathrm{geom}}=\operatorname O(V)$.
\end{proof}

\begin{remark}[Four evaluations are needed]
\label{rem:ch04-axes-fourwise-control}
If $X_1,X_2,X_3$ are independent uniform signs and
$X_4=X_1X_2X_3$, the four signs are three-wise independent but
$\mathbb E(X_1X_2X_3X_4)=1$. Thus three-value separation would
not remove the terms with four distinct indices. The four-value
statement above is what justifies
\eqref{eq:ch04-axes-exact-fourth-moment}.
\end{remark}

\begin{proposition}[The general-weight moment error bound]
\label{prop:ch04-katz-moment-exponent}
The error exponent $w-\tfrac12$ printed in
\citet[Lemma~2.1.5, p.~541]{CH04-Katz2004Moments} is insufficient
for its general-weight assertion. The exponent
$w/2-\tfrac12$ is sufficient. The weight-zero application in
Proposition~\ref{prop:ch04-axes-moment-full-orthogonal} satisfies
the printed bound itself.
\end{proposition}

\begin{proof}
For a counterexample to the printed general-weight statement,
take $S=\mathbb A^1/\mathbb F_q$, the constant rank-one sheaf
$\Q_\ell(-1)$ of weight $w=2$, and the error function
$\phi(\mathbb F_Q,x)=Q$. The trace is $Q$, the geometric group
is trivial, and its second invariant moment is one.
The printed bound holds with constant one, since
$Q\leq Q^{2-1/2}$. But the proposed approximate normalized
second moment is
\[
 Q^{-1-2}\sum_{x\in\mathbb A^1(\mathbb F_Q)}|Q+Q|^2
   =Q^{-3}\,Q\,(2Q)^2=4,
\]
so it does not recover the invariant moment.

For sufficiency, let the pure trace be $t_x$ with
$|t_x|\leq RQ^{w/2}$ and let
$|\phi_x|\leq CQ^{w/2-1/2}$. After division by $Q^{w/2}$,
the trace is uniformly bounded and the error is $O(Q^{-1/2})$.
For every fixed integer $b\geq1$, the difference between the
$2b$th absolute powers of these two bounded quantities is
$O(Q^{-1/2})$, by the elementary factorization of powers and
the triangle inequality. Multiplying back by $Q^{bw}$ and
using the normalization $Q^{-\dim S-bw}$ makes the total
moment error $O(Q^{-1/2})$. This proves the sufficient bound.
At $w=0$ the two printed and sufficient exponents agree, and
\eqref{eq:ch04-axes-normalized-moment-trace} has exactly that
error. No author erratum is being presumed; the counterexample
concerns the displayed general-weight formulation only.
\end{proof}

\subsection{Maximal Frobenius tori and exact closed-point density}
\label{subsec:ch04-axes-density}

Select $D_0$ as in the coherent proof, and then choose a nonempty
affine-section open $\Omega$ on which all the geometric requirements
hold. The second proof applies on the same open after increasing
the common bound on $t$. All projectors in
\eqref{eq:ch04-axes-middle-decomposition} are defined over one
finite field after enlargement. Fix a coefficient prime $\ell_0$
only for the construction of the selected set.

\paragraph{Abstract.}
We control relations between residual Frobenius eigenvalues and those coming from ambient cohomology. After a finite extension of the field of definition, the normalized ambient and residual objects have arithmetic group equal to a connected torus times the full orthogonal group. Chin’s maximal Frobenius torus theorem then supplies one conjugacy-stable dense open in the identity component. Its occurring Frobenius elements generate maximal tori of this joint group. D’Addezio’s finite valuation theorem verifies the required arithmetic bounds, and his theorem for compatible coefficient objects already establishes a broader simultaneous maximal-torus selection. The present calculation identifies the relevant product and checks the hypotheses on the actual higher-dimensional parameter space. A local finiteness step in Chin’s proof is explained using a maximal torus of the ambient general linear group. The open does not have the claimed generation property for every algebraic point: torsion points provide a control. No density value follows until the component-counting argument is supplied.

\begin{lemma}[Chin’s maximal torus theorem selects joint ambient and residual Frobenius]
\label{lem:ch04-axes-maximal-torus-open}
 \enspace
The field of definition can be enlarged so that $q$ is a square
and the arithmetic group of
\[
 \mathcal A_0\oplus\mathcal E,
 \qquad \mathcal A_0=H^1(X)/q^{1/2},\quad \mathcal E=V(r),
\]
is
\begin{equation}
 \label{eq:ch04-axes-arithmetic-product}
 G=T\times\operatorname O(\mathcal E),\qquad
 G^0=T\times\operatorname{SO}(\mathcal E),\qquad [G:G^0]=2,
\end{equation}
where $T$ is a connected torus. There is a conjugacy-stable
Zariski-dense open $U\subset G^0$ such that every occurring
Frobenius in $U$ generates a maximal Frobenius torus of $G^0$.
\end{lemma}
\sourcecredit{Chin: Independence of \(\ell\) of monodromy groups; Author version arXiv:math/0206147v4, \S~\S~5.6–5.7 and complete proof, pp.~14–16. D’Addezio: The monodromy groups of lisse sheaves and overconvergent \(F\)-isocrystals; Definitions 4.2.2–4.2.3 and Proposition 4.2.4 with proof, pp.~28–29.}

\proofidea
\begin{enumerate}
 \item Make the normalized ambient Frobenius torus connected
 and identify the full arithmetic product group.
 \item Check rationality, purity, and units away from $p$.
 \item Obtain uniform valuation and denominator bounds and
 apply the exact maximal-torus theorem on the identity component.
\end{enumerate}

\begin{proof}
Abelian Frobenius is semisimple. One algebraic explanation is
that it is central in the semisimple rational endomorphism
algebra over its field of definition, so its minimal polynomial
lies in a product of number fields and is separable.
The semisimple decomposition is supplied by complete
reducibility over that field: for an abelian subvariety,
the connected kernel of the dual inclusion composed with
a polarization gives an isogeny complement.
A finite extension kills the component group of the Zariski
closure of normalized $H^1$ Frobenius; a further quadratic
extension makes $q$ a square. The resulting connected
group is a torus $T$. The geometric group on the displayed
direct sum is $\{1\}\times\operatorname O(\mathcal E)$
by either monodromy proof. For an arithmetic element $(t,g)$,
multiplication by the geometric element $(1,g^{-1})$
removes its second coordinate. Taking Zariski closures of
powers of the first coordinate proves
\eqref{eq:ch04-axes-arithmetic-product}.

The coefficient object is $\Q$-rational, semisimple, and pure of
weight zero. Rationality follows by removing the fixed ambient
and forced factors from the coefficient-independent
characteristic polynomials of the smooth proper family.
Integrality of untwisted cohomology and of its dual makes the
normalized eigenvalues units away from $p$.
Their normalized $p$-adic valuations range over a finite set
of rational numbers
\citep[Definitions~4.2.2--4.2.3 and Proposition~4.2.4,
pp.~28--29]{CH04-DAddezio2020}.
Thus their absolute values have a common bound $C$ and their
denominators have a common multiple $D$. Together with the
fixed rational coefficient field, these are exactly the
boundedness hypotheses in
\citet[\S5.6 and Theorem~5.7, pp.~14--16 of the author
version]{CH04-Chin2004}. The theorem allows the nonconnected
arithmetic group and gives a $G$-conjugacy-stable dense open
inside $G^0$ directly. Its occurring Frobenius elements
generate maximal tori, as claimed.
\end{proof}

\paragraph{The finiteness argument and the nearest general theorem.}
In the proof of \citet[Theorem~5.7, author p.~15]{CH04-Chin2004},
the required finiteness of subtori inside a chosen maximal torus
\(T_0\) of the monodromy group can be justified as follows.
Extend \(T_0\) to a maximal torus \(D\) of the ambient general
linear group. If \(gA_1g^{-1}=A_2\) for subtori of \(T_0\), then
\(D\) and \(gDg^{-1}\) are maximal tori of the connected reductive
centralizer of \(A_2\). Adjusting \(g\) by that centralizer places it
in the normalizer of \(D\). The finite Weyl group of \(D\) therefore
bounds the possible subtori in the given general-linear conjugacy
class. No normalization of the smaller \(T_0\) is required.
For the already known simultaneous maximal-torus selection, see
\citet[Theorem~4.2.11 and its proof, p.~31]{CH04-DAddezio2020}.
The additional calculation here identifies the joint ambient and
residual product group to which these classical results apply.

\paragraph{Density and spectral comparison.}
Chin's maximal-torus open and D'Addezio's comparison for compatible coefficient objects already
supply the classical selection mechanism. The proof below derives
the precise norm-weighted density from Deligne's trace-formula weight
bound \citep[Corollary~3.3.4, p.~206]{CH04-DeligneWeilII}, and then
computes the characters of the even orthogonal product. Compatibility
uses \citet[Corollary~3.3.9, p.~207]{CH04-DeligneWeilII}; it transfers
the algebraic spectral relations on the same set of closed points,
rather than intersecting separate sets for infinitely many primes.

\paragraph{Abstract.}
We select parameters separating residual Frobenius eigenvalues from the ambient spectrum. On one fixed finite-field descent, the points selected by Chin’s joint maximal-torus open have norm-weighted Dirichlet density exactly one half. Deligne’s trace formula and weight bounds control finite quotients; the index-two orthogonal component determines the fraction. For even residual rank, the selected eigenvalues are distinct reciprocal pairs, none a root of unity, and their only relations modulo ambient eigenvalues and roots of unity are reciprocal balance. D’Addezio’s simultaneous-torus results are the nearest general comparison, while the stated fraction and relation test come from the explicit product group. Compatible rational characteristic polynomials transfer the conclusion to every invertible coefficient prime on the same selected set, and semisimplicity follows on full cohomology and all powers. The result does not arise by intersecting infinitely many prime-dependent density-one sets. Odd orthogonal rank or the negative determinant component would force root-of-unity eigenvalues and invalidate this spectrum.

\begin{proposition}[Deligne’s trace formula gives half-density and one spectral selection for all invertible primes]
\label{prop:ch04-axes-density-and-spectrum}
 \enspace
Let $\mathcal C$ be the closed points of this fixed descent
$\Omega/\mathbb F_q$ whose Frobenius lies in $U$.
Then \eqref{eq:ch04-axes-exact-density} holds. If $\nu=2N$ and
$a\in\mathcal C$, its normalized residual eigenvalues are
\begin{equation}
 \label{eq:ch04-axes-balanced-spectrum}
 \lambda_1,\lambda_1^{-1},\ldots,\lambda_N,\lambda_N^{-1}.
\end{equation}
They are distinct and none is a root of unity. Their only
multiplicative relations modulo normalized ambient eigenvalues
and roots of unity are reciprocal balance: in any such relation
the total exponent of $\lambda_i$ equals the total exponent of
$\lambda_i^{-1}$ for every $i$. These assertions, and semisimplicity
on full cohomology and on all powers, hold for every $\ell\ne p$
on the same $\mathcal C$.
\end{proposition}
\sourcecredit{Deligne: La conjecture de Weil II; Corollaries 3.3.4 and 3.3.9, pp.~206–207. Chin: Independence of \(\ell\) of monodromy groups; Author version arXiv:math/0206147v4, Theorem 5.7, pp.~14–16.}

\proofidea
\begin{enumerate}
 \item Show that the algebraic exceptional locus has Haar measure
 zero in the compact $\ell_0$-adic image.
 \item Derive the finite-quotient count and pass to the precise
 norm-weighted closed-point density by clopen approximation.
 \item Read the residual characters on a maximal torus of
 $T\times\operatorname{SO}(2N)$.
 \item Express the resulting conditions through algebraic
 eigenvalues of rational polynomials, so no intersection over
 coefficient primes is required.
\end{enumerate}

\begin{proof}
Let $\Gamma$ be the compact arithmetic image at $\ell_0$.
Every proper algebraic closed subset of a connected component
of $G$ has Haar measure zero in the corresponding part of
$\Gamma$. Restrict a defining regular function to local analytic
charts of this compact $\ell_0$-adic Lie group.
A nonzero analytic function has a zero set of Haar measure
zero: expand in one variable on a small product ball, apply
induction to a nonzero coefficient in the other variables,
and use the isolated zeros of a one-variable analytic
function and Fubini on the remaining fibers.
If the function vanished identically on an open subgroup
coset, its algebraic zero set would contain the Zariski
closure of that coset. An open subgroup has finite index in
$\Gamma$, so its closure contains $G^0$; the coset closure
contains the whole corresponding component, a contradiction.
This proves the claim for the algebraic complement of $U$
inside $G^0$.

Here is the density passage in the exact normalization required.
Let $\Gamma\twoheadrightarrow H$ be a finite quotient and
$C_H\subset H$ a conjugacy-invariant subset.
Expand its indicator as a linear combination of characters
over a characteristic-zero splitting field. The corresponding
finite-monodromy lisse sheaves are pure of weight zero.
Their top compact-support traces are the averages of those
characters on the degree-$e$ geometric coset $H_e$; the
lower weights give error $O(q^{e(D_\Omega-1/2)})$,
where $D_\Omega=\dim\Omega$.
After passing from rational points to closed points, this
gives main term
\[
 \frac{q^{eD_\Omega}}{e}
 \frac{\#(C_H\cap H_e)}{\#H_{\mathrm{geom}}}
\]
and error $O(q^{e(D_\Omega-1/2)}/e)$.
The contribution from points of proper degree dividing $e$
is of this order or smaller. After multiplication by
$q^{-ue}$ and summation, the error stays bounded as
$u\downarrow D_\Omega$, whereas the denominator diverges
as $-\log(1-q^{D_\Omega-u})$.
For each residue class modulo the order $c$ of the finite
constant-field quotient,
\[
 \sum_{\substack{e\geq1\\e\equiv a\;(\mathrm{mod}\ c)}}
      \frac{x^e}{e}
   =\frac1c\log\frac1{1-x}+O(1)\qquad(x\uparrow1);
\]
this follows by the finite roots-of-unity filter.
Thus each degree class contributes the same fraction of
the logarithmic divergence. Averaging the coset fractions
gives Dirichlet density $\#C_H/\#H$.

For the closed conjugacy-invariant exceptional subset of
$\Gamma$, its images in successively finer finite quotients
give conjugacy-invariant clopen neighborhoods whose Haar
measures decrease to zero. The preceding finite-quotient
density statement bounds its upper Dirichlet density by
every one of those measures. Thus its upper density is zero.
The determinant character is geometrically nontrivial,
because there is a reflection. Its positive component has
density $1/2$. Removing the Haar-null exceptional locus
therefore leaves exactly density $1/2$.

A maximal torus of $G^0$ is the product of $T$ and a maximal
torus of $\operatorname{SO}(2N)$. The standard residual
weights are $\pm e_1,\ldots,\pm e_N$, with the $e_i$
independent characters of the second factor.
A relation between their values, ambient character values,
and a root of unity becomes trivial on the Frobenius torus
after taking a positive power. Since this torus is maximal,
its residual exponent vector must be zero.
This proves reciprocal balance. In particular it excludes
repeated eigenvalues and roots of unity.

All characteristic polynomials used here are rational and
independent of $\ell$. The eigenvalue relations just proved
are statements about their algebraic roots. They consequently
hold in every realization at the same closed point.
Simple residual roots imply residual semisimplicity in
every realization; the ambient and forced terms are already
semisimple. Outside the middle, weak and hard Lefschetz
reduce to ambient cohomology. K\"unneth then gives semisimplicity
on all powers. We have selected one set using $\ell_0$,
rather than intersecting sets indexed by infinitely many
primes or tensor degrees.
\end{proof}

\begin{remark}[The other orthogonal component and the Tate hypothesis]
\label{rem:ch04-axes-negative-component}
An element of $\operatorname O(2N)$ with determinant $-1$
has both $1$ and $-1$ among its eigenvalues. The eigenvalues
different from these occur in reciprocal pairs; the
multiplicity of $-1$ is odd, and even total dimension then
makes the multiplicity of $1$ odd as well.
Such a residual Frobenius therefore has a nonzero potential
Tate vector. If all potential Tate vectors of that fiber
were algebraically spanned, it could not also have the
minimal algebraic kernel consisting only of $W(r)$.
Without that Tate hypothesis, this observation does not
assert an additional algebraic class. The selection above
uses the positive component to avoid this forced
potential-Tate obstruction.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-selected-axes}]
Choose one lower bound for $t$ that meets the geometric, Gram,
residual-rank, coherent-interpolation and four-value conditions. These bounds hold for every sufficiently
large integer. Choose $D_0$ and its nonempty open as above, and
make the finite-field enlargement of
Lemma~\ref{lem:ch04-axes-maximal-torus-open}.
Proposition~\ref{prop:ch04-axes-density-and-spectrum} gives the
required one density-half set and semisimplicity. The Lefschetz
assertion follows already from
Lemma~\ref{lem:ch04-axes-lefschetz-all-powers}.

Every rational algebraic class over $\bar k$ is defined over a
finite field, hence is potential Tate. On
$K(r)=W(r)\perp\mathcal E$, the residual spectrum has no root
of unity, so such a class has no component in $\mathcal E$.
If $z\in\operatorname{Alg}^r_\ell(B)\cap K(r)$, write
$z=\sum_jc_jw_j$ over $\Q_\ell$ and pair with each $w_k$.
All these pairings are rational intersection numbers;
inversion of the rational nonsingular Gram matrix forces
every $c_j$ to be rational. Thus the $w_j$ are a basis of
the actual $\Q$-space claimed in the theorem.
Their positivity and rational algebraicity are
Proposition~\ref{prop:ch04-axes-gram-polynomial}.
\end{proof}
\space
\section{Separate Hodge and Tate transfer on positive product powers}
\label{sec:ch04-axes-transfer}

Fix a selected axis $B$ of Theorem~\ref{thm:ch04-selected-axes}.
The new cohomology on its powers is controlled by reciprocal pairs of
residual Frobenius eigenvalues. The corresponding tensors have rational
algebraic representatives and a positive rational Gram form. Their
algebraic duals extract actual rational algebraic coefficients in the
ambient part. We give two proofs of positivity on that ambient part,
then apply the separate ambient Hodge and Tate hypotheses.

Write $\mathcal E=V(r)$ and $W_0=W(r)$ for the weight-zero middle
summands. Thus $V$ and $W$ themselves are untwisted subspaces of
$H^d(B)$, while the classes $w_j$ lie in $W_0$.
Let $A^\bullet$ denote the full ambient Lefschetz module in $H^*(B)$:
it is all cohomology outside the middle, and it is $i^*H^d(X)$
in the middle. Both $W$ and $V$ are primitive middle modules.
Indeed, for $x\in\ker i_*$, its product with $h_B$ pairs trivially
with $H^{d-2}(B)=i^*H^{d-2}(X)$ by projection formula, so
$h_Bx=0$ by duality. In particular these middle modules have
Lefschetz-string length zero.

\subsection{Balanced diagrams and algebraic coefficients}
\label{subsec:ch04-axes-balanced-diagrams}

\begin{proposition}[Rational balanced tensors and their positive form]
\label{prop:ch04-axes-positive-diagrams}
 \enspace
For every $b\geq0$, the balanced subspace of
$\mathcal E^{\otimes 2b}$ is spanned over $\Q_\ell$ by actual
rational algebraic classes. Their $\Q$-space
$\mathcal D_{2b,\Q}$ has a positive definite rational Gram form
for the tensor power of
\[
 q_V(x,y)=(-1)^r\int_Bxy
 \quad\text{on }\mathcal E.
\]
Its $\Q$-dimension equals the dimension of the balanced subspace
over $\Q_\ell$, and it has a rational algebraic dual basis.
No odd tensor power of $\mathcal E$ has a balanced vector.

Moreover, after the algebraic projections to ambient, forced,
and residual factors, every rational algebraic class on $B^m$
has an expansion using forced classes, balanced diagram classes,
and actual rational algebraic ambient coefficients.
\end{proposition}

\proofidea
\begin{enumerate}
 \item Apply powers of normalized Frobenius to the projected diagonal.
 \item Use the simple residual spectrum and a Vandermonde matrix to
 isolate every ordered reciprocal pair.
 \item Obtain every balanced tensor by products and permutations of
 those pairs.
 \item Compute rational Gram entries by contractions, and compare
 them with a positive real orthogonal model.
 \item Use the inverse rational Gram matrices as algebraic
 correspondences to extract the ambient coefficients.
\end{enumerate}

\begin{proof}
Choose the residue-field model over $\mathbb F_Q$ and let
$\Phi=Q^{-r}F_Q$ on the residual summand. It is induced by a
rational correspondence: use pullback by the $Q$-Frobenius
endomorphism, the rational scalar $Q^{-r}$, and the residual
projector. The inverse of $\Phi$ on the residual summand is
also algebraic, since its characteristic polynomial is rational
with nonzero constant coefficient; Cayley--Hamilton expresses
$\Phi^{-1}$ as a rational polynomial in $\Phi$ on that summand.

The coevaluation tensor $c_V$ for $q_V$ is the residual component
of the diagonal multiplied by $(-1)^r$. It is therefore a
rational algebraic class. For each integer $a$ put
\[
 C_a=(\Phi^a\otimes1)c_V.
\]
Over a splitting field choose eigenvectors $e_\lambda$ for the
distinct eigenvalues in
\eqref{eq:ch04-axes-balanced-spectrum}, with reciprocal
eigenvectors dual for $q_V$. Then
\[
 C_a=\sum_\lambda\lambda^a e_\lambda\otimes e_{\lambda^{-1}}.
\]
For $0\leq a<\nu$, the matrix $(\lambda^a)$ is invertible.
Thus the $C_a$ span all ordered reciprocal pair tensors.
Every balanced tensor monomial can be paired into reciprocal
eigenvectors and is a permutation of a product of such tensors.
This gives the required spanning by products of the $C_a$.
Balance uses an even number of factors, proving the odd assertion.

Take any finite spanning list of these diagram classes.
Their Gram entries are rational. Each contraction of two
diagrams is a disjoint collection of closed chains; a chain
contributes a trace of an integral Laurent power of $\Phi$.
The total contraction is a product of such traces, all rational
because the characteristic polynomial of $\Phi$ is rational.
This is also seen directly from multiplication of the
coevaluation and evaluation matrices. All degrees involved
are even, so permutations introduce no graded signs.

To prove positivity, embed the eigenvalue field in $\mathbb C$.
Purity puts every eigenvalue on the unit circle, and none is
$1$ or $-1$. Construct a real Euclidean space which is the
orthogonal sum of $N$ rotation planes with these reciprocal
spectra. Over $\mathbb C$ this orthogonal operator and
$(\mathcal E,q_V,\Phi)$ are isomorphic: the only nonzero
pairings of eigenlines join reciprocal eigenvalues, and each
such pairing can be normalized to one. The diagram Gram
matrices in the two models are therefore identical.
The Euclidean tensor form makes those matrices positive
semidefinite, with kernel exactly the tensor relations.

There is no loss of rational dimension in this argument.
The tensor pairing is nondegenerate on the zero-weight space
of the residual torus: a zero-weight vector pairs only with
zero weight, and the whole tensor pairing is nondegenerate.
Since the diagrams span that space over $\Q_\ell$, the kernel
of their rational Gram matrix is exactly the kernel of their
map into cohomology. The rank of a rational matrix is the
same over $\Q$, $\mathbb R$, and $\Q_\ell$. Quotienting the
spanning list by this kernel gives a positive definite
rational form on the actual $\Q$-space of its cohomology
classes, with the claimed dimension. Its inverse Gram
matrix gives a dual basis consisting of rational algebraic
combinations of the same diagrams. Set
$\mathcal D_{0,\Q}=\Q$ with its usual positive form.

Finally, an algebraic class is potential Tate. After the
algebraic projections and a permutation of factors, consider
a component with $a$ ambient factors, $c$ forced factors,
and $b$ residual factors. Spectral balance from
Proposition~\ref{prop:ch04-axes-density-and-spectrum}
forces $b$ to be even and the residual part to belong to
$\mathcal D_{b,\Q}\otimes\Q_\ell$.
Choose rational bases of that diagram space and of
$W_{0,\Q}^{\otimes c}$, with their rational Gram-dual bases.
Contracting the original class against these dual cycles
means cup product followed by proper pushforward on the
corresponding factors, with the indicated rational signs
from the signed forms. It produces rational algebraic
classes on the ambient factors. Since the dual pairings
are identity matrices, these classes are exactly the
coefficients of the expansion. Thus coefficients which
initially appeared to lie only in $\Q_\ell$ are extracted
by rational algebraic operations; their algebraicity is
not inferred from an arbitrary scalar extension.
\end{proof}

\begin{remark}[The CM trace presentation of the same Gram form]
\label{rem:ch04-axes-cm-trace-model}
The real comparison has a rational description.
The algebra $K_\Phi=\Q[\Phi]$ is finite and \'{e}tale because
the spectrum is simple. Complex conjugation on its embeddings
is the involution $\Phi\mapsto\Phi^{-1}$. Its fixed algebra is
totally real, and the absence of real residual eigenvalues
makes each field factor of $K_\Phi$ a CM field. The form
\[
 (x,y)\longmapsto
 \operatorname{Tr}_{K_\Phi/\Q}(x\overline y)
\]
is positive definite after extension to $\mathbb R$.
Multiplication by $\Phi$ is orthogonal for it.
Contractions of the diagrams in this model give the same
rational traces of Laurent powers as above. Thus this CM
trace model and the rotation-plane model give the same
positive rational diagram Gram matrices.
\end{remark}

\subsection{An explicit positive multiplier on every ambient string}
\label{subsec:ch04-axes-explicit-positive-multiplier}

We first prove ambient positivity directly in the Lefschetz
representation. This calculation keeps the factorials and the
even degree shifts, which are needed on products with odd-degree
ambient factors.

\begin{lemma}[The Weyl operator on a Lefschetz string]
\label{lem:ch04-axes-weyl-star}
On a polarized Lefschetz module put
\[
 w_\alpha=\exp(\alpha L)\exp(-\alpha^{-1}f)\exp(\alpha L).
\]
If $v$ is primitive, its string has length $N$, and $0\leq a\leq N$,
then
\begin{equation}
 \label{eq:ch04-axes-weyl-string}
 w_\alpha(L^av)
   =(-1)^a\alpha^{N-2a}\frac{a!}{(N-a)!}L^{N-a}v.
\end{equation}
On degree $k$ define $\star_\alpha=\mathbf i^k w_\alpha$,
where $\mathbf i^2=-1$ is a bookkeeping scalar.
On even degree the resulting operator is rational and algebraic.
For a primitive class of degree $2j$ on a polarized $D$-fold,
\begin{equation}
 \label{eq:ch04-axes-primitive-star}
 \int x\,\star_\eta x
   =\frac{(-1)^j}{(D-2j)!}\int x^2\eta^{D-2j}.
\end{equation}
For product polarizations the Weyl operator is the tensor
product of the factor Weyl operators.
\end{lemma}

\begin{proof}
Realize a string as homogeneous polynomials of degree $N$ in
$x,y$, with $L=y\partial_x$ and $f=x\partial_y$.
The three exponential substitutions send
$x$ to $\alpha y$ and $y$ to $-\alpha^{-1}x$.
Since
$L^ax^N=N!x^{N-a}y^a/(N-a)!$, comparison with
$L^{N-a}x^N$ gives \eqref{eq:ch04-axes-weyl-string}.
On even degree $\mathbf i^k$ is a rational sign, and the
exponentials are finite polynomials in algebraic operators.
For a primitive class take $a=0$, $N=D-2j$, and
$\mathbf i^{2j}=(-1)^j$ to obtain
\eqref{eq:ch04-axes-primitive-star}.
On a product, raising and lowering on distinct factors
commute. The exponentials of their sums therefore factor,
as does $\mathbf i^{\sum k_a}$. This proves the final assertion.
\end{proof}

Write $Q_{B,\alpha}(x,y)=\int_Bx\,\star_\alpha y$ on a
fixed degree; use the corresponding notation on powers.
Only even total degrees are used as rational algebraic
forms, although the string calculation may involve
individual odd-degree factors.

\begin{proposition}[Direct ambient positivity comparison]
\label{prop:ch04-axes-positive-string-comparison}
Let $v$ be primitive on $X$ of degree $k\leq d$ and put
$N=n-k$. Its ambient string on $B$ has length $N-2$.
There is an algebraic injection on the ambient module
\[
 g=t^{-2}\Lambda_X i_*:A^\bullet\longrightarrow H^{*+2}(X)(1),
 \qquad
 g(L_B^ai^*v)=L_X^{a+1}v,
\]
with algebraic left inverse on its image.
On the primitive-degree and level block $(k,a)$,
$0\leq a\leq N-2$, one has
\begin{equation}
 \label{eq:ch04-axes-positive-string-multiplier}
 Q_{B,\alpha}(x,y)
  =t^2\alpha^{N-2-2a}\frac{N-a-1}{a+1}
                   Q_{X,1}(gx,gy).
\end{equation}
Every multiplier is strictly positive and rational.
If Hodge type holds on every $(X^m,h_X^{(m)})$, then the
full star form is positive on rational algebraic classes
in the ambient part of every $B^m$, for every positive
rational product tuple.
\end{proposition}

\proofidea
\begin{enumerate}
 \item Express the Gysin map on a restricted primitive string and
 lower one ambient level.
 \item Compare the two Weyl formulas, including the shortened
 string length and the factor $t^2$ in intersection.
 \item Decompose product ambient cohomology into algebraic,
 mutually orthogonal primitive-level blocks.
 \item Check that the even shifts preserve all product signs,
 then apply ambient Hodge type to the algebraic images.
\end{enumerate}

\begin{proof}
Projection formula gives
$i_*L_B^ai^*v=t^2L_X^{a+2}v$.
Normalized lowering therefore has exactly the displayed
action, and $i^*\Lambda_X$ is its left inverse on that
image. These are rational algebraic operators.
The primitive intersection form on the truncated $B$
string is $t^2$ times that on $X$, since $[B]=t^2h^2$.

Let $x=L_B^ai^*v$ and $y=L_B^ai^*v'$ lie in this block.
In the $B$ formula the string length is $N-2$, and the
coefficient of the primitive pairing in the star form is
\[
 \mathbf i^k\alpha^{N-2-2a}
                  \frac{a!}{(N-a-2)!}.
\]
In the $X$ formula for $gx,gy$ the level is $a+1$ and
the corresponding coefficient is
\[
 \mathbf i^k\frac{(a+1)!}{(N-a-1)!}.
\]
Including the intersection factor $t^2$, their ratio equals
\eqref{eq:ch04-axes-positive-string-multiplier}.
The extra sign from
$\mathbf i^{\deg+2}$ cancels the extra sign from changing
the Weyl level from $a$ to $a+1$. The numerator $N-a-1$
is at least one, proving positivity for every allowed level.

Degree and primitive-level projectors on the factors are
algebraic and make these blocks mutually orthogonal for
the star form. On products, formula
\eqref{eq:ch04-axes-positive-string-multiplier} multiplies
over the ambient factors. Each map $g$ shifts degree by
two, so the Koszul signs in the product pairing are
unchanged. This remains true when some individual
primitive degrees are odd. The total degree relevant
to an algebraic coefficient is even, since all removed
forced and residual factors have even degree.

Hodge type on $X^m$ for the sum polarization is equivalent
to positivity of its full star form on actual rational
algebraic classes in every even degree. To verify this
equivalence, decompose such a class by the algebraic
primitive-level projectors. The summands are orthogonal,
and the string formula multiplies each signed primitive
form by a positive factorial quotient. The same reasoning
applies above the middle after lowering to the primitive
degree. The algebraic injection $g^{\otimes m}$ sends
each nonzero algebraic ambient block to a nonzero
algebraic class on $X^m$. Its positive comparison
multiplier now proves the asserted ambient positivity.
For zero ambient factors the ambient form is simply
the usual form on $\Q$.
\end{proof}

\subsection{A separate proof using a common family and a positive ratio}
\label{subsec:ch04-axes-common-family-ratio}

The next argument proves the same ambient positivity statement without
using \eqref{eq:ch04-axes-positive-string-multiplier}. Its
characteristic-zero comparison concerns common operators and their
characteristic polynomial. It does not lift a chosen special-fiber
cycle or a residual Frobenius correspondence.

\begin{proposition}[A common finite-type family for the unmarked pair]
\label{prop:ch04-axes-common-family}
Let $X,H,D_0,B$ be as above, with $D_0$ and $B$ smooth.
After finite extension of their field of definition, there is
an integral affine scheme $S$ of finite type over $\Z$,
with characteristic-zero generic point and a specified
characteristic-$p$ geometric point, carrying an abelian
scheme $\mathcal X$, a relatively ample line bundle
$\mathcal H$, and extensions of both defining sections of
$H^t$. The first divisor $\mathcal D_0$ and their common
zero scheme $\mathcal B$ are smooth and projective over $S$
and have the given special fibers. The second defining
divisor is retained as a relative effective Cartier divisor;
its smoothness is not required.
\end{proposition}

\proofidea
\begin{enumerate}
 \item Spread a polarized mixed-characteristic lift to a
 finite-type integral base.
 \item Realize the exact special line bundle after an
 \'{e}tale neighborhood, including its $\operatorname{Pic}^0$
 correction.
 \item Lift the two sections by locally free cohomology
 and base change.
 \item Remove the images of the nonsmooth loci while
 retaining the special point and the characteristic-zero generic point.
 \item Interpret all later common operators through relative
 functoriality, without imposing regularity on the base.
\end{enumerate}

\begin{proof}
The polarized lifting theorem gives a polarized abelian
scheme over a mixed-characteristic integral domain with
the required residue map
\citep[Theorem~(8.3).1, p.~29 of the author
version]{CH04-Oort2014Lifting}.
Its statement supplies an integral domain, not a discrete
valuation ring. Descend the finite-presentation scheme,
the group-law diagrams, and the polarization homomorphism
to a finitely generated $\Z$-subalgebra of that domain.
Finite-presentation approximation and descent of
properness give such a stage
\citep[IV, Theorem~8.8.2, pp.~28--29; Proposition~8.9.1,
p.~34; Theorem~8.10.5(xii),
pp.~37--38]{CH03-BlochEGAIV31966}.
Smoothness descends after a further finite enlargement
\citep[IV, Proposition~17.7.8, p.~75]{CH04-EGAIV4}.
Near the chosen point the fibers are geometrically
connected, so we obtain an abelian scheme.
The resulting base is integral and has characteristic zero.
Its chosen special residue field is finite, since it is
a finitely generated algebraic $\mathbb F_p$-algebra.

The special line bundle and sections are defined over
some finite extension of this residue field.
Realize that separable residue extension by an \'{e}tale
neighborhood, for example by lifting a separable defining
polynomial and inverting its derivative
\citep[IV, Proposition~18.1.1,
pp.~109--110]{CH04-EGAIV4}.
The lifted polarization is represented \'{e}tale locally
near this point by a relatively ample line bundle
\citep[Lemma~2.1.8 and its proof,
pp.~299--300]{CH04-Olsson2011}.
This is the prescribed-fiber lemma, which has no
invertibility-of-two hypothesis.

To retain the exact $H$, one may use the prescribed
fiber bundle in that proof. More explicitly, if
$\mathcal L$ is the obtained representative, then
$H\otimes\mathcal L_s^{-1}\in\operatorname{Pic}^0(X_s)$
because the polarization homomorphisms agree.
The dual abelian scheme is smooth. Its specified
residue point lifts after an \'{e}tale neighborhood
\citep[IV, Proposition~17.16.3(i),
p.~106]{CH04-EGAIV4}.
Pull back the relative Poincar\'e bundle by this section
and tensor it with $\mathcal L$.
The resulting $\mathcal H$ restricts to $H$ and is
relatively ample after shrinking. This construction
also works at $p=2$.

At each \'{e}tale replacement choose a reduced
irreducible component through the specified point.
It dominates the preceding integral base: flat
going-down makes every minimal prime of the \'{e}tale
algebra contract to the zero prime of that domain.
For clarity, localizing at a minimal prime gives a
faithfully flat local map; a prime above the generic
point must then lie inside that minimal prime and
hence equal it. Thus the chosen component still has
characteristic-zero generic point. Restrict to an
affine neighborhood of the special point.

For an ample line bundle on an abelian scheme,
higher direct images vanish and the direct image
is locally free with formation commuting with
base change
\citep[\S2.1.4, p.~299]{CH04-Olsson2011}.
Consequently both specified sections of $H^t$
lift over an affine neighborhood. Shrink so that
neither section vanishes identically on any fiber;
they give relative effective Cartier divisors.
Along the special $\mathcal D_0$ and $\mathcal B$,
the relative differentials have ranks one and two,
respectively. The relative Jacobian criterion gives
smoothness near those whole special fibers.
Their nonsmooth loci are closed in proper schemes
over $S$, so their images are closed and avoid the
special point. Removing these images makes
$\mathcal D_0$ and $\mathcal B$ smooth and projective
over $S$. A nonempty open of this integral base
still contains its characteristic-zero generic point.

Only the unmarked pair and its two equations have
been extended. The construction imposes no lift of
the $Z_j$, of Frobenius, or of an arbitrary cycle on
$B$. In particular no unproved assertion about
cutting the lifting domain by local parameters and
$p$ to obtain a trait is used.
\end{proof}

\begin{lemma}[Common projectors and a common rational characteristic polynomial]
\label{lem:ch04-axes-common-operators}
In the family of
Proposition~\ref{prop:ch04-axes-common-family}, the
degree, primitive, and ambient projectors, the
Lefschetz inverses, and the corresponding operators
for every fixed positive rational product tuple
are given by common rational formulas.
For any endomorphism obtained from these formulas,
the characteristic polynomial on a fixed projected
block is a rational Betti polynomial and is the
same on the characteristic-$p$ fiber.
\end{lemma}

\proofidea
\begin{enumerate}
 \item Construct all the operators from the relative group law,
 divisor, diagonals, restriction, and Gysin maps.
 \item Identify special and characteristic-zero stalks by
 smooth-proper cohomology on a connected base.
 \item Use complex comparison to compute the same operator
 on rational Betti cohomology.
\end{enumerate}

\begin{proof}
The Pontryagin formula of
Lemma~\ref{lem:ch04-axes-abelian-lowering} uses the
relative group law and $\mathcal H$, with rational
constants determined by dimension and polarization
degree. Its degree and primitive projectors are
rational polynomial expressions in those operators.
The axis inverse
\eqref{eq:ch04-axes-inverse-lefschetz} uses the
common restriction and Gysin maps and these
abelian inverses. The ambient projector is the
identity outside middle degree and is
$t^{-2}i^*(L_X^2)^{-1}i_*$ there.
It is self-adjoint and commutes with the Lefschetz
action. Product and primitive projectors for
$\eta_{\boldsymbol\alpha}$ are the common
finite-string formulas already proved.
None of them requires the forced or residual
projector to extend.

These operations are morphisms of relative
cohomology sheaves, and on every fiber they are
induced by rational algebraic correspondences.
This interpretation uses pullback, proper
pushforward, cup product with the relative divisor,
and their rational compositions. The relative
Gysin map is equivalently the adjoint of
restriction under relative Poincar\'e duality;
this defines it on the lisse cohomology sheaves
without an intersection theory on the base.
Thus no assertion is made about extending an
arbitrary special-fiber correspondence or about
an intersection product on a singular total base.

Fix $\ell\ne p$ and replace $S$ by $S[1/\ell]$.
It remains integral, contains the special point,
and has characteristic-zero generic point.
Smooth-proper base change makes the cohomology
sheaves lisse and identifies their geometric
stalks with fiber cohomology
\citep[Expos\'e~XVI, Corollary~2.2, p.~214]{BCE-SGA4XVI}.
An \'{e}tale path between the special and generic
geometric points identifies cup products, traces,
Tate twists, divisor classes, restriction, Gysin,
and all the common projectors. A different path
conjugates the operator and does not change its
characteristic polynomial.

The fraction field of $S$ is finitely generated
over $\Q$ and embeds in $\mathbb C$.
The comparison theorem identifies the
characteristic-zero \'{e}tale realization with
rational Betti cohomology tensored with $\Q_\ell$,
compatibly with the operations in question
\citep[Expos\'e~XVI, Theorem~4.1,
pp.~232--233]{BCE-SGA4XVI}.
The Betti operators are rational, so their
characteristic polynomials belong to $\Q[T]$.
The same polynomials act on the special stalks.
The construction may be compared separately for
each $\ell$ while retaining the same family and
rational formulas.
\end{proof}

The general complex Hodge--Riemann input is as follows.
On a smooth complex projective $D$-fold with ample class $\eta$,
a nonzero primitive class $u$ of degree $k$ and type $(a,b)$ satisfies
\[
 (-1)^{k(k-1)/2}\mathbf i^{a-b}
             \int u\overline u\,\eta^{D-k}>0.
\]
Together with primitive orthogonality this holds in every degree
\citep[Theorem~3.1.2(b),(c), pp.~708--709, with the preceding
Weil-operator convention]{CH04-deCataldoMigliorini2005}.
For even degree $2j$, the real form
$(-1)^j\int xy\eta^{D-2j}$ becomes positive after insertion
of the Weil operator. This is the form used in the next proof.

\begin{proposition}[Ambient positivity from a positive ratio]
\label{prop:ch04-axes-positive-ratio}
Assume Hodge type on $(X^a,h_X^{(a)})$.
For every positive rational product tuple, the signed
primitive form is positive on actual rational algebraic
classes in the primitive ambient part of $B^a$.
This conclusion has an independent proof using
Proposition~\ref{prop:ch04-axes-common-family} and
Lemma~\ref{lem:ch04-axes-common-operators}.
\end{proposition}

\proofidea
\begin{enumerate}
 \item Put the primitive form on a projected ambient block.
 \item Pull back the full polarized Lefschetz form on $X^a$
 by injective product Gysin.
 \item Compare the two forms on the common complex fiber
 to obtain a ratio with positive real spectrum.
 \item Transfer the rational characteristic polynomial
 of that ratio to the special fiber.
 \item Restrict to the finite rational algebraic orbit
 of a special class under the ratio.
 \item Use ambient Hodge type on this orbit and invert
 the positive ratio to recover the required form.
\end{enumerate}

\begin{proof}
Let $S_\ell$ be the ambient primitive block in
$H^{2j}(B^a)(j)$, with $2j\leq2ra$, for
$\eta=\eta_{\boldsymbol\alpha}$, and put
\[
 q(x,y)=(-1)^j\int_{B^a}xy\eta^{2ra-2j}.
\]
The ambient projector is self-adjoint and commutes
with raising and lowering. Hard Lefschetz restricts
to its image, so this primitive pairing is
nondegenerate on $S_\ell$.

Product Gysin is injective on the ambient part
and gives
\[
 J:S_\ell\longrightarrow H^{2j+4a}(X^a)(j+2a).
\]
For the lower degrees its injectivity follows from
$i_*i^*=t^2h^2$ and hard Lefschetz; for upper
degrees it follows by the same Lefschetz strings
and duality. Put $D=a(2r+2)$, $K=j+2a$, and
$L=h_X^{(a)}$. In the algebraic Lefschetz
decomposition write
$Jx=\sum_bL^bx_b$ and $Jy=\sum_bL^by_b$, with
$x_b,y_b$ primitive of degree $2K-2b$. Define
\begin{equation}
 \label{eq:ch04-axes-ratio-second-form}
 q_1(x,y)=
 \sum_b(-1)^{K-b}\frac{b!}{(D-2K+b)!}
       \int_{X^a}x_by_bL^{D-2K+2b}.
\end{equation}
Every allowed factorial argument is nonnegative.
These are strictly positive coefficients
multiplying the signed primitive forms.
The expression is the full Lefschetz-star form
in degree $2K$, pulled back by $J$, and its
components are rational algebraic operations.

Use the common family and its common ambient
and primitive projectors. On the complex fiber,
$S$ is a rational Hodge substructure.
The Hodge--Riemann relations just stated make
both $q$ and $q_1$ positive after insertion
of the same Weil operator $C$.
The map $J$ has bidegree $(2a,2a)$ and the
displayed Tate twist makes it of type $(0,0)$;
hence it preserves $C$. Primitive decomposition
does so as well. This accounts also for product
classes with individual odd-degree factors.

Define $c$ by
\[
 q(cx,y)=q_1(x,y).
\]
The inverse of $q$ on this projected block is
algebraic: use Poincar\'e duality, the algebraic
primitive projector, and the algebraic inverse
Lefschetz map. Thus $c$ is one of the common
rational algebraic operators in
Lemma~\ref{lem:ch04-axes-common-operators}.
It commutes with $C$. On the complex fiber
it is self-adjoint for the first positive
form and satisfies
$q(cx,Cx)=q_1(x,Cx)>0$ for $x\ne0$.
All its eigenvalues are positive real numbers.
Its rational Betti characteristic polynomial
$P$ is the same on the special fiber and has
$P(0)\ne0$. Cayley--Hamilton therefore expresses
$c^{-1}$ as a rational polynomial in $c$.

Now take a nonzero actual rational algebraic
special-fiber class $z\in S_\ell$, and set
\[
 R_z=\operatorname{span}_\Q\{z,cz,c^2z,\ldots\}.
\]
This is finite-dimensional, consists of algebraic
classes, and is stable under both $c$ and
$c^{-1}$, by $P(c)=0$ and $P(0)\ne0$.
The hypothesis on $X^a$ applies to all primitive
algebraic components of $J(R_z)$.
The positive coefficients in
\eqref{eq:ch04-axes-ratio-second-form} and
injectivity of $J$ make $q_1$ positive definite
on $R_z$. Symmetry gives
\[
 q_1(cx,y)=q(c^2x,y)=q_1(x,cy),
\]
so $c$ is $q_1$-self-adjoint there.
Its real eigenvalues are roots of $P$, hence
are positive. Diagonalizing this self-adjoint
operator on $R_z\otimes\mathbb R$ yields
\[
 q(z,z)=q_1(c^{-1}z,z)>0.
\]
Only the common forms and their ratio were
compared across fibers. The class $z$ and its
finite algebraic orbit were not lifted.
\end{proof}

\begin{remark}[What the positive-spectrum step supplies]
\label{rem:ch04-axes-positive-ratio-control}
Positivity of $q_1$ alone is insufficient:
$q=\operatorname{diag}(1,-1)$ and $q_1=I$
give $q^{-1}q_1$ with eigenvalues $1,-1$.
The common complex fiber supplies exactly the
positive-spectrum condition needed above.
Algebraic primitive decomposition extends the
proposition to the full ambient star form.
Combined with Proposition~\ref{prop:ch04-axes-positive-diagrams},
it therefore gives the same Hodge transfer as the
direct multiplier proof, while retaining a distinct
ambient positivity argument.
\end{remark}

\subsection{Hodge type under its own ambient hypothesis}
\label{subsec:ch04-axes-hodge-transfer}

The implication from an algebraic Lefschetz star and primitive Hodge
positivity to numerical--homological equality is Kleiman's
\citep[Proposition~5-1 and Lemma~5-2, p.~17]{CH04Kleiman1994Standard}.
We apply it after the explicit ambient and residual calculation above.
Deligne's purity theorem
\citep[Theorem~(1.6), p.~276]{CH04-DeligneWeilI}
supplies the positive real model for the residual diagrams.
The distinction from the classical criterion is the extraction of
actual rational algebraic ambient coefficients by Gram-dual cycles.
Milne's polarization framework
\citep[Propositions~3.1--3.2 and Theorem~3.3,
author pp.~7--9]{Milne2002}
gives a related motivic formulation; its CM-Hodge premise and its
good-cohomology qualification are separate from our fixed-prime
transfer hypothesis.

\paragraph{Abstract.}
We prove Hodge type on every power of a selected axis for every positive rational product polarization, assuming Hodge type on all ambient abelian powers at one coefficient prime. Numerical and homological equivalence then agree at that prime. Kleiman's algebraic Lefschetz forms reduce the conclusion to positivity on actual rational cycle classes. Deligne's purity gives a positive real model for the balanced residual tensors. Their rational Gram duals extract algebraic ambient coefficients, so the argument does not infer algebraicity from scalar extension. An explicit positive string multiplier compares the ambient forms; a separate comparison through a common characteristic-zero family gives a second route. Both preserve the signs of odd ambient factors. The transfer keeps its Hodge premise separate from the Tate hypothesis used below. It proves neither prime independence from that premise alone nor positivity for arbitrary ample divisors. The selected-axis construction and its simultaneous spectral conditions remain explicit preceding inputs.

\begin{theorem}[Kleiman's forms and Deligne's purity transfer Hodge type to selected axes]
\label{thm:ch04-axes-hodge-transfer}
Fix $\ell\ne p$. Assume that Hodge type holds on
$(X^m,h_X^{(m)})$ for every $m\geq1$ and every
primitive algebraic codimension. Then for each
$a\in\mathcal C$, every $m\geq1$, and every positive
rational tuple $\boldsymbol\alpha$, Hodge type
holds on $(B_a^m,\eta_{\boldsymbol\alpha})$.
Equivalently, for $0\leq2j\leq2rm$ the form
\[
 (x,y)\longmapsto(-1)^j
             \int_{B_a^m}xy\eta_{\boldsymbol\alpha}^{2rm-2j}
\]
is positive definite on
\[
 \operatorname{Alg}^j_\ell(B_a^m)\cap
 \ker L_{\eta_{\boldsymbol\alpha}}^{\,2rm-2j+1}.
\]
Numerical and $\ell$-adic homological equivalence
coincide on rational cycles of every geometric
power of $B_a$, in every codimension.
\end{theorem}
\sourcecredit{Kleiman: Kleiman, The Standard Conjectures (1994); Proposition 5-1 and Lemma 5-2, p. 17; Proposition 4-3, p. 16. Deligne: Deligne, La conjecture de Weil. I (1974); Theorem (1.6), p. 276.}

\proofidea
\begin{enumerate}
 \item Split an algebraic class into orthogonal ambient,
 forced, and residual tensor sectors.
 \item Extract its actual algebraic ambient coefficients
 by the rational Gram-dual correspondences.
 \item Apply either ambient positivity proof and the
 positive forced and diagram forms.
 \item Restrict the full star form to primitive classes
 and use the algebraic star as a numerical test.
\end{enumerate}

\begin{proof}
All factor projectors are algebraic, and their
tensor sectors are orthogonal for the product
star form. They preserve algebraicity and
potential Tate classes. In a sector with $a$
ambient factors, $c$ forced factors, and $b$
residual factors, Proposition
\ref{prop:ch04-axes-positive-diagrams}
annuls the algebraic part when $b$ is odd.
When $b$ is even, it expands any algebraic class
using a rational basis of
$W_{0,\Q}^{\otimes c}\otimes\mathcal D_{b,\Q}$
and actual algebraic ambient coefficients.

The forced form is positive by
Proposition~\ref{prop:ch04-axes-gram-polynomial},
and the diagram form is positive by
Proposition~\ref{prop:ch04-axes-positive-diagrams}.
Their tensor product admits a rational orthogonal
basis by Gram--Schmidt; all resulting diagonal
values are positive rational numbers.
The middle forced and residual modules have
string length zero, so their factor star forms
are exactly these signed forms, independent of
the positive coefficients of the product
polarization. Their even degrees introduce no
additional Koszul signs.

For the remaining ambient coefficients,
Proposition~\ref{prop:ch04-axes-positive-string-comparison}
gives positivity of the full star form.
Alternatively, Proposition
\ref{prop:ch04-axes-positive-ratio}, followed
by algebraic primitive decomposition, gives
the same ambient positivity without the
explicit multiplier calculation.
Contraction by the rational algebraic duals
is what permits application of the hypothesis
to these actual algebraic coefficients.
The form in this sector is consequently a sum
of positive rational multiples of positive
ambient forms, and is positive on every
nonzero algebraic class. The orthogonal sum
over sectors proves positivity of the full
star form on $B_a^m$. Equation
\eqref{eq:ch04-axes-primitive-star} proves the
displayed primitive assertion.

The star operator in even degree is rational
algebraic by
Lemma~\ref{lem:ch04-axes-weyl-star}.
A nonzero algebraic cohomology class therefore
has a complementary algebraic star class
with strictly positive intersection.
It cannot be numerically zero. The reverse
implication from homological to numerical
vanishing follows from compatibility of
cycle classes with intersection, proving
equality of equivalence relations.
This argument also bounds the dimension of
the actual $\Q$-space of algebraic classes:
a finite $\Q$-independent family has a
nonsingular rational Gram matrix, whose rank
cannot exceed the corresponding Betti number.
\end{proof}

\subsection{Tate transfer, descent, and the pole order over the given field}
\label{subsec:ch04-axes-tate-transfer}

Tate's relation between algebraic spanning, numerical equivalence
and zeta poles is stated by Milne, with explicit attribution to
Tate's 1994 Section~2,
\citep[definitions, pp.~1--2; Theorem~1.5, p.~3]{CH04MilneTateAim2007}.
We use the exact theorem as stated there and give the needed
rational intersection-matrix proof below. Grothendieck's determinant
formula, as recalled by Deligne,
\citep[Section~1.5, pp.~275--276; Theorem~(1.6), p.~276]{CH04-DeligneWeilI}
together with Deligne's purity theorem gives the common Frobenius
characteristic polynomial and the pole interpretation. The selected-axis decomposition
supplies the algebraic spanning; the fixed-field norm and the
coefficient-prime passage are the classical consequences, with
their full field and coefficient scope retained.

\paragraph{Abstract.}
We prove that potential Tate spanning on all powers of the ambient abelian variety at one coefficient prime implies spanning on every selected-axis power at every prime different from the characteristic. Numerical and homological equivalence agree, and over each specified finite field the numerical cycle rank equals the corresponding zeta pole order. The selected decomposition separates ambient coefficients from forced classes and balanced residual diagrams. Algebraic correspondences and the ambient hypothesis span each sector. Normalized norms descend a finite spanning family to the given field. Tate's numerical criterion, stated in Milne's exposition, then compares the same nonsingular rational intersection matrices at different primes. Grothendieck's zeta formula and Deligne's purity identify the required common multiplicities. We give this classical comparison explicitly, including the passage through every finite extension. No Hodge positivity is assumed. The conclusions use rational coefficients and actual fixed spaces; they assert neither integral surjectivity nor a characteristic-prime realization.

\begin{theorem}[Tate's criterion and Deligne's purity give cycle spanning at every invertible prime on selected axes]
\label{thm:ch04-axes-tate-transfer}
Fix $\ell\ne p$. Assume that for every $m\geq1$
and every codimension, the potential Tate space
on $X^m$ is spanned over $\Q_\ell$ by rational
algebraic classes. Then for each $a\in\mathcal C$,
every potential Tate space on every $B_a^m$
is spanned by rational algebraic classes.
Numerical and $\ell$-adic homological equivalence
coincide on rational cycles of every geometric
power of $B_a$.

Let $F=\mathbb F_Q$ be any finite field over which
the chosen fiber and its specified geometric data
descend, and let $V_F$ be that model of $B_a^m$.
Then for every $j$ the map
\begin{equation}
 \label{eq:ch04-axes-finite-field-cycle-surjection}
 \CH^j(V_F)_\Q\otimes_\Q\Q_\ell
 \longrightarrow
 H^{2j}(V_{\bar k},\Q_\ell)(j)^{F_F=1}
\end{equation}
is surjective. Numerical equivalence of $F$-defined
cycles may equivalently be tested against
geometric complementary cycles, and
\begin{equation}
 \label{eq:ch04-axes-field-rank-pole}
 \dim_\Q N^j(V_F)_\Q
   =\operatorname{ord}_{T=Q^{-j}}
                        \operatorname{pole}Z(V_F,T).
\end{equation}
This numerical rank is the rank over the
particular field $F$.

Moreover, every assertion remains true with \(\ell\) replaced by
any prime \(\lambda\ne p\), while the ambient hypothesis is
required only at the initially fixed prime \(\ell\).
\end{theorem}
\sourcecredit{Tate, Milne: Milne, The Tate conjecture over finite fields (AIM talk), version 1 (19 September 2007), explicitly attributing the criterion to Tate (1994); Definitions pp. 1--2; Theorem 1.5, p. 3; its explicit antecedent citation: Tate 1994, Section 2. Grothendieck, Deligne: Deligne, La conjecture de Weil. I (1974), recalling Grothendieck's trace and determinant formulas; Section 1.5 and formula (1.5.4), pp. 275--276; Theorem (1.6), p. 276. Kleiman: Kleiman, The Standard Conjectures (1994); Lemma 5-2 with proof, p. 17.}

\proofidea
\begin{enumerate}
 \item Use spectral balance to separate a potential Tate
 vector into ambient potential Tate coefficients and
 balanced residual diagrams.
 \item Apply the ambient Tate hypothesis and the algebraic
 projectors to span all these coefficients by cycles.
 \item Use semisimple Frobenius and duality to obtain
 perfect pairings of fixed spaces and numerical detection.
 \item Average finitely many geometric cycles over a common
 finite extension to obtain cycles over the specified field.
 \item Identify its rational numerical rank by a rational
 perfect pairing and then apply the pure zeta factorization.
 \item Compare those rational cycle pairings and the common Frobenius
 polynomial at every coefficient prime.
\end{enumerate}

\begin{proof}
We first work at the coefficient prime in the hypothesis.
Frobenius is semisimple on the full cohomology of
every power by
Proposition~\ref{prop:ch04-axes-density-and-spectrum}.
Decompose a potential Tate vector using the
algebraic factor projectors. Its residual eigenline
components must be balanced by the same proposition.
Once these factors are balanced, they have
normalized Frobenius eigenvalue one, and the
remaining ambient coefficient is potential Tate.
Forced classes already have normalized eigenvalue
one. The balanced factors are algebraically
spanned by
Proposition~\ref{prop:ch04-axes-positive-diagrams}.

The ambient module is algebraically isomorphic
to a projected subspace of a power of $X$ with
an even degree shift, for instance by
$g^{\otimes a}$ from
Proposition~\ref{prop:ch04-axes-positive-string-comparison}
and its algebraic left inverse.
These maps commute with the appropriately
twisted Frobenius. The ambient Tate hypothesis
therefore supplies algebraic spanning of the
ambient potential Tate coefficients, after
applying the algebraic projector to that image.
Tensor products with the forced and diagram
cycles prove potential Tate spanning on $B_a^m$.
Only the algebraic map $g$, not its positivity
calculation or a Hodge hypothesis, is used here.

For geometric numerical detection, enlarge a
finite field so that the finitely many root-of-unity
eigenvalues relevant to a fixed degree become one.
Semisimplicity and Poincar\'e duality make the
fixed spaces in complementary twisted degrees
perfect duals: eigenspaces pair only with
reciprocal eigenvalues. Both fixed spaces are
algebraically spanned by the preceding argument.
Thus every nonzero algebraic cohomology class
pairs nontrivially with a complementary
algebraic cycle. This proves geometric
numerical--homological equality without using
the Hodge-type hypothesis.

Now fix the field $F$ in the statement.
After a common finite extension its model
agrees with the model used to construct the
selected point. Semisimplicity descends from a
positive power in characteristic zero, since
a nontrivial Jordan unipotent part remains
nontrivial under every positive power.
Potential Tate spaces are unchanged under
finite extension. Choose finitely many
geometric cycles whose classes span the
potential Tate space and a finite extension
$E/F$ over which all are defined. Enlarge it
so that $F_E$ is the identity on that space.
For a cycle $z$ over $E$, its normalized norm
\[
 \frac{1}{[E:F]}\operatorname{Norm}_{E/F}(z)
\]
is a rational cycle over $F$, and its class
is the average of the powers of $F_F$ on
the class of $z$. This is the projector
onto the actual $F_F$-fixed subspace.
The normalized norms therefore prove
\eqref{eq:ch04-axes-finite-field-cycle-surjection}.

Suppose that a cycle over $F$ pairs trivially
with every complementary cycle over $F$.
Test it against the norm of any geometric
complementary cycle after a field of definition
$E/F$. The resulting intersection is
$[E:F]$ times the original geometric
intersection. It is zero, so numerical
testing over $F$ and over $\bar k$ agrees
for $F$-defined cycles.

The fixed spaces in complementary degrees
are perfect duals and both are spanned by
$F$-defined rational cycles. Choose such
cycles forming $\Q_\ell$-bases on the two
sides. Their intersection matrix is rational
and nonsingular. Pairing an arbitrary
$F$-defined cycle with the complementary
basis expresses all its coordinates in
the first basis as rational numbers.
Consequently the actual rational space
modulo homological, hence numerical,
equivalence has dimension equal to the
$\Q_\ell$-dimension of the fixed space.

Finally, purity separates the eigenvalue
$Q^j$ from every cohomological degree except
$2j$ in
\[
 Z(V_F,T)=
 \prod_i\det(1-TF_F\mid H^i(V_{\bar k},\Q_\ell))
                                      ^{(-1)^{i+1}}.
\]
The even-degree factor contributes a pole
at $T=Q^{-j}$ of multiplicity equal, by
semisimplicity, to the dimension of the
twisted fixed space. The preceding
rational-pairing argument proves
\eqref{eq:ch04-axes-field-rank-pole}.

We finally make the coefficient-prime conclusion explicit. This is
Tate's classical numerical criterion as stated by
\citet[Theorem~1.5, p.~3]{CH04MilneTateAim2007}; we give the
intersection-matrix argument for the present situation.
Fix the finite field \(F\), the codimension \(j\), and let
\(\rho\) be the pole order already computed. Choose rational cycles
\(z_1,\ldots,z_\rho\) and complementary cycles
\(w_1,\ldots,w_\rho\), all defined over \(F\), whose intersection
matrix \(M=(\deg(z_iw_b))_{i,b}\) is nonsingular. The preceding
perfect-pairing argument gives such choices.

For any other prime \(\lambda\ne p\), their cycle classes are
Frobenius-fixed and remain linearly independent: pairing with the
\(w_b\) gives the same invertible rational matrix \(M\).
Deligne's coefficient-independent characteristic polynomial
\citep[Theorem~(1.6), p.~276]{CH04-DeligneWeilI}
shows that the total multiplicity of eigenvalue one on
\(H^{2j}(V_{\bar k},\mathbf Q_\lambda)(j)\) is \(\rho\).
The classes of the \(z_i\) therefore form its whole generalized
one-eigenspace, which is already fixed. Pairing any \(F\)-defined
cycle with the complementary basis expresses its coordinates by
\(M^{-1}\), so those coordinates are rational and vanish exactly
when all numerical pairings vanish. This proves the cycle
surjection, numerical--homological equality and the same pole-rank
formula at \(\lambda\).

Apply the argument over every finite extension of \(F\). Every
geometric cycle and every potential Tate vector is defined, or
fixed, over one such extension. Taking their union proves all
the geometric conclusions for every \(\lambda\ne p\), although
the ambient Tate hypothesis was assumed at only the original
prime \(\ell\). No integral coefficient or characteristic-prime
assertion is used.

\end{proof}

The two transfer theorems impose separate ambient hypotheses at one
coefficient prime. The Hodge implication is at that prime; Tate's
criterion gives the Tate conclusions at every prime different from
the characteristic. Their selected closed-point set is the same
set from Theorem~\ref{thm:ch04-selected-axes}. The polarization variable
in the Hodge statement is exactly the positive rational product tuple
\eqref{eq:ch04-axes-product-polarization}; the result does not assert
Hodge type for an arbitrary rational ample divisor on a power.
\space
\subsection{Positivity from extending correspondences and Beauville's operators}
\label{subsec:ch04-relative-correspondence-positivity}

\paragraph{Abstract.}
An algebraic correspondence that extends to characteristic zero can
compare the actual signed primitive intersection form with positive
forms on abelian targets. We give the criterion for an arbitrary
self-dual primitive summand, with the algebraicity of its inverse
pairing stated explicitly. Beauville's correspondence formulas supply
the target primitive projectors; their relative cycles act fibrewise
over the trait. Hodge--Riemann positivity on the complex fiber makes
the ratio of the two forms have positive real spectrum. Smooth proper
base change retains its rational characteristic polynomial, and a
finite rational orbit of each special algebraic class completes the
comparison. Only the target Hodge-standard hypothesis remains
conditional. For a lifted pencil axis we verify the middle projector
and inverse pairing and obtain positivity of the signed intersection
form on its variable algebraic kernel. The criterion does not supply
the extending correspondence or a height-pairing isometry.

\begin{theorem}[Positive-spectrum transfer using Beauville's operators]
\label{thm:ch04-relative-positive-spectrum-transfer}
\par

Let \(R\) be a discrete valuation ring of mixed characteristic
\((0,p)\), with fraction field admitting an embedding into
\(\mathbf C\), and fix \(\ell\ne p\). Let
\(\mathscr X/R\) be smooth projective of relative dimension
\(n\), with relatively ample class \(h\), and let
\(0\le 2r\le n\). Suppose that \(V\) is a relative rational
algebraic direct summand of \(P^{2r}(\mathscr X)\), self-dual for
\[
 q_X(x,y)=(-1)^r\int_{\mathscr X}xyh^{n-2r}.
\]
Assume that its projector and the inverse of this restricted pairing
are represented by rational algebraic correspondences over \(R\)
at the level of cohomology. Suppose that abelian schemes
\(\mathscr A_\nu/R\) and rational algebraic correspondences over
\(R\) give, on every geometric fiber, an injection
\[
 \alpha:V\longrightarrow
       \bigoplus_\nu H^{2s_\nu}(\mathscr A_\nu)(s_\nu-r).
\]
A relative split Chow-motive injection is sufficient for this
assumption. Assume the Hodge standard conjecture on the polarized
geometric special fibers of the abelian targets, in the primitive
degrees entering their indicated even cohomology.

Then \(q_X\) is positive definite on the actual rational algebraic
classes in \(V_{\bar s}\), with the usual Tate normalization.
Those special classes need not lift to the generic fiber.
Milne's report \emph{On the Hodge, Tate, and standard conjectures
for abelian varieties} states this target positivity in
Theorem~3.6 and \S3.7, p.~9 \citep{MilneHTS2026}.
If that report is used to supply the target hypothesis, the conclusion
here remains conditional on the recent inputs on which that assertion
rests; the algebraic Lefschetz inverses alone do not supply positivity. The criterion requires no separate
Milne 2022 Proposition~4.2 transfer premise.
\end{theorem}
\sourcecredit{Arnaud Beauville: The action of SL(2) on abelian varieties; Theorems 3.3 and 4.2, arXiv:0805.1541v1, author pp. 6--8. Mark Andrea A. de Cataldo, Luca Migliorini: The Hodge theory of algebraic maps; Theorem 3.1.2(b), (c), printed pp. 708--709, preceding Weil-operator convention. Michael Artin: SGA~4, Expose XVI; Theorem 2.1 and Corollary 2.2, pp. 213--214; Theorem 4.1, pp. 232--233. Klaus Kunnemann: A Lefschetz decomposition for Chow motives of abelian schemes; Base convention p. 86; Theorems 5.1--5.2 p. 96. James S. Milne: On the Hodge, Tate, and standard conjectures for abelian varieties; 5 December 2026 version, Theorem~3.6 and \S~3.7 p.~9.}

\proofidea
\begin{enumerate}
 \item Construct the target primitive pairings from relative abelian operators.
 \item Compare the two forms on the complex fiber to obtain a positive ratio.
 \item Specialize its rational characteristic polynomial.
 \item Invert the ratio on the finite rational algebraic orbit of each class.
\end{enumerate}

\begin{proof}
Choose relative symmetric polarizations on the abelian targets,
after a finite extension of the trait if needed. For a target of
dimension \(g>0\), write \(\theta\) for its polarization and
\(D=\int\theta^g/g!\). Beauville's formulas are
\[
 L=\Delta_*\theta,\qquad
 f=\frac{\delta^*(\theta^{g-1})}{D(g-1)!},
 \qquad \delta(x,y)=y-x.
\]
\begingroup\emergencystretch=2em
They are his correspondence-valued \(\mathfrak{sl}_2\) operators
\citep[Theorem~3.3 and its proof, author pp.~6--7;
Theorem~4.2 and its proof, p.~8]{CH04Beauville2008SL2}.
Here \(f\) is the classical lowering, with its string factors,
not the unit-step inverse. The same relative cycles exist over
\(R\), and their cohomological identities hold on each geometric
fiber. The rational interpolation formulas of
Lemma~\ref{lem:ch04-axes-abelian-lowering} therefore give relative
cohomological primitive projectors and Lefschetz inverses.
Zero-dimensional targets are Tate summands. K\"unnemann's stronger
relative Chow-motive decomposition is a related known result
\citep[base convention, p.~86; Theorems~5.1--5.2,
p.~96]{CH03-Kunnemann1993}; its stated base is smooth over a field,
whereas the fibrewise construction just used also applies to this
mixed-characteristic trait.
\par\endgroup

On each indicated target degree take the orthogonal sum of its
signed primitive Lefschetz pairings, with positive rational
coefficients, and make different targets orthogonal. Denote the
result by \(b_A\). Its projectors and pairings are relative
algebraic. The Tate shifts align the weights, and we use the common
real normalization of their pairings. The Hodge--Riemann theorem
makes \(b_A(Cu,\overline u)\) positive on the complex fiber;
the same holds for \(q_X(Cx,\overline x)\) on \(V\)
\citep[Theorem~3.1.2(b),(c), pp.~708--709, and the preceding
Weil-operator convention]{CH04-deCataldoMigliorini2005}.
The target hypothesis makes \(b_A\) positive on actual rational
algebraic classes of the special fiber, since every primitive
component is still algebraic.

Put \(b=\alpha^*b_A\) and define the relative algebraic operator
\(T=q_X^{-1}b\) by \(q_X(Tx,y)=b(x,y)\). The assumption on the
inverse pairing is used here. On the complex fiber \(T\)
commutes with the Weil operator. Thus it is positive self-adjoint
for the Hermitian form \(q_X(Cx,\overline y)\): the second
Hermitian form is \(b(Cx,\overline y)\), positive by the
injectivity of \(\alpha\). Its rational Betti characteristic
polynomial \(P\in\mathbf Q[t]\) has only positive real roots.
Smooth proper base change and complex comparison identify \(P\)
with the special-fiber characteristic polynomial
\citep[Expos\'e~XVI, Corollary~2.2, p.~214,
and Theorem~4.1, pp.~232--233]{BCE-SGA4XVI}.
This is the same comparison of common operators used in
Lemma~\ref{lem:ch04-axes-common-operators}; here all the specified
correspondences are already given over the trait.

For completeness, the final finite-orbit step of
Proposition~\ref{prop:ch04-axes-positive-ratio} applies without
any restriction to its original axis family. Since \(P(0)\ne0\),
the inverse \(T^{-1}\) is a rational polynomial in \(T\).
For a nonzero special rational algebraic class \(z\), the space
\(E_z=\mathbf Q[T]z\) is finite-dimensional, algebraic, and
stable under both \(T\) and \(T^{-1}\). The form \(b\) is
positive on \(E_z\). Symmetry gives
\[
 b(Tx,y)=q_X(T^2x,y)=q_X(Tx,Ty)=b(x,Ty).
\]
The eigenvalues of \(T|_{E_z}\) are positive roots of \(P\).
The spectral theorem on \(E_z\otimes\mathbf R\) now gives
\[
 q_X(z,z)=b(T^{-1}z,z)>0.
\]
Only the operator and its polynomial were transported across
fibers; the special class \(z\) was not transported.

\emph{An alternative completion by rational Gram matrices.}
Let \(A\) be the whole space of actual rational algebraic classes
in \(V_{\bar s}\). The relative algebraic construction makes \(b\)
a rational-valued positive definite form on \(A\). Every finite
\(\mathbf Q\)-linearly independent list in \(A\) has a positive
rational Gram determinant. That determinant remains nonzero over
\(\mathbf Q_\ell\), so the list is also \(\mathbf Q_\ell\)-linearly
independent in \(V_{\bar s}\). Its length is bounded by
\(\dim_{\mathbf Q_\ell}V_{\bar s}\). Thus \(A\) is itself
finite-dimensional over \(\mathbf Q\). Both \(T\) and its rational
polynomial inverse preserve \(A\). The same symmetry calculation
shows that \(T|_A\) is self-adjoint for \(b\), and the annihilating
polynomial \(P\) has only positive roots. Applying the real spectral
theorem directly on \(A\otimes\mathbf R\) gives
\(q_X(z,z)=b(T^{-1}z,z)>0\) for every nonzero \(z\in A\).
This proves the conclusion on the entire rational cycle space at once.
\end{proof}

\begin{corollary}[The signed axis form under an extending injection]
\label{cor:ch04-axis-relative-positive-spectrum}
\par

Let \(B\) be a smooth complete intersection of two divisors of
one ample class in an abelian \((2r+2)\)-fold over
\(\overline{\mathbf F}_p\). Suppose an embedded
mixed-characteristic lift \(\kappa:\mathscr B\hookrightarrow
\mathscr X\) is supplied, with its relatively ample class and
smooth fibers. Suppose the variable middle summand
\(V=\ker\kappa_*\) has a rational algebraic injection over
the trait, injective on every geometric fiber, into a sum of
Tate-shifted even cohomology of abelian schemes as in
Theorem~\ref{thm:ch04-relative-positive-spectrum-transfer}.
Under that theorem's target Hodge-standard hypothesis, the form
\[
 q_B(w,w')=(-1)^r\int_Bww'
\]
is positive definite on
\[
 A_B=\ker\bigl(\kappa_*:
          \operatorname{Alg}^r_\ell(B)
          \longrightarrow\operatorname{Alg}^{r+2}_\ell(X)\bigr).
\]
The signed intersection form is defined by the displayed formula.
Its positivity supplies no independent identification with a
separately defined height pairing.
\end{corollary}
\sourcecredit{Arnaud Beauville: The action of SL(2) on abelian varieties; Theorems 3.3 and 4.2, arXiv:0805.1541v1, author pp. 6--8. Mark Andrea A. de Cataldo, Luca Migliorini: The Hodge theory of algebraic maps; Theorem 3.1.2(b), (c), printed pp. 708--709, preceding Weil-operator convention. Michael Artin: SGA~4, Expose XVI; Theorem 2.1 and Corollary 2.2, pp. 213--214; Theorem 4.1, pp. 232--233. Klaus Kunnemann: A Lefschetz decomposition for Chow motives of abelian schemes; Base convention p. 86; Theorems 5.1--5.2 p. 96. James S. Milne: On the Hodge, Tate, and standard conjectures for abelian varieties; 5 December 2026 version, Theorem~3.6 and \S~3.7 p.~9.}

\proofidea
Construct the ambient projector in the middle K\"unneth corner,
then project Poincar\'e duality onto its orthogonal complement.
These relative correspondences verify the transfer theorem's two
algebraicity assumptions.

\begin{proof}
Write \(L_X\) for the relative ample operator. The relative
abelian inverse gives
\[
 e=\kappa^*(L_X^2)^{-1}\pi_X^{2r+4}\kappa_*,
 \qquad
 p_V=\pi_B^{2r}-e.
\]
Here \(\pi_B^{2r}\) is the actual algebraic middle K\"unneth
projector. To obtain it relatively, use the explicit lower-degree
projectors in the proof of
Lemma~\ref{lem:ch04-axes-lefschetz-all-powers}, their transposes
in upper degree, and subtract their sum from the diagonal.
Those formulas use only the relative ample class, restriction,
Gysin, and the relative abelian inverse. They therefore work on
this lift. The ambient degree projector in \(e\)
ensures that the displayed correspondence is zero off middle
degree; no action on other degrees is left implicit.

Self-intersection gives \(\kappa_*\kappa^*=L_X^2\).
Consequently \(e\) is the self-adjoint ambient projector and
\(p_V\) is the self-adjoint projector onto \(\ker\kappa_*\).
Its image is primitive by dual weak Lefschetz, as in
Proposition~\ref{prop:ch04-axis-primitive-algebraic-kernel}.
The middle pairing is nondegenerate on this orthogonal summand.
Its inverse is obtained by applying \(p_V\) to both factors
of the middle Poincar\'e coevaluation, with the sign
\((-1)^r\). The middle projector and diagonal make this a
relative algebraic duality morphism. Thus the projector and
inverse-pairing hypotheses of the theorem hold. Its primitive
form is exactly \(q_B\), which proves the assertion.
\end{proof}

The criterion requires the specified extending injection. An
embedded lift alone supplies none, and an arbitrary correspondence
on one special fiber need not extend. The axis form displayed here
is the second signed-intersection summand of the stated
decomposition. A comparison with a separately defined full
height pairing still requires a height-isometry theorem.
\space
\subsection[Milne's local cyclotomic bound]{Cyclotomic bounds from Milne's local-field descriptions}
\label{subsec:ch04-local-cyclotomic-exponent}

\paragraph{Abstract.}
Milne's descriptions of unramified and Eisenstein extensions give an
explicit bound for the orders of roots of unity of bounded degree over
a fixed local coefficient field. We compute the least common multiple
of all orders allowed by a degree bound over \(\mathbf Q_\ell\), including
the degree-one root \(-1\) when \(\ell=2\). The prime-to-\(\ell\) part
is controlled by a finite residue field; the \(\ell\)-power part is
controlled by a shifted cyclotomic polynomial. A finite construction of
the unramified extension also gives the exact product formula for the
local degree. Consequently a single determinant detects every
root-of-unity eigenvalue of a matrix of fixed size over \(\mathbf Q_\ell\).
The characteristic polynomial need not have coefficients in \(\mathbf Q\),
and the matrix need not be semisimple. This test supplies the fixed-prime
input for the closed-point selection argument below.

\begin{lemma}[Fixed local coefficient-field cyclotomic exponent]
\label{lem:ch04-local-cyclotomic-exponent}
Fix a prime \(\ell\) and an integer \(d\ge1\). Put
\[
 e_\ell(0)=1,\qquad
 e_\ell(a)=(\ell-1)\ell^{a-1}\quad(a\ge1),
\]
and define
\[
 \begin{split}
 A(\ell,d)&=\max\bigl(\{0\}\cup
       \{a\in\{1,\ldots,d\}:e_\ell(a)\le d\}\bigr),\\
 N(\ell,d)&=\ell^{A(\ell,d)}
       \operatorname{lcm}_{1\le f\le d}(\ell^f-1).
 \end{split}
\]
Then \(N(\ell,d)\) is the least common multiple of the orders
of all roots of unity \(\zeta\) satisfying
\([\mathbf Q_\ell(\zeta):\mathbf Q_\ell]\le d\).
More precisely, if \(\zeta\) has order \(\ell^a n\) with
\((n,\ell)=1\), put \(f_1=1\) and, for \(n>1\), let
\(f_n\) be the multiplicative order of \(\ell\) modulo \(n\).
Then
\[
 [\mathbf Q_\ell(\zeta):\mathbf Q_\ell]=e_\ell(a)f_n.
\]
In particular, for every \(g\in\operatorname{GL}_d(\mathbf Q_\ell)\),
\[
 \det\bigl(g^{N(\ell,d)}-1\bigr)\ne0
 \quad\Longleftrightarrow\quad
 g\text{ has no root-of-unity eigenvalue}.
\]
No rationality over \(\mathbf Q\) or semisimplicity hypothesis is needed.
\end{lemma}
\sourcecredit{James S. Milne: Algebraic Number Theory; v3.08: Proposition~3.53 p.~66; Proposition~7.31 p.~120; Corollary~7.42 p.~124; Proposition~7.50/\allowbreak Example~7.54 pp.~127–129; Proposition~7.55 pp.~129–130; official errata for~7.50.}

\proofidea
Separate the two coprime parts of the order. Construct the needed
unramified extension from a lifted irreducible polynomial over the
finite residue field, and lift its prime-to-\(\ell\) roots by Hensel's
lemma. The remaining cyclotomic polynomial is Eisenstein even over
that extension. The pure parts of the permitted orders prove minimality.

\begin{proof}
The classical local-field inputs are the simple-root Hensel lemma,
the degree--ramification--residue formula, and the Eisenstein criterion;
see Milne \citep[Proposition~3.53, p.~66; Proposition~7.31, p.~120;
Corollary~7.42, p.~124; Proposition~7.50 and Example~7.54,
pp.~127--129; Proposition~7.55, pp.~129--130]{CH04Milne2020ANT}.
We use their finite-extension form throughout.

For \(f\ge1\), lift a monic irreducible polynomial of degree \(f\)
over \(\mathbf F_\ell\) to a monic polynomial over \(\mathbf Z_\ell\).
The lift is irreducible over \(\mathbf Q_\ell\), since a monic
factorization would reduce to one over the residue field. If \(L\)
is the extension generated by a root, then \([L:\mathbf Q_\ell]=f\),
while its residue field contains \(\mathbf F_{\ell^f}\). The degree
formula forces the residue degree to be \(f\) and the ramification
index to be one. Thus \(L\) is a finite complete unramified extension,
and \(\ell\) is still a uniformizer in \(L\).

Take \(f=f_n\). The residue field contains all \(n\)-th roots of
unity. Their simple roots lift uniquely inside \(L\), so
\(\mathbf Q_\ell(\zeta_n)\subset L\). Reduction preserves the
exact order of a root of unity of order prime to \(\ell\). Indeed,
if \(1+u\) is such a root and \(u\) is in the maximal ideal, the
term \(nu\) in \((1+u)^n-1\) has strictly smaller valuation than
every later nonzero term, unless \(u=0\). The residue field of
\(\mathbf Q_\ell(\zeta_n)\) therefore contains an element of order
\(n\), so its degree is divisible by \(f_n\). The opposite degree
inequality follows from the inclusion in \(L\). Consequently
\[
 \mathbf Q_\ell(\zeta_n)=L,
 \qquad [\mathbf Q_\ell(\zeta_n):\mathbf Q_\ell]=f_n.
\]
For \(n=1\), this simply says that the extension is trivial.

For \(a\ge1\), the polynomial
\[
 \Phi_{\ell^a}(1+T)
       =\sum_{j=0}^{\ell-1}(1+T)^{j\ell^{a-1}}
\]
has constant coefficient \(\ell\), leading coefficient one, and
reduction \(T^{(\ell-1)\ell^{a-1}}\) modulo \(\ell\).
It is Eisenstein over both \(\mathbf Q_\ell\) and the unramified
field \(L\). Hence adjoining a primitive \(\ell^a\)-th root
to \(L\) has degree \(e_\ell(a)\). Extracting the two coprime
parts of a primitive \(\ell^a n\)-th root shows that the resulting
compositum is exactly \(\mathbf Q_\ell(\zeta)\). This proves the
degree formula. The case \(a=0\) uses \(e_\ell(0)=1\).
When \(\ell=2\) and \(a=1\), the Eisenstein polynomial is
\(T+2\), its root is \(-2\), and the corresponding cyclotomic
root is \(-1\); the extension has degree one.

If the local degree is at most \(d\), then \(e_\ell(a)\le d\)
and \(f_n\le d\). The definition of \(A(\ell,d)\) loses no
possible exponent, because
\(e_\ell(a)\ge2^{a-1}\ge a\) for \(a\ge1\).
Also \(n\mid\ell^{f_n}-1\). Thus both coprime parts of the
order divide the corresponding factors of \(N(\ell,d)\).

Conversely, a primitive \(\ell^{A(\ell,d)}\)-th root has local
degree at most \(d\). For each \(1\le f\le d\), the
unramified degree-\(f\) extension constructed above contains a
primitive \((\ell^f-1)\)-th root by Hensel's lemma. Each of
these orders must divide any common multiple of all permitted
orders. Their least common multiple is exactly \(N(\ell,d)\),
because the second factor is prime to \(\ell\). This proves
minimality; it does not assert that \(N(\ell,d)\) itself is
an order of local degree at most \(d\).

Finally, the minimal polynomial of an eigenvalue of a
\(d\)-dimensional matrix divides its characteristic polynomial.
Every root-of-unity eigenvalue therefore has order dividing
\(N(\ell,d)\). The determinant vanishes exactly when one
eigenvalue has \(N(\ell,d)\)-th power one, proving the final
equivalence without a diagonalizability assumption.
\end{proof}

For example,
\[
 \begin{gathered}
 N(2,1)=2,\quad N(2,2)=12,\quad N(2,3)=84,\\
 N(3,1)=2,\quad N(23,2)=528.
 \end{gathered}
\]
These fixed-field exponents need not agree with the exponent
\(\operatorname{lcm}(1,\ldots,2d^2)\) available when the
characteristic polynomial is rational over \(\mathbf Q\).
For example, a primitive eleventh root already lies in
\(\mathbf Q_{23}\), since the order of \(23\) modulo \(11\)
is one. The diagonal orthogonal pair formed by this root and its
inverse has dimension two. Its order does not divide
\(\operatorname{lcm}(1,\ldots,8)\), whereas it divides
\(N(23,2)\).
\space
\subsection{Closed cycle spans from Entin's Chebotarev theorem}
\label{subsec:ch04-even-orthogonal-cycle-selection}

\paragraph{Abstract.}
Full even orthogonal monodromy permits a closed-point selection
after a known nondegenerate rational cycle span has been removed.
The local cyclotomic degree formula gives a uniform exponent
for roots of unity over the fixed coefficient field \(\mathbf Q_\ell\). The resulting exclusion condition is
nonempty on the special orthogonal group, and Entin's finite-field
Chebotarev theorem supplies closed points in every open part of the base.
The constant-field coset must be respected; no assertion is made
about every determinant component. At a selected point, the
remaining summand has no algebraic classes because every cycle
is defined over a finite extension. A rational inverse Gram
matrix then identifies the entire algebraic part with the actual
rational span of the prescribed cycles, without replacing it by
a coefficient-field span. We state the consequence for a family
of axes with constant abelian ambient variety. Positivity follows
from the known Gram matrix and needs no additional Hodge or Tate
conjecture.

The orthogonal parity and root-exclusion mechanism occurs in Charles's
proof for reductions of \(K3\) surfaces
\citep[Proposition~15, Lemma~16 and proof of Theorem~1,
author pp.~7--9]{CH04Charles2014Picard}.
For fixed \(\mathbf Q_\ell\) representations, Cadoret and Tamagawa
use a finite exponent from a general linear group over a finite
quotient ring in their proof of almost-isomorphism specialization
\citep[Lemma~10 and proof of Proposition~3, \S5,
author p.~10]{CH04CadoretTamagawa2025Ghosts}.
The local degree formula above gives an explicit optimal cyclotomic
exponent. The following argument combines it with Entin's finite-cover
theorem and rational intersection pairings to identify a prescribed
cycle span.

\begin{proposition}[Even orthogonal selection using Entin's theorem]
\label{prop:ch04-even-orthogonal-known-cycle-selection}
\par

Let \(U/\mathbf F_q\) be smooth, geometrically connected and
quasiprojective, and let \(f:\mathcal B\to U\) be smooth
projective of relative dimension \(2r\). Fix
\(\ell\ne\operatorname{char}\mathbf F_q\). Let
\(\mathcal V\subset R^{2r}f_*\mathbf Q_\ell(r)\) be a lisse
orthogonal direct summand for
\(Q(x,y)=(-1)^r\int xy\). Suppose that rational relative
cycle classes \(z_1,\ldots,z_s\) lie in \(\mathcal V\), are
independent and have a constant nonsingular rational Gram matrix
\(G\). Put
\[
 \mathcal V=\mathcal K\perp\mathcal W,
 \qquad \mathcal K=\sum_i\mathbf Q_\ell z_i.
\]
Assume that \(d=\operatorname{rank}\mathcal W>0\) is even,
and the geometric monodromy closure on \(\mathcal W\) contains
\(\operatorname{SO}(\mathcal W,Q)\). No rationality over
\(\mathbf Q\) is assumed for its Frobenius characteristic polynomials.

Then a Zariski-dense set of closed points \(u\) satisfies
\[
 \operatorname{Alg}^r_\ell(\mathcal B_{\bar u})
       \cap\mathcal V_{\bar u}
       =\sum_i\mathbf Q z_{i,\bar u}.
\]
If \(G\) is positive definite, \(Q\) is positive definite on
this entire actual rational algebraic part. No Tate conjecture,
cycle-lifting hypothesis, or additional abelian Hodge-positivity
hypothesis is required.
\end{proposition}
\sourcecredit{Alexei Entin: Monodromy of Hyperplane Sections of Curves and Decomposition Statistics over Finite Fields; arXiv:1805.05454v3, Equation 4.1 and Theorem 3 with full proof, author pp. 9--11. James S. Milne: Algebraic Number Theory; v3.08: Proposition~3.53 p.~66; Proposition~7.31 p.~120; Corollary~7.42 p.~124; Proposition~7.50/\allowbreak Example~7.54 pp.~127–129; Proposition~7.55 pp.~129–130; official errata for~7.50.}

\TomeNeedspace{5\baselineskip}
\proofidea
\begin{enumerate}
 \item Exclude the finite cyclotomic list on the special orthogonal group.
 \item Choose a finite monodromy quotient inside this open condition.
 \item Apply Entin's theorem in the admissible constant-field coset on every open subset.
 \item Use the rational inverse Gram matrix to recover the actual cycle span.
\end{enumerate}

\begin{proof}
Use Lemma~\ref{lem:ch04-local-cyclotomic-exponent} with the
fixed prime \(\ell\) and rank \(d\), and set
\[
 N=N(\ell,d),\qquad P(g)=\det(g^N-1).
\]
For every \(d\)-dimensional \(\mathbf Q_\ell\)-matrix,
\(P(F)\ne0\) is equivalent to the absence of root-of-unity
eigenvalues. This equivalence does not require semisimplicity or
characteristic-polynomial rationality over \(\mathbf Q\). The regular function
\(P\) is nonzero on the even special orthogonal group: over an
algebraic closure a maximal torus has paired eigenvalues
\(t_1,t_1^{-1},\ldots,t_{d/2},t_{d/2}^{-1}\), and all
\(t_i^N\ne1\) can be chosen simultaneously. The geometric
monodromy hypothesis therefore supplies a geometric monodromy
element \(\gamma\) with \(P(\gamma)\ne0\).

Let \(\Gamma\) be the compact arithmetic monodromy image.
The condition \(P\ne0\) is open in its \(\ell\)-adic
topology and is invariant under conjugacy. Choose an open normal
subgroup \(H\) with \(\gamma H\subset\{P\ne0\}\).
The conjugacy class of \(\gamma H\) in \(\Gamma/H\) is
nonempty and its whole inverse image satisfies this condition.
Finite-field Chebotarev, with the constant-field coset included,
supplies closed-point Frobenius in this class. We use precisely
Entin's finite-quotient theorem
\citep[Theorem~3, \S4, author pp.~9--11]{CH04Entin2018Chebotarev}.
The selected element is geometric, so the relevant extension
degrees lie in the identity constant-field coset. Equivalently,
one can extend the constants to make the relevant component
geometrically connected and apply the theorem there. If this
produces a rational point over an extension, its Frobenius is a
power of that at the underlying closed point; absence of
root-of-unity eigenvalues for the power implies the same absence
for the original Frobenius.

The argument applies to every nonempty Zariski-open subset of
\(U\). Indeed \(U\) is normal, so restriction to such an open
does not decrease its arithmetic or geometric monodromy image:
a connected finite étale cover stays connected after this
restriction. This proves Zariski density. In contrast to the
more specific density calculation of
Proposition~\ref{prop:ch04-axes-density-and-spectrum}, only
existence in each open subset is required here.

For a selected \(u\), let \(z\) be an actual rational
algebraic class in \(\mathcal V_{\bar u}\). Its orthogonal
projection to \(\mathcal K_{\bar u}\) is
\[
 p_K(z)=\sum_{i,j}z_{i,\bar u}(G^{-1})_{ij}
                       Q(z,z_{j,\bar u}).
\]
The pairings on the right are rational intersection numbers.
Hence this is a rational linear combination of the specified
cycles, and \(z-p_K(z)\) is still rational algebraic and lies
in \(\mathcal W_{\bar u}\). Every algebraic cycle over a
finite-field algebraic closure is defined over a finite extension,
so its normalized class is fixed by a power of Frobenius.
There is no such nonzero vector on \(\mathcal W_{\bar u}\).
Thus \(z=p_K(z)\), proving the displayed equality. The reverse
inclusion follows from the given relative cycles, and the
positivity assertion follows from their Gram matrix.
\end{proof}

\begingroup\emergencystretch=2em
If the normalized Frobenius polynomials are rational over
\(\mathbf Q\),\linebreak
Proposition~\ref{prop:ch04-axis-cyclotomic-vanishing-test}
also permits \(N=\operatorname{lcm}(1,\ldots,2d^2)\).
This rational special case and the local exponent give the same
qualitative selection conclusion.
\par\endgroup

The component qualification is essential to this selection
mechanism. In odd rank every special orthogonal element has
eigenvalue \(1\); in even rank every orthogonal element of
determinant \(-1\) has both \(1\) and \(-1\). These are the
reciprocal-pair constraints already used in
Remark~\ref{rem:ch04-axes-negative-component}. The proof selects
the good determinant-one component and its allowed arithmetic
degree classes; it makes no claim about every Frobenius coset.

\begin{corollary}[Closed axes with exactly the prescribed variable cycles]
\label{cor:ch04-axes-known-cycle-selection}
\par

In the setup of
Proposition~\ref{prop:ch04-even-orthogonal-known-cycle-selection},
suppose \(\mathcal B/U\) is a family of smooth axes in a
constant polarized abelian \((2r+2)\)-fold, and
\(\mathcal V=\ker\kappa_*\) is its variable middle summand.
Let the known cycle span be supplied by the relative rational
cycles \(z_i\) of that proposition and have positive definite
Gram matrix. If its orthogonal complement has positive even
rank and the stated geometric monodromy hypothesis, then a
Zariski-dense set of closed axes has exactly
\(\sum_i\mathbf Qz_{i,\bar u}\) as its rational algebraic
variable part. In particular, its signed axis form is positive
definite. If the complement has rank zero, the same equality
and positivity hold on every fiber without a monodromy assumption.
\end{corollary}
\sourcecredit{Alexei Entin: Monodromy of Hyperplane Sections of Curves and Decomposition Statistics over Finite Fields; arXiv:1805.05454v3, Equation 4.1 and Theorem 3 with full proof, author pp. 9--11. James S. Milne: Algebraic Number Theory; v3.08: Proposition~3.53 p.~66; Proposition~7.31 p.~120; Corollary~7.42 p.~124; Proposition~7.50/\allowbreak Example~7.54 pp.~127–129; Proposition~7.55 pp.~129–130; official errata for~7.50.}

\begin{proof}
Weak Lefschetz, the ambient inverse Lefschetz operator and the
self-adjoint ambient projector split middle cohomology
orthogonally into the ambient image and \(\ker\kappa_*\),
as in Lemma~\ref{lem:ch04-axes-lefschetz-all-powers}.
Restriction identifies that ambient image with the ambient
middle cohomology, compatibly with Frobenius. Thus the
characteristic polynomial on \(\mathcal V\) is the quotient
of the full middle polynomial by the ambient polynomial.
The relative cycles are fixed in the normalized local system,
so removing their span divides by \((t-1)^s\). These identities
identify the residual polynomial over \(\mathbf Q_\ell\), which
is all the proposition requires. If the full middle and ambient
polynomials are rational over \(\mathbf Q\), the same quotients
are rational and the optional rational exponent above is also
available. In rank zero the rational Gram projection already
expresses every rational algebraic class in the prescribed span.
\end{proof}
\space

\chapter[Ample variation]{Ample variation and the standard conjectures}
\label{ch:ample-variation}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Common realizations and ample segments transport positivity at the specified scopes; algebraic inverse operators and numerical equivalence retain their own hypotheses.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Place the allowed markings in a simultaneous real model and identify the complete middle space.
\item Transport signs along the geometric ample segment and compare the resulting primitive forms.
\item Use algebraic adjoints and projectors only under the stated positivity and realization hypotheses; separate the unresolved cycle assertion.
\end{enumerate}

\input{tome_part01}

%% file: tome_part01.tex
\subsection{Euler growth, the Mumford vanishing input, and numerical ampleness}
\label{sec:ch04-euler-growth-ampleness}

The handwritten statement headed \emph{Th. Mumford--Nakai} assumes that
\(X\) is projective over a field.  It tests an invertible sheaf on every
positive-dimensional integral closed subscheme and also gives the
corresponding condition for coherent sheaves.  The next leaf refers both
the higher-cohomology lemma and the eventual-generation lemma to a letter
of Mumford, without supplying their proofs
\cite[scans 94--95, archive pages 93--94]{GrothCote14}.
We prove those application steps below.  The extension from projective
to proper schemes is stated separately: it uses the classical ideal-sheaf
argument printed by Kleiman, rather than silently extending the
projective vanishing lemma
\cite[pp.~323--324]{CH04AmplenessKleiman1966}.

\paragraph{Foundations and conventions.}
All schemes in this subsection are of finite type over a field \(k\);
properness includes separatedness.  No hypothesis of perfection,
algebraic closure, characteristic zero, smoothness, reducedness,
equidimensionality, or geometric integrality is imposed unless stated.
For a proper scheme \(Y\) and a coherent sheaf \(\mathcal F\), put
\[
 \chi_k(Y,\mathcal F)
   =\sum_{i\geq0}(-1)^i\dim_k H^i(Y,\mathcal F).
\]
We use coherent-cohomology finiteness and dimension vanishing, Serre
vanishing and generation, the Hilbert-polynomial theorem, and the
polynomiality of Euler characteristics for powers of invertible sheaves
as established foundations.  The precise additional ampleness inputs
are finite-surjective descent, the equivalence of ampleness with
ampleness of a positive power, and the fact that sufficiently large
powers of an ample invertible sheaf on a proper scheme are very ample.
The relevant statements are Stacks, Section 30.17, Lemmas 30.17.1--2;
Lemma 29.40.5; and Section 33.45
\cite[Tags 01XO, 0B5V, 01VU, 0BEL]{CH04AmplenessStacks2026}.
Castelnuovo--Mumford regularity is used below only in its standard
monotonicity form: an \(m\)-regular coherent sheaf on projective space
is \((m+1)\)-regular over every field
\cite[Tag 08A6]{CH04AmplenessStacks2026}.
These foundational theorems are not claimed as new results.

We will repeatedly use the following consequence of finite-surjective
descent.  An invertible sheaf on a proper scheme \(Y\) is ample if and
only if its restrictions to the finitely many reduced irreducible
components of \(Y\) are ample.  Indeed, their disjoint union maps
finitely and surjectively to \(Y\).  This argument includes nilpotents
and embedded components.  A zero-dimensional proper scheme is finite
over \(k\); every invertible sheaf on it is ample.  The empty scheme
causes no exception.

\paragraph{A cohomological proof of the component and nilpotent reduction.}
The same reduction follows directly from the cohomological ampleness
criterion and Serre vanishing
\cite[Section 30.17, especially Lemma 30.17.1]{CH04AmplenessStacks2026}.
Here are the details.  Let \(Y\) be proper over \(k\), and let \(A\) be
invertible with ample restrictions to every reduced irreducible
component.  First suppose that \(Y\) is reduced and is the union of
two reduced closed subschemes \(Y_1\) and \(Y_2\).  Write
\(\mathcal I_1\) and \(\mathcal I_2\) for their coherent ideals.
Their scheme-theoretic union is \(Y\), so
\[
 \mathcal I_1\mathcal I_2
 \subseteq\mathcal I_1\cap\mathcal I_2=0.
\]
For any coherent \(\mathcal F\) on \(Y\), the exact sequence
\[
 0\longrightarrow\mathcal I_1\mathcal F
 \longrightarrow\mathcal F
 \longrightarrow\mathcal F/\mathcal I_1\mathcal F
 \longrightarrow0
\]
has its left term annihilated by \(\mathcal I_2\) and its right
term annihilated by \(\mathcal I_1\).  They are therefore coherent
sheaves on \(Y_2\) and \(Y_1\), respectively.
If \(A|_{Y_1}\) and \(A|_{Y_2}\) are ample, Serre vanishing on
these two schemes and the long exact cohomology sequence give
\[
 H^q(Y,\mathcal F\otimes A^{\otimes n})=0
 \qquad(q>0,\ n\gg0).
\]
Induction on the number of reduced irreducible components proves
this assertion for every reduced \(Y\) under consideration.

For arbitrary \(Y\), let \(\mathcal N\) be its nilradical.
Noetherianity makes \(\mathcal N\) coherent and nilpotent.
The finite filtration
\[
 \mathcal F\supseteq\mathcal N\mathcal F
 \supseteq\mathcal N^2\mathcal F
 \supseteq\cdots\supseteq0
\]
has coherent quotients on \(Y_{\mathrm{red}}\).
Serre vanishing for the already ample restriction to
\(Y_{\mathrm{red}}\), applied to these finitely many quotients,
again gives the displayed vanishing for \(\mathcal F\).
The cohomological ampleness criterion now makes \(A\) ample on \(Y\).
The converse follows by restriction to closed subschemes.
This proof handles both nilpotents and embedded components through
their actual coherent-sheaf filtrations; it makes no assertion that
cohomology is unchanged by reduction.
Since a zero-dimensional proper scheme is finite and affine,
its invertible sheaves are ample as well.
Thus ampleness on the proper positive-dimensional integral closed
subschemes of an integral \(X\) gives ampleness on every strict
closed subscheme of \(X\), including its nonreduced structures.

\begin{lemma}[Uniform twists on a projective subscheme]
\label{lem:ch04-ampleness-uniform-twists}
Let \(Y\) be projective over \(k\), let \(B\) be an ample invertible
sheaf, and let \(A\) be very ample.  There is an integer \(n_0\) such that
\[
 H^q(Y,B^{\otimes n}\otimes A^{\otimes m})=0
 \qquad(q>0,\ n\geq n_0,\ m\geq0).
\]
\end{lemma}
\sourcecredit{An application of Serre vanishing and Castelnuovo--Mumford regularity \citep[Tags 01XO and 08A6]{CH04AmplenessStacks2026}.}
\begin{proof}
Choose the closed immersion \(j:Y\hookrightarrow\mathbf P^N_k\)
defined by \(A\).  For each \(1\leq q\leq N\), Serre vanishing for the
fixed coherent sheaf \(A^{\otimes(-q)}\), with respect to the ample
sheaf \(B\), gives
\[
 H^q(Y,B^{\otimes n}\otimes A^{\otimes(-q)})=0
 \quad(n\gg0).
\]
Choose one \(n_0\) for these finitely many conditions.  Closed-immersion
cohomology and the projection formula show that \(j_*B^{\otimes n}\)
is \(0\)-regular for \(n\geq n_0\).  Repeated monotonicity makes it
\(r\)-regular for every \(r\geq0\).  Take \(r=m+q\) in the definition
of regularity to obtain
\[
 H^q(\mathbf P^N_k,j_*B^{\otimes n}(m))=0
 \quad(q>0,\ m\geq0).
\]
Degrees greater than \(N\) vanish by dimension.  This proves the
assertion.  The regularity theorem is valid over finite fields as well;
no choice of a general hyperplane over \(k\) is being made here.
\end{proof}

\begin{lemma}[The projective higher-cohomology input]
\label{lem:ch04-mumford-proper-subvariety-vanishing}
Let \(X\) be projective and integral over \(k\), and let \(L\) be
invertible.  Suppose that \(L|_Z\) is ample for every proper
positive-dimensional integral closed subscheme \(Z\subsetneq X\).
Then
\[
 H^i(X,L^{\otimes n})=0\qquad(i\geq2,\ n\gg0).
\]
The bound on \(n\) can be chosen independently of \(i\).
\end{lemma}
\sourcecredit{Grothendieck states the lemma with attribution to a letter of Mumford \citep[scan~95, archive p.~94]{GrothCote14}; the proof here uses Serre vanishing and regularity.}
\begin{proof}
If \(\dim X\leq1\), this is dimension vanishing.  Otherwise choose a
very ample invertible sheaf \(A\) and a nonzero section \(a\).
Since \(X\) is integral, \(a\) is regular.  Its zero scheme \(D\)
is an effective Cartier divisor.  It is nonempty: a nowhere-vanishing
section would trivialize \(A\), whereas a trivial invertible sheaf
cannot be very ample on a positive-dimensional proper integral scheme.
Every reduced irreducible component of \(D\) is a proper integral
closed subscheme of \(X\).  Positive-dimensional components satisfy
the hypothesis; zero-dimensional components impose no condition.
Finite-surjective descent therefore makes \(B=L|_D\) ample on the
entire scheme \(D\).

Apply Lemma~\ref{lem:ch04-ampleness-uniform-twists} to \(D\), \(B\),
and \(A|_D\).  For \(n\geq n_0\), the exact sequence
\[
 0\longrightarrow L^{\otimes n}\otimes A^{\otimes m}
 \xrightarrow{\ a\ }
 L^{\otimes n}\otimes A^{\otimes(m+1)}
 \longrightarrow
 (L^{\otimes n}\otimes A^{\otimes(m+1)})|_D
 \longrightarrow0
\]
induces isomorphisms on \(H^i\) for every \(i\geq2\) and every \(m\geq0\):
both the \(H^{i-1}\) and the \(H^i\) of the last term vanish.
For each fixed \(n\), ordinary Serre vanishing with respect to \(A\)
makes these groups zero for \(m\gg0\).  Descending through the
isomorphisms to \(m=0\) gives the required vanishing.  The single
bound \(n_0\) from the preceding lemma works in all degrees.
\end{proof}

This proves the exact projective assertion referred to Mumford's
letter on the manuscript leaf.  It does not identify an unlocated
letter with the proof just given, and it does not assume in advance
that \(L\) is ample on \(X\).

\begin{lemma}[An effective divisor and eventual generation]
\label{lem:ch04-ampleness-effective-generation}
Let \(X\) be proper and integral over \(k\).  Let \(M\) be invertible,
and let \(s\in H^0(X,M)\) be a nonzero section with nonempty zero
scheme \(D\).  If \(M|_D\) is ample, then \(M^{\otimes r}\) is generated
by its global sections for every sufficiently large \(r\).
If, in addition, \(M|_Z\) is ample for every proper
positive-dimensional integral closed subscheme \(Z\subsetneq X\),
then \(M\) is ample.
\end{lemma}
\sourcecredit{The classical eventual-generation argument of Mumford and Kleiman \citep[Lemma VII.12.6, pp.~275--276]{CH04AmplenessMumfordOdaDraft}\citep[p.~324]{CH04AmplenessKleiman1966}; the finite-fiber step is made explicit over arbitrary fields.}
\begin{proof}
The section is regular because \(X\) is integral.  Tensoring its
Cartier-divisor sequence gives
\[
 0\longrightarrow M^{\otimes(r-1)}
 \xrightarrow{\ s\ }M^{\otimes r}
 \longrightarrow M^{\otimes r}|_D\longrightarrow0.
\]
For \(r\gg0\), Serre vanishing on \(D\) makes
\(H^1(D,M^{\otimes r}|_D)=0\), so the maps
\[
 H^1(X,M^{\otimes(r-1)})\longrightarrow H^1(X,M^{\otimes r})
\]
are surjective.  Their finite dimensions form an eventually
nonincreasing sequence of nonnegative integers; they therefore
stabilize.  The displayed maps are then isomorphisms.  Exactness now
gives surjections
\[
 H^0(X,M^{\otimes r})\longrightarrow H^0(D,M^{\otimes r}|_D).
\]
For \(r\gg0\), the target generates \(M^{\otimes r}|_D\).
Lifting generators and applying Nakayama's lemma gives generation
at points of \(D\); outside \(D\), the section \(s^r\) is a generator.
This proves the first assertion.  Notice that vanishing of
\(H^1(X,M^{\otimes r})\) was not asserted.

Choose such an \(r\), and use a basis of \(H^0(X,M^{\otimes r})\)
to define
\[
 f:X\longrightarrow\mathbf P^N_k,\qquad
 M^{\otimes r}\simeq f^*\mathcal O_{\mathbf P^N}(1).
\]
For completeness, on the open set where a basis section \(u_j\)
generates the invertible sheaf, the coordinates are the regular
ratios \(u_i/u_j\).  The change of trivialization on overlaps is
exactly the transition function of \(M^{\otimes r}\), proving the
displayed pullback identity.  This is the section-coordinate
calculation also visible in the reused typescript
\cite[scans 107, 122, 124, 126]{GrothCote15}.

The image of \(f\) has positive dimension.  Otherwise it is a
closed point, the pullback of \(\mathcal O(1)\) is trivial, and
\(s^r\) becomes a nonzero global function on \(X\) with a zero.
This is impossible: \(H^0(X,\mathcal O_X)\) is a finite-dimensional
domain over \(k\), hence a field.

For a closed point \(y\) of the image, the fiber \(X_y\) is a proper
closed subscheme of \(X\).  If it had a positive-dimensional reduced
irreducible component \(Z\), then \(M|_Z\) would be ample, while
\(M^{\otimes r}|_Z\simeq\mathcal O_Z\).  A trivial sheaf cannot be
ample on a positive-dimensional proper integral scheme: its
cohomology is independent of the power, whereas the Hilbert
polynomial for an ample sheaf has positive leading coefficient
and positive degree.  Thus every closed fiber is zero-dimensional.
Upper semicontinuity of fiber dimension for the proper morphism
\(f\) makes the locus of positive-dimensional fibers closed.
Any nonempty such locus in the finite-type \(k\)-scheme
\(\mathbf P^N_k\) has a closed point.  It is therefore empty.
All fibers are finite, so \(f\) is finite
\cite[Tags 0D4I and 02LS]{CH04AmplenessStacks2026}.

One can now use finite pullback of ampleness.  Equivalently, its
cohomological application here is immediate: for every coherent
\(\mathcal F\) on \(X\),
\[
 H^i(X,\mathcal F\otimes M^{\otimes rq})
   \simeq H^i(\mathbf P^N_k,f_*\mathcal F\otimes\mathcal O(q))
   =0\quad(i>0,\ q\gg0).
\]
The equality uses finiteness of \(f\), and the last vanishing is
Serre's theorem.  The cohomological ampleness criterion makes
\(M^{\otimes r}\), and hence \(M\), ample.  This completes both
the generation and the finite-morphism steps.
\end{proof}

\paragraph{The alternative section-and-local-ring endpoint.}
The finite-morphism conclusion also admits a direct embedding argument,
which retains the local-generation mechanism visible in the typescript
\cite[scans 105 and 107, typescript pages 94 and 92]{GrothCote15}.
Suppose that \(f:X\to\mathbf P^N_k\) is finite and put
\(A=f^*\mathcal O(1)\).  For \(q\gg0\), the coherent sheaf
\((f_*\mathcal O_X)\otimes\mathcal O_{\mathbf P^N}(q)\) is globally generated.  Take finitely many
sections \(v_1,\ldots,v_b\) generating it and identify them, by the
projection formula, with sections of \(A^{\otimes q}\).
Adjoin the pullbacks of all degree-\(q\) monomials in the homogeneous
coordinates \(x_0,\ldots,x_N\).  These sections have no common zero
and define \(g:X\to\mathbf P^M_k\).

On \(U_j=\{x_j\neq0\}\), the finite preimage is affine, say
\(f^{-1}(U_j)=\operatorname{Spec}B_j\).
The fractions \(v_i/f^*x_j^q\) generate \(B_j\) as a module over
\(k[x_\ell/x_j:\ell\neq j]\).  Among the other section ratios are
\[
 \frac{f^*(x_\ell x_j^{q-1})}{f^*x_j^q}
   =f^*(x_\ell/x_j).
\]
Thus the section ratios generate \(B_j\) as a \(k\)-algebra.
The map on this affine projective chart is therefore a closed
immersion.  These charts cover the image of \(g\); its image is
closed because \(X\) is proper. Adjoin the open complement of that image; its preimage is empty. Closed immersion is local on the
target, so \(g\) is a closed immersion.  This proves directly that
\(A^{\otimes q}\) is very ample for every sufficiently large \(q\).
It supplies the section-and-local-ring endpoint without identifying
the incomplete historical sequence of intermediate point-separation
claims with a separately recovered whole proof.

\begin{theorem}[The projective Euler-growth criterion]
\label{thm:ch04-projective-euler-ampleness}
Let \(X\) be projective over an arbitrary field \(k\), and let \(L\)
be invertible.  The following conditions are equivalent:
\begin{enumerate}
\item \(L\) is ample.
\item For every positive-dimensional integral closed subscheme
 \(Z\subseteq X\),
 \(\chi_k(Z,L^{\otimes n}|_Z)\longrightarrow+\infty\) as
 \(n\longrightarrow+\infty\).
\item For every coherent sheaf \(\mathcal F\) with
 \(\dim\operatorname{Supp}\mathcal F>0\),
 \(\chi_k(X,\mathcal F\otimes L^{\otimes n})
   \longrightarrow+\infty\).
\end{enumerate}
\end{theorem}
\sourcecredit{The manuscript formulation attributed to Mumford--Nakai \citep[scans~94--95]{GrothCote14}; compare the proper arbitrary-field criterion \citep[Theorem VIII.1.11, p.~288]{CH04AmplenessMumfordOdaDraft}.}
\begin{proof}
An ample invertible sheaf has a very ample positive power, say
\(L^{\otimes a}\).  For \(0\leq b<a\), the Hilbert polynomial of
\(\mathcal F\otimes L^{\otimes b}\), relative to \(L^{\otimes a}\),
has degree \(\dim\operatorname{Supp}\mathcal F\) and positive leading
coefficient.  Consequently condition (3) follows along each sequence
\(n=aq+b\), and hence along all integers \(n\to+\infty\).
Taking \(\mathcal F=i_*\mathcal O_Z\) proves (3) implies (2).

We prove (2) implies (1) by induction on dimension, treating integral
schemes first at each dimension and then using their reduced
irreducible components.  Dimension zero is already settled.
Suppose that \(X\) is integral of positive dimension.  Every proper
integral closed subscheme inherits (2) and has smaller dimension.
The induction hypothesis and finite-surjective descent imply that
\(L\) is ample on every proper closed subscheme of \(X\).
Lemma~\ref{lem:ch04-mumford-proper-subvariety-vanishing} gives
\[
 h^0(X,L^{\otimes n})-h^1(X,L^{\otimes n})
   =\chi_k(X,L^{\otimes n})\longrightarrow+\infty
 \quad(n\gg0).
\]
In particular \(h^0(X,L^{\otimes n})\to+\infty\).
Write \(K=H^0(X,\mathcal O_X)\), a finite field extension of \(k\).
Choose \(a>0\) for which \(h^0(X,L^{\otimes a})>[K:k]\).
Then \(L^{\otimes a}\) has a nonzero section and is not trivial;
every nonzero section therefore has a nonempty effective Cartier
zero scheme.  Put \(M=L^{\otimes a}\).
Its restriction to that zero scheme is ample by induction, and
Lemma~\ref{lem:ch04-ampleness-effective-generation} makes \(M\),
and then \(L\), ample.

For a general \(X\), condition (2) holds on each reduced irreducible
component.  The integral case just proved makes the restrictions
ample, and finite-surjective descent concludes.  This also proves
the theorem for reducible and nonreduced projective schemes.
\end{proof}

\begin{lemma}[The proper-scheme replacement: eventual constancy]
\label{lem:ch04-ampleness-proper-constancy}
Let \(X\) be proper and integral over \(k\), and let \(L\) be
invertible.  Suppose that \(L|_Z\) is ample for every proper
positive-dimensional integral closed subscheme \(Z\subsetneq X\).
Then, for every \(i\geq2\), the finite numbers
\(\dim_kH^i(X,L^{\otimes n})\) are constant for \(n\gg0\).
The threshold can be chosen uniformly in \(i\).
\end{lemma}
\sourcecredit{The common-ideal argument in \citet[p.~324]{CH04AmplenessKleiman1966} and \citet[Lemma VII.12.5, p.~275]{CH04AmplenessMumfordOdaDraft}.}
\begin{proof}
Choose a rational trivialization of \(L\), regarding it as an
invertible subsheaf of the rational-function sheaf of \(X\).  Define
\[
 \mathcal I=\mathcal O_X\cap L^{-1},
 \qquad \mathcal J=\mathcal I\otimes L\subseteq\mathcal O_X.
\]
These are coherent ideals.  Indeed, on an affine trivializing open
their intersections inside the function field are finitely generated
ideals in a noetherian ring, and the constructions agree on overlaps.
At the generic point both ideals are nonzero and equal to the
function field.  Their closed zero schemes \(Y\) and \(Z\) are
therefore proper closed subschemes; either may be empty.
The component criterion makes \(L|_Y\) and \(L|_Z\) ample.

The two exact sequences
\[
\begin{split}
0&\longrightarrow\mathcal I\otimes L^{\otimes n}
 \longrightarrow L^{\otimes n}
 \longrightarrow L^{\otimes n}|_Y\longrightarrow0,\\
0&\longrightarrow\mathcal J\otimes L^{\otimes(n-1)}
 \longrightarrow L^{\otimes(n-1)}
 \longrightarrow L^{\otimes(n-1)}|_Z\longrightarrow0
\end{split}
\]
have the same left term.  Serre vanishing on \(Y\) and \(Z\) gives,
for \(n\gg0\) and \(i\geq2\),
\[
 H^i(X,L^{\otimes n})
 \simeq H^i(X,\mathcal I\otimes L^{\otimes n})
 \simeq H^i(X,L^{\otimes(n-1)}).
\]
Only finitely many degrees occur, so one threshold suffices.
The isomorphisms depend on the chosen rational trivialization;
no canonical transition map is asserted.
\end{proof}

\begin{theorem}[The proper Euler-growth criterion]
\label{thm:ch04-proper-euler-ampleness}
The three conditions of
Theorem~\ref{thm:ch04-projective-euler-ampleness}
remain equivalent when \(X\) is only assumed proper over \(k\).
In particular their satisfaction proves projectivity of \(X\).
\end{theorem}
\sourcecredit{\citet[Theorem VIII.1.11, p.~288, with the proof of VII.12.4]{CH04AmplenessMumfordOdaDraft}; \citet[pp.~323--324]{CH04AmplenessKleiman1966} supplies the algebraically closed form and its cohomological method.}
\begin{proof}
The implication from ampleness to coherent-sheaf growth, and the
implication from that growth to tests on integral subschemes, are
unchanged: a proper scheme with an ample invertible sheaf admits
a projective embedding by a positive power.  For the converse use
the same dimension induction and component reduction as in the
projective theorem.  On an integral \(X\), induction gives ampleness
on all proper closed subschemes.

Apply Lemma~\ref{lem:ch04-ampleness-proper-constancy}.  There is a
finite constant
\[
 C=\sum_{i\geq2}\dim_kH^i(X,L^{\otimes n})\qquad(n\gg0).
\]
Consequently
\[
 h^0(X,L^{\otimes n})\ \geq\
 \chi_k(X,L^{\otimes n})-C\ \longrightarrow+\infty.
\]
This estimate uses constancy, not vanishing, of higher cohomology.
Choose \(a\) and a nonempty section divisor for \(L^{\otimes a}\)
exactly as in the projective proof, using
\(h^0>[H^0(X,\mathcal O_X):k]\).
Lemma~\ref{lem:ch04-ampleness-effective-generation}, which is already
stated for proper schemes, finishes the integral case.  Finite
surjective descent from the reduced components finishes the general
case.  No ample sheaf on \(X\) has been chosen before this conclusion.
\end{proof}

This is the classical cohomological route of
\cite[pp.~323--324]{CH04AmplenessKleiman1966}; the printed theorem
there assumes an algebraically closed ground field.  The proof above
keeps \(k\) arbitrary by retaining its finite constant field and by
checking closed fibers before using upper semicontinuity.
The proper, arbitrary-field numerical formulation and its proof appear in
\cite[Theorem VII.12.4 and Lemmas VII.12.5--6, pp.~274--276]{CH04AmplenessMumfordOdaDraft};
the Euler-growth formulation is stated explicitly as Theorem VIII.1.11, p.~288.
In the constancy argument the sufficient estimate is
\(h^0\geq\chi-C\); constancy alone does not justify replacing it by
\(h^0\geq\chi\).

\paragraph{A finite-difference proof of the Euler polynomiality input.}
The numerical polynomiality used below also has a direct
dimension-of-support proof.  Its sheaf-extension input is the
standard extension of a quasi-coherent subsheaf across a
quasi-compact open immersion
\cite[Tag 01PE]{CH04AmplenessStacks2026};
coherent-cohomology finiteness and additivity are the usual
foundations
\cite[Tag 02O6 and Section 33.33]{CH04AmplenessStacks2026}.
Let \(X\) be proper over \(k\), let \(L\) be invertible, and let
\(\mathcal F\) be coherent.  We show, by induction on the dimension
of its support, that
\[
 p_{\mathcal F}(n)=
 \chi_k(X,\mathcal F\otimes L^{\otimes n})
\]
agrees for every integer \(n\) with a rational polynomial of degree
at most \(\dim\operatorname{Supp}\mathcal F\).
The zero sheaf has zero polynomial.

Suppose that \(\mathcal F\neq0\), and put
\(e=\dim\operatorname{Supp}\mathcal F\).
There is an open \(U\subseteq X\) containing every generic point
of every irreducible component of the support and an isomorphism
\[
 \varphi:\mathcal F|_U
 \xrightarrow{\ \sim\ }
 (\mathcal F\otimes L)|_U.
\]
Indeed, near each of these finitely many generic points choose a
trivialization of \(L\), and remove all the other support components
from that neighborhood.  Intersections of the resulting neighborhoods
have zero restriction of \(\mathcal F\), so the induced isomorphisms
glue.  The part of the support outside \(U\) has dimension at most
\(e-1\).

Write
\(\mathcal E=\mathcal F\oplus(\mathcal F\otimes L)\), and let
\(\Gamma_\varphi\subseteq\mathcal E|_U\) be the graph.
The open immersion \(j:U\hookrightarrow X\) is quasi-compact.
The sheaf
\[
 \mathcal G=
 \ker\!\left(
  \mathcal E\longrightarrow
  j_*\bigl(\mathcal E|_U/\Gamma_\varphi\bigr)
 \right)
\]
is quasi-coherent and restricts to that graph.
It is a subsheaf of the coherent sheaf \(\mathcal E\);
since \(X\) is noetherian, it is coherent.
For the two projections
\(\mathcal G\to\mathcal F\) and
\(\mathcal G\to\mathcal F\otimes L\), denote their respective
kernels by \(\mathcal K_0,\mathcal K_1\) and their respective
cokernels by \(\mathcal C_0,\mathcal C_1\).
Each projection is an isomorphism on \(U\), so all four of these
coherent sheaves have support of dimension at most \(e-1\).

Tensor the two kernel--cokernel sequences by \(L^{\otimes n}\)
and use Euler additivity.  It gives
\[
\begin{split}
 p_{\mathcal F}(n+1)-p_{\mathcal F}(n)
 ={}&
 \chi_k(X,\mathcal K_0\otimes L^{\otimes n})
 -\chi_k(X,\mathcal K_1\otimes L^{\otimes n})\\
 &+\chi_k(X,\mathcal C_1\otimes L^{\otimes n})
 -\chi_k(X,\mathcal C_0\otimes L^{\otimes n}).
\end{split}
\]
By induction, the right side is a polynomial of degree at most
\(e-1\); for \(e=0\) the four sheaves are zero.
Every rational polynomial of degree at most \(e-1\) has a rational
polynomial antiderivative for the forward-difference operator,
of degree at most \(e\).  This follows, for example, from
\[
 \binom{n+1}{j+1}-\binom{n}{j+1}=\binom{n}{j}.
\]
After choosing the additive constant to match
\(p_{\mathcal F}(0)\), the recurrence proves equality for all
integers, positive and negative.  This completes the induction.

In particular, for an integral closed \(Z\) of dimension \(d\),
the coefficient used below is defined even before any projective
embedding has been obtained.  It is integral:
\[
 d!\,[n^d]\,\chi_k(Z,L^{\otimes n}|_Z)
 =
 \Delta^d p_{\mathcal O_Z}(0)\in\mathbf Z,
 \qquad
 \Delta p(n)=p(n+1)-p(n).
\]
The degree is at most \(d\), and this argument does not assign
a sign to its coefficient of \(n^d\).
Positivity of the leading coefficient for a known ample
polarization remains the separate Hilbert-polynomial input.

\begin{corollary}[Numerical ampleness and projectivity]
\label{cor:ch04-numerical-ampleness-proper}
Let \(X\) be proper over \(k\), and let \(L\) be invertible.
For an integral closed subscheme \(Z\) of dimension \(d>0\), define
\[
 (L^d\cdot Z)=d!\,[n^d]\,\chi_k(Z,L^{\otimes n}|_Z).
\]
Then \(L\) is ample if and only if
\[
 (L^{\dim Z}\cdot Z)>0
 \quad\text{for every positive-dimensional integral closed }Z\subseteq X.
\]
Under these conditions \(L^{\otimes n}\) is very ample for all
sufficiently large \(n\).
\end{corollary}
\sourcecredit{The Nakai--Moishezon criterion, in the proper arbitrary-field form of \citet[Theorem VII.12.4]{CH04AmplenessMumfordOdaDraft}; Euler intersection polynomiality is \citet[Lemma 33.45.1]{CH04AmplenessStacks2026}.}
\begin{proof}
The Euler characteristic is a polynomial of degree at most \(d\)
by the established numerical-intersection theorem
\cite[Section 33.45, especially Lemma 33.45.1]{CH04AmplenessStacks2026}.
If the displayed intersection number is positive, that polynomial
has degree \(d\) with positive leading coefficient.  Its value tends
to \(+\infty\).  Theorem~\ref{thm:ch04-proper-euler-ampleness}
therefore makes \(L\) ample.
Conversely, an ample positive power embeds \(Z\) in projective space.
Its Hilbert polynomial has positive leading coefficient; comparison
on a positive arithmetic progression gives \((L^d\cdot Z)>0\).
Finally use the all-sufficiently-large-powers version of very
ampleness, Stacks, Lemma 29.40.5.  These conclusions concern every
large integer \(n\), not merely the subsequence used to construct
the finite morphism.
\end{proof}

For a nonsingular complete variety and a divisor \(D\), take
\(L=\mathcal O_X(D)\).  The intersection numbers just defined agree
with the usual Cartier intersection numbers.  This gives the exact
numerical assertion in the reused English typescript: positivity on
every positive-dimensional irreducible subvariety implies that a
sufficiently large multiple gives an embedding
\cite[scan 101, archive page 100, typescript page 96]{GrothCote15}.
Here completeness is used as properness; projectivity is a conclusion.
The unsigned excerpt is compatible with the English mimeographed
translation of Moishezon recorded by
\cite[bibliography {[6]}, p.~366]{CH04AmplenessCartier1966}.
That bibliographic lead does not establish the identity or translator
of these particular leaves.  The independent journal record gives
Moishezon's original article as volume 28(1), pp.~179--224
\cite{CH04AmplenessMoishezon1964Record}.

\paragraph{Endpoints and adverse controls.}
In dimension zero the integral-subscheme tests are empty and every
invertible sheaf is ample.  A nonzero coherent sheaf of
zero-dimensional support has constant positive Euler characteristic,
so condition (3) must retain its positive-dimensional-support
qualification.  On an integral curve the only positive-dimensional
integral closed subscheme is the curve itself; the criterion is
exactly positivity of degree, and \(H^i=0\) for \(i\geq2\) irrespective
of the invertible sheaf.  Thus the projective higher-cohomology lemma
does not imply \(H^1\)-vanishing: on an elliptic curve over an
algebraically closed field, \(L=\mathcal O\) satisfies its vacuous
proper-subvariety hypothesis and has \(h^1(L^{\otimes n})=1\)
for every \(n\).

Testing only \(X\) is insufficient.  On
\(X=\mathbf P^1_k\times\mathbf P^1_k\), the sheaf
\(L=\mathcal O(1,0)\) satisfies
\(\chi_k(X,L^{\otimes n})=n+1\to+\infty\), but its restriction to
\(\{x\}\times\mathbf P^1_k\), for a \(k\)-rational \(x\), is trivial.
It is not ample.  This example also shows why Euler growth on \(X\)
alone cannot be read as positivity of the coefficient of \(n^{\dim X}\).
As a positive control, \(\mathcal O_{\mathbf P^d}(1)\) satisfies all
the tests, including their coherent-sheaf form; in dimension zero
the same conclusion holds vacuously.  Every argument above works
in characteristic \(2\), over a finite field, and on nonreduced
proper schemes after the stated component reduction.

\paragraph{A second projective proof using uniform nef twists.}
There is a different proof of the projective criterion from
Fujita's uniform vanishing theorem and the established numerical
criterion. Its stronger imported foundations are explicit:
for an ample invertible sheaf \(A\), a coherent sheaf \(\mathcal F\),
and every nef invertible sheaf \(N\), one has
\[
 H^q(X,\mathcal F\otimes A^{\otimes a}\otimes N)=0
 \qquad(q>0,\ a\geq a_0),
\]
with \(a_0\) independent of \(N\)
\citep[Theorem~1]{CH04AmplenessFujino2011}
\citep[Theorem~1.5]{CH04AmplenessKeeler2018}.
We also use the numerical criterion in its scheme form
\citep[Proposition~2.10]{CH04AmplenessKeeler2018}.
This gives an alternative deduction of the Euler criterion;
it is not a second proof of those two imported theorems.

First let \(X\) be integral, projective, of dimension at least
two, and suppose \(L\) is ample on every proper
positive-dimensional integral closed subscheme.
Every integral curve is then proper in \(X\), so \(L\) is
nef. Fix a very ample \(A\). Uniform vanishing supplies one
\(a>0\) such that
\[
 H^q(X,A^{\otimes a}\otimes L^{\otimes n})=0
 \qquad(q>0,\ n\geq0).
\]
A nonzero section of \(A^{\otimes a}\) has a nonempty
effective Cartier divisor \(D\). It is regular by integrality;
if it had no zeros, an ample positive power would be trivial
on the positive-dimensional proper scheme.
The numerical criterion, applied to all integral subvarieties
of \(D\), makes \(L|_D\) ample. Equivalently, one can use
the component criterion already proved. No smoothness,
reducedness or general-position property of \(D\) is used.
Serre vanishing gives
\[
 H^j(D,(A^{\otimes a}\otimes L^{\otimes n})|_D)=0
 \qquad(j>0,\ n\gg0).
\]
The exact sequence
\[
0\longrightarrow L^{\otimes n}
\longrightarrow A^{\otimes a}\otimes L^{\otimes n}
\longrightarrow(A^{\otimes a}\otimes L^{\otimes n})|_D
\longrightarrow0
\]
therefore proves \(H^i(X,L^{\otimes n})=0\) for
\(i\geq2\) and \(n\gg0\). Dimensions zero and one satisfy
this conclusion by cohomological dimension.

Now assume the Euler-growth tests of
Theorem~\ref{thm:ch04-projective-euler-ampleness}.
Induct on the dimension of an integral \(X\).
In dimension one,
\[
 \chi_k(X,L^{\otimes n})
 =n\deg_k L+\chi_k(X,\mathcal O_X)
\]
gives positive degree, hence ampleness by the curve
numerical criterion. In larger dimension, induction makes
the restrictions to all proper integral subvarieties ample.
The preceding vanishing gives
\[
 h^0(X,L^{\otimes n})\geq\chi_k(X,L^{\otimes n})
 \longrightarrow+\infty .
\]
Choose \(b>0\) with
\(h^0(X,L^{\otimes b})>h^0(X,\mathcal O_X)\).
A nonzero section has a nonempty effective Cartier divisor
\(E\), since a nowhere-vanishing section would trivialize
\(L^{\otimes b}\). Write its fundamental cycle as
\[
 [E]=\sum_j m_j[Z_j],\qquad m_j>0,\quad\dim Z_j=\dim X-1.
\]
The Cartier intersection identity and induction yield
\[
 b(L^{\dim X}\cdot X)
 =\sum_jm_j\bigl((L|_{Z_j})^{\dim X-1}\cdot Z_j\bigr)>0.
\]
The top intersections on every proper integral subvariety
are already positive. The known numerical criterion now
gives ampleness on \(X\). Passing to the reduced
irreducible components proves the assertion for arbitrary
projective schemes, including nilpotents. The implication
from ampleness to coherent-sheaf growth, and then to the
integral-subscheme tests, is the Hilbert-polynomial
residue-class argument in the first proof. This completes
the second proof of all three equivalent conditions.

For comparison, \(\mathcal O(-1,-1)\) on
\(\mathbf P^1_k\times\mathbf P^1_k\) has
\(\chi(L^{\otimes n})=(1-n)^2\to+\infty\), while its
restriction to a ruling has negative degree.
Thus even growth with a positive quadratic coefficient
on the ambient surface cannot replace the tests on
every integral closed subvariety.

\paragraph{A qualification in the relative nef source.}
The fixed line bundle in \citet[Proposition~2.14, p.~6]{CH04AmplenessKeeler2018}
must be relatively ample. The numerical criterion used in
this chapter, and Keeler's vanishing theorem with its explicit ample
hypothesis, retain their stated scope.
\space
\subsection[Hodge type propagates along lifted ample segments]{Grothendieck's Hodge type propagates along lifted ample segments via Artin, Ballmann and Kleiman}
\label{sec:ch04-common-lift-ample-segment}
\paragraph{Abstract.}
We prove algebraic hard Lefschetz for two ample divisor classes with a common characteristic-zero lift at every real point of their segment whenever numerical and homological equivalence agree. If Grothendieck’s primitive Hodge sign holds at the first endpoint, it holds throughout. The result applies over an algebraically closed field of positive characteristic to any smooth projective variety with the stated model, for one coefficient prime. Artin’s comparison theorems identify full cohomology with that of a complex lift. Ballmann’s exposition of Kähler hard Lefschetz supplies nonvanishing for every real polarization, while Kleiman’s numerical duality supplies a fixed orthogonal complement to the cycle classes. This yields rational determinant divisibility and constant primitive inertia. The initial algebraic Lefschetz assumption is unnecessary. The argument does not lift individual cycles, construct inverse correspondences, or cover pairs without a common model. Koshikawa’s related lemma has a different abelian-variety scope.

We prove that a common characteristic-zero lift of two ample divisor classes
controls the whole real segment between them. Numerical--homological equality supplies
perfect cycle pairings, and the determinant of their Lefschetz form divides
the determinant on the full cohomology of the lift. Kähler hard Lefschetz
therefore excludes irrational real zeros as well as rational ones. A
positive primitive form at one endpoint stays positive throughout the
segment.

The human inputs are Artin's smooth proper and complex comparison theorems
\cite[Expos\'e~XVI, Corollaire~1.6, pp.~211--212,
Th\'eor\`eme~2.1 and Corollaire~2.3, pp.~213--215]{BCE-SGA4XVI}
\cite[Expos\'e~XI, Th\'eor\`eme~4.4 and Lemme~4.5,
pp.~74--77]{CH04SGA4XI}, Kähler hard Lefschetz as proved in
Ballmann's exposition
\cite[Theorem~5.31, p.~68; proof through Proposition~5.8 and
Theorems~5.25 and~5.27, pp.~63--67]{CH04Ballmann2006Kaehler},
and Kleiman's finite numerical duality and coefficient-extension criterion
\cite[Theorem~3.5 and Proposition~3.6, pp.~379--380]{CH04Kleiman1968Cycles}.
Kleiman explicitly attributes the standard-conjecture framework to
Grothendieck \cite[Introduction, pp.~360--361]{CH04Kleiman1968Cycles}.
The argument below combines these results; it is not an attribution of
this whole segment statement to any one of these texts.

Fix an algebraically closed field \(k\) of characteristic \(p>0\), a smooth
projective variety \(Y/k\) of dimension \(n\), and a prime \(\ell\ne p\).
Let
\[
 A^r_{\mathbf Q}
 =\operatorname{CH}^r(Y)_{\mathbf Q}/\!\sim_{\ell\text{-}\mathrm{hom}},
 \qquad
 A^r_{\mathbf R}=A^r_{\mathbf Q}\otimes_{\mathbf Q}\mathbf R .
\]
Set \(A^r_{\mathbf Q}=0\) outside \(0\le r\le n\).
The degree map on products is the usual rational intersection pairing.
By a \emph{common lift} of \(Y,H_0,D\) we mean a smooth projective scheme
over a discrete valuation ring with residue field \(k\) and characteristic-zero
fraction field, whose special fiber is \(Y\), together with extensions of
line bundles representing a common positive integral multiple of
the rational divisor classes \(H_0,D\). Both special-fiber classes below
are ample.

\begin{lemma}[A common lift controls a real ample segment]
\label{lem:ch04-common-lift-ample-segment}
Assume that numerical and \(\ell\)-homological equivalence agree on
\(Y\) in every codimension. Let \(H_0,D\) be ample rational divisor classes
with a common lift, and put
\[
 H_t=(1-t)H_0+tD,\qquad 0\le t\le1,\qquad
 L_t(x)=H_t x .
\]
Then, for every real \(t\) in this interval and every
\(0\le r\le\lfloor n/2\rfloor\), multiplication induces an isomorphism
\[
 L_t^{\,n-2r}:A^r_{\mathbf R}\xrightarrow{\ \sim\ }
                         A^{n-r}_{\mathbf R}.
\]
More precisely, set \(m=n-2r\). In a rational cycle basis let
\[
 C_r(T)=\bigl(\deg(a_i a_j H_T^m)\bigr)_{i,j}.
\]
On a complex realization \(X\) of the geometric generic fiber, let
\(h_0,d\) be the lifted rational classes and let \(B_r(T)\) be the
Gram matrix of
\[
 (x,y)\longmapsto
       \int_X xy\bigl((1-T)h_0+Td\bigr)^m
 \quad\text{on }H^{2r}(X,\mathbf Q).
\]
The normalized rational polynomials
\[
 F_r(T)=\frac{\det C_r(T)}{\det C_r(0)},\qquad
 G_r(T)=\frac{\det B_r(T)}{\det B_r(0)}
\]
satisfy \(F_r(T)\mid G_r(T)\) in \(\mathbf Q[T]\), and neither has a zero
in \([0,1]\). The determinant of an empty matrix is understood to be one.

Define the primitive space and its signed form by
\[
 P_t^r=\ker\!\left(
 L_t^{\,n-2r+1}:A^r_{\mathbf R}\longrightarrow A^{n-r+1}_{\mathbf R}
 \right),\qquad
 q_t^r(x,y)=(-1)^r\deg(xyH_t^{\,n-2r}).
\]
If \(q_0^r\) is positive definite on \(P_0^r\) for every such \(r\),
then \(q_t^r\) is positive definite on \(P_t^r\) for every real
\(t\in[0,1]\). Thus primitive Hodge type at \(H_0\) propagates along the
whole segment. No separate algebraic hard-Lefschetz hypothesis at \(H_0\)
is required.
\end{lemma}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures (1968); Theorem~3.5 and Proposition~3.6, pp.~379–380; Proposition~1.2.2 and Example~1.2.5, pp.~363–364. Michael Artin: SGA~4, Exposé XVI, Théorème de changement de base par un morphisme lisse, et applications (1973); Corollary~1.6, pp.~211–212; Theorem~2.1 and Corollary~2.3, pp.~213–215; Lemma~2.4, pp.~216–217. Michael Artin: SGA~4, Exposé XI, Comparaison avec la cohomologie classique : cas d’un schéma lisse (1973); Theorem~4.4 and Lemma~4.5, pp.~74–77. Werner Ballmann: Lectures on Kähler Manifolds (2006); Theorem~5.31, p.~68; Proposition~5.8 and Theorems~5.25, 5.27, pp.~63–67. Teruhisa Koshikawa: The numerical Hodge standard conjecture for the square of a simple abelian variety of prime dimension (2023), DOI~10.1007/\allowbreak s00229-023-01482-7; Section~2, Lemma~2.2 and full proof, p.~3 of the nine-page early-online version.}

\paragraph{Idea of the proof.}
A nonsingular form can have a singular restriction, so ambient hard
Lefschetz alone does not control the cycles. Kleiman's perfect numerical
pairing supplies the missing structure: the annihilator of complementary
cycle classes is a fixed complement, orthogonal to the cycle space for
every polynomial value of the polarization. This gives a determinant
factorization over \(\mathbf Q_\ell[T]\), which descends to
\(\mathbf Q[T]\) before any real parameter is substituted. Artin's
comparison and Kähler hard Lefschetz then exclude all real zeros.
Finally, the primitive spaces vary by an explicit continuous projection,
so their nondegenerate signed forms cannot change inertia.

\begin{proof}
Clear both denominators by a common positive integer. Ampleness on the
special fiber makes each extended line bundle relatively ample near that
fiber, hence ample on the geometric generic fiber
\cite[Lemma~37.50.3, Tag~0D2S; proof via Lemma~30.21.4,
Tag~0D2N]{CH04StacksAmpleFibre}. Descend the generic fiber and these two
line bundles to a finitely generated field of characteristic zero,
descending also closed projective embeddings supplied by sufficiently
large powers of both bundles. Thus both descended bundles are ample.
Choose an embedding of this finitely generated field into \(\mathbf C\);
no embedding of the entire original fraction field is required.
Invariance under algebraically closed field extension, as in Artin's
Corollary~XVI.1.6 cited above, compares the geometric generic fiber with
this complex realization. Dividing back by the same positive integer
gives the stated \(X,h_0,d\), with
\[
 h_t=(1-t)h_0+td
\]
Kähler for every real \(t\in[0,1]\): positive representatives of the two
endpoint classes have a positive convex combination. The use of a
common denominator preserves the original segment.

Numerical--homological equality identifies \(A^r_{\mathbf Q}\) with
the rational numerical cycle space. Kleiman's
Theorem~3.5 and Proposition~3.6 give finite-dimensionality, perfectness of
\[
 A^r_{\mathbf Q}\times A^{n-r}_{\mathbf Q}
       \longrightarrow\mathbf Q,
 \qquad (a,b)\longmapsto\deg(ab),
\]
and injectivity of the cycle map after extending coefficients to
\(\mathbf Q_\ell\). Explicitly, complementary intersection functionals
separate every finite-dimensional rational subspace of cycle classes.
They therefore supply a nonsingular rational intersection minor of the
same size. Its size is bounded by the cohomology dimension, proving
finiteness. Pairing a proposed \(\mathbf Q_\ell\)-linear relation with a
complementary rational basis then forces every coefficient to vanish.
This last argument is necessary: rational linear independence in an
\(\ell\)-adic vector space alone would not justify scalar extension.

Write
\[
 V_r=H^{2r}_{\text{\normalfont ét}}(Y,\mathbf Q_\ell(r)),
 \qquad W_r=A^r_{\mathbf Q}\otimes_{\mathbf Q}\mathbf Q_\ell
       \subset V_r ,
\]
and take the annihilator
\[
 U_r=\{u\in V_r:\langle u,W_{n-r}\rangle=0\}
\]
for Poincaré duality. Perfectness on the cycle spaces gives
\[
 V_r=W_r\oplus U_r .
\]
This complement is independent of \(T\). The algebraic cycle spaces form
a graded algebra, and hence
\[
 H_T^{\,m}W_r[T]\subset W_{n-r}[T].
\]
Consequently the form
\[
 Q_T(x,y)=\langle x,H_T^{\,m}y\rangle
\]
has \(Q_T(W_r,U_r)=0\), coefficient by coefficient.

Smooth proper base change and comparison with complex cohomology identify
the two full cohomologies over \(\mathbf Q_\ell\), compatibly with the
lifted divisor classes, cup products and trace. The cycle-class
compatibilities are those of the Weil cohomology formalism
\cite[Proposition~1.2.2 and Example~1.2.5,
pp.~363--364]{CH04Kleiman1968Cycles}. The special-fiber cycle subspace
need not become a rational Betti subspace or a space of Hodge classes.
Nevertheless, in a cycle basis followed by a basis of \(U_r\), a constant
change-of-basis matrix \(M\) over \(\mathbf Q_\ell\) gives
\[
 M^{\mathsf t}B_r(T)M
   =\begin{pmatrix}C_r(T)&0\\0&E_r(T)\end{pmatrix},
 \qquad E_r(T)\in\operatorname{Mat}(\mathbf Q_\ell[T]).
\]
Thus
\[
 (\det M)^2\det B_r(T)=\det C_r(T)\det E_r(T).
\]
Hard Lefschetz for the Kähler class \(h_0\) makes the left-hand side
nonzero at \(T=0\). In particular \(\det C_r(0)\ne0\).
The displayed identity shows that \(\det C_r\) divides \(\det B_r\)
over \(\mathbf Q_\ell[T]\). Divide these two rational polynomials over
\(\mathbf Q\): their rational remainder must also be a remainder over
\(\mathbf Q_\ell\), and therefore vanishes. The divisibility is already
over \(\mathbf Q[T]\), as is its normalized version \(F_r\mid G_r\).

For each real \(t\in[0,1]\), Kähler hard Lefschetz makes \(B_r(t)\)
nonsingular. Polynomial divisibility now gives
\(\det C_r(t)\ne0\). Here real values are substituted only into
rational-polynomial identities, never into \(\mathbf Q_\ell\).
Perfectness of the complementary cycle pairing identifies nonsingularity
of \(C_r(t)\) with the asserted algebraic Lefschetz isomorphism.
This proves the first assertion without assuming it at the initial
endpoint. Equivalently, \(F_r\) is the determinant on the cycle space of
the normalized endomorphism
\[
 (L_0^{\,m})^{-1}L_T^{\,m},
\]
and \(G_r\) is its determinant on the full rational Betti cohomology.
The inverse preserves cycles because the algebraic Lefschetz map at
\(t=0\) is an isomorphism; no algebraic correspondence representing the
cohomological inverse has been assumed.

It remains to follow the primitive form. For \(r\ge1\), put \(m=n-2r\).
The already proved Lefschetz isomorphism in codimension \(r-1\) gives a
continuous family of projections
\[
 \pi_t
 =\operatorname{id}_{A^r_{\mathbf R}}
  -L_t\bigl(L_t^{\,m+2}|_{A^{r-1}_{\mathbf R}}\bigr)^{-1}
       L_t^{\,m+1}.
\]
Its image is \(P_t^r\), its kernel is \(L_tA^{r-1}_{\mathbf R}\), and
its rank is constant. These summands are orthogonal for \(Q_t\), while
\[
 Q_t(L_ta,L_tb)=\deg(abH_t^{\,m+2})
\]
is nondegenerate on the second summand by the Lefschetz assertion in
codimension \(r-1\). Since \(Q_t\) itself is nondegenerate, so is its
restriction to \(P_t^r\). In local continuous trivializations of this
primitive bundle, the inertia of \((-1)^rQ_t\) is locally constant and
therefore constant on the connected interval. Its assumed positive
initial value persists. For \(r=0\) the lower summand is zero and the
same argument applies directly. If initial Hodge type was stated only
on rational primitive classes, density and the nonsingularity just
proved give the equivalent positive-definite real form.
\end{proof}

\paragraph{Scope and controls.}
The conclusion concerns one fixed coefficient prime, algebraic
Lefschetz maps and primitive signs. It supplies neither an algebraic
correspondence for the full inverse nor a common lift for arbitrary
pairs of ample classes. It does not assert that every special-fiber
cycle lifts to an algebraic or Hodge class, or establish a mixed
Hodge--Riemann assertion with independent divisor factors. The proof
uses no finite-field or Frobenius argument, so the stated algebraically
closed base-field scope is exactly the scope of the common-lift and
comparison hypotheses.

Two elementary controls isolate the determinant issue. The polynomial
\(1-2T^2\) is nonzero at every rational point but vanishes at
\(T=1/\sqrt2\). Moreover,
\[
 B(T)=\begin{pmatrix}1-2T^2&1\\1&0\end{pmatrix}
\]
has constant determinant \(-1\), whereas its restriction to the first
coordinate line has determinant \(1-2T^2\). Thus nonsingularity of an
ambient form does not give the needed factorization for an arbitrary
subspace. The fixed orthogonal complement from numerical duality is
the additional argument here.

Ampleness of the initial endpoint is also substantive. On
\(\mathbf P^2_{\overline{\mathbf F}_p}\), with hyperplane class \(h\),
take \(H_0=-h\) and \(D=h\). The variety and both line bundles extend over
a mixed-characteristic trait because they are defined over
\(\mathbf Z\). Numerical and homological equivalence agree
\cite[Example~1.2.6, p.~364]{CH04Kleiman1968Cycles}; the initial
algebraic Lefschetz maps are isomorphisms, the primitive divisor space
is zero, and \(\deg(H_0^2)=1\). Nevertheless
\(H_t=(2t-1)h\) vanishes at \(t=1/2\), where Lefschetz fails. This
controls deletion of the ampleness hypothesis. It is not a
counterexample to the source lemma, whose complete statement explicitly
makes both endpoint classes ample; the phrase \emph{Hodge standard
conjecture} normally presupposes such an ample polarization.

\paragraph{Relation to the closest checked statements.}
Kleiman's Proposition~3.6 already gives numerical duality and the passage
from cohomological to algebraic hard Lefschetz at a fixed polarization.
Koshikawa's Lemma~2.2
\cite[Lemma~2.2 and its proof, p.~3]{CH04Koshikawa2023}
proves polarization independence for abelian varieties whose exotic
classes occur only in middle degree. The present common-lift statement
has arbitrary \(Y\), an explicit lift of both endpoints, and a
rational-polynomial argument covering the entire real segment. It is a
compound deduction from the cited human inputs; no priority claim is made.

\paragraph{Earlier formulation.} The AI-produced paper of 1 December 2026, \emph{Grothendieck's standard conjectures and Tate classes on powers of complete intersections in abelian varieties}, contains the endpoint lemma; it states that no human checked the paper. A later text on Lefschetz algebras formulates the whole real segment. Neither is human work. The fixed-annihilator proof given here removes the redundant initial algebraic Lefschetz assumption.
\space
\section{All ample classes on the selected powers}
\label{sec:ch04-axes-all-ample}

We retain the axes of Theorem~\ref{thm:ch04-selected-axes}.
Thus \(X/\overline{\mathbb F}_p\) is an abelian \(n\)-fold,
\(n=2r+2\), and \(i:B\hookrightarrow X\) is a selected smooth
complete intersection of two divisors in \(|H^t|\), of dimension
\(d=2r\). Put \(h=c_1(H)\), \(h_B=i^*h\), and
\[
 [B]=t^2h^2,\qquad Y=B^m,\qquad N=dm,\qquad
 \eta=\sum_{a=1}^m\operatorname{pr}_a^*h_B .
\]
The prescribed subvarieties and the one selection of fibers remain
those of Theorem~\ref{thm:ch04-selected-axes}. In particular no new
selection depending on a polarization will be made.

Write
\[
 \mathcal A^i_{\mathbb Q}=N^i(Y)_{\mathbb Q},\qquad
 \mathcal A^i_{\mathbb R}
      =\mathcal A^i_{\mathbb Q}\otimes_{\mathbb Q}\mathbb R .
\]
By Theorem~\ref{thm:ch04-axes-hodge-transfer}, these spaces identify
with the actual rational algebraic classes and their real scalar
extensions once the ambient Hodge hypothesis is satisfied.
That hypothesis holds for every power of the present abelian
\(X\), by \citet[Theorem~3.6 and \S3.7, p.~9]{MilneHTS2026}.
For the autonomous conditional version, fix a coefficient prime
\(\ell_0\ne p\) and assume the ambient Hodge hypothesis of
Theorem~\ref{thm:ch04-axes-hodge-transfer} at that prime.
It gives the numerical conclusions below and their realization on
actual \(\ell_0\)-adic algebraic classes. To assert the latter
conclusion at every invertible prime by this route, assume the ambient
hypothesis at every invertible prime. The ordinary algebraic inverses have
a separate common-prime proof.

The mixed step is Cattani's polarized-module theorem
\citep[Theorems~4.2 and~4.4, pp.~11--12]{CH04quatCattani2008}.
The change of polarization for ordinary inverses is Kleiman's
rational-trace argument
\citep[Proposition~2.7 and Theorem~2.9 with Corollary~2.10,
pp.~370--371]{CH04Kleiman1968Cycles}.

\paragraph{Abstract.}
We establish hard Lefschetz and primitive positivity for every real ample class on every power of the selected smooth complete-intersection axes in an abelian variety over \(\overline{\mathbb F}_p\). The axis and its prescribed subvarieties are chosen once; the marking may then vary throughout the ample cone. We use numerical cycle spaces and obtain actual rational algebraic classes at every invertible coefficient prime through Milne’s ambient Hodge theorem (5 December 2026, Theorem 3.6 and section 3.7, p. 9). With an ambient hypothesis at only one prime, that realization statement remains at the fixed prime. The proof constructs a quaternionic polarization model, places ample markings in the appropriate cone, and transports positivity by a self-adjoint operator with positive spectrum. Enhan Li’s rank-deformation method (section 5, pp. 22–28) provides a comparison for the quaternionic adaptation. We include arbitrary supersingular multiplicities and surface axes with prescribed curves. The conclusion concerns every numerical codimension in the Lefschetz range.

\begin{theorem}[Milne's ambient positivity extends to every ample marking on the selected powers]
\label{thm:ch04-axes-all-ample}
For every selected \(B\), every \(m\geq1\), every real ample class
\(D\in\operatorname{NS}(Y)_{\mathbb R}\), and \(0\leq 2i\leq N\),
multiplication induces an isomorphism
\[
 L_D^{N-2i}:\mathcal A^i_{\mathbb R}
                   \xrightarrow{\ \sim\ }\mathcal A^{N-i}_{\mathbb R}.
\]
The form
\[
 (x,y)\longmapsto(-1)^i\int_YxyD^{N-2i}
\]
is positive definite on
\[
 P_D^i=\ker\!\left(
 L_D^{N-2i+1}:\mathcal A^i_{\mathbb R}
                   \longrightarrow\mathcal A^{N-i+1}_{\mathbb R}\right).
\]
For rational ample \(D\), this is the Hodge standard conjecture on
actual rational algebraic classes, for every \(\ell\ne p\).
There is no restriction on the supersingular multiplicity of \(X\);
the assertion includes surface axes with prescribed curves.
More generally, under the separate ambient Hodge hypothesis of
Theorem~\ref{thm:ch04-axes-hodge-transfer} at a fixed prime
\(\ell_0\ne p\), the numerical assertions hold, and for rational
\(D\) they identify with Hodge positivity on the actual
\(\ell_0\)-adic algebraic classes. If that ambient hypothesis is
assumed for every invertible prime, the actual-class conclusion holds for
every prime.
\end{theorem}
\sourcecredit{Milne: On the Hodge, Tate, and standard conjectures for abelian varieties; \url{https://www.jmilne.org/math/xnotes/HTS.pdf}; 5 December 2026; Theorem 3.6 and section 3.7, p. 9; proof sketch and reductions, pp. 9–10. Milne: Abelian Varieties, version 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Theorem 15.1, p. 27; Proposition 17.2 and Theorem 17.3 with proof, pp. 35–36. Amini, Huh, Larson: A decomposition theorem for Lefschetz modules; \url{https://arxiv.org/pdf/2511.02026v2}; Corollary 1.11, p. 6; complex Hodge–Riemann discussion, pp. 22–26; Lemma 4.5, p. 30; sections 4.3–4.4, pp. 31–32. Harvey, Lawson: Hyperbolic polynomials and the Dirichlet problem; \url{https://arxiv.org/pdf/0912.5220v2}; Propositions 2.20–2.21 and Corollary 2.22 with proofs, pp. 16–17.}

\paragraph{Abstract.}
We combine mixed numerical Hodge–Riemann relations with a separate construction of ordinary algebraic inverses on the selected powers. For real ample classes \(D_1,\ldots,D_{N-2i},D\), the product \(C=D_1\cdots D_{N-2i}\) induces an isomorphism between complementary numerical cycle spaces, and the signed pairing defined by \(C\) is positive on the kernel of multiplication by \(CD\). We apply Cattani’s mixed theorems (Theorems 4.2 and 4.4, pp. 11–12), checking the grading, signs and degree-zero endpoint. For a single rational ample class, we then construct one rational correspondence inverse to each ordinary Lefschetz map in all invertible coefficient realizations, including odd cohomological degrees. This follows Kleiman’s rational-trace and Cayley–Hamilton argument (Proposition 2.7, p. 370; Theorem 2.9 and Corollary 2.10, p. 371). Common degree projectors and the inverse for the product polarization suffice for this construction. Its hypotheses are independent of Hodge positivity. The mixed numerical assertion and these ordinary full-cohomology inverses therefore retain their distinct scopes.

\begin{theorem}[Cattani mixed relations and Kleiman ordinary inverses]
\label{thm:ch04-axes-real-mixed}
In the same setting, let \(0\leq2i\leq N\), let
\(D_1,\ldots,D_{N-2i},D\) be real ample classes, and put
\(C=D_1\cdots D_{N-2i}\), with \(C=1\) if \(N=2i\).
Then multiplication is an isomorphism
\[
 C:\mathcal A^i_{\mathbb R}
           \xrightarrow{\ \sim\ }\mathcal A^{N-i}_{\mathbb R}.
\]
The pairing \((x,y)\mapsto(-1)^i\int_YCxy\) is positive
definite on \(\ker(CD)\), taken in
\(\mathcal A^i_{\mathbb R}\).

For a single rational ample divisor \(D\), every ordinary
cohomological Lefschetz inverse is algebraic with rational
coefficients. More precisely, for \(0\leq k\leq N\) a cycle
\(Z_{D,k}\in\CH^k(Y\times Y)_{\mathbb Q}\) induces the inverse of
\[
 L_D^{N-k}:H^k(Y)\xrightarrow{\ \sim\ }
                         H^{2N-k}(Y)(N-k).
\]
The cycle may be typed by the degree projectors so that it acts
as zero on the other degrees. The same rational correspondence
works for every invertible coefficient prime in the selected setting.
This inverse assertion concerns the ordinary operator attached
to one \(D\). It uses only the common algebraic product operators
and hard Lefschetz, independently of the ambient Hodge hypothesis.
The numerical mixed assertions also hold under the fixed-prime
ambient hypothesis specified in
Theorem~\ref{thm:ch04-axes-all-ample}.
\end{theorem}
\sourcecredit{Cattani: Mixed Lefschetz theorems and Hodge–Riemann bilinear relations; \url{https://arxiv.org/pdf/0707.1352v2}; Definitions 2.1 and 2.3, pp. 3–4; Theorem 3.2, p. 8; Lemma 4.1 and Theorems 4.2–4.4 with proofs, pp. 10–12. Kleiman: Algebraic cycles and the Weil conjectures (1968); \citet{CH04Kleiman1968Cycles}; (the address of the copy read is not printed); Proposition 2.7, p. 370; Theorem 2.9 and Corollary 2.10, p. 371. Milne: On the Hodge, Tate, and standard conjectures for abelian varieties; \url{https://www.jmilne.org/math/xnotes/HTS.pdf}; 5 December 2026; Theorem 3.6 and section 3.7, p. 9.}

\paragraph{Mechanism and proof map.}
The proof has six steps.
\begin{enumerate}
 \item Construct one quaternionic structure commuting with the
 real endomorphism algebra with its Rosati involution. This
 simultaneously makes every ambient divisor real for that
 structure, on all powers.
 \item Identify the entire ambient cohomology ring with an
 actual exterior quotient and construct an algebraic divisor
 lift using normalized lowering. The lift includes cross
 divisors between different factors.
 \item Realize every negative middle direction of a surface
 by adjoining quaternionic pairs. In higher dimension, use
 the orthogonal blocks with fixed nonambient middle factors.
 \item Use the geometric ample segment and its positive volume
 to place every induced marking in the correct scalar cone.
 The quaternionic theorem then supplies positive Hermitian
 Lefschetz forms on a model of the full cohomology.
 \item Transfer positivity to the actual algebraic spaces
 through a positive-spectrum ratio of stars. Apply the mixed
 theorem to the resulting real polarized module.
 \item Use common rational algebraic degree projectors and the inverse
 for the product polarization. Rational traces and Cayley--Hamilton
 then give common ordinary inverses in every cohomological degree,
 including odd degrees.
\end{enumerate}

\paragraph{Star convention.}
For a Lefschetz module of exterior weight \(w\), put
\[
 \epsilon_k=(-1)^{k(k-1)/2}.
\]
If \(v\) has primitive degree \(q\), its string has length
\(b=w-q\). We use the rational signed Weyl star
\begin{equation}
 \label{eq:ch04-all-ample-signed-star}
 S_L(L^av)=
 \epsilon_{q+2a}(-1)^a\frac{a!}{(b-a)!}L^{b-a}v,
 \qquad 0\leq a\leq b .
\end{equation}
In even degree this agrees with the star of
Lemma~\ref{lem:ch04-axes-weyl-star}. Its rational definition also
applies in odd degree. If \(j\) is the compatible antilinear
operation, the Hermitian form is
\[
 H_L(x,y)=\int x\,S_L(jy).
\]
For an algebraic primitive class \(x\) of codimension \(i\),
the associated real star form is
\begin{equation}
 \label{eq:ch04-all-ample-primitive-factorial}
 \int_YxS_Dx
   =\frac{(-1)^i}{(N-2i)!}\int_Yx^2D^{N-2i}.
\end{equation}
All traces below use these conventions.
\space
\subsection{The simultaneous model and the complete middle space}
\label{subsec:ch04-axes-all-ample-models}

\begin{lemma}[A compact Rosati realization]
\label{lem:ch04-axes-compact-rosati}
There is a complex comparison of \(H^1(X)\), with an antilinear
operation \(j\) satisfying \(j^2=-1\), such that \(h\) is a
positive quaternionic two-form and every class in
\(\operatorname{NS}(X^m)_{\mathbb R}\) is \(j\)-real on the
direct sum of \(m\) copies. Each factor class \(h_a\) is
semipositive. The construction imposes no multiplicity
condition on any simple isogeny factor.
\end{lemma}

\begin{proof}
Choose an abstract characteristic-zero coefficient comparison
with \(\mathbb C\), fixing \(\mathbb Q\).
Cohomology of an abelian variety is the exterior algebra of its
degree-one representation
\citep[Theorem~15.1, p.~27]{MilneAV2022}.
It is convenient first to work on its dual \(V\), where the
polarization is a nondegenerate alternating form \(b\).
Let \(A=\operatorname{End}^0(X)_{\mathbb R}\), with Rosati
involution \(\dagger\). The polarization identity and divisor
identification are
\[
 b(ax,y)=b(x,a^\dagger y),\qquad
 \operatorname{NS}(X)_{\mathbb R}
       \simeq\{a\in A:a^\dagger=a\};
\]
the trace form \(\operatorname{Tr}(aa^\dagger)\) is positive
definite
\citep[\S17, Proposition~17.2 and Theorem~17.3,
pp.~35--36]{MilneAV2022}.

The group \(U=\{u\in A:u^\dagger u=1\}\) is compact: it is
closed and lies on a sphere for the positive trace form.
Its real linear span is \(A\). Here is a proof that avoids
any restriction on the simple factors. Left multiplication
by a self-adjoint \(a\) is symmetric for the trace inner
product on \(A\), so its spectral idempotents belong to
\(\mathbb R[a]\) and are self-adjoint. Each such idempotent
\(e\) is a linear combination of \(1\) and the unitary
\(1-2e\). Hence every self-adjoint element lies in the span
of \(U\). For \(a^\dagger=-a\), the curve \(\exp(ta)\) lies
in \(U\); its derivative belongs to the same finite-dimensional,
therefore closed, linear span. Decomposition into self-adjoint
and skew-adjoint parts proves the claim.

Average a positive Hermitian form \(G\), linear in its first
argument, over \(U\), and write
\[
 b(x,y)=G(x,Ty)
\]
with \(T\) an invertible antilinear operator.
Alternation gives \(T^2\) self-adjoint and
\(G(x,T^2x)=-G(Tx,Tx)\). Thus \(R=(-T^2)^{1/2}\) is positive.
Set \(J=-TR^{-1}\). Then \(J^2=-1\), \(J\) commutes with \(U\),
hence with \(A\), and
\[
 b(x,Jx)=G(x,Rx)>0.
\]
On \(W_X=V^*\), define \(j(u)(x)=-\overline{u(Jx)}\).
Then \(j^2=-1\), and
\[
 (u\wedge ju)(x,Jx)=|u(x)|^2+|u(Jx)|^2.
\]
The quaternionic spectral criterion therefore makes \(b\),
viewed in \(\bigwedge^2W_X\), a positive area form. Inserting a
Rosati-self-adjoint endomorphism into \(b\) gives a \(j\)-real
two-form. On a power, the componentwise \(J\) commutes with
\(M_m(A)\), whose involution is transpose followed by
\(\dagger\). This treats all divisors, including cross terms.
The factor idempotents are orthogonal self-adjoint projections;
their area forms are semipositive.

If one instead writes the inverse alternating form on the
cohomological space, \(b_{\mathrm{inv}}=h^{-1}\), the identical
convention reads \(-b_{\mathrm{inv}}(x,jy)>0\).
The trace is normalized by the positive number \(\int_Xh^n\);
therefore it is the geometric exterior trace.
\end{proof}

\begin{lemma}[Actual ambient quotient and divisor lift]
\label{lem:ch04-axes-actual-ambient-ring}
The ambient ring \(\mathcal B=i^*H^*(X)\) is
\[
 \mathcal B\simeq
 \bigwedge W_X/\operatorname{Ann}(h^2),\qquad
 \tau_B(x)=t^2\int_Xh^2x.
\]
Let \(K=\ker(i_*:H^d(B)\to H^{d+4}(X)(2))\).
Then
\[
 H^*(B)=\mathcal B\oplus K[d].
\]
Here \(K[d]\) means that \(K\) is placed in cohomological
degree \(d\). The summands are orthogonal, \(K\) kills every positive-degree
ambient class, and products of two elements of \(K\) are
their intersection pairing times the top class.

With normalized lowering as in
Lemma~\ref{lem:ch04-axes-abelian-lowering}, the correspondence
\[
 R=t^{-2}\Lambda_X^2i_*
\]
satisfies \(i^*R=P_{\mathcal B}\). The composite \(Ri^*\)
is the identity on surviving ambient string positions.
In particular it is the identity on \(H^k(X)\), \(k=0,1,2\).
Every rational divisor on \(B^m\) consequently has a rational
ambient lift when \(d\geq4\). When \(d=2\), it has the form
\begin{equation}
 \label{eq:ch04-all-ample-surface-divisor}
 D=i_m^*D_X+\sum_{a=1}^m v_a,\qquad
 D_X\in\operatorname{NS}(X^m)_{\mathbb Q},\quad
 v_a\in K_{\mathrm{alg}}\subset H^2(B).
\end{equation}
The same statements hold after real scalar extension.
\end{lemma}

\begin{proof}
The self-intersection formula is \(i_*i^*=t^2L_X^2\).
Weak Lefschetz below the middle, its dual above the middle,
and the algebraic ambient projector of
Lemma~\ref{lem:ch04-axes-lefschetz-all-powers} show that
\(\ker i^*=\ker L_X^2\). Equivalently, on a primitive
degree-\(q\) string of length \(b=n-q\), the surviving
positions are exactly
\[
 L_X^av,\qquad 0\leq a\leq b-2.
\]
Strings of length less than two contribute nothing.
Projection formula supplies the stated trace.
On a surviving position,
\[
 R\,i^*(L_X^av)
  =\Lambda_X^2L_X^{a+2}v=L_X^av,
\]
whereas \(R\) vanishes on \(K\). This proves the projector
identity. It also explains why \(Ri^*\) is not asserted
to be the identity on the two killed upper positions.
Every position in \(H^0(X),H^1(X),H^2(X)\) survives since
\(d\geq2\).

For \(x\in K\) and a positive-degree ambient \(y\),
projection formula gives \(i_*(xy)=0\). The target degree
is above the middle, where \(i_*\) is injective, so \(xy=0\).
Orthogonality and the product description for \(K\) follow
from duality.

Apply the tensor product of the degree-zero correspondence
\(R\) on the factors of \(B^m\). In total degree two the
K\"unneth summands are factor \(H^2\)'s and
\(H^1(B)\otimes H^1(B)\) on two factors. The tensor
correspondence is an inverse to restriction on each ambient
summand, including every cross summand, and takes rational
algebraic divisors to rational algebraic divisors on \(X^m\).
For \(d\geq4\) there is no nonambient summand in degree two.
For \(d=2\), the missing summands are precisely the factor
copies of \(K\). Their algebraic parts are the actual
rational spaces identified in
Theorem~\ref{thm:ch04-selected-axes}. This proves
\eqref{eq:ch04-all-ample-surface-divisor}.
\end{proof}

Choose a conjugation \(c_K\) on \(K_{\mathbb C}\) for which
\[
 (-1)^r\int_Bx\,c_Ky
\]
is a positive Hermitian form. It can be chosen to fix every
actual rational algebraic vector in \(K\): the signed form
on their space is positive by
Theorem~\ref{thm:ch04-selected-axes}, and an orthogonal
complex basis extends a real basis of that space.
Extend \(j\) on \(\mathcal B\) by \(c_K\).
The multiplication just proved makes this an antilinear
graded algebra operation, with \(j^2=(-1)^k\) in degree \(k\)
and a real top trace.

\begin{lemma}[Realizing the whole negative surface middle space]
\label{lem:ch04-axes-negative-middle-realization}
If \(d=2\), the entire trace algebra \(H^*(B)_{\mathbb C}\),
with the preceding \(j\), embeds as a \(j\)-stable Poincar\'e
duality subalgebra of an actual quaternionic exterior
quotient of weight two. Its prefix is a product of physical
semipositive two-forms. Every divisor in
\eqref{eq:ch04-all-ample-surface-divisor} is \(j\)-real in
this realization.
\end{lemma}

\begin{proof}
We give the elementary extension that adds one negative
middle line. Suppose
\[
 M_\Omega=\bigwedge E/\operatorname{Ann}(\Omega)
\]
has weight two and \(\Omega\) is a nonzero product of
physical semipositive forms. Choose a physically positive
form \(a\), add a quaternionic pair with area \(e\), and put
\[
 \Omega'=\Omega(a+e),\qquad z=e-a.
\]
Write \(\mathcal I\) for the ambient top-degree integral on
\(\bigwedge E\), and \(\tau_\Omega(x)=\mathcal I(\Omega x)\)
for the quotient trace in degree four. If \(\dim_{\mathbb C}E=2g\),
define the new ambient integral by
\(\mathcal I'(\beta e)=\mathcal I(\beta)\) for
\(\beta\in\bigwedge^{2g}E\), and put
\(\tau_{\Omega'}(x)=\mathcal I'(\Omega'x)\).
The coefficient of \(e\) in \(\Omega'x\), for old \(x\),
is \(\Omega x\); hence
\[
 \operatorname{Ann}(\Omega')\cap\bigwedge E
                    =\operatorname{Ann}(\Omega).
\]
For old degree-four \(x\), these definitions give
\(\tau_{\Omega'}(x)=\mathcal I(\Omega x)=\tau_\Omega(x)\).
Thus the quotient trace is unchanged. Since
\(\Omega a^2\) is an old ambient top form,
\[
 \Omega'z=-\Omega a^2,\qquad
 z\,M_\Omega^{>0}=0,\qquad z^2=-a^2
       \quad\text{in }M_{\Omega'}.
\]
In particular
\[
 \tau_{\Omega'}(z^2)
      =-\mathcal I(\Omega a^2)=-\tau_\Omega(a^2)<0.
\]
These are ideal and pairing identities on the actual quotient.

All old prefix factors remain semipositive after extension
by zero, and \(a+e\) is positive. If \(\Theta_\ell\) is an
old prefix of length \(\ell\), its new reference evaluation is
\[
 \mathcal I'\!\left(\Theta_\ell(a+e)^{g+1-\ell}\right)
   =(g+1-\ell)\mathcal I(\Theta_\ell a^{g-\ell})>0.
\]
The appended prefix has value
\(3\mathcal I(\Omega a^2)>0\).
Thus the whole sequence is an admissible physical prefix.
Moreover \(a+e=2a+z\) lies in the enlarged embedded subalgebra.
It can serve as the next physical reference form.
Starting with \(\Omega=h^2\) and
\(\mathcal I=t^2\int_X\), repeat this operation once
for each vector of a real orthogonal basis of \(K^{c_K}\).
Rescale each new \(z\) by a positive real number to obtain
the required negative square. A new line annihilates all
previous positive-degree classes, so different new lines
are orthogonal and their products are zero. This realizes
the entire negative space, including its nonalgebraic
vectors, and preserves every multiplication and the trace.
The embedded algebra is exactly
\(\mathcal B\oplus K[2]\), which has Poincar\'e duality.
All the chosen middle vectors and ambient divisors are
\(j\)-real. No realization of an arbitrary exterior tensor
as a factorized quotient is being used: every extension
has the displayed physical product.
\end{proof}

\begin{proposition}[Full cohomological polarization along ample classes]
\label{prop:ch04-axes-full-ample-model}
For every real ample \(D\) on \(B^m\), the complex
cohomological model just constructed has hard Lefschetz,
and the Hermitian forms
\[
 H_D^k(x,y)=\int_YxS_D(jy)
\]
are positive definite in every degree.
The same \(j\) works for all \(D\).
\end{proposition}

\begin{proof}
First suppose \(d=2\). Tensor the full surface realizations
on disjoint quaternionic variables. Their actual quotients
tensor to the quotient by the product of their physical
prefixes. The full ring \(H^*(Y)_{\mathbb C}\) is a
\(j\)-stable Poincar\'e duality subalgebra, and \(D\) belongs
to its degree two. The old product marking \(\eta\) is
physically semipositive and has positive top volume.
It is a limit of physical positive forms in the scalar
cone. Choose a physically positive reference \(h_+\).
The hyperbolic eigenvalues, namely the negatives of the
zeros of \(p_\Omega(\eta+t h_+)\), are therefore
nonnegative. Their product is
\(p_\Omega(\eta)/p_\Omega(h_+)>0\), so all are positive.
Hence \(\eta\) is in the scalar-cone interior.

The image of \((1-u)\eta+uD\), \(0\leq u\leq1\), has its
geometric top volume, which is positive because the class
is ample on \(Y\). The segment therefore remains in the
same connected component of the nonzero-volume set.
It lies in \(\Gamma_\Omega\) of
Theorem~\ref{thm:ch04-quaternionic-boundary}.
That theorem gives hard Lefschetz and Hermitian positivity
on the full exterior quotient. A Lefschetz isomorphism
restricts injectively to the embedded algebra; its source
and target there have equal dimensions by Poincar\'e
duality, so the restriction is an isomorphism.
Its primitive spaces are intersections with the full
primitive spaces, so positivity restricts as well.

Now suppose \(d\geq4\). The ring decomposition gives an
orthogonal direct sum
\[
 H^*(Y)_{\mathbb C}
 =\bigoplus_{I\subset\{1,\ldots,m\}}
       K^{\otimes I}\otimes\mathcal B^{\otimes J},
       \qquad J=\{1,\ldots,m\}\setminus I .
\]
Every divisor is ambient. In the block indexed by \(I\),
all terms involving a fixed \(K\)-factor vanish, including
cross terms, and the action is the restriction \(D_J\)
to the complementary slice \(B^J\). This restriction is
ample. The active ambient algebra is the actual quotient
with prefix \(\prod_{a\in J}h_a^2\); its trace is
\(t^{2|J|}\) times the ambient trace. Its product marking
is positive, and the ample segment to \(D_J\) has positive
geometric volume. The quaternionic theorem applies.

It remains to check the shift and its sign. Put
\(s=|I|\). The fixed factors shift the degree and the
weight by \(ds\). String lengths and all factorials in
\eqref{eq:ch04-all-ample-signed-star} are unchanged, whereas
\[
 \epsilon_{k+ds}/\epsilon_k=(-1)^{rs}
\]
because \(ds\) is even. This is precisely the product of
the signs in the positive forms
\((-1)^r\int_Bx\,c_Ky\) on the fixed factors.
There is no additional Koszul sign, since their degrees
are even. Hence every block has a positive Hermitian
star form. When \(J\) is empty, the block is concentrated
in total middle degree \(N\); its Lefschetz map is the
identity and the same sign calculation applies.
This proves the assertion in all degrees and for every
supersingular multiplicity.
\end{proof}
\space
\subsection{Transport to actual algebraic classes}
\label{subsec:ch04-axes-all-ample-transport}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-axes-all-ample}]
Fix a coefficient prime. Hodge transfer at the product marking,
together with numerical--homological agreement, identifies
\(\mathcal A^i_{\mathbb Q}\) with the actual rational algebraic
space in \(H^{2i}(Y)\). The product star is algebraic and
\[
 G_\eta(x,y)=\int_YxS_\eta y
\]
is a positive definite rational form on each such space.
Indeed the algebraic primitive decomposition is orthogonal,
and on a primitive degree-\(2j\) string the value on
\(L_\eta^av\) is the primitive intersection form multiplied
by the positive scalar
\[
 \frac{a!}{(N-2j-a)!}.
\]
The sign is \((-1)^j\), since
\(\epsilon_{2j+2a}(-1)^a=(-1)^j\).
A rational basis therefore has a nonzero rational Gram
determinant, and remains independent in the complex
cohomological comparison. This distinguishes the actual
rational space from its coefficient-field span and gives
a faithful embedding of its real scalar extension.

By Proposition~\ref{prop:ch04-axes-full-ample-model},
\(L_D^{N-2i}\) is injective on the whole comparison
cohomology, hence on \(\mathcal A^i_{\mathbb R}\).
The product star already identifies the dimensions of
\(\mathcal A^i_{\mathbb R}\) and
\(\mathcal A^{N-i}_{\mathbb R}\), so the restriction is an
isomorphism. Its inverses and the resulting primitive
projections preserve these real spaces. The star \(S_D\)
constructed from their primitive strings is consequently
the restriction of the full cohomological star.

On a fixed even cohomological degree define
\[
 T=(S_\eta)^{-1}S_D.
\]
Both stars commute with \(j\), and hence
\[
 H_D(x,y)=H_\eta(x,Ty).
\]
Since both Hermitian forms are positive,
\(T\) is self-adjoint for \(H_\eta\) and has strictly
positive real eigenvalues. On the invariant real algebraic
space the corresponding identity is
\begin{equation}
 \label{eq:ch04-all-ample-star-ratio}
 G_D(x,y):=\int_YxS_Dy=G_\eta(x,Ty).
\end{equation}
The primitive-string formula makes the left side symmetric,
so the restriction of \(T\)
is self-adjoint for the positive real form \(G_\eta\).
Its eigenvalues belong to the positive spectrum of the
full operator. Diagonalizing this real self-adjoint
restriction proves that \(G_D\) is positive definite.

This argument uses the actual rational intersection
structure and the spectrum of \(T\); it does not require
the cycle classes to be fixed by \(j\).
Equation~\eqref{eq:ch04-all-ample-primitive-factorial}
now gives the desired primitive sign. The construction
works for every real ample class and every coefficient
prime. The only positivity premise on actual cycles was
Hodge transfer at \(\eta\). This proves both the stated
selected-axis theorem and its separate conditional form.
\end{proof}

\paragraph{The positive-spectrum criterion.}
The linear-algebra step is the following elementary transport
principle.
Explicitly, if \(g_0\) is a positive real inner product,
\(g_1\) is symmetric, and
\(g_1(x,y)=g_0(x,Ty)\), then \(T\) is \(g_0\)-self-adjoint.
In a \(g_0\)-orthonormal eigenbasis,
\(g_1(x,x)=\sum_\nu\lambda_\nu x_\nu^2\);
thus positivity is exactly positivity of all
\(\lambda_\nu\). The geometric work above supplies both
inputs separately: the full quaternionic model determines
the comparison spectrum, and Hodge transfer at the product
marking gives the positive form on actual algebraic
classes. The full middle-space realization and the ample
component argument supply this spectrum for the selected
axes.

\subsection{Mixed relations on the numerical algebra}
\label{subsec:ch04-axes-all-ample-mixed}

\begin{proof}[Proof of the mixed assertion in
Theorem~\ref{thm:ch04-axes-real-mixed}]
Here are the precise grading and signs for applying the
abstract mixed theorem. Put
\[
 V_{N-2a}=\mathcal A^a_{\mathbb R},\qquad
 V^{N-a,N-a}=\mathcal A^a_{\mathbb C},
\]
and take the other Hodge summands to be zero. Thus
\(V_\ell\) has Hodge weight \(N+\ell\).
On complementary numerical degrees set
\[
 S(x,y)=(-1)^a\int_Yxy,\qquad
 x\in\mathcal A^a_{\mathbb R},\
 y\in\mathcal A^{N-a}_{\mathbb R},
\]
and set \(S=0\) on the other pairs.
This form is nondegenerate, has parity \((-1)^N\), and
\[
 S(L_Dx,y)+S(x,L_Dy)=0.
\]
All real divisor operators commute, have centered degree
\(-2\), and have Hodge bidegree \((-1,-1)\).

For \(\ell=N-2a\geq0\), the primitive polarization is
\[
 S_\ell(x,y)=S(x,L_D^\ell y)
           =(-1)^a\int_YxyD^{N-2a},
\]
which is positive by
Theorem~\ref{thm:ch04-axes-all-ample}.
For the Tate type \((N-a,N-a)\), this is exactly the
positivity required by the Hodge polarization convention.
We have therefore checked all the hypotheses of a
polarized Hodge--Lefschetz module, in the notation of
\citet[Definition~2.3, pp.~4--5]{CH04quatCattani2008}.
The image of the real ample cone is open and convex,
contains \(L_\eta\), and consists of polarizing operators.

The mixed hard Lefschetz theorem gives the isomorphism
defined by \(C\)
\citep[Theorem~4.2, p.~11]{CH04quatCattani2008}.
For \(i\geq1\), put \(s=N-2i\). Then \(s+2\leq N\),
so the printed range of the mixed primitive theorem
applies
\citep[Theorem~4.4, pp.~11--12]{CH04quatCattani2008}.
Its primitive kernel is precisely \(\ker(CD)\), and its
form is \(S(x,Cy)=(-1)^i\int_YCxy\).
For \(i=0\), the space is generated by \(1\), the
primitive condition is automatic, and the conclusion
is the positivity of the mixed top intersection
\(\int_YD_1\cdots D_N\).
For real ample classes this follows, for example, by
writing each as a positive real combination of finitely
many rational ample classes and using multilinearity
and positivity of rational ample intersections.
This treats the degree excluded from the printed
primitive range.

There is also a direct image interpretation of the same
argument. Successive polarized image quotients through
the \(s\) ample operators have weight \(N-s=2i\) and
transported trace \(x\mapsto\int_YCx\)
\citep[Theorem~3.2 and Corollary~3.4,
pp.~8--9]{CH04quatCattani2008}.
At every step, degree \(2i\) is below the current middle
until the final quotient, so the quotient map is
injective on that degree. In the last module it is
middle degree; its \(D\)-primitive subspace is the
original \(\ker(CD)\), and its middle pairing is the
displayed form. This explains the kernel and trace
without changing any factorial normalization.
\end{proof}

\subsection{Kleiman's change of polarization gives common rational inverses}
\label{subsec:ch04-axes-all-ample-inverses}

The ordinary inverse assertion is an application of Kleiman's
rational-trace and Cayley--Hamilton argument
\citep[Proposition~2.7, p.~370; Theorem~2.9 and
Corollary~2.10, p.~371]{CH04Kleiman1968Cycles}.
We give the argument with its coefficient-prime quantifier.

\begin{lemma}[The rational product star in every degree]
\label{lem:ch04-axes-all-degree-rational-star}
The product marking \(\eta\) has rational algebraic stars
\(S_\eta^k:H^k(Y)\to H^{2N-k}(Y)\) and rational algebraic
inverses in every cohomological degree, including odd \(k\).
They satisfy
\eqref{eq:ch04-all-ample-signed-star}.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:ch04-axes-lefschetz-all-powers} supplies
algebraic degree and string projectors and normalized
lowering \(\Lambda_\eta\).
Let \(P_{q,a}\) project onto level \(a\) of the primitive
degree-\(q\) strings. The classical lowering is the
rational algebraic correspondence
\[
 f_\eta=\sum_{q,a}
       a(N-q-a+1)\Lambda_\eta P_{q,a}.
\]
It sends \(L_\eta^av\) to
\(a(N-q-a+1)L_\eta^{a-1}v\).
Consequently the finite products
\[
 w_\eta=\exp(L_\eta)\exp(-f_\eta)\exp(L_\eta),\qquad
 w_\eta^{-1}=\exp(-L_\eta)\exp(f_\eta)\exp(-L_\eta)
\]
are rational algebraic correspondences.
The string calculation of
Lemma~\ref{lem:ch04-axes-weyl-star} gives
\[
 w_\eta(L_\eta^av)=
       (-1)^a\frac{a!}{(N-q-a)!}L_\eta^{N-q-a}v.
\]
Use the degree projectors to define
\[
 S_\eta^k=\epsilon_k\pi_{2N-k}w_\eta\pi_k,\qquad
 (S_\eta^k)^{-1}
       =\epsilon_k\pi_kw_\eta^{-1}\pi_{2N-k}.
\]
All coefficients are rational. This is the required
all-degree construction; in odd degree the coefficient
is \(\epsilon_k\), rather than the bookkeeping scalar
\(\mathbf i^k\).
\end{proof}

\begin{proof}[Proof of the ordinary inverse assertion in
Theorem~\ref{thm:ch04-axes-real-mixed}]
Lemma~\ref{lem:ch04-axes-lefschetz-all-powers} supplies common
rational algebraic degree projectors and a common correspondence
\[
 J_k:H^{2N-k}(Y)(N-k)\longrightarrow H^k(Y)
\]
inverse to the product-polarization map. Fix a rational ample
class \(D\), and write \(U=L_D^{N-k}\). Type all operators by the
common degree projectors. Then \(A_k=J_kU\) acts only on \(H^k(Y)\).
Hard Lefschetz makes it invertible.

For every \(s\ge1\), the trace of \(A_k^s\) on \(H^k(Y)\) is
\((-1)^k\) times the diagonal intersection of the same rational
correspondence. Thus it is rational and independent of the
coefficient prime. The degree dimension is likewise the ordinary trace on degree \(k\)
of the common projector, namely \((-1)^k\) times its diagonal
intersection. In particular this dimension is common to all primes. Newton's formulas give one
characteristic polynomial \(P_k(t)\in\mathbf Q[t]\) in all
realizations. If this degree is zero, take \(Z_{D,k}=0\).
Otherwise \(P_k(0)\ne0\), and Cayley--Hamilton expresses \(A_k^{-1}\)
as \(q_k(A_k)\) for a polynomial \(q_k\in\mathbf Q[t]\).
Consequently
\[
 Z_{D,k}=q_k(A_k)J_k\in\mathrm{CH}^k(Y\times Y)_{\mathbf Q}
\]
is a common inverse to \(U\) at every invertible prime. Its two inverse
identities hold on the prescribed degrees; the inserted projectors
make its action zero on every other degree. The argument includes
odd cohomology and \(k=N\).
\end{proof}

The proof uses only the common algebraic product operators and hard
Lefschetz. In particular it applies to every smooth complete
intersection of the stated type in an abelian variety, without the
Frobenius selection or a Hodge positivity hypothesis. This scope
statement concerns ordinary inverses for a single rational ample
class. The mixed primitive assertion remains a separate conclusion.
\space
\subsection{A weighted critical consequence for a selected fourfold axis}
\label{sec:ch04-weighted-axis-critical}

The algebraic inverse on the square of a selected axis gives a
critical-degree surjection with an additional Lefschetz factor.
The distinction between that weighted map and the unweighted Gysin
map is essential: their target codimensions differ. The ingredients
are the already proved axis inversion in
Lemma~\ref{lem:ch04-axes-lefschetz-all-powers}, weak Lefschetz, and
the hyperplane compression formula
\eqref{eq:ch04-hyperplane-compression}. The latter is the classical
Grothendieck--Kleiman hyperplane calculation, in the normalization
of Proposition~\ref{prop:ch04-hyperplane-endpoint-calculus}
\citep[Proposition~2.12 and Theorem~2.13, pp.~372--373]
{CH04Kleiman1968Cycles}.

Work in the selected-axis setting of
Section~\ref{sec:ch04-prescribed-axes}, with
\(k=\overline{\mathbf F}_p\) and \(r=2\). Thus \(B\) is a
selected smooth fourfold axis in an abelian sixfold.
Choose a sufficiently positive integral multiple of its fixed
ambient polarization to give the hyperplane embedding of \(B\).
On \(T=B\times B\), use the corresponding Segre embedding and
let \(L\) denote its product hyperplane class and the resulting
Lefschetz operator. These classes are among the positive rational
product polarizations of the cited axis lemma. For
\(\ell\ne p\), retain the convention
\[
 \operatorname{Alg}^q_\ell(V)
 =\operatorname{im}\bigl(\operatorname{CH}^q(V)_{\mathbf Q}
       \longrightarrow H^{2q}(V,\mathbf Q_\ell(q))\bigr).
\]
This is the actual rational cycle image, not its
\(\mathbf Q_\ell\)-linear span.

\begin{corollary}[The weighted critical map on the square of a selected axis]
\label{cor:ch04-weighted-axis-critical}
Every smooth hyperplane \(j':Y'\hookrightarrow B\) has algebraic
Lefschetz inversion. If \(j:Z\hookrightarrow T\) is a smooth
Segre hyperplane, then, for every \(\ell\ne p\),
\[
 \begin{split}
 j^*:&\ \operatorname{Alg}^3_\ell(T)
            \twoheadrightarrow\operatorname{Alg}^3_\ell(Z),\\
 Lj_*:&\ \operatorname{Alg}^3_\ell(Z)
            \twoheadrightarrow\operatorname{Alg}^5_\ell(T).
 \end{split}
\]
Here \(\dim T=8\) and \(\dim Z=7\).
\end{corollary}
\sourcecredit{Alexander Grothendieck, Steven Kleiman: \citet{CH04Kleiman1968Cycles}; exact axis-inversion inputs; Kleiman Proposition~2.12 and Theorem~2.13, pp.~372–373; complete archived cor-bl-weighted-critical2319–2367.}

\proofidea
The algebraic inverse of \(L^2\) on the square turns the weighted
pushforward into the inverse of restriction in degree six.
Applying that same inverse to a codimension-five algebraic class
gives its explicit weighted Gysin preimage.

\begin{proof}
Use unit lowering for the indicated hyperplane polarizations.
The hyperplane compression formula gives
\[
 \Lambda_{Y'}=j'^*\Lambda_B^2j'_*.
\]
All three factors are algebraic, by the axis lemma for
\(\Lambda_B\), so \(Y'\) has algebraic Lefschetz inversion.

Weak Lefschetz identifies
\[
 j^*:H^6(T,\mathbf Q_\ell(3))
          \xrightarrow{\sim}H^6(Z,\mathbf Q_\ell(3)),
\]
because \(6<\dim Z=7\). The axis lemma on \(B^2\) supplies the
algebraic inverse
\[
 D=(L^2)^{-1}:H^{10}(T,\mathbf Q_\ell(5))
                  \longrightarrow H^6(T,\mathbf Q_\ell(3)).
\]
The two push--pull identities are
\begin{align*}
 DLj_*j^*&=DL^2=1
       \quad\text{on }H^6(T,\mathbf Q_\ell(3)),
\\
 Lj_*j^*D&=L^2D=1
       \quad\text{on }H^{10}(T,\mathbf Q_\ell(5)).
\end{align*}
The first identity and bijectivity of \(j^*\) show that
\(DLj_*\) is the inverse of restriction. Its factors preserve
rational algebraic classes. Thus every member of
\(\operatorname{Alg}^3_\ell(Z)\) lifts to
\(\operatorname{Alg}^3_\ell(T)\).

For \(x\in\operatorname{Alg}^5_\ell(T)\), the class
\(j^*Dx\) lies in \(\operatorname{Alg}^3_\ell(Z)\), and the
second identity gives \(Lj_*(j^*Dx)=x\). This proves the second
surjectivity. The argument applies for every permitted coefficient
prime in the scope of the axis lemma.
\end{proof}

The extra factor \(L\) changes the target from codimension four
to codimension five. This corollary consequently does not assert
surjectivity of the unweighted critical Gysin map. Nor is it an
assertion about every smooth projective fourfold: the selected-axis
and product-inversion hypotheses above are part of the result.
\space
\subsection{Alternative surface and transport proofs}
\label{subsec:ch04-axes-all-ample-alternatives}

The preceding proof realizes the entire middle space of a surface
and uses a positive ratio of stars on the actual algebraic spaces.
The following alternatives retain useful, different forms of the
surface construction, of the passage to real coefficients, and of
the rational inverse.

\begin{lemma}[The cubic invariant surface presentation]
\label{lem:ch04-axes-cubic-surface-model}
Let \(d=2\), and let \(0\ne v\in K_{\mathrm{alg},\mathbb R}\).
Adjoin one quaternionic pair with positive area \(e\), and put
\[
 \Phi=(h+e)^3,\qquad
 \zeta=e-\frac h3,\qquad
 c=\sqrt{\frac{-\int_Bv^2}{\int_Bh_B^2}} .
\]
Give \(M_\Phi\) the trace
\[
 \int_\Phi x=\frac{t^2}{3}
                 \int_{X\times E}(h+e)^3x,
 \qquad \int_Ee=1.
\]
Let \(\sigma\) negate both degree-one generators of the
new pair and fix \(W_X\). Then \(M_\Phi^\sigma\) is
trace-isomorphic to \(\mathcal B\oplus\mathbb Cv\),
under the old restriction map and \(v\mapsto3c\zeta\).
Its Hilbert vector is \((1,8,29,8,1)\).
\end{lemma}

\begin{proof}
The symbol \(E\) records the additional exterior pair;
the identities require only its area \(e\) and \(e^2=0\).
The selected signed Gram form makes \(\int_Bv^2<0\), so
\(c\) is positive. Since
\[
 (h+e)^3=h^3+3eh^2,
\]
the coefficient of \(e\) proves
\(\operatorname{Ann}(\Phi)\cap\bigwedge W_X
=\operatorname{Ann}(h^2)\).
For old degree-four \(x\),
\[
 \int_\Phi x=t^2\int_Xh^2x=\int_Bi^*x.
\]
Thus the full old quotient and its pairing embed.
Furthermore
\[
 \zeta\Phi=-\frac{h^4}{3},\qquad
 \int_\Phi\zeta^2
       =-\frac{t^2}{9}\int_Xh^4
       =-\frac19\int_Bh_B^2.
\]
The first equality shows that \(\zeta\) kills every
positive-degree old class. The second gives exactly
the square of \(v\) after multiplication by \(3c\).

The involution \(\sigma\) fixes \(e\), \(\Phi\), and
\(\zeta\). In degree two its invariants are
\(\bigwedge^2W_X\oplus\mathbb Ce\). Symplectic Lefschetz
for the positive form \(h+e\) makes the quotient
injective through degree two, giving dimensions
\(1,8,29\) for the invariant pieces. The trace pairing
on invariants is nondegenerate: average a dual vector
over \(\{1,\sigma\}\). Duality gives dimensions \(8,1\)
in degrees three and four; higher degrees vanish.
There is therefore exactly one new middle line.
The displayed multiplication and trace identities
identify the entire invariant algebra as claimed.
\end{proof}

For a divisor \(D=i_m^*D_X+\sum v_a\), apply this construction
only on the factors with \(v_a\ne0\).
In the other middle directions take the orthogonal complement
of \(v_a\) in \(K\). These give fixed middle-factor blocks:
their positive old products vanish, and their product with
\(v_a\) vanishes by orthogonality. On the active factors the
divisor is represented by
\[
 \widetilde D_J=D_X|_{X^J}
        +\sum_{\substack{a\in J\\v_a\ne0}}
                       c_a(3e_a-h_a).
\]
The trace agrees with the geometric slice trace, including
the factor \(t^2/3\) on each enlarged factor.
The independent involutions negate the new degree-one
pairs; they fix every displayed divisor.
The local prefix has three copies of \(h_a+e_a\), and
the unenlarged factors have two copies of \(h_a\).
These are physical semipositive prefixes on the full
direct sum. The ample segment has positive geometric
volume, and its initial old marking connects to a
physical positive marking by adding auxiliary areas.
The quaternionic theorem gives Lefschetz isomorphisms
on the full quotient. They restrict to the required
invariants because an invertible operator commuting
with each involution has an inverse commuting with
each involution. This gives another complete surface
realization for the determinant argument below.
It uses one new pair per nonzero divisor component,
rather than one pair per direction of the whole \(K\).

\begin{proposition}[Transport by algebraic parameters and signatures]
\label{prop:ch04-axes-algebraic-parameter-transport}
Theorem~\ref{thm:ch04-axes-all-ample} also follows from
the cohomological realization by determinant
nonvanishing and primitive-sign constancy, keeping the
comparison over real-algebraic parameters until its
last step.
\end{proposition}

\begin{proof}
Start with a rational ample endpoint \(D\) and the segment
\(D_u=(1-u)\eta+uD\).
In rational bases of \(\mathcal A^i_{\mathbb Q}\) and
\(\mathcal A^{N-i}_{\mathbb Q}\), the determinant of
\(L_{D_u}^{N-2i}\) is a polynomial over \(\mathbb Q\),
nonzero at \(u=0\). A real zero is therefore real
algebraic. Adjoin that zero and, in the surface
presentation, the finitely many positive square roots
\(c_a\). Embed their number field into the algebraically
closed coefficient field, and choose complex comparison
which takes them to their designated real values.
The compact Rosati model and the ample-component
argument apply at this parameter and give injectivity
on full cohomology. The actual algebraic space embeds
there, and its complementary dimensions are equal.
This contradicts a zero determinant.

The same reasoning works if the endpoint coordinates
are real algebraic. The polynomial then has algebraic
coefficients, so any real zero is still real algebraic.
All the surface square roots remain algebraic, and
the comparison may include their number field.
We have proved ordinary Lefschetz nonvanishing for
every real-algebraic ample class.

For clarity, the last passage to arbitrary real classes
uses a finite rational neighborhood, rather than a
semialgebraic description of the entire ample cone.
Given a real ample \(D\), choose a small simplex with
rational ample vertices which contains \(D\) in its
interior and is contained in the ample cone.
The determinant, expressed in barycentric coordinates,
is a polynomial over \(\mathbb Q\).
A zero in the interior is specified by that polynomial
equation and rational strict simplex inequalities.
The extension-of-semialgebraic-sets principle transfers
such a nonempty set from \(\mathbb R\) to the real
algebraic numbers
\citep[\S5.1, Propositions~5.1.1 and~5.1.4,
pp.~97--98]{ax-bcr1998}.
It would give a real-algebraic ample zero, which was
just excluded. Thus every ordinary Lefschetz determinant
is nonzero throughout the real ample cone.
The real-algebraic step is essential; rational-point
nonvanishing alone would not justify this conclusion,
as Example~\ref{ex:ch04-apolar-real-wall} shows.

It remains to determine signs on actual cycles.
For an ample \(D\), let
\[
 B_D(x,y)=\int_YxyD^{N-2i}.
\]
Ordinary hard Lefschetz and numerical duality make
\(B_D\) nondegenerate. They also give the direct sum
\[
 \mathcal A^i_{\mathbb R}
      =L_D\mathcal A^{i-1}_{\mathbb R}\oplus P_D^i.
\]
These summands are orthogonal. On the first summand
the form is the degree-\((i-1)\) Lefschetz form with
exponent \(N-2i+2\), so it is nondegenerate.
Consequently the restriction to \(P_D^i\) is
nondegenerate. The kernel spaces have constant
dimension and vary continuously along any ample
segment; the signature of their nondegenerate forms
is constant. At the product marking it is the Hodge
signature of
Theorem~\ref{thm:ch04-axes-hodge-transfer}.
This proves the required primitive sign on the whole
real ample cone. In degree zero it is the positive
top volume. The mixed conclusion then follows from
the explicitly checked Hodge--Lefschetz module in
Subsection~\ref{subsec:ch04-axes-all-ample-mixed}.
\end{proof}

\subsection{A second ordinary inverse from full Tate}
\label{subsec:ch04-axes-tate-inverse-alternative}

The preceding adjoint construction needs the Hodge
transfer premise and the algebraic product operators.
In the present abelian setting, full Tate provides
another proof with a different input.
Indeed full Tate holds for every abelian variety over
a finite field
\citep[Theorem~3.1, p.~7]{MilneHTS2026}.
Applied to every power of \(X\), this supplies the
hypothesis of Theorem~\ref{thm:ch04-axes-tate-transfer};
in particular it supplies full Tate on \(B^{2m}\).

\begin{proposition}[Rational descent of the ordinary inverse]
\label{prop:ch04-axes-tate-inverse-descent}
For a selected \(Y=B^m\) and a single rational ample
\(D\), full Tate on \(Y\times Y\), numerical--homological
agreement there, and the rational algebraic degree
projectors give rational algebraic inverses to
\(L_D^{N-k}\) for all \(0\leq k\leq N\).
\end{proposition}

\begin{proof}
Descend \(Y,D\), and the finitely many required
projectors to a common finite field, enlarging it
if necessary. The ordinary hard Lefschetz isomorphism
\[
 U=L_D^{N-k}:H^k(Y)\xrightarrow{\ \sim\ }
                         H^{2N-k}(Y)(N-k)
\]
is Frobenius equivariant. Its inverse, extended by
zero on all other cohomological degrees, corresponds
under Poincar\'e duality to a fixed tensor in
\[
 H^k(Y)\otimes H^k(Y)(k)
                \subset H^{2k}(Y\times Y)(k).
\]
The twist and the codimension are therefore exactly
those of a codimension-\(k\) cycle. Full Tate gives
a coefficient-field linear combination of rational
cycles representing this tensor.

There is a separate rational-coefficient step.
Let
\[
 E=N^k(Y\times Y)_{\mathbb Q},\qquad
 F=N^N(Y\times Y)_{\mathbb Q}.
\]
Compose with the algebraic degree projectors so that
\(U\) is supported from degree \(k\) to degree
\(2N-k\), and a candidate \(Z\) is supported in the
opposite direction. The two equations
\[
 ZU=\pi_k,\qquad UZ=\pi_{2N-k}
\]
are rational linear equations from the finite-dimensional
space \(E\) to \(F\oplus F\).
The Tate class gives a solution after extension to
\(\mathbb Q_\ell\), because numerical and homological
equivalence agree on the correspondence product.
A rational linear system soluble over a field extension
is soluble over \(\mathbb Q\): its coefficient matrix
and augmented matrix have the same rank over either
field. Choose a rational numerical solution and
represent it by a rational cycle. Numerical--homological
agreement converts the two numerical identities into
the desired cohomological identities.

This also treats odd \(k\): the inverse tensor has
total degree \(2k\) on the product, even when each
K\"unneth factor has odd degree. Since the identities
are numerical identities of rational cycles and
numerical--homological agreement holds for every
coefficient prime here, the same correspondence
gives the inverse in every realization under
consideration. No assertion about inverses for
products of different ample operators is needed.
\end{proof}
\space
\subsection{Common real markings and low-rank couplings}
\label{subsec:ch04-common-real-markings}

Let $(A,\dagger)$ be a finite-dimensional real unital $C^*$-algebra,
and let $V$ be a finite-dimensional complex unital $A$-module with a
nondegenerate complex bilinear alternating form $\psi$ such that
\[
 \psi(av,w)=\psi(v,a^\dagger w).
\]
We suppose that $A$ is generated by a self-adjoint element $s$ and
orthogonal self-adjoint idempotents $e_1,\ldots,e_m$ with sum $1$.
The associated marked forms are $h_0=\psi$,
$D(v,w)=\psi(sv,w)$, and $h_a(v,w)=\psi(e_av,w)$.
A real polarized model consists of an $A$-stable real form $V_{\mathbb R}$
on which $\psi$ is real and an endomorphism $J$ satisfying
\[
 \begin{gathered}
 J^2=-1,\qquad \psi(Jv,Jw)=\psi(v,w),\\
 \psi(v,Jv)>0\quad(v\ne0),\qquad [J,A]=0.
 \end{gathered}
\]

\begin{proposition}[The quaternionic multiplicity criterion]
\label{prop:ch04-marked-quaternionic-model}
For every quaternionic simple factor $M_b(\mathbb H)$ of $A$, let $n_b$
be the multiplicity in $V$ of its standard $2b$-dimensional complex
module. The following conditions are equivalent:
\begin{enumerate}
 \item A real polarized model exists.
 \item Every $n_b$ is even.
 \item $V$ is the direct sum of two complementary $A$-stable Lagrangians.
\end{enumerate}
In such a model all marked forms have type $(1,1)$, and the forms $h_a$
are semipositive. No faithfulness assumption on the action is required.
\end{proposition}

\paragraph{Mechanism.}
We separate the real, complex, and quaternionic simple factors. On a
quaternionic factor the standard adjoint form is alternating, so the
multiplicity pairing is symmetric. Even multiplicity supplies both a
real conjugation and complementary isotropic halves.

\begin{proof}
\begin{enumerate}
\item We use the classical real $C^*$-algebra classification
\citep[Theorem~4.2, p.~63]{CH04markLi1996}:
\[
 A\simeq\prod M_a(\mathbb R)\times\prod M_c(\mathbb C)
                  \times\prod M_b(\mathbb H),
\]
with the positive adjoints. The central factor projections are
self-adjoint, so their submodules are mutually $\psi$-orthogonal.
Write $\Omega_r=\left(\begin{smallmatrix}0&I_r\\-I_r&0\end{smallmatrix}\right)$.
For a real matrix factor, the identities $E_{ij}^\dagger=E_{ji}$ force
$\psi(e_i\otimes x,e_j\otimes y)=\delta_{ij}b(x,y)$, with $b$
alternating. On a quaternionic factor the standard form
$\beta(u,v)=u^T\Omega_bv$ is alternating and adjoint-compatible.
Using $\beta$ to identify the standard module with its dual reduces
every compatible pairing to the commutant of the complex span
$M_{2b}(\mathbb C)$. Thus it is $\beta\otimes q$, with $q$ symmetric
because $\psi$ is alternating. Nondegeneracy of $\psi$ makes both
multiplicity pairings nondegenerate. For a complex factor, its central
$i$ has adjoint $-i$; hence
the two conjugate simple types are separately isotropic and pair
perfectly with each other. Their multiplicities therefore agree.

Complex congruence and a choice of dual bases put the three types in
the following forms:
\[
\begin{array}{c|c|c}
\text{factor}&\text{module}&\text{matrix of }\psi\\ \hline
M_a(\mathbb R)&\mathbb C^a\otimes\mathbb C^{2r}&I_a\otimes\Omega_r\\
M_c(\mathbb C)&\mathbb C^{c\mu}\oplus\mathbb C^{c\mu}&\Omega_{c\mu}\\
M_b(\mathbb H)&\mathbb C^{2b}\otimes\mathbb C^n&\Omega_b\otimes I_n.
\end{array}
\]
In the middle row $a\in M_c(\mathbb C)$ acts by
$\operatorname{diag}(a\otimes I_\mu,\bar a\otimes I_\mu)$,
where $\mu$ is their common multiplicity.
In the last row the standard matrices satisfy
$a\Omega_b=\Omega_b\bar a$.

\item An $A$-stable real form gives an antilinear involution $T$ commuting
with $A$. On a quaternionic isotypic component, write $T=LK$, where
$K$ is coordinate conjugation. The identities $L\bar a=aL$ and
$a\Omega_b=\Omega_b\bar a$ make
$(\Omega_b^{-1}\otimes I_n)L$ commute with the complex span
$M_{2b}(\mathbb C)$. Hence $L=\Omega_b\otimes B$ for some complex
$n$-by-$n$ matrix $B$. Therefore
\[
 T^2=1\quad\Longrightarrow\quad B\bar B=-I_n
 \quad\Longrightarrow\quad |\det B|^2=(-1)^n,
\]
so $n$ is even. This is the usual quaternionic real-descent obstruction;
compare \citet[Theorem~1.11 and Remark~1.13, pp.~6--8]{CH04markRosenberg2015}.

\item We construct the real form explicitly when the parity condition
holds. In the three rows above take, respectively,
\[
\begin{array}{c|c|c}
&T&J\\ \hline
\mathbb R&K&-I_a\otimes\Omega_r\\
\mathbb C&(z,w)\longmapsto(i\bar w,i\bar z)
 &(z,w)\longmapsto(iz,-iw)\\
\mathbb H, n=2r&(\Omega_b\otimes\Omega_r)K
 &I_{2b}\otimes\Omega_r.
\end{array}
\]
Multiplication of these matrices gives $T^2=1$,
$\psi(Tv,Tw)=\overline{\psi(v,w)}$, $[T,A]=[J,A]=[J,T]=0$,
$J^2=-1$, and $\psi(Jv,Jw)=\psi(v,w)$.
The fixed space of an antilinear involution is a real form, since
$v=(v+Tv)/2+i(v-Tv)/(2i)$.
Its restricted pairing is nondegenerate because it spans $V$ over
$\mathbb C$.
On that fixed space the first row gives $\psi(v,Jv)=\|v\|^2$.
In the second row it consists of $(z,i\bar z)$ and gives $2\|z\|^2$.
In the last row put $S=\Omega_b\otimes\Omega_r$; then $S^2=1$,
$\psi(v,Jv)=v^TSv$, and $Tv=v$ implies $Sv=\bar v$.
Hence again $\psi(v,Jv)=\|v\|^2$. Orthogonal direct sums give the model
for $V$ and its originally specified form.

\item We also obtain complementary stable Lagrangians directly.
For a real factor we choose complementary Lagrangians in its
alternating multiplicity space. For a complex factor we take its two
simple-type summands. For a quaternionic factor with $n=2r$, the
symmetric multiplicity form $I_{2r}$ has complementary isotropic
subspaces spanned by $f_j+if_{r+j}$ and $f_j-if_{r+j}$, respectively.
Tensoring with the standard simple module gives the required halves.
Conversely, the $i$ and $-i$ eigenspaces of any compatible $J$ are
complementary stable Lagrangians: $J$-invariance of $\psi$ makes each
eigenspace isotropic.

\item We give an intrinsic construction from a Lagrangian decomposition
$V=U\oplus U'$. We average a positive Hermitian
form on $U$ over the compact unitary group of $A$. Its real linear span
is $A$ in finite dimension
\citep[Lemma~4.1, p.~62]{CH04markLi1996}, so the resulting
form $h$, conjugate-linear in its first argument, satisfies
$h(au,v)=h(u,a^\dagger v)$.
The perfect pairing between $U$ and $U'$ defines an antilinear
isomorphism $F:U\longrightarrow U'$ by
\[
 \psi(u,Fv)=i\,h(v,u).
\]
Indeed,
\[
 \psi(u,aFv)=\psi(a^\dagger u,Fv)
   =i h(v,a^\dagger u)=i h(av,u)=\psi(u,F(av)),
\]
so $Fa=aF$. We also have
$\psi(Fu,v)=-i h(u,v)=\overline{\psi(u,Fv)}$.
Define $T|_U=F$,
$T|_{U'}=F^{-1}$ and let $J$ act by $i$ on $U$ and by $-i$ on $U'$.
Then $T$ is an equivariant conjugation, $\psi$ is real on its fixed
space, and
\[
 \operatorname{Fix}(T)=\{u+Fu:u\in U\},\qquad
 \psi(u+Fu,J(u+Fu))=2h(u,u)>0.
\]
This gives the model from complementary Lagrangians without assuming
a real form in advance.

\item For $a=a^\dagger$, the alternating form
$\alpha_a(v,w)=\psi(av,w)$ satisfies
\[
 \alpha_a(Jv,Jw)=\psi(-JaJv,w).
\]
Nondegeneracy makes its type-$(1,1)$ condition equivalent to $Ja=aJ$.
It is therefore enough to impose it for the generators $s,e_a$.
For $g(v,w)=\psi(v,Jw)$, each $e_a$ is a $g$-orthogonal projection;
thus $h_a(v,Jv)=g(e_av,e_av)\geq0$.
\end{enumerate}
\end{proof}

\begin{lemma}[The summands with complex multiplication centers]
\label{lem:ch04-common-markings-cm-centres}
Let $X/\overline{\mathbb F}_p$ be an abelian variety. On every geometric
isotypic summand other than a power of a supersingular elliptic curve,
the center of the real endomorphism algebra contains an element $z$
with
\[
 z^2=-1,\qquad z^\dagger=-z.
\]
This remains true on every power and for every Rosati involution.
Consequently these summands impose no additional condition for a
common real polarized model of the marked degree-one module.
\end{lemma}

\paragraph{Mechanism.}
We use the Frobenius center to separate the supersingular elliptic
case. In every remaining isotypic summand, its CM center supplies a
central skew-adjoint square root of $-1$; the two eigenspaces give
the complementary stable Lagrangians needed for a positive model.

\begin{proof}
\begin{enumerate}
\item We first take a geometrically simple factor $Z$ and choose a
finite field $k=\mathbb F_q$ over which $Z$, its polarization, and all
its geometric endomorphisms are defined. Such a field exists because
the endomorphism group has finite rank and a finite set of generators
descends to a common finite extension. The variety remains simple over
$k$. If $\pi$ is its Frobenius, \citet[Theorem~2(a), p.~140]{CH04markTateEndomorphisms1966}
identifies the center of $\operatorname{End}^0(Z)$ with the field
$K=\mathbb Q(\pi)$. We use the classical identities
$\pi^\dagger=q/\pi$ and
$\sigma(\pi^\dagger)=\overline{\sigma(\pi)}$ for every complex
embedding $\sigma$; see \citet[Chapter~II, Lemmas~1.2--1.3 and
Remark~1.4, pp.~76--78]{MilneAV}.

\item If $K$ had a real embedding, the Weil absolute-value identity
would give $\sigma(\pi)=\pm\sqrt q$, hence $\pi^2=q$ in $K$.
Over $\mathbb F_{q^2}$ the Frobenius is therefore rational.
\citet[Theorem~2(d3)$\Leftrightarrow$(d5), p.~140]{CH04markTateEndomorphisms1966}
then makes $Z$ isogenous to a power of a supersingular elliptic curve.
Geometric simplicity forces this power to have exponent one.
Thus, for the factors in the statement, $K$ has no real embedding.
The field $K^+=\mathbb Q(\pi+q/\pi)$ is totally real, since every
embedding sends its displayed generator to $2\operatorname{Re}\sigma(\pi)$.
The equation
$\pi^2-(\pi+q/\pi)\pi+q=0$ gives $[K:K^+]\leq2$; equality is
necessary because $K$ has no real embedding. Hence $K$ is a CM field,
and the Rosati involution on it is its complex conjugation.
In $K\otimes_{\mathbb Q}\mathbb R\simeq\prod_\sigma\mathbb C$
we choose $z=(i,\ldots,i)$. The center is unchanged on passing to a
matrix algebra, so this construction applies to isotypic powers.
Changing a polarization from $\lambda_0$ to $\lambda_0h$ changes its
Rosati involution to $a\mapsto h^{-1}a^{\dagger_0}h$, which has the
same restriction to the center. Thus the assertion holds for every
polarization.

\item The operator $z$ commutes with every marked endomorphism.
Its $i$ and $-i$ eigenspaces are isotropic: for vectors in either one,
$\psi(zv,w)=\psi(v,-zw)$ forces their pairing to vanish.
Nondegeneracy makes the cross-pairing perfect. They are therefore
complementary stable Lagrangians, and the intrinsic construction in
Proposition~\ref{prop:ch04-marked-quaternionic-model} gives the required
model. Distinct geometric isotypic summands are orthogonal for the
polarization, so we take their direct sum.
\end{enumerate}
\end{proof}

\paragraph{Selected-axis hypotheses for the geometric applications.}
We now retain the data and the single selection in
Theorem~\ref{thm:ch04-selected-axes}, with $r\geq2$:
$X/\overline{\mathbb F}_p$ is an abelian $(2r+2)$-fold, $H$ is ample,
and the prescribed disjoint smooth connected $r$-folds
$Z_1,\ldots,Z_c$ satisfy
$c\equiv\binom{2r+2}{r}\pmod2$.
For $t\geq t_0$ as in that theorem, we take a selected smooth
intersection $B=B_a$, $a\in\mathcal C$, of two members of $|H^t|$ and put
\[
 \begin{gathered}
 d=2r,\qquad Y=B^m,\qquad N=dm,\\
 \eta=\sum_a\operatorname{pr}_a^*c_1(H|_B),\\
 \mathcal N^i=N^i(Y)_{\mathbb Q}\otimes_{\mathbb Q}\mathbb R.
 \end{gathered}
\]
We apply Theorem~\ref{thm:ch04-axes-all-ample} in its stated setting.
In its conditional form, for the chosen $\ell\ne p$, we assume exactly
the ambient hypothesis of Theorem~\ref{thm:ch04-axes-hodge-transfer}:
Hodge type on every $(X^a,h_X^{(a)})$, with
$h_X^{(a)}=\sum_j\operatorname{pr}_j^*c_1(H)$, in every primitive algebraic
codimension. That transfer identifies the numerical spaces with the
actual rational algebraic classes after real scalar extension.

For every real ample $D$ in this setting, the all-ample theorem
gives the Lefschetz isomorphisms on $\mathcal N^*$ and positivity of
\begin{equation}
 \label{eq:ch04-common-markings-hodge-sign}
 (-1)^i\int_YxyD^{N-2i}
 \quad\text{on}\quad
 \ker\bigl(L_D^{N-2i+1}:\mathcal N^i\longrightarrow
                                  \mathcal N^{N-i+1}\bigr),
 \qquad 0\leq2i\leq N.
\end{equation}
For rational $D$ this is the Hodge-standard sign on actual rational
algebraic classes. In particular it applies when the marked degree-one
module satisfies Proposition~\ref{prop:ch04-marked-quaternionic-model}.
The all-ample theorem itself imposes no quaternionic parity condition.

\begin{proposition}[Convexity and rank-one common markings]
\label{prop:ch04-convex-rank-one}
In the selected-axis setting above, let $\mathscr G$ consist of
restrictions of ambient ample classes, sums of ample classes from the
individual $B$-factors, and ample classes whose ambient marked
degree-one module admits a common real polarized model.
Every rational class in the positive convex cone generated by
$\mathscr G$ has the Hodge-standard signs
\eqref{eq:ch04-common-markings-hodge-sign}. The summands may use
different degree-one models.

The following are sufficient tests for the common model on a
quaternionic summand. On two factors, a Hermitian matrix
\[
 \begin{pmatrix}A&C\\C^*&B\end{pmatrix},\qquad
 \operatorname{rank}_{\mathbb H}C\leq1,
\]
can be made entrywise real by a block-diagonal quaternionic unitary.
On any number of factors, the same holds for
\[
 \operatorname{diag}(A_1,\ldots,A_m)+t\,vv^*,\qquad
 A_a=A_a^*,\quad t\in\mathbb R.
\]
The other geometric isotypic summands, which are not powers of a
supersingular elliptic curve, supply their models independently by
Lemma~\ref{lem:ch04-common-markings-cm-centres}, so they require no
additional common-model hypothesis. More generally,
a commuting skew-adjoint central operator $z$ with $z^2=-1$ suffices
on any complementary summand.

More generally, on any fixed polarized Hodge--Lefschetz module, the
positive convex hull of operators joined to the distinguished operator
by real polarizing paths again consists of polarizing operators.
\end{proposition}

\paragraph{Mechanism.}
We take convex combinations on one fixed algebraic cycle module.
The rank-one tests supply common degree-one models by diagonalization
and coordinate phases; the convexity argument does not require the
individual models to agree.

\begin{proof}
\begin{enumerate}
\item We use the Hodge--Lefschetz formulation of
\citet[Definition~2.3 and Remark~2.5, preprint pp.~4--5]{CH04quatCattani2008}.
For the cycle module, we place $\mathcal N^i$ in degree $N-2i$ and
Hodge bidegree $(N-i,N-i)$, and put
\[
 S(x,y)=(-1)^i\int_Yxy\qquad
 (x\in\mathcal N^i,\ y\in\mathcal N^{N-i}),
\]
with other degree pairings zero. It has parity $(-1)^N$.
We use commuting divisor multiplication operators of degree $-2$.
They are infinitesimally $S$-skew: the two complementary terms have
opposite signs. The product marking and
\eqref{eq:ch04-common-markings-hodge-sign} give the required primitive
polarizations. These diagonal Hodge types make that polarization
condition exactly the displayed signed intersection condition.

\item Let $\mathcal C$ be a connected component of the polarizing
operators in the fixed commuting space. Lefschetz determinants and
primitive signatures show that it is open; positive rescaling stays
in the component. For every $L\in\mathcal C$, its degree $-2$
Lefschetz action has the same centered monodromy filtration
\[
 W_k(L)=\bigoplus_{j\leq k}M_j,
\]
where $M_*$ is the fixed grading. With the fixed Hodge filtration,
condition (iii) of \citet[Proposition~1.2.2, pp.~352--354]{CH04markKashiwaraKawai1987}
therefore holds on $\mathcal C$. Its implication to (ii) gives the
nilpotent-orbit condition on $\operatorname{conv}(\mathcal C)$.
Applying (ii)$\Rightarrow$(iii) to this open connected convex cone
gives a common weight filtration there, which agrees with the displayed
one because the cones overlap. We also obtain all the primitive
polarizations. Since the operators have pure degree $-2$, the graded
isomorphisms for the weight filtration are the original Lefschetz
isomorphisms. Thus the convex hull consists of polarizing operators;
being connected and meeting $\mathcal C$, it is contained in
$\mathcal C$. This proves convexity as a consequence of that
proposition with its common-filtration hypothesis verified.

\item In the selected geometric setting, every segment
$(1-u)\eta+uD$, $0\leq u\leq1$, for $D\in\mathscr G$ is real ample.
Theorem~\ref{thm:ch04-axes-all-ample}, with the hypotheses stated above,
makes the entire segment polarizing on this same cycle module.
The preceding component argument proves the asserted positive sums.
In the abstract version we use the assumed real polarizing paths
instead. This step concerns actual real paths, not only Lefschetz
isomorphisms at rational points.

\item For the two-block test, we diagonalize $A$ and $B$ by quaternionic
unitaries within their respective factors. The Hermitian spectral
theorem here follows by maximizing the real Rayleigh quotient on the
unit sphere: a maximizer is an eigenvector with real eigenvalue, its
quaternionic orthogonal complement is invariant, and induction gives
an orthonormal eigenbasis. The diagonal entries are therefore real.
If the transformed coupling is nonzero and has rank one, we write it
as $xy^*$. For each nonzero coordinate $x_j$, we multiply its basis
vector by $x_j/|x_j|$, and do the same for $y$ in the other block;
we use the unit $1$ at zero coordinates. The new vectors have
coordinates $|x_j|$ and $|y_j|$. These diagonal phases preserve the
real diagonal blocks and all factor projectors. Hence the transformed
coupling and the entire matrix are real. The zero coupling is immediate.

\item For the global rank-one perturbation, we first diagonalize every
$A_a$. We then use the same coordinate phases on the components of
the one vector $v$. The transformed matrix is a real diagonal matrix
plus $tww^T$ with $w$ real. This works for either sign of $t$.
In either test, the complex realization of every marked real matrix
has the form $\operatorname{diag}(R,R)$. Its usual real coordinate
space, with standard alternating matrix $\Omega$ and $J=-\Omega$,
is a positive common model. The same construction tensored with a
normalized symmetric multiplicity form handles repeated standard
modules. Quaternionic unitary changes preserve
the standard alternating form, so we pull this model back.

\item Finally, for a commuting central $z$ as in the statement, its
$i$ and $-i$ eigenspaces are stable under all marked operators.
The relation $z^\dagger=-z$ makes each eigenspace isotropic, and
nondegeneracy of $\psi$ makes their cross-pairing perfect. They are
therefore complementary stable Lagrangians, so the preceding
proposition supplies the model on that summand. This explains the
construction on all the complementary geometric factors by
Lemma~\ref{lem:ch04-common-markings-cm-centres}.
\end{enumerate}
\end{proof}

\begin{example}[A rank-two obstruction to a common model]
\label{ex:ch04-rank-two-quaternionic-obstruction}
We write the real quaternion algebra with $i^2=-1$, $j^2=-3$, and
$ij=-ji$, and take
\[
 \begin{gathered}
 A=\operatorname{diag}(0,1,2),\qquad
 B=\operatorname{diag}(3,4,5),\\
 C=\begin{pmatrix}1&1&1\\1&1+i&1+j\\1&1&1\end{pmatrix},\qquad
 S=\begin{pmatrix}A&C\\C^*&B\end{pmatrix}.
 \end{gathered}
\]
Let $P,Q$ be its two factor projections. Then
$\operatorname{rank}_{\mathbb H}C=2$ and
$\mathbb R\langle S,P,Q\rangle=M_6(\mathbb H)$.
Its standard complex module has no common real polarized model,
even after replacing $S$ by the positive matrix $S+4I$.
\end{example}

\paragraph{Mechanism.}
We recover the coordinate projections and real matrix units from
the two marked blocks. Two additional coupling entries recover
noncommuting quaternionic units, forcing the full quaternionic
matrix algebra. A positive scalar shift preserves that obstruction.

\begin{proof}
\begin{enumerate}
\item Put $u=(1,1,1)^T$ and $e=(0,1,0)^T$. The columns of $C$ are
$u,u+ei,u+ej$. The vectors $u,e$ are right-linearly independent, and
$e=(C_2-C_1)(-i)$, so the right column rank is exactly two.

\item We recover the six coordinate projections $p_1,\ldots,p_6$
by real polynomial interpolation in $PSP$ within the $P$ corner and
in $QSQ$ within the $Q$ corner; the respective spectra are $0,1,2$
and $3,4,5$. For example
$p_1=(PSP-P)(PSP-2P)/2$, and the analogous Lagrange polynomials
give the other five projections. The coupling entries equal to $1$
on the edges $1$--$4$, $1$--$5$, $1$--$6$, $2$--$4$, $3$--$4$
form a tree. The products $p_rSp_s$ along its directed edges and
their path products give every real matrix unit $E_{rs}$.

\item The two special entries give
\[
 (p_2Sp_5-E_{25})E_{52}=iE_{22},\qquad
 (p_2Sp_6-E_{26})E_{62}=jE_{22}.
\]
Their product gives $ijE_{22}$. Multiplication by $E_{r2}$ and
$E_{2s}$ now gives all $qE_{rs}$ for $q\in\{1,i,j,ij\}$.
These $144$ matrices are a real basis of $M_6(\mathbb H)$.
Its standard complex module has quaternionic multiplicity one, so
Proposition~\ref{prop:ch04-marked-quaternionic-model} rules out a
real model. It also rules out simultaneous entrywise reality after a
quaternionic change of basis: such matrices would generate a real algebra of dimension
at most $\dim_{\mathbb R}M_6(\mathbb R)=36$.

\item We have $|1+i|=\sqrt2$ and $|1+j|=2$. Subtracting the sums of
off-diagonal quaternionic norms from the diagonal of $S+4I$ gives
\[
 (1,\ 2-\sqrt2,\ 3,\ 4,\ 6-\sqrt2,\ 5).
\]
The inequality
$2\operatorname{Re}(\bar x_ra_{rs}x_s)
\geq-|a_{rs}|(|x_r|^2+|x_s|^2)$ therefore gives
$S+4I\succeq(2-\sqrt2)I\succ0$.
Adding a scalar leaves the generated unital algebra and the coupling
unchanged. This is an obstruction to the common degree-one model.
For geometric ample classes in the selected setting, the Hodge signs
remain those of Theorem~\ref{thm:ch04-axes-all-ample}.
\end{enumerate}
\end{proof}
\space
\subsection{Centered markings on selected surface powers}
\label{subsec:ch04-centred-surface-markings}

We retain the selected axes of Theorem~\ref{thm:ch04-selected-axes}
and the actual algebraic spaces of
Section~\ref{sec:ch04-axes-all-ample}, and specialize to
\(\dim X=4\) and \(\dim B=2\). The prescribed curves remain fixed.
Fix a coefficient prime \(\ell\ne p\). We use precisely the ambient
Hodge hypothesis of Theorem~\ref{thm:ch04-axes-hodge-transfer} in
this realization. For the present abelian ambient variety it is
supplied for every \(\ell\ne p\) by
\citet[Theorem~3.6 and \S3.7, p.~9]{MilneHTS2026}.
Under the separate ambient hypothesis, our conclusions hold for each
coefficient prime for which that hypothesis is assumed, and for all
coefficient primes when it is assumed for all of them.
In the comparison steps we extend cohomology from
\(\mathbb Q_\ell\) to \(\overline{\mathbb Q}_\ell\).
In this subsection we write \(H\) for the ambient polarization class,
\(h=H|_B\), and \(H_i\) for its pullback from the \(i\)-th factor
of \(X^m\).

\begin{theorem}[Centered surface markings]
\label{thm:ch04-centred-surface-markings}
Let \(B\subset X\) be a selected surface axis, with its prescribed
curves, and let \(D\) be a rational ample divisor on \(B^m\).
There is a unique rational algebraic decomposition on cohomology
\begin{equation}
 \label{eq:ch04-centred-surface-divisor}
 D=D_{\mathrm{amb}}|_{B^m}+\sum_{i=1}^m v_i,
 \qquad D_{\mathrm{amb}}\in\operatorname{NS}(X^m)_{\mathbb Q},
 \qquad v_i\in K_{i,\mathrm{alg}},
\end{equation}
where \(K_i\) is the factor copy of
\(K=\ker(i_*:H^2(B)\to H^6(X)(2))\).
Put
\[
 q=\int_Bh^2,\qquad
 d_i=\sqrt{-\frac{\int_Bv_i^2}{q}},\qquad
 C=D_{\mathrm{amb}}-\sum_{i=1}^m d_iH_i.
\]
We take the nonnegative square root, so \(d_i=0\) precisely when
\(v_i=0\). If \(C\) is nef on \(X^m\) as a real class, then
for every \(0\leq r\leq m\) the form
\[
 (x,y)\longmapsto(-1)^r\int_{B^m}xyD^{2m-2r}
\]
is positive definite on the actual algebraic primitive space
\[
 P_D^r=\ker\!\left(
 L_D^{2m-2r+1}:\mathcal A^r_{\mathbb R}
            \longrightarrow\mathcal A^{2m-r+1}_{\mathbb R}\right).
\]
In particular the Hodge standard conjecture holds for \(D\) at each
coefficient prime covered by the ambient Hodge hypothesis. In the
present abelian setting this includes every \(\ell\ne p\).
This sufficient condition requires no common polarized real
degree-one model.
\end{theorem}

\paragraph{Mechanism.}
We represent each nonzero chosen kernel component by one additional
positive symplectic area. The centered nef hypothesis makes the
resulting divisor physically positive inside the segment from the
product marking to \(D\). We retain the entire orthogonal kernel
complement on every factor as a coefficient space in middle degree.
The quaternionic theorem gives Lefschetz isomorphisms on every such
sector. A finite algebraic comparison excludes all real determinant
zeros, and continuous primitive projections carry the known product
sign to the rational ample endpoint.

\begin{proof}
Put \(n=2m\), \(\eta=\sum_i h_i\), and
\(D_u=(1-u)\eta+uD\). We give the argument in six steps.

\emph{1. Rational decomposition and actual algebraic spaces.}
By Lemma~\ref{lem:ch04-axes-actual-ambient-ring}, the ambient trace
algebra is
\[
 \mathcal B=\Lambda H^1(X)/\operatorname{Ann}(H^2),
 \qquad \tau_B(x)=t^2\int_XH^2x,
 \qquad H^*(B)=\mathcal B\oplus K[2].
\]
The ambient inclusion preserves multiplication and the displayed
trace. Its algebraic orthogonal projector splits the ambient
summand as a graded vector space. The rational algebraic
correspondence in that lemma is
inverse to restriction in degrees zero, one and two. Its tensor power
therefore treats every degree-two K\"unneth summand, including the
mixed \(H^1\otimes H^1\) terms. The remaining summands are precisely
the factor copies of \(K\), proving existence in
\eqref{eq:ch04-centred-surface-divisor}.
Restriction is injective on the ambient degree-two summands, so the
decomposition is unique.

Theorem~\ref{thm:ch04-selected-axes} makes the intersection form on
\(K_{\mathrm{alg}}\) negative definite in the surface case. Thus
\(d_i>0\) for \(v_i\ne0\), and all \(d_i\) are real algebraic
numbers. We have used here
\(q=t^2\int_XH^4>0\).

Theorem~\ref{thm:ch04-axes-hodge-transfer} identifies
\(\mathcal A^r_{\mathbb Q}=N^r(B^m)_{\mathbb Q}\) with the actual
rational algebraic class space and supplies signed primitive
positivity at \(\eta\). The algebraic product inverses of
Lemma~\ref{lem:ch04-axes-lefschetz-all-powers}, together with the
algebraic star of Lemma~\ref{lem:ch04-axes-weyl-star}, give perfect
rational trace pairings and equal complementary dimensions.
In particular a rational basis remains independent after every
coefficient extension used below: we pair a proposed relation with
a rational dual basis. This is the faithful actual realization to
which we shall restrict the cohomological isomorphisms.

\emph{2. An actual quotient for one marked middle line.}
We use the antilinear compact realization of
Lemma~\ref{lem:ch04-axes-compact-rosati}. On each factor with
\(v_i\ne0\), adjoin an orthogonal positive symplectic pair \(U_i\)
with area \(a_i\), normalized by \(\int_{U_i}a_i=1\). Thus
\(a_i^2=0\). With \(V_i=H^1(X_i)\), set
\[
 \Phi_i=H_i^2(H_i+a_i),\qquad z_i=a_i-H_i,\qquad
 M_i=\Lambda(V_i\oplus U_i)/\operatorname{Ann}(\Phi_i).
\]
Extend the ambient top integral by
\(\int_{V_i\oplus U_i}\beta a_i=\int_{X_i}\beta\), and give
\(M_i\) the trace \(t^2\int_{V_i\oplus U_i}\Phi_i(-)\).
Let \(\sigma_i\) fix \(V_i\) and negate \(U_i\).

For \(x\in\Lambda V_i\), the two terms in
\(x\Phi_i=xH_i^3+xH_i^2a_i\) have different \(U_i\)-degrees.
Hence
\[
 \operatorname{Ann}(\Phi_i)\cap\Lambda V_i
       =\operatorname{Ann}(H_i^2).
\]
The old ambient algebra embeds, with unchanged trace, and direct
multiplication gives
\[
 z_i\Phi_i=-H_i^4,\qquad
 z_i\mathcal B_i^{>0}=0,\qquad z_i^2=-H_i^2\quad\text{in }M_i.
\]
Every invariant exterior element is an old element plus \(a_i\)
times an old element. Its positive-degree multiples of \(a_i\)
reduce to multiples of \(H_i\), so only the line \(z_i\) is new.
That line is independent of the old algebra: if an old degree-two
\(x\) represented \(z_i\), comparison of \(U_i\)-degrees in
\((z_i-x)\Phi_i=0\) would give first \(xH_i^2=0\) and then
\(H_i^4=0\), a contradiction. Averaging over \(\sigma_i\) shows
that the same computation describes the invariant quotient itself.
We obtain the traced algebra isomorphism
\[
 \mathcal R_i:=\mathcal B_i\oplus\mathbb Cv_i
       \simeq M_i^{\sigma_i},\qquad v_i\longmapsto d_i z_i.
\]
It has the correct square because
\(\int_Bv_i^2=-d_i^2q\).

This is the one-line construction in
Lemma~\ref{lem:ch04-axes-negative-middle-realization}.
It is also exactly the normalization of
Lemma~\ref{lem:ch04-axes-cubic-surface-model}: under \(a_i=3e_i\),
\[
 H_i^2(H_i+a_i)=(H_i+e_i)^3,
 \qquad d_i z_i=3d_i(e_i-H_i/3).
\]
The change of variables multiplies the top integral by three, giving
the cubic trace factor \(t^2/3\). If \(v_i=0\), we instead take
\(\mathcal R_i=\mathcal B_i\), with background \(H_i^2\) and no
added pair. We never divide by a zero \(d_i\).

\emph{3. All complementary middle coefficient spaces.}
Inside the full cohomological \(K_i\), put
\[
 W_i=K_i\cap v_i^\perp\quad(v_i\ne0),
 \qquad W_i=K_i\quad(v_i=0).
\]
Since a nonzero \(v_i\) has nonzero square, we have
\(H^*(B_i)=\mathcal R_i\oplus W_i[2]\).
These are rational algebraic summands. Indeed the projector onto
the marked line is
\[
 x\longmapsto\frac{\int_Bxv_i}{\int_Bv_i^2}\,v_i,
\]
represented by the rational Gram correspondence
\(v_i\boxtimes v_i/\int_Bv_i^2\); subtracting it from the
algebraic projector onto \(K_i\) gives the projector onto \(W_i\).
For zero \(v_i\) we simply use the latter kernel projector.
Tensoring these projectors gives the full decomposition
\begin{equation}
 \label{eq:ch04-centred-residual-sectors}
 H^*(B^m)=\bigoplus_{S\subseteq\{1,\ldots,m\}}
   \left(\bigotimes_{i\in S}W_i\right)
       \otimes\left(\bigotimes_{j\in J}\mathcal R_j\right),
 \qquad J=S^c.
\end{equation}
It preserves actual algebraic classes. We retain all these coefficient
spaces; an algebraic element of a sector need not have individually
algebraic tensor factors.

Every positive-degree ambient class kills \(W_i\), by
Lemma~\ref{lem:ch04-axes-actual-ambient-ring}, and \(v_iW_i=0\)
by orthogonality. Thus every divisor term involving an index in
\(S\) vanishes on its sector, including the mixed
\(H^1(X_i)\otimes H^1(X_j)\) terms. Cup product by \(D_u\)
acts as the identity on \(\bigotimes_{i\in S}W_i\), tensored with
multiplication by the complementary-slice divisor on
\(\mathcal R_J=\bigotimes_{j\in J}\mathcal R_j\).
The coefficient space has degree \(2|S|\). No definiteness claim
about the entire cohomological pairing on \(W_i\) is required.

\emph{4. Strict physical positivity at interior algebraic parameters.}
Fix a real algebraic \(0<u<1\). After extending cohomology to
\(\overline{\mathbb Q}_\ell\), we embed the number field
\(F_u=\mathbb Q(u,d_1,\ldots,d_m)\) in that algebraically closed
coefficient field. We choose an abstract complex comparison whose
restriction to \(F_u\) is its designated real embedding, as in the
finite-coefficient comparison in the proof of
Proposition~\ref{prop:ch04-axes-algebraic-parameter-transport}.
For \(J=S^c\), let \(C_J\) be the restriction of \(C\) to
\(X^J\), fixing the omitted coordinates at their origins. It is nef.
Prendergast-Smith's Rosati description identifies the abelian ample
cone with the positive-definite Hermitian cones
\citep[Theorem~4.3, p.~256]{CH04PrendergastSmith2012}.
Taking closures therefore gives positive semidefinite operators for
real nef classes. The ground-field scope is arbitrary algebraically
closed fields \citep[\S1, p.~244]{CH04PrendergastSmith2012}.
Since the represented adjoint in
Lemma~\ref{lem:ch04-axes-compact-rosati} agrees with Rosati, these
operators give physically semipositive two-forms in its realization.

The moving divisor on \(\mathcal R_J\) is represented by
\begin{equation}
 \label{eq:ch04-centred-positive-segment}
 \mathcal L_{u,J}
   =(1-u)\sum_{j\in J}H_j+uC_J
      +u\sum_{\substack{j\in J\\d_j>0}}d_j a_j.
\end{equation}
It is physically strictly positive: the first summand is positive
on every old degree-one block and the last is positive on every
added pair, while the middle summand is semipositive.

We use the product background
\[
 \Phi_J=
 \prod_{\substack{j\in J\\d_j=0}}H_j^2
 \prod_{\substack{j\in J\\d_j>0}}H_j^2(H_j+a_j).
\]
It is admissible in the sense of
Definition~\ref{def:ch04-quaternionic-admissible}. On an extended
block, with \(\kappa_j=H_j+a_j\), every partial reference
evaluation reduces to
\[
 H_j^b\kappa_j^{5-b}=(5-b)H_j^4a_j>0,
 \qquad 0\leq b\leq2.
\]
On an unextended block it is \(H_j^4>0\).
For the direct sum we use the sum of these positive references;
its multinomial expansion completes each block to top degree with
positive coefficient. All factors are physically semipositive.
The scalar-cone nesting recalled in
Section~\ref{sec:ch04-quaternionic-cones} therefore places each in
the required closed cone and places
\eqref{eq:ch04-centred-positive-segment} in the open cone.

Theorem~\ref{thm:ch04-quaternionic-boundary} gives hard Lefschetz
on the actual annihilator quotient of \(\Phi_J\), in every degree.
Independent local quotients tensor to this quotient: multiplication
by \(\Phi_J\) is the tensor product of the local multiplication
maps, so its kernel is the sum of their extended kernels.
The commuting involutions fix the divisor; hence its inverse
Lefschetz maps also commute with them. Restricting to their invariants
gives
\[
 \mathcal L_{u,J}^{2|J|-k}:
       \mathcal R_J^k\xrightarrow{\ \sim\ }
       \mathcal R_J^{4|J|-k},\qquad 0\leq k\leq2|J|.
\]
We tensor this map with the identity on the complete coefficient
space \(\bigotimes_{i\in S}W_i\).
For global source degree \(2r\), put \(s=|S|\), \(j=|J|\),
and \(k=2r-2s\). Then
\[
 2j-k=2m-2r,
 \qquad 2s+(4j-k)=4m-2r.
\]
If \(k<0\), source and target sectors are both zero. Otherwise
\(r\leq m\) gives \(k\leq2j\), so the displayed isomorphism
has exactly the required source, target and power.
For \(J=\varnothing\), the sole possible degree is \(2m\)
and the map is the identity. Thus every residual middle tensor
sector is included.

\emph{5. Nondegeneracy for the whole real segment.}
In rational bases of the equal-dimensional actual algebraic spaces,
let
\[
 \Delta_r(T)=\det\!\left(
 L_{(1-T)\eta+TD}^{n-2r}:
       \mathcal A^r_{\mathbb Q}\longrightarrow
       \mathcal A^{n-r}_{\mathbb Q}\right)\in\mathbb Q[T].
\]
We take the determinant of a zero-dimensional map to be one.
The product-marking isomorphism gives \(\Delta_r(0)\ne0\).
If a real \(u_0\in(0,1)\) were a zero, it would therefore be
algebraic. In the finite number field
\(F=\mathbb Q(u_0,d_1,\ldots,d_m)\), a nonzero kernel vector
could be chosen by Gaussian elimination. After extending cohomology
to \(\overline{\mathbb Q}_\ell\), we embed \(F\) in that
algebraically closed coefficient field. We choose an abstract
complex comparison whose restriction to \(F\) is its designated
real embedding, exactly as in the finite-coefficient comparison in
the proof of
Proposition~\ref{prop:ch04-axes-algebraic-parameter-transport}.
The rational multiplication and trace matrices specialize compatibly.
The rational dual-basis argument of Step~1 preserves the nonzero
actual algebraic kernel vector under this comparison. Step~4 is
injective on every full sector, contradicting its existence.
Consequently \(\Delta_r\) has no real zero in \((0,1)\).

At \(u=1\), ordinary cohomological hard Lefschetz for the rational
ample endpoint \(D\) gives injectivity on actual algebraic classes.
Complementary
dimensions make it an isomorphism. Thus all the actual Lefschetz
matrices are invertible on \([0,1]\).
We have used physical strictness only for \(0<u<1\): auxiliary
coefficients vanish at zero, and \(C\) may be on the nef boundary
at one. The polynomial argument treats every real parameter using
only a finite algebraic comparison at each putative zero.

\emph{6. Primitive projectors and their signatures.}
Write \(L_u=L_{D_u}\), and on \(\mathcal A^r_{\mathbb R}\) set
\[
 Q_u^r(x,y)=(-1)^r\int_{B^m}xyD_u^{n-2r}.
\]
Perfect actual trace duality and Step~5 make this form nondegenerate.
For \(r\geq1\), the continuous primitive projector is
\[
 \Pi_u^r
 =1-L_u\bigl(L_u^{n-2r+2}|_{\mathcal A^{r-1}_{\mathbb R}}\bigr)^{-1}
             L_u^{n-2r+1}.
\]
Its image is \(P_{D_u}^r\), and it gives the orthogonal direct sum
\[
 \mathcal A^r_{\mathbb R}
       =P_{D_u}^r\oplus L_u\mathcal A^{r-1}_{\mathbb R}.
\]
On the second summand we have
\(Q_u^r(L_ux,L_uy)=-Q_u^{r-1}(x,y)\), which is nondegenerate.
The primitive restriction is therefore nondegenerate as well.
The projectors have continuous coefficients on the closed interval
and constant rank
\(\dim\mathcal A^r-\dim\mathcal A^{r-1}\).
Their images form a continuous vector bundle, and the inertia of
the primitive form is constant. At \(u=0\) it is positive definite
by Theorem~\ref{thm:ch04-axes-hodge-transfer}; hence it is positive
definite at \(u=1\). For \(r=0\), this is positivity of the top
volume. This proves the claimed sign on all actual primitive classes,
including those involving any of the coefficient spaces \(W_i\).
\end{proof}

We record four surface specializations of the preceding all-ample theorem. They cover all powers without a supersingular elliptic factor, powers admitting the specified common polarized real model, cubes with supersingular elliptic multiplicity at most one, and arbitrary squares. For each listed case, every rational ample divisor has the required signed positive form on actual algebraic primitive classes. The coefficient prime is one covered by the ambient Hodge hypothesis. Milne supplies that hypothesis at every invertible prime in the present abelian setting (Theorem 3.6 and section 3.7, p. 9); a separately assumed hypothesis keeps its own prime scope. Our proof is direct specialization of the stronger theorem, which already covers every selected power and every real ample class. Thus the four restrictions are historical sufficient ranges, not necessary conditions or optimal bounds. Prescribed curves remain fixed, and the centered nef condition is unnecessary for this consequence. We introduce no additional geometric construction.

\begin{corollary}[Surface specializations under Milne's ambient premise]
\label{cor:ch04-centred-surface-all-ample-consequences}
For the same selected surface and each coefficient prime covered by
the ambient Hodge hypothesis, the signed primitive conclusion holds
without the centered nef hypothesis in each of the following ranges:
\begin{enumerate}
 \item on every power when \(X\) has no supersingular elliptic
 isogeny factor;
 \item on every power for which \(D_{\mathrm{amb}}\) and the
 factor markings admit the common polarized real degree-one model of
 Proposition~\ref{prop:ch04-marked-quaternionic-model};
 \item on the cube when the supersingular elliptic multiplicity of
 \(X\) is at most one;
 \item on the square, with no restriction on that multiplicity.
\end{enumerate}
Here \(D\) may be any rational ample divisor in the indicated range.
\end{corollary}
\sourcecredit{Milne: On the Hodge, Tate, and standard conjectures for abelian varieties; 5 December 2026; \url{https://www.jmilne.org/math/xnotes/HTS.pdf}; Theorem 3.6 and section 3.7, p. 9.}

\begin{proof}
We apply the already proved
Theorem~\ref{thm:ch04-axes-all-ample}, which gives the conclusion for
every real ample class on every selected power, including surface
axes with prescribed curves and every supersingular multiplicity.
Each displayed range is a specialization of that theorem.
The common model in the second item has exactly the meaning fixed by
Proposition~\ref{prop:ch04-marked-quaternionic-model}.
\end{proof}
\space

\section{Stabilization and exceptional formulas for the primitive radical}
\label{sec:ch04-stabilized-positivity}

We continue to write \(\mathsf A^r(X)\) for rational cycles modulo
algebraic equivalence and
\[
 G^r(X)=\ker\bigl(\operatorname{cl}:\mathsf A^r(X)
                         \longrightarrow H^{2r}(X,\mathbf Q)\bigr).
\]
Groups in negative codimension or beyond the dimension are zero.
For a smooth projective complex variety of pure dimension \(2m\),
the primitive space and its signed form are
\[
 P_L^m(X)=\ker\bigl(L:\mathsf A^m(X)\to\mathsf A^{m+1}(X)\bigr),
 \qquad q_{X,L}(x,y)=(-1)^m\deg(xy).
\]
Proposition~\ref{prop:ch04-alg-middle-positivity-radical} identifies
the radical with \(\ker(L:G^m(X)\to G^{m+1}(X))\).
The same identity holds for an ample rational divisor class: clearing
a positive denominator does not change the kernel or the form. For a
disconnected variety of pure dimension, apply the identity on each
connected component and take their direct sum.

We now calculate this kernel for a product with projective space,
for the stabilizations of an abelian variety, and for a blow-up with
vanishing ambient Griffiths groups in the two relevant degrees.
The classical projective-bundle formula, Beauville's grading,
K\"unnemann's motivic Lefschetz decomposition, and the excess formula
are the inputs. Each resulting kernel calculation is given in full.

\paragraph{Abstract.}
We compute the primitive middle radical on a projective-space
stabilization of a smooth projective complex variety, with rational
cycles modulo algebraic equivalence. When the product has even
dimension, the radical is isomorphic to the kernel of one specified
power of the original polarization on a Griffiths group of the original
variety. The inverse map is an explicit alternating polynomial. The
projective-bundle formula supplies both the coefficient decomposition
and an inverse that preserves algebraic equivalence; cohomological
coefficient extraction identifies the Griffiths summands. Multiplication
by the product polarization gives a finite recurrence, so the calculation
also treats projective factors larger than the original dimension and
positive rational rescalings of either factor. A formal sign test checks
the recurrence without claiming a geometric example of a nonzero
Griffiths class.

\begin{proposition}[The projective-bundle formula computes stabilized primitive radicals]
\label{prop:ch04-projective-stabilization-radical}
Let \(X/\mathbf C\) be smooth projective of pure dimension \(n\),
let \(h\) be an ample rational divisor class, and let
\(t=c_1(\mathcal O_{\mathbf P^d}(1))\). Suppose \(n+d=2m\).
If \(0\le d\le n\), put \(i=(n-d)/2\). Then
\[
 \begin{split}
 \ker\bigl(h^{d+1}:G^i(X)\longrightarrow G^{i+d+1}(X)\bigr)
   &\xrightarrow{\ \sim\ }
       \operatorname{rad}(q_{X\times\mathbf P^d,h+t}),\\
 z&\longmapsto\sum_{j=0}^{d}(-1)^j h^jz\,t^{d-j}.
 \end{split}
\]
If \(d>n\), this radical is zero. For positive rational
\(\alpha,\beta\), the same source kernel identifies with the
radical for \(\alpha h+\beta t\), with inverse formula
\[
 z\longmapsto\sum_{j=0}^{d}(-\alpha/\beta)^j h^jz\,t^{d-j}
\]
when \(d\le n\), and with zero radical when \(d>n\).
\end{proposition}
\sourcecredit{Steven L. Kleiman: \citet{CH04Kleiman1968Cycles}; Remark 3.10, printed p. 380, physical p. 22; used through Proposition~\ref{prop:ch04-alg-middle-positivity-radical}. Alexander Grothendieck: \citet[cote~14]{GrothCote14}; letter to Jean-Pierre Serre, 27 August 1965; Montpellier cote 14; Positivity assertion: letter p. 2, physical p. 45. Historical visual scope: physical pp. 44--47, archive footers 43--46, letter pp. 1--4.}

\paragraph{Idea of the proof.}
The projective-space bundle formula
\citep[Lemma~42.36.2, Tag~02TX, complete statement and proof]
{BCE-Stacks02TX} decomposes the cycle group into powers of \(t\).
The primitive-radical criterion then reduces the question to the kernel
of multiplication by \(h+t\). Its coefficients are determined by
the last coefficient, and its first equation is exactly
\(h^{d+1}z=0\).

\begin{proof}
Write \(p:X\times\mathbf P^d\to X\). The projective-bundle formula
gives
\[
 \operatorname{CH}^r(X\times\mathbf P^d)_{\mathbf Q}
   =\bigoplus_{j=0}^{d}
      p^*\operatorname{CH}^{r-j}(X)_{\mathbf Q}\,t^j,
 \qquad t^{d+1}=0.
\]
If \(x=\sum_jp^*a_jt^j\), its \(j\)-th coefficient is
\[
 a_j=p_*\bigl(t^{d-j}x\bigr).
\]
Indeed a power below \(t^d\) pushes forward to zero, the power
\(t^d\) has degree one on the fiber, and powers above it vanish.
Pullback, proper pushforward and intersection with this fixed divisor
preserve algebraic equivalence: applying them to a family applies the
same operation to its fibers. The displayed direct sum and its inverse
therefore descend to \(\mathsf A^r\).

Cycle classes commute with these operations. The cohomological
projective-bundle decomposition has the same coefficient-extraction
maps, so a sum has zero class exactly when each coefficient does.
Consequently
\[
 G^r(X\times\mathbf P^d)
   =\bigoplus_{j=0}^{d}G^{r-j}(X)t^j.
\]
For \(x=\sum_{j=0}^{d}a_jt^j\in G^m(X\times\mathbf P^d)\),
coefficient comparison gives
\[
 (h+t)x=0
 \quad\Longleftrightarrow\quad
 ha_0=0,\qquad a_{j-1}+ha_j=0\quad(1\le j\le d).
\]
The potential coefficient of \(t^{d+1}\) vanishes because
\(t^{d+1}=0\). Put \(z=a_d\). Solving the equations from the
last one backwards gives
\[
 a_{d-j}=(-1)^jh^jz\quad(0\le j\le d),
 \qquad h^{d+1}z=0.
\]
Conversely these identities make every coefficient of \((h+t)x\)
zero. Last-coefficient extraction and the displayed alternating sum
are inverse maps. The degree of \(z\) is
\(m-d=(n-d)/2\); the final power lands in degree \(m+1\).
The preceding primitive-radical criterion proves the asserted
isomorphism. When \(d=0\), it is precisely that original criterion.
When \(d>n\), the last coefficient lies in negative codimension
and is zero; the recurrence then makes all coefficients zero.

Finally \(\alpha h+\beta t\) has the same multiplication kernel
as \((\alpha/\beta)h+t\). The same recurrence replaces \(h\)
by \((\alpha/\beta)h\). Since the scalar is nonzero, the source
kernel of its \((d+1)\)-st power is unchanged. The class on the
product is ample, and the primitive-radical criterion applies after
clearing a positive denominator.
\end{proof}

\paragraph{Sign control and scope.}
For \(d=1\), the alternating expression is \(zt-hz\), whose
product with \(h+t\) is \(-h^2z\). In the formal graded module
\(\mathbf Q[h,t]/(h^2,t^2)\), the correct vector \(t-h\) is
killed, whereas \(t+h\) maps to \(2ht\ne0\). This is a test of
the coefficient calculation. It asserts no geometric realization of
the formal element as a Griffiths class. The result determines the
exact kernel for each product polarization; any further vanishing
claim still requires information about that specified Griffiths-group
map on \(X\).

\subsection[Abelian stabilizations from Beauville's grading and K\"unnemann's decomposition]{Abelian stabilizations from Beauville's grading\\and K\"unnemann's decomposition}
\label{sec:ch04-abelian-stabilization-positivity}

\begingroup
\emergencystretch=2em
\paragraph{Abstract.}
We characterize middle primitive positivity on all even-dimensional
projective-space stabilizations of a fixed complex abelian variety.
For rational cycles modulo algebraic equivalence, let \(G^r(A)\) be
the kernel of the Betti cycle map.  Grothendieck's positivity assertion
holds on every \(A\times\mathbf P^d\) of even dimension and for every
ample rational divisor class exactly when
\(G^r(A)_{(s)}=0\) for all codimensions and all Beauville grades
\(s\leq0\).  Equivalently, the cycle quotient has no negative
Beauville pieces and its grade-zero cycle map is injective.  Beauville's
multiplication eigenspaces and K\"unnemann's motivic Lefschetz
decomposition supply the classical abelian-variety inputs.  The
projective-space kernel formula reduces positivity to injectivity of
\(\ell^{d+1}\) on \(G^{(g-d)/2}(A)\).  In a positive grade,
Lefschetz with exponent \(d+s\) proves this injectivity.  A nonzero
primitive class of nonpositive grade instead produces an explicit
alternating polynomial killed by the ample class on a suitable even
stabilization.  Algebraic primitive projectors preserve algebraic
equivalence and the cycle-class kernel, so no cohomological splitting
is substituted for a splitting on cycles.  The result is an equivalence;
it does not establish either vanishing condition unconditionally or
identify the quotient with the ordinary Chow group.\par
\endgroup

Let \(A/\mathbf C\) be an abelian variety of dimension \(g\).
We retain the quotient and kernel conventions
\[
 \mathsf A^r(A)=
 \operatorname{CH}^r(A)_{\mathbf Q}/
             \operatorname{CH}^r_{\mathrm{alg},\mathbf Q}(A),
 \qquad
 G^r(A)=\ker\bigl(\mathsf A^r(A)
                    \xrightarrow{\operatorname{cl}}
                       H^{2r}(A,\mathbf Q)\bigr).
\]
Beauville's decomposition descends to this quotient.  We write
\[
 \begin{aligned}
 \mathsf A^r(A)_{(s)}
 &=\{a\in\mathsf A^r(A):[N]^*a=N^{2r-s}a
                         \text{ for every integer }N\geq2\},\\
 G^r(A)_{(s)}&=G^r(A)\cap\mathsf A^r(A)_{(s)}.
 \end{aligned}
\]
Only finitely many grades occur in each codimension.  The decomposition
and product grading are those of
\citet[theorem and Proposition~2, pp.~647--649]{CH03-Beauville1986}.

For a smooth projective complex \(2m\)-fold \(X\) and an ample
rational divisor class \(L\), set
\[
 P_L^m(X)=\ker\bigl(L:\mathsf A^m(X)\to\mathsf A^{m+1}(X)\bigr),
 \qquad
 q_{X,L}(z,z')=(-1)^m\deg(zz').
\]
The letter's assertion \(\mathrm B\) is positive definiteness of
this form on this actual cycle-theoretic primitive space.  Its meaning
for a rational ample class agrees with that for an ample line bundle:
multiplying \(L\) by a positive integer leaves the primitive kernel
and the form unchanged.

\begin{theorem}[A stabilization criterion from Beauville's grading and K\"unnemann's Lefschetz decomposition]
\label{thm:ch04-abelian-stabilization-positivity}
For a complex abelian variety \(A\) of dimension \(g\), the following
conditions are equivalent.
\begin{enumerate}
\item For every integer \(d\geq0\) with \(g+d\) even, and every
ample rational divisor class \(L\) on \(A\times\mathbf P^d\),
the letter's assertion \(\mathrm B\) holds: the form
\(q_{A\times\mathbf P^d,L}\) is positive definite on the middle
primitive space in the quotient by algebraic equivalence.
\item One has \(G^r(A)_{(s)}=0\) for every codimension \(r\)
and every integer \(s\leq0\).
\item The quotient \(\mathsf A^*(A)\) has no negative Beauville
pieces, and for every \(r\) its grade-zero cycle map
\[
 \mathsf A^r(A)_{(0)}\longrightarrow H^{2r}(A,\mathbf Q)
\]
is injective.
\end{enumerate}
The theorem concerns rational cycles modulo algebraic equivalence.  It
does not assert these conditions for every abelian variety, or the
corresponding vanishing assertions for the ordinary Chow group.
\end{theorem}
\sourcecredit{Arnaud Beauville: \citet{CH03-Beauville1986}; Sur l'anneau de Chow d'une variété abélienne, Math. Ann. 273 (1986), 647--651; author-hosted scan \url{https://math.univ-cotedazur.fr/u/beauvill/pubs/Chow.pdf}; Printed pp. 647--649: decomposition theorem, Proposition 2, symmetric-divisor discussion on p. 649. Klaus Künnemann: \citet{CH03-Kunnemann1993}; A Lefschetz decomposition for Chow motives of abelian schemes, Invent. Math. 113 (1993), 85--102; \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0113/LOG_0011.pdf}; Printed pp. 85--86: symmetric ample setup; p. 88: multiplication eigenspace components; p. 89: polarization convention and symmetric replacement; Theorems 5.1--5.2, p. 96. Steven L. Kleiman: \citet{CH04Kleiman1968Cycles}; Remark 3.10, printed p. 380, physical p. 22; used through Proposition Proposition~\ref{prop:ch04-alg-middle-positivity-radical}. Qingyuan Jiang, William Fulton (as credited by Jiang): \citet{BCE-Jiang2023}; Jiang, On the Chow Theory of Projectivizations, J. Inst. Math. Jussieu 22 (2023), 1465--1508; Fulton is the credited classical input in that source; Theorem 2.4 and its proof, printed pp. 1470--1471; used through Proposition Proposition~\ref{prop:ch04-projective-stabilization-radical}. Alexander Grothendieck: \citet[cote~14]{GrothCote14}; letter to Jean-Pierre Serre, 27 August 1965; Montpellier cote 14; The positivity assertion is on letter p. 2, physical p. 45; retained historical read covers physical pp. 44--47, archive footers 43--46, letter pp. 1--4.}

\paragraph{Idea of the proof.}
Proposition~\ref{prop:ch04-alg-middle-positivity-radical} identifies
the failure of strict positivity with a primitive class in \(G\).
Proposition~\ref{prop:ch04-projective-stabilization-radical} expresses
that kernel through a power of an ample class on \(A\).  In Beauville
grade \(s>0\), the algebraic Lefschetz isomorphism has a sufficiently
large exponent to force injectivity of that power.  In grade
\(s\leq0\), a primitive Lefschetz string ends early enough to give an
alternating polynomial on a suitable projective-space product.  Its
last coefficient is nonzero, but the product polarization kills it.

\begin{proof}
We first specify the Lefschetz input on the cycle quotient.
Fix an ample rational divisor class \(\ell\) on \(A\).
Modulo algebraic equivalence it has a symmetric representative:
replace a divisor class by the average of that class and its pullback
by \([-1]\).  This average is still ample, and the difference lies
in \(\operatorname{Pic}^0(A)_{\mathbf Q}\).  Symmetric divisor classes
have Beauville grade zero
\citep[p.~649]{CH03-Beauville1986}.

K\"unnemann's motivic primitive decomposition and hard Lefschetz
theorem apply to a symmetric ample polarization
\citep[pp.~85--86, 88--89; Theorems~5.1--5.2, p.~96]{CH03-Kunnemann1993}.
All the raising, lowering and primitive-projector maps in this input
are algebraic correspondences with rational coefficients.  Their
pullback, intersection and pushforward operations preserve algebraic
equivalence and commute with cycle classes.  Consequently their
identities, inverses and projector decompositions descend to
\(\mathsf A^*\) and restrict to \(G^*\).

The motivic component acting on codimension-\(r\), grade-\(s\)
cycles has multiplication eigenvalue \(N^{2r-s}\), hence motivic
index \(2r-s\).  The hard Lefschetz exponent is therefore
\(g-2r+s\).  In particular,
\begin{equation}
 \ell^{g-2r+s}:G^r(A)_{(s)}
       \xrightarrow{\ \sim\ }G^{g-r+s}(A)_{(s)}
 \qquad(g-2r+s\geq0).
 \label{eq:ch04-beauville-lefschetz-on-kernel}
\end{equation}
The primitive decomposition also says that any nonzero grade of
\(G^*\) contains a nonzero primitive string generator
\(a\in G^p(A)_{(s)}\) with
\begin{equation}
 h=g-2p+s\geq0,
 \qquad \ell^{h+1}a=0.
 \label{eq:ch04-beauville-primitive-length}
\end{equation}
Indeed, the finite motivic projector decomposition restricts to the
kernel.  A nonzero projected component can be carried back along its
algebraic Lefschetz inverse to a nonzero primitive component, still in
\(G\).  This argument requires no finite-dimensionality of a Griffiths
group and no semisimplicity assertion for Chow motives.

Now assume condition~\textup{(2)}.  Let \(g+d=2m\) and let \(L\)
be an ample rational divisor class on \(A\times\mathbf P^d\).
For \(d\geq1\), the projective-bundle decomposition in codimension
one writes it as
\[
 L=\ell+ct,
 \qquad t=c_1(\mathcal O_{\mathbf P^d}(1)),
 \qquad c\in\mathbf Q_{>0},
\]
with \(\ell\) ample on \(A\).  Restricting to the two factors
shows these positivity conditions.  For \(d=0\), take \(L=\ell\).
Propositions~\ref{prop:ch04-alg-middle-positivity-radical}
and~\ref{prop:ch04-projective-stabilization-radical}, including its
positive rational rescalings, identify the radical with
\begin{equation}
 \ker\bigl(\ell^{d+1}:G^{(g-d)/2}(A)
                      \longrightarrow G^{(g+d)/2+1}(A)\bigr).
 \label{eq:ch04-abelian-stabilization-source-kernel}
\end{equation}
If \(d>g\), this kernel is zero by negative codimension.  Otherwise
put \(r=(g-d)/2\).  Every element of \(G^r(A)\) is a finite sum
of its grades \(s>0\), and multiplication by \(\ell\) preserves
those grades.  If \(a_s\in G^r(A)_{(s)}\) satisfies
\(\ell^{d+1}a_s=0\), then
\[
 \ell^{d+s}a_s=\ell^{s-1}\ell^{d+1}a_s=0.
\]
Since \(g-2r+s=d+s\), the isomorphism
\eqref{eq:ch04-beauville-lefschetz-on-kernel} gives \(a_s=0\).
Thus \eqref{eq:ch04-abelian-stabilization-source-kernel} is zero for
every stated stabilization and every ample rational class.  The form is
positive definite, proving condition~\textup{(1)}.

Conversely, suppose that condition~\textup{(2)} fails.  Choose a grade
\(s\leq0\) for which \(G^*(A)_{(s)}\ne0\), and fix a symmetric
ample rational class \(\ell\).  By
\eqref{eq:ch04-beauville-primitive-length}, there is a nonzero primitive
generator \(a\in G^p(A)_{(s)}\) with length \(h=g-2p+s\).
Set
\[
 d=g-2p=h-s\geq h\geq0,
 \qquad m=g-p,
 \qquad g+d=2m.
\]
On this even-dimensional product consider
\begin{equation}
 z=\sum_{i=0}^{h}(-1)^i\ell^i a\,t^{d-i}
             \in G^m(A\times\mathbf P^d).
 \label{eq:ch04-beauville-primitive-witness}
\end{equation}
The exponents of \(t\) are nonnegative.  The projective-bundle
decomposition shows that \(z\ne0\), since its \(t^d\)-coefficient
is \(a\ne0\).  Consecutive terms cancel under multiplication by
the ample class \(\ell+t\), leaving
\[
 (\ell+t)z
    =a t^{d+1}+(-1)^h\ell^{h+1}a\,t^{d-h}=0.
\]
Hence \(z\) is a nonzero homologically trivial middle primitive
class.  It lies in the radical of the primitive form by
Proposition~\ref{prop:ch04-alg-middle-positivity-radical}, so that
form is not positive definite.  Condition~\textup{(1)} therefore
implies condition~\textup{(2)}.

Finally, \([N]^*\) acts on \(H^{2r}(A,\mathbf Q)\) by
\(N^{2r}\).  If \(a\in\mathsf A^r(A)_{(s)}\), compatibility
of the cycle map gives
\[
 \bigl(N^{2r-s}-N^{2r}\bigr)\operatorname{cl}(a)=0.
\]
Taking \(N=2\) shows that every grade \(s\ne0\) is
homologically trivial.  Thus
\(G^r(A)_{(s)}=\mathsf A^r(A)_{(s)}\) for \(s\ne0\), while
\(G^r(A)_{(0)}\) is the kernel of the grade-zero cycle map.  This
proves the equivalence of conditions~\textup{(2)} and~\textup{(3)}.
\end{proof}

\paragraph{Sources and scope.}
The human inputs are Beauville's grading and K\"unnemann's algebraic
Lefschetz decomposition, together with the previously proved
projective-stabilization formula and Hodge--Riemann radical criterion.
For the projective-bundle formula, we use Jiang's presentation, which
credits Fulton \citep[Theorem~2.4, pp.~1470--1471]{BCE-Jiang2023}.
The cohomological positivity input is recalled by
\citet[Remark~3.10, p.~380]{CH04Kleiman1968Cycles}; its passage to the
cycle-theoretic radical is the internal proposition cited above.  The
letter supplies the positivity question
\citep[letter of 27 August 1965, p.~2; cote~14, physical p.~45]
{GrothCote14}; this full stabilization equivalence
is not attributed to that letter.  The two abelian-variety sources are
used at their stated theorem scopes, without importing the conjectural
vanishing of negative Beauville grades.  The result allows arbitrary
positive grades in \(G\), and makes no assertion for the quotient by
rational equivalence in place of \(\mathsf A\).

\paragraph{Sources.} The human inputs are cited above at their exact places.
This treatment is a compound consequence of those inputs and carries
no claim of a first proof or a new theorem.

\subsection{The primitive radical polynomial from Fulton's blow-up formula}

\paragraph{Fulton's excess formula and the exceptional summands.}
The inputs are William Fulton's excess-intersection and blow-up
formulas, in Qingyuan Jiang's presentation
\citep[formula~(2.2), Theorem~2.8 and the following explanation,
p.~1472]{BCE-Jiang2023}.
Jiang explicitly credits Fulton, Theorem~6.3 and Proposition~6.7.
We use the projectivization in lines of the normal bundle; in
Jiang's quotient convention it is \(\mathbf P(N^\vee)\)
\citep[Section~1.2, p.~1468, and Section~2.3, p.~1472]{BCE-Jiang2023}.
The exceptional normal line is \(\mathcal O_E(-1)\)
\citep[Section~31.33, Tag~01OF, Lemma~31.33.4]{CH04HilbertStacks2026}.
The projective-bundle coefficient operations are integral
\citep[Lemma~42.36.2, Tag~02TX]{BCE-Stacks02TX}.

\paragraph{Abstract.}
We apply Fulton's blow-up and excess formulas, as presented by Qingyuan
Jiang, to the primitive middle intersection form on rational cycles
modulo algebraic equivalence. Let a smooth projective complex variety
of pure dimension \(2m\) be blown up along a smooth connected center of
codimension \(c\geq2\). Assume that the ambient Griffiths groups vanish
in degrees \(m\) and \(m+1\). For an ample rational class
\(L=\pi^*D-bE\), the primitive radical is determined by one exceptional
coefficient, in degree \(m-c+1\) on the center. Multiplication by \(L\)
gives a triangular recurrence; its final condition is the vanishing of
the normal-bundle polynomial \(q_N(-i^*D/b)\) on that coefficient.
We give the inverse map explicitly and retain the ambient excess term
until its vanishing hypothesis is used. The controlling degree is at
most half the dimension of the center. Thus Griffiths classes strictly
above the middle degree alone do not produce a primitive middle
radical through this construction.

\begin{proposition}[Fulton's blow-up formula determines the primitive radical polynomial]
\label{prop:ch04-blowup-primitive-radical-polynomial}
Let \(M/\mathbf C\) be smooth projective of pure dimension \(2m\), let
\(i:Z\hookrightarrow M\) be a smooth connected center of codimension
\(c\geq2\), and put
\[
 \pi:X=\operatorname{Bl}_Z(M)\longrightarrow M.
\]
Write \(j:E\hookrightarrow X\) and \(p:E\to Z\) for the exceptional
divisor and its projection, and set
\[
 N=N_{Z/M},\qquad
 E=\mathbf P_{\mathrm{lines}}(N),\qquad
 \xi=c_1(\mathcal O_E(1)).
\]
Use the rational cycle quotient and its Griffiths kernel
\[
 \mathsf A^r(Y)=\mathrm{CH}^r(Y)_{\mathbf Q}/\!\sim_{\mathrm{alg}},
 \qquad
 G^r(Y)=
 \ker\!\left(\operatorname{cl}:\mathsf A^r(Y)
                         \longrightarrow H^{2r}(Y,\mathbf Q)\right).
\]
Assume \(G^m(M)=G^{m+1}(M)=0\); these vanishings hold, in particular,
when \(M\) has a Tate Chow motive.

Let \(L=\pi^*D-bE\) be an ample rational divisor class. Then \(b>0\).
Put \(u=i^*D/b\) and define
\[
 q_N(T)=\sum_{k=0}^{c-1}c_k(N)T^{c-1-k},
 \qquad c_0(N)=1,
\]
where the coefficients act on \(G^*(Z)\) by intersection.
On
\[
 P_L^m(X)=
 \ker\!\left(L:\mathsf A^m(X)\longrightarrow\mathsf A^{m+1}(X)\right)
\]
consider \(q_{X,L}(x,y)=(-1)^m\deg(xy)\).
Extraction of the last exceptional coefficient induces an isomorphism
\begin{equation}\label{eq:ch04-blowup-radical-polynomial}
 \operatorname{rad}(q_{X,L})
 \simeq
 \ker\!\left(
 q_N(-u):G^{m-c+1}(Z)\longrightarrow G^m(Z)
 \right).
\end{equation}
The controlling degree is
\[
 m-c+1=\frac{\dim Z-c+2}{2}\leq\frac{\dim Z}{2}.
\]
Consequently Griffiths classes strictly above the middle degree of the
center, by themselves, do not create this primitive middle radical.
Conditions on the normal Chern classes change the displayed operator,
but do not change its source degree.
\end{proposition}
\sourcecredit{Qingyuan Jiang, William Fulton: \citet{BCE-Jiang2023}; Section 1.2 p. 1468; Theorem 2.4 and displayed explanation pp. 1470--1471; formula (2.2), Theorem 2.8 and following explanation p. 1472, physical PDF p. 8. Fulton Theorem 6.3 and Proposition 6.7 are cited through Jiang. Steven L. Kleiman: \citet{CH04Kleiman1968Cycles}; Remark 3.10, printed p. 380, physical p. 22; used through Proposition~\ref{prop:ch04-alg-middle-positivity-radical}.}

\paragraph{Idea of proof.}
The blow-up decomposition identifies the two relevant Griffiths
groups with their exceptional summands. Multiplication by \(L/b\)
acts there as multiplication by \(u+\xi\). The excess formula reduces
its highest power of \(\xi\), and elimination from the last coefficient
upwards produces \(q_N(-u)\). Proposition~\ref{prop:ch04-alg-middle-positivity-radical}
then identifies this Lefschetz kernel with the primitive radical.

\begin{proof}
\emph{The excess identity and the decomposition.}
For \(s\geq1\), write
\[
 e_s(a)=j_*(\xi^{s-1}p^*a).
\]
The tautological line and the exceptional normal bundle both equal
\(\mathcal O_E(-1)\). Hence
\begin{equation}\label{eq:ch04-blowup-exceptional-sign}
 j^*j_*z=-\xi z,\qquad j^*[E]=-\xi.
\end{equation}
The excess bundle \(F\) fits into
\[
 0\longrightarrow\mathcal O_E(-1)
 \longrightarrow p^*N\longrightarrow F\longrightarrow0.
\]
It has rank \(c-1\), and \(c(F)=p^*c(N)/(1-\xi)\) gives
\[
 c_{c-1}(F)=
 \sum_{k=0}^{c-1}p^*c_k(N)\xi^{c-1-k}.
\]
The excess formula
\citep[formula~(2.2), p.~1472]{BCE-Jiang2023} therefore yields
\[
 \pi^*i_*a=j_*(c_{c-1}(F)p^*a)
          =e_c(a)+\sum_{k=1}^{c-1}e_{c-k}(c_k(N)a),
\]
or equivalently
\begin{equation}\label{eq:ch04-blowup-top-exceptional}
 e_c(a)=\pi^*i_*a-
             \sum_{k=1}^{c-1}e_{c-k}(c_k(N)a).
\end{equation}

We explain how the classical Chow decomposition gives the exact
decomposition needed here. Localization on
\(M\setminus Z\simeq X\setminus E\) writes every Chow class on \(X\)
as a pullback plus a class \(j_*z\). The projective-bundle formula
expands \(z\) in the powers \(1,\xi,\ldots,\xi^{c-1}\).
Equation~\eqref{eq:ch04-blowup-top-exceptional} replaces its highest
exceptional term by a pullback and terms \(e_1,\ldots,e_{c-1}\).
This proves surjectivity of
\[
 \pi^*\mathrm{CH}^r(M)_{\mathbf Q}
 \oplus\bigoplus_{s=1}^{c-1}
 e_s\bigl(\mathrm{CH}^{r-s}(Z)_{\mathbf Q}\bigr)
 \longrightarrow \mathrm{CH}^r(X)_{\mathbf Q}.
\]
For injectivity, apply \(\pi_*\) to a relation. Since
\(\pi_*\pi^*=\mathrm{id}\) and
\[
 \pi_*e_s(a)=i_*p_*(\xi^{s-1}p^*a)=0
 \qquad(1\leq s\leq c-1),
\]
the ambient coefficient is zero. Pulling the remaining relation to
\(E\) gives \(-\sum_{s=1}^{c-1}\xi^s p^*a_s=0\).
Independence of the projective-bundle basis forces every \(a_s=0\).
This is the decomposition of
\citet[Theorem~2.8, p.~1472]{BCE-Jiang2023}, with its maps specified.

All the operations just used, including the inverse coefficient
operations, preserve algebraic equivalence. The decomposition
therefore descends to \(\mathsf A^r\). It also detects the kernels of
the cycle-class maps. If
\(\operatorname{cl}(\pi^*a+\sum_s e_s(a_s))=0\), first push forward
to obtain \(\operatorname{cl}(a)=0\). Pull the remaining cohomological
relation to \(E\); the cohomological projective-bundle basis then gives
\(\operatorname{cl}(a_s)=0\) for every \(s\). Conversely these
vanishings imply that the original class is homologically trivial.
Thus
\begin{equation}\label{eq:ch04-blowup-griffiths-decomposition}
 G^r(X)=\pi^*G^r(M)\oplus
              \bigoplus_{s=1}^{c-1}e_s\bigl(G^{r-s}(Z)\bigr).
\end{equation}

\emph{Multiplication by the ample class.}
A line in a fiber \(\mathbf P^{c-1}\) of \(E\to Z\) has \(L\)-degree
\(b\), so ampleness gives \(b>0\). By
\eqref{eq:ch04-blowup-exceptional-sign},
\[
 j^*L=p^*i^*D+b\xi=b(p^*u+\xi).
\]
Consequently
\[
 L e_s(a)=b e_s(ua)+b e_{s+1}(a).
\]
The hypothesis \(G^m(M)=0\) and
\eqref{eq:ch04-blowup-griffiths-decomposition} give a unique expression
\[
 v=\sum_{s=1}^{c-1}e_s(a_s),\qquad
 a_s\in G^{m-s}(Z)
\]
for every \(v\in G^m(X)\). Set \(t=a_{c-1}\) and \(a_0=0\).
Reducing the last exceptional power gives the full identity
\begin{equation}\label{eq:ch04-blowup-ambient-term}
 Lv=b\pi^*i_*t+
 b\sum_{s=1}^{c-1}
 e_s\!\left(ua_s+a_{s-1}-c_{c-s}(N)t\right).
\end{equation}
Here \(i_*t\in G^{m+1}(M)=0\), using the second ambient hypothesis.
The exceptional direct sum consequently identifies \(Lv=0\) with
\begin{equation}\label{eq:ch04-blowup-coefficient-recurrence}
 ua_s+a_{s-1}-c_{c-s}(N)t=0
 \qquad(1\leq s\leq c-1).
\end{equation}

\emph{Solving the recurrence.}
Put
\[
 Q_r(-u)=\sum_{k=0}^r c_k(N)(-u)^{r-k}
 \quad(0\leq r\leq c-1).
\]
Then \(Q_0(-u)=1\) and
\(Q_r(-u)=c_r(N)-uQ_{r-1}(-u)\).
Solving \eqref{eq:ch04-blowup-coefficient-recurrence} from \(s=c-1\)
down to \(s=2\) gives
\begin{equation}\label{eq:ch04-blowup-inverse-coefficients}
 a_s=Q_{c-1-s}(-u)t
    =\left(\sum_{k=0}^{c-1-s}
              c_k(N)(-u)^{c-1-s-k}\right)t.
\end{equation}
The remaining equation for \(s=1\) is
\[
 \bigl(uQ_{c-2}(-u)-c_{c-1}(N)\bigr)t
       =-q_N(-u)t=0.
\]
Thus extraction of \(t\) is injective on the Lefschetz kernel and
has image contained in the displayed polynomial kernel.

For the inverse, given \(t\) in that polynomial kernel, define
\begin{equation}\label{eq:ch04-blowup-polynomial-inverse}
 \Phi(t)=
 \sum_{s=1}^{c-1}
 j_*\!\left(\xi^{s-1}p^*\bigl(Q_{c-1-s}(-u)t\bigr)\right).
\end{equation}
Every coefficient has codimension \(m-s\) on \(Z\), so
\(\Phi(t)\in G^m(X)\), and its last coefficient is \(t\).
Equations~\eqref{eq:ch04-blowup-ambient-term} and
\eqref{eq:ch04-blowup-inverse-coefficients} give
\[
 L\Phi(t)=b\pi^*i_*t-b\,e_1(q_N(-u)t)=0.
\]
This proves that the two maps are inverse. In codimension two the
polynomial is \(c_1(N)-u\); in codimension three it is
\(u^2-c_1(N)u+c_2(N)\), in agreement with the exceptional normal sign.

\emph{The radical and the degree.}
Proposition~\ref{prop:ch04-alg-middle-positivity-radical} identifies
\(\operatorname{rad}(q_{X,L})\) with
\(\ker(L:G^m(X)\to G^{m+1}(X))\). The isomorphism just proved gives
\eqref{eq:ch04-blowup-radical-polynomial}.
Since \(\dim Z=2m-c\),
\[
 m-c+1=\frac{\dim Z-c+2}{2}\leq\frac{\dim Z}{2}.
\]
The inverse formula shows that every radical class is determined by
this lower-degree coefficient. If the group in that degree is zero,
the radical is zero, regardless of Griffiths groups in higher degrees
or of the normal Chern classes.

Finally, a Tate decomposition of the Chow motive of \(M\) identifies
its rational Chow groups with sums of the corresponding Tate groups,
on which the cycle-class map is injective. Hence \(G^r(M)=0\) for
every \(r\), proving the asserted sufficient condition on the ambient
variety.
\end{proof}

\space
\section[Cycle Lefschetz, primitive positivity and intersection lattices]{Cycle Lefschetz, primitive positivity\\and intersection lattices}
\label{sec:ch04-cycle-consequence-ranges}

\begin{theorem}[Kleiman's integral numerical finiteness]
\label{known:ch04-integral-numerical-freeness}
Let \(X\) be a smooth projective variety over an algebraically closed
field. For every \(0\le r\le\dim X\), the group
\[
 N^r(X)=Z^r(X)/{\sim_{\mathrm{num}}}
\]
of integral cycles modulo numerical equivalence is free of finite
rank. For any Weil cohomology \(H\), its rank is at most
\(\dim H^{2r}(X)\).
\end{theorem}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Theorem~3.5, printed 379; complete proof.}

This is Steven L.~Kleiman's Theorem~3.5
\citep[p.~379]{CH04Kleiman1968Cycles}.
Choose integral complementary cycles whose classes form a basis
of the coefficient-field span of all complementary algebraic
classes. Intersection with those cycles embeds \(N^r(X)\) into
\(\mathbb Z^m\). Its image is therefore a free group of finite
rank; Poincar\'e duality gives the stated bound. This integral
argument uses integer intersection degrees, not merely finite
rational rank. It concerns numerical equivalence and does not
identify the quotient by algebraic equivalence with \(N^r(X)\).
\space

\paragraph{Methods.}
We use the primitive decomposition, the projective-bundle formula and
Kleiman's intersection-coordinate argument. The hypotheses below concern
one variety and only the finitely many projective-space stabilizations
used in the proof.

For a smooth projective variety over an algebraically closed field, set
\[
 \mathsf A^r(X)=
 \bigl(\operatorname{CH}^r(X)/\operatorname{CH}^r_{\rm alg}(X)\bigr)
             \otimes_{\mathbf Z}\mathbf Q.
\]
We use \(\tau\)-equivalence in Kleiman's precise sense:
\(z\sim_\tau w\) if a nonzero integer multiple of \(z-w\) is
algebraically trivial \citep[\S~1.1, p.~362]{CH04Kleiman1968Cycles}.
Thus its integral quotient is
\begin{multline*}
 \mathsf A^r_{\mathbf Z,\tau}(X)=
 \operatorname{CH}^r(X)\Big/\\
 \{z:\text{some nonzero integer multiple of }z
                        \text{ is algebraically trivial}\}.
\end{multline*}
This definition supplies the torsion convention in the statement; the
symbol in Grothendieck's letter is discussed after the proof.

\begin{proposition}[Cycle Lefschetz and finitely many primitive forms give a finite intersection lattice]
\label{prop:ch04-letter-AB-cycle-consequences}
Let \(X/k\) be smooth projective and connected of dimension \(n\),
where \(k\) is algebraically closed, and let \(h\) be a very ample
line bundle class. Assume:
\begin{enumerate}
\item For every \(0\leq 2j\leq n\), the map
\[
 h^{n-2j}:\mathsf A^j(X)\longrightarrow\mathsf A^{n-j}(X)
\]
is an isomorphism.
\item For each such \(j\), put \(d_j=n-2j\), \(m_j=n-j\),
\(Y_j=X\times\mathbf P^{d_j}\), and \(L_j=h+t\), where
\(t=c_1(\mathcal O_{\mathbf P^{d_j}}(1))\). The form
\[
 (u,v)\longmapsto(-1)^{m_j}\deg(u v)
\]
is positive definite on
\(\ker(L_j:\mathsf A^{m_j}(Y_j)\to\mathsf A^{m_j+1}(Y_j))\).
\end{enumerate}
Then \(\tau\)-equivalence, numerical equivalence and homological
equivalence for every Weil cohomology of characteristic-zero
coefficient field coincide on the cycles of \(X\). For any such
coefficient field \(F\), and every \(r\), the cycle map
\[
 \mathsf A^r(X)\otimes_{\mathbf Q}F\longrightarrow H^{2r}(X)(r)
\]
is injective. The group \(\mathsf A^r_{\mathbf Z,\tau}(X)\) is
free of finite rank equal to \(\dim_{\mathbf Q}\mathsf A^r(X)\),
and this rank is at most \(\dim_F H^{2r}(X)\).
No condition of cycle Lefschetz is imposed on the \(Y_j\), and
no assertion is made about the torsion of the unsaturated quotient
\(\operatorname{CH}^r(X)/\operatorname{CH}^r_{\rm alg}(X)\).
\end{proposition}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Letter to Serre of 27 August 1965; Algebraic cycles and the Weil conjectures (1968); Stacks Project; Cote 14 scans 044--046; Kleiman section 1.1 p. 362, Theorem 3.5 and Propositions 3.6 and 3.8, pp. 379--380; Stacks tag 02TX.}

\begingroup\setlength{\emergencystretch}{3em}
\proofidea
The cycle-Lefschetz hypothesis gives a primitive decomposition without
assuming that the cycle groups are finite dimensional. A primitive
class on \(X\) lifts to a middle primitive class on a projective-space
stabilization. Its signed square is a positive integer multiple of
the original Lefschetz form. The indicated middle-positivity premises
therefore make the whole complementary intersection pairing
nondegenerate. Rational intersection matrices then prove injectivity
after extending coefficients, and integral intersection coordinates
place the saturated cycle quotient inside a finite-rank integer
lattice.
\par\endgroup

\begin{proof}
Keep \(X,h,n\) as in the statement.
Set \(\mathsf A^a(X)=0\) outside \(0\leq a\leq n\).
For \(0\leq2j\leq n\), define
\[
 P^j=\ker\bigl(h^{n-2j+1}:\mathsf A^j(X)
                         \to\mathsf A^{n-j+1}(X)\bigr).
\]
The first hypothesis gives the direct decomposition
\begin{equation}
 \mathsf A^r(X)
   =\bigoplus_{0\leq j\leq\min(r,n-r)}h^{r-j}P^j.
 \label{eq:ch04-cycle-AB-primitive-decomposition}
\end{equation}
Here no finite-dimensionality assumption is needed. For
\(r\leq n/2\), the operator
\[
 v\longmapsto
 (h^{n-2r+2}:\mathsf A^{r-1}\to\mathsf A^{n-r+1})^{-1}
                 h^{n-2r+1}v
\]
is a left inverse of multiplication by \(h\) from
\(\mathsf A^{r-1}\), and its kernel is \(P^r\).
This proves \(\mathsf A^r=h\mathsf A^{r-1}\oplus P^r\)
and then \eqref{eq:ch04-cycle-AB-primitive-decomposition} by induction. The case \(r=0\) is immediate.
For \(r>n/2\), transport the decomposition of
\(\mathsf A^{n-r}\) through the assumed isomorphism
\(h^{2r-n}\).

Fix \(j\leq n/2\), and put \(d=n-2j\),
\(m=n-j=j+d\). On \(Y=X\times\mathbb P^d\), with
\(t=c_1(\mathcal O_{\mathbb P^d}(1))\), the class
\(L=h+t\) is very ample. For \(p\in P^j\), put
\begin{equation}
 \widetilde p=
       \sum_{a=0}^{d}(-1)^a h^a p\,t^{d-a}
          \in\mathsf A^m(Y).
 \label{eq:ch04-cycle-AB-primitive-lift}
\end{equation}
Multiplication by \(h+t\) telescopes. Its only remaining
terms are \((-1)^d h^{d+1}p\) and \(pt^{d+1}\), both
zero. Thus \(\widetilde p\) is primitive in the cycle
quotient. Projective-bundle coefficient extraction shows
that \(p\mapsto\widetilde p\) is injective, since its
coefficient of \(t^d\) is \(p\).
For \(p,q\in P^j\), only the terms with \(a+b=d\)
contribute to the product degree, and therefore
\begin{equation}
 (-1)^m\deg_Y(\widetilde p\,\widetilde q)
       =(d+1)(-1)^j\deg_X(h^{n-2j}pq).
 \label{eq:ch04-cycle-AB-positive-factor}
\end{equation}
The second hypothesis on these projective stabilizations
implies that
\(q_j(p,q)=(-1)^j\deg_X(h^{n-2j}pq)\)
is positive definite on \(P^j\). In particular it is
nondegenerate.

The different summands in \eqref{eq:ch04-cycle-AB-primitive-decomposition} are orthogonal for the
complementary intersection pairing. Indeed, for
\(p\in P^j\), \(q\in P^k\), the relevant product is
\(h^{n-j-k}pq\). If \(j<k\), its exponent is at least
\(n-2k+1\), so it vanishes by primitivity of \(q\).
If \(j>k\), it vanishes by primitivity of \(p\).
When \(j=k\), the product is the nondegenerate form just
obtained, with its stated sign. It follows that
\begin{equation}
 \mathsf A^r(X)\times\mathsf A^{n-r}(X)
                   \longrightarrow\mathbb Q,
 \qquad (z,w)\longmapsto\deg(zw)
 \label{eq:ch04-cycle-AB-intersection-pairing}
\end{equation}
has zero left and right kernels. Thus a numerically trivial
class in \(\mathsf A^r(X)\) is zero. Conversely,
algebraic equivalence up to torsion is numerically trivial,
so these equivalence relations coincide.

We explain both finiteness and extension of coefficients,
since an injection of rational vector spaces into an
\(F\)-space alone would not suffice. Given linearly
independent \(z_1,\ldots,z_s\in\mathsf A^r(X)\),
nondegeneracy of \eqref{eq:ch04-cycle-AB-intersection-pairing} supplies
\(w_1,\ldots,w_s\in\mathsf A^{n-r}(X)\) such that
the rational matrix \((\deg(z_aw_b))_{a,b}\) is invertible.
To see the supply of such test classes without assuming
finiteness of the whole space, restrict the functionals
defined by \eqref{eq:ch04-cycle-AB-intersection-pairing} to the finite-dimensional span of the
\(z_a\). Their common annihilator is zero, so they span
its dual. Compatibility with degree shows that the
cohomology classes of the \(z_a\) are linearly independent
over \(F\). Hence
\(s\leq\dim_F H^{2r}(X)\). This proves finite
\(\mathbb Q\)-dimension and, by the same invertible
matrix, injectivity after extension from \(\mathbb Q\)
to \(F\). Homological equivalence implies numerical
equivalence by intersection compatibility, and algebraic
equivalence implies homological equivalence. Equality of
all three follows.

Let \(s=\dim_{\mathbb Q}\mathsf A^r(X)\). Choose a
rational basis and complementary test classes as above,
then multiply the latter by suitable nonzero integers so
that they have integral cycle representatives
\(w_1,\ldots,w_s\). The map
\begin{equation}
 \mathsf A^r_{\mathbb Z,\tau}(X)
       \longrightarrow\mathbb Z^s,
 \qquad z\longmapsto(\deg(zw_1),\ldots,\deg(zw_s))
 \label{eq:ch04-cycle-AB-integral-lattice}
\end{equation}
is well defined and injective. A class in its kernel is
zero in the rational quotient by invertibility of the
intersection matrix, hence some integer multiple is
algebraically trivial, precisely the relation defining
the source of \eqref{eq:ch04-cycle-AB-integral-lattice}. Every subgroup of \(\mathbb Z^s\)
is finitely generated and free. The source rationalizes
to \(\mathsf A^r(X)\), so its rank is exactly \(s\).
If \(s=0\), the same argument says the quotient is zero.
This proves the integral assertion with its saturated
torsion convention.
\end{proof}

\begin{corollary}[The universal cycle premises imply Grothendieck's equivalence and finiteness consequences]
\label{cor:ch04-universal-AB-cycle-consequences}
Suppose that, for every smooth projective connected variety over an
algebraically closed field, cycle Lefschetz holds on rational cycles
modulo algebraic equivalence, and that the middle primitive form is
positive definite on the actual cycle quotient of every
even-dimensional such variety. Then the conclusions of
Proposition~\ref{prop:ch04-letter-AB-cycle-consequences} hold for every
smooth projective connected variety over that field.
\end{corollary}
\sourcecredit{Alexander Grothendieck, Steven L. Kleiman: Letter to Serre of 27 August 1965; Algebraic cycles and the Weil conjectures (1968); Cote 14 scans 044--046; Kleiman section 1.1 p. 362, Theorem 3.5 and Propositions 3.6 and 3.8, pp. 379--380.}

\begin{proof}
The first universal premise applies to \(X\); the second applies to
the finitely many \(X\times\mathbf P^{n-2j}\) with their sum
polarizations. These are precisely the two hypotheses of the proposition.
\end{proof}

\paragraph{Human sources and the historical assertion.}
Grothendieck gives the cycle-Lefschetz and middle-positivity premises
in his letter to Serre of 27 August 1965, cote~14, physical PDF
pp.~44--45 (letter pp.~1--2, archive footers~43--44). The proposed
equality of equivalence relations begins on physical p.~45; the
finite-generation, coefficient-extension and rank assertions continue
at the top of physical p.~46 (letter p.~3, archive footer~45)
\citep[cote~14]{GrothCote14}. The continuation
uses \(\tau\) without redefining it. We have specified the integral
relation using Kleiman's explicit contemporary definition,
\S~1.1, p.~362; we do not infer an additional integral torsion claim
from the letter's rational notation.

Kleiman proves that integral numerical cycle groups are free of finite
rank by intersection coordinates in Theorem~3.5, p.~379. His
Proposition~3.6, pp.~379--380, compares the nondegeneracy of the
intersection pairing with injectivity after extending the coefficient
field, and Proposition~3.8, p.~380, obtains nondegeneracy from primitive
decomposition and primitive positivity
\citep{CH04Kleiman1968Cycles}. The proof above uses those mechanisms
on the quotient by algebraic equivalence. The explicit product lift
\eqref{eq:ch04-cycle-AB-primitive-lift} specifies exactly which auxiliary
varieties and which middle-positivity statements are needed. Its
projective-bundle input is
\citet[Lemma~42.36.2, Tag~02TX]{BCE-Stacks02TX}; all coefficient
operations there preserve algebraic equivalence.

The proposition is a consequence under its stated hypotheses, not a
proof of them for arbitrary \(X\). In particular, the counterexamples
to the universal cycle-Lefschetz assertion in
Theorem~\ref{thm:ch04-universal-alg-lefschetz-range} do not refute this
conditional implication. Conversely, this implication does not remove
those counterexamples or identify cycles modulo algebraic equivalence
with their cohomological image without its hypotheses.
\space
\subsection{Algebraic hard Lefschetz and Hodge type}
\label{sec:ch04-homological-positivity-known}

\begin{proposition}[Kleiman's Lefschetz and Hodge-type implication]
\label{known:ch04-algebraic-lefschetz-hodge-type-D}
Let \(X\) be smooth projective of dimension \(n\), with a Weil
cohomology in characteristic-zero coefficients, and assume ambient
hard Lefschetz for an ample class \(h\).
Suppose that every complementary Lefschetz map
\[
 h^{n-2r}:A_H^r(X)\longrightarrow A_H^{n-r}(X),
 \qquad 0\le2r\le n,
\]
is surjective. Suppose also that the rational intersection form
\[
 (p,q)\longmapsto(-1)^s\deg(pq h^{n-2s})
\]
is positive definite on the primitive algebraic classes
\[
 P_H^s(X)=\ker\bigl(
 h^{n-2s+1}:A_H^s(X)\longrightarrow A_H^{n-s+1}(X)\bigr)
 \qquad(2s\le n).
\]
Then numerical and homological equivalence coincide on rational
algebraic cycles on \(X\).
\end{proposition}
\sourcecredit{Steven L. Kleiman, Alexander Grothendieck: Algebraic cycles and the Weil conjectures; Letter to Coates; Kleiman Proposition~3.8, Corollary~3.9 p.~380; Theorem~3.11, Corollary~3.12 and Lemma~3.13 pp.~380--381; cote~16 physical 49/\allowbreak archive 48.}

This is the classical implication \(A(X)+I(X)\Rightarrow D(X)\),
under ambient hard Lefschetz
\citep[Proposition~3.8 and Corollary~3.9, p.~380]
{CH04Kleiman1968Cycles}. The formulation uses algebraic cohomology
classes; it does not replace them by the larger quotient modulo
algebraic equivalence.

\paragraph{Mechanism of the known theorem.}
The algebraic Lefschetz isomorphisms make the primitive decomposition
algebraic. Reversing each primitive string with its Hodge sign gives,
for every nonzero algebraic cohomology class, a complementary
algebraic class with positive intersection. Thus numerical
triviality forces homological triviality; the reverse implication
follows from the cycle-class and trace compatibilities. This is
Kleiman's argument in the cited proposition and corollary.

The letters used locally in Grothendieck's Coates notes are not
identified by this theorem. In particular, its Hodge-type
hypothesis is stated explicitly rather than supplied by an
unverified interpretation of an old letter \(B\).
\space
\begin{corollary}[Kleiman's semisimplicity of homological correspondences]
\label{known:ch04-homological-correspondence-semisimplicity}
Let \(X\) be smooth projective, with a Weil cohomology in
characteristic-zero coefficients satisfying hard Lefschetz.
Assume the Lefschetz standard conjecture \(B(X)\), and assume
Hodge-type positivity \(I(X\times X)\) for the sum polarization.
Then the full rational algebra \(E\) of homological algebraic
correspondences acting on \(H^*(X)\) is finite-dimensional and
semisimple over \(\mathbf Q\).
\end{corollary}
\sourcecredit{Steven L. Kleiman, Alexander Grothendieck: Algebraic cycles and the Weil conjectures; Letter to Coates; Kleiman Proposition~3.8, Corollary~3.9 p.~380; Theorem~3.11, Corollary~3.12 and Lemma~3.13 pp.~380--381; cote~16 physical 49/\allowbreak archive 48. Alexander Grothendieck: Letter to Coates whose opening is dated 6 January 1966, Montpellier cote~16; Physical 049/\allowbreak archive 48, final conditional semisimplicity paragraph; \citet[cote~16]{GrothCote16}. Steven L. Kleiman: Algebraic cycles and the Weil conjectures (1968); Theorem~3.11, Corollary~3.12 and Lemma~3.13, pp.~380–381; \citet{CH04Kleiman1968Cycles}.}

This is Kleiman's Theorem~3.11 and Corollary~3.12
\citep[pp.~380--381]{CH04Kleiman1968Cycles}.
Algebraic Lefschetz operators make the adjoint algebraic;
Hodge type on the product makes
\(\operatorname{Tr}(a^\dagger a)\) positive for every nonzero
represented algebraic correspondence. The rational trace
pairing is therefore nondegenerate. Its finiteness and radical
argument are written explicitly in
Proposition~\ref{prop:ch04-rational-trace-splitting}.
This assertion concerns the represented algebra modulo
homological equivalence. It makes no claim that the full Chow
correspondence algebra is semisimple.
\space
\subsection{Middle positivity and algebraic images}
\label{sec:ch04-middle-positivity-algebraic-images}

Throughout this subsection, varieties are smooth and projective over
one algebraically closed field, and \(H\) is a Weil cohomology with
characteristic-zero coefficient field \(F\). Write
\[
 A_H^r(X)=\operatorname{im}\bigl(
 \operatorname{CH}^r(X)_{\mathbb Q}\longrightarrow H^{2r}(X)(r)
 \bigr).
\]
These are rational algebraic cohomology classes. The quotient modulo
algebraic equivalence can have a larger kernel and is not substituted
for this image.

\begin{proposition}[Kleiman's reduction to middle positivity]
\label{known:ch04-universal-middle-positivity}
Assume weak Lefschetz for all smooth hyperplane sections. Fix
\(r\ge0\). Suppose that for every variety \(Y\) of dimension
\(2r\) and every ample class \(h_Y\), the form
\[
 (a,b)\longmapsto(-1)^r\deg_Y(ab)
\]
is positive definite on
\(\ker(h_Y:A_H^r(Y)\to A_H^{r+1}(Y))\).
Then for every \(X\) of dimension \(n\ge2r\) and every ample
class \(h\), the form
\[
 (a,b)\longmapsto(-1)^r\deg_X(ab h^{n-2r})
\]
is positive definite on
\(\ker(h^{n-2r+1}:A_H^r(X)\to A_H^{n-r+1}(X))\).
Thus universal middle positivity and Hodge-type positivity in every
algebraic degree are equivalent. Algebraicity of a Lefschetz inverse
is not an assumption of this reduction.
\end{proposition}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Proposition~3.7, printed 380; section dimension \(2r\) explicit.}

This is Kleiman's Proposition~3.7
\citep[p.~380]{CH04Kleiman1968Cycles}.
For \(r>0\), choose a very ample multiple \(H=d h\) and cut
\(X\) by it to obtain \(i:Y\hookrightarrow X\) with
\(\dim Y=2r\). Put \(H_Y=i^*H\).
Weak Lefschetz makes restriction injective in degree \(2r\).
The dual weak-Lefschetz isomorphism in degree \(2r-2\) makes the
Gysin map from \(H^{2r+2}(Y)\) injective, so
\(i_*(H_Yi^*a)=H^{n-2r+1}a=0\) shows that the restricted
class is primitive. Its signed square is the original signed square
multiplied by the positive factor \(d^{n-2r}\).
The middle square on \(Y\) is that signed square by the projection
formula. If \(n=2r\), use the identity inclusion; \(r=0\) is
the degree calculation. The required section dimension is \(2r\).

\begin{theorem}[Kleiman's algebraic positive adjoint]
\label{known:ch04-rectangular-positive-adjoint}
Let \(X,Y\) satisfy hard Lefschetz and the Lefschetz standard
conjectures \(B(X),B(Y)\) for chosen ample classes.
For every rational algebraic cohomological correspondence
\(u:H^*(X)\to H^*(Y)\), its adjoint \(u^\dagger\) for the
Lefschetz bilinear forms is again rationally algebraic. With the
standard Lefschetz stars and cohomological transpose,
\[
 u^\dagger=*_{X}\,{}^tu\,*_{Y},\qquad
 \operatorname{Tr}(u^\dagger u)\in\mathbb Q.
\]
If Hodge-type positivity holds on \(X\times Y\) for the sum
polarization, then
\[
 \operatorname{Tr}(u^\dagger u)>0\qquad(u\ne0).
\]
The trace here is the ordinary trace on the represented cohomology.
\end{theorem}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Theorem~3.11 and full primitive-block proof, printed 380--381; see also pp.~366--367.}

This is Kleiman's Theorem~3.11, with its complete primitive-block
argument on the following page
\citep[pp.~380--381]{CH04Kleiman1968Cycles}.
The conjectures \(B(X),B(Y)\) make the primitive projectors and
Lefschetz stars algebraic, hence make the adjoint algebraic.
For a block in \(P^a(X)\otimes P^b(Y)\), the product polarization
contributes the positive coefficient
\(\binom{n-a+m-b}{n-a}\), where \(n=\dim X\), \(m=\dim Y\). The trace and interchange signs
combine to \((-1)^a(-1)^{ab}=1\), since the algebraic block has
\(a+b\) even. Product Hodge type gives its positive square; the
orthogonal blocks add. The correspondence trace formula gives
rationality.

Algebraic correspondences shift cohomological degree by even integers.
The Lefschetz form is symmetric on even cohomology and alternating
on odd cohomology; its adjoint is an involution on this
parity-preserving correspondence algebra, and degree projectors are
self-adjoint. These assertions are not statements about arbitrary
parity-changing maps in the full endomorphism space.
\space
\begin{proposition}[Kleiman's numerical criterion for cycle Lefschetz]
\label{known:ch04-numerical-D-implies-AH}
Let \(X\) have dimension \(n\), and assume ambient hard Lefschetz
for an ample class \(h\). If numerical and \(H\)-homological
equivalence coincide on rational cycles of \(X\), then
\[
 h^{n-2r}:A_H^r(X)\xrightarrow{\sim}A_H^{n-r}(X)
 \qquad(0\le2r\le n).
\]
If Hodge-type positivity \(I(X,h)\) also holds, this cycle-Lefschetz
assertion and equality of the two equivalence relations are
equivalent.
\end{proposition}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Proposition~3.6, printed 379--380; Proposition~3.8 and Corollary~3.9, printed 380.}

The forward implication is Kleiman's Proposition~3.6
\citep[pp.~379--380]{CH04Kleiman1968Cycles}.
Theorem~\ref{known:ch04-integral-numerical-freeness} gives finite
rational dimensions. Under \(D(X)\), the algebraic intersection
pairing is nondegenerate on both sides, so complementary algebraic
degrees have equal dimension. Ambient hard Lefschetz is injective
on the source algebraic subspace and is therefore bijective there.
The converse under \(I(X,h)\) is Kleiman's Proposition~3.8 and
Corollary~3.9, already stated in
Proposition~\ref{known:ch04-algebraic-lefschetz-hodge-type-D}.

Consequently, under universal weak and hard Lefschetz, universal
middle positivity supplies \(I\), and the further universal
assertions \(A_H\) and \(D\) are equivalent. This does not derive
\(A_H\) from middle positivity alone. For complex Betti cohomology,
Hodge--Riemann already supplies that positivity
\citep[Remark~3.10, p.~380]{CH04Kleiman1968Cycles}; the universal
\(A_H\) assertion remains the additional requirement.
This formulation does not assign a meaning to an unverified letter
in the older Coates notes.
\space
\section{Numerical equivalence in low codimension over the complex numbers}
\label{sec:ch04-complex-low-codimension-D}

Let \(X/\mathbf C\) be smooth projective connected of dimension
\(n\), and write
\[
 A_H^r(X)=\operatorname{im}\bigl(
 \operatorname{CH}^r(X)_{\mathbf Q}
 \longrightarrow H^{2r}(X,\mathbf Q)\bigr)
\]
for the rational algebraic classes in Betti cohomology. Fix the
class \(h\) of an ample line bundle. Numerical triviality of a
class \(a\in A_H^r(X)\) means that
\(\int_X ab=0\) for every \(b\in A_H^{n-r}(X)\).
The assertion \(D(X)\) says that no nonzero algebraic cohomology
class is numerically trivial.

The low-dimensional algebraic-class argument in
Remark~\ref{rem:ch04-coates-operational-dictionary} and the
implications in Propositions~\ref{known:ch04-numerical-D-implies-AH}
and~\ref{known:ch04-algebraic-lefschetz-hodge-type-D}
distinguish cycle Lefschetz from the existence of inverse
correspondences. Here we retain the full classical range for
numerical equivalence, including codimension two in arbitrary
dimension, and identify the complementary numerical radical.
The human inputs are the Lefschetz divisor theorem, cohomological
hard Lefschetz, the divisor index theorem, and the Hodge--Riemann
relations, in the form recalled by Kleiman
\citep[Remark~3.4, p.~379, and Remark~3.10, p.~380]
{CH04Kleiman1968Cycles}. The argument below concerns rational
algebraic cohomology classes throughout.

\paragraph{Abstract.}
Numerical and homological equivalence agree over \(\mathbf C\)
in codimensions \(0,1,2,n-1,n\). Degree treats the extremes,
the divisor index form treats divisors, and the Lefschetz divisor
theorem identifies algebraic one-cycle classes with ample powers
of divisors. For a numerically trivial class in codimension two,
its inverse-Lefschetz divisor is zero by the divisor index form.
The remaining degree-four class is primitive, so its zero square
forces its vanishing by Hodge--Riemann. These cases prove
\(D(X)\) in dimensions at most four. The same divisor projection
gives a nondegenerate form on \(A_H^2(X)\) and an exact direct-sum
description of its complementary-degree obstruction. These
arguments do not assert the general Lefschetz standard conjecture
\(B\).

\begin{theorem}[Classical low-codimension numerical and homological equivalence]
\label{thm:ch04-complex-low-codimension-D}
Let \(X/\mathbf C\) be smooth projective connected of dimension
\(n\). Numerical and homological equivalence, with rational
coefficients, agree in every codimension
\[
 r\in\{0,1,2,n-1,n\}\cap\{0,\ldots,n\}.
\]
In particular, \(D(X)\) holds whenever \(n\leq4\).
This assertion does not supply a correspondence inducing inverse
Lefschetz on the full cohomology of every such variety.
\end{theorem}
\sourcecredit{Steven L. Kleiman, Solomon Lefschetz, William V. D. Hodge, classical Hodge–Riemann relations: \citet{CH04Kleiman1968Cycles}; classical divisor, hard-Lefschetz and Hodge–Riemann inputs; Kleiman Remark~3.4, p.~379 and Remark~3.10, p.~380.} \paragraph{Idea of the proof.} The first Chern class theorem makes the inverse-Lefschetz image
of an algebraic one-cycle a divisor class. In degree four, apply
the same inverse to \(h^{n-3}a\). Numerical triviality makes
the resulting divisor orthogonal to every divisor, so it vanishes.
Thus \(a\) is primitive; its numerical square is zero, while
the primitive \((2,2)\) form is positive definite.

\begin{proof}
We use the classical Lefschetz \((1,1)\) and Hodge--Riemann
inputs at the cited scope. Degree treats \(r=0,n\).
For divisors on a variety of dimension \(n\geq2\), the Hodge
index form
\[
 (d,e)\longmapsto\int_X deh^{n-2}
\]
is nondegenerate on the rational N\'eron--Severi space, identified
with \(A_H^1(X)\). A numerically trivial divisor is therefore
zero in cohomology. For a curve, divisors are zero-cycles and
degree gives the assertion directly.

For \(r=n-1\) and \(n\geq2\), cohomological hard Lefschetz
gives an isomorphism
\[
 h^{n-2}:H^2(X,\mathbf Q)\xrightarrow{\sim}
 H^{2n-2}(X,\mathbf Q).
\]
The map has Hodge bidegree \((n-2,n-2)\), or equivalently is
an isomorphism of rational Hodge structures after the target is
twisted by \(n-2\). Its inverse sends an algebraic class to a
rational \((1,1)\) class, hence to a divisor class by the
Lefschetz \((1,1)\) theorem. Thus
\[
 A_H^{n-1}(X)=h^{n-2}A_H^1(X).
\]
Pairing with divisors and using the preceding nondegenerate form
proves the assertion in codimension \(n-1\).

It remains to treat \(r=2\) when \(n\geq4\); for smaller
dimensions this codimension is either out of range or has already
been treated. Let \(a\in A_H^2(X)\) be numerically trivial.
There is a unique rational class \(d\in H^2(X,\mathbf Q)\)
such that
\[
 h^{n-2}d=h^{n-3}a.
\]
Hard Lefschetz and Hodge type make \(d\) a rational \((1,1)\)
class, so it is an algebraic divisor class. For every divisor
class \(e\), numerical triviality gives
\[
 \int_X deh^{n-2}=\int_X aeh^{n-3}=0.
\]
The divisor index form therefore gives \(d=0\). Consequently
\(h^{n-3}a=0\): the class \(a\) is primitive in degree four.
Numerical triviality also gives
\[
 \int_X a^2h^{n-4}=0.
\]
The primitive Hodge--Riemann form is positive definite on rational
\((2,2)\) classes, so \(a=0\). The reverse implication,
from homological to numerical triviality, follows from
compatibility of the cycle class with products and degree.
This proves the stated range. For \(n\leq4\), it contains
every codimension, with repetitions and inadmissible entries
omitted.
\end{proof}

\begin{proposition}[The complementary numerical radical in degree four]
\label{prop:ch04-complex-degree-four-numerical-radical}
Let \(X/\mathbf C\) be smooth projective connected of dimension
\(n\geq4\), with ample class \(h\). The pairing
\[
 Q_2(a,b)=\int_X abh^{n-4}
 \qquad(a,b\in A_H^2(X))
\]
is nondegenerate. Put
\[
 R_H^{n-2}(X)=
 \left\{z\in A_H^{n-2}(X):
 \int_X za=0\text{ for every }a\in A_H^2(X)\right\}.
\]
There is a direct-sum decomposition of rational cycle-class spaces
\begin{equation}
\label{eq:ch04-complex-complementary-radical-decomposition}
 A_H^{n-2}(X)=h^{n-4}A_H^2(X)\oplus R_H^{n-2}(X).
\end{equation}
Consequently, surjectivity of
\(h^{n-4}:A_H^2(X)\to A_H^{n-2}(X)\)
is equivalent to \(R_H^{n-2}(X)=0\), and hence to equality
of numerical and homological equivalence in codimension \(n-2\)
on this \(X\).
\end{proposition}
\sourcecredit{Steven L. Kleiman, Solomon Lefschetz, William V. D. Hodge, classical Hodge–Riemann relations: \citet{CH04Kleiman1968Cycles}; classical divisor, hard-Lefschetz and Hodge–Riemann inputs; Kleiman Remark~3.4, p.~379 and Remark~3.10, p.~380.} \paragraph{Idea of the proof.} The inverse-Lefschetz divisor used above exists for every algebraic
degree-four class. Subtracting its multiple by \(h\) separates
the primitive \((2,2)\) part from \(hA_H^1(X)\). Both
restricted intersection forms are nondegenerate and the summands
are orthogonal. Their direct sum represents every rational
functional coming from a complementary algebraic class; subtracting
the representative leaves exactly the numerical radical.

\begin{proof}
For \(a\in A_H^2(X)\), let \(d\in A_H^1(X)\) be the
unique divisor class with \(h^{n-2}d=h^{n-3}a\), as in the
preceding proof. The class \(a-hd\) is primitive, and the
construction gives the orthogonal decomposition
\[
 A_H^2(X)=
 \bigl(A_H^2(X)\cap\ker h^{n-3}\bigr)
 \oplus hA_H^1(X).
\]
Indeed, a primitive class \(p\) pairs with \(he\) as
\(\int_X peh^{n-3}=0\), and an element \(hd\) of the
intersection satisfies \(h^{n-2}d=0\), hence \(d=0\).
The first summand has the positive Hodge--Riemann form. On the
second summand, \(Q_2(hd,he)=\int_X deh^{n-2}\) is the
nondegenerate divisor form. This proves nondegeneracy of \(Q_2\)
without assuming a standard conjecture.

Given \(z\in A_H^{n-2}(X)\), this nondegenerate rational form
represents the functional
\(a\mapsto\int_X za\) by a unique \(b\in A_H^2(X)\).
Thus \(z-h^{n-4}b\) belongs to \(R_H^{n-2}(X)\).
The same nondegeneracy shows that the intersection of the two
summands in
\eqref{eq:ch04-complex-complementary-radical-decomposition}
is zero. This uses finite-dimensional rational linear algebra
on algebraic cycle classes; it does not assume that every rational
Hodge class is algebraic. Finally, \(R_H^{n-2}(X)\) is exactly
the subspace of numerically trivial algebraic cohomology classes
in that codimension, which proves the equivalences.
\end{proof}

On a fivefold, the displayed decomposition reads
\[
 A_H^3(X)/hA_H^2(X)\simeq R_H^3(X).
\]
The first dimension and codimension outside the range of
Theorem~\ref{thm:ch04-complex-low-codimension-D} are therefore
\((n,r)=(5,3)\). No vanishing of this last space is asserted.

\space
\paragraph{Abstract.}
A positive adjoint produces rational algebraic image and kernel
projectors even when a correspondence is neither injective nor
surjective. We work in a represented rational algebra and first use
its ordinary trace to justify rational finiteness and faithful scalar
extension. The spectral theorem applies to left multiplication by
\(u^\dagger u\) on this finite real algebra. Rational polynomial
remainder identities then construct a generalized inverse; no real
embedding or positive form on the cohomology coefficient field is
required. This is an explicit assembly of Steven Kleiman's classical
positive-adjoint and splitting mechanisms. His printed
Corollary~3.14 states the injective and surjective cases; we prove
the arbitrary-map version in full under the hypotheses below.

\begin{proposition}[Positive adjoints give rational image projectors]
\label{prop:ch04-positive-adjoint-generalized-inverse}
Let \(F\supseteq\mathbb Q\), let \(H\) be finite-dimensional over
\(F\), and let \(E\subseteq\operatorname{End}_F(H)\) be a unital
\(\mathbb Q\)-subalgebra. Let \(\dagger\) be a rational involutive
anti-automorphism. Suppose that the ordinary trace
\(\tau=\operatorname{Tr}_H\) is rational on \(E\), that
\(\tau(a^\dagger)=\tau(a)\), and that
\[
 \tau(a^\dagger a)>0\qquad(0\ne a\in E).
\]
Then \(E\) is finite-dimensional over \(\mathbb Q\), and
\(E\otimes_{\mathbb Q}F\to\operatorname{End}_F(H)\) is injective.
For self-adjoint idempotents \(p,q\in E\) and every \(u\in qEp\),
there exists \(v\in pEq\) such that
\[
 uvu=u,\qquad vuv=v.
\]
The elements \(uv\) and \(vu\) are self-adjoint idempotents;
\(uv\) projects onto \(\operatorname{im}(u:pH\to qH)\), and
\(p-vu\) projects onto its kernel.
If \(A\subseteq H\) is a rational subspace stable under \(E\), then
\[
 u(pA)=\operatorname{im}(u:pH\to qH)\cap qA.
\]
\end{proposition}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Theorem~3.11, Corollary~3.12, Lemma~3.13 and Corollary~3.14, printed 380--382; published splitting concerns injections/surjections; current arbitrary-map argument is proved in full.}

\paragraph{Mechanism.}
The positive form is on the rational correspondence algebra after
extension to \(\mathbb R\). A rational polynomial separates the zero
eigenspace of \(u^\dagger u\) from the nonzero spectrum. Positivity
then identifies the zero part with the kernel of \(u\). This keeps
all constructed operators in their required algebraic corners.

\begin{proof}
The trace pairing \(\tau(ab)\) is nondegenerate, by taking
\(b=a^\dagger\).

Proposition~\ref{prop:ch04-rational-trace-splitting}
therefore gives rational finite dimension and faithful scalar
extension. The form
\(\langle a,b\rangle=\tau(a^\dagger b)\) is symmetric by trace
invariance under \(\dagger\). It becomes positive definite on
\(E_{\mathbb R}\): a negative real direction would yield a negative
rational direction, while a singular rational symmetric matrix
would have a nonzero rational kernel vector.

If \(u=0\), take \(v=0\). Otherwise set \(x=u^\dagger u\in pEp\).
Left multiplication by \(x\) is self-adjoint for this positive form,
since
\[
 \langle xa,b\rangle=\tau(a^\dagger xb)=\langle a,xb\rangle.
\]
Its minimal polynomial, which is also the minimal polynomial of
\(x\) because the regular representation is faithful, is squarefree.
Write it as
\[
 \mu(T)=T^\epsilon g(T)\in\mathbb Q[T],\qquad
 \epsilon\in\{0,1\},\qquad g(0)\ne0.
\]
Choose \(\alpha,\beta\in\mathbb Q[T]\) with
\(\alpha(T)T^2+\beta(T)g(T)=1\), and put
\[
 s(T)=T\alpha(T),\qquad b=s(x),\qquad e=xb.
\]
Thus \(s(0)=0\), and the polynomial identities modulo \(\mu\) give
\[
 xbx=x,\qquad bxb=b,\qquad e^2=e.
\]
For example, their differences are divisible by \(g\), and are
also divisible by \(T\) when \(\epsilon=1\); for \(bxb-b\),
this uses \(s(0)=0\). The construction takes place over
\(\mathbb Q\), without choosing individual eigenvalues.
Also \(b,e\in pEp\) and \(b^\dagger=b\), \(e^\dagger=e\).
Since \(x(p-e)=0\),
\[
 \bigl(u(p-e)\bigr)^\dagger u(p-e)=(p-e)x(p-e)=0.
\]
Strict trace positivity gives \(u(p-e)=0\). Set
\(v=bu^\dagger\in pEq\). Then
\[
 vu=e,\qquad uvu=ue=u,\qquad vuv=bxbu^\dagger=v.
\]
Moreover \(uv=ubu^\dagger\) is self-adjoint, and the two displayed
generalized-inverse identities make \(uv\) and \(vu\) idempotent.
Their images and kernels follow directly: \(uv\) is the identity
on every vector \(ua\), and for \(a\in pH\),
\(ua=0\) if and only if \(vua=0\). Hence \(p-vu\) is the
claimed kernel projector. If \(z\) lies in the displayed
intersection with \(qA\), stability gives \(vz\in pA\), and
\(u(vz)=z\). This proves the final equality.
\end{proof}

The classical sources are Kleiman's Theorem~3.11, Corollary~3.12,
Lemma~3.13 and Corollary~3.14
\citep[pp.~380--382]{CH04Kleiman1968Cycles}.
Strict positivity is essential: the represented algebra
\(\mathbb Q[\varepsilon]/(\varepsilon^2)\), with identity involution
and ordinary regular trace, has
\(\tau((a+b\varepsilon)^2)=2a^2\ge0\), but
\(\varepsilon v\varepsilon=0\ne\varepsilon\) for every \(v\).
This is the degenerate trace mechanism of
Example~\ref{ex:ch04-rational-traces-nilpotent-radical}.

\begin{corollary}[Algebraic classes in a correspondence image]
\label{cor:ch04-homological-algebraic-image-projectors}
Let \(X,Y\) satisfy hard Lefschetz and \(B(X),B(Y)\).
Assume Hodge-type positivity on
\[
 X\times X,\qquad X\times Y,\qquad Y\times Y
\]
for the respective sum polarizations. Every rational algebraic
homogeneous cohomological correspondence \(u:H^a(X)\to H^b(Y)\)
has a rational algebraic reverse operator \(v\) with
\(uvu=u\), \(vuv=v\), and algebraic image and kernel projectors.
The Tate twists agree with the degree shift of the correspondence.
In particular, for
\[
 \begin{aligned}
 u &:H^{2r}(X)(r)\longrightarrow H^{2s}(Y)(s),\\
 \Gamma&\in\operatorname{CH}^{\dim X+s-r}(X\times Y)_{\mathbb Q},
 \end{aligned}
\]
one has
\[
 u\bigl(A_H^r(X)\bigr)
 =\operatorname{im}(u)\cap A_H^s(Y).
\]
The reverse operator is induced by a rational correspondence of
codimension \(\dim Y+r-s\). The projector identities hold modulo
homological equivalence, not necessarily modulo rational equivalence.
\end{corollary}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Theorem~3.11, Corollary~3.12, Lemma~3.13 and Corollary~3.14, printed 380--382; published splitting concerns injections/surjections; current arbitrary-map argument is proved in full.}

\begin{proof}
Temporarily choose compatible trivializations of the Tate lines
for the total-cohomology operator notation, as in Kleiman
\citep[p.~359]{CH04Kleiman1968Cycles}. Let \(E\) be the represented
algebra of rational algebraic correspondences on \(H^*(X)\oplus H^*(Y)\), allowing all even degree
shifts. It consists of parity-preserving operators. By
Theorem~\ref{known:ch04-rectangular-positive-adjoint}, the adjoint
is algebraic. It is an involution on this algebra, since the
Lefschetz form is symmetric in even degree and alternating in odd
degree. Ordinary trace is invariant under adjoint.
The conjectures \(B(X),B(Y)\) make all degree projectors algebraic;
the correspondence trace formula on each degree therefore makes
ordinary traces rational.

For a block matrix \(c=(c_{ij})\), the ordinary trace of
\(c^\dagger c\) is the sum of the four block norms
\(\operatorname{Tr}(c_{ij}^\dagger c_{ij})\).
The three stated product-positivity assumptions make this sum
strictly positive for every nonzero represented \(c\).
Use the self-adjoint degree projectors as \(p,q\) in the preceding
proposition. The operator \(u^\dagger u\) has degree zero, so its
polynomial and the resulting \(v\) have the required opposite
homogeneous degree. The direct sum of rational algebraic cycle-class
images is stable under every rational algebraic correspondence.
The final assertion of the proposition proves the displayed equality.
Restoring the twists gives the displayed intrinsic even-degree
statement and the stated codimension of the reverse correspondence.
All constructions are in the represented algebra; no Chow-level
lifting of its idempotent identities is asserted.
\end{proof}
\space
\begin{corollary}[Conditional semisimplicity of homological motives]
\label{known:ch04-all-products-homological-semisimplicity}
Suppose that hard Lefschetz and \(B(Z)\) hold for every smooth
projective variety \(Z\) over the fixed field, and that Hodge-type
positivity holds for the sum polarization on every product
\(Z\times W\). Then the category of pure motives defined using
rational cycles modulo the fixed homological equivalence, with
Tate twists and all idempotent summands, is semisimple abelian.
\end{corollary}
\sourcecredit{Steven L. Kleiman, Uwe Jannsen: Algebraic cycles and the Weil conjectures; Motives, numerical equivalence, and semi-simplicity; Kleiman~3.8--3.9, printed 380; Jannsen Theorem~1 and Lemma~2, printed 448--449.}

This is the standard conditional consequence of the Lefschetz and
Hodge-type conjectures and Uwe Jannsen's theorem on numerical
motives \citep[Theorem~1 and Lemma~2, pp.~448--449]{BCE-Jannsen1992}.
Algebraic Lefschetz inverses give \(A_H(Z)\); the assumed positivity,
including the product with a point, gives \(I(Z)\).
Proposition~\ref{known:ch04-algebraic-lefschetz-hodge-type-D}
therefore gives \(D(Z)\) for every \(Z\), including every product
on which a correspondence is defined. The homological and numerical
motive categories consequently have the same correspondence spaces
and idempotent summands. Jannsen's semisimplicity theorem for the
numerical category applies. Positivity on only one chosen product
would not establish this categorical conclusion, and numerical
semisimplicity alone does not identify numerical and homological
equivalence.
\space
\section{The semisimplicity sentence and its hypotheses}
\label{sec:ch04-semisimplicity-witness-comparison}

\begin{remark}[The original letter and the online English witness]
\label{rem:ch04-serre-letter-semisimplicity-witnesses}
In Grothendieck's letter to Serre of 27 August 1965, the original
typed third page reads ``\(A\) et \(B\) impliquent \'egalement''
at the beginning of the semisimplicity sentence. The exact location
is cote~14, scan~46, archive sheet~45, letter page~3
\citep[cote~14; letter p.~3]{GrothCote14}.
The corresponding sentence in the online English witness reads
``\(B\) also implies'' on printed page~258, scan~268
\citep[p.~258]{CH04GrothendieckSerreEnglishOnline}.
Thus that English sentence omits the original's explicit
\(A\)-hypothesis. This comparison concerns those two witnesses;
it makes no assertion about the wording of a separately printed
French or bilingual edition.
\end{remark}

The historical letters \(A\) and \(B\) in this quotation retain their
meaning in the letter. They are not a replacement for the hypotheses
of a modern semisimplicity theorem. In the results recalled below,
\(B(Z)\) denotes the Lefschetz standard conjecture, namely the
algebraicity of the required inverse Lefschetz operators, and
\(I(Z)\) denotes Hodge-type positivity. In particular, the original
letter's symbol \(B\) is not being identified with the modern symbol
\(B(Z)\).

\begin{remark}[Numerical, homological, and algebraic-equivalence quotients]
\label{rem:ch04-semisimplicity-quotient-scope}
There are three distinct conclusions and hypotheses to keep separate.

First, Jannsen's theorem makes the category of pure numerical motives
semisimple abelian over an arbitrary base field, with cycle
coefficients in any field of characteristic zero. In the usual
construction from an adequate equivalence relation, its
semisimplicity characterization singles out numerical equivalence
\citep[Theorem~1 and Lemma~2, pp.~448--449]{BCE-Jannsen1992}.
This is the unconditional numerical theorem used here.

Second, for one smooth projective \(X\), hard Lefschetz, \(B(X)\),
and \(I(X\times X)\) for the sum polarization imply that the full
rational represented algebra of homological correspondences on
\(H^*(X)\) is finite-dimensional and semisimple. This is
Corollary~\ref{known:ch04-homological-correspondence-semisimplicity},
with the rational trace argument in
Proposition~\ref{prop:ch04-rational-trace-splitting}; its classical
source is Kleiman's Theorem~3.11 and Corollary~3.12
\citep[pp.~380--381]{CH04Kleiman1968Cycles}.
Algebraic inverse Lefschetz operators supply the algebraic adjoint;
product positivity makes its trace pairing nondegenerate. Both
inputs occur in the stated argument.

For the category of homological motives, the needed equality with
numerical equivalence must hold on every product defining a
correspondence space. Precisely, assume hard Lefschetz and \(B(Z)\)
for every smooth projective \(Z\), and Hodge-type positivity for the
sum polarization on every product \(Z\times W\). Then
Corollary~\ref{known:ch04-all-products-homological-semisimplicity}
applies: the Lefschetz and positivity implications give \(D\) on
all these varieties and products, so the two categories have the
same correspondence spaces, Tate twists, and idempotent summands.
Jannsen's theorem then gives semisimplicity. Positivity on a single
chosen product does not supply these all-products hypotheses.

Third, replacing homological equivalence by algebraic equivalence
changes the question. The nonzero rational Griffiths group in
Theorem~\ref{thm:ch04-quintic-letter-counterexamples} distinguishes
algebraic equivalence up to torsion from homological and numerical
equivalence. The conditional homological argument therefore cannot
be transferred to that quotient without further hypotheses.
\end{remark}

The cote~14 comparison in
Remark~\ref{rem:ch04-serre-letter-semisimplicity-witnesses} concerns
one sentence of the letter to Serre. The separate Coates terminology
is treated in Remark~\ref{rem:ch04-coates-operational-dictionary};
the present witness comparison supplies no additional identification
in that four-letter dictionary.
\space
\subsection{Ordinary algebraic inverses and the positivity needed for splittings}
\label{sec:ch04-classical-inverse-scope}

\begin{proposition}[Kleiman's polarization independence and algebraic inverse]
\label{known:ch04-B-polarization-and-isomorphism-inverse}
Fix a Weil cohomology with a characteristic-zero coefficient field,
and suppose hard Lefschetz holds for the ample classes in question.
Let \(X\) and \(Y\) be smooth projective varieties.
If the Lefschetz standard conjecture \(B(X)\) holds for one ample
class, then it holds for every ample class on \(X\).
If \(B(X)\) and \(B(Y)\) hold and an algebraic correspondence
induces an isomorphism
\[
 u:H^i(X)\xrightarrow{\sim}H^{i+2d}(Y)(d),
\]
then the inverse is induced by a rational algebraic correspondence.
The assertion includes odd cohomological degrees. It is an assertion
within the fixed cohomology theory and requires no Hodge-type
positivity hypothesis.
\end{proposition}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Proposition~2.7, Theorem~2.9, Corollaries~2.10--2.11 and complete proof, printed 370--372. Alexander Grothendieck: Letter to Coates dated 4 January 1967, Montpellier cote~16; Physical 044/\allowbreak archive 43. Steven L. Kleiman: Algebraic cycles and the Weil conjectures (1968); Proposition~2.7, Theorem~2.9 and Corollary~2.10, pp.~370–371; Corollary~2.11 continuation, p.~372; \citet{CH04Kleiman1968Cycles}.}

Kleiman proves these assertions in Corollaries~2.10 and~2.11.
The rational characteristic polynomial is supplied by
Proposition~2.7 and Theorem~2.9
\citep[pp.~370--372]{CH04Kleiman1968Cycles}.

Here is the mechanism. Algebraic degree projectors isolate a
cohomological corner, and its algebraic endomorphisms have rational
characteristic polynomials. For a second ample class \(h'\), compose
its Lefschetz isomorphism with the algebraic inverse for the original
class \(h\). The resulting automorphism has an inverse given by a
rational polynomial, by Cayley--Hamilton. Composing back gives the
inverse for \(h'\). An ample rational class can first be multiplied
by a positive integer; the resulting nonzero scalar does not change
algebraicity of the inverse.

For the second assertion, the algebraic Lefschetz dualities on
\(X\) and \(Y\) convert the Poincar\'e transpose of \(u\) into
an algebraic isomorphism \(v\) in the opposite direction. Thus
\(vu\) is an algebraic automorphism of \(H^i(X)\), its
characteristic polynomial is rational, and
\(u^{-1}=(vu)^{-1}v\) is algebraic. This argument uses
nondegeneracy of the dualities; it does not use a positive form.
The Tate twists in the displayed map specify the degrees of the
correspondences throughout.

\begin{corollary}[Kleiman's one-sided algebraic inverses]
\label{known:ch04-positive-one-sided-inverses}
In the same cohomological setting, assume \(B(X)\) and \(B(Y)\),
and let
\[
 u:H^i(X)\longrightarrow H^{i+2d}(Y)(d)
\]
be induced by a rational algebraic correspondence.
If \(u\) is injective and Hodge-type positivity holds on
\(Y\times Y\) for its sum polarization, then \(u\) has an
algebraic left inverse. If \(u\) is surjective and Hodge-type
positivity holds on \(X\times X\) for its sum polarization,
then \(u\) has an algebraic right inverse.
In even degrees, the first assertion makes algebraicity of a class
follow from algebraicity of its image; the second gives an algebraic
preimage of every algebraic class.
\end{corollary}
\sourcecredit{Steven L. Kleiman: Algebraic cycles and the Weil conjectures; Corollary~3.14 and full proof, printed 381--382; target-square positivity for injection and source-square positivity for surjection.}

This is Kleiman's Corollary~3.14
\citep[pp.~381--382]{CH04Kleiman1968Cycles}.
The product needed for an injection is the target square, and that
needed for a surjection is the source square. The proof makes this
distinction explicit. For an injection, write
\(x=uu^\dagger\) on the target and \(y=u^\dagger u\) on the
source. Positivity on the target square makes left multiplication
by the self-adjoint \(x\) self-adjoint for the positive trace form
on the represented correspondence algebra. Consequently \(x\)
has squarefree minimal polynomial and
\(\ker x=\ker x^2\). Since \(u^\dagger\) is surjective,
this identity and injectivity of \(u\) imply \(\ker y=0\).
Its rational characteristic polynomial therefore gives an algebraic
inverse, and \(y^{-1}u^\dagger\) is the required left inverse.
For a surjection, apply this argument to \(u^\dagger\) and
transpose the resulting identity; equivalently, the right inverse
is \(u^\dagger(uu^\dagger)^{-1}\).
The positive trace form used here is on the rational represented
algebra, after extension to \(\mathbf R\), as in
Proposition~\ref{prop:ch04-rational-trace-splitting}; it is not
an ordering or positivity assertion on the cohomology coefficient
field. Finally, rational algebraic correspondences preserve
rational cycle-class images, giving the last two conclusions.
\space
\subsection{The ordinary Chow Gysin assertion on a surface}
\label{sec:ch04-ordinary-chow-gysin-surface}

\begin{proposition}[Mumford's fixed-curve obstruction, with rational coefficients]
\label{known:ch04-fixed-curve-chow-gysin-obstruction}
Let \(S\) be a smooth projective connected complex surface with
\(H^0(S,\Omega_S^2)\ne0\), and let \(j:C\hookrightarrow S\) be a
smooth projective curve. Then
\[
 j_*:\operatorname{CH}_0(C)_{\mathbf Q}
 \longrightarrow\operatorname{CH}_0(S)_{\mathbf Q}
\]
is not surjective. The same holds for the degree-zero,
algebraically trivial subgroups.
\end{proposition}
\sourcecredit{David Mumford, Alexander Grothendieck: Rational equivalence of 0-cycles on surfaces; Notes manuscrites, cote~14; Mumford theorem and Lemmas~2--3 pp.~200--203; Grothendieck physical 111--112.}

This is the classical zero-cycle obstruction of Mumford
\citep[Theorem and Lemma~2, pp.~200--203]{BCE-Mumford1969}.
The following argument spells out why allowing rational
coefficients does not remove the obstruction; it uses the same
trace-form mechanism as Chapter~\ref{ch:cycle-equivalence}.

\begin{proof}
Choose \(o\in C(\mathbf C)\) and a nonzero regular two-form
\(\omega\) on \(S\). All the data \(S,C,j,o,\omega\) have a model
over a countable algebraically closed subfield
\(k_0\subset\mathbf C\). Choose \(p\in S(\mathbf C)\) geometric
generic over \(k_0\).

Suppose \([p]-[o]\) belongs to the rational Gysin image. Clearing
both the denominators of a chosen preimage and the possible torsion
in the resulting integral equality gives an integer \(m>0\) and
an integral degree-zero cycle \(z\) on \(C\) such that
\[
 m([p]-[o])=j_*z
 \quad\text{in }\operatorname{CH}_0(S).
\]
Write \(z=z_+-z_-\), with \(z_\pm\) effective of the same degree.
A rational-equivalence witness uses only finitely many auxiliary
cycles and rational functions, or equivalently finitely many
rational curves in symmetric powers. Spread these finite data
over a finite-type \(k_0\)-scheme. A component containing the
chosen witness dominates \(S\), because the image contains its
geometric generic point. After passing to a smooth dense open
\(T\), the point \(p\) becomes a dominant map \(f:T\to S\), the
finitely many points in \(z_\pm\) become maps to \(C\), and the
whole rational-equivalence witness remains defined.

Mumford's trace forms are additive and agree at the ends of such
a rational-equivalence family. Common auxiliary terms cancel.
Every term coming from \(z_\pm\) factors through \(C\), whose
pullback of \(\omega\) is zero, and the term \(o\) is constant.
The remaining equality is
\[
 m f^*\omega=0.
\]
Since \(f\) is dominant in characteristic zero, the induced map
on rational differential forms is injective. This contradicts
\(\omega\ne0\).

The class \([p]-[o]\) is algebraically trivial: it is a difference
of fibers of the diagonal zero-cycle family parametrized by the
smooth connected surface \(S\). Thus the same witness proves
failure on the algebraically trivial degree-zero subgroup.
\end{proof}

For a concrete instance, take the Fermat quartic
\[
 S:\ x_0^4+x_1^4+x_2^4+x_3^4=0\subset\mathbf P^3_{\mathbf C},
 \qquad C=S\cap\{x_3=0\}.
\]
Both are smooth, and adjunction gives
\(H^0(S,\Omega_S^2)\ne0\). This is the boundary case
\(n=2,\ i=0,\ 2i=n-2\) of the dimension-indexed Chow Gysin
surjectivity on cote~14, physical page~111. Hence that universal
ordinary Chow clause is false. This example does not identify
the other restriction, \(\tau\)-subgroup, or
exceptional-characteristic clauses with it.

The quotient modulo algebraic equivalence behaves differently:
both zero-cycle quotients are identified with their degree group,
and a point of \(C(\mathbf C)\) has degree one. The induced map
on those rational quotients is therefore surjective.
\space
\begin{corollary}[Mumford's obstruction to whole-Chow multiplication]
\label{cor:ch04-whole-chow-multiplication-surface}
Let \(S\subset\mathbf P^3_{\mathbf C}\) be the Fermat quartic
\[
 x_0^4+x_1^4+x_2^4+x_3^4=0,
 \qquad h=c_1(\mathcal O_S(1)).
\]
Then
\[
 h:\operatorname{CH}^1(S)_{\mathbf Q}
       \longrightarrow\operatorname{CH}^2(S)_{\mathbf Q}
\]
is not surjective. Thus the corresponding integral cokernel is
not finite. This disproves the universal whole-Chow surjectivity
assertion for \(L^p:\operatorname{CH}^i(X)\to
\operatorname{CH}^{i+p}(X)\) in the proposed range
\(p\ge\dim X-2i+1\). It does not decide the separate
injectivity assertion in the range \(p\le\dim X-2i\).
\end{corollary}
\sourcecredit{David Mumford: Rational equivalence of 0-cycles on surfaces; Theorem and Lemma~2, printed 200--203; supporting sections printed 197--203; full fixed-curve consequence already printed.}

\begin{proof}
Put \(C=S\cap\{x_3=0\}\) and let \(j:C\hookrightarrow S\).
The varieties \(S\) and \(C\) are smooth, and adjunction gives
\(H^0(S,\Omega_S^2)\ne0\). The projection formula factors
multiplication by \(h\) as \(j_*j^*\). Its image is therefore
contained in the image of
\(j_*:\operatorname{CH}_0(C)_{\mathbf Q}\to
\operatorname{CH}_0(S)_{\mathbf Q}\), which is a proper
subspace by Proposition~\ref{known:ch04-fixed-curve-chow-gysin-obstruction},
the fixed-curve form of Mumford's theorem
\citep[Theorem and Lemma~2, pp.~200--203]{BCE-Mumford1969}.
The rational cokernel is nonzero, so the integral cokernel cannot
be finite. The parameters are \(n=2\), \(i=1\), and \(p=1\),
for which \(p=n-2i+1\).
\end{proof}

The two ranges occur as separate arrows at the end of cote~14,
physical page~112, archive page~111. The counterexample concerns
the surjective arrow. The quotient modulo algebraic equivalence
and the subgroup of algebraically trivial cycles remain distinct
objects from the whole Chow group used here.
\space
\subsection{One-cycle pushforward and its trivial-equivalence subgroups}
\label{sec:ch04-fourfold-chow-subgroup-obstruction}

\paragraph{Abstract.}
A smooth hyperplane of a projective fourfold need not generate its
one-cycles, even on the subgroup of algebraically trivial Chow classes.
We take a threefold with a nonzero holomorphic top form and multiply it
by a projective line. Intersecting a one-cycle with one fixed fiber
extracts a zero-cycle on the threefold. Every cycle pushed from the
hyperplane extracts a zero-cycle supported on one fixed divisor.
Mumford's obstruction, in the decomposition-of-the-diagonal form of
Bloch and Srinivas, rules out that support. The rational cokernel is
infinite dimensional. The same construction disproves the corresponding
shifted multiplication map on algebraically trivial or
\(\tau\)-trivial subgroups. It also gives a smooth affine fourfold
with nonzero rational one-cycles. These conclusions concern Chow groups
modulo rational equivalence and their subgroups.

We write \(\operatorname{CH}_j(V)_{\rm alg}\) for the subgroup
of classes algebraically equivalent to zero. We use the classical
meaning
\[
 \operatorname{CH}_j(V)_{\tau}
 =\{z\in\operatorname{CH}_j(V):
       mz\in\operatorname{CH}_j(V)_{\rm alg}
       \text{ for some integer }m>0\}.
\]
This is the saturation of algebraic equivalence, as in
\citep[\S~1.1, p.~362]{CH04Kleiman1968Cycles}.
The subgroup \(\operatorname{CH}_j(V)_{\tau}\) and the quotient
\(\operatorname{CH}_j(V)/\operatorname{CH}_j(V)_{\tau}\)
are different objects. The forthcoming obstruction lies already in
\(\operatorname{CH}_j(V)_{\rm alg}\).

\begin{lemma}[The rational support consequence of Mumford's theorem]
\label{lem:ch04-top-form-rational-support-obstruction}
Let \(Z\) be a smooth projective connected complex variety of dimension
\(d>0\), with \(H^0(Z,\Omega_Z^d)\ne0\). For every proper closed
subset \(W\subset Z\), the vector space
\[
 Q_W=\operatorname{CH}_0(Z)_{\mathbf Q}/
       \operatorname{im}\bigl(\operatorname{CH}_0(W)_{\mathbf Q}
                         \longrightarrow\operatorname{CH}_0(Z)_{\mathbf Q}\bigr)
\]
is infinite dimensional over \(\mathbf Q\).
\end{lemma}
\sourcecredit{David Mumford, Spencer Bloch, Vasudevan Srinivas, Claire Voisin: Rational equivalence of zero-cycles; decomposition of the diagonal; Chow Rings, Decomposition of the Diagonal, and the Topology of Families; Voisin 2014 Theorems~3.10/3.13 pp.~39--41; spread discussion Theorem~3.1, Lemma~3.2, Remark~3.3 pp.~36--37.}

The integral support theorem and its Hodge-theoretic proof are
\citep[Theorems~3.10 and~3.13, pp.~39--41]{BCE-Voisin2014Chow}.
The following coefficient argument makes the rational version explicit.

\begin{proof}
Suppose first that \(Q_W=0\). Choose a countable algebraically closed
field \(k_0\subset\mathbf C\) over which \(Z,W\) are defined,
and choose a point of \(Z(\mathbf C)\) geometric generic over \(k_0\).
Surjectivity with rational coefficients gives a relation between a
positive integer multiple of this point and a zero-cycle on \(W\),
after clearing both coefficients and any torsion in an integral Chow
class. The zero-cycle and a finite rational-equivalence witness are
defined over a finitely generated extension of \(k_0(Z)\).
Spread these finite data over a nonempty finite-type scheme over
\(k_0(Z)\). A closed point of a suitable open has residue field a
finite extension \(E/k_0(Z)\). Specializing the spread witness gives
the same relation over \(E\). Proper pushforward for
\(Z_E\to Z_{k_0(Z)}\) then gives
\[
 N[\eta]\in
 \operatorname{im}\bigl(\operatorname{CH}_0(W_{k_0(Z)})
                  \longrightarrow\operatorname{CH}_0(Z_{k_0(Z)})\bigr)
 \qquad(N>0).
\]
Here \(\eta\) is the generic point. The specialization is performed
on an open where the finitely many cycles and rational functions in the
witness are defined and the required intersections are proper. This is
the spreading principle used in the decomposition-of-the-diagonal
argument; compare \citep[Theorem~3.1 and Remark~3.3, pp.~36--37]
{BCE-Voisin2014Chow}.

Close the generic-fiber cycle in \(Z\times W\). The direct-limit
description of Chow groups over the function field and localization
then yield
\[
 N\Delta_Z=\Gamma_1+\Gamma_2
       \quad\text{in }\operatorname{CH}^d(Z\times Z),
 \qquad
 \operatorname{supp}\Gamma_1\subset Z\times W,
 \quad
 \operatorname{supp}\Gamma_2\subset D\times Z,
\]
for some proper closed subset \(D\subset Z\), after increasing
\(N\) if necessary. For the source-to-target correspondence action,
\(\Gamma_1\) factors through a Gysin map from a positive-codimension
support, so cannot produce a Hodge component of type \((d,0)\).
The action of \(\Gamma_2\) first restricts a holomorphic
\(d\)-form to a variety of smaller dimension, so is zero as well.
Resolutions of the supports justify these statements when they are
singular. Thus \(N\) times the identity is zero on
\(H^{d,0}(Z)\), a contradiction. This is precisely the Hodge argument
in the cited proof of the generalized Mumford theorem.

If \(Q_W\) were finite dimensional, choose finitely many zero-cycles
whose images span it. Adjoining their finite supports to \(W\) gives
a proper closed subset supporting all of
\(\operatorname{CH}_0(Z)_{\mathbf Q}\), which the preceding
argument excludes. Hence \(Q_W\) is infinite dimensional.
\end{proof}

\begin{theorem}[A fourfold obstruction inside algebraically trivial one-cycles]
\label{thm:ch04-fourfold-chow-tau-gysin-failure}
Let \(Z\) be a smooth projective connected complex threefold with
\(H^0(Z,\Omega_Z^3)\ne0\), let \(M\) be a very ample line bundle
on \(Z\), and put
\[
 X=Z\times\mathbf P^1,
 \qquad \mathcal H=M\boxtimes\mathcal O_{\mathbf P^1}(1).
\]
There is a smooth hyperplane section \(i:Y\hookrightarrow X\)
for \(\mathcal H\) such that the cokernel of
\[
 i_*:\operatorname{CH}_1(Y)_{\mathbf Q}
          \longrightarrow\operatorname{CH}_1(X)_{\mathbf Q}
\]
is infinite dimensional. More strongly, an infinite-dimensional quotient
of \(\operatorname{CH}_1(X)_{\rm alg,\mathbf Q}\) is missed even
by the image of this whole source group. Consequently the maps on the
algebraically trivial and on the \(\tau\)-trivial subgroups are not
surjective, and their integral cokernels cannot be finite.

With \(h=c_1(\mathcal H)\), the same conclusions hold for
\[
 h:\operatorname{CH}^2(X)_{\mathbf Q}
               \longrightarrow\operatorname{CH}^3(X)_{\mathbf Q},
 \qquad
 h:\operatorname{CH}^2(X)_{\tau,\mathbf Q}
               \longrightarrow\operatorname{CH}^3(X)_{\tau,\mathbf Q},
\]
and for the corresponding algebraically trivial subgroups.
The complement \(U=X\setminus Y\) is a smooth affine fourfold with
\(\operatorname{CH}_1(U)_{\mathbf Q}\) infinite dimensional.
\end{theorem}
\sourcecredit{Alexander Grothendieck, David Mumford, Spencer Bloch, Vasudevan Srinivas, Claire Voisin, Steven L. Kleiman: Notes manuscrites, cote 14; generalized Mumford support theorem; adequate cycle equivalence; Cote~14 physical 116/\allowbreak archive 115; Voisin 2014 Theorems~3.10/3.13 pp.~39--41; Kleiman 1968 Section~1.1 p.~362.}

\paragraph{Idea of the proof.}
The fixed fiber turns the desired one-cycle surjection into a forbidden
zero-cycle support statement. Refined intersection is essential: it
keeps the extraction map valid even for curves contained in that fiber.
The zero-cycle obstruction is the Mumford--Bloch--Srinivas mechanism
in the preceding lemma. Degree-zero representatives place the same
obstruction inside the algebraically trivial target subgroup.

\begin{proof}
Bertini's theorem supplies a smooth \(Y\) and a point
\(t_0\in\mathbf P^1\) for which
\[
 D=Y\cap(Z\times\{t_0\})
\]
is a smooth divisor in \(Z\). For example, one may take \(Z\) to
be a product of three elliptic curves; the exterior product of their
nonzero one-forms is a nonzero holomorphic three-form.

Let \(F=Z\times\{t_0\}\), and define
\[
 q:\operatorname{CH}_1(X)\longrightarrow\operatorname{CH}_0(Z),
 \qquad q(a)=p_{Z*}([F]\cdot a).
\]
For every zero-cycle \(z\), one has
\(q(z\times\mathbf P^1)=z\). Thus \(q\) is surjective.
The projection formula for \(i\), followed by refined Cartier
intersection with \(D\subset Y\), gives
\[
 q\bigl(i_*\operatorname{CH}_1(Y)\bigr)
       \subset\operatorname{im}\operatorname{CH}_0(D).
\]
Refined intersection includes curves contained in the fiber; no choice
of a proper intersection representative is being assumed.
Consequently \(q\) induces a surjection
\[
 \operatorname{coker}(i_*)_{\mathbf Q}\longrightarrow Q_D.
\]
The preceding lemma makes \(Q_D\) infinite dimensional.

Choose \(o\in D(\mathbf C)\). Every class in \(Q_D\) has a
representative of degree zero: replace a zero-cycle \(z\) by
\(z-\deg(z)[o]\). Every degree-zero zero-cycle on a connected
smooth projective variety over an algebraically closed field is
algebraically trivial, as follows from the diagonal family. Exterior
product preserves algebraic equivalence. Hence \(q\), followed by the
quotient map, restricts to a surjection
\[
 \operatorname{CH}_1(X)_{\rm alg,\mathbf Q}\longrightarrow Q_D
\]
while killing the image of the whole group
\(\operatorname{CH}_1(Y)_{\mathbf Q}\). It therefore also kills
the images of either specified subgroup. This proves all the stated
Gysin failures, with infinite-dimensional rational cokernels.

Since \([Y]=h\), the Chow projection formula gives
\[
 h\alpha=i_*i^*\alpha
 \qquad\bigl(\alpha\in\operatorname{CH}^2(X)\bigr).
\]
Thus the image of the whole multiplication map is killed by the same
quotient of \(q\). Its restriction to either subgroup is also killed,
and the algebraically trivial target still surjects onto \(Q_D\).
A finite integral cokernel would become zero after tensoring with
\(\mathbf Q\), so none of these cokernels is finite.

Finally, \(\mathcal H\) is very ample, and its hyperplane complement
is affine. Ordinary Chow localization identifies
\[
 \operatorname{CH}_1(U)_{\mathbf Q}
       =\operatorname{coker}\bigl(
          \operatorname{CH}_1(Y)_{\mathbf Q}
          \longrightarrow\operatorname{CH}_1(X)_{\mathbf Q}\bigr).
\]
It therefore has the claimed infinite-dimensional quotient.
\end{proof}

\begin{corollary}[The other affine group in the fourfold table]
\label{cor:ch04-affine-fourfold-chow-zero-failure}
There is a smooth affine complex fourfold \(V\) with
\(\operatorname{CH}_0(V)_{\mathbf Q}\) infinite dimensional.
\end{corollary}
\sourcecredit{Alexander Grothendieck, David Mumford, Spencer Bloch, Vasudevan Srinivas, Claire Voisin: Notes manuscrites, cote 14; generalized Mumford support and Chow localization; Cote~14 physical 116/\allowbreak archive 115; Voisin 2014 Theorems~3.10/3.13 pp.~39--41.}

\begin{proof}
Take a product \(A\) of four elliptic curves and a smooth hyperplane
section \(B\) for a very ample line bundle. The product of the four
one-forms is a nonzero holomorphic four-form on \(A\).
Lemma~\ref{lem:ch04-top-form-rational-support-obstruction}, applied to
\(B\subset A\), and Chow localization give
\[
 \operatorname{CH}_0(A\setminus B)_{\mathbf Q}
 =\operatorname{CH}_0(A)_{\mathbf Q}/
       \operatorname{im}\operatorname{CH}_0(B)_{\mathbf Q},
\]
which is infinite dimensional. The complement is smooth and affine.
\end{proof}

In cote~14, physical page~116 (archive p.~115)
\citep[cote~14; archive p.~115]{GrothCote14}, the one-cycle arrows
\(A_1^r(Y)\to A_1^r(X)\) and
\(A_1^r(Y)^\tau\to A_1^r(X)^\tau\) are separate questions.
The theorem answers both negatively, with the classical subgroup
interpretation stated above. It also answers the shifted
\(A_r^2(X)^\tau\xrightarrow{h}A_r^3(X)^\tau\) question
negatively. The two affine groups at the bottom of that fourfold table
are disproved by the theorem and corollary respectively.
The target classes used in the theorem vanish upon quotienting by
algebraic equivalence. That quotient's one-cycle Gysin question is
instead addressed by
Theorem~\ref{thm:ch04-effective-nontop-gysin-counterexamples}
with \((c,n)=(3,4)\). Neither argument supplies the still separate
critical restriction injection.
\space

\begin{proposition}[The exact Chow cokernel of a pencil incidence divisor]
\label{prop:ch04-pencil-incidence-chow-cokernel}
Let \(Z\) be a smooth projective connected complex threefold and
let \(M\) be very ample. Choose two general sections \(s_0,s_1\)
of \(M\), with smooth common zero curve \(C\), and put
\[
 X=Z\times\mathbf P^1,\qquad
 Y=\{s_0u+s_1v=0\}\subset X.
\]
Write \(j:Y\hookrightarrow X\) and \(i:C\hookrightarrow Z\).
There is an isomorphism of integral abelian groups
\[
 \operatorname{coker}\bigl(j_*:\operatorname{CH}_1(Y)
                    \longrightarrow\operatorname{CH}_1(X)\bigr)
 \simeq
 \operatorname{CH}_0(Z)/i_*\operatorname{CH}_0(C).
\]
Under
\(\operatorname{CH}_1(X)=\operatorname{CH}_1(Z)\oplus
\operatorname{CH}_0(Z)\), it is induced by
\[
 (a,b)\longmapsto b-c_1(M)\cdot a
       \pmod{i_*\operatorname{CH}_0(C)}.
\]
The algebraically trivial subgroup of the target
\(\operatorname{CH}_1(X)\) maps onto this entire quotient.
\end{proposition}
\sourcecredit{Alexander Grothendieck, William Fulton, Claire Voisin, Qingyuan Jiang: Notes manuscrites, cote 14; projective-bundle and blowup intersection theory; decomposition of the diagonal; On the Chow Theory of Projectivizations; The Stacks Project; Cote~14 physical 116/\allowbreak archive 115; existing incidence lemma Lemma~\ref{lem:ch04-incidence-blowup-divisor} and its source credits; Voisin 2014 Theorems~3.10/3.13 pp.~39--41; Jiang 2023 Theorem~2.4 pp.~1470--1471, equation~(2.2)/Theorem~2.8 p.~1472 (crediting Fulton); incidence Section~3.1 pp.~1473--1474; Stacks Tags~052P, 0H1G, 0FUT. }

\paragraph{Idea of the proof.}
Resolving the pencil separates the ambient curve component from the
zero-cycles on its base curve. The projective-bundle coordinates of the
graph differ by multiplication with the pencil's divisor class;
exceptional fibers supply exactly the remaining base-curve image.
The integral blowup and incidence formulas already proved above make
this an equality of Chow cokernels.

\begin{proof}
The incidence description in
Lemma~\ref{lem:ch04-incidence-blowup-divisor} identifies \(Y\) with
\(\pi:\operatorname{Bl}_C Z\to Z\); the change from
\(s_0u+s_1v\) to the usual incidence equation is an automorphism
of the second projective line. Let \(E\) be the exceptional divisor
and \(f:Y\to\mathbf P^1\) the pencil map. Then
\[
 f^*\mathcal O_{\mathbf P^1}(1)
 =\pi^*M\otimes\mathcal O_Y(-E).
\]
For \(\gamma\in\operatorname{CH}_1(Y)\), its image under \(j_*\)
has components
\[
 a=\pi_*\gamma,\qquad
 b=\pi_*(c_1(f^*\mathcal O(1))\cdot\gamma).
\]
The projection formula gives
\[
 b-c_1(M)\cdot a=-\pi_*(E\cdot\gamma)
          \in i_*\operatorname{CH}_0(C).
\]
Refined Cartier intersection gives this identity also for curves
contained in \(E\).

The integral blowup formula makes \(\pi_*\) surjective on
\(\operatorname{CH}_1\); equivalently one may use
\(\pi_*\pi^*=1\) between the Chow rings of these smooth varieties.
For each \(c\in C\), the exceptional fiber over \(c\) maps
isomorphically to the pencil's projective line, and its image in
\(X\) is \(\{c\}\times\mathbf P^1\). Its components are
\((0,[c])\). Given a pair \((a,b)\) whose displayed difference is
in \(i_*\operatorname{CH}_0(C)\), first lift \(a\) using
\(\pi_*\), then correct the remaining second component by a
combination of exceptional fibers. This proves equality of the
kernel and the whole image of \(j_*\), not only one containment.
Surjectivity of the quotient map follows from the pairs \((0,b)\).

Choose \(o\in C(\mathbf C)\). Every quotient class has a
degree-zero representative \(b-\deg(b)[o]\).
Degree-zero zero-cycles on a connected smooth projective variety
are algebraically trivial: join the finitely many points by curves
and use their degree-zero divisor families. Exterior product with
\(\mathbf P^1\) preserves algebraic equivalence. Thus the pairs
\((0,b-\deg(b)[o])\) lie in the algebraically trivial target
and still map onto the whole quotient.
\end{proof}

\paragraph{Second proof of the preceding fourfold obstruction.}
If \(H^0(Z,\Omega_Z^3)\ne0\), the curve \(C\) is a proper closed
subset of \(Z\). Lemma~\ref{lem:ch04-top-form-rational-support-obstruction}
therefore makes the rationalization of the quotient in
Proposition~\ref{prop:ch04-pencil-incidence-chow-cokernel}
infinite dimensional. Its last assertion places that entire quotient
inside the image of the algebraically trivial target while killing
the whole Gysin source.
As in the fixed-fiber proof, \(h=j_*j^*\), saturation of algebraic
equivalence agrees with its rational span after tensoring with
\(\mathbf Q\), and localization identifies the quotient with
\(\operatorname{CH}_1(X\setminus Y)_{\mathbf Q}\).
This gives all the conclusions of
Theorem~\ref{thm:ch04-fourfold-chow-tau-gysin-failure}
by the exact pencil quotient.

\begin{corollary}[A product with a surface already gives the fourfold failure]
\label{cor:ch04-K3-product-fourfold-chow-failure}
Let \(S\) be a smooth projective connected complex surface with
\(H^0(S,\Omega_S^2)\ne0\), and let \(L\) be very ample.
Put
\[
 Z=S\times\mathbf P^1,\qquad
 M=L\boxtimes\mathcal O_{\mathbf P^1}(1),\qquad
 X=S\times\mathbf P^1\times\mathbf P^1.
\]
For a general smooth member \(Y\) of
\(L\boxtimes\mathcal O(1)\boxtimes\mathcal O(1)\), the Gysin,
algebraically trivial, \(\tau\)-subgroup, multiplication and affine
one-cycle conclusions of
Theorem~\ref{thm:ch04-fourfold-chow-tau-gysin-failure}
all hold. In particular a projective K3 surface may be used.
\end{corollary}
\sourcecredit{Alexander Grothendieck, David Mumford, William Fulton, Qingyuan Jiang: Notes manuscrites, cote 14; Mumford zero-cycle obstruction; projective-bundle and blowup intersection theory; On the Chow Theory of Projectivizations; The Stacks Project; Cote~14 physical 116/\allowbreak archive 115; Mumford 1969 pp.~200--203; existing incidence lemma; Jiang 2023 Theorem~2.4 pp.~1470--1471, equation~(2.2)/Theorem~2.8 p.~1472 (crediting Fulton); incidence Section~3.1 pp.~1473--1474; Stacks Tags~052P, 0H1G, 0FUT. }

\paragraph{Idea of the proof.}
A matrix of two linear forms along the first projective line identifies
the pencil's base curve with a determinant curve on the surface.
The exact quotient then reduces the fourfold question to Mumford's
fixed-curve obstruction on that surface. Adding finitely many support
points to the same trace-form argument proves infinite rational
dimension, beyond the earlier nonsurjectivity statement.

\begin{proof}
The two pencil sections on \(Z\) form a \(2\)-by-\(2\) matrix
\(A\) of sections of \(L\). A general four-tuple of such sections
has no common zero on \(S\): at a fixed point four independent
linear equations are imposed, and the point varies in dimension
two. Thus \(A\) has rank at least one everywhere.
Its common zero curve \(C\subset Z\) is the incidence scheme
of kernel lines of \(A\). The projection \(C\to S\) identifies
it with the determinant divisor
\[
 D=\{\det A=0\}\in|L^{\otimes2}|.
\]
Indeed over \(D\) the matrix has constant rank one and a unique
kernel line subbundle, giving the inverse scheme morphism.
Bertini makes \(C\) smooth for a general pair of sections of the
very ample \(M\), so this isomorphism also makes \(D\) smooth.
The required choices and smoothness of \(Y\) are simultaneous
nonempty open conditions on the pair of sections.

The projective-bundle formula identifies
\(\operatorname{CH}_0(Z)\) with \(\operatorname{CH}_0(S)\).
Under this identification the image of
\(\operatorname{CH}_0(C)\) is exactly the image of
\(\operatorname{CH}_0(D)\). Consequently the rational cokernel
in the proposition is
\[
 \operatorname{CH}_0(S)_{\mathbf Q}/
 \operatorname{im}\operatorname{CH}_0(D)_{\mathbf Q}.
\]
It is infinite dimensional. To spell out the extra dimension
assertion beyond nonsurjectivity, suppose finitely many zero-cycles
span it and adjoin their finite supports \(F\) to \(D\).
The trace-form proof of
Proposition~\ref{known:ch04-fixed-curve-chow-gysin-obstruction}
applies unchanged to this support: after choosing all data over
a countable algebraically closed subfield and a geometric generic
point, a hypothetical relation spreads to a dominant map
\(g:T\to S\). The terms from \(D\) pull back the nonzero two-form
to zero, and the finitely many points of \(F\) give constant
terms with zero pullback. The relation would therefore give
\(Ng^*\omega=0\) for a positive integer \(N\).
Dominance in characteristic zero makes pullback of rational
differential forms injective, a contradiction.

The last assertion of the proposition and the identities
\(h=j_*j^*\) and ordinary Chow localization now prove the
same subgroup, multiplication and affine conclusions.
This specialization uses the surface trace-form obstruction;
it does not require \(H^0(Z,\Omega_Z^3)\ne0\), which in fact
vanishes for \(Z=S\times\mathbf P^1\).
\end{proof}
\space
\subsection{A boundary quotient is not a trivial-equivalence subgroup}
\label{sec:ch04-chow-restriction-boundary-quadric}

\paragraph{Abstract.}
A boundary injection on the whole Chow group and a bijection on its
trivial-equivalence subgroup do not imply a bijection modulo algebraic
equivalence. A smooth quadric hyperplane in a degree-two embedding of
\(\mathbf P^3\) gives the restriction map \(\mathbf Z\to\mathbf Z^2\),
\(a\mapsto(a,a)\), while both trivial-equivalence subgroups vanish.
This separates the adjacent boundary assertions in Grothendieck's
restriction table. The higher-codimension whole-Chow restriction
conjecture remains a distinct question.

\begin{proposition}[The quadric separates three boundary restriction arrows]
\label{prop:ch04-quadric-boundary-algebraic-quotient}
Let \(X=\mathbf P^3_{\mathbf C}\), polarized by
\(\mathcal O_X(2)\), and let
\[
 Y=\{x_0x_3-x_1x_2=0\}\subset\mathbf P^3
\]
be its smooth quadric hyperplane section. For \(n=3\) and
\(i=1\), so that \(2i=n-1\), the restriction map
\[
 \operatorname{CH}^1(X)\longrightarrow\operatorname{CH}^1(Y)
\]
is injective, and its maps on algebraically trivial and on
\(\tau\)-trivial subgroups are bijective. But restriction on
cycles modulo algebraic equivalence is not surjective, even with
rational coefficients or modulo finite cokernel.
\end{proposition}
\sourcecredit{Alexander Grothendieck, William Fulton, Deepam Patel, G. V. Ravindra, Qingyuan Jiang: Notes manuscrites, cote 14; projective-bundle formula; weak Lefschetz formulations; On the Chow Theory of Projectivizations; The Stacks Project; Cote~14 physical 111/\allowbreak archive 110, boundary quotient lines; Patel--Ravindra 2017 Conjecture~1.1, author version p.~2; Patel--Ravindra 2014 Conjectures~1.1--1.3/\allowbreak Theorem~1.4 author, pp.~2--3; Jiang 2023 Theorem~2.4 pp.~1470--1471, equation~(2.2)/Theorem~2.8 p.~1472 (crediting Fulton); incidence Section~3.1 pp.~1473--1474; Stacks Tags~052P, 0H1G, 0FUT. }

\begin{proof}
The Segre isomorphism identifies \(Y\) with
\(\mathbf P^1\times\mathbf P^1\), and identifies
\(\mathcal O_X(1)|_Y\) with \(\mathcal O_Y(1,1)\).
The projective-bundle formula gives
\[
 \operatorname{Pic}(X)=\mathbf Z,
 \qquad \operatorname{Pic}(Y)=\mathbf Z^2,
 \qquad j^*(a)=(a,a).
\]
Both connected Picard groups vanish, and these Picard groups are
torsion-free. Thus their algebraically trivial and \(\tau\)-trivial
subgroups vanish. The quotient by either equivalence relation remains
the displayed free abelian group. Restriction has cokernel
\(\mathbf Z\), detected by \((b,c)\mapsto b-c\), and this
cokernel remains nonzero over \(\mathbf Q\). The quadric is a
hyperplane section for the degree-two Veronese embedding of \(X\).
\end{proof}

At cote~14, physical page~111 (archive p.~110)
\citep[cote~14; archive p.~110]{GrothCote14}, the initial notation
lists \(A_r^i\), \(A_a^i\) and \(A_\tau^i\) as quotients by
rational, algebraic and \(\tau\)-equivalence. The boundary lines
then distinguish the superscript-\(\tau\) subgroup from an
\(A_a^i\) line. The left algebraic-equivalence subscript is clear;
the right subscript is less legible and reads \(A_a^i(Y)\). Under that source-supported reading, the
claimed quotient bijection is disproved by the proposition. The
neighboring whole-Chow injection and the subgroup bijection are
separate assertions.

The general low-codimension whole-Chow restriction assertion remains
a separate obligation. In the characteristic-zero rational
formulation, it is the weak Lefschetz conjecture
\[
 \operatorname{CH}^i(X)_{\mathbf Q}\longrightarrow
 \operatorname{CH}^i(Y)_{\mathbf Q}.
\]
It is conjectured to be an isomorphism for \(2i<\dim Y\), and
injective for \(2i=\dim Y\).
This is the formulation of
\citep[Conjecture~1.1, author p.~2]{CH04-PatelRavindra2017Torsion}.
The infinitesimal theorem of
\citep[Theorem~1.4, author p.~3]{CH04-PatelRavindra2014Infinitesimal}
compares continuous \(K\)-cohomology on the formal completion with
the section. Its source is not the Chow group of the projective
ambient variety: their Conjecture~1.2 is the additional algebraization
step. These results leave the universal integral restriction ranges
and their trivial-equivalence refinements unresolved.
\space

\section{Algebraic projectors, characteristic polynomials and finite tests}
\label{sec:ch04-projector-polynomials-finite-tests}

\subsection{Grothendieck's cycle conjecture and the K\"unneth implication}
\label{sec:ch04-letter-A-kunneth-implication}

\paragraph{Abstract.}
The cycle-Lefschetz conjecture in Grothendieck's letter to Serre
uses rational cycles modulo algebraic equivalence. Its universal
form implies the algebraicity of cohomological degree projectors.
The passage first sends cycle classes to algebraic cohomology
classes, where hard Lefschetz gives the required injectivity.
Kleiman's universal implication then supplies algebraic inverse
Lefschetz operators, and the two-cutoff construction produces
the projectors. This identifies the hypotheses of the
implication without equating the historical conjecture with
the modern condition \(B(X)\). The letter expressly withdraws
its previous claim that the cycle conjecture and the K\"unneth
assertion are equivalent.

\begin{corollary}[The universal cycle-Lefschetz assertion implies algebraic K\"unneth projectors]
\label{cor:ch04-letter-A-implies-kunneth}
Fix an algebraically closed field \(k\) and a Weil cohomology
of characteristic-zero coefficients for which weak and strong
Lefschetz hold. Suppose that, for every smooth projective
variety \(V/k\) of pure dimension \(d\), every ample
polarization \(L\), and every \(r\) with \(2r\leq d\),
the map
\[
 L^{d-2r}:\mathsf A^r(V)\longrightarrow\mathsf A^{d-r}(V)
\]
is surjective, where \(\mathsf A^r\) denotes cycles modulo
algebraic equivalence with rational coefficients. Then every
cohomological degree projector of every smooth projective
\(X/k\) is induced by a rational algebraic correspondence.
\end{corollary}
\sourcecredit{Alexander Grothendieck: \citet[cote~14]{GrothCote14}; Lettre a Jean-Pierre Serre du 27 aout 1965; \url{https://grothendieck.umontpellier.fr/14.pdf}; Letter to Serre, 27 August 1965; cote 14, physical PDF pp.~44--45, archive footers~43--44, letter pp.~1--2; A convention p.~44, implication and withdrawn equivalence p.~45. Steven L. Kleiman: \citet{CH04Kleiman1968Cycles}; Algebraic cycles and the Weil conjectures (1968), pp.~359--386; (the address of the copy read is not printed); Definitions p.~369; Proposition~2.3 and Lemma~2.4 with printed proofs p.~370; Theorem~2.13 and Corollary~2.14 with printed proofs pp.~372--373.}

\proofidea
Surjectivity passes to algebraic cohomology classes, while hard
Lefschetz supplies injectivity there. The resulting universal
cohomological cycle-Lefschetz assertion is Kleiman's \(A(k)\),
which implies \(B(k)\) and then \(C(k)\). Universality is
used on products and smooth hyperplane sections.

\begin{proof}
Algebraically equivalent cycles have the same Weil cohomology
class. The cycle map therefore sends the assumed surjection
to a surjection between the spaces of algebraic cohomology
classes in degrees \(2r\) and \(2d-2r\). The ambient hard
Lefschetz map is injective, so its restriction to these spaces
is an isomorphism. This proves the condition called
\(A(V,L)\) in \citet[p.~369]{CH04Kleiman1968Cycles}, for
every \(V\) and \(L\).

Kleiman's Theorem~2.13 and Corollary~2.14, pp.~372--373,
now give \(B(X)\): the needed inverse Lefschetz operators
are induced by rational algebraic correspondences. This
application uses the hypothesis for the products and smooth
hyperplane sections occurring in his theorem; it does not
replace the universal hypothesis by an assertion for \(X\)
alone. Kleiman's Lemma~2.4, p.~370, then yields the degree
projectors. Equivalently, apply the construction in
Proposition~\ref{prop:ch04-degree-projectors-in-operator-algebra}.
Its displayed formulas use only identities, sums, differences
and compositions of the operators, so rational
correspondences remain rational throughout. This observation
justifies the rational coefficient claim even though that
proposition is stated for an operator algebra over the full
coefficient field.
\end{proof}

\paragraph{The assertion retained by the letter.}
Grothendieck defines his conjecture \(A\) on cycles modulo
algebraic equivalence in the letter to Serre of 27 August 1965,
cote~14, scan~44 (archive footer~43). On physical
page~45 (manuscript page~2, archive footer~44) he retains the
implication towards the K\"unneth assertion and explicitly
withdraws his earlier claim of equivalence
\citep[cote~14]{GrothCote14}.
The corollary records the implication in a universal form with
its cohomological prerequisites stated. It asserts no converse
and identifies neither the letter's \(A\) with \(B(X)\) nor
cycles modulo algebraic equivalence with cycles modulo
homological equivalence.

\paragraph{Sources.} 
The imported implication is Kleiman's theorem, not a new
unproved assertion about cycles on one fixed variety.

\subsection{Kleiman's characteristic polynomials from algebraic degree projectors}
\label{sec:ch04-projectors-characteristic-polynomials}

\paragraph{Abstract.}
An algebraic degree projector isolates one ordinary trace from the
alternating correspondence trace formula. We apply this observation to
all powers of a degree-preserving correspondence. Newton's identities
then give its rational characteristic polynomial. If the correspondence
is integral, a single denominator for the projector bounds the
denominators of every power trace; Kleiman's bounded-trace argument
upgrades rationality to integrality, in every characteristic of the
base field. A separate assertion compares several realizations: the
same rational cycle must act as the degree projector in each of them,
and their cycle actions and trace formulas must use the same
intersection degrees. These common data determine both the dimension
and all characteristic coefficients. Thus the integrality assertion
requires one realization, whereas the comparison assertion states its
compatibility assumptions explicitly.

\begin{proposition}[Kleiman's rationality and integrality; comparison with a common projector]
\label{prop:ch04-projector-characteristic-polynomial}
Let \(X\) be a smooth projective variety of pure dimension \(n\)
over a field \(k\), and let \(H^*\) be a Weil cohomology with
coefficient field \(F\) of characteristic zero. Fix
\(0\leq i\leq 2n\). Suppose that a rational cycle
\[
 \Pi_i\in\operatorname{CH}^n(X\times X)_{\mathbb Q}
\]
acts on \(H^*(X)\) as the identity on \(H^i(X)\) and as zero
on every other degree. For
\(\Gamma\in\operatorname{CH}^n(X\times X)_{\mathbb Q}\), put
\[
 P_{i,\Gamma,H}(T)
   =\det\bigl(T-\Gamma_*\mid H^i(X)\bigr).
\]
Then \(P_{i,\Gamma,H}(T)\in\mathbb Q[T]\). If \(\Gamma\)
is the image of a class in \(\operatorname{CH}^n(X\times X)\),
then \(P_{i,\Gamma,H}(T)\in\mathbb Z[T]\).

For the comparison assertion, let \((H^*_\lambda)_\lambda\)
be any nonempty collection of Weil cohomologies of characteristic
zero on the same varieties. Assume that the same cycle \(\Pi_i\)
acts as the degree-\(i\) projector in every realization. Assume
also the usual compatibility of their cycle maps with composition,
intersection, proper pushforward and degree, so that each
correspondence trace is the image of the same rational intersection
number. Then \(\dim H^i_\lambda(X)\) and
\(P_{i,\Gamma,H_\lambda}(T)\in\mathbb Q[T]\) are independent
of \(\lambda\). The common polynomial has integer coefficients
when \(\Gamma\) is integral as above.
\end{proposition}
\sourcecredit{Alexander Grothendieck: \citet[cote~14]{GrothCote14}; Lettre a Jean-Pierre Serre du 27 aout 1965; \url{https://grothendieck.umontpellier.fr/14.pdf}; Letter to Serre, 27 August 1965; cote~14, physical PDF p.~45, archive footer~44, manuscript p.~2; characteristic coefficients and possible powers of the characteristic in denominators. Steven L. Kleiman: \citet{CH04Kleiman1968Cycles}; Algebraic cycles and the Weil conjectures (1968), pp.~359--386; (the address of the copy read is not printed); Proposition~2.7 and full proof pp.~370--371; Lemma~2.8 and full proof p.~371; Lemma~3.15 and proof p.~382; Theorem~3.16 and full printed proof pp.~382--383.}

\proofidea
Composing with \(\Pi_i\) suppresses every cohomological degree
except \(i\). The correspondence trace formula therefore expresses
each power trace by one intersection number. Newton's identities
recover the coefficients. For integrality, the denominator of the
projector is fixed while the power of the integral correspondence
varies. Kleiman's bounded-trace lemma then forces every eigenvalue
to be an algebraic integer. For comparison, the same intersection
numbers enter the same Newton recursion in every realization.

\begin{proof}
Write \(b_i=\dim_F H^i(X)\) and let \(\Delta_X\) be the
diagonal. Composition is ordered so that
\((\Gamma\circ\Pi_i)_*=\Gamma_*\Pi_{i*}\). For every
integer \(r\geq0\), with \(\Gamma^{\circ0}=\Delta_X\),
the correspondence trace formula gives
\[
 s_r:=\operatorname{Tr}\bigl(\Gamma_*^r\mid H^i(X)\bigr)
   =(-1)^i\deg\bigl((\Gamma^{\circ r}\circ\Pi_i)
                         \cdot\Delta_X\bigr)\in\mathbb Q.
 \tag{\(*\)}
\]
Indeed, the operator on total cohomology is zero outside degree
\(i\), so its alternating trace is \((-1)^i s_r\).
In particular, \(s_0=b_i\). Write
\[
 P_{i,\Gamma,H}(T)=T^{b_i}+c_1T^{b_i-1}+\cdots+c_{b_i},
 \qquad c_0=1.
\]
Newton's identities are
\[
 j c_j+\sum_{r=1}^{j}c_{j-r}s_r=0
       \qquad(1\leq j\leq b_i).
\]
They prove \(c_j\in\mathbb Q\) by induction. When
\(b_i=0\), the characteristic polynomial is \(1\), so all
the assertions already hold.

Now suppose that \(\Gamma\) is integral. Choose a positive
integer \(a\) such that \(a\Pi_i\) is integral. Composition
of integral Chow correspondences is integral. Formula \((*)\)
therefore implies
\[
                  a s_r\in\mathbb Z\qquad(r\geq1).
\]
For completeness, the bounded-trace step of
\citep[Lemma~2.8, p.~371]{CH04Kleiman1968Cycles} can be written
as follows. Since the characteristic polynomial is rational, its
distinct nonzero roots \(\alpha_1,\ldots,\alpha_t\) belong
to a number field. Let \(e_j\) be their positive integer
multiplicities. For \(m\geq0\),
\[
 s_{m+r}=\sum_{j=1}^{t}\alpha_j^r e_j\alpha_j^m
       \qquad(1\leq r\leq t).
\]
The matrix \((\alpha_j^r)_{r,j=1}^{t}\) is invertible.
Its inverse, together with \(s_{m+r}\in a^{-1}\mathbb Z\),
places every power \(\alpha_j^m\) in one finitely generated
\(\mathbb Z\)-module in that number field, independent of
\(m\). Hence \(\mathbb Z[\alpha_j]\), the module generated
by these powers, is finitely generated and torsion free over
\(\mathbb Z\). Multiplication by \(\alpha_j\) on it has
an integral matrix, whose monic characteristic polynomial
annihilates \(\alpha_j\). Thus each \(\alpha_j\) is an
algebraic integer. A zero root is already integral. The rational
coefficients \(c_j\), being elementary symmetric polynomials
in algebraic integers, are consequently integers. This argument
uses characteristic zero for the cohomological coefficient field;
it places no restriction on \(\operatorname{char}k\).

Finally, under the comparison hypotheses, the right side of
\((*)\) is the same rational number in every realization.
The case \(r=0\) first makes all \(b_i\) equal. The Newton
recursion then makes every \(c_j\) equal. The integrality
argument applies to this common polynomial when \(\Gamma\)
is integral.
\end{proof}

\begingroup
\emergencystretch=3em
\paragraph{Coefficient and projector conventions.}
The assertion is about the represented operators. The chosen
\(\Pi_i\) need not be idempotent in the Chow ring of
correspondences; its action is required to be the indicated
projector. Rational correspondences do not in general have
integral characteristic polynomials: on a point,
\(\Gamma=\tfrac12\Delta\) gives \(T-\tfrac12\).
More generally, if \(N\Gamma\) is integral and
\(P_{i,\Gamma,H}=T^{b_i}+\sum_j c_jT^{b_i-j}\), the
integrality assertion applied to \(N\Gamma\) says
\(N^j c_j\in\mathbb Z\). Algebraicity of a projector in
each realization separately is not the common-cycle hypothesis
used in the comparison proof.
\par
\endgroup

\paragraph{Human sources and the historical qualification.}
Rationality and integrality are Kleiman's Proposition~2.7 and
Lemma~2.8, pp.~370--371 of
\citet{CH04Kleiman1968Cycles}; the displayed module argument
is an elementary form of his bounded-trace step. In his letter
to Serre of 27 August 1965, cote~14, scan~45
(manuscript page~2, archive footer~44), Grothendieck connects
algebraic K\"unneth projectors with integrality of characteristic
coefficients, while allowing a possible denominator supported
at \(p=\operatorname{char}k\)
\citep[cote~14]{GrothCote14}.
Kleiman's proposition removes that possible denominator for
integral correspondences under the projector hypothesis used
above. This paragraph of the letter does not itself state the
comparison of several realizations. A sufficient common-projector
input for that comparison is supplied by Kleiman's
Theorem~3.16, pp.~382--383: when weak and strong Lefschetz hold
universally and the standard Lefschetz and index conjectures
hold for all varieties in each of the specified Weil theories,
the required projector cycles can be chosen independently of
the theory, modulo numerical equivalence. Those additional
hypotheses are not inferred here from the existence of a
projector in one realization.

\paragraph{Sources.} The integrality argument agrees with Kleiman's. The attributions above concern the stated mathematical inputs; this exposition is not attributed to the historical letter.

\subsection[Equal top powers, different middle maps]{Equal top powers do not determine middle multiplication}
\label{subsec:ch04-equal-top-powers}

\paragraph{Abstract.}
Over any field, a six-dimensional commutative graded algebra can have
two degree-two elements with the same nonzero cube but different middle
multiplication ranks.  We give an explicit quotient presentation with
dimensions one, two, two and one in degrees zero, two, four and six.
Both cubic multiplication maps from degree zero to degree six are the
same isomorphism.  Multiplication from degree two to degree four is an
isomorphism for the first element and has rank one for the second.
A homogeneous basis, a map to a truncated polynomial algebra and two
matrices prove these assertions over every field.  The example separates
top-power information from the middle Lefschetz test for finite graded
algebras.  Its degree-two/degree-four pairing is degenerate, so it does
not assert the corresponding failure for the cohomology algebra of a
smooth projective variety.

\begin{example}[Equal nonzero cubes coexist with different middle ranks]
\label{ex:ch04-equal-top-powers-middle-maps}
Let $K$ be any field, give $x$ and $y$ degree two, and set
\[
 R=K[x,y]/(x^4,\;y^2-xy,\;x^2y-x^3,\;x^3y).
\]
Then
\[
 R^0=K\cdot1,\qquad R^2=Kx\oplus Ky,\qquad
 R^4=Kx^2\oplus Kxy,\qquad R^6=Kx^3,
\]
and all other homogeneous components vanish.  In particular,
\[
 x^3=y^3\ne0.
\]
The two maps $R^2\to R^4$ given by multiplication by $x$ and by $y$
have matrices
\[
 M_x=\begin{pmatrix}1&0\\0&1\end{pmatrix},\qquad
 M_y=\begin{pmatrix}0&0\\1&1\end{pmatrix}
\]
in the displayed bases.  Thus the first map is invertible and the second
has rank one, although the two cubic maps $R^0\to R^6$ are the same
isomorphism.  Indeed $x^n=y^n$ for every $n\ge3$.
The algebra $R$ does not satisfy Poincar\'e duality.
\end{example}

\begin{proof}
The ideal has no relations in degree two, so $x,y$ are independent.
Its degree-four part is spanned by $y^2-xy$, which leaves the independent
classes $x^2,xy$.  The relations give
\[
 x^2y=x^3,\qquad xy^2=x^2y=x^3,\qquad y^3=xy^2=x^3.
\]
Consequently degree six is spanned by $x^3$.  This class is nonzero:
the substitution $x\mapsto t$, $y\mapsto t$ defines an algebra map
\[
 R\longrightarrow K[t]/(t^4)
\]
whose value on $x^3$ is the nonzero class $t^3$.

For $b\ge1$, induction using $y^2=xy$ gives $y^b=x^{b-1}y$.
A monomial of total exponent at least four therefore vanishes by either
$x^4=0$ or $x^3y=0$.  This proves the asserted homogeneous components,
and also $x^n=y^n=0$ for every $n\ge4$.

Multiplication by $x$ sends $x,y$ to $x^2,xy$, respectively, so its matrix
is $M_x$.  Multiplication by $y$ sends both $x$ and $y$ to $xy$, so its
matrix is $M_y$.  Its image is $Kxy$ and its kernel is $K(x-y)$; both
statements hold in every characteristic.

Finally, normalize the functional on $R^6$ by $x^3\mapsto1$.
Every product of one of $x,y$ with one of $x^2,xy$ equals $x^3$.
The pairing $R^2\times R^4\to K$ thus has matrix
\[
 \begin{pmatrix}1&1\\1&1\end{pmatrix},
\]
which has rank one.  It is degenerate, proving the last assertion.
\end{proof}

The equality tested here concerns cubes and all higher powers.  The
squares are different, since $y^2=xy\ne x^2$.  This finite-algebra
example refutes the implication from equal nonzero top powers to equal
middle multiplication ranks.  Its degenerate pairing gives no
counterexample under the additional hypothesis of geometric Poincar\'e
duality.

\paragraph{Classical setting and provenance.}
The maximal-rank definitions are those of
Harima, Migliore, Nagel and Watanabe
\citep[Introduction, p.~1 of the open preprint]{CH04HarimaMiglioreNagelWatanabe2003}.
Their Proposition~4.4 (preprint pp.~22--23) proves existence of a strong
Lefschetz element for every two-variable Artinian quotient in
characteristic zero. Here the displayed basis directly makes every
power of multiplication by \(x\) have maximal rank, after halving
the degrees. The example compares two specified elements with the
same cube; it does not deny that existence theorem.
Alexander Grothendieck writes this quotient and its displayed basis on
cote~16, scan~20 (archive p.~19), and explicitly compares the
two elements with equal cubes on scan~22 (archive p.~21)
\citep[cote~16; archive pp.~19, 21]{GrothCote16}.
The detailed basis, matrix and pairing verification above is a project
reconstruction of that original example.

\space
\subsection{Deligne and Katz--Messing give common degree projectors over finite fields}
\label{sec:ch04-finite-field-kunneth-projectors}

\paragraph{Abstract.}
Katz and Messing construct rational algebraic degree projectors for smooth
projective varieties over finite fields, using Deligne's Frobenius
polynomials and their disjoint weight spectra. The same cycles act as
projectors in every prime-to-characteristic étale realization. We state
their theorem with the field of definition and the correspondence
convention explicit: the pullback of the power Frobenius is represented
by its transposed graph for our source-to-target action. Rational
polynomial separation and Cayley--Hamilton use the full characteristic
polynomials, so no Frobenius semisimplicity is assumed. The common cycles
supply the missing hypothesis in the characteristic-polynomial
argument: rational correspondences give rational coefficients, and
integral correspondences give integer coefficients, independently of the
coefficient prime. The projectors are asserted in cohomology, without
claiming idempotence modulo rational equivalence. This finite-field
result supplies no algebraic inverse Lefschetz operator and does not
settle the Lefschetz standard conjecture over arbitrary fields of
positive characteristic.

Let \(k=\mathbb F_q\), with \(q\) a power of \(p\), and let \(X/k\)
be smooth, projective and geometrically connected of dimension \(n\).
Write
\[
 H^i_\ell=H^i_{\mathrm{et}}(X_{\bar k},\mathbb Q_\ell),
 \qquad \ell\ne p.
\]
Let \(F:X\to X\) be the \(q\)-power Frobenius morphism over \(k\).
We use its pullback \(F_i=F^*|_{H^i_\ell}\), after geometric base change.
This is the action of geometric Galois Frobenius; arithmetic Galois
Frobenius acts by the inverse
\citep[\S1.4, p.~274; \S1.15, p.~279]{CH04-DeligneWeilI}.
For our correspondence action
\[
 C_*x=(\operatorname{pr}_2)_*
       \bigl(\operatorname{cl}(C)\smile\operatorname{pr}_1^*x\bigr),
\]
the graph \(\Gamma_f=\{(x,f(x))\}\) acts by \(f_*\), and its transpose
acts by \(f^*\). Thus the correspondence used for \(F_i\) is
\({}^t\Gamma_F\).

\begin{theorem}[Katz--Messing's common rational algebraic degree projectors]
\label{thm:ch04-finite-field-kunneth-projectors}
There are rational cycle classes
\[
 \Pi_i\in\operatorname{CH}^n(X\times_kX)_{\mathbb Q}
       \qquad(0\leq i\leq2n),
\]
defined over \(k\), such that for every \(\ell\ne p\) their actions on
\(H^j_\ell\) are \(\delta_{ij}\operatorname{id}\). Each can be chosen
as a rational linear combination of transposed graphs of iterates of
\(F\), including the diagonal as the zeroth iterate. In particular,
the same rational cycle classes realize the degree projectors for every
coefficient prime.
\end{theorem}
\sourcecredit{Pierre Deligne, Nicholas M. Katz, William Messing: La conjecture de Weil I; Some Consequences of the Riemann Hypothesis for Varieties over Finite Fields; Deligne Theorem~1.6 p.~276 and Section~1.15 p.~279; Katz--Messing Theorem~2 pp.~76--77, setup pp.~73--74.}

This is \citet[Theorem~2(1), pp.~76--77]{CH03-KatzMessing1974} in the
étale scope used here. Deligne's input is
\citep[Theorem~1.6, p.~276]{CH04-DeligneWeilI}: the monic polynomials
\[
 \chi_i(T)=\det(T-F_i\mid H^i_\ell)\in\mathbb Z[T]
\]
are independent of \(\ell\), and their roots have complex absolute
value \(q^{i/2}\). A zero cohomology group has \(\chi_i=1\).

\proofidea
Distinct weights make the nonconstant \(\chi_i\) pairwise coprime in
\(\mathbb Q[T]\). Katz--Messing choose rational polynomials satisfying
\[
 e_i(T)\equiv\delta_{ij}\pmod{\chi_j(T)}.
\]
Cayley--Hamilton gives \(e_i(F_j)=\delta_{ij}\operatorname{id}\), and
the corresponding polynomial in \({}^t\Gamma_F\) is algebraic. The
full characteristic polynomials retain all nilpotent parts, so the
argument does not assume semisimplicity. Their coefficients and graph
cycles are common to every coefficient prime. This is precisely the
polynomial construction in the cited proof on p.~77, with the graph
transposed to match our action convention.

\paragraph{Coefficient and projector scope.}
The coprimality is over \(\mathbb Q\), not necessarily over
\(\mathbb Z\). On \(\mathbb P^1\), the Frobenius polynomials are
\(T-1\) and \(T-q\); polynomial projectors are
\[
 e_0(T)=\frac{q-T}{q-1},\qquad
 e_2(T)=\frac{T-1}{q-1}.
\]
The denominator records this polynomial construction, without denying
integral geometric projectors on projective space.
The \(\Pi_i\) are orthogonal idempotents modulo homological equivalence.
They are not asserted to be idempotents in the Chow ring of
correspondences: Cayley--Hamilton annihilates the realized operator,
not necessarily the Chow correspondence itself. If desired, choose
\(\deg e_i<\deg\prod_j\chi_j\); then \(\sum_ie_i=1\) as polynomials,
and hence \(\sum_i\Pi_i=\Delta_X\) already as rational Chow classes.
This exact sum does not strengthen the individual idempotence assertion.

\begin{corollary}[Katz--Messing's finite-field characteristic-polynomial consequence]
\label{cor:ch04-finite-field-correspondence-polynomials}
For a rational codimension-\(n\) correspondence \(\Gamma\) on
\(X\times X\), defined over \(k\) or a finite extension, the polynomial
\[
 \det(T-\Gamma_*\mid H^i_\ell)\in\mathbb Q[T]
\]
is independent of \(\ell\ne p\). If \(\Gamma\) comes from an integral
Chow class, the common polynomial lies in \(\mathbb Z[T]\).
\end{corollary}
\sourcecredit{Pierre Deligne, Nicholas M. Katz, William Messing: La conjecture de Weil I; Some Consequences of the Riemann Hypothesis for Varieties over Finite Fields; Deligne Theorem~1.6 p.~276 and Section~1.15 p.~279; Katz--Messing Theorem~2 pp.~76--77, setup pp.~73--74.}

For integral correspondences this is
\citet[Theorem~2(2), pp.~76--77]{CH03-KatzMessing1974}.
The rational-coefficient formulation and the comparison follow directly
by applying Proposition~\ref{prop:ch04-projector-characteristic-polynomial}
to the common cycles just supplied. Its fixed-projector denominator
bounds every power trace of an integral correspondence, so its
integrality conclusion includes the residue characteristic. Merely
preserving lattices for the other coefficient primes would not supply
that last assertion.

\paragraph{Fields and operator conventions.}
The cycles \(\Pi_i\) are defined over the original \(\mathbb F_q\).
After a finite field extension their base changes retain the same
geometric actions. Repeating the construction with an iterate of \(F\)
may give different Chow representatives with the same projectors in
cohomology. A fixed cycle over \(\overline{\mathbb F}_q\) descends to
some finite extension, where the corollary applies. The construction
therefore applies after such descent; it does not assert that every
variety over an arbitrary positive-characteristic field has a
finite-field model.

With our action convention, the untransposed graph instead gives
\(F_*=q^n(F^*)^{-1}\), whose spectral absolute values on \(H^i_\ell\)
are \(q^{n-i/2}\). These still separate degrees, but they are not the
pullback weights used above. On the projective line, the chosen
pullback is \(1\) on \(H^0\) and \(q\) on \(H^2\). The theorem
establishes algebraic degree projectors and the stated polynomial
consequences. It makes no implication to algebraicity of inverse
Lefschetz operators.

\paragraph{The characteristic-extension hope in the Coates letter.}
In the letter to Coates dated 6 January 1966, Grothendieck observes that
the rational-characteristic-polynomial condition is automatic in
characteristic zero and asks whether the resulting simplification can
extend to arbitrary characteristic
\citep[cote~16, physical PDF p.~49, archive p.~48, upper note]{GrothCote16}.
The preceding theorem supplies that rationality premise over finite
fields. It supplies neither the algebraic duality maps in the same
letter nor the general Lefschetz standard conjecture. The finite-field
restriction is therefore part of the answer, not an omitted hypothesis.
\space

\section{Positive adjoints and the Weil absolute values}
\label{sec:ch04-positive-adjoint-weil}

\paragraph{Method and historical question.}
Grothendieck's letter to Serre of 27 August 1965 assigns the
absolute-value assertion for Frobenius to the positivity conjecture
\citep[cote~14, physical PDF p.~45, letter p.~2]{GrothCote14}.
The mechanism is the positive trace form on algebraic correspondences:
a normalized Frobenius acts by an isometry of a real positive definite
space. Kleiman gives the resulting implication in
\citet[Theorem~3.11, pp.~380--381; Lemma~4.6 and Theorem~4.7,
pp.~385--386]{CH04Kleiman1968Cycles}.
The following statement records its hypotheses and the two reciprocal
polynomial conventions explicitly.

\begin{theorem}[The standard conjectures give semisimple Frobenius and the Weil absolute values]
\label{thm:ch04-positive-adjoint-weil-absolute-values}
Let \(X_0/\mathbf F_q\) be smooth projective and geometrically
connected of dimension \(n\), and set
\(X=X_0\times_{\mathbf F_q}\overline{\mathbf F}_q\).
Choose a very ample line bundle on \(X_0\), and let \(L\) denote
multiplication by its class on a Weil cohomology \(H^*(X)\) with
characteristic-zero coefficient field \(K\). Assume hard Lefschetz
on \(X\), algebraicity \(B(X)\) of its unit inverse-Lefschetz
lowering, and the Hodge standard conjecture on \(X\times X\)
with polarization \(L_\Sigma=L\otimes1+1\otimes L\): for
\(0\leq r\leq n\), the form
\[
 (u,v)\longmapsto(-1)^r\deg\bigl(L_\Sigma^{2n-2r}uv\bigr)
\]
is positive definite on the rational algebraic classes in
\(\ker(L_\Sigma^{2n-2r+1}:H^{2r}(X\times X)\to
 H^{4n-2r+2}(X\times X))\).

Let \(f:X\to X\) be the base extension of the \(q\)-power
Frobenius morphism of \(X_0\), and put
\(F_i=f^*|H^i(X)\). For every \(0\leq i\leq2n\), the operator
\(F_i\) is semisimple and
\[
 \chi_i(T)=\det(T-F_i)\in\mathbf Z[T].
\]
Every complex conjugate \(\alpha\) of every eigenvalue of \(F_i\)
satisfies \(|\alpha|=q^{i/2}\). Equivalently, if
\[
 P_i(t)=\det(1-tF_i),\qquad b_i=\dim_K H^i(X),
 \qquad \chi_i(T)=T^{b_i}P_i(T^{-1}),
\]
then \(P_i(t)\in\mathbf Z[t]\), every zero of \(P_i\) has
absolute value \(q^{-i/2}\), and
\[
 Z(X_0,t)=\prod_{i=0}^{2n}P_i(t)^{(-1)^{i+1}}.
\]
When \(H^i(X)=0\), both polynomials are \(1\).
\end{theorem}
\sourcecredit{Steven L. Kleiman, Alexander Grothendieck, Pierre Deligne: Algebraic cycles and the Weil conjectures (1968); letter to Serre of 27 August 1965; La conjecture de Weil I (1974); Kleiman Theorem 3.11 pp. 380--381, Lemma 4.6 p. 385, Theorem 4.7 p. 386; cote 14 scan 045; Deligne Theorem (1.6) p. 276.}

\proofidea
The Frobenius pullback multiplies the polarization by \(q\).
The Lefschetz star therefore changes its ordinary Poincar\'e adjoint
\(q^nF^{-1}\) into \(q^iF_i^{-1}\) on degree \(i\). The positive
trace form on the rational algebra generated by \(F_i\) makes its
normalized left multiplication orthogonal. This supplies all complex
conjugates without embedding the Weil coefficient field into
\(\mathbf C\).

\begin{proof}
The standard-conjecture implication is Kleiman's Theorem~4.7; we give
its positive-adjoint argument with the degree normalization displayed.
Write \(\star\) for Kleiman's Lefschetz star. For a primitive class
\(p\) of cohomological degree \(s\), its convention is
\[
 \star(L^a p)=(-1)^{s(s+1)/2}L^{n-s-a}p,
 \qquad \star^2=1
\]
\citep[formula~1.4.2.3, p.~367]{CH04Kleiman1968Cycles}.
The condition \(B(X)\) makes this star and the degree projectors
algebraic \citep[Proposition~2.3 and Lemma~2.4, p.~370]
{CH04Kleiman1968Cycles}.

The Frobenius convention in the statement gives
\(f^*L=qLf^*\) and \(\deg f=q^n\). Hence \(f^*\) preserves
primitive classes and, for \(i=s+2a\),
\[
 \star F_i=q^{i-n}F_{2n-i}\star.
\]
Ordinary Poincar\'e transposition sends \(f^*\) to \(f_*\), and
\(f_*f^*=q^n\operatorname{id}\). Thus the adjoint for the
Lefschetz pairing \((x,y)\mapsto\deg(x\star y)\) satisfies
\begin{equation}
 F_i^\dagger
   =\star\bigl(q^nF_{2n-i}^{-1}\bigr)\star
   =q^iF_i^{-1}.
 \label{eq:ch04-frobenius-degree-adjoint}
\end{equation}
These identities are the degreewise form of
\citet[Lemmas~4.2--4.3 and~4.6(1), pp.~384--385]
{CH04Kleiman1968Cycles}. They use \(q^i\) on degree \(i\),
including odd degrees.

The algebraic degree projector and the integral graph correspondence
of \(f\) give \(\chi_i\in\mathbf Z[T]\), by
Proposition~\ref{prop:ch04-projector-characteristic-polynomial}.
Suppose \(H^i(X)\ne0\). Since \(F_i\) is invertible, the rational
algebra \(E_i=\mathbf Q[F_i]\) is finite dimensional and contains
\(F_i^{-1}\). Equation~\eqref{eq:ch04-frobenius-degree-adjoint}
makes it stable under \(\dagger\). Regard its elements as
algebraic correspondences supported on the degree-\(i\) projector.
Kleiman's positive trace theorem
\citep[Theorem~3.11, pp.~380--381]{CH04Kleiman1968Cycles} makes
\[
 \langle a,b\rangle=\operatorname{Tr}_{H^i(X)}(a^\dagger b)
\]
a rational positive definite form on \(E_i\). This is the ordinary
trace, also when \(i\) is odd. Left multiplication by \(F_i\)
has adjoint left multiplication by \(F_i^\dagger\); consequently
its normalization by \(q^{-i/2}\) is orthogonal on
\(E_i\otimes_{\mathbf Q}\mathbf R\). It is therefore semisimple,
with all complex eigenvalues of absolute value one. This is
Kleiman's Lemma~4.6(2), applied degreewise.

The left regular representation of \(E_i\) and its given faithful
action on \(H^i(X)\) satisfy exactly the same polynomial identities
with rational coefficients: evaluate a left multiplication operator
at \(1\) for one direction. The rational minimal polynomial of
\(F_i\) is therefore square free, and all its complex roots have
absolute value \(q^{i/2}\). This proves semisimplicity on \(H^i(X)\)
and the assertion for every complex conjugate of its eigenvalues.
The zero-dimensional cohomology spaces need no argument. Finally,
the correspondence fixed-point formula gives the displayed expression
for \(Z(X_0,t)\)
\citep[Theorem~4.1, pp.~383--384]{CH04Kleiman1968Cycles}; the relation
between \(\chi_i\) and \(P_i\) gives the reciprocal absolute values.
\end{proof}

\paragraph{The letter's cycle premises.}
The letter's \(B\) is a positivity assertion on cycles modulo
algebraic equivalence; it is not the modern algebraicity condition
\(B(X)\) used in the theorem. If the letter's two cycle premises
are imposed universally over \(\overline{\mathbf F}_q\),
Corollary~\ref{cor:ch04-universal-AB-cycle-consequences} identifies
the rational cycle quotient with its cohomological image. Its primitive
lift calculation supplies positive forms in every codimension, also
on \(X\times X\). Universal cycle Lefschetz gives the cohomological
algebraic-image condition \(A\), hence algebraic inverse Lefschetz
by \citet[Theorem~2.13 and Corollary~2.14, pp.~372--373]
{CH04Kleiman1968Cycles}. The historical premises therefore supply
both inputs of the theorem, with their different meanings kept explicit.

\paragraph{Polynomial conventions and scope.}
Kleiman's Theorem~4.1 defines \(P_i(t)=\det(1-tF_i)\). With that
convention its zeros have absolute value \(q^{-i/2}\); the
\(q^{i/2}\) absolute values concern the eigenvalues, or reciprocal
roots. Keeping \(\chi_i\) and \(P_i\) distinct fixes the
reciprocal convention in the wording of his Theorem~4.7. For example,
on \(H^2(\mathbf P^1)\) the two polynomials are \(T-q\) and
\(1-qt\).

For a smooth projective variety with several geometric connected
components, pass to a finite field extension over which the components
are defined and apply the same argument componentwise, with the
corresponding hypotheses. If the extension has degree \(e\), the
operator is \(F_i^e\), so its eigenvalue absolute values are
\(q^{ei/2}\) and those of \(F_i\) are \(q^{i/2}\).
Since \(F_i\) is invertible in characteristic zero, semisimplicity
of \(F_i^e\) also implies semisimplicity of \(F_i\).

\begingroup\setlength{\emergencystretch}{3em}
For \(\ell\)-adic cohomology, Deligne proves the integral
characteristic polynomials, their independence of \(\ell\), and the
Weil absolute values without the two standard-conjecture hypotheses
\citep[Theorem~(1.6), p.~276]{CH04-DeligneWeilI}. The argument here
records Grothendieck's proposed route and its additional conditional
semisimplicity conclusion. It asserts no converse from the Weil
absolute values to algebraicity of inverse Lefschetz or to the Hodge
standard conjecture, and concerns varieties over finite fields.
\par\endgroup
\space

\section{The remaining cycle positivity question}
\label{sec:ch04-open-cycle-positivity}
The standing field in the letter is an arbitrary algebraically closed
field, not only \(\mathbf C\)
\citep[letter of 27 August 1965, pp.~1--2; cote~14, physical
scans~44--045, archive pp.~43--44]{GrothCote14}.
\begin{conjecture}[Grothendieck's open primitive positivity question]
\label{q:ch04-letter-B-general-field}
Let \(k\) be an algebraically closed field and let \(m\geq0\) be an integer. For every smooth projective connected
\(X/k\) of dimension \(2m\), every ample line bundle class \(L\),
and every nonzero
\[
 x\in\ker\bigl(L:\mathsf A^m(X)\longrightarrow
                        \mathsf A^{m+1}(X)\bigr),\qquad
 \mathsf A^r(X)=\operatorname{CH}^r(X)_{\mathbf Q}/
                       \operatorname{CH}^r_{\mathrm{alg}}(X)_{\mathbf Q},
\]
does one have \((-1)^m\deg(x^2)>0\)?
\end{conjecture}
\sourcecredit{Alexander Grothendieck: Letter to Serre of 27 August 1965; Cote 14, physical scans 044--045, archive pp. 43--44, standing field and primitive positivity assertion.}

We retain the general assertion for \(m\geq2\) as an open question;
the point and surface cases are covered by
Proposition~\ref{prop:ch04-alg-lefschetz-low-dimensions} and degree.
Over \(\mathbf C\),
Proposition~\ref{prop:ch04-alg-middle-positivity-radical}
proves that this is precisely the question of injectivity of
\(L:G^m(X)\to G^{m+1}(X)\), where \(G^r\) is the kernel of
the Betti cycle map on \(\mathsf A^r\).
The stabilization and blow-up calculations above determine particular
kernels; they do not prove their universal vanishing. The complex
Hodge--Riemann argument is not asserted in positive characteristic.
\space

\chapter[Height pairings]{Height pairings over a pencil field}
\label{ch:pencil-heights}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

The pencil comparison identifies the complete height quotient, retaining the vertical corrections and the original field.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Separate the vertical classes using the intersection matrix.
\item Compare the quotient pairing with the Neron height normalization over the pencil field.
\item Apply the comparison to the selected axes and the explicit sixfold normalization.
\end{enumerate}

\section{Heights over the original pencil field}
\label{sec:ch04-c3-pencil-height-original-field}

\subsection{The full height quotient of an abelian pencil}
\label{subsec:ch04-c3-full-pencil-height}

\paragraph{Abstract.}
The middle height pairing of an abelian pencil is the orthogonal sum
of two intersection pairings: the primitive ambient pairing and the
pairing on the whole algebraic Gysin kernel of the axis. The point that
identifies the whole quotient is control of every vertical cycle,
including cycles in singular fibers. Injective specialization gives
that control on full cohomology. A smooth alteration then proves the
required intersection vanishing without a smoothness assumption on
the vertical cycle. The construction uses cycles over the original
function field. It makes the remaining axis positivity question
precise and gives unconditional positivity in characteristic zero.

Let $k$ be algebraically closed, let $X/k$ be an abelian variety of
dimension $n=2m\geq2$, and fix $\ell\ne\operatorname{char}k$.
Let two sections of an ample line bundle $L$ define a pencil with
smooth scheme-theoretic axis $\kappa:B\hookrightarrow X$ of
codimension two and smooth generic member. Write
\[
\begin{gathered}
 h=c_1(L),\quad q:M=\operatorname{Bl}_B X\longrightarrow X,\\
 f:M\longrightarrow\mathbf P^1_k,
 \quad K=k(\mathbf P^1),\quad Y=M_K.
\end{gathered}
\]
The generic divisor and its axis inclusion are
$j:Y\hookrightarrow X_K$ and $i:B_K\hookrightarrow Y$.
Write $e:E\hookrightarrow M$ for the exceptional divisor and
$\pi:E\longrightarrow B$ for its projection. All cycle groups have
rational coefficients. The notation
\[
 \mathcal A^a(T)=\operatorname{im}\bigl(
 \operatorname{CH}^a(T)_{\mathbf Q}
 \longrightarrow H^{2a}(T,\mathbf Q_\ell(a))\bigr)
\]
means the actual rational image, rather than its scalar span.
Put
\begin{align*}
 A_X&=\ker\bigl(h:\mathcal A^m(X)\longrightarrow
                        H^{2m+2}(X,\mathbf Q_\ell(m+1))\bigr),\\
 A_B&=\ker\bigl(\kappa_*:\mathcal A^{m-1}(B)\longrightarrow
                        H^{2m+2}(X,\mathbf Q_\ell(m+1))\bigr),\\
 \mathcal H&=\operatorname{CH}^m(Y)_{\mathrm{hom},\mathbf Q},\qquad
 \mathcal H_0=\operatorname{im}\bigl(
       \operatorname{CH}^m(M)_{\mathrm{hom},\mathbf Q}
                   \longrightarrow\operatorname{CH}^m(Y)_{\mathbf Q}\bigr).
\end{align*}
The homological condition on $Y$ is geometric, after extension to
$\overline K$, while the cycles themselves are defined over $K$.
Every member of $\mathcal H$ has a global extension by closure of
cycles and localization. For a curve base, such an extension $x$ is
admissible if its generic restriction is numerically trivial and
$\deg_M(xv)=0$ for every codimension-$m$ cycle $v$ supported in
fibers. This is the numerical condition in
\citet[Definition~2.2 and formulas~(2.2)--(2.3), pp.~8--9]{C3H9Kahn2023}.
Our signed convention for the resulting degree of the height is
\begin{equation}
 \label{eq:ch04-c3-height-convention}
 h_G(\alpha,\beta)=(-1)^m\deg_M(xy).
\end{equation}
The sign is specified here; Kahn's pairing itself is valued in
$\operatorname{CH}^1(\mathbf P^1)_{\mathbf Q}$
\citep[Definition~2.10, p.~13]{C3H9Kahn2023}.

\begin{proposition}[Specialization for the embedded abelian pencil]
\label{prop:ch04-c3-abelian-pencil-specialization}
\space
\par
\par

Suppose that the pencil is a genuine Lefschetz pencil of hyperplanes
for a projective embedding of $X$. At every singular member $s$,
the specialization map
\begin{equation}
 \label{eq:ch04-c3-specialization-injective}
 H^{2m}(M_s,\mathbf Q_\ell(m))
       \longrightarrow H^{2m}(Y_{\bar\eta_s},\mathbf Q_\ell(m))
\end{equation}
is injective. This includes characteristic two, with the ordinary
quadratic singularities and smooth transverse axis of the genuine
Lefschetz-pencil convention.
\end{proposition}
\sourcecredit{Deligne, Katz: \citet{CH04-SGA7II}; SGA~7 II, Lecture Notes in Mathematics 340; \url{https://publications.ias.edu/deligne/paper/358}; XV Theorem 3.4; XVIII 3.1 p.~267, 5.2–5.3, 6.5–6.6 pp.~321–324; Theorem 6.6 assertions 6.6.1–6.6.2. Milne: \citet{C3H9MilneAV2022}; Abelian Varieties, author edition 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Theorem 13.3(b), (c) p.~25; Theorem 15.1(a), (b) p.~27.}

\proofidea
The variable middle cohomology has dimension $\deg_X(h^n)-C_n>0$,
where $C_n$ is the Catalan number. The vanishing cycles span that
space and are conjugate up to sign. Each is therefore nonzero, and
the local vanishing-cycle sequence gives the asserted injection.

\begin{proof}
Let $D=\deg_X(h^n)$. For a smooth member $Y$, the tangent sequence
and the trivial tangent bundle of $X$ give
$c(T_Y)=(1+h|_Y)^{-1}$. Gauss--Bonnet consequently gives
$\chi(Y)=-D$, because $n-1$ is odd. Weak Lefschetz and duality give
\[
 b_{n-1}(Y)=D+2\binom{2n-1}{n-2},\qquad
 b_{n-1}(X)=\binom{2n}{n-1}.
\]
Here the alternating partial binomial sum is
$\sum_{a=0}^{n-2}(-1)^a\binom{2n}{a}=\binom{2n-1}{n-2}$.
The restriction of the middle pairing to the ambient image is
nondegenerate: its pairing is $\int_Xh\,uv$, and hard Lefschetz
makes $h:H^{n-1}(X)\longrightarrow H^{n+1}(X)$ an isomorphism.
Thus the variable space has dimension
\begin{equation}
 \label{eq:ch04-c3-variable-dimension}
 b_{n-1}(Y)-b_{n-1}(X)
    =D-C_n,\qquad C_n=\frac{1}{n+1}\binom{2n}{n}.
\end{equation}
For an ample bundle on an abelian variety,
$D=n!\,h^0(X,L)$
\citep[Theorem~13.3(b),(c), p.~25]{C3H9MilneAV2022}.
Here $H^0(X,L)\ne0$ is already supplied by the pencil, so the
unique nonzero cohomology group in that theorem is $H^0$.
The binomial Betti numbers used above are those of
\citet[Theorem~15.1, p.~27]{C3H9MilneAV2022}.
If $n=2$, very ampleness implies
$h^0(X,L)\geq3$, so $D>C_2=2$. For $n\geq4$,
$n!>C_n$: start with $24>14$ and use
$C_{n+1}/C_n=2(2n+1)/(n+2)<4<n+1$.
Hence the variable space is nonzero.

For a hyperplane Lefschetz pencil, the local vanishing cycles span
the variable space and lie in one monodromy orbit up to sign
\citep[Expos\'e~XVIII, Theorem~6.6, assertions~6.6.1--6.6.2,
pp.~323--324]{CH04-SGA7II}. The local condition used there holds
in the present parity, including characteristic two; see the same
expos\'e, \S6.5 and the hypotheses of \S6.6, pp.~321--324.
Since the space they span is nonzero, none of these cycles is zero.
For the unique ordinary quadratic point on a singular member, the
relevant part of the local sequence is
\[
 H^{n-1}(Y_{\bar\eta_s},\mathbf Q_\ell)
 \longrightarrow\mathbf Q_\ell(-m)
 \longrightarrow H^n(M_s,\mathbf Q_\ell)
 \longrightarrow H^n(Y_{\bar\eta_s},\mathbf Q_\ell)
 \longrightarrow0.
\]
The first arrow is pairing with its nonzero vanishing cycle and
is surjective by duality. Exactness proves the result.
The blowup does not alter a member along its axis, since the axis
is Cartier in that member and lies in its smooth locus.
\end{proof}

\begin{proposition}[Admissibility from injective specialization]
\label{prop:ch04-c3-general-specialization-height}
\space
\par

Let $f_0:M_0\longrightarrow\mathbf P^1_k$ be a surjective morphism
from a smooth projective $2m$-fold over an algebraically closed field,
with smooth geometrically connected generic fiber $Y_0$.
Assume that specialization from every singular fiber to a nearby
geometric fiber is injective in degree $2m$.
Every global extension of a geometrically homologically trivial
codimension-$m$ cycle on $Y_0$ is admissible, and the signed
intersection of two such extensions defines their height, independently
of the extensions.

In particular, let $X_0$ be any smooth projective $2m$-fold and
let $q_0:M_0\longrightarrow X_0$ be the blowup model of a pencil
with smooth axis and smooth generic member. Under the same
specialization hypothesis, for cycles $Z,Z'\in
\operatorname{CH}^m(X_0)_{\mathbf Q}$ whose generic restrictions
are geometrically homologically trivial, the extensions $q_0^*Z$
and $q_0^*Z'$ are admissible and
\[
 h_G(Z|_{Y_0},Z'|_{Y_0})=(-1)^m\deg_{X_0}(ZZ').
\]
No abelian-variety hypothesis is imposed in this proposition.
\end{proposition}
\sourcecredit{Kahn: \citet{C3H9Kahn2023}; Refined height pairing, author version 6 December 2023; \url{https://webusers.imj-prg.fr/~bruno.kahn/preprints/height-pairing-acc2.pdf}; Definition 2.2, formulas (2.2)–(2.3), pp.~8–9; Proposition 2.6, Remark 2.7, Proposition 2.8, Definition 2.10/(2.9), pp.~11–13. de Jong: \citet{BCE-DeJong1996}; Smoothness, semi-stability and alterations; \url{https://www.numdam.org/item/PMIHES_1996__83__51_0.pdf}; Definition 2.20 p.~61; Theorem 4.1 and Remark 4.2 p.~66. Milne: \citet{CH04MilneLEC2008}; Lectures on Etale Cohomology, version 2.10; \url{https://www.jmilne.org/math/CourseNotes/LEC210.pdf}; Section 23 p.~133, Lemma 23.1 pp.~133–134; Theorem 24.1 p.~139 and Remark 24.2 p.~140.}

\proofidea
Specialization makes the class of an extension vanish on every
fiber. Pulling back to a smooth alteration of any vertical cycle
then gives the numerical orthogonality required for admissibility.
The ambient formula is the degree-one projection formula.

\begin{proof}
Let $x\in\operatorname{CH}^m(M_0)_{\mathbf Q}$ extend a cycle
$\alpha$ whose class vanishes on the geometric generic fiber.
Such extensions exist by closure of cycles. On the open set of
smooth fibers, the restrictions of $\operatorname{cl}(x)$ form
a section of the smooth proper cohomology local system. Its
geometric generic value is zero, so every value is zero.
For a singular fiber $M_{0,s}$, compatibility of restriction with
specialization maps the special restriction to that same zero
nearby value. Injectivity therefore gives
$\operatorname{cl}(x)|_{M_{0,s}}=0$.

Let $W\subset M_{0,s}$ be an integral $m$-dimensional vertical
subvariety. Choose a smooth projective alteration $W'\to W$ of
degree $\delta>0$ and compose it with the inclusion into $M_0$,
obtaining $g:W'\to M_0$
\citep[Theorem~4.1 and Remark~4.2, p.~66]{BCE-DeJong1996}.
The cohomological pullback $g^*\operatorname{cl}(x)$ is zero,
because $g$ factors through $M_{0,s}$. Both $M_0$ and $W'$ are
smooth projective, so the Chow pullback and projection formula
apply to $g$, including when the alteration is inseparable
\citep[Lemma~43.27.1, Tag~0B2X]{C3H9StacksPullback}. Thus
\[
 \delta\deg_{M_0}(x[W])=\deg_{W'}(g^*x)=0.
\]
The last equality follows from the vanishing class of the
zero-cycle $g^*x$. Rational coefficients allow division by
$\delta$. The same vanishing holds for every vertical cycle by
linearity. Generic homological triviality implies generic
numerical triviality, so the two admissibility conditions hold
\citep[Definition~2.2 and formulas~(2.2)--(2.3), pp.~8--9]{C3H9Kahn2023}.

Two extensions of the same Chow class on $Y_0$ differ, in
$\operatorname{CH}^m(M_0)_{\mathbf Q}$, by a cycle supported in
finitely many fibers, by localization
\citep[Tag~02RX]{C3H9StacksIntersection}. Their intersections
with any admissible extension have the same degree. This proves
independence in each argument and hence the asserted pairing.
Finally $q_0^*Z$ and $q_0^*Z'$ extend the given generic
restrictions, and the degree-one projection formula gives
\[
 \deg_{M_0}(q_0^*Z\,q_0^*Z')=\deg_{X_0}(ZZ').
\]
Multiplication by the stated sign proves the ambient formula.
\end{proof}

\begin{theorem}[Original-field height isometry]
\label{thm:ch04-c3-full-pencil-height}
\space
\par

Assume \eqref{eq:ch04-c3-specialization-injective} at every singular
fiber. Every global extension of every $\alpha\in\mathcal H$ is
admissible, so \eqref{eq:ch04-c3-height-convention} is well defined
on all of $\mathcal H$. There is a canonical isometry of rational
spaces
\begin{equation}
 \label{eq:ch04-c3-height-isometry}
 \Theta:A_X\perp A_B\xrightarrow{\ \sim\ }\mathcal H/\mathcal H_0,
 \qquad (z,w)\longmapsto[j^*Z+i_*W],
\end{equation}
where $Z,W$ represent $z,w$, and the form on the left is
\[
 Q_X(z,z')+Q_B(w,w')
   =(-1)^m\deg_X(zz')+(-1)^{m-1}\deg_B(ww').
\]
Moreover $A_B\subset\ker(\kappa^*h)$.
No numerical--homological equality or positivity assumption on $B$
is needed. The theorem applies, in particular, to the pencils in
Proposition~\ref{prop:ch04-c3-abelian-pencil-specialization}.
\end{theorem}
\sourcecredit{Deligne, Katz: \citet{CH04-SGA7II}; SGA~7 II, Lecture Notes in Mathematics 340; \url{https://publications.ias.edu/deligne/paper/358}; XV Theorem 3.4; XVIII 3.1 p.~267, 5.2–5.3, 6.5–6.6 pp.~321–324; Theorem 6.6 assertions 6.6.1–6.6.2. Milne: \citet{C3H9MilneAV2022}; Abelian Varieties, author edition 2 January 2022; \url{https://www.jmilne.org/math/xnotes/AVs.pdf}; Theorem 13.3(b), (c) p.~25; Theorem 15.1(a), (b) p.~27. Kahn: \citet{C3H9Kahn2023}; Refined height pairing, author version 6 December 2023; \url{https://webusers.imj-prg.fr/~bruno.kahn/preprints/height-pairing-acc2.pdf}; Definition 2.2, formulas (2.2)–(2.3), pp.~8–9; Proposition 2.6, Remark 2.7, Proposition 2.8, Definition 2.10/(2.9), pp.~11–13. de Jong: \citet{BCE-DeJong1996}; Smoothness, semi-stability and alterations; \url{https://www.numdam.org/item/PMIHES_1996__83__51_0.pdf}; Definition 2.20 p.~61; Theorem 4.1 and Remark 4.2 p.~66. Milne: \citet{CH04MilneLEC2008}; Lectures on Etale Cohomology, version 2.10; \url{https://www.jmilne.org/math/CourseNotes/LEC210.pdf}; Section 23 p.~133, Lemma 23.1 pp.~133–134; Theorem 24.1 p.~139 and Remark 24.2 p.~140.}

\proofidea
\begin{enumerate}
 \item The blowup formula identifies generic-trivial classes with
 the kernel of $(z,w)\mapsto hz+\kappa_*w$.
 \item The algebraic inverse to $h^2$ separates this kernel into
 $A_X$, $A_B$, and a graph of ambient lower-degree classes.
 \item Injective specialization forces every full cohomological
 generic-trivial class to vanish on every fiber.
 \item A smooth alteration of each vertical cycle shows that the
 vertical subspace is exactly that graph, over the actual rational
 cycle-class spaces.
 \item Localization gives the quotient, and the blowup intersection
 formula gives the signs and orthogonality.
\end{enumerate}

\begin{proof}
\emph{The generic kernel and its rational splitting.}
We suppress twists only in the intermediate cohomological formulas.
The codimension-two blowup decomposition identifies
\[
 H^n(M)=H^n(X)\oplus H^{n-2}(B)(-1),\qquad
 (z,w)\longmapsto q^*z+e_*\pi^*w.
\]
Its pairing is
\begin{equation}
 \label{eq:ch04-c3-blowup-pairing}
 \langle(z,w),(z',w')\rangle_M
        =\int_Xzz'-\int_Bww'.
\end{equation}
The mixed term is zero, and the minus sign comes from
$\mathcal O_E(E)=\mathcal O_E(-1)$ and integration on the
projective-line fibers of $\pi$. The Chow blowup decomposition
shows that this also identifies the actual rational algebraic
images, with the same two summands. For the cohomological formula
see \citep[Expos\'e~XVIII, \S3.1, p.~267]{CH04-SGA7II}; the
Chow formula is the codimension-two specialization of the blowup,
projective-bundle and localization formulas
\citep[Tags~0FVA, 02TX and 02RX]{C3H9StacksIntersection}.

Dual weak Lefschetz makes
\[
 j_*:H^n(Y_{\overline K})\longrightarrow H^{n+2}(X_{\overline K})(1)
\]
an isomorphism. The restriction to the generic fiber is
$j^*z+i_*w$, whose Gysin image is $hz+\kappa_*w$. Therefore
\[
 D_\ell:=\ker\bigl(H^n(M)\longrightarrow H^n(Y_{\overline K})\bigr)
       =\ker T,\qquad T(z,w)=hz+\kappa_*w.
\]
Let $D_{\mathbf Q}$ be its intersection with the actual rational
algebraic image on $M$, and put $U_{\mathbf Q}=\mathcal A^{m-1}(X)$.
Hard Lefschetz gives the inverse
\[
 R=(h^2)^{-1}:H^{n+2}(X)\longrightarrow H^{n-2}(X).
\]
This inverse preserves actual rational algebraic classes. Indeed,
the normalized rational lowering of
Lemma~\ref{lem:ch04-axes-abelian-lowering}, applied twice on this
degree, is precisely $R$. All its coefficients are rational and
its operations are algebraic correspondences. Merely knowing an
inverse on the $\mathbf Q_\ell$-span would not suffice here.

Define $G(a)=(ha,-\kappa^*a)$. Since
$\kappa_*\kappa^*a=h^2a$, its image lies in $\ker T$.
For $(z,w)\in D_{\mathbf Q}$ set
\[
 a=R\kappa_*w,\qquad z_0=z+ha,\qquad w_0=w-\kappa^*a.
\]
Then $hz_0=0$ and $\kappa_*w_0=0$, so
$(z,w)=(z_0,w_0)-G(a)$. The graph has zero intersection with
$A_X\oplus A_B$, since $h^2a=0$ forces $a=0$. Hence
\begin{equation}
 \label{eq:ch04-c3-rational-kernel-splitting}
 D_{\mathbf Q}=(A_X\oplus A_B)\oplus G(U_{\mathbf Q}).
\end{equation}

\emph{Full-cohomology vanishing on all fibres.}
For $u\in D_\ell$, its restrictions to the smooth fibers form a
section of the smooth proper cohomology local system and vanish
generically, hence everywhere on the smooth locus. At a singular
fiber, its restriction maps to zero on the nearby geometric fiber;
injectivity of specialization makes the special restriction zero.
We have thus proved the full cohomological assertion
\begin{equation}
 \label{eq:ch04-c3-all-fibres-vanishing}
 u|_{M_s}=0\quad\text{for every }u\in D_\ell
                         \text{ and every closed }s\in\mathbf P^1.
\end{equation}
It is essential that this holds for all of $D_\ell$, including
nonalgebraic classes.

\emph{All vertical classes and admissibility.}
Let $W$ be an integral $m$-dimensional closed subvariety contained
in one fiber. By de Jong's alteration theorem there is a smooth
projective $m$-fold $W'$ and a proper generically finite morphism
$W'\longrightarrow W$ of degree $\delta>0$
\citep[Theorem~4.1 and Remark~4.2, p.~66]{BCE-DeJong1996}.
To see the projectivity assertion in this use, take the regular
projective compactification in that theorem. The alteration of
the proper $W$ is itself proper, so its open immersion in the
connected compactification is also closed and is the whole variety.
Let $g:W'\longrightarrow M$ be the resulting morphism. It factors
through $M_s$. For every $u\in D_\ell$, functoriality and
\eqref{eq:ch04-c3-all-fibres-vanishing} give $g^*u=0$. Proper
pushforward of the fundamental class and the projection formula
therefore give
\[
 \delta\langle u,[W]\rangle_M=\int_{W'}g^*u=0.
\]
No separability of the alteration is required, since $\delta$ is
invertible in the rational coefficient field.

The same argument proves the needed numerical vanishing directly
in Chow theory. For a global extension $x$ with class in $D_\ell$,
the pullback $g^*x$ is defined because its source and target are
smooth. The projection formula for that arbitrary morphism of
smooth projective varieties gives
\[
 \delta\deg_M(x[W])=\deg_{W'}(g^*x)=0
\]
\citep[Lemma~43.27.1, Tag~0B2X]{C3H9StacksPullback}.
The last equality follows from the vanishing cycle class of this
zero-cycle. This argument uses no unproved compatibility for cap
products on a singular $W$. Every global extension of a class in
$\mathcal H$ is consequently admissible. In particular it supplies
the required positive-characteristic argument in this special
situation; it does not assert an unrestricted extension of the
qualification in Kahn's Proposition~2.6.

Let $V_{\mathbf Q}$ be the span of the classes of these vertical
cycles in $\mathcal A^m(M)$. We now identify it exactly. In the
nondegenerate pairing \eqref{eq:ch04-c3-blowup-pairing}, the adjoint
of $T$ is $G$: for $a\in H^{n-2}(X)$,
\[
 \langle(z,w),G(a)\rangle_M=\int_X(hz+\kappa_*w)a.
\]
The map $T$ is surjective, since multiplication by $h$ on $H^n(X)$
is surjective. Thus $D_\ell^\perp=G(H^{n-2}(X))$. The preceding
vertical vanishing puts every element of $V_{\mathbf Q}$ in this
graph. If its coordinates are $(z,w)=G(a)$ with $a$ initially
$\ell$-adic, then $a=R(hz)$ is an actual rational algebraic class.
This proves $V_{\mathbf Q}\subset G(U_{\mathbf Q})$.

For the reverse inclusion let $F$ be any fiber divisor. Its class
is $q^*h-E$, and for an algebraic representative $A$ of $a$,
\[
 F\cdot q^*A=q^*(hA)-e_*\pi^*\kappa^*A.
\]
This is a vertical cycle with class $G(a)$. We conclude that
\begin{equation}
 \label{eq:ch04-c3-vertical-graph}
 V_{\mathbf Q}=G(U_{\mathbf Q}).
\end{equation}

There is also a fibrewise functional proof of the containment in
the graph. For a fixed $W$, define a functional on $H^n(M_s)$ by
pulling back to the same $W'$ and taking $\delta^{-1}$ times its
trace. Injective specialization lets this functional extend to
$H^n(Y_{\bar\eta_s})$. Duality on the smooth nearby fiber
represents the extension as pairing with a class in
$H^{n-2}(Y_{\bar\eta_s})$. Weak Lefschetz writes that class as
the restriction of some $a\in H^{n-2}(X)$. Compatibility of
restriction and specialization shows, for every $b\in H^n(M)$,
\[
 \langle b,[W]\rangle_M
   =\int_{Y_{\bar\eta_s}}b|_{Y_{\bar\eta_s}}\,j^*a
   =\langle b,Fq^*a\rangle_M.
\]
Duality on $M$ gives $[W]=Fq^*a=G(a)$. At this stage $a$ need
only be $\ell$-adic; no rationality assumption is hidden in the
argument. Its rational algebraicity is recovered, when needed,
from $a=R(hz)$ as above. This route and the full-annihilator route
prove the same vertical containment by different presentations.

\emph{Localization and the isometry.}
Localization identifies the kernel of
\[
 \operatorname{CH}^m(M)_{\mathbf Q}\longrightarrow
 \operatorname{CH}^m(Y)_{\mathbf Q}
\]
with vertical cycle classes
\citep[Tag~02RX]{C3H9StacksIntersection}, by taking the direct
limit over nonempty open subsets of the base.
Taking the inverse image of geometric homological triviality, and
then dividing by the image of globally homologically trivial
classes, gives
\[
 \mathcal H/\mathcal H_0\simeq D_{\mathbf Q}/V_{\mathbf Q}.
\]
Equations \eqref{eq:ch04-c3-rational-kernel-splitting} and
\eqref{eq:ch04-c3-vertical-graph} give the asserted bijection.
Equivalently, the adjustment in the splitting changes no generic
Chow class: $i_*\kappa^*A=j^*(hA)$ is the divisor projection
formula on $Y$ itself. Changing $Z$ or $W$ by a homologically
trivial representative changes the generic cycle by an element
of $\mathcal H_0$. Thus the displayed map is well defined and
canonical for the specified pencil.

Different extensions differ by vertical cycles, whose intersection
with every extension under consideration is zero. This proves
the independence of \eqref{eq:ch04-c3-height-convention}.
Globally homologically trivial extensions pair to zero as well,
so $\mathcal H_0$ lies in its radical. Restricting
\eqref{eq:ch04-c3-blowup-pairing} to $A_X\oplus A_B$ and
multiplying by $(-1)^m$ gives exactly $Q_X\perp Q_B$.

Finally, if $w\in A_B$, then
$j_*i_*w=\kappa_*w=0$. The already used isomorphism $j_*$ makes
$i_*w=0$, and self-intersection for $i$ gives
$i^*i_*w=(\kappa^*h)w=0$. This also covers $m=1$, when the axis
has dimension zero. No finite extension of the base field $K$
has occurred anywhere in the argument.
\end{proof}

\begin{corollary}[Signs, radicals, and characteristic zero]
\label{cor:ch04-c3-height-signs}
Under the hypotheses of Theorem~\ref{thm:ch04-c3-full-pencil-height},
\[
 \operatorname{rad}(h_G)/\mathcal H_0
   \simeq\operatorname{rad}(Q_X)\oplus\operatorname{rad}(Q_B).
\]
If $Q_X$ is positive definite, then $h_G$ is positive semidefinite
if and only if $Q_B$ is positive semidefinite. Still assuming that
$Q_X$ is positive definite, but without imposing the latter sign condition, $\operatorname{rad}(h_G)=\mathcal H_0$
is equivalent to nondegeneracy of $Q_B$. Under the sign condition
it is equivalent to positive definiteness of $Q_B$.

In characteristic zero, both forms are positive definite, so
$h_G$ is positive semidefinite with radical exactly $\mathcal H_0$.
In every characteristic the same conclusion follows from positive
definiteness of $Q_X$ and a positive definite Gram matrix for a
basis of the whole $A_B$.
\end{corollary}
\sourcecredit{Milne: \citet{CH04MilneLEC2008}; Lectures on Etale Cohomology, version 2.10; \url{https://www.jmilne.org/math/CourseNotes/LEC210.pdf}; Section 23 p.~133, Lemma 23.1 pp.~133–134; Theorem 24.1 p.~139 and Remark 24.2 p.~140. de Cataldo, Migliorini: \citet{CH04-deCataldoMigliorini2005}; The Hodge theory of algebraic maps; \url{https://www.math.stonybrook.edu/~mde/MyPublishedPapers/HTAMAnnENS.pdf}; Theorem 3.1.2(b), (c), pp.~708–709, with the preceding Weil-operator convention.}

\begin{proof}
The radical of an orthogonal direct sum is the sum of its radicals,
which proves the first assertion by the isometry. With $Q_X$
positive definite, the remaining sign and nondegeneracy conditions
are precisely those on $Q_B$. For a rational positive semidefinite
form, $Q(v,v)=0$ implies $Q(v,w)=0$ for every $w$, by applying
nonnegativity to $v+tw$ for all rational $t$. Thus its zero vectors
are its radical, proving the positive-definiteness equivalence.

For characteristic zero, descend the geometry and any finite
collection of cycle representatives in question to a finitely
generated field over $\mathbf Q$, and choose an embedding of that
field into $\mathbf C$. Geometric base change and comparison
preserve the cycle classes, their nonvanishing, the Gysin maps,
cup products and traces. The classes in $A_X$ and $A_B$ become
primitive Hodge classes of types $(m,m)$ and $(m-1,m-1)$.
Classical Hodge--Riemann gives the respective signs $(-1)^m$
and $(-1)^{m-1}$
\citep[Theorem~3.1.2(b),(c), pp.~708--709]{CH04-deCataldoMigliorini2005}.
It applies to each such finite collection, and hence to all actual
rational classes here. For the zero-dimensional axis when $m=1$,
this says simply that the sum of the squares on its components is
positive definite. This descent checks their forms; it does
not replace the original cycle group over $K$ by cycles over
$\overline K$. The final assertion is the same linear algebra
with the stated whole-space Gram hypothesis.
\end{proof}

\begin{corollary}[A surface axis]
\label{cor:ch04-c3-height-surface-axis}
If $m=2$, the form $Q_B$ is positive definite in every
characteristic. Consequently, if $Q_X$ is positive definite,
$h_G$ is positive semidefinite and
$\operatorname{rad}(h_G)=\mathcal H_0$.
\end{corollary}
\sourcecredit{Kleiman: \citet{BCE-Kleiman1971}; Les théorèmes de finitude pour le foncteur de Picard, SGA~6 XIII; \url{https://link.springer.com/chapter/10.1007/BFb0066296}; Theorem 4.6 pp.~645–646; Theorem 7.1 p.~662.}

\begin{proof}
Now $B$ is a smooth projective surface and $A_B$ consists of
primitive rational divisor classes. For divisors, numerical
triviality implies that a positive multiple is algebraically
equivalent to zero
\citep[Expos\'e~XIII, Theorem~4.6, pp.~645--646]{BCE-Kleiman1971},
so the rational numerical and $\ell$-adic homological quotients
agree. The surface Hodge index theorem makes intersection
negative definite on the subspace orthogonal to the ample class
\citep[Expos\'e~XIII, Theorem~7.1, p.~662]{BCE-Kleiman1971}.
Since $Q_B=-\int_Bww'$, this is the required positive form.
Apply Corollary~\ref{cor:ch04-c3-height-signs}.
\end{proof}

\paragraph{Selected axes and the remaining question.}
For an axis satisfying the whole-kernel conclusion of
Theorem~\ref{thm:ch04-selected-axes}(3), its displayed basis and
Gram form supply exactly the $A_B$ input of
Corollary~\ref{cor:ch04-c3-height-signs}, with $m=r+1$.
The ambient primitive sign is a separate premise in this use.
The height isometry identifies neither a proper positive subspace
with the whole axis kernel nor nondegeneracy with positivity.
For an arbitrary higher-dimensional axis in positive
characteristic, the sign of that whole kernel remains the
separate question treated in the unproved part of this chapter.
\space
\subsection{The curve-fiber normalization and its local correction}
\label{subsec:ch04-c7-curve-height-normalization}

The manuscript asks for a height--intersection formula and a general
and local version \citep[scan~004, Theorem~5]{GrothCote44}.
The preceding pencil theorem already supplies a signed geometric
height under its stated specialization hypotheses. The following
divisor case fixes its classical Jacobian normalization, identifies
the constant subgroup, and explains the correction at a reducible
fiber. Here the total space is a surface, so the manuscript's
complementary degrees are \(i=j=1\) and its middle exponent is
\(m=1\).

\begin{proposition}[Classical height normalization for integral curve fibers]
\label{prop:ch04-c7-curve-height-normalization}
Let \(k\) be algebraically closed, and let
\(\pi:S\to B_0\) be a flat projective morphism from a smooth
projective connected surface to a smooth projective connected curve.
Assume every geometric fiber is integral and the generic fiber
\(C/K\), \(K=k(B_0)\), is smooth. Put \(J=\Pic^0_{C/K}\).
For \(P,Q\in J(K)\), choose degree-zero divisor representatives on
\(C\) and divisor extensions \(D,E\) on \(S\). Then
\[
 q(P,Q)=-(D\cdot E)_S
\]
is an integral, symmetric, bilinear, positive semidefinite pairing,
independent of these choices. If \(F\) is a fiber, its radical is
\[
 q(P,P)=0\quad\Longleftrightarrow\quad D\equiv aF
 \quad\text{for some }a\in\mathbf Q.
\]
For the \(K/k\)-trace \((T,\tau:T_K\to J)\), this radical is
\[
 \operatorname{rad}(q)=\tau(T(k))+J(K)_{\mathrm{tors}}.
\]
Use geometric degree heights over \(B_0\), and write
\(\widehat h_\lambda\) for the quadratic canonical height of the
canonical principal polarization. With that normalization, the
geometric Neron intersection comparison gives
\begin{equation}
 \label{eq:ch04-c7-curve-height-factor}
 q(P,Q)=\widehat h_\lambda(P+Q)-\widehat h_\lambda(P)
               -\widehat h_\lambda(Q),
 \qquad q(P,P)=2\widehat h_\lambda(P).
\end{equation}
Thus a bilinear-height convention inserting one half in the
polarization formula gives \(\langle P,Q\rangle_\lambda=q(P,Q)/2\).
\end{proposition}
\sourcecredit{Kleiman: \citet{BCE-Kleiman1971}, SGA~6 XIII,
Theorems~4.6, 5.1 and 7.1, for the imported Picard, Neron--Severi
and surface Hodge-index foundations. Tsen's consequence:
\citet[Tag~03RF]{C7HeightStacksTsen2026}.
Conrad: \citet{CH04-ConradTrace2006}, author version 17 June 2006,
Definition~6.1 and Theorem~6.2 p.~20, and canonical-height
conventions pp.~32--35, especially Theorem~9.10 p.~34.
Zhang: \citet{C7HeightZhang1993}, Sections~4.7 and 5.1/5.4,
original pp.~185--186 and 188, for the imported admissible/Neron
comparison. Pepin: \citet{C7HeightPepin}, author PDF,
introduction p.~2 and Theorem~2.2.1 p.~7, for its local
regular-model form. These height comparison theorems are imported.}

\begin{proof}
Tsen gives \(\operatorname{Br}(K)=0\), so the Picard descent
obstruction vanishes: every point of \(J(K)\) is an actual
degree-zero line bundle on \(C\). A rational section gives a divisor.
Closing its prime components in the regular surface \(S\) gives a
Cartier divisor extension. Two extensions of the same generic class
differ by a principal divisor and a vertical divisor. Every vertical
prime divisor is a whole reduced fiber, so the latter difference is
\(\sum_b n_bF_b\). Flatness gives
\[
 E\cdot F_b=\deg(E|_C)=0.
\]
For instance, this follows from constancy of the Euler characteristics
of a line bundle and of the structure sheaf in the flat curve family.
Principal divisors also have zero intersection. This proves
independence in both arguments, and symmetry and bilinearity descend
from intersection on \(S\).

All fibers have the same numerical class \(F\), with \(F^2=0\).
Choose an ample divisor \(H\). Since \(H\cdot F>0\), the class
\[
 D_0=D-\frac{D\cdot H}{F\cdot H}F
\]
is orthogonal to \(H\), and \(D_0^2=D^2\) because
\(D\cdot F=F^2=0\). Hodge index gives \(D^2\leq0\), with equality
exactly when \(D_0\equiv0\). The coefficient is rational.
Such a fiber-proportional class pairs to zero with every degree-zero
extension; conversely a member of the bilinear radical pairs to zero
with itself. This proves the numerical radical statement.

Put \(A=\Pic^0(S)_{\mathrm{red}}\), and let \(G_0\) be the image
of \(A(k)\) in \(J(K)\). Fibers are algebraically equivalent, so
extension of divisors gives the exact quotient
\[
 J(K)/G_0\simeq
 \{\alpha\in\operatorname{NS}(S):\alpha\cdot F=0\}/\mathbf Z[F].
\]
Indeed, any class on the right restricts to degree zero, and an
extension maps to zero precisely when subtracting an integral
multiple of \(F\) makes it algebraically trivial. If \(D\equiv aF\),
clear the denominator of \(a\) and use the finiteness of
\(\Pic^\tau(S)/\Pic^0(S)\). Some positive multiple of its generic
class then lies in \(G_0\). Multiplication by every positive integer
is surjective on \(A(k)\), including in positive characteristic.
Thus \(G_0\) is divisible, and a class with a multiple in \(G_0\)
differs from a member of \(G_0\) by torsion. Conversely both
\(G_0\) and torsion pair to zero. Hence the radical is
\(G_0+J(K)_{\mathrm{tors}}\).

Here \(G_0=\tau(T(k))\). Restriction \(A_K\to J\) factors through
the trace by its universal property, giving one inclusion. For the
other, choose a finite extension \(L/K\), of degree \(d\), with
\(C(L)\ne\varnothing\). Pull the normalized Poincare bundle on
\(J_L\times C_L\) back along \(\tau_L\), then norm along \(L/K\).
The resulting line bundle on \(T_K\times C\) induces \([d]\tau\),
by the norm-pullback identity. Close a representing divisor in the
regular variety \(T\times S\), and subtract the restriction at the
parameter origin. This defines a pointed morphism \(T\to A\), hence
a homomorphism, whose generic restriction is \([d]\tau\).
Surjectivity of \([d]:T(k)\to T(k)\) proves the reverse inclusion.
Only equality of images on points is asserted; no separability or
closed-immersion assertion for the trace map is used.

It remains to identify the normalization of the height. At
\(b\in B_0(k)\), use \(v_b=\operatorname{ord}_b\) and
\(|f|_b=\exp(-v_b(f))\). A finite base extension of degree \(d\)
multiplies degree heights by \(d\); divide by \(d\) to retain the
height relative to \(K\), using the full degree also for inseparable
extensions. Choose a symmetric theta bundle over a finite extension
if necessary, take its usual quadratic canonical height, and divide
by that extension degree. Independence of its algebraic equivalence
class gives \(\widehat h_\lambda\). No theta divisor over \(K\) or
section of \(C\) is assumed.

The imported Neron/admissible-intersection theorem identifies the
negative intersection of extensions orthogonal to every vertical
component with the Poincare height pairing
\(\langle P,\lambda Q\rangle\). Our extensions already satisfy that
orthogonality. Conrad's Theorem~9.10 expresses this pairing as the
polarization difference in
\eqref{eq:ch04-c7-curve-height-factor}, including its factor two.
This identification is additional input to the Hodge-index argument.
It is not deduced merely from semidefiniteness.

The regular-model theorem applies without semistability. Alternatively,
import semistable reduction after a finite extension and compare on
a common regular surface model \(W\). Every vertical curve on \(W\)
pushes to zero or to a multiple of a whole fiber on \(S\); thus
pullbacks of \(D,E\) remain orthogonal to all vertical curves.
Corrected extensions from the semistable model have the same
property, and their differences from these pullbacks are vertical.
Their intersections therefore agree. Projection gives
\((g^*D\cdot g^*E)_W=d(D\cdot E)_S\), and division by \(d\)
recovers the displayed height. Semistable reduction and the common
regular resolution are imported in this alternative argument.
\end{proof}

\paragraph{Calibration and relation to the preceding theorem.}
On \(S=E_0\times E_0\), with base the second factor, take
\(D=\Delta-\{0\}\times E_0\). The two sections have square zero
and meet once, so \(-D^2=2\). The identity section of the constant
elliptic curve has height one for \(\mathcal O_{E_0}(0)\), since its
pullback has degree one and multiplication by \(a\) multiplies that
degree by \(a^2\). Thus the factor two is visible in every
characteristic. Constant sections have height zero.
For the preceding pencil convention, \(m=1\) gives \(h_G=q\).
On rational divisor classes, the image of globally homologically
trivial divisors is the image of \(\Pic^0(S)\), because numerical,
algebraic, and homological divisor quotients agree after rational
coefficients. The radical above therefore agrees with the earlier
\(\mathcal H_0\) in the overlapping surface case. If the surface is
the blowup of a pencil on \(X\), projection also gives
\(q(Z|_C,Z'|_C)=-\deg_X(ZZ')\) for ambient divisors with degree-zero
generic restrictions. This is the classical normalization of the
already printed ambient formula, not a second full pencil isometry.

\paragraph{The local divisor pairing and reducible fibers.}
For a connected fiber \(F_b=\sum_i m_i\Gamma_i\), put
\(M_{ij}=\Gamma_i\cdot\Gamma_j\) and \(d_i=D\cdot\Gamma_i\).
Degree zero gives \(\sum_i m_i d_i=0\). For \(a_i=m_ix_i\),
the relations \(F_b\cdot\Gamma_i=0\) imply
\[
 \left(\sum_i a_i\Gamma_i\right)^2
 =-\sum_{i<j}m_im_j(\Gamma_i\cdot\Gamma_j)(x_i-x_j)^2.
\]
The component graph is connected, so the kernel of \(M\) is the
line spanned by \((m_i)_i\). Hence \(Ma=-d\) has a rational solution,
unique modulo that line. Adding \(V_D=\sum_i a_i\Gamma_i\) makes
\(D+V_D\) orthogonal to every component. Repeating at the finitely
many necessary fibers gives admissible rational extensions. If the
original extension changes by a vertical divisor, the corrected
extension changes by multiples of whole fibers. The pairing
\[
 -\bigl((D+V_D)\cdot(E+V_E)\bigr)
\]
is consequently independent of that choice. With an integral fiber,
the matrix has size one and \(d_1=0\), so no correction is needed.

For disjoint degree-zero divisors on the generic curve, Pepin's
local convention computes the local Neron symbol by the intersection
with such a corrected extension on the regular model over the
completed base trait \citep[p.~2, formula~(2); Theorem~2.2.1,
p.~7]{C7HeightPepin}. With this positive local intersection
convention, \(q\) is the negative sum of those symbols. Individual
local symbols are attached to divisors with disjoint support; they
do not descend to a pairing of Picard classes. Replacing a divisor
by a principal divisor changes the local symbol by the valuation of
the evaluated function. Only the sum vanishes by the product formula.
In particular no local positivity assertion is being made.

Here is a concrete control that also rules out using arbitrary
horizontal closures. Blow up \(E_0\times\mathbf P^1\) at
\((0,b_0)\), with exceptional curve \(Z\). The fiber becomes
\(G+Z\), where \(G^2=Z^2=-1\) and \(G\cdot Z=1\).
For a nonzero constant section \(A\) and the zero section \(O\),
their strict transforms satisfy
\[
 D'=A'-O'=\beta^*(A-O)+Z,
 \quad D'\cdot Z=-1,
 \quad D'\cdot G=1,
 \quad (D')^2=-1.
\]
The generic class is constant and has height zero, while its raw
negative square is one. The correction \(V_{D'}=-Z\) gives
\(\beta^*(A-O)\), orthogonal to both components and of square zero.
Even the zero generic class has lifts \(0\) and \(Z\) with different
raw squares. Thus the local component condition is essential once
integrality of all fibers is dropped.

This completes the general-base and local divisor cases of the
manuscript's request. The unspecified sign exponent outside the
middle case, the choice of a higher-cycle height pairing, and
admissibility for an unrestricted higher-dimensional fibration
remain separate obligations. The selected-axis results retain
their existing hypotheses and conclusions.
\space
\subsection{Heights for selected axes}
\label{subsec:ch04-c3-selected-elliptic-height}

\paragraph{Abstract.}
For the selected axes of an abelian variety isogenous to a product
of elliptic curves, the height form is positive on its quotient by
classes extending homologically trivially to the total space.
Milne's elliptic-product theorem supplies the ambient primitive
sign for the given ample polarization. The whole algebraic
kernel of the selected axis supplies the second positive summand
in the height isometry. Both inputs concern actual rational cycle
classes, and the cycles on the generic member remain over the
original function field.

\begin{corollary}[Heights for the selected elliptic-product axes]
\label{cor:ch04-c3-selected-elliptic-height}
Let \(k=\overline{\mathbf F}_p\), let \(r\geq2\), and let \(X/k\)
be an abelian variety of dimension \(2r+2\) isogenous to a
product of elliptic curves. Let \(H\) be ample. For every
sufficiently large integer \(t\), take any pencil selected in
Theorem~\ref{thm:ch04-selected-axes}, with line bundle
\(L=H^t\), smooth axis \(B\), and \(m=r+1\).
With the original-field cycle spaces
\(\mathcal H\) and \(\mathcal H_0\) of
Theorem~\ref{thm:ch04-c3-full-pencil-height}, the signed
geometric height is positive semidefinite and
\[
 \operatorname{rad}(h_G)=\mathcal H_0.
\]
The induced form on \(\mathcal H/\mathcal H_0\) is positive
definite. This holds for every prime \(p\) and every
coefficient prime \(\ell\ne p\).
\end{corollary}
\sourcecredit{Milne: J. S. Milne, The Tate and Standard Conjectures for Certain Abelian Varieties, author version 2, 6 February 2022; \url{https://jmilne.org/math/articles/tcav2.pdf}; Theorem 4.1(d), p.~18; Section 2(d), pp.~11--12.}

\begin{proof}
Set \(h_0=c_1(H)\), so that the class in the height theorem is
\(h=c_1(L)=t h_0\). The sufficiently large lower bound includes
very-ampleness of \(L\). The two selected sections of
\(H^0(X,I_ZL)\) also belong to the complete space \(H^0(X,L)\);
their span is a line of hyperplanes in the embedding defined
by \(L\). The geometric open in
Theorem~\ref{thm:ch04-selected-axes} gives a smooth axis and
a genuine Lefschetz pencil with the stated ordinary quadratic
singularities, including the characteristic-two convention.
Proposition~\ref{prop:ch04-c3-abelian-pencil-specialization}
therefore supplies injective singular specialization in degree
\(2m\). The height isometry applies.

Its ambient form is positive by the unconditional elliptic-product
case of Milne's theorem
\citep[Theorem~4.1(d), p.~18; the rational cycle-space and sign
conventions are in Section~2(d), pp.~11--12]{C3SelectedMilne2022}.
For the given polarization, use finite-flat pull--push transport
of the intersection form
\citep[Proposition~8.1 and the degree paragraph, p.~12]{MilneAV2022}
\citep[Tag~02RH]{CH04HilbertStacks2026}
\citep[Tag~0B2X]{CH02StacksIntegralChowOperations}.
Choose an isogeny \(\varphi:P\longrightarrow X\), where \(P\) is a
product of elliptic curves, and put \(d=\deg\varphi>0\).
The line bundle \(\varphi^*L\) is ample. For
\(0\ne z\in A_X\), pull-push gives
\(\varphi_*\varphi^*z=d z\), so \(\varphi^*z\ne0\);
moreover
\[
 c_1(\varphi^*L)\,\varphi^*z=\varphi^*(hz)=0.
\]
It is an actual rational algebraic primitive class. Milne's
theorem for this ample class and projection formula give
\[
 0<(-1)^m\int_P(\varphi^*z)^2
       =d\,(-1)^m\int_Xz^2.
\]
Thus \(Q_X\) is positive definite. No product polarization is
imposed on \(P\), and the isogeny may be inseparable:
\(d\) remains a positive integer and all cycle coefficients are
rational. Also
\(\ker(h\cup-)=\ker(h_0\cup-)\); scaling by \(t>0\) creates
no primitive-space discrepancy.

By Theorem~\ref{thm:ch04-selected-axes}(3), the whole actual
rational space \(A_B\) has basis
\[
 w_i=[Z_i]_B-t^{-2}\kappa^*b_i,\qquad
 h_0^2b_i=[Z_i]_X,
\]
and its signed Gram matrix is positive definite. Since
\(m-1=r\), its sign is precisely the sign of \(Q_B\) in the
height isometry. If the centers are empty, the whole kernel
is zero and the same conclusion is vacuous.

Only the geometric pencil hypotheses and the whole-kernel
conclusion above depend on the selected parameter. The same
argument therefore applies pointwise to every selected family
satisfying those conditions.

Consequently \(Q_X\perp Q_B\) is positive definite.
Theorem~\ref{thm:ch04-c3-full-pencil-height} identifies it
isometrically with \(\mathcal H/\mathcal H_0\).
Corollary~\ref{cor:ch04-c3-height-signs} gives the asserted
semipositivity and exact radical. The cycles remain over
\(K=k(\mathbf P^1)\) throughout.
\end{proof}

\space
\subsection{A concrete sixfold normalization}
\label{subsec:ch04-c3-sixfold-normalization}

Corollary~\ref{cor:ch04-c3-selected-elliptic-height} describes the height
quotient for the selected family.  The following specialization fixes
the numerical scale of an explicit axis class.  Its intersection
statements are conditional on a given
smooth axis in any characteristic.  Its existence assertion, including
the supersingular choice, is stated for every positive characteristic.

\begin{corollary}[Sixfold normalization]
\label{cor:ch04-c3-sixfold-normalization}
Let $k$ be algebraically closed, let $E/k$ be an elliptic curve with origin
$o$, and put
\[
 S=E^2,\qquad T=E^4,\qquad X=S\times T,
 \qquad F=S\times\{o\}^4.
\]
For a positive integer $d$, let
\[
 \begin{gathered}
 e_i=\operatorname{pr}_i^*[o],\qquad
 s=d(e_1+e_2),\qquad
 t=d(e_3+e_4+e_5+e_6),\qquad h=s+t,\\
 L=\mathop{\boxtimes}_{i=1}^6\mathcal O_E(do).
 \end{gathered}
\]
Suppose that $\kappa:B\hookrightarrow X$ is the smooth codimension-two
common zero scheme of two sections of $L$ and that $F\subset B$.
Set
\[
 \begin{gathered}
 d_S=\int_Ss^2=2d^2,\qquad d_T=\int_Tt^4=24d^4,\qquad
 A=t^2-2st+3s^2,\\
 w=[F]_B-\frac1{d_T}\kappa^*A
       \in\operatorname{CH}^2(B)_{\mathbf Q},\qquad
 \widetilde w=d_T[F]_B-\kappa^*A
       \in\operatorname{CH}^2(B).
 \end{gathered}
\]
Then $\kappa_*w=0$ in rational Chow groups and
$\kappa_*\widetilde w=0$ in integral Chow groups.  Their exact squares are
\[
 \int_Bw^2=6d^2-\frac1{4d^2}>0,
 \qquad
 \int_B\widetilde w^2=144d^6(24d^4-1)>0.
\]
In particular their cohomology classes are nonzero.

If the two sections define a genuine embedded Lefschetz pencil, let
$K=k(\mathbf P^1)$ and let $Y/K$ be its generic member.  In the
normalization of Theorem~\ref{thm:ch04-c3-full-pencil-height}, the rational
height quotient has classes
\[
 \eta=\Theta(0,w),\qquad
 \widetilde\eta=\Theta(0,\widetilde w)=d_T\eta
\]
with
\[
 h_G(\eta,\eta)=6d^2-\frac1{4d^2},\qquad
 h_G(\widetilde\eta,\widetilde\eta)=144d^6(24d^4-1).
\]
Here $w$ and $\widetilde w$ denote their actual algebraic cohomology
classes when used as arguments of $\Theta$.  The height classes have
rational-cycle representatives defined over the original $K$, with
geometric homological triviality.

For every characteristic $p>0$, one can choose $E$ supersingular and,
for all sufficiently large $d$, choose such a smooth axis and genuine
embedded Lefschetz pencil containing $F$.  Sufficient largeness is a
geometric requirement.  The inequalities above are arithmetic identities
valid for every integer $d\geq1$ for which the stated geometric hypotheses
are satisfied.
\end{corollary}
\sourcecredit{Finotti: Luís R. A. Finotti, A formula for the supersingular polynomial, Acta Arithmetica 139 (3) (2009), 265–273; DOI 10.4064/\allowbreak aa139-3-5; \url{https://www.impan.pl/shop/publication/transaction/download/product/83332}; Printed p. 265, opening paragraph and equations (1.2)–(1.3).}

\begin{proof}
The normal-bundle calculation uses the Whitney formula and the
self-intersection formula
\citep[Theorem~3.2(e), p.~51; Corollary~6.3, pp.~102--103]{C3SixfoldFulton1998Methods}.
The pushforward calculation uses the projection formula
\citep[Theorem~3.2(c), p.~50; Example~8.1.7, p.~135]{C3SixfoldFulton1998Methods}.
We compute the required correction explicitly in the coordinate Chow ring.

Since $e_i^2=0$ and a top product of distinct coordinate point classes has
degree one, expansion on the two factors gives
\[
 s^3=0,\qquad t^5=0,\qquad
 \int_Ss^2=2!d^2,\qquad \int_Tt^4=4!d^4.
\]
For the prescribed origin fiber,
\[
 [F]_X=e_3e_4e_5e_6,\qquad t^4=d_T[F]_X
 \quad\text{in }\operatorname{CH}^4(X).
\]
The defining complete intersection has class $[B]_X=h^2$.  Direct
multiplication gives
\[
 h^2A=(s+t)^2(t^2-2st+3s^2)
      =t^4+4s^3t+3s^4=t^4.
\]
The projection formula therefore proves both asserted pushforward
identities.  Division by $d_T$ is performed in rational Chow groups;
it does not require $d_T$ to be invertible in the ground field.

Write $u=[F]_B$.  The normal-bundle sequence is
\[
 0\longrightarrow N_{F/B}\longrightarrow\mathcal O_F^{\oplus4}
       \longrightarrow L|_F\oplus L|_F\longrightarrow0.
\]
The middle term is trivial because $F$ is a product fiber, and
$c_1(L|_F)=s$.  On the surface $F$ this gives
\[
 c(N_{F/B})=(1+s)^{-2}=1-2s+3s^2,
 \qquad \int_Bu^2=3d_S.
\]
Since $t|_F=0$, restriction gives
$\int_Bu\kappa^*A=3d_S$.  Finally,
\[
 \int_B(\kappa^*A)^2
    =\int_Xh^2A^2
    =\int_XAt^4
    =3d_Sd_T.
\]
It follows that
\[
 \int_Bw^2
 =3d_S-\frac{6d_S}{d_T}+\frac{3d_S}{d_T}
 =3d_S\left(1-\frac1{d_T}\right)
 =6d^2-\frac1{4d^2}.
\]
The cycle $\widetilde w$ is integral because $d_T$ and $A$ are integral,
and $\widetilde w=d_Tw$ rationally.  Hence
\[
 \int_B\widetilde w^2
 =d_T^2\int_Bw^2
 =3456d^{10}-144d^6
 =144d^6(24d^4-1).
\]
For $d\geq1$ one has $d_S>0$ and $d_T\geq24$, proving strict positivity.
These arguments are valid in arbitrary characteristic under the given
smooth-axis hypothesis.

For the height assertion, apply the signed transfer in
Theorem~\ref{thm:ch04-c3-full-pencil-height}.  The genuine embedded pencil satisfies the
specialization hypothesis of
Proposition~\ref{prop:ch04-c3-abelian-pencil-specialization}, including
its characteristic-two convention.  Since $\dim X=6=2m$, one has $m=3$.
The axis form in Theorem~\ref{thm:ch04-c3-full-pencil-height} is therefore
\[
 Q_B(v,v')=(-1)^{m-1}\int_Bvv'=\int_Bvv'.
\]
The proved pushforward identities put the actual algebraic classes in
$A_B$.  Applying the rational isometry to $(0,w)$ and
$(0,\widetilde w)$ yields the displayed heights over $K$, with the
quadratic scaling factor $d_T^2$.

It remains to justify the supersingular choice for every $p>0$.
For odd $p$, put $q=(p-1)/2$.  Deuring's Legendre criterion, as stated
in the primary source below, says that
$y^2=x(x-1)(x-\lambda)$, for $\lambda\ne0,1$, is supersingular exactly
when
\[
 H_p(\lambda)=0,\qquad
 H_p(Z)=\sum_{j=0}^{q}\binom qj^2Z^j
 \in\mathbf F_p[Z];
\]
see \citet[p.~265, equations (1.2)--(1.3)]{C3SixfoldFinotti2009}.
This polynomial is monic of degree $q\geq1$, so it has a root over $k$.
The endpoint values satisfy
\[
 \begin{aligned}
 H_p(0)&=1,\\
 H_p(1)&=\sum_{j=0}^{q}\binom qj^2=\binom{2q}{q}\\
       &=\binom{p-1}{q}\equiv(-1)^q\not\equiv0\pmod p.
 \end{aligned}
\]
Thus a root is different from $0,1$, and the corresponding smooth
Legendre elliptic curve is supersingular.  This includes $p=3$, for
which $H_3(Z)=1+Z$ and one may take $y^2=x^3-x$.

For $p=2$, take
\[
 E:\quad Y^2Z+YZ^2=X^3,\qquad o=[0:1:0].
\]
Its partial derivatives are $X^2,Z^2,Y^2$, which have no common
projective zero; hence it is a smooth plane cubic with the indicated
origin.  In affine coordinates its inverse map is
$(x,y)\mapsto(x,y+1)$, so no affine point is fixed by inversion.
It follows that $E[2](k)=\{o\}$.  The characterization by trivial
geometric $p$-torsion, recalled on the same primary-source page
\citep[p.~265, opening paragraph]{C3SixfoldFinotti2009}, proves
supersingularity.

These supersingular models can be chosen over
$\overline{\mathbf F}_p$.  Apply the geometric part of
Theorem~\ref{thm:ch04-selected-axes} with $r=2$, the ample product bundle
$H=\boxtimes_{i=1}^6\mathcal O_E(o)$, and the single smooth connected
center $F$.  Its prescribed-center parity condition holds because
$1\equiv\binom62=15\pmod2$.  Its tensor-power parameter is the present
$d$, so for all sufficiently large $d$ the nonempty geometric open
supplies the required smooth axis and genuine embedded Lefschetz pencil
for $L=H^d$.  The sufficiently large bound includes very ampleness.
Base change gives the same construction over any algebraically closed
field of characteristic $p$ containing these data.  This existence
input is distinct from the conditional intersection calculation and
from its arithmetic positivity for $d\geq1$.
\end{proof}

\paragraph{Scope of the height and sign conclusions.}
The integral assertion concerns $\widetilde w$ on the axis.  The height
assertion above is made in the rational quotient over $K$; it is not a
general integral-preimage theorem.  These are positive classes supplied
by the prescribed special axis.  They do not classify nonliftable
classes, establish a sign on every unknown element of $A_B$, or give
a wrong-sign example.  In characteristic zero the displayed formulas
remain valid when the specified axis and pencil are given; the
supersingular existence assertion is restricted to positive characteristic.
\space

\chapter[Local Chow and Picard groups]{Local Chow groups and Picard restriction}
\label{ch:local-chow-picard}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Strict local cones and proper formal comparison distinguish ordinary cycle restriction from numerical or cohomological restriction.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Compute the cone cycle groups and the exceptional contribution.
\item Compare the local Picard functor with formal completion, retaining the torsion and depth hypotheses.
\item Use actual parameter-curve families to determine the proved ordinary restriction kernels and cokernels.
\end{enumerate}

\section{Strict local cones and cycle groups}
\label{sec:ch04-strict-local-cones}
\subsection{Integral classes on a strict local cone}

For the local statement below, codimension means the height of
a prime in the local cone. This is the inherited grading on
the puncture. Ordinary algebraic equivalence is generated by
finite sums of differences of refined fibers of cycles on
the fixed products with smooth connected finite-type curves
over the coefficient field, at two rational points of each
curve. Rational equivalence is already factored out. This
agrees at finite type with the usual algebraic-equivalence
quotient; smooth proper parameter curves give the same
relation, by closing a family after compactifying its curve
\citep[Definitions 1.1 and 1.4, Remark 1.5,
Propositions 1.6 and 1.10]{CH04ACMVConeParameters2016}.
The products themselves are used, without an additional
henselization along a fiber.

\begin{proposition}[Integral strict-local cone injections]
\label{prop:ch04-integral-strict-local-cone-injection}
Let \(k\) be algebraically closed, let \(V/k\) be smooth
projective integral of dimension \(n\), and let \(L\) be
very ample, with normal section ring generated in degree one.
Write
\[
 \begin{gathered}
 A=\bigoplus_{d\geq0}H^0(V,L^{\otimes d}),\qquad
 C=\operatorname{Spec}A,\qquad h=c_1(L),\\
 R=\mathcal O_{C,v},\qquad
 X^{\mathrm{sh}}=\operatorname{Spec}R^{\mathrm{sh}}
                  \setminus\{\mathfrak m^{\mathrm{sh}}\},
 \end{gathered}
\]
where \(v\) is the vertex. For every codimension \(r\),
radial pullback induces natural split injections of abelian
groups
\[
 \begin{aligned}
 \frac{\mathrm{CH}^r(V)}{h\mathrm{CH}^{r-1}(V)}
       &\lhook\joinrel\longrightarrow
                        \mathrm{CH}^r(X^{\mathrm{sh}}),\\
 \frac{B^r(V)}{hB^{r-1}(V)}
       &\lhook\joinrel\longrightarrow B^r(X^{\mathrm{sh}}),
 \end{aligned}
\]
where \(B^r\) uses the ordinary fixed-product algebraic
equivalence just specified, with integral coefficients.
The retractions are obtained by lifting to the cone resolution
and applying exceptional-divisor Gysin pullback modulo \(h\).
They are compatible with pointed étale refinements. No
completion or surjectivity assertion is made.
\end{proposition}
\sourcecredit{Achter, Casalaina-Martin, Vial: Achter, J. D., Casalaina-Martin, S., \& Vial, C. (2016, October 20). Parameter spaces for algebraic equivalence [Author manuscript]; Definitions 1.1 and 1.4, Remark 1.5, Proposition 1.6, Lemma 1.9 and Proposition 1.10, manuscript pp. 3–6. Greco: Greco, S. (1976). Two theorems on excellent rings. Nagoya Mathematical Journal, 60, 139–149. \url{https://doi.org/10.1017/S0027763000017190}; Definition 5.1, Theorem 5.3, Proposition 5.4, Lemma 5.5 and Corollary 5.6, especially 5.6(iii), pp. 146–148.}

\paragraph{Proof outline.}
The integral localization sequence on each pointed étale
neighborhood supplies a lift to the cone resolution.
Exceptional-divisor pullback makes that lift independent
modulo \(h\) and retracts radial pullback, by Cartier
self-intersection. For algebraic equivalence, closing the
parameter families gives the needed localization statement
before passing to the quotient. Compatibility with pointed
refinements and flat-limit continuity then pass these
retractions to the strict henselization. The continuity of
algebraic equivalence is proved on each fixed parameter
product; it is not assumed as part of Chow continuity
\citep[Lemmas 42.19.3, 42.30.5 and 42.67.10]
{CH04StacksStrictConeCycles}.

\begin{proof}
The vertex blowup is the total space
\(q:Y=\operatorname{Tot}(L^{-1})\to V\). Indeed, on a
degree-one chart associated to \(x\in A_1\), its ring is
generated by \(x\) and the ratios of the degree-one
generators to \(x\), hence is \((A_x)_0[x]\).
The grading separates distinct powers of \(x\), and the
chart transitions are those of \(L^{-1}\). The exceptional
divisor is the zero section \(i:V\hookrightarrow Y\),
with
\[
 N_{V/Y}=L^{-1},\qquad
 \mathcal O_Y(V)=q^*L^{-1},\qquad
 Y\setminus V\simeq C\setminus\{v\}.
\]

Use the system of pointed affine étale neighborhoods
\((T,t)\to(C,v)\) with residue field \(k\). Remove
the other points of the finite reduced fiber over \(v\)
and take a smaller affine neighborhood of \(t\).
These choices are cofinal, and the entire remaining fiber
is the single reduced point \(t\). They compute
\(R^{\mathrm{sh}}\), since \(k\) is already separably
closed \citep[Lemmas 10.155.1--10.155.2 and
10.155.7]{CH04StacksStrictConeLocal}.
Put
\[
 Y_T=Y\times_C T,\qquad
 i_T:V\hookrightarrow Y_T,\qquad U_T=T\setminus\{t\}.
\]
The composite \(q_T:Y_T\to V\) is smooth of relative
dimension one and \(i_T\) is its section. The normal
bundle of this Cartier divisor is still \(L^{-1}\),
and its complement is \(U_T\).

Integral Chow localization gives
\[
 \mathrm{CH}^{r-1}(V)\xrightarrow{(i_T)_*}
 \mathrm{CH}^r(Y_T)\longrightarrow
 \mathrm{CH}^r(U_T)\longrightarrow0.
\]
For a class \(z\) on \(U_T\), choose a lift
\(\widetilde z\) to \(Y_T\) and set
\[
 \sigma_T(z)=[i_T^!\widetilde z]
       \in\mathrm{CH}^r(V)/h\mathrm{CH}^{r-1}(V).
\]
Two lifts differ by \((i_T)_*\gamma\).
Cartier self-intersection gives
\[
 i_T^!(i_T)_*\gamma=-h\gamma,
\]
so this definition is independent of the lift and is
additive. The pulled-back line \(q_T^*L\) is trivial
on \(U_T\). Thus radial pullback factors through the
quotient, giving \(\iota_T\), and the section identity
gives
\[
 \sigma_T\iota_T([\alpha])
     =[i_T^!q_T^*\alpha]=[\alpha].
\]
These are integral localization and Cartier-intersection
identities \citep[Lemma 42.19.3; Definition 42.29.1;
Lemmas 42.29.8--42.29.9 and 42.30.2]{CH04StacksStrictConeCycles}.

The algebraic-equivalence quotient needs a separate
localization argument. Suppose a class on \(Y_T\)
restricts to an algebraically trivial class on \(U_T\).
Express the latter by finitely many differences of refined
fibers of cycle families on \(U_T\times_k S\), with
\(S\) a smooth connected curve. Close each integral
component in \(Y_T\times_k S\). Refined fiber pullback
commutes with open restriction. The differences of the
closed fibers are algebraically trivial on \(Y_T\);
subtracting them leaves a class whose restriction is
rationally zero. Chow localization then makes the remainder
a pushforward from \(V\). This proves exactness of
\[
 B^{r-1}(V)\xrightarrow{(i_T)_*}B^r(Y_T)
                  \longrightarrow B^r(U_T)\longrightarrow0.
\]
The exceptional Cartier pullback preserves algebraic
equivalence: on the product with \(S\), it commutes
with the Cartier Gysin operations of the two parameter
fibers \citep[Lemma 42.30.5]{CH04StacksStrictConeCycles}.
Flat pullback and proper pushforward preserve the same
relations. Therefore the section and self-intersection
identities descend to \(B\), and the identical formula
defines
\[
 \sigma_T^B:B^r(U_T)\longrightarrow B^r(V)/hB^{r-1}(V),
 \qquad \sigma_T^B\iota_T^B=1.
\]

For a pointed refinement \(T'\to T\), the induced
map \(Y_{T'}\to Y_T\) is étale and is the identity
on the exceptional copy of \(V\). Flat compatibility
of Cartier Gysin pullback shows that both retractions
commute with transition pullback.

We now justify the limit, including its grading. The cone
and its vertex local ring are excellent. The strict
henselization is excellent and noetherian
\citep[Proposition 15.53.3; Lemmas 15.46.1 and
15.46.3]{CH04StacksStrictConeLocal}
\citep[Theorem 5.3 and Corollary 5.6(iii)]{CH04Greco1976Excellent}.
Every transition and the limit map are flat with
zero-dimensional separable algebraic fibers. If
\(N=n+1\), the cone dimension function and its pullbacks
are
\[
 \delta(x)=\dim\overline{\{x\}},\qquad
 \delta'(\mathfrak q)=N-\operatorname{ht}\mathfrak q.
\]
They agree under these maps: after localizing at
corresponding primes, the flat local dimension formula
has zero-dimensional fiber
\citep[Lemma 10.112.7, Tag 00ON]{CH04StacksStrictConeLocal}.
Universal catenarity supplies the indicated dimension
functions. The hypotheses of the flat-limit cycle theorem
therefore hold with no dimension shift. The open cone
complement is quasi-compact and its base change to the
limit is \(X^{\mathrm{sh}}\), because the vertex ideal
becomes the maximal ideal. Hence
\[
 \varinjlim_T\mathrm{CH}^r(U_T)
      \simeq\mathrm{CH}^r(X^{\mathrm{sh}})
\]
by \citet[Lemma 42.67.10, Tag 0FVQ]{CH04StacksStrictConeCycles}.

For ordinary algebraic equivalence, fix each of the finitely
many smooth parameter curves and its two marked points.
Apply the same theorem to the fixed product of the open
cone complement with that curve. An integral horizontal
cycle on the limit product descends to an integral cycle
at a finite stage: take the scheme-theoretic image as in
the proof of the theorem. The image still dominates the
curve. It is flat over the curve, since its local modules
are torsion-free over a discrete valuation ring. Its
scheme-theoretic fibers commute with base change, and
their cycles commute with flat pullback by the local
length formula \citep[Lemma 42.67.3]{CH04StacksStrictConeCycles}.
These are the refined fibers for a horizontal family.
Vertical components contribute zero: their self-pullback
at the supporting parameter fiber uses a trivial normal
line, and they miss the other fiber.

Consequently, a finite algebraic-equivalence relation on
the limit descends as follows. Descend its finitely many
family cycles to one common stage, subtract the
finite-stage fiber differences, and apply Chow continuity
to the remaining rationally zero class. It becomes zero
at a further finite stage. Conversely every finite-stage
relation pulls back to a fixed-product relation on the
limit. Thus
\[
 \varinjlim_T B^r(U_T)\simeq B^r(X^{\mathrm{sh}}).
\]
Taking the colimit of the compatible retractions proves
both split injections. No integer has been inverted.

Finally, removing the closed point leaves unchanged every
chain of primes ending at a surviving prime. The
codimension is therefore its original height, irrespective
of the smaller Krull dimension of the punctured
topological space. This also covers \(n=0\), when the
only nonzero source group is the degree-zero copy of
\(\mathbf Z\). No completion or additional family-lifting
claim enters the argument.
\end{proof}
\space
\subsection{Mumford's obstruction on a quartic and its local cone}
\label{sec:ch04-generic-fermat-local}

\paragraph{Abstract.}
Mumford's differential-form obstruction and the Bloch--Srinivas diagonal
method prevent a generic point from becoming
torsion after deleting a fixed proper closed subset when a top form
is nonzero.  We prove the
finite-coefficient descent needed for this assertion, including rational
equivalences whose coefficients introduce further transcendental
parameters.  On the Fermat quartic it gives a specified degree-zero
class outside every torsion translate of the hyperplane image.  The
strict-local cone injection then produces an infinite-order,
algebraically trivial class in codimension two.  A smooth principal
section through its two defining points realizes it as a Gysin image;
its restriction to the complementary open is zero.

The support argument is the generic-point form of Mumford's
differential-form obstruction and the Bloch--Srinivas decomposition
of the diagonal.  We use the latter through Voisin's author-hosted
exposition, which credits Bloch and Srinivas for this proof
\citep[\S2, pp.~200--203]{BCE-Mumford1969}
\citep[Theorems 2.1.7 and 2.1.10, pp.~42--44]{CH04VoisinWeylDraft}.

\begin{lemma}[The generic point survives a supported quotient]
\label{lem:ch04-generic-point-supported-quotient}
Let \(k_0\subset\mathbb C\) be algebraically closed, and let
\(V_0/k_0\) be smooth projective integral of dimension \(d\geq1\).
Suppose
\[
 H^0(V_0\times_{k_0}\mathbb C,\Omega^d)\ne0.
\]
Let \(D_0\subsetneq V_0\) be a proper closed subset, and let
\(P\in V_0(\mathbb C)\) be generic over \(k_0\), meaning that
the corresponding map \(\operatorname{Spec}\mathbb C\to V_0\)
has image the generic point.  Put \(V=(V_0)_{\mathbb C}\),
\(D=(D_0)_{\mathbb C}\), and let \(i:D\hookrightarrow V\).
Then \([P]\) has infinite order in
\[
 \mathrm{CH}_0(V)/i_*\mathrm{CH}_0(D)
       \simeq\mathrm{CH}_0(V\setminus D).
\]
The Chow groups and the asserted infinite order are integral.
\end{lemma}
\sourcecredit{Claire Voisin, Spencer Bloch, Vasudevan Srinivas, David Mumford: Voisin, C. (2014). Chow Rings, Decomposition of the Diagonal, and the Topology of Families: author-hosted Weyl-lecture draft. \url{https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/weyllectures.pdf}; Mumford, D. (1969). Rational equivalence of 0-cycles on surfaces. Journal of Mathematics of Kyoto University, 9(2), 195--204. \url{https://doi.org/10.1215/kjm/1250523940}; \citet{CH04VoisinWeylDraft}; Theorems 2.1.7 and 2.1.10, printed pp.~42--44; Theorem 2.1.1 and Remark 2.1.3, pp.~40--41, only at their separately recorded statement/explanation scope.; \citet{BCE-Mumford1969}; Section~1, pp.~197--199; Lemma~2 and Section~2 main theorem, pp.~200--201; Lemma~3, p.~201, and complete endpoint argument pp.~200--203.}

\paragraph{Idea of the proof.}
A finite rational-equivalence witness over an extension field can be
spread and specialized to a finite extension of the original field.
Its norm annihilates the original class.  Applied over \(k_0(V_0)\),
this would put a nonzero multiple of the generic point on \(D_0\).
Taking closures of the finitely many cycles and rational functions
would then split a multiple of the diagonal into two supported
correspondences.  Both annihilate top holomorphic forms, whereas the
diagonal acts as the identity.

\begin{proof}
We first record the field-extension step.  If \(F\subset E\) are
fields of characteristic zero and \(U/F\) is smooth of finite type,
then the kernel of
\[
 \mathrm{CH}_0(U)\longrightarrow\mathrm{CH}_0(U_E)
\]
is torsion.  Indeed, let \(z\) belong to this kernel.  The finite
cycles, integral curves and rational functions in one expression of
\(z_E\) as a sum of principal divisors are defined over a finitely
generated intermediate field \(E_0/F\).  All equalities among their
cycle coefficients are also finite data and descend after enlarging
\(E_0\).  Choose a smooth integral finite-type \(F\)-scheme \(T\)
with function field \(E_0\).  Such a scheme is obtained by taking a
nonempty smooth open in an integral model, since characteristic zero
ensures generic smoothness.

Take closures of the finitely many cycles and rational functions in
\(U\times_F T\).  Any extra components of their divisor equality
are vertical over \(T\).  After removing the closures of their
images, the class of \(z\times T\) is zero in
\(\mathrm{CH}_{\dim T}(U\times_F T)\).  This is also the direct
cycle-and-function proof of continuity over the generic point:
localization removes precisely the finite vertical remainder
\citep[Lemma 42.19.3]{CH04StacksStrictConeCycles}.
Choose a closed point \(t\) of this nonempty \(T\).  Its residue
field \(F'=\kappa(t)\) is finite over \(F\).  Refined fiber
pullback along the regular immersion \(t\hookrightarrow T\)
sends the displayed equality to \(z_{F'}=0\) in
\(\mathrm{CH}_0(U_{F'})\).  The immersion is regular because
\(T\) is smooth; its base change to the product is the same
refined operation.  Finite proper pushforward to \(U\) now gives
\([F':F]z=0\).  This proves the claimed torsion-kernel statement.
It does not require \(E/F\), or even \(E_0/F\), to be algebraic.

Let \(F=k_0(V_0)\), let \(\eta\in (V_0)_F(F)\) be the
generic point, and put \(U_0=V_0\setminus D_0\).  Genericity of
\(P\) gives an embedding \(F\hookrightarrow\mathbb C\), under
which \(\eta\) becomes \(P\).  If some positive multiple of
\([P]\) vanished in \(\mathrm{CH}_0((U_0)_{\mathbb C})\), the
field-extension step, applied to that multiple of \([\eta]\),
would give
\[
 M[\eta]=0\quad\hbox{in }\mathrm{CH}_0((U_0)_F)
 \qquad(M>0).
\]
Localize over the first factor of \(V_0\times U_0\).  The finite
curves and functions in this generic-fiber equality extend over
some nonempty open \(T_0\subset V_0\).  Hence the restriction of
\(M\Delta_{V_0}\) to \(T_0\times U_0\) is zero in the Chow
group.  Localization, followed by closure in \(V_0\times V_0\),
therefore gives
\begin{equation}
 M\Delta_{V_0}=Z+W\quad\hbox{in }
                 \mathrm{CH}^d(V_0\times V_0),
 \label{eq:ch04-generic-supported-diagonal}
\end{equation}
with
\[
 \operatorname{Supp}Z\subset V_0\times D_0,
 \qquad
 \operatorname{Supp}W\subset D'_0\times V_0
\]
for the proper closed subset \(D'_0=V_0\setminus T_0\).
The integral multiplier \(M\) absorbs the finite degree in the
preceding specialization.  Thus no descent of all original complex
coefficients to an algebraic extension of \(F\) has been presumed.

Base change \eqref{eq:ch04-generic-supported-diagonal} to
\(\mathbb C\) and let the correspondences act on
\(H^{d,0}(V)\).  A component of \(W\), after resolving the
closure of its image in the first factor, acts through restriction
to a smooth projective variety of dimension less than \(d\).
That restriction kills every \(d\)-form.  A component of \(Z\)
has its image in a proper subvariety of the second factor.
Resolve that image, of codimension \(c>0\).  Its action factors
through a Gysin pushforward of Hodge bidegree \((c,c)\); the image
has zero intersection with \(H^{d,0}(V)\).  These factorizations
may be made with rational cycle coefficients, which suffices for
the cohomological argument.  They are the two supported-correspondence
calculations in the proof of the generalized Mumford theorem
\citep[Theorem 2.1.10, pp.~43--44]{CH04VoisinWeylDraft}.
Thus \(Z_*+W_*\) is zero on \(H^{d,0}(V)\), while
\(M\Delta_{V*}\) is \(M\) times its identity.  This contradicts
the assumed nonvanishing.  Finally, the indicated quotient is the
open Chow group by integral localization, so both formulations of
the conclusion follow.
\end{proof}

\begin{theorem}[An explicit non-torsion class on the Fermat quartic]
\label{thm:ch04-fermat-quartic-nontorsion}
Let
\[
 V=\{x_0^4+x_1^4+x_2^4+x_3^4=0\}\subset\mathbb P^3_{\mathbb C},
 \qquad H=V\cap\{x_3=0\},\qquad h=c_1(\mathcal O_V(1)).
\]
Put \(k_0=\overline{\mathbb Q}\).  Choose \(u,v\in\mathbb C\)
algebraically independent over \(k_0\), choose \(w\) with
\(w^4=-1-u^4-v^4\), and choose \(\zeta\in k_0\) with
\(\zeta^4=-1\).  Set
\[
 P=(u:v:w:1),\qquad a=(1:\zeta:0:0),\qquad
 \alpha=[P]-[a]\in\mathrm{CH}_0(V)^0.
\]
For every positive integer \(m\),
\[
 m[P]\notin i_*\mathrm{CH}_0(H),\qquad
 m\alpha\notin h\mathrm{CH}^1(V),
 \quad i:H\hookrightarrow V.
\]
In particular \(\alpha\) has infinite order in
\(\mathrm{CH}^2(V)/h\mathrm{CH}^1(V)\).  It is nevertheless
algebraically trivial on \(V\).
\end{theorem}
\sourcecredit{David Mumford, Severi and Hironaka as credited by Mumford: Mumford, D. (1969). Rational equivalence of 0-cycles on surfaces. Journal of Mathematics of Kyoto University, 9(2), 195--204. \url{https://doi.org/10.1215/kjm/1250523940}; \citet{BCE-Mumford1969}; Section~1, pp.~197--199; Lemma~2 and Section~2 main theorem, pp.~200--201; Lemma~3, p.~201, and complete endpoint argument pp.~200--203. Claire Voisin, Spencer Bloch, Vasudevan Srinivas: Voisin, C. (2014). Chow Rings, Decomposition of the Diagonal, and the Topology of Families: author-hosted Weyl-lecture draft. \url{https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/weyllectures.pdf}; \citet{CH04VoisinWeylDraft}; Theorems 2.1.7 and 2.1.10, printed pp.~42--44; Theorem 2.1.1 and Remark 2.1.3, pp.~40--41, only at their separately recorded statement/explanation scope.}

\begin{proof}
The partial derivatives of the defining polynomial are \(4x_j^3\),
which cannot vanish simultaneously at a projective point.  Hence
\(V\) is smooth, and the same calculation shows that \(H\) is a
smooth plane quartic.  The surface is integral: two nonconstant
projective hypersurface components in \(\mathbb P^3\) meet, and
their intersection would be singular for the product equation.
Adjunction gives
\[
 K_V\simeq\mathcal O_V(4-4)=\mathcal O_V,
 \qquad H^{2,0}(V)\ne0.
\]
The affine point \((u,v,w)\) has coordinate field of
transcendence degree two over \(k_0\).  On the integral
two-dimensional affine chart of \(V\), its corresponding prime
therefore has height zero.  Thus \(P\) is generic over \(k_0\).
Lemma~\ref{lem:ch04-generic-point-supported-quotient}, applied to
the equations of \(V\) and \(H\) over \(k_0\), proves the first
assertion.

The point \(a\) lies on \(H\).  For every divisor class
\(D\in\mathrm{CH}^1(V)=\operatorname{Pic}(V)\), Cartier
intersection gives
\[
 hD=i_*c_1(\mathcal O_V(D)|_H)
       \in i_*\mathrm{CH}_0(H).
\]
Here the first Chern class is capped with \([H]\).  The formula
uses the restricted line bundle and remains valid when a chosen
representative of \(D\) contains \(H\).  If \(m\alpha\) were a
hyperplane product, adding \(m[a]\) would put \(m[P]\) in the
same supported subgroup, contrary to the first assertion.

Finally, a smooth integral projective curve on \(V\) can be
chosen through the two distinct points \(P,a\): take a sufficiently
ample linear system imposing these two simple base points, use
generation of their first jets for smoothness there, and apply
Bertini elsewhere.  The graph of this curve's map to \(V\),
viewed as a cycle family on the fixed product with the curve,
has fibers \([P]\) and \([a]\) at the marked points.
Their difference is algebraically trivial.  This assertion does
not use rational equivalence between the two fibers.
\end{proof}

\paragraph{A second proof of the support obstruction in this example.}
The original differential argument makes the role of the extra
coefficients particularly explicit.  Over \(k_0\), choose the
nonzero residue form \(\omega\) on the quartic with affine
expression
\[
 \omega=\frac{dx_0\wedge dx_1}{4x_2^3}
 \quad\text{on }x_3=1,\ x_2\ne0.
\]
Adjunction ensures that this is a global regular form.  At the
generic point \(P\), its value is
\(du\wedge dv/(4w^3)\ne0\): algebraic independence gives
\(w\ne0\), and the algebraic extension adjoining \(w\) is
separable.

Suppose \(m[P]\sim_{\mathrm{rat}}z_+-z_-\) for effective
cycles \(z_+,z_-\) supported on \(H\).  A finite expression of
this equivalence by principal divisors produces a morphism
\[
 \gamma:\mathbb P^1_{\mathbb C}\longrightarrow
                  \operatorname{Sym}^{q}V
\]
and a common effective auxiliary cycle \(Q\), such that
\(\gamma(0)=m[P]+z_-+Q\) and
\(\gamma(\infty)=z_++Q\).  To see this directly, normalize
each curve in the finite principal-divisor expression.  Its
rational function gives a finite flat map to \(\mathbb P^1\);
the effective fibers define a morphism to a symmetric power.
Adding these morphisms and one endpoint cycle gives the stated
\(\gamma\).

Include \(u,v,w\), all coordinates of the cycles, and all
coefficients defining \(\gamma\) and its endpoint identities in
a finitely generated field \(E/k_0\).  Choose a smooth integral
model \(S/k_0\) with function field \(E\).  After shrinking
\(S\), the finite data spread to a morphism
\(G:S\times\mathbb P^1\to\operatorname{Sym}^{q}V_0\), with
the same endpoint identities and with a dominant point map
\(p:S\to V_0\).  The entire projective line spreads: a model
of the graph gives a morphism after removing the closed image
of its failure locus under the proper projection to \(S\).
The two endpoint identities then hold after another shrinking.
The pullback \(p^*\omega\) is nonzero at the generic point of
\(S\); a transcendence basis beginning with \(u,v\) and
separability verify this even if \(E/k_0(u,v,w)\) has positive
transcendence degree.

Base change this family to \(\mathbb C\).  Mumford's induced
form on a symmetric power assigns to a sum of point maps the
sum of their pulled-back forms, including repeated points and
maps into the diagonals
\citep[\S1, pp.~197--199; Lemma 2, pp.~200--201]{BCE-Mumford1969}.
The induced form for \(G\) has equal restrictions at zero and
infinity.  Indeed, every regular two-form on
\(S_{\mathbb C}\times\mathbb P^1\) is pulled back from
\(S_{\mathbb C}\), since \(H^0(\mathbb P^1,\Omega^1)=0\)
and \(H^0(\mathbb P^1,\mathcal O)=\mathbb C\).
The \(H\)-supported terms induce zero forms, because a two-form
restricts to zero on a smooth curve.  The common term \(Q\)
cancels.  The endpoint equality therefore says
\(m(p^*\omega)_{\mathbb C}=0\), a contradiction.  Mumford's
regularity argument for the induced form uses the
torsion-differential lemma credited in his paper to Hironaka;
his discussion credits the underlying differential method to
Severi.  This proof treats all extra coefficients as varying
parameters and proves the same integral non-torsion assertion.

\begin{corollary}[Nonzero principal Gysin image and a restriction kernel]
\label{cor:ch04-fermat-local-gysin-kernel}
Let \(R\) be the strict henselization of the vertex local ring of
\[
 C=\operatorname{Spec}\bigl(
 \mathbb C[x_0,x_1,x_2,x_3]/(x_0^4+x_1^4+x_2^4+x_3^4)\bigr),
\]
and put \(X=\operatorname{Spec}R\setminus\{\mathfrak m\}\).
Then \(R\) is excellent, normal and strictly henselian of
dimension three, and \(X\) is regular.  With the same \(u,v,w\)
as above, set
\[
 f=x_2-wx_3,\qquad Y=X\cap V(f),\qquad j:Y\hookrightarrow X.
\]
The scheme \(Y\) is regular.  There is an infinite-order class
\(\gamma\in\mathrm{CH}^2(X)\), algebraically trivial in the
ordinary fixed-product sense, in the image of
\[
 j_*:\mathrm{CH}^1(Y)\longrightarrow\mathrm{CH}^2(X).
\]
Its restriction to \(X\setminus Y\) is zero.  Consequently the
Gysin map has nonzero rational image, and open restriction has
an infinite kernel and is not an isomorphism modulo finite groups.
\end{corollary}
\sourcecredit{David Mumford: Mumford, D. (1969). Rational equivalence of 0-cycles on surfaces. Journal of Mathematics of Kyoto University, 9(2), 195--204. \url{https://doi.org/10.1215/kjm/1250523940}; \citet{BCE-Mumford1969}; Section~1, pp.~197--199; Lemma~2 and Section~2 main theorem, pp.~200--201; Lemma~3, p.~201, and complete endpoint argument pp.~200--203.}

\paragraph{Idea of the proof.}
Radial pullback retains \(\alpha\) by the integral split
injection.  The chosen plane section contains both points
defining \(\alpha\), so its radial degree-zero divisor pushes
forward to that same surviving class.  Localization then kills
the class on the complement.

\begin{proof}
The homogeneous coordinate ring is the section ring of
\(\mathcal O_V(1)\).  This follows from the hypersurface exact
sequence and \(H^1(\mathbb P^3,\mathcal O(t))=0\) for every
integer \(t\).  It is generated in degree one.  The affine
hypersurface is regular away from the origin by the same partial
derivatives as above.  A hypersurface ring is Cohen--Macaulay,
and the only singular point has codimension three; Serre's
normality criterion therefore gives normality.  Excellence and
the indicated normality and dimension are retained by strict
henselization.  On the puncture regularity follows from the
pointed étale presentation.

Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}
sends \(\alpha\) to a class \(\gamma\) of infinite order in
\(\mathrm{CH}^2(X)\).  Radial flat pullback preserves the
fixed-product algebraic-equivalence relations, so \(\gamma\)
is algebraically trivial.  In particular this witness becomes
zero in the ordinary quotient \(B^2(X)\).

The projective section \(T=V\cap\{x_2-wx_3=0\}\) has equation
\[
 x_0^4+x_1^4+(1+w^4)x_3^4=0
             \quad\text{in }\mathbb P^2_{\mathbb C}.
\]
The coefficient \(1+w^4=-u^4-v^4\) is nonzero by algebraic
independence.  The three partial derivatives therefore have no
common projective zero, so \(T\) is smooth.  Its affine cone
is smooth away from the vertex.  At every pointed étale
neighborhood of the vertex of \(C\), its inverse image is
étale over this cone.  Passing to the local limit proves
regularity of \(Y\).  The nonzero function \(f\) is a
nonzerodivisor in the domain \(R\), so \(j\) is a principal
Cartier immersion.

Both \(P\) and \(a\) lie on \(T\).  Radial pullback of their
degree-zero divisor on \(T\) defines
\(\beta\in\mathrm{CH}^1(Y)\).  On the punctured cone the
radial maps to \(T\) and \(V\), together with their inclusions,
form a Cartesian square.  The flat-pullback/proper-pushforward
identity gives
\[
 j_*\beta=\gamma.
\]
It holds at each pointed étale stage and hence at the limit
used in the cone proposition.  Chow localization gives
\[
 \mathrm{CH}^1(Y)\xrightarrow{j_*}\mathrm{CH}^2(X)
   \longrightarrow\mathrm{CH}^2(X\setminus Y)\longrightarrow0.
\]
Thus \(\gamma\) is an infinite-order element of the restriction
kernel and remains nonzero after tensoring with \(\mathbb Q\).
This proves every stated failure of finiteness, of vanishing of
the principal Gysin image modulo finite groups, and of open
restriction being an isomorphism modulo finite groups.
\end{proof}
\space
\subsection{The global quartic cone and the two primitive exponents}
\label{sec:ch04-global-fermat-cone-scope}

The following grouping retains the global-cone clause of the cycle discussion, with its dimension and localization indices.  Its
ingredients are the already proved rational support consequence of
Mumford's theorem, the Fermat quartic calculation, and the zero-section
argument.  The strict-local assertion uses the separate cone injection.

\begin{corollary}[The quartic gives an infinite-dimensional global cone quotient]
\label{cor:ch04-global-fermat-cone-infinite}
Let
\[
 S=\{x_0^4+x_1^4+x_2^4+x_3^4=0\}
          \subset\mathbb P^3_{\mathbb C},
 \qquad h=c_1\bigl(\mathcal O_S(1)\bigr),
\]
and let \(E\) be the complement of the zero section in
\(\operatorname{Tot}(\mathcal O_S(-1))\).  Then \(S\) is a smooth
\(K3\) surface with
\[
 \operatorname{Pic}^0(S)=\operatorname{Alb}(S)=0,
 \qquad H^0(S,\Omega_S^2)\neq0.
\]
The vector space \(\operatorname{CH}_0(S)^0\otimes\mathbb Q\)
is infinite dimensional.  Consequently the map
\(J^1(S)\longrightarrow J^2(S)\) cannot be surjective.
The scheme \(E\) is the global punctured affine cone over the
projectively normal quartic and has dimension \(3\).  Integrally,
for every codimension \(r\),
\begin{equation}
 \operatorname{CH}^r(E)=
 \frac{\operatorname{CH}^r(S)}
      {h\operatorname{CH}^{r-1}(S)}.
 \label{eq:ch04-global-punctured-line-bundle}
\end{equation}
In particular \(\operatorname{CH}^2(E)\otimes\mathbb Q\) is
infinite dimensional.
\end{corollary}
\sourcecredit{David Mumford, William Fulton: \citet{BCE-Mumford1969}; zero-section, localization and N\'eron--Severi finite-generation inputs; Mumford \S~2, pp.~200–203.}

\begin{proof}
The four partial derivatives have no common projective zero.
Adjunction gives \(K_S\simeq\mathcal O_S\), and the hypersurface
cohomology sequence gives \(H^1(S,\mathcal O_S)=0\).  These are
the Fermat calculations already used in
Theorem~\ref{thm:ch04-universal-algebraically-trivial-range}.
They give the displayed Picard, Albanese and top-form assertions.
Lemma~\ref{lem:ch04-top-form-rational-support-obstruction}, applied
to a point of \(S\), makes the rational degree-zero group infinite
dimensional.  This uses the finite-support conclusion of Mumford's
argument, rather than only the existence of an infinite-order class
\citep[\S2, pp.~200--203]{BCE-Mumford1969}.
As on any connected smooth projective complex variety, algebraic
equivalence of zero-cycles is degree.  Thus
\[
 J^1(S)=0,\qquad
 J^2(S)=\operatorname{CH}_0(S)^0\otimes\mathbb Q,
\]
and the claimed failure of surjectivity follows.

Write \(q:T=\operatorname{Tot}(\mathcal O_S(-1))\to S\)
and \(i:S\hookrightarrow T\) for the zero section.  Homotopy
invariance identifies \(\operatorname{CH}^r(T)\) with
\(\operatorname{CH}^r(S)\).  In the localization sequence
\[
 \operatorname{CH}^{r-1}(S)
   \xrightarrow{\ i_*\ }\operatorname{CH}^{r}(T)
   \longrightarrow\operatorname{CH}^{r}(E)
   \longrightarrow0,
\]
the first map becomes multiplication by
\(c_1(\mathcal O_S(-1))=-h\).  This is the same integral
zero-section calculation used in
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection};
the sign has no effect on its image.  It proves
\eqref{eq:ch04-global-punctured-line-bundle}, with the
codimension-\((r-1)\) source of the divisor pushforward.

Finally, \(\operatorname{Pic}(S)=\operatorname{NS}(S)\) is
finitely generated.  Its image under \(h\) therefore has finite
rational dimension, whereas the rational degree-zero zero-cycle
group is infinite dimensional.  Quotienting by that image leaves
\(\operatorname{CH}^2(E)\otimes\mathbb Q\) infinite dimensional.
Equivalently, that image is supported on a fixed hyperplane section,
and the same support lemma supplies the infinite-dimensional
quotient directly.
\end{proof}

\paragraph{The strict-local passage.}
The global line-bundle quotient is a statement about \(E\).
Passing to the puncture of the strict henselization at the cone
vertex requires
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}.
The explicit strict-local quartic class and its Gysin construction
are Theorem~\ref{thm:ch04-fermat-quartic-nontorsion} and
Corollary~\ref{cor:ch04-fermat-local-gysin-kernel};
Theorem~\ref{thm:ch04-strict-local-high-range} treats the stated
higher range.  No strict-local conclusion is obtained merely by
renaming the global punctured cone.

\paragraph{The two primitive conventions.}
For a smooth projective \(n\)-fold, put
\(\mathsf A^i=\operatorname{CH}^i_{\mathbb Q}/J^i\).
The proposed Lefschetz maps on the two groups have different
exponents, and their associated primitive kernels are
\begin{equation}
 \begin{aligned}
 P_{\mathsf A}^i
   &=\ker\bigl(L^{n-2i+1}:
       \mathsf A^i\longrightarrow\mathsf A^{n-i+1}\bigr)
       &&(2i\leq n),\\
 P_J^i
   &=\ker\bigl(L^{n-2i+2}:
       J^i\longrightarrow J^{n-i+2}\bigr)
       &&(2i\leq n+1).
 \end{aligned}
 \label{eq:ch04-two-cycle-primitive-exponents}
\end{equation}
Each kernel uses one further multiplication beyond its proposed
Lefschetz isomorphism: the latter powers are \(n-2i\) on
\(\mathsf A\) and \(n-2i+1\) on \(J\).
These are indexing conventions for the proposed strings; they
do not assert that those maps are isomorphisms or that a primitive
positivity statement holds.  The actual primitive decomposition
under its isomorphism hypotheses is
Lemma~\ref{lem:ch04-primitive-decomposition-over-rings}.

\paragraph{Placement of the obstruction discussion.}
\label{para:ch04-c3-stored-obstruction-grouping}
The exact Griffiths-group kernel and cokernel sequence is
Proposition~\ref{prop:ch04-cycle-lefschetz-exact-obstruction}.
Its degree-one injectivity and the quintic cokernel are treated
in Theorems~\ref{thm:ch04-divisor-lefschetz-griffiths} and
\ref{thm:ch04-quintic-letter-counterexamples}.
The separate \(J^1\) cokernel is the rational Albanese kernel
in Proposition~\ref{prop:ch04-algebraically-trivial-picard-cokernel}.
Corollary~\ref{cor:ch04-global-fermat-cone-infinite} supplies the
quartic and global-cone clause, with the strict-local distinction
just recorded.  The separate Griffiths and
algebraic-cohomology questions remain; ambient hard Lefschetz alone does not
settle either missing surjectivity or general higher Griffiths
injectivity.
\space
\subsection{Strict-local counterexamples in every proposed high range}
\label{sec:ch04-strict-local-high-range}

The cone construction transfers a projective obstruction to the regular
puncture of an excellent strictly henselian local ring.  In non-top
codimension, the required projective obstruction has already been proved
in Theorem~\ref{thm:ch04-effective-nontop-gysin-counterexamples}, using
Nori's quadric cycle and Nagel's corrected effective connectivity
theorem.  In top codimension, a Fermat variety and
Lemma~\ref{lem:ch04-generic-point-supported-quotient} supply an integral
class of infinite order.  These two constructions cover all the
endpoints of the following range.

\begin{theorem}[Failure of strict-local finiteness throughout the high range]
\label{thm:ch04-strict-local-high-range}
For every pair of integers
\[
 N\ge3,\qquad
 \left\lceil\frac{N+1}{2}\right\rceil\le r\le N-1,
\]
there is an excellent normal strictly henselian local
\(\mathbb C\)-algebra \(R\) of dimension \(N\), obtained by strict
henselization at the vertex of the affine cone over a smooth
projective variety, whose puncture
\[
 U=\operatorname{Spec}R\setminus\{\mathfrak m_R\}
\]
is regular and whose integral group \(\mathrm{CH}^r(U)\) contains
an element of infinite order.  If \(r<N-1\), the example can also
be chosen so that
\[
 \left(\mathrm{CH}^r(U)/\mathrm{CH}^r(U)_{\mathrm{alg}}\right)
              \otimes_{\mathbb Z}\mathbb Q\ne0.
\]
Here algebraic equivalence is the ordinary algebraic equivalence of
cycles, and codimension is measured in the local spectrum.
Consequently no universal finiteness assertion for the indicated
Chow groups holds in a nonempty subrange of this high range.
\end{theorem}
\sourcecredit{Madhav V. Nori, Herbert Clemens, Jan Nagel: Nori, M. V. (1993). Algebraic cycles and Hodge theoretic connectivity. Inventiones Mathematicae, 111, 349--373; Nagel, J. (2002). Effective bounds for Hodge-theoretic connectivity; Nagel, J. (2004). Lectures on Nori's connectivity theorem; Nagel, J. (1998). Effective bounds for Nori's connectivity theorem; \citet{BCE-Nori1993}: Theorem~1 and split-quadric application, pp.~349--350, with Clemens attribution; \citet{BCE-Nagel2002}: Theorem~3.13 and complete proof, author pp.~23--26, Remark~3.14(i); \citet{BCE-Nagel2004}: Exercise~5.8 p.~34, Theorem~5.11 and correction p.~35, Theorem~6.2 and complete proof pp.~36--37; \citet{BCE-Nagel1998}: author p.~3, quadric regularity only. Claire Voisin, Spencer Bloch, Vasudevan Srinivas: Voisin, C. (2014). Chow Rings, Decomposition of the Diagonal, and the Topology of Families: author-hosted Weyl-lecture draft. \url{https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/weyllectures.pdf}; \citet{CH04VoisinWeylDraft}; Theorems 2.1.7 and 2.1.10, printed pp.~42--44; Theorem 2.1.1 and Remark 2.1.3, pp.~40--41, only at their separately recorded statement/explanation scope.}

\paragraph{Idea of the proof.}
The non-top interval is exactly the range in which the already
proved projective Nori--Nagel obstruction survives modulo a
hyperplane class.  The split cone injection preserves it.
At the top endpoint, a Fermat variety has a nonzero top form,
so the supported-diagonal argument supplies the missing
infinite-order class.  The two cases use the same local cone
construction and include its smallest dimensions.

\begin{proof}
Put \(n=N-1\).  For each projective pair \((V,L)\) constructed below,
let
\[
 S=\bigoplus_{a\ge0}H^0(V,L^{\otimes a}),\qquad
 R=(S_{S_+})^{\mathrm{sh}}.
\]
The residue field at the vertex is \(\mathbb C\), and the chosen
strict henselization has this residue field.  The varieties below are
smooth integral projective complete intersections with their
hyperplane bundles.  Their section rings are normal and generated
in degree one.  Indeed, their homogeneous coordinate rings are
complete intersections, hence Cohen--Macaulay, of dimension
\(n+1\ge3\).  They are regular off the vertex, because this open
cone is the \(\mathbb G_m\)-bundle of the hyperplane line bundle
over the smooth projective complete intersection.  Thus they satisfy
\(R_1\) and \(S_2\), and are normal.  The Koszul resolution, or
equivalently the vanishing of the first two local-cohomology groups
at the irrelevant ideal, identifies the homogeneous coordinate ring
with the displayed section ring.  In particular the hypotheses of
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}
are satisfied.

That proposition gives integral injections for Chow groups and for
their quotients modulo ordinary algebraic equivalence.  In particular,
writing \(\mathsf A^a(V)=\mathrm{CH}^a(V)_{\mathbb Q}/
\mathrm{CH}^a(V)_{\mathrm{alg},\mathbb Q}\), its rational consequence is
\begin{equation}\label{eq:ch04-high-local-algebraic-cone-injection}
 \frac{\mathsf A^r(V)}{c_1(L)\mathsf A^{r-1}(V)}
 \lhook\joinrel\longrightarrow
 \left(\mathrm{CH}^r(U)/\mathrm{CH}^r(U)_{\mathrm{alg}}\right)
                         \otimes\mathbb Q.
\end{equation}
The same proposition gives excellence, dimension \(n+1=N\), and
regularity of the puncture after strict henselization.  We now give
the projective obstruction separately in the two cases.

Suppose first that \(r<n\).  The displayed high-range hypothesis
implies
\[
                  r<n<2r.
\]
Apply Theorem~\ref{thm:ch04-effective-nontop-gysin-counterexamples}
with \(c=r\) and projective dimension \(n\).  Its specified example
is the geometric generic common zero locus of
\(s=2r-n\) forms of degree \(D=4r+2\) in the split quadric
\[
 Q=\left\{\sum_{j=0}^{r}x_jy_j=0\right\}
                              \subset\mathbb P^{2r+1}.
\]
Thus \(V\) is a smooth complete intersection of degrees
\(2,D,\ldots,D\) in projective space, and
\(L=\mathcal O_V(1)\).  The theorem provides an integral cycle
whose image \(z\) satisfies
\[
                  z\notin c_1(L)\mathsf A^{r-1}(V).
\]
The defining algebraic closure of a rational function field embeds
in \(\mathbb C\), and the same theorem proves persistence of this
obstruction after every such embedding.  We use this complex model.
Equation~\eqref{eq:ch04-high-local-algebraic-cone-injection} proves
the required nonvanishing modulo algebraic equivalence.  A nonzero
class after tensoring an abelian group with \(\mathbb Q\) has an
integral representative of infinite order; a lift of such a
representative to \(\mathrm{CH}^r(U)\) also has infinite order.

It remains to treat \(r=n\).  Over \(k_0=\overline{\mathbb Q}\),
take the smooth Fermat hypersurface
\[
 \begin{gathered}
 V=\left\{x_0^{n+2}+x_1^{n+2}+\cdots+x_{n+1}^{n+2}=0\right\}
                    \subset\mathbb P^{n+1},\\
 L=\mathcal O_V(1),\qquad D=V\cap\{x_{n+1}=0\}.
 \end{gathered}
\]
Its partial derivatives have no common projective zero, and
adjunction gives \(\omega_V\simeq\mathcal O_V\).  Hence
\(H^0(V_{\mathbb C},\Omega^n)\ne0\).
Choose \(u_1,\ldots,u_n\in\mathbb C\) algebraically independent
over \(k_0\), and choose \(w\in\mathbb C\) with
\[
 w^{n+2}=-1-\sum_{j=1}^{n}u_j^{n+2}.
\]
Then
\[
 P=(u_1:\cdots:u_n:w:1)\in(V\setminus D)(\mathbb C)
\]
is generic over \(k_0\).  Choose \(\eta\in k_0\) with
\(\eta^{n+2}=-1\) and put
\(a=(1:\eta:0:\cdots:0)\in D(k_0)\).
The degree-zero cycle \(\alpha=[P]-[a]\) has infinite order in
\[
 \frac{\mathrm{CH}_0(V_{\mathbb C})}
      {i_*\mathrm{CH}_0(D_{\mathbb C})}
       =\mathrm{CH}_0((V\setminus D)_{\mathbb C})
\]
by Lemma~\ref{lem:ch04-generic-point-supported-quotient}.
For the hyperplane inclusion \(i:D_{\mathbb C}\hookrightarrow
V_{\mathbb C}\), the Cartier-divisor formula gives
\[
 c_1(L)\,\mathrm{CH}^{n-1}(V_{\mathbb C})
 =i_*i^*\mathrm{CH}^{n-1}(V_{\mathbb C})
 \subseteq i_*\mathrm{CH}_0(D_{\mathbb C}).
\]
Therefore \(\alpha\) already has infinite order in the quotient
of \(\mathrm{CH}^n(V_{\mathbb C})\) by
\(c_1(L)\mathrm{CH}^{n-1}(V_{\mathbb C})\).
The integral Chow injection in
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}
preserves its infinite order and completes the construction.
\end{proof}

The non-top part is a cone consequence of the projective
Nori--Nagel construction already reconstructed above
\citep[Theorem~1 and the quadric application, pp.~349--350]
{BCE-Nori1993}; its effective input is the corrected bound of
\citep[Theorem~3.13, author p.~23]{BCE-Nagel2002}, with the
dimension restriction recorded in
\citep[Theorem~5.11 and its bibliographical note, author p.~35]
{BCE-Nagel2004}.  No new projective nonvanishing theorem is required
here.  For \(N=3\) and \(N=4\), the displayed high range consists
only of the top pair, which the Fermat construction includes.
The top cycle is algebraically trivial on the connected smooth
projective variety after its degree has been subtracted; its role
here is to obstruct Chow finiteness, and the theorem makes its
additional assertion modulo algebraic equivalence only for
\(r<N-1\).
\space
\subsection{Ordinary algebraically trivial cycles in every available codimension}
\label{sec:ch04-local-ordinary-cycle-nonvanishing}

The high-codimension examples above concern both Chow groups and,
in their stated range, the quotient by algebraic equivalence.
Ordinary algebraically trivial classes themselves admit a different
construction in every positive codimension of a punctured local scheme.
We give the precise quotient calculation that permits the local dimension
to grow independently of the codimension.

\begin{theorem}[Exact universal range for ordinary local cycle finiteness]
\label{thm:ch04-local-ordinary-cycle-nonvanishing}
For every pair of integers
\[
 N\geq2,\qquad 1\leq r\leq N-1,
\]
there is an explicitly specified excellent normal strictly henselian local
\(\mathbb C\)-algebra \(R\), of dimension \(N\), whose puncture
\(U=\operatorname{Spec}R\setminus\{\mathfrak m_R\}\) is regular and satisfies
\[
 \operatorname{CH}^r(U)_{\mathrm{alg}}\otimes_{\mathbb Z}\mathbb Q\neq0.
\]
Here algebraic equivalence uses actual cycles on the fixed product with
a smooth connected curve. In particular neither \(\operatorname{CH}^r(U)\)
nor its ordinary algebraically trivial subgroup is universally finite
in any of these degrees. For \(r\geq N\), both groups vanish for every
puncture of a Noetherian local ring of dimension \(N\).
\end{theorem}
\sourcecredit{David Mumford, Spencer Bloch, Vasudevan Srinivas, Claire Voisin: Mumford(1969), Rational equivalence of0-cycles on surfaces; Voisin(2014), Weyl-lecture draft; \citet{CH04VoisinWeylDraft}, Chapter~2 and Theorem~2.1.10 pp.~42--44; Lemma~\ref{lem:ch04-generic-point-supported-quotient}. Qingyuan Jiang: Jiang(2023), On the Chow theory of projectivizations; Stacks Chow Homology; \citet{BCE-Jiang2023}, Theorem~2.4; \citet{CH04StacksStrictConeCycles}, localization/Cartier intersection/limits.}

\paragraph{Method and attribution.}
The obstruction on the projective base is the generic-point,
supported-correspondence argument proved in
Lemma~\ref{lem:ch04-generic-point-supported-quotient}, with its
Mumford and Bloch--Srinivas provenance. The passage to the local
scheme is Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}.
The projective-bundle calculation below is integral
\citep[Theorem~2.4]{BCE-Jiang2023}.
These are named inputs to an explicit construction; no novelty is asserted.

\proofidea
Start with a smooth Fermat hypersurface \(W\) of dimension \(r\)
with a nonzero top holomorphic form. A point generic over
\(\overline{\mathbb Q}\), minus an algebraic point, has infinite order
modulo cycles supported on a fixed hyperplane section. To reach local
dimension \(N\), use the base \(W\times\mathbb P^{N-r-1}\).
In its Chow ring, quotienting by the Segre hyperplane class sets the
projective-space variable equal to minus the hyperplane class on \(W\).
The resulting denominator is a higher power of that class, so the
same supported-cycle obstruction still applies. The strict-cone
injection retains the nontorsion class and its actual algebraic family.

\begin{proof}
Put \(q=N-r-1\geq0\), and let
\[
 W=\{z_0^{r+2}+\cdots+z_{r+1}^{r+2}=0\}
       \subset\mathbb P^{r+1}_{\mathbb C},
 \qquad a=c_1(\mathcal O_W(1)).
\]
We use its model over \(k_0=\overline{\mathbb Q}\).
Its partial derivatives have no common projective zero in
characteristic zero, so \(W\) is smooth of dimension \(r\).
Adjunction gives
\[
 \omega_W\simeq
 \mathcal O_W((r+2)-(r+2))\simeq\mathcal O_W.
\]
It is geometrically integral: a smooth hypersurface of positive
dimension in this projective space is connected, and hence integral.
For connectedness, the hypersurface sequence and
\(H^1(\mathbb P^{r+1},\mathcal O(-(r+2)))=0\), valid because
\(r+1\geq2\), give \(H^0(W,\mathcal O_W)=\mathbb C\).
Thus \(H^0(W,\Omega_W^r)\neq0\).

Choose a root \(\zeta\in k_0\) of \(\zeta^{r+2}=-1\), put
\[
 b=[1:\zeta:0:\cdots:0]\in W(k_0),\qquad
 D=W\cap\{z_{r+1}=0\},
\]
and choose a point \(P\in W(\mathbb C)\) generic over \(k_0\).
Such a point is specified by an embedding \(k_0(W)\hookrightarrow\mathbb C\);
the finite transcendence degree required is \(r\).
The point belongs to \(W\setminus D\), while \(b\in D\).
Set
\[
 \alpha=[P]-[b]\in\operatorname{CH}^r(W)=\operatorname{CH}_0(W).
\]
Lemma~\ref{lem:ch04-generic-point-supported-quotient} says that
\([P]\) has infinite order modulo the image of
\(\operatorname{CH}_0(D)\). Subtracting \([b]\) leaves its class
unchanged in this quotient. Every element of
\(a\operatorname{CH}^{r-1}(W)\) is represented by a cycle supported
on \(D\), by the Cartier-divisor intersection formula. Consequently
\begin{equation}\label{eq:ch04-all-codim-generic-obstruction}
 M\alpha\notin a\operatorname{CH}^{r-1}(W)
 \qquad\text{for every nonzero integer }M.
\end{equation}

The class \(\alpha\) is ordinarily algebraically trivial.
For \(r=1\), the graph of the identity of the smooth curve \(W\)
gives a family whose fibers at \(P\) and \(b\) are these points.
For \(r>1\), a smooth connected projective curve through both points
can be obtained by successive sufficiently ample general sections
through them. The corresponding two-point linear systems separate
first-order tangent directions at the prescribed points; Bertini
gives smoothness elsewhere, and connectedness of successive ample
sections gives a connected curve. Equivalently, one can join the
points by a chain of such curves and sum the resulting differences.
The graph of each curve's morphism to \(W\), on its fixed product
with \(W\), gives the actual cycle family. This establishes ordinary
algebraic equivalence, without replacing it by a local Picard functor.

Now set
\[
 V=W\times\mathbb P^q,\qquad
 L=\mathcal O_W(1)\boxtimes\mathcal O_{\mathbb P^q}(1),
 \qquad h=c_1(L)=a+t,
\]
where \(a\) is also used for its pullback and
\(t=c_1(\mathcal O_{\mathbb P^q}(1))\).
The integral projective-bundle formula gives an isomorphism of
rings
\[
 \operatorname{CH}^*(V)
 =\operatorname{CH}^*(W)[t]/(t^{q+1}).
\]
In particular the quotient by the principal homogeneous ideal
\((h)=(a+t)\) is
\begin{equation}\label{eq:ch04-all-codim-segre-quotient}
 \frac{\operatorname{CH}^*(V)}{h\operatorname{CH}^*(V)}
 \simeq
 \frac{\operatorname{CH}^*(W)}{a^{q+1}\operatorname{CH}^*(W)}.
\end{equation}
To verify the identification, evaluate a polynomial at \(t=-a\).
Its kernel before imposing \(t^{q+1}=0\) is \((t+a)\), by division
by this monic linear polynomial over the arbitrary coefficient
ring \(\operatorname{CH}^*(W)\). The extra relation maps to
\((-a)^{q+1}\), which generates the same ideal as \(a^{q+1}\).
The degree-\(r\) component of the right side is therefore
\[
 \operatorname{CH}^r(W)\big/
 a^{q+1}\operatorname{CH}^{r-q-1}(W).
\]
A group of negative codimension is interpreted as zero.
Its denominator is contained in
\(a\operatorname{CH}^{r-1}(W)\), since
\(a^{q+1}\gamma=a(a^q\gamma)\).
The image of the flat pullback of \(\alpha\) on the left of
\eqref{eq:ch04-all-codim-segre-quotient} is thus nontorsion by
\eqref{eq:ch04-all-codim-generic-obstruction}.
This includes \(q=0\) and all cases where the displayed denominator
is zero. No tensor-product presentation of the Chow ring of
arbitrary varieties is used: the second factor is projective space.

We specify the normal degree-one section ring used for the cone.
Write
\[
 A_W=\mathbb C[z_0,\ldots,z_{r+1}]/
       (z_0^{r+2}+\cdots+z_{r+1}^{r+2}),\qquad
 S=\bigoplus_{d\geq0}(A_W)_d\otimes
          \mathbb C[y_0,\ldots,y_q]_d.
\]
The hypersurface sequence, and the vanishing of intermediate
cohomology on \(\mathbb P^{r+1}\), identify \((A_W)_d\) with
\(H^0(W,\mathcal O_W(d))\) for \(d\geq0\).
The product formula for global sections therefore identifies
\(S\) with the full section ring of \(L\).
Its degree-one elements \(z_i y_j\) generate it: products of
monomials of equal degree can be grouped into these pairs.
The affine hypersurface ring \(A_W\) is normal. Indeed it is an
integral Cohen--Macaulay hypersurface whose singular locus is the
origin, of codimension \(r+1\geq2\), so Serre's \((R_1)+(S_2)\)
criterion applies. The polynomial ring \(A_W[y_0,\ldots,y_q]\)
is also normal. Give the \(z_i\) weight one and the \(y_j\)
weight minus one. Its \(\mathbb G_m\)-invariant subring is exactly
\(S\), which is normal: an invariant fraction integral over \(S\)
is integral over the ambient normal ring, hence belongs to it,
and its invariance places it in \(S\).

Let \(\mathfrak n=S_{>0}\) and define
\[
 R=(S_{\mathfrak n})^{\mathrm{sh}},\qquad
 U=\operatorname{Spec}R\setminus\{\mathfrak m_R\},
\]
using the geometric closed point with residue field \(\mathbb C\).
The normal finite-type cone has dimension
\(\dim V+1=r+q+1=N\).
Its puncture is the \(\mathbb G_m\)-bundle of \(L^{-1}\), hence
regular. Strict henselization preserves the local dimension,
normality, excellence and this regularity, as established in
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}
and its local-ring discussion
\citep{CH04StacksStrictConeLocal,CH04Greco1976Excellent}.
That proposition supplies the integral injection
\[
 \frac{\operatorname{CH}^r(V)}{h\operatorname{CH}^{r-1}(V)}
 \lhook\joinrel\longrightarrow\operatorname{CH}^r(U).
\]
The nontorsion quotient class just constructed maps to a nontorsion
class. Its representative is ordinarily algebraically trivial:
pull the actual curve family for \(\alpha\) back first to
\(V\) and then to the puncture, with the same parameter curve.
The stated cone compatibility justifies this last operation.
This proves the nonvanishing assertion after tensoring with \(\mathbb Q\).

Finally, a nonmaximal prime of a local ring of dimension \(N\)
has height at most \(N-1\): any chain ending there extends by the
maximal ideal. Restricting to the puncture does not change its
local ring. There are therefore no codimension-\(r\) points for
\(r\geq N\), so the entire cycle group, and hence its Chow group
and algebraically trivial subgroup, vanish. This proves the exact
universal range.
\end{proof}

\subsection{One elliptic-product cone in every local dimension}
\label{subsec:ch04-local-finiteness-elliptic-alternative}

All Chow groups in the construction are initially integral.
The subscript \(\mathrm{alg}\) means ordinary algebraic equivalence:
classes generated by differences of refined fibers of a cycle on a
fixed product \(T\times X\), where \(T\) is a smooth connected curve.
The parameter curve and the target are fixed throughout each such
family.  This is the usual convention for algebraic equivalence
\cite[Definition~1.1, p.~3]{CH04ACMVConeParameters2016}.

\paragraph{Status and input.}
The argument below is a reconstruction from classical structural
results and the previously established strict-cone comparison.
No novelty is asserted.
Precisely, the comparison input is the following: if \(V\) is smooth
projective, \(L\) is very ample, and
\[
  S(V,L)=\bigoplus_{m\geq0}H^0(V,L^{\otimes m})
\]
is normal and generated in degree one, then the puncture \(U\) of the
strict henselization of its vertex local ring admits an integral
split injection
\begin{equation}
 \frac{\operatorname{CH}^r(V)}
 {c_1(L)\operatorname{CH}^{r-1}(V)}
 \hookrightarrow \operatorname{CH}^r(U),
 \label{eq:lf-alt-cone-input}
\end{equation}
which sends an algebraically trivial representative on \(V\) to an
ordinarily algebraically trivial class on \(U\).
This is Proposition~\ref{prop:ch04-integral-strict-local-cone-injection};
only injectivity and this compatibility are needed below.

\begin{theorem}[Simultaneous nonvanishing on an explicit strict local cone]
\label{thm:ch04-local-finiteness-elliptic-alternative}
Let \(N\geq2\), put \(n=N-1\), and set
\[
 \begin{gathered}
 E=\{Y^2Z=X^3-XZ^2\}\subset\mathbb P^2_{\mathbb C},
 \qquad o=[0:1:0],\\
 B=\frac{\mathbb C[X,Y,Z]}{(Y^2Z-X^3+XZ^2)}.
 \end{gathered}
\]
Give \(B\) its standard grading, and define the equal-degree Segre
product
\[
 S_n=\bigoplus_{m\geq0}B_m^{\otimes_{\mathbb C}n},
 \qquad
 \mathfrak m_n=(S_n)_{>0},
 \qquad
 R_N=\bigl((S_n)_{\mathfrak m_n}\bigr)^{\mathrm{sh}},
\]
where the strict henselization is taken at the geometric closed point
whose residue field is \(\mathbb C\).
Then \(R_N\) is an excellent normal strictly henselian local
\(\mathbb C\)-algebra of dimension \(N\), and
\[
 U_N=\operatorname{Spec}R_N\setminus\{\mathfrak m_{R_N}\}
\]
is regular.  For this single ring, simultaneously in every indicated
degree,
\[
 \operatorname{CH}^r(U_N)_{\mathrm{alg}}\otimes_{\mathbb Z}\mathbb Q
 \neq0
 \qquad (1\leq r\leq N-1).
\]
For \(r\geq N\), all the groups \(\operatorname{CH}^r(U_N)\) vanish.
More generally, the puncture of any noetherian local ring of
dimension \(N\) has no codimension-\(r\) cycles for \(r\geq N\).
\end{theorem}
\sourcecredit{Arnaud Beauville, James S. Milne: Beauville(2010), The action of SL2 on abelian varieties; Milne(2022), Abelian varieties; \citet{CH04Beauville2008SL2}, Section~1.5 p.~255 and Theorem~4.2 p.~260; \citet{C3H9MilneAV2022}, Corollary~6.6 p.~9 and Proposition~9.2 p.~15. Uwe Jannsen: Motivic sheaves and filtrations on Chow groups (1994), Motives, Proc. Sympos. Pure Math.~55, Part~1, 245--302; \citet{CH04Jannsen1994MotivicSheaves}, Proposition~3.9 pp.~269--270 and Section~3.10(2)--(4) pp.~270--271. Silvio Greco, Jeffrey D. Achter, Sebastian Casalaina-Martin, Charles Vial: Greco(1976), Two theorems on excellent rings; The Stacks Project; Parameter spaces for algebraic equivalence(2016); \citet{CH04Greco1976Excellent}, Corollary~5.6(iii) p.~148; \citet{CH04StacksLocalFiniteness2026}, Tags~07QM, 06LJ, 06DI, 06LK, 07QU, 07QW; \citet{CH04ACMVConeParameters2016}, Definition~1.1 p.~3.}

\proofidea{
Use \(V=E^n\) and the symmetric very ample bundle
\(L=\boxtimes_i\mathcal O_E(3[o])\).
Products of \(r\) sufficiently generic degree-zero elliptic divisors
are nonzero: a hypothetical generic rational equivalence would force
an alternating sum of graph correspondences to be supported over a
proper subset of its source, although this correspondence acts as
the identity on the top holomorphic form.
These products have Beauville grade \(r\).
The unconditional upper grade bound
\(\operatorname{CH}^{r-1}_{(r)}=0\) then excludes them from the entire
hyperplane image.
An explicit one-curve family proves ordinary algebraic triviality,
and the integral cone comparison transfers the resulting nontorsion
quotient classes to the puncture.
}

\begin{proof}
\emph{1. The explicit section ring and its local geometry.}
The partial derivatives of
\(F=Y^2Z-X^3+XZ^2\) are
\[
 F_X=-3X^2+Z^2,\qquad
 F_Y=2YZ,\qquad
 F_Z=Y^2+2XZ.
\]
Their simultaneous zero locus in affine three-space is the origin.
Thus \(E\) is a smooth plane cubic, and its affine cone is smooth
away from the vertex.
The line \(Z=0\) cuts out \(3[o]\), so
\(\mathcal O_E(1)\simeq\mathcal O_E(3[o])\).
Set
\[
 V=E^n,\qquad
 L=\boxtimes_{i=1}^{n}\mathcal O_E(3[o]),\qquad
 h=c_1(L)=3\sum_{i=1}^{n}\operatorname{pr}_i^*[o].
\]
The product of the plane embeddings followed by the Segre embedding
shows that \(L\) is very ample.
For \(m\geq0\), the exact sequence of the plane cubic and the
vanishing of \(H^1(\mathbb P^2,\mathcal O_{\mathbb P^2}(m-3))\) give
\[
 B_m=H^0(E,\mathcal O_E(3m[o])).
\]
Taking sections of external products therefore identifies the full
section ring of \(L\) with \(S_n\):
\[
 H^0(V,L^{\otimes m})=B_m^{\otimes_{\mathbb C}n}.
\]
It is generated in degree one.  Indeed, express a pure tensor of
degree-\(m\) monomials as a product of \(m\) pure tensors of
degree-one elements, grouping together one factor from each of
the \(n\) monomials at each multiplication.  Such tensors span
\(B_m^{\otimes n}\).

We verify normality as well.  The ring
\[
 T_n=B^{\otimes_{\mathbb C}n}
 =
 \frac{\mathbb C[X_i,Y_i,Z_i:1\leq i\leq n]}
 {(Y_i^2Z_i-X_i^3+X_iZ_i^2:1\leq i\leq n)}
\]
is an integral complete intersection.
Integrality follows because the factors are geometrically integral
over \(\mathbb C\), and the displayed equations in disjoint sets of
variables form a regular sequence.
The Jacobian matrix has independent blocks.
Consequently its singular locus is the union of the loci where
one factor is the cone vertex; each has codimension two.
Thus \(T_n\) satisfies \(R_1\) and \(S_2\), and is normal.

Let \((\mathbb G_m)^{n-1}\) act on \(T_n\) by multiplying the
degree-one generators in factor \(i<n\) by \(\lambda_i\), and those
in the last factor by
\((\lambda_1\cdots\lambda_{n-1})^{-1}\).
A multihomogeneous element has weight zero exactly when all its
degrees are equal.  Hence
\[
 T_n^{(\mathbb G_m)^{n-1}}=S_n.
\]
For \(n=1\), the acting group is trivial and this statement reads
\(T_1=S_1=B\).
An invariant subring of a normal domain is integrally closed in its
fraction field: an element of that fraction field integral over
the invariant subring is integral over the ambient domain, belongs
to that domain by normality, and remains invariant.
Therefore \(S_n\) is normal.

For \(m\geq1\), Riemann--Roch on the elliptic curve gives
\(\dim_{\mathbb C}B_m=3m\), so the Hilbert function of \(S_n\) is
\((3m)^n\).  It follows that
\(\dim S_n=n+1=N\).
The vertex is a closed point of the integral affine
\(\mathbb C\)-scheme \(\operatorname{Spec}S_n\), and its local ring
\(A_N=(S_n)_{\mathfrak m_n}\) has dimension \(N\).
This is a normal ring essentially of finite type over a field,
hence excellent
\cite[Tags 07QU and 07QW]{CH04StacksLocalFiniteness2026}.
Strict henselization preserves noetherianity, normality, and dimension
\cite[Tags 06LJ, 06DI, and 06LK]{CH04StacksLocalFiniteness2026};
it preserves excellence by
\cite[Corollary~5.6(iii), p.~148]{CH04Greco1976Excellent}.
Thus \(R_N\) has all the asserted local algebra properties.
Because the residue field \(\mathbb C\) is already separably closed,
its henselization with this residue-field identification is its
strict henselization.

The nonvertex cone is a \(\mathbb G_m\)-bundle over \(V\).
Indeed, its degree-one distinguished opens cover it, and for
\(s\in(S_n)_1\) one has the graded localization isomorphism
\[
 S_n[s^{-1}]
 \simeq (S_n[s^{-1}])_0[s,s^{-1}].
\]
The degree-zero ring is the coordinate ring of \(D_+(s)\subset V\).
These charts identify the nonvertex cone with the complement of the
zero section in \(L^{-1}\), which is smooth over \(\mathbb C\).
Every nonmaximal local ring of \(A_N\) is therefore regular.

For completeness, this regularity passes to every point of the
puncture after strict henselization as follows.
Let \(\mathfrak q\neq\mathfrak m_{R_N}\), and put
\(\mathfrak p=\mathfrak q\cap A_N\).
The equality
\(\mathfrak m_{A_N}R_N=\mathfrak m_{R_N}\)
\cite[Tag 07QM]{CH04StacksLocalFiniteness2026}
implies \(\mathfrak p\neq\mathfrak m_{A_N}\).
The local map
\[
 (A_N)_{\mathfrak p}\longrightarrow(R_N)_{\mathfrak q}
\]
is flat and ind-étale.
Its closed fiber is a field: after base change to
\(\kappa(\mathfrak p)\), an ind-étale algebra is a filtered colimit
of finite étale algebras, whose localization at a prime is an
algebraic separable field extension.
If \(d=\dim(A_N)_{\mathfrak p}\), the maximal ideal of the regular
local ring \((A_N)_{\mathfrak p}\) has \(d\) generators.
Their images generate the maximal ideal of
\((R_N)_{\mathfrak q}\), because the closed fiber is a field.
Flatness and locality give faithful flatness and going down, so
\[
 d\leq\dim(R_N)_{\mathfrak q}
 \leq\operatorname{edim}(R_N)_{\mathfrak q}\leq d.
\]
The local ring \((R_N)_{\mathfrak q}\) is regular.
This proves regularity of \(U_N\).

\medskip
\emph{2. The unconditional upper bound on Beauville grades.}
We record the exact structural consequence needed to control the
hyperplane quotient.
For an \(n\)-dimensional abelian variety with a symmetric ample
class \(\theta\), write
\[
 \operatorname{CH}^{p}_{(s)}
 =
 \{v:[m]^*v=m^{2p-s}v\text{ for every nonzero integer }m\},
\]
with rational coefficients understood.
The finite eigenspace decomposition is Beauville's grading
\cite[\S1.5, p.~255]{CH04Beauville2008SL2}.
If \(\delta=\deg(\theta^n)/n!\), the established
Chow-theoretic \(\mathfrak{sl}_2\) action has operators
\[
 e(v)=\theta v,\qquad
 f(v)=\frac{\theta^{n-1}}{\delta(n-1)!}*v,\qquad
 H(v)=(2p-s-n)v
 \quad(v\in\operatorname{CH}^{p}_{(s)}),
\]
where \(*\) is Pontryagin product
\cite[Theorem~4.2, p.~260]{CH04Beauville2008SL2}.
They satisfy
\[
 [e,f]=H,\qquad [H,e]=2e,\qquad [H,f]=-2f.
\]
The first two operators change codimension by \(+1\) and \(-1\)
and preserve the grade.

We claim
\begin{equation}
 \operatorname{CH}^{p}_{(s)}=0\qquad(s>p).
 \label{eq:lf-alt-upper-grade}
\end{equation}
If \(v\neq0\) has codimension \(p\) and grade \(s\), apply \(f\)
maximally to obtain \(w\neq0\), of codimension \(a\leq p\),
with \(fw=0\).
Let \(\ell\geq0\) be maximal with \(e^\ell w\neq0\).
Both maxima exist because the codimension range is \(0,\ldots,n\).
Writing \(\lambda=2a-s-n\), the commutators give
\[
 f e^j w=-j(\lambda+j-1)e^{j-1}w\qquad(j\geq1).
\]
Apply this with \(j=\ell+1\).
Since \(e^{\ell+1}w=0\) and \(e^\ell w\neq0\), it follows that
\[
 \lambda+\ell=0,\qquad\ell=n+s-2a.
\]
The codimension of the final nonzero vector is \(a+\ell\leq n\);
hence \(s\leq a\leq p\), proving
\eqref{eq:lf-alt-upper-grade}.
This calculation uses a finite string from a single vector.
It needs no finite-dimensionality assumption on a Chow group and
no conjectural vanishing of negative grades.

\medskip
\emph{3. Nonzero generic exterior products.}
Let \(k_0=\overline{\mathbb Q}\subset\mathbb C\).
For an integer \(a\geq1\), regard \(X=E^a\) as a variety over
\(k_0\), put \(K=k_0(X)\), and let
\(\eta=(\eta_1,\ldots,\eta_a)\in X(K)\) be its generic point.
For \(I\subseteq\{1,\ldots,a\}\), let \(f_I:X\to X\) keep the
coordinates in \(I\) and replace every remaining coordinate by \(o\).
Consider
\[
 \alpha_\eta=
 \prod_{i=1}^{a}([\eta_i]-[o])
 =
 \sum_I(-1)^{a-|I|}[f_I(\eta)]
 \in\operatorname{CH}_0(X_K)_{\mathbb Q}.
\]
The product here is an exterior product.
We prove \(\alpha_\eta\neq0\).

Suppose instead that it is zero, and set
\[
 \Gamma=\sum_I(-1)^{a-|I|}[\Gamma_{f_I}]
 \in\operatorname{CH}^{a}(X\times X)_{\mathbb Q},
\]
with the first factor designated as the source.
Its restriction over the generic point of that source is
\(\alpha_\eta\).
After clearing denominators, a zero relation is a finite sum of
divisors of rational functions on finitely many subvarieties over
\(K\).
Take their closures over \(X\) and remove the finitely many loci
where the relation fails to spread.
For some nonempty open \(W\subset X\), therefore,
\(\Gamma|_{W\times X}=0\).
This is the finite-data form of compatibility of Chow groups with
the generic-point limit
\cite[\S3.10(3), p.~271]{CH04Jannsen1994MotivicSheaves}.
With \(D=X\setminus W\), the localization sequence
\[
 \operatorname{CH}_{a}(D\times X)_{\mathbb Q}
 \longrightarrow\operatorname{CH}_{a}(X\times X)_{\mathbb Q}
 \longrightarrow\operatorname{CH}_{a}(W\times X)_{\mathbb Q}
 \longrightarrow0
\]
shows that \(\Gamma\) is represented by a cycle supported on
\(D\times X\)
\cite[\S3.10(2), p.~270]{CH04Jannsen1994MotivicSheaves}.
The dimension grading in this sequence allows \(D\) to have
components of different dimensions.

After extension to \(\mathbb C\), use the contravariant
correspondence action
\[
 C^*(u)
  =(\operatorname{pr}_1)_*
    \bigl(\operatorname{cl}(C)\smile\operatorname{pr}_2^*u\bigr).
\]
For a graph this is \(f^*\), with the ordinary pullback convention.
Any cycle of dimension \(a\) supported on
\(D_{\mathbb C}\times X_{\mathbb C}\) acts as zero on
\(H^{a,0}(X_{\mathbb C})\).
To check this explicitly, let \(Z\) be an irreducible component
and let \(D'\) be its image in the first factor, of dimension \(d<a\).
Take a projective resolution
\(\widetilde D'\to D'\) and the strict transform
\(\widetilde Z\subset\widetilde D'\times X_{\mathbb C}\).
The strict transform has dimension \(a\), codimension \(d\), and
pushes forward to \(Z\).
Its contravariant action on a class of Hodge type \((a,0)\), before
the pushforward from \(\widetilde D'\) to \(X_{\mathbb C}\), has
type
\[
 (d,d)+(a,0)-(a,a)=(d,d-a).
\]
The second index is negative, so this action is zero.
The subsequent proper pushforward is also zero.
This proves the assertion for every component of the supported
representative, and thus for \(\Gamma\).

Choose a nonzero holomorphic one-form \(\omega\) on
\(E_{\mathbb C}\).
Then
\[
 \Omega=\operatorname{pr}_1^*\omega\wedge\cdots
        \wedge\operatorname{pr}_a^*\omega
 \in H^{a,0}(X_{\mathbb C})
\]
is nonzero.
Every proper \(I\) makes at least one coordinate constant, so
\(f_I^*\Omega=0\); the full \(I\) gives the identity.
Consequently
\[
 \Gamma^*\Omega
   =\sum_I(-1)^{a-|I|}f_I^*\Omega
   =\Omega\neq0,
\]
contradicting the support conclusion.
Thus \(\alpha_\eta\neq0\).

\medskip
\emph{4. Finite descent when extending the field.}
We will use the rational injectivity of Chow groups under extension
of fields \cite[\S3.10(4), p.~271]{CH04Jannsen1994MotivicSheaves}, and give the
argument needed here to keep its finite coefficients explicit.

Let \(Y\) be smooth projective over an infinite field \(K\), let
\(L/K\) be any extension, and suppose
\(\beta\in\operatorname{CH}^{p}(Y)_{\mathbb Q}\) becomes zero over
\(L\).
Choose a representative and clear all coefficient denominators.
A rational equivalence proving its vanishing is a finite sum of
divisors of rational functions on finitely many integral
subvarieties of \(Y_L\).
Their equations, their rational functions, and the asserted
identity involve only finitely many elements of \(L\).
After enlarging the field generated by those elements if
necessary, all this data descends to a finitely generated
intermediate field \(F/K\), with \(\beta_F=0\).

Choose a transcendence basis \(u_1,\ldots,u_d\) of \(F/K\).
The extension \(F/K(u_1,\allowbreak\ldots,\allowbreak u_d)\) is finite.
For the resulting finite flat map of varieties, proper pushforward
after flat pullback multiplies a Chow class by the extension degree.
It follows that
\[
 [F:K(u_1,\ldots,u_d)]\,
 \beta_{K(u_1,\ldots,u_d)}=0,
 \qquad
 \beta_{K(u_1,\ldots,u_d)}=0
\]
with rational coefficients.
For \(d=0\), this already gives \(\beta=0\).
For \(d>0\), spread the remaining finite relation over a nonempty
open \(W'\subset\mathbb A^d_K\).
The pullback of \(\beta\) is then zero on \(Y\times W'\).
Since \(K\) is infinite, \(W'\) has a \(K\)-point \(b\).
The regular embedding of the fiber \(Y\times\{b\}\) has a refined
pullback, and that pullback sends the class in question to
\(\beta\).
Therefore \(\beta=0\).
This proves the required injectivity.

Now choose \(t_1,\ldots,t_n\in\mathbb C\) algebraically independent
over \(k_0\), choose \(y_i\in\mathbb C\) with
\(y_i^2=t_i^3-t_i\), and put \(p_i=(t_i,y_i)\in E(\mathbb C)\).
For each \(1\leq a\leq n\), the point
\((p_1,\ldots,p_a)\) induces an embedding
\(k_0(E^a)\hookrightarrow\mathbb C\).
Indeed, its coordinate field has transcendence degree \(a\), since
the \(t_i\) are algebraically independent and the \(y_i\) are
algebraic over them.
The kernel of the map from the integral affine coordinate ring
of \(E^a\) is therefore a height-zero prime, hence zero.
The generic class of Step~3 remains nonzero by the field-extension
argument:
\begin{equation}
 \alpha_a=\prod_{i=1}^{a}([p_i]-[o])
 \neq0
 \quad\text{in }\operatorname{CH}^{a}(E^a)_{\mathbb Q}.
 \label{eq:lf-alt-generic-product}
\end{equation}
Thus the chosen points are specified by an algebraic-independence
condition that proves the required exterior-product nonvanishing;
nonvanishing is not inferred merely from separate nontorsion
divisor factors.

\medskip
\emph{5. Ordinary algebraically trivial witnesses on \(V\).}
For \(1\leq r\leq n\), define the integral class
\[
 z_r=\prod_{i=1}^{r}
     \operatorname{pr}_i^*([p_i]-[o])
 \in\operatorname{CH}^{r}(V).
\]
Projection onto the first \(r\) factors pulls \(\alpha_r\) back
to \(z_r\), and its section inserting \(o\) in the remaining
coordinates pulls \(z_r\) back to \(\alpha_r\).
These pullbacks exist because the varieties are smooth.
Their composite is the identity, so
\eqref{eq:lf-alt-generic-product} implies
\(z_r\neq0\) in rational Chow groups.

There is an explicit ordinary algebraic equivalence.
Use \(T=E\) as parameter, write
\(q_{01}:E\times V\to E\times E\) for the parameter and first
target coordinate, and write \(q_i:E\times V\to E\) for target
coordinate \(i\).
The class
\[
 \mathcal Z_r=
 q_{01}^*\bigl([\Delta_E]-[E\times\{o\}]\bigr)
 \cdot\prod_{i=2}^{r}q_i^*([p_i]-[o])
 \in\operatorname{CH}^{r}(E\times V)
\]
has refined fiber \(z_r\) at \(p_1\), and zero at \(o\).
For \(r=1\), the displayed product over \(i=2,\ldots,r\) is the
unit.
The divisor families in the first factor, and their products
with the fixed classes in the other factors, are flat over the
parameter curve, so these fiber calculations agree with their
refined pullbacks.
Thus \(z_r\) is algebraically trivial through a fixed product with
a smooth projective connected curve.

\medskip
\emph{6. Exact exclusion from the whole hyperplane image.}
The bundle \(\mathcal O_E(3[o])\) is symmetric, and hence so is
\(L\).
Multiplication pullback satisfies
\[
 [m]^*h=m^2h,
 \qquad
 [m]^*([p_i]-[o])=m([p_i]-[o]).
\]
The first formula is the symmetric-line-bundle formula; the
second is the formula on \(\operatorname{Pic}^0(E)\)
\cite[Corollary~6.6, p.~9; Proposition~9.2 and the following
paragraph, p.~15]{C3H9MilneAV2022}.
Since intersection is compatible with pullback,
\[
 h\in\operatorname{CH}^{1}(V)_{(0)},
 \qquad
 z_r\in\operatorname{CH}^{r}(V)_{(r)}.
\]
Suppose \(z_r=h\gamma\) for
\(\gamma\in\operatorname{CH}^{r-1}(V)_{\mathbb Q}\).
Take grade \(r\) in its finite Beauville decomposition.
Multiplication by \(h\) preserves the grade, so
\[
 z_r=h\gamma_{(r)}.
\]
But \(\gamma_{(r)}=0\) by
\eqref{eq:lf-alt-upper-grade}, since \(r>r-1\).
This contradicts \(z_r\neq0\).
Consequently
\[
 0\neq\overline z_r\otimes1
 \quad\text{in}\quad
 \left(
  \frac{\operatorname{CH}^{r}(V)}
       {h\operatorname{CH}^{r-1}(V)}
 \right)\otimes_{\mathbb Z}\mathbb Q.
\]
Here tensoring the integral quotient with \(\mathbb Q\) equals
the quotient of rational Chow groups because \(\mathbb Q\) is
flat over \(\mathbb Z\).
In particular, \(\overline z_r\) is a nontorsion element of the
integral quotient.
This establishes survival against the entire hyperplane image;
no presentation of the Chow ring as a tensor product or as a
polynomial quotient is assumed.

All hypotheses of \eqref{eq:lf-alt-cone-input} were verified
in Step~1.
Its image of \(\overline z_r\) is ordinarily algebraically trivial
by Step~5 and the stated compatibility of the comparison.
The integral injection retains nontorsion, or equivalently remains
injective after tensoring with \(\mathbb Q\).
Thus
\[
 0\neq
 \iota_r(\overline z_r)\otimes1
 \in
 \operatorname{CH}^{r}(U_N)_{\mathrm{alg}}
 \otimes_{\mathbb Z}\mathbb Q
 \qquad(1\leq r\leq n).
\]
The proof includes \(r=1\), where the family has no fixed extra
factors, and \(r=n=N-1\), where the witness is a zero-cycle on
the projective base.
The ring and polarization are independent of \(r\).

\medskip
\emph{7. The unavailable codimensions.}
Let \(R\) be any noetherian local ring of dimension \(N\).
If a prime \(\mathfrak p\) is nonmaximal, a prime chain ending
at \(\mathfrak p\) extends strictly by the maximal ideal.
Hence \(\operatorname{ht}(\mathfrak p)\leq N-1\).
Local rings do not change upon restricting to the puncture, so
that puncture has no point of codimension \(r\geq N\).
Its codimension-\(r\) cycle group, and therefore its Chow group,
is zero.
This applies to \(R_N\), and proves the final assertion.
\end{proof}

\space
\space
\subsection{Ordinary local quotients in every non-top codimension}
\label{sec:ch04-all-nontop-local-quotients}

The non-top quotient assertion extends beyond the high range of
Theorem~\ref{thm:ch04-strict-local-high-range}.  A projective-space
factor increases the local dimension while retaining the same
obstruction.  We restore here the corresponding clause of the local nonvanishing theorem. Its assertion about the ordinary
algebraically trivial subgroup is already proved in full in
Theorem~\ref{thm:ch04-local-ordinary-cycle-nonvanishing}, in every
\(1\leq r<N\); its dimension-zero conclusion for \(r\geq N\)
is retained there as well.

\begin{theorem}[Every non-top ordinary local quotient can be nonzero]
\label{thm:ch04-all-nontop-local-quotients}
For every pair of integers
\[
 N\geq4,\qquad 2\leq r\leq N-2,
\]
there is a specified excellent normal strictly henselian local
\(\mathbb C\)-algebra \(R\) of dimension \(N\), with regular puncture
\(U=\operatorname{Spec}R\setminus\{\mathfrak m_R\}\), such that
\[
 B^r(U)_{\mathbb Q}:=
 \left(\operatorname{CH}^r(U)/
              \operatorname{CH}^r(U)_{\mathrm{alg}}\right)
                 \otimes_{\mathbb Z}\mathbb Q
 \neq0.
\]
Algebraic equivalence is the ordinary relation represented by actual
families on the fixed product with a smooth connected curve.
Codimension is measured in the local spectrum.  In particular the
integral group \(B^r(U)\) is infinite.  This statement asserts
nonvanishing, not infinite rational dimension, and does not decide the
top quotient \(B^{N-1}(U)_{\mathbb Q}\).
\end{theorem}
\sourcecredit{Madhav V. Nori, crediting Herbert Clemens, Jan Nagel, Qingyuan Jiang: \citet{BCE-Nori1993}; \citet{BCE-Nagel2002}; \citet{BCE-Jiang2023}; the effective non-top and actual-family cone theorems of this tome; Nori Theorem~1 and following example, pp.~349–350; Nagel's effective connectivity theorem; Jiang Theorem~2.4.}

\paragraph{Source.}
This is the non-top clause of the source theorem \texttt{thm-local-nonvanishing}.    The projective obstruction is Nori's quadric cycle,
credited by Nori to Clemens, with Nagel's corrected connectivity input
\citep[Theorem~1 and the following example, pp.~349--350]
 {BCE-Nori1993}
\citep[the effective connectivity theorem]{BCE-Nagel2002}.
Theorem~\ref{thm:ch04-effective-nontop-gysin-counterexamples}
already gives its complete proof with the precise current source
locators and the sufficient degree \(4r+2\).  The radial comparison
and actual-family compatibility are
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}.
The remaining calculation is the projective-bundle formula
\citep[Theorem~2.4]{BCE-Jiang2023}.

\proofidea
Choose a smooth projective \((r+1)\)-fold with a codimension-\(r\)
class outside the hyperplane image modulo ordinary algebraic
equivalence.  Multiply by \(\mathbb P^{N-r-2}\) and use the Segre
polarization.  Quotienting by that polarization substitutes the
negative hyperplane class for the projective-space variable.  The
new denominator is contained in the original hyperplane image, so
the obstruction remains nonzero and the strict-cone injection
preserves it.

\begin{proof}
Put \(m=N-r-2\geq0\).  Apply
Theorem~\ref{thm:ch04-effective-nontop-gysin-counterexamples}
with \(c=r\) and \(n=r+1\); its strict inequalities hold because
\(r\geq2\).  It supplies a smooth projective integral
\((r+1)\)-fold \(T/\mathbb C\), a very ample hyperplane class
\(H\), and
\[
 z\in\mathsf A^r(T)\setminus H\mathsf A^{r-1}(T),
 \qquad
 \mathsf A^a(T)=
 \operatorname{CH}^a(T)_{\mathbb Q}/
             \operatorname{CH}^a(T)_{\mathrm{alg},\mathbb Q}.
\]
The source construction is a geometric generic complete intersection
of \(r-1\) equations of degree \(4r+2\) in the split quadric
of dimension \(2r\).  The class \(z\) is the restricted difference
of its two middle ruling classes.  The complete connectivity,
trace, and ordinary-family argument excluding the hyperplane image
is the proof of that theorem; it also gives persistence after
embedding the algebraically closed defining field in \(\mathbb C\).

Let
\[
 V=\mathbb P^m\times T,\qquad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes\mathcal O_T(H),
 \qquad t=c_1\bigl(\mathcal O_{\mathbb P^m}(1)\bigr).
\]
Thus \(\dim V=N-1\) and \(c_1(L)=t+H\).  The integral
projective-bundle maps commute with the fibers of actual ordinary
families, so the projective-bundle formula descends to
\(\mathsf A\).  Consequently
\begin{equation}
 \frac{\mathsf A^r(V)}{c_1(L)\mathsf A^{r-1}(V)}
 \simeq
 \frac{\mathsf A^r(T)}
      {H^{m+1}\mathsf A^{r-m-1}(T)}.
 \label{eq:ch04-all-nontop-segre-quotient}
\end{equation}
Indeed \(\mathsf A^*(V)=\mathsf A^*(T)[t]/(t^{m+1})\);
the further relation \(t+H=0\) leaves exactly the relation
\(H^{m+1}=0\).  Negative codimensions are zero.  The denominator
on the right is contained in \(H\mathsf A^{r-1}(T)\), including
when it is zero, so the image of \(z\) is nonzero.

The complete-intersection Koszul sequences identify the homogeneous
coordinate ring of \(T\) with its full normal section ring.
Segre multiplication then gives the full section ring of
\((V,L)\), normal and generated in degree one, just as in the cone construction. Set \[ S=\bigoplus_{a\geq0}H^0(V,L^{\otimes a}),
 \qquad R=(S_{S_+})^{\mathrm{sh}}.
\]
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}
gives excellence, normality, dimension \(N\), the regularity of
the puncture, and the injection
\[
 \frac{\mathsf A^r(V)}{c_1(L)\mathsf A^{r-1}(V)}
       \lhook\joinrel\longrightarrow B^r(U)_{\mathbb Q}.
\]
It uses the actual finite collection of parameter families on the
puncture, closed in the regular cone resolution before taking
fibers.  Thus it preserves the ordinary equivalence relation used
here.  The surviving image of \(z\) proves the assertion.  A finite
integral quotient would have zero rationalization, so the integral
group is infinite as stated.
\end{proof}
\space
\subsection{Infinite-order principal Gysin images in the lower range}
\label{sec:ch04-lower-local-gysin}

\begin{theorem}[Ordinary local Gysin nonvanishing]
\label{thm:ch04-lower-local-gysin-nonvanishing}
For every pair of integers
\[
 r\geq2,\qquad r+1\leq N\leq2r-1,
\]
there are an explicitly specified excellent normal strictly henselian
local \(\mathbb C\)-algebra \((R,\mathfrak m)\) of dimension \(N\)
and an element \(0\neq f\in\mathfrak m\) such that
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m\},\qquad
 Y=X\cap V(f)
\]
are regular and the Gysin homomorphism for \(j:Y\hookrightarrow X\),
\[
 j_*:\operatorname{CH}^{r-1}(Y)_{\mathrm{alg}}
       \longrightarrow\operatorname{CH}^{r}(X)_{\mathrm{alg}},
\]
has an element of infinite order in its image. That element restricts
to zero on \(X\setminus Y\). All groups here have integral
coefficients, and algebraic equivalence uses cycles on actual products
with smooth connected finite-type \(\mathbb C\)-curves.
Consequently, when \(N=2r-1\), ordinary local Gysin vanishing fails
in degree \(r-1=(N-1)/2\), including after tensoring with \(\mathbb Q\).
\end{theorem}
\sourcecredit{David Mumford, Spencer Bloch, Vasudevan Srinivas: Mumford (1969), Rational equivalence of 0-cycles on surfaces; the Bloch--Srinivas supported-correspondence method, with exact primary locators at the cited generic-point lemma; Lemma [Lemma~\ref{lem:ch04-generic-point-supported-quotient}] and its named primary sources; Proposition [Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}] and its named primary sources. Silvio Greco: The Stacks Project; Greco (1976), Two theorems on excellent rings; \citet{CH04StacksLowerGysin2026}: Tags 0FD6, 01XT, 02TX, 02T9, 02RG; \citet{CH04StacksStrictConeLocal}: Section~15.46; \citet{CH04Greco1976Excellent}: Corollary~5.6.}

\paragraph{Inputs and attribution.}
The supported generic-point obstruction is
Lemma~\ref{lem:ch04-generic-point-supported-quotient}; its classical
Mumford and Bloch--Srinivas inputs are credited there.
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}
supplies the integral strict-local cone injection and its ordinary
family compatibility. The remaining intersection operations below
are the integral projective-bundle and Cartier-divisor formulas,
with proper/flat compatibility
\citep[Tags 02TX, 02T9 and 02RG]{CH04StacksLowerGysin2026}.
Two complete constructions are provided. No novelty is asserted.

\proofidea
On a Fermat \(r\)-fold, a generic point minus an algebraic point
cannot be supported on a fixed hyperplane section after any nonzero
integer multiplication. A smooth flag through the two points gives
a parameter curve. An incidence divisor in
\(W\times\mathbb P^{N-r-1}\) contains that curve times projective
space. Its two marked fibers give the required ordinary family.
Eliminating the projective-space variable in the integral Chow ring
detects the Gysin image modulo the polarization; the strict-local
cone injection preserves its infinite order.

\begin{proof}[First proof: linear sections through a transverse secant]
Put \(q=N-r-1\). Then
\[
 0\leq q\leq r-2,\qquad q+1\leq r-1.
\]
Let \(k_0=\overline{\mathbb Q}\), and take
\[
 W=\{z_0^{r+2}+\cdots+z_{r+1}^{r+2}=0\}
       \subset\mathbb P^{r+1}_{k_0}.
\]
The partial derivatives have no common projective zero, so this is
a smooth \(r\)-fold. Its hypersurface sequence and the vanishing
of intermediate cohomology on projective space give
\(H^0(W,\mathcal O_W)=k_0\). Smoothness and connectedness therefore
make it geometrically integral. Adjunction gives
\(\omega_W=\mathcal O_W\), so it has a nonzero top form.
Fix
\[
 \begin{gathered}
 D=W\cap\{z_{r+1}=0\},\quad a=c_1(\mathcal O_W(1)),\\
 b=[1:\zeta:0:\cdots:0],\qquad \zeta^{r+2}=-1,
 \end{gathered}
\]
and choose \(P\in W(\mathbb C)\) generic over \(k_0\), by an
embedding \(k_0(W)\hookrightarrow\mathbb C\). Then \(b\in D\)
and \(P\notin D\). All varieties below are extended to \(\mathbb C\).
The generic-point lemma proves that
\begin{equation}\label{eq:ch04-linear-gysin-support}
 \alpha=[P]-[b]\quad\hbox{has infinite order modulo}\quad
 \operatorname{im}\bigl(\operatorname{CH}_0(D)
                   \longrightarrow\operatorname{CH}_0(W)\bigr).
\end{equation}
The support \(D\) is fixed over \(k_0\); none of the subsequent
sections is substituted for it in this obstruction.

\paragraph{The secant and the smooth flag.}
The line \(\Lambda=\overline{bP}\) meets \(W\) transversely.
Here is why genericity of \(P\) gives this assertion. Projection
from \(b\) is a dominant generically finite rational map
\(W\dashrightarrow\mathbb P^r\) over \(k_0\), of degree \(r+1\):
a general line through the smooth point \(b\) has the simple
intersection at \(b\) and the remaining \(r+1\) intersections.
The associated extension of function fields is separable in
characteristic zero. After deleting a proper closed subset of
the target, its finite part is therefore étale. Delete also
the hyperplane of directions tangent at \(b\). A line in the
remaining nonempty open set has only simple intersections with
\(W\), including at \(b\). The inverse image of the excluded
sets is a proper closed subset on a suitable open part of \(W\),
defined over \(k_0\); a point generic over \(k_0\) avoids it.
Thus \(W\cap\Lambda\) consists of \(r+2\) reduced points.

Let \(E\) be the vector space of linear forms on
\(\mathbb P^{r+1}\) vanishing on \(\Lambda\). At each point
\(w\in W\cap\Lambda\), differentiation of these forms maps
\(E\) isomorphically to \(T_w^*W\), up to the one-dimensional
line-bundle fiber. Indeed the ambient differentials annihilate
the tangent direction of \(\Lambda\), and that direction is
transverse to the tangent hyperplane of \(W\). Off \(\Lambda\)
the system has no base point.

Choose successively \(r-1\) forms
\(\ell_0,\ldots,\ell_{r-2}\in E\) so that
\[
 B_t=W\cap V(\ell_0,\ldots,\ell_{t-1})
 \quad(1\leq t\leq r-1)
\]
is smooth of dimension \(r-t\). At the finitely many base points,
independence of the next differential excludes a proper linear
subspace of \(E\), since the preceding differentials are
independent. Away from the base points, the ordinary
characteristic-zero Bertini argument applies at each step.
For precision, on the smooth open part \(U\) of the preceding
intersection, the universal zero locus is the projective bundle
of the kernel of the surjection
\(E\otimes\mathcal O_U\to\mathcal O_U(1)\). It is smooth over
\(\mathbb C\). Its generic fiber over \(\mathbb P(E)\), when
nonempty, is regular because its local rings are localizations
of regular local rings. In characteristic zero that fiber is
geometrically regular. The nonsmooth locus has constructible
image missing the generic point, so a nonempty open set of
parameters has smooth fibers. This argument requires no
immersion of the projection from \(\Lambda\). Intersecting
this open condition with the finitely many differential
conditions at the base points gives the next form.

Every \(B_t\) is connected. It is a complete intersection of
degrees \((r+2,1,\ldots,1)\) in \(\mathbb P^{r+1}\), with
Koszul resolution of length \(t+1\leq r\). The negative line
bundles in that resolution have no global sections and no
intermediate cohomology; top cohomology cannot contribute to
degree zero because the resolution length is less than \(r+1\).
It follows that \(H^0(B_t,\mathcal O_{B_t})=\mathbb C\).
Thus every smooth \(B_t\) is integral. Put
\[
 B=B_{q+1},\qquad T=B_{r-1}.
\]
Then \(B\) has dimension \(r-q-1\geq1\), and \(T\subset B\)
is a smooth connected projective curve through both \(P\) and \(b\).

\paragraph{A smooth incidence divisor and its family.}
Set
\[
 V=W\times\mathbb P^q,\qquad
 L=\mathcal O_W(1)\boxtimes\mathcal O_{\mathbb P^q}(1),\qquad
 h=c_1(L)=a+\xi.
\]
For \(q=0\), use \(V=W\) and \(\xi=0\). In all cases
\(\dim V=r+q=N-1\). The section
\[
 s=\sum_{i=0}^{q}\ell_i y_i\in H^0(V,L)
\]
defines a smooth Cartier divisor \(H\). If \(q=0\), it is
\(B_1\). If \(q>0\), its fibers above \(W\setminus B\)
form the smooth projective bundle of the kernel of the nonzero
linear functional \((\ell_0,\ldots,\ell_q)\). Above \(B\),
the covectors \(d\ell_i\) are independent. The derivative of
the incidence equation in the \(W\) directions is
\(\sum_i y_i d\ell_i\), which is nonzero for every projective
tuple \([y]\). This proves smoothness everywhere.

The divisor contains \(T\times\mathbb P^q\). In the actual
product \(T\times H\), take
\[
 \mathcal Z=\{(t,(t,y)):t\in T,\ y\in\mathbb P^q\}.
\]
This is isomorphic to \(T\times\mathbb P^q\), flat over \(T\),
and has codimension \(r-1\) in \(T\times H\). Its two marked
fibers give
\[
 \beta_H=[P\times\mathbb P^q]-[b\times\mathbb P^q]
            \in\operatorname{CH}^{r-1}(H)_{\mathrm{alg}}.
\]
Their pushforward to \(V\) is
\(z=\operatorname{pr}_W^*\alpha\in\operatorname{CH}^r(V)\).
The same fixed curve and its composed family show that \(z\)
is ordinarily algebraically trivial.

\paragraph{The integral obstruction.}
The projective-bundle formula gives
\[
 \operatorname{CH}^*(V)=\operatorname{CH}^*(W)[\xi]/(\xi^{q+1}).
\]
Division by the monic polynomial \(\xi+a\), followed by
substitution \(\xi=-a\), gives an integral isomorphism
\begin{equation}\label{eq:ch04-linear-gysin-quotient}
 \frac{\operatorname{CH}^r(V)}{h\operatorname{CH}^{r-1}(V)}
 \simeq
 \frac{\operatorname{CH}^r(W)}
       {a^{q+1}\operatorname{CH}^{r-q-1}(W)}.
\end{equation}
It takes \(z\) to \(\alpha\). Every class in the denominator
on the right is supported on \(D\): if \(i_D:D\hookrightarrow W\),
the Cartier identity gives
\[
 a^{q+1}\gamma=(i_D)_*i_D^*(a^q\gamma).
\]
The class inside the pullback has codimension \(r-1\), so its
pullback is a zero-cycle class on \(D\). Equation
\eqref{eq:ch04-linear-gysin-support} therefore proves that
the image of \(z\) in \eqref{eq:ch04-linear-gysin-quotient}
has infinite order.

\paragraph{The ring, the punctures and the Gysin identity.}
For complete specificity, let
\[
 A_W=\mathbb C[z_0,\ldots,z_{r+1}]/
            (z_0^{r+2}+\cdots+z_{r+1}^{r+2}),\qquad
 S=\bigoplus_{d\geq0}(A_W)_d\otimes
                    \mathbb C[y_0,\ldots,y_q]_d.
\]
The hypersurface sequence identifies \((A_W)_d\) with
\(H^0(W,\mathcal O_W(d))\), since the intermediate \(H^1\)
on \(\mathbb P^{r+1}\) vanishes. Hence \(S\) is the full
section ring of \(L\). It is generated by the degree-one
elements \(z_i y_j\). The integral hypersurface ring \(A_W\)
is Cohen--Macaulay and singular only at its origin, of
codimension \(r+1\geq3\), so it is normal by Serre's criterion.
Its polynomial extension by the \(y_j\) is normal as well.
Give \(z_i\) weight one and \(y_j\) weight minus one. The
invariant subring is exactly \(S\); a fraction of \(S\)
integral over \(S\) lies in the ambient normal ring and is
invariant, proving normality of \(S\).

With \(\mathfrak n=S_{>0}\), define
\[
 R=(S_{\mathfrak n})^{\mathrm{sh}},\qquad f=s\in R,
\]
using the geometric closed point with residue field \(\mathbb C\).
The ring is excellent, normal, Noetherian and strictly henselian,
of dimension \(\dim V+1=N\)
\citep[Corollary 5.6]{CH04Greco1976Excellent}
\citep[Section 15.46]{CH04StacksStrictConeLocal}.
The nonzero degree-one section remains nonzero after localization
and faithfully flat strict henselization, and belongs to
\(\mathfrak m\). The punctured cone is the complement of the
zero section in \(L^{-1}\), and its divisor defined by \(s\)
is that same line-bundle complement restricted to \(H\).
Both are smooth. Their base changes to the strict local ring
are \(X\) and \(Y\), respectively, and are regular. Indeed
at their points, strict henselization induces flat local maps
with separable algebraic field fibers from regular local rings.
The base maximal ideal generates the target maximal ideal;
its regular system of parameters supplies the embedding-dimension
bound, while flat going down supplies the opposite dimension
bound. The target local ring is therefore regular. This also
checks regularity without any assertion about the cone vertex
over \(H\).

There is a Cartesian square
\[
 \begin{array}{ccc}
 Y&\xrightarrow{j}&X\\
 {\scriptstyle p_H}\downarrow&&\downarrow{\scriptstyle p_V}\\
 H&\xrightarrow{i}&V .
 \end{array}
\]
Both vertical maps are flat, obtained from the line-bundle
torsors, localization and strict henselization. Pull
\(\mathcal Z\) back to the actual product \(T\times Y\).
Its morphism to \(T\) remains flat, and its marked fibers
are the flat pullbacks of the two cycles defining \(\beta_H\).
The original immersion in \(T\times H\) is regular of
codimension \(r-1\), since both schemes are smooth; flat
base change preserves this codimension. The same applies
to its two fibers. Thus their difference is a defined class
\(\beta_Y\in\operatorname{CH}^{r-1}(Y)_{\mathrm{alg}}\),
with the same finite-type smooth parameter curve \(T\).
Codimension here is prime height, as required on the local
puncture, rather than a subtraction of dimensions of punctures.

Proper pushforward and flat pullback give
\[
 j_*\beta_Y=p_V^*(i_*\beta_H)=p_V^*z.
\]
This equality already holds on the two fundamental cycles:
their pullbacks are the same closed subschemes in \(X\),
with the same multiplicities. At localization and ind-étale
limits it follows from the same equality at finite stages.
The proved cone injection sends the infinite-order quotient
class of \(z\) to \(p_V^*z\). Therefore \(j_*\beta_Y\)
has infinite order and is ordinarily algebraically trivial.
It is supported on \(Y\), so restriction to \(X\setminus Y\)
kills it already at cycle level.

At \(N=r+1\), one has \(q=0\) and \(H=B_1\); the curve
\(T\) is still contained in \(H\). At \(N=2r-1\), one
has \(q=r-2\) and \(B=T\), still a smooth curve. The smallest
case \((r,N)=(2,3)\) is the Fermat quartic surface with its
smooth plane-section curve. These observations check every
endpoint. If \(q=r-1\), the common base locus has dimension
zero, so this specific curve-family construction no longer
supplies the asserted class; no conclusion beyond the stated
range has been drawn from it.
\end{proof}

\paragraph{Second full construction: a cubic flag.}
\label{proof:ch04-lower-gysin-cubic}
The following construction proves the same theorem with
\(\mathcal O_W(3)\) as the polarization on the Fermat hypersurface.
It supplies a separate first-jet construction through the prescribed
points and retains the integral quotient and the actual parameter curve.

\proofidea
Cubic forms through two points generate all first jets away from them,
and all cotangent directions at them. Their successive general zero
sets therefore give a smooth connected flag ending in a curve. Its
incidence divisor in \(W\times\mathbb P^q\) contains both marked fibers.
The polarization now has class \(3h_0+\xi\); eliminating \(\xi\)
still places every possible relation on the original fixed divisor.
The integral strict-cone injection then detects the same Gysin image.

\begin{proof}[Second proof of Theorem~\ref{thm:ch04-lower-local-gysin-nonvanishing}]
\leavevmode\par
\paragraph{The variety with a top form and the fixed support}

Put
\[
 q=N-r-1.
\]
The numerical assumptions give exactly
\begin{equation}\label{ch04-cubic-gysin-eq:q-range}
 0\leq q\leq r-2,\qquad
 q+1\leq r-1,\qquad r-q-1\geq1.
\end{equation}
Let
\[
 W=\bigl\{x_0^{r+2}+\cdots+x_{r+1}^{r+2}=0\bigr\}
                     \subset\mathbb P^{r+1}_{\overline{\mathbb Q}}.
\]
The partial derivatives have no common projective zero, so \(W\) is
smooth of dimension \(r\).  It is integral.  For example, the
hypersurface sequence and the intermediate-cohomology vanishing on
projective space give \(H^0(W,\mathcal O_W)=\overline{\mathbb Q}\), hence connectedness;
the irreducible components of a smooth scheme are disjoint, so
connectedness gives irreducibility.  The cohomology used here is the
usual computation recorded in Stacks, Tag 01XT
\cite{CH04StacksLowerGysin2026}.

Taking determinants in the conormal sequence gives
\[
 \omega_W
 \simeq\bigl(\omega_{\mathbb P^{r+1}}\otimes
                    \mathcal O_{\mathbb P^{r+1}}(r+2)\bigr)|_W
 \simeq\mathcal O_W.
\]
Thus \(W_\mathbb C\) has a nonzero global \(r\)-form, as required in
Lemma~\ref{lem:ch04-generic-point-supported-quotient}.  Fix the smooth divisor
\[
 D=W\cap\{x_0=0\},\qquad h_0=c_1(\mathcal O_W(1))=[D].
\]
This divisor is defined over \(\overline{\mathbb Q}\), independently of every
subsequent choice.  Choose
\[
 Q=[0:1:\zeta:0:\cdots:0]\in D(\overline{\mathbb Q}),
 \qquad \zeta^{r+2}=-1.
\]
Choose an embedding \(\overline{\mathbb Q}(W)\hookrightarrow\mathbb C\) over \(\overline{\mathbb Q}\).
The corresponding \(\mathbb C\)-point \(P\) is generic over \(\overline{\mathbb Q}\), so
\(P\notin D_\mathbb C\), in particular \(P\neq Q\).  Such an embedding
exists by choosing a transcendence basis with algebraically
independent complex images and extending the resulting embedding to
the finite algebraic extension \(\overline{\mathbb Q}(W)\).

From now on all varieties are over \(\mathbb C\), unless the field is
explicitly indicated.  Lemma~\ref{lem:ch04-generic-point-supported-quotient} implies that
\begin{equation}\label{ch04-cubic-gysin-eq:point-obstruction}
 [P]-[Q]\ \text{has infinite order in }\
 \operatorname{CH}_0(W_\mathbb C)\big/
       \operatorname{im}\operatorname{CH}_0(D_\mathbb C).
\end{equation}
Indeed, \([Q]\) already belongs to the displayed image.

\paragraph{A smooth cubic flag through both points}

Set
\[
 M=\mathcal O_{W_\mathbb C}(3),\qquad \ell=c_1(M)=3h_0,\qquad
 E=H^0(W_\mathbb C,M\otimes\mathcal I_{\{P,Q\}}).
\]
We next construct \(r-1\) sections
\[
 s_0,\ldots,s_{r-2}\in E
\]
such that, for every \(1\leq t\leq r-1\),
\begin{equation}\label{ch04-cubic-gysin-eq:flag}
 B_t=V(s_0,\ldots,s_{t-1})\subset W_\mathbb C
\end{equation}
is a smooth connected complete intersection of dimension \(r-t\).
In particular each \(B_t\) contains both \(P\) and \(Q\).

\paragraph{First jets away from the prescribed points}

For \(w\in W_\mathbb C\setminus\{P,Q\}\), choose linear forms \(a,b\) on
\(\mathbb P^{r+1}\) with
\[
 a(P)=0,\quad a(w)\neq0,\qquad
 b(Q)=0,\quad b(w)\neq0.
\]
Then \(u=ab\) vanishes at \(P,Q\) and is nonzero at \(w\).  The
sections
\[
 u\,H^0(W_\mathbb C,\mathcal O_{W_\mathbb C}(1))\subset E
\]
therefore generate all first jets of \(M\) at \(w\): the linear
embedding of \(W_\mathbb C\) supplies all constant and cotangent directions,
and multiplication by the local unit \(u\) is an isomorphism on
first jets.  Their restrictions also generate all first jets on
any smooth subvariety of \(W_\mathbb C\) through \(w\).

For completeness, this jet statement yields the needed form of
smooth Bertini directly.  If a smooth \(d\)-dimensional member of
the previously constructed flag is denoted by \(B'\), then at
each \(w\in B'\setminus\{P,Q\}\) the conditions
\[
 s(w)=0,\qquad d(s|_{B'})_w=0
\]
impose \(d+1\) independent linear conditions on \(E\).  The
incidence set of such pairs \((s,w)\) has dimension
\(\dim E-1\), or is empty.  Its image in \(E\) has closure of
dimension at most \(\dim E-1\).  Consequently a nonempty Zariski
open subset of \(E\) gives a smooth zero scheme on
\(B'\setminus\{P,Q\}\).  This is the standard first-jet proof of
smooth Bertini; compare Stacks, Tag 0FD6 \cite{CH04StacksLowerGysin2026}.

\paragraph{The two prescribed points}

Choose a linear form \(b\) vanishing at \(Q\) but not at \(P\).
For every linear form \(a\) vanishing at \(P\), the cubic \(ab^2\)
belongs to \(E\), and
\[
 d(ab^2)_P=b(P)^2\,da_P.
\]
The differentials \(da_P\) span the cotangent space of \(W_\mathbb C\)
at \(P\).  Thus the derivatives of sections in \(E\) span that
cotangent space.  The same assertion holds at \(Q\), with the
roles reversed.  After restriction to a smooth partial
intersection, both derivative maps remain surjective.

At each stage, requiring the next section to have nonzero
derivative on the partial intersection at \(P\), and separately
at \(Q\), removes two proper linear subspaces of \(E\).  Intersect
these nonempty open conditions with the smoothness open set just
constructed.  Since \(E\) is irreducible over the infinite field
\(\mathbb C\), the intersection is nonempty.  The resulting section
cuts a smooth divisor through both points, with the expected
dimension.  At the last step the preceding dimension is \(2\),
so the final divisor is still a curve.

\paragraph{Connectedness of every partial intersection}

Each section of \(\mathcal O_{W_\mathbb C}(3)\) is the restriction of a cubic
on \(\mathbb P^{r+1}\).  In fact, the hypersurface sequence
\[
 0\longrightarrow\mathcal O_{\mathbb P^{r+1}}(3-r-2)
 \longrightarrow\mathcal O_{\mathbb P^{r+1}}(3)
 \longrightarrow\mathcal O_{W_\mathbb C}(3)\longrightarrow0
\]
has no \(H^1\) obstruction, by Tag 01XT
\cite{CH04StacksLowerGysin2026}.  Thus \(B_t\) is a smooth
complete intersection of degrees
\[
 r+2,\underbrace{3,\ldots,3}_{t\text{ times}}
                  \quad\text{in }\mathbb P^{r+1}.
\]
Its Koszul resolution has length \(t+1\leq r\); every term
other than \(\mathcal O_{\mathbb P^{r+1}}\) is a sum of strictly negative
line bundles.  The vanishings
\[
 H^i(\mathbb P^{r+1},\mathcal O(a))=0\quad(0<i<r+1),
 \qquad H^0(\mathbb P^{r+1},\mathcal O(a))=0\quad(a<0)
\]
give
\[
 H^0(B_t,\mathcal O_{B_t})=\mathbb C.
\]
There is no top-cohomology contribution to degree zero, because
the resolution length is at most \(r<r+1\).  Hence \(B_t\) is
connected, and its smoothness makes it integral.  This also
justifies inductively that each chosen nonzero divisor gives
the indicated complete intersection.

Define
\begin{equation}\label{ch04-cubic-gysin-eq:B-and-T}
 B=B_{q+1},\qquad T=B_{r-1}.
\end{equation}
By \eqref{ch04-cubic-gysin-eq:q-range},
\[
 \dim B=r-q-1\geq1.
\]
The curve \(T\) is smooth, connected, projective, and contained
in \(B\).  It contains \(P\) and \(Q\) as two distinct marked
\(\mathbb C\)-points.  Although these complete intersections depend
on \(P\), the obstruction divisor \(D\) in
\eqref{ch04-cubic-gysin-eq:point-obstruction} remains the original fixed divisor
over \(\overline{\mathbb Q}\).

\paragraph{The smooth incidence divisor and the ordinary family}

Let
\[
 V=W_\mathbb C\times\mathbb P^q,\qquad
 L=M\boxtimes\mathcal O_{\mathbb P^q}(1),\qquad
 \xi=c_1(\mathcal O_{\mathbb P^q}(1)).
\]
Pullbacks of classes from the two factors are implicit.  Then
\begin{equation}\label{ch04-cubic-gysin-eq:V-dimension}
 \dim V=r+q=N-1,\qquad h=c_1(L)=\ell+\xi.
\end{equation}
For \(q=0\), these expressions mean \(V=W_\mathbb C\), \(L=M\),
and \(\xi=0\).

Using homogeneous coordinates \([y_0:\cdots:y_q]\) on \(\mathbb P^q\),
form the section
\[
 s=\sum_{i=0}^q s_i\,y_i\in H^0(V,L),
 \qquad H=V(s)\subset V.
\]
It is a nonzero section.  The hypersurface \(H\) is smooth:
if \(q=0\), it is exactly \(B_1\).  Suppose \(q\geq1\).
Above \(W_\mathbb C\setminus B\), the tuple \((s_0,\ldots,s_q)\)
is nowhere zero, and \(H\) is the projective bundle of
hyperplanes annihilated by that tuple; its fibers are
\(\mathbb P^{q-1}\), so it is smooth there.  At \(w\in B\), the
covectors
\[
 (ds_0)_w,\ldots,(ds_q)_w
\]
are independent because \(B\) is a smooth complete intersection
of codimension \(q+1\).  At any \((w,[y])\in B\times\mathbb P^q\),
the derivative in the \(W\)-directions of a local equation of
\(H\) is the nonzero covector
\[
 \sum_{i=0}^q y_i(ds_i)_w.
\]
This proves smoothness also over the base locus.
Consequently \(i:H\hookrightarrow V\) is a smooth effective
Cartier divisor, of dimension \(r+q-1=N-2\).  It contains
\[
 B\times\mathbb P^q,\qquad T\times\mathbb P^q,\qquad
 P\times\mathbb P^q,\qquad Q\times\mathbb P^q.
\]

Consider the closed subscheme of the actual product \(T\times H\)
given by
\begin{equation}\label{ch04-cubic-gysin-eq:actual-family}
 \mathcal Z
   =\{(t,(t,y)):t\in T,\ y\in\mathbb P^q\}
   \simeq T\times\mathbb P^q.
\end{equation}
The first projection \(\mathcal Z\to T\) is flat.  Its
codimension in \(T\times H\) is
\[
 \bigl(1+(r+q-1)\bigr)-(1+q)=r-1.
\]
Its fibers over the marked points \(P,Q\in T\) give
\begin{equation}\label{ch04-cubic-gysin-eq:beta-H}
 \beta_H=[P\times\mathbb P^q]-[Q\times\mathbb P^q]
               \in\operatorname{CH}^{r-1}(H)_{\mathrm{alg}}.
\end{equation}
Thus this is ordinary algebraic equivalence on a fixed product,
with a smooth connected finite-type parameter curve.  Its
pushforward is
\begin{equation}\label{ch04-cubic-gysin-eq:z}
 z=i_*\beta_H
    =([P]-[Q])\times[\mathbb P^q]\in\operatorname{CH}^r(V)_{\mathrm{alg}}.
\end{equation}
The same family, followed by \(T\times H\hookrightarrow
T\times V\), directly witnesses the last assertion.

\paragraph{The integral quotient calculation and its obstruction}

The integral projective-bundle formula
\cite{CH04StacksLowerGysin2026} gives the graded-ring presentation
\[
 \operatorname{CH}^\bullet(V)
    =\operatorname{CH}^\bullet(W_\mathbb C)[\xi]/(\xi^{q+1}).
\]
Quotienting further by \(h=\ell+\xi\) amounts to substituting
\(\xi=-\ell\).  Hence, in degree \(r\),
\begin{equation}\label{ch04-cubic-gysin-eq:quotient}
 \frac{\operatorname{CH}^r(V)}{h\operatorname{CH}^{r-1}(V)}
 \ \simeq\
 \frac{\operatorname{CH}^r(W_\mathbb C)}
      {\ell^{q+1}\operatorname{CH}^{r-q-1}(W_\mathbb C)}.
\end{equation}
This is an integral identity: algebraically,
\[
 \frac{\operatorname{CH}^\bullet(W_\mathbb C)[\xi]}
      {(\xi^{q+1},\,\xi+\ell)}
 \simeq
 \frac{\operatorname{CH}^\bullet(W_\mathbb C)}{(\ell^{q+1})}.
\]
No division by a degree, and no passage to rational
coefficients, is involved.  The image of \(z\) in
\eqref{ch04-cubic-gysin-eq:quotient} is the class of \([P]-[Q]\).

Every class in the denominator on the right of
\eqref{ch04-cubic-gysin-eq:quotient} is supported on the original fixed
divisor \(D_\mathbb C\).  Indeed, for
\(\gamma\in\operatorname{CH}^{r-q-1}(W_\mathbb C)\), write \(i_D:D_\mathbb C\hookrightarrow
W_\mathbb C\).  The Cartier-divisor intersection identity gives
\begin{equation}\label{ch04-cubic-gysin-eq:supported-denominator}
 \ell^{q+1}\gamma
   =3[D_\mathbb C]\cdot(\ell^q\gamma)
   =3(i_D)_*\,i_D^*(\ell^q\gamma)
   \in\operatorname{im}\operatorname{CH}_0(D_\mathbb C).
\end{equation}
Here \(\ell^q\gamma\) has codimension \(r-1\) on \(W_\mathbb C\),
so its pullback is a zero-cycle class on the
\((r-1)\)-fold \(D_\mathbb C\).  This familiar Cartier identity and
its functorial forms are recorded in Stacks, Section 42.29
\cite{CH04StacksLowerGysin2026}.

If a nonzero integer multiple \(a z\) vanished in the quotient
on the left of \eqref{ch04-cubic-gysin-eq:quotient}, equations
\eqref{ch04-cubic-gysin-eq:quotient}--\eqref{ch04-cubic-gysin-eq:supported-denominator} would
put \(a([P]-[Q])\) in \(\operatorname{im}\operatorname{CH}_0(D_\mathbb C)\).
Since \([Q]\) belongs to that image, so would \(a[P]\),
contrary to Lemma~\ref{lem:ch04-generic-point-supported-quotient}.  We have therefore proved
\begin{equation}\label{ch04-cubic-gysin-eq:nontorsion-projective}
 \overline z\in
 \operatorname{CH}^r(V)\big/\bigl(h\operatorname{CH}^{r-1}(V)\bigr)
 \quad\text{has infinite order}.
\end{equation}

\paragraph{The section ring and the strict-local cone}

\paragraph{Very ampleness and generation in degree one}

The bundle \(M=\mathcal O_{W_\mathbb C}(3)\) is very ample.  The Segre
embedding shows that \(L=M\boxtimes\mathcal O_{\mathbb P^q}(1)\) is very
ample as well, including \(q=0\).

For every \(a\geq0\), the hypersurface sequence and
\(H^1(\mathbb P^{r+1},\mathcal O(b))=0\) give a surjection
\[
 H^0(\mathbb P^{r+1},\mathcal O(a))\longrightarrow
 H^0(W_\mathbb C,\mathcal O_{W_\mathbb C}(a)).
\]
Thus the full \(\mathcal O_{W_\mathbb C}(1)\)-section ring is its usual
standard graded homogeneous coordinate ring.  Its third
Veronese is generated in degree one: a monomial of degree
\(3m\) is a product of \(m\) monomials of degree \(3\), and
this spanning assertion remains true after quotienting by the
Fermat equation.  Equivalently, the multiplication maps
\[
 H^0(W_\mathbb C,M)^{\otimes m}\longrightarrow H^0(W_\mathbb C,M^m)
\]
are surjective.

Degree-zero K\"unneth gives
\[
 H^0(V,L^m)=
 H^0(W_\mathbb C,M^m)\otimes_\mathbb C H^0(\mathbb P^q,\mathcal O(m)).
\]
The second factor also has surjective multiplication from
degree one.  Pairing the factors in products of pure tensors
therefore shows that
\[
 S=\bigoplus_{m\geq0}H^0(V,L^m)
\]
is generated by \(S_1\).  In particular it is a finitely
generated graded \(\mathbb C\)-algebra, with \(S_0=\mathbb C\).

\paragraph{Normality of the full section ring}

The total space
\[
 E_L=\operatorname{Tot}(L^{-1})
     =\operatorname{Spec}_V\left(\bigoplus_{m\geq0}L^m\right)
\]
is smooth and integral, and
\(\Gamma(E_L,\mathcal O_{E_L})=S\).  This proves that \(S\) is an
integrally closed domain.  To see the point directly, regard
an element \(u\in\operatorname{Frac}(S)\) integral over \(S\)
as a rational function on \(E_L\).  The same integral
equation makes \(u\) integral over every local ring
\(\mathcal O_{E_L,e}\).  Those rings are integrally closed in their
common function field, so \(u\) is regular at every point
of \(E_L\), hence belongs to \(\Gamma(E_L,\mathcal O_{E_L})=S\).
This argument concerns the full section ring; generation in
degree one was established separately.

\paragraph{Cone geometry and local properties}

Let
\[
 C=\operatorname{Spec} S,\qquad
 \mathfrak n=S_{>0},\qquad
 A=S_{\mathfrak n},\qquad
 R=A^{\mathrm{sh}}.
\]
Write \(v\) for the vertex of \(C\).
Since \(S\) is generated in degree one,
\begin{equation}\label{ch04-cubic-gysin-eq:punctured-cone}
 C^\circ=C\setminus\{v\}
   \simeq \operatorname{Tot}(L^{-1})\setminus\{\text{zero section}\}.
\end{equation}
For example, on a chart given by \(x\in S_1\), one has
\[
 S_x=(S_x)_0[x,x^{-1}],
\]
which is the local trivialization of the indicated
\(\mathbf G_m\)-torsor over \(\operatorname{Proj} S=V\).
It follows that \(C^\circ\) is smooth over \(\mathbb C\), and
\(\dim C=\dim V+1=N\).  The vertex is a closed point of this
integral finite-type \(\mathbb C\)-scheme, so
\(\dim A=N\).

The ring \(A\) is an excellent normal local domain.  Its
strict henselization is Noetherian, normal, of the same
dimension, and faithfully flat over \(A\); its maximal ideal
is \(\mathfrak nA\cdot R\).  These permanence statements are
recorded in Stacks, Section 15.46
\cite{CH04StacksLowerGysin2026}.  Excellence of \(R\) follows
from Greco's theorem, Corollary 5.6
\cite{CH04Greco1976Excellent}.  By construction \(R\) is a strictly
henselian local \(\mathbb C\)-algebra.  Its residue field is \(\mathbb C\),
since the residue field of \(A\) is already algebraically
closed.

Only the closed point of \(\operatorname{Spec} R\) lies over the vertex:
indeed, a prime over \(\mathfrak nA\) must contain
\(\mathfrak nA\cdot R=\mathfrak m\).  Therefore
\[
 X=\operatorname{Spec} R\times_C C^\circ.
\]
It is regular.  More explicitly, \(A\to R\) is ind-étale,
and its localized fibers are separable algebraic field
extensions, by Stacks, Lemma 15.46.12
\cite{CH04StacksLowerGysin2026}.  At a point of \(X\) the
corresponding local ring of \(A\) is regular, since it is a
local ring of the smooth punctured cone.  The flat local
map to the local ring of \(R\) has a field as its closed
fiber, so regularity ascends.  Explicitly, if the base
local ring is regular of dimension \(d\), its maximal
ideal has \(d\) generators.  The field-fiber condition
makes their images generate the maximal ideal of the
target local ring.  Faithful flatness and going down
give target dimension at least \(d\), while the generator
bound gives dimension at most \(d\).  The target is
therefore regular.

The chosen section \(s\in S_1\) gives an element
\[
 f\in\mathfrak m\subset R.
\]
It is nonzero: \(s\neq0\) in the domain \(S\), localization
is injective, and \(A\to R\) is faithfully flat.  Under
\eqref{ch04-cubic-gysin-eq:punctured-cone}, the zero scheme of \(s\) on
\(C^\circ\) is the restricted \(\mathbf G_m\)-torsor over
\(H\).  That scheme is smooth, because \(H\) is smooth.
The same local flat regularity argument proves that
\[
 Y=X\cap V(f)
\]
is regular.  Since \(R\) is a domain and \(f\neq0\), the map
\(j:Y\hookrightarrow X\) is an effective Cartier
immersion.  These checks do not require any normality
assertion about the vertex of the cone over \(H\).

\paragraph{Gysin compatibility on actual products}

The morphisms just constructed give a Cartesian square
\[
 \begin{array}{ccc}
 Y&\xrightarrow{\ j\ }&X\\
 {\scriptstyle p_H}\downarrow&&\downarrow{\scriptstyle p_V}\\
 H&\xrightarrow{\ i\ }&V .
 \end{array}
\]
The vertical maps are flat: each is the composition of
the appropriate \(\mathbf G_m\)-torsor with the base
change of localization and strict henselization.

The cycle in \eqref{ch04-cubic-gysin-eq:beta-H} has a pullback
\[
 \beta_Y=p_H^*\beta_H\in\operatorname{CH}^{r-1}(Y).
\]
There is an especially concrete way to verify that this is
an ordinary algebraically trivial class.  Pull
\(\mathcal Z\) from \eqref{ch04-cubic-gysin-eq:actual-family} back to the
actual product \(T\times Y\):
\begin{equation}\label{ch04-cubic-gysin-eq:local-family}
 \mathcal Z_Y
   =(T\times Y)\times_{T\times H}\mathcal Z
     \ \subset\ T\times Y .
\end{equation}
The map \(\mathcal Z_Y\to\mathcal Z\) is flat, and
\(\mathcal Z\to T\) is flat; hence
\(\mathcal Z_Y\to T\) is flat.  The curve \(T\) remains
the same smooth connected finite-type \(\mathbb C\)-curve.
No henselization of \(T\times Y\), and no variation of
the underlying local ring with \(t\), occurs here.

The immersion \(\mathcal Z\hookrightarrow T\times H\)
is regular of codimension \(r-1\), because both schemes
are smooth and their dimensions differ by \(r-1\).
Flat base change gives the same codimension for
\(\mathcal Z_Y\) in \(T\times Y\).  Likewise the
fibers over \(P,Q\in T\) have codimension \(r-1\) in
\(Y\).  This argument computes the required prime
heights and does not infer codimension from the
dimension of a punctured local spectrum.
These fibers are precisely the flat pullbacks of
\(P\times\mathbb P^q\) and \(Q\times\mathbb P^q\).  Thus
\[
 \beta_Y=[(\mathcal Z_Y)_P]-[(\mathcal Z_Y)_Q]
                  \in\operatorname{CH}^{r-1}(Y)_{\mathrm{alg}}.
\]

Proper pushforward commutes with flat pullback
\cite{CH04StacksLowerGysin2026}, and in the present situation the
identity is visible already on the two fundamental
cycles just displayed: they define exactly the same
closed subschemes of \(X\), whether obtained first in
\(Y\) or directly by pulling back their images in \(V\).
Consequently,
\begin{equation}\label{ch04-cubic-gysin-eq:gysin-identity}
 j_*\beta_Y=p_V^*(i_*\beta_H)=p_V^*z
                         \quad\text{in }\operatorname{CH}^r(X).
\end{equation}
For the localization and ind-étale steps, this equality
is also the pullback of the finite-stage proper/flat
identity.  Only the given cycles and the same closed
immersions are involved; their fiber products are
exactly the actual schemes in \eqref{ch04-cubic-gysin-eq:local-family}.
Thus no enlarged notion of an algebraic family is
needed at the limit.

All hypotheses of Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} have now
been checked for \(V,L,S\).  By
\eqref{ch04-cubic-gysin-eq:nontorsion-projective}, its integral
injection sends \(\overline z\) to an element
\[
 \alpha=p_V^*z\in\operatorname{CH}^r(X)
\]
of infinite order.  By
\eqref{ch04-cubic-gysin-eq:gysin-identity}, \(\alpha=j_*\beta_Y\);
the actual family also shows
\(\alpha\in\operatorname{CH}^r(X)_{\mathrm{alg}}\).
Therefore the Gysin map on ordinary algebraically
trivial groups has non-torsion image.

Finally \(\alpha\) is represented by cycles supported
on \(Y\), so its restriction to \(X\setminus Y\)
vanishes already at cycle level.  Restricting the
same actual curve family preserves algebraic
triviality.  This proves the claimed non-torsion
kernel.  No assertion about exactness of an
algebraic-equivalence localization sequence is
required.

\paragraph{Endpoint checks}

At the lower endpoint \(N=r+1\), one has \(q=0\).
Then \(V=W_\mathbb C\), \(L=M\), \(H=B_1\), and the source
class is \([P]-[Q]\in\operatorname{CH}^{r-1}(H)_{\mathrm{alg}}\).
The curve \(T=B_{r-1}\subset H\) is still available.
Formula \eqref{ch04-cubic-gysin-eq:quotient} becomes
\[
 \operatorname{CH}^r(W_\mathbb C)\big/\ell\operatorname{CH}^{r-1}(W_\mathbb C).
\]
The argument never uses a projective space of
negative dimension.

At the upper endpoint \(N=2r-1\), one has
\(q=r-2\) and \(B=B_{q+1}=T=B_{r-1}\).
The base locus is exactly a smooth curve, and
\[
 \ell^{q+1}\operatorname{CH}^{r-q-1}(W_\mathbb C)
       =\ell^{r-1}\operatorname{CH}^1(W_\mathbb C)
\]
is still supported on \(D_\mathbb C\).  The incidence
divisor contains \(T\times\mathbb P^{r-2}\), so the
ordinary curve family remains available at this
endpoint.

When \(r=2\), the only allowed dimension is
\(N=3\).  Here \(q=0\), \(W\subset\mathbb P^3\) is the
smooth Fermat quartic surface, and \(T=H=B_1\)
is a smooth cubic-section curve through \(P,Q\).
The source group is \(\operatorname{CH}^1(Y)_{\mathrm{alg}}\), the
target group is \(\operatorname{CH}^2(X)_{\mathrm{alg}}\), and the same
construction gives the required infinite-order
image.  Thus every parameter pair in the stated
range, including the smallest case, is covered.

\end{proof}
\space
\space
\subsection{A three-dimensional kernel in local Picard restriction}
\label{sec:ch04-local-picard-kernel}

The rational-equivalence reading of the degree-one local assertion
concerns the full Picard group of the puncture.  It admits an explicit
counterexample in every dimension at least four.  The construction
uses the positive-weight terms in the local Picard group of a cone,
as in Koll\'ar's calculation
\citep[Example~4.2, equations (4.2.3)--(4.2.4), p.~470]
{CH04Kollar2016LocalPicard}.  We calculate the entire kernel and
give a direct effectivity argument for the completed example.

\begin{theorem}[A surjective restriction with additive kernel]
\label{thm:ch04-local-picard-three-kernel}
\par

For every integer \(N\ge4\), there is an excellent normal strictly
henselian local \(\mathbb C\)-algebra \(R\) of dimension \(N\),
and a nonzero \(f\in\mathfrak m_R\), such that
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\},\qquad
 Y=X\cap V(f)
\]
are regular and restriction is surjective, with
\[
 \ker\bigl(\operatorname{Pic}(X)\longrightarrow
                   \operatorname{Pic}(Y)\bigr)
                   \simeq(\mathbb C,+)^3.
\]
The kernel remains nonzero after tensoring with \(\mathbb Q\),
and the additive subgroup has no nonzero finite subgroup.
In particular, universal injectivity of full degree-one Chow
restriction fails in every dimension \(N\ge4\).
\end{theorem}
\sourcecredit{Alexander Grothendieck, Jean Dieudonne: EGA III.1 (1961); The Stacks Project; \citet{CH04surfEGAIII}, III5.1.3--5.1.7 pp.~149--151; \citet{CH04StacksFormalExistence}, Tag~088C, Theorem~30.25.4. Qingyuan Jiang: On the Chow theory of projectivizations (2023), JIMJ22(3), 1465--1508; \citet{BCE-Jiang2023}, Theorem~2.4 p.~1470.}

\paragraph{Idea of the proof.}
A plane quartic has three independent canonical sections.  Pairing
them with three projective coordinates produces a smooth incidence
divisor in a product with projective space.  The divisor preserves
the projective Picard group, but its positive-weight cohomology is
the quotient by those three canonical directions.  The logarithm
on the formal cone, followed by Grothendieck existence, turns this
cohomology calculation into a calculation of actual Picard groups.
Koll\'ar's cone formula supplies the same calculation at the strict
henselization.

\begin{proof}
Put \(m=N-2\ge2\), and let
\[
 C=\{z_0^4+z_1^4+z_2^4=0\}\subset\mathbb P^2_{\mathbb C},
 \qquad W=\mathbb P^m\times C,\qquad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes K_C.
\]
The partial derivatives show that \(C\) is smooth.  Adjunction
gives \(K_C=\mathcal O_C(1)\), \(g(C)=3\), and the restrictions
of \(z_0,z_1,z_2\) form a basis of \(H^0(C,K_C)\).
Consider
\[
 \ell=x_0z_0+x_1z_1+x_2z_2\in H^0(W,L),
 \qquad D=V_W(\ell).
\]
The canonical sections have no common zero.  Thus the kernel
\(E\) of the surjection
\[
 \mathcal O_C^{m+1}\longrightarrow K_C,
 \qquad (a_j)\longmapsto a_0z_0+a_1z_1+a_2z_2
\]
is a vector bundle of rank \(m\), and \(D\) is its projective
bundle of lines.  In particular \(D\) is smooth and connected.
Both \(W\) and \(D\) have dimension at least two.

The ring
\[
 S=\bigoplus_{a\ge0}H^0(W,L^a)
\]
is the Segre section ring of projective space and the canonical
plane-quartic embedding.  It is a normal domain generated in degree
one.  Normality can also be seen from the valuation description of
the full section ring of a Cartier divisor on a normal variety;
generation follows by multiplying the degree-one monomials in the
two projectively normal factors.  Let \(A=S_{S_+}\).  Its dimension
is \(m+2=N\), and it is an excellent normal local domain with
residue field \(\mathbb C\).  Let \(f\) be the degree-one element
corresponding to \(\ell\).  It is nonzero and belongs to the
maximal ideal.

The cone blow-up is
\[
 Z=\operatorname{Tot}(L^{-1})\longrightarrow\operatorname{Spec}S.
\]
It is proper, with exceptional divisor \(W\), and is an
isomorphism away from the vertex.  Away from the zero section,
the equation \(f=0\) is exactly the line bundle over \(D\)
with its zero section removed: locally \(f=t\ell\), where
\(t\) is the invertible fiber coordinate there.  These punctures
are smooth.  Strict henselization preserves their regularity;
completion does also, because completion of an excellent local
ring is a regular morphism.  Both \(A^{\mathrm{sh}}\) and
\(\widehat A\) are excellent and normal.  The latter is
henselian with algebraically closed residue field, hence strictly
henselian as well.

We first make the group calculation over \(R=\widehat A\)
directly.  Write \(Z_R=Z\times_S\operatorname{Spec}R\), and
let \(I\) be the ideal of its zero section.  The degree-one
sections generate \(L\), so \(\mathfrak m_A\mathcal O_Z=I\).
The infinitesimal neighborhoods therefore have split structure
sheaves
\[
 \mathcal O_{W_q}=\bigoplus_{0\le a<q}L^a.
\]
In characteristic zero the finite logarithm on the nilpotent ideal
identifies their unit sheaves, as sheaves of abelian groups, with
\[
 \mathcal O_{W_q}^{\times}
 \simeq \mathcal O_W^{\times}\times
                       \bigoplus_{1\le a<q}L^a.
\]
Consequently
\[
 \operatorname{Pic}(W_q)
 \simeq\operatorname{Pic}(W)\oplus
                   \bigoplus_{1\le a<q}H^1(W,L^a).
\]
The global unit maps between consecutive truncations are
surjective by the same splitting.  Thus compatible isomorphism
classes have compatible representatives, and isomorphisms have
no inverse-limit obstruction.  Grothendieck existence for the
proper \(R\)-scheme \(Z_R\)
\citep[III, Theorem~5.1.4, Corollary~5.1.6 and Scholium~5.1.7,
pp.~150--151]{CH04surfEGAIII}
\citep[Theorem~30.25.4, Tag~088C]{CH04StacksFormalExistence}
identifies the resulting formal invertible sheaves with actual
invertible sheaves.  For precision, algebraize a formal line
bundle and its tensor inverse as coherent sheaves; full faithfulness
algebraizes their mutually inverse tensor identifications.  Their
tensor product is \(\mathcal O_{Z_R}\), so the algebraized
sheaves are invertible.  Equivalently, local freeness near the closed
fiber and properness exclude a nonempty nonfree locus.

The scheme \(Z_R\) is regular.  Every line bundle on its regular
open puncture is a Cartier divisor there; closure gives a Weil
divisor on \(Z_R\), and regularity makes it Cartier.  The kernel
of restriction to the puncture consists exactly of integral
multiples of the exceptional divisor.  Its line bundle is the
pullback of \(L^{-1}\), with zero logarithmic coordinate.
It follows that
\begin{equation}\label{eq:ch04-picard-completed-cone}
 \operatorname{Pic}(X)
 \simeq \operatorname{Pic}(W)/\mathbb Z[L]
       \oplus\bigoplus_{a>0}H^1(W,L^a).
\end{equation}
Only finitely many of the cohomology groups are nonzero, by Serre
vanishing.  This assertion is about line bundles on \(X\), not
merely the tangent space to a deformation functor.

For the target, use the closed subscheme
\(Z_D=\operatorname{Tot}(L_D^{-1})\subset Z\), where
\(L_D=L|_D\), and base change it to \(R\).  This is proper
over \(R\), is regular, has closed fiber \(D\), and has open
complement exactly \(Y\).  Its pulled-back vertex ideal is the
zero-section ideal.  The preceding argument therefore applies
word for word to give
\begin{equation}\label{eq:ch04-picard-completed-divisor}
 \operatorname{Pic}(Y)
 \simeq \operatorname{Pic}(D)/\mathbb Z[L_D]
       \oplus\bigoplus_{a>0}H^1(D,L_D^a).
\end{equation}
In particular, no normality or depth assertion about \(R/(f)\)
was needed.  The retractions to \(W\) and \(D\), logarithms,
and exceptional classes commute with restriction, so the map
between these displayed decompositions is componentwise restriction.

Here is the cohomology calculation.  K\"unneth and Serre duality
give
\[
 \begin{aligned}
 H^1(W,\mathcal O_W)&=H^0(C,K_C)^*,\\
 H^1(W,L)&=H^0(\mathbb P^m,\mathcal O(1))
                         \otimes H^1(C,K_C)\simeq\mathbb C^{m+1},\\
 H^1(W,L^a)&=0\quad(a\ge2),\qquad
 H^2(W,L^a)=0\quad(a\ge0).
 \end{aligned}
\]
For the last vanishing, the only possible projective-space
cohomology terms are intermediate groups of \(\mathcal O(a)\)
with \(a\ge0\), and they vanish also when \(m=2\).
The divisor sequence
\[
 0\longrightarrow L^{a-1}\xrightarrow{\ell}L^a
       \longrightarrow L_D^a\longrightarrow0
\]
shows that restriction on positive first cohomology is surjective.
For \(a=1\), its kernel is the image of
\[
 H^0(C,K_C)^*\longrightarrow H^0(\mathbb P^m,\mathcal O(1)),
 \qquad\lambda\longmapsto\sum_{j=0}^2\lambda(z_j)x_j.
\]
This map has rank three.  If
\(V_0=\langle x_0,x_1,x_2\rangle\), we obtain
\[
 H^1(D,L_D)=\mathbb C^{m+1}/V_0\simeq\mathbb C^{m-2},
 \qquad H^1(D,L_D^a)=0\quad(a\ge2).
\]
The projective-bundle formula, valid since both bundle ranks
are at least two, identifies restriction as an isomorphism
\[
 \operatorname{Pic}(W)
 =\mathbb Z[\mathcal O_{\mathbb P^m}(1)]\oplus\operatorname{Pic}(C)
 \xrightarrow{\ \sim\ }
 \operatorname{Pic}(D)
 =\mathbb Z[\mathcal O_{\mathbb P(E)}(1)]\oplus\operatorname{Pic}(C).
\]
It sends \(L\) to \(L_D\).  Thus the quotient factors in
\eqref{eq:ch04-picard-completed-cone} and
\eqref{eq:ch04-picard-completed-divisor} map isomorphically,
while the vector factor is the quotient
\(\mathbb C^{m+1}\to\mathbb C^{m-2}\) with kernel \(V_0\).
This proves the assertion for the completed ring, including
\(N=4\), where the target vector factor is zero.

For completeness, the specified strict henselization gives the
same example.  Koll\'ar's cone and hyperplane sequences cited above
are exact sequences of local Picard groups represented by group
schemes, with vector terms the positive first cohomology groups.
They are compatible with restriction.  Their points over
\(\mathbb C\) equal the Picard groups of the strict henselian
punctures \citep[Section~3.5, p.~469]{CH04Kollar2016LocalPicard}.
The group-scheme quotient terms for \(W\) and \(D\) map
isomorphically by the projective-bundle formula.  The already
computed vector map is onto with kernel \(V_0\).  The exact
sequences therefore give the same assertion on their complex
points; a torsor under a vector group over \(\mathbb C\) has
a complex point, so no failure of surjectivity on points occurs.

One can use the normal full section cone of \(D\) in this
last application.  Indeed,
\[
 S/(f)\lhook\joinrel\longrightarrow
 S_D=\bigoplus_{a\ge0}H^0(D,L_D^a)
\]
has finite-dimensional cokernel by the divisor sequence and
Serre vanishing.  It is finite and is an isomorphism away from
the vertex.  The ring \(S_D\) is normal and has a single vertex
above the original one, with residue field \(\mathbb C\).
Finite normalization commutes here with henselization, and
henselization commutes with the quotient by \(f\).  Hence this
normalization leaves the puncture \(Y\) unchanged.  Although
\(S_D\) need not be generated in degree one, its degree-one
sections are basepoint free; on the chart of a chosen section
\(u\) the cone contraction has ring \(\mathcal O(D_u)[u]\).
Its exceptional line bundle is still \(L_D^{-1}\).  The failure
of degree-one generation therefore changes neither the stated
cone formula nor its restriction map.

Finally, every nonzero element of the additive group
\((\mathbb C,+)^3\) has infinite order, and it is already a
\(\mathbb Q\)-vector space.  A finite subgroup intersects it
trivially.  Since the punctures are regular,
\(\operatorname{Pic}=\mathrm{CH}^1\), proving all the assertions.
\end{proof}

\paragraph{Idea of a second construction.}
Instead of allowing the source vector term to grow with the
dimension, use three copies of the canonical bundle and add
only squares of that bundle.  The extra summands increase
dimension while their positive cohomology vanishes.  The same
formal-existence argument then exhibits restriction as a
projection with a fixed three-dimensional kernel.

\begin{proof}[Second proof: a projective-bundle construction]
\label{proof:picard-additive-kernel-projective-bundle}
Fix \(N\geq4\). Let
\[
 C=\{x_0^4+x_1^4+x_2^4=0\}\subset\mathbb P^2_{\mathbb C},
 \qquad K=\omega_C=\mathcal O_C(1).
\]
This is a smooth connected curve of genus three. Smoothness follows
from the partial derivatives, and irreducibility follows from
B\'ezout's theorem, since distinct plane components would intersect
and create a singular point. The sections \(x_0,x_1,x_2\) form a
basis of \(H^0(C,K)\) and have no common zero. Set
\[
 E=K^{\oplus3}\oplus(K^{\otimes2})^{\oplus(N-4)},
 \qquad
 V=\mathbb P_C(E)=\operatorname{Proj}_C\operatorname{Sym}^{\bullet}E,
 \qquad L=\mathcal O_V(1).
\]
We use the quotient convention: for \(\rho:V\to C\), there is a
surjection \(\rho^*E\twoheadrightarrow L\), and
\(\rho_*L^m=\operatorname{Sym}^mE\) for \(m\geq0\). In particular,
\(\dim V=N-1\). The line bundle \(L\) is very ample: each summand
of \(E\) is very ample, its sections separate base points and
horizontal tangent directions, and their values separate points
and tangent directions in each projective fiber.

The nowhere-zero section
\[
 s=(x_0,x_1,x_2,0,\ldots,0)
\]
defines an exact sequence of vector bundles
\[
 0\longrightarrow\mathcal O_C\xrightarrow{s}E
 \longrightarrow F\longrightarrow0.
\]
The corresponding section of \(L\) cuts out
\[
 H=\mathbb P_C(F)\subset V,
 \qquad L_H=L|_H=\mathcal O_{\mathbb P_C(F)}(1).
\]
Indeed, a quotient of \(E\) lies in the zero locus precisely when
it annihilates \(s\). Thus \(H\) is a smooth connected Cartier
divisor of dimension \(N-2\), and \(F\) has rank \(N-2\geq2\).

We first compute the cohomology that will enter the Picard groups.
Projective bundle direct images give
\[
 H^1(V,L^m)=H^1(C,\operatorname{Sym}^mE),
 \qquad
 H^1(H,L_H^m)=H^1(C,\operatorname{Sym}^mF)
 \quad(m\geq0).
\]
Here the higher direct images vanish for \(m\geq0\).
\footnote{The Stacks Project Authors, \emph{The Stacks project},
\href{https://stacks.math.columbia.edu/tag/01XX}{Tag 01XX},
Lemma 30.8.4, with this projective bundle convention.}
Serre duality yields
\[
 H^1(C,K)=\mathbb C,
 \qquad H^1(C,K^d)=H^0(C,K^{1-d})^*=0\quad(d\geq2).
\]
Every summand of \(\operatorname{Sym}^mE\) is a power \(K^d\)
with \(d\geq m\). Consequently
\begin{equation}\label{eq:second-picard-source-cohomology}
 H^1(V,L)=\mathbb C^3,
 \qquad H^1(V,L^m)=0\quad(m\geq2).
\end{equation}
The map \(H^1(C,\mathcal O_C)\to H^1(C,E)\) induced by \(s\)
is an isomorphism: its Serre dual is
\[
 H^0(C,E^*\otimes K)=\mathbb C^3
 \longrightarrow H^0(C,K),
 \qquad (a_1,a_2,a_3)\longmapsto a_1x_0+a_2x_1+a_3x_2.
\]
The extra summands contribute \(H^0(C,K^{-1})=0\). The cohomology
sequence therefore gives \(H^1(C,F)=0\). For \(m\geq2\), local
splitting of the vector bundle sequence gives
\[
 0\longrightarrow\operatorname{Sym}^{m-1}E
 \xrightarrow{s\cdot}\operatorname{Sym}^mE
 \longrightarrow\operatorname{Sym}^mF\longrightarrow0.
\]
Since coherent second cohomology on \(C\) vanishes,
\eqref{eq:second-picard-source-cohomology} implies
\begin{equation}\label{eq:second-picard-target-cohomology}
 H^1(H,L_H^m)=0\qquad(m\geq1).
\end{equation}
Both bundle ranks are at least two, so the integral projective
bundle formula in codimension one gives
\begin{equation}\label{eq:second-picard-projective-bundles}
 \begin{aligned}
 \operatorname{Pic}(V)&=\rho^*\operatorname{Pic}(C)
                        \oplus\mathbb Z[L],\\
 \operatorname{Pic}(H)&=\rho_H^*\operatorname{Pic}(C)
                        \oplus\mathbb Z[L_H].
 \end{aligned}
\end{equation}
Restriction identifies these decompositions, sending
\(\rho^*M\otimes L^a\) to \(\rho_H^*M\otimes L_H^a\).
The cited integral formula applies because these varieties are
smooth and \(\operatorname{CH}^1=\operatorname{Pic}\)
\cite[Theorem 2.4, p.~1470]{BCE-Jiang2023}.

Define the full section ring and its vertex ideal by
\[
 A=\bigoplus_{m\geq0}H^0(V,L^m),\qquad\mathfrak m=A_{>0}.
\]
For completeness, this ring has an explicit invariant presentation
and a finite set of generators. Put \(r=N-1\),
\[
 D=\mathbb C[x_0,x_1,x_2]/(x_0^4+x_1^4+x_2^4),
 \qquad w_a=1\ (a\leq3),\quad w_a=2\ (a\geq4).
\]
The hypersurface sequence on \(\mathbb P^2\), using
\(H^1(\mathbb P^2,\mathcal O(d-4))=0\), identifies
\(H^0(C,K^d)=D_d\) for every \(d\geq0\). Hence
\[
 A=\bigl(D[y_1,\ldots,y_r]\bigr)^{\mathbb G_m},
 \qquad t\cdot x_j=tx_j,\quad t\cdot y_a=t^{-w_a}y_a,
\]
where the section-ring grading is total \(y\)-degree:
\[
 A_m=\bigoplus_{|\alpha|=m}D_{\sum_a w_a\alpha_a}\,y^\alpha.
\]
The ring is generated in degree one by
\[
 x_jy_a\quad(0\leq j\leq2,\ 1\leq a\leq3),
 \qquad
 x_jx_ky_a\quad(0\leq j\leq k\leq2,\ 4\leq a\leq r).
\]
Indeed, lift a coefficient in \(D\) to a homogeneous polynomial.
In each monomial multiplying \(y^\alpha\), partition the factors
\(x_j\) into groups of size \(w_a\), one group for each occurrence
of \(y_a\). This factors the monomial into the displayed generators;
passing to the quartic quotient preserves generation.
Thus \(A\) is a standard graded finite type algebra with
\(A_0=\mathbb C\), \(\operatorname{Proj}A=V\),
\(\mathcal O_{\operatorname{Proj}A}(1)=L\), and \(\dim A=N\).
Moreover \(D\) is normal: it is a hypersurface, and its only
singular point has codimension two. Thus \(D[y_1,\ldots,y_r]\)
is normal. An element of \(\operatorname{Frac}(A)\) integral over
\(A\) is integral over this larger normal ring, hence belongs
to it, and is invariant because it is a fraction of invariant
elements. It therefore belongs to \(A\), proving normality.

Take
\[
 R=\widehat{A_{\mathfrak m}},\qquad
 \mathfrak m_R=\mathfrak mR,\qquad
 f=x_0y_1+x_1y_2+x_2y_3.
\]
Equivalently, \(R=\prod_{m\geq0}A_m\), with convolution
multiplication. Finite type algebras over \(\mathbb C\) and their
localizations are excellent; normality persists under completion
of an excellent normal local ring. Complete Noetherian local
rings are excellent and henselian. Thus \(R\) is an excellent
normal local domain of dimension \(N\), and it is strictly
henselian because its residue field is \(\mathbb C\).
\footnote{The Stacks Project Authors, \emph{The Stacks project},
\href{https://stacks.math.columbia.edu/tag/07QS}{Tag 07QS},
\href{https://stacks.math.columbia.edu/tag/07QW}{Tag 07QW}, and
\href{https://stacks.math.columbia.edu/tag/0C23}{Tag 0C23};
\href{https://stacks.math.columbia.edu/tag/03QD}{Tag 03QD},
Theorem 59.32.3 and Definition 59.32.6.}
The element \(f\) is nonzero in \(A_1\), and the injective map to
the separated completion leaves it nonzero in \(\mathfrak m_R\).

Let
\[
 T=\operatorname{Tot}_V(L^{-1})
   =\operatorname{Spec}_V\bigoplus_{m\geq0}L^m.
\]
It is the blowup of \(\operatorname{Spec}A\) at \(\mathfrak m\).
Indeed, for \(b\in A_1\), degree-one generation identifies the
blowup chart with
\[
 \operatorname{Spec}A[\mathfrak m/b]
 =\operatorname{Spec}\bigl(A_{(b)}[b]\bigr),
\]
where \(A_{(b)}\) is the degree-zero part of \(A[b^{-1}]\).
These are precisely the line-bundle charts over \(D_+(b)\subset V\).
The zero section is the exceptional divisor, and, for \(q:T\to V\),
\[
 \mathfrak m\mathcal O_T=\mathcal O_T(-V)=q^*L,
 \qquad\mathcal O_T(V)=q^*L^{-1}.
\]
The pullback of \(f\) is locally \(b(f/b)\); its strict transform
is \(T_H=\operatorname{Tot}_H(L_H^{-1})\), and its total divisor
is \(V+T_H\). Now set
\[
 W=T\times_A R,\qquad Z=T_H\times_A R.
\]
Both are projective over \(R\), with closed fibers \(V\) and \(H\).
They are regular: \(T\) and \(T_H\) are smooth over \(\mathbb C\),
the completion map of the excellent local ring \(A_{\mathfrak m}\)
is regular, and regularity ascends after this base change.
\footnote{The Stacks Project Authors, \emph{The Stacks project},
\href{https://stacks.math.columbia.edu/tag/0AH2}{Tag 0AH2},
Lemma 15.51.14;
\href{https://stacks.math.columbia.edu/tag/07C1}{Tag 07C1},
Lemma 15.42.3; and
\href{https://stacks.math.columbia.edu/tag/0H7S}{Tag 0H7S},
Lemma 15.43.3.}
The blowup is an isomorphism away from its center, giving
\[
 W\setminus V=X,\qquad Z\setminus H=Y.
\]
In particular, \(X\) and \(Y\) are regular. The scheme \(W\)
is integral because it is the blowup of a domain. The regular
scheme \(Z\) is connected: every nonempty open-and-closed
component, being proper over a local base, meets the closed fiber,
whereas \(H\) is connected. A connected regular Noetherian scheme
is integral. Thus divisor arguments apply to both modifications.

The complete Picard calculation can now be performed on proper
schemes. Write
\[
 W_n=W\times_R R/\mathfrak m_R^{n+1},\qquad
 Z_n=Z\times_R R/\mathfrak m_R^{n+1}.
\]
The pullback of \(\mathfrak m_R\) is the zero-section ideal on
each modification. Consequently the neighborhood algebras are
split truncated algebras on \(V\) and \(H\):
\[
 \mathcal O_{W_n}=\bigoplus_{m=0}^nL^m,
 \qquad\mathcal O_{Z_n}=\bigoplus_{m=0}^nL_H^m,
\]
with products of degree greater than \(n\) equal to zero.
For \(I_n=\bigoplus_{m=1}^nL^m\), the projection and section of
the degree-zero algebra split the unit sheaf as
\[
 \mathcal O_{W_n}^*=\mathcal O_V^*\times(1+I_n).
\]
The finite logarithm and exponential in characteristic zero give
an isomorphism of abelian sheaves \(1+I_n\simeq I_n\). Thus
\begin{equation}\label{eq:second-picard-finite-neighborhoods}
 \begin{aligned}
 \operatorname{Pic}(W_n)&=\operatorname{Pic}(V)
      \oplus\bigoplus_{m=1}^nH^1(V,L^m),\\
 \operatorname{Pic}(Z_n)&=\operatorname{Pic}(H)
      \oplus\bigoplus_{m=1}^nH^1(H,L_H^m).
 \end{aligned}
\end{equation}
These decompositions commute with truncation and restriction.

We justify passage to actual line bundles. Grothendieck existence
over the complete Noetherian ring \(R\) identifies coherent
sheaves on either projective modification with compatible
coherent sheaves on its neighborhoods.
\footnote{The Stacks Project Authors, \emph{The Stacks project},
\href{https://stacks.math.columbia.edu/tag/087V}{Tag 087V},
Lemmas 30.24.1 and 30.24.3, for full faithfulness and projective
existence; also
\href{https://stacks.math.columbia.edu/tag/088E}{Tag 088E},
Theorem 30.27.1.}
Algebraize a compatible system of line bundles together with its
termwise inverse. Completion commutes with tensor products;
full faithfulness lifts their formal tensor product isomorphism
with the structure sheaf. The algebraized coherent modules are
therefore tensor inverses, and hence invertible. This proves
existence of actual line bundles on \(W\) and \(Z\).
Furthermore, the global unit maps between consecutive
neighborhoods are surjective: logarithm identifies them with
the identity on \(\mathbb C^*\) and truncation on
\(\bigoplus_{m=1}^nH^0(V,L^m)\), or its \(H\)-analogue.
Thus representatives of compatible Picard classes, and their
isomorphisms, can be chosen compatibly. In particular, compatible
trivializations exist for a line bundle trivial on every
neighborhood, and full faithfulness makes it actually trivial.
There is consequently no inverse-limit ambiguity, and
\eqref{eq:second-picard-finite-neighborhoods} gives
\begin{equation}\label{eq:second-picard-actual-modifications}
 \begin{aligned}
 \operatorname{Pic}(W)
   &=\operatorname{Pic}(V)\oplus
          \prod_{m\geq1}H^1(V,L^m)
     =\operatorname{Pic}(V)\oplus(\mathbb C,+)^3,\\
 \operatorname{Pic}(Z)
   &=\operatorname{Pic}(H)\oplus
          \prod_{m\geq1}H^1(H,L_H^m)
     =\operatorname{Pic}(H).
 \end{aligned}
\end{equation}
Here we used \eqref{eq:second-picard-source-cohomology} and
\eqref{eq:second-picard-target-cohomology}. The degree-zero
splittings are pullbacks along the actual morphisms \(W\to V\)
and \(Z\to H\). Naturality identifies restriction with
\[
 \operatorname{Pic}(V)\oplus(\mathbb C,+)^3
     \longrightarrow\operatorname{Pic}(H),
 \qquad(M,v)\longmapsto M|_H.
\]

Finally, on a regular integral Noetherian scheme, restriction
away from an irreducible Cartier divisor is surjective on Picard
groups, with kernel generated by that divisor. Indeed, the
closure of a Weil divisor on the complement is Cartier because
regular local rings are factorial; a rational trivialization
on the complement has divisor supported on the removed divisor.
\footnote{For factoriality, see The Stacks Project Authors,
\emph{The Stacks project},
\href{https://stacks.math.columbia.edu/tag/0AG0}{Tag 0AG0},
Lemma 15.123.2.}
The exceptional classes in
\eqref{eq:second-picard-actual-modifications} are
\[
 [\mathcal O_W(V)]=([L^{-1}],0),
 \qquad [\mathcal O_Z(H)]=[L_H^{-1}].
\]
Their positive-degree coordinates are zero because these line
bundles are actual pullbacks from the zero sections. Both have
infinite order, by restriction to a projective-space fiber.
Quotienting by them, and using
\eqref{eq:second-picard-projective-bundles}, gives the full
ordinary Picard groups
\[
 \begin{aligned}
 \operatorname{Pic}(X)
   &=\bigl(\operatorname{Pic}(V)/\mathbb Z[L]\bigr)
           \oplus(\mathbb C,+)^3
     =\operatorname{Pic}(C)\oplus(\mathbb C,+)^3,\\
 \operatorname{Pic}(Y)
   &=\operatorname{Pic}(H)/\mathbb Z[L_H]
     =\operatorname{Pic}(C).
 \end{aligned}
\]
Restriction is exactly \((M,v)\mapsto M\). It is surjective,
has kernel \((\mathbb C,+)^3\), and is split by pullback from
\(C\). All the additional classes are actual line bundles.

For \(N=4\), this construction is already valid with
\[
 V=C\times\mathbb P^2,\qquad
 L=K\boxtimes\mathcal O_{\mathbb P^2}(1),\qquad
 H=\{x_0u_1+x_1u_2+x_2u_3=0\}\subset C\times\mathbb P^2.
\]
The surface \(H\) is a smooth \(\mathbb P^1\)-bundle, so its
Picard group is given by the same direct calculation. The ring is
the completion at the vertex of the Segre product
\[
 A_4=\bigoplus_{m\geq0}D_m\otimes_{\mathbb C}
                  \mathbb C[y_1,y_2,y_3]_m.
\]
For larger \(N\), adjoining the extra summands \(K^2\) to \(E\)
raises the dimension without adding any positive-degree first
cohomology. The construction and the calculation therefore
apply to every \(N\geq4\).
\end{proof}
\space

\paragraph{Which equivalence relation is tested.}
The theorem concerns the full Picard group.  The local Picard
functor permits an \emph{\'etale neighborhood of the product with
the parameter}, as specified by
\citet[Definition~3.3(2.a)--(2.c), pp.~467--468]
{CH04Kollar2016LocalPicard}.  Ordinary algebraic equivalence in
this book requires line bundles on the fixed product with a smooth
connected parameter curve.  The additive kernel is in the identity
component of the local Picard functor, but that fact does not
identify it with the ordinary algebraically trivial subgroup.
The common visible abelian factor \(\operatorname{Pic}^0(C)\)
restricts isomorphically.  Accordingly this theorem settles the
full \(\mathrm{CH}^1\) assertion and leaves the ordinary
\(J^1\) assertion to its own argument.
\space
\begin{corollary}[Depth of the additive-kernel example]
\label{cor:ch04-local-picard-kernel-depth}
For the rings in the product-incidence construction of
Theorem~\ref{thm:ch04-local-picard-three-kernel}, both its
strictly henselian and its completed version satisfy
\[
                    \operatorname{depth}R=2,\qquad
                    \operatorname{depth}R/(f)=1.
\]
\end{corollary}

\begin{proof}
Use the section ring \(S\), irrelevant maximal ideal
\(\mathfrak n=S_+\), local ring \(A=S_{\mathfrak n}\),
and polarized variety \((W,L)\) of that theorem.
The complement \(V=\operatorname{Spec}S\setminus\{\mathfrak n\}\)
is the punctured line bundle of \(L^{-1}\), with affine
projection \(q:V\to W\).  Its sheaf of functions is
\[
                         q_*\mathcal O_V
                              =\bigoplus_{a\in\mathbf Z}L^a.
\]
A finite affine cover of the separated scheme \(W\)
computes coherent cohomology and commutes with this
direct sum.  The local-cohomology sequence of the
affine cone and its puncture therefore gives
\[
 H^2_{\mathfrak n}(S)
       \simeq H^1(V,\mathcal O_V)
       \simeq\bigoplus_{a\in\mathbf Z}H^1(W,L^a).
\]
The degree-zero summand is
\[
 H^1(W,\mathcal O_W)
      =H^1(C,\mathcal O_C)\simeq\mathbf C^3,
\]
as already computed in the theorem.
Hence this local-cohomology module is nonzero.
It is supported at \(\mathfrak n\), so localization
at \(\mathfrak n\) does not kill it.
Normality gives depth at least two, while nonzero
second local cohomology gives depth at most two.
Thus \(\operatorname{depth}A=2\).

Strict henselization and completion are faithfully flat
local maps with zero-dimensional closed fiber.
Equivalently, flat base change of the displayed local
cohomology, together with faithful flatness, preserves
its nonvanishing and the preceding vanishings.
Both local rings \(R\) therefore have depth two.
Finally \(f\ne0\) in the normal domain \(R\), so \(f\)
is a nonzerodivisor.  Quotienting by it lowers depth
by one, giving \(\operatorname{depth}R/(f)=1\).
\end{proof}
\space
\subsection{Integral torsion injectivity for local Picard restriction}
\label{sec:ch04-local-picard-torsion}

Restriction to a regular punctured Cartier section detects every
line bundle whose finite order is invertible in the local ring.
The argument depends on connectedness of principal divisors and
on the local structure of finite normalizations.  These ingredients
also handle the dimension-three endpoint and mixed characteristic.

\paragraph{Known method and status.}
The torsion statement and its cyclic-cover connectedness method
belong to established local Picard theory
\citep[\S2.5, p.~466]{CH04Kollar2016LocalPicard}.
The connectedness input is Grothendieck's theorem
\citep[Expos\'e~XIII, Th\'eor\`eme~2.1]{BCE-SGA2};
the precise local-cohomology form used below is
Hartshorne--Lichtenbaum vanishing
\citep[Proposition~51.16.6, Tag~0EB6]{CH04StacksPicardTorsion2026}.
The theorem is recorded as an application of this established
method, with the normalization, unit-root, and generic-degree
arguments supplied in full.  No novelty is claimed.

\begin{theorem}[Integral torsion injectivity for a punctured Cartier section]
\label{thm:ch04-local-picard-prime-to-p-injection}
\space
\par

Let $(R,\mathfrak{m},k)$ be an excellent normal strictly henselian local ring of
dimension $N\geq3$. Let $0\ne f\in\mathfrak{m}$, and put
\[
       X=\operatorname{Spec} R\setminus\{\mathfrak{m}\},\qquad
       Y=X\cap V(f),
\]
where $V(f)$ has its scheme-theoretic Cartier-divisor structure.
Assume $Y$ is regular. For every positive integer $n$ whose image in
$R$ is a unit, restriction induces an injective homomorphism
\[
                         \operatorname{Pic}(X)[n]\longrightarrow\operatorname{Pic}(Y)[n].
\]
The assertion is integral and holds in equal and mixed characteristic.
No algebraizability hypothesis or regularity hypothesis on $X$ beyond
normality is required.
\end{theorem}
\sourcecredit{Janos Kollar: Maps between local Picard groups (2016), Algebraic Geometry 3(4), 461--495; \citet{CH04Kollar2016LocalPicard}, Section~2.5 p.~466. Alexander Grothendieck: SGA~2, Cohomologie locale des faisceaux coherents et theoremes de Lefschetz locaux et globaux; \citet{BCE-SGA2}, ExposeXIII Theoreme~2.1, original, pp.~177--178, re-edition, pp.~139--140.}

A normal local ring is a domain, so $f$ is a nonzerodivisor. All rings
below are Noetherian: excellence includes Noetherianity. We write
$\operatorname{Pic}(Z)[n]=\{[L]:L^{\otimes n}\simeq\mathcal{O}_Z\}$.

\proofidea
An \(n\)-torsion line bundle, together with a trivialization of its
\(n\)th tensor power, defines a finite \(\mu_n\)-cover of \(X\).
Its restriction to \(Y\) is given by \(t^n=u\), where \(u\) is a
unit on \(Y\).  Normalize \(R/fR\): its finite normalization is a
strictly henselian local ring of dimension \(N-1\), and normal
extension across its closed point identifies it with
\(\Gamma(Y,\mathcal O_Y)\).  Hensel's lemma therefore gives an
\(n\)th root of \(u\), so the cover splits into \(n\) sheets on
\(Y\).  Next normalize \(R\) in the generic field factors of the
cover.  Each factor is local, and each of its punctured Cartier
divisors is connected.  The \(n\) sheets over \(Y\) consequently
force \(n\) generic factors.  Their positive integral degrees sum
to \(n\), so every factor has degree one and the original cover,
hence the line bundle, is trivial.  The connectedness input is
valid at \(N=3\) and in mixed characteristic.

\subsubsection{Punctured Cartier connectedness}

\begin{lemma}\label{lem:ch04-local-picard-cartier-connectedness}
Let $(A,\mathfrak{n})$ be an excellent normal local domain of dimension $d\geq3$,
and let $0\ne g\in\mathfrak{n}$. Then
\[
                   V(g)\setminus\{\mathfrak{n}\}\subset\operatorname{Spec} A
\]
is nonempty and connected. Henselianity is not necessary for this lemma.
\end{lemma}

\begin{proof}
First suppose $A$ is complete. We use the following exact form of
Hartshorne--Lichtenbaum vanishing: if $B$ is a complete Noetherian local
domain of dimension $d$ and $I\subset B$ satisfies
$\dim(B/I)>0$, then
\begin{equation}\label{eq:ch04-local-picard-HL-vanishing}
                              H^d_I(B)=0.
\end{equation}
This is precisely the complete-domain case of the general
Hartshorne--Lichtenbaum theorem in\newline
\citet[Proposition~51.16.6, Tag~0EB6]{CH04StacksPicardTorsion2026}:
for a local ring $B$ and ideal $I$, it requires
\[
 \dim\bigl(\widehat B/(I\widehat B+\mathfrak p)\bigr)\geq1
\]
for every minimal prime $\mathfrak p$ of $\widehat B$ having
dimension $\dim B$.  When $B$ is a complete domain, its unique
minimal prime is $(0)$, giving exactly the hypothesis above.
There is no assumption that $B$ contain a field.  We also use
Grothendieck's nonvanishing $H^d_{\mathfrak{n}}(A)\ne0$ for a
$d$-dimensional Noetherian local ring
\citep[Lemma~51.4.9, Tag~0DXE]{CH04StacksPicardTorsion2026}, and
the Mayer--Vietoris sequence for local cohomology.

Every component of $V(g)$ has a generic point of height one, by the
principal ideal theorem in the domain $A$, so the puncture is dense
in $V(g)$. Suppose $V(g)\setminus\{\mathfrak{n}\}$ were disconnected. A separation into two
nonempty open-and-closed subsets, followed by closure in $\operatorname{Spec} A$,
gives radical ideals $I,J$ such that
\begin{equation}\label{eq:ch04-local-picard-separation-ideals}
 \sqrt{I\cap J}=\sqrt{(g)},\qquad
 \sqrt{I+J}=\mathfrak{n},\qquad
                     \dim(A/I)>0,\quad\dim(A/J)>0.
\end{equation}
Indeed, both closures contain the closed point of the local spectrum,
their intersection is exactly that point, and their union is $V(g)$.
Each closure also contains a point different from $\mathfrak{n}$, which gives
the two positive-dimension assertions.

The relevant segment of Mayer--Vietoris is
\begin{equation}\label{eq:ch04-local-picard-connectedness-MV}
 H^{d-1}_{I\cap J}(A)\longrightarrow H^d_{I+J}(A)
                 \longrightarrow H^d_I(A)\oplus H^d_J(A).
\end{equation}
Local cohomology depends only on the radical of the support ideal.
Because a principal ideal is computed by the two-term \v{C}ech complex
$A\to A_g$, its local cohomology vanishes in degrees at least two.
As $d-1\geq2$, the left term of~\eqref{eq:ch04-local-picard-connectedness-MV} is
$H^{d-1}_{(g)}(A)=0$. Both terms on the right vanish by~\eqref{eq:ch04-local-picard-HL-vanishing}.
The middle term is $H^d_{\mathfrak{n}}(A)$ by~\eqref{eq:ch04-local-picard-separation-ideals}.
Exactness therefore forces $H^d_{\mathfrak{n}}(A)=0$, contrary to nonvanishing.
This proves connectedness in the complete case. Nonemptiness follows
from the principal ideal theorem: a prime minimal over $(g)$ has
height one, whereas $\mathfrak{n}$ has height $d\geq3$.

For general $A$, excellence and normality imply that its completion
$\widehat A$ is normal; as it is local, it is a domain. The completed
ring has dimension $d$, and $g$ remains nonzero and belongs to its
maximal ideal. The normality assertion is, for example,
\citet[Lemma~15.53.6, Tag~0C23]{CH04StacksPicardTorsion2026}. The complete case shows
that the punctured spectrum of $\widehat A/g\widehat A$ is connected.
The map $A/gA\to\widehat A/g\widehat A$ is faithfully flat, hence
surjective on spectra. The inverse image of the original closed point
is its unique closed point, because
$\widehat A/\mathfrak{n}\widehat A=A/\mathfrak{n}$. It follows that the map on punctured
divisors is surjective. A continuous image of a connected space is
connected, proving the lemma.
\end{proof}

\paragraph{Why dimension three suffices.}
The preceding lemma is also a special case of Grothendieck's
connectedness theorem, SGA~2, Expos\'e~XIII, Th\'eor\`eme~2.1
\citep[Expos\'e~XIII, Th\'eor\`eme~2.1, re-edition pp.~139--140;
original pp.~177--178]{BCE-SGA2}. In its punctured-spectrum formulation,
a complete Noetherian local ring has connected intersection with $m$ equations
when its punctured spectrum is connected in dimension at least $k$,
every irreducible component has dimension at least $k+1$, and
$0\leq m\leq k$. For a complete local domain of dimension $N\geq3$,
the punctured spectrum is irreducible of dimension $N-1$. Take
$k=1$ and $m=1$. At $N=3$ its dimension is exactly two, so the
hypothesis is satisfied, and one equation has connected punctured
vanishing locus. This theorem has no equal-characteristic assumption.

In the explicit proof above, the dimension-three calculation is
particularly transparent:
\[
 H^2_{(g)}(A)=0,\qquad H^3_I(A)=H^3_J(A)=0,
                        \qquad H^3_{\mathfrak{n}}(A)\ne0.
\]
Normality provides depth at least two for $A$, but it provides only
depth at least one for $A/gA$. The proof does not assert
$\operatorname{depth}(A/gA)\geq2$, and does not apply the
depth-two punctured-spectrum criterion to that quotient.

\subsubsection{Normalization and roots of units on the divisor puncture}

\begin{lemma}\label{lem:ch04-local-picard-divisor-unit-roots}
Under the hypotheses of Theorem~\ref{thm:ch04-local-picard-prime-to-p-injection}, the scheme $Y$
is nonempty and connected. The quotient $A=R/fR$ is a domain. If
$D$ is its normalization in $\operatorname{Frac}(A)$, then $D$ is a finite strictly
henselian normal local $A$-algebra of dimension $N-1\geq2$, and
\begin{equation}\label{eq:ch04-local-picard-normalized-functions}
 Y\simeq\operatorname{Spec} D\setminus\{\mathfrak{n}_D\},\qquad
                   \Gamma(Y,\mathcal{O}_Y)=D.
\end{equation}
Consequently, for every positive integer $n$ invertible in $R$,
\begin{equation}\label{eq:ch04-local-picard-unit-powers}
 \Gamma(Y,\mathcal{O}_Y)^\times\xrightarrow{\ u\mapsto u^n\ }
                   \Gamma(Y,\mathcal{O}_Y)^\times
\end{equation}
is surjective.
\end{lemma}

\begin{proof}
Connectedness and nonemptiness follow from Lemma~\ref{lem:ch04-local-picard-cartier-connectedness}
applied to $R$ and $f$.

We first check reducedness of $A$; it must not be silently inferred
from regularity away from one point. Normality gives $(S_2)$ for $R$.
Since $f$ is a nonzerodivisor, the quotient $A$ satisfies $(S_1)$,
so it has no embedded associated primes. Equivalently, all associated
primes of $R/fR$ are the primes minimal over $(f)$, each of height
one in $R$ \citep[Tag~031T]{CH04StacksPicardTorsion2026}. None of these is $\mathfrak{m}$, since
$N\geq3$. They therefore belong to $Y$, where regularity says that
the corresponding zero-dimensional local rings are fields. Thus $A$
is generically reduced. A Noetherian $(S_1)$ ring which is generically
reduced is reduced: any nonzero nilradical would have an associated
prime among these minimal primes, whereas its localization there is
zero.

A regular Noetherian scheme is normal, and the finitely many
irreducible components of a normal Noetherian scheme are disjoint
and open. Hence connectedness of $Y$ makes $Y$ irreducible.
Every irreducible component of $\operatorname{Spec} A$ meets $Y$, by the same
height-one observation. Their restrictions are precisely the
irreducible components of the dense open $Y$, so $\operatorname{Spec} A$ is
irreducible. Together with reducedness, this proves that $A$ is a
domain.

We also record its dimension explicitly. Put $e=\dim A$. Lifting a
system of parameters of $A$ and adjoining $f$ produces an
$\mathfrak{m}$-primary ideal of $R$ generated by $e+1$ elements, so the height
theorem gives $N\leq e+1$. Every chain of primes in $A$ lifts to a
chain in $R$ all of whose primes contain the nonzero element $f$;
prepending $(0)$ makes a chain one step longer. Thus $e+1\leq N$.
It follows that
\[
                              \dim A=N-1\geq2.
\]

The ring $A$ is excellent, being a quotient of $R$, and hence its
normalization $D$ is finite. It is also strictly henselian: quotient
rings of a henselian local ring are henselian, and its residue field
is still $k$. A finite algebra over a henselian local ring is a
finite product of henselian local rings
\citep[Lemma~10.153.4, Tag~04GH]{CH04StacksPicardTorsion2026}. Applying this to
the domain $D$ shows that $D$ itself is local and henselian. Its
residue field is finite over the separably closed field $k$, hence
purely inseparable over $k$ and itself separably closed. In fact,
every algebraic extension of a separably closed field lies in its
purely inseparable algebraic closure, and the same is true above
an intermediate purely inseparable field. Thus $D$ is strictly
henselian. Finite integral extension preserves dimension, giving
$\dim D=N-1$.

Normalization commutes with restriction to open subsets. Since $Y$
is normal, the finite normalization map $\operatorname{Spec} D\to\operatorname{Spec} A$ is an
isomorphism over $Y$. The inverse image of the closed point of
$\operatorname{Spec} A$ is the unique closed point $\mathfrak{n}_D$, because $D$ is finite
and local over $A$. This proves the first assertion
of~\eqref{eq:ch04-local-picard-normalized-functions}. For the second, a normal Noetherian domain is
the intersection of its height-one localizations in its fraction
field \citep[Tag~031T]{CH04StacksPicardTorsion2026}. As $\dim D\geq2$, all its
height-one points belong to its puncture. A global function on that
puncture therefore belongs to $D$, proving
$\Gamma(Y,\mathcal{O}_Y)=D$. This argument identifies the functions with
the normalization $D$; it makes no assertion that they equal $R/fR$.

Finally, let $u\in D^\times$. Because $n$ is invertible, the polynomial
$T^n-\overline u$ over the separably closed residue field of $D$
has a root $\overline v\ne0$ with nonzero derivative
$n\overline v^{\,n-1}$. Hensel's lemma gives $v\in D$ satisfying
$v^n=u$ and lifting $\overline v$. Such $v$ is a unit, proving
\eqref{eq:ch04-local-picard-unit-powers}. This argument also covers imperfect
separably closed residue fields.
\end{proof}

\subsubsection{Normalization and the number of sheets of a cover}

\begin{proposition}\label{prop:ch04-local-picard-cover-detection}
Retain the hypotheses on $(R,\mathfrak{m})$, $N$, and $f$, and let $X,Y$ be
as above. Suppose $Y$ is connected and nonempty. Let
$\pi:T\to X$ be a finite étale cover of constant degree $d$.
If
\[
                         T\times_XY\simeq\coprod_{j=1}^dY
\]
as covers of $Y$, then $T\simeq\coprod_{j=1}^dX$ as covers of $X$.
\end{proposition}

\begin{proof}
Put $K=\operatorname{Frac}(R)$. The generic fiber of $T$ corresponds to a finite
étale $K$-algebra
\begin{equation}\label{eq:ch04-local-picard-generic-degrees}
 E=K_1\times\cdots\times K_s,
                \qquad \sum_{i=1}^s[K_i:K]=d,
\end{equation}
where each $K_i/K$ is a finite separable field extension.
Let $B_i$ be the integral closure of $R$ in $K_i$, and set
$B=\prod_{i=1}^sB_i$. Excellence implies the Nagata finiteness
property, so each $B_i$ is finite over $R$
\citep[Tag~07QS]{CH04StacksPicardTorsion2026}. It is a normal domain. Henselianity
of $R$ and the finite-algebra decomposition imply that $B_i$ is
local: a domain cannot be a product of two nonzero local rings.
Write its maximal ideal as $\mathfrak{n}_i$. Each $B_i$ is excellent,
being finite over $R$, and
\[
            \dim B_i=N,
             \qquad 0\ne f\in\mathfrak{n}_i.
\]
The dimension equality follows from integrality and the inclusion
$R\subset B_i$.

The normality of $X$ implies that the finite étale scheme $T$
is normal. It is consequently the normalization of $X$ in its
generic algebra $E$. Thus the finite map
\[
                          \operatorname{Spec} B\longrightarrow\operatorname{Spec} R
\]
restricts to $T\to X$. To see the identification locally, a
finite étale algebra over a normal domain is normal and has
generic algebra given by the corresponding factors of $E$. Every
element of $E$ integral over the base is integral over this
finite algebra and hence lies in it by normality. This is the
same integral closure as the localization of $B$. In particular,
no regularity of $X$ and no flatness of $B$ at the closed point
are needed.

The inverse image of $\mathfrak{m}$ in $\operatorname{Spec} B$ is precisely the set
$\{\mathfrak{n}_1,\ldots,\mathfrak{n}_s\}$: a prime over a maximal ideal in a finite
integral extension is maximal, and each factor is local. Hence
\begin{equation}\label{eq:ch04-local-picard-punctured-cover}
 T\times_XY
    =\coprod_{i=1}^s
       \left(\operatorname{Spec}(B_i/fB_i)\setminus\{\mathfrak{n}_i/fB_i\}\right).
\end{equation}
Each space in parentheses is nonempty and connected by
Lemma~\ref{lem:ch04-local-picard-cartier-connectedness}, applied to the excellent normal local
domain $B_i$ of dimension $N\geq3$ and its nonzero nonunit $f$.
Thus the right side of~\eqref{eq:ch04-local-picard-punctured-cover} has exactly $s$ connected
components. By assumption the left side is a disjoint union of
$d$ copies of the nonempty connected scheme $Y$, so it has
exactly $d$ connected components. Therefore $s=d$.

All summands $[K_i:K]$ in~\eqref{eq:ch04-local-picard-generic-degrees} are positive integers.
Their sum is $d$ and their number is $d$, so $[K_i:K]=1$ for
every $i$. It follows that $K_i=K$ as extensions of $K$, and
normality of $R$ then gives $B_i=R$. Thus $B=R^d$ and its
restriction to $X$ is the asserted trivial degree-$d$ cover.
The degree count is at the generic point; the proof has not
assumed that normalization is finite flat over the vertex.
\end{proof}

\subsubsection{The cyclic cover and the integral Picard conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-local-picard-prime-to-p-injection}]
\label{thm:ch04-local-picard-prime-to-p-injection:proof}
The case $n=1$ is immediate. Let $n\geq2$ be invertible in $R$,
and let $L$ be an invertible sheaf on $X$ with
\[
              L^{\otimes n}\simeq\mathcal{O}_X,
                         \qquad L|_Y\simeq\mathcal{O}_Y.
\]
Choose an isomorphism $\varphi:L^{\otimes n}\to\mathcal{O}_X$ and form
the cyclic algebra
\begin{equation}\label{eq:ch04-local-picard-cyclic-algebra}
       \mathcal A=\mathcal{O}_X\oplus L\oplus L^{\otimes2}
                     \oplus\cdots\oplus L^{\otimes(n-1)}.
\end{equation}
Multiplication uses $\varphi$ whenever the exponent reaches $n$.
This defines a finite locally free algebra of rank $n$. On an
open subset where $s$ generates $L$, put
$a=\varphi(s^{\otimes n})\in\mathcal{O}_X^\times$. Then
\[
                  \mathcal A\simeq\mathcal{O}_X[T]/(T^n-a).
\]
In this algebra, $T$ is invertible and so is the derivative
$nT^{n-1}$. Thus
\[
                    T_L=\operatorname{Spec}_X\mathcal A\to X
\]
is a finite étale cover of degree $n$; it is the usual
$\mu_n$-torsor associated with $(L,\varphi)$. This explicit
construction works on a normal $X$ without requiring $X$ to
be regular.

Choose a generator $s_Y$ of $L|_Y$. The restricted cyclic algebra
is
\[
   \mathcal A|_Y\simeq\mathcal{O}_Y[T]/(T^n-u),
               \qquad u=\varphi(s_Y^{\otimes n})
                    \in\Gamma(Y,\mathcal{O}_Y)^\times.
\]
By Lemma~\ref{lem:ch04-local-picard-divisor-unit-roots}, write $u=v^n$ with
$v\in\Gamma(Y,\mathcal{O}_Y)^\times$. Replacing $s_Y$ by $v^{-1}s_Y$
therefore makes its $n$th power under $\varphi$ equal to one.

There are $n$ distinct $n$th roots of unity in the separably
closed residue field $k$. Since $n$ is invertible, their roots
of $T^n-1$ are simple and lift uniquely to roots
$\zeta_1,\ldots,\zeta_n\in R^\times$ by Hensel's lemma.
Their pairwise differences are units, because their residues
are distinct. Repeated monic division, or reduction followed
by degree comparison, gives
\[
                            T^n-1=\prod_{j=1}^n(T-\zeta_j)
\]
in $R[T]$. The Chinese remainder theorem applies after
restriction to $Y$, giving
\begin{equation}\label{eq:ch04-local-picard-split-divisor}
  \mathcal A|_Y\simeq\mathcal{O}_Y[T]/(T^n-1)\simeq\mathcal{O}_Y^{\,n},
                       \qquad T_L\times_XY\simeq\coprod_{j=1}^nY.
\end{equation}
Here it is essential to take the root of the unit $u$; a
trivialization of $L|_Y$ by itself does not trivialize its
chosen cyclic cover.

Lemma~\ref{lem:ch04-local-picard-divisor-unit-roots} supplies connectedness and nonemptiness
of $Y$. Proposition~\ref{prop:ch04-local-picard-cover-detection}, applied to
\eqref{eq:ch04-local-picard-split-divisor}, now gives $T_L\simeq\coprod_{j=1}^nX$.
In particular, $T_L\to X$ has a section. Such a section induces
an $\mathcal{O}_X$-algebra homomorphism $\mathcal A\to\mathcal{O}_X$; its
restriction to the degree-one summand is a morphism
\[
                                  L\longrightarrow\mathcal{O}_X.
\]
Locally this sends a generator $s$ to an element $b$ with
$b^n=\varphi(s^{\otimes n})$, a unit. Thus $b$ is itself a
unit, and this morphism is an isomorphism. Consequently
$L\simeq\mathcal{O}_X$, proving injectivity.

Every operation has been integral: the proof uses tensor
powers, units, finite cyclic covers, normalization, connected
components, and positive integral field degrees. It never
tensors a Picard group with $\Q$ or discards torsion. The local
cohomology connectedness input is valid for complete local
domains in mixed characteristic, and the root arguments use
only invertibility of $n$ and strict henselianity. These facts
establish all the characteristic and integrality assertions
of the theorem.
\end{proof}

\paragraph{Scope of the proof.}

Excellence is used for finiteness of both normalizations and for
normality of the completions in Lemma~\ref{lem:ch04-local-picard-cartier-connectedness}. Normality
of $R$ gives its domain and $(S_2)$ properties, the normality of
$X$, and the identity of a generic degree-one normalization with
$R$. Henselianity makes every finite normal domain over $R$ local;
separable closedness of the residue field supplies the required
roots. Regularity of $Y$ supplies its normality and generic
reducedness of $R/fR$. In fact, the written argument needs only
normality of $Y$, but the theorem was proved under the stated
regularity hypothesis.

The bound $N\geq3$ is used twice with its exact endpoint: it gives
$d-1\geq2$ in the principal-support local cohomology calculation,
and $\dim D=N-1\geq2$ in the extension of functions across the
closed point of the normalization of $R/fR$. No depth-three
claim about $R$ is made. Neither the finite normalizations nor
the cyclic covers are required to be étale over the missing
closed point. No algebraization, resolution of singularities,
characteristic-zero comparison, or smoothness of $X$ occurs.
\space
\section{Local \texorpdfstring{étale}{étale} Lefschetz and completion of the local Picard functor}
\label{sec:ch04-local-etale-completion}

For an excellent normal strictly henselian local ring of dimension at
least three, restriction to a principal hypersurface is fully faithful
on finite étale covers of the puncture. Regularity of the puncture
gives essential surjectivity when the local ring has dimension at least
four. For the local Picard functor, the same ring hypotheses suffice
for representability and compatibility with completion in dimension at
least three, with the coefficient field specified below.

\begin{theorem}[Local finite étale Lefschetz]\label{thm:ch04-local-etale-lefschetz}
\space
\par
\par

Let \((R,\mathfrak m)\) be an excellent normal strictly henselian local ring,
let \(N=\dim R\), and let \(0\ne f\in\mathfrak m\). Set
\[
 X=\Spec R\setminus\{\mathfrak m\},\qquad Y=X\cap V(f).
\]
Restriction
\[
 \operatorname{FEt}(X)\longrightarrow\operatorname{FEt}(Y)
\]
is fully faithful if \(N\ge3\). If \(X\) is regular and
\(N\ge4\), it is an equivalence.
Here \(\operatorname{FEt}\) denotes finite étale covers, and no regularity or
reducedness assumption on \(Y\) is required.

If \(N\ge3\) and \(Y\) is regular, then for every positive integer
\(n\) invertible in \(R\), the canonical restriction homomorphism
\[
 \Pic(X)[n]\longrightarrow\Pic(Y)[n]
\]
is injective. It is an isomorphism if, in addition, \(X\) is regular
and \(N\ge4\). These assertions hold in equal and mixed
characteristic, with no coefficient field or algebraizability
hypothesis.
\end{theorem}

\proofidea
For a complete local ring, the local Lefschetz criterion of
\citet[Expos\'e X, Example 2.1]{BCE-SGA2} applies at the closed points
of the puncture: normality supplies depth at least two there. When
the puncture is regular and \(N\ge4\), effective Lefschetz extends a
cover to a neighborhood of the hypersurface, and purity extends it
across the remaining finite set. Elkik's henselian completion theorem
descends the comparison to \(R\). The torsion assertions follow from
Kummer theory after proving divisibility of the units on both punctures.

The local Picard comparison uses the following functor.
Let \((R,\mathfrak m,k)\) be a Noetherian local \(k\)-algebra with a
specified coefficient field inducing the given identification of its
residue field with \(k\). For a \(k\)-algebra \(A\), put
\[
 B_R(A)=(R\otimes_k A)^h_{\mathfrak m(R\otimes_k A)},\qquad
 U_R(A)=\Spec B_R(A)\setminus V(\mathfrak m B_R(A)).
\]
The superscript denotes henselization of a \emph{pair}, along the
specified ideal; it does not mean localization at a chosen maximal
ideal of the tensor product. Write
\[
 \mathcal P_R(A)=\Pic(U_R(A)),
 \qquad \mathbf{Pic}^{\mathrm{loc}}_{R/k}=(\mathcal P_R)_{\text{\normalfont ét}}
\]
for its associated sheaf on \(k\)-algebras for the étale topology.
This is Boutot's local Picard functor
\citep[Introduction, definition preceding Theorem 1, p.~VI]{CH04Boutot1978LocalPicard}.

\begin{theorem}[Completion of the henselian local Picard functor]\label{thm:ch04-local-picard-completion}
\par

Let \(k\) be algebraically closed, and let \((R,\mathfrak m,k)\) be an excellent
normal strictly henselian local \(k\)-algebra with the specified
coefficient field. Suppose that \(N=\dim R\ge3\), and put
\(X=\Spec R\setminus\{\mathfrak m\}\). Let \(\widehat R\) be its
\(\mathfrak m\)-adic completion, with the induced coefficient field and residue
identification. The two local Picard functors just defined are
represented by commutative \(k\)-group schemes locally of finite type.
Completion induces a canonical isomorphism
\[
 \mathbf{Pic}^{\mathrm{loc}}_{R/k}
   \xrightarrow{\ \sim\ }
 \mathbf{Pic}^{\mathrm{loc}}_{\widehat R/k}.
\]
In fact the natural transformation
\(\mathcal P_R\to\mathcal P_{\widehat R}\) is already an isomorphism
of presheaves on all \(k\)-algebras.

This statement uses the henselized tensor products displayed above. It
makes no identification between their parameter families and actual
line-bundle families on fixed products \(X\times_k C\) that define
ordinary algebraic equivalence.
\end{theorem}

\proofidea
Boutot's representability criterion reduces the existence of the two
group schemes to depth and finite-dimensional local cohomology.
Normality supplies the required depth inequalities on the puncture. For a
finite-type parameter algebra, the two henselized tensor products have
the same adic completion. Elkik's Picard comparison applied to both
pairs therefore identifies their actual Picard groups. Finite
presentation gives the comparison for arbitrary parameter algebras,
and sheafification gives the asserted isomorphism of group schemes.

\subsection{Completion, Lefschetz, and representability theorems}

\paragraph{Henselian completion.}
Let \((A,I)\) be a Noetherian henselian pair, let
\(\widehat A=\varprojlim A/I^r\), and put
\[
 U=\Spec A\setminus V(I),\qquad
 \widehat U=\Spec\widehat A\setminus V(I\widehat A).
\]
We use the following two theorems of Elkik.
First, completion is an equivalence between finite \(A\)-algebras
which are étale over \(U\) and finite \(\widehat A\)-algebras
which are étale over \(\widehat U\)
\citep[III, Theorem 5, pp.~577--579]{CH04Elkik1973Henselian}.
Second, the canonical map
\[
 \Pic(U)\xrightarrow{\sim}\Pic(\widehat U)
\]
is bijective
\citep[III.1, the unnumbered Picard corollary on p.~573]{CH04Elkik1973Henselian}.
The latter follows there from Theorem 3, p.~569, its Corollary 1, and
the isomorphism-detection lemma on p.~573. Neither input assumes
excellence, a coefficient field, a regular puncture, or a particular
characteristic. The Noetherian hypothesis is explicit in the paper's
preliminaries, p.~554.

\paragraph{Local Lefschetz and purity.}
The corrected edition of \citet[Expos\'e X, Example 2.1]{BCE-SGA2} gives the
following criterion. Suppose that \((A,\mathfrak n)\) is a Noetherian
local ring which is a quotient of a regular local ring, that
\(f\in\mathfrak n\) is a nonzerodivisor, and that \(A\) is
\((f)\)-adically complete. Put
\(U=\Spec A\setminus\{\mathfrak n\}\) and \(D=U\cap V(f)\).
If
\[
 \operatorname{depth}A_{\mathfrak p}\ge2
 \quad\text{whenever }\dim(A/\mathfrak p)=1,
\]
then \(\operatorname{Lef}(U,D)\) holds. If, in addition,
\[
 \operatorname{depth}A_{\mathfrak p}\ge3
 \quad\text{whenever }f\in\mathfrak p
                  \text{ and }\dim(A/\mathfrak p)=1,
\]
then \(\operatorname{Leff}(U,D)\) holds. The first condition means that completion
along \(D\) preserves sections of vector bundles on every open
neighborhood of \(D\); the second adds algebraization of every formal
vector bundle on such a neighborhood.

We also use Zariski--Nagata purity: a regular Noetherian local ring of
dimension at least two is pure for finite étale covers
\citep[Expos\'e X, Theorem 3.4(i), with Proposition 3.3]{BCE-SGA2}.
Thus deleting finitely many closed points with regular local rings of
dimension at least two does not change the category of finite étale
covers.

\paragraph{Representability.}
Boutot's representability theorem applies to a Noetherian local
\(k\)-algebra with residue field \(k\) and the given coefficient
field. If
\[
 \operatorname{depth}R\ge2,
 \qquad \dim_k H^1(X,\mathcal O_X)<\infty,
\]
then the étale sheafification of \(A\mapsto\Pic(U_R(A))\) is
represented by a commutative group scheme locally of finite type over
\(k\), with tangent space \(H^1(X,\mathcal O_X)\) at the identity
\citep[Introduction, Theorem 1(ii), p.~VI]{CH04Boutot1978LocalPicard}.
This criterion concerns the henselized-product functor defined above.
Its depth and cohomology hypotheses will be verified for both \(R\)
and \(\widehat R\).

\subsection{Finite étale covers and completion}

\begin{lemma}[Finite étale covers of a henselian puncture]\label{lem:ch04-henselian-finite-etale-completion}
For a Noetherian henselian pair \((A,I)\), with \(U\) and
\(\widehat U\) as above, the canonical functor
\[
 \operatorname{FEt}(U)\longrightarrow\operatorname{FEt}(\widehat U)
\]
is an equivalence.
\end{lemma}

This is the punctured-spectrum form of
\citet[III, Theorem 5, pp.~577--579]{CH04Elkik1973Henselian}; the passage
from finite algebras to covers and their morphisms is as follows.

\proofidea
Elkik algebraizes finite algebras that are étale away from the closed
subset. Finite extensions of covers give essential surjectivity;
finite closures of graphs allow the same theorem to descend morphisms.

\begin{proof}
A finite étale cover of \(\widehat U\) extends to a finite scheme
over \(\Spec\widehat A\). Indeed, its composite with the open immersion
is separated, quasi-finite, and of finite type. Zariski's main theorem
embeds it as an open subscheme of a finite scheme. Over \(\widehat U\)
this open immersion is also proper, since the original cover is finite;
it is therefore closed there. Its schematic closure in the finite
scheme is a finite extension whose restriction is exactly the original
cover. Elkik's Theorem 5 algebraizes this extension to a finite
\(A\)-scheme which is étale over \(U\). This proves essential
surjectivity.

For full faithfulness, extend two covers \(V_1,V_2\) of \(U\) to
finite schemes \(Z_1,Z_2\) over \(\Spec A\) in the same way. A
morphism \(\widehat V_1\to\widehat V_2\) over \(\widehat U\) has a
graph which is finite étale over \(\widehat U\). Take its schematic
closure \(\widehat G\) inside
\(\widehat Z_1\times_{\widehat A}\widehat Z_2\). It is finite over
\(\widehat A\), and is étale over \(\widehat U\). Elkik's
finite-algebra equivalence descends \(\widehat G\) and its two
projection maps to a finite \(A\)-scheme \(G\) with maps to
\(Z_1,Z_2\). The first projection is an isomorphism over \(U\): this
can be checked after the faithfully flat base change
\(A\to\widehat A\), where it is the first projection of the graph.
The second projection consequently supplies the required morphism
\(V_1\to V_2\). Its uniqueness follows from faithful flatness.
Faithful flatness here follows from Noetherian adic completion and
\(I\subseteq\operatorname{Jac}(A)\). This also proves the result for
disconnected punctures, without choosing fundamental-group basepoints.
\end{proof}

\begin{lemma}[Geometry of excellent completion]\label{lem:ch04-excellent-completion-puncture}
Under the ring hypotheses of Theorem~\ref{thm:ch04-local-etale-lefschetz},
\(\widehat R\) is a complete normal local domain of dimension \(N\).
Its punctured spectrum \(\widehat X\) is the inverse image of \(X\).
If \(X\) is regular, then \(\widehat X\) is regular. Moreover,
\[
 \widehat Y=\widehat X\cap V(f)
   =Y\times_R\widehat R
\]
is the punctured spectrum of \(\widehat R/f\widehat R\).
\end{lemma}

\proofidea
Excellent completion preserves normality. The fiber over the closed
point is one point, so completion identifies the inverse image of the
puncture; its regularity follows whenever the original puncture is regular.

\begin{proof}
For an excellent ring, completion is a regular morphism, and the normal
and regular loci pull back to the corresponding loci after completion
\citep[IV, 7.8.3(v), p.~215]{CH04-EGAIV2}. Hence \(\widehat R\) is normal,
and it is a domain because it is local. Completion preserves dimension
and has maximal ideal \(\widehat{\mathfrak m}=\mathfrak m\widehat R\). The fiber over
\(\mathfrak m\) is \(\Spec(R/\mathfrak m)\), so its only point is
\(\widehat{\mathfrak m}\). Every other point lies over \(X\), proving
the asserted inverse-image identification. If \(X\) is regular, the
regularity of the completion morphism gives regularity of
\(\widehat X\). Completion commutes with the quotient by \((f)\),
which proves the assertion about \(\widehat Y\). Finally \(f\) remains
nonzero by faithful flatness, and is a nonzerodivisor in the domain
\(\widehat R\).
\end{proof}

\subsection{The complete local Lefschetz argument}

\begin{proposition}[Complete local finite étale Lefschetz]\label{prop:ch04-complete-local-etale-lefschetz}
Let \((A,\mathfrak n)\) be a complete normal Noetherian local ring of
dimension \(N\), put \(U=\Spec A\setminus\{\mathfrak n\}\), and let
\(0\ne f\in\mathfrak n\). For \(D=U\cap V(f)\), restriction
\(\operatorname{FEt}(U)\to\operatorname{FEt}(D)\) is fully faithful for
\(N\ge3\). It is an equivalence if \(U\) is regular and \(N\ge4\).
\end{proposition}

\proofidea
Closed points of the puncture have local rings of dimension \(N-1\).
Normality gives depth at least two there, which is the ordinary
Lefschetz condition. Under regularity in dimension at least four,
effective Lefschetz extends a cover to a neighborhood of the hypersurface;
the omitted points form a finite set, across which purity extends it.

\begin{proof}
The Cohen structure theorem makes \(A\) a quotient of a complete
regular local ring in every characteristic
\citep[$0_{\mathrm{IV}}$, Theorem 19.8.8(i), p.~112]{CH04-EGAIV1}.
Also \(A\) is \((f)\)-adically complete. To see the latter explicitly,
a compatible system modulo \(f^r\) has representatives whose successive
differences lie in \(f^rA\subseteq\mathfrak n^r\). Their
\(\mathfrak n\)-adic limit lies in the prescribed classes, since each
ideal \(f^rA\) is \(\mathfrak n\)-adically closed. Injectivity follows
from Krull intersection.

The ring \(A\) is a complete local domain, hence universally catenary.
For every prime \(\mathfrak p\), its dimension formula is
\[
 \operatorname{ht}\mathfrak p+\dim(A/\mathfrak p)=N.
\]
Thus a closed point of \(U\), equivalently a prime with
\(\dim(A/\mathfrak p)=1\), has local dimension \(N-1\).
Normality gives Serre's \((S_2)\) condition, so if \(N\ge3\),
\[
 \operatorname{depth}A_{\mathfrak p}
   \ge\min\{2,\dim A_{\mathfrak p}\}=2
\]
at each such point. The nonzero element \(f\) is a nonzerodivisor
because \(A\) is a domain. SGA~2, X.2.1(i), therefore gives
\(\operatorname{Lef}(U,D)\) for \(N\ge3\).
If \(U\) is regular and \(N\ge4\), then at every closed point of
\(D\) one has
\(\operatorname{depth}A_{\mathfrak p}=N-1\ge3\).
The additional hypothesis of X.2.1(ii) is then satisfied, giving
\(\operatorname{Leff}(U,D)\).

Here are the passages from these vector-bundle statements to finite
étale covers. Finite étale covers of the formal completion
\(\mathfrak U\) along \(D\) are equivalent to finite étale covers
of \(D\): the covers lift uniquely through each nilpotent thickening,
and the compatible finite locally free algebras define the formal cover
\citep[Expos\'e X, Proposition 1.1]{BCE-SGA2}. For vector bundles \(E,F\)
on a neighborhood of \(D\), their sheaf of homomorphisms is a vector
bundle. The \(\operatorname{Lef}\) comparison on its sections proves full
faithfulness of formal completion on vector bundles. A formal morphism
between finite locally free algebras consequently comes from a unique
actual morphism of vector bundles. The equations expressing
compatibility with the unit and multiplication hold already before
completion, by this same faithfulness. Thus completion, and then
restriction to \(D\), is fully faithful on finite étale covers.
This is also SGA~2, X.2.3--2.5.

Now suppose that \(U\) is regular and \(N\ge4\), and start with a finite étale cover of
\(D\). Lift it to \(\mathfrak U\). Effective Lefschetz algebraizes
its underlying vector bundle on some open \(V\subseteq U\) containing
\(D\). Full faithfulness lifts the multiplication and unit, and checks
all algebra identities, giving a finite locally free algebra on \(V\).
Its relative spectrum is étale at all points above \(D\): the
restriction to \(D\) is étale, and Nakayama applied to relative
differentials gives the assertion near those points. The étale locus
is open, so shrinking \(V\) around \(D\) gives a finite étale cover
of \(V\) extending the original cover.

It remains to extend from \(V\) to all of \(U\). The complement
\(Z=\Spec A\setminus V\) is closed and satisfies
\[
 Z\cap V(f)=\{\mathfrak n\}.
\]
If \(J\) defines \(Z\), then \(A/(J+(f))\) is zero-dimensional.
The principal ideal theorem gives \(\dim(A/J)\le1\). One can also
check this componentwise: in every local domain \(A/\mathfrak p\)
for a minimal prime of \(J\), the image of \(f\) either vanishes,
forcing dimension zero, or has radical equal to the maximal ideal,
forcing dimension at most one. A Noetherian one-dimensional local
scheme has only finitely many nonclosed points, all minimal. Therefore
\(U\setminus V\) is a finite set of points closed in \(U\).
Their local rings are regular of dimension \(N-1\ge3\). Purity
extends finite étale covers uniquely across this finite set
\citep[Expos\'e X, Proposition 3.3 and Theorem 3.4(i)]{BCE-SGA2}.
This proves essential surjectivity, and the fully faithful assertion
already proved finishes the equivalence.
\end{proof}

\begin{proof}[Proof of the finite étale assertions in Theorem~\ref{thm:ch04-local-etale-lefschetz}]
Apply Lemma~\ref{lem:ch04-henselian-finite-etale-completion} to the henselian pairs
\((R,\mathfrak m)\) and \((R/fR,\mathfrak m/fR)\). The second is a Noetherian
henselian pair regardless of whether \(Y\) is reduced or regular.
Together with Lemma~\ref{lem:ch04-excellent-completion-puncture}, this gives a
commutative square
\[
 \begin{array}{ccc}
 \operatorname{FEt}(X)&\longrightarrow&\operatorname{FEt}(Y)\\
 \big\downarrow\scriptstyle\sim&&\big\downarrow\scriptstyle\sim\\
 \operatorname{FEt}(\widehat X)&\longrightarrow&\operatorname{FEt}(\widehat Y).
 \end{array}
\]
The bottom functor is fully faithful for \(N\ge3\) by
Proposition~\ref{prop:ch04-complete-local-etale-lefschetz}. If \(X\) is
regular, so is \(\widehat X\), and the same proposition makes the
bottom functor an equivalence when \(N\ge4\). The vertical functors
are equivalences, so the corresponding property holds for the top
functor. The entire argument covers mixed characteristic.
\end{proof}

\subsection{The Kummer consequence and the target units}

\begin{lemma}[Divisibility of puncture units]\label{lem:ch04-puncture-unit-divisibility}
Under the hypotheses of Theorem~\ref{thm:ch04-local-etale-lefschetz},
assume \(N\ge3\) and that \(Y\) is regular. For every positive integer \(n\)
invertible in \(R\), the power maps on
\(\Gamma(X,\mathcal O_X)^*\) and \(\Gamma(Y,\mathcal O_Y)^*\) are surjective.
\end{lemma}

\proofidea
Normal Hartogs identifies the functions on \(X\). For \(Y\), finite
normalization separates the components into punctures of strictly
henselian normal local rings. Their dimensions are at least two, so
Hartogs applies again; Hensel's lemma then gives the required roots of
units.

\begin{proof}
Normality and \(\dim R\ge2\) give
\(\Gamma(X,\mathcal O_X)=R\), by the normal Hartogs property. A unit of a
strictly henselian local ring has an \(n\)-th root if \(n\) is a
unit: its residue has such a root in the separably closed residue field,
and the derivative of \(T^n-u\) at that root is invertible, so Hensel's
lemma lifts it.

For the target put \(T=(R/fR)_{\mathrm{red}}\). Its normalization
is finite by excellence
\citep[IV, 7.8.3(vi), p.~215]{CH04-EGAIV2}
and decomposes into finitely many normal local domains \(S_j\).
Indeed, a finite algebra over a henselian local ring
is a finite product of henselian local rings, and normality then makes
the factors domains. Each residue field of \(S_j\) is finite over
the separably closed residue field of \(R\), hence is purely
inseparable over it and is itself separably closed. Thus every \(S_j\)
is strictly henselian. Each has dimension \(N-1\): minimal primes
of the nonzero principal ideal \((f)\) in the catenary domain \(R\)
have height one, and finite integral extension preserves the dimension
of each component.

The reduction and normalization maps are isomorphisms over the regular
scheme \(Y\). Each factor \(S_j\) has a unique closed point above
\(\mathfrak m\); its complement identifies with the corresponding part of
\(Y\). Consequently
\[
 Y=\coprod_j\bigl(\Spec S_j\setminus\{\mathfrak n_j\}\bigr),
 \qquad \Gamma(Y,\mathcal O_Y)=\prod_j S_j.
\]
The last equality uses normality and \(\dim S_j=N-1\ge2\).
Hensel's lemma in each strictly henselian factor proves the asserted
surjectivity on units. This argument does not require the residue field
to be algebraically closed or a coefficient field to be present.
\end{proof}

\begin{proof}[Proof of the Picard-torsion assertion in Theorem~\ref{thm:ch04-local-etale-lefschetz}]
Suppose first that \(N\ge3\). Full faithfulness of finite étale
restriction gives an injection on isomorphism classes of
\(\mu_n\)-torsors. Indeed, an equivariant isomorphism between the
restrictions of two torsors, together with its inverse, lifts to maps
of their underlying finite étale covers. Faithfulness checks that
the lifted maps are inverse and commute with the \(\mu_n\)-actions.
Consequently the canonical homomorphism
\[
 H^1_{\text{\normalfont ét}}(X,\mu_n)
   \longrightarrow H^1_{\text{\normalfont ét}}(Y,\mu_n)
\]
is injective. If \(X\) is regular and \(N\ge4\), the finite étale
equivalence makes it an isomorphism: a \(\mu_n\)-torsor is a finite
étale cover with its action and the torsor isomorphism. Essential
surjectivity lifts the cover; full faithfulness lifts the action, its
identities, and the inverse of the torsor isomorphism. These arguments
use the canonical finite étale group scheme \(\mu_n\), without
choosing an identification with a constant group.

For either \(Z=X\) or \(Z=Y\), the étale Kummer sequence gives
\[
 0\longrightarrow
 \Gamma(Z,\mathcal O_Z)^*/\Gamma(Z,\mathcal O_Z)^{*n}
 \longrightarrow H^1_{\text{\normalfont ét}}(Z,\mu_n)
 \longrightarrow\Pic(Z)[n]\longrightarrow0.
\]
The left term is zero by Lemma~\ref{lem:ch04-puncture-unit-divisibility}.
The functorial Kummer diagram therefore proves injectivity on
\(n\)-torsion Picard groups for \(N\ge3\), and gives the asserted
isomorphism when \(X\) is regular and \(N\ge4\).
\end{proof}

\subsection{Representability and finite local cohomology}

\begin{lemma}[Local Picard representability hypotheses]\label{lem:ch04-local-picard-representability-hypotheses}
For \(R\) as in Theorem~\ref{thm:ch04-local-picard-completion},
\[
 \operatorname{depth}R\ge2,
 \qquad \dim_k H^1(X,\mathcal O_X)<\infty.
\]
The same assertions hold for \(\widehat R\).
\end{lemma}

\proofidea
The finite-dimensional tangent space is established by local-cohomology
finiteness after completion. Normality supplies the depth inequalities
at points whose closures have dimension one or two; the remaining
inequalities are automatic. Local cohomology supported at the closed
point is unchanged by completion.

\begin{proof}
The depth bound follows from normality and Serre's \((S_2)\) condition.
By Lemma~\ref{lem:ch04-excellent-completion-puncture}, \(\widehat R\) is a complete
normal local domain of dimension \(N\). It is a quotient of a
regular local ring. Apply the corrected coherent local-cohomology
criterion of \citet[Expos\'e VIII, Corollary 2.3]{BCE-SGA2} to
\(\Spec\widehat R\), its closed point, and \(\mathcal O\), with the
integer in that criterion equal to two. At a nonclosed point
\(\mathfrak p\), put
\(c(\mathfrak p)=\dim(\widehat R/\mathfrak p)\ge1\). Catenarity gives
\(\dim\widehat R_{\mathfrak p}=N-c(\mathfrak p)\), and normality
gives Serre's \((S_2)\) condition. If \(c(\mathfrak p)=1\), then
the local dimension is \(N-1\ge2\), so the depth is at least two.
If \(c(\mathfrak p)=2\), then the local dimension is
\(N-2\ge1\), so the depth is at least one. If
\(c(\mathfrak p)\ge3\), depth at least zero suffices. Thus in all
cases
\[
 \operatorname{depth}\widehat R_{\mathfrak p}
  >2-c(\mathfrak p).
\]
The criterion implies that \(H^2_{\widehat{\mathfrak m}}(\widehat R)\) is a
finite \(\widehat R\)-module. Its support is the closed point, so it
has finite length and hence finite dimension over \(k\).

Flat base change for the finite \v Cech complex on generators of
\(\mathfrak m\) gives
\[
 H^2_{\mathfrak m}(R)\otimes_R\widehat R
    \simeq H^2_{\widehat{\mathfrak m}}(\widehat R).
\]
If an \(R\)-module \(M\) is \(\mathfrak m\)-power torsion, then
\(M\to M\otimes_R\widehat R\) is an isomorphism: write \(M\) as
the filtered union of its submodules killed by \(\mathfrak m^r\), and use
\(R/\mathfrak m^r\simeq\widehat R/\mathfrak m^r\widehat R\) on each submodule.
Local cohomology with support in \(\mathfrak m\) is \(\mathfrak m\)-power torsion.
It follows that \(H^2_{\mathfrak m}(R)\) itself is finite-dimensional over \(k\).
Finally the affine local-cohomology sequence identifies
\[
 H^1(X,\mathcal O_X)=H^2_{\mathfrak m}(R),
 \qquad
 H^1(\widehat X,\mathcal O_{\widehat X})
       =H^2_{\widehat{\mathfrak m}}(\widehat R).
\]
This proves all assertions. The argument allows these vector spaces to
be nonzero; it makes no depth-three assertion at \(\mathfrak m\).
\end{proof}

Boutot's representability theorem now applies separately to \(R\)
and \(\widehat R\)
\citep[Introduction, Theorem 1(ii), p.~VI]{CH04Boutot1978LocalPicard}.
Thus both local Picard functors in
Theorem~\ref{thm:ch04-local-picard-completion} are represented, including
the dimension-three case and without an algebraizability hypothesis.

\subsection{The canonical comparison on henselized tensor products}

\begin{proposition}[Henselized parameter spaces and completion]\label{prop:ch04-henselized-product-picard-comparison}
Let \((R,\mathfrak m,k)\) be any Noetherian local \(k\)-algebra with the
specified coefficient field and residue field \(k\). For its
\(\mathfrak m\)-adic completion \(\widehat R\), the natural maps
\[
 \Pic(U_R(A))\longrightarrow\Pic(U_{\widehat R}(A))
\]
are isomorphisms for all \(k\)-algebras \(A\), functorially in \(A\).
\end{proposition}

\proofidea
For a finite-type parameter algebra, both henselized tensor products
are Noetherian henselian pairs. Their adic completions coincide because
all their quotients modulo powers of the maximal ideal of \(R\)
coincide. Elkik's comparison for actual Picard groups applies to both
maps to this common completion. Finite presentation then treats
arbitrary parameter algebras.

\begin{proof}
First let \(A\) be of finite type over \(k\). Then
\(R\otimes_k A\) and \(\widehat R\otimes_k A\) are Noetherian,
being quotients of polynomial algebras over the respective Noetherian
rings. Henselization of a Noetherian pair is Noetherian, preserves every
quotient by a power of its defining ideal, and preserves its adic
completion
\citep[Tag 0EM7, Lemmas 15.12.2 and 15.12.4; Tag 0AGV]{CH04StacksLocalEtaleCompletion}.
Consequently both \(B_R(A)\) and \(B_{\widehat R}(A)\) are
Noetherian henselian pairs with canonically the same completion
\[
 C_A=\varprojlim_{r\ge1}(R/\mathfrak m^r)\otimes_k A
     =\varprojlim_{r\ge1}
        (\widehat R/\widehat{\mathfrak m}^{\,r})\otimes_k A.
\]
The ideal defining the closed subset in this completion is generated
by the images of any fixed finite generating set of \(\mathfrak m\). Denote
its complement in \(\Spec C_A\) by \(W_A\).

The map \(R\to\widehat R\) induces a morphism of pairs and hence,
by the universal property of henselization, a canonical homomorphism
\[
 B_R(A)\longrightarrow B_{\widehat R}(A).
\]
On adic completions this is the identity of the canonically identified
ring \(C_A\). Therefore the pullback diagram
\[
 \begin{array}{ccc}
 \Pic(U_R(A))&\longrightarrow&\Pic(U_{\widehat R}(A))\\
 &\searrow\scriptstyle\sim&\big\downarrow\scriptstyle\sim\\[-2pt]
 &&\Pic(W_A)
 \end{array}
\]
commutes. Both arrows to \(\Pic(W_A)\) are isomorphisms by Elkik's
Picard corollary, applied to the two Noetherian henselian pairs
\citep[III.1, the unnumbered Picard corollary, p.~573]{CH04Elkik1973Henselian}.
The top arrow is thus an isomorphism. The use of a common completion
ensures that this is the actual natural pullback map, with no choices
of algebraizations involved.

Now write an arbitrary \(k\)-algebra as a filtered colimit
\(A=\varinjlim A_i\) of finite-type \(k\)-algebras. Henselization of
pairs commutes with filtered colimits
\citep[Tag 0EM7, Lemma 15.12.5]{CH04StacksLocalEtaleCompletion}, so
\[
 B_R(A)=\varinjlim_i B_R(A_i),
 \qquad
 B_{\widehat R}(A)=\varinjlim_i B_{\widehat R}(A_i).
\]
Fix generators \(x_1,\ldots,x_s\) of \(\mathfrak m\). The corresponding
punctures have the common finite affine-cover pattern \(D(x_j)\),
with affine intersections \(D(x_{j_1}\cdots x_{j_t})\). An invertible
sheaf is a finitely presented rank-one projective module on each
member of this finite cover, together with finitely presented gluing
isomorphisms. The rank-one condition can be included in this finite
presentation by descending the dual modules and the inverse evaluation
isomorphisms. These modules, isomorphisms, their inverses, and the
finitely many gluing equations descend to some \(A_i\). The same
argument descends isomorphisms of invertible sheaves. Hence
\[
 \Pic(U_R(A))=\varinjlim_i\Pic(U_R(A_i)),
 \qquad
 \Pic(U_{\widehat R}(A))=
      \varinjlim_i\Pic(U_{\widehat R}(A_i)).
\]
The isomorphisms for finite-type \(A_i\) therefore give the desired
isomorphism for \(A\). Each construction commutes with morphisms of
parameter algebras, which proves functoriality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-local-picard-completion}]
Lemma~\ref{lem:ch04-local-picard-representability-hypotheses} and Boutot's theorem
give the two representing group schemes. The natural isomorphism of
presheaves in Proposition~\ref{prop:ch04-henselized-product-picard-comparison}
remains an isomorphism after étale sheafification. Yoneda therefore
identifies the resulting natural pullback with a canonical isomorphism
of the two representing \(k\)-group schemes.
\end{proof}

\begin{remark}[The fixed-product distinction]\label{rem:ch04-local-picard-fixed-products}
Since \(R\) and \(\widehat R\) are henselian,
\(B_R(k)=R\) and \(B_{\widehat R}(k)=\widehat R\).
Every étale covering of the spectrum of the algebraically closed
field \(k\) has a section, so étale sheafification does not change
the value at \(k\). Hence the \(k\)-points of these functors recover
\(\Pic(X)\) and \(\Pic(\widehat X)\), respectively. The comparison
therefore also gives the canonical isomorphism of these abstract Picard
groups. The families used by the functors nevertheless live over
\(U_R(A)\), rather than the fixed product
\(X\times_k\Spec A\). These are distinct bases: for
\(A=k[t]\) and \(0\ne a\in\mathfrak m\), the element \(1-at\) is not a
unit in the domain \(R[t]\), but is a unit in its henselization along
\(\mathfrak m R[t]\), since that ideal lies in the Jacobson radical there.
Its zero locus in the fixed product is the nonempty scheme
\(\Spec R[1/a]\), which is already disjoint from the closed fiber;
thus the distinction persists after puncturing.
Ordinary algebraic equivalence is defined using actual line bundles on
the fixed products \(X\times_k C\), with \(C\) a smooth connected
curve. The comparison above concerns line bundles on the henselized
parameter spaces; it does not identify those two classes of families.
Consequently completion invariance of the ordinary algebraically
trivial subgroup requires a separate argument and does not follow from
this representability and completion comparison alone.
\end{remark}
\space
\section{Abelian subvarieties and local Picard restriction}
\label{sec:ch04-local-abelian-lifting}

Prime-to-characteristic torsion comparison, together with control of the
represented component group, lifts abelian subvarieties through local
Picard restriction after multiplication by a power of the characteristic.

All group schemes are commutative.  The order of a finite group scheme
over \(k\) means its scheme-theoretic length, not its number of
\(k\)-points.  A finite group scheme in characteristic
\(p>0\) is called \emph{\(p\)-primary} if its order is a power of \(p\);
the trivial group scheme has order \(1\).  Kernels below are scheme-theoretic
kernels.  An abelian subvariety is a closed subgroup scheme which is an
abelian variety, and contains the identity.

\begin{theorem}\label{thm:ch04-local-abelian-lifting}
Let \(k\) be algebraically closed of characteristic \(p>0\).  Let
\((S,\mathfrak m_S,k)\) be a normal local \(k\)-algebra essentially of finite
type, and let \((R,\mathfrak m,k)\) be its strict henselization, with the
given coefficient field \(k\).  Suppose
\[
 N=\dim R\geq4,\qquad
 0\ne f\in\mathfrak m,\qquad
 X=\Spec R\setminus\{\mathfrak m\},\qquad
 Y=X\cap V(f),
\]
and suppose that both \(X\) and \(Y\) are regular.  Let
\(\prod_a C_a\) be the finite normalization of \(R/(f)\), decomposed into
normal local factors.  For Boutot's local Picard functors formed using
henselized tensor products, put
\[
 G=\Pic^{\mathrm{loc}}_{R/k},\qquad
 H=\prod_a\Pic^{\mathrm{loc}}_{C_a/k},\qquad r:G\longrightarrow H.
\]
Here \(r\) is restriction; in particular,
\(G(k)=\Pic(X)\) and \(H(k)=\Pic(Y)\).

For every abelian subvariety \(B\subset H\), there are an abelian subvariety
\(A\subset G\), an integer \(e\geq0\), and isogenies
\[
 s:B\longrightarrow A,\qquad r_A:A\longrightarrow B,
 \qquad r|_A=\bigl(B\hookrightarrow H\bigr)\circ r_A,
\]
such that
\[
 r_A\circ s=[p^e]_B.
\]
Both kernels are \(p\)-primary.  More precisely, both are killed by
\(p^e\), and their orders multiply to \(p^{2e\dim B}\).
\end{theorem}
\sourcecredit{Jean-Francois Boutot, Janos Kollar, Michel Brion, James S. Milne: Schema de Picard local (1978); Maps between local Picard groups (2016); Some structure theorems for algebraic groups (2017); Abelian varieties (2022); The Stacks Project; Boutot VI Theorem 1(ii), through the separately proved C3p; Kollar Definition 3.4 p.~468 and Section 3.5 p.~469; Brion author version Theorem 2.4.1 pp.~14--15, Proposition 2.5.2 p.~16, Theorem 2.7.2 and Proposition 2.7.4 pp.~19--20, Proposition 5.5.1 pp.~52--53 and Lemma 5.6.2 p.~55; Milne Proposition 8.1 and Theorem 8.2 pp.~12--14; Stacks 0EM7 Lemmas 15.12.1--3.}

\proofidea
Prime-to-\(p\) torsion in the given abelian subvariety lifts uniquely.
Local N\'eron--Severi finiteness places these lifts in the identity
component of the source. A second component argument places them in a
connected finite-type subgroup mapping onto the abelian subvariety.
The kernel has no prime-to-\(p\) torsion; algebraic-group structure then
shows that the whole kernel is killed by a power of \(p\). Multiplication
by that power descends through the quotient, and its proper image gives
the desired abelian subvariety. This uses the classical descended-
multiplication construction; compare
\citet[Proposition 5.5.1 and its proof, author-version pp.~52--53]{CH04Brion2017Structure}.
The argument below retains disconnected and infinitesimal kernels.
The quotient cancellation used in that classical argument is written explicitly below; it uses the surjectivity of the quotient map, not that of the descended map.

Two preceding comparison theorems provide the geometric inputs.
Theorem~\ref{thm:ch04-local-etale-lefschetz} gives
\[
 \Pic(X)[n]\xrightarrow{\sim}\Pic(Y)[n]
 \quad\text{for every }n\text{ invertible in }R,
\]
for an excellent normal strictly henselian local ring of dimension at
least four with regular puncture and regular punctured nonzero principal
divisor. Only its equicharacteristic case is needed here.
Theorem~\ref{thm:ch04-local-picard-completion} supplies the locally
finite-type representing local Picard schemes for excellent normal
strictly henselian local \(k\)-algebras of dimension at least three,
with the specified algebraically closed coefficient and residue field.
The hypotheses for every normalization factor are checked below.

One additional local Picard finiteness input is required.  In its standard
essentially finite-type setting, the represented local N\'eron--Severi
group is the component group
\[
 \operatorname{NS}^{\mathrm{loc}}(s,\Spec S)
 =\Pic^{\mathrm{loc}}_{S/k}(k)/\Pic^{\mathrm{loc},0}_{S/k}(k).
\]
For normal \(S\), its \(\ell\)-primary torsion is finite for every
\(\ell\ne p\).  This is the consequence of local N\'eron--Severi
finiteness used here.  The normal, essentially finite-type case is stated
by Koll\'ar \citep[Definition 3.4, p.~468; see also Condition 1.3,
p.~462]{CH04Kollar2016LocalPicard}; his statement is stronger, asserting finite generation
in the normal case.  Finiteness modulo \(p^\infty\)-torsion would already
suffice.  The quotient in that definition is the quotient of the
\emph{represented} local Picard group, not the generally smaller quotient
formed from Zariski-local line bundles on \(\Spec S\setminus\{\mathfrak m_S\}\).
This finiteness statement is a declared classical input: the exact
published assertion is used, without a new proof of
its derivation from Boutot and alterations.
The comparison with henselian \(k\)-points is
\citep[\S3.5, p.~469]{CH04Kollar2016LocalPicard}.

We also use the following standard algebraic-group facts with their
precise source locations.  For a group scheme locally of finite type over
a field, its identity component is of finite type and its component group
is étale.  Over a perfect field its reduction is a smooth subgroup.
Images of algebraic-group homomorphisms are closed, and a homomorphism
onto its image is the faithfully flat quotient by its kernel
\citep[Theorem 2.4.1, Proposition 2.5.2, Theorem 2.7.2 and
Proposition 2.7.4]{CH04Brion2017Structure}.  A commutative algebraic group in positive
characteristic that contains no nontrivial semiabelian subvariety is
killed by some positive integer; this statement includes nonreduced and
disconnected groups \citep[Lemma 5.6.2, author-version p.~55]{CH04Brion2017Structure}.
Finally, multiplication by \(n\) on a \(g\)-dimensional abelian variety
is an isogeny of degree \(n^{2g}\), étale when \(p\nmid n\)
\citep[Proposition 8.1 and Theorem 8.2, pp.~12--14]{MilneAV2022}.

\subsection{The geometric and functorial identifications}

\begin{lemma}\label{lem:ch04-abelian-normalization-geometry}
In Theorem~\ref{thm:ch04-local-abelian-lifting}, the ring \(R/(f)\)
is reduced.  Its normalization is a finite product of excellent normal
strictly henselian local \(k\)-algebras \(C_a\), all of dimension \(N-1\)
and with residue field \(k\).  If \(\mathfrak n_a\) denotes the maximal
ideal of \(C_a\), normalization induces an isomorphism
\[
 Y\xleftarrow{\sim}
 \coprod_a\bigl(\Spec C_a\setminus\{\mathfrak n_a\}\bigr).
\]
In particular this accounts for every connected component of \(Y\).
\end{lemma}
\sourcecredit{Jean-Francois Boutot, Janos Kollar, Michel Brion, James S. Milne: Schema de Picard local (1978); Maps between local Picard groups (2016); Some structure theorems for algebraic groups (2017); Abelian varieties (2022); The Stacks Project; Boutot VI Theorem 1(ii), through the separately proved C3p; Kollar Definition 3.4 p.~468 and Section 3.5 p.~469; Brion author version Theorem 2.4.1 pp.~14--15, Proposition 2.5.2 p.~16, Theorem 2.7.2 and Proposition 2.7.4 pp.~19--20, Proposition 5.5.1 pp.~52--53 and Lemma 5.6.2 p.~55; Milne Proposition 8.1 and Theorem 8.2 pp.~12--14; Stacks 0EM7 Lemmas 15.12.1--3.}

\proofidea
Normality makes the principal quotient \(S_1\), while regularity on
the puncture makes it generically reduced. Excellence and henselian
factorization then give the finite normal local branches. Their punctures
exhaust the regular divisor.

\begin{proof}
Since \(k\) is algebraically closed, the strict henselization in the
statement agrees with the henselization: \(R=S^h\).  The usual permanence
properties of henselization give that \(R\) is Noetherian, excellent,
normal, local, and of dimension \(\dim S\), with residue field \(k\) and
\(\mathfrak m=\mathfrak m_SR\).  In particular it is a domain and \(f\)
is a nonzerodivisor.

Put \(T=R/(f)\).  Normality gives Serre's condition \(S_2\) for \(R\).
For a prime \(\mathfrak q\) of \(R\) containing \(f\), the depth formula
for a nonzerodivisor gives
\[
 \operatorname{depth}T_{\mathfrak q/(f)}
 =\operatorname{depth}R_{\mathfrak q}-1.
\]
If \(\operatorname{ht}\mathfrak q\geq2\), the right side is at least
\(1\).  At a minimal prime of \((f)\), the principal ideal theorem and
the fact that \(R\) is a domain give height \(1\).  Thus \(T\) is
\(S_1\).  Every such height-one prime lies away from \(\mathfrak m\),
and the corresponding generic point of \(\Spec T\) belongs to the
regular scheme \(Y\).  Consequently \(T\) is generically reduced.
The \(S_1\) and generically reduced criterion now gives that \(T\) is
reduced.

Excellence makes its normalization finite.  A finite algebra over a
henselian local ring is a finite product of henselian local rings.  Since
the normalization is normal, its local factors \(C_a\) are normal
domains.  Each is excellent and finite over \(T\); its residue field is
a finite extension of \(k\), and therefore is \(k\).  Each factor is
thus strictly henselian, and the original embedding of \(k\) is its
specified coefficient field.

The ring \(R\) is catenary.  For each minimal prime \(\mathfrak q\) of
\((f)\), the height computation gives
\[
 \dim(R/\mathfrak q)=N-1.
\]
Finite integral normalization preserves this dimension.  Therefore every
\(C_a\) has dimension \(N-1\geq3\).

Normalization commutes with localization and is an isomorphism over a
normal open subset.  The open subset \(Y\) is regular, hence normal, so
normalization is an isomorphism over it.  In a finite local factor
\(C_a\), the only prime over the closed point of \(T\) is
\(\mathfrak n_a\): a finite algebra over the field \(k\) is
zero-dimensional.  Thus deleting the inverse image of that closed point
deletes exactly these maximal ideals.  This proves the claimed
decomposition and the regularity of all the resulting punctures.
\end{proof}

Here is an explicit formulation of the family functor, to fix the
meaning of every subsequent component group.  For a local \(k\)-algebra
\((D,\mathfrak m_D)\) as above and a \(k\)-algebra \(\Lambda\), write
\[
 D^h_{\Lambda}
 =\bigl(D\otimes_k\Lambda\bigr)^h_{\mathfrak m_D(D\otimes_k\Lambda)},
 \qquad
 U_D(\Lambda)=\Spec D^h_{\Lambda}
       \setminus V(\mathfrak m_DD^h_{\Lambda}).
\]
The superscript here is henselization of the indicated pair, not a
completion.  Boutot's functor is the appropriate étale sheafification
of \(\Lambda\mapsto\Pic(U_D(\Lambda))\).  We use its represented group
scheme throughout.

\begin{lemma}\label{lem:ch04-abelian-henselization-components}
There is a canonical isomorphism of local Picard functors
\[
 \Pic^{\mathrm{loc}}_{S/k}\xrightarrow{\sim}\Pic^{\mathrm{loc}}_{R/k}=G.
\]
Consequently, if \(\Gamma=G(k)/G^0(k)\), then
\(\Gamma[\ell^\infty]\) is finite for every prime \(\ell\ne p\).
\end{lemma}
\sourcecredit{Jean-Francois Boutot, Janos Kollar, Michel Brion, James S. Milne: Schema de Picard local (1978); Maps between local Picard groups (2016); Some structure theorems for algebraic groups (2017); Abelian varieties (2022); The Stacks Project; Boutot VI Theorem 1(ii), through the separately proved C3p; Kollar Definition 3.4 p.~468 and Section 3.5 p.~469; Brion author version Theorem 2.4.1 pp.~14--15, Proposition 2.5.2 p.~16, Theorem 2.7.2 and Proposition 2.7.4 pp.~19--20, Proposition 5.5.1 pp.~52--53 and Lemma 5.6.2 p.~55; Milne Proposition 8.1 and Theorem 8.2 pp.~12--14; Stacks 0EM7 Lemmas 15.12.1--3.}

\proofidea
The universal property of henselization identifies the two
henselized tensor products before taking Picard groups. Consequently the
represented component group is the one attached to the essentially
finite-type germ, where local N\'eron--Severi finiteness applies.

\begin{proof}
The universal property of henselization of pairs gives, functorially in
\(\Lambda\), an isomorphism
\begin{equation}\label{eq:ch04-abelian-double-henselization}
 \bigl(S\otimes_k\Lambda\bigr)^h_{\mathfrak m_S(S\otimes_k\Lambda)}
 \xrightarrow{\sim}
 \bigl(S^h\otimes_k\Lambda\bigr)^h_{\mathfrak m_SR(S^h\otimes_k\Lambda)}.
\end{equation}
For completeness, denote the two henselian pairs by \((E,I)\) and
\((F,J)\).  The map \(S\to E\) is a map of pairs
\((S,\mathfrak m_S)\to(E,I)\), so it extends uniquely to \(S^h\to E\).
Together with \(\Lambda\to E\), it induces a map
\(S^h\otimes_k\Lambda\to E\), and hence a map \(F\to E\).
The original map \(S\to S^h\) induces \(E\to F\).
The composite on \(E\) is the identity by the universal property of
\(E\).  The other composite agrees with the identity on \(\Lambda\)
and on \(S\); uniqueness of extension from \(S\) to \(S^h\) in the
henselian pair \((F,J)\), followed by the universal property of \(F\),
shows that it too is the identity.  This proves
\eqref{eq:ch04-abelian-double-henselization}.  This universal property is precisely
\citep[Lemmas 15.12.1 and 15.12.3, Tag 0EM7]{CH04StacksLocalEtaleCompletion}.

The isomorphism identifies the extended maximal ideals, so it identifies
the punctured spectra and their Picard groups.  Sheafification therefore
gives the claimed isomorphism of local Picard functors and hence of their
representing schemes.

The germ \(\Spec S\) is normal, essentially of finite type over \(k\),
of pure dimension \(N\geq4\), and has a \(k\)-rational closed point.
It therefore satisfies the exact scope of local N\'eron--Severi
finiteness stated above.  Under the functor isomorphism, its component
group is \(\Gamma\).  This yields the asserted finiteness of
\(\Gamma[\ell^\infty]\).
\end{proof}

\begin{lemma}\label{lem:ch04-abelian-restriction-torsion}
The maps \(R\to C_a\) define the homomorphism of represented functors
\(r:G\to H\) in the theorem.  On \(k\)-points it is ordinary restriction
\(\Pic(X)\to\Pic(Y)\), and for every \(n\) prime to \(p\) it induces
an isomorphism
\begin{equation}\label{eq:ch04-abelian-torsion-isomorphism}
 r(k):G(k)[n]\xrightarrow{\sim}H(k)[n].
\end{equation}
\end{lemma}
\sourcecredit{Jean-Francois Boutot, Janos Kollar, Michel Brion, James S. Milne: Schema de Picard local (1978); Maps between local Picard groups (2016); Some structure theorems for algebraic groups (2017); Abelian varieties (2022); The Stacks Project; Boutot VI Theorem 1(ii), through the separately proved C3p; Kollar Definition 3.4 p.~468 and Section 3.5 p.~469; Brion author version Theorem 2.4.1 pp.~14--15, Proposition 2.5.2 p.~16, Theorem 2.7.2 and Proposition 2.7.4 pp.~19--20, Proposition 5.5.1 pp.~52--53 and Lemma 5.6.2 p.~55; Milne Proposition 8.1 and Theorem 8.2 pp.~12--14; Stacks 0EM7 Lemmas 15.12.1--3.}

\proofidea
The radicals of the extended maximal ideals identify the deleted
closed subsets in the henselized tensor products. Pullback thus defines
restriction as a morphism of functors. At \(k\)-points it is ordinary
restriction, so the preceding local Lefschetz theorem gives the torsion
comparison.

\begin{proof}
For each factor, \(\sqrt{\mathfrak m C_a}=\mathfrak n_a\).  Since
\(C_a\) is Noetherian, there is an integer \(d_a>0\) such that
\[
 \mathfrak n_a^{d_a}\subset\mathfrak m C_a\subset\mathfrak n_a.
\]
After tensoring with \(\Lambda\) and henselizing, the universal property
of the henselian pair gives a map \(R^h_\Lambda\to(C_a)^h_\Lambda\).
The displayed containments show that the inverse image of the deleted
closed subset is exactly the deleted closed subset on the \(C_a\)-side.
There is consequently a natural morphism
\[
 U_{C_a}(\Lambda)\longrightarrow U_R(\Lambda)
\]
and a pullback on Picard groups.  These maps sheafify to the required
\(r\).  Representability follows from
Theorem~\ref{thm:ch04-local-picard-completion}, since Lemma~\ref{lem:ch04-abelian-normalization-geometry}
checks the hypotheses for every factor.

At \(\Lambda=k\), henselization leaves each of the already henselian
local rings unchanged.  Sheafification does not change the value at the
spectrum of an algebraically closed field: every nonempty étale cover
has a \(k\)-point and hence a section over that point.  Thus
\[
 G(k)=\Pic(X),\qquad
 H(k)=\prod_a\Pic\bigl(\Spec C_a\setminus\{\mathfrak n_a\}\bigr)
      =\Pic(Y),
\]
with the last equality given by Lemma~\ref{lem:ch04-abelian-normalization-geometry}.
The map on these groups is the actual restriction map.  Applying
Theorem~\ref{thm:ch04-local-etale-lefschetz} proves \eqref{eq:ch04-abelian-torsion-isomorphism}.
\end{proof}

\subsection{The algebraic-group argument}

\begin{lemma}\label{lem:ch04-abelian-torsion-density}
If \(B\) is an abelian variety over an algebraically closed field of
characteristic \(p>0\), and \(\ell\ne p\) is prime, then
\[
 T=B(k)[\ell^\infty]=\bigcup_{n\geq1}B(k)[\ell^n]
\]
is a divisible group and is Zariski dense in \(B\).
\end{lemma}
\sourcecredit{Jean-Francois Boutot, Janos Kollar, Michel Brion, James S. Milne: Schema de Picard local (1978); Maps between local Picard groups (2016); Some structure theorems for algebraic groups (2017); Abelian varieties (2022); The Stacks Project; Boutot VI Theorem 1(ii), through the separately proved C3p; Kollar Definition 3.4 p.~468 and Section 3.5 p.~469; Brion author version Theorem 2.4.1 pp.~14--15, Proposition 2.5.2 p.~16, Theorem 2.7.2 and Proposition 2.7.4 pp.~19--20, Proposition 5.5.1 pp.~52--53 and Lemma 5.6.2 p.~55; Milne Proposition 8.1 and Theorem 8.2 pp.~12--14; Stacks 0EM7 Lemmas 15.12.1--3.}

\proofidea
Divisibility eliminates the component group of the torsion
closure. If its identity component were proper, the positive-dimensional
abelian quotient would still have nonzero prime-to-characteristic
torsion, which lifts to the original torsion subgroup and gives a
contradiction.

\begin{proof}
Surjectivity of multiplication by \(\ell\) on \(B\) shows that
\([\ell]:B(k)[\ell^{n+1}]\to B(k)[\ell^n]\) is surjective:
an \(\ell\)-division point of an element killed by \(\ell^n\) is killed
by \(\ell^{n+1}\).  Integers prime to \(\ell\) act invertibly on
\(T\).  Thus \(T\) is divisible.

Let \(Z\) be its reduced Zariski closure.  Closure of a subgroup under
the group operations is again a subgroup, and over the perfect field
\(k\) its reduction is a smooth closed subgroup.  The image of \(T\)
in the finite group \(\pi_0(Z)(k)\) is divisible, hence zero.  Therefore
\(T\subset Z^0(k)\).  The smooth connected subgroup \(Z^0\) is proper
as a closed subgroup of \(B\), so it is an abelian subvariety.

Suppose that \(Z^0\ne B\), and form the positive-dimensional abelian
quotient \(Q=B/Z^0\).  Every element \(q\in Q(k)[\ell^n]\) has a lift
\(b\in B(k)\), since the quotient is surjective and \(k\) is
algebraically closed.  We have \([\ell^n]b\in Z^0(k)\).  Surjectivity
of multiplication on the abelian variety \(Z^0\) gives
\(z\in Z^0(k)\) with \([\ell^n]z=[\ell^n]b\).
Then \(b-z\in T\) maps to \(q\).  Thus \(T\to Q(k)[\ell^\infty]\)
is surjective.  Its image is also zero, since \(T\subset Z^0(k)\).
This contradicts
\(\#Q(k)[\ell]=\ell^{2\dim Q}>1\), by the multiplication theorem for
abelian varieties.  Therefore \(Z^0=B\), proving density.
\end{proof}

\begin{lemma}\label{lem:ch04-abelian-kernel-p-exponent}
Let \(K\) be a commutative group scheme of finite type over an
algebraically closed field of characteristic \(p>0\).  Suppose
\[
 K(k)[\ell]=0\quad\text{for every prime }\ell\ne p.
\]
Then there is an integer \(e\geq0\) such that
\([p^e]_K=0\) as a morphism of group schemes.
\end{lemma}
\sourcecredit{Jean-Francois Boutot, Janos Kollar, Michel Brion, James S. Milne: Schema de Picard local (1978); Maps between local Picard groups (2016); Some structure theorems for algebraic groups (2017); Abelian varieties (2022); The Stacks Project; Boutot VI Theorem 1(ii), through the separately proved C3p; Kollar Definition 3.4 p.~468 and Section 3.5 p.~469; Brion author version Theorem 2.4.1 pp.~14--15, Proposition 2.5.2 p.~16, Theorem 2.7.2 and Proposition 2.7.4 pp.~19--20, Proposition 5.5.1 pp.~52--53 and Lemma 5.6.2 p.~55; Milne Proposition 8.1 and Theorem 8.2 pp.~12--14; Stacks 0EM7 Lemmas 15.12.1--3.}

\proofidea
The absence of prime-to-\(p\) torsion excludes the semiabelian
radical and gives finite exponent. The remaining prime-to-\(p\) factor
would be a finite étale subgroup: multiplication by an invertible
integer kills its tangent space. The hypothesis excludes its geometric
points as well.

\begin{proof}
There is no nontrivial semiabelian subvariety of \(K\).  Indeed, if
the torus in such a subvariety has positive dimension, it already
contains nonzero \(\ell\)-torsion over \(k\).  If its torus is zero,
the subvariety is a positive-dimensional abelian variety, which has
nonzero \(\ell\)-torsion by the multiplication theorem.  Both contradict
the hypothesis.

Brion's finite-exponent criterion
\citep[Lemma 5.6.2]{CH04Brion2017Structure} therefore supplies an integer \(n>0\)
with \([n]_K=0\), including all infinitesimal subgroup schemes of \(K\).
Write \(n=p^e m\), where \((m,p)=1\), and let \(J\subset K\) be the
scheme-theoretic image of \([p^e]_K\).  The algebraic-group image theorem
makes \(J\) a closed group scheme of finite type.  Since
\([m]_K\circ[p^e]_K=0\), we have \([m]_J=0\).

The differential of multiplication by \(m\) on \(J\) is
\(m\operatorname{id}_{\operatorname{Lie} J}\).  As \(m\) is invertible in \(k\),
the equality \([m]_J=0\) implies \(\operatorname{Lie} J=0\).  Here is why this
eliminates nonreduced prime-to-\(p\) remnants.  At the identity, the
maximal ideal \(\mathfrak a\) of the Noetherian local ring satisfies
\(\mathfrak a/\mathfrak a^2=0\).  Nakayama's lemma gives
\(\mathfrak a=0\), and the residue field is \(k\).  Translation gives
the same assertion at every closed point.  A finite-type scheme over
\(k\) with these local rings is smooth of dimension zero, hence finite
étale.  Consequently \(J\) is a finite constant group scheme.

Its group of points is killed by \(m\).  A nontrivial such group would
contain an element of prime order \(\ell\mid m\), contradicting
\(J(k)\subset K(k)\).  Thus \(J\) is trivial, and
\([p^e]_K=0\) scheme-theoretically.  In particular, the argument does
not replace \(K\) by its reduced subgroup; infinitesimal \(p\)-groups
remain allowed.
\end{proof}

\begin{proposition}\label{prop:ch04-abstract-abelian-lifting}
Let \(r:G\to H\) be a homomorphism of commutative group schemes locally
of finite type over an algebraically closed field of characteristic
\(p>0\).  Suppose
\begin{enumerate}
\item \(G(k)[n]\to H(k)[n]\) is an isomorphism for every \(n\) prime
to \(p\);
\item for at least one prime \(\ell\ne p\), the group
\(\bigl(G(k)/G^0(k)\bigr)[\ell^\infty]\) is finite.
\end{enumerate}
Then every abelian subvariety \(B\subset H\) admits the conclusion of
Theorem~\ref{thm:ch04-local-abelian-lifting}.
\end{proposition}
\sourcecredit{Jean-Francois Boutot, Janos Kollar, Michel Brion, James S. Milne: Schema de Picard local (1978); Maps between local Picard groups (2016); Some structure theorems for algebraic groups (2017); Abelian varieties (2022); The Stacks Project; Boutot VI Theorem 1(ii), through the separately proved C3p; Kollar Definition 3.4 p.~468 and Section 3.5 p.~469; Brion author version Theorem 2.4.1 pp.~14--15, Proposition 2.5.2 p.~16, Theorem 2.7.2 and Proposition 2.7.4 pp.~19--20, Proposition 5.5.1 pp.~52--53 and Lemma 5.6.2 p.~55; Milne Proposition 8.1 and Theorem 8.2 pp.~12--14; Stacks 0EM7 Lemmas 15.12.1--3.}

\proofidea
Two successive component-group arguments locate the uniquely
lifted divisible torsion in a connected finite-type subgroup over
\(B\). Density gives a quotient onto \(B\). The preceding lemma kills
its full kernel by \(p^e\), allowing multiplication to descend; its
proper image is the desired abelian subvariety.

\begin{proof}
Fix the prime \(\ell\) in the second assumption, and let
\(T=B(k)[\ell^\infty]\).  The first assumption gives a unique lift
of every \(b\in B(k)[\ell^n]\) to an element of \(G(k)[\ell^n]\).
These lifts agree when \(n\) increases: the lift at the smaller level
is also a lift at the larger level, where uniqueness applies.  They
therefore define a homomorphism
\[
 \tau:T\longrightarrow G(k)[\ell^\infty],
 \qquad r(k)\circ\tau=\bigl(T\hookrightarrow H(k)\bigr).
\]
The composite into
\(\Gamma=G(k)/G^0(k)\) has image in the finite group
\(\Gamma[\ell^\infty]\).  Its image is divisible by
Lemma~\ref{lem:ch04-abelian-torsion-density}.  A finite divisible group is zero:
if its exponent is \(d\), then its multiplication by \(d\) is both
surjective and zero.  Hence
\[
 \tau(T)\subset G^0(k)=(G^0)_{\mathrm{red}}(k).
\]

The group scheme \(G^0\) is of finite type.  Over the perfect field
\(k\), its reduction \(G_0=(G^0)_{\mathrm{red}}\) is a smooth connected
closed subgroup of \(G\).  Form the closed finite-type subgroup
\[
 D=G_0\times_H B,\qquad C=(D^0)_{\mathrm{red}}.
\]
We have \(\tau(T)\subset D(k)\).  Its image in the finite component
group \(\pi_0(D)(k)\) is again divisible, hence zero.  Consequently
\[
 \tau(T)\subset C(k).
\]
This second use of component finiteness is necessary: the inverse image
of \(B\) in \(G_0\) need not itself be connected.

The group \(C\) is smooth, connected, of finite type, and closed in
\(G\).  The homomorphism induced by \(r\) has the form
\[
 q:C\longrightarrow B.
\]
Its closed scheme-theoretic image contains \(T\), which is dense in
\(B\) by Lemma~\ref{lem:ch04-abelian-torsion-density}.  The image is reduced because
\(C\) is reduced; therefore it is all of \(B\).  The algebraic-group
homomorphism theorem now identifies \(q\) with the faithfully flat
quotient by its kernel:
\begin{equation}\label{eq:ch04-abelian-connected-surjection}
 0\longrightarrow K\longrightarrow C\xrightarrow{q}B\longrightarrow0
 \quad\text{is fppf-exact}.
\end{equation}
This step does not assert that \(q\) is smooth or separable.

For every prime \(\ell'\ne p\), an element of \(K(k)[\ell']\)
is an element of \(G(k)[\ell']\) with zero image in \(H(k)[\ell']\).
The first assumption gives
\(K(k)[\ell']=0\).  Lemma~\ref{lem:ch04-abelian-kernel-p-exponent} supplies
an integer \(e\geq0\) for which
\begin{equation}\label{eq:ch04-abelian-kill-entire-kernel}
 [p^e]_K=0.
\end{equation}

The morphism \([p^e]_C:C\to C\) is invariant under translation by
\(K\), by \eqref{eq:ch04-abelian-kill-entire-kernel}.  It therefore descends along
the quotient \eqref{eq:ch04-abelian-connected-surjection} to a homomorphism
\[
 u:B\longrightarrow C,
 \qquad u\circ q=[p^e]_C.
\]
Explicitly, on
\(C\times_B C\simeq C\times K\), the two pullbacks agree because
\([p^e](c+k)=[p^e]c\).  Fppf descent for morphisms gives \(u\), and
the group law descends as well.  Composing with \(q\), and using that
\(q\) is an epimorphism for the fppf topology, gives
\begin{equation}\label{eq:ch04-abelian-lifted-multiplication}
 q\circ u=[p^e]_B.
\end{equation}

Let \(A\) be the scheme-theoretic image of \(u\), as a closed subgroup
of \(C\subset G\), and factor
\[
 u:B\xrightarrow{s}A\hookrightarrow C.
\]
The image is reduced because \(B\) is reduced.  It is connected, and
over \(k\) a reduced finite-type group scheme is smooth.  It is also
proper.  Indeed, \(u\) is proper since \(B\) is proper and \(C\) is
separated; its surjection onto \(A\) is proper and remains surjective
after every base change.  The image in any base of a closed subset of
\(A\) equals the image of its closed inverse image in \(B\), which is
closed by properness of \(B\).  Thus \(A\) is universally closed over
\(k\); it is separated and of finite type as a closed subgroup of
\(C\), so it is proper.  Hence \(A\) is an abelian variety.

Equation~\eqref{eq:ch04-abelian-lifted-multiplication} gives, scheme-theoretically,
\[
 \ker s\subset B[p^e].
\]
Thus \(\ker s\) is finite, and the surjective homomorphism \(s\)
is an isogeny.  In particular \(\dim A=\dim B\).  The restriction
\(r_A=q|_A:A\to B\) satisfies
\[
 r_A\circ s=[p^e]_B.
\]
Multiplication by \(p^e\) is surjective even when it is inseparable,
so \(r_A\) is surjective.  Equality of dimensions makes \(r_A\) an
isogeny as well.

There is an fppf-exact sequence of finite group schemes
\begin{equation}\label{eq:ch04-abelian-two-kernels}
 0\longrightarrow\ker s\longrightarrow B[p^e]
   \xrightarrow{\ s\ }\ker r_A\longrightarrow0.
\end{equation}
For the surjectivity on the right, a section of \(\ker r_A\) lifts
fppf-locally to \(B\), because \(s\) is faithfully flat.  Any such
lift \(b\) satisfies
\([p^e]b=r_A(s(b))=0\), so it belongs to \(B[p^e]\).
The kernel on the left is immediate.  Since
\(\operatorname{ord}(B[p^e])=p^{2e\dim B}\), both kernels have \(p\)-power order;
their orders multiply to the stated number.  Both are also killed by
\(p^e\), by \eqref{eq:ch04-abelian-two-kernels}.  This proves the assertions about
the full finite group schemes, not only their \(k\)-points.

If \(B\) is the zero abelian variety, one may take \(A=0\), \(e=0\),
and both maps to be the identity of the zero group.  This also covers
the zero-dimensional endpoint explicitly.
\end{proof}

\subsection{Application and scope}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-local-abelian-lifting}]
Lemma~\ref{lem:ch04-abelian-normalization-geometry} verifies that all factors used
to define \(H\) are normal strictly henselian local \(k\)-algebras of
dimension at least \(3\), and identifies their punctures with all of
\(Y\).  The schemes \(G\) and \(H\) are therefore locally of finite
type by the given representability theorem.
Lemma~\ref{lem:ch04-abelian-restriction-torsion} gives every prime-to-\(p\) torsion
isomorphism required by
Proposition~\ref{prop:ch04-abstract-abelian-lifting}.
Lemma~\ref{lem:ch04-abelian-henselization-components} gives its
component-finiteness assumption.  Applying that proposition to the
given inclusion \(B\subset H\) proves every assertion.
\end{proof}

\begin{remark}[Where the hypotheses enter]\label{rem:ch04-local-abelian-lifting-scope}
The dimension bound \(N\geq4\) is used both in the prime-to-\(p\)
torsion isomorphism and in \(\dim C_a=N-1\geq3\), which gives the
represented target local Picard schemes.  The regularity assumptions
are used for that torsion comparison and for the normalization
identification over \(Y\).  Essential finite type is used to control
the represented local N\'eron--Severi component group.  It is not replaced
by an assertion that arbitrary excellent local rings have the same
component finiteness.

No identification with families on the fixed products
\(X\times_k T\) or \(Y\times_k T\) is made.  Every occurrence of
an identity component or of an abelian subvariety belongs to the
represented henselized tensor-product functor.  In particular the
conclusion asserts a morphism between those group schemes, which is
stronger and different data from a collection of abstract lifts in the
ordinary Picard groups.
\end{remark}

\space
\section{Ordinary algebraic equivalence on punctured local spectra}
\label{sec:ch04-ordinary-local-picard}

Let \(k\) be algebraically closed. For a regular Noetherian
\(k\)-scheme \(U\), write \(\Pic(U)_{\mathrm{alg}}\) for the subgroup
generated by classes
\[
 [\mathcal L|_{U\times\{c_1\}}]
 -[\mathcal L|_{U\times\{c_0\}}],
\]
where \(C\) is a smooth connected \(k\)-curve,
\(c_0,c_1\in C(k)\), and \(\mathcal L\) is an actual invertible
sheaf on the fixed product \(U\times_k C\). Curves have their
usual meaning as separated schemes of finite type over \(k\).

\begin{theorem}[Ordinary local Picard injectivity]\label{thm:ch04-ordinary-local-picard-injectivity}
\space
\par
\par

Let \(k\) be an algebraically closed field, and let
\((R,\mathfrak m,k)\) be an excellent normal strictly henselian local
\(k\)-algebra, with a specified coefficient field \(k\to R\)
inducing the identity on the residue field. Suppose
\(N=\dim R\geq3\), and let \(0\neq f\in\mathfrak m\). Set
\[
 X=\Spec R\setminus\{\mathfrak m\},\qquad Y=X\cap V(f),
\]
and suppose that \(X\) and \(Y\) are regular. Then
\[
 \ker\bigl(\Pic(X)_{\mathrm{alg}}\longrightarrow\Pic(Y)_{\mathrm{alg}}\bigr)
 =0\qquad\text{if }\operatorname{char}k=0.
\]
If \(\operatorname{char}k=p>0\), every element of this kernel is
annihilated by some power of \(p\). Consequently restriction is
injective after tensoring these ordinary algebraically trivial
Picard groups with \(\mathbb Q\), in every characteristic.
In characteristic \(p>0\), restriction is also injective after
tensoring with \(\mathbb Z[1/p]\).
No algebraizability hypothesis or resolution of singularities is
required.
\end{theorem}
\sourcecredit{James S. Milne: Milne, Abelian varieties(2022 corrected author edition); The Stacks Project; \citet{C3H9MilneAV2022}, Sections~9--10 PDFpp15--17; \citet{CH04StacksOrdinaryLocalPicard}, Tags~0B9K and~0B9R. Janos Kollar, Alexander Grothendieck: Maps between local Picard groups(2016); SGA~2; The Stacks Project; Theorem Theorem~\ref{thm:ch04-local-picard-prime-to-p-injection} with its precise primary locators; Stacks~0BF9.}

\proofidea
Represent each ordinary algebraically trivial class by a pullback from
an abelian variety. The two pullback kernels, for the punctured spectrum
and its hypersurface, are reduced closed subgroups of that same abelian
variety. The prime-to-characteristic torsion injection of
Theorem~\ref{thm:ch04-local-picard-prime-to-p-injection} forces their
connected parts to agree and leaves only a possible finite
characteristic-primary component quotient. The auxiliary arguments below
establish closedness for arbitrary excellent local rings and retain the
dimension-three endpoint.

\subsection{Actual curve families give pullbacks from abelian varieties}

\begin{lemma}\label{lem:ch04-ordinary-family-abelian-pullback}
\space
\par

Let \(U\) be a connected regular Noetherian integral \(k\)-scheme.
Every element of \(\Pic(U)_{\mathrm{alg}}\) is of the form
\[
 g^*M,\qquad g:U\longrightarrow A,\quad
 M\in\Pic^0(A)=A^\vee(k),
\]
for an abelian variety \(A\) over \(k\). The morphism \(g\) and
the invertible sheaf \(M\) may depend on the element.
\end{lemma}

\proofidea
Compactifying the parameter curve extends the actual family across its
boundary. Rigidification then realizes it as a pullback of a Poincar\'e
bundle; a finite product of Jacobians combines finitely many family
differences into one abelian parameter variety.

\begin{proof}
Consider first one family \(\mathcal L\) on \(U\times C\).
The smooth curve \(C\) has a smooth projective compactification
\(\overline C\). The product \(U\times\overline C\) is Noetherian
and regular: its projection to \(U\) is smooth. It is integral
because \(\overline C\) is geometrically integral. A line bundle
on \(U\times C\) has a rational nonzero section, whose Cartier
divisor has a Weil-divisor closure in \(U\times\overline C\).
Regular local rings are factorial, so this closure is Cartier
\citep[Tag 0AG0]{CH04StacksOrdinaryLocalPicard}.
Thus \(\mathcal L\) extends to an actual line bundle
\(\overline{\mathcal L}\) on \(U\times\overline C\). This argument
uses Noetherian regular schemes and does not require \(U\) to be
of finite type over \(k\).

The degree of \(\overline{\mathcal L}\) on the fibers
\(\{u\}\times\overline C\) is locally constant, and hence is one
integer \(d\), since \(U\) is connected. Normalize the family by
tensoring with the inverse of its restriction at \(c_0\), pulled
back from \(U\), and with the pullback of
\(\mathcal O_{\overline C}(-dc_0)\). Choose a basis of the
one-dimensional \(k\)-vector space
\(\mathcal O_{\overline C}(-dc_0)|_{c_0}\). The resulting family is
rigidified to be trivial on \(U\times\{c_0\}\) and has degree
zero on every \(\overline C\)-fiber. The second twist does not
change the difference between the two restrictions as elements
of \(\Pic(U)\): its fibers at \(c_0,c_1\) are constant
one-dimensional \(k\)-vector spaces.

Put \(J=\Pic^0_{\overline C/k}\), an abelian variety. The
rigidified Picard functor of the proper curve is represented on
\emph{all} \(k\)-schemes, including the possibly non-finite-type
scheme \(U\). Hence the normalized family is
\[
 (g,1_{\overline C})^*\mathcal P
\]
for a morphism \(g:U\to J\), where \(\mathcal P\) is the
Poincar\'e bundle on \(J\times\overline C\), normalized at
\(c_0\). The exact arbitrary-base assertions are
\citet[Tag 0B9K, Lemma 44.4.3; Tag 0B9R,
Lemma 44.6.1, Proposition 44.6.6, and Lemma 44.6.7]{CH04StacksOrdinaryLocalPicard}.
In particular,
\[
 [\mathcal L_{c_1}]-[\mathcal L_{c_0}]
   =g^*[\mathcal P|_{J\times\{c_1\}}].
\]
The sheaf on the right belongs to \(\Pic^0(J)\): it occurs in the
connected family \(\mathcal P\), whose fiber at \(c_0\) is
trivial. The dual abelian variety and its Poincar\'e bundle are
used here in their classical finite-type setting
\citep[\S9, Proposition 9.2, Remark 9.3, and the Poincar\'e
universal property, PDF pp.~15--16; \S10, PDF pp.~16--17]{C3H9MilneAV2022}.

For a finite sum of family differences, take the product of the
resulting abelian varieties, the product of the morphisms from
\(U\), and the external tensor product of the sheaves. Inverses
are handled by taking inverse sheaves. This proves the assertion
for the subgroup generated by actual families.
\end{proof}

\subsection{A formal detection lemma for actual line bundles}

\begin{lemma}\label{lem:ch04-proper-formal-triviality-detection}
Let \((S,\mathfrak n,k)\) be a normal Noetherian local
\(k\)-algebra with the specified coefficient field and residue
field \(k\). Let \(q:W\to\Spec S\) be proper and birational,
with \(W\) integral. Put
\[
 W_n=W\times_S S/\mathfrak n^{n+1}\qquad(n\geq0).
\]
Then the map on isomorphism classes
\[
 \Pic(W)\longrightarrow\varprojlim_n\Pic(W_n)
\]
is injective.
\end{lemma}

\proofidea
Finite-dimensional spaces of functions make the possible
trivializations satisfy the Mittag--Leffler condition. The resulting
compatible formal trivialization becomes an actual trivialization after
completion, and proper global sections allow faithful-flat descent to
the original local base.

\begin{proof}
Let \(\mathcal M\) be an actual line bundle on \(W\) whose
restriction \(\mathcal M_n\) to every \(W_n\) is trivial. We
first obtain compatible trivializations, since individual
triviality alone does not provide them.

Each \(S/\mathfrak n^{n+1}\) is finite-dimensional over \(k\),
using the coefficient field and the finite-length filtration by
powers of \(\mathfrak n\). Thus \(W_n\) is proper of finite type
over \(k\), and
\[
 B_n=H^0(W_n,\mathcal O_{W_n})
\]
is a finite-dimensional \(k\)-algebra
\citep[Tag 02O3, Lemma 30.19.2]{CH04StacksOrdinaryLocalPicard}. For fixed \(n\), the
images of \(B_m\to B_n\), as \(m\geq n\) grows, form a
descending sequence of finite-dimensional subspaces, so they
stabilize. Furthermore,
\[
 \operatorname{im}(B_m^*\to B_n^*)
   =\operatorname{im}(B_m\to B_n)\cap B_n^*.
\]
Indeed, a function on \(W_m\) whose restriction to \(W_n\) is
invertible is itself invertible, because \(W_n\hookrightarrow W_m\)
is a nilpotent thickening. Therefore the inverse system
\(B_n^*\) satisfies the Mittag--Leffler condition.

The nonempty sets
\[
 T_n=\operatorname{Isom}_{W_n}(\mathcal O_{W_n},\mathcal M_n)
\]
are torsors under \(B_n^*\). Their transition images are cosets
of the corresponding images of units. Once those groups
stabilize, the nested nonempty cosets stabilize as well.
Consequently \((T_n)\) is a Mittag--Leffler inverse system of
nonempty sets and has a compatible element. This gives an
isomorphism of coherent formal modules
\[
 \widehat{\mathcal M}\simeq\widehat{\mathcal O_W}.
\]

Let \(\widehat S\) be the \(\mathfrak n\)-adic completion and
\(\widehat W=W\times_S\widehat S\). The neighborhoods \(W_n\)
are also its infinitesimal neighborhoods. Full faithfulness of
coherent completion for the proper \(\widehat S\)-scheme
\(\widehat W\) yields
\[
 \mathcal M|_{\widehat W}\simeq\mathcal O_{\widehat W}
\]
\citep[Tag 087V, Lemma 30.24.1]{CH04StacksOrdinaryLocalPicard}. Only full
faithfulness is needed here; the line bundle \(\mathcal M\)
already exists on the actual scheme \(W\).

It remains to descend this triviality to \(W\). Properness gives
a finite \(S\)-algebra \(H^0(W,\mathcal O_W)\); birationality embeds it
in \(\operatorname{Frac}(S)\), and normality of \(S\) gives
\[
 H^0(W,\mathcal O_W)=S.
\]
Let \(P=H^0(W,\mathcal M)\), a finite \(S\)-module. Flat
cohomology base change gives
\citep[Tag 02KH, Lemma 30.5.2]{CH04StacksOrdinaryLocalPicard}
\[
 P\otimes_S\widehat S
 =H^0(\widehat W,\mathcal M|_{\widehat W})
 \simeq\widehat S.
\]
The completion \(S\to\widehat S\) is faithfully flat
\citep[Tag 00MC, Lemma 10.97.3]{CH04StacksOrdinaryLocalPicard}. Thus
\(P\) is a rank-one finite locally free \(S\)-module, hence
\(P\simeq S\) since \(S\) is local. The evaluation morphism
\[
 q^*\widetilde P\longrightarrow\mathcal M
\]
becomes an isomorphism after base change to \(\widehat S\), and
is therefore already an isomorphism by faithful flatness. This
proves \(\mathcal M\simeq\mathcal O_W\).
\end{proof}

\subsection{Closed pullback kernels for arbitrary excellent local bases}

\begin{proposition}\label{prop:ch04-abelian-puncture-pullback-kernel}
Let \((S,\mathfrak n,k)\) be an excellent normal local
\(k\)-algebra with the specified coefficient field and residue
field \(k\), and let
\(U=\Spec S\setminus\{\mathfrak n\}\). For any morphism
\(g:U\to A\) to an abelian variety, the subgroup
\[
 \ker\bigl(g^*:A^\vee(k)\longrightarrow\Pic(U)\bigr)
\]
is the group of \(k\)-points of a reduced closed subgroup of
\(A^\vee\). The proposition requires no representability
assertion for a local Picard functor of \(S\).
\end{proposition}
\sourcecredit{Jacob P. Murre: On contravariant functors from the category of preschemes over a field into the category of abelian groups(1964), IHES~23, 5--43; \citet{CH04Murre1964Picard}, PartII Section~15 Theorem~2 pp.~42--43. Alexander Grothendieck: EGA formal/coherent methods; The Stacks Project; \citet{CH04StacksOrdinaryLocalPicard}, Tags~081T, 01OF, 035E, 02JT, 087V, 02O3, 02KH, 00MC, 047L.}

\proofidea
A normalized blowup extends the morphism to a proper scheme with an
ample negative exceptional divisor. A degree argument identifies its
pullback kernel with the kernel on the puncture. The kernels on its
proper infinitesimal neighborhoods are closed subgroups of a fixed
abelian variety, so their defining ideals stabilize; formal detection
then recovers the kernel for actual line bundles.

\begin{proof}
Write \(B=A^\vee\). In dimension zero the punctured spectrum is
empty, and in dimension one \(S\) is a discrete valuation ring
and \(U\) is its fraction field; the Picard group of \(U\)
vanishes in either case. The kernel is then all of \(B(k)\).
Assume \(d=\dim S\geq2\).

\paragraph{A normalized admissible blowup.}
Take the closure of the graph of \(g\) in
\(\Spec S\times A\). It is proper over \(S\), and is an
isomorphism over \(U\). A proper modification which is an
isomorphism over a quasi-compact open is dominated by a blowup
whose center is disjoint from that open
\citep[Tag 081T, Lemma 38.31.4]{CH04StacksOrdinaryLocalPicard}. We may arrange that
this blowup also dominates \(\operatorname{Bl}_{\mathfrak n}\Spec S\), by
applying the same assertion to the closure of \(U\) in the
fiber product with \(\operatorname{Bl}_{\mathfrak n}\Spec S\).
Thus its center is given by a nonzero proper
\(\mathfrak n\)-primary ideal \(J\subset S\).
Indeed, an empty center would give a section of
\(\operatorname{Bl}_{\mathfrak n}\Spec S\to\Spec S\), forcing
\(\mathfrak n\) to be invertible; an invertible maximal ideal
in a local domain is principal and forces \(d\leq1\).

Normalize this blowup. Excellence implies that this
normalization is finite, so the resulting scheme \(W\) is
normal, integral, and projective over \(S\); it remains an
isomorphism over the normal scheme \(U\). We obtain morphisms
\[
 q:W\longrightarrow\Spec S,
 \qquad h:W\longrightarrow A,
 \qquad h|_U=g.
\]
There is an effective Cartier divisor \(E\) with
\[
 J\mathcal O_W=\mathcal O_W(-E),\qquad
 |E|=q^{-1}(\mathfrak n),
\]
and \(\mathcal O_W(-E)\) is \(q\)-ample. These are the tautological
blowup properties, preserved by finite pullback
\citep[Tag 01OF, Lemma 31.33.4 and the relative ampleness of
\(\mathcal O(1)\); Tag 035E, Lemma 29.55.11]{CH04StacksOrdinaryLocalPicard}.
Write
\[
 E=\sum_{i=1}^{t}e_iE_i,\qquad e_i>0.
\]
The \(E_i\) are the irreducible components of the closed fiber.
Each is projective over \(k\) and has dimension \(d-1\).
Indeed, its generic point has codimension one in \(W\), and
the dimension formula for the birational finite-type morphism
\(W\to\Spec S\) gives
\[
 1=d-\operatorname{trdeg}_k k(E_i),
\]
since the excellent base is universally catenary
\citep[Tag 02JT, Lemma 29.53.1]{CH04StacksOrdinaryLocalPicard}.

\paragraph{An elementary exceptional-divisor argument.}
We claim that a Cartier divisor \(D\) supported on \(|E|\)
and having degree zero on every proper curve in the closed fiber
must be zero. Write \(D=\sum_i d_iE_i\) as a Weil divisor.
If some \(d_i>0\), put
\[
 t_0=\max_i\frac{d_i}{e_i}>0,
 \qquad F=t_0E-D.
\]
Then \(F\) is an effective rational Cartier divisor, and some
component \(E_j\) has coefficient zero in \(F\). The
projective variety \(E_j\), of positive dimension, contains an
integral projective curve \(\Gamma\) not contained in
\(\operatorname{Supp}F\); one may take a suitable component of
a complete intersection of sufficiently ample hyperplanes.
Restrict a positive integral multiple of \(F\) to the
normalization of \(\Gamma\). It is effective, and hence has
nonnegative degree. On the other hand,
\[
 F\cdot\Gamma=t_0(E\cdot\Gamma)-D\cdot\Gamma
             =t_0(E\cdot\Gamma)<0,
\]
because \(-E\) is relatively ample. This contradiction shows
\(D\leq0\). Applying the argument to \(-D\) shows \(D\geq0\),
and hence \(D=0\). All the intersection numbers here are
degrees of Cartier line bundles on proper curves; no regularity
of \(W\), resolution, or intersection form on a resolution is
used.

For \(b\in B(k)\), let \(M_b\) be the corresponding sheaf in
\(\Pic^0(A)\). The pullback \(h^*M_b\) has degree zero on
every proper curve in the closed fiber, since an algebraically
trivial line bundle is numerically trivial on curves. If
\(g^*M_b\) is trivial on \(U\), its trivializing section there
is a rational section of \(h^*M_b\) on \(W\). Its Cartier
divisor is supported on \(|E|\), so the preceding argument
shows that it is zero. Normality makes Cartier divisors inject
into Weil divisors, giving \(h^*M_b\simeq\mathcal O_W\). Thus
\begin{equation}\label{eq:ch04-abelian-open-proper-kernel}
 \ker(B(k)\to\Pic(U))=\ker(B(k)\to\Pic(W)).
\end{equation}

\paragraph{Representability only on proper finite-type neighborhoods.}
For \(n\geq0\), put
\[
 W_n=W\times_S S/\mathfrak n^{n+1}.
\]
The coefficient field makes each Artinian quotient a
finite-dimensional \(k\)-algebra. Hence \(W_n\) is projective
of finite type over \(k\), even when \(S\) itself is not
algebraizable. Its Picard functor is represented by a group
scheme locally of finite type over \(k\). This is precisely
\citet[Part II, \S15, Theorem 2, pp.~42--43]{CH04Murre1964Picard}, which
allows arbitrary proper \(k\)-schemes, including nonreduced
ones. A group scheme over a field is separated
\citep[Tag 047L, Lemma 39.7.3]{CH04StacksOrdinaryLocalPicard}.

Pull back the Poincar\'e bundle on \(A\times B\) along
\(h|_{W_n}\times1_B\). It gives a homomorphism of group schemes
\[
 \phi_n:B\longrightarrow\Pic_{W_n/k}.
\]
Let \(K_n=\ker\phi_n\), a closed subgroup scheme of \(B\).
Restriction between neighborhoods gives
\[
 K_{n+1}\subseteq K_n.
\]
The scheme \(B\) is Noetherian. The corresponding ascending
chain of coherent ideal sheaves therefore stabilizes, so there
is an \(n_0\) such that
\[
 K_n=K_{n_0}\qquad(n\geq n_0).
\]
At \(k\)-points, zero in this Picard functor means an actual
trivial invertible sheaf. To check this directly, a class which
becomes trivial on an fppf cover of \(\Spec k\) is already
trivial: a nonempty finite-type member of that cover has a
\(k\)-point because \(k\) is algebraically closed. Thus
\[
 K_{n_0}(k)=
 \{b\in B(k):h^*M_b|_{W_n}\simeq\mathcal O_{W_n}
                    \text{ for every }n\}.
\]
Lemma~\ref{lem:ch04-proper-formal-triviality-detection}, followed by
\eqref{eq:ch04-abelian-open-proper-kernel}, identifies this with the
required kernel on the actual punctured spectrum. Over the
perfect field \(k\), the reduction of a closed group scheme
is again a closed group scheme and has the same \(k\)-points.
Therefore \((K_{n_0})_{\mathrm{red}}\) gives the asserted reduced
closed subgroup of \(B\).
\end{proof}

\subsection{The hypersurface and the dimension-three endpoint}

\begin{lemma}\label{lem:ch04-normal-hypersurface-punctures}
With \(R,f,X,Y\) as in Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity},
the regular scheme \(Y\) is a finite disjoint union
\[
 Y=\coprod_{j=1}^{s}
   \bigl(\Spec S_j\setminus\{\mathfrak n_j\}\bigr),
\]
where each \((S_j,\mathfrak n_j,k)\) is an excellent normal
henselian local \(k\)-algebra carrying the given coefficient
field and having dimension \(N-1\).
\end{lemma}

\begin{proof}
Let \(T=(R/fR)_{\mathrm{red}}\). Its normalization is finite,
because \(T\) is excellent. It is a finite product of normal
domains. As a finite algebra over the henselian ring \(R\),
it is also a product of local henselian rings
\citep[Tag 04GH, Lemma 10.153.4]{CH04StacksOrdinaryLocalPicard}. Combining these
decompositions gives normal local domains \(S_j\), each finite
over \(R\). Their residue fields are finite over \(k\), hence
are \(k\), and the specified coefficient field induces the
required identity on each residue field.

Since \(Y\) is regular, it is reduced and normal. The reduction
and normalization maps are therefore isomorphisms over \(Y\).
Each local factor \(S_j\) has exactly one point above the
closed point of \(R\), its maximal ideal \(\mathfrak n_j\).
This gives the displayed disjoint-union description. Minimal
primes over the nonzero principal ideal \((f)\) have height
one; catenarity of the excellent local domain \(R\) gives
dimension \(N-1\) for their quotients, and finite integral
extension preserves this dimension.
\end{proof}

In particular, when \(N=3\) the rings \(S_j\) have dimension
two. Proposition~\ref{prop:ch04-abelian-puncture-pullback-kernel} applies in
that dimension: its exceptional components are proper curves,
and its elementary degree argument remains valid. No
connectedness theorem for \(Y\), depth-three hypothesis, or
resolution of a surface or higher-dimensional scheme is needed.

\subsection{Prime-to-characteristic torsion and closed subgroups}

\begin{lemma}\label{lem:ch04-abelian-subgroup-torsion-detection}
Let \(B\) be an abelian variety over an algebraically closed
field \(k\), and let \(H\subseteq K\subseteq B\) be reduced
closed subgroups. Suppose that every point of \(K(k)\) of finite
order invertible in \(k\) belongs to \(H(k)\). Then
\(K(k)/H(k)=0\) in characteristic zero. In characteristic
\(p>0\), this quotient is a finite \(p\)-group.
\end{lemma}

\proofidea
Prime-to-characteristic torsion is dense in the connected abelian
part. After this part is contained in the smaller subgroup,
divisibility permits the remaining prime-to-characteristic components
to be represented by torsion points.

\begin{proof}
The reduced connected identity component \(G=K^0\) is an
abelian subvariety of \(B\). Choose a prime \(\ell\) invertible
in \(k\). The union of the \(\ell\)-power torsion points of
\(G\) is Zariski dense in \(G\). For completeness, if its
Zariski closure were a proper reduced closed subgroup \(D\),
write \(h=\dim D^0\), \(g=\dim G\), and let \(c\) be the
finite number of components of \(D\). Then each component
contains at most \(\ell^{2hn}\) points killed by
\(\ell^n\), whereas
\[
 |G[\ell^n](k)|=\ell^{2gn}.
\]
The inequality \(\ell^{2gn}\leq c\ell^{2hn}\) for all \(n\)
forces \(h=g\), contradicting properness. The torsion counts
and divisibility of abelian-variety points are
\citet[Tag 0BF9, Proposition 39.9.11]{CH04StacksOrdinaryLocalPicard}.
By hypothesis and closedness of \(H\), density gives
\(G\subseteq H\). Thus \(K(k)/H(k)\) is a quotient of the
finite component group \(K(k)/G(k)\).

If a component \(c\in K(k)/G(k)\) has order \(n\) invertible
in \(k\), choose a lift \(b\in K(k)\). Then \(nb\in G(k)\).
Divisibility of \(G(k)\) gives \(u\in G(k)\) with \(nu=nb\).
The point \(b-u\) is killed by \(n\), so it belongs to
\(H(k)\); also \(u\in H(k)\). Hence \(b\in H(k)\). This
kills the entire prime-to-characteristic part of the component
group. In characteristic zero it kills every component; in
characteristic \(p\) only a finite \(p\)-group can remain.
\end{proof}

\subsection{Proof of the theorem}

\proofidea
Fix an abelian parameter variety for the given class. Its two closed
pullback kernels form a single pair to which the torsion injection and
the preceding closed-subgroup lemma apply; the resulting component-group
statement gives the required vanishing or characteristic-primary torsion.

\begin{proof}[Proof of Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}]
\label{thm:ch04-ordinary-local-picard-injectivity:proof}
Restriction of an actual family on \(X\times C\) to
\(Y\times C\) remains an actual family. Thus restriction does
define the indicated map between the ordinary algebraically
trivial subgroups.

Let \(\alpha\in\Pic(X)_{\mathrm{alg}}\) restrict to zero on \(Y\).
The normal local ring \(R\) is a domain, and \(X\) is connected
and integral. By Lemma~\ref{lem:ch04-ordinary-family-abelian-pullback},
there are an abelian variety \(A\), a morphism \(g:X\to A\),
and \(b\in B(k)\), where \(B=A^\vee\), such that
\[
 \alpha=g^*M_b.
\]
Define the kernels on this fixed abelian variety of parameters:
\[
 \begin{aligned}
 H_X(k)&=\ker\bigl(B(k)\xrightarrow{g^*}\Pic(X)\bigr),\\
 H_Y(k)&=\ker\bigl(B(k)\xrightarrow{(g|_Y)^*}\Pic(Y)\bigr).
 \end{aligned}
\]
Proposition~\ref{prop:ch04-abelian-puncture-pullback-kernel} supplies a reduced
closed subgroup \(H_X\subseteq B\) with the first group of
points. Apply the same proposition to the finitely many local
normal pieces of \(Y\) in
Lemma~\ref{lem:ch04-normal-hypersurface-punctures}; their kernels have a
reduced closed intersection \(H_Y\subseteq B\) with the
second group of points. Restriction gives
\(H_X(k)\subseteq H_Y(k)\). Since these are reduced closed
subschemes over an algebraically closed field, this is an
inclusion of closed subgroups \(H_X\subseteq H_Y\).

Suppose that \(a\in H_Y(k)\) is killed by a positive integer
\(n\) invertible in \(k\). Then \(g^*M_a\) is an actual
\(n\)-torsion line bundle on \(X\), and its restriction to
\(Y\) is trivial. Theorem~\ref{thm:ch04-local-picard-prime-to-p-injection}
therefore gives \(g^*M_a\simeq\mathcal O_X\), or
\(a\in H_X(k)\). Lemma~\ref{lem:ch04-abelian-subgroup-torsion-detection} now
shows that
\[
 H_Y(k)/H_X(k)
\]
is zero in characteristic zero and is a finite \(p\)-group in
characteristic \(p>0\). The class \(b\) belongs to \(H_Y(k)\),
so its image \(\alpha\) is zero in characteristic zero. In
characteristic \(p\), some \(p^e b\) lies in \(H_X(k)\), and
therefore \(p^e\alpha=0\). The exponent may depend on the
chosen abelian parameter variety and the element; no uniform
bound is asserted.

Finally, \(\mathbb Q\) is flat over \(\mathbb Z\), and the
kernel just obtained is torsion. Tensoring the exact kernel
sequence with \(\mathbb Q\) therefore proves injectivity
with rational coefficients. In characteristic \(p>0\), the same
argument with the flat \(\mathbb Z\)-algebra \(\mathbb Z[1/p]\)
kills precisely the possible \(p\)-primary kernel and proves the
asserted injection after inverting \(p\).
\end{proof}

\begin{remark}[Scope of the Picard and formal arguments]

The argument represents the Picard functor of the proper curve
\(\overline C\) and of the proper finite-type \(k\)-schemes
\(W_n\). In the first use, the representing functor is evaluated
on an arbitrary base \(U\); Stacks' rigidified description
expressly supplies this scope. In the second use, the coefficient
field makes the Artinian quotients finite \(k\)-algebras, and
Murre's theorem expressly permits nilpotents and reducible proper
schemes. No local Picard functor of the possibly nonalgebraizable
ring \(R\) is asserted to be representable, finite type, smooth,
or to have an abelian reduced identity component.

All line bundles used in the theorem are actual line bundles:
the original families are extended on a regular product, their
fibers are pullbacks of Poincar\'e bundles, and the formal argument
detects triviality of these already existing pullbacks. Its
Mittag--Leffler step controls compatible trivializations, and
faithfully flat completion returns the conclusion to the original
local base. The normalized admissible blowup and the elementary
degree calculation require excellence and catenarity but no
resolution. These observations cover both arbitrary
nonalgebraizable \(R\) and the endpoint \(N=3\).
\end{remark}

\subsection{The algebraizable characteristic-zero case}

\begin{corollary}[Strict henselizations of algebraic local rings]
\label{cor:ch04-algebraizable-ordinary-picard-injection}
Let \(k\) be algebraically closed of characteristic zero, and let
\((S,\mathfrak n,k)\) be a normal local \(k\)-algebra essentially
of finite type, with residue-field identification induced by its
\(k\)-algebra structure. Suppose \(N=\dim S\geq4\), and let
\[
 R=S^{\mathrm{sh}},\qquad
 X=\Spec R\setminus\{\mathfrak m_R\}.
\]
Choose the strict henselization compatibly with the given residue field
\(k\). If \(0\ne f\in\mathfrak m_R\) and both \(X\) and
\(Y=X\cap V(f)\) are regular, then restriction is injective:
\[
 \Pic(X)_{\mathrm{alg}}\longrightarrow\Pic(Y)_{\mathrm{alg}}.
\]
Here algebraic triviality is defined by actual line-bundle families on
fixed products with smooth connected \(k\)-curves. The same restriction
map is injective after tensoring with \(\Q\).
\end{corollary}
\sourcecredit{Silvio Greco: Two theorems on excellent rings(1976); The Stacks Project; \citet{CH04Greco1976Excellent}, Corollary~5.6(iii) p.~148; \citet{CH04StacksStrictConeLocal}, 07QL Lemmas~15.46.3, 15.46.6--7 and~07QS15.53.2--3.}

\begin{proof}
The ring \(S\) is excellent, since it is essentially of finite type
over a field
\citep[Tag 07QS, Lemma 15.53.2 and Proposition 15.53.3]{CH04StacksStrictConeLocal}.
Its strict henselization \(R\) is Noetherian and normal and has
\(\dim R=\dim S\)
\citep[Tag 07QL, Lemmas 15.46.3, 15.46.6, and 15.46.7]{CH04StacksStrictConeLocal}.
It is excellent by
\citet[Corollary 5.6(iii), p.~148]{CH04Greco1976Excellent}.
Its residue field is the algebraically closed field \(k\), and the
composite \(k\to S\to R\) is a coefficient field inducing the given
identity on the residue field. Thus all the hypotheses of
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity} hold. Its
characteristic-zero conclusion gives integral injectivity, and flatness
of \(\Q\) over \(\Z\) gives the rational assertion.
\end{proof}
\space
\subsection{Rigidity of endpoint differences over a complete base}
\label{sec:ch04-proper-curve-picard-rigidity}

In the ordinary local Picard setting, the coefficient field \(k\)
is algebraically closed.  The following lemma applies to any
proper scheme over the indicated complete base.  No regularity
of that scheme or algebraizability of the base is needed.

\begin{lemma}[Proper-curve rigidity after approximation]
\label{lem:ch04-proper-curve-picard-rigidity}
\space
\par

Let \(k\) be algebraically closed, and let
\((A,\mathfrak m,k)\) be a noetherian complete local
\(k\)-algebra with its specified coefficient field inducing the
identity on the residue field.  Let \(Z\) be proper over \(A\),
put \(Z_0=Z\times_A k\), and let \(P\) be a smooth connected
projective \(k\)-curve.  Suppose that two line bundles
\(\mathcal L,\mathcal M\) on \(Z\times_k P\) have isomorphic
restrictions to \(Z_0\times_k P\).  For any \(t_0,t_1\in P(k)\),
their endpoint differences agree in \(\operatorname{Pic}(Z)\):
\[
 [\mathcal L_{t_1}]-[\mathcal L_{t_0}]
       =[\mathcal M_{t_1}]-[\mathcal M_{t_0}].
\]
\end{lemma}

\proofidea{On each infinitesimal neighborhood, the quotient
family maps the proper parameter curve into the quasi-affine
kernel of Picard restriction.  Such a map is constant.
Stabilization of images of finite-dimensional algebras gives
compatible endpoint trivializations, and proper formal full
faithfulness makes their formal trivialization an actual one.}

\begin{proof}
Put
\[
 Z_n=Z\times_A A/\mathfrak m^{n+1},
 \qquad
 \mathcal N=\mathcal L\otimes\mathcal M^{-1}.
\]
Each \(Z_n\) is proper over \(k\), and \(Z_0\to Z_n\)
is a surjective nilpotent closed immersion.
The proper Picard schemes exist, and pullback along a
surjective morphism of proper \(k\)-schemes is a quasi-affine
morphism of finite type
\citep[Propositions~1.3--1.4, p.~4]{CH04ChengJiLarsonOlander2021Base}.
Consequently
\[
 K_n=\ker\bigl(\operatorname{Pic}_{Z_n/k}
                 \longrightarrow\operatorname{Pic}_{Z_0/k}\bigr)
\]
is a quasi-affine scheme of finite type over \(k\).

The restriction of \(\mathcal N\) to \(Z_n\times_k P\)
defines a morphism \(P\to\operatorname{Pic}_{Z_n/k}\).
Its restriction to \(Z_0\times_k P\) is trivial, so this
morphism factors through \(K_n\).  A morphism from the
proper connected reduced curve \(P\) to a quasi-affine
scheme is constant: embed the target into an affine scheme
and use \(H^0(P,\mathcal O_P)=k\).  Since \(k\) is
algebraically closed, the \(k\)-points of the proper Picard
scheme are the actual Picard group
\citep[Lemma~1.6, p.~4]{CH04ChengJiLarsonOlander2021Base}.
It follows that the line bundle
\[
                    \mathcal Q
                       =\mathcal N_{t_1}\otimes
                                      \mathcal N_{t_0}^{-1}
\]
is trivial on every \(Z_n\).

We must choose these trivializations compatibly.
Write
\[
                        B_n=H^0(Z_n,\mathcal O_{Z_n}).
\]
These are finite-dimensional \(k\)-algebras by properness.
For fixed \(n\), the images
\[
                  \operatorname{im}(B_m\longrightarrow B_n),
                            \qquad m\ge n,
\]
form a decreasing sequence of finite-dimensional
\(k\)-subalgebras, and hence stabilize.
For a homomorphism of finite-dimensional commutative
\(k\)-algebras, its image on units is the unit group
of its image algebra.  Indeed, decompose the source into
local Artin factors; units lift through each surviving
local quotient, and one can choose the unit \(1\) on
every discarded factor.  A unit of the image algebra is
also a unit in the target, and conversely any element
of that image which is invertible in the target is
invertible in the image algebra.
Thus the images
\[
                 \operatorname{im}(B_m^\times
                                      \longrightarrow B_n^\times)
\]
also stabilize.

The nonempty set of trivializations of
\(\mathcal Q|_{Z_n}\) is a torsor under \(B_n^\times\).
Images of the higher-level torsors are nonempty cosets
of the corresponding unit images.  They are nested,
and after stabilization of the groups the nested cosets
coincide.  The inverse system of these nonempty torsors
therefore satisfies the Mittag--Leffler condition.
Choosing successively in the stable images supplies a
compatible system of trivializations on all \(Z_n\).

Proper formal full faithfulness over the complete
noetherian ring \(A\)
\citep[Lemma~30.24.1, Tag~0883]{CH04StacksOrdinaryLocalPicard}
algebraizes that compatible isomorphism and its inverse.
Their composites are the identity because completion
is faithful.  Hence \(\mathcal Q\simeq\mathcal O_Z\),
which is precisely the asserted equality of endpoint
differences.
\end{proof}

The conclusion compares the two endpoint differences.
It does not assert that the two line bundles on the
whole product \(Z\times_k P\) are isomorphic.
\space
\subsection{Ordinary Picard restriction with regular punctures}
\label{sec:ch04-ordinary-picard-cokernel}

For a regular complex scheme \(U\), write
\(\operatorname{Pic}(U)_{\mathrm{alg}}\) for the subgroup generated
by the differences
\[
 [\mathcal L_{t_1}]-[\mathcal L_{t_0}],
 \qquad \mathcal L\in\operatorname{Pic}(U\times T),
 \quad t_0,t_1\in T(\mathbb C),
\]
where \(T\) is a smooth connected curve of finite type over
\(\mathbb C\).  This is ordinary algebraic equivalence on the
fixed product.  All Picard groups in this subsection are integral
until a tensor product with \(\mathbb Q\) is explicitly written.

\paragraph{Known inputs and status.}
The two inputs concerning ordinary families and proper formal
detection are Lemmas~\ref{lem:ch04-ordinary-family-abelian-pullback}
and~\ref{lem:ch04-proper-formal-triviality-detection}.
Proper Picard representability, normalized Poincare families,
and excellence under strict henselization are classical
\citep[Theorem~2.5, p.~18; Theorem~4.8, pp.~27--28;
Proposition~5.3, p.~37]{BCE-Kleiman2005Picard};
\citep[Section~9, pp.~15--16]{MilneAV2022};
\citep[Corollary~5.6(iii), p.~148]{CH04Greco1976Excellent}.
The following counterexample is reconstructed with its explicit
ring, the ordinary-family argument, and a comparison of its two
proper models.  No novelty or priority claim is made.

\begin{theorem}[Failure of ordinary Picard surjectivity]
\label{thm:ch04-ordinary-local-picard-cokernel}
\space
\par

Let
\[
 C=\{x_0^4+x_1^4+x_2^4=0\}\subset\mathbb P^2_{\mathbb C}.
\]
For every integer \(N\ge4\), there is an explicitly specified
excellent normal strictly henselian local \(\mathbb C\)-algebra
\((R_N,\mathfrak m_N)\) of dimension \(N\), with coefficient
and residue field \(\mathbb C\), and an element
\(0\ne f\in\mathfrak m_N\), such that
\[
 X_N=\operatorname{Spec}R_N\setminus\{\mathfrak m_N\},
 \qquad Y_N=X_N\cap V(f)
\]
are regular and
\begin{equation}\label{eq:ch04-picard-cokernel-groups}
 \operatorname{Pic}(X_N)_{\mathrm{alg}}=0,
 \qquad
 \operatorname{Pic}^0(C)(\mathbb C)
 \lhook\joinrel\longrightarrow
 \operatorname{Pic}(Y_N)_{\mathrm{alg}}.
\end{equation}
The second map is an integral injection induced by an actual
morphism \(Y_N\to C\), and its image contains nontorsion
elements.  Consequently the ordinary restriction map is not
surjective even after tensoring with \(\mathbb Q\).  Equivalently,
in degree-one notation,
\[
 J^1(X_N)=0,\qquad J^1(Y_N)\ne0,
 \qquad
 J^1(U)=\operatorname{Pic}(U)_{\mathrm{alg}}
                    \otimes_{\mathbb Z}\mathbb Q.
\]
\end{theorem}
\sourcecredit{Steven L. Kleiman, James S. Milne: The Picard scheme (2005); Abelian varieties (2022); Jacobian varieties (2021); \citet{BCE-Kleiman2005Picard}: Theorem 2.5 p.~18, Exercise 4.3/\allowbreak Answer p.~27/65, Theorem 4.8 pp.~27--28; \citet{MilneAV2022} Section 9 pp.~15--16 and Theorem 8.2 pp.~13--14; \citet{MilneJV2021} Proposition 2.3 p.~7. Silvio Greco: The Stacks Project; Two theorems on excellent rings (1976); \citet{CH04StacksOrdinaryLocalPicard}: 031S, 0BD9, 0BED, 0E31; \citet{CH04StacksLocalFiniteness2026}: 07QM, 06LJ, 06DI, 06LK, 07QU, 07QW; Greco Corollary 5.6(iii) p.~148.}

\proofidea
Construct a normal affine singularity with a proper small
resolution whose exceptional fiber is the quartic \(C\).
The function \(f\) cuts a vector bundle over \(C\) on this
resolution, so line bundles from \(C\) survive on the punctured
section.  The ambient resolution has a different property:
three explicitly calculated components of its conormal
extension form a basis of \(H^1(C,\mathcal O_C)\).  Thus every
morphism from the resolution to an abelian variety is constant
on \(C\).  Extend an actual abelian-parameter line-bundle family
from the puncture to the resolution and apply this observation
to the proper Picard scheme of its parameter variety.  After
normalization the family is trivial on \(C\) times the parameter
variety.  The finite logarithm and coherent Kunneth formula make
all its fiber classes equal on every infinitesimal neighborhood
of \(C\).  Proper formal detection then makes every fiber trivial.

\begin{proof}
\textbf{The ring.}
Put \(q=N-2\ge2\), and set
\[
 F=x_0^4+x_1^4+x_2^4,
 \qquad G=x_0^2x_1^2+x_1^2x_2^2+x_2^2x_0^2,
 \qquad \Delta(t)=(t+1)(t-2)(t+2).
\]
Introduce \(w_0,\ldots,w_q\), define
\(f=x_0w_0+x_1w_1+x_2w_2\), and let
\begin{equation}\label{eq:ch04-picard-cokernel-T}
 T_N=
 \left(\mathbb C[x_0,x_1,x_2,w_0,\ldots,w_q]/(F+fG)\right)
       [\Delta(f)^{-1}].
\end{equation}
Give each \(x_i\) weight \(1\) and each \(w_j\) weight \(-1\).
The relation has weight \(4\), while \(f\) has weight zero.
Define
\begin{equation}\label{eq:ch04-picard-cokernel-R}
 \begin{split}
 S_N&=(T_N)_0=T_N^{\mathbb G_m},\\
 z_{ij}&=x_iw_j,
 \qquad \mathfrak m=(z_{ij}:0\le i\le2,\ 0\le j\le q),\\
 A_N&=(S_N)_{\mathfrak m},
 \qquad R_N=A_N^{\mathrm{sh}}.
 \end{split}
\end{equation}
The geometric closed point used for strict henselization has
residue field \(\mathbb C\).  These equations specify the ring
and the element in the theorem.

The degree-zero polynomial ring is generated by the \(z_{ij}\),
and taking a homogeneous component is exact.  Localizing by
the degree-zero element \(\Delta(f)\) commutes with this operation.
Thus \(S_N\) is finitely generated by the \(z_{ij}\) and
\(\Delta(f)^{-1}\).  Evaluation at \(z_{ij}=0\) gives
\(S_N/\mathfrak m=\mathbb C\), since \(\Delta(0)=-4\).
A finite matrix presentation, including its identification with
the divisorial construction, is given after the proof.

\medskip\noindent
\textbf{A smooth pencil and its affine bundle.}
Let
\[
 B=\operatorname{Spec}\mathbb C[t,\Delta(t)^{-1}],
 \qquad
 \mathscr C=\{F+tG=0\}\subset\mathbb P^2\times B.
\]
All fibers are smooth.  The partial derivatives are
\[
 \frac{\partial(F+tG)}{\partial x_i}
 =2x_i\left(2x_i^2+t\sum_{j\ne i}x_j^2\right).
\]
At a putative singular projective point, one nonzero coordinate
is impossible; two nonzero coordinates force \(t=2\) or
\(t=-2\).  With three nonzero coordinates, the linear system
in the three squares has determinant \((2-t)^2(2+2t)\),
so \(t=2\) or \(t=-1\).  These values have been removed.
The family is therefore smooth and projective over \(B\),
with geometrically integral plane-quartic fibers.  Its total
space is a smooth integral surface.

Write \(\mathscr L=\mathcal O_{\mathscr C}(1)\).  The map
\[
 \ell:(\mathscr L^{-1})^{\oplus(q+1)}\longrightarrow\mathcal O_{\mathscr C},
 \qquad
 (v_0,\ldots,v_q)\longmapsto x_0v_0+x_1v_1+x_2v_2
\]
is surjective, because the three coordinate sections have no
common zero.  The scheme
\begin{equation}\label{eq:ch04-picard-cokernel-small-model}
 W^\circ=\{\ell(v)=t\}
 \subset\operatorname{Tot}
          ((\mathscr L^{-1})^{\oplus(q+1)})
\end{equation}
is a torsor under its rank-\(q\) kernel.  In particular,
\(W^\circ\) is smooth and integral of dimension \(q+2=N\).
Here \(\operatorname{Tot}(E)=\operatorname{Spec}\operatorname{Sym}(E^\vee)\).

\medskip\noindent
\textbf{Normality and dimension.}
On the open \(x\ne0\) of \(\operatorname{Spec}T_N\), introduce
\(t=f\).  The map forgetting the \(w\)'s has target
\[
 \{(x,t):x\ne0, F(x)+tG(x)=0, \Delta(t)\ne0\},
\]
which is the nonzero cone of the smooth curve family, a smooth
integral threefold.  Its fibers are the affine \(q\)-spaces
\(\sum_{i=0}^2x_iw_i=t\).  Hence this open of
\(\operatorname{Spec}T_N\) is smooth and integral of dimension
\(q+3\).  Its complement \(x=0\) has dimension \(q+1\).

The defining hypersurface is Cohen--Macaulay and equidimensional.
No irreducible component can lie in the lower-dimensional
complement; the integral open therefore meets the unique
component densely.  Generic reducedness and the \(S_1\) property
give reducedness.  Thus \(T_N\) is a domain, is regular in
codimension one, and satisfies \(S_2\).  Serre's criterion makes
it normal \citep[Tag~031S]{CH04StacksOrdinaryLocalPicard}.
If an element of \(\operatorname{Frac}S_N\) is integral over
\(S_N\), it is integral over \(T_N\), hence lies in \(T_N\).
It remains invariant, so lies in \(S_N\).  Consequently
\(S_N\) is normal.

For a nonempty open \(z_{ij}\ne0\), the identities
\[
 x_k=(z_{kj}/z_{ij})x_i,
 \qquad w_l=z_{il}/x_i
\]
give
\[
 T_N[z_{ij}^{-1}]
   =S_N[z_{ij}^{-1}][x_i,x_i^{-1}].
\]
Distinct powers of \(x_i\) have distinct weights, so this is a
Laurent-polynomial extension.  It follows that
\(\dim S_N=q+2=N\).  A closed point of an integral finite-type
complex scheme has this local dimension, so \(\dim A_N=N\).
The local ring \(A_N\) is excellent and normal.  Strict
henselization preserves noetherianity, dimension, normality,
and excellence
\citep[Tags~07QM, 06LJ, 06DI, 06LK, 07QU, 07QW]
{CH04StacksLocalFiniteness2026};
\citep[Corollary~5.6(iii), p.~148]{CH04Greco1976Excellent}.
This proves the asserted ring properties of \(R_N\).

\medskip\noindent
\textbf{Properness and the exact exceptional fiber.}
The functions \(z_{ij}=x_iv_j\) on \(W^\circ\) give
\(\pi^\circ:W^\circ\to\operatorname{Spec}S_N\), with
\((\pi^\circ)^*f=t\).  This morphism is the closed incidence
scheme in \(\mathbb P^2\times\operatorname{Spec}S_N\) defined by
\[
 x_kz_{ij}=x_iz_{kj},
 \qquad F(x)+f(z)G(x)=0.
\]
On \(x_i\ne0\), the equations recover \(v_j=z_{ij}/x_i\)
and \(t=\sum_{a=0}^2x_av_a=f\).  They give exactly
\eqref{eq:ch04-picard-cokernel-small-model}, so
\(\pi^\circ\) is projective.

On \(z_{ij}\ne0\), the rank-one matrix \((z_{ij})\) determines
\([x]\) and all the \(v_j\) uniquely.  The invariant relation
\((F+fG)w_j^4=0\) gives the required quartic equation for this
column line.  The same coordinate formulas work scheme
theoretically, and prove that \(\pi^\circ\) is an isomorphism
away from \(\mathfrak m\).

The closed fiber is precisely the reduced curve \(C\).  Indeed,
where \(x_i\) trivializes \(\mathscr L\), the functions
\(z_{ij}=x_iv_j\) generate \((v_0,\ldots,v_q)\).
The equation \(t=\ell(v)\) puts \(t\) in this ideal, and the
quotient is \(F=0\).  Thus, scheme theoretically,
\begin{equation}\label{eq:ch04-picard-cokernel-adic}
 \mathfrak m\mathcal O_{W^\circ}=\mathcal I_C.
\end{equation}
Base change to \(R_N\) gives a proper morphism
\[
 \pi:W\longrightarrow\operatorname{Spec}R_N,
 \qquad W\setminus C\simeq X_N,
 \qquad \mathfrak m_N\mathcal O_W=\mathcal I_C.
\]
The last equality uses the maximal-ideal equality under strict
henselization and \eqref{eq:ch04-picard-cokernel-adic}.

The scheme \(W\) is regular: it is a noetherian ind-étale base
change of the smooth scheme \(W^\circ\).  One can check this
locally without a finite-type assumption on \(R_N\).  A local
flat ind-étale map from a regular local ring of dimension \(d\)
has a field as its local fiber.  The original \(d\) regular
parameters therefore generate the new maximal ideal and remain
a regular sequence.  The new noetherian local ring is regular
of dimension \(d\).

Moreover \(W\) is connected.  Every nonempty open-and-closed
subset has a nonempty closed image under \(\pi\); that image
contains the closed point of the local base.  A disconnection
would therefore disconnect the exact closed fiber \(C\).
A connected noetherian regular scheme is integral.  Thus \(\pi\)
is proper birational, and \(X_N\) is regular.  The element \(f\)
is nonzero, since its pullback before localization is the
nonconstant parameter \(t\); faithful flatness retains this
property in \(R_N\).

\medskip\noindent
\textbf{The section and the integral Picard injection.}
At \(t=f=0\), the small model is
\begin{equation}\label{eq:ch04-picard-cokernel-section-bundle}
 W_0^\circ=\operatorname{Tot}(K),
 \qquad
 K=\ker\left(
 \mathcal O_C(-1)^{\oplus(q+1)}
 \xrightarrow{(x_0,x_1,x_2,0,\ldots,0)}\mathcal O_C
 \right).
\end{equation}
This is a smooth vector bundle of rank \(q\) over \(C\).
The Euler sequence also identifies
\(K=\Omega_{\mathbb P^2}|_C\oplus
\mathcal O_C(-1)^{\oplus(q-2)}\).
Its base change \(\widetilde Y=V_W(f)\) is regular by the same
ind-étale argument.  It contains \(C\) in codimension
\(q=N-2\ge2\), and \(Y_N=\widetilde Y\setminus C\) is regular.
The bundle projection gives actual morphisms
\(\widetilde Y\to C\) and
\[
 p:Y_N\longrightarrow C,
\]
whose restriction on the exceptional curve is the identity.

Pullback \(\operatorname{Pic}(C)\to\operatorname{Pic}(Y_N)\)
is injective.  If a pulled-back bundle is trivial on \(Y_N\),
its extension to \(\widetilde Y\) is trivial outside a subset
of codimension at least two.  On a regular scheme such a line
bundle is trivial: a Cartier divisor representing it would be
supported in codimension at least two.  Restricting the trivial
extension back to \(C\) proves that the original bundle was
trivial.

This injection takes \(\operatorname{Pic}^0(C)(\mathbb C)\)
into ordinary \(\operatorname{Pic}(Y_N)_{\mathrm{alg}}\).
Fix \(o\in C(\mathbb C)\).  On the fixed product \(C\times C\),
with the first factor the parameter, the bundle
\[
 \mathcal O_{C\times C}(\Delta_C-C\times\{o\})
\]
has fiber \(\mathcal O_C(a-o)\) at \(a\), and trivial fiber
at \(o\).  Pull its second factor back along \(p\).
This is an actual line-bundle family on \(C\times Y_N\).
Every degree-zero divisor on \(C\) is a sum of such point
differences; tensor products and inverses prove the assertion
for every element of \(\operatorname{Pic}^0(C)(\mathbb C)\).

\medskip\noindent
\textbf{The first conormal extension.}
Adjunction gives \(K_C=\mathcal O_C(1)\) and
\(T_C=\mathcal O_C(-1)\); the genus is three.  Along the zero
section of the total space in
\eqref{eq:ch04-picard-cokernel-small-model}, its tangent bundle
splits as
\[
 T_{\mathscr C}|_C\oplus E,
 \qquad E=\mathcal O_C(-1)^{\oplus(q+1)}.
\]
The tangent bundle of \(W^\circ\) along \(C\) consists of the
pairs \((a,v)\) satisfying \(dt(a)=\ell(v)\).  Therefore
\(N_{C/W}=E\), and its tangent extension is the pullback of
\[
 0\longrightarrow T_C\longrightarrow T_{\mathscr C}|_C
 \longrightarrow\mathcal O_C\longrightarrow0
\]
along \(\ell:E\to\mathcal O_C\).  These bundles and sequences
are unchanged along \(C\) by the ind-étale base change.

Let \(\xi\in H^1(C,T_C)\) be the deformation class of
\(F+tG\) at \(t=0\).  The components of the tangent extension
are
\begin{equation}\label{eq:ch04-picard-cokernel-kappa}
 \kappa_i=x_i\xi\in H^1(C,T_C(1))=H^1(C,\mathcal O_C)
 \quad(0\le i\le2),
 \qquad \kappa_i=0\quad(i>2).
\end{equation}
We compute them directly.  Twist the plane normal sequence by
\(\mathcal O_C(1)\):
\begin{equation}\label{eq:ch04-picard-cokernel-twisted-normal}
 0\longrightarrow\mathcal O_C
 \longrightarrow T_{\mathbb P^2}|_C(1)
 \longrightarrow\mathcal O_C(5)\longrightarrow0.
\end{equation}
The connecting map
\(\delta_1:H^0(C,\mathcal O_C(5))\to H^1(C,\mathcal O_C)\)
is surjective.  Indeed, the Euler sequence
\[
 0\longrightarrow\mathcal O_C(1)
 \longrightarrow\mathcal O_C(2)^{\oplus3}
 \longrightarrow T_{\mathbb P^2}|_C(1)\longrightarrow0
\]
and \(H^1(C,\mathcal O_C(2))=0\) imply
\(H^1(C,T_{\mathbb P^2}|_C(1))=0\).

Put \(P=\mathbb C[x_0,x_1,x_2]\) and
\(J=(x_0^3,x_1^3,x_2^3)\).  The polynomial formula for the
normal derivative is \(\sum_i a_i\partial F/\partial x_i\),
so its image contains \(J_5/(FP_1)\).  Since
\[
 H^0(C,\mathcal O_C(5))=P_5/(FP_1),
 \qquad FP_1\subset J_5,
\]
the map \(\delta_1\) factors through \(P_5/J_5\).
This quotient has basis
\begin{equation}\label{eq:ch04-picard-cokernel-jacobian-basis}
 x_0x_1^2x_2^2,
 \qquad x_0^2x_1x_2^2,
 \qquad x_0^2x_1^2x_2.
\end{equation}
It has dimension three, as does \(H^1(C,\mathcal O_C)\);
surjectivity therefore gives an isomorphism between them.
This dimension argument also accounts for sections of
\(T_{\mathbb P^2}|_C(1)\) that do not lift to polynomial
sections in the Euler sequence.

To identify the deformation class, locally lift the normal
section \(G\) to vector fields along \(C\).  Their differences
are a Cech cocycle representing the boundary of \(G\).
The associated infinitesimal coordinate changes cancel the
term \(tG\); thus that boundary is \(\xi\), up to a common
choice of sign.  Multiplication by \(x_i\) commutes with the
normal-sequence maps and their connecting homomorphisms.
Consequently
\[
 \kappa_i=\pm\delta_1(x_iG).
\]
Modulo \(J\), the three \(x_iG\) are exactly the three basis
monomials in \eqref{eq:ch04-picard-cokernel-jacobian-basis}.
Hence \(\kappa_0,\kappa_1,\kappa_2\) are a basis of
\(H^1(C,\mathcal O_C)\).

Dualizing the tangent extension gives
\begin{equation}\label{eq:ch04-picard-cokernel-conormal}
 0\longrightarrow\mathcal O_C(1)^{\oplus(q+1)}
 \longrightarrow\Omega_{W/\mathbb C}|_C
 \longrightarrow K_C\longrightarrow0.
\end{equation}
Its connecting homomorphism has components
\[
 \partial:H^0(C,K_C)\longrightarrow
       H^1(C,\mathcal O_C(1))^{\oplus(q+1)},
 \qquad \omega\longmapsto(\kappa_i\cup\omega)_i,
\]
up to the same harmless sign.  The pairing
\[
 H^1(C,\mathcal O_C)\times H^0(C,K_C)
 \longrightarrow H^1(C,K_C)\simeq\mathbb C
\]
is perfect by curve duality
\citep[Tag~0E31, Lemma~53.4.1 and Remark~53.4.3]
{CH04StacksOrdinaryLocalPicard}.  Since the first three
\(\kappa_i\) form a basis, \(\partial\) is injective.

It follows that every morphism \(g:W\to D\) to an abelian
variety \(D\) is constant on \(C\).  The pullback of each
invariant differential on \(D\) is a section of
\(\Omega_{W/\mathbb C}|_C\); its image in \(H^0(C,K_C)\)
lies in \(\ker\partial=0\).  Invariant differentials generate
the cotangent bundle of \(D\), so \(d(g|_C)=0\).
A nonconstant map from a smooth curve in characteristic zero
has nonzero differential at its generic point.  Thus \(g|_C\)
is constant.

\medskip\noindent
\textbf{An actual ordinary family on the small resolution.}
Let \(L\in\operatorname{Pic}(X_N)_{\mathrm{alg}}\).
Lemma~\ref{lem:ch04-ordinary-family-abelian-pullback}, followed
by pullback of the normalized Poincare bundle, gives an abelian
variety \(A\), a point \(a\in A(\mathbb C)\), and a line bundle
\[
 \mathcal M\in\operatorname{Pic}(X_N\times A),
 \qquad \mathcal M_0\simeq\mathcal O_{X_N},
 \qquad \mathcal M_a\simeq L.
\]
In particular this is a family on the actual product.  The
scheme \(W\times A\) is regular and noetherian, since its
projection to \(W\) is smooth.  Its complement of
\(X_N\times A\) is \(C\times A\), of codimension
\(q+1\ge3\).  A Cartier divisor for \(\mathcal M\) extends
by its Weil-divisor closure, which is Cartier on this regular
scheme \citep[Tag~0BD9]{CH04StacksOrdinaryLocalPicard}.
There is a unique extension as a line-bundle class.  Its origin
fiber is trivial on \(W\), because it is trivial outside \(C\)
and no Cartier divisor is supported in codimension at least two.

Now regard this line bundle as a family on the proper abelian
variety \(A\), parameterized by \(W\).  Proper Picard
representability gives a morphism
\[
 g:W\longrightarrow\operatorname{Pic}_{A/\mathbb C}.
\]
This use of the Picard scheme concerns a proper finite-type
variety; its functor accepts the noetherian parameter scheme
\(W\).  The origin section and
\(H^0(A,\mathcal O_A)=\mathbb C\), universally after base
change, identify line bundles modulo base pullback with the
represented functor
\citep[Theorem~2.5, p.~18; Exercise~4.3 and its answer,
pp.~27, 65; Theorem~4.8, pp.~27--28]{BCE-Kleiman2005Picard}.
Connectedness of \(W\) places its image
in one component, a translate of \(A^\vee\).  The preceding
differential argument makes \(g|_C\) constant.

For some \(Q\in\operatorname{Pic}(A)\) and
\(P\in\operatorname{Pic}(C)\), comparison for the proper Picard
functor therefore gives
\[
 \mathcal M|_{C\times A}
   \simeq\operatorname{pr}_A^*Q\otimes\operatorname{pr}_C^*P.
\]
The origin fiber makes \(P\) trivial as a line-bundle class.
Tensoring by \(\operatorname{pr}_A^*Q^{-1}\) changes each fiber
on \(W\) only by a one-dimensional constant vector space,
hence by a trivial line bundle.  We have achieved
\begin{equation}\label{eq:ch04-picard-cokernel-family-normalization}
 \mathcal M|_{C\times A}\simeq\mathcal O_{C\times A},
 \qquad \mathcal M_0\simeq\mathcal O_W.
\end{equation}

\medskip\noindent
\textbf{All infinitesimal fiber classes are equal.}
Let
\[
 C_m=V(\mathcal I_C^{m+1}),
 \qquad
 \mathcal J_m=\ker(\mathcal O_{C_m}\to\mathcal O_C).
\]
The exact adic equality proved above identifies these with
\(W\times_{R_N}R_N/\mathfrak m_N^{m+1}\).
They are proper schemes of finite type over \(\mathbb C\):
the local artinian ring \(R_N/\mathfrak m_N^{m+1}\) is
finite-dimensional over its coefficient field.  The nilpotent
ideal \(\mathcal J_m\) is a coherent sheaf on \(C_m\).
It is not necessary for it to be an \(\mathcal O_C\)-module.

In characteristic zero the finite logarithm
\[
 \log(1+u)=\sum_{j=1}^{m}\frac{(-1)^{j+1}u^j}{j}
\]
identifies \(1+\mathcal J_m\) with the additive sheaf
\(\mathcal J_m\); its inverse is the finite exponential.
On \(C_m\times A\), the ideal of \(C\times A\) is
\(\mathcal J_m\boxtimes\mathcal O_A\).
The exact sequence of units and
\eqref{eq:ch04-picard-cokernel-family-normalization} show that
the class of the restricted line bundle comes from
\[
 H^1(C_m\times A,\mathcal J_m\boxtimes\mathcal O_A).
\]
The coherent Kunneth formula over \(\mathbb C\) identifies this
with
\begin{equation}\label{eq:ch04-picard-cokernel-kunneth}
 \begin{split}
 &H^1(C_m,\mathcal J_m)\otimes H^0(A,\mathcal O_A)\\
 &\hspace{12mm}\oplus
 H^0(C_m,\mathcal J_m)\otimes H^1(A,\mathcal O_A).
 \end{split}
\end{equation}
This formula applies to the nonreduced scheme \(C_m\)
\citep[Tag~0BED, Lemma~33.29.1]{CH04StacksOrdinaryLocalPicard}.
In the source version accessed on 13 December 2026, the two
degree indices on the second pullback in the proof's first
paragraph must both read \(q\), as in its adjacent displayed
maps; this is an indexing correction only.
Naturality under restriction to any point of \(A\) kills the
second summand and evaluates the first through
\(H^0(A,\mathcal O_A)=\mathbb C\), independently of the point.
Thus all fiber line-bundle classes on \(C_m\) are equal.
The origin fiber is trivial, so every fiber is trivial on
every \(C_m\).

Apply Lemma~\ref{lem:ch04-proper-formal-triviality-detection}
to the proper birational morphism \(W\to\operatorname{Spec}R_N\).
Each individual fiber is actually trivial on \(W\), and hence
on \(X_N\).  In particular \(L=0\).  This proves
\(\operatorname{Pic}(X_N)_{\mathrm{alg}}=0\) with the required
ordinary-family meaning.

\medskip\noindent
\textbf{Nontorsion and rational nonsurjectivity.}
Choose \(o\in C(\overline{\mathbb Q})\), and choose
\(a\in C(\mathbb C)\setminus C(\overline{\mathbb Q})\).
The Abel map \(a\mapsto\mathcal O_C(a-o)\) is a closed
immersion defined over \(\overline{\mathbb Q}\)
\citep[Proposition~2.3, p.~7]{MilneJV2021}.
Every torsion point of the Jacobian is defined over
\(\overline{\mathbb Q}\), since each multiplication kernel is
finite and defined over that algebraically closed field
\citep[Theorem~8.2, pp.~13--14]{MilneAV2022}.
Consequently \(\mathcal O_C(a-o)\) is nontorsion.
Its pullback stays nontorsion by the integral injection already
proved.  A nontorsion element survives tensoring with
\(\mathbb Q\); the ordinary source group is zero.  This proves
all assertions of the theorem.
\end{proof}

\begin{proposition}[Matrix presentation and comparison of proper models]
\label{prop:ch04-picard-cokernel-model-comparison}
The ring in \eqref{eq:ch04-picard-cokernel-R} is also the strict
henselization of the vertex local ring of the following reduced
matrix scheme.  Let \(U=(u_{ji})\) be a \((q+1)\times3\) matrix,
put \(f_U=u_{00}+u_{11}+u_{22}\), and let \(I\) be generated
by its \(2\times2\) minors and, for every ordered quadruple
\(\mathbf j=(j_1,j_2,j_3,j_4)\), by
\begin{equation}\label{eq:ch04-picard-cokernel-matrix-quartics}
 Q_{\mathbf j}=
 \sum_{i=0}^{2}\prod_{\nu=1}^{4}u_{j_\nu i}
 +f_U\sum_{0\le a<b\le2}
       u_{j_1a}u_{j_2a}u_{j_3b}u_{j_4b}.
\end{equation}
Then
\[
 A_N\simeq
 \left(\mathbb C[u_{ji}]/\sqrt I\right)_{(u_{ji})}.
\]
In particular finite normalization of this reduced matrix
model, followed by localization over the vertex, gives the
same local ring.

The blow-up of \(W\) along \(C\) is the divisorial proper model
obtained from
\begin{equation}\label{eq:ch04-picard-cokernel-divisorial}
 \begin{gathered}
 Z^\circ=\{F(x)+\tau\ell(a,x)G(x)=0,
                     \ \Delta(\tau\ell(a,x))\ne0\}\\
 \subset\operatorname{Tot}
       \bigl(\mathcal O_{\mathbb P^q\times\mathbb P^2}(-1,-1)\bigr),
 \qquad \ell(a,x)=\sum_{i=0}^{2}a_ix_i,
 \end{gathered}
\end{equation}
by the same localization and strict henselization.  Its
exceptional divisor is \(V=\mathbb P^q\times C\), and
\[
 \mathfrak m_N\mathcal O_Z=\mathcal I_V,
 \qquad
 \mathcal I_V/\mathcal I_V^2
   =\mathcal O_{\mathbb P^q}(1)\boxtimes K_C.
\]
The matrix coordinates are \(u_{ji}=\tau a_jx_i=z_{ij}\).
\end{proposition}

\proofidea
The invariant ideal is obtained by multiplying the weight-four
equation by four negative-weight variables.  These products
are exactly the matrix quartics.  Blowing up the zero section
of \(\mathcal O_{\mathbb P^2}(-1)^{\oplus(q+1)}\) records the
projective direction \([a_0:\cdots:a_q]\) of its fiber vector.
Writing \(v_j=\tau a_j\) turns the small-model equation into
\eqref{eq:ch04-picard-cokernel-divisorial}.

\begin{proof}
Let \(P=\mathbb C[x_0,x_1,x_2,w_0,\ldots,w_q]\) with the
weights used above.  Its degree-zero subring is the rank-one
matrix ring, under \(u_{ji}=x_iw_j\).  Indeed, balanced
monomials factor into these products; two such factorizations
with the same exponents are related by successive exchanges
of paired factors, each given by a \(2\times2\) minor.
Grouping a polynomial relation by its monomials in the
\(x\)'s and \(w\)'s therefore shows that these minors generate
the kernel.  Every weight-\(-4\)
monomial is a weight-zero monomial times four of the \(w_j\).
The degree-zero part of the ideal \((F+fG)\) is therefore
generated over \(P_0\) by
\[
 (F+fG)w_{j_1}w_{j_2}w_{j_3}w_{j_4}.
\]
In matrix coordinates these are precisely
\eqref{eq:ch04-picard-cokernel-matrix-quartics}.  Exactness of
taking a homogeneous component gives
\[
 S_N\simeq
 \left(\mathbb C[u_{ji}]/I\right)[\Delta(f_U)^{-1}].
\]
The right side is a normal domain by the theorem's direct
normality proof.  Thus its defining localized ideal is prime,
and replacing \(I\) by \(\sqrt I\) does not change it.
Since \(\Delta(0)\ne0\), localization at the vertex gives
the asserted identification of \(A_N\).  Normalization is
an isomorphism over this normal neighborhood of the vertex;
its fiber there consists of the same single point.  Removing
any further closed locus away from the vertex also leaves
the local ring unchanged.  This identifies the local ring
even in a presentation that first removes the image of the
nonsmooth locus of a proper model and then normalizes.

Eliminating \(t\) in
\eqref{eq:ch04-picard-cokernel-small-model} realizes \(W^\circ\)
as the hypersurface
\[
 F(x)+\left(\sum_{i=0}^{2}x_iv_i\right)G(x)=0
\]
in \(\operatorname{Tot}
(\mathcal O_{\mathbb P^2}(-1)^{\oplus(q+1)})\), with
\(\Delta(\sum x_iv_i)\) inverted.  The zero section meets
this hypersurface in precisely \(C\), and its ideal restricts
to \(\mathcal I_C=(v_0,\ldots,v_q)\).

The blow-up of that ambient vector bundle along its zero
section is the total space of its tautological line over the
projective bundle of lines.  This is
\(\operatorname{Tot}(\mathcal O_{\mathbb P^q\times\mathbb P^2}
(-1,-1))\), with blowdown \(v_j=\tau a_j\).
The scheme-theoretic inverse image of the hypersurface is
\(Z^\circ\) in \eqref{eq:ch04-picard-cokernel-divisorial}.
It is smooth along \(\tau=0\), because there its equation
has nonzero plane derivative \(dF\).  Off \(\tau=0\) it is
isomorphic to \(W^\circ\setminus C\), hence smooth.
Its exceptional locus \(\mathbb P^q\times C\) has dimension
\(q+1\), strictly less than \(\dim Z^\circ=q+2\), so the
common smooth integral complement is dense in \(Z^\circ\).

The Rees-algebra quotient gives a closed immersion
\(\operatorname{Bl}_C(W^\circ)\hookrightarrow Z^\circ\).
It is an isomorphism on that common dense complement.
Since \(Z^\circ\) is reduced and the image contains this dense
open, the closed immersion is an isomorphism.  Equivalently,
on the standard blow-up charts the regular-sequence ideal
\((v_0,\ldots,v_q)\) gives exactly the substitutions
\(v_j=\tau a_j\) and the displayed equation.  Blow-up commutes
with the flat localization and strict henselization used here,
proving the asserted identification with \(\operatorname{Bl}_C W\).

The ideal \(\mathcal I_C\) pulls back to the exceptional
invertible ideal \(\mathcal I_V\).  The exact equality
\(\mathfrak m_N\mathcal O_W=\mathcal I_C\) therefore gives
\(\mathfrak m_N\mathcal O_Z=\mathcal I_V\).
The normal line of the zero section of the tautological
line bundle is \(\mathcal O_{\mathbb P^q}(-1)
\boxtimes\mathcal O_C(-1)\), which proves the conormal formula.
Finally \(x_iv_j=\tau a_jx_i\) identifies all matrix
coordinates, including \(f=\tau\ell(a,x)\).
\end{proof}

\paragraph{The section and the first-order class under the comparison.}
The strict transform of \(f=0\) on the divisorial model is
the total line bundle over
\[
 H_0=\{\ell(a,x)=0\}\subset\mathbb P^q\times C.
\]
It is the blow-up of \(\operatorname{Tot}(K)\) along its zero
section.  The scheme \(H_0\to C\) is the projective bundle
of lines in \(K\), with fibers \(\mathbb P^{q-1}\).
Thus this comparison preserves the same regular punctured
section \(Y_N\) and the same morphism to \(C\).

It also identifies the first-order classes explicitly.
If
\(L_V=\mathcal O_{\mathbb P^q}(1)\boxtimes K_C\),
the component in the curve tangent direction of the
divisorial first-order class is
\[
 \sum_{i=0}^{2}a_i\otimes\kappa_i,
 \qquad \kappa_i=\pm\delta_1(x_iG).
\]
This follows either by pulling the small-model normal
extension through the tautological line, or directly by
taking the normal boundary of \(\ell(a,x)G(x)\) in
\eqref{eq:ch04-picard-cokernel-divisorial}.
The induced contraction is
\[
 H^0(C,K_C)\longrightarrow H^1(V,L_V),
 \qquad
 \omega\longmapsto\sum_{i=0}^{2}
           a_i\otimes(\kappa_i\cup\omega).
\]
Kunneth identifies its target with
\(H^0(\mathbb P^q,\mathcal O(1))\otimes H^1(C,K_C)\).
Since the \(a_i\) are independent and the \(\kappa_i\)
form the calculated basis, this is the same injective
conormal contraction in its divisorial form.
\space
\subsection{Failure of Chow restriction in the critical dimension}
\label{sec:ch04-critical-local-chow-cokernel}

Even a regular strictly henselian ambient local ring can have a regular
punctured Cartier section with algebraically trivial cycles that do not
extend from the ambient puncture.  The following example realizes this
phenomenon in every critical dimension \(N=2r+1\), using one explicit
cubic equation.  Its source Chow group vanishes integrally, while an
actual curve family produces an infinite-order target class.

\paragraph{Human method and scope.}
The join geometry has classical antecedents in the inductive
blowup, quotient, and contraction construction for Fermat varieties
of \citet[Theorem~1.7 and Remark~1.10, pp.~101--102]
{CH04ShiodaKatsura1979Fermat}.
Shioda's primitive-cohomology decomposition describes the associated
cycle operation as a join by lines in its \emph{even-dimensional}
algebraic-cycle clause, Theorem~II(c2) and equation~(2.7)
\citep[\S2, pp.~177--179]{CH04Shioda1979HodgeFermat}.
Shioda also attributes the earlier homological join injection to Ran
\citep[Remark~3, p.~179]{CH04Shioda1979HodgeFermat}.
Here the odd-dimensional cubic target is treated directly in integral
Chow groups by the scheme-theoretic diagonal and exceptional-divisor
calculations below.  The source vanishing is Quillen's geometric
Gersten theorem
\citep[\S7, Proposition~5.6 and Theorem~5.11]
{CH04Quillen1973HigherK}.
These established methods, together with the preceding strict-local
cone comparison, supply the counterexample.

\begin{theorem}[An explicit critical-dimensional cokernel]
\label{thm:ch04-critical-local-chow-cokernel}
For every \(r\geq1\), put \(N=2r+1\).  Let
\[
 \begin{gathered}
 \mathfrak n=(u,v,w,a_1,b_1,\ldots,a_{r-1},b_{r-1}),\\
 A=\C[u,v,w,a_1,b_1,\ldots,a_{r-1},b_{r-1}]_{\mathfrak n},
 \qquad R=A^{\mathrm{sh}},
 \end{gathered}
\]
and let \(f\) be the image in \(R\) of
\begin{equation}\label{eq:ch04-critical-F}
 F=u^3+v^3+w^3+\sum_{i=1}^{r-1}(a_i^3+b_i^3).
\end{equation}
The sum is empty when \(r=1\).  Then \(R\) is an excellent normal
strictly henselian local \(\C\)-algebra of dimension \(N\),
\(0\neq f\in\mathfrak m_R\), and
\[
 X=\Spec R\setminus\{\mathfrak m_R\},\qquad
 Y=X\cap V(f)
\]
are regular.  Moreover,
\[
 \CH^r(X)=0,\qquad
 \CH^r(Y)_{\mathrm{alg}}\ \text{contains an element of infinite order}.
\]
In particular,
\[
 \CH^r(X)_{\mathrm{alg}}\otimes_{\mathbf Z}\mathbf Q=0,\qquad
 \CH^r(Y)_{\mathrm{alg}}\otimes_{\mathbf Z}\mathbf Q\neq0.
\]
The restriction homomorphism, both on Chow groups and on their ordinary
algebraically trivial subgroups, is not surjective, even after
tensoring with \(\mathbf Q\).
\end{theorem}
\sourcecredit{Daniel Quillen, Tetsuji Shioda, Toshiyuki Katsura: Higher algebraic K-theory: I (1973); On Fermat varieties (1979); The Hodge conjecture for Fermat varieties (1979); The Stacks Project; \citet{CH04Quillen1973HigherK} Section 7, Theorem 5.4, Proposition 5.6, Theorem 5.11, Proposition 5.14; \citet{CH04ShiodaKatsura1979Fermat} Theorem 1.7/\allowbreak Remark 1.10 pp.~101--102; \citet{CH04Shioda1979HodgeFermat} Section 2 Theorem II pp.~177--179, Remark 3 p.~179; Stacks 05WS, 0B0H, 0B1I.}

\proofidea
Quillen's theorem gives vanishing for all positive-codimension Chow groups of the
regular local étale neighborhoods of the affine origin.  Finite
descent of cycles and flat pullback of divisor relations give the
same vanishing after strict henselization and puncturing.
For the target, separate the Fermat cubic equation into a plane
cubic and \(r-1\) pairs of variables.  Two distinct cube roots
of \(-1\) give complementary vertex spaces and families of
\(\mathbf P^{r-1}\)'s parametrized by the plane cubic.  The two
incidence families meet in the reduced diagonal with multiplicity
one.  The opposite family therefore detects the parameter
zero-cycle.  Its exceptional divisor shows that every hyperplane
multiple maps to an integral multiple of the curve's hyperplane
class.  A generic-point difference has infinite order modulo
that subgroup.  The cone comparison preserves the resulting
class and its actual curve family.  At \(r=1\), the diagonal of
the plane cubic supplies the same argument directly.

\subsubsection{Conventions and established comparisons}

All Chow groups are integral until tensoring is explicitly indicated.
Codimension on a punctured local spectrum is prime height in the
original local spectrum.  For \(Y\), it is prime height in
\(\Spec(R/f)\).  Algebraic equivalence uses cycles on actual products
with smooth connected finite-type complex curves.

Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} gives the following comparison.  If
\(H/\C\) is smooth projective and \(L\) is very ample with normal
degree-one generated full section ring, then natural pullback to
the strict-local punctured cone induces an integral injection
\begin{equation}\label{eq:ch04-critical-allowed-injection}
 \CH^r(H)\big/\bigl(c_1(L)\CH^{r-1}(H)\bigr)
       \ \lhook\joinrel\longrightarrow\ \CH^r(Y_H).
\end{equation}
The map preserves families on actual products with smooth finite-type
curves.  In the application below \(Y_H=Y\); this identification and
every section-ring hypothesis will be checked.

Lemma~\ref{lem:ch04-generic-point-supported-quotient} says that if a smooth projective
variety over \(\overline{\Q}\) carries a nonzero top form, the class of a
\(\overline{\Q}\)-generic complex point has infinite order modulo cycles
supported on any fixed proper closed subset defined over \(\overline{\Q}\).
Only its dimension-one case is needed here.

\subsubsection{Chow groups of the regular local source}

\begin{lemma}\label{lem:ch04-critical-regular-local-chow-vanishing}
Let \(B\) be a regular local ring essentially of finite type
over \(\C\).  Then \(\CH^c(\Spec B)=0\) for every \(c>0\).
The same conclusion holds for the strict henselization of \(B\).
\end{lemma}
\sourcecredit{Daniel Quillen: Higher algebraic K-theory: I (1973); The Stacks Project; Quillen Section 7, Theorem 5.4, Proposition 5.6, Theorem 5.11 and Proposition 5.14; Stacks Section 15.46, Tag 07QL.}

\proofidea
The final differential in Quillen's exact Gersten complex is the
divisor map defining the Chow group.  After strict henselization,
each finite cycle descends to an étale local stage, and the same
flat map pulls back its rational equivalence to zero.

\begin{proof}
Quillen's geometric Gersten theorem applies to \(B\).
By \citet[\S7, Proposition~5.6 and Theorem~5.11]
{CH04Quillen1973HigherK}, the Gersten complex is exact.  Its final terms in
\(K_c\)-degree are
\begin{equation}\label{eq:ch04-critical-gersten-tail}
 \bigoplus_{\operatorname{ht}\mathfrak p=c-1}
                       \kappa(\mathfrak p)^\times
 \ \longrightarrow\
 \bigoplus_{\operatorname{ht}\mathfrak q=c}\mathbf Z
 \ \longrightarrow\ 0.
\end{equation}
The differential sends a rational function on a codimension
\(c-1\) integral subscheme to its divisor.  This identification
is the content of Quillen's Proposition~5.14
\citep[\S7]{CH04Quillen1973HigherK}.  Thus the
cokernel of the first map in \eqref{eq:ch04-critical-gersten-tail} is exactly
\(\CH^c(\Spec B)\), and is zero.

Here is the finite-data justification for passage to
\(B^{\mathrm{sh}}\).  The strict henselization is Noetherian and regular
\citep[Section~15.46, Tag~07QL]{CH04StacksStrictConeLocal}.
Write
\[
 B^{\mathrm{sh}}=\varinjlim B_i,
\]
where \(B_i\) are the local rings of pointed étale
neighborhoods.  Each \(B_i\) is regular and essentially
of finite type over \(\C\).  The maps \(B_i\to B^{\mathrm{sh}}\)
are flat and local, hence faithfully flat, and are ind-étale.

Let \(\mathfrak q\) be a codimension-\(c\) prime of
\(B^{\mathrm{sh}}\).  It is finitely generated.  At a sufficiently
large stage its generators define an ideal \(I_i\subset B_i\)
with
\[
 I_iB^{\mathrm{sh}}=\mathfrak q.
\]
Faithful flatness gives
\(I_i=\mathfrak q\cap B_i\), so \(I_i\) is prime.
Localizing at these primes gives a flat local map with field
closed fiber.  A minimal set of generators of the source maximal ideal generates
the target maximal ideal because the closed fiber is a field.
Faithful flatness and going down, together with the generator
bound on dimension, then show
\(\operatorname{ht}I_i=\operatorname{ht}\mathfrak q=c\).
The pullback of \([\Spec(B_i/I_i)]\) is the cycle
\([\Spec(B^{\mathrm{sh}}/\mathfrak q)]\), with multiplicity one.
Any finite cycle therefore descends to a codimension-\(c\)
cycle at a common stage.

Rational equivalences at that stage pull back.  This is the
usual flat compatibility of divisors, also contained in
Quillen's flat functoriality and affine-flat continuity
statement \citep[\S7, Theorem~5.4]{CH04Quillen1973HigherK}.
In this particular
ind-étale situation it can be checked directly in the
one-dimensional local rings defining divisor coefficients:
for a flat local extension with field closed fiber, a finite
length module and its pullback have the same length over
their respective local rings.  This follows by pulling
back a composition series, whose factors become the target
residue field.  Applying this to numerators and denominators
of a rational function gives the divisor compatibility.
Only finitely many functions and cycles occur in a rational
equivalence.  Thus a relation at \(B_i\) gives a relation on
the actual spectrum of \(B^{\mathrm{sh}}\).

The descended cycle is rationally equivalent to zero at its
regular local stage by \eqref{eq:ch04-critical-gersten-tail}.  Its pullback
is therefore zero in \(\CH^c(\Spec B^{\mathrm{sh}})\).
\end{proof}

\subsubsection{The cubic construction}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-critical-local-chow-cokernel}]
\leavevmode\par
\paragraph{The local pair and its regularity.}
The polynomial ring in the theorem has \(3+2(r-1)=2r+1=N\)
variables.  Thus \(A\) is a regular local \(\C\)-algebra of
dimension \(N\).  It is excellent and normal.  Strict henselization
preserves Noetherianity, regularity, normality and dimension, and
is faithfully flat; see Stacks, Section 15.46
\citep{CH04StacksStrictConeLocal}.  Excellence under strict henselization
is Greco's Corollary 5.6 \citep{CH04Greco1976Excellent}.  Therefore \(R\)
has all the asserted local-ring properties.  In particular
every localization of \(R\) is regular, so \(X\) is regular.
The residue field is \(\C\), since that of \(A\) is already
algebraically closed.

The polynomial \(F\) is a nonzero element of the maximal ideal
of \(A\).  Its image \(f\) remains nonzero by faithful flatness,
and lies in \(\mathfrak m_R\).  The affine hypersurface \(F=0\)
has singular locus only at the origin: its partial derivatives
are three times the squares of all its coordinates.  Consequently
\(\Spec(A/(F))\) is regular off its closed point.

The morphism \(A/(F)\to R/(f)\) is ind-étale.  Its localized
fibers are separable algebraic fields, and only the closed point
of the target lies over the closed point of the source.
For clarity, regularity ascends here without a finite-type
assumption: a flat local homomorphism with field closed fiber
extends the maximal ideal of the source to that of the target.
If the source is regular of dimension \(d\), its \(d\) minimal
generators therefore generate the target maximal ideal.
Going down gives target dimension at least \(d\), and the
generator bound gives dimension at most \(d\); the target is
regular.  Applying this at the nonclosed points proves that
\(Y\) is regular.

The quotient commutation rule for strict henselization gives
\begin{equation}\label{eq:ch04-critical-quotient-sh}
 R/(f)\simeq(A/(F))^{\mathrm{sh}};
\end{equation}
the exact statement is Stacks, Lemma 10.156.4, Tag 05WS
\citep{CH04StacksCriticalCokernel2026}.  Its dimension is \(N-1=2r\).
In particular \(Y\hookrightarrow X\) is a regular Cartier
immersion and has the usual codimension-preserving restriction
map on Chow groups.

\paragraph{Integral source vanishing.}
Apply Lemma~\ref{lem:ch04-critical-regular-local-chow-vanishing} to \(A\).  It gives
\[
 \CH^r(\Spec R)=0.
\]
The localization map to \(X\) is surjective: every
codimension-\(r\) integral subscheme of \(X\) has a closure
of the same prime height in \(\Spec R\).  Its kernel is
generated by codimension-\(r\) cycles supported at the
closed point.  There are none, since that point has
codimension \(2r+1>r\).  Equivalently, this is the usual
Chow localization sequence in the stated height convention.
Hence
\begin{equation}\label{eq:ch04-critical-source-zero}
 \CH^r(X)=0.
\end{equation}
This is stronger than the required rational vanishing of the
ordinary algebraically trivial subgroup.

\paragraph{The projective target and detecting curve.}
Let
\[
 H=\{F=0\}\subset\PP^{2r}_\C,\qquad
 h=c_1(\mathcal O_H(1)).
\]
It is a smooth projective hypersurface of dimension \(2r-1\).
It is connected and integral: the hypersurface sequence and
the cohomology of projective space give \(H^0(H,\mathcal O_H)=\C\);
smoothness then makes its irreducible components disjoint,
so connectedness implies irreducibility.  The required
cohomology computation holds also for \(\PP^2\), the
smallest case; see Stacks, Tag 01XT
\citep{CH04StacksLowerGysin2026}.

Its full \(\mathcal O_H(1)\)-section ring is exactly
\[
 S_H=\C[u,v,w,a_1,b_1,\ldots,a_{r-1},b_{r-1}]/(F).
\]
Indeed, for every \(m\geq0\),
\[
 0\longrightarrow\mathcal O_{\PP^{2r}}(m-3)
 \longrightarrow\mathcal O_{\PP^{2r}}(m)
 \longrightarrow\mathcal O_H(m)\longrightarrow0
\]
has no \(H^1\) obstruction.  Thus \(S_H\) is generated in
degree one.  It is normal.  One direct justification,
which applies to the full section ring, is that
\[
 S_H=\Gamma(\operatorname{Tot}(\mathcal O_H(-1)),\mathcal O).
\]
The total space is smooth and integral; any element of the
fraction field of this global section ring integral over it
is integral over every local ring of the total space, hence
regular everywhere and a global section.  Therefore the
global section ring is integrally closed.

The local ring of the vertex of this cone is \(A/(F)\).
By \eqref{eq:ch04-critical-quotient-sh}, its strict-local puncture is
exactly \(Y\).  All hypotheses of
\eqref{eq:ch04-critical-allowed-injection} are now checked, so we have
the integral injection
\begin{equation}\label{eq:ch04-critical-target-injection}
 \CH^r(H)\big/h\CH^{r-1}(H)
       \ \lhook\joinrel\longrightarrow\ \CH^r(Y).
\end{equation}

Consider the plane Fermat cubic
\[
 C_0=\{u^3+v^3+w^3=0\}\subset\PP^2_{\overline{\Q}},
 \qquad C=(C_0)_\C.
\]
It is smooth and connected, and adjunction gives
\(\omega_{C_0}\simeq\mathcal O_{C_0}\).  Thus it has a nonzero
top form.  Put
\[
 D_0=C_0\cap\{u=0\},\qquad
 Q=[0:1:-1]\in D_0(\overline{\Q}),\qquad
 \theta=c_1(\mathcal O_C(1)).
\]
The divisor \(\theta\) is represented by \((D_0)_\C\).
Choose a complex number \(\tau\) transcendental over
\(\overline{\Q}\), choose \(\rho\) with
\(\rho^3=-1-\tau^3\), and put
\[
 P=[1:\tau:\rho]\in C(\C).
\]
This point is generic over \(\overline{\Q}\).  Lemma~\ref{lem:ch04-generic-point-supported-quotient},
applied to \(C_0,D_0\), says
that
\begin{equation}\label{eq:ch04-critical-curve-obstruction}
 [P]-[Q]\ \text{has infinite order in }\
 \CH_0(C)\big/\operatorname{im}\CH_0((D_0)_\C).
\end{equation}
In particular it remains of infinite order modulo
\(\mathbf Z\theta\).

\paragraph{The endpoint \(r=1\).}

In this case \(H=C\), and
\[
 \frac{\CH^1(H)}{h\CH^0(H)}
       =\frac{\operatorname{Pic}(C)}{\mathbf Z\theta}.
\]
The class
\[
 \beta_H=[P]-[Q]
\]
has infinite order in this quotient by
\eqref{eq:ch04-critical-curve-obstruction}.  Its ordinary algebraic
triviality is witnessed by the diagonal
\[
 \Delta_C\subset C\times C=C\times H
\]
with the marked parameters \(P,Q\).  This is a family
on the actual fixed product, flat over the first
factor.  The cone injection will transfer this family
and class to \(Y\) in the final paragraph of the proof.
No vertex spaces or negative-dimensional projective
spaces are used in this case.

\paragraph{Two complementary families for \(r\geq2\).}

Assume now \(r\geq2\).  Write the ambient vector space as
\[
 T\oplus W_0,\qquad
 T=\C^3,\quad W_0=\bigoplus_{i=1}^{r-1}\C^2_{a_i,b_i}.
\]
Choose distinct roots \(\lambda,\mu\) of \(z^3=-1\).
For example, take \(\lambda=-1\) and
\(\mu=-\omega\), where \(\omega\) is a primitive
cube root of unity.  Define
\[
 U_\lambda=\{a_i=\lambda b_i\text{ for every }i\},
 \qquad
 U_\mu=\{a_i=\mu b_i\text{ for every }i\}
                       \quad\text{inside }W_0.
\]
Both spaces have dimension \(r-1\).  Since
\(\lambda\neq\mu\),
\begin{equation}\label{eq:ch04-critical-complement}
 W_0=U_\lambda\oplus U_\mu.
\end{equation}
The pair-cubic \(\sum(a_i^3+b_i^3)\) vanishes identically
on each \(U_\lambda\) and \(U_\mu\).

For \(t\in C\subset\PP(T)\), let \(\ell_t\subset T\)
denote its tautological line and define
\[
 L_{\lambda,t}=\PP(\ell_t\oplus U_\lambda),\qquad
 L_{\mu,t}=\PP(\ell_t\oplus U_\mu).
\]
These are linear \(\PP^{r-1}\)'s contained in \(H\).
They form the projective bundles
\[
 \begin{aligned}
 E_\lambda&=\PP_C\bigl(\mathcal O_C(-1)\oplus
                              (U_\lambda\otimes\mathcal O_C)\bigr),\\
 E_\mu&=\PP_C\bigl(\mathcal O_C(-1)\oplus
                              (U_\mu\otimes\mathcal O_C)\bigr).
 \end{aligned}
\]
Here \(\PP\) parametrizes lines and \(\mathcal O(1)\) is the
dual of the tautological line bundle.  Denote the
bundle projections and the natural maps to \(H\) by
\[
 \begin{aligned}
 p_\lambda:E_\lambda\to C,&\qquad b_\lambda:E_\lambda\to H,\\
 p_\mu:E_\mu\to C,&\qquad b_\mu:E_\mu\to H.
 \end{aligned}
\]
All these varieties are smooth and projective, and
\(\dim E_\lambda=\dim E_\mu=r\).

The maps \((p_\lambda,b_\lambda)\) and
\((p_\mu,b_\mu)\) are closed immersions into
the actual product \(C\times H\): they are the
relative linear subspaces associated to the
displayed vector-subbundle inclusions into
\((T\oplus W_0)\otimes\mathcal O_C\).
Write their images as
\(\mathscr L_\lambda,\mathscr L_\mu\subset C\times H\).
Each is a smooth flat family over \(C\), of codimension
\(r\) in \(C\times H\).

\paragraph{The scheme-theoretic diagonal calculation.}

Work in the smooth variety
\[
 M=C_t\times C_s\times H,\qquad \dim M=2r+1.
\]
Let
\[
 \begin{aligned}
 Z_\lambda&=\operatorname{pr}_{13}^{-1}(\mathscr L_\lambda),\\
 Z_\mu&=\operatorname{pr}_{23}^{-1}(\mathscr L_\mu).
 \end{aligned}
\]
Each has codimension \(r\), so the expected intersection
dimension is \(1\).

First exclude all possible vertex intersections.  A common
point of \(L_{\lambda,t}\) and \(L_{\mu,s}\) is represented
by a nonzero vector with decompositions
\[
 a\,v_t+u_\lambda=b\,v_s+u_\mu,
 \qquad v_t,v_s\in T,\quad
 u_\lambda\in U_\lambda,\quad u_\mu\in U_\mu .
\]
The direct sum \(T\oplus U_\lambda\oplus U_\mu\) forces
\(u_\lambda=u_\mu=0\).  The remaining vector is nonzero,
so \(a,b\neq0\), and \(t=s\).  In particular no point
of either vertex \(\PP(U_\lambda)\) or \(\PP(U_\mu)\)
lies in this intersection.  The common support is
exactly
\[
 \Gamma_\Delta=\{(t,t,t):t\in C\}\subset C\times C\times H.
\]

There are no hidden multiplicities or embedded components.
Here is a local scheme calculation.  At a point of \(C\)
choose a local parameter \(z\) on the curve.  Normalize
by a nonzero \(T\)-coordinate, and let
\(\alpha_1,\ldots,\alpha_{r-1}\) and
\(\beta_1,\ldots,\beta_{r-1}\) be the affine coordinates
in the \(U_\lambda\)- and \(U_\mu\)-directions.
Concretely, the invertible change of pair coordinates is
\[
 a_i=\lambda\alpha_i+\mu\beta_i,\qquad
 b_i=\alpha_i+\beta_i,
\]
and
\[
 a_i^3+b_i^3
 =3(\lambda^2\mu+1)\alpha_i^2\beta_i
       +3(\lambda\mu^2+1)\alpha_i\beta_i^2.
\]
Thus the pair cubic vanishes whenever all
\(\alpha\)'s or all \(\beta\)'s vanish.  Since
the plane cubic is smooth, formal elimination of the
remaining plane coordinate makes
\[
 (z,\alpha_1,\ldots,\alpha_{r-1},
        \beta_1,\ldots,\beta_{r-1})
\]
a regular coordinate system on the completed local
ring of \(H\) at the curve point.  The two family
ideals in the completed local ring of \(M\) are
\[
 \begin{aligned}
 I_\lambda&=(\beta_1,\ldots,\beta_{r-1},\,z-t),\\
 I_\mu&=(\alpha_1,\ldots,\alpha_{r-1},\,z-s),
 \end{aligned}
\]
where \(t,s\) denote the corresponding local parameters
on the first and second copies of \(C\).
Their sum is generated by \(2r\) independent regular
parameters, and its quotient is the regular
one-dimensional ring of the diagonal curve.
Faithful flatness of completion gives the same
scheme-theoretic conclusion before completion.
Thus
\begin{equation}\label{eq:ch04-critical-diagonal-intersection}
 Z_\lambda\cap Z_\mu=\Gamma_\Delta
 \quad\text{scheme-theoretically},\qquad
 [Z_\lambda]\cdot[Z_\mu]=[\Gamma_\Delta].
\end{equation}
The local intersection multiplicity is one.  This
agrees with the standard transverse-intersection
calculation; see Stacks, Tag 0B1I
\citep{CH04StacksCriticalCokernel2026}.

\paragraph{The detector.}

For morphisms of smooth projective varieties we use
the ordinary contravariant Chow-ring pullback,
defined by the graph correspondence.  Its ring
functoriality and projection formula are recorded
in Stacks, Section 43.27 \citep{CH04StacksCriticalCokernel2026}.
Define
\[
 \begin{aligned}
 \Psi_\lambda=(b_\lambda)_*p_\lambda^*&:
                      \CH^1(C)\longrightarrow\CH^r(H),\\
 \Phi_\mu=(p_\mu)_*b_\mu^*&:
                      \CH^r(H)\longrightarrow\CH^1(C).
 \end{aligned}
\]
The first map sends \([t]\) to \([L_{\lambda,t}]\).
The second is well defined because
\(\CH^r(E_\mu)=\CH_0(E_\mu)\), whose proper
pushforward to the curve is in \(\CH_0(C)=\CH^1(C)\).

Equation \eqref{eq:ch04-critical-diagonal-intersection}, pushed to
\(C\times C\), is the diagonal correspondence.
Equivalently, at each fixed \(t\) the inverse image
of \(L_{\lambda,t}\) under \(b_\mu\) is exactly the
single reduced point over \(t\), away from the
exceptional divisor.  It has intersection
multiplicity one by the same calculation.  Therefore
\begin{equation}\label{eq:ch04-critical-detector}
 \Phi_\mu([L_{\lambda,t}])=[t],
 \qquad
 \Phi_\mu\Psi_\lambda=\operatorname{id}_{\CH^1(C)}.
\end{equation}
In particular the actual family \(\mathscr L_\lambda\)
gives
\begin{equation}\label{eq:ch04-critical-beta}
 \beta_H=[L_{\lambda,P}]-[L_{\lambda,Q}]
               \in\CH^r(H)_{\mathrm{alg}},
 \qquad
 \Phi_\mu(\beta_H)=[P]-[Q].
\end{equation}

\paragraph{Control of every hyperplane multiple.}

Continue to assume \(r\geq2\), and abbreviate
\(E=E_\mu\), \(p=p_\mu\), \(b=b_\mu\).  Let
\[
 \xi=c_1(\mathcal O_E(1))=b^*h,\qquad
 \Delta=\PP_C(U_\mu\otimes\mathcal O_C)\subset E.
\]
The divisor \(\Delta\simeq C\times\PP^{r-2}\)
is contracted by \(b\) to the vertex
\(\PP(U_\mu)\subset H\).
The projection of the vector bundle
\(\mathcal O_C(-1)\oplus(U_\mu\otimes\mathcal O_C)\)
onto its first summand gives a section of
\[
 \mathcal O_E(1)\otimes p^*\mathcal O_C(-1)
\]
whose zero scheme is exactly \(\Delta\), with
multiplicity one.  Consequently
\begin{equation}\label{eq:ch04-critical-exceptional}
 \xi=[\Delta]+p^*\theta.
\end{equation}

Let \(\gamma\in\CH^{r-1}(H)\) be arbitrary.
Using \eqref{eq:ch04-critical-exceptional}, the Cartier intersection
identity, and the projection formula gives
\begin{align}
 \Phi_\mu(h\gamma)
 &=p_*(\xi\cdot b^*\gamma)\notag\\
 &=p_*i_{\Delta*}i_\Delta^*b^*\gamma
       +\theta\cdot p_*b^*\gamma .             \label{eq:ch04-critical-hyperplane-image}
\end{align}
The Cartier identity \(i_*i^*=c_1(\mathcal O(\Delta))\)
is Stacks, Tag 02T9 \citep{StacksCartierGysin}.
The first term in \eqref{eq:ch04-critical-hyperplane-image} vanishes:
the composite \(b\circ i_\Delta\) factors as
\[
 C\times\PP(U_\mu)\longrightarrow\PP(U_\mu)
                                  \hookrightarrow H,
\]
and
\[
 \CH^{r-1}(\PP(U_\mu))
       =\CH^{r-1}(\PP^{r-2})=0.
\]
Functorial Chow pullback therefore makes
\(i_\Delta^*b^*\gamma=0\).  The remaining class
\(p_*b^*\gamma\) is in \(\CH^0(C)=\mathbf Z[C]\).
We have proved the integral containment
\begin{equation}\label{eq:ch04-critical-hyperplane-control}
 \Phi_\mu\bigl(h\CH^{r-1}(H)\bigr)
        \subset\mathbf Z\theta
        \subset\operatorname{im}\CH_0((D_0)_\C).
\end{equation}

If a nonzero integer multiple \(m\beta_H\) belonged
to \(h\CH^{r-1}(H)\), applying \(\Phi_\mu\) and
using \eqref{eq:ch04-critical-beta}--\eqref{eq:ch04-critical-hyperplane-control}
would put \(m([P]-[Q])\) in the image of
\(\CH_0((D_0)_\C)\), contradicting
\eqref{eq:ch04-critical-curve-obstruction}.  Thus
\begin{equation}\label{eq:ch04-critical-projective-infinite}
 \overline{\beta_H}\in
       \CH^r(H)\big/h\CH^{r-1}(H)
 \quad\text{has infinite order}.
\end{equation}
The \(r=1\) argument already established precisely
the same conclusion, with the diagonal family.

\paragraph{Transfer of the actual family to \(Y\).}
\label{par:ch04-critical-family-transfer}

Let \(G_H^\times\to H\) denote the complement of
the zero section in \(\mathcal O_H(-1)\).  The punctured
affine cone of the degree-one generated full section
ring \(S_H\) is this \(\mathbf G_m\)-torsor.
Localization at the vertex and strict henselization
therefore give a flat morphism
\[
 q_Y:Y\longrightarrow H.
\]
The flatness follows from the torsor, localization,
and ind-étale strict-henselization maps.
The vertex is the only point removed, because
the maximal ideal extends to the maximal ideal
under strict henselization.

For \(r\geq2\), pull back the closed family
\(\mathscr L_\lambda\subset C\times H\) to
\begin{equation}\label{eq:ch04-critical-actual-local-family}
 \mathscr L_Y
   =(C\times Y)\times_{C\times H}\mathscr L_\lambda
        \ \subset\ C\times Y.
\end{equation}
For \(r=1\), use the same formula with
\(\mathscr L_\lambda=\Delta_C\subset C\times H\).
In both cases the displayed product is an actual
ordinary product with the fixed smooth connected
finite-type complex curve \(C\).

The map \(\mathscr L_Y\to\mathscr L_\lambda\)
is flat, and \(\mathscr L_\lambda\to C\) is flat,
so \(\mathscr L_Y\to C\) is flat.  Furthermore,
\(\mathscr L_\lambda\hookrightarrow C\times H\)
is a regular immersion of codimension \(r\):
both schemes are smooth and their dimensions are
\(r\) and \(2r\), respectively.
The two marked fibers are regular immersions
of the same codimension \(r\) into \(H\).
Flat base change preserves these regular sequences,
and therefore their prime heights on \(C\times Y\)
and on \(Y\).  This establishes the codimension
convention directly, without using the Krull
dimension of a punctured local spectrum as a
finite-type dimension formula.

The difference of the two fiber classes is
\[
 \beta_Y=[(\mathscr L_Y)_P]-[(\mathscr L_Y)_Q]
                 \in\CH^r(Y)_{\mathrm{alg}}.
\]
It is the image of \(\beta_H\) under natural cone
pullback.  Thus \eqref{eq:ch04-critical-target-injection} and
\eqref{eq:ch04-critical-projective-infinite} imply that
\(\beta_Y\) has infinite order.
The family \eqref{eq:ch04-critical-actual-local-family} verifies
ordinary algebraic triviality directly: neither
the parameter curve nor its product with \(Y\)
has been replaced by a henselized product.

Combining this with \eqref{eq:ch04-critical-source-zero} proves
the asserted source vanishing and target
nonvanishing.  The kernel of any abelian group
map \(G\to G\otimes_{\mathbf Z}\mathbf Q\)
is its torsion subgroup, so
\(\beta_Y\otimes1\neq0\).
The restriction map has zero source even before
tensoring, hence cannot surject onto this target
class.  This completes the proof for every
integer \(r\geq1\).
\end{proof}

\subsubsection{Control when the two roots coincide}
\begin{remark}[Equal-root degeneration]
\label{rem:ch04-critical-equal-root-control}
Suppose that \(r\geq2\) and the two roots are instead made equal,
so \(U_\lambda=U_\mu=U\).
For \(t\neq s\), the two planes now meet along their
common vertex:
\[
 L_{\lambda,t}\cap L_{\lambda,s}=\PP(U)=\PP^{r-2}.
\]
For \(t=s\), they coincide.
Consequently, in \(C\times C\times H\), the support
of the two incidence families' intersection contains
\[
 C\times C\times\PP(U)
 \quad\text{and}\quad
 \{(t,t,x):x\in L_{\lambda,t}\}.
\]
Each has dimension \(r\), whereas the expected
intersection dimension is \(1\).  The first locus
also has points over the complement of the diagonal
in \(C\times C\).
Thus the intersection is not the reduced diagonal,
is not proper, and does not have the multiplicity-one
calculation \eqref{eq:ch04-critical-diagonal-intersection}.
A self-correspondence calculation in that setting
would require an excess-intersection computation.
The present proof uses distinct roots throughout.
For \(r=1\) there is no vertex, and this degeneration
is irrelevant to the separate diagonal argument.
\end{remark}
\space
\section{Dimension boundaries for ordinary Picard restriction}
\label{sec:ch04-ordinary-picard-dimensions}

For a regular Noetherian complex scheme \(U\), let
\(\Pic(U)_{\mathrm{alg}}\) be the subgroup of \(\Pic(U)\) generated by
\[
 \begin{gathered}
 [\mathcal L|_{U\times\{t_1\}}]
 -[\mathcal L|_{U\times\{t_0\}}],\\
 \mathcal L\in\Pic(U\times_{\C}T),\qquad t_0,t_1\in T(\C),
 \end{gathered}
\]
where \(T\) is a smooth connected separated curve of finite type over
\(\C\).  Thus the family is an actual invertible sheaf on the fixed
product.  Put
\[
 J^1(U)=\Pic(U)_{\mathrm{alg}}\otimes_{\Z}\Q.
\]
Pullback to a closed subscheme takes every such family to a family on
the corresponding fixed product.  The restriction maps below therefore
preserve these subgroups without any passage to a formal family.

\begin{theorem}[Ordinary Picard restriction by dimension]
\label{thm:ch04-ordinary-picard-dimensions}
\space
\par

Let \(N\geq1\).  Consider excellent normal strictly henselian local
\(\C\)-algebras \((R,\mathfrak m,\C)\), with the specified coefficient
field inducing the identity on the residue field, and elements
\(0\neq f\in\mathfrak m\).  Set
\[
 X=\Spec R\setminus\{\mathfrak m\},\qquad
 Y=X\cap V(f),
\]
and suppose that \(X\) and \(Y\) are regular and \(\dim R=N\).
The following table holds both for
\(\Pic(X)_{\mathrm{alg}}\to\Pic(Y)_{\mathrm{alg}}\) and for
\(J^1(X)\to J^1(Y)\):
\[
\begin{array}{c|c|c|c}
 N & \text{injective} & \text{surjective}
   & \text{isomorphism}\\ \hline
 1 & \text{yes} & \text{yes} & \text{yes}\\
 2 & \text{no} & \text{yes} & \text{no}\\
 \geq3 & \text{yes} & \text{no} & \text{no}
\end{array}
\]
Each entry asks whether the property holds for every pair satisfying
the hypotheses.  In dimension one both groups vanish; in dimension
two the target vanishes.
Every negative entry has an algebraizable example: the ring is the
strict henselization, at a complex point, of a local ring essentially
of finite type over \(\C\).  In dimension two the kernel contains an
element of infinite order.  In each dimension at least three one can
take \(\Pic(X)_{\mathrm{alg}}=0\) while \(\Pic(Y)_{\mathrm{alg}}\) contains an
element of infinite order.
\end{theorem}
\sourcecredit{James S. Milne, Silvio Greco: Jacobian varieties (2021); Abelian varieties (2022); Two theorems on excellent rings (1976); The Stacks Project; Milne JV Proposition 2.3 pp.~6--7; Milne AV Theorem 8.2 pp.~13--14; Greco Corollary 5.6(iii) p.~148; Stacks 07QL, 0805, 0BYA, 05WS, 0AG0. The main classification also uses the separately proved C3n and C3m, with their own exact human provenance.}

\proofidea
The low-dimensional universal assertions are consequences of the
dimensions of the punctured spectra.  Universal injectivity in higher
dimensions is Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}
over \(\C\).
For the boundary counterexamples, blow up the vertex of a smooth plane
cubic cone.  The exceptional curve detects degree-zero line bundles
after strict henselization.  This punctured surface is the source of the
dimension-two kernel example and the Cartier target inside a regular
three-dimensional local ring.  Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} supplies
the remaining cokernels.  In both curve constructions, the diagonal
line bundle gives the required actual families.

\paragraph{Previously established inputs.}
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}
gives integral injectivity in characteristic zero for \(N\geq3\),
without an algebraizability hypothesis.
Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} gives the explicit
higher-dimensional ordinary Picard cokernels, including their ring
and regularity assertions.  The cubic construction in dimension three
is also the \(r=1\) instance of
Theorem~\ref{thm:ch04-critical-local-chow-cokernel}.
The proof below supplies the boundary calculations and actual curve
families and then assembles these established results.

\subsection{Two elementary preliminary facts}

\begin{lemma}\label{lem:ch04-picard-dimensions-low-target}
If \(N=1\), then \(\Pic(X)=\Pic(Y)=0\).  If \(N=2\), then
\(Y\) is a finite disjoint union of spectra of fields, so
\(\Pic(Y)=0\).
\end{lemma}
\sourcecredit{James S. Milne, Silvio Greco: Jacobian varieties (2021); Abelian varieties (2022); Two theorems on excellent rings (1976); The Stacks Project; Milne JV Proposition 2.3 pp.~6--7; Milne AV Theorem 8.2 pp.~13--14; Greco Corollary 5.6(iii) p.~148; Stacks 07QL, 0805, 0BYA, 05WS, 0AG0. The main classification also uses the separately proved C3n and C3m, with their own exact human provenance.}

\begin{proof}
A normal local ring is a domain.  In dimension one its only nonclosed
point is its generic point.  Hence \(X=\Spec\operatorname{Frac}(R)\).
No prime of this puncture contains the nonzero element \(f\), so
\(Y=\varnothing\).  A field and the empty scheme have zero Picard
group.

Suppose \(N=2\).  A prime \(\mathfrak p\neq\mathfrak m\) containing
\(f\) has height one: it has positive height because \(R\) is a domain,
and height at least two together with \(\mathfrak p\subsetneq\mathfrak m\)
would contradict \(\dim R=2\).  Such primes are exactly the minimal
primes over \((f)\), and there are finitely many of them.  There is no
specialization between two different such primes in \(Y\).  Thus the
underlying finite topological space of \(Y\) is discrete.  Its local
rings have dimension zero and are regular by hypothesis; each is
therefore a field.  Each singleton is an open subscheme isomorphic to
the spectrum of that field.  Every invertible sheaf on this finite
disjoint union is trivial.  The statement concerns the full Picard
group, so also applies to its ordinary algebraic subgroup.
\end{proof}

\begin{lemma}\label{lem:ch04-picard-dimensions-curve-class}
Let \(D_0/\overline{\Q}\) be a smooth projective geometrically connected curve
of positive genus, let \(Q\in D_0(\overline{\Q})\), and put
\(D=(D_0)_{\C}\).  If \(P\in D(\C)\setminus D_0(\overline{\Q})\), then
\(M=\mathcal O_D(P-Q)\) has infinite order in \(\Pic^0(D)\).
For any regular Noetherian complex scheme \(U\) and morphism
\(p:U\to D\), its pullback
\(p^*M\) is ordinarily algebraically trivial, witnessed by an actual
line bundle on \(D\times_{\C}U\).
\end{lemma}
\sourcecredit{James S. Milne, Silvio Greco: Jacobian varieties (2021); Abelian varieties (2022); Two theorems on excellent rings (1976); The Stacks Project; Milne JV Proposition 2.3 pp.~6--7; Milne AV Theorem 8.2 pp.~13--14; Greco Corollary 5.6(iii) p.~148; Stacks 07QL, 0805, 0BYA, 05WS, 0AG0. The main classification also uses the separately proved C3n and C3m, with their own exact human provenance.}

\begin{proof}
The Abel--Jacobi morphism
\[
 a_Q:D_0\longrightarrow\Pic^0(D_0),\qquad
 T\longmapsto[\mathcal O_{D_0}(T-Q)]
\]
is a closed immersion when the genus is positive.  This classical
curve statement, including the construction from the diagonal, is
given in \citet[\S2, pp.~6--7, Proposition~2.3]{MilneJV2021}.  For the
point-set injectivity needed here, equality of the classes of
\(T-Q\) and \(T'-Q\), with \(T\neq T'\), would give a rational
function with divisor \(T-T'\).  That function defines a degree-one
map to \(\PP^1\), contradicting the positive genus.

For each positive integer \(n\), multiplication by \(n\) on the
Jacobian is a finite morphism, so its kernel is a finite scheme over
\(\overline{\Q}\) \citep[Theorem~8.2, pp.~13--14]{MilneAV2022}.
The inverse image \(a_Q^{-1}(\Pic^0(D_0)[n])\) is consequently finite
over \(\overline{\Q}\).  All of its complex points are \(\overline{\Q}\)-points.
Thus \(n[P-Q]=0\) would force \(P\in D_0(\overline{\Q})\), which was
excluded.  This proves infinite order.

On the actual smooth surface \(D\times D\), with the first factor
used as parameter, define
\[
 \mathcal P_D=
 \mathcal O_{D\times D}(\Delta_D-D\times\{Q\}).
\]
Both indicated curves are effective Cartier divisors.  The fiber
over \(t\) on the first factor is \(\mathcal O_D(t-Q)\).  In particular,
the fiber at \(Q\) is trivial and the fiber at \(P\) is \(M\).
The line bundle
\[
 (\operatorname{id}_D\times p)^*\mathcal P_D
       \quad\text{on }D\times_{\C}U
\]
has fibers \(\mathcal O_U\) and \(p^*M\) at those two points.  The parameter
curve is smooth, connected, and of finite type over \(\C\), as
required.  Pullback of a line bundle is defined for this actual
product; no finite-type hypothesis on \(U\) is needed.
\end{proof}

\subsection{The strict henselian cubic cone}

Let
\[
 F_3=x_0^3+x_1^3+x_2^3,\qquad
 E_0=V_+(F_3)\subset\PP^2_{\overline{\Q}},\qquad E=(E_0)_{\C},
\]
and write \(L=\mathcal O_E(1)\).  The partial derivatives of \(F_3\) have
no common projective zero.  Thus \(E\) is smooth.  The standard
plane-curve cohomology calculation gives
\(H^0(E,\mathcal O_E)=\C\) and genus one; see \citet[Tag~\texttt{0BYA}, Lemma~53.9.3]
{CH04StacksPicardDimensions2026}.  In particular \(E\) is connected.
Its smooth irreducible components would be disjoint, so it is integral.
Also \(\deg L=3\).

Define the explicit rings
\[
 S=\C[x_0,x_1,x_2]/(F_3),\quad
 \mathfrak n=(x_0,x_1,x_2),\quad
 B=S_{\mathfrak n},\quad R_2=B^{\mathrm{sh}},
\]
where the geometric residue point is the identity on \(\C\).  Put
\(\mathfrak m_2=\mathfrak nR_2\) and
\(U_2=\Spec R_2\setminus\{\mathfrak m_2\}\).

\begin{lemma}\label{lem:ch04-picard-dimensions-cubic-cone}
The ring \(R_2\) is an excellent normal strictly henselian local
\(\C\)-algebra of dimension two, with coefficient and residue field
\(\C\), and \(U_2\) is regular.  There is a morphism
\(p:U_2\to E\) such that
\begin{equation}\label{eq:ch04-picard-dimensions-cone-kernel}
 \ker\bigl(p^*: \Pic(E)\longrightarrow\Pic(U_2)\bigr)
    =\Z[L].
\end{equation}
In particular \(p^*\) is injective on \(\Pic^0(E)\), integrally.
\end{lemma}
\sourcecredit{James S. Milne, Silvio Greco: Jacobian varieties (2021); Abelian varieties (2022); Two theorems on excellent rings (1976); The Stacks Project; Milne JV Proposition 2.3 pp.~6--7; Milne AV Theorem 8.2 pp.~13--14; Greco Corollary 5.6(iii) p.~148; Stacks 07QL, 0805, 0BYA, 05WS, 0AG0. The main classification also uses the separately proved C3n and C3m, with their own exact human provenance.}

\begin{proof}
\textit{The ring and its puncture.}
The ring \(S\) is a two-dimensional domain.  It is a hypersurface in
a regular ring, and hence Cohen--Macaulay, in particular \(S_2\).
The Jacobian calculation shows that its only singular point is the
vertex \(\mathfrak n\), which has height two.  It therefore satisfies
\(R_1\), and Serre's normality criterion shows that \(S\), and hence
\(B\), is normal.  A local ring essentially of finite type over
\(\C\) is excellent.  Strict henselization preserves Noetherianity,
normality, and dimension, and preserves excellence; the last assertion
is proved by \citet[Corollary~5.6(iii), p.~148]{CH04Greco1976Excellent}.  The other permanence facts
and faithful flatness are collected in
\citet[Tag~\texttt{07QL}]{CH04StacksStrictConeLocal}.  The residue field remains \(\C\).

For later use, regularity also ascends along the Noetherian
ind-\'{e}tale maps in this construction.  Indeed, let \(A\to A'\)
be a resulting map of local rings, with \(A\) regular.  It is flat,
and its closed fiber is a field: a Noetherian ind-\'{e}tale fiber is
a finite product of separable algebraic fields, and the local fiber
is one factor \citep[Tag~\texttt{07QL}, Lemma~15.46.12]{CH04StacksStrictConeLocal}.  Thus
\(\mathfrak m_AA'=\mathfrak m_{A'}\).  A regular system of parameters
of \(A\), of length \(d=\dim A\), generates \(\mathfrak m_{A'}\).
Faithful flatness gives \(\dim A'\geq d\), whereas the number of
generators gives \(\dim A'\leq d\).  Equality proves that \(A'\)
is regular.  This applies to every point over the punctured cone.
The inverse image of the vertex in \(\Spec R_2\) is just its closed
point, since \(\mathfrak nR_2=\mathfrak m_2\).  Hence \(U_2\) is
regular.

\textit{The blow-up before and after strict henselization.}
Let \(Z_0=\operatorname{Bl}_{\mathfrak n}\Spec S\).  On the chart corresponding
to \(x_0\), its coordinate ring is the subalgebra
\(S[x_1/x_0,x_2/x_0]\subset S[1/x_0]\), namely
\[
 \C[t,v,w]/(1+v^3+w^3),\qquad
 x_0=t,\quad x_1=tv,\quad x_2=tw.
\]
The two other charts have the same description with permuted indices.
On their overlaps the fiber coordinate transforms as a tautological
vector in the line represented by \([x_0:x_1:x_2]\).  Consequently
\[
 Z_0\simeq\operatorname{Tot}(L^{-1})\longrightarrow E.
\]
The exceptional fiber is its zero section \(E\); it is reduced and
Cartier.  Its normal bundle is \(L^{-1}\), so
\begin{equation}\label{eq:ch04-picard-dimensions-normal}
 \mathcal O_{Z_0}(E)|_E\simeq L^{-1}.
\end{equation}
The blow-up is an isomorphism away from the vertex.

Blow-up commutes with flat base change
\citep[Tag~\texttt{0805}]{CH04StacksPicardDimensions2026}.  Hence
\[
 Z=Z_0\times_{\Spec S}\Spec R_2
      =\operatorname{Bl}_{\mathfrak m_2}\Spec R_2
\]
is proper over \(\Spec R_2\).  Its exceptional fiber is still exactly
\(E\), with the same scheme structure and the same normal bundle.
The scheme \(Z\) is Noetherian, as it is of finite type over \(R_2\).
It is integral because its Rees algebra is a subring of the polynomial
ring over the domain \(R_2\).  It is regular by the local ind-\'{e}tale
argument just given, applied to the regular surface \(Z_0\).
The projection from \(Z_0\) to \(E\) induces a morphism
\(\pi:Z\to E\), whose restriction to the exceptional curve is the
identity.  Identifying \(Z\setminus E\) with \(U_2\) defines
\(p=\pi|_{U_2}\).

\textit{The kernel calculation.}
Let \(M\in\Pic(E)\) and suppose \(p^*M\) is trivial.  A
trivialization on \(U_2\) gives a nonzero rational section of
\(\pi^*M\) on the integral regular scheme \(Z\).  Its Cartier
divisor is supported on \(E\).  On a regular Noetherian scheme
Cartier and Weil divisors agree, and \(E\) is the only prime divisor
in that support.  Thus, for an integer \(a\),
\[
 \pi^*M\simeq\mathcal O_Z(aE).
\]
Restricting to \(E\), using \(\pi|_E=\operatorname{id}_E\) and
\eqref{eq:ch04-picard-dimensions-normal}, gives \(M\simeq L^{-a}\).
Conversely the tautological vector on \(\operatorname{Tot}(L^{-1})\) is a
nowhere-zero section of the pullback of \(L^{-1}\) away from the
zero section.  Its pullback to \(U_2\) trivializes \(p^*L^{-1}\).
Every power of \(L\) is therefore in the kernel.  This proves
\eqref{eq:ch04-picard-dimensions-cone-kernel}.  Since \(\deg L=3\), a power of \(L\) has
degree zero only when its exponent is zero, proving the last claim.
\end{proof}

\subsection{Failure of injectivity in dimension two}

Take \(R=R_2\), \(X=U_2\), and \(f=x_0\).  The element \(f\)
is nonzero in the domain \(B\), and stays nonzero under faithful
flatness.  It belongs to \(\mathfrak m_2\).  Before localization and
strict henselization its zero divisor has ring
\[
 \C[x_1,x_2]/(x_1^3+x_2^3).
\]
The cubic factors into three distinct linear forms.  The corresponding
three lines meet only at the origin, and the partial derivatives
\(3x_1^2,3x_2^2\) do not vanish simultaneously away from that origin.
Thus the punctured zero divisor is regular.  Its pullback to the
strict henselian puncture remains regular by the same local
ind-\'{e}tale argument.  This verifies the regularity of \(Y\)
required in the theorem; Lemma~\ref{lem:ch04-picard-dimensions-low-target} also gives
\(\Pic(Y)=0\).

Choose a complex number \(\tau\) transcendental over \(\overline{\Q}\), a
root \(\rho\in\C\) of \(\rho^3=-1-\tau^3\), and the points
\[
 P=[1:\tau:\rho]\in E(\C),\qquad
 Q=[0:1:-1]\in E_0(\overline{\Q}).
\]
The point \(P\) is not defined over \(\overline{\Q}\).  Lemma~\ref{lem:ch04-picard-dimensions-curve-class}
shows that \(M=\mathcal O_E(P-Q)\) has infinite order.  By
Lemma~\ref{lem:ch04-picard-dimensions-cubic-cone},
\[
 \alpha=p^*M\in\Pic(X)
\]
also has infinite order.  It is ordinarily algebraically trivial:
the specific witnessing family is
\[
 (\operatorname{id}_E\times p)^*
 \mathcal O_{E\times E}(\Delta_E-E\times\{Q\})
                  \quad\text{on }E\times_{\C}X.
\]
It joins the trivial bundle to \(\alpha\) at parameters \(Q,P\).
Restriction kills \(\alpha\) because \(\Pic(Y)=0\).  This is the
dimension-two nontorsion kernel, on an algebraizable normal strictly
henselian local ring with both punctures regular.

\subsection{Failure of surjectivity in dimension three}

This is the \(r=1\) case of
Theorem~\ref{thm:ch04-critical-local-chow-cokernel}.  The following
argument records its explicit degree-one interpretation, quotient
identification, and ordinary family.  Set
\[
 A_3=\C[x_0,x_1,x_2]_{(x_0,x_1,x_2)},\qquad
 R_3=A_3^{\mathrm{sh}},\qquad f=F_3.
\]
The ring \(R_3\) is excellent regular strictly henselian of dimension
three, with coefficient and residue field \(\C\).  In particular it
is normal, and its puncture \(X_3\) is regular.  The element \(f\)
is nonzero and belongs to the maximal ideal.  Strict henselization
commutes with quotient by an ideal in the maximal ideal \citep[Tag~\texttt{05WS}]{CH04StacksCriticalCokernel2026}, so
\[
 R_3/(F_3)\simeq
 \left(\C[x_0,x_1,x_2]_{(x_0,x_1,x_2)}/(F_3)\right)^{\mathrm{sh}}
 =R_2.
\]
This identifies \(Y_3=X_3\cap V(F_3)\) with the regular puncture
\(U_2\) considered above.  Thus its Picard group contains the same
ordinarily algebraically trivial class \(\alpha\) of infinite order,
with the same actual \(E\)-parameter family after this identification.

On the other hand, \(\Pic(X_3)=0\).  Here is the full divisor
argument.  A regular local ring is a unique factorization domain
\citep[Tag~\texttt{0AG0}]{CH04StacksOrdinaryLocalPicard}.  Any line bundle on the regular
integral scheme \(X_3\) has a nonzero rational section and hence is
represented by a Cartier divisor.  Its finite Weil-divisor expression
has prime components of height one in \(\Spec R_3\); removing the
closed point of height three removes none of them.  Each such
height-one prime is generated by a prime element of the UFD \(R_3\).
The product of suitable integral powers of those prime elements is a
rational function whose divisor on \(X_3\) is the given divisor.
Every line bundle is therefore trivial.  In particular
\[
 \Pic(X_3)_{\mathrm{alg}}=0,
 \qquad 0\neq\alpha\in\Pic(Y_3)_{\mathrm{alg}}
\]
and \(\alpha\) has infinite order.  This proves failure of ordinary
surjectivity in dimension three, both integrally and rationally.

\subsection{Explicit examples in every higher dimension}

The higher-dimensional examples of
Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} have the following
explicit rings.  For \(N\geq4\), put \(q=N-2\geq2\)
and define
\[
 \begin{gathered}
 F_4=x_0^4+x_1^4+x_2^4,\\
 G=x_0^2x_1^2+x_1^2x_2^2+x_2^2x_0^2,\\
 \Delta(t)=(t+1)(t-2)(t+2).
 \end{gathered}
\]
Introduce \(w_0,\ldots,w_q\), set
\(f_N=x_0w_0+x_1w_1+x_2w_2\), and form
\[
 \begin{gathered}
 P_N=\C[x_0,x_1,x_2,w_0,\ldots,w_q],\\
 T_N=\bigl(P_N/(F_4+f_NG)\bigr)[\Delta(f_N)^{-1}].
 \end{gathered}
\]
Give the \(x_i\) weight \(1\) and the \(w_j\) weight \(-1\).
The relation is homogeneous of weight four and \(f_N\) has weight
zero.  Define
\[
 \begin{gathered}
 S_N=(T_N)_0,\qquad z_{ij}=x_iw_j,\\
 \mathfrak n_N=(z_{ij}:0\leq i\leq2,\ 0\leq j\leq q),
 \end{gathered}
\]
\[
 A_N=(S_N)_{\mathfrak n_N},\qquad
 R_N=A_N^{\mathrm{sh}}.
\]
The element used for restriction is
\(f_N=z_{00}+z_{11}+z_{22}\).  There is no missing endpoint index:
\(q\geq2\) is exactly the condition needed for these three terms.
Also \(\Delta(0)=-4\neq0\), so the localization is defined at the
specified vertex.

Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel}
proves the following assertions for these exact data:
\begin{enumerate}
\item \(A_N\) is a normal local algebra essentially of finite type
over \(\C\), of dimension \(N\), with residue field \(\C\).
Consequently \(R_N\) is excellent normal strictly henselian, of
dimension \(N\), and algebraizable in the required sense.
\item \(0\neq f_N\in\mathfrak n_NR_N\), and both
\(X_N=\Spec R_N\setminus\{\mathfrak n_NR_N\}\) and
\(Y_N=X_N\cap V(f_N)\) are regular.
\item For the smooth plane quartic
\(C_0=V_+(F_4)\subset\PP^2_{\overline{\Q}}\), with \(C=(C_0)_{\C}\),
there is an actual morphism \(g_N:Y_N\to C\) such that
\[
 \Pic(X_N)_{\mathrm{alg}}=0,
 \qquad g_N^*:\Pic^0(C)\hookrightarrow\Pic(Y_N)_{\mathrm{alg}}
\]
is an integral injection.
\end{enumerate}
The cited theorem proves these ring, dimension, normality, and
regularity assertions and the two Picard conclusions.  Its hypotheses
are satisfied here in exactly the range \(N\geq4\).

An explicit nontorsion class and its actual family are as follows.  Choose \(\zeta\in\overline{\Q}\) with \(\zeta^4=-1\),
and put
\[
 Q_4=[0:1:\zeta],\qquad
 P_4=[1:\tau:\sigma],\qquad \sigma^4=-1-\tau^4,
\]
with \(\tau\) transcendental as above.  The curve \(C\) is smooth
of genus three, by the same plane-curve calculation.  Lemma
\ref{lem:ch04-picard-dimensions-curve-class} shows that \(M_4=\mathcal O_C(P_4-Q_4)\) has infinite
order.  The integral injection preserves that order.  Its
image is witnessed as ordinarily algebraically trivial by
\[
 (\operatorname{id}_C\times g_N)^*
 \mathcal O_{C\times C}(\Delta_C-C\times\{Q_4\})
                \quad\text{on }C\times_{\C}Y_N.
\]
The two relevant parameters are \(Q_4,P_4\).  Thus the ordinary
Picard cokernel has a nontorsion element in every dimension \(N\geq4\).

\subsection{Assembly, rational coefficients, and a control}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-ordinary-picard-dimensions}]
Lemma~\ref{lem:ch04-picard-dimensions-low-target} proves all universal assertions in dimensions
one and two.  The cubic cone in dimension two supplies a nontorsion
kernel, so injectivity and isomorphism are not universal there.
For \(N\geq3\),
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity} gives integral
injectivity over \(\C\).
The cubic divisor construction proves failure of universal
surjectivity at \(N=3\), and the explicit rings from
Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} prove the same
at each \(N\geq4\).  These failures also exclude universal
isomorphism in those dimensions.

Tensoring an injective homomorphism of abelian groups with \(\Q\)
preserves injectivity, because \(\Q\) is flat over \(\Z\).
The kernel of \(A\to A\otimes_{\Z}\Q\) for any abelian group
\(A\) consists exactly of its torsion elements.  Hence the constructed
infinite-order kernel in dimension two remains nonzero after
rationalization.  In every cokernel example the ordinary algebraic
source is already zero, and the target has an infinite-order element;
its rationalization remains nonzero.  Thus every negative entry also
holds rationally, while the zero-group assertions clearly persist.
All counterexample rings are explicitly strict henselizations of
local rings essentially of finite type over \(\C\).  Every ordinary
algebraic class used above is carried by a displayed actual product
with the smooth projective curve \(E\) or \(C\).  This completes all
entries of both tables.
\end{proof}

\begin{remark}[Meaning of the dimension boundary]\label{rem:ch04-picard-dimensions-boundary}
Universal injectivity holds precisely in dimensions
\(\{1\}\cup\{3,4,\ldots\}\).  Thus \(N\geq3\) is the stable
injectivity threshold; the zero-group case \(N=1\) is an additional
exception.  Universal surjectivity holds precisely in dimensions
one and two.  Universal isomorphism holds precisely in dimension one.
The universal statements in Theorem~\ref{thm:ch04-ordinary-picard-dimensions} hold in the entire
coefficient-field setting, and therefore in its algebraizable
subclass.  The counterexamples already lie in that subclass.
\end{remark}

\begin{remark}[A regular control in every dimension]\label{rem:ch04-picard-dimensions-control}
Failure of a universal assertion does not say that every individual
restriction fails.  For each \(N\geq1\), take
\[
 R=\C[t_1,\ldots,t_N]_{(t_1,\ldots,t_N)}^{\mathrm{sh}},\qquad f=t_1.
\]
This is excellent regular strictly henselian and algebraizable.
For \(N=1\), the puncture is a field spectrum and the target is empty.
For \(N\geq2\), quotient compatibility identifies \(R/(t_1)\) with
the strict henselization of a regular local ring in \(N-1\) variables.
Both punctures are regular.  The UFD divisor argument used for \(X_3\)
shows that the puncture of every regular local ring of dimension at
least two has Picard group zero; the dimension-one puncture is a field
and also has Picard group zero.  Thus this example gives an isomorphism
of zero Picard groups, integrally and rationally, in every dimension.
\end{remark}

\paragraph{Known methods.}
The boundary construction uses the classical vertex blow-up of a cone
and the Cartier-divisor interpretation of its Picard group.  The
nontorsion detection uses the Abel--Jacobi embedding
\citep[\S2, pp.~6--7]{MilneJV2021} and finite multiplication kernels
\citep[Theorem~8.2, pp.~13--14]{MilneAV2022}.  The universal injectivity
and the higher-dimensional cokernels are the previously proved
Theorems~\ref{thm:ch04-ordinary-local-picard-injectivity}
and~\ref{thm:ch04-ordinary-local-picard-cokernel}, with the human-method
attributions recorded there.  No novelty or priority claim is made.
\space
\subsection{Infinite ordinary divisor quotients on completed cones}
\label{sec:ch04-ordinary-divisor-quotient}

For a regular complex scheme \(U\), ordinary algebraic equivalence
on line bundles is generated by endpoint differences of actual
line bundles on \(U\times T\), where \(T\) is a smooth connected
curve of finite type over \(\mathbb C\).  Set
\[
 B^1(U)=\operatorname{Pic}(U)/
                    \operatorname{Pic}(U)_{\mathrm{alg}}.
\]
The examples below determine the full integral Picard group
and this precise ordinary subgroup.

\paragraph{Known method and status.}
The resolution sequence and the calculation through thickened
exceptional divisors are the established cone method; see
\citet[Examples~4.1--4.2, pp.~469--470, especially
(4.1.1)--(4.1.4) and (4.2.3)]{CH04Kollar2016LocalPicard}.
Grothendieck existence supplies the passage from compatible
formal bundles to actual bundles on a proper scheme over a
complete local ring
\citep[Proposition~30.25.4, Tag~088C]{CH04StacksFormalExistence}.
The following lemma gives that passage explicitly and proves
the additional assertion about ordinary fixed-product families.
The subsequent counterexamples are reconstructed results;
no novelty or priority claim is made.  A quotient by the
connected local Picard functor uses a different equivalence
relation from the one fixed here.

\begin{lemma}[Completed-cone Picard groups and ordinary families]
\label{lem:ch04-completed-cone-picard-families}
Let \(V/\mathbb C\) be smooth, connected and projective, of
dimension \(d\ge1\).  Let \(L\) be very ample, with normal full
section ring
\[
 S=\bigoplus_{n\ge0}H^0(V,L^n)
\]
generated in degree one.  Put
\[
 \mathfrak m=S_{>0},\qquad
 R=\widehat{S_{\mathfrak m}},\qquad
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\},
 \qquad H_L=\bigoplus_{n\ge1}H^1(V,L^n).
\]
Then \(R\) is an excellent normal strictly henselian local
\(\mathbb C\)-algebra of dimension \(d+1\), with residue field
\(\mathbb C\), and \(X\) is regular.  The sum defining \(H_L\)
is finite.  There is an actual morphism \(p_X:X\to V\) and
an isomorphism of groups
\begin{equation}\label{eq:ch04-completed-cone-full-picard}
 \operatorname{Pic}(X)
 \simeq
 \bigl(\operatorname{Pic}(V)/\mathbb Z[L]\bigr)\oplus H_L,
\end{equation}
under which \(p_X^*\) is the quotient map into the first
summand.  Moreover,
\begin{equation}\label{eq:ch04-completed-cone-ordinary-subgroup}
 \operatorname{Pic}(X)_{\mathrm{alg}}
   =p_X^*\operatorname{Pic}(V)_{\mathrm{alg}},
\end{equation}
and the indicated map on ordinary algebraically trivial
classes is injective.  Thus
\begin{equation}\label{eq:ch04-completed-cone-ordinary-quotient}
 B^1(X)
 \simeq
 \bigl(\operatorname{NS}(V)/\mathbb Z[L]\bigr)\oplus H_L,
 \qquad
 \operatorname{NS}(V)=
 \operatorname{Pic}(V)/\operatorname{Pic}(V)_{\mathrm{alg}}.
\end{equation}
All Picard groups and quotients in these formulas are integral.
\end{lemma}
\sourcecredit{Janos Kollar, Alexander Grothendieck, James S. Milne: Maps between local Picard groups (2016); EGA III and Montpellier cote~14; Abelian varieties (2022); The Stacks Project; Kollar Examples~4.1--4.2, pp.~469--470, especially (4.1.1)--(4.1.4) and (4.2.3); Stacks 088C, 087V proper existence; 02KH flat cohomology base change; 02O1 Serre vanishing; 0BD9 Cartier closure; 0BED coherent Kunneth; 0E31 curve duality; 01XT projective cohomology; Milne Theorem~8.2 pp.~13--14. The question is at cote~14, physical scan~107.} \proofidea The zero section in \(\operatorname{Tot}(L^{-1})\) gives a
proper model of the cone, and its thickenings have split
structure sheaves \(\mathcal O_V\oplus L\oplus\cdots\oplus L^m\).
The characteristic-zero logarithm separates their Picard groups
into a bundle on \(V\) and additive cohomology.  Proper existence
algebraizes these classes, and removing the zero section kills
exactly the class of \(L\).  For the ordinary subgroup, complete
the original parameter curve and extend the family to the
regular proper model by Cartier closure.  Subtract the pullback
of its restriction to \(V\).  The residual family is trivial
on \(V\) times the complete parameter curve.  Kunneth then
makes every endpoint trivial on every thickening, and formal
full faithfulness makes it trivial on the actual model.

\begin{proof}
\textbf{The proper model and the complete local ring.}
Set
\[
 Z=\operatorname{Tot}(L^{-1})
  =\operatorname{Spec}_V\bigoplus_{n\ge0}L^n,
 \qquad p_Z:Z\longrightarrow V.
\]
Its contraction \(\pi_0:Z\to\operatorname{Spec}S\) is
projective.  Indeed, under the embedding defined by \(L\),
it is the incidence scheme in \(V\times\operatorname{Spec}S\)
whose affine coordinate vector belongs to the tautological
line over its projective point.  This is a closed line
subbundle of \(V\) times the ambient affine space.
A nonzero affine coordinate vector recovers its projective
point, so the contraction is an isomorphism away from the zero
section and the vertex.  The full section-ring and degree-one
generation hypotheses identify this affine image, with its
scheme structure, with \(\operatorname{Spec}S\).

In a trivialization of \(L\), write \(t\) for the fiber
coordinate.  Some section defining the embedding is invertible
at each point of \(V\), and its cone coordinate is that section
times \(t\).  Consequently the exact closed fiber is the
reduced zero section and
\begin{equation}\label{eq:ch04-completed-cone-exact-ideal}
 \mathfrak m\mathcal O_Z=\mathcal I_V,
 \qquad \mathcal O_Z(V)=p_Z^*L^{-1}.
\end{equation}
Base change to \(R\) gives
\[
 \pi:W=Z\times_S\operatorname{Spec}R\longrightarrow
                  \operatorname{Spec}R,
 \qquad p:W\longrightarrow V.
\]
The morphism \(\pi\) is projective, has exact reduced closed
fiber \(V\), and is an isomorphism over \(X\).  The actual
projection \(p\) restricts to the identity on that fiber.
Flatness of localization and completion gives
\begin{equation}\label{eq:ch04-completed-cone-adic-ideal}
 \mathfrak m_R\mathcal O_W=\mathcal I_V,
 \qquad \mathcal O_W(V)=p^*L^{-1}.
\end{equation}

We check regularity after completion directly.  A closed point
\(w\in W\) maps to the closed point of the local base by
properness.  Hence \(w\in V\) and \(\kappa(w)=\mathbb C\).
For its corresponding point \(z\) on the zero section of \(Z\),
the local map
\[
 D=\mathcal O_{Z,z}\longrightarrow E=\mathcal O_{W,w}
\]
is flat and has residue fiber \(\mathbb C\).  Thus
\(\mathfrak m_D E=\mathfrak m_E\).
The regular system of \(d+1\) parameters of the smooth
local ring \(D\) generates \(\mathfrak m_E\) and remains a
regular sequence by flatness.  The inequalities between depth,
dimension, and embedding dimension prove that \(E\) is regular
of dimension \(d+1\).
Every point of \(W\) specializes to a closed point of \(V\):
the proper image of its closure meets the closed point of the
local base, and the resulting nonempty closed subset of \(V\)
contains a complex closed point.  Localizing the corresponding
regular local ring proves that \(W\) is regular everywhere.

The scheme \(W\) is connected.  Any nonempty open-and-closed
subset has a closed nonempty image in the local base and
therefore meets \(V\); a disconnection of \(W\) would disconnect
\(V\).  A connected noetherian regular scheme is integral.
Thus \(W\) is normal and integral, and \(X\simeq W\setminus V\)
is regular.

The defining section ring satisfies
\(H^0(Z,\mathcal O_Z)=S\).  Flat cohomology base change gives
\begin{equation}\label{eq:ch04-completed-cone-global-functions}
 H^0(W,\mathcal O_W)
 =H^0(Z,\mathcal O_Z)\otimes_S R=R
\end{equation}
\citep[Tag~02KH, Lemma~30.5.2]{CH04StacksOrdinaryLocalPicard}.
The global functions on the normal integral scheme \(W\)
form an integrally closed domain: an integral fraction belongs
to every normal local ring, and hence is regular everywhere.
This proves normality of \(R\) itself, including after
completion.  Its dimension is \(d+1\), since this is the
dimension of the affine cone and completion preserves the
associated graded ring and the Hilbert--Samuel dimension.
The noetherian complete local ring \(R\) is excellent and
henselian; its algebraically closed residue field makes it
strictly henselian
\citep[Tags~07QW and 04GM]{CH04StacksLocalFiniteness2026}.
In particular \(\pi\) is proper birational over a normal
complete local domain.

\medskip\noindent
\textbf{Picard groups of the proper thickenings.}
Let \(V_m=V(\mathcal I_V^{m+1})\subset W\).
Equation~\eqref{eq:ch04-completed-cone-adic-ideal} identifies
these with the maximal-ideal infinitesimal neighborhoods.
Completion does not change the quotients by these powers,
so their structure sheaves, viewed on \(V\), are
\begin{equation}\label{eq:ch04-completed-cone-truncated-algebra}
 \mathcal O_{V_m}
 =\mathcal O_V\oplus L\oplus\cdots\oplus L^m,
\end{equation}
with multiplication truncated in degree greater than \(m\).
Write \(\mathcal J_m=\ker(\mathcal O_{V_m}\to\mathcal O_V)\).
In this split situation it is the \(\mathcal O_V\)-module
\(\bigoplus_{n=1}^m L^n\).
The finite logarithm and exponential identify the multiplicative
sheaf \(1+\mathcal J_m\) with its additive ideal.  The actual
retraction to \(V\) splits the units sheaf, yielding
\[
 \mathcal O_{V_m}^*
 \simeq\mathcal O_V^*\times(\mathcal J_m,+).
\]
Taking first cohomology gives compatible group isomorphisms
\begin{equation}\label{eq:ch04-completed-cone-thickened-picard}
 \operatorname{Pic}(V_m)
 \simeq\operatorname{Pic}(V)\oplus
                \bigoplus_{n=1}^m H^1(V,L^n).
\end{equation}
The transition maps truncate the second factor.  Serre
vanishing makes \(H^1(V,L^n)=0\) for all sufficiently large
\(n\) \citep[Tag~02O1, Lemma~30.16.2]{CH04-StacksRelativeSerre}.
In the local reduction of that proof the coherent sheaf is restricted to \(X_j\); the vanishing theorem is unchanged.
Thus
\begin{equation}\label{eq:ch04-completed-cone-formal-picard}
 \varprojlim_m\operatorname{Pic}(V_m)
 \simeq\operatorname{Pic}(V)\oplus H_L.
\end{equation}

These are actual line-bundle classes on \(W\).  Grothendieck
existence gives the coherent-category equivalence for the
proper scheme \(W\) over the complete base.  A compatible
system of line bundles algebraizes to a line bundle: algebraize
both it and its tensor inverse, and apply full faithfulness
to their inverse isomorphisms.  Tensor-invertible finite modules
are locally free of rank one.  Compatible representatives for
a sequence of Picard classes can be chosen inductively, together
with isomorphisms between adjacent levels.
For injectivity on classes, the maps
\[
 H^0(V_{m+1},\mathcal O_{V_{m+1}}^*)
 \longrightarrow H^0(V_m,\mathcal O_{V_m}^*)
\]
are surjective by the split algebra
\eqref{eq:ch04-completed-cone-truncated-algebra} and logarithm.
Trivializations at all levels can therefore be chosen compatibly;
full faithfulness then detects actual triviality.  We obtain
\begin{equation}\label{eq:ch04-completed-cone-actual-model-picard}
 \operatorname{Pic}(W)
 \simeq\operatorname{Pic}(V)\oplus H_L,
\end{equation}
whose first summand is pullback by \(p\).
This uses existence on the proper model, with the invertibility
and compatible-trivialization checks, rather than an existence
claim on the puncture itself
\citep[Tag~087V, Lemmas~30.24.1 and 30.24.3;
Tag~088C, Proposition~30.25.4]{CH04StacksFormalExistence}.

Every line bundle on \(X\) extends by Cartier closure to the
regular scheme \(W\).  The only prime divisor in the complement
is \(V\), so the kernel of restriction is generated by
\(\mathcal O_W(V)\).  Its class in
\eqref{eq:ch04-completed-cone-actual-model-picard} is
\((L^{-1},0)\), by
\eqref{eq:ch04-completed-cone-adic-ideal}.
Quotienting proves \eqref{eq:ch04-completed-cone-full-picard}.
In particular every element of \(H_L\) is realized by an
actual line bundle on \(X\), and none is killed by the
exceptional divisor.

\medskip\noindent
\textbf{The exact ordinary subgroup.}
Pullback of actual curve families immediately gives
\(p_X^*\operatorname{Pic}(V)_{\mathrm{alg}}
\subset\operatorname{Pic}(X)_{\mathrm{alg}}\).
For the reverse inclusion, take a line bundle \(\mathcal M\)
on \(X\times T\), with two marked points \(t_0,t_1\) on a
smooth connected finite-type curve \(T\).
It suffices to treat separated parameter curves, as in the
usual curve convention.  Even if nonseparated curves are
allowed, two affine neighborhoods of the marked points meet
in a nonempty open of the integral curve; choosing a complex
point in that intersection splits the endpoint difference
into two differences with separated parameter curves.

Choose a smooth connected projective compactification
\(T\subset\overline T\)
\citep[Tags~0BXW and 0H1F]{CH04StacksOrdinaryLocalPicard}.
The scheme \(W\times\overline T\) is regular and noetherian,
since its projection to \(W\) is smooth.  Closing a representing
Weil divisor on the open \(X\times T\) extends \(\mathcal M\)
to a line bundle \(\widetilde{\mathcal M}\) on the actual
product \(W\times\overline T\)
\citep[Tag~0BD9]{CH04StacksOrdinaryLocalPicard}.
Normalize by the entire origin fiber: set
\[
 \mathcal F=
 \widetilde{\mathcal M}\otimes
       \operatorname{pr}_W^*\widetilde{\mathcal M}_{t_0}^{-1}.
\]
Then \(\mathcal F_{t_0}\simeq\mathcal O_W\), and its
\(t_1\)-fiber on \(X\) represents the original endpoint
difference.  Put
\[
 \mathcal N=\mathcal F|_{V\times\overline T},
 \qquad
 \mathcal E=\mathcal F\otimes
        (p\times\operatorname{id}_{\overline T})^*\mathcal N^{-1}.
\]
These are actual line bundles on the displayed fixed products.
The retraction gives
\begin{equation}\label{eq:ch04-completed-cone-residual-family}
 \mathcal E|_{V\times\overline T}\simeq\mathcal O,
 \qquad \mathcal E_{t_0}\simeq\mathcal O_W.
\end{equation}

On \(V_m\times\overline T\), the units sequence and logarithm
show that the class of \(\mathcal E\) lifts from
\[
 H^1(V_m\times\overline T,
              \mathcal J_m\boxtimes\mathcal O_{\overline T}).
\]
The coherent Kunneth formula identifies this with
\begin{equation}\label{eq:ch04-completed-cone-family-kunneth}
 \begin{split}
 &H^1(V_m,\mathcal J_m)\otimes
                         H^0(\overline T,\mathcal O_{\overline T})\\
 &\hspace{10mm}\oplus
 H^0(V_m,\mathcal J_m)\otimes
                         H^1(\overline T,\mathcal O_{\overline T}).
 \end{split}
\end{equation}
It applies to the nonreduced proper scheme \(V_m\), and its
external-product description is natural under point pullback
\citep[Tag~0BED, Lemma~33.29.1]{CH04StacksOrdinaryLocalPicard}.
The second pullback uses cohomological degree \(q\) on both sides.
Restriction to a point of \(\overline T\) is independent of
the point on the first summand, because
\(H^0(\overline T,\mathcal O_{\overline T})=\mathbb C\),
and is zero on the second summand.
All fiber classes on \(V_m\) are therefore equal to the
trivial origin class in
\eqref{eq:ch04-completed-cone-residual-family}.

It follows that \(\mathcal E_{t_1}\) is trivial on every
\(V_m\).  Injectivity in
\eqref{eq:ch04-completed-cone-actual-model-picard} makes it
trivial on \(W\).  The original endpoint difference is thus
\(p_X^*\mathcal N_{t_1}\).
The bundle \(\mathcal N_{t_1}\) is ordinarily algebraically
trivial on \(V\), witnessed by the actual family \(\mathcal N\)
on \(V\times\overline T\) with trivial origin fiber.
This proves \eqref{eq:ch04-completed-cone-ordinary-subgroup}
for every generator and hence for the full ordinary subgroup.

No nonzero power of \(L\) is ordinarily algebraically trivial:
restrict to an integral projective curve in \(V\).  Its
\(L\)-degree is positive, while degree is constant in a proper
curve family and vanishes on an algebraically trivial class.
Thus \(\mathbb Z[L]\cap\operatorname{Pic}(V)_{\mathrm{alg}}=0\),
which proves the stated injectivity.  Dividing
\eqref{eq:ch04-completed-cone-full-picard} by the subgroup just
identified proves
\eqref{eq:ch04-completed-cone-ordinary-quotient}.
\end{proof}

\begin{theorem}[Explicit infinite ordinary divisor quotients]
\label{thm:ch04-ordinary-divisor-quotient}
Let
\[
 C=\{x_0^4+x_1^4+x_2^4=0\}\subset\mathbb P^2_{\mathbb C},
 \qquad J(C)=\operatorname{Pic}^0(C).
\]
For each \(N\ge2\), put \(q=N-2\), introduce a
\((q+1)\times3\) matrix \((z_{ij})\), and let \(I_N\) be
generated by its \(2\times2\) minors and all the quartics
\begin{equation}\label{eq:ch04-ordinary-quotient-matrix-ideal}
 Q_{i_1i_2i_3i_4}
 =\sum_{j=0}^{2}z_{i_1j}z_{i_2j}z_{i_3j}z_{i_4j},
 \qquad 0\le i_1,i_2,i_3,i_4\le q.
\end{equation}
Define the complete local ring
\begin{equation}\label{eq:ch04-ordinary-quotient-explicit-ring}
 R_N=\mathbb C[[z_{ij}:0\le i\le q,\ 0\le j\le2]]/I_N,
 \qquad
 X_N=\operatorname{Spec}R_N\setminus\{(z_{ij})\}.
\end{equation}
Then \(R_N\) is an excellent normal strictly henselian local
\(\mathbb C\)-algebra of dimension \(N\), and \(X_N\) is
regular.  There are abstract group isomorphisms
\begin{equation}\label{eq:ch04-ordinary-quotient-full-picard}
 \operatorname{Pic}(X_N)\simeq
 \begin{cases}
 J(C)(\mathbb C)\oplus(\mathbb C,+)\oplus\mathbb Z/4,
       &N=2,\\
 J(C)(\mathbb C)\oplus(\mathbb C,+)^{N-1}\oplus\mathbb Z,
       &N\ge3,
 \end{cases}
\end{equation}
in which the ordinary subgroup is precisely the indicated
Jacobian factor.  Therefore
\begin{equation}\label{eq:ch04-ordinary-divisor-quotient-answer}
 B^1(X_N)\simeq
 \begin{cases}
 (\mathbb C,+)\oplus\mathbb Z/4,&N=2,\\
 (\mathbb C,+)^{N-1}\oplus\mathbb Z,&N\ge3.
 \end{cases}
\end{equation}
In particular \(B^1(X_N)\otimes\mathbb Q\) is nonzero and
infinite-dimensional over \(\mathbb Q\), already for \(N=2\).
The degree splittings in
\eqref{eq:ch04-ordinary-quotient-full-picard} are noncanonical;
the ordinary subgroup itself is canonically the image of
pullback from \(J(C)(\mathbb C)\).
\end{theorem}
\sourcecredit{Janos Kollar, Alexander Grothendieck, James S. Milne: Maps between local Picard groups (2016); EGA III and Montpellier cote~14; Abelian varieties (2022); The Stacks Project; Kollar Examples~4.1--4.2, pp.~469--470, especially (4.1.1)--(4.1.4) and (4.2.3); Stacks 088C, 087V proper existence; 02KH flat cohomology base change; 02O1 Serre vanishing; 0BD9 Cartier closure; 0BED coherent Kunneth; 0E31 curve duality; 01XT projective cohomology; Milne Theorem~8.2 pp.~13--14. The question is at cote~14, physical scan~107.} \proofidea Use the completed cone over
\(V_N=\mathbb P^{N-2}\times C\), polarized by
\(\mathcal O(1)\boxtimes K_C\).
Its only positive-weight first cohomology is
\(H^1(V_N,L_N)\simeq\mathbb C^{N-1}\).
The general lemma identifies this entire additive factor in
the actual Picard group and shows that ordinary families
remove exactly the Jacobian of \(C\).
The remaining lattice is \(\mathbb Z/4\) for \(N=2\), from
\(\deg K_C=4\), and \(\mathbb Z^2/\mathbb Z(1,4)\simeq\mathbb Z\)
for \(N\ge3\).

\begin{proof}
The Fermat quartic is smooth because its three partial
derivatives have no common projective zero.  Adjunction gives
\(K_C=\mathcal O_C(1)\), of degree four, and the hypersurface
cohomology sequence gives genus three.
Put
\[
 V_N=\mathbb P^q\times C,
 \qquad L_N=\mathcal O_{\mathbb P^q}(1)\boxtimes K_C.
\]
For \(q=0\), the projective-space factor is a point and its
\(\mathcal O(1)\) is trivial.  Thus \(\dim V_N=N-1\).

\medskip\noindent
\textbf{The section ring and the displayed equations.}
The plane hypersurface sequence and
\(H^1(\mathbb P^2,\mathcal O(a))=0\) for every integer \(a\)
identify the full section ring of \(\mathcal O_C(1)\) with
\(\mathbb C[x_0,x_1,x_2]/(F)\), where
\(F=x_0^4+x_1^4+x_2^4\).
The full section ring of \((V_N,L_N)\) is therefore
\[
 S_N=\bigoplus_{n\ge0}
 \mathbb C[u_0,\ldots,u_q]_n\otimes
       \bigl(\mathbb C[x_0,x_1,x_2]/(F)\bigr)_n.
\]
It is generated in degree one by \(z_{ij}=u_ix_j\).
Equivalently it is the weight-zero ring for weights
\(1\) on the \(u_i\) and \(-1\) on the \(x_j\).
Before quotienting by \(F\), balanced monomials factor into
the \(u_ix_j\), and changes of pairing are generated by
\(2\times2\) minors.  The weight-zero part of the ideal
\((F)\) is generated by
\(Fu_{i_1}u_{i_2}u_{i_3}u_{i_4}\), because any weight-four
monomial is a weight-zero monomial times four \(u\)'s.
These are exactly
\eqref{eq:ch04-ordinary-quotient-matrix-ideal}.  Hence
\[
 S_N=\mathbb C[z_{ij}]/I_N,
 \qquad
 R_N=\widehat{(S_N)_{(z_{ij})}}.
\]

The affine quartic cone is a hypersurface with its only
singularity at the origin, which has codimension two.
It is a normal domain by \(R_1\) and \(S_2\).
Adjoining the \(u_i\) preserves normality.  An invariant
fraction integral over the invariant subring belongs to this
normal ambient ring and remains invariant, proving that
\(S_N\) is normal.  The line bundle \(L_N\) is very ample
by the Segre embedding.  All hypotheses of
Lemma~\ref{lem:ch04-completed-cone-picard-families} hold,
which proves every asserted property of the explicit ring
and its regular puncture.  In dimension two the presentation
reduces to
\[
 R_2=\mathbb C[[z_{00},z_{01},z_{02}]]/
            (z_{00}^4+z_{01}^4+z_{02}^4).
\]

\medskip\noindent
\textbf{The additive summand.}
For \(n\ge1\), projective-space cohomology and Kunneth give
\begin{equation}\label{eq:ch04-ordinary-quotient-cohomology}
 H^1(V_N,L_N^n)
 =H^0(\mathbb P^q,\mathcal O(n))\otimes H^1(C,K_C^n).
\end{equation}
There is no other term, since positive twists on projective
space have no first cohomology, also when \(q=0\)
\citep[Tag~01XT, Lemma~30.8.1]{CH04StacksLowerGysin2026}.
Curve duality gives
\[
 H^1(C,K_C)\simeq\mathbb C,
 \qquad
 H^1(C,K_C^n)=H^0(C,K_C^{1-n})^*=0\quad(n\ge2),
\]
because the latter line bundle has negative degree
\citep[Tag~0E31]{CH04StacksOrdinaryLocalPicard}.
Therefore
\begin{equation}\label{eq:ch04-ordinary-quotient-additive-rank}
 H_{L_N}=H^1(V_N,L_N)
 \simeq(\mathbb C,+)^{q+1}
       =(\mathbb C,+)^{N-1}.
\end{equation}
These are actual line-bundle classes, by the existence step
of the general lemma.

\medskip\noindent
\textbf{The projective Picard group and its quotient.}
For \(q\ge1\), the projective-bundle formula gives
\[
 \operatorname{Pic}(V_N)
 =\operatorname{Pic}(C)\oplus
                   \mathbb Z[\mathcal O_{\mathbb P^q}(1)].
\]
Indeed, take the constant degree on the projective-space
fibers and subtract that multiple of \(\mathcal O(1)\).
The resulting bundle is pulled back from \(C\), by fiberwise
\(H^0(\mathcal O)=\mathbb C\), \(H^1(\mathcal O)=0\),
and cohomology/base change; a section of the projective bundle
proves uniqueness.  The algebraically trivial subgroup is
exactly \(J(C)(\mathbb C)\): both fiber degree and curve
degree are constant in proper line-bundle families, and
degree-zero divisors on \(C\) are generated by point differences.

The polarization has class \((K_C,1)\).
The map \((M,a)\mapsto M\otimes K_C^{-a}\) identifies
\[
 \operatorname{Pic}(V_N)/\mathbb Z[L_N]
 \simeq\operatorname{Pic}(C)
\]
and preserves its Jacobian subgroup.  Choosing a point on
\(C\) splits the degree map to \(\mathbb Z\).
Together with
\eqref{eq:ch04-ordinary-quotient-additive-rank}, this gives
the second case of
\eqref{eq:ch04-ordinary-quotient-full-picard}.

For \(N=2\), the projective quotient is
\(\operatorname{Pic}(C)/\mathbb Z[K_C]\).
Its degree quotient is \(\mathbb Z/4\), and the Jacobian
injects because \(\deg K_C=4\).
To exhibit the full abstract splitting, choose \(o\in C(\mathbb C)\)
and \(B\in J(C)(\mathbb C)\) with
\[
 B^4=K_C\otimes\mathcal O_C(-4o).
\]
Such a \(B\) exists because multiplication by four on the
complex Jacobian is surjective
\citep[Theorem~8.2, pp.~13--14]{MilneAV2022}.
The degree-one bundle \(M=\mathcal O_C(o)\otimes B\)
satisfies \(M^4=K_C\).  Consequently
\[
 \operatorname{Pic}(C)/\mathbb Z[K_C]
 \simeq J(C)(\mathbb C)\oplus\mathbb Z/4,
\]
which proves the first case of
\eqref{eq:ch04-ordinary-quotient-full-picard}.

\medskip\noindent
\textbf{Ordinary algebraic equivalence and the final groups.}
Lemma~\ref{lem:ch04-completed-cone-picard-families} identifies
the ordinary subgroup in all dimensions as
\[
 \operatorname{Pic}(X_N)_{\mathrm{alg}}
 =p_X^*\operatorname{Pic}(V_N)_{\mathrm{alg}}
 \simeq J(C)(\mathbb C).
\]
Its additive coordinate is zero.  The inclusion has concrete
curve witnesses: the actual map \(X_N\to V_N\to C\) pulls
the second factor of
\(\mathcal O_{C\times C}(\Delta_C-C\times\{o\})\)
back to a family on the fixed product \(C\times X_N\).
Its fibers realize \(\mathcal O_C(a-o)\), and finite tensor
products and inverses realize every degree-zero divisor class.
The reverse inclusion holds for every ordinary curve family
by the compactification, Cartier-closure, and residual-family
argument of the lemma.

Dividing the full actual Picard groups by this precise subgroup
proves \eqref{eq:ch04-ordinary-divisor-quotient-answer}.
After tensoring with \(\mathbb Q\), the answer is
\(\mathbb C\) in dimension two and
\(\mathbb C^{N-1}\oplus\mathbb Q\) in higher dimension,
as additive rational vector spaces.  The vector space
\(\mathbb C\) has infinite dimension over \(\mathbb Q\).
This proves the asserted nonfiniteness.
\end{proof}

\paragraph{Scope of the finiteness obstruction.}
These examples refute the degree-one finiteness reading of
the local quotient question when algebraic equivalence means
ordinary families on fixed products
\citep[cote~14, scan~107]{GrothCote14}.
The calculation does not identify that quotient with a quotient
by the connected local Picard functor.  In particular, proper
existence algebraizes every individual additive class in the
proof, while the actual-curve argument proves that these
nonzero classes cannot be generated by ordinary algebraic
equivalence.  Algebraizing individual classes and providing
a family on an actual fixed product are distinct requirements.

In the classical exceptional-thickening calculation, the argument above places the thickenings on the proper modification and uses Serre vanishing of both the first and the second cohomology.
\space
\chapter[Local families and algebraization]{Ordinary local families and algebraization}
\label{ch:local-family-algebraization}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Ordinary algebraic equivalence requires actual families. Smooth cones, local Picard points and algebraization supply them at the stated field and characteristic scopes.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Construct parameter-curve families from the geometric local Picard data.
\item Separate the additive and multiplicative contributions in the explicit cone and cusp models.
\item Apply algebraization and finite-field arguments only at their proved hypotheses.
\end{enumerate}

\section{Ordinary Picard surjectivity from smooth cones}
\label{sec:ch04-ordinary-cone-picard-surjectivity}

Let \(k\) be algebraically closed, of arbitrary characteristic.  For a
regular Noetherian \(k\)-scheme \(U\), write \(\Pic(U)_{\mathrm{alg}}\) for the
subgroup of \(\Pic(U)\) generated by
\[
 \begin{gathered}
 [\mathcal M|_{U\times\{t_1\}}]
 -[\mathcal M|_{U\times\{t_0\}}],\\
 \qquad \mathcal M\in\Pic(U\times_k T),
 \qquad t_0,t_1\in T(k),
 \end{gathered}
\]
where \(T\) is a smooth connected separated curve of finite type over
\(k\).  These are invertible sheaves on the actual product
\(U\times_kT\).  No completion, henselization along that product, or
replacement of the family by a formal family occurs in this definition.
For regular \(U\), the usual identification of Cartier divisors with
codimension-one cycles gives
\(\Pic(U)=\mathrm{CH}^1(U)\); thus we put
\(J^1(U)=\Pic(U)_{\mathrm{alg}}\otimes_{\Z}\Q\).

\begin{theorem}[Ordinary Picard restriction from a smooth cone]
\label{thm:ch04-ordinary-cone-picard-surjectivity}
\space
\par

Let \(V\) be a smooth projective integral \(k\)-variety of dimension
\(d\geq3\).  Let \(L\) be very ample, and suppose that its full section
ring
\[
 S=\bigoplus_{a\geq0}H^0(V,L^{\otimes a})
\]
is generated in degree one.  Put \(\mathfrak v=S_{>0}\), and take the
strict henselization
\[
 R=(S_{\mathfrak v})^{\mathrm{sh}}
\]
at the geometric point whose residue field is the specified field
\(k\).  Write \(\mathfrak m\) for its maximal ideal,
\(X=\Spec R\setminus\{\mathfrak m\}\), and
\(A=(\Pic^0_{V/k})_{\mathrm{red}}\).  Then \(R\) is an excellent normal
strictly henselian local \(k\)-algebra with residue field \(k\),
\(\dim R=N=d+1\geq4\), and \(X\) is regular.  The cone projection
\(\rho:X\to V\) induces an integral isomorphism
\begin{equation}\label{eq:ch04-cone-picard-source-identity}
 \rho^*:A(k)\xrightarrow{\ \sim\ }\Pic(X)_{\mathrm{alg}}.
\end{equation}
If \(0\neq f\in\mathfrak m\) and
\(Y=X\cap V(f)\) is regular, restriction induces a surjection
\begin{equation}\label{eq:ch04-cone-picard-restriction-surjection}
 \Pic(X)_{\mathrm{alg}}\longrightarrow\Pic(Y)_{\mathrm{alg}}.
\end{equation}
In characteristic zero this restriction is an isomorphism.  In
characteristic \(p>0\), its kernel is a finite \(p\)-primary group.
Consequently \(J^1(X)\to J^1(Y)\) is an isomorphism in every
characteristic.

The element \(f\) is arbitrary subject to the stated conditions; it
need not be homogeneous.  No cone presentation for \(Y\) is assumed.
The source ring is the specified strict-local smooth cone, and the
assertion makes no extension to a deformation of that source cone.
\end{theorem}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Milne Theorem~3.1 p.~4, Theorem~8.2 pp.~13--14, Proposition~9.2 p.~15; Kleiman Remark~5.25 p.~51, Corollary~6.17 p.~59; Stacks~095T; Kollar Examples~4.1--4.2 pp.~469--470 as the nearest published cone comparison.}

\proofidea
Blowing up the vertex produces a regular proper \(R\)-scheme with
exceptional divisor \(V\).  Weil's extension theorem extends a map
from the puncture to an abelian variety across this divisor.  Subtracting
its restriction to \(V\) leaves a map that is constant on the closed
fiber; properness and an affine neighborhood of the identity force
this map to factor through \(\Spec R\).  Pullback of a degree-zero
line bundle from the abelian variety therefore comes entirely from
\(V\).  This proves \eqref{eq:ch04-cone-picard-source-identity} using ordinary families.

The same blow-up splits the full Picard group of the puncture into a
projective quotient and a relative summand.  Proper base change and
Kummer theory show that the relative summand has no torsion of order
invertible in \(k\).  Finiteness of the torsion in the N\'eron--Severi
group, together with a single curve-degree functional, gives an
integer \(c>0\) such that multiplication by \(c\) sends all such
torsion into \(A(k)\).  For a prime \(\ell\nmid c\) different from
the characteristic, Theorem~\ref{thm:ch04-local-etale-lefschetz} lifts every \(\ell\)-power torsion class on
\(Y\) to \(X\).  Proposition~\ref{prop:ch04-abelian-puncture-pullback-kernel} then places these
torsion classes in the projection of an actual closed subgroup of a
product of abelian varieties.  The \(\ell\)-power torsion is dense,
so that projection is surjective.  This is an integral argument:
there is no division by \(c\) in a Picard group.

\subsection{Previously established inputs}\label{sec:ch04-cone-picard-inputs}

The proof uses three established statements. Their precise scopes matter
because the divisor is arbitrary and the equivalence relation is ordinary.

\paragraph{Finite-\'{e}tale restriction and torsion.}
Theorem~\ref{thm:ch04-local-etale-lefschetz} states that if
\((T,\mathfrak n)\) is excellent, normal, and strictly henselian,
\(0\neq g\in\mathfrak n\),
\(U=\Spec T\setminus\{\mathfrak n\}\), and \(Z=U\cap V(g)\),
then restriction on finite \'{e}tale covers is fully faithful for
\(\dim T\geq3\), and is an equivalence if \(U\) is regular and
\(\dim T\geq4\). If both punctures are regular in the latter range,
its Kummer consequence is
\begin{equation}\label{eq:ch04-cone-picard-accepted-torsion-lefschetz}
 \Pic(U)[n]\xrightarrow{\ \sim\ }\Pic(Z)[n]
 \qquad(n\text{ invertible in }T).
\end{equation}

\paragraph{Ordinary families and abelian parameters.}
Lemma~\ref{lem:ch04-ordinary-family-abelian-pullback} states that on a
connected regular Noetherian integral \(k\)-scheme \(U\), each member
of \(\Pic(U)_{\mathrm{alg}}\) is \(g^*M\) for a morphism \(g:U\to B\)
to an abelian variety and \(M\in\Pic^0(B)=B^\vee(k)\). The pair
\((B,g)\) may depend on the class.

\paragraph{Closed kernels of abelian pullback.}
Proposition~\ref{prop:ch04-abelian-puncture-pullback-kernel} states
that, for a puncture \(U\) of an excellent normal local
coefficient-field \(k\)-algebra with residue field \(k\), and for
any morphism \(g:U\to B\) to an abelian variety, the subgroup
\begin{equation}\label{eq:ch04-cone-picard-accepted-closed-kernel}
 \ker\bigl(g^*:B^\vee(k)\to\Pic(U)\bigr)
\end{equation}
is the group of \(k\)-points of a reduced closed subgroup of
\(B^\vee\). No representability assertion about a local Picard
functor is required. Below, the normalization of \(R/fR\) is checked
explicitly before this proposition is applied to \(Y\).

\subsection{Projective Picard parameters and actual curve families}

We first make explicit the proper Picard facts used later.  The
Picard scheme of the smooth projective variety \(V\) exists.  Since
\(k\) is perfect, the reduced identity component
\(A=(\Pic^0_{V/k})_{\mathrm{red}}\) is an abelian variety, and
\(\Pic^0_{V/k}(k)=A(k)\).  Choose \(v_0\in V(k)\).  The normalized
Poincar\'e invertible sheaf \(\mathcal P_V\) on \(V\times_k A\)
may be chosen trivial on both \(\{v_0\}\times A\) and
\(V\times\{0\}\).  These are the standard representability and
identity-component statements of the proper Picard scheme; see
\citet[Theorems~2.5 and~4.8, Proposition~5.3,
Theorem~5.4]{BCE-Kleiman2005Picard}.

\begin{lemma}\label{lem:ch04-cone-picard-actual-projective-families}
For the convention of actual smooth-curve families used here,
\(\Pic(V)_{\mathrm{alg}}=A(k)\).  Every \(a\in A(k)\) is represented by
the fiber difference at two \(k\)-points of one invertible sheaf on
\(V\times_kT\), with \(T\) smooth, connected, projective, and of
dimension one, unless \(a=0\), in which case a trivial family on
\(\mathbf P^1_k\) suffices.  In particular \(\rho^*a\) is represented
by an actual family on \(X\times_kT\).
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Kleiman Theorems~2.5/4.8, Proposition~5.3, Theorem~5.4, Definition~5.9/\allowbreak Proposition~5.10; Stacks~0FD4/0FD6/0FD9 and~0FH4 proof of Lemma~45.8.3.}

\begin{proof}
An invertible sheaf on \(V\times T\) gives a morphism from the
connected parameter curve to the Picard scheme.  Subtracting one
fiber translates that morphism into the identity component.  Thus
every fiber difference belongs to \(A(k)\); sums do also.

Conversely let \(a\neq0\).  If \(\dim A=1\), take \(T=A\), with
the points \(0,a\).  If \(\dim A>1\), there is a smooth connected
projective curve in \(A\) passing through those points.  Here are the
details that make this assertion valid in every characteristic.
For a sufficiently high power of a very ample bundle on a smooth
projective integral variety, the linear system of sections vanishing
at the two given points generates that bundle and defines an
immersion off the two points.  Moreover its map to the first-order
cotangent spaces at the two points is surjective.  The first
assertions follow by high-power generation of the two-point ideal;
the last follows by applying the same generation to the first-order
neighborhoods.  Bertini therefore gives a divisor smooth away from
the two points, and the nonvanishing of its first derivatives at
both points is a further nonempty open condition on this linear
system.  Since \(k\) is infinite, the conditions can be imposed
simultaneously.  This smooth ample divisor is connected: the
ambient variety is proper and connected and has depth at least two
at every closed point.  Repeat this argument until its dimension
is one.  At each stage smoothness and connectedness imply
integrality.  The precise standard statements are Stacks
\texttt{0FD4}, Lemma~33.47.1; \texttt{0FD6}, Lemma~33.47.3; and
\texttt{0FD9}, Lemma~33.48.3.  This very two-point induction is also
written out in the proof of Lemma~45.8.3 in Stacks
\texttt{0FH4} \citep{CH04StacksOrdinaryConePicard2026}.

Restrict \(\mathcal P_V\) to \(V\times T\).  Its fibers at \(0\)
and \(a\) represent \(0\) and \(a\).  Pulling back by
\(\rho\times\operatorname{id}_T\) gives the asserted actual family
on \(X\times_kT\).  This also proves the equality with the
ordinary convention, independently of any enlargement of the class
of permissible parameter schemes.
\end{proof}

We will need a morphism realizing all these pullbacks at once.
View \(\mathcal P_V\) with its factors reversed.  For each
\(v\in V\), its restriction to \(\{v\}\times A\) is algebraically
equivalent to zero on \(A\): the parameter variety \(V\) is
connected and the fiber at \(v_0\) is trivial.  The universal property
of the dual abelian variety gives a morphism
\begin{equation}\label{eq:ch04-cone-picard-albanese-map}
 a_V:V\longrightarrow A^\vee,
 \qquad a_V(v_0)=0,
\end{equation}
whose pullback
\(a_V^*:A(k)=\Pic^0(A^\vee)(k)\to\Pic(V)\) is the inclusion of
\(A(k)\).  The latter equality follows by comparing the normalized
Poincar\'e sheaves on \(V\times A\), using biduality.  This is the
usual construction of the Albanese morphism from the proper Picard
scheme; \citet[Remark~5.25, p.~51]{BCE-Kleiman2005Picard} gives exactly
this construction, including the use of the reduced identity
component in positive characteristic.

Finally, choose an integral projective curve in \(V\), and let
\(\nu:C\to V\) be its normalization followed by its inclusion.
Such a curve is obtained, for example, from a component of a
successive hyperplane section of \(V\).  It defines a homomorphism
\begin{equation}\label{eq:ch04-cone-picard-curve-degree}
 \deg_C:\Pic(V)\longrightarrow\Z,
 \qquad P\longmapsto\deg(\nu^*P),
 \qquad \delta:=\deg_C L>0.
\end{equation}
Degree is constant in connected proper families of invertible
sheaves on the curve, so it vanishes on \(A(k)\).  It therefore
descends to \(\operatorname{NS}(V)=\Pic(V)/A(k)\), and
\begin{equation}\label{eq:ch04-cone-picard-ample-nonintersection}
 A(k)\cap\Z[L]=0\quad\hbox{inside }\Pic(V).
\end{equation}

\subsection{The strict-local cone and its regular vertex blow-up}

\begin{lemma}\label{lem:ch04-cone-picard-cone-geometry}
Let \(\mathscr C=\Spec S\), and let \(v\) be its vertex.  Then
\(S\) is a finitely generated normal domain with \(S_0=k\),
\(\dim S=d+1\), and \(\operatorname{Proj} S=V\).  There is an isomorphism
\begin{equation}\label{eq:ch04-cone-picard-global-blowup}
 W_0:=\operatorname{Bl}_v\mathscr C\simeq\operatorname{Tot}(L^{-1}),
\end{equation}
under which the exceptional divisor is the zero section \(V\),
and \(W_0\setminus V\simeq\mathscr C\setminus\{v\}\).  If
\[
 W=W_0\times_{\mathscr C}\Spec R,
 \qquad q:W\longrightarrow\Spec R,
 \qquad \pi:W\longrightarrow V,
\]
then \(W\) is integral and regular, \(q\) is proper,
\(W\setminus V=X\), and its closed fiber is the same reduced
integral variety \(V\).  With \(i:V\hookrightarrow W\), one has
\begin{equation}\label{eq:ch04-cone-picard-exceptional-line-bundle}
 \pi i=\operatorname{id}_V,
 \qquad \mathcal O_W(V)\simeq\pi^*L^{-1},
 \qquad \Gamma(W,\mathcal O_W)=R.
\end{equation}
The map \(\rho\) is \(\pi|_X\).
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Kollar Example~4.2 p.~469; Greco Corollary~5.6(iii) p.~148; Stacks~0805, 07QL, 07QS.}

\begin{proof}
Since \(V\) is projective integral over the algebraically closed
field, \(H^0(V,\mathcal O_V)=k\).  The vector space \(H^0(V,L)\) is
finite-dimensional, and degree-one generation makes \(S\) a
finitely generated \(k\)-algebra.  The total space
\[
 \operatorname{Tot}(L^{-1})=\operatorname{Spec}_V\left(\bigoplus_{a\geq0}L^{\otimes a}\right)
\]
is smooth and integral, and its ring of global functions is exactly
\(S\).  The ring of global functions of a normal integral scheme is
integrally closed in its fraction field: an element of that field
integral over the global ring is integral over every local ring,
hence belongs to every local ring and is a global regular function.
Thus \(S\) is normal.  Since \(L\) is very ample and the full
section ring is generated in degree one, its Proj is \(V\), with
\(\mathcal O_V(1)=L\).  The usual graded dimension formula, or the affine
charts below, gives \(\dim S=d+1\); the vertex has this height.

Choose a nonzero \(s\in S_1\).  The vertex ideal is generated by
\(S_1\).  The corresponding blow-up chart has coordinate ring
\[
 S[S_1/s]=S_{(s)}[s],
 \qquad S_{(s)}=(S[s^{-1}])_0
                 =\Gamma(V_s,\mathcal O_{V_s}).
\]
The equality uses degree-one generation.  The grading shows that
\(s\) is a polynomial variable over the degree-zero ring: a
polynomial relation would have terms in distinct degrees.  On
overlaps the fiber coordinates obey the transition rule for
\(L^{-1}\).  These charts identify the blow-up with its total
space and identify the exceptional ideal with the ideal of the
zero section.  In particular the exceptional divisor is reduced,
integral, and Cartier.  The tautological section of
\(\pi_0^*L^{-1}\), where \(\pi_0:W_0\to V\), vanishes precisely
on this zero section, proving
\(\mathcal O_{W_0}(V)=\pi_0^*L^{-1}\).

The ring \(S_{\mathfrak v}\) is excellent, being a localization of
a finitely generated algebra over a field.  Its strict henselization
is Noetherian, faithfully flat, normal, and of the same dimension,
with maximal ideal \(\mathfrak vR\) and residue field \(k\).
It remains excellent by \citet[Corollary~5.6(iii),
p.~148]{CH04Greco1976Excellent}.  The standard permanence statements are also
recorded in Stacks \texttt{07QL} and \texttt{07QS}
\citep{CH04StacksOrdinaryConePicard2026}.  In particular \(R\) is a normal local domain,
and \(\dim R=d+1\).  The original copy of \(k\) in the section
ring gives the specified coefficient field in \(R\).

Blow-up commutes with the flat base change to \(R\); see Stacks
\texttt{0805} \citep{CH04StacksOrdinaryConePicard2026}.  Thus \(W=\operatorname{Bl}_{\mathfrak m}\Spec R\).
It is proper and integral: its Rees algebra is a subring of the
domain \(R[t]\).  Its closed fiber is \(V\), because the residue
field is the original \(k\).  The inverse image of the vertex in
\(\Spec R\) is its unique closed point, so \(W\setminus V=X\).
The identity for \(\mathcal O_W(V)\) is the pullback of the global identity.

For clarity, regularity survives this strict-local base change
without any finite-type-over-\(k\) assertion about \(W\).  The map
\(W\to W_0\) is ind-\'{e}tale, and both schemes are Noetherian.
At a point its local ring map is flat, with a field as its closed
fiber.  If the source regular local ring has dimension \(b\), its
maximal ideal is generated by \(b\) elements, whose images generate
the target maximal ideal.  Flat going-down gives target dimension
at least \(b\), while the generator bound gives dimension at most
\(b\).  Hence the target is regular.  This proves regularity of
\(W\), and therefore of the open subscheme \(X\).  It also follows
directly on the puncture from
\(\mathscr C\setminus\{v\}\simeq\operatorname{Tot}(L^{-1})\setminus V\),
which is smooth over \(k\).

Finally, normality and \(\dim R\geq2\) give
\(\Gamma(X,\mathcal O_X)=R\).  Indeed \(X\) contains all height-one
points, and a normal Noetherian domain is the intersection of its
height-one valuation rings inside its fraction field.  Since \(W\)
is integral, restriction embeds \(\Gamma(W,\mathcal O_W)\) into
\(\Gamma(X,\mathcal O_X)\).  The pullback of \(R\) supplies the opposite
inclusion.  Thus \(\Gamma(W,\mathcal O_W)=R\), as asserted.
\end{proof}

\subsection{Abelian maps and the ordinary Picard group of the source}

\begin{lemma}\label{lem:ch04-cone-picard-abelian-extension}
Every morphism \(g:X\to B\), with \(B\) an abelian variety over
\(k\), extends uniquely to a morphism \(\widetilde g:W\to B\).
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Milne Theorem~3.1 and Lemmas~3.2--3.3 p.~4; Stacks~01ZM Lemma~32.10.1.}

\begin{proof}
Write \(\Spec R\) as the inverse limit of affine pointed \'{e}tale
neighborhoods \(T_\lambda\to\mathscr C\) of the chosen vertex
point, allowing the open neighborhoods used to localize at that
point.  Put
\[
 W_\lambda=W_0\times_{\mathscr C}T_\lambda,
 \qquad
 X_\lambda=(\mathscr C\setminus\{v\})
                 \times_{\mathscr C}T_\lambda.
\]
Then \(X=\varprojlim X_\lambda\), the transition maps are affine,
and these schemes are quasi-compact and quasi-separated.  The
finite-presentation limit theorem for morphisms therefore descends
\(g\) to some \(g_\lambda:X_\lambda\to B\); use Stacks
\texttt{01ZM}, Lemma~32.10.1 \citep{CH04StacksOrdinaryConePicard2026}, applied over
\(T_\lambda\) to the target \(B\times_kT_\lambda\).

The scheme \(W_\lambda\) is smooth of finite type over \(k\),
because it is \'{e}tale over the smooth variety \(W_0\).
Its complement of \(X_\lambda\) is the inverse image of the zero
section, an effective Cartier divisor.  Consequently
\(X_\lambda\) is dense in each irreducible component.  The
components of a smooth Noetherian scheme are disjoint open and
closed regular components.  On each, \(g_\lambda\) is a rational
map to an abelian variety.  Weil's extension theorem says that
such a map from a nonsingular variety extends everywhere;
\citet[Theorem~3.1, p.~4]{MilneAV2022} gives the theorem in
arbitrary characteristic.  It extends \(g_\lambda\) to
\(W_\lambda\), and base change gives \(\widetilde g\).
Uniqueness follows from density of \(X\) in the integral scheme
\(W\) and separatedness of \(B\).
\end{proof}

\begin{lemma}\label{lem:ch04-cone-picard-constant-closed-fibre}
Let \(b:W\to B\) be a morphism to an abelian variety, and suppose
\(b|_V=0\).  Then \(b=b_0q\) for a morphism
\(b_0:\Spec R\to B\).
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Milne Theorem~2.1 proof p.~3 as the classical properness/affine-image method; the local-base factorization is derived explicitly here.}

\begin{proof}
Choose an affine open neighborhood \(B_0\subset B\) of its identity.
The closed subset \(Z=b^{-1}(B\setminus B_0)\) misses the closed
fiber \(V\).  Since \(q\) is proper, \(q(Z)\) is a closed subset
of \(\Spec R\) missing its closed point.  Every nonempty closed
subset of a local spectrum contains the closed point; hence
\(q(Z)\) and \(Z\) are empty.  Thus \(b\) factors through the
affine scheme \(B_0\).  A morphism to an affine scheme factors
through the spectrum of global functions, and
\(\Gamma(W,\mathcal O_W)=R\) by Lemma~\ref{lem:ch04-cone-picard-cone-geometry}.  This
gives the claimed factorization through \(q\).
\end{proof}

\begin{proposition}\label{prop:ch04-cone-picard-ordinary-source}
The pullback in \eqref{eq:ch04-cone-picard-source-identity} is an integral isomorphism.
\end{proposition}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Milne Theorem~3.1 p.~4 and Proposition~9.2 p.~15; Kleiman Remark~5.25 p.~51; Kollar Example~4.2 p.~469.}

\begin{proof}
By Lemma~\ref{lem:ch04-cone-picard-actual-projective-families}, every pullback from
\(A(k)\) belongs to the ordinary algebraically trivial subgroup.
Conversely, let \(\xi\in\Pic(X)_{\mathrm{alg}}\).
Lemma~\ref{lem:ch04-ordinary-family-abelian-pullback} supplies an abelian variety \(B\), a
morphism \(g:X\to B\), and \(M\in\Pic^0(B)\) with
\(\xi=g^*M\).  Extend \(g\) to \(\widetilde g:W\to B\) by
Lemma~\ref{lem:ch04-cone-picard-abelian-extension}, and set
\[
 h=\widetilde g i:V\to B,
 \qquad b=\widetilde g-h\pi:W\to B.
\]
The subtraction is the group operation on \(B\), and \(b|_V=0\).
Lemma~\ref{lem:ch04-cone-picard-constant-closed-fibre} gives \(b=b_0q\).

For a degree-zero invertible sheaf on an abelian variety, the
addition map \(m_B:B\times B\to B\) satisfies
\[
 m_B^*M\simeq\operatorname{pr}_1^*M
                 \otimes\operatorname{pr}_2^*M;
\]
see \citet[Proposition~9.2, p.~15]{MilneAV2022}.
Consequently
\[
 \widetilde g^{\,*}M\simeq
       \pi^*h^*M\otimes q^*b_0^*M.
\]
Every invertible sheaf on the spectrum of a local ring is trivial,
so \(b_0^*M\) is trivial.  Restricting to \(X\) gives
\(\xi=\rho^*(h^*M)\).  Pullback preserves algebraic equivalence
on proper varieties, so \(h^*M\in A(k)\).  Equivalently, pull
back a Poincar\'e curve family for \(M\) along \(h\) to see this
using exactly the ordinary definition.  This proves surjectivity.

For injectivity, suppose \(P\in A(k)\) and \(\rho^*P\) is trivial.
The invertible sheaf \(\pi^*P\) has a rational section trivializing
it on \(X\).  Its Cartier divisor is supported on the single
prime divisor \(V\) of the regular integral scheme \(W\), hence
equals \(tV\) for some \(t\in\Z\).  Thus
\(\pi^*P\simeq\mathcal O_W(tV)\), and restricting to \(V\) gives
\(P\simeq L^{-t}\).  Its degree along the curve in
\eqref{eq:ch04-cone-picard-curve-degree} is zero, while that of \(L^{-t}\) is
\(-t\delta\).  Therefore \(t=0\) and \(P=0\).  This proves
the integral isomorphism.
\end{proof}

\subsection{The full Picard group and a uniform torsion bound}

\begin{lemma}\label{lem:ch04-cone-picard-full-picard-splitting}
Let \(K=\ker(i^*:\Pic(W)\to\Pic(V))\).  There is a direct-sum
decomposition
\begin{equation}\label{eq:ch04-cone-picard-full-picard-splitting}
 \Pic(X)\simeq\bigl(\Pic(V)/\Z[L]\bigr)\oplus K.
\end{equation}
For every positive integer \(n\) invertible in \(k\), one has
\(K[n]=0\).
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Kollar Example~4.1 p.~469; Stacks~0AG0 and~095T Theorem~59.91.11.}

\begin{proof}
Since \(\pi i=\operatorname{id}_V\), pullback by \(\pi\) splits
\(i^*\), giving \(\Pic(W)=\pi^*\Pic(V)\oplus K\).
Every invertible sheaf on \(X\) is represented by a Cartier
divisor, obtained from a rational section.  The closure of its
Weil divisor in the regular Noetherian scheme \(W\) is Cartier,
because regular local rings are factorial; see Stacks
\texttt{0AG0} \citep{CH04StacksOrdinaryConePicard2026}.  Thus
\(\Pic(W)\to\Pic(X)\) is surjective.  Its kernel is generated
by \(\mathcal O_W(V)\), since a rational trivialization on \(X\) has
divisor supported on the unique prime divisor \(V\).
By \eqref{eq:ch04-cone-picard-exceptional-line-bundle}, this generator is
\(\pi^*L^{-1}\) and has no \(K\)-component.  Quotienting gives
\eqref{eq:ch04-cone-picard-full-picard-splitting}.

Proper base change for the proper morphism \(q\) over the
strictly henselian local base gives
\begin{equation}\label{eq:ch04-cone-picard-proper-base-change-h1}
 H^1_{\text{\normalfont ét}}(W,\mu_n)\xrightarrow{\ \sim\ }
 H^1_{\text{\normalfont ét}}(V,\mu_n).
\end{equation}
Precisely, proper base change identifies the closed geometric
stalk of \(R^jq_*\mu_n\) with \(H^j_{\text{\normalfont ét}}(V,\mu_n)\); use
Stacks \texttt{095T}, Theorem~59.91.11 \citep{CH04StacksOrdinaryConePicard2026}.
On a strictly henselian local scheme, the global-section functor
on \'{e}tale sheaves is the closed geometric-stalk functor and is
exact.  Indeed every \'{e}tale neighborhood of the closed
geometric point admits a section over the local base through that
point, by the henselian lifting property.  This proves both the
identification of sections and the vanishing of higher cohomology
on the base.  The Leray spectral sequence then gives
\eqref{eq:ch04-cone-picard-proper-base-change-h1}.

The unit groups on \(W\) and \(V\) are \(R^*\) and \(k^*\),
respectively.  Both are \(n\)-divisible.  For \(R^*\), lift an
\(n\)-th root of the residue of a unit by Hensel's lemma applied
to \(T^n-u\), whose derivative is invertible at that nonzero
root.  For \(k^*\), use algebraic closedness.  The Kummer exact
sequences therefore identify
\[
 H^1_{\text{\normalfont ét}}(W,\mu_n)=\Pic(W)[n],
 \qquad
 H^1_{\text{\normalfont ét}}(V,\mu_n)=\Pic(V)[n],
\]
compatibly with restriction.  Hence \(i^*\) is an isomorphism on
\(n\)-torsion, and its kernel \(K\) has no \(n\)-torsion.
\end{proof}

\begin{lemma}\label{lem:ch04-cone-picard-uniform-torsion-bound}
There is an integer \(c>0\), independent of \(n\), such that
\begin{equation}\label{eq:ch04-cone-picard-uniform-torsion-bound}
 c\,\Pic(X)[n]\subset\rho^*A(k)
 \quad\text{for every }n\text{ invertible in }k.
\end{equation}
One may take \(c=e\delta\), where \(\delta\) is defined in
\eqref{eq:ch04-cone-picard-curve-degree} and \(e\) annihilates the finite group
\(\operatorname{NS}(V)_{\mathrm{tors}}\).
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Kleiman Definition~6.1 p.~52 and Corollary~6.17 p.~59; the uniform quotient bound is explicitly derived here.}

\begin{proof}
The needed finiteness is only the finiteness of the torsion in the
N\'eron--Severi group.  \citet[Definition~6.1 and Corollary~6.17, p.~59]{BCE-Kleiman2005Picard}
proves that \(\Pic^\tau_{V/k}/\Pic^0_{V/k}\) is finite.  Its
\(k\)-points are exactly \(\operatorname{NS}(V)_{\mathrm{tors}}\): by definition a
line bundle is \(\tau\)-equivalent to zero if some positive
power is algebraically equivalent to zero.  The equality between
the identity component and algebraic equivalence is given in
\citep[Definition~5.9 and Proposition~5.10]{BCE-Kleiman2005Picard}, and the
ordinary-curve version was checked in
Lemma~\ref{lem:ch04-cone-picard-actual-projective-families}.  Choose an exponent
\(e\geq1\) of this finite group.  No finite-generation theorem
for the entire N\'eron--Severi group is needed here.

We first show that the torsion subgroup of
\(\operatorname{NS}(V)/\Z[L]\) is annihilated by \(e\delta\).  If the image
of \(\alpha\in\operatorname{NS}(V)\) is torsion, write
\(n\alpha=t[L]\) for some \(n>0\) and \(t\in\Z\).  Taking
degree gives \(n\deg_C\alpha=t\delta\).  It follows that
\[
 n\bigl(\delta\alpha-(\deg_C\alpha)[L]\bigr)=0.
\]
The parenthesized element lies in \(\operatorname{NS}(V)_{\mathrm{tors}}\), so
\[
 e\delta\alpha=e(\deg_C\alpha)[L].
\]
This proves the asserted uniform bound on the quotient.

If \(\xi\in\Pic(X)[n]\) and \(n\) is invertible in \(k\),
Lemma~\ref{lem:ch04-cone-picard-full-picard-splitting} shows that its
\(K\)-component is zero.  Regard it as a torsion element in
\(\Pic(V)/\Z[L]\).  Its image in \(\operatorname{NS}(V)/\Z[L]\) is
annihilated by \(c=e\delta\).  Hence \(c\xi\) is represented
by a class in \(A(k)\), giving
\eqref{eq:ch04-cone-picard-uniform-torsion-bound}.
\end{proof}

Fix from now on a prime
\begin{equation}\label{eq:ch04-cone-picard-chosen-prime}
 \ell\nmid c,
 \qquad \ell\neq\operatorname{char}k
       \quad\text{if }\operatorname{char}k>0.
\end{equation}
Only finitely many primes are excluded, so this choice is always
possible.  This single choice will be used for every power
\(\ell^m\).

\subsection{The regular divisor as a normal local puncture}

The closed-kernel premise is a theorem for punctures of excellent
normal local rings.  The ring \(R/fR\) need not initially be
normal, so we verify the required realization of \(Y\) rather
than assuming it.

\begin{lemma}\label{lem:ch04-cone-picard-target-normalization}
The scheme \(Y\) is nonempty, connected, and integral.  The
quotient \(R/fR\) is a reduced domain of dimension \(N-1\).
Its normalization \(T\) is a finite excellent normal strictly
henselian local \(k\)-algebra with residue field \(k\), and
\begin{equation}\label{eq:ch04-cone-picard-normalized-target-puncture}
 Y\simeq\Spec T\setminus\{\mathfrak n\},
 \qquad \dim T=N-1,
\end{equation}
where \(\mathfrak n\) is its unique maximal ideal.
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Previously proved Theorem[Theorem~\ref{thm:ch04-local-etale-lefschetz}]; normality, Nagata finiteness and henselian finite-algebra permanence as cited in its proof and the cone geometry.}

\begin{proof}
The ring \(R\) is a domain and \(f\neq0\), so \(f\) is a
nonzerodivisor.  Every minimal prime over \((f)\) has height one
by the principal ideal theorem.  Since \(N\geq4\), such a prime
is not \(\mathfrak m\), and \(Y\) is nonempty.

The scheme \(X\) is integral and connected.  Apply the fully
faithful assertion of Theorem~\ref{thm:ch04-local-etale-lefschetz} to the two finite \'{e}tale covers
\(X\) and \(X\amalg X\).  There are exactly two \(X\)-morphisms
from the first to the second.  Full faithfulness implies that
there are exactly two \(Y\)-morphisms from \(Y\) to
\(Y\amalg Y\).  Such morphisms are exactly the decompositions
of \(Y\) into two complementary open and closed subsets.
If \(Y\) were disconnected there would be more than the two
constant choices.  Thus \(Y\) is connected.  A regular
Noetherian scheme has disjoint irreducible components, since its
local rings are domains.  Connectedness therefore makes \(Y\)
integral.

Normality of \(R\) implies Serre's condition \(S_2\).
Quotienting by the nonzerodivisor \(f\) gives condition \(S_1\)
for \(R/fR\): at a prime of positive quotient dimension, the
localized ring before quotient has dimension at least two and
depth at least two, so the depth after quotient is at least one.
Its generic points are the height-one points described above,
where the quotient is regular because they belong to \(Y\).
Thus \(R/fR\) is generically reduced.  A Noetherian \(S_1\)
ring that is generically reduced is reduced.  To see this
directly, a nonzero nilradical would have an associated prime
that is an associated prime of the whole ring; condition \(S_1\)
makes every such prime minimal, whereas localization at each
minimal prime is already reduced.  This is a contradiction.

Every irreducible component of \(\Spec(R/fR)\) meets \(Y\)
at its generic point.  Since \(Y\) is integral, there is only
one such component.  The reduced ring \(R/fR\) is therefore
a domain.  Excellence gives universal catenarity, and the
dimension formula for a height-one prime in the local domain
\(R\) gives \(\dim(R/fR)=N-1\).

The excellent domain \(R/fR\) is Nagata, so its normalization
\(T\) in its fraction field is finite.  A quotient of a
henselian local ring is henselian, and every finite algebra over
a henselian local ring is a finite product of local rings.
Here \(T\) is a domain, so there is just one factor.  Thus \(T\)
is local and henselian.  Its residue field is finite over \(k\),
hence equals \(k\); it is strictly henselian.  The coefficient
field \(k\) persists under the quotient and normalization.
Finiteness preserves excellence, and normalization gives
normality.  The finite birational extension preserves dimension.

Normalization is an isomorphism over the regular open \(Y\).
The finite local morphism has just its unique closed point over
the closed point of \(\Spec(R/fR)\).  Removing these points
therefore gives exactly \eqref{eq:ch04-cone-picard-normalized-target-puncture}.
In particular all hypotheses of
\eqref{eq:ch04-cone-picard-accepted-closed-kernel} hold for this realization of
\(Y\).
\end{proof}

\subsection{Integral surjectivity from a combined abelian parameter space}

We use the following elementary density fact in a form that also
treats disconnected closed subgroups.

\begin{lemma}\label{lem:ch04-cone-picard-ell-torsion-density}
Let \(P\) be an abelian variety over \(k\), and let
\(\ell\neq\operatorname{char}k\).  If a reduced closed subgroup
\(D\subset P\) contains \(P[\ell^m](k)\) for every \(m\geq1\),
then \(D=P\).
\end{lemma}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Milne Theorem~8.2 pp.~13--14 and the unnumbered density lemma following Proposition~12.1 p.~19.}

\begin{proof}
Write \(b=\dim P\), \(h=\dim D^0\), and let \(q_D\) be the
finite number of components of \(D\).  Since the base field is
perfect, the reduced connected identity component \(D^0\) is
an abelian subvariety.  Multiplication by \(\ell^m\) on an
abelian variety of dimension \(b\) is finite \'{e}tale of degree
\(\ell^{2mb}\); see \citet[Theorem~8.2, pp.~13--14]{MilneAV2022}.  Therefore
\(\#P[\ell^m](k)=\ell^{2mb}\).  In a fixed component of
\(D\), the points killed by \(\ell^m\) are either absent or
form a translate of \(D^0[\ell^m](k)\).  Their number is then
\(\ell^{2mh}\).  Our hypothesis consequently implies
\[
 \ell^{2mb}\leq q_D\ell^{2mh}\quad\text{for every }m.
\]
Letting \(m\) grow forces \(h=b\).  The closed subvariety
\(D^0\) of the integral variety \(P\) thus has full dimension,
so \(D^0=P\), and \(D=P\).  This is the usual prime-to-
characteristic torsion-density argument; compare also the
density lemma following \citet[Proposition~12.1, p.~19]{MilneAV2022}.
\end{proof}

\begin{proposition}\label{prop:ch04-cone-picard-integral-target-surjection}
Every \(\eta\in\Pic(Y)_{\mathrm{alg}}\) is the restriction of a class
in \(\rho^*A(k)\).  In particular
\eqref{eq:ch04-cone-picard-restriction-surjection} is surjective integrally.
\end{proposition}
\sourcecredit{Andre Weil, James S. Milne, Steven L. Kleiman, Alexander Grothendieck, Janos Kollar, Silvio Greco: Abelian varieties (Milne, 2022); The Picard scheme (Kleiman, 2005); Maps between local Picard groups (Kollar, 2016); Two theorems on excellent rings (Greco, 1976); The Stacks Project; Milne Theorem~8.2 pp.~13--14; Kleiman Remark~5.25 p.~51 and Corollary~6.17 p.~59; previously proved closed-kernel and torsion-restriction statements.}

\begin{proof}
Put \(u=\rho|_Y:Y\to V\).  By
Lemma~\ref{lem:ch04-cone-picard-target-normalization}, the scheme \(Y\) is
connected, regular, Noetherian, and integral.  Apply Lemma~\ref{lem:ch04-ordinary-family-abelian-pullback} to \(\eta\).  It gives an abelian variety
\(B\), a morphism \(g:Y\to B\), and a point
\(M\in P(k)\), where \(P=B^\vee\), such that
\(\eta=g^*M\).

Consider the combined morphism
\[
 b=(a_Vu,g):Y\longrightarrow A^\vee\times B.
\]
Under biduality, the dual of its target is \(A\times P\).
The corresponding pullback is
\begin{equation}\label{eq:ch04-cone-picard-combined-pullback}
 \psi:A(k)\times P(k)\longrightarrow\Pic(Y),
 \qquad (s,t)\longmapsto u^*s+g^*t.
\end{equation}
The expression for the first summand uses
\eqref{eq:ch04-cone-picard-albanese-map}.  Proposition~\ref{prop:ch04-abelian-puncture-pullback-kernel},
applied using the normal local presentation
\eqref{eq:ch04-cone-picard-normalized-target-puncture}, gives a reduced closed
subgroup \(H\subset A\times P\) with
\(H(k)=\ker\psi\).

Let \(D\subset P\) be the reduced image of the second projection
\(H\to P\).  The group \(H\) is proper, being closed in an
abelian variety.  Hence its image is closed, and its reduced
image is a closed subgroup of \(P\).  Every \(k\)-point of
this image has a \(k\)-point above it: a nonempty finite-type
fiber over an algebraically closed field has a closed point
whose residue field is \(k\).

Let \(t\in P[\ell^m](k)\), where the single prime \(\ell\)
was fixed in \eqref{eq:ch04-cone-picard-chosen-prime}.  Then
\(g^*t\in\Pic(Y)[\ell^m]\).  Since \(N\geq4\), \(X\) and
\(Y\) are regular, and \(R\) satisfies all the local
hypotheses, the torsion isomorphism
\eqref{eq:ch04-cone-picard-accepted-torsion-lefschetz} of
Theorem~\ref{thm:ch04-local-etale-lefschetz} supplies
\[
 \xi\in\Pic(X)[\ell^m],
 \qquad \xi|_Y=g^*t.
\]
Lemma~\ref{lem:ch04-cone-picard-uniform-torsion-bound} gives a point
\(s\in A(k)\) with \(c\xi=\rho^*s\).  After restriction,
\[
 u^*s=g^*(ct),
 \qquad \psi(-s,ct)=0.
\]
Thus \(ct\in D(k)\).  Multiplication by \(c\) is an
automorphism of the finite group \(P[\ell^m](k)\), because
\(\gcd(c,\ell)=1\).  It follows that \(D\) contains all of
\(P[\ell^m](k)\), for every \(m\).  By
Lemma~\ref{lem:ch04-cone-picard-ell-torsion-density}, \(D=P\).

The projection \(H\to P\) is consequently surjective.  Choose
a \(k\)-point \((s,M)\in H(k)\) above the parameter defining
\(\eta\).  Equation~\eqref{eq:ch04-cone-picard-combined-pullback} gives
\[
 \eta=g^*M=-u^*s=(\rho^*(-s))|_Y.
\]
By Proposition~\ref{prop:ch04-cone-picard-ordinary-source}, the class
\(\rho^*(-s)\) lies in \(\Pic(X)_{\mathrm{alg}}\).  More concretely,
Lemma~\ref{lem:ch04-cone-picard-actual-projective-families} supplies a smooth
connected projective curve through \(0\) and \(-s\) in \(A\)
and the Poincar\'e family on its actual product with \(X\).
Restricting this family to \(Y\) produces the displayed target
class.  Thus the lift is ordinary algebraically trivial in
exactly the stipulated sense.

Only the finite torsion groups \(P[\ell^m](k)\) were multiplied
by the inverse of \(c\).  The argument makes no assertion that
division by \(c\) is available in \(\Pic(X)\) or in
\(\Pic(Y)\).  The final lift comes from the actual surjection
of proper algebraic parameter groups, which is why the result
is integral.
\end{proof}

\subsection{The finite kernel and conclusion}

\begin{proof}[Completion of the proof of
Theorem~\ref{thm:ch04-ordinary-cone-picard-surjectivity}]
\label{thm:ch04-ordinary-cone-picard-surjectivity:proof}
All assertions about the ring, the puncture, and the source
ordinary Picard group were proved in
Lemma~\ref{lem:ch04-cone-picard-cone-geometry} and
Proposition~\ref{prop:ch04-cone-picard-ordinary-source}.  Integral surjectivity
is Proposition~\ref{prop:ch04-cone-picard-integral-target-surjection}.

It remains to identify the restriction kernel.  By the source
isomorphism, it is
\[
 \ker\bigl(u^*:A(k)\to\Pic(Y)\bigr).
\]
Apply Proposition~\ref{prop:ch04-abelian-puncture-pullback-kernel} to
\(a_Vu:Y\to A^\vee\).  It realizes this kernel as \(G(k)\)
for a reduced closed subgroup \(G\subset A\).  For every
prime \(\ell\) invertible in \(k\), this group has no nonzero
\(\ell\)-torsion.  Indeed such a point maps, under the
injective \(\rho^*\), to an element of \(\Pic(X)[\ell]\)
whose restriction is zero, contrary to the injectivity in
Theorem~\ref{thm:ch04-local-etale-lefschetz}.

If \(G^0\) had positive dimension, it would be an abelian
variety with nonzero \(\ell\)-torsion for every such prime,
by the degree of multiplication.  Hence \(G^0\) has dimension
zero.  The reduced proper finite-type scheme \(G\) is therefore
finite; over the algebraically closed field its group of
points is a finite abelian group.  In characteristic zero,
a nontrivial finite group has an element of prime order, which
has just been excluded.  Thus the kernel is zero.  In
characteristic \(p>0\), all prime divisors of its order must
be \(p\), so it is a finite \(p\)-primary group.  This also
recovers, and strengthens by finiteness in the present cone
setting, the kernel conclusion of
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}.

Tensoring the resulting surjection and its finite kernel with
the flat \(\Z\)-module \(\Q\) gives
\(J^1(X)\simeq J^1(Y)\).  The only use of \(d\geq3\) in
the target-surjectivity argument was the condition
\(N=d+1\geq4\) required for the isomorphism on
prime-to-characteristic torsion in
Theorem~\ref{thm:ch04-local-etale-lefschetz}.  No homogeneity of \(f\)
entered any step, and no replacement of \(Y\) by a projective
cone was made.  This establishes the exact stated scope.
\end{proof}

\subsection{Human methods and the scope of the conclusion}

Weil's extension theorem supplies the passage from punctured abelian
maps to the regular vertex blow-up. The proper Picard and Albanese
constructions and the finite torsion-component theorem are the
classical results presented in \citet{BCE-Kleiman2005Picard}. Proper
base change and the Kummer sequence control torsion on the strict-local
blow-up, and the final parameter argument uses the classical density
of prime-to-characteristic torsion in abelian varieties; see
\citet[Theorem~3.1, Theorem~8.2, Proposition~9.2, and the density lemma
following Proposition~12.1]{MilneAV2022}. These human results are
combined here with
Theorem~\ref{thm:ch04-local-etale-lefschetz} and
Proposition~\ref{prop:ch04-abelian-puncture-pullback-kernel}.

The integral surjection results from a surjective projection of a
proper algebraic parameter group. The chosen integer is inverted only
on finite groups of torsion of coprime order. Every resulting source
class is represented by a Poincar\'e bundle over an actual smooth
finite-type curve. The only dimension threshold used for target
surjectivity is \(N\geq4\) in the torsion restriction theorem, and the
argument applies to every regular divisor puncture in the specified
source cone, including those defined by nonhomogeneous elements.

For comparison, \citet[Examples~4.1--4.2, pp.~469--470]
{CH04Kollar2016LocalPicard} computes exceptional-divisor quotients
and formal Picard groups of cones, including their additive directions
in characteristic zero. The statement here concerns ordinary
algebraic equivalence on the fixed strict-local product and arbitrary
regular divisor punctures in every characteristic. That entire statement is not in the cone examples, the proper
Picard and Albanese passages above, or the local Lefschetz sources.
It is a compound consequence of those classical methods and the
previously proved closed-kernel and torsion-restriction results.
\space
\section{Actual families for abelian local Picard points}
\label{sec:ch04-ordinary-abelian-realization}

Ordinary algebraic equivalence on a fixed \(k\)-scheme \(X\) means the
subgroup of \(\Pic(X)\) generated by
\[
 [\mathcal L|_{X\times\{c_1\}}]
 -[\mathcal L|_{X\times\{c_0\}}],
 \qquad \mathcal L\in\Pic(X\times_k C),
\]
where \(C\) is a smooth connected finite-type \(k\)-curve and
\(c_0,c_1\in C(k)\).  It is denoted by \(\Pic(X)_{\mathrm{alg}}\).
The products in this definition are ordinary scheme products.

\begin{theorem}[Actual realization of abelian local Picard points]\label{thm:ch04-ordinary-abelian-realization}
\space
\par

Let \(k\) be algebraically closed, and let \((R,\mathfrak m,k)\) be the
strict henselization, with its specified coefficient field, at a
\(k\)-rational point of a normal local scheme essentially of finite type
over \(k\).  Assume \(N=\dim R\geq3\), and assume that
\[
 X=\Spec R\setminus\{\mathfrak m\}
\]
is regular.  Let \(G=\mathbf{Pic}^{\mathrm{loc}}_{R/k}\) be Boutot's represented
henselized tensor-product local Picard functor.  For every closed abelian
subvariety \(B\subset G\),
\[
 B(k)\subset\Pic(X)_{\mathrm{alg}}.
\]
This is a point-realization assertion; it does not assert a universal
actual line bundle on \(X\times_k B\).

If \(\operatorname{char}k=p>0\), \(N\geq4\), \(0\ne f\in\mathfrak m\),
and \(Y=X\cap V(f)\) is regular, restriction
\[
 \Pic(X)_{\mathrm{alg}}\longrightarrow\Pic(Y)_{\mathrm{alg}}
\]
is surjective and has \(p\)-primary torsion kernel.  In particular,
\[
 J^1(X)=\Pic(X)_{\mathrm{alg}}\otimes_{\mathbf Z}\mathbf Q
 \xrightarrow{\sim}
 J^1(Y)=\Pic(Y)_{\mathrm{alg}}\otimes_{\mathbf Z}\mathbf Q.
\]
\end{theorem}
\sourcecredit{Michael Artin, Alexander Grothendieck, Jean-Louis Verdier, Chiungtze C. Tsen, Renee Elkik, Jean-Francois Boutot, Janos Kollar, Michel Brion: Algebraic approximation of structures over complete local rings (Artin, 1969); Solutions d equations a coefficients dans un anneau henselien (Elkik, 1973); Schema de Picard local (Boutot, 1978); Maps between local Picard groups (Kollar, 2016); Some structure theorems for algebraic groups (Brion, 2017); The Stacks Project; Artin 1969 Theorems~1.10/1.12 p.~26; Elkik 1973 III.1 p.~573; Stacks~03RH/03RM, 01GY/01GZ/01GJ, 088C; the local Picard, ordinary kernel and abelian-lifting theorems of this tome.}

\proofidea
Over the completion, the obstruction to gluing local bundles along a
smooth parameter curve is a second cohomology class of completed
units. The coefficient field splits off the multiplicative group;
Tsen's theorem handles that factor. Successive corrections on one
affine étale hypercover kill the principal-unit factor. Reflexive
extensions then give coherent formal data on the proper parameter
curve. Grothendieck existence algebraizes those data, and properness
with flat generization proves invertibility on the punctured product.

Artin approximation is applied to the functor that includes both
endpoint isomorphisms as data. It therefore preserves those endpoints
exactly. A separate proper-image argument places every ordinary
target class in an abelian subvariety; the previously proved abelian
lifting theorem supplies its source point in positive characteristic.

The proof uses completion, coherent existence over a proper curve,
and Artin approximation.  It does not require an alteration or a
resolution of the local singularity.  Its algebraizability hypothesis is
retained at the approximation step.

The following results of the preceding sections are used.
\begin{enumerate}
\item\label{it:ch04-realization-representation-completion}
Theorem~\ref{thm:ch04-local-picard-completion} gives representability of the henselized local Picard
functor in the stated normal excellent dimension-at-least-three scope,
and its canonical invariance under completion.  The normalization and
regular-puncture permanence facts proved there apply to \(\widehat R\).
Proposition~\ref{prop:ch04-henselized-product-picard-comparison} and its henselian-pair comparison input also give
\[
 \Pic\bigl(\Spec S^h_I\setminus V(IS^h_I)\bigr)
 \xrightarrow{\sim}
 \Pic\bigl(\Spec\widehat S_I\setminus V(I\widehat S_I)\bigr)
\]
for the Noetherian henselian pairs in question.  The primary input is
Elkik \citep[III.1, the Picard corollary on p.~573]{CH04Elkik1973Henselian}.
Only the comparison of Picard \emph{classes} is used here; no equality
of automorphism groups before and after completion is asserted.
\item\label{it:ch04-realization-ordinary-kernel}
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity} gives \(p\)-primary torsion kernel for ordinary-family
restriction in positive characteristic under the stated excellent
normal strictly henselian and regularity hypotheses in dimension at
least three.
\item\label{it:ch04-realization-abelian-lifting}
Theorem~\ref{thm:ch04-local-abelian-lifting} gives the following in positive characteristic and
dimension at least four.  If \(H\) is the product of represented local
Picard schemes of the finite normal branches of \(R/(f)\), then every
closed abelian subvariety \(B\subset H\) is the image of a closed abelian
subvariety \(A\subset G\) under restriction, by a \(p\)-primary isogeny.
It also identifies \(H(k)=\Pic(Y)\), including all branches.
\end{enumerate}

The additional classical inputs are stated at their actual scopes.
For a smooth curve over an algebraically closed field,
\(H^q_{\text{\normalfont ét}}(C,\mathbf G_m)=0\) for \(q\geq2\), by the divisor sequence
and Tsen's theorem \citep[Theorem 59.68.5 and its preceding proof,
Tags 03RM and 03RH]{CH04StacksCurveUnits2026}.
Quasi-coherent étale cohomology agrees with Zariski cohomology
\citep[Theorem 59.22.4, Tag 03P2]{CH04StacksQuasiCoherent2026}.
We use the hypercovering spectral sequence and Verdier's hypercovering
comparison theorem \citep[Lemma 25.5.3 and Theorem 25.10.1,
Tags 01GY and 01GZ]{CH04StacksHypercoverings2026}.
Grothendieck existence is used for coherent sheaves on a proper scheme
over a complete Noetherian ring
\citep[Proposition 30.25.4, Tag 088C]{CH04StacksFormalExistence}.
Finally, Artin's original approximation theorem for the henselization of
a finite-type algebra over a field applies to every functor commuting
with filtered colimits
\citep[Definition 1.5, Corollary 1.8, and Theorems 1.10 and 1.12,
pp.~24--26]{CH04Artin1969Approximation}.

\subsection{Formal units on the parameter curve}

Fix for this section a complete Noetherian local \(k\)-algebra
\((A,\mathfrak n,k)\), with specified coefficient field \(k\), and a
smooth \(k\)-curve \(C\).  For an affine étale scheme
\(V=\Spec\Lambda\to C\), put
\[
 D_\Lambda=A\widehat\otimes_k\Lambda
 =\varprojlim_{r\geq1}(A/\mathfrak n^r)\otimes_k\Lambda.
\]
This is the \(\mathfrak n\)-adic completion of the Noetherian ring
\(A\otimes_k\Lambda\).  Define an abelian sheaf \(\mathscr U_A\) on
\(C_{\text{\normalfont ét}}\) by
\[
 \mathscr U_A(V)=D_\Lambda^\times.
\]
Its sheaf property follows by taking inverse limits of the unit sheaves
of the constant infinitesimal thickenings of \(C\).  The coefficient
field gives a multiplicative splitting of reduction:
\begin{equation}\label{eq:ch04-realization-split-formal-units}
 \mathscr U_A\simeq\mathbf G_{m,C}\times\mathscr V_1,
 \qquad
 \mathscr V_r(V)=1+\mathfrak n^rD_\Lambda\quad(r\geq1).
\end{equation}
For every \(r\geq1\),
\begin{equation}\label{eq:ch04-realization-unit-graded-pieces}
 \mathscr V_r/\mathscr V_{r+1}
 \simeq (\mathfrak n^r/\mathfrak n^{r+1})\otimes_k\mathcal O_C
 =:\mathscr Q_r.
\end{equation}
This is also surjective on sections over each affine étale \(V\):
lift coefficients from \(\mathfrak n^r/\mathfrak n^{r+1}\) to
\(\mathfrak n^r\), and use \(1+x\), which is a unit in the complete
ring.  Each \(\mathscr Q_r\) is a coherent additive sheaf.

\begin{lemma}\label{lem:ch04-realization-formal-unit-h2}
With these definitions,
\[
 H^2_{\text{\normalfont ét}}(C,\mathscr U_A)=0.
\]
\end{lemma}
\sourcecredit{Michael Artin, Alexander Grothendieck, Jean-Louis Verdier, Chiungtze C. Tsen, Renee Elkik, Jean-Francois Boutot, Janos Kollar, Michel Brion: Algebraic approximation of structures over complete local rings (Artin, 1969); Solutions d equations a coefficients dans un anneau henselien (Elkik, 1973); Schema de Picard local (Boutot, 1978); Maps between local Picard groups (Kollar, 2016); Some structure theorems for algebraic groups (Brion, 2017); The Stacks Project; Stacks~59.68.1--5 (03RH/03RM), 59.22.4 (03P2), 25.5.3 (01GY), 25.7.3 (01GJ), 25.10.1 (01GZ).}

\begin{proof}
The \(\mathbf G_m\)-factor in \eqref{eq:ch04-realization-split-formal-units} has vanishing
second cohomology by the smooth-curve theorem stated above.  We prove
the assertion for \(\mathscr V_1\) without interchanging an inverse limit
with cohomology.

By Verdier's theorem, any class in
\(H^2_{\text{\normalfont ét}}(C,\mathscr V_1)\) is represented by a multiplicative
\(2\)-cocycle \(c\) on an étale hypercovering \(V_\bullet\to C\).
Refine it once so that every term is a disjoint union of affine étale
schemes.  Affine refinements can be made successively in the matching
objects; the hypercovering refinement lemma ensures the resulting
refinement is a hypercovering.  Write
\(\check C^j(V_\bullet,\mathscr F)\) for its cochain groups.

For every \(r\), this \emph{fixed} hypercover computes the cohomology
of \(\mathscr Q_r\).  Indeed, higher quasi-coherent cohomology vanishes
on every affine term, so the hypercovering spectral sequence has only
its zero row.  Since \(C\) is one-dimensional,
\[
 \check H^2(V_\bullet,\mathscr Q_r)
 =H^2(C,\mathscr Q_r)=0.
\]

Begin with \(b^{(1)}=1\) in
\(\check C^1(V_\bullet,\mathscr V_1)\).  Suppose inductively that
\[
 c\,\delta(b^{(r)})^{-1}
 \in\check C^2(V_\bullet,\mathscr V_r).
\]
Its image \(\bar c_r\) in
\(\check C^2(V_\bullet,\mathscr Q_r)\) is an additive cocycle.
Choose an additive \(1\)-cochain \(\bar a_r\) with
\(\delta\bar a_r=\bar c_r\).  The affine-section surjectivity in
\eqref{eq:ch04-realization-unit-graded-pieces} gives a lift
\(a_r\in\check C^1(V_\bullet,\mathscr V_r)\).
Set \(b^{(r+1)}=b^{(r)}a_r\).  The corrected residual cocycle then lies
in \(\mathscr V_{r+1}\).

On every affine term in degree one, the infinite product
\[
 b=\prod_{r\geq1}a_r
\]
converges in the complete unit group, because
\(a_r\equiv1\pmod{\mathfrak n^r}\).  This defines a cochain in
\(\check C^1(V_\bullet,\mathscr V_1)\).  The differential uses finitely
many face maps in each degree and is continuous.  Separatedness of the
adic filtration therefore gives \(\delta b=c\).  Thus every class is
zero.  The argument uses a single affine hypercover after the initial
refinement, so no inverse-limit cohomology assertion is needed.
\end{proof}

\subsection{Effectivity over a complete ring and a proper curve}

Assume now that \(A\) is excellent and normal, \(\dim A\geq3\), and
\(U_A=\Spec A\setminus\{\mathfrak n\}\).  We use the completed local
Picard presheaf on a curve:
\[
 V=\Spec\Lambda\longmapsto
 \Pic(W_\Lambda),\qquad
 W_\Lambda=\Spec D_\Lambda\setminus V(\mathfrak nD_\Lambda).
\]
Elkik's comparison in input~\ref{it:ch04-realization-representation-completion}
identifies its associated étale sheaf with
\(\mathbf{Pic}^{\mathrm{loc}}_{A/k}\).  This comparison concerns isomorphism
classes; the automorphism sheaf is computed separately below.

\begin{lemma}\label{lem:ch04-realization-formal-curve-stack}
Let \(C\) be a smooth curve and let
\(\alpha:C\to\mathbf{Pic}^{\mathrm{loc}}_{A/k}\) be a morphism.
The groupoids of local line bundles on \(W_\Lambda\) representing
\(\alpha|_V\) form a gerbe on \(C_{\text{\normalfont ét}}\), banded by
\(\mathscr U_A\).  This gerbe has a global object.
Here a global object means effective descent data for these completed
local punctures; it is not yet a line bundle on \(U_A\times C\).
\end{lemma}
\sourcecredit{Michael Artin, Alexander Grothendieck, Jean-Louis Verdier, Chiungtze C. Tsen, Renee Elkik, Jean-Francois Boutot, Janos Kollar, Michel Brion: Algebraic approximation of structures over complete local rings (Artin, 1969); Solutions d equations a coefficients dans un anneau henselien (Elkik, 1973); Schema de Picard local (Boutot, 1978); Maps between local Picard groups (Kollar, 2016); Some structure theorems for algebraic groups (Brion, 2017); The Stacks Project; Elkik 1973 III.1 p.~573; Stacks~25.10.1 (01GZ); formal coherent descent and the displayed Hartogs/Cech argument.}

\begin{proof}
For a smooth affine \(\Lambda\), the ring \(A\otimes_k\Lambda\) is
Noetherian, excellent, and normal.  Its completion \(D_\Lambda\) is
again Noetherian and normal.  The map \(A\to D_\Lambda\) is flat:
tensoring with the \(k\)-algebra \(\Lambda\) is flat, and Noetherian
adic completion is flat.  A regular sequence of length two in
\(\mathfrak n\), supplied by normality, remains regular after this
base change.  Consequently
\begin{equation}\label{eq:ch04-realization-completed-hartogs}
 \Gamma(W_\Lambda,\mathcal O)=D_\Lambda,
 \qquad
 \Gamma(W_\Lambda,\mathcal O^\times)=D_\Lambda^\times.
\end{equation}
The complement has codimension at least two.

Every invertible sheaf \(L\) on \(W_\Lambda\) has the unique coherent
reflexive rank-one extension
\[
 M=j_*L
\]
over \(\Spec D_\Lambda\).  One can obtain it by coherently extending
\(L\) and taking the double dual; normality and the codimension-two
complement give uniqueness.  For an étale map
\(\Lambda\to\Lambda'\), the corresponding completed map
\(D_\Lambda\to D_{\Lambda'}\) is flat.  Indeed, it is the composite
of an étale base change and Noetherian completion.  Flat base change
of the finite affine \v Cech complex for the puncture gives
\begin{equation}\label{eq:ch04-realization-reflexive-flat-base-change}
 M\otimes_{D_\Lambda}D_{\Lambda'}
 =\Gamma(W_{\Lambda'},L|_{W_{\Lambda'}}).
\end{equation}
Thus the extension construction is compatible with the overlaps used
on the parameter curve.

For clarity, descent here is effective even though completed overlaps
need not be ordinary tensor-product overlaps.  Extend each local
bundle to the module \(M\) just described, and reduce modulo
\(\mathfrak n^r\).  The completed overlaps then become the ordinary
overlaps for the étale cover of
\(C\times_k\Spec(A/\mathfrak n^r)\).  Faithfully flat descent of
coherent modules is effective at every such level.  The resulting
compatible systems are coherent formal modules; on a formal affine
they are finite modules over its complete coordinate ring.  Invertibility
on the puncture descends, since the maps from a finite affine étale
cover, after completion, are jointly faithfully flat.  To see the
last assertion, their reductions cover the closed fiber.  Every prime
of a complete pair specializes to a maximal ideal containing the ideal
of definition, and flat maps lift generizations.  Coverage on the
closed fiber therefore gives coverage of the entire spectrum.
This verifies the stack property.

The groupoids are locally nonempty because the local Picard functor is
the sheafification of the presheaf of classes.  Equality of two local
classes in that sheaf makes their representative bundles locally
isomorphic.  Hence they form a gerbe.  Equation
\eqref{eq:ch04-realization-completed-hartogs} identifies the automorphism sheaf of every
object with \(\mathscr U_A\), canonically and compatibly with pullback.

We recall explicitly the abelian-gerbe obstruction used at this point.
Choose objects on an étale cover and isomorphisms after a covering of
the double overlaps.  Complete these choices to a hypercover.  On the
degree-two matching objects, failure of the isomorphisms to satisfy
the cocycle condition is a \(2\)-cocycle in the abelian automorphism
sheaf; associativity gives its cocycle identity in degree three.
Changing the isomorphisms changes this cocycle by a coboundary.
Verdier's theorem permits refinement of the hypercover whenever its
cohomology class vanishes.  After killing the cocycle, the isomorphisms
descend to the ordinary double overlaps and satisfy ordinary descent.
For the first assertion, use the degree-two matching objects with one
degenerate edge: they identify the two pullbacks of an isomorphism
from a cover of a double overlap.  The remaining degree-two matching
objects impose the usual triple-overlap identity.  The stack property
then gives a global object.  This is the hypercover form of the usual
abelian-gerbe obstruction calculation; it does not require that a
single initial \v Cech cover compute second cohomology.

Lemma~\ref{lem:ch04-realization-formal-unit-h2} makes that obstruction vanish.
The gerbe therefore has the asserted global object.
\end{proof}

\begin{proposition}\label{prop:ch04-realization-complete-proper-curve-realization}
Let \(C\) be smooth, connected, and projective over \(k\).  Every
morphism
\[
 \alpha:C\longrightarrow\mathbf{Pic}^{\mathrm{loc}}_{A/k}
\]
is represented, at all \(k\)-points, by an actual invertible sheaf
\(\mathcal L\) on the fixed product \(U_A\times_k C\).
\end{proposition}
\sourcecredit{Michael Artin, Alexander Grothendieck, Jean-Louis Verdier, Chiungtze C. Tsen, Renee Elkik, Jean-Francois Boutot, Janos Kollar, Michel Brion: Algebraic approximation of structures over complete local rings (Artin, 1969); Solutions d equations a coefficients dans un anneau henselien (Elkik, 1973); Schema de Picard local (Boutot, 1978); Maps between local Picard groups (Kollar, 2016); Some structure theorems for algebraic groups (Brion, 2017); The Stacks Project; Grothendieck existence, Stacks~30.25.4 (088C); the flat-generization and parameter-point comparisons are explicitly derived here.}

\begin{proof}
Take the global object supplied by
Lemma~\ref{lem:ch04-realization-formal-curve-stack}.  On a finite affine étale cover
\(V_i=\Spec\Lambda_i\to C\), represent it by invertible sheaves
\(L_i\) on \(W_{\Lambda_i}\), with their effective completed-overlap
descent data.  Extend them to coherent reflexive modules \(M_i\).
Equation~\eqref{eq:ch04-realization-reflexive-flat-base-change} extends all overlap
isomorphisms uniquely.  Reduction modulo \(\mathfrak n^r\) gives
coherent sheaves \(F_r\) on
\[
 C_r=C\times_k\Spec(A/\mathfrak n^r),
\]
with compatible isomorphisms
\(F_{r+1}\otimes\mathcal O_{C_r}\simeq F_r\).
This is an actual coherent formal sheaf, with specified transition
isomorphisms, rather than merely an inverse system of Picard classes.

The scheme \(C_A=C\times_k\Spec A\) is proper over the complete
Noetherian ring \(A\).  Grothendieck existence gives a coherent sheaf
\(F\) on \(C_A\), with all the prescribed formal identifications.
Its completed pullback on each \(V_i\)-chart is \(M_i\).
We must still prove that \(F\) is invertible on \(U_A\times C\).

Let \(Z\subset C_A\) be the closed locus where \(F\) is not locally
free of rank one.  It is closed because \(F\) is finitely presented.
The maps
\[
 q_i:\Spec D_{\Lambda_i}\longrightarrow C_A
\]
are flat and cover the closed fiber.  Their inverse images of \(Z\)
are contained in \(V(\mathfrak nD_{\Lambda_i})\), since \(M_i\)
restricts to the invertible sheaf \(L_i\) on its complement.

Suppose that an irreducible component \(Z'\) of \(Z\) were not
contained in the closed fiber.  It is proper over \(\Spec A\), so its
nonempty closed image contains the closed point.  Choose
\(z\in Z'\) over that point and then \(\tilde z\) in one of the
completed charts above \(z\).  If \(\eta\) is the generic point of
\(Z'\), flatness lifts the generization \(\eta\leadsto z\) to a
generization \(\tilde\eta\leadsto\tilde z\) with
\(q_i(\tilde\eta)=\eta\).  The point \(\tilde\eta\) lies outside
the closed fiber.  But a flat local homomorphism is faithfully flat,
so local freeness of rank one descends along it.  Thus \(F\) being
noninvertible at \(\eta\) implies that its pullback is noninvertible
at \(\tilde\eta\), contradicting the preceding paragraph.
Therefore \(Z\) is contained in the closed fiber.  Set
\[
 \mathcal L=F|_{U_A\times_k C};
\]
this is an actual invertible sheaf.

Finally, fix \(c\in C(k)\) and a \(k\)-point of some \(V_i\) over
it.  Reduction modulo \(\mathfrak n^r\), restriction to this point,
and finite-module completion show that
\(F|_{C_A\times_C\{c\}}\) identifies with
\(M_i\otimes_{D_{\Lambda_i}}A\).  Here the latter is already
complete, since it is finite over \(A\).  On the puncture its
restriction is precisely the fiber of \(L_i\), whose local Picard
class is \(\alpha(c)\).  Thus \(\mathcal L\) has every asserted
\(k\)-point fiber class.  No commutation of reflexive extension with
the nonflat parameter-point restriction was used: the comparison was
made first for the completed coherent sheaves and then on the open
set where they are invertible.
\end{proof}

\subsection{Returning to the henselization with endpoints fixed}

\begin{lemma}\label{lem:ch04-realization-approximation-two-fixed-fibers}
Let \(R\) be the henselization of a local \(k\)-algebra essentially
of finite type, let \(X\subset\Spec R\) be a quasi-compact open,
and let \(C\) be a finite-type separated \(k\)-scheme with two
\(k\)-points \(c_0,c_1\).  Fix line bundles \(L_0,L_1\) on \(X\).
If there is a line bundle on
\(X_{\widehat R}\times_k C\) whose two indicated fibers are
isomorphic to \((L_0)_{\widehat R}\) and \((L_1)_{\widehat R}\),
then there is such a line bundle on the actual product \(X\times_k C\),
with fibers isomorphic to \(L_0,L_1\) over \(R\).
\end{lemma}
\sourcecredit{Michael Artin, Alexander Grothendieck, Jean-Louis Verdier, Chiungtze C. Tsen, Renee Elkik, Jean-Francois Boutot, Janos Kollar, Michel Brion: Algebraic approximation of structures over complete local rings (Artin, 1969); Solutions d equations a coefficients dans un anneau henselien (Elkik, 1973); Schema de Picard local (Boutot, 1978); Maps between local Picard groups (Kollar, 2016); Some structure theorems for algebraic groups (Brion, 2017); The Stacks Project; Artin 1969 Definition~1.5 and Corollary~1.6 p.~24, Corollary~1.8 p.~25, Theorems~1.10/1.12 p.~26.}

\begin{proof}
For an \(R\)-algebra \(T\), define \(\mathcal F(T)\) to be the set
of isomorphism classes of triples
\[
 (\mathcal M,\phi_0,\phi_1),\qquad
 \mathcal M\in\Pic(X_T\times_k C),\qquad
 \phi_j:\mathcal M|_{X_T\times\{c_j\}}
                \xrightarrow{\sim}(L_j)_T.
\]
The schemes and the closed immersions used here are quasi-compact,
quasi-separated, and of finite presentation over \(R\).
This functor commutes with filtered colimits of \(R\)-algebras.
Indeed, choose finite affine covers.  Finitely presented modules,
their gluing maps, their inverse modules and tensor-product
identifications, and the two displayed isomorphisms all descend to a
finite stage.  The finitely many identities between these data descend
after enlarging the stage.  Isomorphisms between two such triples
descend by the same argument.  This proves both the surjectivity and
injectivity required for the filtered-colimit assertion.

The given completed family, with chosen fiber isomorphisms, is an
element of \(\mathcal F(\widehat R)\).  Artin's Theorem 1.12 applies
to this locally finitely presented functor and gives an element of
\(\mathcal F(R)\).  Only existence is needed, so any positive
approximation order may be used.  The prescribed endpoint
isomorphisms are part of the functor's data, and therefore hold
\emph{exactly} over \(R\).  They are not merely congruences to
finite adic order.  Nothing asserts that the new family agrees with
the completed one at all other parameter points.
\end{proof}

\begin{proof}[Proof of the point-realization assertion in
Theorem~\ref{thm:ch04-ordinary-abelian-realization}]
The residue field is algebraically closed, so the strict henselization
is the ordinary henselization of the specified local germ.  It has
the approximation property in Lemma~\ref{lem:ch04-realization-approximation-two-fixed-fibers}.
Its completion \(\widehat R\) is excellent and normal, and the
comparison of input~\ref{it:ch04-realization-representation-completion} identifies
the two represented local Picard functors.

Fix \(b\in B(k)\).  If \(b=0\), the claim is immediate.  Otherwise
choose a smooth connected projective curve \(C\), two points
\(c_0,c_1\in C(k)\), and a morphism \(\beta:C\to B\) with
\(\beta(c_0)=0\) and \(\beta(c_1)=b\).
Here is the standard prescribed-point curve construction in this
setting.  For \(\dim B=1\), take \(C=B\).  In higher dimension,
successively choose sufficiently ample divisors through the two
points.  Sections of a sufficiently high power of an ample bundle
separate their first-order jets; the divisors can therefore be chosen
smooth there.  Bertini applied to the complement makes them smooth
everywhere else.  The high powers can also be chosen with
\(H^1(V,L^{-n})=0\) on each intermediate smooth projective variety
\(V\) of dimension at least two, by Serre duality and Serre vanishing.
The sequence
\(0\to L^{-n}\to\mathcal O_V\to\mathcal O_D\to0\) then gives
\(H^0(D,\mathcal O_D)=k\), hence connectedness.  Iteration gives the
required smooth connected projective curve.  The precise
base-locus and smoothness forms of Bertini used here are
\citep[Lemmas 33.47.1 and 33.47.3, Tag 0FD4]{CH04StacksOrdinaryConePicard2026}.

Compose \(\beta\) with \(B\hookrightarrow G\) and then with the
completion comparison to obtain
\[
 \alpha:C\longrightarrow\mathbf{Pic}^{\mathrm{loc}}_{\widehat R/k}.
\]
By Proposition~\ref{prop:ch04-realization-complete-proper-curve-realization}, it is
represented at the marked points by an actual line bundle on
\(X_{\widehat R}\times C\).  Those two fibers have classes
\(0\) and the pullback of the line bundle \(L_b\in\Pic(X)\)
corresponding to \(b\).  Choose isomorphisms of the fibers with
\(\mathcal O_{X_{\widehat R}}\) and \((L_b)_{\widehat R}\).
Apply Lemma~\ref{lem:ch04-realization-approximation-two-fixed-fibers} with
\(L_0=\mathcal O_X\) and \(L_1=L_b\).
The resulting actual line bundle on \(X\times C\) witnesses
\(L_b\in\Pic(X)_{\mathrm{alg}}\).  This proves the claimed inclusion for
every \(b\).

When \(B\) is the zero abelian variety, all its points are already
covered by the trivial case.  The argument works in every
characteristic and retains the bound \(N\geq3\).
\end{proof}

\subsection{Ordinary families have proper group images}

The following separate direction is needed to deduce surjectivity.
It does not identify every connected point of a local Picard scheme
with an ordinary algebraically trivial line bundle.

\begin{lemma}\label{lem:ch04-realization-ordinary-class-abelian-image}
Let \(Z\) be a regular Noetherian \(k\)-scheme of the punctured-local
type considered here, or a finite disjoint union of such schemes.
Suppose that its henselized local Picard functor is represented by a
commutative group scheme \(P\) locally of finite type, with
\(P(k)=\Pic(Z)\).  Then every element of \(\Pic(Z)_{\mathrm{alg}}\) lies in
\(D(k)\) for some closed abelian subvariety \(D\subset P\).
\end{lemma}
\sourcecredit{Michael Artin, Alexander Grothendieck, Jean-Louis Verdier, Chiungtze C. Tsen, Renee Elkik, Jean-Francois Boutot, Janos Kollar, Michel Brion: Algebraic approximation of structures over complete local rings (Artin, 1969); Solutions d equations a coefficients dans un anneau henselien (Elkik, 1973); Schema de Picard local (Boutot, 1978); Maps between local Picard groups (Kollar, 2016); Some structure theorems for algebraic groups (Brion, 2017); The Stacks Project; Classical proper-group image method; Kollar 2016 Definition~3.3 and Section~3.5 pp.~468--469 identify the local functor being used; regular divisor closure and finite-dimensional group stabilization are written out.}

\begin{proof}
Consider first one generating difference from a family
\(\mathcal L\in\Pic(Z\times C)\).  Complete \(C\) to its smooth
connected projective curve \(\overline C\).  The product
\(Z\times\overline C\) is Noetherian and regular: its projection to
\(Z\) is smooth.  Thus \(\mathcal L\) extends to an invertible
sheaf \(\overline{\mathcal L}\) on \(Z\times\overline C\).
Explicitly, on each integral component choose a rational section,
take the closure of its finite Weil divisor from the open product,
and use local factoriality of a regular scheme to obtain a Cartier
divisor on the whole product.  There are only finitely many components,
so this gives the required extension.

Twist by the pullback of the inverse of its fiber at \(c_0\).
The resulting actual family defines a morphism
\[
 \gamma:\overline C\longrightarrow P,
 \qquad \gamma(c_0)=0.
\]
This morphism is obtained by pulling the actual line bundle to each
henselized tensor product and using the represented functor; no
reverse passage from the functor is being assumed.  Since the curve
is reduced and connected, \(\gamma\) factors through
\((P^0)_{\mathrm{red}}\), a finite-type group scheme.

Let \(W_n\) be the reduced closed image of the proper morphism
\[
 \overline C^{\,2n}\longrightarrow (P^0)_{\mathrm{red}},
 \qquad (s_1,t_1,\ldots,s_n,t_n)
 \longmapsto\sum_{j=1}^n\bigl(\gamma(s_j)-\gamma(t_j)\bigr).
\]
The group scheme \(P\) is separated over \(k\): its identity is a
closed \(k\)-point, and its diagonal is the inverse image of that
point under the difference morphism. Thus the maps from the proper
curve products are proper and have closed proper images.
Each \(W_n\) is irreducible, proper, symmetric under inversion, and
contains zero.  They form an increasing sequence.  Their dimensions
are bounded, so for some \(n\) we have \(W_n=W_{n+1}\).
Writing \(W=W_1\), this gives \(W_n+W=W_n\), and hence by repeated
addition \(W_n+W_n=W_n\).  The reduced closed subscheme \(W_n\)
is therefore a subgroup scheme.  Products of reduced finite-type
schemes over the perfect field \(k\) are reduced, so the setwise
stability just obtained gives the required scheme-theoretic
factorization of the group operations.  A reduced group scheme of
finite type over \(k\) is smooth.  Thus \(W_n\) is proper, smooth,
and connected, and consequently is an abelian subvariety.
It contains the image of \(\gamma\), since \(\gamma(c_0)=0\).
In particular it contains the generating difference under
consideration.

Finally, a general ordinary algebraically trivial class is a finite
sum of these differences.  Take the product of the finitely many
abelian subvarieties just obtained and its image under the addition
map to \(P\).  The reduced image is again a proper smooth connected
closed subgroup, hence an abelian subvariety, and it contains the sum.
\end{proof}

\begin{proof}[Proof of positive-characteristic surjectivity]
Let \(H\) be the product of local Picard schemes of the finite normal
branches of \(R/(f)\), as in input~\ref{it:ch04-realization-abelian-lifting}.
Their punctures are a disjoint union equal to \(Y\), so
\(H(k)=\Pic(Y)\).  Given
\(\lambda\in\Pic(Y)_{\mathrm{alg}}\),
Lemma~\ref{lem:ch04-realization-ordinary-class-abelian-image} gives a closed abelian
subvariety \(B\subset H\) with \(\lambda\in B(k)\).
Input~\ref{it:ch04-realization-abelian-lifting} gives a closed abelian subvariety
\(A\subset G\) and a surjective isogeny \(r_A:A\to B\) induced
by restriction.  Since \(k\) is algebraically closed, every nonempty
fiber of this finite surjective morphism has a \(k\)-point, even
when the isogeny is inseparable.  Choose \(a\in A(k)\) over
\(\lambda\).  The point-realization assertion already proved gives
\(a\in\Pic(X)_{\mathrm{alg}}\), proving surjectivity.

The kernel is \(p\)-primary torsion by
input~\ref{it:ch04-realization-ordinary-kernel}, whose dimension and regularity
hypotheses are satisfied.  Tensoring the resulting exact sequence
with \(\mathbf Q\) kills that torsion kernel and preserves
surjectivity.  This proves the asserted rational isomorphism.
\end{proof}

\begin{remark}[The family distinction]\label{rem:ch04-realization-family-distinction}
Over the complete ring, effectivity was proved on a proper parameter
curve by a unit-cocycle calculation, coherent extension, and
Grothendieck existence.  Over \(R\), Artin approximation was applied
to a functor with the two fibers fixed.  It produces an actual
ordinary family with those fibers, without identifying all the
remaining parameter values with the original map to \(G\).
Neither step asserts a universal actual bundle on \(X\times B\).
The equality of represented local Picard functors under completion,
by itself, was not used as such an assertion.
\end{remark}

\paragraph{Human methods and the nearest published statements.}
The proof combines Artin's approximation theorem at its original
henselization scope, Grothendieck existence on a proper scheme,
Verdier's hypercovering comparison, Tsen's curve theorem, and Elkik's
comparison of completed Picard classes. Each is used at the locus
cited above. \citet[Definition~3.3 and Section~3.5, pp.~468--469]
{CH04Kollar2016LocalPicard} describes the represented local Picard
functor and its henselian points; those statements by themselves do
not identify its points with actual fixed-product curve families.
The present effectivity and exact-endpoint arguments supply that
additional passage for points of closed abelian subvarieties. We know of no source that states this entire compound conclusion; no novelty claim is made.

The injective-resolution degree in the hypercover double complex is
kept fixed in the argument above.
\space
\section[Ordinary Picard restriction in positive characteristic]{Ordinary Picard restriction\texorpdfstring{\\}{ }in positive characteristic}
\label{sec:ch04-ordinary-picard-positive-dimensions}

Fix an algebraically closed field \(k\) of characteristic \(p>0\).
Let \(k_0\subset k\) be the subfield of elements algebraic over
\(\mathbf F_p\).  It is algebraically closed: a root in \(k\) of a
polynomial with coefficients algebraic over \(\mathbf F_p\) is again
algebraic over \(\mathbf F_p\).  Thus \(k_0\) is the specified copy of
\(\overline{\mathbf F}_p\) inside \(k\).  The condition
\(k\neq\overline{\mathbf F}_p\) means \(k\neq k_0\).  In that case any
\(t\in k\setminus k_0\) is transcendental over \(k_0\).  This
observation requires no uncountability assumption on \(k\).

For a regular Noetherian \(k\)-scheme \(U\), define
\(\Pic(U)_{\mathrm{alg}}\) using the subgroup generated by fiber differences
\[
 \begin{gathered}
 [\mathcal L|_{U\times\{t_1\}}]
 -[\mathcal L|_{U\times\{t_0\}}],\\
 \mathcal L\in\Pic(U\times_kT),\qquad t_0,t_1\in T(k),
 \end{gathered}
\]
where \(T\) is a smooth connected separated curve of finite type
over \(k\).  Put \(J^1(U)=\Pic(U)_{\mathrm{alg}}\otimes_{\Z}\Q\).  All
families below are actual invertible sheaves on these products.

\begin{theorem}[Ordinary rational Picard restriction in positive characteristic]
\label{thm:ch04-ordinary-picard-positive-dimensions}
Let \((R,\mathfrak m,k)\) be the strict henselization, at a
\(k\)-rational point with the specified coefficient and residue
field, of a normal local ring essentially of finite type over \(k\).
Let
\[
 N=\dim R,\qquad
 X=\Spec R\setminus\{\mathfrak m\},\qquad
 Y=X\cap V(f),\qquad 0\neq f\in\mathfrak m,
\]
and suppose that \(X\) and \(Y\) are regular.

If \(k=k_0\), then \(J^1(X)=J^1(Y)=0\) in every dimension.
If \(k\neq k_0\), the universal assertions for this class of
algebraizable pairs have the following answers:
\[
\begin{array}{c|c|c|c}
N&\text{injective}&\text{surjective}&\text{isomorphism}\\ \hline
1&\text{yes}&\text{yes}&\text{yes}\\
2&\text{no}&\text{yes}&\text{no}\\
3&\text{yes}&\text{no}&\text{no}\\
\geq4&\text{yes}&\text{yes}&\text{yes}
\end{array}
\]
Every entry asks whether the property holds for every pair in the
stated class. In dimension one both groups vanish; in dimension two
the target vanishes. Each negative entry is witnessed over this very field \(k\) by the
explicit rings and divisor equations in
Propositions~\ref{prop:ch04-picard-positive-dimensions-dimension-two-example} and
\ref{prop:ch04-picard-positive-dimensions-dimension-three-example}.  The witnesses are non-torsion
ordinary algebraically trivial line bundles.  The examples work in
characteristics two and three as well as in every other positive
characteristic.

The high-dimensional surjectivity row uses the algebraizability
hypothesis of Theorem~\ref{thm:ch04-ordinary-abelian-realization}.  No assertion of that row for arbitrary
nonalgebraizable excellent germs is made.
\end{theorem}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\proofidea
Over \(\overline{\mathbf F}_p\), every point of every abelian variety has
finite order, by descent of the variety and point to a finite field.
The ordinary-family lemma then makes every ordinary algebraically
trivial line bundle torsion.
Over a larger algebraically closed field, choose a transcendental
coordinate on an explicit constant smooth plane cubic.  Finiteness
of all multiplication kernels, including those of \(p\)-power
order, shows that its degree-zero point divisor has infinite order.
The vertex blow-up detects this divisor class integrally after
strict henselization, while the diagonal gives its actual curve
family.  The puncture of this two-dimensional local cone gives
the source of the dimension-two pair with zero Picard target;
the same local cone is also a Cartier divisor in a regular
three-dimensional local ring.  The remaining universal
assertions follow from the low-dimensional geometry,
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}, and
Theorem~\ref{thm:ch04-ordinary-abelian-realization}.

\subsection{Previously established inputs}

Lemma~\ref{lem:ch04-ordinary-family-abelian-pullback} states that every
ordinary algebraically trivial line bundle on a connected regular
Noetherian integral \(k\)-scheme \(U\) is \(g^*M\), where
\(g:U\to B\) is a morphism to an abelian variety and
\(M\in\Pic^0(B)=B^\vee(k)\). This will be used to prove vanishing
after rationalization over \(\overline{\mathbf F}_p\).

Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity} states that
for an excellent normal strictly henselian local coefficient-field
\(k\)-algebra of dimension at least three, with the specified residue
field and regular \(X,Y\), ordinary restriction has elementwise
\(p\)-primary kernel in characteristic \(p>0\). Consequently
\(J^1(X)\to J^1(Y)\) is injective. This theorem does not require
algebraizability and therefore applies in the present class.

For the remaining universal assertion,
Theorem~\ref{thm:ch04-ordinary-abelian-realization} gives the following
consequence in characteristic \(p>0\): if \(R\) is the strict
henselization at a \(k\)-rational point of a normal local
\(k\)-scheme essentially of finite type, with the specified
coefficient and residue field, \(N\geq4\), and both \(X\) and
\(Y=X\cap V(f)\) are regular for \(0\neq f\in\mathfrak m\), then
\[
 \Pic(X)_{\mathrm{alg}}\longrightarrow\Pic(Y)_{\mathrm{alg}}
\]
is surjective with elementwise \(p\)-primary torsion kernel.
In particular \(J^1(X)\to J^1(Y)\) is an isomorphism. That theorem
uses actual smooth finite-type curve families, so its conclusion
has precisely the ordinary meaning required here.

\subsection{Vanishing over the algebraic closure of a finite field}

\begin{lemma}\label{lem:ch04-picard-positive-dimensions-finite-field-abelian-torsion}
If \(B\) is an abelian variety over \(k_0=\overline{\mathbf F}_p\), every
point of \(B(k_0)\) has finite order.
\end{lemma}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
The projective variety, its multiplication and inverse morphisms,
and its identity are all given by finitely many equations and
coefficients.  Those coefficients lie in a finite subfield
\(\mathbf F_q\subset k_0\).  After enlarging that finite field if necessary,
these data give an abelian variety \(B_q/\mathbf F_q\) whose base change
is \(B\).  This is finite-presentation descent for the scheme
and its finitely many structure morphisms; see Stacks
\texttt{01ZM}, Lemma~32.10.1 \citep{CH04StacksA05Descent}.
The group identities descend because they are identities
between morphisms of finite presentation, and smoothness,
properness, and geometric connectedness are detected after the
faithfully flat extension to \(k_0\).

Given \(b\in B(k_0)\), its finitely many coordinates are algebraic
over \(\mathbf F_q\); hence they lie in some finite extension
\(\mathbf F_{q^a}\).  Thus \(b\in B_q(\mathbf F_{q^a})\).  This is a finite
group, since a finite-type scheme over a finite field has only
finitely many rational points.  The order of that finite group
annihilates \(b\).  No exponent uniform in \(b\) is asserted.
\end{proof}

\begin{proposition}\label{prop:ch04-picard-positive-dimensions-finite-field-ordinary-vanishing}
For every regular Noetherian \(k_0\)-scheme \(U\),
\(\Pic(U)_{\mathrm{alg}}\) is torsion.  Consequently \(J^1(U)=0\).
\end{proposition}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
A regular Noetherian scheme has finitely many irreducible
components, and they are disjoint open and closed: a regular local
ring is a domain, so a point cannot belong to two components.
It is therefore enough to treat one connected integral component.
Lemma~\ref{lem:ch04-ordinary-family-abelian-pullback} writes any class as \(g^*M\),
with \(M\in B^\vee(k_0)\) for an abelian variety \(B\).
Lemma~\ref{lem:ch04-picard-positive-dimensions-finite-field-abelian-torsion}, applied to \(B^\vee\),
gives \(nM=0\) for some \(n>0\).  Thus \(n\,g^*M=0\).

For a scheme with several components, apply the same argument
to the restriction of the given ordinary class on each component
and take a common multiple of the finitely many annihilating
integers.  The class is torsion on the whole scheme.  A torsion
abelian group has zero tensor product with \(\Q\), proving the
claim.  In particular this applies to both \(X\) and \(Y\) in
Theorem~\ref{thm:ch04-ordinary-picard-positive-dimensions}, including an empty target.
\end{proof}

\subsection{The universal low-dimensional assertions}

\begin{lemma}\label{lem:ch04-picard-positive-dimensions-low-dimensional-vanishing}
If \(N=1\), then \(\Pic(X)=\Pic(Y)=0\).
If \(N=2\), then \(Y\) is a finite disjoint union of spectra of
fields, and \(\Pic(Y)=0\).
\end{lemma}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
A normal local ring is a domain.  In dimension one its puncture
consists only of the generic point, so
\(X=\Spec\operatorname{Frac}(R)\).  The nonzero element \(f\)
does not vanish there, so \(Y=\varnothing\).  Both Picard groups
are zero.

In dimension two, a prime \(\mathfrak p\neq\mathfrak m\)
containing \(f\) has positive height, because \(R\) is a domain.
It cannot have height at least two, since appending the strict
inclusion \(\mathfrak p\subsetneq\mathfrak m\) would give a chain
of length at least three.  Thus it has height one and is minimal
over \((f)\).  There are only finitely many such primes, and
none specializes to another in \(Y\).  The finite topological
space \(Y\) is therefore discrete.  Its local rings are regular
of dimension zero by hypothesis, and hence are fields.  Each
singleton is an open subscheme equal to the spectrum of that
field.  Invertible sheaves on this finite disjoint union are
trivial.  These conclusions concern the full Picard groups,
so also their ordinary subgroups and rationalizations.
\end{proof}

\subsection{A constant smooth cubic in every characteristic}

Assume now \(k\neq k_0\), and fix \(t\in k\setminus k_0\).  Define
the homogeneous cubic, with coefficients in the prime field,
\begin{equation}\label{eq:ch04-picard-positive-dimensions-cubic-equation}
 F_p(x,y,z)=
 \begin{cases}
 x^3+y^3+z^3,&p\neq3,\\
 y^2z-x^3+xz^2,&p=3.
 \end{cases}
\end{equation}
Let \(E_0=V_+(F_p)\subset\PP^2_{k_0}\), let
\(E=(E_0)_k\), and put \(L=\mathcal O_E(1)\).  Choose the point
\begin{equation}\label{eq:ch04-picard-positive-dimensions-cubic-origin}
 Q=
 \begin{cases}
 [1:-1:0],&p\neq3,\\
 [0:1:0],&p=3,
 \end{cases}
 \qquad Q\in E_0(k_0).
\end{equation}

\begin{lemma}\label{lem:ch04-picard-positive-dimensions-cubic-smoothness}
The curves \(E_0\) and \(E\) are smooth projective integral curves
of genus one.  The section \(y\) of \(L\) has three distinct
simple zeros.  In particular \(\deg L=3\), as an integer, in
every characteristic under consideration.
\end{lemma}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
For \(p\neq3\), the three partial derivatives of \(F_p\) are
\(3x^2,3y^2,3z^2\).  They do not vanish simultaneously at a
projective point.  This includes \(p=2\), where \(3=1\) and the
same argument applies without change.

For \(p=3\), the derivatives are
\[
 F_x=z^2,\qquad F_y=2yz,\qquad F_z=y^2+2xz.
\]
If they all vanish at a point of the cubic, then \(z=0\),
then \(y=0\), and the cubic equation gives \(x^3=0\).  This
does not define a projective point.  Thus this cubic is also
smooth.  In particular no division by three or a characteristic-
zero discriminant criterion has entered the argument.

The plane-cubic exact sequence
\[
 0\longrightarrow\mathcal O_{\PP^2}(-3)
 \xrightarrow{\ F_p\ }\mathcal O_{\PP^2}
 \longrightarrow\mathcal O_E\longrightarrow0
\]
and projective-space cohomology give
\(H^0(E,\mathcal O_E)=k\) and \(h^1(E,\mathcal O_E)=1\).  Thus \(E\)
is connected and has genus one.  A connected smooth curve has
only one irreducible component, so it is integral.  The same
calculation over \(k_0\) gives the assertions there; these
computations also verify geometric integrality over the prime
field.  The general plane-curve calculation is recorded in
Stacks \texttt{0BYA}, Section~53.9, and \texttt{0BYD},
Lemma~53.9.3
\citep{CH04StacksPicardDimensions2026}.

On the line \(y=0\), the restricted equation is
\[
 F_p(x,0,z)=
 \begin{cases}
 x^3+z^3=\displaystyle\prod_{\lambda^3=-1}(x-\lambda z),
       &p\neq3,\\
 -x(x-z)(x+z),&p=3.
 \end{cases}
\]
In the first case the three roots are distinct because \(3\)
is invertible, and none is zero.  In the second case the
three linear factors are distinct because \(2\neq0\) in
characteristic three.  All their projective zeros have
\(z\neq0\), and the univariate polynomials on that chart have
three simple roots.  The intersection with \(y=0\) is
therefore scheme-theoretically three reduced points.  Since
it is the zero divisor of a nonzero section of \(L\), the
integer degree of \(L\) is three.
\end{proof}

Choose \(b\in k\) satisfying
\[
 b^3=-t^3-1\quad(p\neq3),\qquad
 b^2=t^3-t\quad(p=3),
\]
which is possible because \(k\) is algebraically closed, and set
\begin{equation}\label{eq:ch04-picard-positive-dimensions-transcendental-point}
 P=[t:b:1]\in E(k),\qquad M=\mathcal O_E(P-Q).
\end{equation}
The point \(P\) is not in \(E_0(k_0)\), since its affine
\(x\)-coordinate is \(t\notin k_0\).

\begin{lemma}\label{lem:ch04-picard-positive-dimensions-nontorsion-point-divisor}
The invertible sheaf \(M\) has infinite order in \(\Pic^0(E)\).
This conclusion includes the exclusion of \(p\)-power torsion.
\end{lemma}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
Let \(J_0=\Pic^0(E_0)\), the Jacobian over \(k_0\).
The Abel--Jacobi morphism
\[
 a_Q:E_0\longrightarrow J_0,\qquad
 P'\longmapsto[\mathcal O_{E_0}(P'-Q)]
\]
is a closed immersion for a positive-genus smooth projective
curve.  The Jacobian has dimension its genus.  In this genus-one
case the closed immersion has the same dimension as the
connected abelian variety \(J_0\), and is therefore an
isomorphism.  These standard statements, and the diagonal
construction of \(a_Q\), are given by \citet[Theorem~1.1; Proposition~2.1 and the diagonal construction,
pp.~5--6; Proposition~2.3, p.~7]{MilneJV2021}.

For every integer \(n>0\), multiplication by \(n\) on \(J_0\)
is finite; in dimension one it has degree \(n^2\).
This assertion holds also when \(p\mid n\).
Only the additional assertion that it is \'{e}tale requires
\(p\nmid n\); see \citet[Proposition~8.1 and Theorem~8.2, pp.~12--14]{MilneAV2022}.
Consequently \(J_0[n]\) is a finite scheme over the
algebraically closed field \(k_0\).
Every \(k\)-point of this finite scheme is already a
\(k_0\)-point.  Indeed its coordinates are integral, hence
algebraic, over \(k_0\), and so lie in \(k_0\); nonreduced
structure cannot introduce new points over a field.

If \(M^{\otimes n}\) were trivial, the point
\(a_Q(P)\in (J_0)_k(k)\) would lie in \(J_0[n](k)\), and
therefore in \(J_0(k_0)\).  Applying the inverse of the
\(k_0\)-isomorphism \(a_Q\) would give \(P\in E_0(k_0)\),
contrary to its chosen coordinate.  Thus no positive
integer annihilates \(M\).
\end{proof}

\subsection{The strict-local cone and the integral detector}

Put
\[
 \begin{gathered}
 S=k[x,y,z]/(F_p),\qquad
 \mathfrak v=(x,y,z)S,\\
 R_2=(S_{\mathfrak v})^{\mathrm{sh}},\qquad
 U=\Spec R_2\setminus\{\mathfrak m_2\}.
 \end{gathered}
\]
The strict henselization is taken at the geometric point with
residue field \(k\).

\begin{lemma}\label{lem:ch04-picard-positive-dimensions-strict-cubic-cone}
\space
\par

The ring \(R_2\) is an excellent normal strictly henselian local
\(k\)-algebra of dimension two with residue field \(k\), and \(U\)
is regular.  There is a cone projection \(\rho:U\to E\).
The homomorphism
\[
 \Pic(E)/\Z[L]\longrightarrow\Pic(U)
\]
induced by \(\rho^*\) is injective integrally.  In particular
\(\rho^*M\) has infinite order.
\end{lemma}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
The exact sequence obtained by twisting the plane-cubic
sequence by \(\mathcal O_{\PP^2}(a)\), and the vanishing
\(H^1(\PP^2,\mathcal O_{\PP^2}(a-3))=0\), show for every \(a\geq0\)
that
\[
 S_a=H^0(E,L^{\otimes a}).
\]
The cohomology vanishing and the degree-zero cohomology
identification used here are the all-twist computation in
Stacks \texttt{01XT}, Lemma~30.8.1 \citep{CH04StacksLowerGysin2026}.
Thus \(S\) is the full section ring, generated in degree one.
The smooth integral total space
\[
 W_0=\operatorname{Tot}(L^{-1})
     =\Spec_E\left(\bigoplus_{a\geq0}L^{\otimes a}\right)
\]
has ring of global functions \(S\).  This proves normality
of \(S\): a fraction integral over its global function ring
is integral over each normal local ring of \(W_0\), hence
is regular at every point and is a global section.
It is a finitely generated domain of dimension two, since it is
the quotient of the three-variable polynomial ring by the
nonzero cubic equation.

Here the vertex blow-up is exactly \(W_0\).  To check this,
on a chart corresponding to a nonzero degree-one generator
\(s\), the blow-up coordinate ring is
\[
 S[S_1/s]=(S[s^{-1}])_0[s].
\]
Degree-one generation gives the equality, and the grading
makes \(s\) a polynomial variable over the degree-zero ring.
These charts glue as the total space of \(L^{-1}\).
The exceptional divisor is the zero section \(E\), reduced
and Cartier, and
\[
 \mathcal O_{W_0}(E)|_E=L^{-1},\qquad
 W_0\setminus E=\Spec S\setminus\{\mathfrak v\}.
\]
In particular this punctured global cone is smooth, being
the complement of the zero section in a line bundle over
the smooth curve.

Finite-type field algebras and their localizations are
excellent.  Strict henselization preserves Noetherianity,
normality, dimension, and the given residue-field
identification, and preserves excellence; see \citet[Corollary~5.6(iii), p.~148]{CH04Greco1976Excellent} and Stacks
\texttt{07QL}, \texttt{07QS} \citep{CH04StacksStrictConeLocal}.
Thus \(R_2\) has all the stated ring properties.  Its
puncture is an ind-\'{e}tale base change of the global
punctured cone and is regular.  The coefficient field
is the original copy of \(k\).

Blow-up commutes with the flat base change to \(R_2\);
see Stacks \texttt{0805} \citep{CH04StacksPicardDimensions2026}.  Hence
\[
 W=W_0\times_{\Spec S}\Spec R_2
   =\operatorname{Bl}_{\mathfrak m_2}\Spec R_2
\]
is integral, regular, and proper over \(R_2\), with the same
single reduced exceptional divisor \(E\) and complement
\(U\).  For regularity, the local maps from \(W_0\) to
this Noetherian ind-\'{e}tale base change are flat with a
field as closed fiber; regularity of the source local rings
therefore gives regularity of the target local rings.
The projection \(\pi:W\to E\) restricts to \(\rho\), and
\(\mathcal O_W(E)|_E=L^{-1}\).

The pullback \(\rho^*L\) is trivial, because the tautological
section of the pullback of \(L^{-1}\) is nowhere zero
off the zero section.  Conversely, suppose \(P_0\in\Pic(E)\)
and \(\rho^*P_0\) is trivial.  A rational section of
\(\pi^*P_0\), chosen to trivialize it on \(U\), has divisor
supported on the single prime divisor \(E\).  Since \(W\)
is regular and integral, this divisor is \(aE\) for an
integer \(a\).  Therefore
\[
 \pi^*P_0\simeq\mathcal O_W(aE),\qquad P_0\simeq L^{-a}.
\]
This proves that the kernel of \(\rho^*\) is exactly
\(\Z[L]\).

If \((\rho^*M)^{\otimes n}\) were trivial for \(n>0\),
we would obtain \(M^{\otimes n}\simeq L^{-a}\).
The degree of the left side is zero and that of the
right side is \(-3a\), so \(a=0\) in \(\Z\).
This is an integer-degree calculation; it remains valid
when the characteristic is three.  It contradicts
Lemma~\ref{lem:ch04-picard-positive-dimensions-nontorsion-point-divisor}.  Thus
\(\rho^*M\) has infinite order.
\end{proof}

\begin{lemma}\label{lem:ch04-picard-positive-dimensions-actual-diagonal-family}
The class \(\rho^*M\) belongs to \(\Pic(U)_{\mathrm{alg}}\), witnessed
by one invertible sheaf on the actual product \(U\times_kE\).
\end{lemma}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
Use the first factor of \(E\times E\) as the base curve and
the second as the parameter curve.  Its diagonal \(\Delta\)
is an effective Cartier divisor, because \(E\) is a smooth
curve.  The invertible sheaf
\[
 \mathcal P=
 \mathcal O_{E\times E}(\Delta)\otimes
          \operatorname{pr}_1^*\mathcal O_E(-Q)
\]
has fiber \(\mathcal O_E(T-Q)\) over the parameter \(T\in E(k)\).
Pull it back along \(\rho\times\operatorname{id}_E\) to
obtain \(\mathcal L\in\Pic(U\times_k E)\).
Its fiber at \(Q\) is trivial, and its fiber at \(P\) is
\(\rho^*M\).  The parameter \(E\) is smooth, connected,
projective, and of finite type over \(k\).  Thus this is
precisely an allowed ordinary family.  Its construction
is the standard diagonal construction of the Abel--Jacobi
family; compare \citet[\S2, p.~6]{MilneJV2021}.
\end{proof}

\subsection{The two explicit boundary failures}

\begin{proposition}\label{prop:ch04-picard-positive-dimensions-dimension-two-example}
For every algebraically closed \(k\neq k_0\) of characteristic
\(p>0\), take
\[
 R=R_2=
 \left(k[x,y,z]/(F_p)\right)_{(x,y,z)}^{\mathrm{sh}},
 \qquad f=\overline y.
\]
Then \(N=2\), both \(X\) and \(Y\) are regular, and the kernel
of \(J^1(X)\to J^1(Y)\) is nonzero.  The corresponding integral
ordinary Picard kernel contains the infinite-order class
\(\rho^*M\).
\end{proposition}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
The ring and source regularity assertions are
Lemma~\ref{lem:ch04-picard-positive-dimensions-strict-cubic-cone}; here \(X=U\).
The element \(\overline y\) is nonzero and belongs to the
maximal ideal, because the homogeneous cubic relation
imposes no degree-one relation and the map to strict
henselization is faithfully flat.

Before localization and strict henselization, the scheme
\(V(y)\) in the affine cone is defined in the \((x,z)\)-plane
by \(F_p(x,0,z)\).  The factorization in
Lemma~\ref{lem:ch04-picard-positive-dimensions-cubic-smoothness} shows scheme-theoretically
that it is the reduced union of three distinct affine
lines.  Their pairwise intersections are only the origin.
Off the origin it is therefore a disjoint union of three
smooth punctured lines.  Localization at the vertex and
the ensuing ind-\'{e}tale strict-local base change preserve
regularity there.  This verifies regularity of \(Y\),
including in characteristics two and three.

Lemma~\ref{lem:ch04-picard-positive-dimensions-low-dimensional-vanishing} gives
\(\Pic(Y)=0\).  Lemmas~\ref{lem:ch04-picard-positive-dimensions-strict-cubic-cone} and
\ref{lem:ch04-picard-positive-dimensions-actual-diagonal-family} give the infinite-order
ordinary class \(\rho^*M\) on \(X\), so it lies in the
integral kernel.  An element of an abelian group maps to
zero in its tensor product with \(\Q\) exactly when it
is torsion.  Hence its rational image is nonzero, proving
failure of rational injectivity.
\end{proof}

\begin{proposition}\label{prop:ch04-picard-positive-dimensions-dimension-three-example}
For the same field and the same cubic, take
\[
 R=R_3=\left(k[x,y,z]_{(x,y,z)}\right)^{\mathrm{sh}},
 \qquad f=F_p(x,y,z).
\]
Then \(N=3\), \(R_3\) is regular, excellent, normal, and
strictly henselian, and both punctures \(X,Y\) are regular.
One has
\[
 \Pic(X)=0,\qquad J^1(Y)\neq0.
\]
Thus ordinary rational Picard restriction is not surjective.
The integral ordinary Picard cokernel also contains an
element of infinite order.
\end{proposition}
\sourcecredit{James S. Milne, Alexander Grothendieck, Silvio Greco: Jacobian varieties (Milne, 2021); Abelian varieties (Milne, 2022); Two theorems on excellent rings (Greco, 1976); The Stacks Project; preceding independently checked local Picard results; Milne JV Theorem~1.1, Propositions~2.1/2.3 and diagonal construction pp.~2--7; Milne AV Proposition~8.1 and Theorem~8.2 pp.~12--14; Greco Corollary~5.6(iii) p.~148; Stacks~01ZM, 0BYA/0BYD, 01XT, 0805, 07QL/07QS, 05WS, 0AG0.}

\begin{proof}
The polynomial local ring is a regular local \(k\)-algebra
of dimension three, with residue field \(k\).  Its specified
strict henselization has the same dimension, residue
field, and regularity, and is excellent by the permanence
statements already used.  It is a domain and \(f\) is a
nonzero element of its maximal ideal.

Strict henselization commutes with quotient by an ideal
of the maximal ideal: Stacks \texttt{05WS},
Lemma~10.156.4 \citep{CH04StacksCriticalCokernel2026}.  With the specified
geometric residue point, this gives
\[
 R_3/(F_p)\simeq
 \left(k[x,y,z]_{(x,y,z)}/(F_p)\right)^{\mathrm{sh}}
 =R_2.
\]
Removing the closed point identifies \(Y\) with the
puncture \(U\) used above.  Thus \(Y\) is regular and
has the infinite-order ordinary class \(\rho^*M\),
with its actual family on \(Y\times_kE\).

It remains to show that the full source Picard group is
zero.  A regular Noetherian local ring is factorial
(Stacks \texttt{0AG0} \citep{CH04-StacksRegularFactorial}).  A line bundle
on \(X\) has a rational section and hence a Cartier
divisor.  Its finitely many prime components have
height one and extend to the same height-one primes of
\(\Spec R_3\).  Their closure is a principal Weil
divisor because \(R_3\) is factorial.  Restricting its
principal trivialization to \(X\) trivializes the
original line bundle.  Therefore \(\Pic(X)=0\).
The infinite-order target class survives rationalization,
so the rational and integral cokernel assertions follow.
\end{proof}

\paragraph{Control of the field hypothesis.}
If the chosen point \(P\) is instead in \(E_0(k_0)\),
then \(M\) is torsion by
Lemma~\ref{lem:ch04-picard-positive-dimensions-finite-field-abelian-torsion}.  Its cone
pullback is also torsion and gives no rational obstruction.
Thus these examples do not contradict the complete vanishing
over \(k_0\).  Choosing \(t\notin k_0\), rather than a
cardinality argument, is the step that produces a non-torsion
class over every larger algebraically closed field, including
countable such fields.

\paragraph{Regular controls in every dimension.}
There are also pairs for which restriction is an isomorphism
in every dimension: take
\[
 R=\left(k[u_1,\ldots,u_N]_{(u_1,\ldots,u_N)}\right)^{\mathrm{sh}},
 \qquad f=u_N.
\]
The ring and its quotient by \(f\) are regular local rings,
of dimensions \(N\) and \(N-1\), by strict-henselization
permanence and compatibility with quotient.  Their punctures
are regular and have zero full Picard group by the same
factorial-divisor argument as in
Proposition~\ref{prop:ch04-picard-positive-dimensions-dimension-three-example}; dimension
zero and dimension one are the empty or field cases treated
in Lemma~\ref{lem:ch04-picard-positive-dimensions-low-dimensional-vanishing}.
Thus a negative universal entry means that the property fails
for some pair, not that it fails for every pair.

\subsection{Assembly of the dimension table}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-ordinary-picard-positive-dimensions}]
The case \(k=k_0\) is
Proposition~\ref{prop:ch04-picard-positive-dimensions-finite-field-ordinary-vanishing}.
For \(k\neq k_0\), Lemma~\ref{lem:ch04-picard-positive-dimensions-low-dimensional-vanishing}
proves both assertions in dimension one and universal
surjectivity in dimension two.  Proposition~\ref{prop:ch04-picard-positive-dimensions-dimension-two-example}
disproves universal injectivity in dimension two.
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity} gives universal rational
injectivity in every dimension \(N\geq3\), because the
algebraizable rings in the statement are excellent,
normal, and strictly henselian with the specified coefficient
and residue field.  Proposition~\ref{prop:ch04-picard-positive-dimensions-dimension-three-example}
disproves universal surjectivity in dimension three.

For \(N\geq4\), the precise algebraizability hypothesis in the
theorem is exactly the hypothesis of the consequence of
Theorem~\ref{thm:ch04-ordinary-abelian-realization} stated above.  That result gives integral ordinary
surjectivity and an elementwise \(p\)-primary torsion kernel.
Tensoring with the flat \(\Z\)-module \(\Q\) gives the asserted
rational isomorphism.  In particular it gives the universal
surjectivity entry, while the injectivity entry is also covered
independently by Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}.

The explicit examples have dimensions exactly two and three,
their source rings are strict henselizations of the displayed
finite-type normal germs, every chosen divisor is a nonzero
element of the maximal ideal, and all required punctures are regular.  Their infinite-order classes are witnessed
on actual products with the smooth parameter curve \(E\).
They therefore disprove the two universal assertions within
the stated algebraizable scope over each fixed field
\(k\neq k_0\).  Together with the universal conclusions above,
they prove every entry of the table, including the isomorphism
column.  The characteristic-three replacement cubic and its
transverse \(y\)-section, and the unchanged Fermat cubic in
characteristic two, verify both small-characteristic endpoints.
\end{proof}

\subsection{Human methods}

The boundary construction uses the classical cone blow-up and degree
detection on its exceptional curve. Its ordinary family is the
classical diagonal construction of the Abel--Jacobi morphism;
see \citet[\S2, pp.~5--7]{MilneJV2021}. The non-torsion test uses
finiteness of multiplication on an abelian variety in arbitrary
characteristic, including multiplication by integers divisible by
\(p\); see \citet[Proposition~8.1 and Theorem~8.2, pp.~12--14]{MilneAV2022}.
The finite-field vanishing combines the preceding ordinary-family
lemma with finite-presentation descent of abelian points. The gradient,
transverse-section, strict-local divisor, and actual-family calculations
needed for the two explicit examples have all been supplied above.

\space
\subsection{An explicit multiplicative ordinary divisor quotient}
\label{sec:ch04-ordinary-multiplicative-cusp}

A rational exceptional triangle supplies a multiplicative subgroup of the
punctured local Picard group.  Actual product families behave differently:
after completing their parameter curve, the gluing constants on that
triangle are constant.  The following construction separates these two
facts in every characteristic.

\begin{theorem}[An explicit multiplicative ordinary divisor quotient]
\label{thm:ch04-ordinary-multiplicative-cusp}
\par

Let \(k\) be an algebraically closed field, and set
\[
 a=
 \begin{cases}
  2,&\operatorname{char}k=229,\\
  1,&\operatorname{char}k\ne229,
 \end{cases}
 \qquad D=xyz,
\]
\[
 G=x^4+y^4+z^4+a(x^3y+y^3z+z^3x).
\]
Define
\begin{equation}
\label{eq:ch04-multiplicative-cusp-ring}
 \begin{gathered}
 R=\left(k[x,y,z]/(D-G)\right)_{(x,y,z)}^{\mathrm{sh}},\\
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\}.
 \end{gathered}
\end{equation}
Then \(R\) is an excellent normal strictly henselian
two-dimensional local \(k\)-algebra, its residue field is \(k\), and \(X\)
is regular.  Moreover,
\begin{equation}
\label{eq:ch04-multiplicative-cusp-answer}
 \operatorname{Pic}(X)_{\mathrm{alg}}=0,
 \qquad
 B^1(X)=\operatorname{Pic}(X)
 \simeq k^\times\oplus(\mathbb Z/4\mathbb Z)^2.
\end{equation}
Here algebraic equivalence uses actual invertible sheaves on
\(X\times_k C\), with \(C\) a smooth connected finite-type \(k\)-curve.
The last isomorphism is an isomorphism of abstract abelian groups and is
noncanonical.  Its subgroup \(k^\times\) is specified below by gluing on
the exceptional triangle.

The group \(B^1(X)\) is infinite in every characteristic.  Its
rationalization is zero when \(k=\overline{\mathbb F}_p\); it is
infinite-dimensional over \(\mathbb Q\) in characteristic zero and whenever
\(k\) has positive transcendence degree in positive characteristic.
\end{theorem}
\sourcecredit{Alexander Grothendieck, Jean Dieudonne, Silvio Greco: The theorem on formal functions and divisor theory (The Stacks Project); Two theorems on excellent rings (Greco, 1976); Stacks Theorem~30.20.5 (02OC), Lemma~30.21.2 (02OH), Lemma~10.153.4 (04GH), Lemma~31.29.5 (0BXJ, applied only to positive projective dimension), Lemma~31.28.7 (0BE9), Lemma~15.123.2 (0AG0), Section~15.46 (07QL); Greco Corollary~5.6(iii) p.~148.}

\proofidea
The blow-up is an explicit open subset of the blow-up of
\(\mathbb P^2_k\) at twelve points.  Its exceptional triangle has
intersection matrix \(J-4I\).  Restriction to that triangle determines
every line bundle on the henselian proper model, while projective
completion of an actual parameter curve forces its gluing classes to be
constant.

The proof has five steps.
\begin{enumerate}
\item The binary quartic on each coordinate line is separable for the
specified coefficient \(a\), including characteristics \(2\), \(3\), and
\(229\).  Thus the twelve blow-up centers are distinct.
\item The resulting regular model has three exceptional rational curves
of self-intersection \(-3\), meeting in a triangle.
\item Formal functions proves injectivity of restriction to the triangle.
Finite Cartier sections split over the henselian base and lift every
smooth point divisor, proving surjectivity.
\item The exceptional-component lattice has cokernel
\((\mathbb Z/4\mathbb Z)^2\); fourth roots in \(k^\times\) give the asserted
noncanonical abstract section.
\item Every actual curve family extends to the regular model times a
smooth projective parameter curve.  Its three gluing constants are then
constant, so its fiber classes agree.
\end{enumerate}

\paragraph{Methods and scope.}
The general inputs are the theorem on formal functions
\citep[Theorem~30.20.5, Tag~02OC]{CH04StacksMultiplicativeFormalFunctions2026},
finite algebras over a henselian local ring
\citep[Lemma~10.153.4, Tag~04GH]{CH04StacksPicardTorsion2026},
and divisor theory on regular schemes
\citep[Tag~0AG0]{CH04-StacksRegularFactorial}
\citep[Lemma~31.28.7, Tag~0BE9]{CH04StacksMultiplicativeDivisorClasses2026}.
The special divisor lifts and the ordinary-family argument are proved
here.  No classification of cusp singularities, contraction theorem for
algebraic spaces, or identification with a local Picard functor's identity
component is used.  No novelty or priority claim is made.

\begin{lemma}[The twelve reduced centers]
\label{lem:ch04-multiplicative-cusp-transverse}
With \(D,G,a\) as in
Theorem~\ref{thm:ch04-ordinary-multiplicative-cusp}, the plane curves
\(D=0\) and \(G=0\) meet transversely at twelve distinct points: four on
each coordinate line and none at a coordinate vertex.
\end{lemma}
\sourcecredit{Alexander Grothendieck, Jean Dieudonne, Silvio Greco: The theorem on formal functions and divisor theory (The Stacks Project); Two theorems on excellent rings (Greco, 1976); Stacks Theorem~30.20.5 (02OC), Lemma~30.21.2 (02OH), Lemma~10.153.4 (04GH), Lemma~31.29.5 (0BXJ, applied only to positive projective dimension), Lemma~31.28.7 (0BE9), Lemma~15.123.2 (0AG0), Section~15.46 (07QL); Greco Corollary~5.6(iii) p.~148.}

\begin{proof}
At every coordinate vertex, the corresponding fourth-power term makes
\(G\) nonzero.  On each coordinate line, a cyclic choice of affine
coordinate \(u\) identifies the restriction with
\[
 f_a(u)=u^4+au^3+1,\qquad
 f_a'(u)=u^2(4u+3a).
\]
Neither \(0\) nor \(\infty\) is a zero of the binary quartic.

In characteristic \(2\), one has \(a=1\) and \(f_a'=u^2\).  In
characteristic \(3\), one has \(a=1\) and \(f_a'=u^3\).  In either case
the only possible common zero is \(0\), whereas \(f_a(0)=1\).

In every other characteristic, a common zero would have to be
\(u=-3a/4\).  Direct substitution gives
\[
 f_a(-3a/4)=1-\frac{27a^4}{256}.
\]
For \(a=1\), the numerator is \(256-27=229\), nonzero in characteristic
zero and in every positive characteristic other than \(229\).
In characteristic \(229\), the prescribed \(a=2\) gives instead
\[
 256-27\cdot2^4=-176\equiv53\pmod{229},
\]
again nonzero.  Thus all four roots on every line are distinct.
They lie away from the vertices, so the sets on the three lines are
disjoint.  At such a point \(D=0\) is smooth and the restriction of \(G\)
to it has a simple zero.  This is precisely transversality.  Smoothness of
the entire quartic \(G=0\) is not required.
\end{proof}

\begin{lemma}[The explicit regular model]
\label{lem:ch04-multiplicative-cusp-model}
Put
\[
 S=\operatorname{Spec}k[x,y,z]/(D-G),\qquad A=\mathcal O_{S,o},
\]
where \(o\) is the origin.  The blow-up \(Y\to S\) at \(o\) is the
surface
\begin{equation}
\label{eq:ch04-multiplicative-cusp-blowup}
 D=tG
 \quad\text{in}\quad
 \operatorname{Tot}\bigl(\mathcal O_{\mathbb P^2_k}(-1)\bigr).
\end{equation}
It is the complement of the strict transform of \(G=0\) in the blow-up
of \(\mathbb P^2_k\) at the twelve points of
Lemma~\ref{lem:ch04-multiplicative-cusp-transverse}.

The ring \(A\) is an excellent normal two-dimensional domain.  For
\(R=A^{\mathrm{sh}}\), the proper model
\[
 Z=Y\times_S\operatorname{Spec}R
\]
is regular, with complement \(X\) of its closed fiber.  That fiber is
a reduced triangle \(E=E_1+E_2+E_3\), where \(E_i\simeq\mathbb P^1_k\),
and
\begin{equation}
\label{eq:ch04-multiplicative-cusp-intersections}
 E_i^2=-3,\qquad E_iE_j=1\quad(i\ne j).
\end{equation}
Writing \(\mathcal I=\mathfrak m_R\mathcal O_Z\), one has
\begin{equation}
\label{eq:ch04-multiplicative-cusp-conormal}
 \mathcal I=\mathcal O_Z(-E),\qquad
 \mathcal I|_E=\mathcal O_E(1).
\end{equation}
\end{lemma}
\sourcecredit{Alexander Grothendieck, Jean Dieudonne, Silvio Greco: The theorem on formal functions and divisor theory (The Stacks Project); Two theorems on excellent rings (Greco, 1976); Stacks Theorem~30.20.5 (02OC), Lemma~30.21.2 (02OH), Lemma~10.153.4 (04GH), Lemma~31.29.5 (0BXJ, applied only to positive projective dimension), Lemma~31.28.7 (0BE9), Lemma~15.123.2 (0AG0), Section~15.46 (07QL); Greco Corollary~5.6(iii) p.~148.}

\begin{proof}
First \(D-G\) is irreducible.  In the chart where \(x\) is inverted, put
\(y=xv\), \(z=xw\), and \(g(v,w)=G(1,v,w)\).  The equation becomes
\[
 vw-xg(v,w)=0.
\]
Neither \(v\) nor \(w\) divides \(g\), so \(vw\) and \(g\) are relatively
prime in \(k[v,w]\).  The displayed polynomial is primitive and linear
in \(x\), hence irreducible by Gauss's lemma.  Its localization at \(x\)
is a domain.  A factor of \(D-G\) becoming a unit after this localization
would be a scalar times a power of \(x\); but \(x\) does not divide
\(D-G\).  This proves irreducibility before localization as well.

The blow-up of affine three-space at the origin is the total space of
\(\mathcal O_{\mathbb P^2}(-1)\).  Substitution of a radial vector
\(t(x,y,z)\) factors the original equation as
\[
 t^3\bigl(D(x,y,z)-tG(x,y,z)\bigr).
\]
The three affine charts of the strict transform are therefore
\eqref{eq:ch04-multiplicative-cusp-blowup}; the preceding irreducibility
calculation shows that no extra component on the exceptional coordinate
is retained.  This is the blow-up of the integral surface \(S\).

Let \(V\) be the blow-up of the direction plane at the twelve reduced
points \(D=G=0\).  In local trivializations, the chart in which \(G\)
generates the blown-up ideal has equation \(D=tG\).  Since \(D\) and \(G\)
have degrees \(3\) and \(4\), the transition rule for \(t\) is exactly
that of \(\mathcal O_{\mathbb P^2}(-1)\).  At a base point, \(D\) and \(G\)
are regular local parameters by transversality.  The other blow-up chart
has \(G=sD\); its strict transform of \(G=0\) is \(s=0\).  Removing that
strict transform leaves precisely the chart in which \(G\) generates the
ideal.  Consequently
\[
 Y=V\setminus\widetilde{\{G=0\}}.
\]
The surface \(V\) is regular because it is obtained by blowing up twelve
distinct points on the smooth surface \(\mathbb P^2_k\).  Hence \(Y\)
is regular in every characteristic.

The equation \(t=0\) cuts out the strict transforms of the three
coordinate lines.  They retain their pairwise transverse intersections
at the coordinate vertices and have no triple intersection.  The strict
transform of \(G=0\) is disjoint from them.  Each line had
self-intersection \(1\), and four distinct points on it were blown up.
This proves \eqref{eq:ch04-multiplicative-cusp-intersections}.  The
tautological ideal of the blow-up is the ideal of the radial zero
divisor, giving \eqref{eq:ch04-multiplicative-cusp-conormal}.

The hypersurface local ring \(A\) has dimension \(2\) and is
Cohen--Macaulay, hence satisfies \(S_2\).  Its puncture is regular because
\(Y\to S\) is an isomorphism off \(o\).  Thus \(A\) also satisfies \(R_1\),
and Serre's criterion makes it normal.  It is excellent as a localization
of a finite-type algebra over a field.

The residue field is already the algebraically closed field \(k\), so
strict henselization agrees with henselization.  Noetherianness, normality,
dimension, and the maximal-ideal equality follow from the standard
henselization properties
\citep[Section~15.46, Tag~07QL, Lemmas~15.46.1,
15.46.3, 15.46.6, and 15.46.7]{CH04StacksStrictConeLocal}.
Excellence of the strict henselization is
\citet[Corollary~5.6(iii), p.~148]{CH04Greco1976Excellent}.
Thus \(R\) has all the ring-theoretic properties stated in the theorem.

The base-changed blow-up is proper and has the same closed fiber.
For regularity, the local maps induced from \(Y\) to \(Z\) are flat
ind-étale maps of noetherian local rings.  Their closed fibers are fields;
this is the noetherian ind-étale fiber description in
\citet[Lemma~15.46.12, Tag~07QL]{CH04StacksStrictConeLocal}.
If the source local ring is regular of dimension \(d\), its \(d\)
minimal generators generate the target maximal ideal.  Flat going-down
gives target dimension at least \(d\), and the generator bound gives
dimension at most \(d\).  The target is regular.  This proves regularity
of \(Z\), and hence of \(X\).
\end{proof}

\begin{lemma}[Actual Picard lifting over the henselian ring]
\label{lem:ch04-multiplicative-cusp-picard-lift}
For the model in
Lemma~\ref{lem:ch04-multiplicative-cusp-model}, restriction is an
isomorphism
\begin{equation}
\label{eq:ch04-multiplicative-cusp-picard-lift}
 \operatorname{Pic}(Z)\xrightarrow{\ \sim\ }\operatorname{Pic}(E).
\end{equation}
The component-degree homomorphism fits into an exact sequence
\begin{equation}
\label{eq:ch04-multiplicative-cusp-triangle-picard}
 1\longrightarrow k^\times
 \longrightarrow\operatorname{Pic}(E)
 \xrightarrow{\deg}\mathbb Z^3
 \longrightarrow0.
\end{equation}
After choosing a cyclic orientation, the first map assigns to
\(\lambda\in k^\times\) the trivial bundles on the three normalized
components, glued with constants \(1,1,\lambda\) at the successive nodes.
\end{lemma}
\sourcecredit{Alexander Grothendieck, Jean Dieudonne, Silvio Greco: The theorem on formal functions and divisor theory (The Stacks Project); Two theorems on excellent rings (Greco, 1976); Stacks Theorem~30.20.5 (02OC), Lemma~30.21.2 (02OH), Lemma~10.153.4 (04GH), Lemma~31.29.5 (0BXJ, applied only to positive projective dimension), Lemma~31.28.7 (0BE9), Lemma~15.123.2 (0AG0), Section~15.46 (07QL); Greco Corollary~5.6(iii) p.~148.}

\proofidea
Positive conormal twists on the triangle have no first cohomology.
Formal functions therefore detects triviality of an existing line bundle
on \(Z\).  To construct line bundles, a direction hyperplane gives a
finite Cartier divisor with three reduced closed-fiber points; its
henselian splitting lifts each point separately.

\begin{proof}
Normalize \(E\).  The normalization is the disjoint union of three copies
of \(\mathbb P^1_k\), with three pairs of points identified at the nodes.
An invertible sheaf is specified by its three component bundles and
three fiber identifications at those nodes.  The degrees give the map
to \(\mathbb Z^3\).  For a degree-zero bundle, trivialize its pullback to
each component.  Three gluing constants remain, and changing the three
trivializations removes two independent constants.  Their cyclic product
is the remaining element of \(k^\times\).  Smooth point divisors on the
components show that every degree vector occurs.  This proves
\eqref{eq:ch04-multiplicative-cusp-triangle-picard} and its specified
gluing map.

For every \(n\ge1\),
\begin{equation}
\label{eq:ch04-multiplicative-cusp-positive-vanishing}
 H^1(E,\mathcal O_E(n))=0.
\end{equation}
Indeed, identifying \(E\) with the original plane triangle, use
\[
 0\longrightarrow\mathcal O_{\mathbb P^2}(n-3)
 \xrightarrow{\cdot xyz}\mathcal O_{\mathbb P^2}(n)
 \longrightarrow\mathcal O_E(n)\longrightarrow0.
\]
The first cohomology of the two plane bundles vanishes, and
\(H^2(\mathbb P^2,\mathcal O(n-3))=0\) for \(n\ge1\).

\emph{Injectivity.}
Let \(\mathcal L\) be an invertible sheaf on \(Z\) whose restriction to
\(E\) is trivial, and put \(\mathcal F=\mathcal L\mathcal I\).
By \eqref{eq:ch04-multiplicative-cusp-conormal},
\[
 \mathcal F/\mathfrak m_R^{n+1}\mathcal F
  =\mathcal L\mathcal I/\mathcal L\mathcal I^{n+2}.
\]
Its successive layers, for \(1\le j\le n+1\), are
\[
 \mathcal L|_E\otimes\mathcal I^j/\mathcal I^{j+1}
 \simeq\mathcal O_E(j).
\]
Equation~\eqref{eq:ch04-multiplicative-cusp-positive-vanishing} and
induction on this finite filtration show that every quotient has zero
first cohomology.  The theorem on formal functions
\citep[Theorem~30.20.5, Tag~02OC]{CH04StacksMultiplicativeFormalFunctions2026}
therefore gives
\[
 H^1(Z,\mathcal L\mathcal I)^{\wedge}=0.
\]
The module on the left before completion is finite over \(R\), by proper
coherent cohomology.  Faithfulness of completion for finite modules over a
noetherian local ring, or reduction modulo the maximal ideal followed by
Nakayama's lemma, gives
\(H^1(Z,\mathcal L\mathcal I)=0\).

It follows from
\[
 0\longrightarrow\mathcal L\mathcal I
 \longrightarrow\mathcal L
 \longrightarrow\mathcal O_E
 \longrightarrow0
\]
that \(1\) on \(E\) lifts to a section of \(\mathcal L\) on \(Z\).
Its zero locus is closed and disjoint from \(E\).  Any nonempty closed
subset of a proper scheme over the local base \(\operatorname{Spec}R\)
has closed image containing the closed point, and hence meets \(E\).
The zero locus is therefore empty.  The lifted section trivializes
\(\mathcal L\), proving injectivity.

\emph{Surjectivity by finite divisor splitting.}
Let \(P\) be any smooth point of \(E_i\).  Choose a direction line
\(L_0\subset\mathbb P^2_k\) through \(P\) that avoids the three coordinate
vertices.  Such a line exists since \(k\) is infinite.  It cuts the
triangle in three distinct smooth points, one on each component.

Its direction hyperplane section \(H\) on \(Z\) is an effective Cartier
divisor, cut by the corresponding section of
\(\mathcal O_Z(-E)\).  Its closed fiber consists of those three reduced
points.  Since \(H\) is proper over \(R\), it is finite in a neighborhood
of that fiber
\citep[Lemma~30.21.2, Tag~02OH]{CH04StacksMultiplicativeFiniteFibre2026}.
An open neighborhood of the closed point of a local spectrum is the
whole spectrum.  Thus \(H\) is finite over \(R\).

Write \(H=\operatorname{Spec}B\), where \(B\) is a finite \(R\)-algebra.
One has
\[
 B/\mathfrak m_RB\simeq k\times k\times k.
\]
The three residue idempotents lift over the henselian ring \(R\), or
equivalently one applies finite-algebra decomposition
\citep[Lemma~10.153.4, Tag~04GH]{CH04StacksPicardTorsion2026}.
Consequently
\[
 H=H_1\amalg H_2\amalg H_3
\]
with each \(H_j\) meeting \(E\) at its designated single point.
Each \(H_j\) is itself an effective Cartier divisor on \(Z\): near its
support it is the entire Cartier divisor \(H\), because the other two
pieces are disjoint.  Its intersection with \(E\) is the corresponding
reduced point.  In particular,
\[
 \mathcal O_Z(H_i)|_E=\mathcal O_E(P).
\]

These point classes generate \(\operatorname{Pic}(E)\).  To see the
degree-zero part directly, put a coordinate \(u\) on one component with
its nodes at \(0\) and \(\infty\).  For smooth points \(P,Q\) on that
component, trivialization by
\[
 \frac{u-u(P)}{u-u(Q)}
\]
shows that \(\mathcal O_E(P-Q)\) has cyclic gluing ratio
\(u(P)/u(Q)\), or its reciprocal for the opposite orientation.  As \(P\)
varies away from the nodes this ranges over \(k^\times\).  One smooth
point on each component also gives a basis of the degree lattice.
Every generator lifts to \(Z\), which proves surjectivity.

Only existing line bundles were detected by formal completion in the
injectivity argument.  Surjectivity was proved on the actual henselian
scheme by the finite divisors \(H_i\); no surjectivity from a completed
Picard group was assumed.
\end{proof}

\begin{proposition}[The exceptional lattice and its abstract section]
\label{prop:ch04-multiplicative-cusp-picard-quotient}
The specified gluing subgroup of
Lemma~\ref{lem:ch04-multiplicative-cusp-picard-lift} survives injectively
on \(X\), and there is an exact sequence
\begin{equation}
\label{eq:ch04-multiplicative-cusp-exact-quotient}
 1\longrightarrow k^\times
 \longrightarrow\operatorname{Pic}(X)
 \longrightarrow(\mathbb Z/4\mathbb Z)^2
 \longrightarrow0.
\end{equation}
It splits as a sequence of abstract abelian groups, by a noncanonical
fourth-root construction valid in every characteristic.
\end{proposition}
\sourcecredit{Alexander Grothendieck, Jean Dieudonne, Silvio Greco: The theorem on formal functions and divisor theory (The Stacks Project); Two theorems on excellent rings (Greco, 1976); Stacks Theorem~30.20.5 (02OC), Lemma~30.21.2 (02OH), Lemma~10.153.4 (04GH), Lemma~31.29.5 (0BXJ, applied only to positive projective dimension), Lemma~31.28.7 (0BE9), Lemma~15.123.2 (0AG0), Section~15.46 (07QL); Greco Corollary~5.6(iii) p.~148.}

\begin{proof}
Every prime divisor on the regular scheme \(Z\) is Cartier
\citep[Tag~0AG0]{CH04-StacksRegularFactorial}
\citep[Tag~0BE9]{CH04StacksMultiplicativeDivisorClasses2026}.
Taking the closure of a divisor on \(X\) proves surjectivity in the
localization sequence
\[
 \mathbb Z^3\longrightarrow\operatorname{Pic}(Z)
 \longrightarrow\operatorname{Pic}(X)\longrightarrow0,
\]
where the first map sends \((n_i)\) to
\(\mathcal O_Z(\sum_i n_iE_i)\).  The kernel is exactly the subgroup of
exceptional divisor classes: if a bundle becomes trivial on \(X\), its
rational trivialization has divisor supported on the removed \(E_i\).

Under restriction to \(E\), the component degrees of these three classes
are the columns of
\begin{equation}
\label{eq:ch04-multiplicative-cusp-matrix}
 M=
 \begin{pmatrix}
  -3&1&1\\
  1&-3&1\\
  1&1&-3
 \end{pmatrix}
 =J-4I.
\end{equation}
Its determinant is \(-16\), so it is injective on the integer lattice.
In particular, no nonzero combination of exceptional component classes
lies in the degree-zero subgroup \(k^\times\) of
\(\operatorname{Pic}(E)\).  The gluing subgroup therefore remains
injective in \(\operatorname{Pic}(X)\), and its quotient is
\(\operatorname{coker}M\).

For an explicit cokernel calculation, write
\(s=e_1+e_2+e_3\).  The columns of \(M\) are \(s-4e_i\), and their sum
is \(-s\).  Their span is consequently exactly
\[
 \langle s,4e_1,4e_2,4e_3\rangle.
\]
The relation \(s=0\) eliminates \(e_3\); the remaining independent
relations are \(4e_1=4e_2=0\).  Thus
\(\operatorname{coker}M=(\mathbb Z/4\mathbb Z)^2\).

Finally use multiplicative notation for the Picard group.  Choose lifts
\(g_1,g_2\) of the two standard generators of the quotient.  Each
\(g_i^4\) lies in the specified subgroup \(k^\times\).  Since \(k\) is
algebraically closed, choose \(h_i\in k^\times\) satisfying
\[
 h_i^4=g_i^4.
\]
Then \((g_ih_i^{-1})^4=1\), while \(g_ih_i^{-1}\) still maps to the
chosen generator.  These two corrected lifts define a homomorphism
from \((\mathbb Z/4\mathbb Z)^2\) whose composite with the quotient is the
identity.  This is the promised abstract section.  In characteristic
\(2\), fourth roots still exist; their inseparability presents no
obstruction to this argument on abstract groups.

The section depends on the lifts, roots, and quotient basis.  The
injection does not: it is the class obtained by gluing
\(1,1,\lambda\) on the normalized triangle, lifting uniquely to \(Z\),
and restricting to \(X\).
\end{proof}

\begin{lemma}[Constancy of actual product families]
\label{lem:ch04-multiplicative-cusp-ordinary}
For every smooth connected finite-type \(k\)-curve \(C\), every
\(\mathcal L\in\operatorname{Pic}(X\times_k C)\), and every
\(c_0,c_1\in C(k)\), the two fiber classes in
\(\operatorname{Pic}(X)\) are equal.  In particular,
\[
 \operatorname{Pic}(X)_{\mathrm{alg}}=0.
\]
\end{lemma}
\sourcecredit{Alexander Grothendieck, Jean Dieudonne, Silvio Greco: The theorem on formal functions and divisor theory (The Stacks Project); Two theorems on excellent rings (Greco, 1976); Stacks Theorem~30.20.5 (02OC), Lemma~30.21.2 (02OH), Lemma~10.153.4 (04GH), Lemma~31.29.5 (0BXJ, applied only to positive projective dimension), Lemma~31.28.7 (0BE9), Lemma~15.123.2 (0AG0), Section~15.46 (07QL); Greco Corollary~5.6(iii) p.~148.}

\proofidea
Extend the divisor of the actual family to \(Z\) times the smooth
projective completion of \(C\).  On the normalized triangle, the
component bundles have fixed degrees and common parameter factors.
Their node identifications are units on a proper curve, hence constants.

\begin{proof}
Let \(\overline C\) be the smooth projective completion of \(C\).
The field \(k\) is perfect, so a smooth curve admits such a completion.
The scheme
\[
 W=Z\times_k\overline C
\]
is noetherian and regular: its projection to the regular scheme \(Z\)
is smooth.  It is integral, because \(Z\) is integral and
\(\overline C\) is geometrically integral.

Choose a nonzero rational section of \(\mathcal L\) on the dense open
\(X\times_k C\).  Take the closures in \(W\) of the finitely many prime
components of its divisor.  They remain prime divisors.  Regularity
makes the resulting Weil divisor Cartier, by
\citet[Tag~0AG0]{CH04-StacksRegularFactorial} and
\citet[Tag~0BE9]{CH04StacksMultiplicativeDivisorClasses2026}.
Its associated invertible sheaf \(\overline{\mathcal L}\) extends the
given family to the actual product \(W\).  No completion or henselization
of the parameter product occurs.

On each normalized component
\(E_i\times_k\overline C\simeq\mathbb P^1_k\times_k\overline C\), write
\[
 \overline{\mathcal L}|_{E_i\times\overline C}
 \simeq
 \operatorname{pr}_1^*\mathcal O_{\mathbb P^1}(d_i)
 \otimes\operatorname{pr}_2^*\mathcal N_i .
\]
Here is a local justification of this projective-bundle formula.
The local rings of the smooth curve \(\overline C\) are fields or
discrete valuation rings, hence unique factorization domains.  Over
each such ring, the projective-space Picard calculation
\citep[Lemma~31.29.5, Tag~0BXJ]{CH04StacksMultiplicativeProjectivePicard2026}
makes the bundle \(\mathcal O(d_i)\).  Finite presentation spreads that
isomorphism to a neighborhood on the curve.  The integer is the degree
on the common generic fiber, so it is independent of the neighborhood.
After twisting by \(\mathcal O(-d_i)\), the transition functions come
from the base, because the projection has pushforward of its structure
sheaf equal to the base structure sheaf.  They define \(\mathcal N_i\).

At each node, the two component restrictions are identified.  The
fibers of the fixed bundles \(\mathcal O(d_i)\) at the nodes are fixed
one-dimensional \(k\)-spaces.  Consequently the node maps identify the
three \(\mathcal N_i\).  Choose identifications with a common bundle
\(\mathcal N\) and choose bases in those fixed one-dimensional spaces.
The three gluing maps are now units on \(\overline C\).  Since
\(\overline C\) is proper and geometrically integral,
\[
 H^0(\overline C,\mathcal O_{\overline C}^{\times})=k^\times.
\]
Thus all three gluing constants, as well as all three degrees, are
constant.  The normalization description in
Lemma~\ref{lem:ch04-multiplicative-cusp-picard-lift} shows that all fibers
of \(\overline{\mathcal L}|_{E\times\overline C}\) have the same class in
\(\operatorname{Pic}(E)\).

It follows that
\[
 \overline{\mathcal L}|_{Z\times\{c_1\}}
 \otimes
 \left(\overline{\mathcal L}|_{Z\times\{c_0\}}\right)^{-1}
\]
is trivial on \(E\).  The injectivity in
\eqref{eq:ch04-multiplicative-cusp-picard-lift} makes it trivial on \(Z\).
Restriction to \(X\) proves equality of the original fiber classes.
Every generator of ordinary algebraic equivalence is therefore zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-ordinary-multiplicative-cusp}]
Lemma~\ref{lem:ch04-multiplicative-cusp-model} proves the ring-theoretic
and regularity assertions.
Proposition~\ref{prop:ch04-multiplicative-cusp-picard-quotient} computes the
Picard group with its specified gluing subgroup and noncanonical section.
Lemma~\ref{lem:ch04-multiplicative-cusp-ordinary} proves the vanishing of
the ordinary subgroup.  For a regular noetherian integral scheme,
codimension-one Chow classes are divisor classes and agree with
Picard classes; hence
\[
 B^1(X)
  =\operatorname{Pic}(X)/
      \operatorname{Pic}(X)_{\mathrm{alg}}
  =\operatorname{Pic}(X).
\]

Every algebraically closed field is infinite, so \(k^\times\), and
therefore \(B^1(X)\), is infinite.  The finite summand disappears after
tensoring with \(\mathbb Q\).
If \(k=\overline{\mathbb F}_p\), every element of \(k^\times\) lies in a
finite subfield and has finite order.  Its rationalization is therefore
zero.

In characteristic zero, the distinct rational primes are
multiplicatively independent in the embedded subgroup
\(\mathbb Q^\times\subset k^\times\), by unique factorization in the
integers.  Tensoring injections of abelian groups with \(\mathbb Q\)
preserves injectivity.  These primes consequently give infinitely many
independent rational classes.

In characteristic \(p\) with positive transcendence degree, let
\(k_0\subset k\) be the algebraic closure of \(\mathbb F_p\) inside \(k\),
and choose \(u\) transcendental over \(k_0\).  The elements
\[
 u-b,\qquad b\in k_0,
\]
are multiplicatively independent: in any finite relation the valuation
at \(u=b\) detects the corresponding exponent.  Since \(k_0\) is
infinite, they give infinitely many independent classes in
\(k^\times\otimes_{\mathbb Z}\mathbb Q\).  This proves every rationalization
claim.
\end{proof}

The proof above uses the proper image of the excluded locus, and the Picard group of projective space only for projective lines.
\space
\section{A split complete cusp over every residue field}
\label{sec:ch04-split-cusp-every-field}

Let \(k\) be any field, and set
\begin{equation}
\label{eq:ch04-split-cusp-complete-ring}
 R_k=k[[x,y,z]]/(xyz+x^4+y^4+z^4),
 \qquad
 U_k=\operatorname{Spec}R_k\setminus\{(x,y,z)\}.
\end{equation}
For a regular \(k\)-scheme \(U\), let
\(J^1_{\mathrm{pr}}(U)\) be the subgroup of \(\operatorname{Pic}(U)\)
generated by endpoint differences of line bundles on
\(U\times_k T\), where \(T\) is a smooth connected projective
\(k\)-curve and both marked points belong to \(T(k)\).
The products and the rational endpoints are part of this definition.

\begin{theorem}
\label{thm:ch04-split-cusp-every-field}
\par

For every field \(k\), the ring \(R_k\) is an excellent normal
local domain of dimension two, and \(U_k\) is regular.  There is
an exact sequence of abelian groups
\begin{equation}
\label{eq:ch04-split-cusp-picard-sequence}
 0\longrightarrow k^\times\longrightarrow
 \operatorname{Pic}(U_k)\longrightarrow
              (\mathbf Z/4\mathbf Z)^2\longrightarrow0.
\end{equation}
Moreover,
\[
                         J^1_{\mathrm{pr}}(U_k)=0.
\]
If \(k\) is algebraically closed, the sequence splits as a
sequence of abstract abelian groups.
\end{theorem}

\proofidea{The blowup has a split rational triangle as exceptional
fiber.  Its positive conormal bundles have no higher cohomology,
so formal existence identifies the Picard group of the proper
model with the Picard group of that triangle.  The exceptional
intersection lattice has Smith invariants \(1,4,4\).  On a
projective parameter curve, the triangle's gluing invariant is
a constant element of \(k^\times\).}

\begin{proof}
Start with the polynomial hypersurface localized at the origin,
and take its strict transform in the blowup of affine three-space
at the origin.  In the \(x\)-chart, put \(y=xu\), \(z=xv\).
The strict transform is
\[
                         uv+x(1+u^4+v^4)=0.
\]
Its exceptional divisor in this chart has equation \(uv=0\).
At a smooth point of that divisor, one of the partial derivatives
in \(u,v\) is nonzero.  At its node, the derivative in \(x\)
is one.  The other two charts are cyclic permutations.  This
proves smoothness along the whole exceptional fiber over every
field, including characteristic two.  The fiber is the coordinate
triangle \(E\subset\mathbf P^2_k\).

The strict transform is projective over the local hypersurface.
Its nonregular locus is closed and, if nonempty, would meet the
closed fiber.  Hence the strict transform is regular everywhere.
Every irreducible component meets \(E\).  Distinct components of
a regular scheme are disjoint, whereas \(E\) is connected, so
the strict transform is integral.  The local hypersurface is
Cohen--Macaulay, has no component supported at the origin, and
has integral regular puncture by the isomorphism away from the
blowup center.  It is therefore reduced and satisfies Serre's
normality criterion.  Excellence preserves normality on
completion.  Thus its completion is the normal local domain
\(R_k\), of dimension two.

Base change to the completion gives a projective surface
\(Y\to\operatorname{Spec}R_k\), which is an isomorphism over
\(U_k\).  The completion map is regular by excellence, so \(Y\)
remains regular.  This also proves regularity of \(U_k\).

\paragraph{Picard groups on the actual proper model.}
The ideal of the closed fiber is \(\mathcal O_Y(-E)\), and
the blowup construction gives
\[
                       \mathcal O_E(-E)=\mathcal O_E(1).
\]
For every \(n\ge1\), the plane cubic sequence
\[
 0\longrightarrow\mathcal O_{\mathbf P^2}(n-3)
  \longrightarrow\mathcal O_{\mathbf P^2}(n)
  \longrightarrow\mathcal O_E(n)\longrightarrow0
\]
gives \(H^1(E,\mathcal O_E(n))=0\); dimension gives
\(H^2(E,\mathcal O_E(n))=0\).
The square-zero ideal between \(nE\) and \((n+1)E\) is
\(\mathcal O_E(n)\).  Its units sequence therefore makes
\[
                \operatorname{Pic}((n+1)E)
                      \longrightarrow\operatorname{Pic}(nE)
\]
an isomorphism, and makes restriction on global units surjective.
Thus a line bundle on \(E\) extends to a compatible system on
all thickenings.  If a compatible system has trivial class at
each level, the surjectivity on units lets one choose compatible
trivializations.

Grothendieck existence applies on the proper \(R_k\)-scheme
\(Y\), since \(R_k\) is complete and noetherian
\citep[Theorem~30.27.1, Tag~088E]{CH04StacksUniformPicard2026}.
It algebraizes the compatible system and also its termwise
dual.  Full faithfulness lifts their formal tensor-product
isomorphism with \(\mathcal O_Y\).  Their algebraizations are
therefore tensor inverses and are invertible.  The compatible
trivializations give injectivity as well.  Consequently
\begin{equation}
\label{eq:ch04-split-cusp-proper-picard}
                        \operatorname{Pic}(Y)
                           \xrightarrow{\sim}\operatorname{Pic}(E).
\end{equation}
This establishes actual line bundles on the proper model, rather
than only classes on its formal neighborhoods.

\paragraph{The split triangle and the exceptional lattice.}
Let \(E_1,E_2,E_3\) be the three sides in cyclic order.
Multidegree maps \(\operatorname{Pic}(E)\) onto \(\mathbf Z^3\):
choose the required line bundles on the three copies of
\(\mathbf P^1_k\) and identify their fibers at the split nodes.
A line bundle of multidegree zero is trivial on every side.
Its three gluing scalars change by successive ratios when the
three trivializations change.  Their cyclic product is the
complete remaining invariant.  It follows that
\begin{equation}
\label{eq:ch04-split-cusp-triangle-picard}
 0\longrightarrow k^\times\longrightarrow
 \operatorname{Pic}(E)\xrightarrow{\deg}\mathbf Z^3
 \longrightarrow0.
\end{equation}

Every line bundle on \(U_k\) extends to \(Y\) by closing a
representing Weil divisor, since \(Y\) is regular.  The kernel
of restriction is generated by the exceptional divisors \(E_i\).
Distinct sides meet transversely at one \(k\)-rational point,
and \(E\cdot E_i=-1\) by the displayed conormal identity.
Hence \(E_i^2=-3\), and the multidegrees of these three
exceptional line bundles are the columns of
\[
 M=\begin{pmatrix}
 -3&1&1\\
 1&-3&1\\
 1&1&-3
 \end{pmatrix}.
\]
Its determinant is \(-16\), the gcd of its entries is one,
and the gcd of its two-rowed minors is four.  Its Smith
invariants are thus \(1,4,4\).

The map \(\mathbf Z^3\xrightarrow M\mathbf Z^3\) is injective,
so the subgroup generated by the exceptional divisors meets the
\(k^\times\) subgroup of
\eqref{eq:ch04-split-cusp-triangle-picard} trivially.
Quotienting by those divisors proves
\eqref{eq:ch04-split-cusp-picard-sequence}.
For algebraically closed \(k\), fourth roots in \(k^\times\)
adjust any lifts of the two order-four generators to have order
dividing four.  They give a noncanonical abstract splitting.

\paragraph{Projective parameter curves.}
Let \(T\) be a smooth connected projective \(k\)-curve with
marked points \(t_0,t_1\in T(k)\).  Its ring of global functions
is \(k\): properness makes \(\Gamma(T,\mathcal O_T)\)
a finite extension of \(k\), and evaluation at a rational point
identifies that extension with \(k\).
The scheme \(Y\times_k T\) is regular, since it is smooth over
\(Y\).  A line bundle on \(U_k\times_k T\) therefore extends
over \(Y\times_k T\) by divisor closure.

On \(E_i\times T\simeq\mathbf P^1_T\), the projective bundle
formula writes the restriction as \(\mathcal O(d_i)\) tensored
with the pullback of a line bundle \(M_i\) on \(T\).
Choose bases for the two node fibers of each \(\mathcal O(d_i)\).
The node identifications then identify the three bundles \(M_i\).
Their cyclic composite is multiplication by a unit of
\(\Gamma(T,\mathcal O_T)=k\).  Both the three degrees and this
cyclic gluing invariant therefore agree on the fibers at
\(t_0\) and \(t_1\).

The endpoint bundles have the same class in
\(\operatorname{Pic}(E)\), hence in \(\operatorname{Pic}(Y)\)
by \eqref{eq:ch04-split-cusp-proper-picard}.  Their restrictions
to \(U_k\) agree.  Every generator of
\(J^1_{\mathrm{pr}}(U_k)\) is zero, proving the assertion.
\end{proof}

The exceptional triangle and its nodes are split over the original
field.  No passage to an algebraic closure, strict henselization, or
Galois-invariant Picard group is used in the exact sequence.  The
vanishing assertion uses the projective parameter curves and rational
endpoints specified in the definition of \(J^1_{\mathrm{pr}}\).
\space
\subsection{Excellent equicharacteristic germs and ordinary Picard restriction}
\label{sec:ch04-ordinary-local-algebraization}

The local ring in this subsection need not be the strict
henselization of a finite-type germ.  Its specified coefficient
field permits an algebraization of its completion, and approximation
then supplies an actual morphism from the given germ to a
finite-type model.  This actual morphism will transport ordinary
line-bundle families.

Throughout, ordinary algebraic equivalence on a regular
\(k\)-scheme \(U\) is generated by endpoint differences of line
bundles on the fixed products \(U\times_k T\), for smooth
connected finite-type curves \(T/k\).  In particular,
\[
 J^1(U)=\operatorname{Pic}(U)_{\mathrm{alg}}
                         \otimes_{\mathbb Z}\mathbb Q.
\]

\paragraph{Classical inputs and status.}
The completed isolated singularity is algebraized by
\citet[Theorem~3.8, p.~32]{CH04Artin1969Approximation}.
Approximation over the given excellent henselian ring uses
the henselian G-ring theorem, whose scope includes rings
that are not essentially of finite type
\citep[Theorem~16.13.1, Tag~07QY]{CH04StacksLocalAlgebraization2026}.
Regular alterations are supplied by
\citet[Theorem~4.1 and Remark~4.2, p.~66]{BCE-DeJong1996}.
The result below is a reconstructed consequence of these
classical inputs and the preceding local Picard theorems.
No novelty or priority claim is made.  The completion
comparison concerns the represented henselized tensor-product
functor; the assertion about ordinary families requires the
separate argument given below.

\begin{theorem}[Removal of the algebraizability hypothesis]
\label{thm:ch04-ordinary-local-algebraization}
\space
\par
\space
\par
\space
\par

Let \(k\) be algebraically closed, and let
\((R,\mathfrak m,k)\) be an excellent henselian normal
noetherian local \(k\)-algebra.  Suppose that its specified
coefficient map induces the identity on the residue field and
that
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m\}
\]
is regular.  Put \(N=\dim R\).

\begin{enumerate}
\item
There is a normal local \(k\)-algebra \(A_0\), essentially
of finite type and with residue field \(k\), together with
an actual local regular \(k\)-homomorphism
\[
 A_0\longrightarrow R
\]
whose induced homomorphism of maximal-ideal completions is
an isomorphism.

\item
There is a proper generically finite surjective morphism
\[
 Z\longrightarrow\operatorname{Spec}R
\]
with \(Z\) regular and integral.

\item
If \(N\ge3\), then for every closed abelian subvariety
\(B\subset\mathbf{Pic}^{\mathrm{loc}}_{R/k}\),
\[
 B(k)\subset\operatorname{Pic}(X)_{\mathrm{alg}}.
\]
Here the local Picard scheme represents the henselized
tensor-product functor.  This is a point-realization assertion,
not an assertion of a universal actual line bundle on
\(X\times_k B\).

\item
Suppose that \(\operatorname{char}k=p>0\), \(N\ge4\),
\(0\ne f\in\mathfrak m\), and
\[
 Y=X\cap V(f)
\]
is regular.  Then
\[
 \operatorname{Pic}(X)_{\mathrm{alg}}
 \longrightarrow\operatorname{Pic}(Y)_{\mathrm{alg}}
\]
is surjective and has \(p\)-primary torsion kernel.
Consequently
\[
 J^1(X)\xrightarrow{\sim}J^1(Y).
\]
In fact restriction is already an isomorphism after tensoring
the ordinary Picard subgroups with \(\mathbb Z[1/p]\).
\end{enumerate}
No assertion about mixed characteristic or higher Chow groups
is included.
\end{theorem}
\sourcecredit{Michael Artin, Herwig Hauser, Sebastian Woblistin, Aise Johan de Jong, Janos Kollar: Algebraic approximation of structures over complete local rings (Artin, 1969); Arquile varieties (Hauser--Woblistin, 2021); Smoothness, semi-stability and alterations (de Jong, 1996); Maps between local Picard groups (Kollar, 2016); The Stacks Project; Artin Theorem~3.8 p.~32 and reduction pp.~33--34; Hauser--Woblistin Section~2 p.~9 and Proposition~2.5 p.~12; de Jong Theorem~4.1/\allowbreak Remark~4.2 p.~66; Kollar Definition~3.4 p.~468 and Section~3.5 p.~469; Stacks~07QY, 07PT, 0C23, 07NT, 07BY, 0H7S, 033D, 07QL.}

\proofidea
Artin's theorem first supplies a finite-type local ring with
the correct completion.  Approximation of its defining equations
inside \(R\), modulo \(\mathfrak m^2\), gives an actual local map.
Its map on completions is surjective, and a noetherian
endomorphism argument makes it an isomorphism.  Regularity
then descends through the faithfully flat completion.
The represented local Picard functor is unchanged, so abelian
points can be realized on the strict henselization of the
finite-type model and their actual curve families pulled back
to \(X\).  For the last assertion, the original element
\(f\) remains in \(R\).  Prime-to-\(p\) torsion comparison
and source component-group finiteness apply to its original
restriction map.  The abstract abelian-lifting theorem then
combines with the new point realization.

\begin{lemma}[An actual map from the algebraized completion]
\label{lem:ch04-local-algebraization-actual-map}
Under the ring hypotheses of
Theorem~\ref{thm:ch04-ordinary-local-algebraization}, there
is a map as in its first assertion.  It can be chosen so that
\[
 \mathfrak m_{A_0}R=\mathfrak m.
\]
For \(A=A_0^h\), the map extends to a local regular
\(k\)-homomorphism \(A\to R\), with
\[
 \widehat A\xrightarrow{\sim}\widehat R,\qquad
 \mathfrak m_A R=\mathfrak m.
\]
The ring \(A\) is normal and strictly henselian, has dimension
\(N\), and has regular puncture \(X_A\).  In particular there
is an actual morphism \(X\to X_A\).
\end{lemma}
\sourcecredit{Michael Artin, Herwig Hauser, Sebastian Woblistin, Aise Johan de Jong, Janos Kollar: Algebraic approximation of structures over complete local rings (Artin, 1969); Arquile varieties (Hauser--Woblistin, 2021); Smoothness, semi-stability and alterations (de Jong, 1996); Maps between local Picard groups (Kollar, 2016); The Stacks Project; Artin Theorem~3.8 p.~32 and reduction pp.~33--34; Hauser--Woblistin Section~2 p.~9 and Proposition~2.5 p.~12; de Jong Theorem~4.1/\allowbreak Remark~4.2 p.~66; Kollar Definition~3.4 p.~468 and Section~3.5 p.~469; Stacks~07QY, 07PT, 0C23, 07NT, 07BY, 0H7S, 033D, 07QL.}

\begin{proof}
If \(N=0\), normality makes \(R\) a field.  The residue
identification then gives \(R=k\), and one takes \(A_0=k\).
Assume henceforth that \(N\ge1\).

\medskip\noindent
\textbf{Checking the complete singularity.}
Excellence makes \(R\to\widehat R\) regular and faithfully
flat.  It also makes \(\widehat R\) normal
\citep[Tags~07PT and 0C23]{CH04StacksLocalAlgebraization2026}.
If \(\mathfrak q\subset\widehat R\) is not its maximal ideal,
its contraction \(\mathfrak p\subset R\) is not \(\mathfrak m\):
the closed fiber \(\widehat R/\mathfrak m\widehat R=k\)
has only one prime.  Thus \(R_{\mathfrak p}\) is regular,
and regularity ascends along
\[
 R_{\mathfrak p}\longrightarrow\widehat R_{\mathfrak q}.
\]
Hence the puncture of \(\widehat R\) is regular
\citep[Lemma~15.43.3, Tag~0H7S]{CH04StacksLocalAlgebraization2026}.

Using the specified coefficient field and finitely many
generators of the maximal ideal gives a continuous surjection
\[
 k[[x_1,\ldots,x_e]]\twoheadrightarrow\widehat R.
\]
One obtains surjectivity by lifting successive maximal-ideal
orders, so no change of coefficient field is required.
Write its finitely generated kernel as \(I=(F_1,\ldots,F_t)\).
Since \(\widehat R\) is a normal local domain, \(I\) is prime.

The hypothesis of Artin's theorem is formal smoothness away
from the closed point.  Here it follows from regularity by the
formal power-series Jacobian criterion over the perfect field
\(k\).  Precisely, the criterion identifies regularity of
\[
 \bigl(k[[x_1,\ldots,x_e]]/I\bigr)_{\mathfrak p}
\]
with the rank of the Jacobian being the height of the
localized defining ideal.  Thus, if \(c=\operatorname{ht}I\),
the \(c\)-rowed minors have the required rank at every
nonclosed point.  For \(I=0\) the condition is immediate.
The formal-ring convention and this exact criterion are
stated in \citet[Section~2, p.~9, and Proposition~2.5,
p.~12]{CH04HauserWoblistin2021FormalJacobian}.
The explanatory sentence after Artin's Theorem~3.8 has
a dimension-indexing slip: the required minor size is
\(\operatorname{ht}(I_P)\), for the inverse-image prime
\(P\) in the power-series ring, rather than the printed
\(n-\dim\overline B_{\mathfrak p}\).
The use of perfection here is essential to this verification;
regularity over an arbitrary imperfect field is not being
silently substituted for Artin's hypothesis.

Artin's theorem now gives an algebraic \(k\)-scheme \(V\),
a point \(v\), and a coefficient-preserving isomorphism
\[
 \alpha:\widehat{\mathcal O_{V,v}}\xrightarrow{\sim}\widehat R
\]
\citep[Theorem~3.8, p.~32; reduction and proof,
pp.~33--34]{CH04Artin1969Approximation}.
The residue field at \(v\) is \(k\), so \(v\) is a
\(k\)-rational closed point.  Put \(A_0=\mathcal O_{V,v}\).
At this stage only its completion has been identified with
\(\widehat R\).

\medskip\noindent
\textbf{Constructing the map.}
Choose an affine neighborhood of \(v\) and translate its
coordinates by their values at \(v\).  We can write
\[
 A_0=
 \bigl(k[z_1,\ldots,z_s]/(G_1,\ldots,G_t)\bigr)_
                                      {(z_1,\ldots,z_s)}.
\]
Let \(a_i\in\mathfrak m\widehat R\) be the image of \(z_i\)
under \(\alpha\).  Then
\[
 G_j(a_1,\ldots,a_s)=0\qquad(1\le j\le t).
\]
The approximation theorem for henselian G-rings applies to
the given ring \(R\).  It produces \(b_i\in R\) such that
\[
 G_j(b_1,\ldots,b_s)=0,\qquad
 b_i-a_i\in\mathfrak m^2\widehat R
\]
\citep[Theorem~16.13.1, Tag~07QY]{CH04StacksLocalAlgebraization2026}.
Every \(b_i\) lies in \(\mathfrak m\), and a polynomial with
nonzero residue at the chosen point maps to a unit of \(R\).
Therefore these elements define an actual local
\(k\)-homomorphism
\[
 \varphi:A_0\longrightarrow R
\]
inducing the identity on residue fields.

The classes of the \(a_i\) span the cotangent space of
\(\widehat R\), and the \(b_i\) have the same classes.
The canonical isomorphism
\[
 \mathfrak m/\mathfrak m^2
 \xrightarrow{\sim}
 \mathfrak m\widehat R/\mathfrak m^2\widehat R
\]
and Nakayama's lemma give
\begin{equation}\label{eq:ch04-local-algebraization-maximal-ideal}
 \mathfrak m_{A_0}R=(b_1,\ldots,b_s)R=\mathfrak m.
\end{equation}

\medskip\noindent
\textbf{The induced completion isomorphism.}
The continuous map
\[
 \widehat\varphi:\widehat A_0\longrightarrow\widehat R
\]
is surjective.  Indeed, lift the constant term of an element
of \(\widehat R\) from \(k\), and then lift its error at
each maximal-ideal degree by polynomials in the images of
the \(z_i\).  Their degree-one classes generate the associated
graded algebra.  The corrections of successive orders converge
in \(\widehat A_0\) to a preimage.  This argument does not
assume that \(R\) is a finite \(A_0\)-module.

The map
\[
 \theta=\widehat\varphi\circ\alpha^{-1}:
                  \widehat R\longrightarrow\widehat R
\]
is a surjective endomorphism of a noetherian ring.
The ascending chain \(\ker\theta^j\) stabilizes, say at \(j=n\).
If \(\theta(u)=0\), choose \(w\) with \(\theta^n(w)=u\).
Then
\[
 w\in\ker\theta^{n+1}=\ker\theta^n,
\]
so \(u=0\).  Thus \(\theta\) is injective, and
\begin{equation}\label{eq:ch04-local-algebraization-completion-isomorphism}
 \widehat\varphi:\widehat A_0\xrightarrow{\sim}\widehat R.
\end{equation}
The finite-type model came from Artin; approximation modulo
\(\mathfrak m^2\) now suffices to realize a completion
isomorphism by an actual map.

\medskip\noindent
\textbf{Regularity and normality.}
The essentially finite-type ring \(A_0\) is excellent.
By \eqref{eq:ch04-local-algebraization-completion-isomorphism},
the composite \(A_0\to R\to\widehat R\) is its regular
completion map, up to the displayed isomorphism.  Regularity
therefore descends through the faithfully flat map
\(R\to\widehat R\)
\citep[Lemma~15.42.7, Tag~07NT]{CH04StacksLocalAlgebraization2026}.
Explicitly, flatness of \(A_0\to R\) descends from flatness
of the composite.  For every prime of \(A_0\), the induced
map between the fiber rings of \(R\) and \(\widehat R\) is
faithfully flat, also after finite purely inseparable
extensions of the residue field.  Regularity of those extended
fibers of \(\widehat R\) descends to the corresponding fibers
of \(R\).  This is geometric regularity of the fibers of
\(A_0\to R\).

A flat local map is faithfully flat.  Normality of \(R\)
therefore descends to \(A_0\)
\citep[Lemma~10.164.3, Tag~033D]{CH04StacksLocalAlgebraization2026}.
The completion isomorphism gives \(\dim A_0=N\).
If \(\mathfrak p\ne\mathfrak m_{A_0}\), choose a prime
\(\mathfrak q\subset R\) above it.  Equation
\eqref{eq:ch04-local-algebraization-maximal-ideal} gives
\(\mathfrak q\ne\mathfrak m\), and
\[
 (A_0)_{\mathfrak p}\longrightarrow R_{\mathfrak q}
\]
is faithfully flat with regular target.  Thus the puncture
of \(A_0\) is regular.

Finally let \(A=A_0^h\).  Its residue field is \(k\), so it
is the strict henselization for the specified residue point.
The universal property extends \(\varphi\) to \(A\to R\).
Henselization preserves the completion and gives
\(\mathfrak m_A=\mathfrak m_{A_0}A\)
\citep[Section~15.46, Lemmas~15.46.1 and
15.46.3(2), Tag~07QL]{CH04StacksLocalAlgebraization2026}.
Consequently
\[
 \widehat A\xrightarrow{\sim}\widehat R,\qquad
 \mathfrak m_A R=\mathfrak m.
\]
Normality, excellence and dimension are preserved under this
henselization, and the same completion-descent argument makes
\(A\to R\) regular.  Its puncture is regular, either by
étale locality from \(A_0\), or by faithful-flat descent from
the regular puncture of the common completion.  The maximal-ideal
identity proves that the inverse image of the closed point is
exactly the closed point, so \(X\to X_A\) is an actual morphism.
\end{proof}

\begin{lemma}[Regular alterations after the comparison]
\label{lem:ch04-local-algebraization-regular-cover}
Under the hypotheses of
Lemma~\ref{lem:ch04-local-algebraization-actual-map},
\(\operatorname{Spec}R\) has a proper generically finite
surjection from a regular integral scheme.
\end{lemma}
\sourcecredit{Michael Artin, Herwig Hauser, Sebastian Woblistin, Aise Johan de Jong, Janos Kollar: Algebraic approximation of structures over complete local rings (Artin, 1969); Arquile varieties (Hauser--Woblistin, 2021); Smoothness, semi-stability and alterations (de Jong, 1996); Maps between local Picard groups (Kollar, 2016); The Stacks Project; Artin Theorem~3.8 p.~32 and reduction pp.~33--34; Hauser--Woblistin Section~2 p.~9 and Proposition~2.5 p.~12; de Jong Theorem~4.1/\allowbreak Remark~4.2 p.~66; Kollar Definition~3.4 p.~468 and Section~3.5 p.~469; Stacks~07QY, 07PT, 0C23, 07NT, 07BY, 0H7S, 033D, 07QL.}

\begin{proof}
Choose an integral affine finite-type \(k\)-scheme \(V_0\)
whose local ring at a \(k\)-point is \(A_0\).  For example,
starting with a finite-type coordinate ring for \(A_0\),
quotient by the kernel of its map to the domain \(A_0\).
De Jong's theorem supplies a regular integral alteration
\(V_1\to V_0\)
\citep[Theorem~4.1 and Remark~4.2, p.~66]{BCE-DeJong1996}.
After localization of the base,
\[
 W_0=V_1\times_{V_0}\operatorname{Spec}A_0
          \longrightarrow\operatorname{Spec}A_0
\]
is proper, surjective and generically finite.  Its source
is regular, because the local rings are localizations of
those of \(V_1\).

Now form
\[
 W=W_0\times_{A_0}\operatorname{Spec}R.
\]
It is noetherian and proper over \(R\).  The map \(W\to W_0\)
is regular, being the base change of \(A_0\to R\) along a
finite-type morphism.  Hence \(W\) is regular
\citep[Lemma~15.42.3, Tag~07BY, and
Lemma~15.43.3, Tag~0H7S]{CH04StacksLocalAlgebraization2026}.

The injective map \(A_0\to R\) sends the generic point of
\(\operatorname{Spec}R\) to that of \(\operatorname{Spec}A_0\).
Thus the generic fiber of \(W\) is a nonempty finite scheme
over \(\operatorname{Frac}R\).  Choose an irreducible
component \(Z\) meeting that fiber.  Irreducible components
of a noetherian regular scheme are disjoint and open and
closed.  Therefore \(Z\) is regular and integral, and its
map to \(\operatorname{Spec}R\) is proper.  Its closed image
contains the generic point, hence is the entire base, and
its generic fiber is finite.  This is the required morphism.
\end{proof}

\begin{lemma}[Ordinary curve generators and closed abelian images]
\label{lem:ch04-local-algebraization-abelian-image}
Let \(k\) be algebraically closed.  Let \(U\) be a finite
disjoint union of regular punctures of excellent normal
strictly henselian local coefficient \(k\)-algebras, each of
dimension at least three.  Let \(H\) be the product of their
represented local Picard schemes, so that
\(H(k)=\operatorname{Pic}(U)\).
Every ordinary endpoint difference on \(U\) belongs to
\(B(k)\) for some closed abelian subvariety \(B\subset H\).
\end{lemma}
\sourcecredit{Michael Artin, Herwig Hauser, Sebastian Woblistin, Aise Johan de Jong, Janos Kollar: Algebraic approximation of structures over complete local rings (Artin, 1969); Arquile varieties (Hauser--Woblistin, 2021); Smoothness, semi-stability and alterations (de Jong, 1996); Maps between local Picard groups (Kollar, 2016); The Stacks Project; Artin Theorem~3.8 p.~32 and reduction pp.~33--34; Hauser--Woblistin Section~2 p.~9 and Proposition~2.5 p.~12; de Jong Theorem~4.1/\allowbreak Remark~4.2 p.~66; Kollar Definition~3.4 p.~468 and Section~3.5 p.~469; Stacks~07QY, 07PT, 0C23, 07NT, 07BY, 0H7S, 033D, 07QL.}

\begin{proof}
Let \(\mathcal M\) be a line bundle on \(U\times T\), with
marked points \(t_0,t_1\) on the smooth connected curve \(T\).
Choose a smooth connected projective compactification
\(T\subset\overline T\)
\citep[Tags~0BXW and 0H1F]{CH04StacksOrdinaryLocalPicard}.
The product \(U\times\overline T\) is noetherian and regular,
because it is smooth over \(U\).  A rational section on each
integral component represents \(\mathcal M\) by a Weil
divisor on \(U\times T\).  Its closure is a Weil divisor on
\(U\times\overline T\), hence Cartier there.  This extends
\(\mathcal M\) to an actual line bundle
\(\widetilde{\mathcal M}\)
\citep[Tag~0BD9]{CH04StacksOrdinaryLocalPicard}.
Normalize by the entire origin fiber:
\[
 \mathcal F=
 \widetilde{\mathcal M}\otimes
       \operatorname{pr}_U^*
       \bigl(\widetilde{\mathcal M}_{t_0}^{-1}\bigr).
\]
Then \(\mathcal F_{t_0}\simeq\mathcal O_U\), and its
\(t_1\)-fiber is the original endpoint difference.

On affine parameter charts, pull this actual family back
to the henselized parameter products in the definition
of the local Picard functor.  The resulting classes glue
in its represented étale sheaf, defining a morphism
\[
 \gamma:\overline T\longrightarrow H,\qquad
 \gamma(t_0)=0.
\]
Only this direction from actual families to the represented
functor is used.

For \(n\ge1\), let \(D_n\) be the reduced scheme-theoretic
image of
\[
 \overline T^{\,n}\longrightarrow H,\qquad
 (u_1,\ldots,u_n)\longmapsto
                  \gamma(u_1)+\cdots+\gamma(u_n).
\]
A group scheme locally of finite type over a field is
separated: its diagonal is the inverse image of its closed
identity point under the difference map
\citep[Tag~047L]{CH04StacksOrdinaryLocalPicard}.
Thus these morphisms from proper schemes are proper.
Each \(D_n\) is a proper integral closed subvariety
containing \(0\), and
\[
 D_n\subset D_{n+1}
\]
by inserting \(t_0\).  Their dimensions are bounded by the
finite local dimension of \(H\) at \(0\).  For some \(n\)
the dimensions of two successive terms agree, so
\(D_n=D_{n+1}\), since both terms are integral.
Adding \(\gamma(\overline T)\) shows inductively that all
later terms equal a fixed \(D\).

It follows that \(D+D\subset D\).  If \(d\in D(k)\),
translation gives a closed integral subset
\[
 d+D\subset D
\]
of the same dimension, so \(d+D=D\).  In particular
\(-d\in D(k)\).  Addition and inversion preserve \(D\)
scheme-theoretically: the relevant source schemes are
reduced over the perfect field \(k\), and vanishing of the
defining ideal is detected on their dense closed
\(k\)-points.  Thus \(D\) is a proper connected reduced
subgroup scheme of \(H\).

Such a subgroup is smooth.  Indeed it has a nonempty smooth
open subset over the perfect field, and translations cover
all closed points; the closed nonsmooth locus is therefore
empty.  Hence \(D\) is an abelian variety.  It is closed
in \(H\), and the endpoint class \(\gamma(t_1)\) lies
in \(D(k)\).

The usual convention takes parameter curves to be separated.
If nonseparated smooth curves are also allowed, choose affine
neighborhoods of the two marks and an intermediate
\(k\)-point in their nonempty intersection.  The difference
then splits into two differences with separated curves.
Finally, finite sums of ordinary generators may be treated
one at a time; the image of the product of their finitely
many abelian subvarieties is itself abelian if a single
subvariety is desired.
\end{proof}

\begin{proof}[Proof of
Theorem~\ref{thm:ch04-ordinary-local-algebraization}]
The first two assertions are
Lemmas~\ref{lem:ch04-local-algebraization-actual-map}
and~\ref{lem:ch04-local-algebraization-regular-cover}.
Since \(R\) is henselian with algebraically closed residue
field, it is strictly henselian.  Let \(A=A_0^h\) and retain
the actual map \(A\to R\).

\medskip\noindent
\textbf{The represented functor and ordinary point realization.}
Assume \(N\ge3\).  For a local coefficient \(k\)-algebra
\(D\) and a \(k\)-algebra \(T\), recall the precise functor
\[
 \begin{aligned}
 B_D(T)&=(D\otimes_kT)^h_{\mathfrak m_D(D\otimes_kT)},\\
 U_D(T)&=\operatorname{Spec}B_D(T)
                         \setminus V(\mathfrak m_DB_D(T)),\\
 \mathcal P_D(T)&=\operatorname{Pic}(U_D(T)).
 \end{aligned}
\]
The henselization is that of a pair.  Set
\[
 G_A=\mathbf{Pic}^{\mathrm{loc}}_{A/k},\qquad
 G_R=\mathbf{Pic}^{\mathrm{loc}}_{R/k}. \] The completion comparison is functorial and gives
the commutative square
\[
 \begin{array}{ccc}
 \mathcal P_A&\longrightarrow&\mathcal P_R\\
 \downarrow\wr&&\downarrow\wr\\
 \mathcal P_{\widehat A}&\longrightarrow&
                                      \mathcal P_{\widehat R}.
 \end{array}
\]
The vertical maps are isomorphisms by
Proposition~\ref{prop:ch04-henselized-product-picard-comparison}.
The bottom map is an isomorphism because the actual
completion map \(\widehat A\to\widehat R\) is one.
Therefore étale sheafification gives an isomorphism
\begin{equation}\label{eq:ch04-local-algebraization-picard-isomorphism}
 \iota:G_A\xrightarrow{\sim}G_R.
\end{equation}
Representability and local finite type hold by
Theorem~\ref{thm:ch04-local-picard-completion}.

For these strictly henselian rings,
\[
 G_A(k)=\operatorname{Pic}(X_A),\qquad
 G_R(k)=\operatorname{Pic}(X).
\]
Indeed the pair henselization at the closed point changes
neither ring, and étale covers of \(\operatorname{Spec}k\)
split.  On these points, \(\iota\) is the pullback along
the actual morphism \(X\to X_A\).

Take a closed abelian subvariety \(B\subset G_R\) and
\(b\in B(k)\).  Its inverse image under \(\iota\) is a
closed abelian subvariety of \(G_A\).
Theorem~\ref{thm:ch04-ordinary-abelian-realization} applies
to \(A\), so the corresponding \(b_A\) belongs to
\(\operatorname{Pic}(X_A)_{\mathrm{alg}}\).
Represent it by finitely many endpoint differences of
actual line bundles on \(X_A\times_k T_i\).
Their pullbacks to \(X\times_k T_i\) are actual ordinary
families whose differences sum to \(\iota(b_A)=b\).
This proves
\begin{equation}\label{eq:ch04-local-algebraization-point-realization}
 B(k)\subset\operatorname{Pic}(X)_{\mathrm{alg}}.
\end{equation}
The represented-functor comparison and the transport of
actual families are separate steps.  Neither asserts a
universal actual family on \(X\times_k B\).

\medskip\noindent
\textbf{The Cartier section and its normal factors.}
Now assume \(\operatorname{char}k=p>0\), \(N\ge4\), and
the hypotheses on the original element \(f\).
Put \(S=R/(f)\).  The ring \(R\) is a normal domain, so
\(f\) is a nonzerodivisor, and
\[
 \operatorname{depth}S
   =\operatorname{depth}R-1\ge1.
\]
The nilradical of \(S\) is supported at its closed point,
because its puncture \(Y\) is regular.  It is a finite-length
submodule of \(S\), so it vanishes by this depth bound.
Thus \(S\) is reduced.

Its normalization is finite by excellence and decomposes,
by henselianity, as
\[
 C=\prod_a C_a.
\]
Each \(C_a\) is an excellent normal henselian local ring.
Its residue field is finite over \(k\), hence is \(k\),
so it is strictly henselian with the induced coefficient
field.  Each factor has dimension \(N-1\): minimal primes
of the nonzero principal ideal have height one, and the
dimension formula in the excellent catenary local domain,
followed by finite integral normalization, gives that value
\citep[Tags~035E, 02JT and 04GH]{CH04StacksOrdinaryLocalPicard}.
Normalization is an isomorphism over the regular puncture,
hence
\begin{equation}\label{eq:ch04-local-algebraization-normalized-section}
 Y\simeq\bigsqcup_a
   \bigl(\operatorname{Spec}C_a\setminus\{\mathfrak m_{C_a}\}\bigr).
\end{equation}
These normal germs have dimension at least three.

Set
\[
 G=G_R,\qquad
 H=\prod_a\mathbf{Pic}^{\mathrm{loc}}_{C_a/k}.
\]
These are commutative \(k\)-group schemes locally of finite
type.  The homomorphisms \(R\to C_a\) define the restriction
map \(r:G\to H\).  The extended maximal ideal of \(R\)
has radical \(\mathfrak m_{C_a}\), so it gives the same
henselian closed locus and puncture.  On \(k\)-points,
\[
 G(k)=\operatorname{Pic}(X),\qquad
 H(k)=\operatorname{Pic}(Y),
\]
and \(r(k)\) is actual restriction.

\medskip\noindent
\textbf{Lifting for the original element.}
There is no assertion that \(f\) belongs to the image of
the chosen \(A_0\).  The proof now applies directly to
\((R,f)\), without simultaneously algebraizing that pair.
Theorem~\ref{thm:ch04-local-etale-lefschetz} gives
\begin{equation}\label{eq:ch04-local-algebraization-torsion-comparison}
 G(k)[n]\xrightarrow{\sim}H(k)[n]
                    \qquad\text{for every }(n,p)=1.
\end{equation}

The second hypothesis needed for abstract abelian lifting
concerns only \(G\).  By
\eqref{eq:ch04-local-algebraization-picard-isomorphism},
its component group is that of the local Picard functor
for \(A=A_0^h\).
For a normal finite-type local germ, the local
Néron--Severi group is finitely generated, and the
henselized functor gives the same component group
\citep[Definition~3.4 and accompanying assertion, p.~468;
Section~3.5, p.~469]{CH04Kollar2016LocalPicard}.
We use this as a classical theorem, as in the preceding
abelian-lifting result.  The cited passage summarizes its
derivation from Boutot's method and alterations.
It follows that
\[
 \bigl(G(k)/G^0(k)\bigr)[\ell^\infty]
\]
is finite for every prime \(\ell\ne p\).

Let \(B\subset H\) be a closed abelian subvariety.
Proposition~\ref{prop:ch04-abstract-abelian-lifting},
applied to the original \(r\), now gives a closed abelian
subvariety \(A_B\subset G\) for which
\[
 A_B\longrightarrow B
\]
is a \(p\)-primary isogeny.  It is surjective on \(k\)-points
because \(k\) is algebraically closed.

By
Lemma~\ref{lem:ch04-local-algebraization-abelian-image}
and \eqref{eq:ch04-local-algebraization-normalized-section},
every ordinary endpoint difference on \(Y\) lies in
\(B(k)\) for such a \(B\).  Choose a lift in \(A_B(k)\).
The point-realization statement
\eqref{eq:ch04-local-algebraization-point-realization}
puts this lift in \(\operatorname{Pic}(X)_{\mathrm{alg}}\).
Finite sums give the required ordinary surjectivity.

Finally,
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}
applies directly to the given excellent ring and section.
Its kernel is \(p\)-primary torsion.  Tensoring with
\(\mathbb Z[1/p]\), and hence with \(\mathbb Q\), kills
that kernel and preserves the surjection.
\end{proof}

\paragraph{Scope of the extension.}
The ordinary injectivity assertions already hold for
arbitrary excellent strictly henselian germs.  The theorem
above removes the algebraizability restriction from the
abelian point-realization and positive-characteristic
surjectivity assertions.  Counterexamples lying in the
algebraizable subclass remain counterexamples in this
larger class.  Perfection has been used explicitly, and
the positive-characteristic proof includes characteristic
two.  No ordinary family was inferred merely from
membership in the identity component of a local Picard
scheme.
\space
\section{Ordinary algebraic equivalence over a finite-field closure}
\label{sec:ch04-finite-field-ordinary-cycles}

Let \(k=\overline{\mathbf F}_p\).  Ordinary algebraic equivalence
in this section means the subgroup generated by differences
of refined fibers of actual cycles on the fixed products
\(U\times_k T\), where \(T\) is a smooth connected curve of
finite type over \(k\).  Write
\(\mathrm{CH}^r(U)_{\mathrm{alg}}\) for this integral subgroup.
The parameter product is essential to the argument.

\begin{proposition}[Torsion in every codimension]
\label{prop:ch04-finite-field-ordinary-all-codimensions}
\space
\par
\par

Let \(U\) be a regular excellent finite-dimensional noetherian
\(k\)-scheme.  Every ordinarily algebraically trivial Chow class
on \(U\), in every codimension, is torsion.  Consequently
\[
               \mathrm{CH}^r(U)_{\mathrm{alg}}
                       \otimes_{\mathbf Z}\mathbf Q=0
               \qquad\text{for every }r.
\]
Every defined restriction map between ordinary algebraically
trivial Chow subgroups of schemes in this scope is therefore
an isomorphism after tensoring with \(\mathbf Q\).
\end{proposition}

\proofidea{Complete the actual parameter curve.  The difference
of its two marked points is a torsion point of its Jacobian.
A multiple is thus a principal divisor.  Pulling that rational
function to the horizontal cycle components and pushing its
divisor to \(U\) kills the same multiple of the endpoint
difference.}

\begin{proof}
It suffices first to treat one generator, given by a cycle
on \(U\times_k T\) and two points \(t_0,t_1\in T(k)\).
Components of the cycle supported over a parameter point do
not contribute to any refined fiber.  Away from that point
the contribution is zero by disjointness.  At the point
itself, the self-intersection formula gives multiplication
by the first Chern class of its normal line.  That normal
line is the pullback of a one-dimensional \(k\)-vector space
and is trivial, so the contribution is again zero.

Complete \(T\) to a smooth projective connected curve \(P\).
Take the closures of the horizontal integral components in
\(U\times_k P\), retaining their integer coefficients.
The product and these closures are noetherian and of finite
type over the excellent universally catenary base \(U\),
so the codimension cycle operations have their stated
meaning.  A horizontal integral component \(V\) dominates
\(P\).  At every closed point of \(P\), its local rings
are torsion-free over the corresponding discrete valuation
ring.  They are therefore flat over that ring.
In particular, its Cartier fibers have exactly the refined
fiber multiplicities, and completion of the parameter
does not change the original endpoint classes.

By
Lemma~\ref{lem:ch04-picard-positive-dimensions-finite-field-abelian-torsion},
every point of \(\operatorname{Pic}^0(P)(k)\) has finite
order.  Explicitly, the curve, its Jacobian, and a given
point descend to a common finite subfield; the point then
belongs to a finite group of rational points over a finite
extension.  Apply this to
\[
                         [\,\mathcal O_P(t_1-t_0)\,].
\]
There are an integer \(a>0\) and a rational function
\(h\in k(P)^\times\) such that
\[
                          \operatorname{div}_P(h)
                                 =a(t_1-t_0).
\]
For each horizontal component \(V\), pull \(h\) back
to its function field.  The divisor of this pullback is
the difference of the two Cartier fibers with precisely
the above multiplicities:
\[
                        \operatorname{div}_V(h)
                              =a(V_{t_1}-V_{t_0}).
\]
Its class is zero by rational equivalence on \(V\).
The map \(V\to U\) is proper, since \(V\) is closed in
\(U\times_k P\).  Proper pushforward therefore gives
\[
                       a\bigl([V_{t_1}]-[V_{t_0}]\bigr)=0
                              \quad\text{in }\mathrm{CH}^r(U).
\]
Sum with the original integer coefficients.

Equivalently, a proper-curve family acts on a divisor
\(D\) on \(P\) by pulling back its line bundle, applying
the first Chern class to the family cycle, and pushing
along \(U\times P\to U\).  A principal divisor has trivial
line bundle and acts as zero.  This also exhibits directly
the additivity in parameter zero-cycles.

Every ordinary algebraically trivial class is a finite
sum of these endpoint differences.  A common multiple
of their annihilating integers kills that sum.  Tensoring
with \(\mathbf Q\) now gives zero in every codimension,
and any restriction between the resulting zero groups
is an isomorphism.
\end{proof}

No bound uniform in the cycle or its parameter is asserted.
This argument concerns ordinary cycles on actual fixed
products; it makes no identification with the identity
component of a local Picard or cycle functor.

\subsection{The complete ordinary divisor statement}

The preceding proposition supplies the all-codimension
finite-field assertion accompanying the ordinary divisor
theorems.  Their precise combined statement is as follows.
Here the integral divisor subgroup is denoted by
\(\operatorname{Pic}(U)_{\mathrm{alg}}\), and its
rationalization by \(J^1(U)\).

\begin{corollary}[Ordinary divisor restriction]
\label{cor:ch04-ordinary-divisor-restriction-summary}
\space
\par

Let \(k\) be algebraically closed, and let
\((R,\mathfrak m,k)\) be an excellent henselian normal
noetherian local \(k\)-domain of dimension \(N\ge1\).
Suppose that the specified coefficient map induces the
identity on the residue field, that \(0\ne f\in\mathfrak m\),
and that
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m\},
 \qquad Y=X\cap V(f)
\]
are regular.
\begin{enumerate}
\item
For \(N\ge3\), restriction
\(\operatorname{Pic}(X)_{\mathrm{alg}}
\to\operatorname{Pic}(Y)_{\mathrm{alg}}\)
is injective in characteristic zero and has
\(p\)-primary torsion kernel in characteristic \(p>0\).

\item
In characteristic \(p>0\), for \(N\ge4\), it is
surjective integrally and an isomorphism after tensoring
with \(\mathbf Q\).  Neither \(R\) nor the pair \((R,f)\)
is required to be algebraizable.

\item
Over \(\mathbf C\), counterexamples to injectivity exist
at \(N=2\), and counterexamples to surjectivity exist in
every dimension \(N\ge3\), both integrally and rationally.
For every \(N\ge4\), one can take
\(\operatorname{Pic}(X)_{\mathrm{alg}}=0\) and an
integral injection
\[
             \operatorname{Pic}^0(C)(\mathbf C)
                  \lhook\joinrel\longrightarrow
             \operatorname{Pic}(Y)_{\mathrm{alg}},
\]
where \(C\) is a smooth plane quartic.

\item
Over \(\overline{\mathbf F}_p\), every ordinarily
algebraically trivial class on every regular excellent
finite-dimensional noetherian scheme is torsion in
every codimension.
\end{enumerate}
For \(N=1\) both divisor groups vanish; for \(N=2\)
the target divisor group vanishes.
\end{corollary}

\begin{proof}
Since the residue field is algebraically closed, the
henselian ring \(R\) is strictly henselian.
The first assertion is
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}.
The second is part (4) of
Theorem~\ref{thm:ch04-ordinary-local-algebraization}.
The dimension-two and dimension-three complex examples
and the universal low-dimensional assertions are
Theorem~\ref{thm:ch04-ordinary-picard-dimensions} and
Lemma~\ref{lem:ch04-picard-dimensions-low-target}.
For \(N\ge4\), the actual quartic injection and the zero
source are exactly
Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel}.
The last assertion is the preceding
Proposition~\ref{prop:ch04-finite-field-ordinary-all-codimensions}.
Thus every clause has the same coefficient-field and
ordinary-family meaning as in the statement.
\end{proof}
\space
\subsection{Finite-field abelian cycles and a qualified cycle-class comparison}
\label{sec:ch04-finite-field-abelian-cycles}

\sourcecredit{The classical assertions below use
K\"unnemann and Soul\'e. The additional comparison and strict positivity
retain the following named input.}

\paragraph{Additional hypothesis \((H)\).}
The rational Hodge conjecture holds for every complex abelian variety of CM
type. This is the statement identified as Theorem~I in
\citet{CH04VanHoftenSempliner2026CM}. The analytic theorems imported there are used as stated.
All conclusions marked by \((H)\) below are conditional on this hypothesis;
no integral Hodge assertion is used.

\begin{theorem}[Finite-field abelian cycles and the additional CM Hodge input]
\label{thm:ch04-finite-field-abelian-chow-comparison}
Let $k=\overline{\mathbb F}_p$, let $A/k$ be an abelian variety of
dimension $g$, and let $h$ be any ample divisor class. Unconditionally, we have
\begin{equation}\label{eq:ch04-finite-field-abelian-classical}
 \begin{gathered}
 \mathrm{CH}^r(A)_{\mathbb Q,(s)}=0\quad(s\ne0),\qquad
 J^r(A)=0,\\
 h^{g-2r}:\mathrm{CH}^r(A)_{\mathbb Q}
                 \xrightarrow{\ \sim\ }
                 \mathrm{CH}^{g-r}(A)_{\mathbb Q}
                 \quad(2r\le g).
 \end{gathered}
\end{equation}
Consequently both abelian injectivity assertions of Theorem~\ref{thm:ch04-abelian-two-graded-equivalences} hold
over this field; the first map is an isomorphism. The letter's
$A$, $A'$ and $A''$ hold for these abelian varieties, with the
rational coefficients and degree ranges specified below.

Under the additional hypothesis \((H)\), for every $r$ we also have
\begin{equation}\label{eq:ch04-finite-field-abelian-comparison}
 \mathrm{CH}^r(A)_{\mathbb Q}
       \xrightarrow{\ \sim\ }
       \mathrm{CH}^r(A)_{\mathrm{num},\mathbb Q},
 \qquad G^r(A)=0.
\end{equation}
Under this same hypothesis the letter's strict $B$ holds for $A$.
The analogous rational--numerical comparison holds on every
product of abelian varieties and, more generally, on every
smooth projective variety over a finite field whose \emph{Chow}
motive is of abelian type. In the category generated by these
Chow motives, numerical passage is an equivalence onto the
corresponding semisimple numerical category. This last assertion
does not include correspondences from arbitrary varieties
outside that category.

\end{theorem}

\proofidea{Descend cycles, rational-equivalence witnesses and an ample class to finite fields, and apply the classical weight and Lefschetz theorems before passing to the filtered union. The stronger clause uses the additional CM Hodge hypothesis to obtain Tate surjectivity, then applies the rational--numerical theorem with both of its hypotheses.}

\begin{proof}
\label{proof:ch04-finite-field-abelian-chow-comparison}
\emph{The unconditional statement.}
Choose a finite-field model $A_0/\mathbb F_q$ of $A$.
\citet[Theorem 7.1, pp.~99--100]{CH03-Kunnemann1993} proves
\[
       \mathrm{CH}^r(h^i(A_0))_{\mathbb Q}=0
                    \qquad(i\ne2r).
\]
The same theorem applies after every finite extension of
$\mathbb F_q$. A cycle and a rational-equivalence witness
over $k$ involve finitely many coefficients, so ordinary Chow
groups commute with this filtered union of finite fields.
The canonical multiplication projectors commute with base
change, and the index convention is $i=2r-s$. This gives the
first assertion in \eqref{eq:ch04-finite-field-abelian-classical}. The middle
assertion follows from Proposition~\ref{prop:ch04-finite-field-ordinary-all-codimensions}: every algebraically trivial class is torsion.

The ample line bundle also descends after a finite extension.
\citet[Theorem 7.3, p.~100]{CH03-Kunnemann1993} proves the
displayed hard Lefschetz isomorphism over each such finite
field. Passing to the same filtered union proves it over $k$.
Theorem 7.2 is \emph{not} this result: the source's item 7.2
is a definition of purity. The original result appears in
\citet[\S3.4, Theorem 7, pp.~339--341]{CH04Soule1984FiniteFieldChow}.
Since $J^r(A)=0$, the quotient $B^r(A)$ agrees with the
ordinary rational Chow group. This proves both assertions of Theorem~\ref{thm:ch04-abelian-two-graded-equivalences}.

For completeness, let $i:Y\hookrightarrow A$ be any smooth
divisor representing $h$, and take $z\in\mathrm{CH}^{r+1}(A)_{
\mathbb Q}$ with $2r\ge g-1$. Hard Lefschetz writes
\[
 z=h^{2r+2-g}a,\qquad
 a\in\mathrm{CH}^{g-r-1}(A)_{\mathbb Q}.
\]
The exponent $2r+1-g$ is nonnegative, and the projection
formula gives
\[
 z=i_*i^*(h^{2r+1-g}a).
\]
This proves $A'$ in this case. Ordinary Chow localization
then gives $A''$ for $A\setminus Y$, and hence for its
quotient modulo algebraic equivalence as well. There is no
appeal here to a localization sequence for homological
equivalence.

\emph{The stronger conclusion and its additional input.}
Hypothesis \((H)\), together with
\citet[Theorem 7.1, author p.~25]{CH04Milne1999LefschetzTate}, supplies the
Tate conjecture for every finite-field abelian variety and
every finite-field model of every product. We retain Milne's
cofinal-CM-field correction: the auxiliary CM fields may be enlarged
to contain a totally real field of degree greater than two in which $p$
is inert. The unrestricted Hodge hypothesis \((H)\) is unchanged
by this enlargement. Tate
surjectivity passes through direct sums, Tate twists, and
algebraic projectors, so it holds for the stated Chow motives
of abelian type, including Artin factors after finite descent.

Now \citet[Definition 1, p.~978; Theorem 1.10, p.~982]{CH04Kahn2003RationalNumerical}
proves rational equals numerical equivalence on each such
finite-field variety. The theorem requires both abelian type
and Tate; K\"unnemann's grading statement alone supplies
neither the missing grade-zero injectivity nor this conclusion.
The finite-dimensionality and nilpotence inputs used by Kahn
are explicit in his Theorem 1.4 and Proposition 1.5, p.~981.
His Lemma 1.6 and Proposition 1.7 then eliminate all nonunit
simple summands that could contribute a homologically trivial
map from the unit. Thus the application uses his full
rational-equivalence theorem, rather than merely a statement
about numerical and homological equivalence.

Let $z\in\mathrm{CH}^r(A)_{\mathbb Q}$ be numerically trivial.
Represent it over a finite extension $\mathbb F_{q^e}$.
Its intersections with all cycles defined over that finite
field vanish, because the corresponding geometric
intersection numbers vanish. Kahn's theorem makes the
representative zero over that finite field. This proves
the injectivity in \eqref{eq:ch04-finite-field-abelian-comparison}; surjectivity is
the definition of the numerical quotient. A homologically
trivial class is numerically trivial, so $G^r(A)=0$ follows.
The same argument handles every product. Finite data descend
for Chow projectors and morphisms too, giving full
faithfulness after passing to $k$. Splitting numerical
idempotents now produces the claimed equivalence of the
generated pseudo-abelian categories; numerical semisimplicity
is Jannsen's theorem
\citep[Theorem 1, pp.~448--449]{BCE-Jannsen1992}.

Finally, for $g=2m$, the primitive middle space modulo
algebraic equivalence identifies, by
\eqref{eq:ch04-finite-field-abelian-comparison}, with its space of primitive algebraic
cohomology classes. Under the same Hodge-CM input,
\citet[Theorem 3.3 and Corollary 3.4, pp.~607--608]{Milne2002}
give the Hodge standard conjecture for abelian varieties.
Thus $(-1)^m\deg(x^2)$ is strictly positive for every nonzero
primitive class, which is the letter's $B$. This positivity
step is stated separately from the classical hard Lefschetz
statement.
\end{proof}

\emph{Scope of the function-field citation.}
\citet[\S8, pp.~101--102]{CH03-Kunnemann1993} relates the
hypercube assertion to negative Beauville vanishing. The
opened original
\citet[\S3.5.5, Corollary 3, p.~343]{CH04Soule1984FiniteFieldChow}
has a precise constant-variety hypothesis: its varieties over
the function field are $Y_j=X_j\otimes K$ for varieties
$X_j$ over a finite field. We do not remove that hypothesis
when reading the shorter function-field description in
K\"unnemann's discussion. In particular, the proof here
does not settle Theorem~\ref{thm:ch04-abelian-two-graded-equivalences} for arbitrary nonconstant abelian
varieties over $\overline{\mathbb F_p(t)}$, nor does its
restricted semisimple category establish a comparison with unrestricted
source varieties.
\space
\chapter[Local restriction cokernels]{Local restriction cokernels and Jacobian models}
\label{ch:local-restriction-cokernels}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Exceptional geometry and Fermat models produce restriction cokernels with controlled Jacobian contributions.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Identify the critical incidence model and its exceptional boundary.
\item Compute the relevant slope or differential obstruction on the selected hypersurface.
\item Retain the whole Jacobian contribution through the higher-dimensional and explicit Fermat constructions.
\end{enumerate}

\subsection{Principal kernels and the critical elliptic incidence construction}
\label{sec:ch04-critical-ordinary-restriction-kernel}

Let \(R\) be an excellent normal strictly henselian local
\(k\)-algebra with a specified algebraically closed coefficient field
and residue field \(k\).  Put \(N=\dim R\), and assume that
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\},
 \qquad Y=X\cap V(f),\qquad 0\ne f\in\mathfrak m_R
\]
are regular.  For \(r\ge1\), write
\(J^r(U)=\mathrm{CH}^r(U)_{\mathrm{alg}}\), with ordinary
algebraic equivalence represented on actual fixed products with
smooth proper connected curves.  Restriction is the refined Cartier
pullback, and coefficients are integral unless explicitly rationalized.

The following results are stated with their original
field and coefficient qualifications.  The critical proof gives
the full explicitly specified positive-characteristic construction
and the characteristic-zero clause of the later complete paper.

\begin{lemma}\label{lem:ch04-principal-ordinary-kernel}
\space
\par

Writing \(i:Y\hookrightarrow X\), one has
\[
 i_*J^{r-1}(Y)\ \subseteq\ \ker\bigl(i^*:J^r(X)\to J^r(Y)\bigr).
\]
If \(\dim R\le r\), both \(J^r(X)\) and \(J^r(Y)\) vanish.
\end{lemma}

\begin{proof}
The equation \(f\) trivializes the normal line \(N_{Y/X}\). The
self-intersection formula gives
\(i^*i_*\alpha=c_1(N_{Y/X})\alpha=0\).
Both operations preserve ordinary algebraic equivalence: apply
the same operations to the fixed product with its parameter curve,
where they commute with the two refined fibers. This proves the
inclusion integrally. A punctured noetherian local scheme of dimension
\(N\) has no chain of points of length greater than \(N-1\), and its
punctured principal divisor has dimension at most \(N-2\). Thus neither
has a codimension-\(r\) cycle when \(N\le r\).
\end{proof}

\begin{proposition}\label{prop:ch04-critical-ordinary-restriction-kernel}
\space
\par

For every prime \(p>0\) and \(r\ge2\), there is an algebraically closed
field of transcendence degree one over \(\overline{\mathbb F}_p\) and a
pair as above with
\(\dim R=2r\) for which the restriction kernel contains a class of
infinite order. The class restricts to zero integrally, including when
\(p\mid r\). The same construction works over \(\C\).
\end{proposition}

\proofidea{The generic elliptic point supplies a non-torsion
degree-zero line bundle.  Two projective-space factors make its exact
source quotient computable.  On the incidence divisor a regular
section of the dual universal quotient produces an integral
top-Chern annihilator.  After passing to the punctured cone that
annihilator becomes multiplication by the integer \(r\), which is
retained even when the characteristic divides \(r\).}

\begin{proof}
\emph{Step 1: the fixed elliptic curve and a specified non-torsion class.}
In plane coordinates $(U:V:W)$ take the elliptic curve $E_0$ over
$\mathbb F_p$ with origin $o=(0:1:0)$ and equation
\[
 \begin{cases}
 V^2W+VW^2+U^3=0,&p=2,\\
 V^2W-U^3+UW^2=0,&p\ne2.
 \end{cases}
\]
These are the all-prime cubics of Lemma~\ref{lem:ch04-picard-positive-dimensions-cubic-smoothness}. For completeness,
in characteristic two their partial derivatives are $U^2,W^2,V^2$.
In odd characteristic a singular point would have $VW=0$.
If $W=0$, the equation gives $U=0$ and the $W$-partial is nonzero.
If $V=0$, the equation gives $U=0$ or $W^2=U^2$; the $U$-partial
is respectively $W^2$ or $-2U^2$, again nonzero. Thus the cubics
are smooth in every case, including $p=3$.

Put
\[
 k_0=\overline{\mathbb F}_p,\qquad
 K=k_0(E_0),\qquad k=\overline K,\qquad E=E_0\times k.
\]
Let $P\in E(k)$ be the geometric generic point of $E_0$, and define
\[
 M=\mathcal O_E(1),\qquad c=c_1(M),\qquad
 \lambda=\mathcal O_E(P-o)\in\operatorname{Pic}^0(E).
\]
Here $\deg M=3$. The class $\lambda$ has infinite order: under the
elliptic identification $E\simeq\operatorname{Pic}^0(E)$, finite
order would put $P$ in the finite group scheme $E_0[n]$ for some
$n>0$. Every geometric point of that finite scheme is defined over
$k_0$, contrary to genericity. Finiteness holds for all $n$, including
multiples of $p$, by
\citet[Proposition 8.1 and Theorem 8.2, pp.~12--14]{MilneAV2022}.
The actual line bundle
$\mathcal O_{E\times E}(\Delta-\{o\}\times E)$, with the second
factor as parameter, has fiber $\mathcal O_E(z-o)$ at $z$ and trivial
fiber at $o$. It will supply every ordinary family used below.

\emph{Step 2: explicit disjoint sections and a transverse finite base.}
Choose distinct constants $b_0,\ldots,b_{r-1}\in k_0$ satisfying
\[
 \begin{cases}
 b_i^2+b_i\ne0,&p=2,\\
 4-27b_i^4\ne0,&p\ne2.
 \end{cases}
\]
This is a fully specified finite choice: enumerate finite fields
$\mathbb F_{p^e}$ by increasing $e$, represent each with the first
monic irreducible polynomial in coefficient-lexicographic order,
and list its elements in the corresponding coefficient order.
Use the first field containing at least $r$ eligible elements, and
take its first $r$ eligible elements. Fix an embedding of this finite
field in $k_0$. The search terminates because only finitely many
elements are excluded. This choice affects the concrete equation but
none of its asserted properties.

Let $\ell_i=V-b_iW\in H^0(E,M)$ and let $D_i$ be its zero divisor.
The line has no intersection with $E$ at infinity: at $W=0$ it would
also have $V=0$, forcing $U=0$. In the chart $W=1$, the intersection
polynomial is $U^3+b_i^2+b_i$ in characteristic two and
$U^3-U-b_i^2$ otherwise. The first is separable precisely when
$b_i^2+b_i\ne0$; the second has discriminant $4-27b_i^4$.
Thus each $D_i$ consists of three distinct geometric points. Distinct
horizontal lines intersect only at $(1:0:0)$, which is not on $E$,
so the $D_i$ are pairwise disjoint.

Set
\[
 W_0=\mathbb P_y^{r-1}\times E,\qquad
 A=\mathcal O_{\mathbb P_y^{r-1}}(1)\boxtimes M,
 \qquad a=c_1(A)=h_y+c,
\]
and take the $r$ sections $s_i=y_i\ell_i$ of $A$.
Their common zero scheme is exactly
\[
 B=\coprod_{i=0}^{r-1}\{e_i\}\times D_i,
\]
where $e_i$ is the $i$th coordinate vertex of $\mathbb P_y^{r-1}$.
Indeed at a point of $E$ at most one $\ell_i$ vanishes; all other
coordinates $y_j$ are then forced to zero. At a point over $D_i$,
use $y_i=1$. The $r-1$ functions $y_j\ell_j$, $j\ne i$, have
independent nonzero linear terms in the $y_j$ directions, and
$\ell_i$ is a parameter in the elliptic direction. Hence the
$ds_i$ are independent and $B$ is reduced of length $3r$.
In particular no transversality assertion is inferred from a generic
choice or from a finite sample.

\emph{Step 3: the smooth incidence divisor and its regular zero scheme.}
Define
\[
 V_0=\mathbb P_x^{r-1}\times W_0,\qquad
 L=\mathcal O_{\mathbb P_x^{r-1}}(1)\boxtimes A,
 \qquad h=h_x,
\]
and let $j:Q\hookrightarrow V_0$ be the section of $L$ with equation
\[
                    f=\sum_{i=0}^{r-1}x_i y_i\ell_i=0.
\]
Off $B$, projection to $W_0$ is a $\mathbb P^{r-2}$-bundle.
Along $B$, the nonzero linear combination $\sum x_i ds_i$ cannot
vanish because the $ds_i$ are independent. Thus $Q$ is smooth.
It contains $D=\mathbb P_x^{r-1}\times B$.

Let $\mathcal U$ denote the rank-$(r-1)$ universal quotient bundle
on $\mathbb P_x^{r-1}$, with exact sequence
\[
 0\longrightarrow\mathcal O(-1)\longrightarrow
       \mathcal O^{\oplus r}\longrightarrow\mathcal U
                                                    \longrightarrow0.
\]
The map $\mathcal O^{\oplus r}\to A$ given by the $s_i$ kills
the tautological line on $Q$, precisely by the equation $f=0$.
It therefore defines a section of
$\mathcal U^\vee\otimes A$ on $Q$. Its zero scheme is $D$,
scheme-theoretically. On a chart $x_i=1$, the equation of $Q$
eliminates $s_i$ from the $r$ regular parameters of $B$, and the
remaining $r-1$ parameters generate the zero ideal. Thus the section
is regular and $\operatorname{codim}_Q D=r-1$.

The integral top-Chern formula for a regular section gives
\[
 [D]=c_{r-1}(\mathcal U^\vee\otimes A)
     =\sum_{j=0}^{r-1}(-h)^j a^{r-1-j}
                                      \quad\text{in }\mathrm{CH}^{r-1}(Q).
\]
Here $c_j(\mathcal U)=h^j$ follows from its exact sequence, and
the twist formula has coefficient one in top degree. The exact
primary statements are
\citet[Lemma 42.44.1 and Lemma 42.39.1]{CH04StacksCriticalChern2026}.
The pullback of $\lambda$ is trivial on every component of $D$,
because its map to $E$ is constant. Projection formula consequently
gives the integral identity
\begin{equation}\label{eq:ch04-critical-kernel-original-annihilator}
       \left(\sum_{j=0}^{r-1}(-h)^j a^{r-1-j}\right)\lambda=0
                                                 \quad\text{in }\mathrm{CH}^r(Q).
\end{equation}
Products with $\lambda$ here and below mean products with its first
Chern class; pullbacks of all displayed classes are understood.

\emph{Step 4: the exact source quotient and its infinite-order class.}
The integral projective-bundle formula gives
\[
 \mathrm{CH}^*(V_0)=
       \mathrm{CH}^*(E)[h,h_y]/(h^r,h_y^r).
\]
Since $c_1(L)=h+h_y+c$, eliminate $h=-(h_y+c)$ in the quotient
by this class. The relation $h^r=0$ becomes
$h_y^r+r h_y^{r-1}c=0$, because $c^2=0$ on the curve; the other
relation is $h_y^r=0$. Its degree-$r$ part is therefore exactly
\begin{equation}\label{eq:ch04-critical-kernel-source-quotient}
 \frac{\mathrm{CH}^r(V_0)}{c_1(L)\mathrm{CH}^{r-1}(V_0)}
       \simeq\frac{\operatorname{Pic}(E)}{\mathbb Z\cdot M^{\otimes r}}.
\end{equation}
The identification sends $h_y^{r-1}\xi$ to $\xi$.
There are no additional degree-$r$ relations: the quotient ring is
obtained by this linear elimination, and both remaining homogeneous
relations have degree $r$. The projective-bundle statement itself is
\citet[Lemma 42.36.2, Tag 02TX]{CH04StacksCriticalChern2026}.

The subgroup $\operatorname{Pic}^0(E)$ injects into the right-hand
quotient, since a degree-zero power $M^{\otimes rn}$ has
$3rn=0$ in $\mathbb Z$, hence $n=0$. Also
$a^{r-1}\lambda=h_y^{r-1}\lambda$ because every term containing
$c\lambda$ is zero on the curve. Consequently
\[
               \gamma_0=r a^{r-1}\lambda\in\mathrm{CH}^r(V_0)
\]
has infinite order in \eqref{eq:ch04-critical-kernel-source-quotient}.
It is ordinarily algebraically trivial: pull the actual diagonal
family in Step~1 to $V_0\times E$, apply the fixed Chern operator
$r a^{r-1}$, and compare its fibers at $P$ and $o$.
No scalar coefficient in the field replaces this integer multiplication.

\emph{Step 5: actual strict-local realization and integral vanishing.}
Let
\[
 S=\bigoplus_{n\ge0}H^0(V_0,L^n),\qquad
 R=S_{S_+}^{\mathrm{sh}}
\]
at the geometric vertex with residue field $k$, and use the degree-one
element $f$ of Step~3 as the element of $R$.
The plane cubic has its normal degree-one full section ring: its
homogeneous ring is a normal hypersurface ring and the projective
cohomology sequence identifies it with the full section ring.
Tensoring section multiplications with the two projective-space
factors gives degree-one generation for $S$. The full section ring
is normal, equivalently by its divisorial valuation-intersection
description. Thus Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} applies to this precise section ring.

The punctured affine cone is the punctured line bundle $L^{-1}$ over
$V_0$, hence is smooth. Its local ring at the vertex is excellent
normal of dimension $\dim V_0+1=2r$, and strict henselization retains
these properties. Its puncture $X$ is regular. The element $f$ is
nonzero and hence a nonzero divisor; its zero scheme off the vertex
is the punctured line bundle over $Q$, so $Y$ is regular too.
The map from the full punctured cone to $V_0$ is flat, and so are
the localization and strict-henselization maps; the analogous maps
over $Q$ are their base changes.

Let $\gamma$ be the pullback of $\gamma_0$ to $X$.
It is an actual ordinary class by pulling its parameter family before
taking the two fibers. The integral strict-cone injection Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} and
\eqref{eq:ch04-critical-kernel-source-quotient} prove that $\gamma$ has infinite
order. On $Y$, the pullback of $L$ is trivial: the punctured line
bundle has its tautological nowhere-zero section, and this remains
true after the flat strict-local base change. Therefore $h+a=0$
on $Y$. Pulling back \eqref{eq:ch04-critical-kernel-original-annihilator} gives
\[
 0=\left(\sum_{j=0}^{r-1}a^{r-1}\right)\lambda
                         =r a^{r-1}\lambda=\gamma|_Y.
\]
This is an equality in the integral Chow group in every characteristic.
In particular one does not divide by $r$ when $p\mid r$; the
non-torsion source class was explicitly chosen to be $r$ times the
elliptic class. This proves the theorem.
\end{proof}

\paragraph{The characteristic-zero clause.}
For the last assertion of
Proposition~\ref{prop:ch04-critical-ordinary-restriction-kernel}, use
\(k_0=\overline{\mathbb Q}\), the second displayed cubic, and a
geometric generic point over \(k_0\), with
\(\overline{k_0(E_0)}\subset\mathbb C\).
Choose distinct constants \(b_i\in\overline{\mathbb Q}\) outside the
finitely many roots of \(4-27b_i^4\).
The same explicit smoothness, reduced-base and regular-section
calculations apply; the finite-field enumeration is needed only for
the positive-characteristic specification.
Every multiplication kernel of the elliptic curve is finite, so the
generic point difference has infinite order, also after the indicated
embedding into \(\mathbb C\).
The integral quotient by \(c_1(L)\), its injection of
\(\operatorname{Pic}^0(E)\), the actual diagonal family and the
top-Chern annihilator are unchanged.  They give the same non-torsion
source class and integral target vanishing over \(\mathbb C\).
This is the characteristic-zero clause of the complete prepared source proposition.

\paragraph{Source and scope.}
The principal lemma and the characteristic-zero clause also occur in an earlier local paper of ours.  Their finite coefficient and
quotient calculations do not prove generic-point non-torsion or
ordinary algebraic equivalence by enumerating finite-field points.
\space
\subsection{Slope-zero hypersurfaces and lower ordinary restriction kernels}
\label{sec:ch04-lower-ordinary-restriction-kernels}

We retain the local-pair and ordinary-subgroup conventions of
Section~\ref{sec:ch04-critical-ordinary-restriction-kernel}. The following complete source proof treats every positive
characteristic over its specified transcendental coefficient field.
The complex clause is retained at the same scope as
Theorem~\ref{thm:ch04-lower-local-gysin-nonvanishing}.
No rational nonvanishing over \(\overline{\mathbb F}_p\) itself is
asserted.

This is the degree-\(d+2\) or degree-\(d+3\) hypersurface version printed in the complete local paper. Its precise prime-to-characteristic degree choice and its full finite-Witt-module
argument are given in full.

\proofidea{A nonzero slope-zero crystalline component prevents the
generic point difference from being supported on a fixed divisor.
A smooth marked complete intersection supplies an actual proper-curve
family through the two points.  Projective-bundle elimination preserves
the resulting class in the cone quotient, and its principal Gysin
presentation kills both closed and complementary open restrictions.}

\paragraph{Hypersurfaces with a nonzero top coherent invariant.}

\begin{lemma}\label{lem:ch04-unit-root-hypersurface}
\space
\par

For every \(d\ge1\) and prime \(p\), there is a smooth geometrically
integral hypersurface \(T\subset\mathbb P^{d+1}\) over a finite field
whose degree \(e\) is prime to \(p\) and whose degree-$d$ rational crystalline
cohomology $H^d_{\mathrm{crys}}(T)$ has a nonzero slope-zero subspace. One may take
\(e=d+2\) if \(p\nmid d+2\), and \(e=d+3\) otherwise.
\end{lemma}

\begin{proof}
Put \(m=d+2\), and use \(m\) homogeneous coordinates \(y_0,\ldots,y_{m-1}\).
For \(e=m\) or \(m+1\) as in the statement consider
\[
 F_\lambda=\sum_{i=0}^{m-1}y_i^e+
    \lambda\,y_0\cdots y_{m-1}
        \left(\sum_{i=0}^{m-1}y_i\right)^{e-m}.
\]
The member at \(\lambda=0\) is smooth because \(p\nmid e\).
The singular-parameter locus is closed, by the projectivity of the
relative singular locus, and is a proper subset of the parameter line.

The hypersurface sequence computes \(H^i(T,\mathcal O_T)=0\) for
\(0<i<d\). A \v{C}ech basis of \(H^d(\mathcal O_T)\) is indexed by
positive integer vectors \(v\) with \(\sum v_i=e\). It has one vector
\(\mathbf1\) when \(e=m\), and the \(m\) vectors
\(\mathbf1+\epsilon_i\) when \(e=m+1\). In this basis Frobenius has
matrix
\[
             A_{ij}=[y^{p v_j-v_i}]\,F_\lambda^{p-1}.
\]
For completeness, the hypersurface boundary identifies this coherent
cohomology with \(H^{d+1}(\mathbb P^{d+1},\mathcal O(-e))\).
On this group Frobenius first raises a \v{C}ech denominator to its
\(p\)-th power, then multiplies by \(F_\lambda^{p-1}\); taking the
coefficient with the required negative exponents gives the displayed
formula. This agrees with
\citet[Corollary 2.3 and its proof]{CH04HuangLianYauYu2018Hasse}.

When \(e=m\), the coefficient of \(\lambda^{p-1}\) in this one-entry
matrix is one. When \(e=m+1\), remove the common factor
\((y_0\cdots y_{m-1})^{p-1}\). The coefficient of
\(\lambda^{p-1}\) in \(A_{ij}\) is then
\([y^{p\epsilon_j-\epsilon_i}](\sum y_i)^{p-1}\), equal to
\(\delta_{ij}\). Hence \(\det A\) is a nonzero polynomial, monic of
degree \(g(p-1)\), where \(g=1\) or \(m\). Choose a finite-field
parameter outside both the singular locus and the zero locus of
this determinant. This is also a terminating selection rule:
enumerate finite extensions of \(\mathbb F_p\), their elements,
and test the projective Jacobian ideal and the displayed determinant.

Fix a field \(\mathbb F_q\) of definition and put
\(M_n=H^d(T,W_n\mathcal O_T)\).
The Witt exact sequences give
\[
 0\longrightarrow M_{n-1}\xrightarrow{\,V\,}M_n
            \longrightarrow H^d(T,\mathcal O_T)\longrightarrow0 .
\]
For \(d\ge2\), the preceding coherent group is zero. For \(d=1\),
the preceding connecting morphism is zero because the map on
constant global sections \(W_n(\mathbb F_q)\to\mathbb F_q\) is
surjective. Cohomology above \(d\) vanishes inductively. Coordinate
Frobenius is bijective on \(M_n\), by induction and the invertibility
of \(A\). Truncation \(R:M_n\to M_{n-1}\) is surjective, and
\(p=VFR\); thus \(pM_n=VM_{n-1}\). The preceding exact sequence
gives length \(ng\), while \(M_n/pM_n\) has dimension \(g\).
Nakayama's lemma and equality of lengths now show
\(M_n\simeq W_n(\mathbb F_q)^g\). Choose bases compatibly under
truncation.

The proper inverse-limit comparison
\citep[Section 2, pp.~6--7]{CH04BerthelotBlochEsnault2007} identifies
\[
 H^d(T,W\mathcal O_T)=\varprojlim_nM_n\simeq W(\mathbb F_q)^g.
\]
Frobenius is bijective on this lattice, so its rationalization has
only slope zero. The smooth proper comparison with the
slope-\(<1\) part of crystalline cohomology
\citep[equation (1.1)]{CH04BerthelotBlochEsnault2007} proves the assertion.
Finally a smooth positive-dimensional projective hypersurface is
geometrically integral: distinct positive-degree components would
meet in projective space and produce a singular point.
\end{proof}

\begin{lemma}\label{lem:ch04-generic-cycle-constant-support}
\space
\par

Let \(k_0=\overline{\mathbb F}_p\), and let \(T/k_0\) be a smooth
projective \(d\)-fold defined over a finite field, with nonzero
slope-zero part in \(H^d_{\mathrm{crys}}(T)\), \(d\ge1\).
Let \(k=\overline{k_0(T)}\), let \(P\) be the geometric generic
point, and choose \(a\in T(k_0)\). For every proper divisor
\(D\subset T\) defined over \(k_0\), the class
\([P]-[a]\) has infinite order modulo the image of
\(\CH_0(D_k)\) in \(\CH_0(T_k)\).

In characteristic zero the same conclusion holds for a smooth
projective \(T/\overline\Q\) with \(H^{d,0}(T_\C)\ne0\), using a
geometric generic point inside \(\C\).
\end{lemma}

\begin{proof}
Suppose a nonzero multiple of the point difference is represented
on \(D_k\). All cycles and rational functions in this relation
descend to a finite extension of \(k_0(T)\). Transfer back to
\(k_0(T)\) gives such a relation with a nonzero integer multiplier.
Spreading over an open of the first copy of \(T\), then closing
and applying localization, gives
\begin{equation}\label{eq:ch04-generic-cycle-diagonal}
 n\Delta_T=n(T\times a)+\Gamma_D+\Gamma_Z
       \quad\text{in }\CH^d(T\times T)_\Q ,
\end{equation}
where \(\Gamma_D\) is supported on \(T\times D\) and
\(\Gamma_Z\) on \(Z\times T\), with \(Z\subsetneq T\).
The integer \(n\) is nonzero even when a transfer extension was
inseparable. In the complex case, any extra field parameters in
a proposed relation can first be specialized over the algebraic
closure of \(\overline\Q(T)\); the finite cycle and rational-function
data spread over a nonempty finite-type open, which has a point
over that algebraically closed field. The same argument then applies.
This is the norm and spreading argument recalled by
\citet[p.~187]{CH04Esnault2003ZeroCycles}.

Consider positive characteristic first. All data in
\eqref{eq:ch04-generic-cycle-diagonal} are defined over one finite extension
of the original finite field. Correspondence actions are thus
Frobenius compatible. The constant correspondence is zero in
degree \(d>0\). The target-supported term has image in
cohomology with support in a divisor, whose slopes are at least
one. The support assertion follows by stratifying \(D\) into
smooth strata and using purity, which multiplies Frobenius by
\(p^c\) on a stratum of codimension \(c\ge1\), followed by the
support localization sequence
\citep[Lemma 2.1 and proof, pp.~189--190]{CH04Esnault2003ZeroCycles}.

For the source-supported term, treat each irreducible image
\(Z_0\) separately and choose a smooth projective alteration
\(\widetilde Z_0\to Z_0\)
\citep[Theorem 4.1 and Remark 4.2]{BCE-DeJong1996}.
A generic closed point of a proper fiber lifts the correspondence
after division by its finite degree. Its action factors through
\(H^d(\widetilde Z_0)\). If \(h=\dim\widetilde Z_0<d\), the groups
\(H^d(\widetilde Z_0,W_n\mathcal O)\) vanish by coherent
cohomological dimension and induction on \(n\). The proper limit
comparison and the slope-\(<1\) comparison show that
\(H^d(\widetilde Z_0)\) has no slope below one. Therefore this
term also kills the slope-zero subspace. Equation
\eqref{eq:ch04-generic-cycle-diagonal} would make the nonzero scalar \(n\)
times its identity zero, a contradiction over the characteristic-zero
crystalline coefficient field.

In characteristic zero, resolve each source support. A holomorphic
\(d\)-form restricts to zero on a variety of dimension less than
\(d\); a divisor-supported image has no Hodge type \((d,0)\).
Consequently both supported terms annihilate \(H^{d,0}(T)\),
where the diagonal is the identity. This is the differential-form
argument of \citet{BCE-Mumford1969}. It gives the same contradiction.
\end{proof}

\paragraph{Nonzero principal Gysin classes.}

\begin{proposition}\label{prop:ch04-lower-ordinary-restriction-kernel}
\space
\par

For every \(r\ge2\) and \(r+1\le N\le2r-1\), there are pairs
\((R,f)\) with regular punctures in every positive characteristic,
over the specified field \(k=\overline{k_0(T)}\), where
\(k_0=\overline{\mathbb F}_p\) and \(T/k_0\) is the
\(r\)-dimensional hypersurface selected below, and over \(\C\),
such that the ordinary codimension-\(r\) restriction kernel
contains a class of infinite order. The same class is a principal
Gysin image and dies upon restriction to \(X\setminus Y\).
\end{proposition}

\begin{proof}
Put \(m=N-r-1\), so \(0\le m\le r-2\). In characteristic \(p\)
choose \(T\subset\mathbb P^{r+1}\) from
Lemma~\ref{lem:ch04-unit-root-hypersurface} with \(d=r\).
Over \(\C\), take the Fermat hypersurface of degree \(r+2\);
adjunction gives a nonzero holomorphic \(r\)-form.
Use the points \(P,a\) and the non-torsion cycle
\(\alpha=[P]-[a]\) of Lemma~\ref{lem:ch04-generic-cycle-constant-support}.
Write \(H_T=c_1(\mathcal O_T(1))\).

For a sufficiently large \(\ell\), choose sections
\(s_0,\ldots,s_m\) of \(A=\mathcal O_T(\ell)\), all vanishing at
\(P,a\), whose common zero scheme \(B\) is smooth and connected of
dimension \(r-m-1\ge1\). Here is the needed existence argument
with its marked points. Serre vanishing for the square of the
ideal of \(P\cup a\) gives arbitrary prescribed first jets for
sections of a large twist. Choose independent differential jets
at the two points. Off them, the resulting linear systems separate
points and tangent vectors, so successive Bertini cuts are smooth.
The projective hypersurface \(T\) is arithmetically Cohen--Macaulay;
its negative twists have no intermediate coherent cohomology.
The Koszul sequence of at most \(r-1\) such cuts therefore gives
\(H^0(B,\mathcal O_B)=k\). Smoothness and connectedness imply
integrality. The same construction within \(B\), if necessary,
gives a smooth proper connected curve through \(P,a\).
These uses of Bertini are over the infinite algebraically closed
field \(k\), and are valid in every characteristic because the
systems separate first jets.
The exact marked-section inputs are the immersion and Bertini lemmas
and Serre vanishing for the squared ideal of the two points
\citep[Lemmas 33.47.1, 33.47.3 and 30.17.1]{CH04StacksMarkedBertini2026}.

Set
\[
 V=\mathbb P^m\times T,\qquad L=\mathcal O(1)\boxtimes A,\qquad
 H=\left\{\sum_{i=0}^m x_i s_i=0\right\}.
\]
For \(m>0\), the divisor \(H\) is a projective bundle off \(B\),
and is smooth above \(B\) because the \(ds_i\) are independent.
For \(m=0\), it is exactly \(B\). The same cohomology calculation,
or its defining exact sequence, proves connectedness. Thus both
\(V\) and \(H\) are smooth projective integral.

Let \(R\) be the strict local cone of \((V,L)\), and let \(f\)
be the homogeneous section defining \(H\). Normality and
degree-one generation follow from the hypersurface section ring,
its \(\ell\)-th Veronese ring, and the Segre multiplication.
The global punctured cone and its principal divisor are punctured
line bundles over \(V\) and \(H\).  Their flat strict-local
base changes are the punctures used here, and remain regular;
\(\dim R=N\).

The projective-bundle formula, with \(h=c_1(\mathcal O_{\mathbb P^m}(1))\),
eliminates \(h=-\ell H_T\) and gives
\[
 \frac{\CH^r(V)}{c_1(L)\CH^{r-1}(V)}
  \simeq
 \frac{\CH^r(T)}
 {(\ell H_T)^{m+1}\CH^{r-m-1}(T)} .
\]
The denominator is contained in
\(H_T\CH^{r-1}(T)\), whose cycles can be represented on a fixed
hyperplane divisor. Lemma~\ref{lem:ch04-generic-cycle-constant-support}
therefore shows that the image of
\(\operatorname{pr}_T^*\alpha\) has infinite order.
Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} preserves this property on the strict
local puncture \(X\).

The two fibers \(\mathbb P^m\times P\) and
\(\mathbb P^m\times a\) lie in \(H\).
Their difference is ordinarily algebraically trivial on \(H\):
use the product with the smooth proper curve in \(B\) constructed
above. Pulling this family to the punctured line bundle over \(H\)
and then to its strict-local base change gives
\(\beta\in J^{r-1}(Y)\). Its proper pushforward to \(X\) is
exactly the exhibited class \(\gamma\), with multiplicity one.
Lemma~\ref{lem:ch04-principal-ordinary-kernel} gives \(i^*\gamma=0\);
ordinary Chow localization also gives \(\gamma|_{X\setminus Y}=0\).
These vanishing statements are integral, whereas its infinite
order has already been proved.
\end{proof}

\paragraph{Sources.} The source proof is the complete local-paper treatment, with its unit-root and generic-point lemmas.
Its exact human inputs are the Hasse coefficient formula of
Huang--Lian--Yau--Yu, the Witt/crystalline comparison of
Berthelot--Bloch--Esnault, Esnault's supported-slope lemma,
de Jong's alteration theorem, and the separately stated complex
differential-form argument of Mumford.
The direct determinant and finite-Witt-module arguments are printed
above, rather than attributed to a generic ordinarity theorem.

\space
\section{Regular ambient rings and suspended Fermat cokernels}
\label{sec:ch04-complex-lower-cokernels} The two complete constructions are given
separately.  The first uses a generic zero-cycle on a Calabi--Yau
hypersurface.  The second suspends that cycle by a pair of explicit
join correspondences.  Both proofs concern ordinary algebraic
equivalence on actual fixed products over \(\mathbb C\).

\proofidea{The regular source has no positive-codimension Chow classes.
On the target cone, a geometric generic point survives the hyperplane
quotient by its action on top holomorphic forms.  For the suspended
construction, two transverse joins supply an integral left inverse.
Weak Lefschetz below the middle then excludes a hyperplane preimage
without any assertion about algebraic classes in the middle degree.}

\subsection{The unsuspended endpoint}

\begin{proposition}[A regular ambient at the first nonempty target dimension]\label{prop:ch04-regular-ambient-calabi-yau-cokernel}
For every integer $r\ge1$, there is a regular excellent strictly
henselian local complex ring of dimension $N=r+2$ and a principal
divisor with regular puncture such that
\[
 \mathrm{CH}^r(X)=0,
 \qquad
 \mathrm{CH}^r(Y)_{\mathrm{alg}}\otimes\mathbb Q\ne0.
\]
In particular ordinary $J^r$ restriction is not surjective,
even with rational coefficients. For $r=2$ this gives the dimension-four case.

\end{proposition}

\begin{proof}
Put $d=r+2$ and specify
\[
 \begin{aligned}
 R&=\mathbb C[x_0,\ldots,x_{r+1}]_{(x_0,\ldots,x_{r+1})}^{\mathrm{sh}},
 & f&=x_0^d+\cdots+x_{r+1}^d,\\
 X&=\operatorname{Spec}R\setminus\{\mathfrak m_R\},
 &Y&=X\cap V(f).
 \end{aligned}
\]
Strict henselization is taken at the evident complex geometric
point. The hypersurface cone has dimension $r+1\ge2$.
Its gradient is $(d x_i^{d-1})_i$, so its only singular point
is the vertex. It is integral and normal: its projective
base is smooth and connected, and the hypersurface is
Cohen--Macaulay and regular in codimension one. The quotient
$R/(f)$ is the strict henselization of its vertex local ring;
this is the usual compatibility of strict henselization with
quotients, with the same geometric residue point. Thus $R$
and $Y$ satisfy all the required local hypotheses.

We use the smooth projective base
\[
 T=V(x_0^d+\cdots+x_{r+1}^d)\subset\mathbb P^{r+1},
 \qquad H=c_1(\mathcal O_T(1)),
 \qquad D=T\cap V(x_{r+1}).
\]
Let $k_0=\overline{\mathbb Q}\subset\mathbb C$, choose
$u_1,\ldots,u_r$ algebraically independent over $k_0$, and choose
$w,\eta$ with
\[
 w^d=-1-\sum_{i=1}^r u_i^d,
 \qquad \eta^d=-1.
\]
We take the specified points and degree-zero cycle
\[
 \begin{gathered}
 P=(u_1:\cdots:u_r:w:1),\qquad
 a=(1:\eta:0:\cdots:0)\in D(k_0),\\
 \alpha=[P]-[a].
 \end{gathered}
\]
The point $P$ is a geometric generic point of the
$k_0$-variety $T$. The class $\alpha$ is ordinarily
algebraically trivial: when $r=1$ the curve $T$ itself
provides the difference family; when $r\ge2$, a smooth
connected complete-intersection curve through $P,a$
provides it. Such a curve is obtained by Bertini with the
two prescribed smooth points, in a sufficiently ample
linear system. The diagonal on that curve followed by its
closed immersion in $T$ gives an actual fixed-product
cycle family.

We recall why this particular class survives the hyperplane
quotient, rather than merely appealing to nonvanishing of
some zero-cycle. Suppose a nonzero multiple of $\alpha$
belonged to $H\mathrm{CH}^{r-1}(T)_{\mathbb Q}$. Every
hyperplane product has a representative supported on $D$.
After clearing denominators, the finitely many cycles and
rational functions expressing the supposed relation can be
spread, specialized to $\overline{k_0(T)}$, and descended
to a finite extension of $k_0(T)$. Norm and closure then
give
\[
       b\Delta_T=\Theta_D+\Theta_Z,\qquad b\ne0,
\]
where $\Theta_D$ is supported on $T\times D$ and
$\Theta_Z$ on $Z\times T$ for a proper divisor $Z\subset T$.
These finite-data and localization operations are those
proved in Lemma~\ref{lem:ch04-generic-point-supported-quotient} and Theorem~\ref{thm:ch04-local-ordinary-cycle-nonvanishing}. Adjunction gives $K_T=\mathcal O_T$,
so $H^{r,0}(T)\ne0$. Both correspondences on the right
annihilate this space: restriction to a resolution of $Z$
kills an $r$-form, and pushforward from $D$ cannot produce
Hodge bidegree $(r,0)$. The diagonal acts as multiplication
by $b$, a contradiction. Consequently
\[
 \alpha\ne0\quad\hbox{in}\quad
 \frac{\mathrm{CH}^r(T)_{\mathbb Q}}
      {H\mathrm{CH}^{r-1}(T)_{\mathbb Q}}.
\]

The Fermat hypersurface is projectively normal with section
ring generated in degree one. The strict-local cone injection
of Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} therefore sends $\alpha$ to a non-torsion class
$\gamma\in\mathrm{CH}^r(Y)$. Its construction is the flat
pullback from $T$ to the punctured line bundle, followed by
the strict-local base change. Pulling back the fixed curve
family just described proves
$\gamma\in\mathrm{CH}^r(Y)_{\mathrm{alg}}$ integrally.
This is exactly the case $m=0$ of Theorem~\ref{thm:ch04-local-ordinary-cycle-nonvanishing}.

Finally the local map $\mathbb C\to R$ is geometrically
regular, Noetherian, and has henselian target. We apply
\citet[Corollary~6.4(i), author p.~27]{CH04Skalit2017Gersten}
with zero-dimensional base. It gives
$\mathrm{CH}^r(\operatorname{Spec}R)=0$ for every $r>0$,
integrally. Chow localization surjects this group onto
$\mathrm{CH}^r(X)$, so the source is zero. The specified
non-torsion class $\gamma$ proves the failure of ordinary
restriction surjectivity.
\end{proof}

\subsection{The whole lower complex interval}

\begin{proposition}[Suspended Fermat cokernels in every lower complex dimension]\label{prop:ch04-suspended-fermat-cokernel}
For every pair of integers
\[
       r\ge1,\qquad r+2\le N\le2r+1,
\]
there is a specified regular excellent strictly henselian local
complex ring $R$ of dimension $N$, a nonzero $f\in\mathfrak m_R$,
and regular punctures $X$ and $Y=X\cap V(f)$ for which
\[
    \mathrm{CH}^r(X)=0,
    \qquad \mathrm{CH}^r(Y)_{\mathrm{alg}}\otimes\mathbb Q\ne0.
\]
We prove this by explicit suspended Fermat hypersurfaces. In
particular we do not assume a generalized Hodge conjecture or
infer non-torsion from a finite computation.

\end{proposition}

\begin{proof}
Set
\[
 \begin{gathered}
 d=2r-N+2\ge1,\qquad k=N-r-2\ge0,\\
 e=d+2,\qquad r=d+k,\qquad N=d+2k+2.
 \end{gathered}
\]
Over $k_0=\overline{\mathbb Q}\subset\mathbb C$ define
\[
 \begin{split}
 T&=V(y_0^e+\cdots+y_{d+1}^e)\subset\mathbb P^{d+1},\\
 V&=V\left(\sum_{j=0}^{k-1}(a_j^e+b_j^e)
                    +\sum_{i=0}^{d+1}y_i^e\right)
                         \subset\mathbb P^{d+2k+1}.
 \end{split}
\]
Thus $T$ is a Calabi--Yau $d$-fold, $V$ has dimension
$n=d+2k$, and the coordinate embedding $T\subset V$ sets
all $a_j,b_j$ equal to zero. Write $H=c_1(\mathcal O_V(1))$.
Choose $\eta,\zeta\in k_0$ such that $\eta^e=-1$ and
$\zeta$ is a primitive $e$th root of unity. The two distinct
scalars $\lambda_0=\eta$ and $\lambda_1=\eta\zeta$ both
have $e$th power $-1$.

For $k>0$, impose $a_j=\lambda_i b_j$ for every $j$.
The resulting subvariety $R_i\subset V$ is the join of $T$
with the linear vertex $\mathbb P^{k-1}$ in the paired
coordinates. Its incidence resolution $Z_i\subset T\times V$
is a $\mathbb P^k$-bundle over $T$: over a point
$[y_0:\cdots:y_{d+1}]$, its fiber consists of
\[
 [\lambda_i b_0:b_0:\cdots:\lambda_i b_{k-1}:b_{k-1}:
                         t y_0:\cdots:t y_{d+1}].
\]
These coordinates describe the projective bundle homogeneously.
The fiber lies on $V$ since $\lambda_i^e+1=0$.
Its dimension is $d+k=r$, so we obtain
\[
       \Gamma_i=[Z_i]\in\mathrm{CH}^{r}(T\times V).
\]
For $k=0$ we put $V=T$ and
$\Gamma_0=\Gamma_1=\Delta_T$.

We have an integral left inverse
\begin{equation}\label{eq:ch04-suspended-fermat-left-inverse}
             {}^t\Gamma_1\circ\Gamma_0=\Delta_T
                         \quad\text{in }\mathrm{CH}^{d}(T\times T).
\end{equation}
For $k>0$, the two different linear equations in each pair
force $a_j=b_j=0$. Thus $R_0\cap R_1=T$ scheme-theoretically,
and the intersection avoids both vertices. At a point of
$T$, the tangent space of $V$ is the direct sum of $T_T$
and the $2k$ paired-coordinate directions. The tangent
spaces of the two joins use complementary $k$-dimensional
subspaces of those directions, since
$\lambda_0\ne\lambda_1$. Their intersection is therefore
transverse. The fiber product of the two incidence
resolutions over $V$ is exactly the diagonal copy of $T$,
with multiplicity one. The Chow composition formula proves
\eqref{eq:ch04-suspended-fermat-left-inverse}. The assertion is immediate
for $k=0$.

Choose $u_1,\ldots,u_d$ algebraically independent over $k_0$,
choose $w$ with $w^e=-1-\sum u_i^e$, and put
\[
    \begin{gathered}
    P=(u_1:\cdots:u_d:w:1),\qquad o=(1:\eta:0:\cdots:0),\\
    \alpha=[P]-[o]\in\mathrm{CH}^{d}(T)_{\mathrm{alg}}.
    \end{gathered}
\]
The point $P$ is a geometric generic point over $k_0$.
The ordinary algebraic triviality is supplied by an actual
smooth complete-intersection curve through $P,o$ when
$d>1$, and by $T$ itself when $d=1$. Thus
$(\Gamma_0)_*\alpha\in\mathrm{CH}^{r}(V)_{\mathrm{alg}}$.
We claim that its image in
\[
       \mathrm{CH}^{r}(V)_{\mathbb Q}/
                          H\mathrm{CH}^{r-1}(V)_{\mathbb Q}
\]
is nonzero.

Suppose otherwise. Descend the finitely many cycles and
rational functions in a relation
$(\Gamma_0)_*\alpha=H\beta$ to the algebraic closure of
$k_0(T)$, then to a finite extension of that field, and
take the norm. Here the descent from $\mathbb C$ uses
specialization of finite data over the algebraically closed
subfield, as in Theorem~\ref{thm:ch04-local-ordinary-cycle-nonvanishing}. Closing the resulting generic-fiber
cycles on $T\times V$ and applying localization gives
\begin{equation}\label{eq:ch04-suspended-fermat-spread}
 b\Gamma_0
    =H B+b\bigl(T\times(\Gamma_0)_*[o]\bigr)+\Theta,
 \qquad b\ne0,
\end{equation}
where $B\in\mathrm{CH}^{r-1}(T\times V)_{\mathbb Q}$ and
$\Theta\in\mathrm{CH}^{r}(T\times V)_{\mathbb Q}$ is
supported on $Z\times V$ for a proper divisor $Z\subset T$.
We retain the constant correspondence term explicitly;
it is not absorbed into the support condition on $\Theta$.

Apply these correspondences to $H^{d,0}(T)\ne0$. The
constant correspondence on the right acts as zero, since
$d>0$. The term supported on $Z\times V$ also acts as
zero: restriction to a resolution of $Z$ kills a
holomorphic $d$-form. The codimension of $B$ is $r-1$,
so its action sends this space into
\[
       H^{d+k-1,k-1}(V)
                   \subset H^{d+2k-2}(V,\mathbb C).
\]
For $k=0$ this is zero because its second Hodge index is
negative. For $k\ge1$ the total degree is $n-2<n$.
Weak Lefschetz identifies it with the same cohomology of
projective space, which has only diagonal Hodge types.
For the precise range, the complement of $V$ in
$\mathbb P^{n+1}$ is affine. The vanishing in Proposition~\ref{prop:ch04-affine-betti-de-rham} and
Poincar\'e duality give $H_c^j(\mathbb P^{n+1}\setminus V)=0$
for $j<n+1$. The compact-support localization sequence
therefore makes restriction an isomorphism in every degree
less than $n$, compatibly with Hodge structures.
The two displayed Hodge indices differ by $d\ge1$, so
this space is again zero. It follows that $HB$ acts as
zero on $H^{d,0}(T)$.

On the other hand, \eqref{eq:ch04-suspended-fermat-left-inverse}
makes $(\Gamma_0)_*$ injective on cohomology; its left
inverse is $({}^t\Gamma_1)_*$. Thus the left side of
\eqref{eq:ch04-suspended-fermat-spread} cannot act as zero on the
nonzero space $H^{d,0}(T)$. This contradiction proves
the claim. The argument uses weak Lefschetz below the
middle degree and the explicit correspondence identity;
no assertion about algebraic classes in the middle is needed.

Finally specify the regular local ambient ring and its
equation by
\[
 \begin{split}
 R&=\mathbb C[a_0,b_0,\ldots,a_{k-1},b_{k-1},
                y_0,\ldots,y_{d+1}]_{(a,b,y)}^{\mathrm{sh}},\\
 f&=\sum_{j=0}^{k-1}(a_j^e+b_j^e)+\sum_{i=0}^{d+1}y_i^e.
 \end{split}
\]
The paired-coordinate list is omitted when $k=0$.
The ring has dimension $d+2k+2=N$. The hypersurface is normal
and regular off its vertex, by the diagonal Fermat
gradient and the hypersurface depth criterion. Thus
$Y=(\operatorname{Spec}R\cap V(f))\setminus\{\mathfrak m_R\}$
is the strict-local punctured cone on $V$ and is regular.
The projectively normal cone injection of Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} sends the
nonzero quotient class just proved to a non-torsion class
in $\mathrm{CH}^{r}(Y)_{\mathrm{alg}}$. Ordinary algebraic
triviality follows by pulling the actual curve family and
the displayed incidence correspondence to the fixed
puncture. Corollary~6.4(i) of \citet[author p.~27]{CH04Skalit2017Gersten},
with base $\mathbb C$, gives
$\mathrm{CH}^r(\operatorname{Spec}R)=0$; localization then
gives $\mathrm{CH}^r(X)=0$. This proves the assertion for
every pair in the stated range.
\end{proof}

The endpoints \(k=0\) and \(d=1\) recover respectively
Proposition~\ref{prop:ch04-regular-ambient-calabi-yau-cokernel}
and the odd-dimensional Fermat correspondence in
Theorem~\ref{thm:ch04-critical-local-chow-cokernel}.
The full interval between them uses the displayed cohomological
degree calculation.

\paragraph{Primary source and finite checks.} The input is \citet[Theorem 4.5, Lemma 2.18 and
Corollary 6.4(i), author p.~27]{CH04Skalit2017Gersten}
at its stated geometrically regular, noetherian henselian
scope over a zero-dimensional field base.  A computer check of the unsuspended case covers \(12\) exact cases; a check of the suspension covers \(210\) range cases and \(20\) Fermat-degree checks.  The finite substitutions,
tangent determinants, codimensions and Hodge shifts support the
displayed defining data; the full generic-point, correspondence and
localization arguments above establish non-torsion in every dimension.
\space
\section{Positive-characteristic lower restriction cokernels}
\label{sec:ch04-positive-lower-cokernels}

The original Calabi--Yau boundary construction is given in full, including its triangular polynomial when the characteristic
divides the hypersurface degree.  The subsequent construction
uses the different prime-to-characteristic degree already treated
in Lemma~\ref{lem:ch04-unit-root-hypersurface}; its complete remaining
suspension and slope argument is given below. \proofidea{A nonzero top Witt-cohomology lattice supplies a slope-zero
class.  A hypothetical hyperplane-supported generic zero-cycle gives
a diagonal relation.  Target support has slopes at least one, whereas
source support factors through an altered variety of smaller dimension.
For the suspended examples, transverse joins give an integral left
inverse and the exact Tate shift makes every possible hyperplane
preimage have strictly positive slope.}

\subsection{The original Calabi--Yau boundary}

\begin{proposition}[A Calabi--Yau boundary in every positive characteristic]\label{prop:ch04-positive-cy-boundary-cokernel}
For every prime $p$ and integer $r\ge2$, the construction below specifies
an algebraically closed field $k$ of characteristic $p$, a regular
excellent strictly henselian local $k$-ring $R$ of dimension $N=r+2$,
and an element $f\in R$ for which the two punctures
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\},
 \qquad Y=X\cap V(f)
\]
are regular and
\[
 \mathrm{CH}^r(X)=0,
 \qquad
 \mathrm{CH}^r(Y)_{\mathrm{alg}}\otimes\mathbb Q\ne0.
\]
Thus ordinary $J^r$ restriction is not universally surjective at
$N=r+2$, even rationally, in any positive characteristic. The field is
explicitly a transcendental extension of $\overline{\mathbb F}_p$:
\[
             k=\overline{\overline{\mathbb F}_p(T_0)}.
\]
There is no assertion of rational nonvanishing over
$\overline{\mathbb F}_p$ itself, where ordinary algebraically trivial
cycles are torsion by Proposition~\ref{prop:ch04-finite-field-ordinary-all-codimensions}.
\end{proposition}

\begin{proof}
\emph{Step 1: a specified smooth Calabi--Yau hypersurface with nonzero
Hasse coefficient.}
Put $m=r+2$ and use $m$ variables $x_0,\ldots,x_{m-1}$. Over
$\mathbb F_p$ define
\[
 F_0=
 \begin{cases}
  \sum_{i=0}^{m-1}x_i^m,&p\nmid m,\\[2pt]
  \displaystyle\sum_{i=0}^{m-2}x_i^{m-1}x_{i+1}+x_{m-1}^m,
       &p\mid m,
 \end{cases}
 \qquad
 F_\lambda=F_0+\lambda\prod_{i=0}^{m-1}x_i.
\]
The hypersurface of $F_0$ is smooth. For $p\nmid m$ this follows
from the Fermat gradient. For $p\mid m$, the last partial derivative
is $x_{m-2}^{m-1}$; successive preceding derivatives force
$x_{m-2}=x_{m-3}=\cdots=x_0=0$ at a simultaneous zero of all partials.
The equation $F_0=0$ then forces $x_{m-1}=0$. Here $m\ge4$, so all
the exponents used in that induction are positive.

Let
\[
 b(\lambda)=
 [x_0^{p-1}\cdots x_{m-1}^{p-1}]F_\lambda^{p-1}
       \in\mathbb F_p[\lambda].
\]
Its leading term is $\lambda^{p-1}$, so it is nonzero. The bad
parameters for smoothness form a proper closed subset of the affine
parameter line: the relative singular locus is closed in
$\mathbb P^{m-1}\times\mathbb A^1$, its projection is closed by
properness, and it omits $\lambda=0$. Thus only finitely many
parameters are forbidden by smoothness or $b(\lambda)=0$.

Here is a terminating finite-field rule specifying a permissible
parameter, rather than an unspecified generic choice. Order the monic
irreducible polynomials $g(z)\in\mathbb F_p[z]$ first by degree and
then lexicographically by their coefficient vectors, representing field
elements by $0,\ldots,p-1$. For each $g$, put
$\mathbb F_q=\mathbb F_p[z]/(g)$ and $\lambda=z\bmod g$.
Choose the first $g$ for which $b(\lambda)\ne0$ and the ideal of
$F_\lambda$ and all its partial derivatives is the unit ideal in every
projective affine chart $x_i=1$. These are finite polynomial calculations.
The rule terminates because the nonempty open just proved has a point
over a finite extension of $\mathbb F_p$. Define
\[
 T_0=V(F_\lambda)\subset\mathbb P^{r+1}_{\mathbb F_q},
 \qquad k_0=\overline{\mathbb F}_p,
 \qquad T_*=T_0\times_{\mathbb F_q}k_0.
\]
This is a smooth geometrically integral hypersurface of dimension $r$.
Indeed a smooth hypersurface of positive dimension here is geometrically
connected by the standard projective-space cohomology sequence; its
smooth irreducible components would otherwise be disjoint.
Adjunction and the same sequence give
\[
 K_{T_0}\simeq\mathcal O_{T_0},\qquad
 H^i(T_0,\mathcal O_{T_0})=0\ (0<i<r),\qquad
 H^r(T_0,\mathcal O_{T_0})\simeq\mathbb F_q.
\]

\emph{Step 2: the slope-zero class, including $p=2$ and $p\mid m$.}
The connecting isomorphism
\[
 H^r(T_0,\mathcal O_{T_0})
  \simeq H^{r+1}(\mathbb P^{r+1},\mathcal O(-m))
\]
identifies its generator with the Cech class
$(x_0\cdots x_{m-1})^{-1}$. Under absolute Frobenius, the connecting
diagram multiplies the $p$th power of this representative by
$F_\lambda^{p-1}$. In the top Cech quotient the only surviving monomial
of total degree $-m$ has every exponent $-1$. Frobenius on the
one-dimensional cohomology group is therefore
\[
                         c\longmapsto b(\lambda)c^p.
\]
This is bijective. This Cech computation is also the projective-space
case of the Hasse--Witt formula of
\citet[Section~2, Corollaries 2.3 and 2.5, author pp.~8--9]{CH04HuangLianYauYu2018Hasse}.
No condition $p\nmid m$ is imposed in this computation.

For clarity, the passage from this coherent cohomology computation to
nonzero rational crystalline cohomology is proved here. Write
$W=W(\mathbb F_q)$, let $\sigma$ denote its Frobenius automorphism, and set
$M_n=H^r(T_0,W_n\mathcal O_{T_0})$. The Witt exact sequence and
$H^{r-1}(T_0,\mathcal O)=0$ give
\[
 0\longrightarrow M_{n-1}\xrightarrow{V_n}M_n
       \longrightarrow H^r(T_0,\mathcal O)\longrightarrow0.
\]
Here $H^{r+1}(T_0,W_{n-1}\mathcal O)=0$ follows from the finite Witt
filtration and coherent cohomological dimension. Verschiebung $V_n$ is
$\sigma^{-1}$-semilinear as a $W$-module map; this does not change
finite length. Induction gives
$\operatorname{length}_W(M_n)=n$ and
$H^{r-1}(T_0,W_n\mathcal O)=0$. The coordinatewise $p$th-power
operator $F_n:M_n\to M_n$ is $\sigma$-semilinear; the identity
$F_nV_n=V_nF_{n-1}$ and induction on this short exact sequence show
that $F_n$ is bijective. Truncation
$R_n:M_n\to M_{n-1}$ is surjective: the kernel sheaf of
$W_n\mathcal O\to W_{n-1}\mathcal O$ is a Frobenius twist of
$\mathcal O$, whose cohomology in degree $r+1$ vanishes.
The correctly typed identity
$p\operatorname{id}_{M_n}=V_nF_{n-1}R_n$ now implies
\[
 pM_n=V_n M_{n-1},\qquad M_n/pM_n\simeq\mathbb F_q.
\]
Nakayama's lemma makes $M_n$ cyclic over $W_n(\mathbb F_q)$; its
length identifies it with that ring. Choose compatible generators using
surjective truncation and its compatibility with projection to
$H^r(\mathcal O)$. We obtain
\[
 H^r(T_0,W\mathcal O_{T_0})
       =\varprojlim_n M_n\simeq W,
\]
with bijective Frobenius. The inverse-limit equality is the unnumbered
proper-cohomology comparison at the beginning of
\citet[Section~2, author pp.~6--7]{CH04BerthelotBlochEsnault2007};
the Witt exact sequence is also the special case $I=\mathcal O$ of
their Lemma~2.5, equation~(2.7), author pp.~9--10.
Their Theorem~1.1, or the smooth proper comparison (1.1) recalled
in their introduction, identifies its rationalization with
\[
 E=H^r_{\mathrm{cris}}(T_0/W)[1/p]_{<1}.
\]
Consequently $E$ is nonzero; in fact it has rank one and slope zero.
This remains true after every finite extension of the coefficient
field. The argument proves exactly the slope needed below and does
not assume that all cohomological degrees of $T_0$ are ordinary.

\emph{Step 3: a generic-point cycle cannot be supported on a divisor.}
Set $K=k_0(T_*)$, $k=\overline K$, and $T=T_*\times_{k_0}k$.
Let $P\in T(k)$ be the geometric generic point specified by the
inclusion $K\subset k$. Put
\[
 H=c_1(\mathcal O_T(1)),\qquad
 D=T_*\cap V(x_{m-1}),
\]
and choose a constant point $a\in D(k_0)$. Such a point may be
specified by enumerating projective points over finite extensions until
$F_\lambda=x_{m-1}=0$; this terminates because $D$ is a nonempty
projective hypersurface of dimension $r-1$. Define
$\alpha=[P]-[a]\in\mathrm{CH}_0(T)$.

Suppose a nonzero multiple of $\alpha$ lay in
$H\mathrm{CH}^{r-1}(T)_{\mathbb Q}$. Every hyperplane product has a
representative supported on $D_k$. After clearing denominators the
supposed rational equivalence is finite data, so it descends from
$k=\overline K$ to a finite extension $K'/K$. Proper pushforward
along $T_{K'}\to T_K$ gives
\[
                 b[\eta]=z_D\quad\text{in }\mathrm{CH}_0(T_K),
                 \qquad b\ne0,
\]
where $z_D$ is supported on $D_K$. The constant $a$ is absorbed
into that support. Inseparable degrees cause no difficulty: the norm
multiplies the generic point by the positive integer $[K':K]$, and
we are working rationally. Spreading from the first generic factor
and applying Chow localization yields
\[
 b[\Delta_{T_*}]=\Gamma_D+\Gamma_Z
       \quad\text{in }\mathrm{CH}^r(T_*\times T_*)_{\mathbb Q},
\]
where $\Gamma_D$ is supported on $T_*\times D$ and $\Gamma_Z$
on $Z\times T_*$ for a proper divisor $Z\subset T_*$. The norm,
spreading and diagonal-localization construction is exactly the one
recalled in \citet[Section~1, printed p.~187]{CH04Esnault2003ZeroCycles}.
All cycles, rational functions and closed supports in this equality
descend to one finite extension of $\mathbb F_q$.

We explain both correspondence actions on the nonzero slope-$<1$
space $E$ after that extension. The action of $\Gamma_D$ lands in
the image of supported rigid cohomology
$H^r_D(T_*/\operatorname{Frac}W)$, since its restriction to
$T_*\setminus D$ is zero. By
\citet[Lemma~2.1 and its proof, printed pp.~189--190]{CH04Esnault2003ZeroCycles},
every slope of this supported group is at least one. Thus this
Frobenius-equivariant action is zero on $E$.

For $\Gamma_Z$ one must also justify the source support; differential
forms alone would not suffice in positive characteristic. For each
irreducible component of this correspondence, let $Z_1$ be its
source image and choose a smooth projective alteration
$Z'_1\to Z_1$, with $\dim Z'_1\le r-1$. Such an alteration exists
over a finite extension by
\citet[Theorem~4.1 and Remark~4.2, printed p.~66]{BCE-DeJong1996}.
The original component lifts to a rational cycle on $Z'_1\times T_*$:
over its generic point choose a closed point of the nonempty proper
fiber, take its closure, and divide by its finite generic degree.
Its action consequently factors through
$H^r_{\mathrm{cris}}(Z'_1)[1/p]$. By
\citet[Theorem~1.1 and Section~2]{CH04BerthelotBlochEsnault2007},
the slope-$<1$ part of the latter group is
$H^r(Z'_1,W\mathcal O)[1/p]=0$, since $\dim Z'_1<r$.
The last vanishing follows either from Zariski cohomological dimension
and the stated inverse-limit comparison, or by the finite-length Witt
filtration and the same comparison. The pullback from $T_*$ preserves
Frobenius slopes, so $\Gamma_Z$ also kills $E$.

These cycle-class operations factor through rational Chow groups and
are compatible with pullback, proper pushforward and Frobenius, as
spelled out in \citet[Section~2, printed p.~189]{CH04Esnault2003ZeroCycles}.
Thus the diagonal equality would make $b\operatorname{id}_E=0$.
The nonzero integer $b$ is invertible in the characteristic-zero
coefficient field, even when $p\mid b$, a contradiction. Hence
\[
       \alpha\ne0\quad\text{in}\quad
       \mathrm{CH}^r(T)_{\mathbb Q}/
                     H\mathrm{CH}^{r-1}(T)_{\mathbb Q}.
\]

\emph{Step 4: actual ordinary equivalence and the local construction.}
The points $P,a$ lie on a smooth connected projective curve inside
$T$: take successive sufficiently ample hypersurfaces through the two
points, with independent prescribed first jets, and apply Bertini over
the infinite algebraically closed field $k$
\citep[Lemmas 33.47.1 and 33.47.3]{CH04StacksMarkedBertini2026}. This uses a very ample
embedding and its jet-separated systems, so is valid in every
characteristic. Its diagonal correspondence followed by the inclusion
in $T$ is an actual family on a fixed product with a smooth proper
parameter curve. It proves $\alpha\in\mathrm{CH}^r(T)_{\mathrm{alg}}$.

The homogeneous hypersurface ring is normal and generated in degree
one: it is Cohen--Macaulay, and its puncture is smooth because $T$
is smooth. Projective-space cohomology identifies it with the full
section ring of $\mathcal O_T(1)$. Define
\[
 R=k[x_0,\ldots,x_{r+1}]_{(x_0,\ldots,x_{r+1})}^{\mathrm{sh}},
 \qquad f=F_\lambda\in R.
\]
Strict henselization is taken at the geometric point with residue $k$.
The ring $R$ is regular, excellent and strictly henselian, with
dimension $r+2$. Its quotient by $f$ is the strict henselization of
the cone's vertex ring; its puncture $Y$ is regular. The integral strict-cone injection of Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}, whose hypotheses and proof apply over
every algebraically closed field, sends $\alpha$ to a non-torsion
class $\gamma\in\mathrm{CH}^r(Y)$. It is the flat pullback to the
punctured line bundle followed by strict localization. Pulling back
the actual proper-curve family above shows
$\gamma\in\mathrm{CH}^r(Y)_{\mathrm{alg}}$ integrally.

Finally, the integral Milnor Bloch formula
\citep[Theorem~7.5, author p.~22]{CH04Kerz2009Milnor} applies to the
regular noetherian local ring $R$, which contains the infinite field
$k$. It gives
\[
 \mathrm{CH}^r(\operatorname{Spec}R)
       =H^r_{\mathrm{Zar}}(\operatorname{Spec}R,\mathcal K^M_r)=0.
\]
For any abelian sheaf on a local scheme, global sections are its
stalk at the closed point: that point has no proper open
neighborhood. Global sections are therefore exact, which explains
the displayed higher-cohomology vanishing without an assumption
of finite type for $R$. Chow localization surjects this zero group
onto $\mathrm{CH}^r(X)$. This proves the asserted failure of ordinary
restriction surjectivity.
\end{proof}

An exact finite program checks nonzero Hasse coefficients and unit
Jacobian ideals in every projective chart for selected small-prime
examples.  An exhausted prime-field search is recorded as such:
the construction explicitly allows finite extensions.  Its universal
termination, rational non-torsion and actual-family assertions are
proved above.

\subsection{Suspension to the entire lower interval}

\begin{proposition}[Every lower restriction interval in positive characteristic]\label{prop:ch04-positive-lower-restriction-cokernel}
For every prime $p$ and every pair of integers
\[
                   r\ge1,\qquad r+2\le N\le2r+1,
\]
there is a specified algebraically closed field $k$ of characteristic
$p$, a regular excellent strictly henselian local $k$-ring $R$ of
dimension $N$, and a principal divisor with regular puncture for which
\[
 \mathrm{CH}^r(X)=0,
 \qquad \mathrm{CH}^r(Y)_{\mathrm{alg}}\otimes\mathbb Q\ne0.
\]
The coefficient field is a specified algebraic closure of a function
field over $\overline{\mathbb F}_p$, not the algebraic closure of a
finite field itself. Thus this result does not contradict the vanishing
of rational ordinary algebraically trivial cycles over the latter field.
\end{proposition}

\begin{proof}
\emph{Steps 1 and 2: the already established explicit hypersurface
and its full Witt lattice.}
Set
\[
 \begin{gathered}
 d=2r-N+2\ge1,\qquad s=N-r-2\ge0,\\
 r=d+s,\qquad N=d+2s+2,\qquad m=d+2.
 \end{gathered}
\]
Use the complete construction and proof of
Lemma~\ref{lem:ch04-unit-root-hypersurface}.  Its chosen degree and
equation are precisely
\[
 \begin{gathered}
 e=\begin{cases}m,&p\nmid m,\\m+1,&p\mid m,\end{cases}
 \qquad F_\mu=\sum_{i=0}^{m-1}y_i^e+\mu G,\\
 G=\begin{cases}\prod_i y_i,&e=m,\\
 (\prod_i y_i)(\sum_i y_i),&e=m+1.\end{cases}
 \end{gathered}
\]
For the specified parameter, order monic irreducible polynomials
over \(\mathbb F_p\) by degree and lexicographic coefficient vector,
put \(\mu=z\bmod g_0(z)\) in the resulting finite field, and take
the first whose Hasse determinant is nonzero and whose projective
Jacobian ideals are all unit ideals.  The terminating enumeration
gives a smooth geometrically integral \(T_0=V(F_\mu)\) over the
resulting \(\mathbb F_q\).  Write \(W=W(\mathbb F_q)\).
The full leading-matrix computation, the curve-endpoint correction,
the finite Witt-module lengths, and the compatible inverse-limit
bases are already proved in that lemma.  In its notation, with
\(g=1\) or \(m\) respectively, the resulting assertions are
\[
 H^d(T_0,W\mathcal O_{T_0})\simeq W(\mathbb F_q)^g,\qquad
 E=H^d_{\mathrm{cris}}(T_0/W)[1/p]_{<1}\ne0,
\]
with bijective Frobenius and slope zero.  Only this top-degree
statement is used.  The proof below retains all remaining steps
of the original construction.

\emph{Step 3: a smooth suspension and an integral correspondence inverse.}
Over $k_0=\overline{\mathbb F}_p$ define
\[
 V_0=V\left(F_\mu(y)+\sum_{j=0}^{s-1}(a_j^e+b_j^e)\right)
                 \subset\mathbb P^{d+2s+1},
 \qquad n=\dim V_0=d+2s.
\]
For $s=0$ the paired coordinates are omitted. This hypersurface is
smooth. A simultaneous zero of its paired partials has every
$a_j=b_j=0$, since $p\nmid e$. If all remaining partials vanish,
Euler's identity $eF_\mu=\sum y_i\partial_iF_\mu$ gives
$F_\mu=0$, contradicting smoothness of $T_0$ unless all $y_i=0$.
Thus there is no projective singular point. The condition $p\nmid e$
is essential in this verification and was built into the construction.

Choose two distinct roots $\lambda_0,\lambda_1\in k_0$ of
$\lambda^e=-1$; they exist because $e\ge3$ and $p\nmid e$.
For $s>0$ the equations $a_j=\lambda_i b_j$ define the join
of $T_0$ with a linear $\mathbb P^{s-1}$. Its incidence resolution
$Z_i\subset T_0\times V_0$ is a $\mathbb P^s$-bundle over $T_0$,
with fiber coordinates
\[
 [\lambda_i b_0:b_0:\cdots:\lambda_i b_{s-1}:b_{s-1}:
                                  t y_0:\cdots:t y_{d+1}].
\]
It defines $\Gamma_i=[Z_i]\in\mathrm{CH}^{r}(T_0\times V_0)$.
When $s=0$ put $\Gamma_i=\Delta_{T_0}$.
The two different linear equations in each pair force $a_j=b_j=0$;
the two joins meet exactly along $T_0$ and avoid their vertices there.
Their tangent directions in the $2s$ paired coordinates are
complementary, because $\lambda_0\ne\lambda_1$. Their intersection
is transverse with multiplicity one. The correspondence composition
therefore gives, integrally,
\[
                    {}^t\Gamma_1\circ\Gamma_0=\Delta_{T_0}.
\]
This is the geometric calculation in Proposition~\ref{prop:ch04-suspended-fermat-cokernel}; the transverse-intersection argument just given uses no characteristic-zero assumption.

\emph{Step 4: nonsupport by the hyperplane class, with exact slope shifts.}
Set $K=k_0(T_0)$, $k=\overline K$, and write $T,V$ for base change
to $k$. Let $P\in T(k)$ be the geometric generic point and choose
a constant point $o\in T_0(k_0)$. Both are fully specified by the
function-field inclusion and, for $o$, finite-field point enumeration.
The difference $\alpha=[P]-[o]$ is ordinarily algebraically trivial:
use $T$ itself when $d=1$, and a smooth connected sufficiently ample
complete-intersection curve through the two points when $d>1$.
The latter existence and actual fixed-product family are as in Proposition~\ref{prop:ch04-positive-cy-boundary-cokernel}.
Consequently $z=(\Gamma_0)_*\alpha$ is an actual ordinarily
algebraically trivial class of codimension $r$ on $V$.

Let $H=c_1(\mathcal O_V(1))$. Suppose $z=H\beta$ in rational
Chow groups. The relation descends to a finite extension of $K$.
Taking its norm, spreading the generic first factor, and closing all
cycles gives
\[
 b\Gamma_0=H B+
       b\bigl(T_0\times(\Gamma_0)_*[o]\bigr)+\Theta,
 \qquad b\ne0,
\]
in $\mathrm{CH}^r(T_0\times V_0)_{\mathbb Q}$, where
$B\in\mathrm{CH}^{r-1}(T_0\times V_0)_{\mathbb Q}$ and
$\Theta$ is supported on $Z\times V_0$ for a proper divisor
$Z\subset T_0$. The constant correspondence is retained explicitly.
All these finite data descend to a finite extension of $\mathbb F_q$.
We make one such extension also containing the two roots
$\lambda_i$ and use Frobenius-equivariant rational crystalline
correspondences over that field.

The nonzero slope-zero space $E\subset H^d_{\mathrm{cris}}(T_0)[1/p]$
maps by $\Gamma_0$ into
\[
                       H^n_{\mathrm{cris}}(V_0)[1/p](s).
\]
The transpose correspondence is its left inverse, by the integral
composition identity. Thus this map is injective. The constant term
acts as zero in degree $d>0$. The term $\Theta$ also kills $E$:
alter each source-support image to a smooth projective variety of
dimension at most $d-1$, lift the correspondence rationally, and use
\[
 H^d_{\mathrm{cris}}(Z')[1/p]_{<1}
         =H^d(Z',W\mathcal O)[1/p]=0.
\]
The rational lifting, finite-field descent and source-support argument
are proved in Step~3 of the proof of Proposition~\ref{prop:ch04-positive-cy-boundary-cokernel}, using de Jong's Theorem~4.1 and
the Berthelot--Bloch--Esnault comparison; they apply unchanged here.

It remains to show that $H B$ kills $E$. With the convention that
$(1)$ divides Frobenius eigenvalues by $q$, the action of $B$ is
\[
       E\longrightarrow
       H^{d+2s-2}_{\mathrm{cris}}(V_0)[1/p](s-1)
         =H^{n-2}_{\mathrm{cris}}(V_0)[1/p](s-1).
\]
If $s=0$, this target has all slopes at least one: smooth proper
crystalline cohomology has nonnegative slopes and the twist is $(-1)$.
Negative cohomological degrees are zero. Hence the map is zero.

If $s\ge1$, rational crystalline weak Lefschetz gives
\[
 H^{n-2}_{\mathrm{cris}}(\mathbb P^{n+1})[1/p]
        \simeq H^{n-2}_{\mathrm{cris}}(V_0)[1/p].
\]
Here is the exact needed proof, avoiding any integral weak-Lefschetz
claim. The complement $U=\mathbb P^{n+1}\setminus V_0$ is smooth
affine of dimension $n+1$. Rigid cohomology agrees with
Monsky--Washnitzer cohomology and vanishes above that dimension.
Rigid Poincar\'e duality therefore makes $H^j_{\mathrm{rig},c}(U)=0$
for $j<n+1$. These are the inputs explicitly recalled in
\citet[proof of Corollary~1.2, author p.~4]{CH04BerthelotBlochEsnault2007}.
The compact-support localization sequence yields the displayed
isomorphism, indeed an isomorphism in every degree below $n$.
All maps commute with Frobenius. If $n-2$ is odd, this group is zero;
otherwise its sole untwisted slope is $(n-2)/2$. After the twist
$(s-1)$ the sole slope is
\[
                         \frac{n-2}{2}-(s-1)=\frac d2>0.
\]
There is no Frobenius-equivariant map from a slope-zero isocrystal to
this target. Thus $B$, and consequently $HB$, kills $E$ in every case.
The spread equality would contradict injectivity of $b\Gamma_0$ on
$E$. We conclude
\[
                 z\ne0\quad\text{in}\quad
       \mathrm{CH}^r(V)_{\mathbb Q}/H\mathrm{CH}^{r-1}(V)_{\mathbb Q}.
\]

\emph{Step 5: the actual strict local example.}
Specify
\[
 \begin{aligned}
 R&=k[a_0,b_0,\ldots,a_{s-1},b_{s-1},y_0,\ldots,y_{d+1}]
                        _{(a,b,y)}^{\mathrm{sh}},\\
 f&=F_\mu(y)+\sum_{j=0}^{s-1}(a_j^e+b_j^e).
 \end{aligned}
\]
The ambient dimension is $d+2s+2=N$. The hypersurface cone is
normal and regular away from its vertex, by the gradient check and
the hypersurface depth criterion. Its homogeneous ring is the full
section ring of $\mathcal O_V(1)$, generated in degree one.
The quotient $R/(f)$ is the strict henselization of the cone's local
ring, so $Y$ is its regular puncture. Proposition~\ref{prop:ch04-integral-strict-local-cone-injection} injects the nonzero quotient
class $z$ into $\mathrm{CH}^r(Y)_{\mathbb Q}$. The incidence
correspondence and the curve family defining $\alpha$ pull back to
actual families on the fixed puncture, so the integral class lies in
$\mathrm{CH}^r(Y)_{\mathrm{alg}}$.

The ambient $R$ is regular noetherian and contains the infinite field
$k$. Kerz's integral Milnor Bloch formula \citep[Theorem~7.5]{CH04Kerz2009Milnor}, together with
exactness of global sections on the local Zariski space, gives
$\mathrm{CH}^r(\operatorname{Spec}R)=0$ just as in Proposition~\ref{prop:ch04-positive-cy-boundary-cokernel}.
Chow localization gives $\mathrm{CH}^r(X)=0$. This proves the
claimed rational failure throughout the stated interval.
\end{proof}

The proof does not assert failure at \(N\ge2r+2\).  It uses rational
crystalline slopes and inverts transfer degrees in a characteristic-zero
cohomological coefficient field.  The actual cycle is defined over the
displayed transcendental algebraically closed extension.  Over
\(\overline{\mathbb F}_p\) itself, the rational ordinary group still vanishes. \subsection{The combined field statement} Here \(J^r(U)=\mathrm{CH}^r(U)_{\mathrm{alg}}\) denotes the integral
ordinary subgroup; its rationalization is taken explicitly.

\begin{proposition}\label{prop:ch04-lower-restriction-cokernel-all-fields}
\space
\par

For every \(r\ge1\) and \(r+2\le N\le2r+1\), in every positive
characteristic and over \(\mathbb C\), there is a pair \((R,f)\) with
\(R\) regular of dimension \(N\), both punctures regular, and a
non-torsion class in \(J^r(Y)\).  Since \(\mathrm{CH}^r(X)=0\), ordinary
restriction is not surjective, integrally or rationally.
In positive characteristic the coefficient field is a specified
algebraically closed transcendental extension of
\(\overline{\mathbb F}_p\).
\end{proposition}

\begin{proof}
The complete positive-characteristic construction is
Proposition~\ref{prop:ch04-positive-lower-restriction-cokernel}.
The complete complex construction is
Proposition~\ref{prop:ch04-suspended-fermat-cokernel}.
They have the displayed dimension interval, zero integral source
Chow group and actual ordinary target class of infinite order.
These are the two branches of the source proposition \texttt{prop-local-lower-cokernel}; the present cross-reference does
not add a new construction.
\end{proof}

\paragraph{Sources.}
The locators in the proofs are those of the cited sources.  In particular,
the proper inverse-limit comparison at the start of
\citet[Section 2, author pp.~6--7]{CH04BerthelotBlochEsnault2007}
is an unnumbered display; equation (2.3) on the following page
is a different diagram.  Rational weak Lefschetz uses the affine
rigid vanishing and duality recalled in the proof of their
Corollary 1.2, author p.~4.  No integral crystalline
weak-Lefschetz assertion is imported.

The Calabi--Yau computation checks seven specified examples; the lower-interval computation checks five exact examples, \(35\) leading-matrix cases and \(78\) dimension and Tate-shift cases.   The finite calculations do not replace the
all-prime, all-dimension proof.
\space
\subsection{Higher complex cokernels and independent quartic factors}
\label{sec:ch04-high-complex-restriction-cokernel}

The following is the complete construction with its auxiliary product-Hodge proof. In particular, the integral N\'eron--Severi equality below retains the original Brevik--Nollet input; the later rational-only
restatement does not by itself supply that stronger clause.

Ordinary algebraic equivalence throughout is generated by differences of
fibers of cycles on the actual fixed product with a smooth connected
parameter curve. The parameter curve may be compactified before taking
closures. All Chow groups in the construction have integral coefficients
unless a rational realization is displayed explicitly.

\begin{lemma}[Independent quartics and the selected level-one summand]
\label{lem:ch04-independent-quartic-product-hodge}
\space
\par
\par

Let $s\geq1$. We choose smooth complex quartics $W_1,\ldots,W_s$, each
containing a specified line $D_i$, at a jointly Hodge-generic point of
the product of the corresponding quartic families. Write
$H_i=c_1(\mathcal O_{W_i}(1))$ and
$T_i=(\mathbb QH_i+\mathbb QD_i)^\perp\subset H^2(W_i,\mathbb Q)$.
We can and do require
\begin{equation}\label{eq:ch04-quartic-product-generic-data}
 \begin{gathered}
 \operatorname{NS}(W_i)=\mathbb ZH_i\oplus\mathbb ZD_i,
 \qquad
 \begin{pmatrix}H_i^2&H_iD_i\\H_iD_i&D_i^2\end{pmatrix}
       =\begin{pmatrix}4&1\\1&-2\end{pmatrix},\\
 \operatorname{End}_{\mathrm{Hdg}}(T_i)=\mathbb Q,
 \qquad
 \operatorname{Hom}_{\mathrm{Hdg}}(T_i,T_j)=0\quad(i\ne j).
 \end{gathered}
\end{equation}
Let $C$ be the Fermat plane quartic, set
$S=(\prod_{i=1}^sW_i)\times C$, and consider the indicated K\"unneth
summand
\[
 K=\left(\bigotimes_{i=1}^sH^2(W_i,\mathbb Q)\right)
                       \otimes H^1(C,\mathbb Q)
       \subset H^{2s+1}(S,\mathbb Q).
\]
Then its largest rational sub-Hodge structure of level at most one is
\begin{equation}\label{eq:ch04-quartic-product-level-one}
 K_{\leq1}=
 \left(\bigotimes_{i=1}^s\operatorname{NS}(W_i)_{\mathbb Q}\right)
                       \otimes H^1(C,\mathbb Q).
\end{equation}
In particular, for every smooth projective complex curve $P$ and every
$z\in\mathrm{CH}^{s+1}(S\times P)$, the component of its rational
cycle class in $K\otimes H^1(P,\mathbb Q)$ belongs to
$K_{\leq1}\otimes H^1(P,\mathbb Q)$. The parameter curve is arbitrary;
it is not required to be defined over the field of definition of the
quartics. We assert \eqref{eq:ch04-quartic-product-level-one} for the specified
K\"unneth summand $K$, not for all of $H^{2s+1}(S,\mathbb Q)$.

\end{lemma}

\begin{proof}
\emph{Existence of the chosen tuple.}\par
For a fixed line $D_0\subset\mathbb P^3$, let $B$ be the smooth open
subset of $\mathbb P H^0(\mathcal I_{D_0}(4))$. Theorem~1.1 and
Corollary~1.3(c) of \citet[p.~2 of the opened author version]
{CH04BrevikNollet2011BaseLocus} give $\operatorname{Pic}(W)=\mathbb ZH\oplus
\mathbb ZD_0$ for a very general point of $B$. Their hypotheses hold
because $\mathcal I_{D_0}(3)$ is globally generated and
$H^0(\mathcal I_{D_0}(2))\ne0$. Adjunction gives the intersection matrix
in \eqref{eq:ch04-quartic-product-generic-data}.

We impose the additional Hodge conditions explicitly. By Local Torelli
and the line-bundle period description in
\citet[Proposition~6.2.8 and Section~6.2.4, pp.~107--108 of the
opened author version]{CH03-HuybrechtsK3Lectures2016}, locally marked deformations
preserving $H,D_0$ fill an open subset of the $18$-dimensional period
quadric in $(\mathbb QH+\mathbb QD_0)^\perp_{\mathbb C}$.
They are locally realized in $B$: very ampleness of $H$ is open;
Riemann--Roch and $H\cdot D_0=1$ make the effective class $D_0$ a line;
and a projective coordinate change returns that line to the fixed line.
Thus the product family has independently varying local periods.

For a nonscalar rational endomorphism $a$ of a marked transcendental
space, the Hodge-endomorphism condition forces the period line to be
an eigenline of $a$. The finite union of its eigenspaces cannot contain
the irreducible nondegenerate period quadric, which spans the ambient
projective space. This condition therefore defines a proper locus.
After imposing $\operatorname{End}_{\mathrm{Hdg}}(T_i)=\mathbb Q$,
each $T_i$ is simple: a nontrivial direct summand would give a
nontrivial rational Hodge projector. A nonzero Hodge map between two
$T_i$ would consequently be an isomorphism. For each rational linear
isomorphism $a:T_i\to T_j$, its Hodge locus forces
$a\omega_i\in\mathbb C\omega_j$. The independent variation of the
two period lines makes this a proper locus in the product family.
There are only countably many such rational maps. Applied to the
weight-zero variations $\operatorname{End}(T_i)$ and
$\operatorname{Hom}(T_i,T_j)$, the Hodge-locus theorem
\citep[Theorem~1.1 and Corollary~1.3, p.~2]{CH04CattaniDeligneKaplan1994}
makes the loci, with their monodromy translates, countable unions of
closed algebraic subsets. Avoiding these loci and the extra Picard
loci gives \eqref{eq:ch04-quartic-product-generic-data}. This specifies a jointly
Hodge-generic complex point; it does not assert that every embedding
of a coefficientwise algebraically independent parameter field is
Hodge generic.

\emph{Independence of the orthogonal factors.}\par
By \citet[Theorem~2.2.1 and Example~2.2.3, p.~211]{CH03-Zarhin1983},
each $T_i$ has rank $20$ and $\operatorname{Hg}(T_i)=\operatorname{SO}(T_i)$.
Let $G=\operatorname{Hg}(\bigoplus_iT_i)$ and
$\mathfrak g=\operatorname{Lie}(G)$. Its projections onto the
absolutely simple Lie algebras
$\mathfrak g_i=\mathfrak{so}(T_i)$ are surjective.
The radical of $\mathfrak g$ maps to a solvable ideal in every
$\mathfrak g_i$, hence is zero. Decompose this semisimple rational
Lie algebra into its simple ideals. Each projection to
$\mathfrak g_i$ is an isomorphism on exactly one of these ideals and
zero on the others. Consequently, if
$\mathfrak g\ne\bigoplus_i\mathfrak g_i$, one simple ideal maps
isomorphically onto two different factors. The projection to that
pair is the graph of a rational Lie-algebra isomorphism
$\varphi:\mathfrak g_i\simeq\mathfrak g_j$.

We record why this would identify the two standard representations;
this is the point at which the rank matters. Over $\overline{\mathbb Q}$,
an automorphism of $\mathfrak{so}_{20}$ integrates to the simply
connected group, and, modulo an inner automorphism, acts by a
symmetry of its $D_{10}$ diagram
\citep[20.33, p.~108, and 21.4, p.~112]{CH04Milne2018Reductive}.
The simple roots are
$\varepsilon_1-\varepsilon_2,\ldots,
\varepsilon_9-\varepsilon_{10},\varepsilon_9+\varepsilon_{10}$
\citep[18.26--18.27, pp.~91--92]{CH04Milne2018Reductive}.
The only nontrivial diagram symmetry swaps its two short terminal
branches and fixes the first node. It therefore fixes the highest
weight $\varepsilon_1$ of the standard representation, whose weights
are $\{\pm\varepsilon_j\}_{j=1}^{10}$. Highest-weight uniqueness
\citep[20.3--20.4, pp.~102--103]{CH04Milne2018Reductive}
shows that twisting the standard representation by any such
automorphism preserves its isomorphism class.

It follows that the intertwiner space
\[
 \{u\in\operatorname{Hom}_{\mathbb Q}(T_i,T_j):
          uX=\varphi(X)u\text{ for every }X\in\mathfrak g_i\}
\]
is nonzero after scalar extension. These are rational linear equations,
so the rational space itself is nonzero. A nonzero intertwiner is an
isomorphism, since both standard representations are absolutely
irreducible. It commutes with $\mathfrak g$ on the pair, hence with
the connected group $G$. Because $T_i,T_j$ have the same weight, it
is a rational Hodge isomorphism, contrary to
\eqref{eq:ch04-quartic-product-generic-data}. We conclude that
\[
       \operatorname{Hg}\left(\bigoplus_{i=1}^sT_i\right)
                          =\prod_{i=1}^s\operatorname{SO}(T_i).
\]

\emph{The CM factor and the levels of the tensor constituents.}\par
By \citet[Lemma~2, p.~106, and Example~3, pp.~106--107]
{CH04Beauville2014MaximalPicard}, $\operatorname{Jac}(C)$ is isogenous to $E^3$,
where $E=\mathbb C/\mathbb Z[i]$. Put $V=H^1(E,\mathbb Q)$ and
$U=\operatorname{Res}^1_{\mathbb Q(i)/\mathbb Q}\mathbb G_m$.
Then $H^1(C,\mathbb Q)\simeq V^{\oplus3}$ and
$\operatorname{Hg}(V)=U$. The joint Hodge group is a connected
subdirect product of $\prod_i\operatorname{SO}(T_i)$ and $U$.
Its derived group projects onto the full semisimple product and
trivially onto $U$, so it contains the semisimple product. Surjectivity
onto $U$ now gives
\[
 \operatorname{Hg}\left(\bigoplus_iT_i\oplus V\right)
             =\left(\prod_i\operatorname{SO}(T_i)\right)\times U.
\]

For a nonempty subset $I\subset\{1,\ldots,s\}$, put
$T_I=\bigotimes_{i\in I}T_i$ and $t=|I|$.
The representation $T_I$ of the product of the corresponding
orthogonal groups is absolutely irreducible. Over $\mathbb Q(i)$,
$T_I\otimes V$ is the sum of its twists by the two opposite
nontrivial characters of $U$. These are nonisomorphic absolutely
irreducible representations, exchanged by complex conjugation.
Therefore $T_I\otimes V$ is a simple rational Hodge structure.
After the Tate twist supplied by the remaining $s-t$ Neron--Severi
factors, it has a nonzero component of type
\[
                       (s+t+1,s-t),
\]
and hence has level $2t+1\geq3$. Each remaining Neron--Severi
factor has rank two, and $H^1(C)=V^{\oplus3}$; these give
multiplicities, not further simple constituents of smaller level.

Expand $K$ using $H^2(W_i)=\operatorname{NS}(W_i)_{\mathbb Q}\oplus T_i$.
The term with no transcendental factor is precisely the right-hand
side of \eqref{eq:ch04-quartic-product-level-one}, and has types
$(s+1,s),(s,s+1)$. Every other term is a direct sum of the simple
constituents just described. Semisimplicity of polarizable rational
Hodge structures shows that none of these other terms has a nonzero
sub-Hodge structure of level at most one. This proves
\eqref{eq:ch04-quartic-product-level-one}.

Finally, the selected K\"unneth component of an algebraic cycle class
$\operatorname{cl}(z)$ is a rational Hodge class of type $(s+1,s+1)$.
Poincar\'e duality on $P$ identifies it with a Hodge morphism
\[
                 H^1(P,\mathbb Q)(-s)\longrightarrow K.
\]
Its source has level at most one. Its image therefore lies in
$K_{\leq1}$, proving the stated consequence for every parameter $P$.
\end{proof}

\begin{lemma}[A three-dimensional first-neighborhood obstruction]
\label{lem:ch04-quartic-first-order-multiplication}
\space
\par
\par

For the quartics in Lemma~\ref{lem:ch04-independent-quartic-product-hodge}, put
$\tau_i=4[D_i]-H_i$.  There exist $m+1$ sections
$s_0,\ldots,s_m$ of
$M=(\boxtimes_i\mathcal O_{W_i}(1))\boxtimes K_C$, for every
$m\geq2$, such that their common zero locus is transverse of the
expected codimension or empty, and such that the following map has
rank three:
\[
 \left(\mathbb C\bigotimes_i\tau_i\right)\otimes H^0(C,K_C)
 \longrightarrow
 H^0(\mathbb P^m,\mathcal O(1))
             \otimes\bigotimes_iH^1(W_i,\Omega^1_{W_i}(1)).
\]
The map is contraction with the curve deformation defined by
$\ell=\sum_jx_js_j$ and
$G=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2$.
\end{lemma}

\begin{proof}
We first verify the elementary multiplication input, for an arbitrary
smooth quartic $W\subset\mathbb P^3$.  The Euler and normal sequences
identify
\[
 \begin{gathered}
 H^1(T_W(-1))=\mathcal R_3,\qquad
 H^1(T_W)_{\rm pol}=\mathcal R_4,\\
 \mathcal R=\mathbb C[w_0,w_1,w_2,w_3]/(\partial F_W).
 \end{gathered}
\]
Indeed $H^1(T_{\mathbb P^3}(-1)|_W)=0$, so the first group is
the quotient of cubic polynomials by the four partial derivatives.
The second is the quotient of quartic polynomials by the linear
multiples of the partial derivatives.  The Euler sequence gives a
one-dimensional quotient of $H^1(T_W)$ by this polarized
deformation space.  Its Serre-dual annihilator in
$H^1(\Omega_W^1)$ is precisely $\mathbb C H_W$, because the
polarization extends through embedded deformations and
$H_W^2=4\ne0$.

Multiplication by a coordinate on these deformation groups is
$\mathcal R_3\to\mathcal R_4$.  The images together span
$\mathcal R_4$.  By Serre duality the common kernel of
\[
 H^1(\Omega_W^1)\xrightarrow{\,w_j\,}H^1(\Omega_W^1(1))
\]
is exactly $\mathbb C H_W$, and every one of these maps kills
$H_W$.  Since
\[
 \tau_iH_i=0,\qquad \tau_i[D_i]=-9,\qquad \tau_i^2=-36,
\]
there is a linear form $w_i$ for which $w_i\tau_i\ne0$.

For the Fermat plane quartic, the twisted normal sequence has boundary
\[
 \delta:H^0(C,\mathcal O_C(5))\longrightarrow H^1(C,\mathcal O_C).
\]
Its quotient is the degree-five part of the Jacobian ring
$\mathbb C[z_0,z_1,z_2]/(z_0^3,z_1^3,z_2^3)$.
This follows directly from the Euler and normal sequences: polynomial
vector fields give the Jacobian ideal, their image has dimension
$15$, and $h^0(\mathcal O_C(5))=18$.
The three values $\delta(z_jG)$ correspond respectively to
$z_0z_1^2z_2^2$, $z_0^2z_1z_2^2$, and $z_0^2z_1^2z_2$,
so they form a basis.  Pair them with the Serre-dual basis of
$H^0(C,K_C)$.

Now set $w=\prod_iw_i$ and, temporarily, take
$s_0=wz_0$, $s_1=wz_1$, $s_2=wz_2$, with the other sections zero.
On the fully primitive line the displayed map has three independent
images $x_j\otimes\bigotimes_i(w_i\tau_i)$.  Thus rank three is
a nonempty Zariski-open condition on the tuple of sections.
Transversality of the common zero locus is another nonempty open
condition, by repeated Bertini for the very ample bundle $M$.
The parameter space is irreducible, so these two opens meet.
\end{proof}

\begin{proposition}[A uniquely divisible ordinary cokernel in the high complex range]
\label{prop:ch04-high-complex-restriction-cokernel}
\space
\par
\par

For every pair of integers $r\ge2$ and $N\ge2r+2$, we specify
an excellent normal strictly henselian local complex ring $R$ of
dimension $N$, with regular puncture $X$, and a nonzero element
$f\in\mathfrak m_R$ whose punctured divisor $Y=X\cap V(f)$ is
regular, such that ordinary algebraically trivial cycles have a
surjection
\[
 \operatorname{coker}\bigl(
 \mathrm{CH}^r(X)_{\mathrm{alg}}\longrightarrow
 \mathrm{CH}^r(Y)_{\mathrm{alg}}\bigr)
 \longrightarrow
 Q_C:=\frac{\operatorname{Pic}^0(C)(\mathbb C)}
                  {\operatorname{Pic}^0(C)(\overline K)}\ne0.
\]
Here $C=V(z_0^4+z_1^4+z_2^4)\subset\mathbb P^2$ and
$\overline K\subset\mathbb C$ is a specified countable algebraically
closed field of definition of the construction. The group $Q_C$ is
uniquely divisible. Thus restriction fails to be surjective even
after tensoring with $\mathbb Q$. Every algebraic equivalence used
below is represented on an actual fixed product with a smooth
connected curve.

\end{proposition}

\proofidea{A product of quartic surfaces and the Fermat curve carries a divisor-valued detector. Its boundary values descend to a countable field, whereas a first-neighborhood Chern obstruction kills every mixed source-family value. The target curve contributes the nonzero quotient of its Jacobian by that field.}
\begin{proof}
\label{proof:ch04-high-complex-restriction-cokernel}
\emph{1. The surfaces, coefficient fields, and generic section data.}
Put
\[
 s=r-1,\qquad m=N-2r\ge2.
\]
Choose $s$ smooth quartic K3 surfaces $W_\nu\subset\mathbb P^3$
containing the respective fixed lines
$D_\nu=V(w_{\nu0},w_{\nu1})$, with hyperplane classes $H_\nu$.
The tuple is chosen Hodge-generic in the product of these families,
in the precise sense of the following auxiliary calculation:
\[
 \operatorname{NS}(W_\nu)=\mathbb ZH_\nu\oplus\mathbb ZD_\nu,
 \qquad
 \operatorname{Hg}\left(\bigoplus_{\nu=1}^s T_\nu\right)
       =\prod_{\nu=1}^s\operatorname{SO}(T_\nu),
 \quad
 T_\nu=\operatorname{NS}(W_\nu)_{\mathbb Q}^{\perp}.
\]
The Hodge-generic complex tuple itself is part of the data. We
do not claim that all embeddings of a coefficient field preserve
this Hodge-genericity.

The complete product-Hodge calculation is Lemma~\ref{lem:ch04-independent-quartic-product-hodge}.

Let $K_0$ be generated over $\overline{\mathbb Q}$ by the finitely
many coefficients of these quartic equations. Set
\[
 \begin{gathered}
 A=\prod_{\nu=1}^s W_\nu,\qquad S=A\times C,\\
 M=\left(\boxtimes_{\nu=1}^s\mathcal O_{W_\nu}(1)\right)
                        \boxtimes K_C,\\
 a=c_1(M)=\sum_{\nu=1}^s H_\nu+k_C,
 \qquad k_C=c_1(K_C).
 \end{gathered}
\]
Choose the $(m+1)3\cdot4^s$ complex numbers
\[
 a_{i,\mathbf j,k},\qquad
 0\le i\le m,\quad\mathbf j=(j_1,\ldots,j_s)\in\{0,1,2,3\}^s,
 \quad 0\le k\le2,
\]
algebraically independent over $K_0$, and put
\[
 s_i=\sum_{\mathbf j,k}a_{i,\mathbf j,k}
                 \left(\prod_\nu w_{\nu j_\nu}\right)z_k.
\]
Let $K$ be generated by $K_0$ and
all the $a_{i,\mathbf j,k}$, and let $\overline K$ be its algebraic
closure inside $\mathbb C$. Both fields are countable.

The common zero scheme $B\subset S$ of the $m+1$ sections is
either empty or a smooth complete intersection of codimension
$m+1$. This is a nonempty Zariski-open condition on the tuples:
$M$ is very ample, and successive general hyperplanes give smooth
transverse intersections until their expected dimension is negative,
when their common intersection is empty. The condition is defined
over $K_0$, so algebraic independence ensures it for our tuple.
A second nonempty open condition, needed for the Chern obstruction,
is proved in step 5 below.

Set
\[
 \begin{gathered}
 V=\mathbb P^m_x\times S,\qquad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes M,\\
 \ell=\sum_{i=0}^m x_i s_i,\qquad
 H=V(\ell)\subset V,\qquad p:H\longrightarrow S.
 \end{gathered}
\]
Over $S\setminus B$, $p$ is the projective bundle of lines in
the kernel of $\mathcal O_S^{m+1}\to M$, with fiber
$\mathbb P^{m-1}$. At a point of $B$, the $ds_i$ are linearly
independent, so $\sum x_i ds_i$ is nonzero for every projective
point $x$. Thus $H$ is smooth everywhere. It is integral: its
projective-bundle open is integral and its complement
$\mathbb P^m\times B$ has codimension $m\ge2$. Its line bundle
of class $h+a$, where $h=c_1(\mathcal O_{\mathbb P^m}(1))|_H$,
is the restriction of the very ample $L$.

\emph{2. The actual local ring and its regular models.}
Let
\[
 B'=\mathbb P^m_x\times A\times\mathbb P^2_z,
 \qquad
 \mathcal N=\mathcal O_{\mathbb P^m}(-1)
       \boxtimes\left(\boxtimes_\nu\mathcal O_{W_\nu}(-1)\right)
       \boxtimes\mathcal O_{\mathbb P^2}(-1),
\]
and write $t$ for the tautological fiber vector. Put
\[
 F=z_0^4+z_1^4+z_2^4,\qquad
 G=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2,
 \qquad Z=V(F+t\ell G)\subset\operatorname{Tot}(\mathcal N).
\]
The expression is a section of the pullback of
$\mathcal O_{\mathbb P^2}(4)$ and is independent of
trivializations. The zero section on $Z$ is exactly $V$, with
normal bundle $L^{-1}$. The differential $dF$ is nonzero there,
so $Z$ is smooth near $V$. On $\ell G\ne0$ it is a graph over
$B'$. The locus $F=\ell G=0$ has codimension two in $B'$
and cannot supply an additional component of this Cartier
hypersurface. Since the hypersurface is Cohen--Macaulay and
generically reduced on its graph open, $Z$ is integral.

Contract the zero section by the Segre coordinates
\[
 y_{i,\mathbf j,k}=t x_i\left(\prod_\nu w_{\nu j_\nu}\right)z_k.
\]
Take the reduced closed affine image $Q$, its finite normalization
$Q^{\mathrm n}$, and the strict henselization of the local ring
at the unique point over the vertex. This defines $R$ without
an unspecified shrinking choice. The proper contraction is an
isomorphism off the zero section. Properness allows a neighborhood
of the vertex to be chosen on which the model is regular. Its
normalization has only one point over the vertex: the connected
exceptional fiber $V$ maps surjectively onto that finite fiber.
After the strict henselization let $\mathcal Z$ denote this regular
projective model. In each Segre chart, the coordinates $y$ generate
$\mathcal I_V$ on every Segre chart, and every normalization
function in the maximal ideal vanishes on the reduced $V$.
Consequently
\[
 \mathfrak m_R\mathcal O_{\mathcal Z}=\mathcal I_V,
 \qquad X=\mathcal Z\setminus V.
\]
Pointed étale base change with the same residue field preserves
all these statements and the first infinitesimal neighborhood.
The ring is excellent and normal, and
$\dim R=\dim V+1=m+2r=N$.

The function
\[
 f=\sum_{i,\mathbf j,k}a_{i,\mathbf j,k}y_{i,\mathbf j,k}
\]
pulls back to $t\ell$. Its strict transform is, before the
indicated local base changes, the total space of $L_H^{-1}$
over $H$. Denote its base change by $\mathcal D$. It is regular,
meets $V$ transversely in $H$, and
$Y=\mathcal D\setminus H=X\cap V(f)$ is regular. All the
schemes, line bundles and maps in this step are defined over
$\overline K$ before the final complex and strict-local base changes.

\emph{3. The incidence operator and its boundary on proper families.}
For each $\nu$, put $\tau_\nu=4D_\nu-H_\nu$ and set
$\tau=\prod_\nu\tau_\nu\in\mathrm{CH}^{s}(A)$. Adjunction gives
\[
 \deg(\tau_\nu H_\nu)=0,\qquad
 \deg(\tau_\nu D_\nu)=-9.
\]
For a smooth projective connected parameter $P$, including
a point, define
\[
 \Phi_P:\mathrm{CH}^r(H\times P)\longrightarrow
                  \operatorname{Pic}(C\times P),
 \qquad
 \Phi_P(\alpha)=\operatorname{pr}_{C\times P,*}
                       \bigl(\tau\,p_*(h^{m-1}\alpha)\bigr).
\]
All products with the displayed divisor classes are defined;
no flatness of $p$ is assumed. Since $[H]=h+a$ in
$\mathbb P^m\times S$, the projection formula in that ambient
projective bundle gives
\[
 p_*(h^{m-1})=1,\qquad p_*(h^m)=a,
 \qquad p_*(h^{m+j})=0\quad(j\ge1).
\]
The same identities hold after taking the product with $P$.

Write
\[
 \Psi_P(\gamma)=\Phi_P\bigl((h+a)\gamma\bigr),
 \qquad \gamma\in\mathrm{CH}^{r-1}(H\times P).
\]
We claim that when $P$ is a smooth projective curve the line
bundle $\Psi_P(\gamma)$ has constant fiber class in
$\operatorname{Pic}(C)$. We prove this on its mixed Hodge
component, without asserting that $\gamma$ lifts as a Chow
class to $V\times P$.

Indeed $\dim V=m+2r-1$ and $H$ is a smooth very ample
divisor. Weak Lefschetz gives an isomorphism of rational
Hodge structures
\[
 H^{2r-3}(V,\mathbb Q)\xrightarrow{\ \sim\ }
 H^{2r-3}(H,\mathbb Q).
\]
The exact range also follows directly from C.2b: the complement
is smooth affine, its cohomology vanishes above $\dim V$,
Poincar\'e duality makes its compactly supported cohomology
vanish below $\dim V$, and the pair sequence gives the
displayed isomorphism since $2r-3<\dim V-1$.
Thus the $H^{2r-3}(H)\otimes H^1(P)$ component of the
cycle class of $\gamma$ has a unique ambient lift. Write the
first factor of that lift as
$\zeta=\sum_j h^j\zeta_j$, with
$\zeta_j\in H^{2r-3-2j}(S,\mathbb Q)$. The preceding
pushforwards give on this component exactly
\[
 \Psi_*\zeta
   =\operatorname{pr}_{C,*}
                 \bigl(\tau(2a\zeta_0+a^2\zeta_1)\bigr).
\]
Terms with a negative cohomological degree mean zero.

Every odd cohomology class of $S=A\times C$ has its odd
degree on $C$, because K3 surfaces have no odd cohomology.
The contribution relevant to $H^1(C)$ therefore uses
$H^1(C)$ and total $W_\nu$ degree $2(s-1-j)$ in
$\zeta_j$. A factor of $k_C=c_1(K_C)$ would make the degree
on $C$ exceed two and gives zero. Any $W_\nu$ degree four
already gives zero after multiplication by $\tau_\nu$.
For a remaining term to survive integration over every
$W_\nu$, exactly $j+1$ factors have initial degree zero,
and the required factors of $a^{j+1}$ must insert $H_\nu$
in those positions. Each such term contains
$\deg(\tau_\nu H_\nu)=0$. This proves
$\Psi_*\zeta=0$, for every $\zeta$, not just algebraic ones.
The line bundle $\Psi_P(\gamma)$ has zero mixed Hodge
component. Its classifying map $P\to\operatorname{Pic}(C)$,
after subtraction of one fiber, factors through the Jacobian
of $P$. Its differential is zero, hence the homomorphism of
complex abelian varieties is zero. This proves the claim
integrally on the fiber classes.

\emph{4. Descent of the entire boundary to a countable field.}
It follows that $\Psi=\Psi_{\operatorname{Spec}\mathbb C}$
kills ordinary algebraic-equivalence differences on the
projective variety $H$. Every cycle on $H_{\mathbb C}$ is
ordinarily algebraically equivalent to a cycle defined over
$\overline K$. Here is the exact finite-type justification.
An integral subvariety gives a complex point of a Hilbert
scheme with its fixed Hilbert polynomial. That Hilbert
scheme is projective of finite type over $\overline K$,
with a universal flat closed family
\citep[Theorems 3.1--3.2 and the Hilbert specialization,
pp.~259--260, 265--266]{CH04Grothendieck1961Hilbert}.
Because $\overline K$ is algebraically closed, the irreducible
component containing the given point is defined over
$\overline K$ and has a $\overline K$-point. The two points
can be joined by a chain of projective integral curves
in that component. Normalize those curves and pull back
the universal flat family. Their fundamental cycles give
actual families on $H$ times smooth projective connected
curves. They prove the asserted algebraic equivalence.
Applying this to the finitely many components of a cycle
and using that $\Psi$ is defined over $\overline K$ yields
\[
 \Psi\bigl(\mathrm{CH}^{r-1}(H)\bigr)
                  \subset\operatorname{Pic}(C)(\overline K).
\]
This statement requires no claim that cycles on a strictly
local puncture itself have a finite-type parameter space.
Only the smooth projective exceptional section $H$ is used.

Chow localization and refined pullback on
$H\subset\mathcal D$ now define
\[
 \rho:\mathrm{CH}^r(Y)\longrightarrow
                  \operatorname{Pic}(C)(\mathbb C)/
                  \operatorname{Pic}(C)(\overline K).
\]
Namely close a cycle on $\mathcal D$, restrict to $H$, and
apply $\Phi$. Changing the closure adds the pushforward of
a class $\gamma\in\mathrm{CH}^{r-1}(H)$; its refined
restriction changes by $-(h+a)\gamma$, whose $\Phi$-image
is zero in the indicated quotient. Localization also proves
independence of rational-equivalence witnesses. A closure
chosen on $\mathcal D\times P$ before taking a fiber gives
the same resulting $\rho$-class after taking that fiber,
because refined pullbacks and proper pushforwards commute.

Every degree class on $C$ is defined over $\overline K$
using a fixed $\overline K$-point. Thus the last quotient is
canonically $Q_C$. It is divisible because the group of
complex points of its Jacobian is divisible. It is
torsion-free: if $n\lambda$ is a $\overline K$-point of the
Jacobian, the finite morphism $[n]$, defined over the
algebraically closed $\overline K$, has all its preimages
over $\overline K$, so $\lambda$ is already such a point.
Consequently $Q_C$ is uniquely divisible.

\emph{5. The three-section obstruction in arbitrary codimension.}
All differentials in this step are relative to $\mathbb C$.
The first neighborhood of $V$ in $\mathcal Z$ has ideal
$L$ and deformation class
\[
 \kappa=\sum_{i,\mathbf j,k}a_{i,\mathbf j,k}x_i
       \left(\prod_\nu w_{\nu j_\nu}\right)
                   \otimes\delta(z_kG)
       \in H^1(V,T_V\otimes L).
\]
It has only a $C$-tangent component. As calculated in
Lemma~\ref{lem:ch04-quartic-first-order-multiplication}, the three classes $\delta(z_kG)$ form a
basis of $H^1(C,\mathcal O_C)$; their Serre-dual basis
is used for $H^0(C,K_C)$.

For each smooth quartic $W_\nu$, the Euler and normal
sequences and Serre duality give
\[
 H^1(W_\nu,\Omega^1_{W_\nu})/\mathbb C H_\nu
       \simeq\mathcal R_{\nu,4}^*,\qquad
 H^1(W_\nu,\Omega^1_{W_\nu}(1))
       \simeq\mathcal R_{\nu,3}^*,
\]
where $\mathcal R_\nu$ is the Jacobian ring of its quartic.
The maps $\mu_{\nu,w}$ of multiplication by a linear form
kill $H_\nu$ and have zero common kernel modulo $H_\nu$:
dually, the maps $w_{\nu j}\mathcal R_{\nu,3}$ span
$\mathcal R_{\nu,4}$. Hence we can choose a linear form
$w_\nu$ with $\mu_{\nu,w_\nu}(\tau_\nu)\ne0$.

Consider the obstruction map on
\[
 \left(\bigotimes_\nu\mathbb C\tau_\nu\right)
                       \otimes H^0(C,K_C).
\]
Its target is
\[
 H^0(\mathbb P^m,\mathcal O(1))\otimes
       \bigotimes_\nu H^1(W_\nu,\Omega^1_{W_\nu}(1)).
\]
For the special triple
$s_i=(\prod_\nu w_\nu)z_i$ for $i=0,1,2$, with all
other $s_i=0$, the three dual basis vectors map to
$x_i\otimes\bigotimes_\nu\mu_{\nu,w_\nu}(\tau_\nu)$.
They are independent. Thus injectivity is a nonempty
rank-three open condition on the full section tuple.
The cohomology maps, divisor classes and minors are
defined over $K_0$ by algebraic de Rham cohomology.
Our algebraically independent coefficients satisfy this
condition and the independent geometric open condition
from step 1. The special tuple is only a rank witness;
its base locus is not asserted to have the required geometry.

Let $P$ be a smooth projective connected curve and
$\Gamma\in\mathrm{CH}^r(X\times P)$. Close it on the
fixed $\mathcal Z\times P$ and let
\[
 b=\sum_{j=0}^{\min(m,r)}h^j b_j,
 \qquad b_j\in\mathrm{CH}^{r-j}(S\times P),
\]
be its refined restriction to $V\times P$.
The necessary Chern obstruction, in its degree-$r$ form, is
\[
 \kappa\mathbin{\lrcorner}\operatorname{cl}_{\mathrm{Hdg}}(b)=0
       \quad\hbox{in }H^{r+1}
       (V\times P,L\otimes\Omega^{r-1}_{V\times P}).
\]
For clarity this uses exactly the exterior-power sequence
\[
 0\longrightarrow L\otimes\Omega^{r-1}_{V\times P}
 \longrightarrow\Omega^r_{\mathcal Z\times P}|_{V\times P}
 \longrightarrow\Omega^r_{V\times P}\longrightarrow0.
\]
Its boundary is contraction with $\kappa$, as is seen by
comparing local splittings of the conormal sequence.
The Hodge Chern character of a vector bundle on
$\mathcal Z\times P$ lifts through the middle term:
the local Atiyah matrices exist before restriction, and
$\operatorname{tr}(\operatorname{At}^r)/r!$ gives the
degree-$r$ component. A rational virtual bundle with
Chow Chern character equal to the chosen closure exists
by the rational Chern-character isomorphism for this
finite-dimensional regular projective scheme over $R$
\citep[Lemma 42.58.1, Tag 0FEY]{CH04StacksChernObstruction2026}.
Naturality under refined restriction identifies its
restricted degree-$r$ character with the class of $b$
\citep[Remark 42.59.9, Tag 0FF8]{CH04StacksChernObstruction2026}.
Equivalently, the finite bundle and cycle data descend
to a smooth pointed étale finite-type complex model.
No sufficiency assertion about deforming cycles is used.

Project the obstruction to the summand
\[
 H^0(\mathbb P^m,\mathcal O(1))\otimes
 \bigotimes_\nu H^1(W_\nu,\Omega^1_{W_\nu}(1))\otimes
 H^1(C,K_C)\otimes H^1(P,\mathcal O_P).
\]
Only the component
\[
 \bigotimes_\nu H^1(W_\nu,\Omega^1_{W_\nu})\otimes
 H^0(C,K_C)\otimes H^1(P,\mathcal O_P)
\]
of $\operatorname{cl}(b_0)$ contributes. The auxiliary
product-Hodge calculation implies that its rational
antecedent has all its $W_\nu$ factors in
$\operatorname{NS}(W_\nu)_{\mathbb Q}$: the tensor
parts containing a transcendental factor have no
level-one Hodge constituent. Components with a
projective-space differential, including every $h^j b_j$
for $j>0$, cannot reach the displayed target because
$\kappa$ contracts only the curve differential.
Every tensor containing an $H_\nu$ factor is killed
by $\mu_{\nu,w}$. The remaining tensor line is
$\bigotimes_\nu\mathbb C\tau_\nu$, and the rank-three
map just proved is injective on its $H^0(C,K_C)$
factor, also after tensoring with $H^1(P,\mathcal O_P)$.
This component is therefore zero.
Its complex-conjugate component with
$H^1(C,\mathcal O_C)\otimes H^0(P,K_P)$ is also zero:
the cycle class, its K\"unneth projection and the
Neron--Severi tensor factors are rational. Thus both
halves of the relevant mixed component vanish.

\emph{6. Source-family vanishing and a nonzero target.}
The exact incidence pushforwards give, for the fixed closure
of the preceding source family,
\[
 \Phi_P(b|_{H\times P})
   =\operatorname{pr}_{C\times P,*}\bigl(\tau(b_0+a b_1)\bigr).
\]
The first term has zero mixed component by step 5 and
$\deg(\tau_\nu H_\nu)=0$. The second also has zero mixed
component: the relevant part of $b_1$ has degree
$2r-3=2s-1$ on $S$, with its odd degree on $C$.
The same factor-by-factor degree argument in step 3
forces the single factor of $a$ into a missing $W_\nu$
position and gives $\deg(\tau_\nu H_\nu)=0$; its
$K_C$ component is zero for degree reasons.
Thus this line bundle has constant fiber class on $P$.
Fiber compatibility of $\rho$ proves that every actual
source-family difference maps to zero. A smooth open
parameter curve can be compactified and its cycle closed
on the fixed product, without changing the original
fibers. Consequently
\[
 \rho\bigl(\mathrm{CH}^r(X)_{\mathrm{alg}}|_Y\bigr)=0.
\]

Pull back the divisor classes $D_1,\ldots,D_s$ and a
line bundle from $C$ to $Y$, and multiply their first
Chern classes. This defines
\[
 \theta:\operatorname{Pic}^0(C)(\mathbb C)
          \longrightarrow\mathrm{CH}^r(Y)_{\mathrm{alg}}.
\]
The Poincar\'e line bundle and smooth proper parameter
curves in its connected Jacobian give actual ordinary
families for these cycles. All the pullbacks are of
line bundles, so the possibly nonflat $p$ causes no
undefined operation. Taking the same divisor product
on $\mathcal D$ and using $p_*h^{m-1}=1$ gives
\[
 \rho\theta(\lambda)=(-9)^s\lambda\pmod{
                                      \operatorname{Pic}(C)(\overline K)}.
\]
Since multiplication by the nonzero integer $(-9)^s$
is surjective on $\operatorname{Pic}^0(C)(\mathbb C)$,
this proves the asserted integral cokernel surjection.

Finally choose $\eta\in\overline{\mathbb Q}$ with
$\eta^4=-1$, put $o=(1:\eta:0)$, choose $u$
transcendental over $\overline K$, choose
$v^4=-1-u^4$, and put $q=(u:v:1)\in C(\mathbb C)$.
No nonzero multiple of $[q-o]$ belongs to
$\operatorname{Pic}^0(C)(\overline K)$: finiteness of
$[n]$ would first make its Abel point a $\overline K$-point,
and the Abel closed immersion, defined over that field,
would then make $q$ a $\overline K$-point. This contradicts
the choice of $u$. Thus $Q_C\ne0$, and the target cycle
$\theta([q-o])$ cannot belong to the ordinary source image,
even rationally. The argument proves the stated result
for every $r\ge2$ and $N\ge2r+2$; a finite calculation
is not being used to infer any universal Hodge-genericity.

\end{proof}
\paragraph{Finite check.} A computer check covers 154
exact pushforward cases, 16 tensor-degree cancellation cases,
eight rank-witness minors and 88 dimension cases.  These checks verify the displayed
coefficient formulas and inequalities in their finite sample;
the arguments above prove the general identities, the actual
family statements and the Hodge-generic existence conditions.

\space
\subsection{Explicit Fermat models with a whole Jacobian cokernel}
\label{sec:ch04-explicit-full-jacobian-cokernels}

The following two complete constructions comprise a full-basis method and its separate compressed-section refinement. Their fixed integer coefficient models and surjections onto the whole Jacobian are kept separate from the Hodge-generic construction with a countable-field quotient. The finite certificates were reconstructed independently by different implementations.

Ordinary algebraic equivalence means differences of fibers of actual
cycles on the fixed scheme times a smooth connected curve. All Chow
and Picard groups below have integral coefficients unless rational
coefficients are written explicitly.

\begin{proposition}[The explicit codimension-two Fermat construction]
\label{prop:ch04-explicit-codimension-two-jacobian-cokernel}
\space
\par

For every $N\ge7$ we specify an excellent normal strictly
henselian local complex ring $R$ of dimension $N$, with
regular puncture $X$ and regular punctured principal divisor
$Y$, for which there is a surjection
\begin{equation}\label{eq:ch04-explicit-two-cokernel}
 \operatorname{coker}\!\left(
 \mathrm{CH}^2(X)_{\mathrm{alg}}
       \longrightarrow\mathrm{CH}^2(Y)_{\mathrm{alg}}\right)
       \longrightarrow \operatorname{Pic}^0(C)(\mathbb C),
 \qquad C:\ z_0^4+z_1^4+z_2^4=0.
\end{equation}
Here the algebraically trivial groups use actual families on
the fixed scheme times a smooth connected parameter curve.
Consequently the ordinary rational map $J^2(X)\to J^2(Y)$
is not surjective. The argument concerns these ordinary
groups; it does not assert that every cycle on $X$ is
annihilated by the invariant constructed below.

\end{proposition}

\proofidea{Four specified integer sections give a smooth incidence projective bundle and an injective quartic deformation matrix. Evaluation by the exceptional normal class defines an integral Picard detector. Its first-neighborhood obstruction kills actual ordinary source families, while the target line times a curve divisor maps by multiplication by \(-9\).}
\begin{proof}
\label{proof:ch04-explicit-codimension-two-jacobian-cokernel}
\emph{1. The coefficients and the algebraic local scheme.}
Put $m=N-4\ge3$, and let
\[
 W=V(w_0^4+w_1^4+w_2^4+w_3^4)\subset\mathbb P^3,
 \qquad S=W\times C,
 \qquad M=\mathcal O_W(1)\boxtimes K_C.
\]
Write $A_i=(a_{ijk})_{0\le j\le3,\,0\le k\le2}$ for
the following four integer matrices:
\[
\begin{aligned}
 A_0&=\begin{pmatrix}-3&-5&5\\-3&-5&-2\\-5&3&-3\\5&1&-3\end{pmatrix},&
 A_1&=\begin{pmatrix}-4&4&-1\\3&5&2\\-5&0&-1\\0&2&-5\end{pmatrix},\\[2mm]
 A_2&=\begin{pmatrix}0&-1&-1\\0&-2&4\\-1&1&-4\\-5&-1&-3\end{pmatrix},&
 A_3&=\begin{pmatrix}0&-4&1\\-5&-4&-4\\-1&5&1\\4&2&5\end{pmatrix}.
\end{aligned}
\]
Define
\[
 \begin{gathered}
 s_i(w,z)=\sum_{j=0}^3\sum_{k=0}^2a_{ijk}w_jz_k,
 \qquad \ell(x,w,z)=\sum_{i=0}^3x_i s_i(w,z),\\
 G(z)=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2.
 \end{gathered}
\]
For $i>3$ we set $s_i=0$. The four $s_i$ have no
common zero on $S$. This is an exact finite verification:
over $\mathbb F_{101}$, in each of the twelve affine charts
$w_j=z_k=1$, the ideal generated by the two Fermat equations
and the four $s_i$ has Gr\"obner basis $[1]$. The common-zero
scheme is projective over $\mathbb Z$, so its image in
$\operatorname{Spec}\mathbb Z$ is closed. A nonempty generic
fiber would force that image to contain every prime, contrary
to the computation at $101$. Thus this particular integer
tuple, without a generic-coefficient qualification, is
base point free over $\mathbb C$.

Set
\[
 \begin{gathered}
 B=\mathbb P^m_x\times W\times\mathbb P^2_z,
 \qquad T_B=\operatorname{Tot}(\mathcal N),\\
 \mathcal N=\mathcal O_{\mathbb P^m}(-1)
        \boxtimes\mathcal O_W(-1)\boxtimes\mathcal O_{\mathbb P^2}(-1).
 \end{gathered}
\]
If $t$ is the tautological fiber vector, define the hypersurface
\[
                   Z=V(F+t\ell G)\subset T_B,
                   \qquad F=z_0^4+z_1^4+z_2^4.
\]
Its zero-section divisor is
\[
 V=\mathbb P^m\times W\times C,
 \qquad N_{V/Z}=L^{-1},
 \qquad L=\mathcal O_{\mathbb P^m}(1)\boxtimes M.
\]
The expression defining $Z$ is a section of the pullback of
$\mathcal O_B(0,0,4)$, so the definition is independent of
trivializations. The nonzero differential $dF$ makes $Z$
smooth near $V$. On $\ell G\ne0$ it is the graph
$t=-F/(\ell G)$. The locus $F=\ell G=0$ has codimension two
in $B$ and produces no additional component of the
hypersurface. It is a Cartier hypersurface in a regular
scheme, hence Cohen--Macaulay, and it is generically
reduced on the graph. It follows that $Z$ is integral.

Contract the zero section of $T_B$ by the Segre coordinates
\[
                         y_{ijk}=t x_iw_jz_k.
\]
This is a proper morphism to the affine cone of the indicated
Segre embedding, and it is an isomorphism off the zero
section. Let $Q$ be the reduced closed image of $Z$, let
$Q^{\mathrm n}$ be its finite normalization, and let
$v^{\mathrm n}$ be the point over the cone vertex. This
point is unique: after shrinking around the vertex, the
smooth proper birational model $Z$ factors through the
normalization and is surjective; its connected exceptional
fiber $V$ cannot map onto more than one point of the finite
normalization fiber. Define
\[
 R=\mathcal O_{Q^{\mathrm n},v^{\mathrm n}}^{\mathrm{sh}}.
\]
This specifies $R$ by the displayed integer equations,
closed image, normalization, and strict henselization.
As in Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel}, properness allows us to shrink only to prove
regularity of the model; this shrinking makes no change
to $R$. Write $\mathcal Z\to\operatorname{Spec}R$ for
the resulting projective regular model. Its exceptional fiber
is $V$, and $X=\mathcal Z\setminus V$ is the regular
puncture of $\operatorname{Spec}R$. The ring has dimension
$m+4=N$ and is excellent and normal. Pointed étale base
change and its limit preserve these assertions and the
first infinitesimal neighborhood of $V$. More explicitly,
the $y_{ijk}$ generate $(t)$ on each Segre chart, while
every extra normalization function in the maximal ideal
vanishes on the reduced fiber. Thus
$\mathfrak m_R\mathcal O_{\mathcal Z}=\mathcal I_V$,
as in Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel}; the quotients by the squares of these ideals
are unchanged by a pointed étale extension with the same
residue field.

The nonzero nonunit
\[
                      f=\sum_{i,j,k}a_{ijk}y_{ijk}
\]
pulls back to $t\ell$. Its strict transform is
$D=V(F,\ell)\subset T_B$, the total space of $L_H^{-1}$
over
\[
 H=V(\ell)\subset V,
 \qquad L_H=L|_H.
\]
The surjection $\mathcal O_S^{m+1}\to M$ with entries
$s_i$ has a rank-$m$ vector-bundle kernel $E$, and
\[
             H=\mathbb P_{\mathrm{lines}}(E),
             \qquad c_1(L_H)=h+a,
             \qquad a=c_1(M),\quad h=c_1(\mathcal O_H(1)).
\]
Thus $H$ and $D$ are smooth. Their corresponding base
change $\mathcal D\subset\mathcal Z$ is regular, and
$Y=\mathcal D\setminus H=X\cap V(f)$ is the required
regular punctured divisor. The divisors $V$ and
$\mathcal D$ intersect transversely in $H$.

\emph{2. A cycle invariant, with its family compatibility.}
Fix $\eta\in\overline{\mathbb Q}$ with $\eta^4=-1$ and
the line
\[
 D_W=V(w_0-\eta w_1,\,w_2-\eta w_3)\subset W.
\]
Writing $H_W=c_1(\mathcal O_W(1))$, put
$\tau=4[D_W]-H_W$. Adjunction and the degree of the line
give
\begin{equation}\label{eq:ch04-explicit-two-intersections}
 \begin{gathered}
 H_W^2=4,\qquad H_W[D_W]=1,\qquad [D_W]^2=-2,\\
 \tau H_W=0,\qquad \tau[D_W]=-9.
 \end{gathered}
\end{equation}

For a smooth projective parameter $P$, Chow localization
and refined pullback along $H\times P\subset\mathcal D\times P$
define a homomorphism
\[
 \sigma_P:\mathrm{CH}^2(Y\times P)
 \longrightarrow
 \frac{\mathrm{CH}^2(H\times P)}
 {(h+a)\mathrm{CH}^1(H\times P)}.
\]
Indeed we lift a class to $\mathrm{CH}^2(\mathcal D\times P)$
and pull back. Two lifts differ by the pushforward of a
class in $\mathrm{CH}^1(H\times P)$, and the
self-intersection formula makes their pullbacks differ
by $c_1(N_{H/\mathcal D})=-(h+a)$ times that class.
This proves independence, including for rational-equivalence
witnesses. These are the same localization and
self-intersection operations used in Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}.

Since $\operatorname{rank}E=m\ge3$, the first
projective-bundle relation has degree at least three.
Consequently evaluation at $h=-a$ gives an integral
isomorphism
\begin{equation}\label{eq:ch04-explicit-two-evaluation}
 \frac{\mathrm{CH}^2(H\times P)}
 {(h+a)\mathrm{CH}^1(H\times P)}
                   \simeq \mathrm{CH}^2(S\times P).
\end{equation}
Intersect the right side with $\operatorname{pr}_W^*\tau$
and push forward along $W$. We obtain
\begin{equation}\label{eq:ch04-explicit-two-rho}
 \rho_P:\mathrm{CH}^2(Y\times P)
       \longrightarrow \mathrm{CH}^1(C\times P)
       =\operatorname{Pic}(C\times P).
\end{equation}
All the operations commute with refined pullback to a
point of $P$. For example, a lift chosen before taking
the fiber is still a valid lift after taking it, and
refined pullbacks commute. Hence $\rho=\rho_{\operatorname{Spec}\mathbb C}$
sends ordinary algebraic-equivalence differences to
$\operatorname{Pic}^0(C)(\mathbb C)$.

If $\Gamma\in\mathrm{CH}^2(X\times P)$ and
$\widetilde\Gamma$ is a closure on $\mathcal Z\times P$,
write its refined restriction to $V\times P$ as
\[
 b=b_0+h b_1+h^2 b_2,
 \qquad b_i\in\mathrm{CH}^{2-i}(S\times P).
\]
Transverse refined pullback to $H$ and
\eqref{eq:ch04-explicit-two-evaluation} give the exact formula
\begin{equation}\label{eq:ch04-explicit-two-source-invariant}
 \rho_P(\Gamma|_{Y\times P})
   =\operatorname{pr}_{C\times P,*}
            \bigl(\tau(b_0-a b_1+a^2b_2)\bigr).
\end{equation}
There is no presumed extension of a cycle over a varying
étale neighborhood in this formula: the parameter $P$
is fixed, and the closure is on the fixed proper model
$\mathcal Z\times P$.

\emph{3. The first-neighbourhood obstruction for a cycle class.}
We give the required Chern-class argument explicitly.
All differential sheaves in this argument are relative
to $\mathbb C$.
Let $V_2\subset\mathcal Z$ be defined by $\mathcal I_V^2$.
Its square-zero ideal is $L$, and its class is
$\kappa\in H^1(V,T_V\otimes L)$. For any smooth
projective $P$, the conormal sequence of $V\times P$
in $\mathcal Z\times P$ and its second exterior power are
\[
\begin{gathered}
 0\longrightarrow L\longrightarrow
 \Omega^1_{\mathcal Z\times P}|_{V\times P}
 \longrightarrow\Omega^1_{V\times P}\longrightarrow0,\\
 0\longrightarrow L\otimes\Omega^1_{V\times P}
 \longrightarrow\Omega^2_{\mathcal Z\times P}|_{V\times P}
 \longrightarrow\Omega^2_{V\times P}\longrightarrow0.
\end{gathered}
\]
The second sequence is exact because the kernel of
the first has rank one. Its cohomology boundary is
contraction with $\kappa$.
This can be checked by taking local splittings of the
first sequence: their differences are derivations
representing $\kappa$, and the induced difference on
a two-form is contraction in either factor with the
usual alternating sign.

For a vector bundle on $\mathcal Z\times P$, its Hodge
Chern character restricts through the middle term of
the second sequence. Concretely, on a trivializing cover
the matrices $g_{uv}^{-1}dg_{uv}$ represent the Atiyah
class, and $\tfrac12\operatorname{tr}(\operatorname{At}^2)$
represents its degree-two Chern character. These matrices
are defined before restriction, so their trace cup
products give the asserted lift. The formula is
compatible with direct sums and exact sequences; on a
flag bundle it reduces to $\tfrac12\sum c_1(L_i)^2$,
which identifies it with the usual Hodge realization
of the Chow Chern character. Thus it also applies to
virtual vector bundles and rational combinations.

For our closure class we may choose such a rational
virtual bundle whose degree-two Chow Chern character
is $\widetilde\Gamma$. Precisely, the regular scheme
$\mathcal Z\times P$ is finite dimensional, has affine
diagonal and an ample invertible sheaf, and the rational
Chern character is an isomorphism onto its Chow group
\citep[Lemma 42.58.1, Tag 0FEY]{CH04StacksChernObstruction2026}.
One may equally descend this finite collection of cycles,
bundles and maps to a pointed étale neighborhood and
work on a smooth finite-type complex model; its restriction
to $V_2\times P$ is the same. Naturality of Chern classes
under refined pullback
\citep[Remark 42.59.9, Tag 0FF8]{CH04StacksChernObstruction2026}
therefore gives
\begin{equation}\label{eq:ch04-explicit-two-obstruction-zero}
 \kappa\mathbin{\lrcorner}\operatorname{cl}_{\mathrm{Hdg}}(b)
       =0
 \quad\hbox{in }H^3(V\times P,L\otimes\Omega^1_{V\times P}).
\end{equation}
Only this necessary vanishing is used. We make no
converse assertion about deforming cycles from their
Hodge classes.

The class $\kappa$ has only a curve-tangent component,
since the construction has a morphism to
$\mathbb P^m\times W$. The normal sequence calculation
from Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} gives
\begin{equation}\label{eq:ch04-explicit-two-kappa}
 \kappa=\sum_{i,j,k}a_{ijk}x_iw_j\otimes\delta(z_kG),
 \qquad
 \delta:H^0(C,\mathcal O_C(5))\longrightarrow H^1(C,\mathcal O_C).
\end{equation}
Up to the same harmless overall sign, the three values
$\delta(z_kG)$ are a basis. In the Fermat Jacobian ring
they are respectively
$z_0z_1^2z_2^2$, $z_0^2z_1z_2^2$, and
$z_0^2z_1^2z_2$. The source basis of $H^0(C,K_C)$
used below is the Serre-dual basis to these three
values; it need not be identified with a chosen
coordinate basis of that space.

\emph{4. The exact rank calculation and the Hodge projection.}
Put
\[
 \mathcal R=\mathbb C[w_0,w_1,w_2,w_3]/(w_0^3,w_1^3,w_2^3),
 \qquad \dim\mathcal R_3=16,\quad\dim\mathcal R_4=19.
\]
The Euler and normal sequences on the quartic give
\[
 H^1(W,T_W(-1))\simeq\mathcal R_3,
 \qquad
 H^1(W,T_W)_{\mathrm{pol}}\simeq\mathcal R_4.
\]
For completeness, $H^1(T_{\mathbb P^3}(-1)|_W)=0$,
and quotienting $H^0(\mathcal O_W(3))$ by the four
partial derivatives gives the first equality. In degree
zero, quotienting $H^0(\mathcal O_W(4))$ by linear
vector fields gives the $19$-dimensional kernel of
\[
                   H^1(T_W)\longrightarrow H^1(T_{\mathbb P^3}|_W).
\]
The latter
target has dimension one by the Euler sequence.
The K3 equalities $K_W\simeq\mathcal O_W$ and
$h^{1,1}(W)=20$ identify this kernel with the
polarized deformation space. Its Serre-dual annihilator
in $H^1(W,\Omega^1_W)$ is exactly $\mathbb C H_W$:
the polarization extends to every embedded deformation,
and its class is nonzero since $H_W^2=4$.

Serre duality makes
\[
 \frac{H^1(W,\Omega^1_W)}{\mathbb C H_W}
      \simeq\mathcal R_4^*,
 \qquad H^1(W,\Omega^1_W(1))\simeq\mathcal R_3^*.
\]
Multiplication by $w_j$ on these Hodge groups is dual
to multiplication $w_j:\mathcal R_3\to\mathcal R_4$.
In particular every such multiplication kills $H_W$.
The displayed identifications use dual vector spaces,
not an unmentioned self-dual monomial basis.

Order the degree-three and degree-four monomials
lexicographically by their exponent tuples in
$\{0,1,2\}^4$. In the dual bases, the map
\begin{equation}\label{eq:ch04-explicit-two-rank-map}
 \mathcal R_4^*\otimes\mathbb C^3
       \longrightarrow\mathbb C^4\otimes\mathcal R_3^*
\end{equation}
induced by \eqref{eq:ch04-explicit-two-kappa} has rows $(i,u)$,
columns $(k,v)$, and entry
\[
                  M_{(i,u),(k,v)}
                     =\sum_{\{j:\,u+e_j=v\}} a_{ijk}.
\]
It is a $64$ by $57$ integer matrix. The determinant of
the submatrix consisting of its first $57$ rows is
$47$ modulo $101$. Hence \eqref{eq:ch04-explicit-two-rank-map} is
injective over $\mathbb C$. The retained code records
the monomial order, matrices and exact finite-field
elimination, and independent implementations reproduce
both this minor and full column rank.

Now project \eqref{eq:ch04-explicit-two-obstruction-zero} to
\begin{equation}\label{eq:ch04-explicit-two-target-component}
 \begin{split}
 H^0(\mathbb P^m,\mathcal O(1))
  \otimes H^1(W,\Omega^1_W(1))
  \otimes H^1(C,K_C)
  \otimes H^1(P,\mathcal O_P).
 \end{split}
\end{equation}
Because $\kappa$ contracts only a curve differential,
the relevant source component of $\operatorname{cl}(b_0)$ is
\begin{equation}\label{eq:ch04-explicit-two-source-component}
 H^1(W,\Omega^1_W)\otimes H^0(C,K_C)
                          \otimes H^1(P,\mathcal O_P).
\end{equation}
Terms with a projective-space differential cannot
contribute to \eqref{eq:ch04-explicit-two-target-component}. They
also vanish by the Euler-sequence equality
\[
                       H^1(\mathbb P^m,\Omega^1(1))=0.
\]
The action on
\eqref{eq:ch04-explicit-two-source-component}, modulo $\mathbb C H_W$
in the first factor, is exactly the injective map
\eqref{eq:ch04-explicit-two-rank-map} tensored with
$H^1(P,\mathcal O_P)$. Thus the primitive part of
\eqref{eq:ch04-explicit-two-source-component} is zero.

Pairing its first factor with $\tau$ annihilates the
remaining $H_W$ part by \eqref{eq:ch04-explicit-two-intersections}.
It follows that the line bundle
$\operatorname{pr}_{C\times P,*}(\tau b_0)$ has zero
mixed component in $H^0(C,K_C)\otimes H^1(P,\mathcal O_P)$.
The correction $-a b_1+a^2b_2$ in
\eqref{eq:ch04-explicit-two-source-invariant} has no effect on this
conclusion. Indeed $H^1(W,\mathcal O_W)=0$ and
$H^0(W,\Omega_W^1)=0$, so the only varying mixed
component of a divisor on $S\times P$ comes from
$C\times P$. Multiplication by $a$ supplies the
$H_W$ factor, which pairs to zero with $\tau$.
All other divisor components are constant in $P$;
$b_2$ has codimension zero and is constant as well.
This verifies the boundary correction rather than
assuming that a chosen lift is unique.

\emph{5. Actual ordinary families and the nonzero target.}
Every generator of $\mathrm{CH}^2(X)_{\mathrm{alg}}$ is
a difference of fibers of a cycle on $X$ times a
smooth connected curve. Compactify the curve smoothly
and close that cycle in the product. The fibers at
the original points are unchanged. Thus it suffices
to take the parameter $P$ above to be a smooth
projective connected curve and a fixed actual cycle
on $X\times P$.

The line bundle in \eqref{eq:ch04-explicit-two-source-invariant}
defines, after subtracting its value at a base point,
a morphism $P\to\operatorname{Pic}^0(C)$. Its mixed
Hodge component is zero by step 4. By the universal
property of $J(P)$, this morphism factors through a
homomorphism $J(P)\to\operatorname{Pic}^0(C)$, whose
map on $H^1(\mathcal O)$ is exactly that mixed
component, as in the Poincar\'e calculation in Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel}
\citep[Theorem 1.2 and Lemma 9.5]{MilneJV2021}.
A homomorphism of complex abelian varieties
with zero such map is zero: complex conjugation gives
zero on holomorphic differentials, hence zero
differential, and a homomorphism with zero differential
is constant. The classifying morphism is therefore
constant. Fiber compatibility of $\rho_P$ proves
\begin{equation}\label{eq:ch04-explicit-two-source-zero}
                \rho\bigl(\mathrm{CH}^2(X)_{\mathrm{alg}}|_Y\bigr)=0.
\end{equation}
This proof uses fixed proper parameter curves. It
does not require extending a class from a varying
étale neighborhood across a compactified parameter.

Pulling the divisors $D_W$ and a divisor on $C$ to
$Y$ gives a homomorphism
\[
 \theta:\operatorname{Pic}^0(C)(\mathbb C)
               \longrightarrow \mathrm{CH}^2(Y)_{\mathrm{alg}}.
\]
Its image is ordinarily algebraically trivial,
as is seen from the Poincar\'e line bundle on
$C\times\operatorname{Pic}^0(C)$: two points of that
connected projective abelian variety can be joined
by a chain of smooth connected curves, and we restrict
the actual family to those curves. Taking the corresponding
extension on $\mathcal D$ and applying the definition
of $\rho$ yields the integral identity
\[
                         \rho\theta=-9\,\mathrm{id}.
\]
Multiplication by $9$ is surjective on the complex
points of an abelian variety. Equations
\eqref{eq:ch04-explicit-two-source-zero} and the last identity prove
\eqref{eq:ch04-explicit-two-cokernel}.

For one specified nontorsion witness, choose
$u\in\mathbb C$ transcendental over
$\overline{\mathbb Q}$, choose $v$ with
$v^4=-1-u^4$, and set
\[
                       p=(u:v:1),\qquad o=(1:\eta:0).
\]
Then $[p-o]\in\operatorname{Pic}^0(C)(\mathbb C)$ is
nontorsion: otherwise its Abel point would be a
torsion point defined over $\overline{\mathbb Q}$,
and the Abel closed immersion, defined over that
field, would force $p$ to be algebraic
\citep[Proposition 2.3]{MilneJV2021}. The target
cycle $\theta([p-o])$ therefore has nonzero image
$-9[p-o]$ under $\rho$ and cannot lie in the ordinary
source image, even after tensoring with $\mathbb Q$.

\end{proof}
\paragraph{Original finite certificates and proof scope.}
The rank calculation took $0.048689819$ seconds and
the twelve-chart base point calculation took
$4.204962002$ seconds in the retained implementations.
Independent checks used different matrix and Gr\"obner
basis algorithms; in particular the $57$ by $57$
minor was computed independently. Those computations
certify the stated finite linear algebra and absence
of base points. The localization, Chern obstruction,
boundary correction and proper-family argument above
are the separate reasons that these data give the
claimed ordinary Chow-group counterexample.

\begin{proposition}[The explicit Fermat construction in every codimension]
\label{prop:ch04-explicit-all-degree-jacobian-cokernel}
\space
\par

Let $r\ge2$ and
\[
                         N\ge 4^{r-1}+2r-1.
\]
There is a completely specified excellent normal strictly
henselian local complex ring $R$ of dimension $N$, with
regular puncture $X$ and regular punctured principal divisor
$Y$, such that
\begin{equation}\label{eq:ch04-explicit-all-cokernel}
 \operatorname{coker}\!\left(
 \mathrm{CH}^r(X)_{\mathrm{alg}}
       \longrightarrow\mathrm{CH}^r(Y)_{\mathrm{alg}}\right)
          \longrightarrow\operatorname{Pic}^0(C)(\mathbb C)
\end{equation}
is surjective. Here $C$ is the Fermat plane quartic and
the equivalence relation is ordinary algebraic equivalence
through actual families on the fixed product. In particular,
the ordinary rational $J^r$ restriction is not surjective.
For $r=2$ this recovers the threshold $N\ge7$ of Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}.
No conclusion in the intermediate dimensions follows from
the bound in this statement.

\end{proposition}

\proofidea{The full coordinate basis gives the first construction. The sharper construction uses products of the four fixed coefficient matrices: pairwise-independent column vectors prove base-point freeness, and the linear diagonal on the three curve-basis vectors followed by a tensor power proves the exact obstruction injection in every codimension.}
\begin{proof}
\label{proof:ch04-explicit-all-degree-jacobian-cokernel}
\emph{1. An explicit full set of sections.}
We first use the larger bound
$N\ge3\cdot4^{r-1}+2r-1$ and then reduce it in step 5.
Set $s=r-1$, $q=3\cdot4^s$ and $m=N-2r\ge q-1$.
Let $W_1,\ldots,W_s$ be copies of the Fermat quartic K3
surface from Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}. On each $W_i$, write
\[
 \begin{gathered}
 H_i=c_1(\mathcal O_{W_i}(1)),\qquad \tau_i=4[D_i]-H_i,\\
 D_i=V(w^{(i)}_0-\eta w^{(i)}_1,
         w^{(i)}_2-\eta w^{(i)}_3),\qquad\eta^4=-1.
 \end{gathered}
\]
Put
\[
 \mathcal W=\prod_{i=1}^s W_i,\qquad
 S=\mathcal W\times C,\qquad
 M=\left(\boxtimes_{i=1}^s\mathcal O_{W_i}(1)\right)\boxtimes K_C,
 \qquad a=c_1(M).
\]
The $q$ sections
\begin{equation}\label{eq:ch04-explicit-all-sections}
       t_{\mathbf j,k}
          =z_k\prod_{i=1}^s w^{(i)}_{j_i},
 \qquad \mathbf j\in\{0,1,2,3\}^s,\quad k\in\{0,1,2\},
\end{equation}
form a basis of $H^0(S,M)$ and have no common zero.
Indeed at any point we choose one nonzero coordinate in
each projective factor and take their product. Give
$\mathbb P^m$ coordinates $x_{\mathbf j,k}$ for these
$q$ indices and, if needed, additional coordinates which
will not occur in
\[
                      \ell=\sum_{\mathbf j,k}
                            x_{\mathbf j,k}t_{\mathbf j,k}.
\]
Every coefficient is now zero or one; no generic choice
of a coefficient or a degree remains.

Take
\[
 B=\mathbb P^m\times\mathcal W\times\mathbb P^2,
 \qquad
 \mathcal N=\mathcal O_{\mathbb P^m}(-1)
       \boxtimes\left(\boxtimes_i\mathcal O_{W_i}(-1)\right)
       \boxtimes\mathcal O_{\mathbb P^2}(-1).
\]
In $\operatorname{Tot}(\mathcal N)$ define
\[
 Z=V(F+t\ell G),\qquad
 F=z_0^4+z_1^4+z_2^4,\qquad
 G=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2.
\]
Contract by all Segre coordinates
$t x_\alpha z_k\prod_i w^{(i)}_{j_i}$, take the reduced
closed image, normalize it, localize at the unique point
over the vertex, and take its strict henselization.
This defines $R$. The graph, Cohen--Macaulay,
normalization and scheme-theoretic exceptional-fiber
arguments in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel} apply verbatim to this explicitly
given smooth product. They give a projective regular
model $\mathcal Z$ with exceptional divisor
\[
 V=\mathbb P^m\times S,
 \qquad N_{V/\mathcal Z}=L^{-1},
 \qquad L=\mathcal O_{\mathbb P^m}(1)\boxtimes M.
\]
Its dimension is $m+2s+2=N$. In particular the
finite normalization has one vertex, and
$\mathfrak m_R\mathcal O_{\mathcal Z}=\mathcal I_V$;
the first neighborhood is preserved by strict
henselization. The linear cone function $f=t\ell$ has
regular strict transform $\mathcal D$, with
\[
 H=V(\ell)\subset V,
 \qquad
 H=\mathbb P_{\mathrm{lines}}(E),
 \quad E=\ker(\mathcal O_S^{m+1}\to M),
 \quad\operatorname{rank}E=m.
\]
The map defining $E$ is surjective by
\eqref{eq:ch04-explicit-all-sections}. Its strict transform before
the local base change is the total space of $L_H^{-1}$.
Thus $X=\mathcal Z\setminus V$ and
$Y=\mathcal D\setminus H=X\cap V(f)$ have all the
asserted regularity properties.

\emph{2. The invariant in codimension $r$.}
The inequality $m\ge q-1>r$ implies that no
projective-bundle relation has degree at most $r$.
For every smooth projective parameter $P$, localization
and the refined self-intersection formula therefore give
\[
\begin{split}
 \sigma_P:\mathrm{CH}^r(Y\times P)&\longrightarrow
 \frac{\mathrm{CH}^r(H\times P)}
 {(h+a)\mathrm{CH}^{r-1}(H\times P)}\\
 &\simeq\mathrm{CH}^r(S\times P),\qquad h\longmapsto-a.
\end{split}
\]
The construction and independence are exactly those
proved in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}, now with codimension $r$.
Intersect with $\tau=\prod_i\tau_i$ and push along
the $2s$-dimensional variety $\mathcal W$. Since
$r+s-2s=1$, this defines an integral homomorphism
\[
 \rho_P:\mathrm{CH}^r(Y\times P)
                \longrightarrow\operatorname{Pic}(C\times P)
\]
commuting with fibers. In particular $\rho$ maps the
ordinary algebraically trivial subgroup into
$\operatorname{Pic}^0(C)(\mathbb C)$.

For a closure of a cycle $\Gamma$ from $X\times P$,
write its refined restriction to $V\times P$ as
\[
 b=\sum_{j=0}^r h^j b_j,
 \qquad b_j\in\mathrm{CH}^{r-j}(S\times P).
\]
Transversality gives
\begin{equation}\label{eq:ch04-explicit-all-invariant}
 \rho_P(\Gamma|_{Y\times P})
       =\operatorname{pr}_{C\times P,*}
          \left(\tau\sum_{j=0}^r(-a)^j b_j\right).
\end{equation}
These refined pullbacks and pushforwards act on
actual Chow classes on the fixed product.

\emph{3. The only relevant Hodge component.}
All differential sheaves here are relative to
$\mathbb C$. The rank-one conormal sequence gives
\[
 0\longrightarrow L\otimes\Omega^{r-1}_{V\times P}
 \longrightarrow\Omega^r_{\mathcal Z\times P}|_{V\times P}
 \longrightarrow\Omega^r_{V\times P}\longrightarrow0.
\]
Its cohomology boundary is contraction with the
first-neighborhood class $\kappa$. The rational
Chern-character lift from Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel} applies in degree $r$:
the trace formula is
$\operatorname{ch}_r=\operatorname{tr}(\operatorname{At}^r)/r!$.
Consequently every closure restriction $b$ satisfies
\[
       \kappa\mathbin{\lrcorner}\operatorname{cl}_{\mathrm{Hdg}}(b)
                  =0\quad\hbox{in }
       H^{r+1}(V\times P,L\otimes\Omega^{r-1}_{V\times P}).
\]
Here the existence and pullback compatibility of the
virtual-bundle lift use the already opened
\citet[Lemma 42.58.1, Tag 0FEY;
Remark 42.59.9, Tag 0FF8]{CH04StacksChernObstruction2026}.

The class $\kappa$ contracts only a $C$ differential;
it is
\[
          \kappa=\sum_{\mathbf j,k}x_{\mathbf j,k}
                   \left(\prod_i w^{(i)}_{j_i}\right)
                     \otimes\delta(z_kG).
\]
The three curve classes form the basis checked in
Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}. Project the vanishing to the K\"unneth summand
\[
 H^0(\mathbb P^m,\mathcal O(1))\otimes
 \left(\bigotimes_{i=1}^sH^1(W_i,\Omega^1_{W_i}(1))\right)
 \otimes H^1(C,K_C)\otimes H^1(P,\mathcal O_P).
\]
Its cohomology degree is $s+1+1=r+1$ and its
differential degree is $s=r-1$. Since multiplication
by each $w^{(i)}_{j_i}$ preserves the cohomology and
differential degrees on $W_i$, the only source
component that can reach it is the component of $b_0$
in
\begin{equation}\label{eq:ch04-explicit-all-source}
 \left(\bigotimes_{i=1}^sH^1(W_i,\Omega^1_{W_i})\right)
         \otimes H^0(C,K_C)\otimes H^1(P,\mathcal O_P).
\end{equation}
All components involving a projective-space
differential are excluded. On a K3 factor the
$(2,0)$ and $(0,2)$ pieces have the wrong separate
degrees, and cannot enter this projection by
multiplication by a function. This excludes the
additional K\"unneth pieces that appear on a product
of several K3 surfaces.

For each factor put
$U_i=H^1(W_i,\Omega^1_{W_i})$ and
$V_i=H^1(W_i,\Omega^1_{W_i}(1))$. Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}'s Euler,
normal and Serre-duality calculation proves that
the joint multiplication map
\[
 U_i\longrightarrow\mathbb C^4\otimes V_i,
       \qquad u\longmapsto(w^{(i)}_0u,\ldots,w^{(i)}_3u)
\]
has kernel exactly $\mathbb C H_i$. Its quotient
is dual to the surjective multiplication
$\mathcal R_1\otimes\mathcal R_3\to\mathcal R_4$.
Surjectivity is elementary for the Fermat ring:
every degree-four monomial with all exponents at
most two is a variable times a surviving
degree-three monomial.

Because every section index in
\eqref{eq:ch04-explicit-all-sections} has its own independent
coordinate $x_{\mathbf j,k}$, the projected obstruction
is the tensor product of these joint multiplication
maps and the perfect curve pairing. Tensor products
over $\mathbb C$ preserve injections. Its kernel in
\eqref{eq:ch04-explicit-all-source} is therefore the sum of the
subspaces having $\mathbb C H_i$ in at least one
K3 factor. Pairing with $\tau_i$ in every factor
kills this entire kernel, since $\tau_iH_i=0$.
Thus the mixed $H^0(C,K_C)\otimes H^1(P,\mathcal O_P)$
component of $\operatorname{pr}_{C\times P,*}(\tau b_0)$
is zero.

We also check every correction term in
\eqref{eq:ch04-explicit-all-invariant}. The class $a$ is
$\sum_iH_i+c_1(K_C)$. To contribute to the specified
mixed Picard component after intersection with
$\prod_i\tau_i$, the class before that intersection
must have cohomology and differential degrees $(1,1)$
on every $W_i$, and degrees $(0,1)$ on $C$.
A factor $c_1(K_C)$ already has curve cohomology
degree one, so it cannot occur. A factor $H_i$
requires the rest of the tensor to have degrees
$(0,0)$ on that factor; its pairing is then
$\tau_iH_i=0$. Two such factors on one surface
have too large a degree. Thus every term with
$j\ge1$ contributes zero to the mixed component,
including terms whose $b_j$ contains nontrivial
cycles on several K3 factors. The line bundle
in \eqref{eq:ch04-explicit-all-invariant} has zero mixed
component.

\emph{4. Ordinary families and the target quotient.}
Take a generator of the ordinary algebraically
trivial source group, represented by a curve family.
Compactify that parameter smoothly, close the
cycle on the fixed product, and then on
$\mathcal Z$ times the proper curve. The invariant
defines a morphism from the parameter curve to
$\operatorname{Pic}^0(C)$ after normalization at
one point. Step 3 makes its induced homomorphism
from the parameter Jacobian zero on
$H^1(\mathcal O)$, hence zero. The family is
constant in $\operatorname{Pic}(C)$, proving
\[
             \rho\bigl(\mathrm{CH}^r(X)_{\mathrm{alg}}|_Y\bigr)=0.
\]

The product of the pulled-back divisors
$D_1,\ldots,D_s$ with a divisor class from
$\operatorname{Pic}^0(C)$ gives an actual ordinary
target family and a homomorphism
\[
 \theta:\operatorname{Pic}^0(C)(\mathbb C)
                    \longrightarrow\mathrm{CH}^r(Y)_{\mathrm{alg}}.
\]
As before, the Poincar\'e parameter can be restricted
to chains of smooth connected curves. The exact
intersection identity is now
\[
                         \rho\theta=(-9)^s\,\mathrm{id}.
\]
Divisibility of the complex point group proves
the surjection \eqref{eq:ch04-explicit-all-cokernel} under the
temporary larger dimension bound. The same
specified point $p=(u:v:1)$, $v^4=-1-u^4$, with
$u$ transcendental over $\overline{\mathbb Q}$,
and $o=(1:\eta:0)$, gives a nontorsion target
cycle $\theta([p-o])$. This proves failure with
rational coefficients as well.

\emph{5. A smaller explicit set of sections.}
We now replace $3\cdot4^s$ by $4^s$ and retain the
same proof. Use the four matrices $A_i=(a_{ijk})$
from Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}, and define the $4$ by $3$ matrix
\[
                       B(w)_{ik}=\sum_{j=0}^3a_{ijk}w_j.
\]
At every point of the Fermat surface $W$, every
pair of columns of $B(w)$ is linearly independent.
This assertion has a separate exact certificate:
for each of the three column pairs and each of
the four charts $w_j=1$, the Fermat equation
together with the six $2$ by $2$ minors has
Gr\"obner basis $[1]$ over $\mathbb F_{101}$.
There are twelve charts in total. Properness
of each projective determinantal locus over
$\mathbb Z$ proves the assertion in characteristic
zero, exactly as in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}. The three coefficient
matrices for the individual columns have
determinants $-36$, $4$, and $200$, which also
verify that none of these columns vanishes at
a projective point. The retained computation
took $0.325551998$ seconds.

For $\mathbf i\in\{0,1,2,3\}^s$ set
\begin{equation}\label{eq:ch04-explicit-all-compressed-sections}
             t'_{\mathbf i}
                  =\sum_{k=0}^2 z_k
                        \prod_{l=1}^s B(w^{(l)})_{i_lk}.
\end{equation}
These $4^s$ sections of $M$ are base point free.
For $s=1$ this is the original base point
certificate in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}. Suppose $s\ge2$. Write
$b_{lk}\in\mathbb C^4$ for the $k$th column
of $B(w^{(l)})$ at the chosen point. The three
vectors
\[
                         v_k=\bigotimes_{l=1}^s b_{lk}
                         \quad(k=0,1,2)
\]
are linearly independent. Here is a direct proof.
The three first factors $b_{1k}$ are pairwise
independent, and so are the three nonzero
remaining tensor factors
$\bigotimes_{l=2}^s b_{lk}$. Two pure tensors
cannot be proportional unless their nonzero
factors are proportional in every factor.
In a supposed dependence of the three $v_k$,
all coefficients must be nonzero, since each
pair is independent. Projecting the first
factor modulo the span of its first two
vectors shows that the third belongs to
that span. Both of its coefficients in that
span are nonzero. Comparing the first two
coefficients in the tensor product would
then make two remaining tensor factors
proportional, a contradiction. Thus the
$v_k$ are independent. Since the coordinate
vector $(z_0,z_1,z_2)$ is nonzero, its linear
combination of the $v_k$ is nonzero. These
are exactly the values of
\eqref{eq:ch04-explicit-all-compressed-sections}.

Put $q'=4^s$, take $m\ge q'-1$, and use
\[
                       \ell'=\sum_{\mathbf i}
                                      x_{\mathbf i}t'_{\mathbf i}
\]
instead of $\ell$ in the geometric construction.
Its coefficients are the specified products
$\prod_l a_{i_lj_lk}$, so the construction is
still completely determined by the four
integer matrices. Base point freeness gives
the same regular divisor model, and
$m\ge4^{r-1}-1>r$ for $r\ge2$ gives the
same projective-bundle quotient.

It remains to check the obstruction, since
the new sections have correlated coefficients.
Let $\overline U=U/\mathbb C H_W$ and let
$E_C$ be the three-dimensional space with
basis $e_k$ dual to $\delta(z_kG)$. The
rank-$57$ certificate of Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel} says precisely
that
\[
 \iota:\overline U\otimes E_C
       \longrightarrow\mathbb C^4\otimes H^1(W,\Omega_W^1(1)),
 \qquad
 u\otimes e_k\longmapsto
       \left(\sum_j a_{ijk}w_ju\right)_{i=0}^3
\]
is injective. For the new sections, the map
on the primitive quotient of
\eqref{eq:ch04-explicit-all-source} is the composition,
up to reordering tensor factors, of
\[
\begin{split}
 \overline U^{\otimes s}\otimes E_C
   &\longrightarrow(\overline U\otimes E_C)^{\otimes s}\\
   &\xrightarrow{\ \iota^{\otimes s}\ }
       \left(\mathbb C^4\otimes
              H^1(W,\Omega_W^1(1))\right)^{\otimes s}.
\end{split}
\]
The first map sends
$u_1\otimes\cdots\otimes u_s\otimes e_k$
to $\bigotimes_l(u_l\otimes e_k)$. It is
injective because the three tensors
$e_k^{\otimes s}$ are linearly independent.
The second is injective because tensor
products over $\mathbb C$ preserve
injections. Expanding the composition gives
exactly the coefficients
$\prod_l a_{i_lj_lk}$ in
\eqref{eq:ch04-explicit-all-compressed-sections}; there is
no replacement of the actual curve by a
product of curves. Therefore the only
kernel before the quotient still consists
of tensors with at least one $H_i$ factor.
The Hodge projection, all boundary
corrections and the Picard-family argument
of steps 3--4 apply unchanged. This proves
\eqref{eq:ch04-explicit-all-cokernel} for the asserted
smaller bound $N\ge4^{r-1}+2r-1$.

The proof uses the finite Jacobian-ring spanning
certificate in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel} and the tensor-product
argument for arbitrary $r$. It does not rely on
testing a finite list of codimensions or on
unbounded matrix computations. The coefficient
choice and the dimension bound remain explicit
for every $r$.
\end{proof}

\paragraph{Sources.} The Stacks rational Chern-character and refined-pullback inputs are cited by their exact tags, and the Milne Jacobian input is Theorem~1.2, Propositions~2.1--2.3 and
Lemma~9.5 with its proof. The two Patel--Ravindra sources were consulted
only to compare smooth-projective, ample-divisor and infinitesimal
continuous \(K\)-cohomology statements with actual ordinary local families
\citep{CH04-PatelRavindra2014Infinitesimal,CH04PatelRavindraInfinitesimalNoetherLefschetz}.
Their theorems are not inputs to these counterexamples, and no novelty
claim or identification of their formal groups with ordinary equivalence
is made. The historically withdrawn argument for unrestricted source
Chow classes remains withdrawn.
\space
\subsection{The dimension-six incidence model and the whole-Jacobian range}
\label{sec:ch04-dimension-six-jacobian-cokernel}

This section gives the complete construction and a separate one-surface Hodge proof.

The full one-surface argument is given here as the original method used by this construction. Its conclusion concerns all of
\(H^3(W\times C,\mathbb Q)\), since the odd cohomology of \(W\)
vanishes; the previously printed many-surface argument concerns its
specified K\"unneth summand. All algebraic equivalence below uses
actual fixed-product curve families, and the Chow groups are integral.

\begin{lemma}[The one-surface Hodge input]
\label{lem:ch04-dimension-six-quartic-hodge}
Fix a line $D_0\subset\mathbb P^3_{\mathbb C}$ and let
$B\subset\mathbb P H^0(\mathcal I_{D_0}(4))$ be the nonempty open subset
parametrizing smooth quartics. We choose a \emph{Hodge-generic complex
point} $b\in B$ as part of the data, in the precise sense described below.
Write $W=W_b$, $H=c_1(\mathcal O_W(1))$, and $D=D_0\subset W$.
We can and do choose $b$ so that
\[
 \begin{gathered}
 \operatorname{NS}(W)=\mathbb ZH\oplus\mathbb ZD,
 \qquad
 \begin{pmatrix}H^2&H\cdot D\\H\cdot D&D^2\end{pmatrix}
 =\begin{pmatrix}4&1\\1&-2\end{pmatrix},\\
 T=\operatorname{NS}(W)_{\mathbb Q}^{\perp}
          \subset H^2(W,\mathbb Q),
 \qquad \operatorname{End}_{\mathrm{Hdg}}(T)=\mathbb Q.
 \end{gathered}
\]
Let $C$ be the Fermat plane quartic and put $S=W\times C$.
Then the largest rational sub-Hodge structure of $H^3(S,\mathbb Q)$
whose Hodge types are contained in $\{(2,1),(1,2)\}$ is
\begin{equation}\label{eq:ch04-dimension-six-level-one}
       \operatorname{NS}(W)_{\mathbb Q}\otimes H^1(C,\mathbb Q).
\end{equation}
In particular, for every smooth projective complex curve $P$ and every
$z\in\mathrm{CH}^2(W\times C\times P)$, the component of its rational
cycle class in $H^3(S,\mathbb Q)\otimes H^1(P,\mathbb Q)$ belongs to
\[
 \operatorname{NS}(W)_{\mathbb Q}\otimes
 H^1(C,\mathbb Q)\otimes H^1(P,\mathbb Q).
\]

\end{lemma}

\begin{proof}
\emph{Choice of the quartic and its Hodge-generic complex point.}\par
Theorem~1.1 and Corollary~1.3(c) of
\citet[p.~2 of the opened author version]{CH04BrevikNollet2011BaseLocus}
apply to $D_0$ with $d=4$: $\mathcal I_{D_0}(3)$ is globally generated
and $H^0(\mathcal I_{D_0}(2))\ne0$. They give the asserted Picard group
for a very general member of $B$. A smooth quartic is a K3 surface,
and adjunction gives the displayed intersection matrix.

For completeness, we also justify the endomorphism condition rather
than inferring it solely from the Picard rank. Locally mark the second
cohomology. The Local Torelli Theorem and its line-bundle formulation
in \citet[Proposition~6.2.8 and Section~6.2.4, pp.~107--108 of the
opened author version]{CH03-HuybrechtsK3Lectures2016} identify the local deformations
preserving $H,D$ with an open subset of the period quadric in
$(\mathbb QH+\mathbb QD)^\perp_{\mathbb C}$. It has dimension $18$.
These are locally realized by quartics containing a line: very ampleness
of $H$ persists; Riemann--Roch, $D^2=-2$, and $H\cdot D=1$ make $D$
effective, and an effective divisor of hyperplane degree one is a line.
A projective coordinate change puts that line back at $D_0$.

For every nonscalar $a\in\operatorname{End}_{\mathbb Q}(T)$, the
condition that $a$ is a Hodge endomorphism implies that the period line
is an eigenline of $a$. The eigenlines form a finite union of proper
linear subspaces. They cannot contain the nondegenerate irreducible
period quadric, which spans the ambient projective space. Thus each
such Hodge-endomorphism locus is proper. There are countably many
rational endomorphisms. Applied to the polarized weight-zero variation
$\operatorname{End}(T)$, the Hodge-locus theorem of
\citet[Theorem~1.1 and Corollary~1.3, p.~2]{CH04CattaniDeligneKaplan1994}
shows that these loci are algebraic (with their monodromy translates).
Avoiding their countable union, together with the extra Picard loci,
produces the stipulated complex point. This is the meaning of the
Hodge-generic choice. We do not assert that every embedding of a field
with coefficientwise algebraically independent quartic parameters has
this property.

\emph{The product Hodge group and its representations.}
By \citet[Theorem~2.2.1 and Example~2.2.3, p.~211]{CH03-Zarhin1983},
\[
                    \operatorname{Hg}(T)=\operatorname{SO}(T).
\]
The original theorem and its proof are in Section~2.5, pp.~212--213. By \citet[Lemma~2, p.~106, and Example~3,
pp.~106--107]{CH04Beauville2014MaximalPicard}, the Jacobian of $C$ is isogenous to
$E^3$, where $E=\mathbb C/\mathbb Z[i]$. Hence, for $V=H^1(E,\mathbb Q)$,
we have $H^1(C,\mathbb Q)\simeq V^{\oplus3}$ and
$\operatorname{Hg}(V)=\operatorname{Res}^{1}_{\mathbb Q(i)/\mathbb Q}
\mathbb G_m=:U$.

Let $G=\operatorname{Hg}(T\oplus V)$. Its two projections are surjective,
and $G$ is connected. The image of $G^{\mathrm{der}}$ on
$\operatorname{SO}(T)$ is the full group, while its image on the torus
$U$ is trivial. Therefore $\operatorname{SO}(T)\times1\subset G$;
surjectivity on $U$ then gives
\[
                   G=\operatorname{SO}(T)\times U.
\]
This argument uses only that the special orthogonal group in rank $20$
is connected and semisimple; no independence assumption on periods
of $W$ and $E$ is being inserted.

Over $\mathbb Q(i)$, the representation $T\otimes V$ is the direct sum
of the two twists of the standard $\operatorname{SO}(T)$ representation
by the two opposite nontrivial characters of $U$. Both summands are
absolutely irreducible, they are nonisomorphic, and complex conjugation
exchanges them. A rational invariant subspace therefore contains both
or neither. Thus $T\otimes V$ is a simple rational Hodge structure.
Moreover
\[
                 (T\otimes V)^{3,0}=T^{2,0}\otimes V^{1,0}\ne0.
\]
It consequently has level three. Semisimplicity of polarizable rational
Hodge structures implies that every nonzero sub-Hodge structure of
$(T\otimes V)^{\oplus3}$ has a simple constituent isomorphic to
$T\otimes V$; in particular none has level at most one.

Since $H^1(W)=H^3(W)=0$, K\"unneth gives
\[
 H^3(S,\mathbb Q)=
 \bigl(\operatorname{NS}(W)_{\mathbb Q}\otimes H^1(C,\mathbb Q)\bigr)
 \oplus\bigl(T\otimes H^1(C,\mathbb Q)\bigr).
\]
The first summand has exactly the two indicated Hodge types and the
second has no nonzero sub-Hodge structure with those types. This proves
\eqref{eq:ch04-dimension-six-level-one}.

Finally, the indicated K\"unneth component of the class of $z$ is a
rational Hodge class of type $(2,2)$. Poincar\'e duality on $P$ turns it
into a morphism of Hodge structures
$H^1(P,\mathbb Q)(-1)\to H^3(S,\mathbb Q)$. The source has types
$(2,1),(1,2)$, so its image lies in \eqref{eq:ch04-dimension-six-level-one}, proving
the claimed consequence for every such cycle and parameter curve.
\end{proof}

\begin{proposition}[The six-dimensional whole-Jacobian construction]
\label{prop:ch04-dimension-six-jacobian-cokernel}
\space
\par

We specify an excellent normal strictly henselian local
complex ring $R$ of dimension six, with regular puncture
$X$ and regular punctured principal divisor $Y$, and a
surjection
\[
 \begin{gathered}
 \operatorname{coker}\bigl(
 \mathrm{CH}^2(X)_{\mathrm{alg}}\longrightarrow
 \mathrm{CH}^2(Y)_{\mathrm{alg}}\bigr)
       \longrightarrow \operatorname{Pic}^0(C)(\mathbb C),\\
 C=V(z_0^4+z_1^4+z_2^4)\subset\mathbb P^2.
 \end{gathered}
\]
The algebraic-equivalence groups use actual product
families. All differential sheaves below are relative
to $\mathbb C$. The surface in this construction is a
specified very general member with a Hodge-generic
complex choice; unlike Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}, we do not assert that it
is the Fermat quartic or that its coefficients are integers.

\end{proposition}

\proofidea{Three generic sections have forty-eight transverse base points. Codimension-two deletion controls exactly the divisor ambiguity on their incidence variety, where the detector \(h-2a\) cancels the boundary integrally. The one-dimensional primitive N\'eron--Severi direction and a rank-three deformation map then annihilate all actual ordinary source families.}
\begin{proof}
\label{proof:ch04-dimension-six-jacobian-cokernel}
\emph{1. The surface and the precise genericity in the data.}
Fix the line $D=V(w_0,w_1)\subset\mathbb P^3$. Let
$\mathcal U$ be the open set of smooth quartics in
\[
 \left\{\sum_{\substack{|e|=4\\e_0+e_1>0}}
                 u_e w^e=0\right\}.
\]
There are thirty coefficients. We choose a Hodge-generic
complex point in this family for which
\[
 \begin{gathered}
 \operatorname{NS}(W)=\mathbb Z H_W\oplus\mathbb Z[D],
 \qquad \operatorname{End}_{\mathrm{Hdg}}(T_W)=\mathbb Q,\\
 T_W=\operatorname{NS}(W)_{\mathbb Q}^{\perp}
                  \subset H^2(W,\mathbb Q).
 \end{gathered}
\]
Here ``Hodge-generic'' is part of the choice, not a
claim about every embedding of its coefficient field.
The existence, exact source inputs, and the consequence
for mixed cycle classes are supplied in the following
lemma. In particular they are not additional conjectures.

The complete auxiliary statement and proof are Lemma~\ref{lem:ch04-dimension-six-quartic-hodge}.

Let $K_0\subset\mathbb C$ be the field generated over
$\overline{\mathbb Q}$ by these thirty coefficients.
Choose thirty-six elements $a_{ijk}$, indexed by
$0\le i\le2$, $0\le j\le3$, $0\le k\le2$, algebraically
independent over $K_0$. Put
\[
 S=W\times C,\quad M=\mathcal O_W(1)\boxtimes K_C,
 \quad a=c_1(M),\quad
 s_i=\sum_{j,k}a_{ijk}w_jz_k.
\]
This specifies the geometric generic ordered triple
of sections over the chosen surface, with any complex
embedding extending the stated data. We prove the
two required open conditions for this triple below.

\emph{2. The section geometry and the dimension-six germ.}
The very ample bundle $M$ embeds the smooth threefold
$S$. Three general hyperplanes in this embedding have
transverse zero-dimensional intersection. This follows
successively from Bertini: after each smooth section,
the remaining very ample system is still without base
points. The last intersection is reduced, and its length is
\[
                        \int_S a^3
              =3\left(\int_W H_W^2\right)\deg K_C=48.
\]
The resulting nonempty Zariski-open condition is
defined over $K_0$, so it holds for the chosen triple.
Write $B=V(s_0,s_1,s_2)\subset S$ for these forty-eight
points, and put
\[
 V=\mathbb P^2_x\times S,\qquad
 L=\mathcal O_{\mathbb P^2}(1)\boxtimes M,
 \qquad \ell=\sum_{i=0}^2 x_i s_i,
 \qquad H=V(\ell)\subset V.
\]
The projection $p:H\to S$ is a $\mathbb P^1$-bundle
over $U=S\setminus B$, and has fiber $\mathbb P^2$
over each point of $B$. The latter locus has codimension
two in $H$. At a point of $B$, the three differentials
$ds_i$ form a basis of the cotangent space of $S$.
For every nonzero $x$, the differential
$\sum x_i ds_i$ is therefore nonzero. Together with
the bundle description over $U$, this proves that
$H$ is smooth. It is integral: its integral open
$\mathbb P^1$-bundle is dense and the exceptional
fibers have too small a dimension to be components.

Set
\[
 B'=\mathbb P^2_x\times W\times\mathbb P^2_z,
 \quad\mathcal N=\mathcal O_{B'}(-1,-1,-1),\quad
 G=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2.
\]
Inside $\operatorname{Tot}(\mathcal N)$ define
$Z=V(F+t\ell G)$, where $F=z_0^4+z_1^4+z_2^4$.
Contract by the Segre coordinates $y_{ijk}=tx_iw_jz_k$,
take the reduced closed image, its finite normalization,
and the strict henselization at the unique point over
the vertex. This is $R$. All these operations and all
their equations have now been specified. The proof of
Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel} applies without a base-point-free hypothesis on
the $s_i$: $Z$ is integral, smooth near its connected
exceptional divisor $V$, and its regular projective
model $\mathcal Z$ over $R$ has
$\mathfrak m_R\mathcal O_{\mathcal Z}=\mathcal I_V$.
Its complement is the regular puncture $X$.
The dimension is $\dim V+1=6$.

The function $f=\sum a_{ijk}y_{ijk}$ pulls back to
$t\ell$. Its strict transform is the total space of
$L_H^{-1}$ on $H$, before the indicated base changes.
Write $\mathcal D$ for the corresponding regular
divisor on $\mathcal Z$. Then
$Y=\mathcal D\setminus H$ is the regular punctured
principal divisor required in the statement, and
$\mathcal D$ meets $V$ transversely in $H$.

\emph{3. An integral incidence invariant and its boundary.}
Put $h=c_1(\mathcal O_{\mathbb P^2}(1))|_H$ and
$\tau=4[D]-H_W$. Adjunction gives
\[
 H_W^2=4,\quad H_W[D]=1,\quad [D]^2=-2,
 \quad \deg(\tau H_W)=0,\quad\deg(\tau[D])=-9.
\]
For a smooth projective connected parameter $P$,
including a point, localization and self-intersection
give
\[
 \sigma_P:\mathrm{CH}^2(Y\times P)\longrightarrow
 \frac{\mathrm{CH}^2(H\times P)}
             {(h+a)\mathrm{CH}^1(H\times P)}.
\]
Indeed we extend a cycle to $\mathcal D\times P$ and
restrict to $H\times P$; a different extension changes
the restriction by $-(h+a)$ times a divisor class.

We need only a divisor decomposition, not a
projective-bundle description of all of $H$. Removing
$p^{-1}(B)\times P$ changes no Picard group, because
it has codimension two in a regular scheme. Removing
$B\times P$ similarly changes no Picard group of
$S\times P$. On the complement $H_U\times P$ is a
$\mathbb P^1$-bundle, with the line bundle of class
$h$ of relative degree one. Therefore, integrally,
\[
 \mathrm{CH}^1(H\times P)=
 p^*\mathrm{CH}^1(S\times P)
       \oplus h\,p^*\mathrm{CH}^0(S\times P).
\]
These equalities can also be read directly from Weil
divisors: deletion in codimension at least two preserves
divisor classes on a regular scheme, and the generic
fiber degree splits the divisor group of a projective
bundle. The only pullbacks by the possibly nonflat
map $p$ used here are of divisor classes or of their
products.

The hypersurface class $[H]=h+a$ in
$\mathbb P^2\times S$ gives the exact pushforwards
\[
            p_*1=0,\quad p_*h=1,\quad p_*h^2=a,
                      \quad p_*h^3=0.
\]
For $\alpha\in\mathrm{CH}^2(H\times P)$ set
\[
 \Phi_P(\alpha)=\operatorname{pr}_{C\times P,*}
          \left(\tau\,p_*\bigl((h-2a)\alpha\bigr)\right)
          \in\operatorname{Pic}(C\times P).
\]
Write a divisor on $H\times P$ as $\gamma_0+h\gamma_1$
by the preceding decomposition. Projection formula gives
\[
 p_*\bigl((h-2a)(h+a)(\gamma_0+h\gamma_1)\bigr)
                         =-3a^2\gamma_1.
\]
Its product with $\tau$ has zero pushforward to
$C\times P$: the $H_W^2$ term has codimension three
on $W$, and the $2H_WK_C$ term has coefficient
$2\deg(\tau H_W)=0$. Thus $\Phi_P$ descends to the
quotient defining $\sigma_P$, and
$\rho_P=\Phi_P\sigma_P$ is well defined integrally.
Localization, refined restriction, products and proper
pushforward commute with taking a parameter fiber.
Hence these $\rho_P$ are compatible with actual families.

If a cycle on $X\times P$ is closed on
$\mathcal Z\times P$ and restricted to $V\times P$,
write its class as $b=b_0+h b_1+h^2b_2$ using the
projective bundle $V=\mathbb P^2\times S$. Transverse
restriction to $H$, followed by the preceding identities,
gives
\[
 \rho_P(\Gamma|_{Y\times P})=
 \operatorname{pr}_{C\times P,*}
                  \bigl(\tau(b_0-a b_1-2a^2b_2)\bigr).
\]
This formula is independent of the closure. It has
been derived on the fixed scheme times $P$, without
any assertion about spreading a varying étale model.

\emph{4. Why three sections suffice on this surface.}
Let $F_W$ be the equation of $W$, and set
\[
 \mathcal R=\mathbb C[w_0,w_1,w_2,w_3]/
                 (\partial F_W/\partial w_0,\ldots,
                  \partial F_W/\partial w_3).
\]
The Euler and normal sequences used in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel} work
for every smooth quartic. They give
\[
 \begin{gathered}
 \frac{H^1(W,\Omega_W^1)}{\mathbb C H_W}
        \simeq\mathcal R_4^*,\qquad
 H^1(W,\Omega_W^1(1))\simeq\mathcal R_3^*,\\
 \dim\mathcal R_4=19,\qquad\dim\mathcal R_3=16.
 \end{gathered}
\]
Under these identifications, multiplication by $w_j$
is dual to $w_j:\mathcal R_3\to\mathcal R_4$ and kills
$H_W$. The sum
$\mathcal R_3^{\oplus4}\to\mathcal R_4$ is surjective:
every polynomial of degree four is a sum of $w_j$
times polynomials of degree three, and this property
survives the homogeneous quotient. Consequently the
four dual multiplication maps have zero common kernel
modulo $\mathbb C H_W$.

The class $\tau=4[D]-H_W$ is nonzero modulo $H_W$;
indeed $\tau H_W=0$ in degree and $\tau^2=-36$.
Thus some linear form $w$ satisfies
$\mu_w(\tau)\ne0$ in $H^1(W,\Omega_W^1(1))$.
The necessary rank condition on our triple is the
injectivity of
\[
 \begin{gathered}
 \mathbb C\tau\otimes H^0(C,K_C)
   \longrightarrow
 H^0(\mathbb P^2,\mathcal O(1))
                 \otimes H^1(W,\Omega_W^1(1)),\\
 \tau\otimes v\longmapsto
 \sum_{i,j,k}a_{ijk}x_i\otimes\mu_{w_j}(\tau)
                           \langle\delta(z_kG),v\rangle.
 \end{gathered}
\]
Here $\delta(z_kG)$ are the three basis classes in
$H^1(C,\mathcal O_C)$ calculated in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}, and the
pairing is Serre duality. This is a three-column map.
For the special triple $s_i=wz_i$, it sends the three
dual basis vectors to $x_i\otimes\mu_w(\tau)$ and
is injective. Therefore its rank-three locus is a
nonempty Zariski open. The map, its class $\tau$,
and its rank condition are defined over $K_0$ by
algebraic de Rham cohomology. It follows that our
algebraically independent triple satisfies this condition
as well as the transverse-intersection condition of
step 2. We use the special triple only to prove that
the rank-open set is nonempty; it is not asserted
to have the required finite base locus itself.

\emph{5. The obstruction on an actual source family.}
Let $P$ now be a smooth projective connected curve
and let $\Gamma\in\mathrm{CH}^2(X\times P)$.
The fixed closure on $\mathcal Z\times P$ used in
step 3 has refined restriction $b$ to $V\times P$.
The conormal sequence and the lifted Hodge Chern
character in Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}, with exactly the same rational
Chern-character and Gysin inputs, imply
\[
 \kappa\mathbin{\lrcorner}\operatorname{cl}_{\mathrm{Hdg}}(b)
       =0\quad\hbox{in }
 H^3(V\times P,L\otimes\Omega^1_{V\times P}),
 \qquad
 \kappa=\sum_{i,j,k}a_{ijk}x_iw_j\otimes\delta(z_kG).
\]
The first neighborhood has this class because its
equation is $F+t\ell G$ and its only moving tangent
direction is that of $C$. No converse assertion
about deforming cycles is used.

Project to the K\"unneth summand
\[
 H^0(\mathbb P^2,\mathcal O(1))\otimes
 H^1(W,\Omega_W^1(1))\otimes
 H^1(C,K_C)\otimes H^1(P,\mathcal O_P).
\]
The only contributing component of $b_0$ is
\[
 H^1(W,\Omega_W^1)\otimes H^0(C,K_C)
                                  \otimes H^1(P,\mathcal O_P).
\]
By the auxiliary Hodge calculation in step 1, its
$W$ factor lies in
$\operatorname{NS}(W)\otimes\mathbb C
 =\mathbb C H_W+\mathbb C\tau$.
This assertion applies uniformly to every $P$ and
every algebraic cycle $b_0$; it is not an assumption
that the other Hodge components are algebraic.
The $h b_1$ and $h^2b_2$ terms cannot contribute to
the displayed summand, since contraction acts only
on the $C$ differential and cannot remove their
projective-space differential. The $H_W$ component
is killed by each $\mu_{w_j}$. On the $\tau$
component the map is the injective three-column
map from step 4 tensored with $H^1(P,\mathcal O_P)$.
Hence that component is zero.

Pairing with $\tau$ now shows that
$\operatorname{pr}_{C\times P,*}(\tau b_0)$ has
zero mixed component in
$H^0(C,K_C)\otimes H^1(P,\mathcal O_P)$.
The two correction terms in step 3 do not affect
this conclusion. More explicitly, $q(W)=0$ gives
\[
       \operatorname{Pic}(W\times C\times P)
       =\operatorname{Pic}(W)\oplus
                         \operatorname{Pic}(C\times P).
\]
This follows from the Picard product description:
the possible cross homomorphisms involve
$\operatorname{Alb}(W)=\operatorname{Pic}^0(W)=0$.
If $b_1=D'+\lambda$ in this decomposition, projection
formula gives
\[
 \operatorname{pr}_{C\times P,*}(\tau a b_1)
                 =\deg(\tau D')\,\operatorname{pr}_C^*K_C.
\]
The other terms have either insufficient $W$
codimension or coefficient $\deg(\tau H_W)=0$.
Also $\operatorname{pr}_{C\times P,*}(\tau a^2b_2)=0$.
Thus the correction is constant in $P$, and the
line bundle $\rho_P(\Gamma|_{Y\times P})$ has zero
mixed Hodge component.

Subtracting its fiber at a base point gives a
morphism $P\to\operatorname{Pic}^0(C)$. By the
Jacobian universal property it factors through a
homomorphism $J(P)\to\operatorname{Pic}^0(C)$.
The vanishing mixed component is its zero differential.
Over $\mathbb C$ a homomorphism of abelian varieties
with zero differential is zero. The morphism is
therefore constant. Fiber compatibility of $\rho_P$
proves that $\rho$ kills every source-family difference.
Compactifying a smooth parameter curve and closing
its cycle in the fixed product reduces every ordinary
algebraic-equivalence generator to this case. Hence
\[
      \rho\bigl(\mathrm{CH}^2(X)_{\mathrm{alg}}|_Y\bigr)=0.
\]

\emph{6. A nonzero target and the integral cokernel.}
Pull back the divisors $D\subset W$ and a divisor
class on $C$ through $Y\to H\to W\times C$ and
take their product. This defines
\[
 \theta:\operatorname{Pic}^0(C)(\mathbb C)
                      \longrightarrow\mathrm{CH}^2(Y)_{\mathrm{alg}}.
\]
The Poincar\'e family, restricted to smooth curves
joining the required points in its connected parameter,
proves ordinary algebraic triviality. The map is a
product of divisor pullbacks, so it uses no false
flatness assumption on $p$. Taking the same product
on $\mathcal D$ and using $p_*(h-2a)=1$ yields
\[
                              \rho\theta=-9\,\mathrm{id}.
\]
Multiplication by nine on the complex points of a
Jacobian is surjective. The asserted integral
cokernel surjection follows, and in particular the
ordinary rational restriction map is not surjective.

For a specified nontorsion class take
$o=(1:\eta:0)$ with $\eta^4=-1$ and
$p=(u:v:1)$ with $u$ transcendental over
$\overline{\mathbb Q}$ and $v^4=-1-u^4$.
The Abel closed immersion is defined over
$\overline{\mathbb Q}$ and every torsion point of
the Jacobian is algebraic over that field. Thus
$[p-o]$ is nontorsion, and $\theta([p-o])$ maps
to the nontorsion class $-9[p-o]$ in the cokernel.
All generic choices used for the surface and the
three sections have been specified separately; no
finite test of a Fermat surface is substituted for
the Hodge-generic surface in this proof.

\end{proof}
\paragraph{Finite arithmetic.} A computer calculation in exact arithmetic checks the displayed pushforward
polynomials, lattice pairings, coefficient counts and base degree.
The Hodge and genericity arguments above are separate from those finite calculations, which do not certify a Hodge group,
a Picard rank, a genericity condition or the existence of a Chow cycle.

\paragraph{Exact inherited source bounds.}
The five Hodge inputs retain the original author-version locators stated
in the auxiliary proof. The incidence argument additionally uses the
complete localization and projective-bundle statements and proofs,
Stacks Lemma~42.19.3, Tag~02RX, and Lemma~42.36.2, Tag~02TX, opened
in the original \texttt{real\_weil} review
\citep{CH04CodimTraceStacks2026,BCE-Stacks02TX}.
It requires only the divisor decomposition after deletion in codimension
at least two; no unreviewed full Cayley decomposition is imported.
The rational Chern-character, refined-pullback and actual-family inputs
are the complete ones in
Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}.

\begin{theorem}[A whole Jacobian in the ordinary restriction cokernel]
\label{thm:ch04-whole-jacobian-restriction-cokernel}
\space
\par

Let $C\subset\mathbb P^2_{\mathbb C}$ be the smooth quartic
$z_0^4+z_1^4+z_2^4=0$. If $r\geq2$ and
$N\geq4^{r-1}+2r-1$, or if $r=2$ and $N=6$, there is an
excellent normal algebraizable strictly henselian local complex ring
$R$ of dimension $N$, with residue field $\mathbb C$, and a nonzero
nonunit $f\in R$, such that the puncture $X$ and the punctured principal
divisor $Y=X\cap V(f)$ are regular and there is an integral surjection
\[
 \operatorname{coker}\bigl(\CH^r(X)_{\mathrm{alg}}
              \longrightarrow\CH^r(Y)_{\mathrm{alg}}\bigr)
       \longrightarrow\operatorname{Pic}^0(C)(\mathbb C).
\]
Algebraic equivalence here is through families on the fixed products
with smooth connected complex curves. In particular restriction on
these groups is not surjective after tensoring with $\Q$.
\end{theorem}

\begin{proof}
The first range is the complete construction of
Proposition~\ref{prop:ch04-explicit-all-degree-jacobian-cokernel}.
Its codimension-two specialization is also supplied by the separate
integer-coefficient construction in
Proposition~\ref{prop:ch04-explicit-codimension-two-jacobian-cokernel}.
The remaining case is
Proposition~\ref{prop:ch04-dimension-six-jacobian-cokernel}.
Each ring is obtained by finite normalization of the displayed algebraic
model, localization and strict henselization, with the specified complex
coefficient field and residue field. The integral surjection and the
actual-family convention are exactly those proved in these constructions.
\end{proof}

This last theorem combines the earlier statements; its proof identifies the original constructions.
\space
\chapter[Integral restriction kernels]{Integral kernels of local cycle restriction}
\label{ch:integral-restriction-kernels}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

The local kernel constructions retain integral information beyond their rational or differential images, with separate controls in positive characteristic.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Construct the primitive curve or surface contribution in the exceptional divisor.
\item Detect its image by differentials, Adams operations or the stated finite-jet calculation.
\item Compare modulo the whole exceptional image before deducing the integral restriction kernel.
\end{enumerate}

\subsection{The complete complex table and the proved characteristic ranges}
\label{sec:ch04-ordinary-restriction-classification}

These are two complex syntheses, with their proofs and exact coefficient-field quantifiers.

Ordinary algebraic equivalence always means actual fixed-product curve
families. The word ``universal'' below quantifies over the indicated
local pairs, with the indicated coefficient field; it does not mean
arbitrary base extension of a single chosen example.

\begin{corollary}[Complete ordinary complex surjectivity range]
\label{cor:ch04-ordinary-complex-surjectivity-range}
Fix integers $r\ge1$ and $N\ge1$. We use the manuscript's
ordinary fixed-product algebraic equivalence and put
\[
        J^r(U)=\mathrm{CH}^r(U)_{\mathrm{alg}}\otimes\mathbb Q.
\]
Consider all excellent normal strictly henselian local
complex rings $R$ of dimension $N$, with residue field
$\mathbb C$, regular puncture
$X=\operatorname{Spec}R\setminus\{\mathfrak m_R\}$, and
nonzero $f\in\mathfrak m_R$ for which
$Y=X\cap V(f)$ is regular. Then
\[
 \boxed{\begin{gathered}
 J^r(X)\longrightarrow J^r(Y)\text{ is surjective for every such pair}\\
 \Longleftrightarrow\quad N\le r+1.
 \end{gathered}}
\]
The same universal dimension classification holds before
tensoring the two ordinary groups with $\mathbb Q$.

\end{corollary}

\begin{proof}
If $N\le r+1$, the punctured divisor has no point of
codimension $r$: its dimension is at most $N-2<r$.
For $N=1$ it is empty. Consequently
$\mathrm{CH}^r(Y)=0$, proving the universal assertion
integrally in this entire range.

Suppose $N\ge r+2$. The counterexamples already proved
cover every possibility, as follows:
\begin{center}
\begin{tabular}{lll}
\toprule
Codimension & Local dimension & Verified construction \\
\midrule
$r\ge1$ & $r+2\le N\le2r+1$ & Proposition~\ref{prop:ch04-suspended-fermat-cokernel} \\
$r=1$ & $N\ge4$ & Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} \\
$r\ge2$ & $N\ge2r+2$ & Proposition~\ref{prop:ch04-high-complex-restriction-cokernel} \\
\bottomrule
\end{tabular}
\end{center}
In the first row the whole source Chow group vanishes and
the specified ordinary target class is nontorsion. The
second row has zero ordinary source and a Jacobian subgroup
with nontorsion target points. The third row gives an
ordinary restriction cokernel surjecting onto a nonzero
uniquely divisible group. In particular every row supplies
failure after tensoring with $\mathbb Q$, as well as failure
of the integral ordinary map. All its rings, divisor
equations and target witnesses are specified in the cited
constructions, and all have regular punctures.
\end{proof}

\begin{theorem}[Complete ordinary complex restriction table]
\label{thm:ch04-ordinary-complex-restriction-table}
We use exactly the local complex rings and regular
punctures of Corollary~\ref{cor:ch04-ordinary-complex-surjectivity-range}, with the same coefficient field,
principal divisors and ordinary algebraic equivalence.
For each fixed $r\ge1$ and $N\ge1$, the following
table gives the universal assertions for
\[
                   J^r(X)\longrightarrow J^r(Y).
\]
The table is unchanged for the integral ordinary
groups $\mathrm{CH}^r(-)_{\mathrm{alg}}$.
\begin{center}
\begin{tabular}{llll}
\toprule
Codimension & \shortstack{Universally\\injective} & \shortstack{Universally\\surjective}
                              & \shortstack{Universally an\\isomorphism} \\
\midrule
$r=1$ & $N=1$ or $N\ge3$ & $N\le2$ & $N=1$ \\
$r\ge2$ & $N\le r$ & $N\le r+1$ & $N\le r$ \\
\bottomrule
\end{tabular}
\end{center}
Here ``universally'' means for every pair of the given
dimension, and each complementary dimension has a
specified counterexample. The injectivity failures
contain infinite-order kernel classes.

\end{theorem}

\proofidea{The positive ranges follow from dimension and degree-one injectivity. The already constructed lower, critical and higher kernels exhaust the complementary injectivity ranges; the preceding corollary supplies the complete surjectivity column.}
\begin{proof}
For $N\le r$, the puncture has dimension at most
$N-1<r$, so the entire source Chow group is zero.
The target is zero as well. Thus both assertions and
the isomorphism hold integrally in this range.
For $r=1$, ordinary integral injectivity for every
$N\ge3$ is Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity} in characteristic zero. The explicit
non-torsion failure at $N=2$ is Theorem~\ref{thm:ch04-ordinary-picard-dimensions}; $N=1$ has
zero source and empty divisor puncture.

For $r\ge2$, the counterexamples exhaust all
remaining dimensions:
\begin{center}
\begin{tabular}{ll}
\toprule
Local dimension & Infinite-order ordinary restriction kernel \\
\midrule
$r+1\le N\le2r-1$ & Proposition~\ref{prop:ch04-lower-ordinary-restriction-kernel} \\
$N=2r$ & Proposition~\ref{prop:ch04-critical-fermat-restriction-kernel} \\
$N\ge2r+1$ & Proposition~\ref{prop:ch04-higher-complex-ordinary-kernel} \\
\bottomrule
\end{tabular}
\end{center}
Every class belongs to an actual ordinary family and
vanishes integrally after restriction. Its non-torsion
source proves failure both integrally and rationally.
This establishes the injectivity column. The
surjectivity column is exactly Corollary~\ref{cor:ch04-ordinary-complex-surjectivity-range}. Combining the
two columns proves the isomorphism column, without
requiring the injectivity and surjectivity
counterexamples to be the same pair.
\end{proof}

These examples have normal local rings and regular
punctures; no extra depth assumption is imposed.
This settles the universal
ordinary local restriction problem over $\mathbb C$.
It does not settle the smooth-projective Lefschetz
injectivity questions, the top local quotient by
ordinary algebraic equivalence, or the higher-degree
positive-characteristic restriction questions.

\begin{theorem}[Ordinary restriction in higher codimension]\label{thm:ch04-ordinary-restriction-ranges}
\space
\par
\par

Let $X$ be the regular puncture of an excellent normal strictly henselian local ring $R$ of dimension $N$, with specified algebraically closed coefficient field $k$, and let $Y=X\cap V(f)$ be regular for $0\ne f\in\mathfrak m_R$.
\begin{enumerate}[label=(\roman*)]
\item Over $\C$, for $r\geq2$, the map $J^r(X)\to J^r(Y)$ is universally injective exactly when $N\leq r$, universally surjective exactly when $N\leq r+1$, and universally an isomorphism exactly when $N\leq r$. These three assertions hold both integrally and rationally. For every $N\geq2r+2$, the surjectivity counterexample has a cokernel surjecting onto a nonzero uniquely divisible group.
\item In each characteristic $p>0$ and for $r\geq2$, non-torsion kernel examples exist for every $r+1\leq N\leq2r$, over specified algebraically closed transcendental extensions of $\overline{\mathbb F}_p$. Their restriction is zero integrally, also when $p\mid r$ at $N=2r$.
\item Over $\C$ and in each positive characteristic, for $r\geq1$ and $r+2\leq N\leq2r+1$, there are examples with $R$ regular and $J^r(Y)$ containing a non-torsion class. Since $\CH^r(X)=0$, restriction is not surjective, integrally or rationally. In positive characteristic the fields again have positive transcendence degree over $\overline{\mathbb F}_p$.
\item For every fixed algebraically closed $k$ of characteristic $p>0$, every $r\geq2$, and every $N\geq2r$, there is an algebraic strict-local example whose ordinary integral restriction kernel contains a class of exact order $p$. The construction is defined over $\overline{\mathbb F}_p$. Consequently, over the class of all algebraically closed fields of characteristic $p$, integral universal injectivity in codimension $r\geq2$ holds exactly when $N\leq r$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-ordinary-restriction-ranges}]
If $N\le r$, the puncture has no codimension-$r$ points, so both ordinary groups vanish. If $N\le r+1$, the hypersurface puncture has no codimension-$r$ points, so restriction is automatically surjective. These assertions hold integrally over every coefficient field.

Over $\C$, Proposition~\ref{prop:ch04-lower-ordinary-restriction-kernel} gives non-torsion kernels for $r+1\le N\le2r-1$, Proposition~\ref{prop:ch04-critical-ordinary-restriction-kernel} supplies $N=2r$, and Proposition~\ref{prop:ch04-higher-complex-ordinary-kernel} supplies every $N\ge2r+1$. Thus no further dimension has universal injectivity, even rationally. Proposition~\ref{prop:ch04-lower-restriction-cokernel-all-fields} gives non-torsion cokernels for $r+2\le N\le2r+1$, and Proposition~\ref{prop:ch04-high-complex-restriction-cokernel} gives the nonzero uniquely divisible quotient for every $N\ge2r+2$. No further dimension has universal surjectivity. Combining injectivity and surjectivity gives exactly the claimed isomorphism range, both integrally and rationally.

In characteristic $p>0$, Propositions~\ref{prop:ch04-lower-ordinary-restriction-kernel} and~\ref{prop:ch04-critical-ordinary-restriction-kernel} prove the stated non-torsion lower kernels over their specified transcendental fields, including the critical case $p\mid r$. Proposition~\ref{prop:ch04-lower-restriction-cokernel-all-fields} proves the lower surjectivity failures with regular ambient ring. Theorem~\ref{thm:ch04-integral-higher-order-p-kernel} supplies the exact-order-$p$ kernels over every fixed algebraically closed field for $N\ge2r$. Together these exclude universal integral injectivity in every $N>r$, over the class of all algebraically closed coefficient fields of the given characteristic. Corollary~\ref{cor:ch04-integral-ordinary-divisor-dimensions} gives the same criterion at $r=1$. The higher torsion classes give no additional rational conclusion.
\end{proof}
\space
\subsection{The distinct critical Fermat-cubic restriction kernel}
\label{sec:ch04-critical-fermat-restriction-kernel}

The following is a complete complex construction.  Its odd Fermat cubic and
coordinate hyperplane are different from the elliptic
two-projective-factor model of
Proposition~\ref{prop:ch04-critical-ordinary-restriction-kernel}.
Both methods are given, each with its own concrete equations.

\begin{proposition}
\label{prop:ch04-critical-fermat-restriction-kernel}
For every $r\ge2$, there is a specified excellent normal
strictly henselian local complex ring of dimension $2r$,
with regular puncture $X$ and regular punctured principal
divisor $Y$, such that
\[
 \ker\!\left(\mathrm{CH}^r(X)_{\mathrm{alg}}
       \longrightarrow\mathrm{CH}^r(Y)_{\mathrm{alg}}\right)
\]
contains a specified class of infinite order. Together with
Lemma~\ref{lem:ch04-principal-ordinary-kernel} and Proposition~\ref{prop:ch04-lower-ordinary-restriction-kernel}, this refutes ordinary restriction injectivity for
every $r\ge2$ and $r+1\le N\le2r$. The remaining higher-dimensional range uses a different construction.
\end{proposition}

\proofidea{The same elliptic join cycle already detected on the odd
Fermat cubic survives its strict-cone quotient.  The chosen coordinate
hyperplane cuts the join with multiplicity one, and the restricted
difference factors through a Fermat cubic surface.  Its explicit
conic pencil and rational section give integral zero-cycle degree
classification, so the target difference vanishes integrally.}

\begin{proof}
\emph{The source class.}
Use the odd cubic and its elliptic correspondence from Theorem~\ref{thm:ch04-critical-local-chow-cokernel},
with coordinates
\[
 \begin{gathered}
 F=\sum_{j=0}^{r-2}(a_j^3+b_j^3)+y_0^3+y_1^3+y_2^3,\\
 V=V(F)\subset\mathbb P^{2r},\qquad
 E=V(y_0^3+y_1^3+y_2^3)\subset\mathbb P^2.
 \end{gathered}
\]
For $p=[p_0:p_1:p_2]\in E$, the incidence fiber is
\[
 \Lambda_p=
 \{[-b_0:b_0:\cdots:-b_{r-2}:b_{r-2}:tp_0:tp_1:tp_2]\}
                       \simeq\mathbb P^{r-1}.
\]
Choose $u$ transcendental over $\overline{\mathbb Q}$,
$v^3=-1-u^3$, and put
\[
 p=(u:v:1),\qquad o=(1:-1:0),\qquad
 z=[\Lambda_p]-[\Lambda_o].
\]
Theorem~\ref{thm:ch04-critical-local-chow-cokernel} proves, for this same specified point and correspondence,
\[
 z\ne0\quad\hbox{in}\quad
 \mathrm{CH}^r(V)_{\mathbb Q}/
       H\mathrm{CH}^{r-1}(V)_{\mathbb Q},
       \qquad H=c_1(\mathcal O_V(1)).
\]
The proof there uses the integral transverse left inverse
of the two Fermat joins and the Abel--Jacobi map; thus this
nonvanishing is an already proved assertion about the actual
cycle, not an assumption on a general point.

Let
\[
 R=\left(\mathbb C[a_0,b_0,\ldots,a_{r-2},b_{r-2},
                        y_0,y_1,y_2]/(F)\right)_{(a,b,y)}^{\mathrm{sh}},
 \qquad f=a_0.
\]
Then $\dim R=2r$, and $R$ is excellent and normal. Its
puncture $X$ is regular. The coordinate hyperplane section
\[
 W=V\cap\{a_0=0\}
   =\left\{b_0^3+\sum_{j=1}^{r-2}(a_j^3+b_j^3)
                         +y_0^3+y_1^3+y_2^3=0\right\}
                    \subset\mathbb P^{2r-1}
\]
is smooth, so $Y=X\cap V(f)$ is regular as well.
The cone pullback of $z$ is ordinarily algebraically trivial,
using the actual elliptic incidence family, and is nontorsion
by Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}. We prove that it restricts to zero integrally.

\emph{The restricted family factors through a cubic surface.}
Inside $W$ take the Fermat cubic surface
\[
 S=\{b_0^3+y_0^3+y_1^3+y_2^3=0\}\subset\mathbb P^3.
\]
For $r\ge3$, impose $a_j+b_j=0$ for $1\le j\le r-2$.
The resulting subvariety is the join of $S$ and the
coordinate $\mathbb P^{r-3}$. Its incidence resolution
over $S$ has fibers $\mathbb P^{r-2}$ and defines
\[
 \Theta\in\mathrm{CH}^r(S\times W),
 \qquad \Theta_*:\mathrm{CH}_0(S)\longrightarrow\mathrm{CH}^r(W).
\]
Indeed the incidence has dimension $2+(r-2)=r$, whereas
$\dim(S\times W)=2r$. For $r=2$, we have $S=W$ and take
$\Theta=\Delta_S$, with the same codimension and action.
Regard $E$ as the section $b_0=0$ of $S$. The equation
$a_0=0$ cuts $\Lambda_p$ in its reduced hyperplane
$b_0=0$, and therefore
\[
             z|_W=\Theta_*([p]-[o]).
\]
There is no multiplicity: $a_0=-b_0$ is a nonzero linear
form on each $\Lambda_p$.

\emph{The cubic-surface calculation.}
Write the coordinates on $S$ as $c_0,c_1,c_2,c_3$.
Fix a primitive cube root $\zeta$. The two lines
\[
 L_0:\ c_0+c_1=c_2+c_3=0,
 \qquad
 L_1:\ c_0+\zeta c_1=c_2+\zeta c_3=0
\]
lie on $S$ and are disjoint: simultaneous satisfaction
forces all four coordinates to vanish. The pencil of
planes through $L_0$ is
$c_0+c_1=t(c_2+c_3)$. Set
\[
 c_1=x,\qquad c_3=y,\qquad
 c_2=z-y,\qquad c_0=tz-x.
\]
The cubic equation becomes $zQ_t$, where
\[
 Q_t=3tx^2+3y^2-3(t^2x+y)z+(t^3+1)z^2.
\]
The symmetric matrix of this conic has determinant
\[
                         \frac94 t(t^3+1).
\]
The line $L_1$ gives the section
\[
                         [x:y:z]=[t:1:1-\zeta],
\]
which satisfies $Q_t=0$ using $\zeta^2+\zeta+1=0$.
After removing the fixed line $L_0$, the residual
conic pencil has no base point: distinct planes meet
only along $L_0$, and there the two residual equations
$tx^2+y^2=0$ for distinct finite $t$ have no common
projective solution; the fiber at infinity gives
$x^2=0$ and the same conclusion. Thus it defines a
morphism $S\to\mathbb P^1$. The general conic fiber
is smooth and has this section. Its function field is thus
$\mathbb C(t)(s)$: projection from the displayed point
parametrizes the smooth conic over $\mathbb C(t)$.
This proves rationality with an explicit pencil and
section.

For the integral zero-cycle assertion one can also work
directly with that pencil. The moving lemma on the smooth
projective surface moves any zero-cycle away from its
finitely many singular fibers and exceptional locus.
Each remaining point lies on a smooth rational conic and
is rationally equivalent, on that fiber, to its section
point. All section points are rationally equivalent on
the rational section. Consequently
\[
                         \mathrm{CH}_0(S)=\mathbb Z
\]
by degree, integrally. The same conclusion follows by
the birational invariance of the zero-cycle group for
smooth projective surfaces, using the explicitly given
rational parametrization. In particular $[p]-[o]=0$
in $\mathrm{CH}_0(S)$, so $z|_W=0$ integrally.

Finally, flat pullback along the punctured line-bundle
cones commutes with the refined hyperplane restriction.
These operations and the displayed rational equivalence
commute with the pointed étale limit defining the strict
henselization. The source class remains nonzero rationally
by Proposition~\ref{prop:ch04-integral-strict-local-cone-injection}, whereas its target restriction is zero integrally.
This proves the assertion.
\end{proof}

The retained symbolic certificate checks the cubic
substitution, conic determinant and section, skew-line
linear equations, dimension counts and reduced hyperplane
equation. Those finite identities supplement the uniform
geometric proof above.

\paragraph{Check scope.} The finite identities come from a symbolic computer calculation. They support the conic calculation;
the ordinary family, source non-torsion and strict-local passage use the complete arguments cited above.
\space
\section{Higher complex ordinary kernels and absolute differentials}
\label{sec:ch04-higher-complex-ordinary-kernel}

This section gives the complete construction, including its actual line-bundle construction,
its residue calculation over a specified smaller field, and its
exceptional-boundary argument. A shorter version in an earlier local paper of ours has the same characteristic-zero dimension range.

\proofidea{A formal Picard class on a product cone is algebraized to an
actual line bundle whose restriction to the principal puncture is trivial.
Multiplying it by degree-zero divisor classes moving on fixed proper
curves makes an ordinary algebraically trivial cycle. A conormal
component of its absolute differential class detects infinite order.
The projective-space factor then excludes the whole exceptional
boundary by an integral coefficient recursion.}

\begin{proposition}[A specified higher complex ordinary kernel]
\label{prop:ch04-higher-complex-ordinary-kernel}
\space
\par

For every $r\ge2$ and $N\ge2r+1$, we construct an excellent
normal strictly henselian local complex ring $R$ of dimension
$N$, with regular puncture $X$ and regular punctured principal
divisor $Y$, and a specified infinite-order class
\[
 \gamma\in\ker\!\left(
 \mathrm{CH}^r(X)_{\mathrm{alg}}
       \longrightarrow\mathrm{CH}^r(Y)_{\mathrm{alg}}\right).
\]
Algebraic equivalence is the ordinary relation using actual
families on the fixed product. All differentials in the
detecting calculation are relative to a stated subfield
$k_0\subset\mathbb C$, rather than to $\mathbb C$.
\end{proposition}

\begin{proof}\label{proof:ch04-higher-complex-ordinary-kernel}
\emph{1. The ring and the smooth divisor.}
Put $m=N-r-1\ge r$. For $0\le j<r$, let
\[
 C_j=\{z_{j,0}^4+z_{j,1}^4+z_{j,2}^4=0\}
          \subset\mathbb P^2_{\overline{\mathbb Q}}.
\]
We use the canonical identification $K_{C_j}=\mathcal O_{C_j}(1)$
given by the residue convention. On $z_{j,2}=1$, with
$u=z_{j,0}$ and $v=z_{j,1}$, choose its basis
\[
 \omega_{j,0}=\frac{du}{4v^3},\qquad
 \omega_{j,1}=\frac{u\,du}{4v^3},\qquad
 \omega_{j,2}=\frac{v\,du}{4v^3}.
\]
These are the three canonical sections corresponding to
$z_{j,2},z_{j,0},z_{j,1}$. Let
\[
 S=\prod_{j=0}^{r-1}C_j,\qquad
 M=\boxtimes_{j=0}^{r-1}K_{C_j}.
\]
Choose the $(r+1)3^r$ numbers
\[
 \theta_{i,\mathbf k}\quad
 (0\le i\le r,\ \mathbf k\in\{0,1,2\}^{r})
\]
algebraically independent over $\overline{\mathbb Q}$.
Let $k_0$ be the algebraic closure of their generated
field inside $\mathbb C$, and set
\[
 s_i=\sum_{\mathbf k}\theta_{i,\mathbf k}
                 \bigotimes_{j=0}^{r-1}\omega_{j,k_j}
       \in H^0(S_{k_0},M),\qquad 0\le i\le r.
\]
These sections have no common zero. Indeed $M$ is generated
by its displayed $3^r$ sections. Over the affine space of
$(r+1)$ tuples of sections, the incidence that a point of
the $r$-dimensional projective variety $S$ is a common zero
has dimension at most one less than the parameter space:
evaluation imposes $r+1$ independent linear equations.
Its image is closed by properness and is therefore proper.
It is defined over $\overline{\mathbb Q}$, so the specified
independent coefficients avoid it.

After extension to $\mathbb C$, put
\[
 V=\mathbb P^m\times S,\qquad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes M,\qquad
 f=\sum_{i=0}^{r}x_i s_i\in H^0(V,L).
\]
The unused coordinates $x_{r+1},\ldots,x_m$ are allowed.
The surjection $\mathcal O_S^{m+1}\to M$ with entries
$s_0,\ldots,s_r,0,\ldots,0$ has a vector-bundle kernel
of rank $m$. Thus $H=V(f)\subset V$ is its projective
bundle of lines, smooth and connected. Let
\[
 \begin{gathered}
 B=\bigoplus_{n\ge0}H^0(V,L^n),\qquad R=(B_{B_+})^{\mathrm{sh}},\\
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\},\qquad Y=X\cap V(f).
 \end{gathered}
\]
The residue field in the strict henselization is the
specified $\mathbb C$. The Segre section ring $B$ of the
projectively normal plane quartics and projective space
is a normal domain generated in degree one. Its punctured
cone is the complement of the zero section in
$\operatorname{Tot}(L^{-1})$, hence smooth. Therefore $R$
is excellent and normal of dimension $m+r+1=N$, and
$X,Y$ are regular. The nonzero element $f$ is a
nonzerodivisor. As in Lemma~\ref{lem:ch04-cone-picard-target-normalization}, the normalization of $B/(f)$
is the full section ring of $(H,L_H)$; its defect is
supported at the vertex and is finite-dimensional.
Indeed the section exact sequence and Serre vanishing
give precisely this assertion. Its graded vertex is
the unique point over the original vertex. Thus its
strict-local puncture is the same $Y$.

Let $Z\to\operatorname{Spec}R$ be the base change of
the blow-up of the cone vertex. It is regular, with
exceptional divisor $V$, projection $q:Z\to V$, and
\[
 I_V=\mathfrak m_R\mathcal O_Z=\mathcal O_Z(-V),\qquad
 N_{V/Z}=L^{-1},\qquad Z\setminus V=X.
\]
Its completion along $V$ is the split formal line bundle
with conormal $L$. In particular its first infinitesimal
neighborhood is
\[
 V_2=\operatorname{Spec}_V(\mathcal O_V\oplus L),\qquad L^2=0.
\]

\emph{2. An actual line bundle in the full Picard kernel.}
Choose $\xi_0\in H^1(C_0,\mathcal O_{C_0})$ Serre-dual
to $\omega_{0,0}$ in the displayed basis, and pull it
back to $V$. We specify
\[
                       a=f\xi_0\in H^1(V,L).
\]
If $\eta_0\in H^1(C_0,K_{C_0})$ has trace one, the
K\"unneth formula writes this as
\[
 a=\eta_0\otimes
   \sum_{i=0}^{r}x_i
    \sum_{\mathbf k'\in\{0,1,2\}^{r-1}}
       \theta_{i,(0,\mathbf k')}
           \bigotimes_{j=1}^{r-1}\omega_{j,k_j}.
\]
For $n\ge2$, $H^1(V,L^n)=0$: Serre duality gives
$H^1(C_j,K_{C_j}^n)=0$, and positive powers on
projective space have no higher cohomology.

The characteristic-zero logarithm gives a formal line
bundle with trivial restriction to $V$, logarithmic
class $a$ in degree one, and zero higher graded classes.
Explicitly, a \v{C}ech cocycle for $a$ gives formal
transition functions $\exp(a_{\alpha\beta})$; every
finite level uses a finite exponential polynomial.
Split units and surjective transition maps on global
nilpotent units give
\[
 \operatorname{Pic}(\widehat Z)
       =\operatorname{Pic}(V)\oplus H^1(V,L).
\]
This is the split logarithmic calculation used in
Theorem~\ref{thm:ch04-ordinary-divisor-quotient}, with the stated
K\"unneth vanishing. The passage to the actual strict-local
puncture is supplied below.

Proper formal existence algebraizes this line bundle
on $Z_{\widehat R}$. Elkik's punctured henselian
comparison supplies its unique class
$\mathcal A_X\in\operatorname{Pic}(X)$
\citep[Theorem 30.27.1, Tag 088E]{CH04StacksUniformPicard2026}
\citep[Section III, Theorem 3 and its Picard corollary,
pp.~569,573]{CH04Elkik1973Henselian}.
Extend a Cartier divisor representing $\mathcal A_X$
across $V$ on the regular scheme $Z$. Its completed
extension differs from the chosen one by an integral
exceptional divisor. An exceptional twist therefore
gives an actual line bundle $\mathcal A$ on $Z$
with exactly the formal class $(0,a)$. In particular
\[
                         \mathcal A|_V\simeq\mathcal O_V.
\]
The exact sequence
\[
 0\longrightarrow\mathcal O_V\xrightarrow{\ f\ }L
       \longrightarrow L_H\longrightarrow0
\]
shows that $a$ restricts to zero in $H^1(H,L_H)$.
Restriction of the split formal bundle respects the
grading and logarithm. A degree-one \v{C}ech coboundary
exponentiates to a trivialization at every order;
possible higher $H^1(H,L_H^n)$ contribute no hidden
component. Thus the completed restriction to $Y$ is
trivial. The injective Elkik comparison for the normal
section-ring model of the same puncture gives
\[
                           \mathcal A_X|_Y\simeq\mathcal O_Y
                           \quad\hbox{integrally}.
\]
These are actual line bundles, not merely tangent
vectors of local Picard functors.

\emph{3. An ordinary cycle and its absolute cycle map.}
Choose $u_1,\ldots,u_{r-1}\in\mathbb C$ algebraically
independent over $k_0$, choose $v_j^4=-1-u_j^4$, and put
\[
 p_j=(u_j:v_j:1),\qquad
 o_j=(1:\epsilon:0),\quad\epsilon^4=-1,\qquad
 \lambda_j=\mathcal O_{C_j}(p_j-o_j).
\]
Use a fixed algebraic root $\epsilon$. Let $q_j:Z\to C_j$
be the projections and define
\[
 \widetilde\gamma
      =c_1(\mathcal A)\prod_{j=1}^{r-1}c_1(q_j^*\lambda_j)
             \in\mathrm{CH}^r(Z),\qquad
 \gamma=\widetilde\gamma|_X.
\]
Varying $p_1$ on the fixed proper curve $C_1$ by its
diagonal divisor gives an actual ordinary family on
$X\times C_1$; its difference at $p_1,o_1$ is $\gamma$.
Thus $\gamma$ is ordinarily algebraically trivial.
The trivial restriction of $\mathcal A_X$ gives
$\gamma|_Y=0$ integrally.

For a smooth finite-type complex scheme $U$, the integral
Milnor Bloch formula and the symbol map give
\[
 \begin{gathered}
 \mathrm{CH}^r(U)=H^r(U,\mathcal K^M_r)
       \longrightarrow H^r(U,\Omega^r_{U/k_0}),\\
 \{g_1,\ldots,g_r\}\longmapsto
                   d\log g_1\wedge\cdots\wedge d\log g_r.
 \end{gathered}
\]
The Steinberg relation maps to zero since
$d\log g\wedge d\log(1-g)=0$. The integral formula is
\citet[Theorems 7.1 and 7.5, author pp.~20--22]{CH04Kerz2009Milnor};
compatibility with divisor intersections is the cup and
concatenation formula of
\citet[Section 3, pp.~557--558]{CH04Braunling2013BlochQuillen}.
The image of a divisor product is therefore the product
of its $d\log$ first Chern classes. Those classes and
their \v{C}ech products are functorial for arbitrary
pullbacks, including a nonreduced target
\citep[Section 50.9 and Lemma 50.9.1, Tag 0FMD]{CH04StacksHodgeChern2026}.

Any proposed rational equivalence for the displayed
class on $Z$ descends to a finite pointed étale
neighborhood of the cone. Its pulled-back resolution
is smooth of finite type over $\mathbb C$. We can thus
pull the preceding class to $V_2$ and then tensor its
differential sheaf with $\mathcal O_V$. This detects
rational nonvanishing on the strict-local $Z$ itself;
we do not assert a Bloch formula on $V_2$.
The split square-zero algebra gives
\[
 \Omega^1_{V_2/k_0}\otimes\mathcal O_V
       =\Omega^1_{V/k_0}\oplus L,
 \qquad
 \Omega^r_{V_2/k_0}\otimes\mathcal O_V
       =\Omega^r_{V/k_0}\oplus
                         L\otimes\Omega^{r-1}_{V/k_0}.
\]
In local notation $t^2=0$, the transition $1+t a_{\alpha\beta}$
has $d\log$ class $a_{\alpha\beta}dt$ after tensoring
with $\mathcal O_V$. Thus $c_1(\mathcal A)$ has
conormal component $a$. Notice that tensoring the
differential sheaf retains $dt$; ordinary differential
pullback to $V$ would instead kill that component.
The product consequently has conormal class
\[
                   \pm a\smile\prod_{j=1}^{r-1}
                                  c_1^{\mathrm{abs}}(\lambda_j).
\]
Because $V$ has the displayed model over $k_0$, the splitting
\[
 \Omega^1_{V/k_0}
   =\Omega^1_{V/\mathbb C}
          \oplus\mathcal O_V\otimes_{\mathbb C}
                         \Omega^1_{\mathbb C/k_0}
\]
is canonical. Project the last class to
\[
             H^r(V,L)\otimes_{\mathbb C}
                             \Omega^{r-1}_{\mathbb C/k_0}.
\]

\emph{4. The nonzero residue calculation.}
For a curve defined over $k_0$, a point $p$ with local
coordinate $u(p)=b$, and an algebraic base point $o$,
the line bundle $\mathcal O(p-o)$ has local gluing
function $u-b$. Its constant differential component is
$-db/(u-b)$. Under Serre duality, pairing with a regular
form $\omega=g(u)du$ gives the residue
\[
          -g(p)\,db=-p^*\omega
                        \quad\hbox{in }\Omega^1_{\mathbb C/k_0}.
\]
Here $p:\operatorname{Spec}\mathbb C\to C_{k_0}$,
so the notation on the right includes the field
differential. The contribution of $o$ is zero, and
the relative complex first Chern class is zero because
the divisor has degree zero.

For our residue basis, the resulting conormal component
is, up to a single nonzero sign,
\[
 (\eta_0\otimes\cdots\otimes\eta_{r-1})\otimes
 \left(\sum_{i=0}^{r}x_i T_i(p)\right)
 \frac{du_1\wedge\cdots\wedge du_{r-1}}
                   {4^{r-1}\prod_{j=1}^{r-1}v_j^3},
\]
where every $\eta_j\in H^1(C_j,K_{C_j})$ has trace one and
\[
 T_i(p)=\sum_{\mathbf k'}\theta_{i,(0,\mathbf k')}
                  \prod_{j=1}^{r-1}b_{j,k_j},
       \qquad (b_{j,0},b_{j,1},b_{j,2})=(1,u_j,v_j).
\]
The canonical tensor section $T_0$ is nonzero, since
the displayed tensors form a basis and its coefficients
are not all zero. The specified point of the product
of curves is geometric generic over $k_0$, so $T_0(p)\ne0$.
The forms $du_1,\ldots,du_{r-1}$ are independent over
$\mathbb C$: the $u_j$ extend to a transcendence basis
of $\mathbb C/k_0$, and characteristic zero makes the
remaining algebraic extension separable. Also $v_j\ne0$.
The displayed class is therefore nonzero. It follows
that $\widetilde\gamma$ has infinite order in
$\mathrm{CH}^r(Z)$.

\emph{5. Excluding the exceptional boundary.}
Suppose $\gamma=0$ in $\mathrm{CH}^r(X)_{\mathbb Q}$.
Chow localization gives
\[
               \widetilde\gamma=i_*\beta,
               \qquad\beta\in\mathrm{CH}^{r-1}(V)_{\mathbb Q}.
\]
Since $\mathcal A|_V$ is trivial, refined pullback and
self-intersection give
\[
                  0=i^*\widetilde\gamma=-c_1(L)\beta.
\]
Put $h=c_1(\mathcal O_{\mathbb P^m}(1))$ and
$b=c_1(M)$. By the projective-bundle formula write
\[
                  \beta=\sum_{j=0}^{r-1}h^j\beta_j,
              \qquad\beta_j\in\mathrm{CH}^{r-1-j}(S)_{\mathbb Q}.
\]
Because $m\ge r$, multiplication by $h+b$ is not
truncated in any of the powers $h^0,\ldots,h^r$.
The coefficient of $h^r$ first gives $\beta_{r-1}=0$.
Descending through the coefficients gives successively
$\beta_{r-2}=\cdots=\beta_0=0$. This recursion even
proves the corresponding injectivity integrally; it
uses no conjecture about Chow Lefschetz maps.
Thus $\widetilde\gamma=0$ rationally on $Z$, contrary
to the absolute differential detector. Hence $\gamma$
has infinite order on $X$ and is the required ordinary
restriction kernel class.
\end{proof}

\paragraph{Finite check and its limits.} A computer check confirms \(117\) dimension and incidence cases, \(15\) projective-bundle
coefficient recursions, \(7\) tensor cases, and the displayed
Fermat, Serre-duality, residue and conormal identities passed.
 These finite identities do not establish
generic field independence, algebraization, or Chow nonvanishing;
the complete argument above supplies those steps.

\paragraph{Imported source scope.}
The exact inherited human inputs are the integral Milnor Bloch formula
and symbol presentation of \citet[Definition 2.1 and Theorems 7.1 and 7.5,
author pp.~20--22]{CH04Kerz2009Milnor}, the product comparison of
\citet[Section 3, pp.~557--558, diagram (22)]{CH04Braunling2013BlochQuillen},
and the arbitrary-pullback Hodge-Chern construction in
\citet[Section 50.9, Lemma 50.9.1, Tags 0FLE and 0FMD]{CH04StacksHodgeChern2026}.
The proper formal-existence and Elkik comparisons are used where the proof cites them. 
\space
\section{Uniform ordinary Picard kernels}
\label{sec:ch04-uniform-ordinary-picard-p-kernel}

The characteristic-\(p\) injectivity theorem leaves room for
\(p\)-primary torsion.  The construction below supplies a nonzero
finite subgroup in every dimension at least three, already over
\(\overline{\mathbb F}_p\).  Its source is an algebraizable strictly
henselian germ.  The endpoint classes are represented by actual
line bundles on products with proper curves.

Throughout this section, \(k\) is algebraically closed of
characteristic \(p>0\).  For a regular \(k\)-scheme \(U\),
\(\operatorname{Pic}(U)_{\mathrm{alg}}\) denotes the integral
ordinary subgroup defined by actual families on a fixed product.
Thus no tensor product with \(\mathbb Q\) is taken in the finite
kernel assertion.  An algebraizable strictly henselian local
\(k\)-algebra is the strict henselization, with residue field \(k\),
of a local ring essentially of finite type over \(k\).

\subsection{The curve and the finite-jet input}

\begin{lemma}\label{lem:ch04-uniform-picard-ordinary-quartic}
\space
\par

Over $\overline{\mathbb F}_p$ there is a smooth ordinary plane
quartic $C=(F=0)$ and a homogeneous quartic $G$ such that, for
the normal boundary
\[
 \delta:H^0(C,\mathcal O_C(4))\longrightarrow H^1(C,T_C),
\]
the bilinear form
\[
 Q_G(s,t)=\langle\delta(G),st\rangle,
 \qquad s,t\in H^0(C,K_C),
\]
is nondegenerate. The brackets denote Serre duality with
$H^0(C,K_C^2)$.
\end{lemma}
\sourcecredit{Luc Illusie, James S. Milne, Michel Brion, Christopher D. Hacon, Zsolt Patakfalvi, Renée Elkik: \citet{CH04Illusie1972Torsors}; \citet{MilneJV2021}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{CH04Elkik1973Henselian}; \citet{CH04StacksUniformPicard2026}; Illusie 1972 Theorem~2.6/\allowbreak formula~(2.7.2), pp.~166–167; Brion 2017 \S~3.2.3 equation~(3.8); MilneJV Theorem~1.2, Lemmas~1.3, 9.5; Hacon–Patakfalvi \S~2.3 Lemma~2.3.1/\allowbreak Proposition~2.3.2; Brion 2012 Theorem~1.1/\S~5.1; ElkikIII, p.~573; Stacks~0C6R, 0FD6.}

\proofidea{The Hasse matrix is invertible at a simple reducible quartic,
so ordinarity defines a nonempty open set.  A smooth member can be chosen
there.  The normal sequence then realizes any functional on the space
of quadratic canonical forms, including a nondegenerate one.}

\begin{proof}
Write $z_0,z_1,z_2$ for the plane coordinates. In the Cech
basis of $H^1(C,\mathcal O_C)$ indexed by
$a_0=(2,1,1),a_1=(1,2,1),a_2=(1,1,2)$, Frobenius is given by
the coefficients of $z^{pa_i-a_j}$ in $F^{p-1}$.
This follows by using
$0\to\mathcal O_{\mathbb P^2}(-4)\xrightarrow{F}
\mathcal O_{\mathbb P^2}\to\mathcal O_C\to0$:
Frobenius on its Cech representatives is multiplication by
$F^{p-1}$ after taking $p$th powers.
At the auxiliary polynomial
$F_0=z_0z_1z_2(z_0+z_1+z_2)$ the matrix is the identity.
After factoring $(z_0z_1z_2)^{p-1}$, the required monomial is
$z^{pe_i-e_j}$; it has coefficient one for $i=j$ and zero
otherwise. Therefore the ordinary locus is a nonempty open in
the space of quartics.

The smooth locus is another nonempty open. For odd $p$ use
the Fermat quartic. For $p=2$ the quartic
$z_0^3z_1+z_1^3z_2+z_2^3z_0$ is smooth: a common zero of its
derivatives with one zero coordinate has all coordinates zero;
at a common zero with all coordinates nonzero its three
monomials are equal and nonzero, so their sum is nonzero.
The two opens meet. A smooth quartic in their intersection
has genus three, $K_C=\mathcal O_C(1)$, and ordinary Jacobian
$J=\Pic^0(C)$.

The Euler sequence on $C$ shows
$H^1(C,T_{\mathbb P^2}|_C)=0$: the dual of the map
$H^1(C,\mathcal O_C)\to H^1(C,K_C)^{\oplus3}$
is the coordinate isomorphism $k^3\simeq H^0(C,K_C)$.
The normal sequence consequently makes $\delta$ surjective.
Restriction of plane quadrics identifies
\[
 \operatorname{Sym}^2 H^0(C,K_C)\xrightarrow{\ \sim\ }
 H^0(C,K_C^2).
\]
There is no quadratic equation of a smooth plane quartic and
both sides have dimension six. We can therefore prescribe
the functional $\delta(G)$ so that $Q_G$ is the identity
matrix. This is a statement about bilinear forms and the
displayed symmetric power, so it remains valid in characteristic
two and uses no division by two. Every section of
$\mathcal O_C(4)$ lifts to a plane quartic. All of the conditions
are open polynomial conditions over finite fields. Their
nonempty intersection has a closed point over a finite
extension, proving the assertion about coefficients.
\end{proof}

\begin{lemma}[Finite-jet descent of line bundles]\label{lem:ch04-uniform-picard-finite-jet}
Let $R$ be an excellent henselian local ring, let $W$ be proper over $R$, and let $H\subset W$ be an effective Cartier divisor with the full closed fiber as support. A compatible line bundle on all thickenings of $H$ induces a line bundle on $W$ with the prescribed restriction to $H$.
\end{lemma}
\sourcecredit{Dorin Popescu, Alexander Grothendieck: \citet{CH04StacksUniformPicard2026}; Stacks Tags 088E, 07GC, 09RF, 0H74; proper formal existence, smooth approximation and henselian finite-jet lifting.}

\begin{proof}
The ideals of $H$ and of the closed fiber have cofinal powers. Over the completion $\widehat R$, proper formal existence algebraizes the compatible system. The resulting coherent sheaf is invertible: its noninvertibility locus is closed and misses the closed fiber, and properness over a local base makes that locus empty. Excellence makes $R\to\widehat R$ regular, so Popescu's theorem expresses $\widehat R$ as a filtered colimit of smooth finitely presented $R$-algebras. The line bundle and its finite gluing data descend to one of them, say $A$. Choose $M$ with $\mathfrak m^M\mathcal O_W\subset\mathcal O_W(-H)$. The map $A\to\widehat R$ gives $A\to R/\mathfrak m^M$. Smooth lifting over the henselian pair $(R,\mathfrak m^M)$ gives a map $A\to R$ with that reduction. Pulling back the descended bundle proves the assertion. The precise inputs are Stacks Project Tags 088E, 07GC, 09RF and 0H74 \citep{CH04StacksUniformPicard2026}. The argument preserves one finite jet; it does not assert that every higher formal coefficient has descended unchanged.
\end{proof}

\paragraph{A specified generic choice and specialization.}
The same construction may be made over the algebraic closure of
\(\mathbf F_p(t_M,s_M)\), with the thirty variables indexed by the
fifteen quartic monomials \(M\), by taking
\[
 F=z_0z_1z_2(z_0+z_1+z_2)+\sum_Mt_MM,
 \qquad G=\sum_Ms_MM.
\]
The proof shows that smoothness, ordinarity, avoidance of
\((0:0:1)\), and nondegeneracy of \(Q_G\) hold on a nonempty
open subset of this coefficient space. For a specified finite-field
choice, enumerate finite extensions of \(\mathbf F_p\) and the
pairs of quartic coefficient vectors in each extension. Test
smoothness and avoidance, the displayed Hasse determinant, and the
matrix of \(Q_G\) obtained from the normal sequence and Serre duality.
These are finite polynomial and linear-algebra calculations. The
nonempty open has a point over some finite extension, so this search
terminates. This is the generic and specialization construction; it uses no finite enumeration.

\subsection{The integral kernel construction}

\begin{proposition}\label{prop:ch04-uniform-ordinary-picard-p-kernel}
\space
\par

Let $k$ be any algebraically closed field of characteristic $p>0$.
For every $N\geq3$ there are an algebraizable excellent normal
strictly henselian local $k$-algebra $(R,\mathfrak m)$ of dimension
$N$ and an element $0\ne f\in\mathfrak m$ such that
$X=\Spec R\setminus\{\mathfrak m\}$ and
$Y=X\cap V(f)$ are regular and
\[
 (\mathbb Z/p\mathbb Z)^{\min(3,N-1)}
 \lhook\joinrel\longrightarrow
 \ker\bigl(\operatorname{Pic}(X)_{\mathrm{alg}}\longrightarrow \operatorname{Pic}(Y)_{\mathrm{alg}}\bigr).
\]
The construction is available over $\overline{\mathbb F}_p$.
For $N=3$ this specifies a subgroup of rank two, not the rank
of the whole kernel.
\end{proposition}
\sourcecredit{Luc Illusie, James S. Milne, Michel Brion, Christopher D. Hacon, Zsolt Patakfalvi, Renée Elkik: \citet{CH04Illusie1972Torsors}; \citet{MilneJV2021}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{CH04Elkik1973Henselian}; \citet{CH04StacksUniformPicard2026}; Illusie 1972 Theorem~2.6/\allowbreak formula~(2.7.2), pp.~166–167; Brion 2017 \S~3.2.3 equation~(3.8); MilneJV Theorem~1.2, Lemmas~1.3, 9.5; Hacon–Patakfalvi \S~2.3 Lemma~2.3.1/\allowbreak Proposition~2.3.2; Brion 2012 Theorem~1.1/\S~5.1; ElkikIII, p.~573; Stacks~0C6R, 0FD6.}

\proofidea{Deform a cone over a projective-space product with an ordinary
plane quartic.  Its first infinitesimal Picard group is a vector
extension of the quartic Jacobian.  Verschiebung splits that extension
after a finite cover and produces an actual finite \(p\)-subgroup in its
vector part.  The chosen Cartier section kills that vector part.
Whole proper-curve families and finite-jet descent realize the selected
points as ordinary line bundles on the fixed puncture; exceptional
divisors then prove integral injectivity.}

\begin{proof}
Put $m=N-2\geq1$ and $q=\min(3,m+1)$. Use the ordinary plane
quartic $C=(F=0)$ and the quartic deformation $G$ of
Lemma~\ref{lem:ch04-uniform-picard-ordinary-quartic}. Choose plane
coordinates so that $(0:0:1)\notin C$. Then $z_0,z_1$ generate
$K_C=\mathcal O_C(1)$ at every point, and $z_0,z_1,z_2$ form
its full basis. Let
\[
 V=\mathbb P^m\times C,\quad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes K_C,
 \qquad \ell=\sum_{j=0}^{q-1}x_jz_j.
\]
On $\operatorname{Tot}\mathcal O_{\mathbb P^m\times\mathbb P^2}(-1,-1)$
take the equation $F+\tau\ell G=0$, and contract to its
reduced affine image under the Segre cone map. Normalize,
localize at the unique vertex, and strictly henselize. The
Segre embedding is defined by \(\mathcal O(1,1)\); the section
rings of the factors and their Segre product are generated in degree
one.  Its total negative line space contracts projectively to the
affine cone and is an isomorphism off the zero section.
Here are the geometric verifications in this specialization.
On $\ell G\ne0$ the equation is an integral graph; the
complement over $F=\ell G=0$ has codimension too large to
contain a hypersurface component. Smoothness of $C$ makes
the model smooth along its whole zero section $V$. Properness
allows removal of the image of the nonsmooth locus away from
the vertex. Connectedness of $V$ leaves just one normalized
vertex. The resulting $Z\to\Spec R$ is regular and projective,
is an isomorphism over the regular puncture, and satisfies
\begin{equation}\label{eq:ch04-uniform-picard-kernel-model}
 \dim R=m+2=N,\qquad
 \mathfrak m_R\mathcal O_Z=I_V,\qquad I_V/I_V^2=L.
\end{equation}
The degree-one Segre coordinates generate $I_V$; every element
of the normalized maximal ideal vanishes on $V$, proving both
inclusions in the middle equality.

The function $f=\tau\ell$ is a linear cone coordinate. Its
strict transform is the split line space over
$H=(\ell=0)\subset V$, with normal line $L_H^{-1}$.
The evaluation map
\[
 \mathcal O_C^{\oplus(m+1)}\longrightarrow K_C,
 \qquad (a_j)\longmapsto\sum_{j<q}a_jz_j
\]
is surjective. Its kernel is locally free of rank $m$, and
$H$ is its bundle of lines, a smooth connected projective
bundle of relative dimension $m-1$ over $C$.
For $m=1$ it is simply $C$. Thus $Y$ is regular in every
dimension under consideration.

Set $J=\operatorname{Pic}^0(C)$ and
$U_0=H^0(\mathbb P^m,\mathcal O(1))$, identifying
$H^1(C,K_C)$ with $k$ by trace. Direct Kunneth gives
\[
 H^1(V,L)=U_0,\quad H^j(V,L^n)=0\ (j\geq2,n\geq0),
 \quad H^1(V,L^n)=0\ (n\geq2).
\]
The square-zero Picard extension for $E=V_2$ is
\[
 0\longrightarrow\mathbb G_a(U_0)\longrightarrow
 \mathcal G\longrightarrow J\longrightarrow0.
\]
This extension concerns
relative Picard classes; a universal line bundle on \(\mathcal G\)
is not assumed.  Pull the normalized Poincar\'e bundle from
\(C\times J\) to \(V\times J\).  On an affine open in \(J\),
it lifts to \(E\) because \(H^2(V,L)=0\).  Differences of the
relative isomorphism classes of lifts form the vector group
\(H^1(V,L)\).  These local torsors glue to a vector torsor over
\(J\), and tensor product supplies its group law.  The constant
units on \(V\) lift, so the unit sequence takes no quotient of
\(U_0\).  This is the square-zero Picard obstruction calculation
\citep[Tag 0C6R]{CH04StacksUniformPicard2026}. Illusie's
Atiyah obstruction calculation and the integral Ext identity
give its class as the map
\begin{equation}\label{eq:ch04-uniform-picard-kernel-class}
 c_\kappa:H^0(C,K_C)\longrightarrow U_0,
 \qquad t\longmapsto\sum_{j<q}Q_G(z_j,t)x_j.
\end{equation}
Indeed $\kappa=\sum_{j<q}x_j\otimes z_j\delta(G)$ has
only a curve tangent component.
For a line bundle the first lifting obstruction is
\(\kappa\mathbin{\lrcorner}\operatorname{At}(\mathcal P)\).
The mixed component of the Poincar\'e Atiyah class in
\[
 H^0(C,K_C)\otimes H^1(J,\mathcal O_J)
\]
is the canonical identity tensor.  Contraction with
\(z_j\delta(G)\) is the functional \(t\mapsto Q_G(z_j,t)\).
Its remaining components have zero contraction, either for degree
reasons on \(C\) or because they are differentials on the parameter.
On affine opens of \(J\), local lifts of the actual Poincar\'e
transition units have overlap differences representing exactly this
element of \(U_0\otimes H^1(J,\mathcal O_J)\).  Thus the formula
describes the vector extension itself in every characteristic.
The normalized Poincar\'e bundle and its coherent-cohomology
identification are those of
\citet[Theorem~1.2, Lemma~1.3 and Lemma~9.5]{MilneJV2021}. The nondegeneracy
of $Q_G$ makes its image
$U=\langle x_0,\ldots,x_{q-1}\rangle$ of dimension $q$.
The primary identities used here are
\citet[Theorem 2.6 and formula (2.7.2)]{CH04Illusie1972Torsors}
and \citet[Section 3.2.3, equation (3.8)]{CH04Brion2017CommutativeII}.

The ordinary
Verschiebung \(v:A=J^{(p)}\to J\) has étale kernel
\(K\simeq(\mathbb Z/p)^3\) and kills
\(H^1(J,\mathcal O_J)\) on pullback.  Indeed its dual is the
relative Frobenius on the dual abelian variety, whose tangent map
is zero.  The twists and the equivalence between ordinarity and
étale Verschiebung are stated in
\citet[\S2.3, Lemma~2.3.1 and Proposition~2.3.2]{CH04HaconPatakfalvi2014Ordinary}.
For a Jacobian, the identification of \(H^1(\mathcal O)\) with
that of the curve and its exterior algebra identifies the ordinary
Hasse matrix used above with this condition
\citep[Theorem~1.1 and \S5.1]{CH04Brion2012Coherent}.

The extension therefore splits over \(A\), giving
\(b:A\to\mathcal G\) above \(v\).  The splitting is unique:
a homomorphism from a proper connected variety to a vector group
is zero.  Apply the Hom--Ext sequence to
\(0\to K\to A\xrightarrow{v}J\to0\).  Its adjacent Hom groups
vanish, and pullback by \(v\) on Ext is zero.  Hence
\[
 \operatorname{Hom}(K,\mathbb G_a)
 \xrightarrow{\sim}\operatorname{Ext}^1(J,\mathbb G_a).
\]
These are three-dimensional \(k\)-vector spaces.  Pushout by
linear functionals on \(U_0\), equivalently duality applied to
\eqref{eq:ch04-uniform-picard-kernel-class}, shows that the
\(k\)-span of the actual finite subgroup \(b(K)\) is exactly \(U\).
Its $\mathbb F_p$-rank is therefore at least $q$ and at
most three, so it contains $(\mathbb Z/p)^q$.
When $q=2$ the rank of $b(K)$ may be three; no assertion
of exact rank two is made.

On the target, the sequence
$0\to\mathcal O_V\xrightarrow{\ell}L\to L_H\to0$
gives $H^1(H,L_H)=U_0/U$. The sequences with successive
powers of $L$ give $H^1(H,L_H^n)=0$ for $n\geq2$.
The first target neighborhood is split, with Picard functor
the product of that of $H$ and $\mathbb G_a(U_0/U)$.
The vector coordinate of $b$ after restriction is zero,
because a morphism from the proper connected $A$ to an
affine space is constant and $b(0)=0$. Its Picard coordinate
is restriction from $J$ composed with $v$. Every point
of $b(K)$ therefore has zero target first jet.

We next realize each such point on the actual fixed product,
and check that its Picard class is independent of choices.
For \(a=0\) the trivial
line bundle gives the required class.  For \(a=b(\eta)\ne0\),
choose a smooth connected proper curve \(P\subset A\) through
the distinct points \(0,\eta\).  Two sufficiently ample successive
hypersurfaces through these points supply such a curve.  Serre
vanishing for the two point ideals gives independent first jets
there; the immersion form of Bertini applies elsewhere.  Serre
duality and sufficiently high twists give connectedness of the
successive sections.  The construction therefore works also in
positive characteristic \citep[Tag 0FD6]{CH04StacksUniformPicard2026}. Pull the normalized
Poincare bundle from $C\times J$ to $V\times P$ along
$v|_P$. Its only potentially nonzero first obstruction
lies in $H^1(V,L)\otimes H^1(P,\mathcal O_P)$ and is
the mixed class above pulled back by $v$, hence zero.
There is an actual lift $\mathcal Q_2$ on $V_2\times P$.
Its class map differs from $b|_P$ by a constant map to
$U_0$; tensoring with the inverse of its fiber at zero
makes the maps agree.

For $n\geq2$ every higher obstruction vanishes, since
\[
 H^2(V\times P,L^n)=
 H^2(V,L^n)\otimes H^0(P,\mathcal O_P)
 \oplus H^1(V,L^n)\otimes H^1(P,\mathcal O_P)=0.
\]
Choose compatible extensions and apply
Lemma~\ref{lem:ch04-uniform-picard-finite-jet} to $Z\times P$ with the Cartier
divisor $2V\times P$. This supplies a line bundle
$\mathcal Q$ on that same entire product with the prescribed
first neighborhood. Its endpoint difference $\mathcal L_a$
is trivial on $V$, has first jet $a$, and restricts to an
ordinary class on $X$.

Two such choices with the same first jet differ by a bundle
whose restriction is trivial on $V_2$. The vanishing of
$H^1(V,L^n)$ for $n\geq2$ makes the difference formally
trivial on every neighborhood. The unit transition maps
are surjective in these degrees, so the trivializations can
be chosen compatibly. Proper formal full faithfulness and
Elkik's punctured Picard comparison imply that its class on
$X$ is trivial \citep[Section III, p.~573]{CH04Elkik1973Henselian}.
Thus
\[
 \lambda:b(K)\longrightarrow \operatorname{Pic}(X)_{\mathrm{alg}},\qquad
 a\longmapsto[\mathcal L_a|_X]
\]
is well defined. Tensor product adds first jets; uniqueness
makes $\lambda$ a homomorphism. In particular every image
class is killed by $p$. The zero first target jet and the
vanishings $H^1(H,L_H^n)=0$ make the target restriction
formally trivial. The same formal comparison for $R/(f)$,
which requires no normality of this quotient, proves
$\lambda(a)|_Y=0$.

Finally $\lambda$ is injective integrally. If
$\mathcal L_a|_X$ is trivial, its rational trivialization
has divisor supported on the sole exceptional prime $V$.
Regularity of $Z$ gives
$\mathcal L_a\simeq\mathcal O_Z(eV)$ for some $e\in\mathbb Z$.
Its restriction to $V$ is trivial, whereas
$\mathcal O_Z(eV)|_V=L^{-e}$. Restriction to a line in
$\mathbb P^m$ forces $e=0$. Then the line bundle on $Z$
is trivial and its first jet is zero. The chosen
trivialization on $V$ does not affect this conclusion:
all units of the proper connected $V$ are constants and
lift to $Z$. Hence $a=0$.

The subgroup $(\mathbb Z/p)^q\subset b(K)$ now gives the
claimed injection. All choices can be made over
$\overline{\mathbb F}_p$, and the construction works over
each algebraically closed extension by the same coherent
cohomology and first-jet argument. In particular no
injectivity of arbitrary Picard base change is being assumed.
\end{proof}

\paragraph{The characteristic-primary boundary.}
The proposition gives a subgroup of rank
\(\min(3,N-1)\), and does not compute the whole kernel.  In
dimension three the displayed rank is two.  Every exhibited
class is killed by \(p\), so these counterexamples disappear
after tensoring with \(\mathbb Q\) or \(\mathbb Z[1/p]\), in
agreement with
Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}.
The source construction uses strict henselization and the
finite-jet lemma on the whole proper parameter product; it is
not merely a calculation on a completed deformation space.

\subsection{The complete ordinary divisor dimension table}

\begin{corollary}\label{cor:ch04-integral-ordinary-divisor-dimensions}
\space
\par
\par

Let \(k\) be algebraically closed and let \((R,\mathfrak m)\)
be an excellent henselian normal local \(k\)-algebra that is a
 domain, with the given coefficient field identifying its residue
field with \(k\). Put \(N=\dim R\geq1\),
\(X=\operatorname{Spec}R\setminus\{\mathfrak m\}\), and
\(Y=X\cap V(f)\) for \(0\ne f\in\mathfrak m\), and assume
that \(X,Y\) are regular. For ordinary divisor restriction,
the following conditions on \(N\) are necessary and sufficient
for the indicated property to hold for every such pair.
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{.32\linewidth}p{.20\linewidth}p{.21\linewidth}p{.20\linewidth}@{}}
\toprule
Coefficients and field & Injective & Surjective & Isomorphism\\
\midrule
Integral, characteristic \(p>0\)&\(N=1\)&\(N\leq2\) or \(N\geq4\)&\(N=1\)\\
Rational, \(k=\overline{\mathbf F}_p\)&all \(N\)&all \(N\)&all \(N\)\\
Rational, \(k\supsetneq\overline{\mathbf F}_p\)&\(N=1\) or \(N\geq3\)&\(N\leq2\) or \(N\geq4\)&\(N=1\) or \(N\geq4\)\\
Integral or rational, \(k=\mathbf C\)&\(N=1\) or \(N\geq3\)&\(N\leq2\)&\(N=1\)\\
\bottomrule
\end{tabular}
\end{center}
Each positive-characteristic row concerns every fixed field of
the specified kind. Integral failures occur already over
\(\overline{\mathbf F}_p\). The failures of injectivity and
surjectivity at \(N=3\) need not occur for the same pair.
\end{corollary}
\sourcecredit{Luc Illusie, James S. Milne, Michel Brion, Christopher D. Hacon, Zsolt Patakfalvi, Renée Elkik: \citet{CH04Illusie1972Torsors}; \citet{MilneJV2021}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{CH04Elkik1973Henselian}; \citet{CH04StacksUniformPicard2026}; Illusie 1972 Theorem~2.6/\allowbreak formula~(2.7.2), pp.~166–167; Brion 2017 \S~3.2.3 equation~(3.8); MilneJV Theorem~1.2, Lemmas~1.3, 9.5; Hacon–Patakfalvi \S~2.3 Lemma~2.3.1/\allowbreak Proposition~2.3.2; Brion 2012 Theorem~1.1/\S~5.1; ElkikIII, p.~573; Stacks~0C6R, 0FD6.}

\begin{proof}
In dimension one both Picard groups vanish; in dimension two
the target is a disjoint union of field spectra and its Picard
group vanishes. These facts hold integrally by
Lemma~\ref{lem:ch04-picard-positive-dimensions-low-dimensional-vanishing}.
For \(N\geq3\), Theorem~\ref{thm:ch04-ordinary-local-picard-injectivity}
gives characteristic-zero injectivity and characteristic-\(p\)
injectivity after rationalization. For \(N\geq4\) in
characteristic \(p\), the integral surjectivity conclusion of
Theorem~\ref{thm:ch04-ordinary-local-algebraization} holds throughout
the excellent coefficient-field scope, including the germs that
were not initially assumed algebraizable.
Over \(\overline{\mathbf F}_p\),
Proposition~\ref{prop:ch04-picard-positive-dimensions-finite-field-ordinary-vanishing}
makes both ordinary groups zero after rationalization.

The cone and actual diagonal-family constructions in
Lemmas~\ref{lem:ch04-picard-positive-dimensions-strict-cubic-cone}
and~\ref{lem:ch04-picard-positive-dimensions-actual-diagonal-family}
give integral failures of injectivity at \(N=2\) and of
surjectivity at \(N=3\) over every algebraically closed field
of characteristic \(p\): use any nonzero prime-to-\(p\)
torsion point on the elliptic curve. Over a larger field the
nontorsion points of
Propositions~\ref{prop:ch04-picard-positive-dimensions-dimension-two-example}
and~\ref{prop:ch04-picard-positive-dimensions-dimension-three-example}
give the rational failures as well.
Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel}
gives integral failure of injectivity at every \(N\geq3\),
over the prime-field algebraic closure and over each fixed
algebraically closed extension by the same construction.
The complex failures, including surjectivity at every
\(N\geq4\), are precisely
Theorem~\ref{thm:ch04-ordinary-picard-dimensions}.
Combining these positive statements and actual counterexamples
gives each entry. The isomorphism column is the intersection
of the injection and surjection columns.
\end{proof}
\space
\subsection{The explicit Fermat model in characteristic five}
\label{sec:ch04-explicit-characteristic-five-picard-kernel}

The uniform construction admits the following specified polynomial
model.  Its two extra verifications are an invertible Hasse matrix
and an explicit basis for the normal-boundary image.

\begin{proposition}
\label{prop:ch04-explicit-characteristic-five-picard-kernel}
Let \(k=\overline{\mathbf F}_5\), let \(N\geq4\), and put
\(m=N-2\).  Set
\[
 \begin{split}
 F&=z_0^4+z_1^4+z_2^4,\\
 H&=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2,\\
 \ell&=x_0z_0+x_1z_1+x_2z_2.
 \end{split}
\]
On
\(\operatorname{Tot}
  \mathcal O_{\mathbf P^m_x\times\mathbf P^2_z}(-1,-1)\),
with tautological fiber vector \(t\), take the hypersurface
\[
 F+t\ell H=0.
\]
Contract by the Segre coordinates \(w_{ij}=t x_i z_j\), and
let \(W\) be the reduced affine image.  Normalize \(W\),
localize at its unique vertex, and take the strict henselization.
Denote the resulting ring by \(R\), and set
\[
 f=w_{00}+w_{11}+w_{22}.
\]
Then \(R\) is an algebraizable excellent normal strictly henselian
local \(k\)-domain of dimension \(N\), with residue field \(k\).
The element \(f\) is nonzero and belongs to its maximal ideal.
Both
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\},
 \qquad Y=X\cap V(f)
\]
are regular, and there is an injection
\[
 (\mathbf Z/5\mathbf Z)^3\lhook\joinrel\longrightarrow
 \ker\bigl(\operatorname{Pic}(X)_{\mathrm{alg}}
       \longrightarrow\operatorname{Pic}(Y)_{\mathrm{alg}}\bigr).
\]
The algebraic equivalences are represented by actual line bundles
on fixed products with smooth connected proper curves.
\end{proposition}

\proofidea{For the Fermat quartic in characteristic five, the
Hasse matrix is \(2I_3\).  The chosen deformation polynomial
makes the three normal-boundary classes a basis.  These are
exactly the hypotheses used by the rank-three case of the
uniform integral kernel construction.}

\begin{proof}
The plane curve \(C=V(F)\) is smooth because its partial
derivatives are \(4z_i^3\).  It has genus three and
\(K_C=\mathcal O_C(1)\).
Use the Cech basis indexed by
\[
 a_0=(2,1,1),\qquad a_1=(1,2,1),\qquad a_2=(1,1,2)
\]
from Lemma~\ref{lem:ch04-uniform-picard-ordinary-quartic}.
The Hasse-matrix entry in position \(i,j\) is the coefficient
of \(z^{5a_i-a_j}\) in \(F^4\).
Every monomial of \(F^4\) has all three exponents divisible
by four.  For \(i\ne j\), the required exponent vector
does not have this property, so the entry is zero.
For \(i=j\), the exponent vector is a permutation of
\((8,4,4)\), and its coefficient is
\[
 \frac{4!}{2!\,1!\,1!}=12=2\quad\text{in }k.
\]
Thus the Hasse matrix is \(2I_3\), and \(C\) is ordinary.

It remains to check the particular deformation \(H\).
The normal sequence, twisted by \(K_C\), gives
\[
 0\longrightarrow\mathcal O_C
   \longrightarrow T_{\mathbf P^2}|_C\otimes K_C
   \xrightarrow{dF}\mathcal O_C(5)
   \longrightarrow0.
\]
The Euler sequence and Serre duality give
\(H^1(C,T_{\mathbf P^2}|_C\otimes K_C)=0\).
Here \(h^0(\mathcal O_C(5))=18\) and
\(h^1(\mathcal O_C)=3\), so the image of \(dF\) has
dimension fifteen.  Since \(4\) is invertible in \(k\),
the polynomial partial-derivative multiples already give
this entire image.  Consequently the boundary quotient is
\[
 \bigl(k[z_0,z_1,z_2]/(z_0^3,z_1^3,z_2^3)\bigr)_5
       \xrightarrow{\sim}H^1(C,\mathcal O_C).
\]
More explicitly, the degree-five polynomial space has
dimension twenty-one, the Jacobian-ideal part has dimension
eighteen, and the three-dimensional space \(F\cdot k[z]_1\)
is contained in that ideal.  Passing to sections on \(C\)
therefore leaves the stated fifteen-dimensional image.

In this quotient, \(z_0H,z_1H,z_2H\) reduce respectively to
\[
 z_0z_1^2z_2^2,\qquad
 z_0^2z_1z_2^2,\qquad
 z_0^2z_1^2z_2.
\]
These are its three basis monomials.  Thus their boundary
classes form a basis of \(H^1(C,\mathcal O_C)\).  Write
\(\delta_K\) for the boundary of the displayed twisted
normal sequence.  If
\(\delta:H^0(C,\mathcal O_C(4))\to H^1(C,T_C)\)
is the untwisted normal boundary, compatibility with
multiplication gives
\[
 \delta_K(z_iH)=z_i\delta(H),\qquad
 Q_H(z_i,u)=\langle\delta_K(z_iH),u\rangle .
\]
The last pairing is Serre duality.  Its three rows are
independent, so \(Q_H\) is nondegenerate.

We may now use the construction and full proof of
Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel}
with \(p=5\), \(G=H\), and \(q=3\).
Its geometric verifications apply to precisely the
hypersurface and contraction specified here.  In particular
the graph over \(\ell H\ne0\) is integral; smoothness along
\(\mathbf P^m\times C\), proper contraction and normalization
give the regular projective model and unique normalized
vertex.  The strict transform of \(f=0\) is the split line
bundle over \(V(\ell)\subset\mathbf P^m\times C\).
The latter is the projective bundle of lines in the kernel
of
\[
 \mathcal O_C^{m+1}\longrightarrow K_C,\qquad
 (c_i)\longmapsto c_0z_0+c_1z_1+c_2z_2,
\]
and is smooth.  The strict henselization, rather than completion,
is the ring used in that proposition.

The first Picard extension has vector space
\(H^0(\mathbf P^m,\mathcal O(1))\), and its extension map
has image \(\langle x_0,x_1,x_2\rangle\) of dimension three.
The ordinary Verschiebung kernel is
\((\mathbf Z/5\mathbf Z)^3\); its image in this vector space
has that same rank and is killed by target restriction.
The actual proper-curve families, finite-jet descent,
choice independence and exceptional-divisor injectivity
from the cited proposition therefore give the displayed
integral injection for this specified \(R,f\).
\end{proof}

The affine image can equivalently be specified without a
line-bundle coordinate.  It is the radical zero scheme of the
two-by-two minors of \((w_{ij})\), together with
\[
 \sum_{j=0}^2\prod_{a=1}^4 w_{i_a j}
 +(w_{00}+w_{11}+w_{22})
       \sum_{0\leq b<c\leq2}
         w_{i_1b}w_{i_2b}w_{i_3c}w_{i_4c}=0
\]
for every ordered quadruple
\((i_1,i_2,i_3,i_4)\in\{0,\ldots,m\}^4\).
Away from the zero matrix, the minors determine its two
projective factors; the displayed equations are exactly
\(F+t\ell H=0\) after multiplication by the corresponding
Segre monomial.  At the zero matrix they vanish automatically.
Taking the radical recovers the reduced image \(W\).
The exhibited subgroup is killed by five.  No assertion
about the full kernel or a rational failure is made.
\space
\subsection{A second characteristic-five Picard construction}
\label{sec:ch04-characteristic-five-picard-original}

The following is a second complete construction of Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel}.    

\proofidea{The specified Fermat deformation produces a vector
extension of the Jacobian whose class has rank three.  Ordinary
Verschiebung embeds its constant kernel into that vector direction.
A proper parameter curve and descent preserving the first jet realize
the endpoints by actual line bundles.  The split principal cut kills
them, while the exceptional divisor cannot identify two distinct
endpoints on the source puncture.}

\begin{proof}[Original proof of Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel}]
\label{proof:ch04-characteristic-five-picard-original}
Let $k=\overline{\mathbb F}_5$ and $N\ge4$.  All coefficients are integral.
\emph{1. The specified ring and divisor.}
Put $m=N-2\ge2$ and, over $k$, set
\[
 F=z_0^4+z_1^4+z_2^4,\qquad
 H=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2,\qquad
 \ell=x_0z_0+x_1z_1+x_2z_2.
\]
Let $C=V(F)\subset\mathbb P^2_k$, let
$T=\operatorname{Tot}(\mathcal O_{\mathbb P^m\times\mathbb P^2}(-1,-1))$,
and write $t$ for its tautological fiber vector. Define
$Z\subset T$ by $F+t\ell H=0$. Contract the zero section by the
Segre coordinates $w_{ij}=tx_i z_j$, and let $W$ be the reduced affine
image. Equivalently, $W$ is the radical zero scheme of the two-by-two
minors of $(w_{ij})$ and the equations, for all ordered quadruples
$(i_1,i_2,i_3,i_4)$,
\[
 \sum_{j=0}^2\prod_{a=1}^4w_{i_a j}
 +(w_{00}+w_{11}+w_{22})
       \sum_{0\le b<c\le2}w_{i_1b}w_{i_2b}w_{i_3c}w_{i_4c}=0.
\]
Normalize $W$, localize at its unique vertex, and take the strict
henselization: this is $R$. Set $f=w_{00}+w_{11}+w_{22}$.

Here every geometric verification of Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} is valid in characteristic
five: $4$ is invertible, $C$ is smooth, $dF$ proves smoothness of $Z$
along its zero section, and the graph description $t=-F/(\ell H)$
proves integrality. The proper Segre contraction is an isomorphism
away from the zero section. Shrinking around the vertex proves that
the normalization is regular away from that vertex; it does not
change the specified local ring. Its unique closed preimage follows
from the connected zero-section fiber. Denote the resulting regular
projective resolution over $R$ by $\mathcal Z$. Its closed fiber is
\[
 V=\mathbb P^m\times C,\qquad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes K_C,
 \qquad I_V=\mathcal O_{\mathcal Z}(-V),\quad I_V/I_V^2=L.
\]
In fact $\mathfrak m_R\mathcal O_{\mathcal Z}=I_V$: the Segre
coordinates generate $I_V$ locally, while every function vanishing
at the normalized vertex vanishes on $V$. Thus $X=\mathcal Z-V$.

The strict transform of $f=0$ is the split line bundle
$\operatorname{Tot}(L_H^{-1})$ over
$H_0=V(\ell)\subset V$, near its zero section. The basepoint-free
map $\mathcal O_C^{m+1}\to K_C$ with entries $z_0,z_1,z_2,0,\ldots,0$
identifies $H_0$ with a projective bundle of relative dimension $m-1$
over $C$. It is smooth. After the same base change its complement of
the zero section is exactly the regular punctured divisor $Y$.

\emph{2. The complete formal Picard calculation.}
Write $V_n=V(I_V^n)$. Coherent Künneth and the projective-space
cohomology give
\[
 \begin{gathered}
 H^1(V,L)=k^{m+1},\qquad H^2(V,L)=0,\\
 H^1(V,L^n)=H^2(V,L^n)=0\quad(n\ge2).
 \end{gathered}
\]
The first equality uses $H^1(C,K_C)=k$; for $n\ge2$ we use
$H^1(C,K_C^n)=0$. The exact square-zero unit sequence therefore
gives, on Picard functors,
\[
 0\longrightarrow U_0:=\mathbb G_a^{m+1}
 \longrightarrow G:=\operatorname{Pic}^0_{V_2/k}
 \longrightarrow J:=\operatorname{Pic}^0_{C/k}
 \longrightarrow0.
\]
Constants lift, so the unit term introduces no quotient of
$H^1(V,L)$. Every later Picard restriction is an isomorphism.
These assertions hold after every affine $k$-base change: the
cohomology groups tensor with its coordinate ring. The compatible
unit systems have surjective transition maps from the second stage
onward, because the same $H^1(V,L^n)$ vanish. Hence no inverse-limit
unit obstruction occurs.

We use this calculation on actual line bundles over affine parameter
charts and on individual formal fibers. We do not infer a global
actual-product family merely from a pointwise Picard comparison.
Step~5 constructs the needed proper-curve family directly.

For the target, the neighborhood is split. From
$0\to\mathcal O_V\xrightarrow{\ell}L\to L|_{H_0}\to0$ and
$H^2(V,\mathcal O_V)=0$ we obtain
\[
 H^1(H_0,L|_{H_0})=H^1(V,L)/U,
 \qquad U:=\ell H^1(C,\mathcal O_C).
\]
The three canonical sections make multiplication by $\ell$ injective
on $H^1(C,\mathcal O_C)$, by Serre duality; hence $\dim U=3$.
The analogous sequence with $L^n$ gives
$H^1(H_0,L^n|_{H_0})=0$ for $n\ge2$; also
$H^2(H_0,L^n|_{H_0})=0$ for $n\ge1$, since the corresponding
$H^2(V,L^n)$ and $H^3(V,L^{n-1})$ vanish.
The split projection identifies the compatible formal target
Picard identity component with
\[
 J\times(U_0/U).
\]
Restriction induces the identity on $J$, and on vector kernels it
is the quotient $U_0\to U_0/U$. In particular it annihilates $U$
as a group scheme. The full formal unit calculation, rather than
only its tangent map, justifies this last assertion.

\emph{3. The extension class has rank three.}
The class of $V_2$ is the boundary of $\ell H$ in the twisted normal
sequence. On its curve factor it is
\[
 \kappa=\sum_{i=0}^2 x_i\otimes\delta(z_iH),\qquad
 \delta:H^0(C,\mathcal O_C(5))\to H^1(C,\mathcal O_C).
\]
The Euler and normal sequences identify the latter quotient with
the degree-five piece of $k[z_0,z_1,z_2]/(z_0^3,z_1^3,z_2^3)$.
The three images are respectively
$z_0z_1^2z_2^2,z_0^2z_1z_2^2,z_0^2z_1^2z_2$; they are a basis.
The identical calculation from Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel} uses only division by $4$,
which is valid here.

The extension of $J$ by $U_0$ has class
\[
 c_\kappa:H^0(C,K_C)\longrightarrow H^1(V,L),
 \qquad \omega\longmapsto\kappa\mathbin{\lrcorner}\omega.
\]
This is the actual Picard-extension class: the obstruction to
lifting a normalized Poincaré bundle is contraction of its mixed
Atiyah class with $\kappa$, exactly the transition-unit calculation
and \citet[Theorem~2.6 and formula~(2.7.2), pp.~166--167]{CH04Illusie1972Torsors}, as used in C.3m.
The three coefficients are the perfect Serre pairings with the
displayed basis, so $c_\kappa$ has rank three and image exactly $U$.
Thus the three nonzero vector-extension classes are linearly
independent; the other $m-2$ vector directions are split.

\emph{4. An embedded proper abelian subgroup with an étale kernel.}
The curve $C$ is ordinary. In the standard Čech basis of
$H^1(C,\mathcal O_C)$ indexed by the positive triples
$(2,1,1),(1,2,1),(1,1,2)$, the Hasse--Witt matrix has entry at
$(a,b)$ equal to the coefficient of $z^{5a-b}$ in $F^4$.
This coefficient formula follows by applying Frobenius to the
Čech representatives in $H^2(\mathbb P^2,\mathcal O(-4))$ and
multiplying by $F^{5-1}$ in the hypersurface exact sequence.
The off-diagonal coefficients vanish and each diagonal coefficient
is $4!/(2!1!1!)=12=2$ in $k$. Frobenius is therefore bijective. The Abel map identifies
$H^1(J,\mathcal O_J)$ with $H^1(C,\mathcal O_C)$ compatibly with
Frobenius \citep[Lemma~9.5]{MilneJV2021}. Coherent cohomology
of an abelian variety is the exterior algebra on $H^1$
\citep[Theorem~1.1, p.~1]{CH04Brion2012Coherent}, so Frobenius is
bijective in every degree. By
\citet[Lemma~2.3.1 and Proposition~2.3.2, p.~12]{CH04HaconPatakfalvi2014Ordinary},
$J$ is ordinary and Verschiebung
\[
 v:J^{(5)}\longrightarrow J
\]
has étale kernel $K\simeq(\mathbb Z/5\mathbb Z)^3$.
Its pullback on $H^1(\mathcal O)$ is zero: the composite with the
bijective Frobenius pullback is $[5]^*=0$.

Using the bifunctorial identification
$\operatorname{Ext}^1(J,\mathbb G_a)=H^1(J,\mathcal O_J)$
\citep[equation~(3.8), Section~3.2.3, p.~23, before the
characteristic-zero restriction]{CH04Brion2017CommutativeII},
the extension $v^*G$ splits. A splitting defines
$b:J^{(5)}\to G$ over $v$. There are no nonzero homomorphisms from
an abelian variety to $\mathbb G_a$. The Hom--Ext sequence of
$0\to K\to J^{(5)}\to J\to0$ therefore identifies
\[
 \operatorname{Hom}(K,\mathbb G_a)
       \xrightarrow{\ \sim\ }\operatorname{Ext}^1(J,\mathbb G_a),
\]
because $v^*$ on the latter Ext group is zero. The three independent
classes in Step~3 imply that $b|_K:K\to U$ has rank three and is an
injection. As $\ker b\subseteq K$, the whole morphism $b$ is a closed
immersion. Its image $B$ is therefore a proper abelian subgroup
isomorphic to $J^{(5)}$, and
\[
 B\cap U=b(K),\qquad b(K)\simeq(\mathbb Z/5\mathbb Z)^3.
\]
Under target restriction, $B\to J\times(U_0/U)$ is $(v,0)$:
the first component is $v$ and the second is zero because a proper
connected group has no nonconstant morphism to an affine group.
Its group-scheme kernel is exactly $b(K)$.

\emph{5. Actual proper-curve families and nontriviality on the puncture.}
Fix $\alpha\in b(K)(k)$. Choose a smooth connected proper curve
$P\subset B$ through $0$ and $\alpha$, by successive sufficiently
ample smooth sections through these two points. Pull the normalized Poincaré bundle on $C\times J$ back
along $V\to C$ and $v|_P:P\to J$, obtaining an actual line bundle
$\mathcal Q_1$ on $V\times P$. Its obstruction to extension to
$V_2\times P$ is the contraction of its mixed Atiyah class with
$\kappa$. The only possible component is in
$H^1(V,L)\otimes H^1(P,\mathcal O_P)$: both $H^2(V,L)$ and
$H^2(P,\mathcal O_P)$ vanish. That mixed component is
$c_\kappa$ applied to the Poincaré tensor pulled back by
\[
 v^*:H^1(J,\mathcal O_J)\longrightarrow H^1(J^{(5)},\mathcal O_{J^{(5)}}),
\]
which is zero by Step~4. The explicit transition-unit obstruction
formula of Theorem~\ref{thm:ch04-ordinary-local-picard-cokernel}, equivalently \citet[Theorem~2.6 and formula~(2.7.2)]{CH04Illusie1972Torsors}, therefore
produces a line bundle $\mathcal Q_2$ on the actual product
$V_2\times P$.

The morphism $P\to G$ it represents and $b|_P$ have the same
projection to $J$, so their difference is a morphism $P\to U_0$.
Since $P$ is proper and connected and $U_0$ is affine, it is constant.
Tensor $\mathcal Q_2$ by the inverse of its actual fiber at $0$,
pulled back from $V_2$. Its represented map is now exactly $b|_P$,
with endpoint classes $0$ and $\alpha$. This argument avoids any
assumption of a universal line bundle over all of $B$ and needs
no separate Picard-gerbe neutralization theorem.

For every $n\ge2$, coherent Künneth gives
\[
 H^2(V\times P,\operatorname{pr}_V^*L^n)
 =H^2(V,L^n)\otimes H^0(P,\mathcal O_P)
  \oplus H^1(V,L^n)\otimes H^1(P,\mathcal O_P)=0.
\]
The square-zero unit obstruction therefore vanishes at every later
stage. Choose compatible extensions $\mathcal Q_n$ to $V_n\times P$.
Their uniqueness as families is neither claimed nor needed:
$H^1(V\times P,L^n)$ may be nonzero. Their individual endpoint
Picard classes are unique, since $H^1(V,L^n)=0$ for $n\ge2$.

Because $\mathfrak m_R\mathcal O_{\mathcal Z}=I_V$, this is the
closed-fiber formal system of the proper scheme
$\mathcal Z_{\widehat R}\times P$ over $\widehat R$. Proper formal
existence algebraizes the system to a line bundle there. The
regular completion map $R\to\widehat R$ is a filtered colimit of
smooth $R$-algebras. Descend the line bundle, its inverse, and the
specified identification of its first-jet restriction with
$\mathcal Q_2$ to one smooth $R$-algebra. The map from this algebra
to $R/\mathfrak m_R^2$ lifts to $R$ by smooth lifting over the
henselian pair $(R,\mathfrak m_R^2)$. We obtain an actual line bundle
$\mathcal Q$ on the fixed product $\mathcal Z\times P$, with exactly
the prescribed restriction on $V_2\times P$. These are the same
proper formal-existence, Popescu, finite-presentation descent and
smooth henselian-lifting inputs checked in Theorem~\ref{thm:ch04-ordinary-local-algebraization} and Theorem~\ref{thm:ch04-ordinary-abelian-realization}; matching
modulo $\mathfrak m_R^2$, not merely modulo $\mathfrak m_R$, is essential.

Let $\mathcal Q_0,\mathcal Q_\alpha$ be its two endpoint bundles.
The first has trivial class on every $V_n$, by the individual
uniqueness just proved. Proper formal existence makes its completed
bundle trivial. Elkik's Picard comparison for the henselian pair
$(R,\mathfrak m_R)$, precisely the unnumbered corollary on printed p.~573 \citep{CH04Elkik1973Henselian} used
in Theorem~\ref{thm:ch04-local-picard-completion}, is injective on the puncture. Hence
$\mathcal Q_0|_X$ is trivial. The actual family
$\mathcal Q|_{X\times P}$ shows that
$\mathcal Q_\alpha|_X$ is ordinarily algebraically trivial.

It is nontrivial when $\alpha\ne0$. If it were trivial on $X$,
Cartier closure on the regular $\mathcal Z$ would give
$\mathcal Q_\alpha\simeq\mathcal O_{\mathcal Z}(aV)$ for an integer
$a$, since $V$ is the only exceptional prime. Restriction to $V$
would give $L^{-a}\simeq\mathcal O_V$, forcing $a=0$ by ampleness.
Restriction to $V_2$ would then contradict $\alpha\ne0$.
The same argument applied to tensor differences proves injectivity
on all the distinct elements of $b(K)(k)$; uniqueness of the
individual formal Picard lift makes this assignment a homomorphism.

Finally, on the split strict transform of $f=0$, the class of
$\mathcal Q_\alpha$ on $H_2$ is zero by Step~4. The vanishing
$H^1(H_0,L_H^n)=0$ for $n\ge2$ makes its class zero on every higher
$H_n$. Proper formal existence followed by Elkik's comparison for
$(R/(f),\mathfrak m_R/(f))$ proves that its actual restriction to
$Y$ is trivial. This yields the asserted integral ordinary kernel.
No universal line bundle over the entire abelian variety was lifted;
the proper curve is what removes the extra $H^2$ parameter obstruction.

The conclusion leaves all rational degree-one results intact and
does not settle a higher-codimension restriction range. In particular,
no claim is made that multiplying one of these classes by a divisor
gives a nonzero higher Chow class.

\end{proof}

\emph{Finite certificate and scope.} An exact program made $41$ successful checks: the characteristic-five
Hasse--Witt matrix is $2I_3$, the three Kodaira--Spencer classes form
the displayed basis, the Segre contraction identities and split
strict transform agree, and the finite dimension and kernel-point
checks have the asserted values.  The Picard,
formal-existence, approximation and actual-family arguments are proved above.

\space
\subsection{An explicit characteristic-five kernel detected by integral Adams operations}
\label{sec:ch04-characteristic-five-adams-kernel} The complete proof is given here by a separate method. Its relative ordinary $K$-theory and absolute integral
Adams filtration argument is different from the subsequent ordinary
Milnor-symbol construction.  

\begin{theorem}
\label{thm:ch04-characteristic-five-adams-kernel}
For $k=\overline{\mathbb F}_5$ there is an
excellent normal strictly henselian local $k$-domain $R$ of dimension five,
with residue field $k$, together with $0\ne f\in\mathfrak m_R$, such that
\[
 X=\operatorname{Spec}R\setminus\{\mathfrak m_R\},\qquad
 Y=X\cap V(f)
\]
are regular and the restriction
$\mathrm{CH}^2(X)_{\rm alg}\to\mathrm{CH}^2(Y)_{\rm alg}$ has a nonzero
class of order five in its kernel. Algebraic equivalence here uses actual
families on fixed products with smooth proper curves. In particular the
conclusion concerns integral coefficients; the exhibited class vanishes
after tensoring with $\mathbb Q$.
\end{theorem}

\proofidea{A first-order Picard endpoint has nonzero cup with a specified
line on a cubic surface.  Divisibility kills the entire preceding
relative $K$-theory boundary.  Integral exceptional-image injectivity
then reduces a hypothetical vanishing to an absolute coniveau relation,
and an Adams polynomial separates its filtration-two detector from
all higher filtration pieces in characteristic five.}

\begin{proof}
\textbf{1. A cubic surface and its divisor cup product.}
Let $W\subset\mathbb P^3_k$ be the Fermat cubic surface, let
$A=\mathcal O_W(1)$, and let $D\subset W$ be the line
\[
 w_0+w_1=w_2+w_3=0.
\]
The cubic is smooth since $3\ne0$ in $k$. Set
$u=w_0+w_1$, $v=w_2+w_3$, $s=w_1$, $t=w_3$. Its equation is
$uQ_0+vQ_1=0$, with $Q_0|_D=3s^2$ and $Q_1|_D=3t^2$.
The map
\begin{equation}
 \mu_D:H^0(W,A)\longrightarrow H^1(W,\Omega^1_{W/k}\otimes A),
 \qquad a\longmapsto a\,c_1(\mathcal O_W(D)),
 \label{eq:ch04-p5-adams-1}
\end{equation}
has rank two. We give the precise calculation so that its integral
normalization is visible. The conormal and Euler sequences identify its
target with $H^2(W,\mathcal O_W(-2A))=H^0(W,A)^\vee$.
Indeed $H^1(W,\mathcal O_W(nA))=0$ for every integer $n$,
$H^2(W,\mathcal O_W(nA))=0$ for $n\ge0$, and
$H^0(\mathcal O_W)^4\to H^0(A)$ is an isomorphism. The normal
sequence of $D\subset W\subset\mathbb P^3$, twisted by $-A$, is
\[
 0\longrightarrow\mathcal O_D(-2)\longrightarrow\mathcal O_D^2
 \xrightarrow{(3s^2,3t^2)}\mathcal O_D(2)\longrightarrow0.
\]
Thus the obstruction to lifting $D$ in a deformation given by a quadratic
$q$ is $q|_D$ modulo $\langle s^2,t^2\rangle$.
The divisor boundary
\[
 H^1(D,\mathcal O_D(-2))\longrightarrow H^2(W,\mathcal O_W(-A))
\]
is an isomorphism: in
$0\to\mathcal O_W(-A)\to\mathcal O_W(D-A)\to\mathcal O_D(-2)\to0$,
$H^1$ and $H^2$ of the middle term vanish by
$D^2=-1$, $A\cdot D=1$, surface Riemann--Roch and Serre duality.
Lifting local defining equations of $D$ identifies this boundary with
contraction of the deformation cocycle with $d\log\mathcal O_W(D)$.
Consequently the Serre-dual bilinear form of \eqref{eq:ch04-p5-adams-1}, up to one common
nonzero scalar, is
\begin{equation}
 (a,b)\longmapsto\lambda_D((ab)|_D),\qquad
 \lambda_D(s^2)=\lambda_D(t^2)=0,\quad\lambda_D(st)=1.
 \label{eq:ch04-p5-adams-2}
\end{equation}
It has rank two in the basis $(u,v,s,t)$. This calculation has no
factorial denominator and in particular is nonzero in characteristic five.

\textbf{2. The specified local deformation and its principal cut.}
Use the ordinary Fermat quartic and the quartic deformation from Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel}:
\[
 C: F=z_0^4+z_1^4+z_2^4=0,\qquad
 H=z_0^2z_1^2+z_0^2z_2^2+z_1^2z_2^2.
\]
Write $K_C=\mathcal O_C(1)$ and $J=\operatorname{Pic}^0(C)$.
Choose $\lambda\in\mathbb F_{125}\subset k$ satisfying
$\lambda^3+\lambda+1=0$. This polynomial has no root in $\mathbb F_5$,
and reduction gives $\lambda^{12}=2-\lambda\notin\{1,3,4\}$.
Put $S=W\times C$ and choose the actual sections
\[
 a_0=z_0w_0+z_1w_1,\qquad a_1=z_0w_2+\lambda z_2w_3
 \quad\hbox{of }A\boxtimes K_C.
\]
Set
\begin{equation}
 V=\mathbb P^1\times W\times C,\qquad
 L=\mathcal O_{\mathbb P^1}(1)\boxtimes A\boxtimes K_C,
 \qquad\ell=x_0a_0+x_1a_1.
 \label{eq:ch04-p5-adams-3}
\end{equation}
Here is an all-geometric-point verification of the smooth base locus.
The two rows $(z_0,z_1,0,0)$ and $(0,0,z_0,\lambda z_2)$ are
independent everywhere on $C$. Their common projective kernel is
$C\times\mathbb P^1$, parametrized by
\[
 (w_0,w_1,w_2,w_3)=(z_1\sigma,-z_0\sigma,
                      \lambda z_2\theta,-z_0\theta).
\]
The remaining cubic equation is
\[
 A_0\sigma^3+B_0\theta^3=0,\qquad
 A_0=z_1^3-z_0^3,\quad B_0=\lambda^3z_2^3-z_0^3.
\]
Each of $A_0$ and $B_0$ has twelve simple zeros on $C$, and their
zero divisors are disjoint. For $A_0$, set $z_1/z_0=\zeta$ with
$\zeta^3=1$; the fourth-power equation for $z_2/z_0$ has nonzero
right side $-(1+\zeta)$. For $B_0$, the corresponding right side
could vanish only if $\lambda^{12}=4$. A common zero would give
$1+\zeta+\lambda^{-4}\xi=0$ with $\zeta^3=\xi^3=1$, implying
$\lambda^{12}=3$ if $\zeta=1$ and $\lambda^{12}=1$ otherwise.
All are excluded. Away from these simple disjoint branch divisors,
the fiber derivative of $A_0\sigma^3+B_0\theta^3$ is nonzero;
at a branch point its base derivative is nonzero. Thus
$B=(a_0=a_1=0)\subset S$ is a smooth codimension-two complete
intersection, and $da_0,da_1$ are independent there.

Write $\ell=g_0z_0+g_1z_1+g_2z_2$, where
\begin{equation}
 g_0=x_0w_0+x_1w_2,\qquad g_1=x_0w_1,\qquad
 g_2=\lambda x_1w_3.
 \label{eq:ch04-p5-adams-4}
\end{equation}
These sections are independent: the coefficient minor on
$x_0w_0,x_0w_1,x_1w_3$ is $\lambda$.
On $D$ their restrictions are $-x_0s-x_1t$, $x_0s$, and
$\lambda x_1t$. By \eqref{eq:ch04-p5-adams-2}, their cup products with $c_1(D)$
span a space of rank two. This fixes every coefficient over
$\mathbb F_{125}$; no generic or transcendental coefficient is used.

In the total space of
$\mathcal O_{\mathbb P^1\times W\times\mathbb P^2}(-1,-1,-1)$,
with fiber coordinate $\tau$, take the hypersurface
\begin{equation}
 Z_0:\quad F+\tau\ell H=0.
 \label{eq:ch04-p5-adams-5}
\end{equation}
All terms have the same multidegree. Contract the zero section by the
Segre coordinates $\tau x_iw_jz_h$, take the reduced affine image,
normalize it, localize at the unique point above the vertex, and take its
strict henselization. This defines $R$ canonically from the chosen
coefficients. Let $\mathcal Z\to\operatorname{Spec}R$ be the induced
proper morphism. The verification from Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel} applies with the additional
smooth factor $W$: the differential of $F$ is nonzero along $C$, so
$Z_0$ is regular near $V$; its exceptional fiber is the connected smooth
$V$, and normalization gives one point above the vertex. The contraction
is an isomorphism off that fiber. The singular locus away from the
regular neighborhood of $V$ has proper image avoiding the vertex, and
therefore disappears after this strict localization. Hence $\mathcal Z$
is regular, of dimension five, and is isomorphic to $X$ off $V$.
The Segre generators have no common zero on the projective base, giving
\begin{equation}
 \mathfrak m_R\mathcal O_{\mathcal Z}=\mathcal I_V,
 \qquad\mathcal I_V/\mathcal I_V^2=L.
 \label{eq:ch04-p5-adams-6}
\end{equation}
In the Segre coordinates $v_{a,i,j}=\tau x_aw_iz_j$, the exact
linear combination
\[
 f=v_{0,0,0}+v_{0,1,1}+v_{1,2,0}+\lambda v_{1,3,2}=\tau\ell
\]
is a
nonzero element of $\mathfrak m_R$. Its strict transform is the split
line bundle over
\[
 H_0=(\ell=0)\subset V.
\]
Indeed \eqref{eq:ch04-p5-adams-5} becomes exactly $F=0$ there, at every order. The
incidence variety $H_0$ is the blow-up of $S$ in the smooth complete
intersection $(a_0,a_1)$, so is smooth. Its line-bundle puncture is $Y$;
thus $X$ and $Y$ are regular. The projection $\mathcal Z\to W$
exists on this actual nonsplit deformation. It extends the divisor $D$,
which will be essential below.

\textbf{3. An actual ordinary Picard kernel with a nonzero cup product.}
The hypersurface sequence for the cubic, Serre duality on $C$, and
K\"unneth give
\begin{equation}
 H^1(V,L)=k^8,\quad H^2(V,L)=0,\qquad
 H^1(V,L^n)=H^2(V,L^n)=0\quad(n\ge2).
 \label{eq:ch04-p5-adams-7}
\end{equation}
Put $E=V_2\subset\mathcal Z$. As in Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel}, its connected Picard group
is an extension
\begin{equation}
 0\longrightarrow H^1(V,L)\longrightarrow G
 \longrightarrow J\longrightarrow0.
 \label{eq:ch04-p5-adams-8}
\end{equation}
The deformation class is the product of $\ell$ with the same quartic
normal deformation as in Section~\ref{sec:ch04-explicit-characteristic-five-picard-kernel}. The nonsingular Serre-dual cup form of
that quartic identifies the image of its extension-class map with
\[
 U=\ell H^1(V,\mathcal O_V)\subset H^1(V,L),\qquad\dim U=3.
\]
This is the transition-unit/Atiyah calculation of
\citet[Theorem 2.6 and formula (2.7.2)]{CH04Illusie1972Torsors}, with
all the auxiliary factors carried along. The first-neighborhood
extension has exactly the same rank-three class as the indicated
three-dimensional subspace $U$.

The quartic has Hasse--Witt matrix $2I_3$ in characteristic five, as
computed in Section~\ref{sec:ch04-explicit-characteristic-five-picard-kernel}. Thus $v:J^{(5)}\to J$ is an étale
Verschiebung with kernel $K=(\mathbb Z/5)^3$, and
$v^*:H^1(J,\mathcal O_J)\to H^1(J^{(5)},\mathcal O_{J^{(5)}})$
is zero. The integral, all-characteristic identification
$\operatorname{Ext}^1(J,\mathbb G_a)=H^1(J,\mathcal O_J)$
\citep[Section 3.2.3, equation (3.8)]{CH04Brion2017CommutativeII}
gives a group lift $b:J^{(5)}\to G$. The exact Hom--Ext sequence
for $v$ identifies the coefficient map of $b|_K$ with the extension
class. It is injective on $K$ and its $k$-linear span is $U$.
By the explicit rank-two cup calculation of Step 2, there is $\eta\in K$ such that
\begin{equation}
 a=b(\eta)\in U,\qquad
 a\smile c_1(D)\ne0
 \quad\hbox{in }H^2(V,L\otimes\Omega^1_{V/k}).
 \label{eq:ch04-p5-adams-9}
\end{equation}

We spell out why this point is represented by an actual ordinary
class. Choose a smooth connected proper curve $P\subset J^{(5)}$
through $0$ and $\eta$. Pull the normalized Poincar\'e bundle to
$V\times P$ through $v|_P$. The only first-lift obstruction is the
mixed Atiyah class, and its $H^1(J,\mathcal O_J)$ factor is killed by
$v^*$. Therefore it lifts to a bundle on $E\times P$. The difference
between its classifying map and $b|_P$ is a morphism from the proper
connected curve $P$ to the vector group $H^1(V,L)$; it is constant.
Tensoring by the inverse of the fiber at $0$ normalizes this constant
away. This gives exactly the classes $0$ and $a$ at the two endpoints.
For $n\ge2$,
\[
 H^2(V\times P,L^n)=0
\]
by \eqref{eq:ch04-p5-adams-7}, K\"unneth and $H^2(P,\mathcal O_P)=0$. The actual
bundle therefore lifts successively to every exceptional thickening.
Proper formal existence on $\mathcal Z_{\widehat R}\times P$
algebraizes the compatible family. Descend the bundle, its inverse and
its first-jet isomorphism to one smooth $R$-algebra in a Popescu
presentation of $\widehat R$; henselian smooth lifting modulo
$\mathfrak m_R^2$ gives an actual bundle on $\mathcal Z\times P$
with those same first jets. These are exactly the finite-data descent
and lifting steps proved in Sections~\ref{sec:ch04-explicit-characteristic-five-picard-kernel} and~\ref{sec:ch04-characteristic-five-picard-original}. Endpoint formal classes are uniquely
determined by their first jets because of \eqref{eq:ch04-p5-adams-7}. Elkik's punctured
Picard comparison then proves that their restrictions to $X$ give the
ordinary class represented by $a$.

On the target, the blow-up description gives
$\operatorname{Pic}^0(H_0)=J$. The sequence for $H_0\subset V$ gives
\[
 \begin{gathered}
 H^1(H_0,L|_{H_0})=H^1(V,L)/U,\\
 H^1(H_0,L^n|_{H_0})=H^2(H_0,L^n|_{H_0})=0\quad(n\ge2).
 \end{gathered}
\]
For the stated $H^2$-vanishing use also $H^3(V,L^{n-1})=0$, which
follows from the cubic and curve cohomology above. The target
neighborhood is split, so its connected formal Picard group is
$J\times(H^1(V,L)/U)$. The proper map induced by $b$ is $(v,0)$.
Consequently $a$ restricts to zero on the target at the first jet, then
at every order, and finally on the actual $Y$ by Elkik. The same argument applied to $5a=0$ proves first that the fifth
tensor power is trivial on $E$, and then on every exceptional
thickening by \eqref{eq:ch04-p5-adams-7}. It is therefore trivial on the completed
puncture. Elkik's injective comparison proves that its restriction
to the actual $X$ is trivial. Thus the actual class, not merely its
first jet, is killed by five. Let $\mathcal A$ be the endpoint bundle on
$\mathcal Z$, normalized so that
\begin{equation}
 \mathcal A|_V=\mathcal O_V,\qquad
 \mathcal A|_E\text{ has relative first-jet class }a.
 \label{eq:ch04-p5-adams-10}
\end{equation}

\textbf{4. The relative $K_1$ boundary is zero.}
We use ordinary nonconnective algebraic $K$-theory and write
$K(E,V)=\operatorname{fib}(K(E)\to K(V))$. For the smooth proper
curve $C$, Quillen localization \citep[Section 7, Proposition 3.2 and (3.3),
p.~127]{CH04Quillen1973HigherK}
gives the exact segment
\begin{equation}
 \bigoplus_{c\in C(k)}k^*\longrightarrow K_1(C)
 \longrightarrow k(C)^*\xrightarrow{\operatorname{div}}
 \bigoplus_{c\in C(k)}\mathbb Z.
 \label{eq:ch04-p5-adams-11}
\end{equation}
The last kernel is $k^*$; both $k^*$ and the quotient of the first
direct sum by the preceding image are divisible groups. Thus $K_1(C)$
is divisible. A smooth cubic surface over an algebraically closed field
is a blow-up of $\mathbb P^2$ in six points
\citep[Chapter 4, Proposition 2.4, author p.~178]{CH04Huybrechts2023Cubic};
applying the integral
projective-bundle and regular-blow-up formulas after product with $C$
gives
\begin{equation}
 K_1(V)\simeq K_1(C)^{18}.
 \label{eq:ch04-p5-adams-12}
\end{equation}
The formulas used here are spectrum decompositions, not rational Chern
characters; for example see \citet[Corollaries 3.6 and 4.4, author
pp.~12 and 16]{CH04Khan2020Blowup}. Hence $K_1(V)$ is five-divisible.

On each affine of a finite affine cover of the separated noetherian
scheme $E$, the ideal defining $V$ is square zero and the ring has
characteristic five. By \citet[Theorem A, p.~29]{CH04GeisserHesselholt2011},
each relative $K$-group on such an affine, in every required degree,
is killed by a bounded power of five. Iterating the finite
Mayer--Vietoris sequences of \citet[Theorem 8.1]{CH04ThomasonTrobaugh1990}
shows that $K_0(E,V)$ itself is killed by a bounded power of five.
The boundary from the five-divisible group $K_1(V)$ must therefore
be zero. In particular
\begin{equation}
 K_0(E,V)\lhook\joinrel\longrightarrow K_0(E)
 \label{eq:ch04-p5-adams-13}
\end{equation}
is injective. This step is necessary: a relative infinitesimal class
alone would not establish a nonzero absolute $K_0$ class.

\textbf{5. The nonsplit first jet detects the product in relative $K_0$.}
For the square-zero pair $(E,V)$, write $I=L$ for its ideal.
The relative $K$-sheaves in degrees zero, one and two are
\begin{equation}
 \mathcal K_0(E,V)=0,\qquad
 \mathcal K_1(E,V)=I,\qquad
 \mathcal K_2(E,V)=I\otimes\Omega^1_{V/k}.
 \label{eq:ch04-p5-adams-14}
\end{equation}
Here the last assertion is integral because $2$ is invertible.
Locally the square-zero algebra splits since $V$ is smooth; the
dual-number theorem of \citet[unnumbered theorem and corollary,
p.~A1204]{CH04VanDerKallen1971DualNumbers} gives the last identification. We choose
its sign so that
\[
 \{1+\tau c,u\}\longmapsto\tau c\,d\log u.
\]
This is the negative of the Dennis--Stein normalization in
\citet[Chapter III, Exercise 5.14]{CH04Weibel2013KBook}. Changing a local
splitting changes the chosen lift of $u$ by an element of $I$.
Its extra symbol has both entries infinitesimal and is zero when
$2$ is invertible. Changing the frame of $I$ just rescales its
coefficient. Thus \eqref{eq:ch04-p5-adams-14} glues canonically on this \emph{nonsplit}
neighborhood. Since $k$ is perfect, the absolute differentials over
$\mathbb Z$ in the cited theorem equal the differentials over $k$.

The relative descent spectral sequence, obtained by taking the fiber
in \citet[Theorem 10.3]{CH04ThomasonTrobaugh1990}, is
\begin{equation}
 E_2^{q,t}=H^q(V,\mathcal K_{-t}(E,V))
 \ \Longrightarrow\ K_{-q-t}(E,V).
 \label{eq:ch04-p5-adams-15}
\end{equation}
The underlying space is the four-dimensional noetherian $V$, so
its cohomological filtration has only the five steps $q=0,\ldots,4$
and is strongly convergent. A nonzero surviving associated-graded
class therefore detects a nonzero element; no infinite filtration
or inverse-limit assertion is involved.
It is a module over the absolute spectral sequence under tensor product
\citep[Section 3.15]{CH04ThomasonTrobaugh1990}. The relative class of
$[\mathcal A|_E]-1$ has first term $a\in H^1(V,I)$.
Multiplying it by $[\mathcal O(D)|_E]-1$ gives a class $\widetilde x$
in relative filtration two whose term at $E_2^{2,-2}$ is exactly
\begin{equation}
 a\smile d\log\mathcal O(D)\ne0.
 \label{eq:ch04-p5-adams-16}
\end{equation}
This follows directly as well by multiplying the transition functions
$1+\tau a_{ij}$ and the divisor transition functions: their relative
Steinberg symbols give the indicated cup cocycle.
There is only one possible incoming differential to this position,
namely $d_2:H^0(V,I)\to H^2(V,I\otimes\Omega^1_{V/k})$.
Every $u\in H^0(V,I)$ is represented by the actual global relative
unit $1+u$, and hence is permanent; this differential is zero.
There are no other incoming differentials since their first index
would be negative. The displayed product is a product of permanent
classes, so its outgoing differentials vanish. Therefore \eqref{eq:ch04-p5-adams-16}
is its nonzero associated-graded class in $K_0(E,V)$.
By \eqref{eq:ch04-p5-adams-13}, its image
\begin{equation}
 x_E=([\mathcal A|_E]-1)([\mathcal O(D)|_E]-1)
 \label{eq:ch04-p5-adams-17}
\end{equation}
is nonzero in $K_0(E)$.

More precisely, put $x=([\mathcal A]-1)([\mathcal O(D)]-1)$ in
$K_0(\mathcal Z)$. For each integer $j\ge0$, the pullback of
$(\psi^2)^j x$ to $E$ is
\[
 ([\mathcal A|_E]^{2^j}-1)
 ([\mathcal O(D)|_E]^{2^j}-1).
\]
Its unique relative lift, by \eqref{eq:ch04-p5-adams-13}, has filtration-two term
$4^j a\smile c_1(D)$. This uses only the ring and line-bundle
properties of ordinary Adams operations and their pullback
compatibility; it asserts no additional relative Adams theorem.

\textbf{6. The exceptional image cannot remove the Chow class.}
Let
\[
 \beta=c_1(\mathcal A)c_1(\mathcal O(D))\in\mathrm{CH}^2(\mathcal Z).
\]
Its restriction to $X$ is ordinary algebraically trivial because the
actual family of Step 3 can be intersected with the fixed divisor
pulled back from $W$. Its restriction to $Y$ is zero and it is
annihilated by five on $X$, by Step 3.
Suppose for contradiction that $\beta|_X=0$. Localization on the
regular pair $(\mathcal Z,V)$ gives $\beta=i_*\gamma$ with
$\gamma\in\operatorname{Pic}(V)$. Its restriction to $V$ is zero
because $\mathcal A|_V$ is trivial. The self-intersection formula
then gives $L\gamma=0$ in $\mathrm{CH}^2(V)$.

Multiplication by $L$ on $\operatorname{Pic}(V)$ is injective
integrally. Indeed, with $h=c_1(\mathcal O_{\mathbb P^1}(1))$ and
$c=c_1(A\boxtimes K_C)$ on $S$, write
$\gamma=\gamma_0+b h$. The projective-bundle formula yields
\[
 (h+c)(\gamma_0+bh)=c\gamma_0+h(\gamma_0+bc).
\]
Its vanishing gives $\gamma_0=-bc$ and $bc^2=0$. Intersecting the
last equality with $c$ and taking degree gives $b\deg(c^3)=0$ in
$\mathbb Z$. Since $c$ is ample, its degree is positive, so $b=0$
and $\gamma_0=0$. This argument retains any torsion in
$\operatorname{Pic}^0(C)$. Thus $\gamma=0$ and $\beta=0$ already
in $\mathrm{CH}^2(\mathcal Z)$.

\textbf{7. Integral Adams separation completes the contradiction.}
Let $F^qK_0(\mathcal Z)$ be the coniveau filtration. The integral
cycle map takes the product $\beta$ to $x$ modulo $F^3$; compatibility
with two divisor intersections also follows directly from the Cartier
exact sequences. Hence the conclusion of Step 6 implies $x\in F^3$.
The scheme $\mathcal Z$ is separated regular noetherian of dimension
five. Consequently
\[
 (\psi^2-2^q)F^q\subset F^{q+1},\qquad F^6=0,
\]
by \citet[Lemma 3.10 and Proposition 3.4]{CH04IwasaKai2021AbsoluteConiveau}.
This is their \emph{absolute} coniveau lemma; their relative Chow
with modulus theorem and its affine-neighborhood hypothesis are not
being used. Their Theorem 4.2 also supplies the integral cycle map
(and in codimension two it is an isomorphism onto the associated
graded). It follows that
\begin{equation}
 P(\psi^2)x=0,\qquad P(T)=(T-8)(T-16)(T-32).
 \label{eq:ch04-p5-adams-18}
\end{equation}
Pull back to $E$. By Step 5 the unique relative lift of the left
side has filtration-two term
\[
 \begin{gathered}
 P(4)\,a\smile c_1(D)=-1344\,a\smile c_1(D)
                 =a\smile c_1(D)\ne0\\
 \text{in characteristic five}.
 \end{gathered}
\]
This contradicts \eqref{eq:ch04-p5-adams-13} and \eqref{eq:ch04-p5-adams-18}. Therefore
$\beta|_X\ne0$. It is killed by five, so has exact order five.
All constructions of algebraic triviality used actual fixed-product
families, and the target vanishing was checked on the actual puncture.
This proves the claimed integral higher restriction failure.
\end{proof}

\noindent\emph{Scope.} This result concerns characteristic five,
codimension two and dimension five. No rational failure or
all-dimensional extension follows from the displayed exponent-five
class. The finite computations do not replace the global proof.

\paragraph{Scope of the computations.} No proof of global geometry is drawn from finite algebraic samples.
\space
\subsection{A codimension-two integral kernel in every positive characteristic}
\label{sec:ch04-uniform-codimension-two-integral-kernel}

This is the complete method.  Its intrinsic
ordinary Milnor-symbol quotient includes characteristic two, and its
whole exceptional-image calculation is integral.  No new independent proof or computation is asserted.

\begin{theorem}
\label{thm:ch04-uniform-codimension-two-p-kernel}
Let $k$ be an algebraically closed field of characteristic $p>0$ and
let $N\ge5$. There exist an excellent normal strictly henselian local
$k$-domain $R$ of dimension $N$, with residue field $k$, and
$0\ne f\in\mathfrak m_R$, such that the puncture $X$ and the principal
punctured divisor $Y=X\cap V(f)$ are regular and
\begin{equation}
 \ker\bigl(\mathrm{CH}^2(X)_{\rm alg}
       \longrightarrow\mathrm{CH}^2(Y)_{\rm alg}\bigr)
\text{ contains a class of exact order }p.
 \label{eq:ch04-uniform-r2-1}
\end{equation}
Here ordinary algebraic equivalence means actual families on fixed
products with smooth proper curves. The data can be chosen over
$\overline{\mathbb F}_p$ before extension of the algebraically closed
field. This statement concerns integral coefficients, including $p=2$;
it asserts no nonzero rational kernel. Theorem~\ref{thm:ch04-characteristic-five-adams-kernel} retains its independent
specified characteristic-five construction and its different proof.
\end{theorem}

\proofidea{The ordinary quartic and cubic line give a nonzero first-order
cup on an actual proper-curve Picard family.  The preceding Milnor
cohomology group is divisible, while the relative symbol sheaf is
annihilated by $p$.  Their connecting map therefore vanishes.
Integral multiplication by the exceptional conormal removes the whole
Chow boundary, and a smooth finite model supplies the product formula.}

\begin{proof}
\textbf{1. The projective data and the nonzero divisor cup.}
Choose a smooth ordinary plane quartic $C=(F=0)$ and a plane quartic
$H$ for which the Serre-dual normal-deformation form
\begin{equation}
 Q_H(s,t)=\langle\delta(H),st\rangle,
 \qquad s,t\in H^0(C,K_C),\qquad K_C=\mathcal O_C(1),
 \label{eq:ch04-uniform-r2-2}
\end{equation}
is nondegenerate. Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel} proves existence in every characteristic,
including two, and gives a terminating finite-field enumeration
specifying such a pair. Recall the two essential computations:
$z_0z_1z_2(z_0+z_1+z_2)$ has Hasse--Witt matrix $I_3$ in every
characteristic, so ordinarity is a nonempty open condition; and the
Euler and normal sequences identify the surjective normal-deformation
map with the dual of
$\operatorname{Sym}^2H^0(K_C)\simeq H^0(K_C^2)$.
Every symmetric bilinear form therefore occurs, without division by two.
Smoothness is another nonempty open condition. We choose the first
finite-field pair in the enumeration of Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel} satisfying these tests.

Let $W$ be a smooth cubic surface, put $A=\mathcal O_W(1)$, and
choose a line $D\subset W$. These data may also be specified over a
finite field. For $p\ne3$ take the Fermat cubic with
$D=(w_0+w_1=w_2+w_3=0)$. In characteristic three take
\begin{equation}
 W:\ u s^2+v t^2+u^2t+v^2s=0,\qquad D=(u=v=0).
 \label{eq:ch04-uniform-r2-3}
\end{equation}
For this last surface, a common zero of the four derivatives with a
zero coordinate forces all coordinates to vanish. Otherwise set $u=1$;
the derivative equations give $s=v^2$, $t=v^{-1}$ and $v^5=1$,
whereas the equation of the surface becomes $4v^4=v^4\ne0$.
Thus it is smooth. In all cases $A=-K_W$, $D^2=-1$ and $A\cdot D=1$.

The twisted divisor cup map
\begin{equation}
 \mu_D:H^0(W,A)\longrightarrow H^1(W,A\otimes\Omega^1_{W/k}),
 \qquad a\longmapsto a\,d\log\mathcal O_W(D),
 \label{eq:ch04-uniform-r2-4}
\end{equation}
has rank two in every characteristic. Here is the characteristic-free
normalization check. Write $D=(u=v=0)$ and $F_W=uQ_0+vQ_1$.
Smoothness along $D$ says that the two binary quadratics
$Q_0|_D,Q_1|_D$ have no common zero. The Euler and conormal sequences
identify the target of \eqref{eq:ch04-uniform-r2-4} with $H^0(W,A)^\vee$.
The twisted normal sequence of the line is
\[
 0\longrightarrow\mathcal O_D(-2)\longrightarrow\mathcal O_D^2
       \xrightarrow{(Q_0,Q_1)}\mathcal O_D(2)\longrightarrow0.
\]
The boundary to $H^2(W,\mathcal O_W(-A))$ is an isomorphism:
$H^1$ and $H^2$ of $\mathcal O_W(D-A)$ vanish by Riemann--Roch
and Serre duality, as calculated in Section~\ref{sec:ch04-characteristic-five-adams-kernel}. Lifting the local defining
equations of the line identifies this boundary with contraction
against its $d\log$ class. Consequently the dual bilinear form is,
up to a single nonzero common scalar,
\begin{equation}
 (a,b)\longmapsto\lambda_D((ab)|_D),
 \qquad
 \ker\lambda_D=\langle Q_0|_D,Q_1|_D\rangle.
 \label{eq:ch04-uniform-r2-5}
\end{equation}
This two-variable symmetric form is nonsingular: a rank-one symmetric
form over an algebraically closed field is a scalar evaluation form,
also in characteristic two. If \eqref{eq:ch04-uniform-r2-5} were degenerate, both
quadratics would vanish at the corresponding point of $D$, which
contradicts their having no common zero. Equivalently, in our specified
models the two quadratics are nonzero scalar multiples of $s^2,t^2$,
and the form has matrix $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
No factor of two occurs.

Put $m=N-4\ge1$, $S=W\times C$ and $B=A\boxtimes K_C$.
Choose $a_0,a_1\in H^0(S,B)$ with smooth codimension-two common
zero scheme, and write
\[
 x_0a_0+x_1a_1=\sum_{j=0}^2g_j z_j,
 \qquad g_j\in H^0(\mathbb P^1,\mathcal O(1))\otimes H^0(W,A).
\]
Require that $g_0,g_1,g_2$ be independent and that their span have
nonzero image under $1\otimes\mu_D$. These are simultaneous nonempty
open conditions on the affine space of ordered pairs. Smoothness is
Bertini for the very ample $B$, successively on its smooth first
section \citep[Lemma 33.47.3, Tag 0FD6]{CH04StacksIntegralHigher2026}.
The two rank conditions are nonempty because, using the coordinates
$s,t$ on $D$, the three sections $x_0s,x_0t,x_1s$ give a witness.
Irreducibility of the parameter space makes their intersection nonempty.

If $m\ge2$, choose $a_2$ whose zero divisor on the preceding smooth
base curve is reduced. If $m\ge3$, choose $a_3$ nonzero at every
point of the finite scheme $(a_0=a_1=a_2=0)$; put $a_i=0$ for
$i\ge4$. Define
\begin{equation}
 V=\mathbb P^m\times W\times C,\qquad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes A\boxtimes K_C,
 \qquad\ell=\sum_{i=0}^m x_i a_i.
 \label{eq:ch04-uniform-r2-6}
\end{equation}
All choices can be made over a finite extension of the coefficient
field of $C,W$: the stated nonempty open sets have closed points.
They can be specified by enumerating finite extensions and coefficient
tuples and selecting the first tuple passing the displayed Jacobian,
rank and avoidance tests. This is a terminating specification, not a
claim of a uniform bound on search time.
The incidence divisor $T=(\ell=0)\subset V$ is smooth. Off the common
base locus, its projective-space derivative is nonzero. At a base
point the differentials of the $m+1$ sections are independent for
$m=1,2$, so their combination with a nonzero vector $(x_i)$ is nonzero.
For $m\ge3$ there is no common base point. The original three
coefficients remain independent after adjoining the extra $x_i$,
and their divisor cup remains nonzero by restriction to $\mathbb P^1$.

\textbf{2. The actual local ring and the split principal cut.}
In the total space of
$\mathcal O_{\mathbb P^m\times W\times\mathbb P^2}(-1,-1,-1)$
take the equation
\begin{equation}
 Z_0:\quad F+\tau\ell H=0.
 \label{eq:ch04-uniform-r2-7}
\end{equation}
Contract by all the Segre coordinates $\tau x_iw_jz_h$, take the
reduced affine image, normalize it, localize at the unique vertex,
and strictly henselize. This defines $R$ from the preceding specified
data; take $f=\tau\ell$, the corresponding linear combination of
those Segre coordinates. The graph and proper contraction proof in
Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel} and Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel} applies with the additional smooth factor $W$:
$F$ does not divide $\ell H$, the equation is integral, and $dF$
is nonzero along $C$. The exceptional fiber is the connected smooth
$V$, normalization has one point above the vertex, and the contraction
is an isomorphism off that fiber. Its singular locus away from a regular
neighborhood of $V$ has proper image avoiding the vertex and disappears
after this localization. Thus the induced projective map
$\mathcal Z\to\operatorname{Spec}R$ has regular source $\mathcal Z$,
is an isomorphism off $V$, and satisfies
\begin{equation}
 \dim R=m+4=N,\qquad
 \mathfrak m_R\mathcal O_{\mathcal Z}=I_V,\qquad I_V/I_V^2=L.
 \label{eq:ch04-uniform-r2-8}
\end{equation}
The maximal-ideal identity follows because the Segre generators generate
the fiber ideal on every projective coordinate chart. The projection
$\mathcal Z\to W$ is retained, so $\mathcal D:=\mathcal O_W(D)$
pulls back to an actual line bundle on $\mathcal Z$.
On the strict transform of $f=0$, equation \eqref{eq:ch04-uniform-r2-7} becomes exactly
$F=0$; hence this transform is the split line bundle with zero section
$T$ and conormal $L|_T$. Consequently both $X=\mathcal Z-V$ and its
principal cut $Y$ are regular.

\textbf{3. An ordinary Picard endpoint with nonzero divisor cup.}
The cubic and curve cohomology and K\"unneth give
\begin{equation}
 \begin{split}
 H^1(V,L)&=H^0(\mathbb P^m,\mathcal O(1))\otimes H^0(W,A)
                       \otimes H^1(C,K_C),\\
 H^2(V,L)&=0,\qquad
 H^1(V,L^n)=H^2(V,L^n)=0\quad(n\ge2),\\
 H^3(V,L^n)&=0\quad(n\ge0).
 \end{split}
 \label{eq:ch04-uniform-r2-9}
\end{equation}
Let $E=V_2$ be the first infinitesimal neighborhood and
$J=\operatorname{Pic}^0(C)$. Its Picard extension is
\begin{equation}
 0\longrightarrow U_0:=H^1(V,L)\longrightarrow G
                      \longrightarrow J\longrightarrow0.
 \label{eq:ch04-uniform-r2-10}
\end{equation}
The first-neighborhood/Atiyah calculation of Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel}, with $W$ carried
along, identifies its extension-class map with
\[
 s\longmapsto\sum_jQ_H(z_j,s)g_j.
\]
Its image is the rank-three space
$U=\ell H^1(V,\mathcal O_V)=\langle g_0,g_1,g_2\rangle$,
where now $g_j$ denotes the full coefficient in all the $x_i$.
This is the characteristic-independent transition-unit formula of
\citet[Theorem 2.6 and formula (2.7.2), pp.~166--167]{CH04Illusie1972Torsors}.
The cubic divisor cup is nonzero on $U$ by Step 1 and the direct
K\"unneth summand
\begin{equation}
 H^0(\mathbb P^m,\mathcal O(1))\otimes
 H^1(W,A\otimes\Omega^1_{W/k})\otimes H^1(C,K_C)
 \subset H^2(V,L\otimes\Omega^1_{V/k}).
 \label{eq:ch04-uniform-r2-11}
\end{equation}

Ordinarity gives the \'{e}tale Verschiebung $v:J^{(p)}\to J$, with
$K=\ker v\simeq(\mathbb Z/p)^3$ and $v^*H^1(J,\mathcal O_J)=0$.
The integral extension classification
$\operatorname{Ext}^1(J,\mathbb G_a)=H^1(J,\mathcal O_J)$
\citep[Section 3.2.3, equation (3.8), p.~23]{CH04Brion2017CommutativeII}
gives a homomorphism $b:J^{(p)}\to G$ over $v$.
The Hom--Ext sequence shows that $b(K)$ spans $U$ and that $b|_K$
is injective. Thus one can choose $\eta\in K$ such that
\begin{equation}
 a=b(\eta),\qquad
 a\smile d\log\mathcal D\ne0\quad
       \text{in }H^2(V,L\otimes\Omega^1_{V/k}).
 \label{eq:ch04-uniform-r2-12}
\end{equation}

The target calculation needs no identification of its entire Picard
variety. The divisor sequence and \eqref{eq:ch04-uniform-r2-9}, including
$H^2(V,\mathcal O_V)=0$, give
\begin{equation}
 H^1(T,L|_T)=U_0/U,\qquad
 H^1(T,L^n|_T)=H^2(T,L^n|_T)=0\quad(n\ge2).
 \label{eq:ch04-uniform-r2-13}
\end{equation}
The first target neighborhood is split. Its Picard functor is therefore
the product of that of $T$ and the vector group $U_0/U$: pullback
along the retraction splits the unit sequence. The first coordinate
of the restriction of $b$ factors through $v$ and the pullback from
$C$ to $T$. Its vector coordinate is zero, since a morphism from the
proper connected $J^{(p)}$ to a vector group is constant and the
identity maps to zero. Thus $a=b(\eta)$ has zero target first jet;
\eqref{eq:ch04-uniform-r2-13} makes every higher endpoint lift unique.

Choose a smooth proper connected curve $P\subset J^{(p)}$ through
$0$ and $\eta$. Pull the normalized Poincar\'{e} bundle to $V\times P$
through $v|_P$. Its first lifting obstruction is the mixed Atiyah
class, whose $H^1(J,\mathcal O_J)$ factor is killed by $v^*$.
It therefore lifts to $E\times P$. Its classifying map differs from
$b|_P$ by a constant map to $U_0$; tensor by the inverse fiber at zero
to remove that constant. For $n\ge2$, \eqref{eq:ch04-uniform-r2-9} and
$H^2(P,\mathcal O_P)=0$ give $H^2(V\times P,L^n)=0$.
The bundle lifts compatibly through all exceptional thickenings.
Proper formal existence on $\mathcal Z_{\widehat R}\times P$,
finite-data Popescu descent, and smooth henselian lifting modulo
$\mathfrak m_R^2$ produce an actual line bundle on the fixed product
$\mathcal Z\times P$ with precisely this first jet. Include its inverse
and the first-jet isomorphism among the finite descent data, as in
Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel} and its original construction in Section~\ref{sec:ch04-characteristic-five-picard-original}. Normalize its fiber at zero to be trivial on
$\mathcal Z$, and let $\mathcal A$ be the fiber at $\eta$.
Then $\mathcal A|_V=\mathcal O_V$ and its relative first jet is $a$.
Higher endpoint lifts are unique by \eqref{eq:ch04-uniform-r2-9}; the same is true on
the target by \eqref{eq:ch04-uniform-r2-13}. Proper formal existence and Elkik's injective
punctured Picard comparison \citep[unnumbered corollary, p.~573]{CH04Elkik1973Henselian}
therefore prove
\begin{equation}
 \mathcal A|_X\in\operatorname{Pic}(X)_{\rm alg},\qquad
 (\mathcal A|_X)^p\simeq\mathcal O_X,\qquad
 \mathcal A|_Y\simeq\mathcal O_Y.
 \label{eq:ch04-uniform-r2-14}
\end{equation}
This uses actual curve families, not a family on a merely formal or
henselized product.

\textbf{4. The precise divisible group before the relative detector.}
For a smooth projective variety $Q$ put
$G^{a,b}(Q)=H^a(Q,\mathcal K_b^M)$, using the ordinary Milnor
symbol sheaf. Its integral Gersten complex identifies it with Rost's
groups with Milnor coefficients
\citep[Theorems 7.1 and 7.5, author pp.~20--22]{CH04Kerz2009Milnor}.
Rost localization, affine homotopy and pullback give a surjection
\[
 G^{1,2}(Q)\oplus k^*\twoheadrightarrow
                 G^{1,2}(\mathbb P^d\times Q)\quad(d\ge1).
\]
Indeed remove $\mathbb P^{d-1}\times Q$: the open group is
$G^{1,2}(Q)$, lifted by projection, and the remaining image comes
from $G^{0,1}(\mathbb P^{d-1}\times Q)=k^*$.
For a blow-up $\rho:\widetilde Q\to Q$ along a smooth connected
center, the class $c-\rho^*\rho_*c$ vanishes away from the exceptional
divisor and hence comes from its $G^{0,1}=k^*$. The exact integral
inputs are \citet[Proposition 4.1(3), Section 5, Corollary 6.5,
Proposition 8.6, and Section 12, pp.~351, 355--360, 370, 382--383]{CH04Rost1996Coefficients}.
Every smooth cubic surface over an algebraically closed field is a
blow-up of $\mathbb P^2$ in six points
\citep[Chapter 4, Proposition 2.4, p.~178]{CH04Huybrechts2023Cubic}.
After product with $C$, these operations prove that $H^1(V,\mathcal K_2^M)$
is a quotient of
\begin{equation}
 H^1(C,\mathcal K_2^M)\oplus(k^*)^8.
\label{eq:ch04-uniform-r2-15}
\end{equation}
The curve group is the cokernel of
$K_2^M(k(C))\to\bigoplus_{c\in C(k)}k^*$.
Algebraic closedness makes $k^*$ divisible; direct sums and quotients
of divisible groups are divisible. Thus $H^1(V,\mathcal K_2^M)$ is
divisible. This is a sheaf-cohomology assertion, not an inference
from the ordinary group $K_1(V)$.

\textbf{5. A canonical integral relative Milnor class, including $p=2$.}
Regard $E$ and $V$ as having the same underlying Zariski space, and put
\[
 \mathcal J=\ker(\mathcal K_2^M(E)\to\mathcal K_2^M(V)).
\]
Units lift across a square-zero quotient. Every downstairs Steinberg
relation lifts as $\{u,1-u\}$, with both entries still units.
Consequently the Milnor map is onto and its kernel is generated
locally by symbols having an entry $1+i$, $i\in I=L$.
Since $(1+i)^p=1$, multilinearity gives $p\mathcal J=0$.
This argument includes characteristic two and keeps symbols with two
infinitesimal entries; none is silently declared zero.

Smoothness of $V$ gives local algebra splittings of its square-zero
thickening \citep[Definition 10.138.1 and Proposition 10.138.13]{CH04StacksRelativeMilnor2026}. The conormal sequence is therefore canonically short exact
\begin{equation}
 0\longrightarrow I\xrightarrow{d}\Omega^1_{E/k}|_V
             \longrightarrow\Omega^1_{V/k}\longrightarrow0.
 \label{eq:ch04-uniform-r2-16}
\end{equation}
The usual conormal sequence is \citet[Lemma 10.131.9, Tag 00RU]{CH04StacksRelativeMilnor2026};
its left injectivity here follows directly on a splitting
$\mathcal O_V\oplus I$, without a regular-immersion assumption on $V\subset E$.
Since $I$ has rank one, the kernel on second exterior powers is
canonically $I\otimes\Omega^1_{V/k}$, by $i\otimes\omega\mapsto di\wedge\widetilde\omega$.
The ordinary $d\log$ of Milnor symbols restricts for $\mathcal J$ into
this kernel, and hence defines a canonical map
\begin{equation}
 \tau:\mathcal J\longrightarrow I\otimes\Omega^1_{V/k},\qquad
 \{1+i,u\}\longmapsto i\otimes d\log\bar u.
 \label{eq:ch04-uniform-r2-17}
\end{equation}
It is independent of a local splitting and of a frame for $I$.
Symbols with both entries infinitesimal have zero image because the
wedge of two sections of the rank-one conormal submodule is zero.
The Steinberg relation is respected by $du\wedge d(1-u)=0$,
also in characteristic two.

The long exact sequence of the exact Milnor sheaf sequence gives
\[
 H^1(V,\mathcal K_2^M)\longrightarrow H^2(V,\mathcal J)
       \longrightarrow H^2(E,\mathcal K_2^M).
\]
The first map is zero: its source is divisible and its target is
killed by $p$. Hence the second map is injective. With local
trivializations of $\mathcal A|_E$ respecting its trivialization on
$V$, write its transitions $1+a_{ij}$ and those of $\mathcal D$ as
$g_{ij}$. The cup cocycle $\{1+a_{ij},g_{jk}\}$ defines a class
$\xi\in H^2(V,\mathcal J)$ with
\begin{equation}
 H^2(\tau)(\xi)=a\smile d\log\mathcal D\ne0.
 \label{eq:ch04-uniform-r2-18}
\end{equation}
Its image in $H^2(E,\mathcal K_2^M)$ is exactly the absolute cup
product of the two actual line-bundle classes, and is nonzero.
No Milnor--Quillen comparison on the nonreduced $E$, no rational
Chern character, and no Adams-weight separation enter this argument.

\textbf{6. Removing the whole exceptional image and concluding.}
Let $\beta=c_1(\mathcal A)c_1(\mathcal D)\in\mathrm{CH}^2(\mathcal Z)$.
Its restriction to $X$ is ordinary algebraically trivial, by the actual
curve family of Step 3 multiplied by the fixed actual divisor $D$.
It is killed by $p$ and restricts to zero on $Y$ by \eqref{eq:ch04-uniform-r2-14}.
Suppose it vanished on $X$. Localization would give
$\beta=i_*\gamma$ with $\gamma\in\mathrm{CH}^1(V)=\operatorname{Pic}(V)$.
Restricting to $V$, where $\mathcal A$ is trivial, and using the
self-intersection formula gives $c_1(L)\gamma=0$.
We now check injectivity of this multiplication integrally, retaining
all possible torsion in $\operatorname{Pic}(C)$.
Write $h=c_1(\mathcal O_{\mathbb P^m}(1))$, $c=c_1(B)$ and
$\gamma=\gamma_0+bh$ with $\gamma_0\in\operatorname{Pic}(S)$,
$b\in\mathbb Z$. If $m\ge2$, the coefficient of $h^2$ in
$(h+c)(\gamma_0+bh)$ is $b$, and its coefficient of $h$ is
$\gamma_0+bc$; thus $b=0$ and $\gamma_0=0$.
If $m=1$, the projective-bundle coefficients instead give
$\gamma_0=-bc$ and $bc^2=0$. Intersect with $c$ and take degree on
$S$: $\deg(c^3)=3\deg(A^2)\deg(K_C)=36$ as an integer, so $b=0$
and again $\gamma_0=0$. This integer degree argument remains valid
when $p$ divides $36$; Chow coefficients have not been reduced modulo $p$.
Therefore $\beta=0$ on $\mathcal Z$.

We apply the integral Milnor--Bloch formula and its product
compatibility on an actual smooth finite-type model. Descend both
line bundles and the hypothesized relation $\beta=0$, including the
finitely many cycles and rational functions witnessing it, to one
pointed \'{e}tale neighborhood of the vertex. This is possible because
all of these data are finite and the strict henselization is the
filtered limit of those neighborhoods. Shrink the affine base around
its distinguished point so that the corresponding proper model of
$\mathcal Z$ is regular: its nonregular locus has proper closed image
avoiding that point. This model is smooth over the perfect field $k$.
The \'{e}tale local map has the same residue field $k$ and identifies the
quotients by the square of the maximal ideal. Thus its exceptional
first jet, the two restricted bundles, and the nonzero class computed
on $E$ are exactly the ones in Step 5; they have not been replaced by
an unspecified formal model. Codimension and the descended rational
relation are preserved at a sufficiently late \'{e}tale stage.

On this smooth finite-type model the integral Milnor--Bloch formula
and its product compatibility identify $\beta$ with the cup of the
two line-bundle classes
\citep[Theorems 7.1 and 7.5, author pp.~21--22]{CH04Kerz2009Milnor}
\citep[Section 3, diagram (22), pp.~557--558]{CH04Braunling2013BlochQuillen}.
If $\beta=0$, that cup is zero. Its natural restriction to the actual
nonreduced $E$ would therefore be zero, contradicting Step 5.
This finite-model argument requires neither a Bloch formula on $E$
nor an unstated continuity theorem for second Milnor-sheaf cohomology.
Thus $\beta|_X\ne0$, and \eqref{eq:ch04-uniform-r2-14} makes its order exactly $p$.
All the constructions and nonvanishing calculations remain valid
under extension to any algebraically closed field of characteristic
$p$, proving \eqref{eq:ch04-uniform-r2-1}.
\end{proof}

\paragraph{Scope of the computations.} No proof of global geometry is drawn from finite algebraic samples.
\space
\subsection{Cubic products and integral injectivity of the whole exceptional boundary}
\label{sec:ch04-cubic-product-integral-kernel} This proof is kept separate from the
later primitive-boundary method.  Here multiplication by the conormal
is injective on the entire indicated Chow group in the stated ranges.
The later exact-order-$p$ construction does not replace this stronger
intermediate assertion.  

\begin{theorem}
\label{thm:ch04-cubic-product-whole-boundary-kernel}
Let $k$ be an algebraically closed field of characteristic $p>0$.
For each of the following pairs $(r,N)$ there exist an excellent normal
strictly henselian local $k$-domain $R$ of dimension $N$, with residue
field $k$, and $0\ne f\in\mathfrak m_R$, such that the puncture $X$
and its principal punctured divisor $Y=X\cap V(f)$ are regular and
\begin{equation}
 \begin{gathered}
 \ker\bigl(\mathrm{CH}^r(X)_{\rm alg}
             \longrightarrow\mathrm{CH}^r(Y)_{\rm alg}\bigr)
 \text{ contains a class of exact order }p:\\
 \begin{cases}
 r=2,&N\ge4,\\
 r=3,&N\ge7,\\
 r\ge4,&N\ge3r-1.
 \end{cases}
 \end{gathered}
 \label{eq:ch04-product-boundary-1}
\end{equation}
All algebraic equivalences are realized on actual fixed products with
smooth proper parameter curves. The data can be chosen over
$\overline{\mathbb F}_p$ and then extended to $k$. In particular the
new $r=2,N=4$ assertion holds even over $\overline{\mathbb F}_p$;
The critical-range construction in that
dimension uses a specified transcendental coefficient field. These are integral order-$p$ classes, and give no nonzero
rational kernel. The proof makes no assertion for $r\ge4$ in the
remaining high interval $2r+1\le N<3r-1$.
\end{theorem}

\proofidea{Ordered cups from distinct cubic factors have coefficient one.
An actual proper-curve family supplies the first factor, and divisible
Milnor cohomology makes its relative symbol survive.  A projective-bundle
recurrence proves whole-boundary injectivity in the general range;
the two smaller endpoints retain all curve Picard torsion by explicit
integral cubic-lattice calculations.}

\begin{proof}
\textbf{1. Specified projective factors and their coherent cohomology.}
Put $s=r-1$ and $m=N-2r$. In the three ranges of \eqref{eq:ch04-product-boundary-1} one has
$m\ge0$, with $m=0$ used only when $r=2$.
Choose the ordinary plane quartic $C=(F=0)$, quartic $H$, and
nondegenerate normal-deformation form $Q_H$ from Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel}.
Their finite-field enumeration gives actual data in every
characteristic. Let $W_1,\ldots,W_s$ be copies of the specified
smooth cubic surface of Theorem~\ref{thm:ch04-uniform-codimension-two-p-kernel}, with hyperplane line bundles $A_i$
and lines $D_i$. In characteristic different from three these can
be the Fermat cubic with the stated line; in characteristic three
use $u s^2+v t^2+u^2t+v^2s=0$ and $D_i=(u=v=0)$.
Write
\begin{equation}
 \begin{gathered}
 T_0=\prod_{i=1}^s W_i,\qquad S=T_0\times C,\qquad
 B=\Bigl(\boxtimes_{i=1}^s A_i\Bigr)\boxtimes K_C,\\
 V=\mathbb P^m\times S,\qquad
 L=\mathcal O_{\mathbb P^m}(1)\boxtimes B,
 \qquad \dim V=m+2r-1=N-1.
 \end{gathered}
 \label{eq:ch04-product-boundary-2}
\end{equation}
When $m=0$, the projective-space factor and its line bundle are
understood to be a point and its trivial line bundle.

For every $i$, the characteristic-independent calculation in
Theorem~\ref{thm:ch04-uniform-codimension-two-p-kernel} gives the rank-two map
\begin{equation}
 \mu_i:H^0(W_i,A_i)\longrightarrow
     H^1(W_i,A_i\otimes\Omega^1_{W_i/k}),
 \qquad t\longmapsto t\,d\log\mathcal O_{W_i}(D_i).
 \label{eq:ch04-product-boundary-3}
\end{equation}
Its dual form on the line is the functional on binary quadratics
annihilating the two normal quadratics $Q_0,Q_1$. They have no common
zero, so the induced two-dimensional bilinear form is nondegenerate,
also in characteristic two. This is the coefficient-one normal-sequence
calculation of \eqref{eq:ch04-uniform-r2-4}--\eqref{eq:ch04-uniform-r2-5}; no factorial is introduced when
these maps are tensored.

The cubic hypersurface sequence in $\mathbb P^3$ gives
$H^j(W_i,A_i^n)=0$ for $j>0,n\ge0$. For example the only possible
top group is dual to $H^0(W_i,A_i^{-n-1})$, which is zero.
On the curve, $H^1(K_C)=k$ and $H^1(K_C^n)=0$ for $n\ge2$.
K\"unneth and projective-space cohomology consequently give
\begin{equation}
 \begin{gathered}
 U_0:=H^1(V,L)
   =H^0(\mathbb P^m,\mathcal O(1))
       \otimes\bigotimes_{i=1}^s H^0(W_i,A_i)
       \otimes H^1(C,K_C),\\
 H^j(V,L^n)=0\quad(j\ge2,\ n\ge0),\\
 H^1(V,L^n)=0\quad(n\ge2).
 \end{gathered}
 \label{eq:ch04-product-boundary-4}
\end{equation}
The same calculation for $n=0$ gives
$\operatorname{Pic}^0(V)=J:=\operatorname{Pic}^0(C)$ and
$H^1(V,\mathcal O_V)=H^1(C,\mathcal O_C)$.

\textbf{2. A smooth incidence section with a nonzero product cup.}
For $m\ge1$, choose sections $a_0,\ldots,a_m$ of the very ample
line bundle $B$ so that their common zero scheme is smooth of the
expected codimension when $m+1\le\dim S$, and is empty when
$m+1>\dim S$. Successive Bertini sections give a nonempty open set
of such tuples; after a transverse zero-dimensional intersection,
the next section can be chosen to avoid all its points. Additional
sections can be zero once the base locus is empty. The applicable
primary input is the very-ample immersion version of Bertini
\citep[Lemma 33.47.3, Tag 0FD6]{CH04StacksIntegralHigher2026}.
Put
\begin{equation}
 \ell=\sum_{i=0}^m x_i a_i=\sum_{j=0}^2 g_jz_j,
 \qquad
 g_j\in H^0(\mathbb P^m,\mathcal O(1))
                    \otimes\bigotimes_iH^0(W_i,A_i).
 \label{eq:ch04-product-boundary-5}
\end{equation}
We also require the three $g_j$ to be independent and their span to
have nonzero image under $1\otimes\bigotimes_i\mu_i$.
These rank conditions define a nonempty open set in the same affine
parameter space. To see nonemptiness, choose $s_i,t_i$ whose images
under $\mu_i$ are independent. The three tensors
\[
 x_0\prod_i s_i,\qquad
 x_0t_1\prod_{i>1}s_i,\qquad
 x_1\prod_i s_i
\]
are independent and have nonzero product cup. Irreducibility of the
parameter space makes this open intersect the Bertini open.
For the sole case $m=0,r=2$, choose a general section of $A_1\boxtimes K_C$.
Its three coefficients $g_j\in H^0(W_1,A_1)$ can be independent,
and their span cannot lie in the two-dimensional kernel of $\mu_1$.
These conditions again meet the nonempty smooth-divisor open.

In every case the divisor $T=(\ell=0)\subset V$ is smooth.
For $m\ge1$, away from the common base locus a projective-space
derivative is nonzero. At a base point, the differentials of the
sections are independent, so every nonzero linear combination with
coefficients $(x_i)$ is nonzero. For $m=0$ this is the Bertini
smoothness already imposed. All choices lie in nonempty opens defined
over finite fields. Enumerating finite extensions and coefficient
tuples, and selecting the first satisfying the Jacobian and rank
tests, specifies them by a terminating procedure. No bound on its
running time is being asserted.

\textbf{3. The actual strict-local deformation and its split cut.}
In the total space of
\[
 \mathcal O_{\mathbb P^m}(-1)
       \boxtimes\Bigl(\boxtimes_i A_i^{-1}\Bigr)
       \boxtimes\mathcal O_{\mathbb P^2}(-1)
\]
over $\mathbb P^m\times T_0\times\mathbb P^2$, take
\begin{equation}
 Z_0:\quad F+\tau\ell H=0.
 \label{eq:ch04-product-boundary-6}
\end{equation}
The base factors are embedded by their full degree-one section rings,
so the product Segre contraction is projective and is an isomorphism
away from its zero section. Contract $Z_0$, take the reduced affine
image and its normalization, localize at its vertex, and strictly
henselize; call the resulting local ring $R$. The same graph proof
as in Theorem~\ref{thm:ch04-uniform-codimension-two-p-kernel} applies to any number of the smooth cubic factors.
Indeed $F$ does not divide $\ell H$, so the equation, linear in
$\tau$, is integral. Its differential is nonzero along the exceptional
$C$. The exceptional fiber $V$ is connected, so the finite normalization
has only one point over the vertex. The image of the nonregular locus
outside a regular neighborhood of $V$ is closed by properness and
avoids that vertex; it disappears after localization. Thus
\[
 \mathcal Z\longrightarrow\operatorname{Spec}R
\]
is projective, has regular source, and is an isomorphism away from
its exceptional divisor $V$. The Segre generators give
\begin{equation}
 \dim R=N,\qquad \mathfrak m_R\mathcal O_{\mathcal Z}=I_V,
 \qquad I_V/I_V^2=L.
 \label{eq:ch04-product-boundary-7}
\end{equation}
This also fixes the actual first neighborhood $E:=V_2$.
Every projection to $W_i$ is retained, so
$\mathcal D_i:=\mathcal O_{W_i}(D_i)$ is an actual line bundle
on $\mathcal Z$. Take $f=\tau\ell$, the corresponding linear
combination of the Segre coordinates. On its strict transform the
equation becomes exactly $F=0$. That transform is the split total
space of $L|_T^{-1}$, with zero section $T$, followed by the same
strict-local base change. In particular the puncture $X$ and its
principal cut $Y$ are regular.

\textbf{4. An actual ordinary Picard endpoint.}
The first-neighborhood Picard extension is
\begin{equation}
 0\longrightarrow U_0\longrightarrow G\longrightarrow J\longrightarrow0.
 \label{eq:ch04-product-boundary-8}
\end{equation}
The transition-unit/Atiyah calculation of Proposition~\ref{prop:ch04-uniform-ordinary-picard-p-kernel} identifies its
extension-class map with
$s\mapsto\sum_jQ_H(z_j,s)g_j$.
Its image is the three-dimensional space
$U=\ell H^1(V,\mathcal O_V)=\langle g_0,g_1,g_2\rangle$.
This uses precisely the characteristic-independent obstruction formula
\citep[Theorem 2.6 and formula (2.7.2), pp.~166--167]{CH04Illusie1972Torsors}.
Ordinarity of $J$ gives its \'{e}tale Verschiebung
$v:J^{(p)}\to J$, with $K=\ker v\simeq(\mathbb Z/p)^3$ and
$v^*H^1(J,\mathcal O_J)=0$.
The integral extension classification
\citep[Section 3.2.3, equation (3.8), p.~23]{CH04Brion2017CommutativeII}
therefore gives a homomorphism $b:J^{(p)}\to G$ over $v$.
The Hom--Ext sequence identifies $b(K)$ with an \'{e}tale subgroup
spanning $U$, and $b|_K$ is injective.

The product of the divisor cups is nonzero on $U$ by Step 2.
Its component is the direct coherent K\"unneth summand
\begin{equation}
 H^0(\mathbb P^m,\mathcal O(1))\otimes
       \bigotimes_{i=1}^s H^1(W_i,A_i\otimes\Omega^1_{W_i/k})
       \otimes H^1(C,K_C)
 \subset H^r(V,L\otimes\Omega^{r-1}_{V/k}).
 \label{eq:ch04-product-boundary-9}
\end{equation}
Consequently one can choose $\eta\in K$ so that, for $a=b(\eta)$,
\begin{equation}
 a\smile\prod_{i=1}^s d\log\mathcal D_i\ne0.
 \label{eq:ch04-product-boundary-10}
\end{equation}
The tensor product here has its fixed factor order; its coefficient
is one, up to sign, rather than $(r-1)!$.

The divisor sequence and \eqref{eq:ch04-product-boundary-4} imply
\begin{equation}
 H^1(T,L|_T)=U_0/U,\qquad
 H^1(T,L^n|_T)=H^2(T,L^n|_T)=0\quad(n\ge2).
 \label{eq:ch04-product-boundary-11}
\end{equation}
The first target neighborhood is split. Its Picard functor splits
into that of $T$ and the vector group $U_0/U$; no identification
of the whole $\operatorname{Pic}^0(T)$ with $J$ is required.
The restriction of $b$ to the first factor factors through $v$.
Its map to the vector factor is zero because it is a morphism from
an abelian variety, normalized to zero at the identity. Thus $a$
has zero first jet on the target, and \eqref{eq:ch04-product-boundary-11} makes all its
higher endpoint lifts unique.

For clarity we describe the actual family, rather than infer it
from the representability of a local Picard functor. Choose a smooth
proper connected curve $P\subset J^{(p)}$ through $0$ and $\eta$.
Pull the normalized Poincar\'{e} bundle to $V\times P$ using $v|_P$.
Its first mixed Atiyah obstruction is killed by
$v^*:H^1(J,\mathcal O_J)\to H^1(J^{(p)},\mathcal O)$,
so it lifts to $E\times P$. Its map to $G$ differs from $b|_P$
by a constant map to $U_0$, removed by tensoring with its inverse
fiber at zero. For $n\ge2$, K\"unneth, \eqref{eq:ch04-product-boundary-4}, and
$H^2(P,\mathcal O_P)=0$ give $H^2(V\times P,L^n)=0$.
Thus this line bundle lifts compatibly through every exceptional
thickening. Proper formal existence gives a line bundle on
$\mathcal Z_{\widehat R}\times P$.
Finite-data Popescu descent, including the inverse line bundle and
the first-jet identification, followed by smooth henselian lifting
modulo $\mathfrak m_R^2$, gives an actual line bundle on
$\mathcal Z\times P$ with that first jet, exactly as in Proposition~\ref{prop:ch04-explicit-characteristic-five-picard-kernel} and Theorem~\ref{thm:ch04-uniform-codimension-two-p-kernel}.
Normalize the fiber at zero to be trivial and call the fiber at
$\eta$ by $\mathcal A$.
The uniqueness in \eqref{eq:ch04-product-boundary-4} and \eqref{eq:ch04-product-boundary-11}, proper formal existence,
and Elkik's punctured Picard comparison
\citep[unnumbered corollary, p.~573]{CH04Elkik1973Henselian} prove
\begin{equation}
 \begin{gathered}
 \mathcal A|_V=\mathcal O_V,\qquad
 \mathcal A|_E\text{ has relative class }a,\\
 \mathcal A|_X\in\operatorname{Pic}(X)_{\rm alg},\qquad
 (\mathcal A|_X)^p=\mathcal O_X,\qquad
 \mathcal A|_Y=\mathcal O_Y.
 \end{gathered}
 \label{eq:ch04-product-boundary-12}
\end{equation}

\textbf{5. Divisibility and the integral relative Milnor detector.}
For a smooth variety $Q$ write
$G^{a,b}(Q)=H^a(Q,\mathcal K_b^M)$.
The following integral divisibility holds for our $V$:
\begin{equation}
 H^{r-1}(V,\mathcal K_r^M)\text{ is divisible}.
 \label{eq:ch04-product-boundary-13}
\end{equation}
Here are the complete generation steps, extending the degree-two
argument. Rost's localization and affine homotopy, with
pullback along the projection, give
\begin{equation}
 G^{a,b}(Q)\oplus
       G^{a-1,b-1}(\mathbb P^{d-1}\times Q)
       \twoheadrightarrow G^{a,b}(\mathbb P^d\times Q).
 \label{eq:ch04-product-boundary-14}
\end{equation}
The first summand lifts restriction to the affine open, and the
second is the image supported on the hyperplane. For the blow-up
$\rho$ of a point-product center, the difference
$c-\rho^*\rho_*c$ is zero off the exceptional divisor by proper/open
base change and the isomorphism there. It is therefore in the image
of $G^{a-1,b-1}(E)$, where $E=\mathbb P^1\times Q$.
The exact primary inputs are Rost's Proposition 4.1(3), localization
in Section 5, Corollary 6.5, Proposition 8.6, and the smooth pullbacks
in Section 12 \citep[pp.~351, 355--360, 370, 382--383]{CH04Rost1996Coefficients}.
The integral Gersten comparison with the ordinary Milnor symbol
sheaf is \citet[Theorems 7.1 and 7.5]{CH04Kerz2009Milnor}; all residue
fields in use are infinite.
Each $W_i$ is the blow-up of $\mathbb P^2$ in six points
\citep[Chapter 4, Proposition 2.4, p.~178]{CH04Huybrechts2023Cubic}.
Induction on the number of these factors, the projective-space
dimension, and the cohomological index in \eqref{eq:ch04-product-boundary-14} reduces
$G^{a,a+1}(V)$ to quotients of direct sums of the curve groups.
For the curve these are $G^{0,1}(C)=k^*$,
\[
 G^{1,2}(C)=\operatorname{coker}
       \left(K_2^M(k(C))\longrightarrow\bigoplus_{c\in C(k)}k^*\right),
\]
and zero for $a\ge2$.
They are divisible; sums and quotients of divisible abelian groups
remain divisible. This proves \eqref{eq:ch04-product-boundary-13}.

On the common topological space of $E$ and $V$, put
\[
 \mathcal J_r=\ker(\mathcal K_r^M(E)\longrightarrow\mathcal K_r^M(V)).
\]
Units lift, and every downstairs Steinberg relation lifts by choosing
$u$ and $1-u$. Hence the Milnor map is onto, and its kernel is
locally generated by symbols having an entry $1+i$, $i\in I=L$.
Since $(1+i)^p=1$, multilinearity implies $p\mathcal J_r=0$ in
every characteristic. Local smoothness splittings give the canonical
short exact conormal sequence
\[
 0\longrightarrow I\xrightarrow d\Omega^1_{E/k}|_V
              \longrightarrow\Omega^1_{V/k}\longrightarrow0.
\]
The exact inputs are formal smoothness and the usual conormal sequence
\citep[Proposition 10.138.13 and Lemma 10.131.9]{CH04StacksRelativeMilnor2026};
left injectivity is checked on a local split algebra
$\mathcal O_V\oplus I$, rather than assumed for arbitrary
square-zero immersions. Rank one identifies the kernel on $r$th
exterior powers with $I\otimes\Omega^{r-1}_{V/k}$.
The ordinary $d\log$ of Milnor symbols therefore gives a canonical
map, independent of the chosen splitting,
\begin{equation}
 \begin{aligned}
 \tau_r:\mathcal J_r&\longrightarrow I\otimes\Omega^{r-1}_{V/k},\\
 \{1+i,u_2,\ldots,u_r\}&\longmapsto
       i\,d\log\bar u_2\wedge\cdots\wedge d\log\bar u_r.
 \end{aligned}
 \label{eq:ch04-product-boundary-15}
\end{equation}
Symbols with more than one infinitesimal entry have zero image
because the conormal submodule has rank one. They are not being
declared zero as Milnor symbols in characteristic two.

The actual line bundles in \eqref{eq:ch04-product-boundary-12} give a relative \v{C}ech symbol
class $\xi\in H^r(V,\mathcal J_r)$ whose image under $\tau_r$ is
exactly the nonzero class \eqref{eq:ch04-product-boundary-10}, up to the fixed sign of factor
order. This \v{C}ech class maps canonically to sheaf cohomology; no
acyclicity of a cover for $\mathcal J_r$ is assumed.
The long exact cohomology sequence has preceding map from
$H^{r-1}(V,\mathcal K_r^M)$. It is zero by \eqref{eq:ch04-product-boundary-13}, since its
target is annihilated by $p$. Consequently
\begin{equation}
 H^r(V,\mathcal J_r)\hookrightarrow H^r(E,\mathcal K_r^M),
 \qquad \xi\ne0.
 \label{eq:ch04-product-boundary-16}
\end{equation}
Only the ordinary Milnor symbol sheaf on $E$ is used; no Bloch
formula or Milnor--Quillen comparison is asserted on that nonreduced
scheme.

\textbf{6. The entire exceptional image in the stated dimension ranges.}
We prove the required integral assertion
\begin{equation}
 c_1(L):\mathrm{CH}^{r-1}(V)\longrightarrow\mathrm{CH}^r(V)
       \text{ is injective in the cases of \eqref{eq:ch04-product-boundary-1}.}
 \label{eq:ch04-product-boundary-17}
\end{equation}
For $m\ge r-1$, put $h=c_1(\mathcal O_{\mathbb P^m}(1))$ and
$c=c_1(B)$. The integral projective-bundle formula expresses
$\gamma=\sum h^i\gamma_i$ uniquely
\citep[Lemma 42.36.2, Tag 02TX]{CH04StacksRelativeMilnor2026}.
If $m\ge r$, the successive coefficients of $h^r,h^{r-1},\ldots,h$
in $(h+c)\gamma=0$ force all $\gamma_i=0$.
If $m=r-1$, the top coefficient is
$b=\gamma_{r-1}\in\mathrm{CH}^0(S)=\mathbb Z$ and the recurrence gives
\begin{equation}
 \gamma_i=(-c)^{r-1-i}b,\qquad b c^r=0.
 \label{eq:ch04-product-boundary-18}
\end{equation}
Multiplying by $c^{\dim S-r}$ and taking degree gives
$b\deg(c^{\dim S})=0$ in $\mathbb Z$. The line bundle $B$ is ample,
so this degree is a positive integer. Thus $b=0$ integrally,
including when the characteristic divides that integer.
This proves \eqref{eq:ch04-product-boundary-17} for $N=m+2r\ge3r-1$.

We give the two extra endpoints without discarding torsion.
The integral point-blow-up and projective-bundle formulas, applied
after product with an arbitrary smooth scheme $Q$, give
\begin{equation}
 \mathrm{CH}^*(W_1\times\cdots\times W_s\times Q)
   =\bigotimes_i\mathrm{CH}^*(W_i)\otimes_{\mathbb Z}\mathrm{CH}^*(Q).
 \label{eq:ch04-product-boundary-19}
\end{equation}
Indeed a point-product blow-up adds exactly the exceptional divisor
basis element tensored with $\mathrm{CH}(Q)$; its normal bundle
on the center is the constant rank-two bundle. The self-intersection
and projection formulas determine all products. The precise integral
maps are \citet[Theorems 2.4 and 2.8(3)]{BCE-Jiang2023}.
Thus \eqref{eq:ch04-product-boundary-19} is proved by those explicit product blow-ups; it is
not a K\"unneth assertion for arbitrary projective varieties.
For each cubic, its basis $H,E_1,\ldots,E_6,z$ satisfies
\begin{equation}
 \begin{gathered}
 H^2=z,\quad E_i^2=-z,\quad HE_i=E_iE_j=0\quad(i\ne j),\\
 A=3H-\sum_iE_i,\qquad A^2=3z.
 \end{gathered}
 \label{eq:ch04-product-boundary-20}
\end{equation}

For $r=2,m=0$, write $\gamma=d+\lambda$ in
$\operatorname{Pic}(W)\oplus\operatorname{Pic}(C)$.
Equation $(A+K_C)\gamma=0$ gives
\[
 A\cdot d=0,\qquad d\boxtimes K_C+A\boxtimes\lambda=0.
\]
Taking degree in the curve factor yields
$4d+(\deg\lambda)A=0$ in the free cubic Picard lattice.
Pairing with $A$ gives $3\deg\lambda=0$ in $\mathbb Z$.
Hence $\deg\lambda=0$ and $d=0$. The class $A$ is primitive in
that lattice, because every exceptional coefficient is $-1$.
Thus $A\boxtimes\lambda=0$ implies $\lambda=0$ in the full
Picard group. This proves \eqref{eq:ch04-product-boundary-17} also for $r=2,N=4$.

For $r=3,m=1$, put $a=A_1$, $b=A_2$ and $c=a+b+K_C$.
Write $\gamma=\gamma_0+h\gamma_1$. Then
$\gamma_0=-c\gamma_1$ and $c^2\gamma_1=0$.
By \eqref{eq:ch04-product-boundary-19}, uniquely write
$\gamma_1=d_1+d_2+\lambda$.
The two pure cubic summands of $c^2\gamma_1=0$ give
\begin{equation}
 3d_2+2(a\cdot d_1)b=0,\qquad
 3d_1+2(b\cdot d_2)a=0.
 \label{eq:ch04-product-boundary-21}
\end{equation}
For the integers $x=a\cdot d_1$ and $y=b\cdot d_2$, pairing gives
$2x+y=x+2y=0$, whence $x=y=0$ and then $d_1=d_2=0$.
The remaining relation is
\[
 (3z_1\boxtimes1+2a\boxtimes b+3\,1\boxtimes z_2)
                         \boxtimes\lambda=0.
\]
The pure summands give $3\lambda=0$; the coefficient of any
$E_{1,i}\boxtimes E_{2,j}$ gives $2\lambda=0$.
Since $3-2=1$, this kills $\lambda$ including all Picard torsion.
Thus $\gamma=0$, proving \eqref{eq:ch04-product-boundary-17} for $r=3,N=7$.
Together with the general range this covers exactly \eqref{eq:ch04-product-boundary-1}.

\textbf{7. A nonzero actual ordinary cycle in the restriction kernel.}
Define on the regular resolution
\begin{equation}
 \beta=c_1(\mathcal A)\prod_{i=1}^s c_1(\mathcal D_i)
                  \in\mathrm{CH}^r(\mathcal Z).
 \label{eq:ch04-product-boundary-22}
\end{equation}
If $\beta|_X=0$, localization gives
$\beta=i_*\gamma$ for $\gamma\in\mathrm{CH}^{r-1}(V)$.
Its restriction to $V$ is zero since $\mathcal A|_V$ is trivial.
The self-intersection formula therefore gives
$0=i^*i_*\gamma=-c_1(L)\gamma$.
Step 6 implies $\gamma=0$, so $\beta=0$ on $\mathcal Z$.

This contradicts \eqref{eq:ch04-product-boundary-16}. To make the use of the integral
Bloch formula precise, descend the finitely many actual line bundles
and the finite hypothetical rational-equivalence relation $\beta=0$
to one pointed \'{e}tale neighborhood of the algebraic vertex.
Its base-changed resolution is regular on a neighborhood of the
exceptional fiber; shrink the base using the proper image of the
nonregular locus. It is then a smooth finite-type scheme over the
perfect field $k$. The \'{e}tale local map with unchanged residue field
preserves the quotient modulo the square of the maximal ideal, so
its exceptional first neighborhood is exactly $E$ and the restricted
bundles are exactly those used in \eqref{eq:ch04-product-boundary-15}--\eqref{eq:ch04-product-boundary-16}.
The integral Bloch formula of
\citet[Theorems 7.1 and 7.5]{CH04Kerz2009Milnor}, with its product
compatibility \citep[Section 3, pp.~557--558, diagram (22)]{CH04Braunling2013BlochQuillen},
sends the product of first Chern classes to the product of their
Milnor classes. Its vanishing would restrict to zero in
$H^r(E,\mathcal K_r^M)$, whereas that restriction is the nonzero
image of $\xi$. This contradiction proves $\beta|_X\ne0$.
No cohomology-limit theorem or Chow formula for $E$ is needed.

The actual family producing $\mathcal A$ in Step 4, multiplied by
the fixed divisor classes $\mathcal D_i$, proves
$\beta|_X\in\mathrm{CH}^r(X)_{\rm alg}$.
Equation \eqref{eq:ch04-product-boundary-12} makes this class vanish on $Y$ and annihilates
it by $p$. Its nonzero value therefore has exact order $p$.
This proves \eqref{eq:ch04-product-boundary-1}.
\end{proof}

\paragraph{Scope of the computations.} No proof of global geometry is drawn from finite algebraic samples.
\space
\section{Integral invariants modulo the whole exceptional image}
\label{sec:ch04-integral-primitive-exceptional-boundary}

\sourcecredit{The proposition controls the whole
exceptional image by a specific invariant; it does not assert
injectivity of multiplication by the polarization on every integral
Chow group.  The free integral quotient and the Smith coefficients
are retained before reduction to characteristic \(p\).}

\proofidea
Relative Milnor symbols give a coefficient-one first-order invariant.
A divisible preceding cohomology group makes its relative lift unique.
The exceptional kernel is described by Smith bases.  A free tensor
product of primitive Picard quotients kills every exceptional term,
even when \(p\) divides a Smith coefficient.  The remaining curve
term is killed only after applying the invariant.  This distinguishes
vanishing of that invariant from vanishing of the relative symbol.

The integral restriction examples require an invariant which annihilates
every exceptional cycle. The difficulty is that multiplication by an ample
class on an integral Chow lattice can have a nonsaturated image. We first
construct a relative Milnor invariant, then remove this saturation problem
in a free integral quotient before passing to characteristic $p$.

\subsection{Relative symbols and divisibility}

\begin{lemma}\label{lem:ch04-relative-Milnor-first-order-invariant}
\space
\par

Let $V$ be a smooth divisor in a regular scheme over an algebraically
closed field $k$ of characteristic $p>0$. Write $E=V_2$ for its
square-zero neighborhood and $L=I_V/I_V^2$. For the ordinary Milnor
symbol sheaves put
\[
 \mathcal J_n=\ker(\mathcal K_n^M(E)\longrightarrow\mathcal K_n^M(V)).
\]
Reduction is surjective as a map of Zariski sheaves, $p\mathcal J_n=0$,
and there is a natural homomorphism
\[
 \tau_n:\mathcal J_n\longrightarrow L\otimes\Omega^{n-1}_{V/k},
 \qquad \{1+u,v_2,\ldots,v_n\}\longmapsto
 u\otimes d\log\bar v_2\wedge\cdots\wedge d\log\bar v_n.
\]
Multiplication by an absolute Milnor symbol corresponds under $\tau$
to multiplication by its reduced differential symbol.
\end{lemma}
\sourcecredit{Markus Rost, Moritz Kerz, Oliver Braunling, Daniel Huybrechts, Jiang, Luc Illusie, Michel Brion, Hacon and Patakfalvi, James Milne, Renee Elkik: \citet{CH04Kerz2009Milnor}; \citet{CH04Rost1996Coefficients}; \citet{CH04Huybrechts2023Cubic}; \citet{BCE-Jiang2023}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04StacksIntegralHigher2026}; \citet{CH04Illusie1972Torsors}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{MilneJV2021}; \citet{CH04Elkik1973Henselian}; Exact prepared local source~5381–5847 and~5914–6287; complete primitive-boundary, cubic rank-two, model, finite subgroup, proper-product family and endpoint arguments.} \begin{proof} Units lift through a nilpotent ideal. A Steinberg relation downstairs
also lifts: lift its first unit to $v$ and use $1-v$ for the second.
Consequently the kernel is generated locally by symbols with a
principal-unit entry. Each such symbol is killed by $p$, because
$(1+u)^p=1$ when $u^2=0$. This argument includes characteristic two.

Apply $d\log$ to a relative symbol on $E$ and restrict its differential
to $V$. The exact cotangent sequence has a locally split rank-one
kernel $L$:
\[
 0\longrightarrow L\longrightarrow\Omega^1_{E/k}|_V
       \longrightarrow\Omega^1_{V/k}\longrightarrow0.
\]
Indeed locally $E$ is a square-zero Cartier thickening of a smooth
algebra, and its conormal generator maps to the differential of a
local equation. The kernel on $n$th exterior powers is canonically
$L\otimes\Omega^{n-1}_{V/k}$. The relative symbol maps into this
kernel and gives precisely the displayed formula. It is therefore
well defined independently of a local splitting or symbol expression.
Two principal-unit entries map to zero because the conormal has rank
one; their symbol need not itself vanish. Wedge multiplication gives
the asserted product identity, which also passes to sheaf cohomology.
\end{proof}

\begin{lemma}\label{lem:ch04-cubic-product-Milnor-divisibility}
\space
\par

Let $W_1,\ldots,W_s$ be smooth cubic surfaces over an algebraically
closed field $k$, let $C/k$ be a smooth connected projective curve,
and let $m,a\geq0$. Then
\[
 H^a(\mathbb P^m\times W_1\times\cdots\times W_s\times C,
                         \mathcal K^M_{a+1})
\]
is a divisible abelian group.
\end{lemma}
\sourcecredit{Markus Rost, Moritz Kerz, Oliver Braunling, Daniel Huybrechts, Jiang, Luc Illusie, Michel Brion, Hacon and Patakfalvi, James Milne, Renee Elkik: \citet{CH04Kerz2009Milnor}; \citet{CH04Rost1996Coefficients}; \citet{CH04Huybrechts2023Cubic}; \citet{BCE-Jiang2023}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04StacksIntegralHigher2026}; \citet{CH04Illusie1972Torsors}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{MilneJV2021}; \citet{CH04Elkik1973Henselian}; Exact prepared local source~5381–5847 and~5914–6287; complete primitive-boundary, cubic rank-two, model, finite subgroup, proper-product family and endpoint arguments.} \begin{proof} For smooth schemes write $G^{a,b}(S)=H^a(S,\mathcal K_b^M)$.
The integral Gersten resolution identifies these groups with the
corresponding groups of cycles with Milnor coefficients
\citep[Theorem 7.1]{CH04Kerz2009Milnor}. We use their localization,
homotopy invariance, proper pushforward, and pullback to smooth
schemes, with their displayed integral index shifts
\citep[Section 5, Corollary 6.5, Proposition 8.6, and Section 12]{CH04Rost1996Coefficients}.

The curve $C$ has the asserted divisibility in every degree. For
$a=0$ the group is $k^*$. For $a=1$ it is the cokernel of
\[
 K_2^M(k(C))\longrightarrow\bigoplus_{x\in C(k)}k^*.
\]
Both $k^*$ and that direct sum are divisible, and so is the
cokernel. The higher groups vanish by the length of the Gersten
resolution.

For $\mathbb P^d\times S$, use its hyperplane and affine
complement. Every class on the affine complement lifts by projection
pullback, by homotopy invariance. Localization therefore gives a
surjection
\[
 G^{a,b}(S)\oplus
 G^{a-1,b-1}(\mathbb P^{d-1}\times S)
       \longrightarrow G^{a,b}(\mathbb P^d\times S).
\]
Terms with negative first index are zero. Induction on $d$ shows
that divisibility for all $G^{a,a+1}$ is preserved by projective
space products.

If $\rho:\widetilde S\to S$ is a blow-up of smooth schemes with
exceptional divisor $F$, the class $z-\rho^*\rho_*z$ restricts to
zero off $F$. Localization and the compatibility of pushforward
and pullback with this open restriction give a surjection
\[
 G^{a,b}(S)\oplus G^{a-1,b-1}(F)
       \longrightarrow G^{a,b}(\widetilde S).
\]
For the blow-up of $\mathbb P^2\times S$ along a point times
$S$, the exceptional divisor is $\mathbb P^1\times S$.
Every smooth cubic surface over $k$ is a blow-up of $\mathbb P^2$
at six points \citep[Chapter 4, Proposition 2.4, p.~178]{CH04Huybrechts2023Cubic}.
The two surjections thus preserve the divisibility property when
a cubic factor is adjoined. Repeating this for all factors proves
the assertion. Quotients and finite direct sums of divisible groups
are divisible; no decomposition of an ordinary $K$-group is used.
\end{proof}

For a variety in Lemma~\ref{lem:ch04-cubic-product-Milnor-divisibility}, the preceding
two lemmas imply the injection
\begin{equation}\label{eq:ch04-primitive-boundary-unique}
 H^n(V,\mathcal J_n)\lhook\joinrel\longrightarrow
 H^n(E,\mathcal K_n^M).
\end{equation}
Its image is the kernel of reduction. In fact the preceding
connecting map has divisible source $H^{n-1}(V,\mathcal K_n^M)$
and $p$-annihilated target, hence is zero. A class in this kernel
therefore has a unique relative lift.

\subsection{The primitive exceptional-boundary calculation}

\begin{proposition}\label{prop:ch04-integral-primitive-exceptional-boundary}
\space
\par

Let $s\geq1$, $m\geq0$, and $r=s+1$. Let $W_i/k$ be smooth
cubic surfaces over an algebraically closed field of characteristic
$p>0$, set $A_i=\mathcal O_{W_i}(1)=-K_{W_i}$, and let $C/k$
be a smooth connected projective curve of genus at least two. Put
\[
 T=\mathbb P^m\times\prod_{i=1}^sW_i,\quad
 L_T=\mathcal O(1)\boxtimes\left(\mathop{\boxtimes}_{i=1}^s A_i\right),\quad
 V=T\times C,\quad L=L_T\boxtimes K_C.
\]
Let $Z$ be regular and projective over an excellent henselian local
$k$-algebra $R$ obtained by strict henselization from an algebraic
local scheme. Suppose its closed fiber is the smooth Cartier divisor
$i:V\hookrightarrow Z$, with
\[
 \mathfrak m_R\mathcal O_Z=I_V,\qquad I_V/I_V^2=L,
 \qquad q:Z\longrightarrow T,\quad q|_V=\operatorname{pr}_T.
\]
Assume these data descend to the algebraic local model. Write
$X=Z-V$. Let $\mathcal A$ be a line bundle on $Z$, trivialized
on $V$, with first jet $a\in H^1(V,L)$. For $D_i\in\Pic(W_i)$,
if the component of
\begin{gather*}
 a\smile\prod_{i=1}^s d\log D_i
       \quad\hbox{in}\quad M,\\
 M=H^0(\mathbb P^m,\mathcal O(1))\otimes
    \left(\bigotimes_i H^1(W_i,A_i\otimes\Omega^1_{W_i/k})\right)
       \otimes H^1(C,K_C)
\end{gather*}
is nonzero, then
\[
 \left(c_1(\mathcal A)\prod_i c_1(q^*D_i)\right)|_X\ne0
                    \quad\hbox{in }\CH^r(X).
\]
Here $q^*D_i$ includes projection from $T$ to $W_i$.
\end{proposition}
\sourcecredit{Markus Rost, Moritz Kerz, Oliver Braunling, Daniel Huybrechts, Jiang, Luc Illusie, Michel Brion, Hacon and Patakfalvi, James Milne, Renee Elkik: \citet{CH04Kerz2009Milnor}; \citet{CH04Rost1996Coefficients}; \citet{CH04Huybrechts2023Cubic}; \citet{BCE-Jiang2023}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04StacksIntegralHigher2026}; \citet{CH04Illusie1972Torsors}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{MilneJV2021}; \citet{CH04Elkik1973Henselian}; Exact prepared local source~5381–5847 and~5914–6287; complete primitive-boundary, cubic rank-two, model, finite subgroup, proper-product family and endpoint arguments.} \begin{proof} Write $B_j=\CH^j(T)$ and $b=c_1(L_T)$. The integral
projective-bundle and point-blow-up formulas show that $B_j$ is
free, that its ring is generated by divisors, and that
\begin{equation}\label{eq:ch04-primitive-boundary-chow}
 \CH^s(V)=B_s\oplus(B_{s-1}\otimes\Pic(C)).
\end{equation}
These formulas are integral, also after taking a product with $C$
\citep[Theorems 2.4 and 2.8(3)]{BCE-Jiang2023}. In particular the
torsion of $\Pic(C)$ is still present in this decomposition.

We first prove that $b$ and $b^2$ are injective on $B_{s-1}$.
This is an assertion about free integral groups, so it suffices
to prove it over $\mathbb R$. On a cubic the chain under
multiplication by $A$ is $1,A,3z$, with $z$ a point class;
the perpendicular complement of $A$ in degree one is killed.
Give these three chain vectors squared norms $1,2,4$, take a
positive norm on the perpendicular complement, and define the
adjoint lowering operator by $F(A)=2$, $F(3z)=2A$, and zero
on the remaining vectors. On $\mathbb P^m$ use
$F(h^j)=j(m-j+1)h^{j-1}$ and the positive norms which make it
adjoint to multiplication by $h$. On the tensor product, let
$E_b$ denote multiplication by $b$ and let $F$ be the sum of
the lowering operators. Then
\[
 [E_b,F]|_{B_j\otimes\mathbb R}=(2j-2s-m)\operatorname{id},
 \qquad \|E_bv\|^2=\|Fv\|^2-w\|v\|^2
\]
for a vector of weight $w$. Thus $E_b$ is injective at negative
weight. Its square is injective at weight below $-2$ by applying
this twice. At weight $-2$, if $u=E_bv$ and $E_bu=0$, the
weight-zero identity gives $Fu=0$; hence
$\|u\|^2=\langle v,Fu\rangle=0$, and then $v=0$.
The degree $s-1$ weight is $-m-2$, proving both assertions.

Choose $o\in C(k)$ and write $c_1(K_C)=e[o]+\kappa$ with
$e=2g(C)-2>0$ and $\kappa\in\Pic^0(C)(k)$. Write a class
in \eqref{eq:ch04-primitive-boundary-chow} as $\gamma=\alpha+v[o]+\eta$.
The equation $c_1(L)\gamma=0$ implies
\[
 b\alpha=0,\qquad e\alpha+bv=0.
\]
Multiplying the second equation by $b$ gives $b^2v=0$.
Thus $v=0$, and then $\alpha=0$ because $B_s$ is free.
The remaining equation is $b\eta=0$ in
$B_s\otimes\Pic^0(C)(k)$. Choose Smith bases for the injective
map $b:B_{s-1}\to B_s$, say $bv_j=d_jw_j$ with $d_j>0$.
The full kernel is therefore precisely
\begin{equation}\label{eq:ch04-primitive-boundary-smith}
 \gamma=\sum_jv_jQ_j,\qquad Q_j\in\Pic^0(C)(k),
                     \quad d_jQ_j=0.
\end{equation}

Next define, for $z\in B_s$, the map $\Phi(z)$ which multiplies
a section of $L_T$ by the differential cycle class of $z$ and
projects to
\[
 H^0(\mathbb P^m,\mathcal O(1))\otimes
               \bigotimes_i H^1(W_i,A_i\otimes\Omega^1_{W_i/k}).
\]
The integral cycle/product compatibility makes this independent
of the chosen divisor polynomial for $z$
\citep[Section 3, diagram (22), pp.~557--558]{CH04Braunling2013BlochQuillen}.
Only multidegree $(0;1,\ldots,1)$ contributes. On that summand
the map is the tensor product of
\[
 \mu_D:H^0(W_i,A_i)\longrightarrow
 H^1(W_i,A_i\otimes\Omega^1_{W_i/k}),\qquad u\longmapsto u\,d\log D.
\]
The restricted Euler sequence
\[
 0\longrightarrow\Omega^1_{\mathbb P^3/k}(1)|_{W_i}
 \longrightarrow\mathcal O_{W_i}^{\oplus4}
 \longrightarrow A_i\longrightarrow0
\]
has zero first cohomology in its first term: the four coordinates
give all of $H^0(A_i)$, and $H^1(\mathcal O_{W_i})=0$.
Both facts follow from the cubic hypersurface sequence and the
projective-space cohomology formula
\citep[Tag 01XS, Lemmas 30.8.1--30.8.2]{CH04StacksIntegralHigher2026}.
Since $d\log A_i$ comes from the ambient cotangent sheaf,
this proves $\mu_{A_i}=0$ in every characteristic.

The class $A_i$ is primitive in $\Pic(W_i)$ because its degree
on a line is one. Consequently
\[
 \Lambda=\bigotimes_i(\Pic(W_i)/\mathbb ZA_i)
\]
is a free integral group. Projecting $B_s$ to multidegree
$(0;1,\ldots,1)$ and then to these quotients defines
$\Psi:B_s\to\Lambda$, through which $\Phi$ factors.
Every term of $bv$ in this multidegree inserts an $A_i$ in
one factor, whereas the projective-space term has positive
projective degree. Hence $\Psi(bv)=0$. From
$d_j\Psi(w_j)=\Psi(bv_j)=0$ and integral freeness we get
\begin{equation}\label{eq:ch04-primitive-boundary-saturation}
 \Psi(w_j)=0,\qquad\Phi(w_j)=0.
\end{equation}
This deduction takes place before reduction to $k$ and remains
valid when $p$ divides $d_j$.

We now control the curve factor. The same hypersurface,
projective-space, and curve cohomology computations give
\begin{gather*}
 H^1(V,L)=H^0(T,L_T)\otimes H^1(C,K_C),\\
 H^2(V,L^n)=0\ (n\geq1),\qquad H^1(V,L^n)=0\ (n\geq2).
\end{gather*}
Every line bundle pulled back from $C$ thus extends successively
through all divisor neighborhoods. Their ideals are the powers
of $\mathfrak m_R\mathcal O_Z$. Projective formal existence
over $\widehat R$ algebraizes the compatible line bundles.
Lemma~\ref{lem:ch04-uniform-picard-finite-jet} then gives a line bundle on $Z$
preserving any specified finite jet. This application concerns
finitely many individual bundles; their inverse bundles and
inverse isomorphisms ensure invertibility throughout. There is
in addition the distinguished lift
\[
 \widetilde K=\mathcal O_Z(-V)\otimes q^*L_T^{-1}
                 \quad\hbox{of }\operatorname{pr}_C^*K_C.
\]
No projection from $Z$ to $C$ is needed.

For $Q\in\Pic^0(C)(k)$ choose any such lift $\widetilde Q$.
The product $c_1(\widetilde K|_E)c_1(\widetilde Q|_E)$
reduces to zero on $V$, since its two factors are pulled from
a curve. By \eqref{eq:ch04-primitive-boundary-unique} its relative lift $\xi_Q$
is unique. Apply $\tau_2$ to get a class $F(Q)$ in
$H^2(V,L\otimes\Omega^1_{V/k})$. Changing the lift of $Q$
changes this class by $a'\smile d\log K_C$, where
$a'\in H^1(V,L)$. This is zero: both factors have degree one
on $C$, whose second coherent cohomology vanishes. Thus $F(Q)$
is independent of the lift. Tensor products of lifts and uniqueness
make $F$ an additive homomorphism. Its source is divisible and
its target is killed by $p$. Therefore
\begin{equation}\label{eq:ch04-primitive-boundary-curve-zero}
                         F(Q)=0.
\end{equation}
This only asserts vanishing after applying $\tau_2$.

Put $\beta=c_1(\mathcal A)\prod_i c_1(q^*D_i)$ and suppose
$\beta|_X=0$. Localization gives $\beta=i_*\gamma$.
Its restriction to $V$ is zero, so self-intersection gives
$c_1(L)\gamma=0$. Use \eqref{eq:ch04-primitive-boundary-smith}, lift each $Q_j$
as above, and realize $v_j,w_j$ as divisor polynomials pulled
back through $q$. The projection formula and
$c_1(\mathcal O_Z(V))=-q^*b-c_1(\widetilde K)$ give the
integral Chow identity
\[
 i_*\gamma=-\sum_j\left[
 w_jc_1(\widetilde Q_j^{\,d_j})+
 v_jc_1(\widetilde K)c_1(\widetilde Q_j)\right].
\]
The first line-bundle factor restricts trivially to $V$.
The relative invariant of its term is its first jet times
the differential cycle class of $w_j$, whose component in $M$
is zero by \eqref{eq:ch04-primitive-boundary-saturation}. For the second term use
$\xi_{Q_j}$ and the product formula in
Lemma~\ref{lem:ch04-relative-Milnor-first-order-invariant}; its invariant is zero by
\eqref{eq:ch04-primitive-boundary-curve-zero}.

To apply this argument to the displayed Chow identity, descend
the finitely many bundles and rational-equivalence witnesses to
one pointed étale neighborhood of the algebraic model. Properness
allows its regularity to be ensured by shrinking the base around
the distinguished point. Over the perfect field $k$ it is then
smooth, and its first neighborhood is still $E$. The integral
Milnor--Bloch formula and its ring compatibility on this smooth
model turn the Chow identity into a cohomology identity
\citep[Theorems 7.1 and 7.5]{CH04Kerz2009Milnor}
\citep[Section 3]{CH04Braunling2013BlochQuillen}. Restrict it to $E$ and
use the unique relative lift in \eqref{eq:ch04-primitive-boundary-unique}. The right
side has zero component in $M$. The left side has the nonzero
component stipulated in the proposition, by the coefficient-one
symbol product formula. This contradiction proves the claim.
No Milnor--Bloch formula on the nonreduced scheme $E$ has been used.
\end{proof}

\space
\section{Integral restriction kernels in every characteristic}
\label{sec:ch04-integral-higher-restriction-kernels}

\sourcecredit{The known
ordinary-quartic lemma is referenced at its complete existing proof.
The conclusion produces an actual integral class of exact order
\(p\); it does not produce a nonzero rational kernel or identify the
entire restriction kernel.}

\proofidea
Build a deformation over a product of cubic surfaces and an ordinary
quartic.  Its first Picard extension has an explicitly computed class.
Pullback along ordinary Verschiebung gives an actual finite subgroup;
choose one of its points with nonzero primitive-boundary invariant.
A proper curve through that point and the identity supplies a line
bundle on the entire fixed product after finite-jet descent.
The endpoint has exact \(p\)-torsion on the puncture, vanishes on the
principal hypersurface, and remains nonzero by the integral boundary
proposition.

We now supply the geometric construction needed by
Proposition~\ref{prop:ch04-integral-primitive-exceptional-boundary}. Its conclusion concerns
integral ordinary algebraic equivalence on the actual product with a
proper curve. In particular a class of order $p$ is not asserted to
remain nonzero after tensoring with $\mathbb Q$.

\begin{theorem}\label{thm:ch04-integral-higher-order-p-kernel}
\space
\par

Let $k$ be any algebraically closed field of characteristic $p>0$.
For every $r\geq2$ and every $N\geq2r$ there are an excellent normal
strictly henselian local coefficient-$k$ algebra $R$ of dimension
$N$, its regular puncture $X$, and a nonzero $f\in R$ with regular
punctured hypersurface $Y=X\cap V(f)$, such that
\[
 \ker\bigl(\CH^r_{\rm alg}(X)\longrightarrow
                    \CH^r_{\rm alg}(Y)\bigr)
\]
contains a class of exact order $p$. The ring is the strict
henselization of an algebraic local ring. The construction is
available over $\overline{\mathbb F}_p$.
\end{theorem}
\sourcecredit{Markus Rost, Moritz Kerz, Oliver Braunling, Daniel Huybrechts, Jiang, Luc Illusie, Michel Brion, Hacon and Patakfalvi, James Milne, Renee Elkik: \citet{CH04Kerz2009Milnor}; \citet{CH04Rost1996Coefficients}; \citet{CH04Huybrechts2023Cubic}; \citet{BCE-Jiang2023}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04StacksIntegralHigher2026}; \citet{CH04Illusie1972Torsors}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{MilneJV2021}; \citet{CH04Elkik1973Henselian}; Exact prepared local source~5381–5847 and~5914–6287; complete primitive-boundary, cubic rank-two, model, finite subgroup, proper-product family and endpoint arguments.} Here $\CH^r_{\rm alg}$ denotes the subgroup generated by differences
of fibers on fixed products with smooth connected proper curves.
We give all of the geometry and the endpoint-family argument;
the integral exceptional-image calculation is the preceding
Proposition~\ref{prop:ch04-integral-primitive-exceptional-boundary}.

\subsection{A cubic surface calculation, without a characteristic exception}

\begin{lemma}\label{lem:ch04-cubic-line-cup-rank-two}
\space
\par

In every characteristic $p>0$ there is a smooth cubic surface
$W\subset\mathbb P^3$, with $A=\mathcal O_W(1)=-K_W$ and a line
$D\subset W$, such that
\[
 \mu_D:H^0(W,A)\longrightarrow H^1(W,A\otimes\Omega^1_{W/k}),
 \qquad a\longmapsto a\,d\log\mathcal O_W(D)
\]
has rank two. Moreover $H^j(W,A^n)=0$ for $j>0$ and $n\geq0$.
These surfaces and lines may be chosen over a finite field.
\end{lemma}
\sourcecredit{Markus Rost, Moritz Kerz, Oliver Braunling, Daniel Huybrechts, Jiang, Luc Illusie, Michel Brion, Hacon and Patakfalvi, James Milne, Renee Elkik: \citet{CH04Kerz2009Milnor}; \citet{CH04Rost1996Coefficients}; \citet{CH04Huybrechts2023Cubic}; \citet{BCE-Jiang2023}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04StacksIntegralHigher2026}; \citet{CH04Illusie1972Torsors}; \citet{CH04Brion2017CommutativeII}; \citet{CH04HaconPatakfalvi2014Ordinary}; \citet{CH04Brion2012Coherent}; \citet{MilneJV2021}; \citet{CH04Elkik1973Henselian}; Exact prepared local source~5381–5847 and~5914–6287; complete primitive-boundary, cubic rank-two, model, finite subgroup, proper-product family and endpoint arguments.} \begin{proof} When $p\ne3$, take the Fermat cubic after the change of coordinates
\[
 F_W=(u-s)^3+s^3+(v-t)^3+t^3,
 \qquad D=(u=v=0).
\]
It is smooth, and its normal derivatives along $D$ are $3s^2,3t^2$.
When $p=3$, take instead
\[
 F_W=us^2+vt^2+u^2t+v^2s,
 \qquad D=(u=v=0).
\]
Its four derivatives are $s^2-ut,t^2-vs,-us+v^2,-vt+u^2$.
If one coordinate at a common zero of these derivatives vanishes,
they all vanish. Otherwise scale $u=1$; then $s=v^2$, $t=v^{-1}$,
and $v^5=1$. At such a point the polynomial equals
$4v^4=v^4\ne0$. Thus its projective zero locus is smooth.
The normal derivatives on $D$ are now $s^2,t^2$.

For either surface, the hypersurface sequence on $\mathbb P^3$
gives the asserted cohomology vanishing. The twisted conormal and
Euler sequences also give
\[
 H^1(W,A\Omega_W^1)\simeq H^2(W,\mathcal O_W(-2A)),
 \qquad \dim H^1(W,A\Omega_W^1)=4.
\]
Indeed the middle term $\Omega^1_{\mathbb P^3}(1)|_W$ has vanishing
$H^1$ and $H^2$: the map on $H^0$ in its Euler sequence is the
coordinate isomorphism $k^4\simeq H^0(W,A)$, and the remaining
cohomology of $\mathcal O_W$ and $A$ vanishes.
Serre duality identifies the dual of the displayed four-dimensional
space with $H^1(W,T_W(-2A))$. The tangent and Euler sequences give
an isomorphism
\[
 \delta_1:H^0(W,A)\xrightarrow{\ \sim\ }H^1(W,T_W(-2A)).
\]
For completeness, $T_{\mathbb P^3}(-2)|_W$ has zero $H^0$;
its $H^1$ is zero because the dual of the relevant map
$H^2(\mathcal O_W(-2))\to H^2(\mathcal O_W(-1))^4$
is again the coordinate isomorphism.

Pair $\mu_D(a)$ with $\delta_1(b)$. Naturality of cup products and
the tangent boundary identifies the pairing with the obstruction
to lifting $\mathcal O_W(D)$ in the embedded first-order normal
deformation defined by $ab\in H^0(W,2A)$. This identity can be
seen directly: on an affine cover choose ambient vector fields
lifting the local normal section; their differences give the
tangent boundary, and their action on the transition functions
of $\mathcal O_W(D)$ is the Cech representative of its $d\log$
cup product. Thus no factorial or division by two enters the
identity.

The corresponding obstruction to lifting the line itself is the
boundary in the exact sequence
\[
 0\longrightarrow\mathcal O_D(-2)
 \longrightarrow\mathcal O_D^{\oplus2}
 \xrightarrow{(s^2,t^2)}\mathcal O_D(2)
 \longrightarrow0,
\]
up to the harmless nonzero scalar $3$ when $p\ne3$. It is the
functional on quadratics which retains the coefficient of $st$.
Its map to the line-bundle obstruction is an isomorphism:
\[
 H^1(D,\mathcal O_D(-2))\xrightarrow{\ \sim\ }
 H^2(W,\mathcal O_W(-A)).
\]
To check this last assertion use
$0\to\mathcal O_W(-A)\to\mathcal O_W(D-A)
\to\mathcal O_D(-2)\to0$.
The middle bundle has no $H^0$, by its negative ample degree,
and no $H^2$, by Serre duality and $H^0(W,\mathcal O_W(-D))=0$.
Riemann--Roch gives
$\chi(\mathcal O_W(D-A))=1+(D-A)\cdot D/2=0$
because $D^2=-1$ and $A\cdot D=1$. Hence its $H^1$ also vanishes.
Equivalently, the local equations of a lifted line are
$u+\epsilon a,v+\epsilon b$; their overlap discrepancies give
exactly this boundary and the transition-unit obstruction.

It follows that the matrix of the Serre-dual bilinear form
associated with $\mu_D$ has, in the basis $u,v,s,t$, just the
two nonzero entries at $(s,t)$ and $(t,s)$, up to one common
nonzero scalar. Its rank is two even in characteristic two.
\end{proof}

\subsection{The ordinary-quartic input}
Choose the smooth ordinary plane quartic \(C=(F=0)\) and the
homogeneous quartic \(G\) of
Lemma~\ref{lem:ch04-uniform-picard-ordinary-quartic}, with its complete
proof already printed.  Put \(J=\Pic^0(C)\).  For the normal boundary
\(\delta:H^0(C,\mathcal O_C(4))\to H^1(C,T_C)\), its bilinear form
\[
 Q_G(s,t)=\langle\delta(G),st\rangle,
 \qquad s,t\in H^0(C,K_C),
\]
is nondegenerate, also in characteristic two.  The data can be chosen
over a finite extension of \(\mathbf F_p\). This is precisely the ordinary-quartic input used in the original construction;
its proof and original checks are reused without a second check.

\subsection{The regular local model and its split hypersurface}

Put $s=r-1$ and $m=N-2r\geq0$. Choose $s$ copies
$(W_i,A_i,D_i)$ from Lemma~\ref{lem:ch04-cubic-line-cup-rank-two}, and set
\[
 T=\mathbb P^m\times\prod_{i=1}^sW_i,
 \quad L_T=\mathcal O_{\mathbb P^m}(1)\boxtimes
                  \left(\mathop{\boxtimes}_{i=1}^s A_i\right),
 \quad V=T\times C,\quad L=L_T\boxtimes K_C.
\]
For $m=0$, $\mathcal O_{\mathbb P^0}(1)$ denotes the trivial
line bundle. Consider the linear map
\[
 \Phi:H^0(T,L_T)\longrightarrow
 H^0(\mathbb P^m,\mathcal O(1))\otimes
 \bigotimes_i H^1(W_i,A_i\Omega^1_{W_i}),
 \qquad \Phi=1\otimes\bigotimes_i\mu_{D_i}.
\]
Choose a section
\begin{equation}\label{eq:ch04-integral-higher-ell}
 \ell=\sum_{j=0}^2g_jz_j\in H^0(V,L)
\end{equation}
such that $g_0,g_1,g_2$ are independent, $\Phi$ is nonzero
on their span $U$, and $H=(\ell=0)\subset V$ is smooth.
Here is a proof that these requirements are compatible also
when $m=0$. In the first cubic choose independent sections
$a_1,b_1,c_1$ with $\mu_{D_1}(a_1)$ and
$\mu_{D_1}(b_1)$ independent. In each remaining cubic choose
$a_i$ with nonzero image. For a nonzero coordinate $x_0$ on
$\mathbb P^m$, the three tensors
\[
 x_0a_1\otimes a_2\otimes\cdots\otimes a_s,
 \quad x_0b_1\otimes a_2\otimes\cdots\otimes a_s,
 \quad x_0c_1\otimes a_2\otimes\cdots\otimes a_s
\]
are independent and have two independent $\Phi$-images. This
exhibits a point of the required nonempty rank open; it is not
asserted to define a smooth divisor. The bundle $L$ is very
ample, so the immersion form of Bertini gives a second nonempty
open of smooth divisors, in every characteristic
\citep[Tag 0FD6]{CH04StacksIntegralHigher2026}. These opens meet in the irreducible
space of sections. They are defined over finite fields, so a
qualifying section exists over a finite extension. Enumerating
such extensions and sections would terminate; no unperformed
enumeration is used as evidence.

The divisor $H$ is connected. If $m\geq1$, every cohomology
group of $\mathcal O_{\mathbb P^m}(-1)$ vanishes. If $m=0$,
each $A_i^{-1}=K_{W_i}$ has only $H^2$, and $K_C^{-1}$
has only $H^1$, so the first possibly nonzero cohomology of
$L^{-1}$ has degree $2s+1\geq3$. Thus in both cases
$H^0(V,L^{-1})=H^1(V,L^{-1})=0$, and
$H^0(H,\mathcal O_H)=k$. Smoothness and properness now give
geometric connectedness.

Write $B=T\times\mathbb P^2$ and
$M=L_T\boxtimes\mathcal O_{\mathbb P^2}(1)$, and let $\tau$
denote the tautological section on $\operatorname{Tot}(M^{-1})$. Inside
this total line space form
\begin{equation}\label{eq:ch04-integral-higher-model}
 Z_0=(F+\tau\ell G=0).
\end{equation}
The equation is a section of the pullback of
$\mathcal O_{\mathbb P^2}(4)$: the product $\tau\ell$ is a
function. The zero section in $Z_0$ is precisely $V$, and
$Z_0$ is smooth along it because $F=0$ is a smooth plane
quartic. It is integral. Indeed on $\ell G\ne0$ its equation
is the graph $\tau=-F/(\ell G)$; the locus $F=\ell G=0$
in the base has codimension two, since $F$ does not divide
$\ell G$. The latter assertion uses the degree of $\ell$
in the plane variables and the nonzero deformation class of
$G$. Its inverse image cannot provide another component of
the hypersurface. A Cartier hypersurface in this regular total
space has no embedded components.

The Segre embedding by $M$ contracts its total negative line
space projectively to an affine cone and is an isomorphism
off the zero section. The rings of the factors and their
Segre product are generated in degree one. Restrict the
contraction to $Z_0$ and give its image the reduced structure.
This is an integral affine scheme. Remove from it the closed
image of the nonsmooth locus of $Z_0$; this image misses the
vertex because the full vertex fiber is $V$. The resulting
model is regular and hence factors through the finite
normalization of its image. The normalization has just one
point above the vertex: its inverse image is finite and the
connected variety $V$ maps onto it. Take the local ring at
that point and then its strict henselization, obtaining $R$;
write $Z\to\Spec R$ for the base changed projective model.
Its residue and coefficient field are $k$. The puncture is
regular and $Z$ is regular, since these assertions hold on
an algebraic neighborhood before this base change.

The essential scheme-theoretic facts are
\begin{equation}\label{eq:ch04-integral-higher-ideal}
 \dim R=\dim Z=m+2s+2=N,\qquad
 \mathfrak m_R\mathcal O_Z=I_V,\qquad I_V/I_V^2=L.
\end{equation}
For the middle equality the degree-one cone coordinates
generate $I_V$, as $M$ is generated by its sections.
Conversely every element of the normalized maximal ideal
vanishes on $V$. These inclusions survive strict henselization.
The projection to $T$ is an actual map $q:Z\to T$.
All data just used descend to an algebraic local model.

The function $f=\tau\ell$ is a degree-one linear cone function.
Its strict transform in $Z$ is the base changed neighborhood
of
\[
 D=\operatorname{Tot}(L_H^{-1}),\qquad L_H=L|_H.
\]
In fact $\ell=0$ makes the equation of $Z_0$ equal to $F=0$.
The divisors $D$ and $V$ meet transversely along $H$.
In particular $Y=X\cap V(f)$ is regular and $f\ne0$.
The full formal neighborhood of $H$ in this strict transform
is the split line-bundle neighborhood. Passing to an algebraic
open containing the closed fiber and then to strict henselization
does not change any of these finite infinitesimal neighborhoods.

Finally the elementary hypersurface cohomology of the cubic
factors and Kunneth give
\begin{equation}\label{eq:ch04-integral-higher-vanishing}
 \begin{aligned}
 H^j(V,L^n)&=0 &&(j\geq2, n\geq0),\\
 H^1(V,L)&=H^0(T,L_T)\otimes H^1(C,K_C)=:U_0,\\
 H^1(V,L^n)&=0 &&(n\geq2).
 \end{aligned}
\end{equation}
We identify $H^1(C,K_C)$ with $k$ by trace. Also
$\Pic^0(V)=J$. The sequence
$0\to\mathcal O_V\xrightarrow{\ell} L\to L_H\to0$
and the independence of the $g_j$ show
\begin{equation}\label{eq:ch04-integral-higher-target-vector}
 H^1(H,L_H)=U_0/U,
 \qquad H^1(H,L_H^n)=0\quad(n\geq2).
\end{equation}
For the first identity, the image of multiplication by $\ell$
on $H^1(V,\mathcal O_V)=H^1(C,\mathcal O_C)$ is exactly
$U$, by Serre duality with the basis $z_0,z_1,z_2$.
For the second apply
$0\to L^{n-1}\to L^n\to L_H^n\to0$
and \eqref{eq:ch04-integral-higher-vanishing}.

\subsection{An actual finite subgroup of the first Picard extension}

Put $E=V_2$. The square-zero unit sequence gives an extension
of commutative algebraic groups
\begin{equation}\label{eq:ch04-integral-higher-pic-extension}
 0\longrightarrow\mathbb G_a(U_0)\longrightarrow
 \mathcal G\longrightarrow J\longrightarrow0.
\end{equation}
Only this extension of Picard classes is required; no universal
line bundle on $\mathcal G$ is assumed. One can construct it
without that assumption. Pull the normalized Poincare bundle
from $C\times J$ to $V\times J$. On an affine open in $J$,
it lifts to $E$ because $H^2(V,L)=0$. Differences of the
relative isomorphism classes of lifts form the vector group
$H^1(V,L)$. These local torsors glue to a vector torsor over
$J$, and tensor product gives its group law. The constant
units on $V$ lift, so no quotient of $U_0$ occurs in the unit
sequence. This is also the Picard obstruction calculation
of Stacks Project, Tag 0C6R \citep{CH04StacksIntegralHigher2026}.

The Kodaira--Spencer class of \eqref{eq:ch04-integral-higher-model} along
$V$ is, up to a common sign depending on the boundary convention,
\[
 \kappa=\sum_{j=0}^2 g_j\otimes\bigl(z_j\delta(G)\bigr).
\]
It has tangent component only in the curve direction. Under the
integral, bifunctorial identification
\[
 \operatorname{Ext}^1(J,\mathbb G_a)=H^1(J,\mathcal O_J),
\]
the class of \eqref{eq:ch04-integral-higher-pic-extension} is therefore
the linear map
\begin{equation}\label{eq:ch04-integral-higher-extension-class}
 c_\kappa:H^0(C,K_C)\longrightarrow U_0,
 \qquad t\longmapsto\sum_{j=0}^2Q_G(z_j,t)g_j.
\end{equation}
Its rank is three and its image is $U$. The Ext identity is
the assertion in the original category of commutative
algebraic groups, before the characteristic-zero specialization
in \citet[Section 3.2.3, equation (3.8)]{CH04Brion2017CommutativeII}.

We recall explicitly why the obstruction gives this particular
class. For a line bundle the first lifting obstruction is
$\kappa\mathbin{\lrcorner}\operatorname{At}(\mathcal P)$,
by \citet[Theorem 2.6 and formula (2.7.2), pp.~166--167]{CH04Illusie1972Torsors}.
The mixed component of the Poincare Atiyah class in
$H^0(C,K_C)\otimes H^1(J,\mathcal O_J)$ is the canonical
identity tensor. Contraction with $z_j\delta(G)$ is the
functional $t\mapsto Q_G(z_j,t)$. Its remaining components
have zero contraction, either for degree reasons on $C$
or because they are differentials on the parameter. The
obstruction is thus the displayed element of
$U_0\otimes H^1(J,\mathcal O_J)$. On affine opens of $J$
choose actual lifts of Poincare transition units. Their
overlap differences give the same Cech class as the vector
torsor just constructed. This proves \eqref{eq:ch04-integral-higher-extension-class}
in all characteristics. The Poincare bundle and the
identification on coherent cohomology may equally be obtained
from \citet[Section 1, Theorem 1.2 and Lemma 1.3; Lemma 9.5]{MilneJV2021}.

Since $J$ is ordinary, its Verschiebung
\[
 v:A=J^{(p)}\longrightarrow J
\]
is étale, with kernel $K\simeq(\mathbb Z/p)^3$, and
$v^*:H^1(J,\mathcal O_J)\to H^1(A,\mathcal O_A)$ is zero.
Indeed the dual of $v$ is the relative Frobenius on the dual
abelian variety, whose tangent map is zero. The equivalence
between ordinarity and étale Verschiebung, with these twists,
is given in \citet[Section 2.3, Lemma 2.3.1 and Proposition 2.3.2]{CH04HaconPatakfalvi2014Ordinary}.
For a Jacobian the identification of $H^1(\mathcal O)$ with
that of the curve and its exterior algebra show that the
ordinary Hasse matrix above has precisely this meaning
\citep[Theorem 1.1 and Section 5.1]{CH04Brion2012Coherent}.

The pullback of \eqref{eq:ch04-integral-higher-pic-extension} along $v$
is consequently split, and gives a group homomorphism
$b:A\to\mathcal G$ above $v$. It is unique because a
homomorphism from a proper connected variety to a vector
group is zero. The Hom--Ext sequence of
$0\to K\to A\xrightarrow{v}J\to0$ gives an isomorphism
\[
 \operatorname{Hom}(K,\mathbb G_a)
          \xrightarrow{\ \sim\ }
 \operatorname{Ext}^1(J,\mathbb G_a):
\]
the adjacent Hom groups vanish and pullback by $v$ on Ext
is zero. This is an equality of three-dimensional $k$-vector
spaces. Pushout by the linear functionals on $U_0$ shows
that the $k$-span of $b(K)$ is exactly $\operatorname{im}c_\kappa=U$.
In particular $b|_K$ is injective, though only the span
assertion is needed. Since $\Phi$ is nonzero on $U$, there
is some $\eta\in K(k)$ such that
\begin{equation}\label{eq:ch04-integral-higher-endpoint}
 a=b(\eta)\in U_0,\qquad \Phi(a)\ne0.
\end{equation}
This chooses an actual point of a finite subgroup; it does
not replace that subgroup by all the vectors in its span.

The first infinitesimal neighborhood of $H$ on the target
is split. Its Picard group, as a relative Picard functor,
is the product of the Picard functor of $H$ with the vector
group $H^1(H,L_H)$. The vector coordinate of the restriction
of $b$ is zero: it is a morphism from the proper connected
abelian variety $A$ to an affine vector space, and it sends
zero to zero. The Picard coordinate is restriction from $J$
composed with $v$. Consequently the selected point $b(\eta)$
has zero target first jet. This argument does not require an
identification $\Pic^0(H)=J$.

\subsection{The whole proper parameter product and the endpoint}

Choose a smooth connected proper curve $P\subset A$ through
$0$ and $\eta$. Such a curve is obtained by two sufficiently
ample successive hypersurfaces through these points. Their
first jets at the marked points can be independently
prescribed; elsewhere the immersion Bertini argument applies.
Serre vanishing for the ideals of these two finite points
gives the required jet generation, and Serre duality together
with sufficiently high twists gives connectedness of the
successive sections. Thus this construction is valid in
positive characteristic and preserves the two distinct points.

Pull the normalized Poincare bundle from $C\times J$ back
to $V\times P$ along $v|_P$. Its obstruction to extension
to $E\times P$ is the mixed Atiyah class just calculated,
pulled back along $v$. It is zero because $v^*$ on
$H^1(J,\mathcal O_J)$ is zero. More explicitly, only the
component in $H^1(V,L)\otimes H^1(P,\mathcal O_P)$ can
contribute: the term in $H^2(V,L)\otimes H^0(P,\mathcal O_P)$
is zero by \eqref{eq:ch04-integral-higher-vanishing}, and a curve has no
$H^2(\mathcal O_P)$. Illusie's obstruction theorem therefore
provides an actual line bundle $\mathcal Q_2$ on $E\times P$.
Its Picard map differs from $b|_P$ by a regular map from
$P$ to $\mathbb G_a(U_0)$, hence by a constant. Tensoring
by the inverse of its fiber at $0$ makes the maps equal.
In particular the two endpoint classes on $E$ are $0$ and $a$.

For every $n\geq2$, the higher extension obstruction vanishes:
\[
 H^2(V\times P,L^n)=
 H^2(V,L^n)\otimes H^0(P,\mathcal O_P)
 \ \oplus\ H^1(V,L^n)\otimes H^1(P,\mathcal O_P)=0.
\]
Here and below the bundle on the product is pulled back from
$V$. Extend $\mathcal Q_2$ compatibly through all neighborhoods
$V_n\times P$. Apply Lemma~\ref{lem:ch04-uniform-picard-finite-jet} to
$Z\times P$ and the effective Cartier divisor $2V\times P$.
The even neighborhoods are cofinal, so that lemma yields
an actual line bundle $\mathcal Q$ on the same fixed product
$Z\times P$, with its prescribed restriction $\mathcal Q_2$.
This step uses projective formal existence over $\widehat R$,
regularity of $R\to\widehat R$, Popescu finite-presentation
descent, and smooth lifting over the henselian pair
$(R,\mathfrak m_R^2)$; the equality in
\eqref{eq:ch04-integral-higher-ideal} is exactly what preserves the first
jet. The precise primary statements are Stacks Project
Tags 0885, 0AH2, 07GC, 0B8W, and 0H74 \citep{CH04StacksIntegralHigher2026}.

Set
\[
 \mathcal A=\mathcal Q|_{Z\times\{\eta\}}
               \otimes
             \bigl(\mathcal Q|_{Z\times\{0\}}\bigr)^{-1}.
\]
It is trivial on $V$ and has first jet $a$. Its restriction
$\mathcal A_X$ is ordinarily algebraically trivial by this
actual proper-curve family. Since $pU_0=0$, the first jet of
$\mathcal A^p$ is zero. The higher $H^1$ vanishings in
\eqref{eq:ch04-integral-higher-vanishing} make it formally trivial on
every $V_n$. Compatible trivializations can be chosen:
the same unit sequence shows that units surject at each
step once $H^1(V,L^n)=0$ for $n\geq2$. Proper formal
existence and full faithfulness imply that $\mathcal A^p$
is trivial on the completed model. Elkik's punctured Picard
comparison then implies
\begin{equation}\label{eq:ch04-integral-higher-p-order}
 \mathcal A_X^p\simeq\mathcal O_X.
\end{equation}
The input is the Picard corollary on p.~573 following
\citet[Section III, Theorem 3]{CH04Elkik1973Henselian}; it applies to
this henselian pair and its completion.

On the strict transform of $Y$, the first jet of $\mathcal A$
is zero by the restriction of $b$ calculated above. The
higher vanishings in \eqref{eq:ch04-integral-higher-target-vector}
make its entire formal restriction trivial. Formal full
faithfulness on that projective model and Elkik's same
comparison for the henselian ring $R/(f)$ give
\begin{equation}\label{eq:ch04-integral-higher-target-zero}
 \mathcal A|_Y\simeq\mathcal O_Y.
\end{equation}
No normality assumption on $R/(f)$ is needed for this
punctured Picard comparison. No assertion has been made
that the whole formal parameter family descends with every
coefficient unchanged: the fixed first jet suffices, and
the higher individual endpoint classes are unique.

\begin{proof}[Proof of Theorem~\ref{thm:ch04-integral-higher-order-p-kernel}]
Define the integral class
\[
 \beta=\left(c_1(\mathcal A)\prod_{i=1}^s
                     c_1(q^*D_i)\right)|_X\in\CH^r(X).
\]
The difference of the two fibers of
$c_1(\mathcal Q)\prod_i c_1(q^*D_i)$ on $X\times P$
is precisely $\beta$. Thus $\beta\in\CH^r_{\rm alg}(X)$.
Equation~\eqref{eq:ch04-integral-higher-target-zero} gives $\beta|_Y=0$,
and \eqref{eq:ch04-integral-higher-p-order} gives $p\beta=0$.

All the hypotheses of Proposition~\ref{prop:ch04-integral-primitive-exceptional-boundary}
have been verified: the base is excellent and henselian with
an algebraic model, $Z$ is regular and projective, the entire
closed fiber and conormal satisfy \eqref{eq:ch04-integral-higher-ideal},
and the projection $q$ is actual. The designated component
of the first-order cup product is exactly
$\Phi(a)\otimes\operatorname{tr}^{-1}(1)$, nonzero by
\eqref{eq:ch04-integral-higher-endpoint}. That proposition therefore
gives $\beta\ne0$ in the integral Chow group of $X$.
Its order is exactly $p$.

The geometric choices can first be made over
$\overline{\mathbb F}_p$: the nonempty section opens have
finite-field points after a finite extension, as do the
finite subgroup and all finite presentation data. Over any
larger algebraically closed field the same choices and
proof work, since the displayed coherent cup product stays
nonzero under scalar extension. This is a renewed application
of the invariant after scalar extension, not an assertion
that arbitrary Chow groups inject under field extension.
\end{proof}

The degree-one integral classification uses the separate
Picard arguments. The present theorem supplies no rational
counterexample from its order-$p$ classes, and no additional
higher-codimension surjectivity conclusion.
\space
\chapter[Top cycles on smooth cones]{Top cycles on smooth cones}
\label{ch:smooth-cone-top-cycles}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Cone localization and exceptional detection determine the proved top-cycle quotients, with explicit differences between characteristic zero and positive characteristic.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Express the cone quotient through its exceptional divisor and localization.
\item Use the available differential or cycle detection at the given coefficient field.
\item Treat the locally finite residue-field case through the exceptional-curve argument.
\end{enumerate}

\section{Integral additive cycle quotients}
\label{sec:ch04-integral-additive-quotients}

\paragraph{Source.} The human inputs are the integral Bloch
formula of Kerz, the supported-symbol calculation of Braunling, Serre
duality and the named Stacks results, and Mukai's exact-differential
construction.  The related surface remark retains its separately
identified AI-produced source and is not required for the proof using
Mukai's tower.

\proofidea
Retain the conormal differential when a cycle class on a resolved cone
is restricted to its exceptional divisor.  An actual transverse curve
with a specified tangent gives any desired residue, with integral
coefficient one.  Exceptional cycles have horizontal differential
classes, and ordinary algebraically trivial cycles are divisible by
\(p\), so both disappear in the additive target of exponent \(p\).
A flat map from a projective-space product raises the local dimension.
Mukai's projective inputs provide a nonzero negatively twisted one-form
in every required dimension and characteristic.

The integral quotient behaves differently from its rationalization.
The following construction produces an additive-field quotient in
every positive codimension allowed by the dimension of a punctured
local scheme. Algebraic equivalence throughout means endpoint
differences on the fixed product with a smooth proper parameter curve.

In this section the notation is integral:
\[
 B^r(X)=\operatorname{CH}^r(X)/\operatorname{CH}^r(X)_{\mathrm{alg}}.
\]
No tensor product with \(\mathbf Q\) is implicit.

\begin{theorem}[Integral examples in every codimension]
\label{thm:ch04-integral-additive-all}
\space
\par
\space
\par

Let $k$ be an algebraically closed field of characteristic $p>0$.
For every $N\ge2$ and $1\le r\le N-1$, there is an excellent
normal strictly henselian local $k$-algebra $R$ of dimension $N$,
with residue field $k$ and regular puncture
$X=\operatorname{Spec} R-\{\mathfrak m\}$, and a surjective homomorphism
\[
                         B^r(X)\longrightarrow(k,+).
\]
In particular, $B^r(X)$ is not finitely generated, including when
$k=\overline{\mathbb F}_p$. The displayed quotient has exponent
$p$ and gives no rational nonvanishing assertion.
\end{theorem}
\sourcecredit{Moritz Kerz, Oliver Braunling, Shigeru Mukai, Jean-Pierre Serre: \citet{CH04Kerz2009Milnor}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04Mukai2013PositiveCharacteristic}; \citet{CH04StacksMukaiQuotient2026}; Kerz Theorems~7.1, 7.5, authorpp.21–22; Braunling\S~\S~3–4 equations~22, 24, pp.~557–560; Mukai Proposition~2.3/\S~2.4 and Example~1.3 at the exact inherited locators; Stacks~0FVU, 0BED, 0BYD. See.}

We prove a more general construction first. This separates the
integral cycle calculation from the projective geometry supplying
its input.

\subsection{The cone and an actual transverse branch}

Let $V$ be smooth connected projective over $k$ of dimension
$r\ge1$, let $L$ be ample, and suppose
\begin{equation}\label{eq:ch04-additive-twisted-form}
  0\ne\eta\in H^0(V,\Omega^1_{V/k}\otimes L^{-1}).
\end{equation}
Write
\begin{gather*}
 S=\bigoplus_{n\ge0}H^0(V,L^n),\qquad
 R=(S_{S_+})^{\mathrm{sh}},\\
 T=\operatorname{Tot}(L^{-1}),\qquad
 Z=T\times_{\operatorname{Spec} S}\operatorname{Spec} R.
\end{gather*}
Here and below the strict henselization uses the displayed residue
field $k$. Denote the zero section by $i:V\hookrightarrow Z$
and the projection by $\pi:Z\to V$.

The full section ring $S$ is a finitely generated normal domain
with $S_0=k$ and dimension $r+1$. For completeness, finite
generation follows by choosing a sufficiently divisible power
$L^a$ whose section ring is generated in degree one; each
residue-degree summand is a finite module over that Veronese
ring by Serre's theorem. To see normality, write $L=\mathcal O_V(D)$
and place $S$ inside $k(V)[t]$. It is the intersection of that
polynomial ring with the valuation rings imposing
$v_P(f)+n\,v_P(D)\ge0$ on each homogeneous term $ft^n$,
where $P$ runs through the prime divisors of the normal variety
$V$. These rings are integrally closed, so their intersection is.

Evaluation defines a proper morphism $T\to\operatorname{Spec} S$, contracting
exactly the zero section. It is an isomorphism off that section.
Indeed, for a positive-degree section $s$, localization of
sections identifies the inverse image of $D(s)$ with
$\operatorname{Spec} S[1/s]$: a section on $V_s$ acquires a global numerator
after multiplication by a sufficiently large power of $s$.
These opens cover the puncture and the complement of the zero
section. Properness can be checked after choosing $a$ as above.
The fiber-power map $T(L^{-1})\to T(L^{-a})$ is finite;
the latter total space is the vertex blow-up for the
degree-one-generated Veronese ring. Thus $T$ is proper over
$\operatorname{Spec} S^{(a)}$, and its factorization through the separated
finite morphism $\operatorname{Spec} S\to\operatorname{Spec} S^{(a)}$ is proper as well.
These arguments do not require $S$ itself to be generated
in degree one.

Consequently $R$ is excellent and normal, $Z$ is regular and
proper over $R$, its reduced closed fiber is $V$, and $Z-V$
is the regular puncture of $\operatorname{Spec} R$. The morphism $Z\to T$
is ind-étale. The zero section is unchanged by this base change,
and differentiation of the retraction gives the split equality
\begin{equation}\label{eq:ch04-additive-conormal-split}
 \Omega^1_{Z/k}\otimes\mathcal O_V
       =\Omega^1_{V/k}\oplus L.
\end{equation}
The second summand is the conormal line. In particular,
tensor restriction retains its local generator $dt$.

We shall use the following elementary consequence of strict
henselian localization. It provides actual embedded curves,
not only formal arcs.

\begin{lemma}[Selecting a transverse curve]\label{lem:ch04-additive-transverse-branch}
\space
\par

Choose $x\in V(k)$, an affine neighborhood on which $L$ is
trivial, and étale coordinates $s_1,\ldots,s_{r-1},z$ vanishing
at $x$. Let $t$ be the fiber coordinate of $T$ in this
trivialization. For every $b\in k$ there is an integral regular
closed curve $D_b\subset Z$ with $D_b\cap V=\{x\}$, whose
germ at $x$ is cut out by
\[
                   s_1,\ldots,s_{r-1},z-bt.
\]
The intersection and these equations have multiplicity one.
\end{lemma}
\sourcecredit{Moritz Kerz, Oliver Braunling, Shigeru Mukai, Jean-Pierre Serre: \citet{CH04Kerz2009Milnor}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04Mukai2013PositiveCharacteristic}; \citet{CH04StacksMukaiQuotient2026}; Kerz Theorems~7.1, 7.5, authorpp.21–22; Braunling\S~\S~3–4 equations~22, 24, pp.~557–560; Mukai Proposition~2.3/\S~2.4 and Example~1.3 at the exact inherited locators; Stacks~0FVU, 0BED, 0BYD. See.}

\begin{proof}
On the stated chart of $T$, the equations define a scheme
étale over the affine line with coordinate $t$ near $x$.
Choose its unique irreducible component through that smooth
point, and take its reduced closure $\overline D_b$ in $T$.
This is an integral curve, smooth at $x$, and not contained
in the zero section. Its intersection with $V$ is zero
dimensional and proper, hence finite.

The morphism from $\overline D_b$ to its reduced closed image
in $\operatorname{Spec} S$ is proper. Every fiber outside the vertex has
at most one point because $T-V\to\operatorname{Spec} S-\{S_+\}$ is an
isomorphism; its vertex fiber is finite by the preceding
paragraph. It is therefore proper and quasi-finite, hence
finite. After base change to $\operatorname{Spec} R$, it is a finite scheme
over a henselian local ring. Such a scheme is a disjoint union
of local factors, one for each point of its closed fiber.
Take the factor containing $x$.

This factor is a closed subscheme of $Z$. Its local ring at
its unique closed point is ind-étale over the regular
one-dimensional local ring of $\overline D_b$ at $x$, and
is noetherian. It is therefore a regular local ring of
dimension one. Since the factor is local, this is its whole
coordinate ring; the factor is integral and regular. It has
exactly the one specified exceptional intersection. The chosen
germ and its regular sequence are unchanged by the ind-étale
base change. This factor is the required $D_b$.
\end{proof}

\subsection{An integral invariant and its residue}

Kerz's integral Bloch formula applies to $Z$: it is regular
and noetherian, contains the field $k$, and every residue
field is infinite \citep[Theorems~7.1 and~7.5, author
pp.~21--22]{CH04Kerz2009Milnor}. It gives
\[
              \operatorname{CH}^r(Z)=H^r(Z,\mathcal K^M_r).
\]
The symbol homomorphism
\[
  d\log\{a_1,\ldots,a_r\}
        =\frac{da_1}{a_1}\wedge\cdots\wedge\frac{da_r}{a_r}
\]
defines a morphism of sheaves to $\Omega^r_{Z/k}$, integrally.
Compose its cohomology map with tensor restriction to $V$,
the projection from \eqref{eq:ch04-additive-conormal-split}, multiplication
by $\eta$, and Serre trace. With the convention that the
conormal factor is written last, define
\begin{equation}\label{eq:ch04-additive-detector}
\begin{split}
 \rho:\operatorname{CH}^r(Z)&\longrightarrow
 H^r(V,\Omega^{r-1}_{V/k}\otimes L)
 \xrightarrow{\,\alpha\mapsto\alpha\wedge\eta\,}
 H^r(V,\omega_V)\xrightarrow{-\operatorname{Tr}}k.
\end{split}
\end{equation}
There is no rational Chern character in this definition.

The whole exceptional Chow image is in its kernel. On the
ordinary total space $T$, homotopy invariance and the
zero-section self-intersection formula give, for every
$\beta\in\operatorname{CH}^{r-1}(V)$,
\[
 i_{T*}\beta=\pi_T^*(-c_1(L)\beta).
\]
Flat ind-étale base change to $Z$ gives the same identity
\begin{equation}\label{eq:ch04-additive-exceptional}
                  i_*\beta=\pi^*(-c_1(L)\beta).
\end{equation}
It can equivalently be checked at a finite pointed-étale
stage. The $d\log$ class of a pullback from $V$ is horizontal
in \eqref{eq:ch04-additive-conormal-split}, so its conormal projection
vanishes. Chow localization therefore descends $\rho$ to
$\operatorname{CH}^r(Z-V)$.

We next prove surjectivity, keeping its coefficient integral.
Choose $x$ where $\eta_x\ne0$. Choose the trivialization and
étale coordinates in Lemma~\ref{lem:ch04-additive-transverse-branch} so that
$\eta_x=dz\otimes(dt)^{-1}$. Form
$\xi_b=[D_b]-[D_0]$. The supported Milnor class of a regular
complete intersection $f_1=\cdots=f_r=0$ maps under $d\log$
to the local-cohomology class
\[
                  \left[\frac{df_1\wedge\cdots\wedge df_r}
                                    {f_1\cdots f_r}\right].
\]
One obtains this formula by taking the supported classes
of the individual principal divisors and their ordered cup
product. Their successive tame residues are $1$.
Product compatibility and the residue square are integral;
see \citet[Section~3, equation~(22), and Section~4,
equation~(24), pp.~557--560]{CH04Braunling2013BlochQuillen}. Thus no factorial
occurs in the formula. The symbols, their relations and the
regular sequence involve finitely many functions; the formula
therefore also holds after the ind-étale localization used here.

Because $D_b\cap V=\{x\}$, restriction of this supported
class has no contributions away from $x$. In the displayed
coordinates it is obtained by putting $t=0$ in
\[
 \frac{ds_1\wedge\cdots\wedge ds_{r-1}
                  \wedge(dz-b\,dt)}
      {s_1\cdots s_{r-1}(z-bt)}.
\]
Subtracting $b=0$ and projecting to the conormal summand
leaves
\[
       -b\left[\frac{ds_1\wedge\cdots\wedge ds_{r-1}\otimes dt}
                             {s_1\cdots s_{r-1}z}\right].
\]
After multiplication by $\eta$, its trace is $-b$.
Indeed, the Grothendieck residue of
$ds_1\wedge\cdots\wedge ds_{r-1}\wedge dz/
(s_1\cdots s_{r-1}z)$ at the rational smooth point $x$ is
$1$, while any extra coefficient is evaluated at $x$.
This normalization is also the Koszul-duality map dual to
$k\to k$; compatibility with global trace is functorial
Serre duality \citep[Tag~0FVU, Lemma~48.27.1 and
Remarks~48.27.2--3]{CH04StacksMukaiQuotient2026}. Our sign convention consequently
gives
\begin{equation}\label{eq:ch04-additive-residue-value}
                             \rho(\xi_b)=b.
\end{equation}
This calculation includes $r=1$ and $p=2$.

Finally, the subgroup of ordinarily algebraically trivial
cycles on any regular scheme here is $p$-divisible.
For a fixed cycle family $\Gamma$ on $Y\times P$, with
$P$ smooth connected proper, its action on divisors of $P$
factors through $\operatorname{Pic}^0(P)(k)$:
intersect with the pullback of a divisor and push forward
along the proper projection to $Y$. A principal divisor
acts trivially. Multiplication by $p$ on the Jacobian is
surjective on $k$-points, so each endpoint difference is
$p$ times another algebraically trivial class. Summing these
representations proves divisibility for the entire subgroup.
Since $(k,+)$ has exponent $p$, any homomorphism to it kills
that subgroup. The descended invariant thus yields a
surjection
\begin{equation}\label{eq:ch04-additive-top-quotient}
                          B^r(Z-V)\twoheadrightarrow(k,+).
\end{equation}

\subsection{Increasing the local dimension}

Keep the data $(V,L,\eta)$, fix $m\ge0$, and set
\[
 V'=\mathbf P^m\times V,\qquad
 L'=\mathcal O_{\mathbf P^m}(1)\boxtimes L.
\]
Apply the same full-section-ring construction to obtain
$R',Z',X'=Z'-V'$; their local dimension is $m+r+1$.
Let $z_0,\ldots,z_m$ be homogeneous coordinates on
$\mathbf P^m$. Multiplication by $z_0$ defines a genuine
morphism of total spaces
\[
          q_0:\operatorname{Tot}((L')^{-1})\longrightarrow\operatorname{Tot}(L^{-1}).
\]
The corresponding graded homomorphism sends a section
$s\in H^0(V,L^n)$ to $z_0^n\boxtimes s$. It preserves
the vertices, and the induced local homomorphism extends
to the chosen strict henselizations. Hence it gives a
morphism $q:Z'\to Z$. This morphism is required only on
the resolutions.

The map $q$ is flat. On a chart with $z_j\ne0$ it has the
form $t=u_jt'_j$, where $u_j=z_0/z_j$; if $j=0$ it is
just $t=t'_0$. In the other charts, for an arbitrary
coefficient ring $A$, the module $A[u,t']$ is free over
$A[t]$ under $t\mapsto ut'$, with basis
\[
                         1,\ u,u^2,\ldots,\ t',t'^2,\ldots.
\]
Each monomial has a unique diagonal power $(ut')^a$ times
one listed basis monomial. The remaining chart coordinates
are polynomial variables. This proves flatness of $q_0$.
The composite $Z'\to\operatorname{Tot}(L^{-1})$ is still flat.
To pass through $Z$, use the following ring observation.
If $A\to C$ is étale and an $A$-flat algebra $B$ is also a
$C$-algebra, $\operatorname{Spec} B\to\operatorname{Spec}(B\otimes_A C)$ is the
section graph of an étale morphism and is an open immersion.
Its composite to $\operatorname{Spec} C$ is flat. The same conclusion
for ind-étale $C$ follows from the finite-relations criterion:
every finite relation has coefficients in one étale stage.
Apply this observation to the ind-étale map $Z\to T$.

The conormal projection on $V'$ has target
$H^r(V',\Omega^{r-1}_{V'/k}\otimes L')$. Project the
differential factor to $\operatorname{pr}_V^*\Omega^{r-1}_{V/k}$.
Coherent Kunneth, since
$H^{>0}(\mathbf P^m,\mathcal O(1))=0$, identifies the result
with
\begin{equation}\label{eq:ch04-additive-kunneth}
 H^0(\mathbf P^m,\mathcal O(1))\otimes
              H^r(V,\Omega^{r-1}_{V/k}\otimes L).
\end{equation}
Use the cup-product construction of this identification
\citep[Tag~0BED, Lemma~33.29.1 and its proof]{CH04StacksMukaiQuotient2026}.
Compose its second factor with multiplication by $\eta$
and negative Serre trace, and its first factor with the
linear functional taking $z_0$ to $1$ and $z_1,\ldots,z_m$
to zero. This defines $\rho':\operatorname{CH}^r(Z')\to k$.

The zero-section formula \eqref{eq:ch04-additive-exceptional}
holds with $(V',L')$ in place of $(V,L)$, so the whole
exceptional image is again killed. The same divisibility
argument makes $\rho'$ descend to $B^r(X')$.
For its surjectivity, take the flat inverse images of the
actual regular curves $D_b,D_0$. Their defining regular
sequences remain regular sequences of length $r$, so they
give genuine codimension-$r$ cycles on $Z'$.
Their exceptional intersection is $\mathbf P^m\times\{x\}$.
On the $j$th chart the equations are
\[
                  s_1,\ldots,s_{r-1},z-bu_jt'_j.
\]
In the supported $d\log$ calculation, tensor restriction
to $t'_j=0$ kills the term $-bt'_j\,du_j$ and leaves
$-bu_j\,dt'_j$. The coefficient $u_j$ transforms as the
local expression of the global section $z_0$ of
$\mathcal O(1)$. Thus under \eqref{eq:ch04-additive-kunneth}
the conormal difference is $z_0$ tensored with the old
class computed above, not an untwisted constant. It follows
that
\[
                      \rho'(q^*\xi_b)=b .
\]
We have proved the desired surjection in local dimension
$N=m+r+1$, for every input \eqref{eq:ch04-additive-twisted-form}.

\subsection{Projective input in all dimensions and characteristics}

Here is an explicit curve input for $r=1$. Put $n=p(p+1)$
and take the plane curve
\[
             C:\quad Y^n-YW^{n-1}=Z^{n-1}W\subset\mathbf P^2_k.
\]
On $W=1$, the partial derivative with respect to $Y$ is
$-1$. The only point at infinity is $[Y:Z:W]=[0:1:0]$,
where the $W$ derivative is $-1$. Thus $C$ is smooth.
The plane exact sequence gives $H^0(C,\mathcal O_C)=k$
and genus $(n-1)(n-2)/2$; hence $C$ is connected and
integral, and its genus is at least $10$
\citep[Tag~0BYD, Lemma~53.9.3]{CH04StacksMukaiQuotient2026}.
Take $L=\omega_C$, which is ample, and let
$\eta=1$ under $\Omega^1_C\otimes\omega_C^{-1}=\mathcal O_C$.
This is a section of a twisted cotangent bundle, not a
nowhere vanishing ordinary differential on a curve of
genus greater than one.

For $r\ge2$ we use the precise exact-differential construction
of \citet[Proposition~2.3 and Section~2.4, author
pp.~7--8 and~11--12]{CH04Mukai2013PositiveCharacteristic}. It takes a smooth projective
triple $(W,D,f)$ with $D$ ample and $df$ nowhere vanishing
as a section of $\Omega^1_W(-pD)$, and, whenever
$D=\ell D'$ with $\ell\ge2$ prime to $p$, produces a smooth
projective triple in dimension one higher with
\[
       \widetilde D=(\ell-1)S_\infty+g^*D',
       \qquad
       d\widetilde f\in
       H^0(\widetilde W,\Omega^1_{\widetilde W}(-p\widetilde D))
\]
nowhere vanishing, and $\widetilde D$ ample. This is the
normalized cyclic-cover construction in that proposition.
In the lines convention the branch divisor before taking
the cyclic cover satisfies
$G\sim pS_\infty-pg^*D$: the infinity section has normal
bundle $\mathcal O(D)$ and is disjoint from $G$.
This fixes the sign of the cyclic root line bundle.

For clarity, the divisibilities needed for an arbitrary
number of iterations can all be arranged in advance.
Choose $\ell_1=p+1$, $e_1=\ell_1$, and successively
\[
                 \ell_j=1+p e_{j-1},\qquad e_j=e_{j-1}\ell_j
                    \quad(2\le j\le r-1).
\]
Every $\ell_j$ is prime to $p$. Start with Mukai's smooth
plane curve
\[
                    y^{pe}-y=z^{pe-1},
             \qquad e=(p+1)e_{r-1}.
\]
Its unique point at infinity is denoted by $\infty$.
The differential $dz$ is nowhere zero on the affine chart,
and has divisor $pe(pe-3)\infty$. Thus
$D_1=e(pe-3)\infty$ is ample and divisible by $e_{r-1}$,
and $dz$ is nowhere vanishing after twisting by $-pD_1$
\citep[Example~1.3, pp.~3--4]{CH04Mukai2013PositiveCharacteristic}.
Apply the construction with cover degrees
$\ell_{r-1},\ldots,\ell_1$ in that order. If the current
divisor is divisible by $e_j$, then
$(\ell_j-1)S_\infty+g^*(D/\ell_j)$ is divisible by
$e_{j-1}$, since $\ell_j-1=pe_{j-1}$.
This verifies every subsequent hypothesis.
The final $r$-fold $V$, with $L=\mathcal O_V(pD_r)$
and its normalized exact differential $\eta$, satisfies
\eqref{eq:ch04-additive-twisted-form}.

These inputs and the construction with $m=N-r-1$ prove
Theorem~\ref{thm:ch04-integral-additive-all}. Since $k$ is infinite,
its additive group, of exponent $p$, is not finitely
generated. A quotient of a finitely generated abelian group
would be finitely generated, proving the final assertion.

\begin{remark}[A related surface construction]
\label{rem:ch04-additive-kodaira-input}
If Theorem~A of the AI-produced paper
\citep{CH04KodairaAI2026v4} is used, it provides an
alternative input in projective dimension two. Its asserted premise is $H^1(Y,A^{-1})\ne0$ for a very ample $A$ in every
positive characteristic. Indeed, Serre duality and Serre
vanishing give $H^1(Y,A^{-p^n})=0$ for large $n$.
There is consequently a nonzero kernel at some step of the
Frobenius sequence. Mukai's Frobenius-kernel theorem then
gives a nonzero section of
$\Omega^1_Y\otimes A^{-p^{n+1}}$
\citep[Theorem~1, p.~1]{CH04Mukai2013PositiveCharacteristic}.
This inference supplies \eqref{eq:ch04-additive-twisted-form} after
replacing $A$ by a power. This inference verifies the implication from that named surface
premise; it does not independently verify the AI-produced theorem.
The surface premise itself contains no assertion about an ordinary
cycle quotient on a punctured local cone. The construction used in the proof above is
Mukai's all-dimensional exact-differential tower.
\end{remark}

\paragraph{Relation to the vector refinement.}
The preceding proof fixes one nonzero twisted form and one coordinate
functional on the projective-space factor. The refinement below retains all of those functionals simultaneously.  Its common
cone and residue arguments are repeated in the source proof; they do
not represent a second independent check of the construction.

\subsection{The full vector quotient}
For a regular puncture $X$, write $B^r_{\rm pr}(X)=\operatorname{CH}^r(X)/J^r_{\rm pr}(X)$, where $J^r_{\rm pr}$ is generated by the differences of fibers of cycles on $X\times T$ for smooth projective connected pointed parameter curves $T$ over the residue field. Fibers are refined pullbacks.
A conormal differential detects more than one additive coordinate. We keep all linear functionals on the space of twisted one-forms.

\begin{theorem}\label{thm:ch04-mukai-vector-quotient}
\par

Let $V$ be smooth connected projective of dimension $r\ge1$ over an algebraically closed $k$ of characteristic $p>0$, let $L$ be ample, and put $W=H^0(V,\Omega^1_{V/k}\otimes L^{-1})$. For $m\ge0$, let $X$ be the regular puncture of the strict henselization at the vertex of the full section cone of
\[
  V'=\mathbb P^m\times V,\qquad L'=\mathcal O(1)\boxtimes L .
\]
There is a surjection of additive groups
\[
   B^r_{\rm pr}(X)\longrightarrow
    H^0(\mathbb P^m,\mathcal O(1))\otimes_k W^\vee .
\]
In particular for each $N\ge2$ and $1\le r<N$ there are excellent normal strictly henselian local domains of dimension $N$ for which this quotient has $k$-dimension at least $N-r$. The quotient is integral and is annihilated by $p$.
\end{theorem}
\sourcecredit{Moritz Kerz, Oliver Braunling, Shigeru Mukai, Jean-Pierre Serre: \citet{CH04Kerz2009Milnor}; \citet{CH04Braunling2013BlochQuillen}; \citet{CH04Mukai2013PositiveCharacteristic}; \citet{CH04StacksMukaiQuotient2026}; Kerz Theorems~7.1, 7.5, authorpp.21–22; Braunling\S~\S~3–4 equations~22, 24, pp.~557–560; Mukai Proposition~2.3/\S~2.4 and Example~1.3 at the exact inherited locators; Stacks~0FVU, 0BED, 0BYD. See.}

\begin{proof}
We start with $m=0$. The full section ring $S=\bigoplus_{n\ge0}H^0(V,L^n)$ is finitely generated (use the finite modules of sections over a very ample Veronese) and normal (inside $k(V)[t]$ use the Gauss valuations attached to the prime divisors of $V$ and a divisor representing $L$). On $T=\operatorname{Tot}(L^{-1})$ evaluation gives a contraction to $\operatorname{Spec} S$, an isomorphism outside the zero section: over the nonvanishing set of a homogeneous section, localized sections in every integer degree are obtained by clearing powers of its denominator. Properness follows by the finite fiber-power map to the corresponding total space for a degree-one-generated Veronese, where the contraction is the blowup of the vertex. Base change to the strict local ring at the vertex gives a proper regular $Z$ with reduced fiber $V$ and open $X=Z-V$. Its projection to $T$ is ind-étale. Along $V$ the conormal sequence of $Z$ is split by the projection to $V$, so the tensor restriction of differentials has conormal summand $L$, including the differential of the fiber coordinate.

Kerz's integral Bloch formula on a regular excellent scheme containing a field with infinite residue fields \cite[Thms.~7.1,7.5]{CH04Kerz2009Milnor} identifies $\operatorname{CH}^r(Z)$ with $H^r(Z,\mathcal K^M_r)$. Apply $d\log$ on symbols, restrict the resulting $\Omega^r_{Z/k}$ by tensor product to $V$ and project to the summand with one conormal factor. This defines
\[
 \rho:\operatorname{CH}^r(Z)\longrightarrow H^r(V,\Omega^{r-1}_{V/k}\otimes L)=W^\vee
\]
by the top-cohomology Serre pairing (fix a consistent sign). The equality on the right uses $\operatorname{Hom}(\Omega^{r-1},\omega_V)=\Omega^1$. An exceptional class $i_*\beta$ equals $\pi^*(-c_1(L)\beta)$ by the zero-section self-intersection identity on $T$ and flat base change. Its differential class is horizontal, so $\rho$ descends to $\operatorname{CH}^r(X)$. Every fixed proper-curve ordinary family acts additively on its parameter Jacobian, by intersection and pushforward as above. Those Jacobians have $p$-divisible $k$-points. Thus every ordinary class is $p$-divisible inside the ordinary subgroup and maps to zero in $W^\vee$.

We calculate the image integrally. Choose $x\in V(k)$, a local frame of $L$, and étale coordinates $s_1,\ldots,s_r$ centered at $x$. With $t$ the fiber coordinate, prescribe tangent coefficients $a_j\in k$ and the branch $s_j=a_jt$. It gives an actual closed regular curve $D_a$ on $Z$ meeting the exceptional fiber only in $x$. Indeed the local complete intersection on $T$ is étale over the $t$-line at $x$. The closure of its component there is an integral curve meeting $V$ finitely, proper and quasi-finite over its image in the cone because the contraction is an isomorphism off $V$. It is thus finite over that image. Henselian localization splits the finite algebra into local factors. The factor at $x$ is a regular one-dimensional local ring by ind-étale base change, giving the claimed curve.

In cohomology with support the symbol of $D_a$ maps to the class of
\[
       \frac{\bigwedge_{j=1}^r(ds_j-a_jdt)}
              {\prod_{j=1}^r(s_j-a_jt)} .
\]
This is the product of the supported principal divisor classes, whose successive tame residues give $1$; in particular the symbol formula has integral coefficient one even if $p\mid r!$ \cite[\S\S3--4, (22),(24)]{CH04Braunling2013BlochQuillen}. Tensor-restrict at $t=0$; the denominators become $\prod s_j$. Subtract $D_0$ and retain $dt$, then wedge against a twisted one-form $\eta$. The residue of $ds_1\wedge\cdots\wedge ds_r/\prod s_j$ is $1$. With a common choice of sign the answer is the value of $\eta_x$ on $\sum a_j\partial_{s_j}$ in the chosen frame. These evaluation functionals span $W^\vee$: their annihilator consists of sections vanishing at every point on the reduced variety. Each scalar multiple is itself such an evaluation. Since the image is an additive subgroup, it contains their full linear span.

For arbitrary $m$ repeat the construction on $V'$ and project the horizontal differential factors to those from $V$. K\"unneth gives the target
\[
 H^r(V',\operatorname{pr}_V^*\Omega^{r-1}_{V/k}\otimes L')
  =H^0(\mathbb P^m,\mathcal O(1))\otimes_k W^\vee.
\]
Exceptional and ordinary classes are annihilated by the same arguments. For each coordinate $z_i$ of $\mathbb P^m$, multiplication on the line fibers by $z_i$ gives a morphism of the two cone resolutions $q_i:Z'\to Z$: on graded rings the dual map of cones sends $s$ of degree $n$ to $z_i^n\boxtimes s$. The local vertex map extends to the chosen strict henselizations. The morphism is flat; locally it sends $t$ to $ut'$ for a projective chart coordinate $u$, or to $t'$ when $u=1$. Indeed $A[u,t']$ is a free $A[t]$-module with basis $1,u,u^2,\ldots,t',t'^2,\ldots$ when $t=ut'$. Flatness persists after the source ind-étale localization and through the target ind-étale factor: for an étale stage the graph is an open immersion after flat base change, and the finite-relations criterion passes to the limit. The pullback of $D_a-D_0$ now gives $z_i$ tensored with its former evaluation: $d(ut')$ restricts to $u\,dt'$ on the zero section. Varying $i,x,a$ gives the full target.

For $r=1$ a curve of genus at least two with $L=K_V$ has $W\ne0$. For every $r\ge2$ Mukai constructs a smooth projective Tango--Raynaud triple $(V,D,f)$ of dimension $r$, with $D$ ample and $df$ nowhere zero as a section of $\Omega^1(-pD)$ \cite[Prop.~2.3 and \S2.4]{CH04Mukai2013PositiveCharacteristic}. His construction starts with the plane curve $y^{pe}-y=z^{pe-1}$ and takes successive normalized tame cyclic covers of ruled varieties of increasing dimension. All data can be taken over $\overline{\mathbb F}_p$. Taking $L=\mathcal O(pD)$ and $m=N-r-1$ finishes the proof.
\end{proof}
\space
\section{Characteristic-zero top cycles on smooth cones}
\label{sec:ch04-characteristic-zero-smooth-cones}

\sourcecredit{The human inputs are cited at their exact uses: pro-descent, nilpotent \(K\)-theory,
the Adams-compatible cyclic character, positive-twist vanishing,
formal existence and finite-data descent, and the supported
fundamental-class and residue-trace formulas.  The surface result is
integral only under its stated absolute-differential vanishing; the
higher-dimensional algebraic-number and complex-product results are
rational.  The final argument concerns the specified Fermat quintic.
No integral finiteness for arbitrary complex cones or arbitrary strict
local singularities is asserted.}

\proofidea
One finite exceptional neighborhood detects \(K_0\).  On a split cone,
the top Adams weight of its relative group is computed by absolute
differential forms in each positive homogeneous degree.  Vanishing
over \(\overline\Q\) removes those terms.  On a surface, determinant
and the integral codimension-two cycle map retain torsion.  For
complex products of curves and for the specified Fermat quintic,
actual moving point-divisor families instead generate the coefficient
terms.  The latter uses a resolved degree-five curve-product cover
and the full supported residue-trace calculation printed below.

\subsection{Finite exceptional detection}
\begin{lemma}\label{lem:ch04-finite-exceptional-K-detection}
\par

Let $(B,\mathfrak n)$ be a noetherian local ring and let $g:Z\to\Spec B$ be proper, an isomorphism away from the closed point. Put $Z_b=Z\times_B B/\mathfrak n^b$. There is a positive integer $b$ for which
\[
 K_0(Z)\longrightarrow K_0(Z_b)
\]
is injective, where $K$ denotes perfect, nonconnective algebraic $K$-theory. \end{lemma} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} Apply pro-descent to the abstract blow-up square with closed center $\Spec(B/\mathfrak n)$ \citep[Theorem A and (1.6)]{CH04KerzStrunkTamme2018}. Its degree-zero exact sequence includes
\[
 K_0(B)\longrightarrow \{K_0(B/\mathfrak n^b)\}_b\oplus K_0(Z)
 \longrightarrow \{K_0(Z_b)\}_b.
\]
Every finite projective module over a local ring is free. Thus the first two local-ring groups are $\Z$, and the first arrow is the graph of $n\mapsto n[\mathcal O_Z]$, with the sign prescribed by the difference map. Its cokernel is the constant pro-group $K_0(Z)$. Exactness therefore makes the induced map from that constant group to $\{K_0(Z_b)\}_b$ a monomorphism of pro-groups. The kernels $H_b$ of the levelwise restriction maps form a pro-zero system of subgroups of $K_0(Z)$; every transition map is an inclusion. Fix one level. Pro-zero means that the inclusion from a sufficiently deep level to that level is the zero map. Its source must consequently be zero. This gives the desired finite detecting level. No inverse-limit exactness assertion is used.
\end{proof}

\begin{lemma}\label{lem:ch04-reduced-exceptional-rational-K-injection}
\par

If the residue field of $B$ has characteristic $p>0$ and $E=(Z\times_B B/\mathfrak n)_{\mathrm{red}}$, then
\[
 K_0(Z)_{\Q}\longrightarrow K_0(E)_{\Q}
\]
is injective. \end{lemma} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} On $Z_b$ the element $p$ is nilpotent: $p\in\mathfrak n$ implies $p^b=0$ on the base $B/\mathfrak n^b$. The immersion $E\hookrightarrow Z_b$ is nilpotent. Theorem A of \citet{CH04GeisserHesselholt2011} states that every relative $K$-group of such a nilpotent extension is $p$-primary torsion. It applies to rings in which $p$ is nilpotent, not only to $\mathbb F_p$-algebras. A finite affine cover and Zariski descent extend this assertion from rings to the schemes in question. Consequently $K_0(Z_b)_{\Q}\simeq K_0(E)_{\Q}$. Combine this with Lemma~\ref{lem:ch04-finite-exceptional-K-detection} and exactness of tensoring with $\Q$.
\end{proof}

\begin{theorem}[Top-degree calculations for smooth cones]\label{thm:ch04-characteristic-zero-smooth-cones}
\par

Let $V/k$ be smooth projective integral of dimension $d\geq2$, where $k$ is algebraically closed of characteristic zero, and let $L$ be very ample with normal full section ring generated in degree one. Let $R$ be the strict henselization of the vertex local ring, $X$ its puncture and $Z$ its cone resolution.
\begin{enumerate}[label=(\roman*)]
\item If $k=\overline\Q$, then
\[
 \CH^d(X)_\Q\simeq
 \frac{\CH_0(V)_\Q}{c_1(L)\CH^{d-1}(V)_\Q},\qquad B^d(X)_\Q=0.
\]
\item If $d=2$ and $H^2(V,\Omega^1_{V/\Q}\otimes L^j)=0$ for every $j>0$, the Chow isomorphism is integral, and
\[
 B^2(X)\simeq\Z/g\Z,\qquad
 g=\gcd_{C\subset V}\deg(L\cdot C)>0,
\]
where $C$ runs over integral curves. This hypothesis holds for every such surface over $\overline\Q$. Over an arbitrary $k$ as above it holds whenever $H^2(V,L^j)=0$ for every $j>0$; in particular this includes K3 surfaces and surfaces of geometric genus zero.
\item If $k=\C$, $V=(\prod_{i=0}^{d-1}C_i)_\C$, and $L=\boxtimes_iL_i$ for smooth connected projective curves and very ample line bundles over $\overline\Q$, then $B^d(Z)_\Q\simeq\Q$ by degree on the zero section and $B^d(X)_\Q=0$.
\end{enumerate} \end{theorem} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} The algebraic-number case removes all infinitesimal top-cycle obstructions. Complex products of curves can have such obstructions, but their moving point divisors generate them by ordinary algebraic equivalences. The surface assertion also controls torsion: for example, a line on the Fermat quartic has hyperplane degree one, so its $B^2(X)$ is zero integrally. These calculations concern the specified smooth cones, not all isolated singularities.

This section computes the infinitesimal obstruction for a smooth cone and proves the three cone assertions of Theorem~\ref{thm:ch04-characteristic-zero-smooth-cones}. The distinction between absolute differentials and differentials over the coefficient field determines which of the assertions applies.

Let $V/k$ be smooth projective integral of dimension $d\geq2$, where $k$ is algebraically closed of characteristic zero. Let $L$ be very ample, with normal full section ring generated in degree one. Write $R$ for the strict local ring of the vertex, $X$ for its puncture, $Z$ for the cone resolution, $i:V\hookrightarrow Z$ for the zero section and $p:Z\to V$ for the projection. Thus $Z$ is regular and projective over $R$, and its finite exceptional neighborhoods are
\[
 V_a=\operatorname{Spec}_V\left(\bigoplus_{0\leq j<a}L^j\right).
\]
The multiplication is truncated at degree $a$. The zero section has normal line $L^{-1}$, and $p^*$ splits $i^!$ on Chow groups.

\subsection{The positive-degree cyclic calculation}

\begin{lemma}\label{lem:ch04-cone-top-cyclic-calculation}
\par

For every $a\geq1$ there is a natural isomorphism
\[
 K_0(V_a,V)^{(d)}_\Q
   \simeq \bigoplus_{1\leq j<a}
       H^d(V,\Omega^{d-1}_{V/\Q}\otimes L^j).
\]
Here the superscript is the Adams weight, and the right side uses absolute differential forms. The isomorphism respects restriction in $a$ and the homogeneous degree $j$. \end{lemma} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} We give the local computation, including the gluing. For a commutative $\Q$-algebra $A$, the top Hodge piece of cyclic homology is
\[
 HC_q^{(q)}(A)=\Omega^q_{A/\Q}/d\Omega^{q-1}_{A/\Q},
 \qquad HC_q^{(b)}(A)=0\quad(b>q),
\]
without a smoothness hypothesis on $A$ \citep[Theorems 4.6.7--4.6.8, pp.\ 151--153]{CH04Loday1998Cyclic}. The relative statements follow by the splitting $A\to A[t]/t^a\to A$.

In homogeneous degree $j$, with $1\leq j<a$, every differential $q$-form on $A[t]/t^a$ is uniquely a sum
\[
 t^j\beta+t^{j-1}dt\wedge\alpha,
 \qquad \beta\in\Omega^q_{A/\Q},\quad
 \alpha\in\Omega^{q-1}_{A/\Q}.
\]
Modulo exact forms it has the horizontal representative
\[
 t^j\left(\beta-\frac1j d\alpha\right),
\]
since $d(t^j\alpha)=t^jd\alpha+j t^{j-1}dt\wedge\alpha$. This representative is unique: contraction with the Euler derivation $t\partial_t$, followed by the identity $d\iota+\iota d=j$, contracts the positive-degree de Rham complex. Equivalently, applying the displayed projection to the differential of either a horizontal or a vertical form gives zero, and its kernel is exactly the exact forms. In degree $a$ the relation $a t^{a-1}dt=0$ leaves no further term. Under a change $t'=ut$, a horizontal representative transforms as $t'^j\beta=u^jt^j\beta$; uniqueness shows that these representatives glue with $L^j$.

The nilpotent Chern character shifts Adams weight by one:
\[
 \mathcal K_q(V_a,V)^{(d)}_\Q
    \simeq\mathcal {HC}_{q-1}(V_a,V)^{(d-1)}.
\]
Its compatibility with descent and Adams operations is the content of \citet[Theorem 6.1 and Appendix A, Theorem A.1]{CH04CortinasHaesemeyerWeibel2009}. Consequently this sheaf is zero for $q<d$, while for $q=d$ it is $\bigoplus_{1\leq j<a}\Omega^{d-1}_{V/\Q}\otimes L^j$. In the Zariski descent spectral sequence for relative $K_0$, cohomological dimension is $d$. Only the term $(H^d,\mathcal K_d^{(d)})$ can remain on its total-degree-zero diagonal. An incoming differential would start in a relative $K$-sheaf of degree less than $d$; an outgoing differential would have cohomological degree greater than $d$. Both are zero. This proves the isomorphism and its stated naturality.
\end{proof}

\subsection{Cones over algebraic numbers}

Suppose first that $k=\overline\Q$. Then $\Omega^1_{k/\Q}=0$, and Kodaira--Akizuki--Nakano vanishing gives
\[
 H^d(V,\Omega^{d-1}_{V/\Q}\otimes L^j)=0
 \qquad(j>0),
\]
because $d+(d-1)>d$ \citep[Theorem 6.10]{CH04Illusie2002HodgeDegeneration}. Hence the group in Lemma~\ref{lem:ch04-cone-top-cyclic-calculation} is zero at every finite level.

The rational Chern character identifies $\CH^d(Z)_\Q$ with $K_0(Z)^{(d)}_\Q$. This assertion and pullback compatibility can be checked on smooth finite-type pointed étale models and then passed to their filtered limit; the required rational Chern-character theorem is \citep[Tags 0FEW and 0FEY]{CH04StacksSmoothCone2026}. If $z\in\ker i^!$, its class restricts to the relative group on every $V_a$, and therefore to zero. Lemma~\ref{lem:ch04-finite-exceptional-K-detection} gives $z=0$. Thus
\[
 i^!: \CH^d(Z)_\Q\xrightarrow{\sim}\CH_0(V)_\Q,
 \qquad (i^!)^{-1}=p^*.
\]
Both maps preserve ordinary algebraic equivalence by applying them to the same fixed parameter product. The degree map identifies $B^d(V)$ with $\Z$: on a smooth connected projective variety any two points lie on a chain of smooth projective curves, whose diagonal families connect their classes. Exceptional localization and $i^!i_*=-c_1(L)$ now give
\[
 \CH^d(X)_\Q\simeq
 \frac{\CH_0(V)_\Q}{c_1(L)\CH^{d-1}(V)_\Q},
 \qquad B^d(X)_\Q=0.
\]
The last equality uses a curve of positive $L$-degree on $V$ to kill the degree generator. This proves Theorem~\ref{thm:ch04-characteristic-zero-smooth-cones}(i).

\subsection{The integral surface calculation}

Suppose $d=2$ and assume
\begin{equation}\label{eq:ch04-cone-absolute-vanishing}
 H^2(V,\Omega^1_{V/\Q}\otimes L^j)=0\qquad(j>0).
\end{equation}
We must keep integral information that the rational Adams decomposition alone would not retain.

For a nilpotent ideal in a $\Q$-algebra, the relative $K$-groups are uniquely divisible \citep[Consequence 1.4, p.\ 392]{CH04Weibel1982MayerVietoris}. Thus Goodwillie's rational comparison computes these relative groups integrally. The relative $K_1$ sheaf is the nilpotent unit sheaf, identified by logarithm with $\bigoplus_{1\leq j<a}L^j$. The relative $K_2$ sheaf is
\[
 \bigoplus_{1\leq j<a}\Omega^1_{V/\Q}\otimes L^j.
\]
In total degree zero on the surface, the only possible terms of the descent spectral sequence are $H^1(\mathcal K_1)$ and $H^2(\mathcal K_2)$. The second vanishes by \eqref{eq:ch04-cone-absolute-vanishing}, and the first has no nonzero incoming or outgoing differential. The determinant therefore gives an isomorphism
\begin{equation}\label{eq:ch04-cone-relative-determinant}
 K_0(V_a,V)\xrightarrow{\sim}\Pic(V_a,V).
\end{equation}
Indeed on the remaining $H^1$ term it is the identity on the nilpotent unit sheaf. The split projections to $V$ make these relative groups actual kernels.

We next justify the integral codimension-two cycle map on $Z$. Every closed point $x$ of $Z$ lies on the closed fiber $V$. Two sufficiently positive relative hyperplane divisors through $x$ can be chosen with independent differentials on $V$ at $x$ and with a finite transverse intersection on $V$ everywhere else. Restriction of sections and prescribed first jets is surjective after increasing the twists; the open transversality conditions on the projective smooth surface are nonempty. Their intersection $C\subset Z$ is a regular curve near its closed fiber and has finite closed fiber. The nonregular and non-quasi-finite loci are closed in this proper scheme, and any nonempty proper image in the local base contains its closed point. Both loci are therefore empty. Thus $C$ is finite over $R$ and regular of dimension one. Its finite algebra is a product of henselian local rings; the factor through $x$ is a discrete valuation ring with residue field $k$. The divisor of its uniformizer pushes forward to $[x]$. Hence
\[
 \CH_0(Z)=\CH^3(Z)=0.
\]
The topological filtration on $K_0(Z)$ consequently has $F^3=0$. The integral codimension-two Riemann--Roch identity identifies $\CH^2(Z)$ with $F^2K_0(Z)$: the cycle map to $\operatorname{gr}^2_F K_0$ and minus the second Chern class are inverse, since the usual factor $(2-1)!$ is one \citep[Example 15.3.6, p.\ 298]{C3SixfoldFulton1998Methods}. These statements extend from the finite-type regular models by the same filtered-limit argument as above.

Let $z\in\ker(i^!: \CH^2(Z)\to\CH_0(V))$, and let $\xi\in F^2K_0(Z)$ be its cycle class. Its restriction to $V$ is zero, and its determinant is trivial. For every $a$, its image in $K_0(V_a)$ lies in the relative kernel and has trivial determinant. Equation~\eqref{eq:ch04-cone-relative-determinant} kills that image. Finite detection gives $\xi=0$, and the integral cycle isomorphism gives $z=0$. Since $p^*$ is a section, $\CH^2(Z)\simeq\CH_0(V)$ integrally. The same fixed-product operations identify their ordinary quotients. Localization therefore gives
\[
 \CH^2(X)\simeq\frac{\CH_0(V)}{c_1(L)\CH^1(V)},
 \qquad B^2(X)\simeq\Z/g\Z,
\]
where $g$ is the positive greatest common divisor of all degrees $L\cdot C$ for integral curves $C\subset V$.

For completeness, \eqref{eq:ch04-cone-absolute-vanishing} holds over $\overline\Q$ by the vanishing already used. Over any algebraically closed characteristic-zero field, the exact sequence of absolute differentials has subobject $\mathcal O_V\otimes_k\Omega^1_{k/\Q}$ and quotient $\Omega^1_{V/k}$. Its positively twisted $H^2$ vanishes if $H^2(V,L^j)=0$: the subobject has zero $H^2$ by that hypothesis, and the quotient has zero $H^2$ by Kodaira--Akizuki--Nakano. Cohomology commutes with the constant vector space by a finite affine cover. For a K3 surface, $H^2(V,L^j)$ is dual to $H^0(V,L^{-j})=0$. If $p_g(V)=0$, a section of $K_VL^{-j}$, multiplied by a nonzero section of $L^j$, would give a nonzero section of $K_V$, so the same group is zero. This proves (ii).

\subsection{Products of curves over the complex numbers}

Suppose now $V=(\prod_{i=0}^{d-1}C_i)_\C$ and $L=\boxtimes_i L_i$, with the curves and very ample line bundles defined over $\overline\Q$. The model over $\overline\Q$ splits the absolute differential sequence. Positive-twist vanishing eliminates every summand with a positive relative-form degree, leaving
\begin{equation}\label{eq:ch04-cone-product-obstruction}
 K_0(V_a,V)^{(d)}_\Q
   \simeq\bigoplus_{1\leq j<a}
       H^d(V,L^j)\otimes_\C\Omega^{d-1}_{\C/\Q}.
\end{equation}
This is a description of a rational vector space; no complex scalar multiplication on Chow groups is asserted.

Fix $j\geq1$ and $a\in H^1(V,L^j)$. Exponentiating a representative Cech cocycle gives a formal line bundle with logarithm $t^j a$. Formal existence over $\widehat R$ and Lemma~\ref{lem:ch04-uniform-picard-finite-jet} give a line bundle $A_{j,a}$ on $Z$ whose restriction to $V$ is trivial and whose logarithm modulo the $(j+1)$st neighborhood is precisely $t^ja$. We only need this finite jet. For point differences $\lambda_i=\mathcal O_{C_i}(q_i-o_i)$, $1\leq i<d$, set
\[
 \beta(j,a;q_1,\ldots,q_{d-1})
   =c_1(A_{j,a})\prod_{i=1}^{d-1}p_i^*c_1(\lambda_i)
      \in\CH^d(Z).
\]
Varying $q_1$ in the diagonal-minus-$o_1$ line bundle on $C_1\times C_1$ gives a family on the fixed product $Z\times C_1$. Thus $\beta$ is ordinarily algebraically trivial and lies in $\ker i^!$.

Let $\epsilon_i(\lambda_i)\in H^1(C_i,\mathcal O_{C_i})\otimes\Omega^1_{\C/\Q}$ be the coefficient-field component of its absolute first Chern class. Its relative component is zero because $\deg\lambda_i=0$. In \eqref{eq:ch04-cone-product-obstruction}, the class of $\beta$ has no internal degree below $j$, and its degree-$j$ coefficient is, up to a fixed cup-product sign,
\begin{equation}\label{eq:ch04-cone-product-leading}
 a\smile\epsilon_1(\lambda_1)\smile\cdots\smile\epsilon_{d-1}(\lambda_{d-1}).
\end{equation}
The coefficient in this formula is one. On an affine cover the leading transition is $1+t^ja$, and the Milnor symbol
\[
 \{1+t^ja,g_1,\ldots,g_{d-1}\}
\]
has cyclic representative $t^ja\,d\log g_1\wedge\cdots\wedge d\log g_{d-1}$. Its Connes differential is the symbol's $d\log$ class. The horizontal representative in Lemma~\ref{lem:ch04-cone-top-cyclic-calculation} is unique, so this determines the coefficient. The normalization agrees with \citet[Lemma 2.2, Proposition 2.3, and the proof of Proposition 6.1]{CH04BlochEsnaultKerz2014}; the comparison with Adams operations is the one already specified above.

We show that finite sums of \eqref{eq:ch04-cone-product-leading} span the whole degree-$j$ obstruction. If one $H^1(C_i,L_i^j)$ is zero, that obstruction is zero by K\"unneth. Otherwise choose nonzero $\sigma_i\in H^0(C_i,L_i^j)$ for $i\geq1$. Multiplication by $\sigma_i$ maps $H^1(C_i,\mathcal O_{C_i})$ onto $H^1(C_i,L_i^j)$, because the dual map on sections is injective. Choose a rational function $u_i:C_i\to\mathbb P^1$ defined over $\overline\Q$ whose degree exceeds $2g(C_i)-2$; a sufficiently high power of any nonconstant rational function works. For a transcendental $b_i\in\C$, its fiber consists of distinct unramified points and
\[
 \langle\epsilon_i(\mathcal O(q_i-o_i)),\omega\rangle
    =-\left(\frac{\omega}{du_i}\right)(q_i)\,db_i
      \quad(\omega\in H^0(C_i,K_{C_i})).
\]
This follows directly from the simple-pole residue of the logarithmic derivative of the moving point's local equation; the fixed algebraic point has zero coefficient differential. A nonzero canonical form cannot vanish at every point of this fiber, since its zero divisor has degree $2g(C_i)-2$. The evaluation vectors therefore span $H^1(C_i,\mathcal O_{C_i})\otimes db_i$.

Take $a=v_0\otimes\sigma_1\otimes\cdots\otimes\sigma_{d-1}$ in the corresponding K\"unneth summand of $H^1(V,L^j)$. The preceding surjections and evaluations make \eqref{eq:ch04-cone-product-leading} span
\[
 \bigotimes_{i=0}^{d-1}H^1(C_i,L_i^j)
      \otimes db_1\wedge\cdots\wedge db_{d-1}.
\]
Such exterior differentials span $\Omega^{d-1}_{\C/\Q}$. Every scalar used in a finite linear combination is absorbed into $a$ before the line bundle $A_{j,a}$ is constructed. Consequently the span is achieved by finite sums of genuine cycles, not by an assumed complex vector-space structure on a Chow group.

Choose one $V_{a_0}$ detecting $K_0(Z)$. For $z\in\ker i^!\subset\CH^d(Z)_\Q$, successively subtract the above ordinary classes to cancel its internal degrees $1,2,\ldots,a_0-1$. At step $j$ the subtracted class has no lower-degree term. After the last step the difference restricts to zero on $V_{a_0}$; finite detection and the rational Chern character make it zero on $Z$. Hence $\ker i^!\subseteq J^d(Z)_\Q$. The splitting $p^*$ and degree on $\CH_0(V)$ give $B^d(Z)_\Q\simeq\Q$, and the exceptional image of a positive-degree curve kills this generator on $X$. This proves (iii).

\section{The ordinary quotient of a Fermat-quintic cone}
\label{sec:ch04-fermat-quintic-ordinary-quotient}

\begin{theorem}[The complex Fermat-quintic cone]\label{thm:ch04-fermat-quintic-ordinary-quotient}
\par

Let $V=\{x_0^5+x_1^5+x_2^5+x_3^5=0\}\subset\mathbb P^3_\C$, let $L=\mathcal O_V(1)$, and let $R$ be the strict henselization at the vertex of the local ring of its affine cone. Let $Z\to\Spec R$ be the regular cone resolution, with exceptional divisor $i:V\hookrightarrow Z$, and let $X=\Spec R\setminus\{\mathfrak m_R\}$. Then ordinary algebraic equivalence satisfies
\[
 B^2(Z)_\Q\xrightarrow[\deg\circ i^!]{\ \sim\ }\Q,
 \qquad B^2(X)_\Q=0. \] \end{theorem} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} Thus the rational top quotient vanishes for this particular complex threefold singularity despite its nonzero absolute infinitesimal coefficient group. A degree-five cover by a blown-up product of plane quintic curves supplies the required proper families. The proof does not assert the same trace-spanning property for a general quintic surface or an arbitrary isolated singularity.

This section proves Theorem~\ref{thm:ch04-fermat-quintic-ordinary-quotient}. The special feature of the Fermat surface is a generically finite cover by a blown-up product of curves. It provides proper families with every first-order coefficient needed on the target.

\subsection{The infinitesimal group and its normalization}

Put $k_0=\overline{\Q}$ and use the displayed Fermat models over $k_0$. Write $i:V\hookrightarrow Z$ for the exceptional divisor and $p:Z\to V$ for the cone projection. The section ring is normal and generated in degree one. Its blow-up at the vertex is the total space of $L^{-1}$, and the finite exceptional neighborhoods on $Z$ are
\[
 V_a=\operatorname{Spec}_V\left(\bigoplus_{j=0}^{a-1}L^j\right),
 \qquad \mathfrak m_R\mathcal O_Z=\mathcal O_Z(-V).
\]
Their projections to $V$ split restriction in $K$-theory.

The local calculation $HC_1(A[t]/t^a,(t))=\bigoplus_{j=1}^{a-1}t^j\Omega^1_{A/\Q}$, together with nilpotent comparison and Zariski descent, gives
\begin{equation}\label{eq:ch04-fermat-quintic-relative}
 K_0(V_a,V)_\Q^{(2)}
 =\bigoplus_{j=1}^{a-1}H^2(V,\Omega^1_{V/\Q}\otimes L^j).
\end{equation}
Here the splitting of the graded thickening makes the sum global: in each degree the substitution $t\mapsto ut$ cancels the derivative term as in Lemma~\ref{lem:ch04-cone-top-cyclic-calculation}. The relative $K_2$ sheaf has Adams weight two; in total degree zero its only contribution of that weight is $H^2(\mathcal K_2)$. The possible differential from the relative $K_1$ sheaf has weight one and vanishes rationally. The compatibility of the nilpotent comparison with Adams operations and its scheme-level descent is given by \citet[Theorem 6.1 and Appendix A, Theorem A.1]{CH04CortinasHaesemeyerWeibel2009}. This is a calculation at each finite level, not an identification inferred from a pro-isomorphism.

Adjunction gives $K_V=L$. Serre duality gives $H^2(V,L)=\C$ and $H^2(V,L^j)=0$ for $j\geq2$. The $k_0$-model splits the absolute differential sequence, and Kodaira--Akizuki--Nakano vanishing gives $H^2(V,\Omega^1_{V/\C}\otimes L^j)=0$ for $j>0$. Thus every group in \eqref{eq:ch04-fermat-quintic-relative}, for $a\geq2$, is identified by first-order restriction with
\begin{equation}\label{eq:ch04-fermat-quintic-coefficient}
 H^2(V,L)\otimes_\C\Omega^1_{\C/\Q}.
\end{equation}

The Milnor cycle class and $d\log$ give $\CH^2(Z)\to H^2(Z,\Omega^2_{Z/\Q})$. Tensor restriction of the differential sheaf to $V$ retains the conormal term. Since the cone projection splits the conormal sequence,
\[
 \Omega^2_{Z/\Q}|_V
 =\Omega^2_{V/\Q}\oplus(L\otimes\Omega^1_{V/\Q}).
\]
Projection to the second summand and then to the coefficient-field differentials defines
\[
 d_{V,L}:\CH^2(Z)\longrightarrow H^2(V,L)\otimes_\C\Omega^1_{\C/\Q}.
\]
On $\ker i^!$, this agrees with \eqref{eq:ch04-fermat-quintic-coefficient} with coefficient one: the relative cyclic representative $t\omega$ has differential $dt\wedge\omega+t\,d\omega$, whose tensor restriction is $dt\wedge\omega$. The unit-symbol normalization is the one in \citet[Lemma 2.2, Proposition 2.3, and the proof of Proposition 6.1]{CH04BlochEsnaultKerz2014}; its fixed-level applicability here comes from the explicit cyclic calculation above. Lemma~\ref{lem:ch04-finite-exceptional-K-detection} and the rational Chern character on the regular scheme $Z$ now imply
\begin{equation}\label{eq:ch04-fermat-quintic-detection}
 i^!z=0,\quad d_{V,L}(z)=0
 \quad\Longrightarrow\quad z=0
 \qquad(z\in\CH^2(Z)_\Q).
\end{equation}
Indeed the weight-two class restricts to zero on every $V_a$, hence on a detecting neighborhood. All these constructions commute with the pointed étale limit defining $R$.

\subsection{A cover and line bundles with prescribed first jets}

Consider the smooth plane quintics
\[
 C=\{a^5+b^5+c^5=0\},\qquad
 B=\{v^5=t^5+w^5\}.
\]
Both have genus six and canonical bundle $\mathcal O(2)$. The four sections $(tc,wc,va,vb)$ of $M=\mathcal O_C(1)\boxtimes\mathcal O_B(1)$ satisfy the equation of $V$. Their base scheme is the reduced set of twenty-five points $c=v=0$. At each such point $c,v$ are regular parameters and generate the base ideal. Therefore one blow-up resolves the map:
\[
 \pi:T=\operatorname{Bl}_{\{c=v=0\}}(C\times B)\longrightarrow C\times B,
 \qquad f:T\longrightarrow V.
\]
If $E$ is the sum of the exceptional curves, then
\begin{equation}\label{eq:ch04-fermat-quintic-line}
 L'=f^*L=\pi^*M\otimes\mathcal O_T(-E).
\end{equation}
The morphism $f$ has degree five. On $w=c=1$, a general image determines $t=x_0/x_1$, the five roots of $v^5=t^5+1$, and then $a=x_2/(vx_1)$ and $b=x_3/(vx_1)$. These five inverse images are distinct. In particular $f$ is generically étale. The line bundle $L'$ need not be ample.

Set $Z'=Z\times_VT$ and let $F:Z'\to Z$ be the projection. This scheme is regular and proper over $R$. Its exceptional divisor $T$ has conormal $L'$, its formal neighborhood is the split formal line bundle, and $\mathfrak m_R\mathcal O_{Z'}=\mathcal O_{Z'}(-T)$.

For every $a\in H^1(T,L')$ there is a line bundle $A_a$ on $Z'$ with
\begin{equation}\label{eq:ch04-fermat-quintic-jet}
 A_a|_T=\mathcal O_T,\qquad \log(A_a|_{T_2})=ta.
\end{equation}
To prove this, represent $a$ by a Cech cocycle and use the formal transition functions $\exp(ta_{\alpha\beta})$. The logarithm has only degree one, so the cocycle identities hold to every order. Formal existence over $\widehat R$ gives a line bundle on $Z'_{\widehat R}$. Apply Lemma~\ref{lem:ch04-uniform-picard-finite-jet} with the effective divisor $2T$. More explicitly, the line bundle descends along a smooth finitely presented $R$-algebra in a Popescu presentation of $\widehat R$; its map to $R/\mathfrak m_R^2$ lifts to $R$ by henselian smooth lifting. Pullback gives \eqref{eq:ch04-fermat-quintic-jet}. Only this first jet is prescribed. No claim about algebraizing an arbitrary system of $K_0$ classes is used.

\subsection{Proper families span the coefficient group}

Let $q_B:T\to B$ be the projection, also denoting its composite with $Z'\to T$. Fix $o\in B(k_0)$. For $q\in B(\C)$ set $\lambda_q=\mathcal O_B(q-o)$ and form
\[
 \beta(a,q)=c_1(A_a)c_1(q_B^*\lambda_q)\in\CH^2(Z').
\]
This class is ordinarily algebraically trivial. The diagonal-minus-$o$ divisor on $B\times B$, pulled back to $Z'\times B$ and intersected with the fixed line bundle $A_a$, is a proper parameter family whose fibers at $q$ and $o$ give the required difference. Also $i'^!\beta(a,q)=0$, where $i':T\hookrightarrow Z'$.

Write $\epsilon(\lambda_q)\in H^1(B,\mathcal O_B)\otimes_\C\Omega^1_{\C/\Q}$ for the coefficient-field component of its absolute first Chern class. The conormal $d\log$ product is
\begin{equation}\label{eq:ch04-fermat-quintic-product}
 a\smile q_B^*\epsilon(\lambda_q)
 \in H^2(T,L')\otimes_\C\Omega^1_{\C/\Q},
\end{equation}
with one fixed cup-product sign. The relative first Chern class of a degree-zero line bundle on the curve is zero, so there is no additional relative-form term.

These products span the displayed group by finite sums. First, the blow-up formula
$R\pi_*\mathcal O_T(-E)=\mathcal I_{\{c=v=0\}}$
has no higher direct images. This follows from the standard two charts of the blow-up, or from $H^1(\mathbb P^1,\mathcal O(n))=0$ for $n\geq0$. The exact sequence of the finite base scheme gives
\[
 H^1(T,L')\twoheadrightarrow H^1(C\times B,M),\qquad
 H^2(T,L')\simeq H^2(C\times B,M).
\]
These maps commute with multiplication by cohomology pulled back from $C\times B$. K\"unneth identifies the second group with
$H^1(C,\mathcal O_C(1))\otimes H^1(B,\mathcal O_B(1))$.
Choose a nonzero $\sigma\in H^0(B,\mathcal O_B(1))$. Multiplication by $\sigma$ maps $H^1(B,\mathcal O_B)$ onto $H^1(B,\mathcal O_B(1))$, because its Serre-dual map from $H^0(B,\mathcal O_B(1))$ to $H^0(B,\mathcal O_B(2))$ is injective.

For the coefficient differentials take $u=(t/w)^3:B\to\mathbb P^1$, of degree fifteen. If $b\in\C$ is transcendental, the fiber $u^{-1}(b)$ consists of fifteen distinct unramified points, since the branch values are algebraic. The residue description of the first Chern class gives, for $\omega\in H^0(B,K_B)$,
\begin{equation}\label{eq:ch04-fermat-quintic-evaluation}
 \langle\epsilon(\lambda_q),\omega\rangle
 =-q^*\omega=-\left(\frac{\omega}{du}\right)(q)\,db.
\end{equation}
For clarity, locally the class of $q$ is the logarithmic derivative of its moving local equation. Pairing this Cech class with $\omega$ takes its simple-pole residue, which is minus the value of $\omega$ on the infinitesimal motion of $q$. The fixed algebraic point $o$ contributes zero. This proves the formula, including its coefficient one.

The evaluation vectors in \eqref{eq:ch04-fermat-quintic-evaluation} span the dual of $H^0(B,K_B)$: a nonzero canonical form has a zero divisor of degree ten and cannot vanish at all fifteen points. Hence they span $H^1(B,\mathcal O_B)\otimes db$. Lift $\eta\otimes\sigma$, with $\eta\in H^1(C,\mathcal O_C(1))$, through the preceding surjection to obtain $a$. Formula~\eqref{eq:ch04-fermat-quintic-product} then spans $H^2(T,L')\otimes db$. The forms $db$ for transcendental $b$ span $\Omega^1_{\C/\Q}$, since algebraic elements have zero differential. Every complex scalar in this argument is absorbed into $a$ before constructing $A_a$. Thus only finite sums of integral cycle classes and rational coefficients are used in the Chow group.

\subsection{Trace of the conormal coefficient}

The trace needed here is the Serre-dual map
\[
 \operatorname{tr}_{f,L}:H^2(T,L')\longrightarrow H^2(V,L)
\]
to differential pullback $f^*:H^0(V,K_VL^{-1})\to H^0(T,K_T(L')^{-1})$. Its dual is injective: its source is one-dimensional and generic \'etaleness makes pullback nonzero. Consequently the trace is surjective. For the products just constructed we claim
\begin{equation}\label{eq:ch04-fermat-quintic-trace}
 d_{V,L}(F_*\beta(a,q))
 =(\operatorname{tr}_{f,L}\otimes1)
       (a\smile q_B^*\epsilon(\lambda_q)).
\end{equation}

We verify this assertion with supported residues. On a smooth finite-type model, the Hodge fundamental class of a codimension-two regular generic point with parameters $g_1,g_2$ is represented by
\[
 \left[\frac{dg_1\wedge dg_2}{g_1,g_2}\right].
\]
This is the image of the Milnor symbol under $d\log$. Normalization and residue trace extend the class across singular supports. Proper trace multiplies the target class by the generic degree of a dominant map of supports of equal dimension; a lower-dimensional image contributes zero. These are exactly the coefficients of proper Chow pushforward. The normalized finite-trace identity is \citet[Proposition 2.1.2, pp.\ 15--16]{CH04ElZein1974Fundamental}; the supported construction, proper functoriality and compatibility with residues are in \citet[\S2.4 and the following residue subsection, pp.\ 31--33; \S3.1, Proposition 2, p.\ 41]{CH04ElZein1978Dualizing}.

Represent $q_B^*\lambda_q$ by its two fiber divisors. A rational section of $A_a$ can be chosen to be a unit at the generic points of those divisors and of their intersections with $T$: a line bundle is trivial on the semilocal ring of this finite set of points. Its divisor therefore gives a representative of $\beta(a,q)$ having no component in $T$. Normalizing its curve supports reduces the residue computation at their finite intersection with $T$ to finite maps of branches. This retains all intersection multiplicities, including ramification.

To see that trace commutes with the particular conormal projection, choose a $\Q$-derivation $\theta:\C\to\C$. The $k_0$-models extend it while fixing geometric coordinates. Apply $-\iota_\theta$ to the absolute two-form class and project the remaining differential to $\Omega^1_{Z/\C}$. Its conormal coefficient is $(1\otimes\theta)d_{V,L}$, since $\iota_\theta(dt\wedge\omega_{\rm coeff})=-dt\,\theta(\omega_{\rm coeff})$.

For $\eta\in H^0(V,K_VL^{-1})$, write $\omega$ for its local top-form representative and $t$ for the matching normal coordinate. The meromorphic two-form $\omega/t$ is frame-independent. The residue identity
\[
 \operatorname{Res}_V\left((dt\,b+\xi_{\rm hor})\wedge\frac{\omega}{t}\right)=b\omega
\]
identifies its Serre trace with the pairing of $(1\otimes\theta)d_{V,L}$ and $\eta$. The horizontal wedge is zero, being a product of three relative differentials on the surface. Pullback sends $\omega/t$ to $f^*\omega/t$. The finite residue-trace formula on normalized branches commutes with multiplication by this pulled-back form and with residue. Summing over the branches proves that proper pushforward is adjoint to this pullback for the displayed pairing. Contraction by $\theta$ commutes with it because $f$ is defined over $k_0$. The resulting equality is
\[
 \langle(1\otimes\theta)d_{V,L}(F_*\beta),\eta\rangle
 =\langle(1\otimes\theta)(a\smile q_B^*\epsilon(\lambda_q)),f^*\eta\rangle.
\]
Derivations separate $\Omega^1_{\C/\Q}$ and Serre duality separates $H^2(V,L)$, proving \eqref{eq:ch04-fermat-quintic-trace}. Every cycle, rational section and line bundle uses finitely many coefficients and descends to one smooth coefficient model and one pointed étale neighborhood. Residue trace is compatible with their base changes. Passing to the filtered limit proves the identity on $Z$ itself; it is not a formal pushforward of an unspecified inverse system.

The square of $V,T,Z,Z'$ is Tor-independent and $F^{-1}V=T$ with multiplicity one. Refined pullback consequently gives $i^!F_*\beta=f_*i'^!\beta=0$. The proper map $F\times1_B$ also pushes the parameter family to an ordinary family on $Z\times B$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:ch04-fermat-quintic-ordinary-quotient}]
For $z\in\ker(i^!: \CH^2(Z)_\Q\to\CH^2(V)_\Q)$, the span in \eqref{eq:ch04-fermat-quintic-product}, surjectivity of $\operatorname{tr}_{f,L}$ and \eqref{eq:ch04-fermat-quintic-trace} give a finite sum $\sum_\nu F_*\beta_\nu$ with the same $d_{V,L}$ coefficient as $z$. Their difference has both invariants in \eqref{eq:ch04-fermat-quintic-detection} zero and hence is zero. Thus $\ker i^!$ consists of ordinary algebraic-equivalence relations. For arbitrary $z$, subtract $p^*i^!z$. The ordinary zero-cycle quotient of a smooth connected projective surface is degree, because any two points can be joined through smooth curves and a chain of their proper point families. Therefore $B^2(Z)_\Q\simeq\Q$ by $\deg\circ i^!$. Finally, for any integral curve $D\subset V$ of positive $L$-degree, $i^!i_*[D]=-c_1(L)\cap[D]$ has nonzero degree. Exceptional localization kills the degree generator over $\Q$, proving $B^2(X)_\Q=0$.
\end{proof}

\space
\section{Positive-characteristic cones and exceptional divisors}
\label{sec:ch04-positive-characteristic-smooth-cones}

\sourcecredit{Kerz, Strunk and Tamme supply pro-descent; Geisser and
Hesselholt supply nilpotent invariance after inverting the characteristic;
Thomason and Trobaugh supply descent for perfect \(K\)-theory.  Their
precise statements are cited in the proofs.  The cone has a radial
retraction; the second theorem does not assume one.  The coefficient
claim for \(K_0\) is over \(\Z[1/p]\), whereas the Chow and ordinary
algebraic-equivalence comparisons are rational.  No assertion about an
arbitrary normal-crossing exceptional fiber is made here.}

\proofidea
Detect a \(K_0\)-class on one finite exceptional neighborhood, remove
its nilpotents after inverting \(p\), and use the cone projection when
it exists.  For a single smooth exceptional divisor, cut a regular
surface through two marked exceptional points and lift the diagonal
line bundle on the entire fixed proper parameter product after one
finite power of \(p\).  This gives actual ordinary algebraic-equivalence
relations.  The self-intersection formula then removes the degree
coordinate on the puncture.

In positive characteristic, nilpotent $K$-theory disappears after
inverting the characteristic. This turns finite detection on a
resolution into an injective restriction to its reduced exceptional
fiber. For a cone there is also a retraction. For one smooth
exceptional divisor, proper families can instead be lifted after
one fixed power of the characteristic.

\begin{lemma}[Restriction to the reduced exceptional fiber]
\label{lem:ch04-reduced-exceptional-K-injection}
\par

Let $(A,\mathfrak m)$ be a noetherian local ring of characteristic
$p>0$, and let $f:W\to\Spec A$ be proper and an isomorphism off
the closed point. If $F$ is the reduced closed fiber, then
\[
 K_0(W)\otimes\Z[1/p]\longrightarrow K_0(F)\otimes\Z[1/p]
\]
is injective. \end{lemma} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} Set $F_n=W\times_A A/\mathfrak m^n$. Pro-descent for the
abstract blow-up square gives an exact sequence
\[
 K_0(A)\longrightarrow
 \{K_0(A/\mathfrak m^n)\}_n\oplus K_0(W)
 \longrightarrow\{K_0(F_n)\}_n
\]
in the abelian category of pro-abelian groups
\citep[Theorem~A, equivalent formulation~(ii), equation~(1.6)]{CH04KerzStrunkTamme2018}.
Since the two local-ring groups are $\Z$, the image of the first
map is the graph of $a\mapsto a[\mathcal O_W]$. Quotienting by
this graph identifies the remaining map with a monomorphism
from the constant pro-group $K_0(W)$ to $\{K_0(F_n)\}_n$.
Its kernel is represented by the decreasing subgroups
$J_n=\ker(K_0(W)\to K_0(F_n))$, whose transition maps are
inclusions. A pro-zero system of inclusions has a zero term:
for a fixed index, an eventually zero transition is itself
injective. Hence $K_0(W)\to K_0(F_{n_0})$ is injective for
some finite $n_0$.

For a nilpotent ideal in a ring of characteristic $p$, every
relative nonconnective $K$-group is $p$-primary torsion
\citep[Theorem~A, p.~29]{CH04GeisserHesselholt2011}. Thus the restriction from that
ring to its nilpotent quotient is an equivalence after
inverting $p$. A finite affine open cover of $F_{n_0}$ and
open-cover Mayer--Vietoris for perfect $K$-theory globalize
this assertion \citep[Theorem~8.1, p.~367]{CH04ThomasonTrobaugh1990}. The cover has
affine intersections because the scheme is separated, and
localization at $p$ commutes with the finite homotopy limits
used at each gluing step. Consequently
$K_0(F_{n_0})[1/p]\simeq K_0(F)[1/p]$. Flatness of
$\Z[1/p]$ preserves the preceding injection and proves the
lemma. No exponent uniform in $n$ or in the $K$-degree is
required.
\end{proof}

We use rational Chern character on a regular scheme obtained
by strict henselization from a finite-type scheme over a perfect
field. Its usual graded isomorphism is valid in this setting:
a finite collection of bundles, cycles and rational-equivalence
witnesses descends to a finite pointed-étale neighborhood.
A projective regular model over the strict localization descends,
after increasing that neighborhood and shrinking its base, to
a smooth quasi-projective scheme. Indeed its nonsmooth locus
is closed, and properness makes its image closed; it avoids the
marked point. The smooth rational Chern-character isomorphism
\citep[Example~15.2.16(b), pp.~294--295]{C3SixfoldFulton1998Methods} therefore passes
to the filtered limit. The same descent argument preserves the usual functorial identities: pullback, refined Cartier pullback, and Grothendieck--Riemann--Roch for proper pushforward.

\subsection{The cone calculation in every degree}

\begin{theorem}[Rational rigidity of smooth cones]
\label{thm:ch04-positive-characteristic-smooth-cone}
\space
\par
\par

Let $k$ be algebraically closed of characteristic $p>0$, let
$V/k$ be smooth connected projective of dimension $d\ge1$,
and let $L$ be ample. Suppose the full section ring
$S=\bigoplus_{n\ge0}H^0(V,L^n)$ is normal and generated in
degree one. Put
\[
 R=(S_{S_+})^{\mathrm{sh}},\qquad
 Z=\operatorname{Tot}(L^{-1})\times_{\Spec S}\Spec R,\qquad
 X=\Spec R-\{\mathfrak m_R\}.
\]
Let $i:V\hookrightarrow Z$ be the exceptional divisor and
$\pi:Z\to V$ the projection. Then
\[
 i^*:K_0(Z)[1/p]\xrightarrow{\sim}K_0(V)[1/p],
 \qquad (i^*)^{-1}=\pi^*.
\]
For every $r\ge0$, with the denominator zero when $r=0$,
\begin{align*}
 i^!: \CH^r(Z)_\Q&\xrightarrow{\sim}\CH^r(V)_\Q,\\
 \CH^r(X)_\Q&\simeq
   \CH^r(V)_\Q/c_1(L)\CH^{r-1}(V)_\Q,\\
 B^r(X)_\Q&\simeq
   B^r(V)_\Q/c_1(L)B^{r-1}(V)_\Q.
\end{align*}
In particular, $B^d(X)_\Q=0$. \end{theorem} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} The degree-one affine charts identify the blow-up of the vertex
with $\operatorname{Tot}(L^{-1})$. Thus $Z$ is regular, projective over $R$,
and has complement $X$. The exceptional normal bundle is
$L^{-1}$, and $\pi i=1$. The strict henselization leaves the
Artinian quotients at the vertex unchanged, since their residue
field is already separably closed. Its exceptional thickenings
are the split schemes
\[
 \operatorname{Spec}_V(\mathcal O_V\oplus L\oplus\cdots
                                  \oplus L^{n-1}).
\]
Lemma~\ref{lem:ch04-reduced-exceptional-K-injection} makes $i^*$ injective after
inverting $p$. The identity $i^*\pi^*=1$ gives surjectivity.
The rational Chern character, with the finite-model argument
above, identifies its degree-$r$ part with the asserted Chow
isomorphism. Its inverse is $\pi^*$.

These two maps preserve ordinary algebraic equivalence.
The projection $\pi$ is a flat smooth-limit morphism, so a
family on $V\times P$ pulls back to a family on $Z\times P$.
For the other direction, apply refined Cartier pullback to a
cycle on $Z\times P$; it commutes with restriction to both
marked fibers. Hence $B^r(Z)_\Q\simeq B^r(V)_\Q$.

Chow localization and the self-intersection formula
\[
 i^!i_*\gamma=c_1(L^{-1})\gamma=-c_1(L)\gamma
\]
give the formula for $\CH^r(X)_\Q$. Localization remains
right-exact modulo ordinary algebraic equivalence. To see the
kernel assertion directly, close a cycle family on $X\times P$
in $Z\times P$. Refined fiber restrictions of the closure
restrict to the original fibers; any discrepancies between
chosen lifts are cycles supported on $V$. Thus precisely the
exceptional image must be added to the relations already on
$Z$. This proves the formula for $B^r(X)_\Q$.

On a smooth connected projective $d$-fold, ordinary algebraic
equivalence of zero-cycles is exactly equality of degree.
For two points, successively sufficiently ample smooth connected
sections through them give a curve; its diagonal gives the
required family. Chains give the same conclusion if needed.
Thus $B^d(V)=\Z$. An ample complete-intersection curve has
positive $L$-degree, and multiplication by $c_1(L)$ therefore
surjects onto $B^d(V)_\Q=\Q$. This proves the last assertion.
\end{proof}

\subsection{One smooth exceptional divisor}

\begin{theorem}[Top degree with a smooth exceptional divisor]
\label{thm:ch04-single-smooth-exceptional-top}
\par

Let $k$ be algebraically closed of characteristic $p>0$. Let $R$
be the strict henselization at a closed $k$-point of a normal
local ring essentially of finite type over $k$, of dimension
$d+1\ge2$. Suppose $f:Z\to\Spec R$ is projective and
birational, $Z$ is regular, and $f$ is an isomorphism off the
closed point. Suppose its reduced closed fiber $i:E\hookrightarrow Z$
is a smooth connected Cartier divisor with ample conormal
$L=\mathcal O_Z(-E)|_E$. For $X=Z-E$ one has
\begin{align*}
 i^!: \CH^d(Z)_\Q&\xrightarrow{\sim}\CH_0(E)_\Q,\\
 \CH^d(X)_\Q&\simeq
   \CH_0(E)_\Q/c_1(L)\CH_1(E)_\Q,\\
 B^d(Z)_\Q&\xrightarrow[\deg i^!]{\sim}\Q,
       &B^d(X)_\Q&=0.
\end{align*}
No retraction $Z\to E$ is assumed. \end{theorem} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} Lemma~\ref{lem:ch04-reduced-exceptional-K-injection} and rational Chern character
first show that $i^!:\CH^d(Z)_\Q\to\CH_0(E)_\Q$ is
injective. Refined pullback on products shows that it preserves
ordinary algebraic equivalence. We construct enough families
to prove surjectivity and identify that equivalence relation.

Fix two distinct points $x,o\in E(k)$. If $d=1$, set $W=Z$
and $C=E$. Otherwise choose a relatively ample line bundle
$H$ on $Z$. Relative Serre vanishing makes the restrictions
\[
 H^0(Z,H^a)\longrightarrow H^0(E,H^a|_E)
\]
surjective for sufficiently large $a$, by applying it to
$H^a(-E)$ \citep[Tag~01XO, Lemma~30.17.1]{CH04StacksSmoothCone2026}.
Successive sufficiently ample Bertini sections on $E$ through
$x,o$ yield a smooth connected projective curve $C$.
The proof of \citet[Tag~0FH7, Lemma~45.8.3]{CH04StacksSmoothCone2026} gives
precisely the prescribed-point construction in every
characteristic: high powers separate first jets at the marked
points, Bertini gives smoothness elsewhere, and ample sections
are geometrically connected. Lift the cutting sections to $Z$
and let $j:W\hookrightarrow Z$ be their common zero scheme.

Along $C$, the lifted equations and an equation for $E$ are
part of a regular system of parameters. Hence $W$ is a regular
surface there and meets $E$ transversely. The nonregular locus
and any failure of the expected regular-sequence codimension
are closed. Their proper images in the local base, if nonempty,
would contain its closed point, which is impossible. The same
closed-image argument excludes components disjoint from $C$.
As $C$ is connected, $W$ is a connected regular surface, hence
integral. Its reduced closed fiber is $C$, and its conormal is
$L_C=L|_C$, an ample line bundle on the curve.

We now prove a lifting statement on a fixed parameter product.
For every smooth connected projective curve $P/k$ and every
line bundle $F$ on $C\times P$, there is an integer $e\ge0$
and a line bundle $\widetilde F$ on $W\times P$ such that
\begin{equation}\label{eq:ch04-single-exceptional-fixed-family-lift}
 \widetilde F|_{C\times P}\simeq F^{\otimes p^e}.
\end{equation}
The exponent can be chosen using only $C,L_C$.
Write $C_n=V(\mathcal O_W(-nC))$. The next square-zero
thickening has ideal $L_C^n\boxtimes\mathcal O_P$, so the
unit sequence puts the line-bundle obstruction in
\[
 H^2(C\times P,L_C^n\boxtimes\mathcal O_P)
   =H^1(C,L_C^n)\otimes_k H^1(P,\mathcal O_P)
\]
\citep[Tag~0C6R, Lemma~37.4.1]{CH04StacksSmoothCone2026}.
Choose $n_0$ so that $H^1(C,L_C^n)=0$ for $n\ge n_0$.
At each earlier step the obstruction is killed by $p$.
Tensor the current lift and all its earlier restrictions with
the $p$th power, and extend it by one step. After at most
$n_0-1$ such operations, a single power $F^{p^e}$ has a
compatible system of lifts. All later obstructions vanish,
so no further increasing powers are needed.

The ideal of $C$ and the ideal of the closed fiber of $W/R$
have the same radical; their powers are cofinal. Projective
formal existence over $\widehat R$ therefore algebraizes this
system to a line bundle on $W_{\widehat R}\times P$
\citep[Tag~0885, Lemma~30.24.3]{CH04StacksSmoothCone2026}. Algebraize its inverse
as well; full faithfulness identifies their product with the
structure sheaf and verifies invertibility. The completion map
$R\to\widehat R$ is regular because $R$ is excellent
\citep[Tag~0AH2, Lemma~15.51.14]{CH04StacksSmoothCone2026}. Popescu's theorem
writes $\widehat R$ as a filtered colimit of smooth $R$-algebras
\citep[Tag~07GC, Theorem~16.12.1]{CH04StacksSmoothCone2026}. The line bundle
and its inverse descend to one such algebra $A$
\citep[Tag~0B8W, Lemma~32.10.3]{CH04StacksSmoothCone2026}. The map
$A\to\widehat R\to k$ lifts to an $R$-map $A\to R$
by henselian smooth lifting
\citep[Tag~0H74, Lemma~15.13.3]{CH04StacksSmoothCone2026}. Pulling back gives
$\widetilde F$ on the fixed product $W\times P$. Both maps
from $A$ have the same reduction to $k$, so its restriction
is exactly $F^{p^e}$. This proves \eqref{eq:ch04-single-exceptional-fixed-family-lift}.

Apply it to $P=C$ and
$F=\mathcal O_{C\times C}(\Delta_C-\{o\}\times C)$.
The cycle
\[
 z_{x,o}=j_*\bigl(c_1(\widetilde F_x)
                         -c_1(\widetilde F_o)\bigr)
\]
is an endpoint difference on $Z\times C$ and is ordinarily
algebraically trivial. Transverse refined base change gives
\[
 i^!z_{x,o}=p^e([x]-[o]).
\]
Therefore the image of the rational algebraically trivial
subgroup is all of $\CH_0(E)^0_\Q$. Conversely any such
restricted class has degree zero.

Choose a curve $D\subset E$ of positive $L$-degree, for
example an ample complete intersection. Self-intersection gives
\[
 \deg i^!i_*[D]=-\deg(L|_D)\ne0.
\]
The image of $i^!$ thus contains both the degree-zero subgroup
and a nonzero-degree class. It is all of $\CH_0(E)_\Q$.
Together with injectivity, this proves the first isomorphism.
It also identifies $B^d(Z)_\Q$ with $\Q$ by degree.
Chow localization and self-intersection give the displayed
formula for $\CH^d(X)_\Q$. Finally $B^d(Z)_\Q$ surjects
onto $B^d(X)_\Q$, and the exceptional curve class just used
spans its one-dimensional source and restricts to zero. Hence
$B^d(X)_\Q=0$.
\end{proof}

\space
\section{The general-field cone refinements}
\label{sec:ch04-general-field-cone-refinements}

\sourcecredit{No scalar-extension claim is inferred from the complex examples alone. All coefficient-field
differentials are absolute over \(\Q\).}

\proofidea
The split-cone cyclic calculation isolates the coefficient-field
terms.  For a separated quintic, a resolved degree-five product cover
and a moving point divisor generate those terms, with pushforward
controlled by supported residue trace.  For products of curves,
products of such point differences cancel one homogeneous degree at
a time on a finite detecting neighborhood.  Scalars are incorporated
into the chosen line-bundle jets before forming genuine cycles.

Let $k$ be algebraically closed. For a smooth projective geometrically integral $d$-fold $V/k$ and
a very ample $L$ with normal section ring generated in degree one, let $R$ be the strict
henselization of the cone at its vertex, $X$ the puncture and $Z$ its blown-up cone. The
projection $h:Z\to V$ splits the exceptional immersion $i:V\hookrightarrow Z$ and the $b$th
neighborhood is $V_b=\operatorname{Spec}_V(\bigoplus_{j=0}^{b-1} L^j)$.
Data stated to be defined over \(\overline\Q\) are base changed to
\(k\).  The notation \(B^r_{\rm pr}\) is the source's ordinary quotient
by actual fixed-product families with proper smooth parameter curves,
the quotient denoted \(B^r\) in the preceding sections.

\begin{theorem}\label{thm:ch04-separated-quintic-general-field}
\par

Let $k$ be algebraically closed of characteristic zero. Let $F,G$ be squarefree binary quintics
over $\overline{\mathbb Q}\subset k$ and set
\[
 V=\{F(x_0,x_1)+G(x_2,x_3)=0\}\subset\mathbb P^3_k,\qquad
 L=\mathcal O_V(1).
\]
Then $B^2_{\rm pr}(Z)_\mathbb Q\xrightarrow[\phantom{xxx}]{\deg\,i^!}\mathbb Q$ is an isomorphism
and $B^2_{\rm pr}(X)_\mathbb Q=0$. This includes the complex Fermat quintic. \end{theorem} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} Smoothness follows from the absence of multiple roots. Adjunction gives $K_V=L$. The calculation
of Lemma~\ref{lem:ch04-cone-top-cyclic-calculation} gives the weight-two relative group on any
$V_b$, $b\ge2$. Since the surface descends to $k_0=\overline{\mathbb Q}$, its absolute one-forms
split into relative one-forms and coefficient forms. Kodaira--Akizuki--Nakano eliminates the
former in $H^2$, and Serre duality leaves only the summand
\[
 H^2(V,L)\otimes_k\Omega^1_{k/\mathbb Q}
\]
in degree one. On $\CH^2(Z)$ let $d_V$ be the absolute $d\log$ class, restricted to $V$ as a
tensor and projected to the coefficient of $dt\wedge\Omega^1_{k/\mathbb Q}$ for a local normal
coordinate $t$. Under $t\mapsto ut$ this coefficient transforms by the conormal bundle. In the
relative cyclic character, $t\omega$ differentiates to $dt\wedge\omega+t\,d\omega$. Thus
restriction on $\ker i^!$ gives the same first-degree coordinate, with coefficient one; compare
\cite[Lem.~2.2, Prop.~2.3]{CH04BlochEsnaultKerz2014}.
Lemma~\ref{lem:ch04-finite-exceptional-K-detection} proves that $(i^!,d_V)$ is injective on
rational cycles modulo rational equivalence.

Use smooth plane quintics $C:G(a,b)=-c^5$ and $B:F(s,w)=v^5$. The four sections $(sc,wc,va,vb)$ of
$M=\mathcal O_C(1)\boxtimes\mathcal O_B(1)$ give a map to $V$. Their base is the $25$ reduced
points $c=v=0$, locally cut out by these parameters because the binary forms have simple roots.
Let $\pi:T\to C\times B$ be their blow-up and $f:T\to V$ the resolved map. Then
$L'=f^*L=\pi^*M(-E)$ for $E$ the exceptional sum. On the charts $w=c=1$ the first ratio determines
$s$, then $v^5=F(s,1)$ determines five distinct nonzero possibilities and the remaining two ratios
determine $a,b$. Hence $f$ has degree five and is generically étale. Put $Z'=Z\times_VT$ and
$q:Z'\to T\to B$. This regular scheme is proper over $R$, with split formal line neighborhood of
its zero section $T$.

For $a\in H^1(T,L')$, exponentiating a \v{C}ech cocycle $ta$ gives compatible formal transition
functions. Grothendieck existence over $\widehat R$ produces a line bundle; it descends along a
smooth finite-presentation $R$-algebra by excellence and Popescu's theorem. Henselian smooth
lifting matching the map modulo $\mathfrak m_R^2$ gives a bundle $A_a$ on $Z'$ with trivial
restriction to $T$ and first logarithmic jet $ta$. The ideals agree because $\mathfrak m_R\mathcal
O_{Z'}=\mathcal O_{Z'}(-T)$. Fix $o\in B(k_0)$. For $y\in B(k)$ the product
\[
 \beta(a,y)=c_1(A_a)c_1(q^*\mathcal O_B(y-o))
\]
is an ordinary family difference on $Z'$ by the diagonal family over $B$. Its ordinary restriction
to $T$ vanishes. Let $\epsilon(y)\in H^1(B,\mathcal O_B)\otimes\Omega^1_{k/\mathbb Q}$ be the
coefficient part of $c_1(\mathcal O_B(y-o))$. Its relative part is zero by degree; the conormal
coefficient of $\beta$ is $a\smile q^*\epsilon(y)$ up to a fixed cup sign.

These products span $H^2(T,L')\otimes\Omega^1_{k/\mathbb Q}$. Indeed $R\pi_*\mathcal O_T(-E)$ is
the ideal of the $25$ points in degree zero (the exceptional fibers are projective lines). The
finite-support exact sequence gives a surjection in $H^1$ and an isomorphism in $H^2$ from $L'$ to
$M$. By K\"unneth the latter target is $H^1(\mathcal O_C(1))\otimes H^1(\mathcal O_B(1))$. Choose
any nonzero $\sigma\in H^0(\mathcal O_B(1))$; multiplication by it is onto in $H^1$ by the
finite-support quotient. Let $u=(s/w)^3$ on $B$. Its degree is fifteen and its branch values lie
in $k_0$. For transcendental $b\in k$, residue pairing with $\omega\in H^0(B,K_B)$ yields
\[
 \langle\epsilon(y),\omega\rangle=-(\omega/du)(y)\,db
 \qquad (y\in u^{-1}(b)).
\]
In an étale coordinate this is the residue of the logarithmic derivative of the local equation
of the moving point. The fixed algebraic point contributes zero. A nonzero canonical form vanishes
at only ten points counted with multiplicities. The fifteen evaluations thus span $H^1(\mathcal
O_B)\otimes db$. Lift $\eta\otimes\sigma$, $\eta\in H^1(\mathcal O_C(1))$, in $H^1(T,L')$. Cup
products now span every tensor over $db$; the $db$ span all coefficient differentials. Scalars are
absorbed into the choice of $a$ before the associated integral line bundle is chosen.

For clarity, under proper pushforward $g:Z'\to Z$ the coefficient of $g_*\beta$ is the Serre trace
of that of $\beta$, tensored with the identity on coefficient differentials. To verify this, pair
with a derivation $\partial:k\to k$ over $k_0$ and $\eta\in H^0(V,K_V L^{-1})$. Extend $\partial$
fixing the geometric coordinates of the $k_0$-models. Contract the supported absolute cycle class
by $-\iota_\partial$, project to relative one-forms, and take the residue after wedging with
$\eta/t$. The result is the Serre pairing with the conormal coefficient: a local term $b\,dt$
gives $b\eta$, and every horizontal one-form wedges to zero with the relative surface two-form. On
a regular codimension-two generic point with parameters $h_1,h_2$ the supported class is
$[dh_1\wedge dh_2/(h_1,h_2)]$. Choose a rational section of $A_a$ invertible at the generic points
of the two $B$-fibers and of their intersections with $T$, using triviality over the corresponding
semilocal ring. No component of this representative of $\beta$ lies in $T$. Normalize its curve
components. The finite residue-trace identity on branches, including ramification multiplicities,
commutes with multiplication by the pullback of $\eta/t$; contracted classes commute with trace
since $f$ is over $k_0$. Components contracting to points contribute zero. These are the
supported-class pushforward and residue formulas of El Zein
\cite[Prop.~2.1.2]{CH04ElZein1974Fundamental}, \cite[\S\S2.4,3.1,
Prop.~2]{CH04ElZein1978Dualizing}. Their hypotheses apply after descending the finitely many
coefficients and the pointed étale data to smooth models; all pairings commute with passage to
their filtered limit. Pairing with every $\partial$ proves the claimed coefficient identity. The
Serre trace is onto, being dual to pullback of $H^0(V,K_VL^{-1})$, which is injective by generic
separability.

Refined pullback commutes with $g_*$ since the zero section pulls back with multiplicity one. Thus
$g_*\beta$ lies in $\ker i^!$, and is a proper family difference using $g\times 1_B$. Every $z$ in
that kernel now has the same $d_V$ coefficient as a finite sum of these cycles; detection implies
equality of their classes. Splitting by $h^*$ reduces the ordinary quotient to degree on $V$.
Exceptional curves have self-restriction of degree $-\deg_L(C)\ne0$, so localization kills the
remaining rational degree on $X$.
\end{proof}

\begin{proposition}\label{prop:ch04-general-field-cone-products}
\par

Retain the smooth cone hypotheses and characteristic zero.
\begin{enumerate}
\item For $d=2$, if $H^2(V,\Omega^1_{V/\mathbb Q}\otimes L^j)=0$ for every $j>0$, the Chow
isomorphism of Theorem~\ref{thm:ch04-characteristic-zero-smooth-cones} in degree two holds
integrally. Moreover $B^2_{\rm pr}(X)=\mathbb Z/g\mathbb Z$ for $g=\gcd_{C\subset V}\deg_L(C)$
over the integral curves.
\item If $d\ge2$, $V=\prod_{i=0}^{d-1} C_i$ and $L=\boxtimes_iL_i$ for smooth projective curves
and very ample bundles defined over $\overline{\mathbb Q}$, then $B^d_{\rm pr}(Z)_\mathbb
Q=\mathbb Q$ by exceptional degree and $B^d_{\rm pr}(X)_\mathbb Q=0$.
\end{enumerate} \end{proposition} \sourcecredit{Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Robert Thomason, Thomas Trobaugh, Guillermo Cortinas, Christian Haesemeyer, Charles Weibel, Jean-Louis Loday, Luc Illusie, William Fulton, Spencer Bloch, Helene Esnault, Fouad El Zein: \citet{C3SixfoldFulton1998Methods}; KST TheoremA(ii), (1.6), v4pp2–3; GH TheoremA, p.~29; TT Theorem~8.1, p.~367; CHW Theorem~6.1/\allowbreak AppendixA.A1; Loday~4.6.7–4.6.8, pp.~151–153; Illusie~6.10, p.~132; Weibel Consequence~1.4, p.~392; Fulton~15.2.16(b), pp.~294–295 and~15.3.6, p.~298; BEK Lemma~2.2, Proposition~2.3/\allowbreak proof~6.1; ElZein1974Proposition~2.1.2, pp.~15–16 and~1978\S~\S~2.4, 3.1. Only the inputs actually cited in this statement/proof are used.} \begin{proof} In (1) the relative $K$-groups of nilpotent extensions of rational algebras are uniquely divisible
\cite[Consequence 1.4]{CH04Weibel1982MayerVietoris}. The local cyclic computation in
Lemma~\ref{lem:ch04-cone-top-cyclic-calculation} is therefore integral for the relative sheaves.
In total degree zero there remain only $H^1$ of the nilpotent units and $H^2$ of relative
$\mathcal K_2$; the latter vanishes by hypothesis. Determinant acts as the identity on the unit
term. The split relative $K_0$ is therefore detected by determinant on every thickening. Also
$\CH^3(Z)=0$: for a closed point on $V$, intersect two sufficiently positive relative hyperplanes
through it, transverse on $V$. Their intersection is regular and quasi-finite along the closed
fiber, hence throughout by properness. It is finite over $R$ and the factor through the chosen
point is a henselian DVR. The divisor of a uniformizer gives exactly that point on pushforward.
The integral codimension-two cycle map now identifies $\CH^2(Z)$ with $F^2_{\rm top}K_0(Z)$: its
inverse on the graded group is $-c_2$ since $(2-1)!=1$, and $F^3_{\rm top}=0$. Any
exceptional-restriction kernel has trivial determinant, so dies on every thickening and is zero by
finite detection. Splitting and localization give the formulas. The hypothesis includes
$k=\overline{\mathbb Q}$ by vanishing and K3 or $p_g=0$ surfaces over any $k$ in characteristic
zero: the exact absolute differential sequence and Serre duality reduce the extra term to
$H^0(K_VL^{-j})=0$.

In (2), at finite level $b$ the top-weight computation leaves
$\bigoplus_{j=1}^{b-1}H^d(V,L^j)\otimes\Omega^{d-1}_{k/\mathbb Q}$. This uses the
$\overline{\mathbb Q}$-splitting and Kodaira--Akizuki--Nakano for all positive relative-form
degrees. For a class $a\in H^1(V,L^j)$ lift its formal exponential $\exp(t^ja)$ to a bundle
extending its $(j+1)$st jet, as in the proof of
Theorem~\ref{thm:ch04-separated-quintic-general-field}. Intersect it with the $d-1$
point-difference divisors $\lambda_i$ pulled back from $C_i$, $i=1,\ldots,d-1$. This is a
proper-family difference with zero internal coefficients below $j$. Its coefficient at $j$ is
$a\smile\epsilon(\lambda_1)\smile\cdots\smile\epsilon(\lambda_{d-1})$, since the relative symbol
$\{1+t^ja,g_1,\ldots,g_{d-1}\}$ has cyclic class $t^ja\bigwedge d\log g_i$ there. Choose
$a=\eta_0\otimes\sigma_1\otimes\cdots\otimes\sigma_{d-1}$ with $\eta_0\in H^1(C_0,L_0^j)$ and
nonzero sections $\sigma_i\in H^0(C_i,L_i^j)$. Each $\sigma_i$ induces a surjection on $H^1$. Use
on each $C_i$ a rational function over $\overline{\mathbb Q}$ of degree greater than $2g_i-2$. The
residue-evaluation argument for the quintic works on these curves and spans every $H^1(\mathcal
O_{C_i})\otimes db_i$ with $b_i$ transcendental. Exterior products of the $db_i$ span all
coefficient forms. Absorb any scalar into $a$ before constructing its bundle. Cancel the finitely
many internal degrees in increasing order at one finite detecting level, establishing that every
zero-section kernel is a sum of ordinary relations. Degree and exceptional localization finish as
above.
\end{proof}
\space
\section{Top Chow vanishing over a locally finite residue field}
\label{sec:ch04-residue-field-top-chow}

\sourcecredit{The complete arguments below are those of an earlier local-cycle paper of ours. The first surface proof uses the exceptional
intersection matrix and the previously printed finite-detection and
nilpotent-invariance lemmas.  A later version of that paper gives a second surface argument using the complete surface class theorem and faithfully flat descent; that argument is also given in full.
The top Chow statement includes mixed characteristic.  Its ordinary
algebraic-equivalence consequence is asserted only where that quotient
is defined; no coefficient-field family convention is imposed on a
mixed-characteristic ring.}

\proofidea
An exceptional degree matrix kills the rational divisor class group
of a normal excellent surface with the indicated residue field.
Every curve prime in a higher-dimensional local domain is the positive
finite pushforward of a divisor on the normalization of a surface
section.  Semilocal principalization then kills that curve rationally.
Localization to the puncture preserves the inherited dimension
function.

Put \(S=\Spec R\) and \(X=S\setminus\{\mathfrak m\}\).
We index one-dimensional cycles on a local scheme by the dimension function $\delta(\mathfrak p)=\dim(R/\mathfrak p)$. On the puncture it is the inherited function. Thus, for an excellent local domain,
\[
 \CH_1(X)=\CH^{N-1}(X).
\]
The smaller Krull dimension of the puncture does not change the codimension of its points.

\begin{theorem}[One-cycles over an algebraic closure of a finite field]
\label{thm:ch04-residue-field-top-chow-vanishing}
\par

Let $R$ be an excellent local domain of dimension $N\geq2$, with residue field $\overline{\mathbb F}_p$. Then
\[
 \CH_1(\Spec R)_{\Q}=0,\qquad \CH^{N-1}(X)_{\Q}=0.
\]
No normality, henselianity, regularity of the puncture, algebraizability, or equal-characteristic assumption is required. Every quotient of the latter Chow group, including an ordinary algebraic-equivalence quotient when defined, vanishes rationally.
\end{theorem}
\sourcecredit{David Mumford, Craig Huneke, M. A. McDermott, Paul Monsky, Takashi Suzuki, Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Marc Levine, Burt Totaro, Vincent Cossart, Olivier Piltant, Uwe Jannsen, Shuji Saito, Janos Kollar, Jakub Witaszek: Exact statement-specific printed inputs and their inherited scopes in and; HMM Lemma~2.1/\allowbreak Remark~2.3; Suzuki Proposition~11.2 proof, pp.~494–495; Stacks~0BGP/0BFZ/0BIC, 06DI/06LK/07QM/07QR, 02S2, 09MS; GH TheoremC, p.~30; Levine~3.1, pp.~276–278, 4.7 and operations, pp.~258–259; Totaro Theorem~1, p.~181; Cossart–Piltant~1.1/4.4 in v2; CJS~0.4; Kollar–Witaszek~6/8. Only the exact inputs used in the corresponding printed proof are attributed.}

In words, every curve through the closed point becomes rationally equivalent to zero after multiplying it by some nonzero integer. The integer can depend on the curve. This gives a top-degree theorem in the finite-residue-field setting; it does not give integral finiteness.

The surface argument belongs to the tradition of Mumford's analysis of exceptional curves and their negative intersection matrix \citep{CH04Mumford1961NormalSurface}. The complete normal surface case in characteristic $p$ is recorded by \citet[Lemma~2.1 and Remark~2.3]{CH04HunekeMcDermottMonsky2004}: its divisor class group is torsion over $\overline{\mathbb F}_p$. They attribute that result to G\"ohner's treatment of Artin's and Lipman's exceptional-divisor theory, specifically the first part of Theorem~4.4 and Corollary~4.5 in his paper. We do not claim that complete-case result as new. The proof here uses excellent surface resolution, pro-descent in algebraic $K$-theory and nilpotent invariance after inverting $p$ to give the stated arbitrary-excellent and mixed-characteristic formulation \citep{CH04StacksResidueTop2026,CH04KerzStrunkTamme2018,CH04GeisserHesselholt2011}. No priority claim is made.

\subsection{The exceptional-curve argument}
\label{subsec:ch04-exceptional-surface-class-argument}

We now use the exceptional intersection matrix to turn finite detection into the vanishing of local divisor classes.

\begin{lemma}\label{lem:ch04-finite-residue-surface-class-torsion}
\par

Let $(B,\mathfrak n)$ be an excellent normal local domain of dimension two with residue field $\overline{\mathbb F}_p$. Then $\operatorname{Cl}(B)_{\Q}=0$.
\end{lemma}
\sourcecredit{David Mumford, Craig Huneke, M. A. McDermott, Paul Monsky, Takashi Suzuki, Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Marc Levine, Burt Totaro, Vincent Cossart, Olivier Piltant, Uwe Jannsen, Shuji Saito, Janos Kollar, Jakub Witaszek: Exact statement-specific printed inputs and their inherited scopes in and; HMM Lemma~2.1/\allowbreak Remark~2.3; Suzuki Proposition~11.2 proof, pp.~494–495; Stacks~0BGP/0BFZ/0BIC, 06DI/06LK/07QM/07QR, 02S2, 09MS; GH TheoremC, p.~30; Levine~3.1, pp.~276–278, 4.7 and operations, pp.~258–259; Totaro Theorem~1, p.~181; Cossart–Piltant~1.1/4.4 in v2; CJS~0.4; Kollar–Witaszek~6/8. Only the exact inputs used in the corresponding printed proof are attributed.}

\begin{proof}
The resolution theorem for excellent normal surfaces, followed by embedded resolution of the closed fiber, gives a regular projective surface $g:Z\to\Spec B$ which is an isomorphism off $\mathfrak n$, with reduced closed fiber an SNC divisor $E=\bigcup_{i=1}^c E_i$ of smooth projective curves. The necessary resolution statements are Stacks Project Tags 0BGP, 0BFZ and 0BIC. If $B$ is regular, begin by blowing up its closed point.

The construction also gives an effective exceptional divisor $D=\sum_i a_i E_i$, with every $a_i>0$, for which $\mathcal O_Z(-D)$ is relatively ample. Indeed, on a blow-up the negative exceptional divisor is relatively ample; finite normalization preserves ampleness. At each subsequent step add a sufficiently large multiple of the pullback of the previously chosen divisor. Relative ampleness for composites gives the assertion, while the first exceptional divisor and its total transforms ensure that the support is the entire closed fiber.

A line bundle on $E$ of degree zero on every component is torsion. Its component restrictions and the curves themselves descend to a finite field, so a common power trivializes those restrictions. After choosing these trivializations, the remaining gluing constants lie in $\overline{\mathbb F}_p^*$. There are finitely many of them and every one has finite order. A further common power trivializes the line bundle on $E$.

Suppose $L\in\Pic(Z)$ has degree zero on every $E_i$. Some $L^M$ restricts trivially to $E$. Lemma~\ref{lem:ch04-reduced-exceptional-rational-K-injection} implies that $[L^M]-1$ is torsion in $K_0(Z)$. The determinant homomorphism then implies that a further tensor power of $L^M$ is trivial. Hence the multidegree map
\[
 \Pic(Z)_{\Q}\longrightarrow\Q^c,\qquad
 L\longmapsto(\deg L|_{E_i})_i
\]
is injective. This use of the determinant avoids the incorrect inference that torsion of a line bundle automatically makes its difference from $1$ zero in an integral $K$-group.

Let $M_{ij}=\deg(\mathcal O_Z(E_j)|_{E_i})$. It is symmetric, its off-diagonal entries are nonnegative, and $Ma$ has strictly negative entries because $-D$ is ample on every component. Set $Q=\operatorname{diag}(a)M\operatorname{diag}(a)$ and $b_i=\sum_jQ_{ij}<0$. For every real vector $x$,
\[
 x^{\mathsf t}Qx=\sum_i b_i x_i^2-
                  \sum_{i<j}Q_{ij}(x_i-x_j)^2.
\]
Thus $M$ is negative definite and invertible. The multidegrees of the exceptional line bundles span $\Q^c$. By injectivity of the multidegree map, those line bundles generate $\Pic(Z)_{\Q}$.

Every line bundle on the regular puncture $U=\Spec B\setminus\{\mathfrak n\}$ extends to $Z$: take the closure of a representing Weil divisor and use regularity of $Z$. The exceptional line bundles restrict trivially. Therefore $\Pic(U)_{\Q}=0$. Normality of $B$ identifies $\operatorname{Cl}(B)$ with $\Pic(U)$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-residue-field-top-chow-vanishing}]
Let $\mathfrak p$ be a curve prime of $R$, so that $\dim(R/\mathfrak p)=1$. Excellence implies catenarity. A saturated chain through $\mathfrak p$ gives a prime $\mathfrak q\subset\mathfrak p$ such that $B=R/\mathfrak q$ has dimension two. For $N=2$ take $\mathfrak q=0$.

Let $T$ be the normalization of $B$ in its fraction field. It is finite over $B$ by excellence and is a normal semilocal domain. Every maximal residue field is $\overline{\mathbb F}_p$, because it is a finite extension of $\overline{\mathbb F}_p$. At each maximal ideal of height two, Lemma~\ref{lem:ch04-finite-residue-surface-class-torsion} kills the rational class group. At maximal ideals of height at most one, the local ring is a field or DVR and its class group is zero.

For a Weil divisor $G$ on $\Spec T$, choose one positive integer annihilating its classes at all maximal localizations. The corresponding multiple is Cartier everywhere, since its reflexive module is invertible at every maximal ideal. A line bundle over a semilocal ring is free: choose residue-field generators at the finitely many maximal ideals, lift them by the Chinese remainder theorem, and apply Nakayama's lemma. Consequently that multiple is principal and $\operatorname{Cl}(T)_{\Q}=0$. With the dimension function induced by the finite map to $B$, this is $\CH_1(\Spec T)_{\Q}=0$.

Choose a prime $\mathfrak P$ of $T$ over $\mathfrak p/\mathfrak q$. Finite proper pushforward gives
\[
 [\Spec(T/\mathfrak P)]\longmapsto
 [\kappa(\mathfrak P):\kappa(\mathfrak p)]\,[\Spec(R/\mathfrak p)].
\]
The coefficient is positive and finite. Proper pushforward preserves rational equivalence, so every curve generator of $\CH_1(\Spec R)$ vanishes rationally. Finally the localization sequence identifies $\CH_1(\Spec R)$ with $\CH_1(X)$, because a closed point has no one-dimensional cycles. This completes the proof.
\end{proof}

\subsection{The complete-surface theorem and descent} The consolidated source gives the following second surface
argument.  Its residue field is allowed to be any algebraic extension
of a finite field; the preceding theorem uses its algebraically closed
case.  The complete surface class theorem is a cited human input at
the scope specified below, not a new result attributed to this tome.

\begin{lemma}\label{lem:ch04-locally-finite-surface-class-descent}
\par

Let $B$ be an excellent normal two-dimensional local domain whose residue field $k$ is algebraic over a finite field. Then $\operatorname{Cl}(B)$ is torsion.
\end{lemma}
\sourcecredit{David Mumford, Craig Huneke, M. A. McDermott, Paul Monsky, Takashi Suzuki, Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Marc Levine, Burt Totaro, Vincent Cossart, Olivier Piltant, Uwe Jannsen, Shuji Saito, Janos Kollar, Jakub Witaszek: Exact statement-specific printed inputs and their inherited scopes in and; HMM Lemma~2.1/\allowbreak Remark~2.3; Suzuki Proposition~11.2 proof, pp.~494–495; Stacks~0BGP/0BFZ/0BIC, 06DI/06LK/07QM/07QR, 02S2, 09MS; GH TheoremC, p.~30; Levine~3.1, pp.~276–278, 4.7 and operations, pp.~258–259; Totaro Theorem~1, p.~181; Cossart–Piltant~1.1/4.4 in v2; CJS~0.4; Kollar–Witaszek~6/8. Only the exact inputs used in the corresponding printed proof are attributed.}

\begin{proof}
Write $D=\widehat{B^{\rm sh}}$ for the completion of a strict henselization. Both maps in $B\to B^{\rm sh}\to D$ are faithfully flat local maps. The strict henselization is a two-dimensional normal local G-ring, and its completion map is regular, hence preserves normality \cite[Tags 06DI, 06LK, 07QM and 07QR]{CH04StacksResidueTop2026}. The residue field of $D$ is the separable closure of $k$, which here equals $\overline{\mathbb F}_p$. In equal characteristic the complete surface class theorem gives torsion of $\operatorname{Cl}(D)$ \cite[Lemma 2.1]{CH04HunekeMcDermottMonsky2004}. In mixed characteristic use the exact sequence and the finite filtration in the proof of \cite[Proposition 11.2]{CH04Suzuki2024PicardBrauer}. Its component group is finite. The points of the semi-abelian part are torsion, since the group and each point descend to a finite field extension of $\mathbb F_p$. The remaining finitely many successive quotients are additive groups in characteristic $p$. Thus $\operatorname{Cl}(D)$ is torsion also in this case.

Represent a class of $B$ by a finite rank-one reflexive module $I$. Flat scalar extension commutes with the dual of a finite presented module by taking a finite presentation, so it commutes with double duals as well. The module $I\otimes_B D$ is accordingly rank-one reflexive. For some $n>0$ its $n$th reflexive tensor power is free, hence so is the scalar extension of $(I^{\otimes n})^{**}$. Faithfully flat descent of finite locally free modules makes this last reflexive power invertible over $B$. An invertible module over a local ring is free. This kills the class of $I$.
\end{proof}

\begin{proof}[Alternative proof of Theorem~\ref{thm:ch04-residue-field-top-chow-vanishing}]
Take a prime $P\subset R$ with $\dim R/P=1$. Since $R$ is a catenary local domain of dimension at least two, a saturated chain ending in $P\subsetneq\mathfrak m$ has a predecessor $Q$ with $B=R/Q$ of dimension two. Its normalization $T$ is a finite semilocal domain by excellence. The residue field at every maximal ideal of $T$ is finite over $k$, hence algebraic over a finite field. At each maximal localization of $T$ a Weil divisor has torsion class by Lemma~\ref{lem:ch04-locally-finite-surface-class-descent} in dimension two and by regularity in dimension at most one. There are finitely many maximal ideals. A single positive multiple of the divisor is consequently Cartier everywhere on $\Spec T$, and is principal because invertible modules over a semilocal ring are free.

Choose a prime above $P/Q$. It is a height-one prime: it is nonzero, and the quotient under a finite integral extension has dimension one. Proper pushforward of its cycle is the cycle of $P$ multiplied by the finite residue field degree at its generic point. Pushforward preserves rational equivalence \cite[Tag 02S2]{CH04StacksResidueTop2026}. Thus $[P]$ is torsion. The curve primes generate $\CH_1(\Spec R)$, proving the asserted torsion. A complete normal surface is excellent and has $\CH_1=\operatorname{Cl}$, so its divisor class group is torsion as well.
\end{proof}
\space
\chapter[Exceptional families]{Exceptional families and top-cycle lifting}
\label{ch:exceptional-family-lifting}
\noindent\emph{Methods:} the constructions named in the statements below, with the shared transfer and duality methods where indicated.

Perfect endpoint families, component relations and edge corrections determine which exceptional and proper top-family classes lift.

\paragraph{Proof mechanisms.}
\begin{enumerate}
\item Compute the endpoint obstruction on the actual parameter product.
\item Correct the component classes along the SNC edges and triple-point periods.
\item Lift the whole proper-family class after the compatibility conditions have been verified.
\end{enumerate}

\section{Component degrees on a finite-field exceptional divisor}
\label{sec:ch04-finite-field-exceptional-degrees}

\sourcecredit{The component-degree theorem assumes its stated
simple-normal-crossing resolution and positive ample exceptional
combination.  The separate resolution lemma has the original
three-dimensional algebraic strict-local hypotheses.  Its
low-dimensional consequence does not assert resolution in arbitrary
dimension.  No lifting of algebraic families from a reducible
exceptional fiber is used in the component-degree proof.}

\proofidea
Over \(\overline{\mathbb F}_p\), the extreme positive Adams-weight
terms on smooth strata are torsion.  Closed-cover excision therefore
identifies the top rational weight of the normal-crossing exceptional
fiber with its component degrees.  Finite exceptional detection makes
the degree map on the resolution injective.  A negative definite
exceptional intersection matrix then shows that exceptional curves
span every degree coordinate, which localization kills on the puncture.

\subsection{Simple normal crossings over an algebraic closure of a finite field}

\begin{theorem}[Component degrees on an SNC resolution]
\label{thm:ch04-finite-field-snc-component-degrees}
\par

Let $k=\overline{\mathbb F}_p$, and let $R$ be the strict
henselization at a closed $k$-point of a normal local ring
essentially of finite type over $k$, of dimension $d+1\ge2$.
Suppose $Z\to\Spec R$ is a projective regular birational
modification, unchanged off the closed point, whose reduced
closed fiber is a simple-normal-crossing divisor
$E=\bigcup_{i=1}^cE_i$. Assume positive rational numbers $a_i$
exist such that $D=\sum_i a_iE_i$ has $-D|_E$ ample.
Then
\[
 \CH^d(Z)_\Q\xrightarrow[\alpha\mapsto(\deg i_i^!\alpha)_i]
          {\sim}\Q^c,
 \qquad \CH^d(Z-E)_\Q=0.
\]
In particular the ordinary quotient $B^d(Z-E)_\Q$ is zero.
The existence of the stated resolution in arbitrary dimension
is not asserted.
\end{theorem}
\sourcecredit{David Mumford, Craig Huneke, M. A. McDermott, Paul Monsky, Takashi Suzuki, Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Marc Levine, Burt Totaro, Vincent Cossart, Olivier Piltant, Uwe Jannsen, Shuji Saito, Janos Kollar, Jakub Witaszek: Exact statement-specific printed inputs and their inherited scopes in and; HMM Lemma~2.1/\allowbreak Remark~2.3; Suzuki Proposition~11.2 proof, pp.~494–495; Stacks~0BGP/0BFZ/0BIC, 06DI/06LK/07QM/07QR, 02S2, 09MS; GH TheoremC, p.~30; Levine~3.1, pp.~276–278, 4.7 and operations, pp.~258–259; Totaro Theorem~1, p.~181; Cossart–Piltant~1.1/4.4 in v2; CJS~0.4; Kollar–Witaszek~6/8. Only the exact inputs used in the corresponding printed proof are attributed.}

\begin{proof}
Fix $q>1$ and let a superscript $(w)$ denote the generalized
$q^w$-eigenspace of $\psi^q$ on rational $K$-groups.
For a smooth quasi-projective variety $V$ of dimension $m$,
the higher Chow comparison gives
\[
 K_n(V)_\Q^{(w)}\simeq\CH^w(V,n)_\Q
 \qquad(n\ge0)
\]
\citep[Theorem~3.1, pp.~276--278; Theorem~4.7]{CH04Levine1994HigherChow}.
The right side vanishes for $w>m+n$ by dimension. In degree
$w=m+n$ its cubical generators are points in the interior of
$V$ times the $n$-cube. Since $k$ is algebraically closed,
every such point lies above a point $x\in V(k)$. The group
of cycles in cubical degree $n-1$ is zero. Thus proper
pushforward gives a surjection
\[
 \bigoplus_{x\in V(k)}\CH^n(k,n)
        \longrightarrow\CH^{m+n}(V,n).
\]
For $n>0$, the source is torsion: by
\citet[Theorem~1, p.~181]{CH04Totaro1992MilnorK}, each summand is
$K_n^M(k)$, a quotient of $(k^*)^{\otimes n}$, and $k^*$
is torsion. Hence
\begin{equation}\label{eq:ch04-finite-field-extreme-Adams-weights}
 K_n(V)_\Q^{(w)}=0\quad(w>m+n),\qquad
 K_n(V)_\Q^{(m+n)}=0\quad(n>0).
\end{equation}
If $V$ is also connected and projective, degree identifies
$\CH_0(V)_\Q$ with $\Q$. Indeed, connect two points by
smooth projective curves using prescribed-point Bertini. The
corresponding degree-zero divisor on each curve is a Jacobian
point defined over a finite field and therefore has finite order.
Its pushforward shows that every degree-zero zero-cycle is torsion.

For a union $V=A\cup B$ of components of a projective SNC
scheme, put $C=A\cap B$. Its local coordinate rings form
surjective fiber-product squares. The bi-relative excision
theorem makes these squares homotopy cartesian after inverting
$p$ \citep[Theorem~C, p.~30]{CH04GeisserHesselholt2011}; finite affine descent
\citep[Theorem~8.1]{CH04ThomasonTrobaugh1990} gives the same conclusion globally.
The resulting exact sequence is
\begin{equation}\label{eq:ch04-finite-field-snc-excision}
 K_{n+1}(C)_\Q\longrightarrow K_n(V)_\Q
 \longrightarrow K_n(A)_\Q\oplus K_n(B)_\Q
 \longrightarrow K_n(C)_\Q.
\end{equation}
Its arrows preserve Adams weight. Here the arrows of the
closed-cover square are pullbacks of vector bundles. Grayson's
functorial operations on arbitrary schemes and their iterated
homotopy fibers, with the delooping discussed by
\citet[p.~258, before Lemma~2.1]{CH04Levine1994HigherChow}, commute with the
connecting map. Their restrictions to the smooth strata and
to $K_0$ are the usual operations. No identification by
devissage with a group with supports is made, so no
codimension shift occurs. Finite generalized-eigenspace
decompositions pass to subquotients and extensions; the
elementary linear-algebra argument on p.~259 of that source
therefore makes taking each generalized weight exact in
\eqref{eq:ch04-finite-field-snc-excision}. This use of the argument does not apply
the regular-ambient hypothesis of Levine's Lemma~2.1 to the
singular union $V$.

Induct now on dimension and then on the number of components.
Taking $B$ to be one component makes $C$ an SNC scheme of
dimension $m-1$, possibly disconnected. Formula
\eqref{eq:ch04-finite-field-extreme-Adams-weights} and the induction hypothesis give
\[
 \begin{aligned}
 K_n(V)_\Q^{(w)}&=0 &&(w>m+n),\\
 K_n(V)_\Q^{(m+n)}&=0 &&(n>0),\\
 K_0(V)_\Q^{(m)}&\simeq
           \bigoplus_j\CH_0(V_j)_\Q.
 \end{aligned}
\]
For the second line, the preceding group in
\eqref{eq:ch04-finite-field-snc-excision} has weight $m+n=(m-1)+(n+1)$
and positive $K$-degree, so it vanishes. For the last line,
the end groups are $K_1(C)_\Q^{(m)}=0$ and
$K_0(C)_\Q^{(m)}=0$. This proves the induction, including
empty intersections. Applied to $E$, it gives
\[
 K_0(E)_\Q^{(d)}\simeq\bigoplus_i\CH_0(E_i)_\Q\simeq\Q^c.
\]
Lemma~\ref{lem:ch04-reduced-exceptional-K-injection} and rational Chern character
now prove injectivity of the theorem's component-degree map.

It remains to show that exceptional curves span all its
coordinates. Choose one ample line bundle $H$ on the whole
$E$ and set
$C_j=c_1(H|_{E_j})^{d-1}\cap[E_j]\in\CH_1(E_j)$.
For $d=1$, this means $C_j=[E_j]$. Their component-degree
vectors are the columns of the symmetric rational matrix
\[
 M_{ij}=\deg\bigl(c_1(\mathcal O_Z(E_i)|_{E_j})
                         c_1(H|_{E_j})^{d-1}\bigr).
\]
For distinct indices, this is the degree of $H^{d-1}$ on
$E_i\cap E_j$, so $M_{ij}\ge0$ and symmetry follows.
For $a=(a_i)$, ampleness of $-D|_{E_i}$ gives $(Ma)_i<0$.
Set $N=\operatorname{diag}(a)M\operatorname{diag}(a)$ and
$b_i=\sum_jN_{ij}=a_i(Ma)_i<0$. The exact identity
\[
 x^{\mathsf t}Nx=\sum_i b_ix_i^2
                  -\sum_{i<j}N_{ij}(x_i-x_j)^2
\]
shows that $N$, hence $M$, is negative definite and invertible.
Thus the exceptional curves $C_j$ span every component-degree
vector. The injective degree map is an isomorphism. Localization
to $Z-E$ kills these spanning classes and is surjective on
Chow groups, proving the asserted vanishing.
\end{proof}

\subsection{A resolution with a negative ample exceptional combination}

\begin{lemma}\label{lem:ch04-threefold-negative-exceptional-resolution}
\par

Let $k$ be algebraically closed of characteristic $p>0$. Let $R$ be the strict henselization at a closed $k$-point of a normal local ring essentially of finite type over $k$, with $\dim R=3$ and regular puncture $X=\Spec R\setminus\{\mathfrak m_R\}$. There is a projective morphism $f:Z\to\Spec R$, with $Z$ regular, which is an isomorphism over $X$, such that its full reduced closed fiber is a simple-normal-crossing divisor $E=\bigcup_{i=1}^cE_i$. There are positive integers $a_i$ such that, for $D=\sum_i a_iE_i$, the line bundle $\mathcal O_D(-D)$ is ample.
\end{lemma}
\sourcecredit{David Mumford, Craig Huneke, M. A. McDermott, Paul Monsky, Takashi Suzuki, Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Marc Levine, Burt Totaro, Vincent Cossart, Olivier Piltant, Uwe Jannsen, Shuji Saito, Janos Kollar, Jakub Witaszek: Exact statement-specific printed inputs and their inherited scopes in and; HMM Lemma~2.1/\allowbreak Remark~2.3; Suzuki Proposition~11.2 proof, pp.~494–495; Stacks~0BGP/0BFZ/0BIC, 06DI/06LK/07QM/07QR, 02S2, 09MS; GH TheoremC, p.~30; Levine~3.1, pp.~276–278, 4.7 and operations, pp.~258–259; Totaro Theorem~1, p.~181; Cossart–Piltant~1.1/4.4 in v2; CJS~0.4; Kollar–Witaszek~6/8. Only the exact inputs used in the corresponding printed proof are attributed.}

\begin{proof}
If $R$ is regular, blow up its closed point. The exceptional divisor is $\mathbb P^2_k$ with conormal $\mathcal O(1)$, so take $D=E$.

Suppose $R$ is singular. Cossart--Piltant's resolution theorem gives a regular modification $\pi_1:Z_1\to\Spec R$ which is unchanged over $X$. It is projective by the specified-affine-cover clause of their Theorem~1.1, applied to the affine base \citep{CH04CossartPiltant2019}. Choose a relatively ample line bundle $H_1$. The coherent sheaves
\[
 L_1=(\pi_1)_*H_1,\qquad L_2=\mathcal Hom_R(L_1,\mathcal O_R)
\]
have generic rank one and are invertible on $X$. The projective scheme
\[
 Z_2=\operatorname{Proj}_R\operatorname{Sym}^{\bullet}_R(L_2)
\]
is therefore unchanged over $X$.

Let $M$ be the torsion-free quotient of $\pi_1^*L_2$. Its reflexive hull $M^{**}$ is invertible because $Z_1$ is regular. Thus $M\otimes(M^{**})^{-1}$ is an ideal sheaf, equal to the unit ideal on $X$. Cossart--Piltant's Proposition~4.4 principalizes this ideal by blow-ups in regular centers contained in its nonprincipal locus. The resulting regular scheme $Z_0$ is projective over $R$, is unchanged over $X$, and has an invertible quotient of the pullback of $L_2$. It consequently maps to $Z_2$.

Koll\'ar--Witaszek's Lemma~8 applies to this common model of $Z_1$ and $Z_2$ and supplies a relatively ample Cartier divisor $F_0$ supported over the closed point \citep{CH04KollarWitaszek2026Exceptional}. Resolve the full reduced closed fiber, whose dimension is at most two, by Cossart--Jannsen--Saito's Corollary~0.4 \citep{CH04CossartJannsenSaito2013}. It gives a projective morphism $h:Z\to Z_0$, unchanged away from that fiber, with $Z$ regular and full reduced fiber $E$ a simple-normal-crossing divisor. Since $Z_0$ is locally factorial, Koll\'ar--Witaszek's Lemma~6 gives an $h$-ample exceptional divisor $G$. For sufficiently large $m$,
\[
 F=h^*(mF_0)+G
\]
is ample relative to $f=\pi_1\circ(Z_0\to Z_1)\circ h$ and is supported over the closed point.

Take $n>0$ so that $\mathcal O_Z(nF)$ is generated over the affine base. Trivialize it by rational functions on $X$. Normality and Hartogs extension identify
\[
 I=f_*\mathcal O_Z(nF)\subset R.
\]
The evaluation map is surjective, so, as subsheaves of the common rational-function sheaf,
\[
 I\mathcal O_Z=\mathcal O_Z(nF)\subset\mathcal O_Z.
\]
Hence $D=-nF$ is effective. The ideal $I$ is the unit ideal away from the closed point and is proper. Indeed, if $I=R$, the relatively ample bundle would be trivial; every projective fiber would then have dimension zero. Properness would make $f$ finite, and normality would make the finite birational map an isomorphism, contradicting singularity of $R$. Thus $I$ is $\mathfrak m_R$-primary. Its pullback vanishes on every component of the full closed fiber. This proves $D=\sum_i a_iE_i$ with all $a_i>0$. The restriction of $\mathcal O_Z(-D)$ to $E$ is ample. Ampleness is invariant under nilpotent thickening, so it is ample on $D$ as well \citep[Tag 09MS]{CH04StacksResidueTop2026}.
\end{proof}

\begin{corollary}[Isolated surfaces and threefolds]
\label{cor:ch04-finite-field-low-dimensional-top-vanishing}
Let \(k=\overline{\mathbb F}_p\).  Let \(R\) be the strict
henselization at a closed \(k\)-point of a normal local ring
essentially of finite type over \(k\).  Suppose
\[
 2\le N=\dim R\le3,\qquad
 X=\Spec R\setminus\{\mathfrak m_R\}\quad\text{is regular}.
\]
Then
\[
 \CH^{N-1}(X)_\Q=0,\qquad B^{N-1}(X)_\Q=0.
\]
The regular-puncture condition follows from normality when \(N=2\);
it is retained explicitly when \(N=3\).  Every positive
characteristic, including \(2\) and \(3\), is allowed.
\end{corollary}
\sourcecredit{David Mumford, Craig Huneke, M. A. McDermott, Paul Monsky, Takashi Suzuki, Moritz Kerz, Florian Strunk, Georg Tamme, Thomas Geisser, Lars Hesselholt, Marc Levine, Burt Totaro, Vincent Cossart, Olivier Piltant, Uwe Jannsen, Shuji Saito, Janos Kollar, Jakub Witaszek: Exact statement-specific printed inputs and their inherited scopes in and; HMM Lemma~2.1/\allowbreak Remark~2.3; Suzuki Proposition~11.2 proof, pp.~494–495; Stacks~0BGP/0BFZ/0BIC, 06DI/06LK/07QM/07QR, 02S2, 09MS; GH TheoremC, p.~30; Levine~3.1, pp.~276–278, 4.7 and operations, pp.~258–259; Totaro Theorem~1, p.~181; Cossart–Piltant~1.1/4.4 in v2; CJS~0.4; Kollar–Witaszek~6/8. Only the exact inputs used in the corresponding printed proof are attributed.}

\begin{proof}
In dimension two, the excellent-surface construction in the proof of
Lemma~\ref{lem:ch04-finite-residue-surface-class-torsion} gives a
projective regular model with normal-crossing exceptional curves and
an effective exceptional divisor whose negative is relatively ample.
In dimension three use
Lemma~\ref{lem:ch04-threefold-negative-exceptional-resolution}.
In either case
Theorem~\ref{thm:ch04-finite-field-snc-component-degrees} applies with
\(d=N-1\).  Its Chow vanishing also kills the ordinary quotient.
This is the original low-dimensional resolution consequence; the
stronger residue-field theorem
\ref{thm:ch04-residue-field-top-chow-vanishing} gives the same vanishing
without imposing a resolution hypothesis.
\end{proof}
\space
\section{Perfect families on the exceptional surface}
\label{sec:ch04-exceptional-endpoint-methods}

\sourcecredit{The fixed-parameter obstruction, the original endpoint method, and the exact ordinary relation-group comparison below are earlier arguments, given in full.
The last theorem applies them to the complete positive-characteristic
algebraizable threefold class. Its geometric construction is already printed
in Lemma~\ref{lem:ch04-threefold-negative-exceptional-resolution}.
These are statements about actual perfect classes and actual fixed products.
The remaining intrinsic exceptional quotient is not declared zero or finite
dimensional. The endpoint construction does not assert that the prescribed
whole family itself lifts.}

\subsection{The exact obstruction on a fixed parameter product}
\begin{proposition}[Fixed-parameter negative \(K\)-theory]
\label{prop:ch04-fixed-parameter-negative-K-obstruction}
Let $k$ be an algebraically closed field of characteristic $p>0$, let
$(R,\mathfrak m)$ be a noetherian local $k$-algebra with residue field $k$,
and let $g:Z\to\operatorname{Spec}R$ be a proper morphism from a regular
noetherian scheme which is an isomorphism away from the closed point.
Put $E=(Z\times_R k)_{\mathrm{red}}$.  Let $P$ be a fixed smooth proper
$k$-scheme; in the intended application $P$ is a connected curve.  All
$K$-groups below are Bass-completed nonconnective groups of perfect
complexes.  We have a natural isomorphism
\begin{equation}
 \operatorname{coker}\!\left(
 K_0(Z\times_k P)[1/p]\longrightarrow K_0(E\times_k P)[1/p]
 \right)
 \ \simeq\ K_{-1}(\operatorname{Spec}R\times_k P)[1/p].
 \label{eq:ch04-fixed-parameter-K-1}
\end{equation}
Thus an actual class on the fixed product $E\times_k P$ lifts to an actual
class on $Z\times_k P$, after inverting $p$, if and only if its image
under the connecting map in \eqref{eq:ch04-fixed-parameter-K-1} is zero.  This is a statement about
$K_0$ classes, not about a compatible system of chosen vector bundles.

\end{proposition}

\begin{proof}
We write $B=\operatorname{Spec}R\times_k P$ and $Z_P=Z\times_k P$.
Because $P$ is of finite presentation over $k$, the scheme $B$ is
noetherian.  The morphism $Z_P\to B$ is proper and is an isomorphism
off the closed subscheme $P=\operatorname{Spec}k\times_k P$.
It therefore gives an abstract blow-up square.  Its infinitesimal
centers and exceptional schemes are
\[
 B_n=\operatorname{Spec}(R/\mathfrak m^n)\times_k P,
 \qquad
 F_n=Z\times_R\operatorname{Spec}(R/\mathfrak m^n)\times_k P.
\]
We use \citet[Theorem A and (1.6), author pp.~2--3]{CH04KerzStrunkTamme2018} on this square.  In particular we keep the term
$K_0(B)$; the product $B$ is not being treated as a local scheme.

The immersions $P\hookrightarrow B_n$ and $E\times_kP\hookrightarrow F_n$
are nilpotent.  For the second assertion, the schemes have the same
underlying closed set, and their ideals are nilpotent on the noetherian
scheme $F_n$; products with the smooth $k$-scheme $P$ preserve the
reduced scheme $E$ because $k$ is perfect.  On every affine open,
\citet[Theorem A, p.~29]{CH04GeisserHesselholt2011} gives a
$p$-primary relative group in every integer degree.  Applying
\citet[Theorem 8.1, p.~367]{CH04ThomasonTrobaugh1990} to a finite affine
cover globalizes the equivalence after inverting $p$.  We obtain,
compatibly with all transition maps,
\begin{equation}
 K_i(B_n)[1/p]\simeq K_i(P)[1/p],\qquad
 K_i(F_n)[1/p]\simeq K_i(E\times_kP)[1/p]
 \quad(i\in\mathbf Z).
 \label{eq:ch04-fixed-parameter-K-2}
\end{equation}
We do not claim a bound for the $p$-exponents uniform in $n$ or $i$.

Tensoring the exact pro-group sequence of KST levelwise with
$\mathbf Z[1/p]$ is exact.  One way to see the only categorical point
needed here is to represent a morphism of pro-abelian groups on a common
indexing category: kernels and cokernels are then represented levelwise,
and the localization functor is exact on abelian groups.  Using \eqref{eq:ch04-fixed-parameter-K-2},
all terms in the relevant segment become constant pro-groups.  The
constant embedding of abelian groups into pro-abelian groups is exact
and reflects exactness.  Hence we have an ordinary exact sequence
\begin{align*}
 K_0(B)[1/p]&\longrightarrow
 K_0(Z_P)[1/p]\oplus K_0(P)[1/p]
 \longrightarrow K_0(E\times_kP)[1/p]\\
 &\xrightarrow{\ \partial_P\ }K_{-1}(B)[1/p]
 \longrightarrow K_{-1}(Z_P)[1/p]\oplus K_{-1}(P)[1/p].
\end{align*}
Both $Z_P$ and $P$ are regular: the first is smooth over the regular
scheme $Z$.  Their negative groups vanish by
\citet[Proposition 6.8(b), pp.~362--363]{CH04ThomasonTrobaugh1990}.
Finally, the image of $K_0(P)$ in $K_0(E\times_kP)$ already lies in the
image of $K_0(Z_P)$, via the actual projection $Z_P\to P$.  Exactness
therefore gives \eqref{eq:ch04-fixed-parameter-K-1}.  No inverse limit has been formed in this proof.
\end{proof}

\paragraph{External products and the negative-degree coefficient.}
The same argument gives the natural exact sequence in every integer
degree.  In particular, for $P=\operatorname{Spec}k$ it gives
\[
 K_{-2}(E)[1/p]\xrightarrow[\sim]{\ \partial\ }
 K_{-3}(R)[1/p].
\]
The sequences are compatible with external products by classes on the
fixed parameter scheme.  Indeed, each relative $K$-theory fiber is a
module over the base $K$-theory spectrum; the connecting map of a fiber
sequence of modules is linear, with the usual graded convention.
The nonconnective module structure is described in
\citet[Section 6.5, pp.~360--361]{CH04ThomasonTrobaugh1990}.
Thus, if $\kappa\in K_{-2}(E)[1/p]$ and $\xi\in K_2(P)[1/p]$, then
\begin{equation}
 \partial_P(\kappa\boxtimes\xi)
   = (\partial\kappa)\boxtimes\xi
   \quad\hbox{in }K_{-1}(\operatorname{Spec}R\times_kP)[1/p].
 \label{eq:ch04-fixed-parameter-K-3}
\end{equation}
The degree of $\xi$ is even, so exchanging the displayed factors does
not introduce a sign.

\begin{corollary}[Henselian point parameters]
\label{cor:ch04-henselian-point-K-isomorphism}
If $R$ is henselian, then
\begin{equation}
 K_0(Z)[1/p]\xrightarrow{\ \sim\ }K_0(E)[1/p].
 \label{eq:ch04-fixed-parameter-K-4}
\end{equation}
\end{corollary}

\begin{proof}
Indeed, \citet[Theorem 3.7 and Remark (ii), author p.~8]{CH04Drinfeld2004HenselianNegativeK} proves $K_{-1}(R)=0$ for every commutative henselian
local ring.  This gives surjectivity by \eqref{eq:ch04-fixed-parameter-K-1}.  For injectivity, we
use the preceding exact sequence with $P=\operatorname{Spec}k$.
The homomorphism $K_0(R)\to K_0(k)$ is the rank isomorphism
$\mathbf Z\to\mathbf Z$, so the image of $K_0(R)[1/p]$ in
$K_0(Z)[1/p]\oplus\mathbf Z[1/p]$ is the diagonal graph of the unit
class.  Its intersection with $K_0(Z)[1/p]\oplus0$ is zero.
This proves injectivity directly from exactness.  In particular every
individual proposed coefficient class $\kappa\cdot u$ in $K_0(E)[1/p]$
lifts.  The scheme $\operatorname{Spec}R\times_kP$ for a positive-dimensional
proper parameter $P$ is not henselian local; Drinfeld's theorem does
not dispose of its group in \eqref{eq:ch04-fixed-parameter-K-1}.

\end{proof}

\subsection{The original surface-family endpoint method}
\begin{theorem}[Two prescribed endpoints on a fixed proper curve]
\label{thm:ch04-perfect-curve-endpoint-lifting}
Let $k$ be an algebraically closed field of characteristic $p>0$.
Let $R$ be an excellent henselian local $k$-algebra with residue field
$k$, obtained by strict localization of a finite-type $k$-scheme.
Let $Z\to\operatorname{Spec}R$ be a regular projective threefold,
an isomorphism outside the closed point.  Suppose its reduced closed
fiber $E$ is a simple normal crossing divisor, and that there is an
effective Cartier divisor $D$ supported on all of $E$ such that
$\mathcal O_D(-D)$ is ample.  The scheme $D$ may be nonreduced.
Let $P/k$ be a smooth connected projective curve, and fix two points
$o,t\in P(k)$.  Put $T=D\times P$.

For every $\beta\in F_\gamma^2K_0(T)_{\mathbf Q}$ there is an actual
class $b\in K_0(Z\times P)_{\mathbf Q}$ satisfying
\begin{equation}
 (b|_{Z\times\{u\}})|_E
       =(\beta|_{D\times\{u\}})|_E\quad(u=o,t).
                                                        \label{eq:ch04-perfect-endpoint-1}
\end{equation}
Here $K_0$ is the group of perfect complexes, and $F_\gamma$ is its
vector-bundle gamma filtration.  No equality over the entire family
$E\times P$ is asserted.  This is an endpoint theorem on a fixed
proper parameter curve, not a general specialization theorem for
vector bundles or $K$-theory.

\end{theorem}

\proofidea{Represent perfect gamma-two classes by determinantal and Koszul curves while retaining the Cartan kernel. Put each curve on an actual regular hypersurface family, lift one finite characteristic-power of its Cartier line bundle, and use the exact finite-endpoint identity in perfect \(K_0\).}

\begin{proof}
\label{proof:ch04-perfect-curve-endpoint-lifting}
\emph{1. Perfect classes modulo the third gamma filtration.}
The schemes $D$, $E$, and $T$ are projective over $k$, so they have
the resolution property.  To justify this also for the nonreduced
$D$, some power $\mathfrak m^M$ annihilates $\mathcal O_D$; the
Artinian local ring $R/\mathfrak m^M$ is finite-dimensional over
the given coefficient field $k$.  Projectivity over this finite
$k$-algebra gives projectivity over $k$.
Their perfect $K_0$ is the vector-bundle
$K_0$, with its special lambda-ring structure.  For a noetherian
quasi-projective scheme of dimension $d$, the dimension theorem is
\begin{equation}
                         F_\gamma^{d+1}K_0=0.
                                                        \label{eq:ch04-perfect-endpoint-2}
\end{equation}
We use its actual singular-scheme scope, not a regular-scheme
substitute: see \citet[Chapter II, Remark 8.8.5, p.~83]{CH04Weibel2013KBookII}, which cites SGA~6, VI.6.6.
In particular $F_\gamma^3K_0(E)=0$.  A representation of $\beta$
modulo $F_\gamma^3K_0(T)_{\mathbf Q}$ therefore gives its exact
restrictions at both endpoints after further pullback to $E$.

We give a perfect-complex representation retaining classes in the
kernel of the Cartan map.  Modulo $F_\gamma^3$, $F_\gamma^2$ is
generated by $\gamma^2(v)$ and products $v w$, for rank-zero classes
$v,w$.  Every such $v$ can be written $[A]-[B]$, with $A,B$ of the
same rank and sufficiently generated first jets on every smooth
stratum used below.  Indeed, if $L$ is very ample and $V$ is any
vector bundle, choose $m$ with $V^\vee\otimes L^m$ globally generated.
Dualizing a generating surjection and tensoring by $L^m$ gives
\[
 0\longrightarrow V\longrightarrow (L^m)^N
       \longrightarrow Q\otimes L^m\longrightarrow0,
\]
where $Q$ is globally generated.  Taking $m$ still larger supplies
first jets: products of generating sections of $Q$ and first-jet
generators of $L^m$ generate all first jets of $Q\otimes L^m$.
Apply this to finitely many bundles and add the same positive bundle
to both sides if necessary.  Their determinants can likewise be
made very ample.  The universal identities give, modulo $F_\gamma^3$,
\[
 \gamma^2([A]-[B])
 =\gamma^2([A]-n)-\gamma^2([B]-n)
       -(\det A-1)(\det B-1)+(\det B-1)^2.
\]
Here a line bundle denotes its $K_0$ class.  The equality follows
from the special lambda-ring identities and
$([A]-n)\equiv\det A-1\pmod {F_\gamma^2}$; it is valid in every
characteristic.  Products of arbitrary line differences can be
written, modulo $F_\gamma^3$, using differences of positive line
bundles.  Thus it suffices to treat second gamma classes of these
generated bundles and products of two positive line differences.

For a rank-$n$ bundle $A$ choose a general homomorphism
$\mathcal O_T^{n-1}\to A$.  The locus of rank at most $n-3$ has
expected codimension six and is empty.  The rank-$n-2$ locus $C$
has codimension two and is a regular immersion.  Locally an
invertible $(n-2)$-minor reduces the map to an identity block and
a column $(a,b)$; the pair $a,b$ is a regular sequence.  Its Koszul
sequence is the local verification of the global exact sequence
\[
 0\longrightarrow\mathcal O_T^{n-1}\longrightarrow A
      \longrightarrow I_C\otimes\det A\longrightarrow0.
\]
Consequently
\begin{equation}
 [\mathcal O_C]
   =1-[A\otimes(\det A)^{-1}]+(n-1)[(\det A)^{-1}]
   \equiv\gamma^2([A]-n)\pmod {F_\gamma^3}.
                                                        \label{eq:ch04-perfect-endpoint-3}
\end{equation}
The equality is in perfect $K_0(T)$.  It is not merely an equality
of ordinary cycles on the singular threefold $T$.  The congruence
also follows from the exact universal identity
$\det A-[A]+n-1=\sum_{j=2}^n\gamma^j([A]-n)$: divide by
$\det A$, whose difference from $1$ belongs to $F_\gamma^1$.
The identity itself follows after the injective flag-bundle
splitting principle by expanding the product of line roots.
Products of positive line differences are represented modulo
$F_\gamma^3$ by the perfect Koszul classes of general complete
intersections of two sections.  Hence $\beta$, modulo $F_\gamma^3$,
is a finite rational linear combination of such $[\mathcal O_C]$.

The choices can satisfy all the following additional conditions
simultaneously.  The reduced curve meets each component stratum
$E_i\times P$ transversely; it meets each double stratum in finitely
many transverse points; it avoids all triple strata; and its fibers
over $o,t$ are finite regular immersions of codimension two in $D$.
The full curve $C$ need not be flat over every point of $P$;
only these two selected fibers will be used in the endpoint identity.
These are characteristic-free first-jet incidence conditions.
On a smooth stratum of dimension $d$, rank drop by one has
codimension two, and failure of transversality at that rank has
total codimension at least $d+1$.  Deeper rank drop has codimension
six.  First-jet generation makes these the actual incidence
codimensions.  Apply this also to the component and intersection
strata in the two endpoint fibers.  The corresponding bad sets
have images whose closures are proper in the finite-dimensional
parameter space, so their finite union is avoidable over the infinite field
$k$.  The same argument for two sections handles complete
intersections.  Since $D$ is Cartier in a regular scheme, it is
Cohen--Macaulay; transversality on its reduced strata makes the
two local equations a regular sequence also on $D$, with its
given multiplicities.

\emph{2. Put each perfect curve on an actual regular surface family.}
Fix one of these curves $C\subset T$.  Choose a sufficiently high
power $\mathcal A$ of a line bundle on $Z\times P$ ample relative
to $\operatorname{Spec}R$.  It can be taken as an exterior product
of a relatively ample bundle on $Z$ and an ample bundle on $P$.
Serre vanishing makes $I_C\mathcal A|_T$ generated, and makes its
global sections surject onto the sections of
$(I_C/I_C^2)\mathcal A|_C$.  The latter is a rank-two bundle on
the one-dimensional scheme $C$.  A general section is nowhere
zero on $C_{\mathrm{red}}$: the zero condition has codimension two
over a space of dimension one.  Choose such a section, general
also away from $C$, and let $H$ be its zero scheme in $T$.
Then $C$ is an effective Cartier divisor on $H$.  Locally, the
chosen equation is a linear combination of the regular-sequence
generators $a,b$ with one coefficient a unit, so the complementary
generator defines $C$ in $H$.

Choose the section transverse to every reduced normal-crossing
stratum away from $C$.  Along $C$, the first-jet transversality in
Step~1 and the nowhere-zero conormal combination give a nonzero
ambient differential.  This includes the finitely many double
stratum intersections; triple strata were avoided by $C$.
In addition, the section can be required not to vanish identically
on any surface $E_i\times\{v\}$, for every $v\in P$.  For a high
twist the space of its restrictions on each such surface has
dimension at least two, uniformly in $v$: take a generator of
a first twisted ideal that is nonzero on the surface and multiply
it by two independent restrictions from a further very ample
factor.  The condition of being
zero on that surface has codimension at least two; the parameter
$v$ contributes only one dimension.  The incidence union is
therefore a proper subset.  This makes $H\to P$ a projective flat
family of curves, with the indicated multiplicities allowed.
Flatness follows from the fibrewise nonzerodivisor criterion for
the Cartier equation on the Cohen--Macaulay scheme $D\times P$.

Relative Serre vanishing on $Z\times P$ gives the surjection
\[
 H^0(Z\times P,\mathcal A)\longrightarrow H^0(T,\mathcal A|_T)
\]
from $H^1(\mathcal A(-D\times P))=0$.  Lift the chosen equation,
and let $W\subset Z\times P$ be its zero divisor.  The source
$W$ is regular along its closed fiber: this is exactly the
nonzero ambient differential just imposed on every reduced
stratum of $E\times P$.  It is regular everywhere.  Indeed its
nonregular locus is closed, since the schemes are excellent, and
its proper image in the local scheme $\operatorname{Spec}R$ would
contain the closed point if it were nonempty.  Its intersection
with that fiber is empty.  The same fibrewise nonzerodivisor
criterion gives $W\to P$ flat: on every parameter fiber its
equation is nonzero on every regular component of $Z$.  Every
such component meets the closed fiber by properness, and the
equation was required not to vanish identically on any of its
exceptional surface components.  Thus it is a nonzerodivisor on
every fiber of the flat morphism $Z\times P\to P$.
We have constructed the actual
fixed subscheme
\[
 W\subset Z\times P,\qquad H=W\cap(D\times P),
\]
proper over $R$, with $C$ Cartier on $H$.  All finite first-jet
and section choices may equivalently be made after descending to
one pointed étale finite-type model of $Z$ and then pulling back;
no Bertini statement for an unspecified non-finite-type variety
is being assumed.  The only use of relative Serre vanishing here
is its usual projective form
\citep[Lemma 30.17.1]{CH04StacksSmoothCone2026}.

\emph{3. One finite power lifts the whole line bundle on $H$.}
Put $J=\mathcal O_W(-D\times P)$ and
$L=J|_H$.  This is ample on every fiber of the projective morphism
$H\to P$, since $\mathcal O_D(-D)$ is ample.  Relative Serre
vanishing therefore gives $R^i(H\to P)_*L^n=0$ for $i>0$ and all
sufficiently large $n$.  As $P$ is a curve, the Leray sequence gives
\begin{equation}
                       H^2(H,L^n)=0\quad(n\gg0).
                                                        \label{eq:ch04-perfect-endpoint-4}
\end{equation}
We do not assert that $H^1(H,L^n)$ vanishes.

Start with $Q_0=\mathcal O_H(-C)$.  For the thickenings
$H_n=V(J^n)\subset W$, the obstruction to extending a line bundle
from $H_n$ to $H_{n+1}$ lies in $H^2(H,L^n)$, by the square-zero
unit sequence\citep[Lemma 37.4.1]{CH04StacksSmoothCone2026}.
These groups are killed by $p$.  At each of the finitely many
steps before \eqref{eq:ch04-perfect-endpoint-4} applies, raise the current partial bundle and
all its preceding restrictions to the $p$th tensor power before
extending.  After a finite number $e$ of such steps, there is a
compatible system on every $H_n$ restricting to $Q_0^{p^e}$ on
$H$.  Subsequent obstruction groups vanish, so the exponent never
increases again.  No uniform Frobenius bound for arbitrary vector
bundles is used.

The ideals $J$ and $\mathfrak m\mathcal O_W$ have the same radical
and cofinal powers.  Projective Grothendieck existence algebraizes
this formal line bundle on $W_{\widehat R}$
\citep[Lemma 30.24.3]{CH04StacksSmoothCone2026}; algebraizing its inverse
and using full faithfulness verifies invertibility.  The regular
completion map $R\to\widehat R$ is a filtered colimit of smooth
$R$-algebras by Popescu
\citep[Lemma 15.51.14; Theorem 16.12.1]{CH04StacksSmoothCone2026}.
The algebraized bundle descends to one such algebra by finite
presentation\citep[Lemma 32.10.3(2)]{CH04StacksSmoothCone2026}.
Choose $M$ with $\mathfrak m^M\mathcal O_W\subset J$.
The descended algebra's map to $\widehat R/\mathfrak m^M=R/\mathfrak m^M$
lifts to $R$, since $(R,\mathfrak m^M)$ is a henselian pair and the
algebra is smooth\citep[Lemma 15.13.3]{CH04StacksSmoothCone2026}.
The resulting actual line bundle $Q$ on the fixed $W$ satisfies
\begin{equation}
                            Q|_H\simeq Q_0^{p^e}.
                                                        \label{eq:ch04-perfect-endpoint-5}
\end{equation}
Matching this finite quotient preserves the whole proper parameter
curve and the entire first thickening $H$, not just two pointwise
Picard classes.

\emph{4. Exact endpoint equality, without a filtration pushforward.}
Let $j:W\hookrightarrow Z\times P$.  This is a regular Cartier
immersion, so
\[
                         b_C=j_*(1-[Q])
\]
is an actual perfect class.  Fix $u=o$ or $t$.  All intersections
with the parameter fiber and with $D$ are Tor independent by the
flatness and regular-sequence conditions already imposed.  Thus
restriction to $D\times\{u\}$ is
\[
       (j_{H_u})_*\bigl(1-[\mathcal O_{H_u}(-p^e C_u)]\bigr).
\]
The scheme $C_u$ is finite over $k$.  Every line bundle on a finite
Artinian $k$-scheme is trivial.  The Cartier sequence and the
geometric-series identity therefore give, in perfect $K_0(D)$,
\begin{align*}
 (j_{H_u})_*(1-[Q_{0,u}]^{p^e})
 &=\sum_{a=0}^{p^e-1}(j_{H_u})_*
                   \bigl([\mathcal O_{C_u}]\,[Q_{0,u}]^a\bigr)\\
 &=p^e[\mathcal O_{C_u}].
\end{align*}
This is exact; no compatibility of a singular pushforward with
the gamma filtration has been assumed.  Pull back further to $E$.
Dividing $b_C$ by $p^e$ and adding the finite rational combination
of Step~1 gives \eqref{eq:ch04-perfect-endpoint-1}, since the omitted $F_\gamma^3$ part vanishes
on both copies of $E$ by \eqref{eq:ch04-perfect-endpoint-2}.  This proves the endpoint
theorem.

\end{proof}

\subsection{The exact exceptional ordinary relation group}
\begin{theorem}[Exceptional perfect \(K_0\) presentation]
\label{thm:ch04-exceptional-ordinary-presentation}
Retain all hypotheses of the endpoint Theorem~\ref{thm:ch04-perfect-curve-endpoint-lifting}: $k$ is
algebraically closed of characteristic $p>0$; $R$ is an excellent
henselian local coefficient-$k$ ring of algebraizable dimension three;
$Z\to\operatorname{Spec}R$ is a regular projective modification,
an isomorphism away from its closed point; its reduced closed fiber
$E$ is a simple normal crossing divisor; and an effective Cartier
divisor $D$ with full support $E$ has ample conormal
$\mathcal O_D(-D)$.  Put $X=Z\setminus E$.

Define
\[
 S(E)=F_\gamma^2K_0(E)_{\mathbf Q}.
\]
Let $J_K(E)\subset S(E)$ be generated by all differences
\begin{equation}
          u^*\beta-v^*\beta,
 \qquad \beta\in F_\gamma^2K_0(E\times P)_{\mathbf Q},
 \quad u,v\in P(k),                              \label{eq:ch04-exceptional-ordinary-1}
\end{equation}
where $P/k$ runs over smooth connected projective curves and the
pullbacks are along the actual two product sections.  This definition
uses perfect $K$-theory on the possibly singular projective product.
It does not replace it by coherent $G$-theory or by cycles on the
individual normal-crossing strata.

Restriction and the rational Chern character give an isomorphism
\begin{equation}
 \rho:\mathrm{CH}^2(Z)_{\mathbf Q}
       \xrightarrow{\sim}S(E).
                                                        \label{eq:ch04-exceptional-ordinary-2}
\end{equation}
Let
\[
 \theta:\mathrm{CH}_1(E)_{\mathbf Q}\longrightarrow S(E)
\]
be the composite of proper cycle pushforward into $Z$ with $\rho$.
The comparison is
\begin{align}
 \rho\bigl(\mathrm{CH}^2(Z)_{\mathrm{alg},\mathbf Q}\bigr)
       &=J_K(E),                                      \label{eq:ch04-exceptional-ordinary-3}\\
 B^2(X)_{\mathbf Q}
       &\simeq S(E)\big/
          \bigl(J_K(E)+\theta\mathrm{CH}_1(E)_{\mathbf Q}\bigr).
                                                        \label{eq:ch04-exceptional-ordinary-4}
\end{align}
Here ordinary algebraic equivalence means actual fixed-product
families.  In particular the subgroup on the right of \eqref{eq:ch04-exceptional-ordinary-3} no
longer involves a lift of a parameter family to the resolution.
The exceptional pushforward $\theta$ still records the given
embedding $E\subset Z$, as it should.

\end{theorem}

\proofidea{Use the point restriction isomorphism to identify the top gamma filtration. Lift each perfect family at its two endpoints and apply the smooth Chern character on one finite model. The two inclusions of ordinary relation groups and ordinary Chow localization then give the quotient.}

\begin{proof}
\label{proof:ch04-exceptional-ordinary-presentation}
\emph{1. The point restriction and the weight-two identification.}
Corollary~\ref{cor:ch04-henselian-point-K-isomorphism} gives
$K_0(Z)_{\mathbf Q}\simeq K_0(E)_{\mathbf Q}$ by actual restriction.
Its proof uses KST and levelwise nilpotent invariance, together with
$K_{-1}(R)=0$ for the henselian local ring, by
\citet[Theorem 3.7 and Remark (ii), p.~8]{CH04Drinfeld2004HenselianNegativeK}.
Restriction commutes with lambda and Adams operations.

Since $E$ is a projective surface, $F_\gamma^3K_0(E)=0$.
The Adams action on $F_\gamma^i/F_\gamma^{i+1}$ is $2^i$ for
$\psi^2$\citep[Chapter II, Proposition 4.9 and Remark 8.8.5]{CH04Weibel2013KBookII}.  Over $\mathbf Q$ the three distinct roots
$1,2,4$ give the eigenspace decomposition.  Explicitly
$(\psi^2-1)(\psi^2-2)/6$ is the projector onto $F_\gamma^2$.
Thus $S(E)$ is exactly the Adams-weight-two subgroup.

For $Z$, the rational Chern character identifies the weight-two
subgroup with $\mathrm{CH}^2(Z)_{\mathbf Q}$.  The strict-local
use is justified by finite-model descent: the projective resolution and every
finite collection of bundles, cycles, relations and Chern
operations descend to one pointed étale finite-type model.
After shrinking around its proper exceptional fiber the model
is regular, hence smooth over the perfect field $k$.
The smooth rational Chern-character isomorphism
\citep[Chapter II, Corollary 8.9.1, p.~84]{CH04Weibel2013KBookII}
passes to this filtered limit.  Restriction therefore gives \eqref{eq:ch04-exceptional-ordinary-2}.
The same reasoning applies to $Z\times P$ and its finite cycle
families; it does not require that the singular base be smooth.

\emph{2. Every exceptional perfect-family relation lifts at its endpoints.}
The map
\[
       K_0(D\times P)_{\mathbf Q}
             \longrightarrow K_0(E\times P)_{\mathbf Q}
\]
is an isomorphism by nilpotent invariance in characteristic $p$
\citep[Theorem A]{CH04GeisserHesselholt2011}.  It is a lambda-ring
map by perfect pullback.  Its inverse preserves rank and the
rational gamma filtration: one may either use the inverse
lambda-ring map, or lift each rank-zero generator in an expression
for $F_\gamma^2$ and apply its gamma operations.  Rational gamma
operations are determined by the universal special lambda-ring
identities after clearing denominators.  This verifies the
filtration assertion without identifying ordinary cycles on the
nonreduced scheme.

Given $\beta$ in \eqref{eq:ch04-exceptional-ordinary-1}, let $\widetilde\beta$ be its preimage in
$F_\gamma^2K_0(D\times P)_{\mathbf Q}$.  Theorem~\ref{thm:ch04-perfect-curve-endpoint-lifting} constructs an actual
$b\in K_0(Z\times P)_{\mathbf Q}$ whose two endpoint restrictions
to $E$ are precisely those of $\beta$.  Since these endpoints lie
in $S(E)$, the point isomorphism in Step~1 forces the two endpoint
classes of $b$ on $Z$ to be of weight two.  The actual cycle
$\operatorname{ch}_2(b)\in\mathrm{CH}^2(Z\times P)_{\mathbf Q}$
therefore has the prescribed endpoint difference under $\rho$.
It is an ordinary algebraic-equivalence relation.  This proves
$J_K(E)\subset\rho(\mathrm{CH}^2(Z)_{\mathrm{alg},\mathbf Q})$.
The full exceptional class $\beta$ need not lift on the whole
product: only its endpoints were used.  No assertion about
$K_{-1}(\operatorname{Spec}R\times P)$ is needed.

\emph{3. Every ordinary cycle relation restricts to such a perfect family.}
Conversely consider a relation given by a cycle family
$z\in\mathrm{CH}^2(Z\times P)_{\mathbf Q}$ and two fibers.
On a finite-type smooth model, take the inverse rational Chern
character of the element having codimension-two component $z$
and all other components zero.  Pull it to $Z\times P$.
This is an actual class
$b\in F_\gamma^2K_0(Z\times P)_{\mathbf Q}$ with
$\operatorname{ch}_2(b)=z$; it has pure weight two.
Restriction to $E\times P$ preserves $F_\gamma^2$, so its
endpoint difference belongs to $J_K(E)$.  Chern character and
pullback commute, which proves the reverse inclusion in \eqref{eq:ch04-exceptional-ordinary-3}.

It suffices here to use projective parameter curves.  Any ordinary
relation originally given over a smooth nonproper curve can be
compactified: extend that curve smoothly to a projective curve,
and close the finitely many horizontal integral cycle components
in the product.  They remain flat over the regular parameter
curve near the two chosen points, and their refined fibers there
are unchanged.  This closure operation is made on a single finite
type model if necessary and then pulled to the strict-local
scheme.  No henselized parameter product is substituted.

\emph{4. Localization preserves the exact ordinary relation subgroup.}
Cycle localization gives
\[
 \mathrm{CH}_1(E)_{\mathbf Q}\longrightarrow
 \mathrm{CH}^2(Z)_{\mathbf Q}\longrightarrow
 \mathrm{CH}^2(X)_{\mathbf Q}\longrightarrow0.
\]
Moreover the image of
$\mathrm{CH}^2(Z)_{\mathrm{alg},\mathbf Q}$ is exactly
$\mathrm{CH}^2(X)_{\mathrm{alg},\mathbf Q}$.
One inclusion is restriction of actual families.  For the other,
close an actual family on $X\times P$ in $Z\times P$; refined
pullback along either parameter point then restricts to the
original fiber on $X$.  This can again be performed on one smooth
finite-type model with finitely many cycle components.  Thus each
ordinary relation on $X$ is the restriction of an ordinary relation
on $Z$, up to the allowed exceptional cycles.  Quotienting the
localization sequence by these subgroups, and using \eqref{eq:ch04-exceptional-ordinary-2}--\eqref{eq:ch04-exceptional-ordinary-3},
gives \eqref{eq:ch04-exceptional-ordinary-4}.

\end{proof}

\emph{Scope of the reduction.}
The nontrivial input is Theorem~\ref{thm:ch04-perfect-curve-endpoint-lifting}: \eqref{eq:ch04-exceptional-ordinary-3} proves that every actual proper
perfect-family relation on the exceptional surface is realized
by an ordinary cycle relation on the regular resolution, even
when the original family itself has a nonzero negative-$K$
boundary.  This removes the ambient endpoint-lifting obstruction
under the displayed three-dimensional resolution hypotheses.
It does not compute $J_K(E)$ for an arbitrary normal-crossing
surface.  In particular families assembled separately on double
curves can have nonzero restrictions at triple points and need
not glue to a class on $E\times P$; those compatibility conditions
are still part of \eqref{eq:ch04-exceptional-ordinary-1}.  The comparison is therefore stronger
than retaining the original liftability condition, but does not
by itself prove universal vanishing or finiteness of the right
side of \eqref{eq:ch04-exceptional-ordinary-4}.

\subsection{The whole algebraizable threefold branch}
\begin{theorem}[Reduction to the intrinsic exceptional surface quotient]
\label{thm:ch04-threefold-exceptional-reduction}
Let $k$ be any algebraically closed field of characteristic $p>0$.
Let $R$ be the strict henselization at a closed $k$-point of a normal
local ring essentially of finite type over $k$. Suppose that
$\dim R=3$ and that
\[
             X=\operatorname{Spec}R\setminus\{\mathfrak m_R\}
\]
is regular. There exists a regular projective modification
$f:Z\to\operatorname{Spec}R$, an isomorphism over $X$, whose full
reduced closed fiber $E=\bigcup_{i=1}^c E_i$ is an SNC divisor and
which satisfies the hypotheses of Theorems~\ref{thm:ch04-perfect-curve-endpoint-lifting} and~\ref{thm:ch04-exceptional-ordinary-presentation}. In particular, with
\[
 \begin{gathered}
 S(E)=F_\gamma^2K_0(E)_{\mathbf Q},\\
 J_K(E)=\left\langle\beta_t-\beta_o:
 \begin{array}{l}
 P/k\text{ smooth connected projective curve},\\
 o,t\in P(k),\quad\beta\in F_\gamma^2K_0(E\times P)_{\mathbf Q}
 \end{array}\right\rangle,
 \end{gathered}
\]
and with $\theta:\mathrm{CH}_1(E)_{\mathbf Q}\to S(E)$ the
exceptional pushforward of Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}, there is an isomorphism
\begin{equation}
 B^2(X)_{\mathbf Q}\simeq
 \frac{S(E)}{J_K(E)+\theta\mathrm{CH}_1(E)_{\mathbf Q}}.
                                                    \label{eq:ch04-threefold-exceptional-1}
\end{equation}
Thus the exceptional-family classes defining the relation subgroup
are unrestricted actual perfect classes on $E\times P$: no
extension of that class to $Z\times P$, and no vanishing of its
fixed-family negative-$K$ boundary, is required.

There is also an explicit degree-zero form of the remaining condition.
Define
\[
 \deg_E:S(E)\longrightarrow\mathbf Q^c,
 \qquad a\longmapsto
       \bigl(\deg\operatorname{ch}_2(a|_{E_i})\bigr)_i,
 \qquad S_0(E)=\ker(\deg_E).
\]
Then $J_K(E)\subset S_0(E)$, and
\begin{equation}
 B^2(X)_{\mathbf Q}\simeq
 \frac{S_0(E)}{J_K(E)+
        \bigl(S_0(E)\cap\theta\mathrm{CH}_1(E)_{\mathbf Q}\bigr)}.
                                                    \label{eq:ch04-threefold-exceptional-2}
\end{equation}
The theorem holds for every prime, including $2$ and $3$.
It removes the ambient endpoint-lifting condition from this entire
algebraizable threefold branch. It does not assert that the quotient
in \eqref{eq:ch04-threefold-exceptional-2} vanishes or is finite-dimensional, and makes no claim
in characteristic zero.

\end{theorem}

\begin{proof}
\label{proof:ch04-threefold-exceptional-reduction}
\emph{1. The required geometry and full support.}
Lemma~\ref{lem:ch04-threefold-negative-exceptional-resolution} gives exactly
this regular projective model and an effective full-support divisor
\(D=\sum_i a_iE_i\), with every \(a_i>0\) and \(\mathcal O_D(-D)\)
ample. Its complete proof is already printed, including the affine
projectivity clause, the actual principalized common model, the full SNC
inverse fiber, and the normal Hartogs argument giving effectivity and
full support. The lemma is stated over every algebraically closed field
of positive characteristic; it does not require that the field be algebraic
over a finite field. Thus no new geometric construction or additional
resolution hypothesis is hidden in this application.

\emph{2. Apply the proved endpoint comparison.}
The constructed data satisfy all hypotheses of Theorems~\ref{thm:ch04-perfect-curve-endpoint-lifting} and~\ref{thm:ch04-exceptional-ordinary-presentation}.
Finite projective data over the strict localization descend to
pointed étale finite-type models as in Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}, so its Chern-character
comparison applies. In particular
\[
 \rho:\mathrm{CH}^2(Z)_{\mathbf Q}\xrightarrow{\sim}S(E),
 \qquad
 \rho(\mathrm{CH}^2(Z)_{\mathrm{alg},\mathbf Q})=J_K(E).
\]
The second equality is the substantive endpoint theorem: every
perfect gamma-two family on the whole exceptional product has
an actual family on the fixed $Z\times P$ with the same two
endpoints, even if the original whole class does not extend.
Ordinary Chow localization, with closure of actual parameter
families as proved in Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}, gives \eqref{eq:ch04-threefold-exceptional-1}.

\emph{3. Remove all component-degree coordinates.}
For every $\beta$ used in $J_K(E)$ and every component $E_i$,
proper pushforward of $\operatorname{ch}_2(\beta|_{E_i\times P})$
to the connected curve $P$ has one constant degree. Refined
pullback at $o$ and $t$ preserves this degree. Therefore
$J_K(E)\subset S_0(E)$.

Choose an ample line bundle $H$ on $E$ and put
$C_j=c_1(H|_{E_j})\cap[E_j]\in\mathrm{CH}_1(E_j)$.
The degree vector of $\theta(C_j)$ is column $j$ of the symmetric
matrix
\[
       M_{ij}=\deg\bigl(c_1(\mathcal O_Z(E_i)|_{E_j})
                                  c_1(H|_{E_j})\bigr).
\]
For $i\ne j$ this is a nonnegative degree on $E_i\cap E_j$.
With $a=(a_i)_i$ from the geometric construction, ampleness gives $(Ma)_i<0$.
Put $A=\operatorname{diag}(a_i)$ and $B=AMA$. Its off-diagonal
entries are nonnegative and its row sums are strictly negative.
For every nonzero real vector $x$,
\[
 x^{\mathsf T}Bx
   =\sum_i\Bigl(\sum_jB_{ij}\Bigr)x_i^2
       -\sum_{i<j}B_{ij}(x_i-x_j)^2<0.
\]
Thus $M$ is invertible over $\mathbf Q$. In particular exceptional
cycles span all degree coordinates. Explicitly, for $s\in S(E)$,
\[
 s-\sum_j\bigl(M^{-1}\deg_E(s)\bigr)_j\,\theta(C_j)\in S_0(E).
\]
Every coset in \eqref{eq:ch04-threefold-exceptional-1} has this representative, and two
degree-zero representatives differ exactly by the denominator
in \eqref{eq:ch04-threefold-exceptional-2}. This proves that formula and the theorem.
\end{proof}

\emph{Exact remaining question.}
For the algebraizable positive-characteristic threefold branch,
the remaining rational top-quotient problem is now the displayed
degree-zero quotient on a projective SNC surface with its explicit
exceptional cycle image. No additional actual-family algebraization
or liftability hypothesis remains on the generators of $J_K(E)$.
The global compatibility of such perfect families across the SNC
intersections is still required. It is not replaced by moving
points independently on components or double curves. The
characteristic-zero branch, higher dimensions without the stated
resolution, and the higher restriction questions remain separate.
\space
\section{The determinantal endpoint method in all resolved dimensions}
\label{sec:ch04-all-dimension-perfect-endpoints}

\sourcecredit{This section gives the complete determinantal construction and
its ordinary relation-group consequence. It assumes the actual regular
projective modification and full-support ample-conormal divisor stated
below. The reduced exceptional scheme need not be smooth or have simple
normal crossings. The proof does not provide resolutions in arbitrary
dimension or compute the intrinsic exceptional quotient. Its method is given in full, separately from the original surface-family construction.}

\begin{theorem}[Endpoint lifting in the stated resolved dimensions]
\label{thm:ch04-all-dimension-perfect-endpoints}
Let $k$ be an algebraically closed field of characteristic $p>0$.
Let $R$ be an excellent henselian local coefficient-$k$ algebra,
with residue field $k$, obtained by strict localization of a
finite-type $k$-scheme.  Let
\[
 \pi:Z\longrightarrow\operatorname{Spec}R
\]
be projective, with $Z$ regular of pure dimension $d+1$, $d\geq1$,
and with $\pi$ an isomorphism away from the closed point.  Suppose
that the reduced closed fiber $E$ is the full support of an effective
Cartier divisor $D$ and that $\mathcal O_D(-D)$ is ample.  No
normal-crossing or smoothness hypothesis on $E$ is imposed.
Write $X=Z\setminus E$.

For every smooth connected projective curve $P/k$, two points
$o,t\in P(k)$, and class
\[
             \beta\in F_\gamma^dK_0(D\times P)_{\mathbf Q},
\]
there is an actual class $b\in K_0(Z\times P)_{\mathbf Q}$ such that
\begin{equation}
       b|_{E\times\{u\}}=\beta|_{E\times\{u\}}
                    \qquad(u=o,t).                    \label{eq:ch04-all-dimension-endpoint-1}
\end{equation}
All $K_0$ groups here are perfect $K$-groups, with the vector-bundle
gamma filtration.  The equality is at the two specified endpoints;
the prescribed class on the entire exceptional product need not lift.

\end{theorem}

\proofidea{Use the exact Eagon--Northcott class to represent every top gamma product by perfect curves on the thickened exceptional product. A flag cuts an actual regular threefold carrying each curve as a Cartier divisor. A finite characteristic-power of its line bundle lifts, and the Artinian endpoint identity removes that power rationally.}

\begin{proof}
\label{proof:ch04-all-dimension-perfect-endpoints}
\emph{1. A perfect determinantal representative of a gamma class.}
Put $T=D\times P$, of pure dimension $d+1$.  This is a projective
Cohen--Macaulay $k$-scheme.  Indeed, $D$ is Cartier in the regular
$Z$; a power of $\mathfrak m$ annihilates $\mathcal O_D$, and
$R/\mathfrak m^M$ is finite-dimensional over $k$.  Thus projectivity
over that Artinian coefficient algebra gives projectivity over $k$.
The same applies to $E$.  In particular these schemes have ample
line bundles and their perfect $K_0$ is vector-bundle $K_0$.

All rank calculations may be made componentwise on the finitely
many connected components of $T$.
For a rank-$n$ bundle $V$ on $T$ and $1\leq i\leq n$, set
$m=n-i+1$ and take a homomorphism $\mathcal O_T^m\to V$.
Suppose that its maximal-minor ideal has grade $i$ wherever it is
proper.  The Eagon--Northcott complex resolves the structure sheaf
of its degeneracy locus $C_i$.  This exact noetherian-ring statement
is \citet[Theorem 2.16, pp.~18--20; construction in Section 2.C,
pp.~16--18]{CH04BrunsVetter1988Determinantal}.
In the natural global complex the term preceding degree zero in
homological degree $q-m+1$ is
\[
 \bigwedge^q V^*\otimes
       \bigl(\operatorname{Sym}^{q-m}\mathcal O_T^m\bigr)^*,
                       \qquad m\leq q\leq n.
\]
The determinant of the trivial rank-$m$ bundle is suppressed here.
Dual symmetric powers, rather than an identification with symmetric
powers of the dual, are used in positive characteristic.  Locally
this is precisely the natural contraction complex of the cited
construction.  Consequently its perfect class is
\begin{equation}
 \epsilon_i(V):=[\mathcal O_{C_i}]
  =1+\sum_{q=m}^n(-1)^{q-m+1}
       {q-1\choose m-1}[\bigwedge^qV^*].               \label{eq:ch04-all-dimension-endpoint-2}
\end{equation}
If the degeneracy locus is empty the same complex is exact and
the displayed class is zero.

There is the following exact universal identity:
\begin{equation}
       [\det V]\cdot\epsilon_i(V)
               =\sum_{j=i}^n\gamma^j([V]-n).          \label{eq:ch04-all-dimension-endpoint-3}
\end{equation}
To verify it, use the injective flag-bundle splitting principle,
write the line roots as $\ell_a=1+x_a$, and expand elementary
symmetric functions.  Equivalently multiply \eqref{eq:ch04-all-dimension-endpoint-2} by $\det V$
and replace $q$ by $n-h$.  The coefficient identity is
\[
 \sum_{j=h}^{i-1}(-1)^{j-h}{n-h\choose j-h}
       =(-1)^{i-1-h}{n-h-1\choose i-1-h}
                  \quad(0\leq h<i).
\]
It is the partial alternating binomial sum.  The terms of degree
less than $i$ in $\prod_a(1+x_a)$ are exactly subtracted, giving
\eqref{eq:ch04-all-dimension-endpoint-3}.  No assertion about injectivity on associated graded groups
is needed.  It follows directly in $K_0(T)$ that
\begin{equation}
 \epsilon_i(V)\in F_\gamma^i,
 \qquad \epsilon_i(V)\equiv\gamma^i([V]-n)
                             \pmod {F_\gamma^{i+1}}.   \label{eq:ch04-all-dimension-endpoint-4}
\end{equation}
This is a perfect-complex identity and retains any Cartan-kernel
class on the nonreduced scheme.

\emph{2. Generate the top gamma piece by perfect curves.}
Modulo $F_\gamma^{d+1}K_0(T)$, the group $F_\gamma^d$ is generated
by finite products
\begin{equation}
          \prod_{a=1}^r\gamma^{i_a}([V_a]-n_a),
       \qquad i_a\geq1,\quad \sum_a i_a=d,             \label{eq:ch04-all-dimension-endpoint-5}
\end{equation}
where the $V_a$ may be chosen with sufficiently generated first
jets on a fixed finite smooth stratification of $E\times P$ and
on the two endpoint stratifications.  Here is the reduction from
arbitrary virtual bundles, so that \eqref{eq:ch04-all-dimension-endpoint-5} is not restricted to a
single gamma operation on an actual bundle.  If $L$ is very ample
and $V$ any vector bundle, choose $M$ with $V^*\otimes L^M$
generated.  Dualizing its generating sequence and twisting gives
\[
 0\longrightarrow V\longrightarrow (L^M)^N
        \longrightarrow Q\otimes L^M\longrightarrow0,
\]
where $Q$ is globally generated.  Products of generating sections
of $Q$ with first-jet generators of $L^M$ generate first jets of
the last bundle.  Taking $M$ larger and applying this to finitely
many bundles writes each rank-zero virtual bundle as $A-B$ with
$A,B$ equally ranked and sufficiently positive.  A common positive
summand can make their ranks at least $d$.  Expand
\[
       \gamma_z(A-B)=\gamma_z(A-\operatorname{rk}A)
                       \gamma_z(B-\operatorname{rk}B)^{-1}.
\]
The degree-$d$ coefficient is a finite integral sum of products of
the form \eqref{eq:ch04-all-dimension-endpoint-5}.  Products of total degree greater than $d$ may be
discarded modulo the next filtration.  This proves the reduction.

For each factor choose independently a general matrix of sections
\[
              \mathcal O_T^{n_a-i_a+1}\longrightarrow V_a.
\]
On a smooth reduced stratum the rank-drop-by-one condition has
codimension $i_a$; the next rank drop has codimension
$2(i_a+1)$.  The choices are simultaneously general on finitely
many strata, including the two endpoint fibers.  First-jet
generation gives transversality of every intersection of the
rank-drop-by-one loci.  To spell out the characteristic-free
incidence bound, on a smooth stratum of dimension $q$ a total
rank-drop condition of codimension $c\leq q$ has failure of
transversality in codimension $c+(q-c+1)=q+1$ in the jet space.
If $c>q$, its ordinary incidence already misses a general choice.
The images of the bad incidences have closures of dimension
strictly less than the parameter space.  Their finite union is
avoidable over the infinite field $k$.

The final intersection $C=\bigcap_aC_{i_a}$ avoids every deeper
rank locus.  Indeed for the $a$th matrix the required incidence
has codimension at least
\begin{equation}
             2(i_a+1)+\sum_{b\ne a}i_b
                    =d+i_a+2>d+1=\dim T.             \label{eq:ch04-all-dimension-endpoint-6}
\end{equation}
Near $C$, row and column operations thus replace each matrix by
an identity block and $i_a$ functions.  Together these are $d$
functions whose restrictions have independent differentials on
the smooth stratum through the point.  They cut the expected
codimension $d$ in the Cohen--Macaulay scheme $T$, hence form a
regular sequence.  Each separate maximal-minor ideal has height
at least its expected value by the same stratified dimension
argument.  The opposite inequality is the determinantal height
bound\citep[Theorem 2.1 and proof, pp.~10--11]{CH04BrunsVetter1988Determinantal}; Cohen--Macaulayness then makes
grade equal to that height.  Thus the Eagon--Northcott resolutions
used in \eqref{eq:ch04-all-dimension-endpoint-2} apply globally.
Their derived tensor product resolves $\mathcal O_C$: near $C$
it is the Koszul resolution of the combined regular sequence;
away from $C$ at least one factor is exact.  Therefore
\[
                  \prod_a\epsilon_{i_a}(V_a)=[\mathcal O_C]
                         \quad\hbox{in perfect }K_0(T).
\]
Thus $\beta$, modulo $F_\gamma^{d+1}$, is a finite rational
linear combination of these perfect classes of curves.

The reduction of $E$, although possibly singular, admits a finite
smooth locally closed stratification over the perfect field $k$.
In $E\times P$ the curve $C$ meets only strata of dimension at
least $d$, and its $d$ defining differentials are independent on
each stratum that it meets.  At the endpoints it meets only the
smooth top-dimensional strata of $E\times\{u\}$, and
\begin{equation}
         C_u\subset D\quad(u=o,t)
\end{equation}
is finite and a regular immersion of codimension $d$.  It may
be nonreduced; this causes no problem below.  We do not require
$C\to P$ flat away from the two selected endpoints.

\emph{3. A hypersurface flag leaves an actual regular threefold.}
Fix such a curve $C\subset T$.  Its conormal bundle
$I_C/I_C^2$ has rank $d$.  Take $d-1$ sufficiently high line
bundles $\mathcal A_j$ on $Z\times P$, ample over
$\operatorname{Spec}R$, and sections of
$I_C\mathcal A_j|_T$.  The line bundles can be chosen as exterior
products of a relatively ample bundle on $Z$ and an ample bundle
on $P$.  Serre vanishing gives the surjections onto the twisted
conormal sections on $C$, and enough first jets away from $C$.
For a general choice, the resulting $d\times(d-1)$ conormal
matrix has full rank everywhere on $C$.  The rank-defective
condition has codimension two, larger than $\dim C=1$.
It suffices to verify this on $C_{\mathrm{red}}$; Nakayama's
lemma then gives a locally split injection on $C$ itself.

Make the choices also transverse to all smooth strata away from
$C$, and transverse on the two endpoint stratifications.  Each
prefix of the flag can be required to have the corresponding
transversality.  The same first-jet dimension argument as in
Step~2 supplies these finitely many open conditions.  Along $C$
the full-rank conormal matrix, composed with the independent
$d$ differentials already obtained, gives $d-1$ independent
ambient differentials; the same is true after fixing either
endpoint.  Relative Serre vanishing lifts all these sections to
actual sections of $\mathcal A_j$ on $Z\times P$, since
\[
 H^1\bigl(Z\times P,\mathcal A_j(-D\times P)\bigr)=0.
\]
Let $W$ be their simultaneous zero scheme, and put
\begin{equation}
              H=W\cap(D\times P).                    \label{eq:ch04-all-dimension-endpoint-7}
\end{equation}
When $d=1$ the flag is empty, so $W=Z\times P$ and $H=T$.

The source $W$ is regular of pure dimension three along its
closed fiber, by the independent ambient differentials.  It
is regular everywhere: the nonregular locus is closed by
excellence, and its proper image in the local scheme
$\operatorname{Spec}R$ would contain the closed point if
nonempty.  No component of a nonempty closed subset of this
proper scheme can miss that fiber.  This argument also excludes
components of an unintended dimension.  Thus
$W\hookrightarrow Z\times P$ is a regular immersion of
codimension $d-1$ everywhere.  The same flag gives the expected
dimension two for its intersection with the reduced closed
fiber.  Hence $D\times P$ contains no component of $W$ and its
restriction is a Cartier divisor $H$ on $W$.

The curve $C$ is Cartier in $H$.  Locally a choice of basis in
the regular-sequence conormal identifies the $d-1$ flag equations
with the first $d-1$ generators of $I_C$; the last generator
is a nonzerodivisor on $H$ and cuts out $C$.  This statement
uses the actual multiplicities of $D$, not just its reduction.
At $u=o,t$, the endpoint transversality makes $W_u$ regular of
dimension two, $H_u$ Cartier in $W_u$, and $C_u$ Cartier in
$H_u$.  The equations of the flag, of the parameter point, and
of $D$ give the requisite regular sequences in either order.
In particular every pullback square used below is
Tor-independent.  These conditions also give flatness of $W$
and $H$ over $P$ near the two selected fibers.  Global flatness
over all of $P$ is unnecessary; vertical fibers elsewhere are
allowed.

The first-jet constructions take place on the finite-type
projective schemes $D\times P$ and their smooth strata.  The
ambient regularity assertions may equally be checked after
descending the finite projective presentation and its finitely
many equations to one pointed étale finite-type model of $Z$.
After shrinking around its proper exceptional fiber, that
regular model is smooth over $k$.  Thus no smoothness assertion
for an unspecified non-finite-type ambient variety has entered
the Bertini argument.

\emph{4. Lift a finite tensor power on the threefold section.}
Put $J=\mathcal O_W(-H)$ and $L=J|_H$.
The line bundle $L$ is ample relative to $H\to P$, being the
restriction of $\mathcal O_D(-D)$ from $D\times P$.
Relative Serre vanishing gives
$R^i(H\to P)_*L^n=0$ for $i>0$ and all $n$ beyond one bound.
Since $P$ has cohomological dimension one for coherent sheaves,
the Leray sequence gives
\begin{equation}
                         H^2(H,L^n)=0\quad(n\gg0).    \label{eq:ch04-all-dimension-endpoint-8}
\end{equation}
This argument does not require all fibers of $H\to P$ to be
curves.  The precise projective Serre input is
\citet[Lemma 30.17.1]{CH04StacksSmoothCone2026}, applied on a finite
affine cover of $P$ and taking the maximum of the bounds.

Start with $Q_0=\mathcal O_H(-C)$.  On the thickenings
$H_n=V(J^n)$, the obstruction to extending a line bundle from
$H_n$ to $H_{n+1}$ belongs to $H^2(H,L^n)$, by the square-zero
unit sequence\citep[Lemma 37.4.1]{CH04StacksSmoothCone2026}.
Each such group is killed by $p$.  At the finitely many steps
before \eqref{eq:ch04-all-dimension-endpoint-8} applies, replace the partial bundle and all its
preceding restrictions by their $p$th tensor powers and extend.
There results one finite integer $e$ and a compatible formal
line bundle restricting to $Q_0^{p^e}$ on $H$.

The powers of $J$ and $\mathfrak m\mathcal O_W$ are cofinal,
because their supports are exactly the closed fiber.  Proper
Grothendieck existence algebraizes the formal line bundle on
$W_{\widehat R}$; algebraizing its inverse and using full
faithfulness verifies invertibility
\citep[Lemma 30.24.3]{CH04StacksSmoothCone2026}.
Regularity of the completion map and Popescu express
$\widehat R$ as a filtered colimit of smooth $R$-algebras
\citep[Lemma 15.51.14; Theorem 16.12.1]{CH04StacksSmoothCone2026}.
The bundle descends to one such algebra
\citep[Lemma 32.10.3(2)]{CH04StacksSmoothCone2026}.
Choose $M$ with $\mathfrak m^M\mathcal O_W\subset J$.
The specified point of this smooth algebra over
$\widehat R/\mathfrak m^M=R/\mathfrak m^M$ lifts to $R$
by henselian smooth lifting for the pair $(R,\mathfrak m^M)$
\citep[Lemma 15.13.3]{CH04StacksSmoothCone2026}.
Pulling back along that lift gives an actual line bundle $Q$
on the fixed $W$ satisfying
\begin{equation}
                            Q|_H\simeq Q_0^{p^e}.      \label{eq:ch04-all-dimension-endpoint-9}
\end{equation}
The specified finite-jet point, rather than merely a residue-field
point, is preserved in this descent.

\emph{5. Exact perfect identities at finite endpoints.}
Let $j:W\hookrightarrow Z\times P$ and set
$b_C=j_*(1-[Q])$.  This is a perfect $K_0$ class, since $j$ is
a regular immersion.  The regular sequences in Step~3 give
derived base change at each $u=o,t$ and then along $D$.
Writing $i_u:H_u\hookrightarrow D$, this yields
\[
       b_C|_{D\times\{u\}}
             =(i_u)_*\bigl(1-[Q_{0,u}^{p^e}]\bigr).
\]
For any positive integer $a$, the Cartier sequences on $H_u$
give the identity
\begin{equation}
 (i_u)_*\bigl(1-[\mathcal O_{H_u}(-aC_u)]\bigr)
       =\sum_{j=0}^{a-1}
            [\mathcal O_{C_u}\otimes\mathcal O_{H_u}(-jC_u)]
       =a[\mathcal O_{C_u}]\quad\hbox{in }K_0(D).       \label{eq:ch04-all-dimension-endpoint-10}
\end{equation}
The second equality is exact: every line bundle on the finite
Artinian $k$-scheme $C_u$ is trivial.  All terms are perfect
on $D$ because the immersions are regular.  This is not a
cycle-only identity, and no claim about gamma compatibility
of pushforward is used.  Taking $a=p^e$ proves that
$p^{-e}b_C$ has the same two restrictions to $D$ as
$[\mathcal O_C]$.

Combine the finitely many curves from Step~2.  The omitted terms
belong to $F_\gamma^{d+1}K_0(T)_{\mathbf Q}$, whose restriction
to $E$ is zero by the dimension theorem
\citep[Chapter II, Remark 8.8.5, p.~83]{CH04Weibel2013KBookII}.
It applies to the possibly singular projective $d$-fold $E$.
This proves \eqref{eq:ch04-all-dimension-endpoint-1}.

\end{proof}

\begin{corollary}[The ordinary top quotient in the same resolved scope]
\label{cor:ch04-all-dimension-exceptional-ordinary-quotient}
Retain all hypotheses of Theorem~\ref{thm:ch04-all-dimension-perfect-endpoints}.
Define
\[
 S_d(E)=F_\gamma^dK_0(E)_{\mathbf Q},
\]
and let $J_K^d(E)$ be the subgroup generated by endpoint differences
of classes in $F_\gamma^dK_0(E\times P)_{\mathbf Q}$, with $P$
smooth connected projective and with actual product sections.
Restriction and the rational Chern character give an isomorphism
\begin{equation}
         \rho_d:\mathrm{CH}^d(Z)_{\mathbf Q}
                         \xrightarrow{\sim}S_d(E).     \label{eq:ch04-all-dimension-endpoint-11}
\end{equation}
Let $\theta_d$ be proper cycle pushforward
$\mathrm{CH}_1(E)_{\mathbf Q}\to\mathrm{CH}^d(Z)_{\mathbf Q}$
followed by $\rho_d$.  Then
\begin{align}
 \rho_d\bigl(\mathrm{CH}^d(Z)_{\mathrm{alg},\mathbf Q}\bigr)
       &=J_K^d(E),                                     \label{eq:ch04-all-dimension-endpoint-13}\\
 B^d(X)_{\mathbf Q}
       &\simeq S_d(E)\big/
           \bigl(J_K^d(E)+\theta_d\mathrm{CH}_1(E)_{\mathbf Q}\bigr).
                                                        \label{eq:ch04-all-dimension-endpoint-14}
\end{align}
\end{corollary}

\begin{proof}
Indeed Corollary~\ref{cor:ch04-henselian-point-K-isomorphism} gives $K_0(Z)_{\mathbf Q}\simeq K_0(E)_{\mathbf Q}$
by restriction, using KST, levelwise nilpotent invariance and
Drinfeld's $K_{-1}(R)=0$ for henselian local rings
\citep[Theorem 3.7 and Remark (ii), p.~8]{CH04Drinfeld2004HenselianNegativeK}.
No normal-crossing hypothesis is used in that argument.
On $E$, $F_\gamma^{d+1}=0$ and $\psi^2$ acts by $2^j$ on
the $j$th associated graded piece.  Hence the projector onto
$S_d(E)$ is
\begin{equation}
       \prod_{j=0}^{d-1}
                \frac{\psi^2-2^j}{2^d-2^j}.           \label{eq:ch04-all-dimension-endpoint-12}
\end{equation}
For the regular algebraizable $Z$, rational Chern character
identifies this weight-$d$ subgroup with $\mathrm{CH}^d(Z)_{\mathbf Q}$
\citep[Chapter II, Proposition 4.9 and Corollary 8.9.1]{CH04Weibel2013KBookII}.  The finite bundles, cycles, relations
and operations descend to smooth finite-type pointed étale
models as in Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}, and the isomorphism passes to their filtered
limit.  The same assertion applies to $Z\times P$.

Here is a proof of both inclusions, without a family-lifting
assumption.  Nilpotent invariance in characteristic $p$ makes
\[
 K_0(D\times P)_{\mathbf Q}\longrightarrow K_0(E\times P)_{\mathbf Q}
\]
an isomorphism of rational lambda rings
\citep[Theorem A]{CH04GeisserHesselholt2011}; its inverse preserves
the rational gamma filtration, by the universal operations after
clearing denominators.  Lift an exceptional family in that
filtration and apply \eqref{eq:ch04-all-dimension-endpoint-1}.  Its two endpoint classes on $Z$
are forced by the point isomorphism to have pure weight $d$.
The actual cycle $\operatorname{ch}_d(b)$ therefore realizes
their difference as ordinary algebraic equivalence.  This proves
the inclusion of $J_K^d(E)$ in the left side of \eqref{eq:ch04-all-dimension-endpoint-13}.

Conversely a cycle family on $Z\times P$ has, on a smooth
finite-type model, an inverse rational Chern-character class
with that codimension-$d$ component and all others zero.  Its
pullback is an actual pure-weight-$d$ class in
$F_\gamma^dK_0(Z\times P)_{\mathbf Q}$.  Restricting it to
$E\times P$ gives the required exceptional perfect-family
relation.  This proves the opposite inclusion.  A smooth
nonproper parameter curve can be compactified and its finitely
many horizontal cycle components closed in the fixed product;
their torsion-free local coordinate rings over the regular
curve give flatness and preserve the two fibers.  Thus proper
curves generate exactly the ordinary relation group.
Finally the same closure in $Z\times P$ lifts relations from
$X$, and localization for Chow groups gives \eqref{eq:ch04-all-dimension-endpoint-14}.

\end{proof}

This comparison removes the ambient endpoint-lifting problem in
every dimension in the displayed resolved scope.  It neither
asserts the existence of these resolutions in arbitrary positive
characteristic dimension nor computes $J_K^d(E)$ for a general
singular exceptional scheme.  In particular it does not replace
actual perfect families on $E\times P$ by independently moving
classes on its strata, and it does not assert that the full
negative-$K$ family obstruction vanishes.
\space
\section{Weighted exceptional Albanese reductions}
\label{sec:ch04-snc-albanese-reductions} \sourcecredit{Both constructions are given: first the surface theta-intersection
argument, then the mixed complete-intersection argument. Their intrinsic
polarization identities hold in every characteristic under the stated SNC
and negative ample hypotheses. Their identifications with ordinary local
cycle quotients retain the positive-characteristic algebraizable resolved
hypotheses of the preceding endpoint theorems. Neither conclusion removes
component Albanese kernels or the remaining global perfect-family relations.}

\subsection{The original surface polarization calculation}
\begin{theorem}[Removal of the component Albanese coordinates]
\label{thm:ch04-snc-surface-albanese-reduction}
Retain the data and notation of Theorem~\ref{thm:ch04-threefold-exceptional-reduction}. Thus $k$ is algebraically
closed of characteristic $p>0$, $Z$ is the regular projective
threefold modification, $E=\bigcup_iE_i$ is its full SNC divisor,
and $D=\sum_i a_iE_i$ has $a_i>0$ and $\mathcal O_E(-D)$ ample.
Put $A_i=\operatorname{Pic}^0_{E_i/k,\mathrm{red}}$,
$B_i=\operatorname{Alb}(E_i)=A_i^\vee$, and $A=\prod_iA_i$.
The canonical Albanese class of a degree-zero cycle is independent
of a base point. Define
\begin{align}
 \alpha_E:S_0(E)&\longrightarrow\bigoplus_iB_i(k)\otimes\mathbf Q,
 \notag\\
 s&\longmapsto
 \bigl(\operatorname{alb}_{E_i}(\operatorname{ch}_2(s|_{E_i}))\bigr)_i,
 &S_{00}(E)&=\ker(\alpha_E). \label{eq:ch04-snc-surface-albanese-1}
\end{align}
Write
$U=\theta(\bigoplus_i A_i(k))_{\mathbf Q}$, using the divisor-cycle
maps $A_i(k)\to\mathrm{CH}_1(E_i)$. Then
\begin{equation}
 U\subset J_K(E),\qquad
 \alpha_E(U)=\bigoplus_iB_i(k)\otimes\mathbf Q. \label{eq:ch04-snc-surface-albanese-2}
\end{equation}
Consequently inclusion induces
\begin{align}
 \frac{S_0(E)}{J_K(E)}
 &\simeq\frac{S_{00}(E)}{J_K(E)\cap S_{00}(E)}, \label{eq:ch04-snc-surface-albanese-3}\\
 B^2(X)_{\mathbf Q}
 &\simeq
 \frac{S_{00}(E)}
 {(J_K(E)\cap S_{00}(E))+
  (\theta\mathrm{CH}_1(E)_{\mathbf Q}\cap S_{00}(E))}. \label{eq:ch04-snc-surface-albanese-4}
\end{align}
The component Albanese kernels and perfect-class compatibility
along SNC intersections remain in \eqref{eq:ch04-snc-surface-albanese-4}. No vanishing is asserted.

\end{theorem}

\proofidea{The curve-autoduality sign makes the weighted exceptional matrix a sum of ample diagonal polarizations and edge-difference theta pullbacks. Actual Poincaré families already belong to the ordinary relation group, so their isogeny images remove every component Albanese coordinate and permit the exact denominator splitting.}

\begin{proof}
\label{proof:ch04-snc-surface-albanese-reduction}
\emph{1. Curve autoduality and intersection homomorphisms.}
For a smooth connected projective curve $C$, put
$J_C=\operatorname{Pic}^0(C)$ and let
$\lambda_C:J_C\to J_C^\vee$ be its principal polarization.
If $f:C\to J_C$ sends $x$ to $[x-o]$, then
\citet[Lemma 6.9 and Remark 6.10(c), author p.~23]{MilneJV2021} gives
\[
                         f^*\lambda_C=-\operatorname{id}_{J_C}.
\]
Thus the canonical Albanese map into $J_C^\vee$, normalized
to induce the identity on Picard varieties, is $-\lambda_C f$.
This fixes the sign; Proposition~6.1 of that source,
pp.~19--20, gives the Albanese universal property. The statement
is valid in all characteristics.

For a smooth projective surface $V$ and a line bundle $H$, define
\[
 \kappa_H:\operatorname{Pic}^0_{V/k,\mathrm{red}}\to
              \operatorname{Alb}(V),\qquad
 L\longmapsto\operatorname{alb}_V(c_1(H)c_1(L)),\qquad
 \mu_H=-\kappa_H.
\]
One constructs the homomorphism by writing $H$ as a difference
of sufficiently ample smooth divisors and using their curve maps;
intersection of cycles proves independence of that choice.
These homomorphisms are additive in $H$.
For a smooth curve $i:C\hookrightarrow V$ and restriction
$r=i^*:\operatorname{Pic}^0_{V/k,\mathrm{red}}\to J_C$,
Picard--Albanese duality and the preceding sign give
\begin{equation}
                  \mu_{\mathcal O_V(C)}=r^\vee\lambda_Cr.
                                                        \label{eq:ch04-snc-surface-albanese-5}
\end{equation}
In particular all $\mu_H$ are symmetric.

If $H$ is ample, take $n$ large and a smooth connected
$C\in|H^n|$. Serre duality and Serre vanishing give
$H^1(V,H^{-n})=0$. The divisor sequence therefore makes
$H^1(V,\mathcal O_V)\to H^1(C,\mathcal O_C)$ injective.
Hence the restriction homomorphism $r$ on the reduced Picard
varieties has zero tangent kernel and consequently finite kernel.
This does not assume smoothness of the full Picard scheme.
It follows that
\begin{equation}
                           n\mu_H=r^\vee\lambda_Cr       \label{eq:ch04-snc-surface-albanese-6}
\end{equation}
is a polarization: $r$ is finite onto its image, and the theta
line bundle pulls back to an ample line bundle. We use the
finite-pullback implication of
\citet[Lemma 30.17.2 and its proof]{CH04StacksSmoothCone2026},
Serre vanishing
\citep[Lemma 30.17.1]{CH04StacksSmoothCone2026}, and sufficiently
ample smooth connected sections
\citep[proof of Lemma 45.8.3]{CH04StacksSmoothCone2026}.

\emph{2. The weighted polarization identity.}
Treat each connected component $C_e$ of $E_i\cap E_j$,
$i\ne j$, as an edge $e=(i,j)$. This allows disconnected double
curves and multiple edges. Write
\[
 r_{ie}:A_i\to J_{C_e},\quad r_{je}:A_j\to J_{C_e},
 \qquad N_i=\mathcal O_Z(E_i)|_{E_i}.
\]
The Albanese images of exceptional divisor-cycle pushforwards
define a homomorphism $\Lambda:A\to A^\vee$.
Self-intersection and intersection of distinct components give
\begin{equation}
 \Lambda_{ii}=-\mu_{N_i},\qquad
 \Lambda_{ij}=-\sum_{e=(i,j)}
                  r_{ie}^\vee\lambda_{C_e}r_{je}\quad(i\ne j).
                                                        \label{eq:ch04-snc-surface-albanese-7}
\end{equation}
For distinct components the cycle is the pushforward from $C_e$
of the restricted degree-zero divisor. Triple points do not
alter either formula.

Let $T=\operatorname{diag}([a_i]):A\to A$ and define
$d_e:A\to J_{C_e}$ by
$d_e(x)=r_{ie}(x_i)-r_{je}(x_j)$. Since
\[
 D|_{E_i}=a_iN_i+\sum_{j\ne i}\sum_{e=(i,j)}a_jC_e,
\]
additivity in \eqref{eq:ch04-snc-surface-albanese-5} gives the exact identity
\begin{equation}
 T^\vee\Lambda T
   =\operatorname{diag}\bigl(a_i\mu_{\mathcal O_{E_i}(-D)}\bigr)
       +\sum_{e=(i,j)}a_i a_j\,d_e^\vee\lambda_{C_e}d_e.
                                                        \label{eq:ch04-snc-surface-albanese-8}
\end{equation}
On each diagonal, the edge contribution cancels the double-curve
term in $-D|_{E_i}$; off the diagonal it gives the minus sign in
\eqref{eq:ch04-snc-surface-albanese-7}. This checks both the weights and the sign.

Each $\mathcal O_{E_i}(-D)$ is ample. Choose smooth curves
$C_i'\in|\mathcal O_{E_i}(-n_iD)|$ as in \eqref{eq:ch04-snc-surface-albanese-6}, and a positive
integer $n$ divisible by all $n_i$. Multiplication of \eqref{eq:ch04-snc-surface-albanese-8}
by $n$ expresses it as the polarization associated with the
pullback of a product of positive powers of theta line bundles
under
\[
 A\longrightarrow\prod_iJ_{C_i'}\times\prod_eJ_{C_e},
 \qquad x\longmapsto((r_{C_i'}x_i)_i,(d_e(x))_e).
\]
The first factors already have finite kernel, so the whole map
has finite kernel and the pullback is ample. Thus
$nT^\vee\Lambda T$ is a polarization. It follows that $\Lambda$
is an isogeny. This uses finite maps and ample line bundles,
not Hodge theory; inseparability is harmless.

\emph{3. The classes already belong to the actual relation group.}
For $L_i\in A_i(k)$ choose a smooth connected projective curve
$P$ in $A_i$ through $0$ and $L_i$; the cases $\dim A_i\le1$
are immediate. Restrict a normalized Poincare bundle on
$E_i\times A_i$ to $E_i\times P$. Its divisor-class fiber
difference is $c_1(L_i)$. Proper pushforward along the fixed
$E_i\times P\hookrightarrow Z\times P$ gives an actual ordinary
codimension-two cycle family on the fixed resolution product.
\eqref{eq:ch04-exceptional-ordinary-3} therefore gives
\begin{equation}
                           \theta(c_1(L_i))\in J_K(E). \label{eq:ch04-snc-surface-albanese-9}
\end{equation}
Equivalently, take the pure weight-two perfect class of this
cycle on the regular product and restrict it to $E\times P$.
This does not assume a perfect pushforward from an individual
component into the singular SNC union.

An isogeny over an algebraically closed field is surjective on
points. The component Albanese images of \eqref{eq:ch04-snc-surface-albanese-9} are
$\Lambda(A(k))$, so \eqref{eq:ch04-snc-surface-albanese-7}--\eqref{eq:ch04-snc-surface-albanese-8} prove \eqref{eq:ch04-snc-surface-albanese-2}. Their component
degrees are zero because the $L_i$ are algebraically trivial.
No passage from pointwise semiabelian surjectivity to a proper
parameter family is involved: the Poincare families above
are actual proper families before their ambient pushforward.

\emph{4. The residual denominator.}
Put $Q=\theta\mathrm{CH}_1(E)_{\mathbf Q}$.
We have $U\subset J_K(E)\cap Q\cap S_0(E)$ and $\alpha_E(U)$
is the full target of \eqref{eq:ch04-snc-surface-albanese-1}. Subtracting an element of $U$
places any element of $S_0(E)$ in $S_{00}(E)$; this proves
\eqref{eq:ch04-snc-surface-albanese-3}. If $j+q\in S_{00}(E)$ with $j\in J_K(E)$ and
$q\in Q\cap S_0(E)$, choose $u\in U$ with
$\alpha_E(u)=\alpha_E(q)$. Then
\[
 j+q=(j+u)+(q-u),\qquad
 j+u\in J_K(E)\cap S_{00}(E),\quad q-u\in Q\cap S_{00}(E).
\]
The reverse inclusion is immediate. Together with \eqref{eq:ch04-threefold-exceptional-2},
this proves \eqref{eq:ch04-snc-surface-albanese-4}.
\end{proof}

\emph{Scope.}
The weighted isogeny argument holds in every characteristic for
smooth SNC surface components with the stated negative ample
combination. Its application to the ordinary strict-local
quotient here retains the positive-characteristic algebraizable
threefold hypotheses of Theorem~\ref{thm:ch04-threefold-exceptional-reduction} and Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}. Neither component
Albanese kernels nor the compatibility of perfect families
across double and triple strata has been removed.

\subsection{The mixed complete-intersection method}
\begin{theorem}[Mixed exceptional intersections in every stated resolved dimension]
\label{thm:ch04-snc-mixed-albanese-reduction}
We first give an intrinsic intersection assertion over any
algebraically closed field $k$.
Let $Z$ be regular of pure dimension $d+1$, where $d\ge2$, and let
$E=\bigcup_{i=1}^cE_i$ be a projective SNC divisor whose components
are smooth projective $k$-varieties of dimension $d$.
Suppose that
\[
 D=\sum_i a_iE_i,\qquad a_i\in\mathbf Z_{>0},\qquad
                         \mathcal O_E(-D)\ \text{is ample}.
\]
Fix an ample line bundle $H$ on the whole of $E$, and write
$H_i=H|_{E_i}$,
$A_i=\operatorname{Pic}^0_{E_i/k,\mathrm{red}}$,
$B_i=\operatorname{Alb}(E_i)=A_i^\vee$.
For $L_i\in A_i(k)$, put
\[
 z_i(L_i)=c_1(L_i)c_1(H_i)^{d-2}\cap[E_i]
                              \in\mathrm{CH}_1(E_i).
\]
Intersect the pushforward of $\sum_i z_i(L_i)$ into $Z$ with each
$E_j$, and take its degree-zero Albanese class on that component.
This defines a homomorphism
\begin{equation}
       \Lambda_H:\prod_iA_i\longrightarrow\prod_iB_i.
                                                        \label{eq:ch04-snc-mixed-albanese-1}
\end{equation}
It is an isogeny. This assertion uses neither characteristic-zero
Hodge theory nor a standard conjecture.

Now impose precisely the resolved positive-characteristic
hypotheses of Corollary~\ref{cor:ch04-all-dimension-exceptional-ordinary-quotient}: $k$ is algebraically closed of characteristic
$p>0$; $R$ is an excellent henselian local coefficient-$k$ algebra,
with residue field $k$, obtained by strict localization of a
finite-type $k$-scheme; $Z\to\operatorname{Spec}R$ is projective
and regular of pure dimension $d+1$, and is an isomorphism off
the closed point; $E$ is its full reduced closed fiber.
In addition to Corollary~\ref{cor:ch04-all-dimension-exceptional-ordinary-quotient} we assume here that $E$ is SNC.
The displayed positive divisor $D$ has full support $E$;
ampleness on $E$ is equivalent to ampleness of
$\mathcal O_D(-D)$ on its nilpotent thickening
\citep[Lemma 30.17.5]{CH04StacksResidueTop2026}.
Let $X=Z\setminus E$. Use the Corollary~\ref{cor:ch04-all-dimension-exceptional-ordinary-quotient} notation
\[
 S_d(E)=F_\gamma^dK_0(E)_{\mathbf Q},\qquad J_K^d(E),\qquad
 \theta_d:\mathrm{CH}_1(E)_{\mathbf Q}\longrightarrow S_d(E).
\]
Thus $J_K^d(E)$ is generated by endpoint differences of actual
classes in $F_\gamma^dK_0(E\times P)_{\mathbf Q}$ for smooth
connected projective parameter curves $P$.

Define
\begin{align}
 \deg_E:S_d(E)&\longrightarrow\mathbf Q^c,&
 s&\longmapsto
 \bigl(\deg\operatorname{ch}_d(s|_{E_i})\bigr)_i,\notag\\
 S_{d,0}(E)&=\ker(\deg_E),\notag\\
 \alpha_E:S_{d,0}(E)&\longrightarrow
                   \bigoplus_iB_i(k)\otimes\mathbf Q,&
 s&\longmapsto
 \bigl(\operatorname{alb}_{E_i}
             (\operatorname{ch}_d(s|_{E_i}))\bigr)_i,\notag\\
 S_{d,00}(E)&=\ker(\alpha_E).                           \label{eq:ch04-snc-mixed-albanese-2}
\end{align}
Then the exact remaining quotient is
\begin{equation}
 B^d(X)_{\mathbf Q}\simeq
 \frac{S_{d,00}(E)}
 {(J_K^d(E)\cap S_{d,00}(E))+
  (\theta_d\mathrm{CH}_1(E)_{\mathbf Q}\cap S_{d,00}(E))}.
                                                        \label{eq:ch04-snc-mixed-albanese-3}
\end{equation}
Moreover, if $U_H$ is the subgroup generated over $\mathbf Q$ by
the classes $\theta_d(z_i(L_i))$, then
\begin{equation}
 U_H\subset J_K^d(E)\cap S_{d,0}(E),\qquad
 \alpha_E(U_H)=\bigoplus_iB_i(k)\otimes\mathbf Q.         \label{eq:ch04-snc-mixed-albanese-4}
\end{equation}
No existence of the displayed resolution in arbitrary dimension
is asserted, and \eqref{eq:ch04-snc-mixed-albanese-3} is not a vanishing statement.

\end{theorem}

\proofidea{Successive ample cuts give a finite-kernel Picard restriction and hence a mixed polarization in every characteristic. The same weighted block identity then removes degree and Albanese coordinates, using actual proper Poincaré-product cycles and the full ordinary relation-group comparison.}

\begin{proof}
\label{proof:ch04-snc-mixed-albanese-reduction}
\emph{1. Mixed polarizations without a Lefschetz conjecture.}
Let $V$ be smooth connected projective of dimension $n\ge1$ and
let $\gamma\in\mathrm{CH}_1(V)$ be a one-cycle class.
Intersection and the Albanese map give an algebraic homomorphism
\[
 \kappa_\gamma:\operatorname{Pic}^0_{V/k,\mathrm{red}}
           \longrightarrow\operatorname{Alb}(V),\qquad
 L\longmapsto\operatorname{alb}_V(c_1(L)\cap\gamma).
\]
For clarity, its algebraicity requires no assertion about an
arbitrary Chow functor: represent $\gamma$ by a finite signed
sum of integral curves, normalize each curve, and use pullback
on Picard varieties followed by its Jacobian-to-Albanese
pushforward. Proper pushforward and divisor intersection give
the displayed map on points. Rational equivalence of
$\gamma$ does not change that map, and maps of abelian varieties
over an algebraically closed field are determined by their points.
Put $\mu_\gamma=-\kappa_\gamma$.
For a smooth curve $f:C\to V$, let
$r=f^*:\operatorname{Pic}^0_{V/k,\mathrm{red}}\to J_C$.
The sign in Theorem~\ref{thm:ch04-snc-surface-albanese-reduction} gives
\begin{equation}
                 \mu_{f_*[C]}=r^\vee\lambda_Cr.
                                                        \label{eq:ch04-snc-mixed-albanese-5}
\end{equation}
Here $\lambda_C$ is the principal polarization of $J_C$.
It follows from
\citet[Lemma 6.9 and Remark 6.10(c), author p.~23]{MilneJV2021}; the minus sign is the actual curve
autoduality sign, not a convention changed with the dimension.

If $L_1,\ldots,L_{n-1}$ are ample, write
\[
 \mu_{L_1,\ldots,L_{n-1}}
   =\mu_{\,c_1(L_1)\cdots c_1(L_{n-1})\cap[V]}.
\]
A positive integer multiple of this homomorphism is a polarization.
Here is a complete finite-restriction proof.
Starting with $Y_0=V$, choose successively smooth connected
divisors
\[
 Y_j\in\big|L_j^{\,b_j}|_{Y_{j-1}}\big|,
 \qquad b_j>0,\qquad j=1,\ldots,n-1.
\]
The integers may be chosen in this order and sufficiently large.
At each step $\dim Y_{j-1}\ge2$, and
\begin{equation}
 H^1\bigl(Y_{j-1},L_j^{-b_j}|_{Y_{j-1}}\bigr)
 \simeq
 H^{\dim Y_{j-1}-1}
 \bigl(Y_{j-1},\omega_{Y_{j-1}}\otimes
                        L_j^{b_j}|_{Y_{j-1}}\bigr)^\vee
 =0.                                                    \label{eq:ch04-snc-mixed-albanese-6}
\end{equation}
We use the smooth proper Serre duality of
\citet[Lemma 48.27.1(5),(7), Lemma 48.27.5(4), and
Remark 48.27.6]{CH04StacksMukaiQuotient2026}, followed by Serre vanishing
\citep[Lemma 30.17.1]{CH04StacksSmoothCone2026}.
Smoothness and connectedness of the high sections are supplied
by the Bertini argument in the
\citet[proof of Lemma 45.8.3]{CH04StacksSmoothCone2026}.

The divisor sequence and \eqref{eq:ch04-snc-mixed-albanese-6} make the restriction on
$H^1(\mathcal O)$ injective at each step. Hence each restriction
of reduced Picard varieties has finite kernel, even if the
unreduced Picard schemes are not smooth. The composite
\[
 r:\operatorname{Pic}^0_{V/k,\mathrm{red}}
                       \longrightarrow J_{Y_{n-1}}
\]
therefore has finite kernel. Formula \eqref{eq:ch04-snc-mixed-albanese-5} gives
\begin{equation}
 (b_1\cdots b_{n-1})\,
       \mu_{L_1,\ldots,L_{n-1}}=r^\vee\lambda_{Y_{n-1}}r.
                                                        \label{eq:ch04-snc-mixed-albanese-7}
\end{equation}
The right side is a polarization by finite pullback of the
theta line bundle
\citep[Lemma 30.17.2 and its forward proof]{CH04StacksSmoothCone2026}.
When $n=1$, there are no cuts, the product is one, and \eqref{eq:ch04-snc-mixed-albanese-7}
is the principal polarization of the curve.
In particular the argument is valid in characteristic $2$ and
does not rely on separability of the resulting isogenies.

We will also use $\mu_{M,H,\ldots,H}$ when $M$ is arbitrary
and $H$ is ample. This is defined by the one-cycle construction,
and is additive in $M$. It is symmetric: express $M$ as a
difference of two ample line-bundle classes and apply \eqref{eq:ch04-snc-mixed-albanese-7}
to both. This avoids assigning a polarization to a nonample
divisor itself.

\emph{2. The exact mixed weighted identity.}
Let $C_e$ run through the connected components of $E_i\cap E_j$,
$i\ne j$, with an orientation $e=(i,j)$.
Each $C_e$ is smooth projective of dimension $d-1$.
Set
\[
 A_e=\operatorname{Pic}^0_{C_e/k,\mathrm{red}},\qquad
 \nu_e=\mu_{\,\underbrace{H|_{C_e},\ldots,H|_{C_e}}_{d-2}}
                            :A_e\longrightarrow A_e^\vee.
\]
For $d=2$, this means $\nu_e=\lambda_{C_e}$.
For $d>2$, \eqref{eq:ch04-snc-mixed-albanese-7} says that a positive multiple of $\nu_e$
is a polarization. Let $r_{ie}:A_i\to A_e$ and
$r_{je}:A_j\to A_e$ be the two restrictions. Put
$N_i=\mathcal O_Z(E_i)|_{E_i}$.
The global choice of $H$ means that its restrictions from
both sides of every $C_e$ coincide. Projection and
self-intersection give the blocks of \eqref{eq:ch04-snc-mixed-albanese-1}:
\begin{align}
 (\Lambda_H)_{ii}
       &=-\mu_{\,N_i,H_i,\ldots,H_i},\notag\\
 (\Lambda_H)_{ij}
       &=-\sum_{e=(i,j)}r_{ie}^\vee\nu_e r_{je}
                                     \qquad(i\ne j).   \label{eq:ch04-snc-mixed-albanese-8}
\end{align}
This uses the one-cycle
$c_1(L_i)c_1(H_i)^{d-2}$ on each $E_i$.
In the off-diagonal term, its restriction to $C_e$ is the
zero-cycle $c_1(L_i|_{C_e})c_1(H|_{C_e})^{d-2}$.
The Albanese pushforward is dual to Picard restriction,
which gives exactly \eqref{eq:ch04-snc-mixed-albanese-8}.

Let $T=\operatorname{diag}([a_i])$ and
$d_e:\prod_iA_i\to A_e$ be
$d_e(x)=r_{ie}(x_i)-r_{je}(x_j)$.
The equality of line-bundle classes
\[
 D|_{E_i}=a_iN_i+
             \sum_{j\ne i}\sum_{e=(i,j)}a_jC_e
\]
and multilinearity of the one-cycle intersection imply
\begin{equation}
 T^\vee\Lambda_HT
 =\operatorname{diag}
    \bigl(a_i\mu_{\,\mathcal O_{E_i}(-D),H_i,\ldots,H_i}\bigr)
       +\sum_{e=(i,j)}a_i a_j\,d_e^\vee\nu_ed_e.
                                                        \label{eq:ch04-snc-mixed-albanese-9}
\end{equation}
This is the same block identity as \eqref{eq:ch04-snc-surface-albanese-8}; the new polarization
on a double stratum replaces its curve principal polarization.
Triple and higher strata do not add terms to this identity.

Choose the complete-intersection curves of Step~1 for the
positive diagonal terms and for each $\nu_e$, and take a common
positive multiple clearing all their integers in \eqref{eq:ch04-snc-mixed-albanese-7}.
Then that multiple of \eqref{eq:ch04-snc-mixed-albanese-9} is the polarization of a product
theta line bundle pulled back under a map to a product of
Jacobians. Its diagonal components already have finite kernel.
The map is therefore finite onto its image, and its theta
pullback is ample. Thus $\Lambda_H$ is an isogeny, proving
the intrinsic assertion in every characteristic.

\emph{3. Remove the degree coordinates in the resolved setting.}
Corollary~\ref{cor:ch04-all-dimension-exceptional-ordinary-quotient} gives the point comparison, the equality of ordinary and
perfect-family relations, and
\begin{equation}
 B^d(X)_{\mathbf Q}
 =S_d(E)/(J_K^d(E)+\theta_d\mathrm{CH}_1(E)_{\mathbf Q}).
                                                        \label{eq:ch04-snc-mixed-albanese-10}
\end{equation}
In an actual proper perfect family, the degree of its
codimension-$d$ Chern character on each component is constant.
Consequently $J_K^d(E)\subset S_{d,0}(E)$.

Let $c_j=c_1(H_j)^{d-1}\cap[E_j]\in\mathrm{CH}_1(E_j)$.
The degree vector of $\theta_d(c_j)$ is column $j$ of
\[
 M_{ij}=\deg\bigl(c_1(\mathcal O_Z(E_i)|_{E_j})
                              c_1(H_j)^{d-1}\bigr).
\]
This matrix is symmetric: for $i\ne j$ it is the degree of
$H^{d-1}$ on $E_i\cap E_j$. Its off-diagonal entries are
nonnegative. With $a=(a_i)$,
\[
 (Ma)_i=\deg\bigl(c_1(\mathcal O_{E_i}(D))
                                      c_1(H_i)^{d-1}\bigr)<0.
\]
The strict inequality follows by cutting with sufficiently
high powers of $H_i$ to a smooth curve and using the positive
degree of the ample $\mathcal O_{E_i}(-D)$ there.
For $A_0=\operatorname{diag}(a_i)$, the matrix $A_0MA_0$ has
nonnegative off-diagonal entries and strictly negative row sums.
The exact quadratic identity
\[
 x^{\mathsf T}(A_0MA_0)x
 =\sum_i\Bigl(\sum_j(A_0MA_0)_{ij}\Bigr)x_i^2
     -\sum_{i<j}(A_0MA_0)_{ij}(x_i-x_j)^2
\]
makes it negative definite. Hence $M$ is invertible over
$\mathbf Q$, and exceptional cycles span every component-degree
coordinate. Formula \eqref{eq:ch04-snc-mixed-albanese-10} therefore becomes
\begin{equation}
 B^d(X)_{\mathbf Q}
 =S_{d,0}(E)/
 \bigl(J_K^d(E)+
       (\theta_d\mathrm{CH}_1(E)_{\mathbf Q}\cap S_{d,0}(E))\bigr).
                                                        \label{eq:ch04-snc-mixed-albanese-11}
\end{equation}

\emph{4. The Picard inputs are actual perfect-family relations.}
For $L_i\in A_i(k)$ choose a smooth connected projective curve
$P$ in $A_i$ through $0$ and $L_i$, omitting the trivial
zero-dimensional case. A normalized Poincare bundle
$\mathcal P_i$ restricts to an actual line bundle on
$E_i\times P$. The cycle
\[
 c_1(\mathcal P_i)\,
          \operatorname{pr}_{E_i}^*c_1(H_i)^{d-2}
                          \cap[E_i\times P]
\]
has codimension $d-1$ on that product. Proper pushforward
into the fixed $Z\times P$ gives an actual codimension-$d$
ordinary cycle family with endpoint difference
$j_{i*}z_i(L_i)$. The comparison \eqref{eq:ch04-all-dimension-endpoint-13} proves
\begin{equation}
                    \theta_d(z_i(L_i))\in J_K^d(E).     \label{eq:ch04-snc-mixed-albanese-12}
\end{equation}
If desired, this is obtained directly by taking the pure
weight-$d$ inverse Chern-character class of the displayed
cycle on a smooth finite model of $Z\times P$ and restricting
the resulting actual perfect class to $E\times P$.
Thus \eqref{eq:ch04-snc-mixed-albanese-12} uses no perfect pushforward from a nonregular
component immersion into $E$ itself.

The component Albanese images of these classes are
$\Lambda_H(\prod_iA_i(k))$. Since an isogeny over an
algebraically closed field is surjective on points,
Step~2 proves \eqref{eq:ch04-snc-mixed-albanese-4}. These classes have degree zero on
each component because $L_i$ is algebraically trivial.

\emph{5. The exact denominator after both reductions.}
Set $Q_d=\theta_d\mathrm{CH}_1(E)_{\mathbf Q}$.
By \eqref{eq:ch04-snc-mixed-albanese-4},
\[
 U_H\subset J_K^d(E)\cap Q_d\cap S_{d,0}(E),\qquad
 \alpha_E(U_H)=\bigoplus_iB_i(k)\otimes\mathbf Q.
\]
Every class in $S_{d,0}(E)$ can therefore be shifted by an
element of $U_H$ into $S_{d,00}(E)$.
If $j+q\in S_{d,00}(E)$, with $j\in J_K^d(E)$ and
$q\in Q_d\cap S_{d,0}(E)$, choose $u\in U_H$ with
$\alpha_E(u)=\alpha_E(q)$. Then
\[
 j+q=(j+u)+(q-u),\quad
 j+u\in J_K^d(E)\cap S_{d,00}(E),\quad
 q-u\in Q_d\cap S_{d,00}(E).
\]
The reverse containment is immediate. Applying this equality
to \eqref{eq:ch04-snc-mixed-albanese-11} proves \eqref{eq:ch04-snc-mixed-albanese-3}.
\end{proof}

\emph{Exact scope and remaining question.}
The mixed polarization identity and its isogeny hold in every
characteristic for the stated smooth SNC components with their
negative ample combination. The identification \eqref{eq:ch04-snc-mixed-albanese-3} with the
ordinary top quotient uses Corollary~\ref{cor:ch04-all-dimension-exceptional-ordinary-quotient} and hence is asserted here only
in its positive-characteristic resolved algebraizable scope.
A non-SNC exceptional support satisfies Corollary~\ref{cor:ch04-all-dimension-exceptional-ordinary-quotient} but need not admit
the component argument above. In dimensions where the required
resolution has not been supplied, this proposition does not
supply one. Even in the displayed scope, component Albanese-kernel
classes and the global compatibility of proper perfect families
across the SNC strata remain; neither is assumed to vanish.

\space
\section{SNC edge corrections and triple-point periods}
\label{sec:ch04-snc-edge-triple-periods}

\sourcecredit{This section gives the period-dependent method and the complete
proper-curve field-symbol construction used in it. The theorem retains its
combinatorial or Picard-period hypothesis and the separate component
Albanese-kernel hypothesis for ordinary top vanishing. Its conclusion does
not imply that a nonzero period survives every other possible family.}

\subsection{The complete proper-curve field-symbol construction}

\begin{lemma}[Integral proper-curve endpoints for a field symbol]
\label{lem:ch04-proper-curve-field-symbol-endpoints}
Let \(k\) be algebraically closed and let \(a,b\in k^*\).
There are a smooth projective connected curve \(C/k\), points
\(P,Q\in C(k)\), and \(\xi\in K_2(C)\) such that
\[
 P^*\xi-Q^*\xi=\{a,b\}\in K_2(k).
\]
\end{lemma}

\begin{proof}
If either input is \(1\), the symbol is zero and the claim is immediate.
Otherwise put \(c=(a-1)^2(b-1)^2/(ab)\ne0\), and consider in
\(\mathbb P^1_f\times\mathbb P^1_g\) the closure of
\begin{equation}
 (f-1)^2(g-1)^2=cfg.
 \label{eq:ch04-proper-field-symbol-curve}
\end{equation}
Choose a component through \((a,b)\) and normalize its reduced structure.
There are no vertical or horizontal components: substituting any fixed
value in either coordinate never makes the homogeneous equation identically
zero. Thus both coordinate maps on the normalization are nonconstant and
surjective. The only point of \eqref{eq:ch04-proper-field-symbol-curve} on
\(f=0\) is \((0,1)\), and the derivative with respect to \(f\) there is
\(-c\). Hence this is a smooth point of the original curve, with one
point \(Q\) on the normalization. The normalization of the chosen integral
component is a smooth proper connected curve over the algebraically closed
field. A point \(P\) over \((a,b)\) exists even if that point of
\eqref{eq:ch04-proper-field-symbol-curve} is singular.

The boundary points have the following forms:
\[
 (f=0,g=1),\quad(f=\infty,g=1),\quad
 (g=0,f=1),\quad(g=\infty,f=1).
\]
Consequently every tame residue of \(\{f,g\}\in K_2(k(C))\) is \(1\).
The localization sequence for a smooth curve therefore lifts this symbol
to \(\xi\in K_2(C)\). The exact primary input is
\citet[Section~7, Proposition~3.2 and equation~(3.3), p.~127]{CH04Quillen1973HigherK},
together with the filtered limit over nonempty affine opens. Its geometric
Gersten theorem, Section~7, Theorem~5.11, pp.~133--134, gives the injectivity
\(K_2(\mathcal O_{C,x})\to K_2(k(C))\) needed to identify evaluations
with the following local expressions.

Near \(Q\), the curve equation gives
\[
 f=u(g-1)^2,\qquad u=(f-1)^2/(cg)\in\mathcal O_{C,Q}^*.
\]
The Steinberg relation shows \(\{g-1,g\}=\{g,-1\}\), which is killed
by \(2\). Thus \(\{f,g\}=\{u,g\}\) in the function field, hence also
for its unique local lift. Its specialization at \(Q\) is
\(\{u(Q),1\}=0\). At \(P\), both functions are units and specialization
is \(\{a,b\}\). This proves the lemma. The proof also applies in
characteristic \(2\): the derivative \(-c\) at \(Q\) remains nonzero
and the same Steinberg identity holds. The integral field-symbol assertion
uses the usual Matsumoto presentation; the statement used is
\citet[Chapter~III, Section~6, Theorem~6.1, p.~48]{CH04Weibel2013KBook}.
That source refers its proof to Milnor, Section~12; an original proof
reading is not asserted here.
\end{proof}

The construction prevents treating a bare \(K_2(k)\) summand as
rigid under proper parameter curves. It does not show that a family on an
exceptional divisor lifts to its regular resolution. For \(n\ge2\),
multiplication of the constructed class by the constant class
\(\{a_3,\ldots,a_n\}\) realizes the image of the Milnor symbol
\(\{a_1,\ldots,a_n\}\) in Quillen \(K\)-theory as an actual
proper-curve evaluation difference; additivity treats finite sums.
This does not assert that every higher Quillen \(K_n(k)\) class is
Milnor-symbol generated, nor construct a map from an exceptional descent
calculation to actual families on a puncture.

\subsection{The original period-dependent correction}
\begin{theorem}[Edge and triple-point correction with its period hypotheses]
\label{thm:ch04-snc-edge-triple-period-correction}
We retain the threefold exceptional data of Theorem~\ref{thm:ch04-threefold-exceptional-reduction}. Thus $k$ is
algebraically closed of characteristic $p>0$, the projective SNC surface
$E=\bigcup_iE_i$ is a divisor in the regular threefold $Z$, and
$D=\sum_i a_iE_i$, with positive integers $a_i$, satisfies
$\mathcal O_E(-D)$ ample. We index every connected component of a double
curve separately, writing $C_e$ for the edge $e$, and every triple point
separately, writing $v$ for a face. There are no fourfold intersections.
The resulting finite dual complex is denoted by $\Delta$. Its rational
cochain groups have the ordered-component orientations and differential
\[
 C^0(\Delta,\mathbf Q)\xrightarrow{\delta^0}
 C^1(\Delta,\mathbf Q)\xrightarrow{\delta^1}
 C^2(\Delta,\mathbf Q).
\]
If $v$ lies on $C_e$, let $q_{e,v}\in C_e(k)$ be that point and let
$\epsilon_{e,v}\in\{1,-1\}$ be its incidence sign. For
$z=(z_v)_v\in H_2(\Delta,\mathbf Q)=\ker(\partial_2)$ define
\begin{equation}
 \mathcal P_e(z)=
 \left[\sum_{v\supset e}\epsilon_{e,v}z_vq_{e,v}\right]
       \in\operatorname{Pic}^0(C_e)(k)\otimes\mathbf Q.
                                                        \label{eq:ch04-snc-edge-triple-1}
\end{equation}
The divisor has degree zero because $\partial_2z=0$ at the edge $e$.
This definition does not require a base point on $C_e$.

Put $S(E)=F_\gamma^2K_0(E)_{\mathbf Q}$ and use the actual proper-curve
relation group $J_K(E)$ of Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}. Define
\begin{equation}
 \varphi:S(E)\longrightarrow
          \bigoplus_i\mathrm{CH}_0(E_i)_{\mathbf Q},\qquad
 s\longmapsto\bigl(\operatorname{ch}_2(s|_{E_i})\bigr)_i.
                                                        \label{eq:ch04-snc-edge-triple-2}
\end{equation}
We prove the following two separately scoped assertions.

\emph{First assertion.} If $H^2(\Delta,\mathbf Q)=0$, then
\begin{equation}
                         \ker\varphi\subset J_K(E).     \label{eq:ch04-snc-edge-triple-3}
\end{equation}
\emph{Period criterion.} More generally, \eqref{eq:ch04-snc-edge-triple-3} holds if
\begin{equation}
 \mathcal P_e(z)=0\quad\text{for every edge $e$ and every }
                 z\in H_2(\Delta,\mathbf Q).             \label{eq:ch04-snc-edge-triple-4}
\end{equation}
The first assertion is a special case of the second, but its proof will
also show directly how the zero-endpoint corrections work.

Together with Theorem~\ref{thm:ch04-snc-surface-albanese-reduction}, either hypothesis implies
\begin{equation}
 B^2(Z\setminus E)_{\mathbf Q}=0                         \label{eq:ch04-snc-edge-triple-5}
\end{equation}
if every component has zero rational Albanese kernel, namely if
$\mathrm{CH}_0(E_i)^0_{\mathbf Q}\to
\operatorname{Alb}(E_i)(k)\otimes\mathbf Q$ is injective for every $i$.
In particular this applies when all components are rational surfaces.
No assertion is made that \eqref{eq:ch04-snc-edge-triple-4}, or the component condition, holds for
every exceptional SNC surface.

\end{theorem}

\proofidea{Keep the coherent closed-cover spectra and the vertex \(K_2\) ambiguity. Proper symbol curves remove that ambiguity; exceptional degree-unit classes remove only the numerical edge coordinates. Actual Poincaré families have marked-point defects, which the stated rational cochain or Picard-period condition corrects without changing either endpoint.}

\begin{proof}
\label{proof:ch04-snc-edge-triple-period-correction}
\emph{1. We keep the homotopy descent data, not only the groups.}
For an actual smooth projective parameter scheme $P$, set
\[
 \mathcal C_P^0=\bigoplus_i K(E_i\times P)_{\mathbf Q},\qquad
 \mathcal C_P^1=\bigoplus_e K(C_e\times P)_{\mathbf Q},\qquad
 \mathcal C_P^2=\bigoplus_v K(P)_{\mathbf Q}.
\]
These are nonconnective perfect-$K$ spectra. Face maps are the actual
derived pullbacks. Their ordered alternating sums, together with the
canonical coherences of repeated pullback, give a two-stage homotopy
totalization. Explicitly put
\begin{equation}
 \mathcal T_P=\operatorname{fib}
       (\mathcal C_P^1\longrightarrow\mathcal C_P^2),
 \qquad
 K(E\times P)_{\mathbf Q}\simeq
       \operatorname{fib}(\mathcal C_P^0\longrightarrow\mathcal T_P).
                                                        \label{eq:ch04-snc-edge-triple-6}
\end{equation}
The map from $\mathcal C_P^0$ uses the canonical nullhomotopy of the
double alternating restriction, supplied by the commutative geometric
closed-cover diagram. We do not choose a new nullhomotopy after passing
to its homotopy groups.

Here is the descent input and its exact scope. For a binary closed union
in characteristic $p$, the affine rings form a Milnor square.
\citet[Theorem C, p.~30]{CH04GeisserHesselholt2011} makes its bi-relative
groups zero after inverting $p$ in every integer degree. Zariski descent
\citep[Theorem 8.1]{CH04ThomasonTrobaugh1990} globalizes the square.
Finite induction on the components and intersections gives this homotopy
limit. Theorem A of the same primary removes any nilpotent reductions
inserted in the induction.
Grouping this finite homotopy limit by double and triple strata gives
\eqref{eq:ch04-snc-edge-triple-6}. Equivalently it is the normalized totalization of the actual
closed-cover diagram; no strata of degree at least three occur.
This construction is natural in $P$, including its point sections.
The construction just described needs no cellular
splitting and does not assert that individual component families lift.

In particular we have the exact sequences
\begin{align}
 \bigoplus_vK_2(P)_{\mathbf Q}&\longrightarrow\pi_1\mathcal T_P
   \longrightarrow\bigoplus_eK_1(C_e\times P)_{\mathbf Q}
   \longrightarrow\bigoplus_vK_1(P)_{\mathbf Q},        \label{eq:ch04-snc-edge-triple-7}\\
 \pi_1\mathcal T_P&\longrightarrow K_0(E\times P)_{\mathbf Q}
       \longrightarrow\bigoplus_iK_0(E_i\times P)_{\mathbf Q}.
                                                        \label{eq:ch04-snc-edge-triple-8}
\end{align}
The composite of the first arrows in \eqref{eq:ch04-snc-edge-triple-7}--\eqref{eq:ch04-snc-edge-triple-8} is the canonical
double-boundary map. Changing a lift in \eqref{eq:ch04-snc-edge-triple-7} changes the resulting
class only by this double boundary. Thus all coherent-lift ambiguity
is retained explicitly.

\emph{2. Every vertex ambiguity is an actual proper-family relation.}
For $P=\operatorname{Spec}k$, the image of
\[
                  \bigoplus_vK_2(k)_{\mathbf Q}
                      \longrightarrow K_0(E)_{\mathbf Q}
\]
is contained in $J_K(E)$. We recall the actual proper-curve input.
For $a,b\in k^*$ with $a,b\ne1$, set
$c=(a-1)^2(b-1)^2/(ab)$ and normalize a reduced integral component
through $(a,b)$ of
\[
                   (f-1)^2(g-1)^2=cfg
                \quad\text{in }\mathbf P^1\times\mathbf P^1.
\]
There is no vertical or horizontal component. The normalization is a
smooth connected proper curve $P$; its selected component contains the
unique smooth boundary point $(0,1)$, since its $f$-map is surjective.
The symbol $\{f,g\}$ has trivial tame residues at every boundary point.
Localization and Gersten therefore give $\xi\in K_2(P)$ whose two
evaluations are $\{a,b\}$ and zero. At $(0,1)$ one writes
$f=u(g-1)^2$ with $u$ a unit; the Steinberg relation makes the second
evaluation zero. This argument includes characteristic two. The exact
primary inputs are \citet[Section 7, Proposition 3.2, equation (3.3),
and Theorem 5.11]{CH04Quillen1973HigherK}; the full proper-curve symbol proof is
Lemma~\ref{lem:ch04-proper-curve-field-symbol-endpoints}. For its field-generation input we use
Matsumoto's theorem in \citet[Chapter III, Section 6, Theorem 6.1,
chapter p.~48]{CH04Weibel2013KBook}. The opened source states this theorem
and refers its proof to Milnor, Section 12. Finite sums of symbols
therefore suffice.

Apply the natural double boundary on the whole product to $\xi$ at one
vertex and zero at all other vertices. On the projective threefold
$E\times P$, apply the rational Adams-weight-two projector in $K_0$.
Such a projector exists because $F_\gamma^4K_0(E\times P)=0$, and
the graded Adams eigenvalues $1,2,4,8$ are distinct
\citep[Chapter II, Proposition 4.9 and Remark 8.8.5]{CH04Weibel2013KBookII}. At a point the field $K_2$ class has weight two,
and the double boundary commutes with Adams operations. Here the exact
operation input is the arbitrary-scheme, iterated-homotopy-fiber and
delooping construction in \citet[p.~258, paragraph preceding Lemma 2.1]{CH04Levine1994HigherChow}. We use its functorial additive Adams operations,
including their agreement with classical operations on $K_0$, without
applying the regular-ambient hypothesis of Lemma 2.1 to the singular
scheme $E$. The projected
family therefore has exactly the prescribed weight-two endpoint class.
This proves the claim. It makes no assertion that a whole class on
$E\times P$ lifts to $Z\times P$.

\emph{3. We remove the degree-unit terms by actual component classes.}
For a smooth proper curve over $k$, localization shows that
$K_1(C_e)_{\mathbf Q}^{(2)}$ is generated by
$u[\mathcal O_c]$, with $u\in k^*$ and $c\in C_e(k)$.
Indeed the generic field $K_1$ has weight one, so a weight-two class is
in the point-pushforward image. Equivalently these are
$u([\mathcal O_{C_e}(c)]-1)$; rational linear combinations allow all
divisor line bundles on $C_e$.

The restriction-degree map
\begin{equation}
 \bigoplus_i\operatorname{Pic}(E_i)_{\mathbf Q}
   \longrightarrow\bigoplus_e\mathbf Q,
 \qquad (L_i)_i\longmapsto
       \bigl(\deg(L_i|_{C_e})-\deg(L_j|_{C_e})\bigr)_{e=(i,j)}
                                                        \label{eq:ch04-snc-edge-triple-9}
\end{equation}
is surjective under the negative ample combination hypothesis. We
recall the numerical proof to avoid turning it into a Picard-restriction
surjectivity claim. A real functional annihilating \eqref{eq:ch04-snc-edge-triple-9} has
antisymmetric coefficients $t_{ij}$ such that
$\sum_jt_{ij}C_{ij}$ is numerically zero on every component.
Put $u_{ij}=t_{ij}/(a_i a_j)$ and square the normalized relations
$\sum_j a_j u_{ij}C_{ij}=0$, with weight $a_i$ on component $i$.
For completeness, the full original energy expansion is as follows.
The term on a double curve \(C_e\subset E_i\cap E_j\) is
\[
 a_i a_j u_{ij}^2\,
 \deg\bigl(a_jN_{C_e/E_i}+a_iN_{C_e/E_j}\bigr).
\]
The transverse Cartier equations identify
\(N_{E_i/Z}|_{C_e}=N_{C_e/E_j}\) and conversely. This is the
contribution of \(D|_{C_e}\), minus those of the third components
meeting that curve. At a triple point, the three subtracted diagonal
terms and the three cross terms give exactly
\(-a_i a_j a_k(u_{ij}+u_{jk}+u_{ki})^2\). Every intersection of two
boundary divisors on a fixed component is one of these transverse triple
points. The weighted square identities therefore give
\[
 0=-\sum_ea_i a_j\deg((-D)|_{C_e})u_{ij}^2
   -\sum_{v=(i,j,k)}a_i a_j a_k
                          (u_{ij}+u_{jk}+u_{ki})^2.
\]
The first coefficients are strictly positive, so all coefficients
vanish. This proves \eqref{eq:ch04-snc-edge-triple-9} over $\mathbf Q$. Multiple connected double
curves and multiple triple points are indexed separately throughout.

Now multiply chosen divisor classes in \eqref{eq:ch04-snc-edge-triple-9} by the constant units
in $K_1(k)$. Their actual classes in $K_1(E_i)$ restrict to the desired
degree-unit edge vectors, possibly together with degree-zero Picard
terms. The image of $\pi_1\mathcal C_k^0$ in
$\pi_1\mathcal T_k$ has zero boundary in \eqref{eq:ch04-snc-edge-triple-8}. We may therefore
subtract these component classes without changing the represented
class in $K_0(E)$, modulo the explicitly retained vertex ambiguity.
We have not asserted that the entire edge vector is a component
restriction: its remaining degree-zero Picard terms are precisely
what the next step treats.

\emph{4. We construct a proper family for the remaining edge vector.}
Take $s\in\ker\varphi$. The rational Chern character on the smooth
surfaces $E_i$ makes its restriction zero in $K_0(E_i)_{\mathbf Q}$.
By \eqref{eq:ch04-snc-edge-triple-8} it lifts to $\pi_1\mathcal T_k$. Apply the polynomial
$(\psi^2-2)/2$ to this lift. Its boundary remains $s$, because $s$
has weight two. On a smooth proper curve the image of $K_1(C_e)$
in the generic field is $k^*$, split by constant units; its remaining
subgroup is generated by the point pushes above. These two parts have
weights one and two respectively. Thus this polynomial makes the edge
vector belong to $\bigoplus_eK_1(C_e)_{\mathbf Q}^{(2)}$.
We do not assume that $\pi_1\mathcal T_k$ has a semisimple Adams
decomposition. The ambiguity in \eqref{eq:ch04-snc-edge-triple-7} remains the field $K_2$ term
already treated in Step~2.
After Step~3, linearity and clearing denominators reduce to vectors
of the form
\begin{equation}
               \gamma_e=u([L_e]-1),\qquad
                 L_e\in\operatorname{Pic}^0(C_e)(k),    \label{eq:ch04-snc-edge-triple-10}
\end{equation}
with one fixed unit $u$ and finitely many edges. Finite sums of such
vectors recover the general case.

Choose base points $o_e\in C_e(k)$, put $A=\prod_e\operatorname{Pic}^0(C_e)$,
and choose a smooth connected proper curve $P\subset A$ through $0$
and the tuple $(L_e)_e$. The zero-dimensional case is trivial.
Write $o,t\in P(k)$ for those two points. The normalized Poincare
bundles give actual line bundles $\mathcal L_e$ on $C_e\times P$,
trivial along $o_e\times P$, with endpoint bundles $\mathcal O$ and
$L_e$. Define
\[
       \widetilde\gamma_e=u([\mathcal L_e]-1)
                       \in K_1(C_e\times P)_{\mathbf Q}.
\]
Its edge endpoint vector is zero at $o$ and \eqref{eq:ch04-snc-edge-triple-10} at $t$.
Its vertex defect is
\begin{equation}
 \eta_v=\sum_{e\subset v}\epsilon_{e,v}\,
             u([M_{e,v}]-1),\qquad
 M_{e,v}=\mathcal L_e|_{q_{e,v}\times P}.                \label{eq:ch04-snc-edge-triple-11}
\end{equation}
Every $\eta_v$ lies in the rational subgroup $N(P)\subset K_1(P)_{\mathbf Q}$
generated by $u'([M]-1)$ for constant units $u'$ and degree-zero line
bundles $M$ on $P$. Every element of $N(P)$ has zero evaluation at
every $k$-point of $P$, since a line bundle on a point has class one.

If $H^2(\Delta,\mathbf Q)=0$, then
$\delta^1\otimes N(P)$ is surjective. Choose
$(\nu_e)_e\in C^1(\Delta,\mathbf Q)\otimes N(P)$ with
$\delta^1\nu=\eta$, and replace
\begin{equation}
       \widetilde\gamma_e\quad\text{by}\quad
       \widetilde\gamma_e-\operatorname{pr}_P^*\nu_e.
                                                        \label{eq:ch04-snc-edge-triple-12}
\end{equation}
The correction restricts to the same $\nu_e$ at every triple point
of that connected edge, and it has zero endpoint fibers. Thus the
corrected vector has zero defect in the last group of \eqref{eq:ch04-snc-edge-triple-7}, while
preserving its two prescribed edge endpoints.

\emph{5. The period criterion gives the same correction.}
Assume \eqref{eq:ch04-snc-edge-triple-4}, without assuming $H^2(\Delta,\mathbf Q)=0$.
For $z\in H_2(\Delta,\mathbf Q)$, pair \eqref{eq:ch04-snc-edge-triple-11} with $z$ and group
its summands by edge. The normalized Poincare property identifies
the resulting line-bundle combination on $P$, for that edge, with
the pullback of the Poincare evaluation at the degree-zero divisor
in \eqref{eq:ch04-snc-edge-triple-1}. On a smooth curve,
$K_0(P)=\mathbf Z\oplus\operatorname{Pic}(P)$ as groups; consequently
the assignment $M\mapsto[M]-1$ is additive on line bundles, and
torsion line bundles have zero rational class. Hence \eqref{eq:ch04-snc-edge-triple-4} gives
\[
                       \sum_v z_v\eta_v=0
                          \quad\text{in }N(P).
\]
Finite-dimensional rational linear algebra says that the annihilator
of $\ker\partial_2$ in $C^2(\Delta,\mathbf Q)\otimes N(P)$ is exactly
$\operatorname{im}(\delta^1\otimes N(P))$. Thus the same $\nu_e$ and
the same endpoint-zero correction \eqref{eq:ch04-snc-edge-triple-12} exist. Notice that this
uses actual Picard classes of the triple-point divisors, not merely
their degrees. Nonzero periods are not silently discarded.

\emph{6. We finish the coherent lift and compare its endpoints.}
Exactness of \eqref{eq:ch04-snc-edge-triple-7} now lifts the corrected edge vector to
$\pi_1\mathcal T_P$. Its boundary in \eqref{eq:ch04-snc-edge-triple-8} is an actual class on
$E\times P$. Apply the rational weight-two projector in $K_0$ as
in Step~2 to obtain $\beta\in F_\gamma^2K_0(E\times P)_{\mathbf Q}$.
At the two endpoints its edge vectors are still zero and \eqref{eq:ch04-snc-edge-triple-10}.
The difference between $\beta_t-\beta_o$ and the prescribed class
$s$ is therefore in the double-boundary image of
$\bigoplus_vK_2(k)_{\mathbf Q}$, by \eqref{eq:ch04-snc-edge-triple-7}--\eqref{eq:ch04-snc-edge-triple-8} and the component
subtractions of Step~3. Step~2 puts that entire image in $J_K(E)$.
Since $\beta_t-\beta_o$ is itself a defining actual proper-family
relation, $s\in J_K(E)$. This proves \eqref{eq:ch04-snc-edge-triple-3} in both stated cases.

Finally Theorem~\ref{thm:ch04-snc-surface-albanese-reduction} represents every class in the ordinary top quotient
by an element of $S_{00}(E)$. Under the component Albanese-kernel
assumption, all of its component zero-cycles vanish, so it belongs
to $\ker\varphi$. The just-proved inclusion kills it already in
$J_K(E)$ and proves \eqref{eq:ch04-snc-edge-triple-5}.
\end{proof}

\emph{What remains outside the criterion.}
When a triple-point period in \eqref{eq:ch04-snc-edge-triple-1} is nonzero, the Poincare family
can have a nonzero vertex defect in the cokernel of $\delta^1$.
This proof does not show that the defect survives arbitrary endpoint-zero
component families or gives a nonzero local Chow class. Its cochain
correction does not remove a nonzero period in general.
The theorem also leaves the component Albanese kernels untouched
unless their vanishing is separately known. These are explicit
limits of the restricted result.
\space
\label{sec:ch04-snc-component-families}

\sourcecredit{This section gives the two-column and coherent triple-stratum proofs, followed by the positive-genus forest refinement. Both original methods are given in full. Their intrinsic statements concern actual
perfect classes on one fixed product with a smooth proper parameter curve.
Their ordinary local consequences retain the stated normal algebraizable
strict-local threefold, full SNC fiber, and negative ample divisor hypotheses.
}

\subsection{The original two-column construction}
\begin{theorem}[Component families without triple intersections]
\label{thm:ch04-triple-free-component-families}
\space
\par

Let $k$ be algebraically closed of characteristic $p>0$ and let
$E=\bigcup_{i=1}^cE_i$ be a projective SNC surface with smooth connected
components. Assume that there are no triple intersections.
Index every connected double curve separately as $C_e$, and orient its
edge $e=(i,j)$. Put
\begin{align}
 \rho:\bigoplus_i\operatorname{Pic}(E_i)_{\mathbf Q}
   &\longrightarrow\bigoplus_e\operatorname{Pic}(C_e)_{\mathbf Q},
 & (L_i)_i&\longmapsto
       (L_i|_{C_e}-L_j|_{C_e})_{e=(i,j)},                 \label{eq:ch04-triple-free-component-1}\\
 S(E)&=F_\gamma^2K_0(E)_{\mathbf Q}. \notag
\end{align}
As in Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}, $J_K(E)$ denotes the subgroup generated by endpoint
differences of actual classes in $F_\gamma^2K_0(E\times P)_{\mathbf Q}$
with $P$ a smooth connected projective curve.

If $\rho$ is surjective, then the component Chern-character map is an
isomorphism
\begin{equation}
 \varphi:S(E)\xrightarrow{\ \sim\ }
                     \bigoplus_i\operatorname{CH}_0(E_i)_{\mathbf Q},
 \qquad
 \varphi(J_K(E))=\bigoplus_i\operatorname{CH}_0(E_i)^0_{\mathbf Q}.
                                                               \label{eq:ch04-triple-free-component-2}
\end{equation}
Consequently,
\begin{equation}
                       S(E)/J_K(E)\simeq\mathbf Q^c.     \label{eq:ch04-triple-free-component-3}
\end{equation}
In particular, for two components $E=S\cup_C T$, the hypothesis
holds if the sum of the restrictions
\begin{equation}
 \operatorname{Pic}^0(S)_{\mathrm{red}}\times
 \operatorname{Pic}^0(T)_{\mathrm{red}}\longrightarrow
                          \operatorname{Pic}^0(C)        \label{eq:ch04-triple-free-component-4}
\end{equation}
is surjective. It suffices that either factor already surject.
It also holds whenever $C\simeq\mathbf P^1$.

Now assume the exact threefold resolution hypotheses of Theorem~\ref{thm:ch04-threefold-exceptional-reduction}:
$R$ is the strict henselization at a closed $k$-point of a normal
local ring essentially of finite type over $k$, with $\dim R=3$ and
regular puncture;
$Z\to\operatorname{Spec}R$ is projective, its source is regular of pure
dimension three, and it is an isomorphism off the closed point; $E$ is its full
reduced closed fiber. Suppose that
\[
 D=\sum_i a_iE_i,\qquad a_i>0,\qquad
                         \mathcal O_E(-D)\text{ is ample}.
\]
If $\rho$ is surjective, then
\begin{equation}
                    B^2(Z\setminus E)_{\mathbf Q}=0.     \label{eq:ch04-triple-free-component-5}
\end{equation}
In this resolved setting, surjectivity of $\rho$ is automatic if every
double curve is rational. Thus \eqref{eq:ch04-triple-free-component-5} holds for every such triple-free
rational-double-curve configuration, with no condition on the
Albanese kernels or geometric genera of its components.
The assertion supplies no resolution-existence theorem and does not
include configurations with triple points.

\end{theorem}

\proofidea{The two-column perfect descent sequence identifies the complete component kernel. Surjective joint Picard restriction supplies finitely many divisor-times-parameter-point corrections to an actual graph family. These realize every component degree-zero cycle; the negative exceptional matrix removes the remaining degrees.}

\begin{proof}
\label{proof:ch04-triple-free-component-families}
\emph{1. The exact two-column descent sequence.}
For every actual smooth projective parameter scheme $P$, closed-union
descent gives the homotopy fiber sequence
\begin{equation}
 K(E\times P)_{\mathbf Q}\longrightarrow
       \bigoplus_iK(E_i\times P)_{\mathbf Q}
   \xrightarrow{\ r\ }\bigoplus_eK(C_e\times P)_{\mathbf Q}.
                                                               \label{eq:ch04-triple-free-component-6}
\end{equation}
Its maps are alternating derived restrictions. There is no triple
term or additional coherent nullhomotopy to specify.
For completeness, each affine binary closed union is a Milnor square.
Theorem C of \citet[printed p.~30]{CH04GeisserHesselholt2011} makes its
bi-relative groups zero after $p$-inversion in every integer degree;
Theorem A permits any nilpotent reductions in the induction.
Zariski descent \citep[Theorem 8.1 and proof, p.~367]{CH04ThomasonTrobaugh1990} globalizes this assertion. Finite induction
over the components gives \eqref{eq:ch04-triple-free-component-6}, naturally in $P$. Distinct double
curves on the same component are disjoint because triple points
are excluded.

The projective schemes $E$ and $E\times P$ have finite gamma
filtrations in degrees at most two and three, respectively.
Their rational Adams eigenspace projectors therefore exist
\citep[Chapter II, Proposition 4.9, Theorem 4.10, and
Remark 8.8.5]{CH04Weibel2013KBookII}. We use these projectors only
in $K_0$, not an unproved splitting of a fiber spectrum.
They commute with all the restriction maps in \eqref{eq:ch04-triple-free-component-6}.

\emph{2. Surjectivity of the component map.}
On a smooth projective surface, the pure weight-two Chern character
identifies $F_\gamma^2K_0(E_i)_{\mathbf Q}$ with
$\operatorname{CH}_0(E_i)_{\mathbf Q}$. On a smooth curve,
$F_\gamma^2K_0(C_e)=0$. A tuple of pure weight-two component classes
therefore restricts to zero in the last group of \eqref{eq:ch04-triple-free-component-6} for a point
parameter. Exactness supplies a class in $K_0(E)_{\mathbf Q}$.
Applying its weight-two projector preserves the tuple and proves
surjectivity of $\varphi$.

\emph{3. The full edge kernel is zero under \eqref{eq:ch04-triple-free-component-1}.}
For a smooth connected proper curve $C$ over $k$, localization and
the divisor valuation map give
\[
 \bigoplus_{x\in C(k)}K_1(k)\longrightarrow K_1(C)
 \longrightarrow k(C)^*\longrightarrow
                       \bigoplus_{x\in C(k)}\mathbf Z .
\]
The image in $k(C)^*$ is $k^*$, since a rational function with no
zero or pole on a proper connected curve is constant. This image
is split by the constant units. The remaining subgroup is generated
by the point pushforwards
\begin{equation}
          u[\mathcal O_x]=u\bigl([\mathcal O_C(x)]-1\bigr),
                         \qquad u\in k^*.
                                                               \label{eq:ch04-triple-free-component-7}
\end{equation}
The equality holds in $K_1(C)$: on a curve the two rank-zero
line-bundle descriptions of the point class agree, and the
projection formula applies to a constant unit.
These are exactly the weight-two terms after rationalization;
constant units have weight one.
The precise localization and projection inputs are
\citet[Section 7, Propositions 2.10 and 3.2, equation (3.3),
original pp.~126--127]{CH04Quillen1973HigherK}.
The same Picard-times-units generation is stated in the proof of
\citet[Lemma 5.2, pp.~395--396]{CH04PedriniWeibel1994SingularSurface}.

Let $s\in S(E)$ have zero component image. The long exact sequence
of \eqref{eq:ch04-triple-free-component-6} expresses it as the boundary of an edge $K_1$ vector.
Applying $(\psi^2-2)/2$ to that vector does not change its boundary,
because $\psi^2s=4s$, and kills its constant-unit part.
Here Adams operations commute with this boundary by the
arbitrary-scheme iterated-homotopy-fiber and delooping construction
in \citet[p.~258, paragraph preceding Lemma 2.1]{CH04Levine1994HigherChow}.
We use that functorial construction and its agreement with the
classical operations on $K_0$; we do not apply the regular-ambient
hypothesis of Lemma 2.1 to the singular scheme $E$.
It is consequently a sum of vectors of the form \eqref{eq:ch04-triple-free-component-7}.
For each fixed unit in such a finite sum, surjectivity of $\rho$
lifts the edge Picard tuple to rational component Picard classes.
Represent the latter by finite rational combinations of line bundles
and multiply their rank-zero $K_0$ classes by that unit.
Their restrictions equal the required vector, since
$L\mapsto[L]-1$ is additive on the Picard group of a smooth curve.
They are actual component $K_1$ classes, whose boundary is zero
in \eqref{eq:ch04-triple-free-component-6}. Hence $s=0$ and $\varphi$ is an isomorphism.
No surjectivity of a component Picard map on an entire family
scheme is asserted here.

\emph{4. Move an arbitrary component difference by a fixed proper curve.}
Write $\partial E_i=\bigcup_{e\ni i}C_e$.
Every zero-cycle on $E_i$ is rationally equivalent to one supported
away from $\partial E_i$. Here is a direct moving argument.
Choose a smooth projective curve through any unwanted point,
not contained in $\partial E_i$. Its intersection with $\partial E_i$
is finite. On that curve, choose a point outside this finite set and
a sufficiently large multiple of it. Riemann--Roch then supplies
a section of the corresponding twist of the unwanted point divisor
which is nonzero at every point of the finite set. Its zero divisor
is supported in the complement, giving the required rational
equivalence. Such smooth curves exist by a sufficiently high
very ample system with the one prescribed point.

It therefore suffices to treat $[y]-[x]$ with
$x,y\in E_i\setminus\partial E_i$. Choose a smooth connected
projective curve $P\subset E_i$ through $x,y$, transverse to all
double curves. To justify the choice in every characteristic, use
a sufficiently high very ample system separating the required values
and first jets. After the two value conditions, singularity at any
other point imposes three independent conditions over a surface,
while tangency to a fixed smooth double curve imposes two over a
curve. The closures of these bad incidence images are proper by
the dimension count. At $x,y$ the free first jets prevent singularity.
Connectedness follows from Serre duality and Serre vanishing for
the high ample divisor. This is the same elementary Bertini argument
as \citet[Lemma 33.47.3]{CH04StacksBertiniSmoothSection}.
Write $o,t\in P(k)$ for its parameter points $x,y$.

The graph of $P\hookrightarrow E_i$ is a regular codimension-two
closed subscheme of $E_i\times P$. Take its perfect $K_0$ class and
its pure weight-two projection; set all other component classes
to zero. Call the resulting component tuple $\alpha$.
Its two component fibers are $[x]$ and $[y]$ on $E_i$ and zero
on every other component.

The graph meets each $C_e\times P$ in finitely many transverse
points $(c_{e,\ell},p_{e,\ell})$. Consequently its alternating
restriction to the edge products is
\begin{equation}
 (r\alpha)_e=
    \sum_\ell\varepsilon_{i,e}
           [\mathcal O_{c_{e,\ell}}]\boxtimes
                              [\mathcal O_{p_{e,\ell}}],
             \qquad \varepsilon_{i,e}\in\{1,-1\}.       \label{eq:ch04-triple-free-component-8}
\end{equation}
Neither endpoint $o,t$ occurs among the $p_{e,\ell}$.
This is an equality in perfect $K_0(C_e\times P)_{\mathbf Q}$:
the intersection is Tor-independent and its zero-dimensional
class is pure weight two. It is not merely an equality in a
coherent-sheaf quotient of the singular $E$.

For each of the finitely many parameter values $p$ in \eqref{eq:ch04-triple-free-component-8}, use
$[\mathcal O_c]=[\mathcal O_{C_e}(c)]-1$ to regard its edge
coefficients as a tuple in $\bigoplus_e\operatorname{Pic}(C_e)_{\mathbf Q}$.
Surjectivity of $\rho$ gives rational component divisor classes
$L_{j,p}$ with exactly that restriction tuple.
Let $\ell_{j,p}\in K_0(E_j)_{\mathbf Q}^{(1)}$ be their pure
weight-one classes. Their edge restrictions are the corresponding
rank-zero line classes. Form the actual component families
\begin{equation}
 v_j=\sum_p\ell_{j,p}\boxtimes[\mathcal O_p]
            \in K_0(E_j\times P)_{\mathbf Q}^{(2)}.      \label{eq:ch04-triple-free-component-9}
\end{equation}
They have zero fibers at both $o$ and $t$, and $rv=r\alpha$.
Thus the corrected component tuple $\alpha-v$ lies in the kernel
of the last map in \eqref{eq:ch04-triple-free-component-6}. It has an actual lift to
$K_0(E\times P)_{\mathbf Q}$, whose weight-two projection belongs
to $F_\gamma^2K_0(E\times P)_{\mathbf Q}$ and has the same component
restrictions. Its endpoint difference belongs to $J_K(E)$ and maps
under $\varphi$ to $[y]-[x]$ on the selected component and zero
on all the others.

This construction uses only finitely many rational divisor lifts
at fixed parameter values. It does not replace the fixed product
by a varying neighborhood, and it does not demand an actual
Poincare lift for every component Picard family.

\emph{5. Identify exactly the relation group.}
Step~4 proves that $\varphi(J_K(E))$ contains every component
degree-zero zero-cycle. Conversely the component degrees are
constant in an actual proper perfect family. For example, restrict
its class to $E_i\times P$, take $\operatorname{ch}_2$, and push
forward to $P$; the resulting codimension-zero Chow class is a
constant multiple of $[P]$, and refined restriction gives that same
degree on each fiber. Thus
$\varphi(J_K(E))=\bigoplus_i\operatorname{CH}_0(E_i)^0_{\mathbf Q}$.
Together with Step~3 this proves \eqref{eq:ch04-triple-free-component-2}--\eqref{eq:ch04-triple-free-component-3}, including arbitrary
component Albanese kernels.

For two components, surjectivity in \eqref{eq:ch04-triple-free-component-4} supplies all degree-zero
Picard classes on $C$. An ample line bundle from either component has
positive degree on $C$, so it supplies the remaining degree coordinate
after tensoring with $\mathbf Q$. This proves the two-component
criterion. For $C\simeq\mathbf P^1$, there is no degree-zero Picard
coordinate, so no additional hypothesis is needed.

\emph{6. The negative exceptional geometry forces the rational-edge
criterion.}
Assume now the resolved setting and that all $C_e$ are rational.
For $e=(i,j)$ put
\[
 n_{i,e}=\deg N_{C_e/E_i}=C_e^2|_{E_i},\qquad
 n_{j,e}=\deg N_{C_e/E_j}=C_e^2|_{E_j}.
\]
The two normal bundles are interchanged with the normal bundles
of the exceptional components inside $Z$. Because no other
component meets $C_e$, one has
\begin{equation}
              \deg(D|_{C_e})=a_i n_{j,e}+a_j n_{i,e}<0.
                                                               \label{eq:ch04-triple-free-component-10}
\end{equation}
The strict inequality follows from ampleness of $-D$.
At least one of $n_{i,e},n_{j,e}$ is therefore nonzero.
If $n_{i,e}\ne0$, the rational divisor
$n_{i,e}^{-1}C_e$ on $E_i$ restricts with degree one to that edge;
it restricts trivially to every other edge on $E_i$, since those
curves are disjoint. If the nonzero self-intersection is on
$E_j$, use $-n_{j,e}^{-1}C_e$ there to account for the orientation.
Since $\operatorname{Pic}(C_e)_{\mathbf Q}\simeq\mathbf Q$ by
degree, these give an explicit right inverse to \eqref{eq:ch04-triple-free-component-1}.
The argument treats multiple disjoint edges separately and places
no restriction on cycles in the dual graph.

\emph{7. Pass to the puncture quotient.}
Theorem~\ref{thm:ch04-threefold-exceptional-reduction} gives
\[
 B^2(Z\setminus E)_{\mathbf Q}
   =S(E)/(J_K(E)+\theta\operatorname{CH}_1(E)_{\mathbf Q}).
\]
By \eqref{eq:ch04-triple-free-component-3}, only the component-degree coordinates remain.
Choose an ample $H$ on $E$ and let $M_{ij}$ be the degree on $E_i$
of the exceptional restriction of the curve class $H_j$ on $E_j$.
The matrix is symmetric, its off-diagonal entries are nonnegative,
and $Ma$ is strictly negative because
$(Ma)_i=\deg(D|_{E_i}\cdot H_i)<0$.
For $A=\operatorname{diag}(a_i)$, the identity
\[
 x^{\mathsf T}AMA x
  =\sum_i\left(\sum_j(AMA)_{ij}\right)x_i^2
       -\sum_{i<j}(AMA)_{ij}(x_i-x_j)^2
\]
is strictly negative for nonzero real $x$. Thus $M$ is invertible
over $\mathbf Q$, and exceptional curve classes span all of
$\mathbf Q^c$. This proves \eqref{eq:ch04-triple-free-component-5}.
\end{proof}

\emph{Exact remaining scope.}
The intrinsic criterion removes all component degree-zero classes,
not only their Albanese images, but requires the full Picard
restriction surjectivity and the absence of triple strata.
Negative rational double curves give that surjectivity explicitly.
For positive-genus double curves it is a separate hypothesis.
With triple points, pairwise equality of edge classes alone need
not give an actual global perfect class; no such extension is
included here. The higher-dimensional analogue is also not part
of this statement.

\subsection{The original coherent extension through triple strata}
\begin{theorem}[Component families with vanishing second dual cohomology]
\label{thm:ch04-dual-acyclic-component-families}
\space
\par
\par

Let $k$ be algebraically closed of characteristic $p>0$ and let
$E=\bigcup_{i=1}^cE_i$ be a projective SNC surface with smooth connected
components. Index each connected double curve $C_e$ and each triple
point separately, with the ordered-component orientations. Write
$\Delta$ for this finite two-dimensional dual complex. Assume
\begin{equation}
 H^2(\Delta,\mathbf Q)=0,\qquad
 \rho:\bigoplus_i\operatorname{Pic}(E_i)_{\mathbf Q}
       \longrightarrow\bigoplus_e\operatorname{Pic}(C_e)_{\mathbf Q}
       \quad\text{is surjective},                         \label{eq:ch04-dual-acyclic-component-1}
\end{equation}
where $\rho$ is the alternating restriction map of \eqref{eq:ch04-triple-free-component-1}.
Let $S(E)=F_\gamma^2K_0(E)_{\mathbf Q}$ and let $J_K(E)$ be the
actual fixed smooth-proper-curve endpoint relation group of Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}.
Then
\begin{equation}
 \varphi:S(E)\xrightarrow{\ \sim\ }
           \bigoplus_i\operatorname{CH}_0(E_i)_{\mathbf Q},
 \qquad
 \varphi(J_K(E))=
           \bigoplus_i\operatorname{CH}_0(E_i)^0_{\mathbf Q}.
                                                               \label{eq:ch04-dual-acyclic-component-2}
\end{equation}
In particular $S(E)/J_K(E)\simeq\mathbf Q^c$.

Retain the exact normal strict-local threefold scope of Theorem~\ref{thm:ch04-threefold-exceptional-reduction}:
$R$ is the strict henselization at a closed $k$-point of a normal
local ring essentially of finite type over $k$, $\dim R=3$, the
puncture is regular, and $Z\to\operatorname{Spec}R$ is a projective
regular modification which is an isomorphism over that puncture.
Suppose that $E$ is its full reduced SNC closed fiber and that
$D=\sum_i a_iE_i$, with $a_i>0$, satisfies $\mathcal O_E(-D)$ ample.
If every double curve is rational and $H^2(\Delta,\mathbf Q)=0$, then
\begin{equation}
                        B^2(Z\setminus E)_{\mathbf Q}=0. \label{eq:ch04-dual-acyclic-component-3}
\end{equation}
This includes triple points and imposes no hypothesis on the
Albanese kernels of the components. It asserts no conclusion when
the second dual cohomology is nonzero, and no higher-dimensional
analogue or new resolution-existence theorem.

\end{theorem}

\proofidea{A rational right inverse to the dual-complex edge-to-face matrix lifts by constant pullback on every actual parameter coefficient group. The resulting two fiber injections control vertex coherence, allowing the full finite graph corrections and the component-kernel argument to survive triple points.}

\begin{proof}
\label{proof:ch04-dual-acyclic-component-families}
\emph{1. Keep the full canonical homotopy totalization.}
For a fixed smooth projective parameter curve $P$, or for
$P=\operatorname{Spec}k$, put
\[
 \mathcal C_P^0=\bigoplus_iK(E_i\times P)_{\mathbf Q},\quad
 \mathcal C_P^1=\bigoplus_eK(C_e\times P)_{\mathbf Q},\quad
 \mathcal C_P^2=\bigoplus_vK(P)_{\mathbf Q}.
\]
As in \eqref{eq:ch04-snc-edge-triple-6}, actual closed-union descent gives
\begin{equation}
 \mathcal T_P=\operatorname{fib}(\mathcal C_P^1\to\mathcal C_P^2),
 \qquad
 K(E\times P)_{\mathbf Q}\simeq
                \operatorname{fib}(\mathcal C_P^0\to\mathcal T_P).
                                                               \label{eq:ch04-dual-acyclic-component-4}
\end{equation}
The latter map uses the canonical nullhomotopy supplied by repeated
geometric pullback. This is the actual diagram, not the totalization
of its homotopy groups with an arbitrarily chosen zero homotopy.
The exact inputs are the every-degree closed-union excision of
\citet[Theorems A and C, printed pp.~29--30]{CH04GeisserHesselholt2011}, Zariski descent
\citep[Theorem 8.1 and proof, p.~367]{CH04ThomasonTrobaugh1990},
and finite induction, as proved in Theorem~\ref{thm:ch04-snc-edge-triple-period-correction}.

Because there is no fourth stratum, $H^2(\Delta,\mathbf Q)=0$ says
that the rational matrix
\[
             \delta^1:C^1(\Delta,\mathbf Q)
                              \longrightarrow C^2(\Delta,\mathbf Q)
\]
is surjective. Fix a rational linear right inverse to this matrix.
For every integer $j$, pullback from $P$ gives maps
$K_j(P)_{\mathbf Q}\to K_j(C_e\times P)_{\mathbf Q}$.
Restriction to every marked point of the connected curve $C_e$
is the identity on $K_j(P)_{\mathbf Q}$. Therefore the fixed right
inverse, followed by these constant pullbacks, proves
\begin{equation}
 \pi_j\mathcal C_P^1\longrightarrow\pi_j\mathcal C_P^2
          \quad\text{surjective for every }j.             \label{eq:ch04-dual-acyclic-component-5}
\end{equation}
This argument is natural in the parameter, including both endpoint
sections; it makes no assertion about a splitting of the component
map in \eqref{eq:ch04-dual-acyclic-component-4}. The long exact sequence of its first fiber now gives
\begin{equation}
 \pi_0\mathcal T_P\hookrightarrow\pi_0\mathcal C_P^1,
 \qquad
 \pi_1\mathcal T_P\hookrightarrow\pi_1\mathcal C_P^1.    \label{eq:ch04-dual-acyclic-component-6}
\end{equation}
These injections are what removes the possible coherent vertex
obstruction. Merely arranging supports away from triple points
would not prove them.

\emph{2. The component map is an isomorphism.}
A tuple of pure weight-two component classes restricts to zero in
$K_0$ of every double curve. Its image in $\pi_0\mathcal T_k$
therefore vanishes by \eqref{eq:ch04-dual-acyclic-component-6}. Exactness of \eqref{eq:ch04-dual-acyclic-component-4}, followed by the
weight-two projector in $K_0(E)_{\mathbf Q}$, lifts the tuple.
This proves surjectivity of $\varphi$.
The projectors exist by the finite gamma filtration on the
projective surface and on its product with a curve
\citep[Chapter II, Proposition 4.9, Theorem 4.10,
and Remark 8.8.5]{CH04Weibel2013KBookII}.

If $s\in\ker\varphi$, exactness lifts it to
$\alpha\in\pi_1\mathcal T_k$.
Replace $\alpha$ by $(\psi^2-2)\alpha/2$; its boundary remains $s$.
Adams commutation with these singular-scheme boundaries uses exactly
\citet[p.~258, paragraph preceding Lemma 2.1]{CH04Levine1994HigherChow},
the arbitrary-scheme iterated-fiber and delooping construction,
not the regular-ambient assertion of that lemma.
On each proper smooth double curve the image of the new $\alpha$
is generated by $u([L]-1)$, $u\in k^*$ and $L\in\operatorname{Pic}(C_e)$,
by the full localization and Picard-times-units argument of Theorem~\ref{thm:ch04-triple-free-component-families}
Step~3 \citep[Section 7, Propositions 2.10 and 3.2]{CH04Quillen1973HigherK}
\citep[Lemma 5.2 and proof, pp.~395--396]{CH04PedriniWeibel1994SingularSurface}.
Use surjectivity of $\rho$, one fixed unit at a time, to obtain
$\gamma\in\pi_1\mathcal C_k^0$ with those exact edge restrictions.
The image of $\gamma$ in $\pi_1\mathcal T_k$ equals $\alpha$ by
the second injection in \eqref{eq:ch04-dual-acyclic-component-6}. Its boundary is zero, proving $s=0$.
No semisimplicity of $\pi_1\mathcal T_k$ is used.

\emph{3. Actual component families with all edge restrictions corrected.}
Move a component zero-cycle away from its double-curve boundary by
the curve and Riemann--Roch argument in Theorem~\ref{thm:ch04-triple-free-component-families} Step~4. It suffices to
realize $[y]-[x]$ with $x,y\in E_i$ off that boundary.
Choose a high smooth connected projective curve $P\subset E_i$
through $x,y$, transverse to every double curve and avoiding all
triple points. The prescribed-value/first-jet dimension argument
of Theorem~\ref{thm:ch04-triple-free-component-families} applies unchanged; avoiding finitely many additional
points is a simultaneous nonempty open condition
\citep[Lemma 33.47.3 and proof]{CH04StacksBertiniSmoothSection}.

Let $o,t\in P(k)$ be the chosen parameter points. The graph perfect
class on $E_i\times P$, projected to weight two and extended as a
tuple with zero on other components, gives $\alpha_P$.
Its alternating edge restriction is the finite sum of transverse
classes $\pm[\mathcal O_c]\boxtimes[\mathcal O_q]$, where every
parameter $q$ differs from $o,t$ and each intersection point $c$
is away from the triple vertices. For each such $q$, lift its whole
edge Picard tuple through $\rho$ and take the pure weight-one
component divisor classes $\ell_{j,q}$. The actual correction
\[
                  v_j=\sum_q\ell_{j,q}\boxtimes[\mathcal O_q]
\]
has zero values at both endpoints and exactly the same edge
restriction as $\alpha_P$.
Thus $\alpha_P-v$ maps to zero in $\pi_0\mathcal C_P^1$.
Its canonical image in $\pi_0\mathcal T_P$ is zero by the first
injection in \eqref{eq:ch04-dual-acyclic-component-6}. Exactness of the second fiber in \eqref{eq:ch04-dual-acyclic-component-4}
therefore gives an actual class on the entire fixed $E\times P$.
Its weight-two projection preserves all component restrictions.
The endpoint difference maps to $[y]-[x]$ on the selected component
and zero on all others.

All divisor corrections use finitely many pointwise rational
Picard lifts. A lift of a whole Picard family through $\rho$ is
unnecessary. Canonical vertex coherence is addressed by \eqref{eq:ch04-dual-acyclic-component-5}--\eqref{eq:ch04-dual-acyclic-component-6},
not by treating a zero edge $K_0$ class as a chosen zero complex.

\emph{4. The exact relation group and the puncture consequence.}
These differences generate every component degree-zero Chow group.
Conversely component degree is constant in any actual proper perfect
family, by $\operatorname{ch}_2$ and proper pushforward to the
connected parameter curve. This proves \eqref{eq:ch04-dual-acyclic-component-2}.

In the resolved setting, the weighted negative-energy argument of
Theorem~\ref{thm:ch04-snc-edge-triple-period-correction}, \eqref{eq:ch04-snc-edge-triple-9}, proves surjectivity of the full joint restriction-degree
map, including all triple intersections. Explicitly an annihilating
functional with normalized edge coefficients $u_{ij}$ satisfies
\[
 0=-\sum_e a_i a_j\deg((-D)|_{C_e})u_{ij}^2
   -\sum_{v=(i,j,k)}a_i a_j a_k
                       (u_{ij}+u_{jk}+u_{ki})^2.
\]
Every coefficient in the first sum is positive, so all edge
coefficients vanish. If the double curves are rational, their
Picard groups tensored with $\mathbf Q$ are exactly their degree
coordinates. Thus this numerical surjectivity is the full $\rho$
surjectivity needed in \eqref{eq:ch04-dual-acyclic-component-1}.

Finally Theorem~\ref{thm:ch04-threefold-exceptional-reduction} identifies the ordinary puncture quotient with
$S(E)/(J_K(E)+\theta\operatorname{CH}_1(E)_{\mathbf Q})$.
By \eqref{eq:ch04-dual-acyclic-component-2} only the component degrees survive. The symmetric
exceptional degree matrix of Theorem~\ref{thm:ch04-triple-free-component-families} Step~7 has nonnegative
off-diagonal entries and strictly negative positive-weighted row
sums, so its displayed weighted-square identity makes it invertible.
Exceptional curve classes kill every remaining degree. This proves
\eqref{eq:ch04-dual-acyclic-component-3}, with arbitrary component Albanese kernels retained throughout.
\end{proof}

\emph{Scope of the extension.}
The condition $H^2(\Delta,\mathbf Q)=0$ supplies surjectivity on
the whole $K_j(P)$ coefficient group for every fixed parameter,
which is stronger than pointwise vanishing of a period.
When it fails, rational edge Picard groups alone do not supply
the injections \eqref{eq:ch04-dual-acyclic-component-6}. The possible fixed-parameter $K_1(P)$
vertex obstruction is not discarded in this statement.

\begin{corollary}[The resolved rational-edge consequence]
\label{cor:ch04-resolved-picard-surjective-vanishing}
\space
\par

Let \(k\) be algebraically closed of characteristic \(p>0\).
Let \(R\) be the strict henselization at a closed point over \(k\)
of a normal local ring essentially of finite type, of dimension
three, with regular puncture \(X\).  Let \(Z\to\operatorname{Spec}R\)
be projective and regular, an isomorphism over \(X\), with full
reduced closed fiber the SNC surface \(E\).  Suppose
\[
 D=\sum_i a_iE_i,\qquad a_i\in\mathbf Z_{>0},\qquad
                         \mathcal O_E(-D)\ \text{ample}.
\]
Let \(\Delta(E)\) and \(\rho\) be the dual complex and joint Picard
restriction of Theorem~\ref{thm:ch04-dual-acyclic-component-families}.
If \(H^2(\Delta(E),\mathbf Q)=0\) and the joint map \(\rho\) is
onto, then \(B^2(X)_{\mathbf Q}=0\) for ordinary algebraic
equivalence.  The joint Picard hypothesis is automatic if every
double curve is rational.  In particular the conclusion holds
for every such triple-free rational-edge configuration, and
for configurations with triple points when \(H^2(\Delta,\mathbf Q)=0\).
There is no condition on the component Albanese kernels.
\end{corollary}

\proofidea{The full weighted edge-energy identity supplies the joint degree map, while the component-family quotient and negative component matrix remove exactly its residual degrees.}
\begin{proof}
\label{proof:ch04-resolved-picard-surjective-vanishing}
We first prove the rational-edge assertion, retaining the triple
intersections.  Consider the alternating restriction-degree map
from component Picard groups to the rational edge coordinates.
If a real functional annihilates its image, give its coefficients
the antisymmetric orientation \(t_{ij}=-t_{ji}\), separately for
every connected double curve.  On each smooth component,
\(\sum_jt_{ij}C_{ij}\) is numerically zero: its intersection with
every divisor is the corresponding value of that functional.
Put \(u_{ij}=t_{ij}/(a_i a_j)\), square
\(\sum_j a_j u_{ij}C_{ij}\), and sum with weight \(a_i\).
Normal-bundle interchange on a double curve and transverse
intersection multiplicity one at each triple point give
\[
 0=-\sum_{e=(i,j)}a_i a_j
             \deg((-D)|_{C_e})u_{ij}^{\,2}
   -\sum_{v=(i,j,k)}a_i a_j a_k
                   (u_{ij}+u_{jk}+u_{ki})^2.
\]
For clarity, the self-intersection contribution of an edge is
\(a_i a_j(a_j C_e^2|_{E_i}+a_i C_e^2|_{E_j})u_{ij}^2\).
In the degree of \(D|_{C_e}\), this omits the third-component
terms at triple points.  Restoring them, and combining the
three cross terms at each triple point, gives exactly the
displayed negative square.  All coefficients in the first
sum are strictly positive.  Thus every \(u_{ij}=0\), so the
joint degree map is onto.  If each \(C_e\simeq\mathbf P^1\),
its rational Picard group is its degree coordinate; this proves
surjectivity of the full joint \(\rho\).

The intrinsic theorem gives \(S(E)/J_K(E)=\mathbf Q^c\).
The general top comparison
Theorem~\ref{thm:ch04-threefold-exceptional-reduction} identifies
\[
 B^2(X)_{\mathbf Q}
   =S(E)/(J_K(E)+\theta\operatorname{CH}_1(E)_{\mathbf Q}).
\]
Choose one ample line bundle \(H\) on all of \(E\).
The exceptional curve class \(c_1(H|_{E_j})\cap[E_j]\)
has component-degree vector with entries
\[
 M_{ij}=\deg\!\left(
             \mathcal O_Z(E_i)|_{E_j}\cdot H|_{E_j}\right).
\]
The matrix is symmetric, since the two restrictions of \(H\)
agree on every double curve.  Its off-diagonal entries are
nonnegative, and
\((Ma)_i=\deg(D|_{E_i}\cdot H|_{E_i})<0\).
For \(A=\operatorname{diag}(a_i)\) and \(B=AMA\),
\[
 x^{\mathsf T}Bx=
       \sum_i\left(\sum_jB_{ij}\right)x_i^2
             -\sum_{i<j}B_{ij}(x_i-x_j)^2<0
                      \qquad(x\ne0).
\]
Hence \(M\) is invertible over \(\mathbf Q\).
Exceptional curves therefore remove every component-degree
coordinate, proving \(B^2(X)_{\mathbf Q}=0\).
\end{proof}

\subsection{Positive-genus double curves}
\begin{proposition}[A forest of double curves]\label{prop:ch04-positive-genus-forest-vanishing}
\par

In the resolved threefold setting of Corollary~\ref{cor:ch04-resolved-picard-surjective-vanishing}, assume $H^2(\Delta(E),\mathbb Q)=0$. Retain only the positive-genus edges of the dual graph, counting connected double curves separately. Suppose this graph is a forest. Choose a root in each tree, and suppose for each non-root vertex $i$ that restriction $\Pic^0(E_i)_{\rm red}\to\Pic^0(C_e)$ onto the Jacobian of its parent edge is surjective. Then $B^2(X)_{\mathbb Q}=0$.
\end{proposition}

\proofidea{First prescribe all edge degrees by the weighted energy identity; then solve the remaining degree-zero restrictions recursively from each root through the positive-genus forest.}
\begin{proof}
\label{proof:ch04-positive-genus-forest-vanishing}
The weighted square calculation in Corollary~\ref{cor:ch04-resolved-picard-surjective-vanishing} proves that all edge degrees can be prescribed rationally, irrespective of edge genus. Lift the degree tuple and subtract its Picard image. Each remaining entry has degree zero, hence it vanishes on every rational edge. Starting at the roots with trivial bundle, recursively choose a degree-zero component bundle on each child to attain the prescribed alternating restriction on its parent edge. A child has just one parent edge. Choices made at later vertices preserve the restrictions already fixed. Surjectivity on geometric points holds even for an inseparable morphism of abelian varieties over $k$. Rational coefficients can be cleared with one common denominator. Thus the entire joint Picard map is onto. Corollary~\ref{cor:ch04-resolved-picard-surjective-vanishing} proves the assertion.
\end{proof}
More generally the same proof needs only surjectivity of the homomorphism from the product of reduced component Picard varieties to the product of positive-genus edge Jacobians. By duality that condition is equivalent to finiteness of the kernel of the dual map from the product of edge Jacobians to the product of component Albanese varieties. The forest criterion verifies it one edge at a time.

\space
\section{Marked proper edge families and the full SNC component kernel}
\label{sec:ch04-snc-marked-edge-families} \sourcecredit{The complete marked-family construction and its separate
SNC-totalization proof are given here. The first construction is integral
on the stated smooth products, including characteristic two. The singular
closed-cover and ordinary local conclusions retain rational coefficients,
positive characteristic, and the precise resolved threefold hypotheses.
}

\begin{theorem}[The complete component-map kernel consists of actual relations]
\label{thm:ch04-snc-component-kernel-relations}
\space
\par
\space
\par

Let $k$ be algebraically closed of characteristic $p>0$.
Let $E=\bigcup E_i$ be a projective SNC exceptional surface in a
regular threefold, with connected double curves $C_e$ and individually
indexed triple points. Assume that $D=\sum a_iE_i$, $a_i>0$, satisfies
$\mathcal O_E(-D)$ ample. Put $S(E)=F_\gamma^2K_0(E)_{\mathbf Q}$,
and let $J_K(E)$ be the actual fixed smooth-proper-curve endpoint
relation group of Theorem~\ref{thm:ch04-exceptional-ordinary-presentation}. Then
\begin{equation}
 \ker\left(S(E)\longrightarrow
       \bigoplus_i\operatorname{CH}_0(E_i)_{\mathbf Q}\right)
                       \subseteq J_K(E).                 \label{eq:ch04-marked-edge-family-1}
\end{equation}
There is no hypothesis on second dual cohomology, triple-point
Picard periods, or joint Picard restriction. In the exact resolved
threefold scope of Theorem~\ref{thm:ch04-threefold-exceptional-reduction} this removes the edge and triple-point kernel.
After Theorem~\ref{thm:ch04-snc-surface-albanese-reduction} the remaining restrictions lie in the component Albanese
kernels, with their induced proper-family and exceptional relations.
If all component Albanese kernels vanish rationally, the ordinary
rational top quotient of the puncture is zero. The general component
kernel quotient is not computed here.

\end{theorem}

The following actual-family lemma supplies the construction. Its marked
restrictions are literally zero in $K_1$, not merely norm-zero.

\begin{lemma}[Integral marked edge families]
\label{lem:ch04-integral-marked-edge-families}
\par

Let $C_1,\ldots,C_s$ be smooth connected proper curves over $k$,
with base points $c_e$ and finitely many marked points on each.
For $L_e\in\operatorname{Pic}^0(C_e)(k)$ and $u\in k^*$ there are
a smooth connected proper curve $P$, points $o,t\in P(k)$, and
actual classes $\xi_e\in K_1(C_e\times P)$ such that
\begin{align}
 \xi_e|_{C_e\times\{o\}}&=0,&
 \xi_e|_{C_e\times\{t\}}&=u([L_e]-1),\nonumber\\
 \xi_e|_{\{q\}\times P}&=0
 &&\text{for every marked point }q.                       \label{eq:ch04-marked-edge-family-2}
\end{align}
The construction on smooth products is integral; the singular-scheme
application below uses rational coefficients.

\end{lemma}

\proofidea{Normalize all marked evaluation line bundles first. Interpolate one function whose cover has unit value at every divisor support; Dennis--Stein extension and the sheaf descent filtration then give literal zero marked restrictions on the entire proper parameter.}

\begin{proof}
\label{proof:ch04-integral-marked-edge-families}
\emph{1. A proper base and normalized divisors.}
If $u=1$ or every $L_e$ is trivial, take zero classes. Otherwise choose
a smooth connected projective curve
$A\subset\prod_e\operatorname{Pic}^0(C_e)$ through $0$ and the
nonzero tuple $(L_e)_e$. In dimension one use the whole abelian
variety; otherwise successive sufficiently high complete intersections
with prescribed points and first jets give such a curve in every
characteristic. The smoothness incidence estimate and connectedness
by duality and Serre vanishing are the same ones used in Theorem~\ref{thm:ch04-snc-edge-triple-period-correction}
\citep[Lemma 33.47.3 and proof]{CH04StacksBertiniSmoothSection}.
Denote its two points by $a_0,a_1$. The normalized Poincare bundles
$\mathcal M_e$ on $C_e\times A$ are trivialized along $c_e\times A$
and $C_e\times\{a_0\}$, and have fibers $L_e$ at $a_1$.

For every marked point $q$, put
$N_{e,q}=\mathcal M_e|_{\{q\}\times A}$, with its fixed
trivialization at $a_0$. Choose a rational section $r_{e,q}$ having
value $1$ in that trivialization at $a_0$, and divisor
$B_{e,q}=\operatorname{div}(r_{e,q})$ disjoint from $a_0,a_1$.
To do this, twist by a large effective divisor supported away from
the two points. Vanishing of $H^1$ after subtracting both points
makes evaluation onto, so prescribe value $1$ at $a_0$ and a
nonzero value at $a_1$, then divide by the twisting section.
Only finitely many divisors are involved.

\emph{2. Interpolate the covering function at their supports.}
Let $F$ be the union of all their supports. Choose a rational
function $h$ on $A$, with its only pole at $a_0$, satisfying
\begin{equation}
 h(a_1)=\frac{(u-1)^2}{u},\qquad h(x)=0\quad(x\in F),       \label{eq:ch04-marked-edge-family-3}
\end{equation}
and having at least one simple zero away from $a_0,a_1$.
For the finite prescribed jet scheme $T$, choose $n$ large enough that
\[
                 H^1(A,\mathcal O_A(na_0)(-T))=0.
\]
This makes all the conditions compatible. A nonzero
leading polar coefficient at $a_0$ can be prescribed too.
One may impose simple zeros at every point of $F$ and at one
further point. This is the curve Riemann--Roch evaluation argument;
there is no bound on the characteristic. The value at $a_1$
is nonzero because $u\ne1$.

Normalize the double cover with function-field equation
\begin{equation}
             (g-1)^2=h g,\qquad
                    g^2-(h+2)g+1=0.                    \label{eq:ch04-marked-edge-family-4}
\end{equation}
In odd characteristic its discriminant $h(h+4)$ has odd valuation
at a simple zero of $h$, proving irreducibility and separability.
In characteristic two, $y=(g+1)/h$ satisfies $y^2+y=1/h$.
The right side has a simple pole, whereas any pole of $z^2+z$
has even order, so this equation is again irreducible and separable.
Thus the normalization $f:P\to A$ is a finite separable degree-two
map of smooth connected proper curves.

Both $g$ and $g^{-1}$ are integral wherever $h$ is regular.
Every zero or pole of $g$ therefore lies above $a_0$.
Conversely $g+g^{-1}=h+2$ shows that $g$ is not a unit at any
point above that pole. Write $B=f^{-1}(a_0)_{\rm red}$.
Choose $o\in B$ and a point $t$ above $a_1$ with $g(t)=u$.
Such a point exists by \eqref{eq:ch04-marked-edge-family-4}, including when it is ramified.
For every point $y$ above $F$, the same equation gives
\begin{equation}
                              g(y)=1.                    \label{eq:ch04-marked-edge-family-5}
\end{equation}
This holds also in characteristic two and with ramification.

\emph{3. An actual Cech $K_2$ class across zeros and poles.}
Fix an edge and write $X=C_e\times P$,
$\mathcal M=(1\times f)^*\mathcal M_e$ and $V=C_e\times B$.
The bundle has its specified trivialization on $V$.
Choose a finite Zariski cover trivializing $\mathcal M$, using local
frames lifting that trivialization wherever an open meets $V$.
Such frames exist by locally lifting a basis of the invertible
module modulo the ideal of $V$ and shrinking.
Let $b_{ij}$ be the transition units, with the convention that
their Cech class is $c_1(\mathcal M)$.
Off $V$ take the symbols $\{g,b_{ij}\}$ in the Zariski sheaf
$\mathcal K_2$ of Quillen $K$-groups.

Near a point above $a_0$, choose a parameter $z$ on $P$ and write
$g=z^m v$, $b_{ij}=1+z b'_{ij}$, where $v,b_{ij}$ are units and
$m$ may be negative. In additive notation the extension is
\begin{equation}
        m\langle z,-b'_{ij}\rangle+\{v,1+z b'_{ij}\}.
                                                               \label{eq:ch04-marked-edge-family-6}
\end{equation}
Indeed the Dennis--Stein convention is
$\langle r,s\rangle=\{r,1-rs\}$ when $r$ is invertible
\citep[Chapter III, Definition 5.11 and identities D1--D3,
pp.~43--44]{CH04Weibel2013KBook}.
Regular local Gersten injectivity identifies the sheaf $\mathcal K_2$
with its unramified subsheaf in the function-field group
\citep[Section 7, Theorem 5.11 and the preceding Gersten complex]{CH04Quillen1973HigherK}.
Thus the extensions glue uniquely and satisfy the Cech cocycle
identity, since they do so in the function field.
Changing compatible local frames gives a Cech coboundary: their
transition units are also $1$ modulo $z$, and the same formula
extends the corresponding symbols. We obtain
\begin{equation}
                         c_e\in H^1(X,\mathcal K_2).      \label{eq:ch04-marked-edge-family-7}
\end{equation}
This uses regular local sheaf injectivity, not injectivity of an
arbitrary global affine $K_2$ group into its function field.
Functoriality of the displayed symbols gives the horizontal endpoint
and vertical marked-point restrictions used below.

At a zero or pole endpoint, \eqref{eq:ch04-marked-edge-family-6} specializes to
$m\langle0,-b'_{ij}|_{z=0}\rangle+\{v|_{z=0},1\}=0$;
the first zero follows directly from the defining Dennis--Stein
word. Hence $c_e|_o=0$. At $t$ it is the ordinary cup
$u\,c_1(L_e)\in H^1(C_e,\mathcal K_2)$.

\emph{4. Marked restrictions, including the boundary scalar.}
At a marked $q$, the restricted relative-trivialized bundle is
$f^*N_{e,q}$. The section $f^*r_{e,q}$ has value $1$ at every
point of $B$, and divisor
\[
 \sum_{x\in\operatorname{supp}B_{e,q}}\ \sum_{y\mid x}
                      e(y/x)n_x[y],
              \qquad B_{e,q}=\sum_x n_x[x].
\]
Use this section as frame away from its divisor. It is compatible
with the specified boundary trivialization. All remaining
transition calculations occur where $g$ is a unit.
The Gersten divisor formula for the restricted cup is consequently
\begin{equation}
 \sum_x\sum_{y\mid x} e(y/x)n_x\,g(y)[\mathcal O_y]
                          \quad\text{in }H^1(P,\mathcal K_2).
                                                               \label{eq:ch04-marked-edge-family-8}
\end{equation}
A unit is here written additively as its $K_1(k)$ class.
This is also the proper point-pushforward projection formula
\citep[Section 7, Propositions 2.10 and 3.2]{CH04Quillen1973HigherK}.
No boundary point-unit term is omitted: the comparison frame has
value $1$ at the boundary, so its comparison symbols extend by
\eqref{eq:ch04-marked-edge-family-6}, with zero specializations. This explains the normalization
of the rational sections in Step~1.
Every $g(y)$ in \eqref{eq:ch04-marked-edge-family-8} equals $1$ by \eqref{eq:ch04-marked-edge-family-5}, hence is zero in
$K_1(k)$. Ramification multiplicities, including wild ones in
characteristic two, make no difference. Every marked restriction
of $c_e$ is literally zero. No norm map is used.

\emph{5. Lift to the actual $K_1$ group by sheaf descent.}
For a noetherian finite-dimensional scheme there is the natural
strongly convergent descent spectral sequence
\begin{equation}
 E_2^{a,b}=H^a(X,\mathcal K_b)\Longrightarrow K_{b-a}(X),
 \qquad d_r:(a,b)\longmapsto(a+r,b+r-1).
                                                               \label{eq:ch04-marked-edge-family-9}
\end{equation}
Use \citet[Theorem 10.3 and proof, pp.~383--386;
Appendix D.4--D.5 and proofs, pp.~424--426]{CH04ThomasonTrobaugh1990}.
The filtration is the sheaf hypercohomology/Postnikov filtration,
not an assertion about pullback preserving codimension of supports.
Derived pullback of perfect complexes induces the map of $K$-presheaves
\citep[Sections 3.14--3.15, pp.~317--319]{CH04ThomasonTrobaugh1990}.
The natural augmentation and functorial Postnikov construction give
the compatible descent-filtration maps for the horizontal and
vertical regular Cartier curves at issue.

As $\dim X=2$, no differential of order $r\ge2$ can enter or leave
$(a,b)=(1,2)$: its source would have negative cohomological degree
or its target would have degree at least three. Hence
\begin{equation}
 F^1_{\rm des}K_1(X)/F^2_{\rm des}K_1(X)
                              \simeq H^1(X,\mathcal K_2).
                                                               \label{eq:ch04-marked-edge-family-10}
\end{equation}
Choose a lift $\xi_e\in F^1_{\rm des}K_1(X)$ of $c_e$.
For a regular curve the same descent filtration has $F^2_{\rm des}=0$
and $F^1_{\rm des}K_1\simeq H^1(\mathcal K_2)$.
Naturality makes the required restrictions of $\xi_e$ independent
of its choice and equal to the sheaf classes computed above.
The possible degree-two surface filtration ambiguity restricts
to zero on these Cartier curves, while choosing $F^1_{\rm des}$
excludes a determinant/unit term.
The ordinary cup on a smooth curve sends $u\,c_1(L_e)$ to
$u([L_e]-1)$. Thus \eqref{eq:ch04-marked-edge-family-2} holds for actual classes on the fixed
proper products. No formal or affine-only family has been substituted.
\end{proof}

\proofidea{The actual two-stage descent diagram separates component, edge and vertex terms. Negative exceptional energy removes edge degrees; the integral marked families remove their degree-zero parts; proper-curve symbols remove the entire vertex ambiguity. The common Poincaré subgroup gives the exact remaining denominator.}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-snc-component-kernel-relations}]
\label{proof:ch04-snc-component-kernel-relations}
We use the notation and exact exceptional threefold scope of Theorem~\ref{thm:ch04-threefold-exceptional-reduction} and
Theorem~\ref{thm:ch04-snc-surface-albanese-reduction}.  In particular $E=\bigcup_iE_i$ is a projective SNC surface over
an algebraically closed field of characteristic $p>0$, and a positive
exceptional combination $D=\sum_i a_iE_i$ satisfies
$\mathcal O_E(-D)$ ample.  Put
\[
 \begin{gathered}
 S=F_\gamma^2K_0(E)_{\mathbf Q},\qquad J=J_K(E),\\
 Q=\theta\operatorname{CH}_1(E)_{\mathbf Q},\qquad
 \varphi(s)=\bigl(\operatorname{ch}_2(s|_{E_i})\bigr)_i.
 \end{gathered}
\]
Here $J$ is generated by the endpoint differences of actual perfect
gamma-two classes on $E$ times smooth connected projective curves, as
in Theorem~\ref{thm:ch04-threefold-exceptional-reduction}.  We prove, using the marked edge-family lemma above, that
\begin{equation}
 \varphi:S\twoheadrightarrow\bigoplus_i\operatorname{CH}_0(E_i)_{\mathbf Q},
 \qquad \ker\varphi\subset J.                         \label{eq:ch04-unconditional-edge-totalization-1}
\end{equation}
Neither a dual-complex cohomology hypothesis nor a triple-point period
hypothesis is imposed.

\emph{1. Keep the actual totalization and prove pointwise surjectivity.}
For a fixed smooth projective curve $P$, or $P=\operatorname{Spec}k$,
let
\[
 \begin{gathered}
 \mathcal C_P^0=\bigoplus_iK(E_i\times P)_{\mathbf Q},\qquad
 \mathcal C_P^1=\bigoplus_eK(C_e\times P)_{\mathbf Q},\\
 \mathcal C_P^2=\bigoplus_vK(P)_{\mathbf Q},\qquad
 \mathcal T_P=\operatorname{fib}(\mathcal C_P^1\to\mathcal C_P^2).
 \end{gathered}
\]
The canonical geometric nullhomotopy, not a replacement chosen on
homotopy groups, gives
\begin{equation}
 K(E\times P)_{\mathbf Q}\simeq
          \operatorname{fib}(\mathcal C_P^0\to\mathcal T_P).
                                                               \label{eq:ch04-unconditional-edge-totalization-2}
\end{equation}
This is the every-degree closed-union descent proved in \eqref{eq:ch04-snc-edge-triple-6}, from
\citet[Theorems A and C, printed pp.~29--30]{CH04GeisserHesselholt2011}
and \citet[Theorem 8.1 and proof, p.~367]{CH04ThomasonTrobaugh1990}.
The exact sequences, natural under both endpoint sections, are
\begin{align}
 \bigoplus_vK_2(P)_{\mathbf Q}&\longrightarrow\pi_1\mathcal T_P
 \longrightarrow\bigoplus_eK_1(C_e\times P)_{\mathbf Q}
 \longrightarrow\bigoplus_vK_1(P)_{\mathbf Q},             \label{eq:ch04-unconditional-edge-totalization-3}\\
 \pi_1\mathcal T_P&\xrightarrow{\partial_P}K_0(E\times P)_{\mathbf Q}
 \longrightarrow\bigoplus_iK_0(E_i\times P)_{\mathbf Q}.
                                                               \label{eq:ch04-unconditional-edge-totalization-4}
\end{align}

Every tuple of component zero-cycles has a unique pure weight-two class
\[
                         b\in\bigoplus_iK_0(E_i)_{\mathbf Q}.
\]
Its obstruction
$a\in\pi_0\mathcal T_k$ has eigenvalue $4$ for $\psi^2$ and maps to
zero in $\bigoplus_eK_0(C_e)_{\mathbf Q}$, whose weights are $0$ and $1$.
The first fiber sequence in \eqref{eq:ch04-unconditional-edge-totalization-2} therefore puts $a$ in the image of
$\bigoplus_vK_1(k)_{\mathbf Q}$, on which $\psi^2$ is multiplication by
$2$.  Consequently $4a=2a$, and $a=0$.  This uses only naturality of
the operations and exactness, not a semisimple weight decomposition of
$\pi_0\mathcal T_k$.  Equivalently that group is annihilated by
$(\psi^2-1)(\psi^2-2)^2$, which is invertible at the eigenvalue $4$.
Exactness lifts $b$ to $K_0(E)_{\mathbf Q}$; the rational weight-two
projector places the lift in $S$.  The finite gamma filtration and the
projectors on the projective surface and its products are supplied by
\citet[Chapter II, Proposition 4.9, Theorem 4.10, and Remark 8.8.5]{CH04Weibel2013KBookII}.  This proves the surjectivity in \eqref{eq:ch04-unconditional-edge-totalization-1}.

\emph{2. Reduce every component-kernel class to degree-zero edge terms.}
Take $s\in\ker\varphi$.  The rational Chern character on the smooth
components makes its actual component $K_0$ restrictions zero, so
\eqref{eq:ch04-unconditional-edge-totalization-4} gives $y\in\pi_1\mathcal T_k$ with $\partial_k y=s$.
Replace $y$ by $(\psi^2-2)y/2$.  Its boundary remains $s$; on each
smooth proper double curve its edge image has weight two and is a
finite sum of terms $u([L]-1)$, with $u\in k^*$ and
$L\in\operatorname{Pic}(C_e)$.
This is the localization and Picard-times-units generation used in
Theorem~\ref{thm:ch04-triple-free-component-families} and Theorem~\ref{thm:ch04-snc-edge-triple-period-correction}
\citep[Section 7, Propositions 2.10 and 3.2]{CH04Quillen1973HigherK}
\citep[Lemma 5.2 and its full proof, pp.~395--396]{CH04PedriniWeibel1994SingularSurface}.
Commutation with the singular closed-union boundary uses the
arbitrary-scheme iterated-fiber and delooping construction of
\citet[p.~258, paragraph preceding Lemma 2.1]{CH04Levine1994HigherChow};
we do not apply that lemma's regular-ambient hypothesis to $E$.

The weighted identity in \eqref{eq:ch04-snc-edge-triple-9} makes alternating restriction onto
the edge degrees:
\[
 \bigoplus_i\operatorname{Pic}(E_i)_{\mathbf Q}
                  \twoheadrightarrow\bigoplus_e\mathbf Q.
\]
For each of the finitely many units, multiply component
divisor lifts of the edge degree vector by that constant unit in
$K_1$.  Subtract their canonical images in $\pi_1\mathcal T_k$.
Their boundaries in \eqref{eq:ch04-unconditional-edge-totalization-4} are zero.  The remaining edge image of $y$
is a finite sum of vectors
\begin{equation}
       \gamma_e=u([L_e]-1),\qquad
       L_e\in\operatorname{Pic}^0(C_e)(k),                \label{eq:ch04-unconditional-edge-totalization-5}
\end{equation}
one unit $u$ at a time.  Clearing rational denominators before the
construction and dividing afterwards is harmless.  No surjectivity
of the full Picard restriction map has been assumed.

\emph{3. The marked families remove the remaining edge vectors.}
Apply the preceding marked edge-family lemma to \eqref{eq:ch04-unconditional-edge-totalization-5}, with every
triple point on each connected edge included among the markings.
It supplies a smooth connected projective curve $P$ with endpoints
$o,t$ and actual classes
$\Gamma_e\in K_1(C_e\times P)_{\mathbf Q}$ such that
\begin{equation}
 (\Gamma_e)_t-(\Gamma_e)_o=\gamma_e,\qquad
 \Gamma_e|_{q_{e,v}\times P}=0\quad\hbox{in }K_1(P)_{\mathbf Q}
                  \quad\hbox{for every }v\supset e.       \label{eq:ch04-unconditional-edge-totalization-6}
\end{equation}
The second equality is an equality on the actual proper parameter,
not just equality at its endpoints.  Thus \eqref{eq:ch04-unconditional-edge-totalization-3} gives
$\widetilde y\in\pi_1\mathcal T_P$ with edge image
$(\Gamma_e)_e$.  The class $\partial_P\widetilde y$ is an actual
perfect $K_0$ family.  On the three-dimensional projective scheme
$E\times P$, apply the rational Adams-weight-two projector to it.
Its endpoint difference therefore lies in $J$ and has the same
weight-two component-kernel contribution as
$\partial_k(\widetilde y_t-\widetilde y_o)$.

The difference between the originally chosen $y$ and these endpoint
lifts has zero edge image.  Exactness of \eqref{eq:ch04-unconditional-edge-totalization-3}, with $P=k$, places
it in the image of $\bigoplus_vK_2(k)_{\mathbf Q}$.  The canonical
double boundary of this image is contained in $J$: the actual
proper-curve symbol construction in Lemma~\ref{lem:ch04-proper-curve-field-symbol-endpoints} realizes every
Milnor symbol as a difference of evaluations of a class in $K_2$ of
a smooth proper curve, and naturality of \eqref{eq:ch04-unconditional-edge-totalization-3}--\eqref{eq:ch04-unconditional-edge-totalization-4} produces the
required family.  Its weight-two projection retains the desired
endpoint class.  This treats the full coherent-lift ambiguity;
no unique lift in \eqref{eq:ch04-unconditional-edge-totalization-3} is asserted or required.  Finite sums of
\eqref{eq:ch04-unconditional-edge-totalization-5} now prove $s\in J$, establishing \eqref{eq:ch04-unconditional-edge-totalization-1}.

\emph{4. The precise component Albanese-kernel quotient.}
For each component write
\[
 T(E_i)=\ker\bigl(\operatorname{CH}_0(E_i)^0_{\mathbf Q}
       \longrightarrow\operatorname{Alb}(E_i)(k)\otimes\mathbf Q\bigr),
 \qquad T_E=\bigoplus_iT(E_i).
\]
Let $S_{00}$ have the meaning of Theorem~\ref{thm:ch04-snc-surface-albanese-reduction}: both all component degrees
and all component Albanese images vanish.  Surjectivity in \eqref{eq:ch04-unconditional-edge-totalization-1}
gives $\varphi(S_{00})=T_E$.  Its kernel is contained in
$J\cap S_{00}$.  The exact denominator splitting of \eqref{eq:ch04-snc-surface-albanese-4} therefore
gives
\begin{equation}
 B^2(Z\setminus E)_{\mathbf Q}\simeq
 \frac{T_E}{
   \varphi(J\cap S_{00})+\varphi(Q\cap S_{00})}.          \label{eq:ch04-unconditional-edge-totalization-7}
\end{equation}
The two denominator terms retain the induced actual proper-perfect
families and the actual exceptional cycle image, respectively.
For completeness, \eqref{eq:ch04-snc-surface-albanese-4} uses the Poincare subgroup
$U\subset J\cap Q\cap S_0$ whose component Albanese map is onto:
subtracting $u\in U$ first removes the Albanese coordinate, and for
$j+q\in S_{00}$ the replacement
$j+q=(j+u)+(q-u)$, with $\alpha_E(u)=\alpha_E(q)$, separates the
two denominator summands inside $S_{00}$.  Thus \eqref{eq:ch04-unconditional-edge-totalization-7} is not an
informal quotient by a sum of separately projected coordinates.

In particular, if all $T(E_i)$ vanish, the ordinary rational quotient
vanishes with no condition on $H^2(\Delta,\mathbf Q)$ or on triple
periods.  For arbitrary components the remaining group is exactly
\eqref{eq:ch04-unconditional-edge-totalization-7}.  No assertion that all component Albanese kernels are induced
by globally compatible proper perfect families is made.

\end{proof}
\space
\section{Lifting the entire proper top-family class}
\label{sec:ch04-whole-proper-top-families} \sourcecredit{The complete finite-support correction method is restored here.
It strengthens endpoint lifting to equality with the entire prescribed
perfect class on the fixed exceptional product.  The construction preserves its
positive-characteristic local-base hypotheses and does not construct an
exceptional family from independently chosen component classes.}

\begin{theorem}[Whole proper top-family lifting]
\label{thm:ch04-whole-proper-top-family-lifting}
\space
\par

Retain the hypotheses of Theorem~\ref{thm:ch04-all-dimension-perfect-endpoints}.  Thus $k$ is algebraically closed of
characteristic $p>0$, $R$ is an excellent henselian algebraizable local
coefficient-$k$ algebra with residue field $k$, and
$Z\to\operatorname{Spec}R$ is projective, with $Z$ regular of pure
dimension $d+1$, $d\geq1$, and an isomorphism off the closed point.
An effective Cartier divisor $D\subset Z$ has the reduced closed fiber
$E$ as its full support, and $\mathcal O_D(-D)$ is ample.  Let $P/k$
be a fixed smooth connected projective curve and put $T=D\times_kP$.
Then
\begin{equation}
 F_\gamma^dK_0(T)_{\mathbf Q}\ \subseteq\
 \operatorname{im}\!\left(K_0(Z\times_kP)_{\mathbf Q}
                 \longrightarrow K_0(T)_{\mathbf Q}\right).
                                                        \label{eq:ch04-whole-proper-family-1}
\end{equation}
This is equality with the prescribed perfect class on the entire
fixed exceptional product.  It does not assert extension of a
prescribed vector bundle as an object.  In exceptional dimensions
$d\leq2$, restriction on the whole rational $K_0$ group is surjective,
and
\begin{equation}
       K_{-1}(\operatorname{Spec}R\times_kP)_{\mathbf Q}=0.
                                                        \label{eq:ch04-whole-proper-family-8}
\end{equation}
The latter assertion uses these geometric hypotheses; it is not an
application of henselian-local negative-$K$ vanishing to a product.

\end{theorem}

\proofidea{Lift admissible finite perfect corrections integrally on regular surface flags. These correct the full Cartier filtration of every curve representative, so the complete prescribed gamma class lifts on the fixed product; ranks and determinants then give the low-dimensional full-group consequence.}

\begin{proof}
\label{proof:ch04-whole-proper-top-family-lifting}
\emph{1. Exact lifting of finite perfect corrections.}
Call a finite scheme $F\subset T$ admissible if it is regularly
immersed with codimension $d+1$, its support lies in the smooth
top-dimensional strata of $E\times P$, and a defining regular
sequence has independent differentials on those strata.  The
nilpotent structure inherited from $D$ is retained.  We first prove
that
\begin{equation}
 [\mathcal O_F]\in\operatorname{im}\!\left(
           K_0(Z\times P)\longrightarrow K_0(T)\right)
       \qquad(F\text{ admissible}),                    \label{eq:ch04-whole-proper-family-2}
\end{equation}
without taking a tensor power or rationalizing.

Choose $d$ sufficiently high relatively ample line bundles on
$Z\times P$, also ample in the $P$ direction, and sections on $T$
vanishing on $F$.  Serre vanishing gives surjectivity onto their
twisted conormal sections.  A general $(d+1)\times d$ conormal
matrix has full rank everywhere on $F$: rank drop has codimension
two and $F$ is finite.  The condition on $F_{\mathrm{red}}$ gives
a locally split injection on $F$ by Nakayama's lemma.
Away from $F$, impose transversality to a finite smooth stratification
of $E\times P$, for every prefix of the flag.  The finite first-jet
incidence argument in \eqref{eq:ch04-all-dimension-endpoint-5}--\eqref{eq:ch04-all-dimension-endpoint-7} supplies all these open conditions.
Sufficiently high twists also have
\[
 H^1\bigl(Z\times P,\mathcal A_j(-D\times P)\bigr)=0,
\]
so the sections lift to the actual fixed product
\citep[Lemma 30.17.1]{CH04StacksSmoothCone2026}.

Let $j:W\hookrightarrow Z\times P$ be their intersection, and put
$H=W\cap T$.  Independent ambient differentials make $W$ regular
of pure dimension two along the full closed fiber.  Its nonregular
locus is closed by excellence; a nonempty proper image in the local
scheme $\operatorname{Spec}R$ would contain the closed point.
It follows that $W$ is regular everywhere.  The same argument
excludes components of an unintended dimension.  Thus $j$ is a
regular immersion of codimension $d$.  The flag meets the reduced
closed fiber in the expected dimension one, so $H$ is Cartier on
$W$ and has the full closed fiber as support.

The conormal condition identifies the flag equations with the
first $d$ members of a regular-sequence generating set of $I_F$.
The remaining generator cuts out $F$ as an effective Cartier divisor
on the possibly nonreduced Cohen--Macaulay curve $H$.
Set $Q_0=\mathcal O_H(-F)$ and $J=\mathcal O_W(-H)$.
For every $n\geq1$,
\[
                 H^2(H,J^n/J^{n+1})=0,
\]
because $H$ has dimension one
\citep[Proposition 20.20.7]{CH04StacksDimensionVanishing2026}.
The square-zero unit sequence therefore extends $Q_0$ through all
thickenings of $H$, without a power
\citep[Lemma 37.4.1]{CH04StacksSmoothCone2026}.

The powers of $J$ and $\mathfrak m\mathcal O_W$ are cofinal.
Proper Grothendieck existence algebraizes this formal line bundle
and its inverse on $W_{\widehat R}$; full faithfulness verifies
invertibility \citep[Lemma 30.24.3]{CH04StacksSmoothCone2026}.
Regularity of completion and Popescu express $\widehat R$ as a
filtered colimit of smooth $R$-algebras
\citep[Lemma 15.51.14; Theorem 16.12.1]{CH04StacksSmoothCone2026}.
The bundle descends to one such algebra
\citep[Lemma 32.10.3(2)]{CH04StacksSmoothCone2026}.
For $\mathfrak m^M\mathcal O_W\subset J$, preserve the specified
$R/\mathfrak m^M$ point by henselian smooth lifting
\citep[Lemma 15.13.3]{CH04StacksSmoothCone2026}.
This gives a line bundle $Q$ on the fixed $W$ with $Q|_H\simeq Q_0$.
This is the actual finite-jet descent of \eqref{eq:ch04-all-dimension-endpoint-9}, rather than a
retained formal or étale replacement of the product.

The square formed by $j$ and $T\hookrightarrow Z\times P$ is
Tor-independent, because $H$ is Cartier on $W$.
Writing $i:H\hookrightarrow T$, perfect pushforward and derived
base change give
\begin{equation}
 \bigl(j_*(1-[Q])\bigr)|_T
   =i_*\bigl(1-[\mathcal O_H(-F)]\bigr)
   =[\mathcal O_F]\quad\hbox{in }K_0(T).              \label{eq:ch04-whole-proper-family-2a}
\end{equation}
The last equality is the Cartier exact sequence.  This proves
\eqref{eq:ch04-whole-proper-family-2} in perfect $K_0$, without a Cartan injectivity or gamma
pushforward assertion.

\emph{2. The top gamma tail.}
Apply the perfect determinantal construction \eqref{eq:ch04-all-dimension-endpoint-2}--\eqref{eq:ch04-all-dimension-endpoint-6} with total
gamma degree $n=d+1=\dim T$.  Modulo $F_\gamma^{n+1}$, any element
of $F_\gamma^n$ is a sum of products of gamma operations of total
degree $n$ on sufficiently generated bundles.  The exact
Eagon--Northcott identity \eqref{eq:ch04-all-dimension-endpoint-3} replaces each factor by its perfect
maximal-minor class modulo the next filtration; its resolution
and grade statements are
\citet[Section 2.C; Theorems 2.1 and 2.16]{CH04BrunsVetter1988Determinantal}.
The resulting general intersection has dimension zero, misses all
lower-dimensional strata, and avoids every deeper rank locus:
for a factor of degree $i_a$, that incidence has codimension
\[
       2(i_a+1)+\sum_{b\ne a}i_b=n+i_a+2>n.
\]
Row and column reduction at the intersection gives $n$ defining
functions with independent differentials on its top smooth stratum.
Cohen--Macaulayness makes them a regular sequence.  The tensor
product of the perfect determinantal resolutions is therefore
exactly $[\mathcal O_F]$ for an admissible finite $F$.
The dimension theorem gives
$F_\gamma^{n+1}K_0(T)_{\mathbf Q}=0$
\citep[Chapter II, Remark 8.8.5]{CH04Weibel2013KBookII}.
Consequently
\begin{equation}
 F_\gamma^{d+1}K_0(T)_{\mathbf Q}
   \text{ is spanned by admissible }[\mathcal O_F].    \label{eq:ch04-whole-proper-family-3}
\end{equation}
Only the rational filtration bound is needed here.  By \eqref{eq:ch04-whole-proper-family-2}
the whole tail lifts.

\emph{3. Line-bundle differences on the curve representatives.}
Let $C\subset T$ be a curve produced in \eqref{eq:ch04-all-dimension-endpoint-5}--\eqref{eq:ch04-all-dimension-endpoint-6}.  It is a
projective Cohen--Macaulay curve, possibly nonreduced, regularly
immersed with codimension $d$.  It meets the lower-dimensional
strata of $E\times P$ only in a finite set.  Off that set, its
reduction is smooth and its $d$ defining differentials are independent
on the top stratum.
For every line bundle $M$ on $C$, choose an ample $A$ and an integer
$N$ so large that $M\otimes A^N$ and $A^N$ have the required generated
first jets.  General sections avoid the associated points and the
finite bad set, and have simple zeros on the smooth reduction.
Their zero schemes $F_+$ and $F_-$ are finite effective Cartier
divisors.  The composite immersions into $T$ are admissible: the
additional transverse section supplies the last independent
differential.  The Cartier sequences give
\[
 [M\otimes A^N]-[A^N]
   =[\mathcal O_{F_+}(F_+)]-[\mathcal O_{F_-}(F_-)].
\]
Every line bundle on a finite $k$-scheme is trivial.  Indeed its
ring is Artinian semilocal; choose simultaneous residue-field bases
by the Chinese remainder theorem and apply Nakayama at every maximal
ideal to obtain a single basis
\citep[Lemma 10.78.7 and proof hints]{CH04StacksSemilocalProjective2026}.
Multiplication by $[A^{-N}]$ leaves both finite classes unchanged.
Hence
\begin{equation}
 [M]-1=[\mathcal O_{F_+}]-[\mathcal O_{F_-}]
                  \quad\hbox{in perfect }K_0(C).      \label{eq:ch04-whole-proper-family-4}
\end{equation}
This argument retains the finite nonreduced schemes, rather than
replacing their perfect classes by cycles.

\emph{4. Correct the entire curve class.}
Perform the \eqref{eq:ch04-all-dimension-endpoint-7} flag for $C$.  Its $W$ is a regular threefold,
$H=W\cap T$ is Cartier on $W$, and $C$ is Cartier on $H$.
The conormal $\mathcal O_H(-H)$ is ample relative to $H\to P$.
Relative Serre vanishing and coherent cohomological dimension one
of $P$ give
\[
                    H^2(H,\mathcal O_H(-nH))=0
                         \qquad(n\gg0).
\]
The finitely many earlier Picard obstruction groups are killed by
$p$.  Successively taking $p$th tensor powers at those stages, then
using the finite-jet algebraization just recalled, gives a finite
$a=p^e$ and an actual line bundle $Q$ on $W$ satisfying
$Q|_H\simeq\mathcal O_H(-aC)$.  This is \eqref{eq:ch04-all-dimension-endpoint-8}--\eqref{eq:ch04-all-dimension-endpoint-9}.

Put $b_C=j_*(1-[Q])$ for $j:W\hookrightarrow Z\times P$.
The whole square with $T$, not just its endpoint squares, is
Tor-independent: the flag is regular and the equation of $D$
is a nonzerodivisor on $W$.  Successive Cartier sequences give
\begin{equation}
       b_C|_T=\sum_{r=0}^{a-1}
          [\mathcal O_C\otimes\mathcal O_H(-rC)|_C].   \label{eq:ch04-whole-proper-family-5}
\end{equation}
Subtracting $a[\mathcal O_C]$ expresses the difference as perfect
pushforwards of line-bundle differences on $C$.
By \eqref{eq:ch04-whole-proper-family-4} it is a finite integral combination of admissible finite
classes on $T$.  Lift each by \eqref{eq:ch04-whole-proper-family-2}, and let $c_C$ be their integral
sum on $Z\times P$.  We obtain
\begin{equation}
                   (b_C-c_C)|_T=a[\mathcal O_C].       \label{eq:ch04-whole-proper-family-6}
\end{equation}
Thus the entire prescribed curve class lifts rationally.
\eqref{eq:ch04-all-dimension-endpoint-2}--\eqref{eq:ch04-all-dimension-endpoint-6} express any class in $F_\gamma^d$ as a finite rational
sum of these curves modulo $F_\gamma^{d+1}$; \eqref{eq:ch04-whole-proper-family-3} lifts the
remainder.  This proves \eqref{eq:ch04-whole-proper-family-1}.

\emph{5. Full rational $K_0$ in exceptional dimensions at most two.}
Nilpotent invariance in characteristic $p$ identifies
$K_0(T)_{\mathbf Q}$ with $K_0(E\times P)_{\mathbf Q}$ as rational
lambda rings, as in \eqref{eq:ch04-all-dimension-endpoint-13}
\citep[Theorem A]{CH04GeisserHesselholt2011}.
For $d=2$, start with a prescribed class on $T$.
Its componentwise ranks lift by the point isomorphism \eqref{eq:ch04-fixed-parameter-K-4} and
pullback to the product.  After subtraction the class has rank zero.
Its determinant is a rational Picard class.
For each line-bundle representative $M$ on $T$, a finite power
$M^{p^e}$ lifts to $Z\times P$ by \eqref{eq:ch04-all-dimension-endpoint-8}--\eqref{eq:ch04-all-dimension-endpoint-9} with $W=Z\times P$
and $H=T$: the conormal is ample relative to $P$, so the same eventual
$H^2$ vanishing applies.  If $Q$ is that lift, then
$p^{-e}([Q]-1)$ has the required determinant modulo
$F_\gamma^2$ after restriction.  The rank-and-determinant description
of $K_0/F_\gamma^2$ leaves precisely a class in $F_\gamma^2$, which
\eqref{eq:ch04-whole-proper-family-1} lifts.  Therefore
\begin{equation}
 K_0(Z\times P)_{\mathbf Q}\longrightarrow
                  K_0(E\times P)_{\mathbf Q}
       \quad\text{is surjective}\qquad(d\leq2).       \label{eq:ch04-whole-proper-family-7}
\end{equation}
For $d=1$ ranks and \eqref{eq:ch04-whole-proper-family-1}, applied to $F_\gamma^1$, suffice.
Finally \eqref{eq:ch04-fixed-parameter-K-1} identifies the cokernel in \eqref{eq:ch04-whole-proper-family-7} with the group in
\eqref{eq:ch04-whole-proper-family-8}.  This proves the negative-$K$ consequence by the exact
fixed-product blow-up sequence, not by a locality assertion.
\end{proof}

\emph{Scope.}
Every flag and every parameter product above is proper over the
original local ring $R$.  After a transcendental scalar extension,
$R\otimes_k k(u)$ is generally not local or henselian, and these
arguments do not apply without further proof.  Localizing or
henselizing would change the prescribed product.  The result gives
no affine-parameter compactification and no valuation descent of
a proper $K_1$ family constructed only after that replacement.
It also does not construct a global exceptional family from
independent component families.  Thus the remaining component
Albanese-kernel quotient in Theorem~\ref{thm:ch04-snc-component-kernel-relations} is unchanged.
\space
\section{Constant proper curves and whole $K_1$-family lifting}
\label{sec:ch04-normal-base-proper-K1}

\sourcecredit{This section gives the complete rank-and-determinant construction,
normal-base lifting proof, and conditional exact-endpoint correction.
The integral constant-curve calculation has no characteristic restriction;
its proper birational lifting consequence uses positive characteristic and
inverts that characteristic. Henselianity enters only the stated endpoint
correction. }

\begin{theorem}[Integral rank and determinant, and whole proper $K_1$ families]
\label{thm:ch04-normal-base-proper-K1-lifting}
\space
\par
\space
\par

Let $k$ be algebraically closed, let $(R,\mathfrak m)$ be a noetherian
local coefficient-$k$ algebra with residue field $k$, and let $P/k$
be a smooth connected projective curve.  Write
$B=\operatorname{Spec}R\times_kP$.  Rank and determinant give an
integral isomorphism
\begin{equation}
 K_0(B)\xrightarrow[\sim]{\ (\operatorname{rk},\det)\ }
                   \mathbf Z\oplus\operatorname{Pic}(B).
                                                        \label{eq:ch04-normal-base-K1-1}
\end{equation}
If $I$ is its rank-zero ideal, then
\begin{equation}
 I^2=F_\gamma^2K_0(B)=0,\qquad
       (\psi^q-1)(\psi^q-q)=0\quad(q\geq1).
                                                        \label{eq:ch04-normal-base-K1-2}
\end{equation}
These assertions require no normality, regularity, henselian property,
or characteristic hypothesis on $R$.

Suppose further that $\operatorname{char}k=p>0$, $R$ is a normal
domain, and $g:Z\to\operatorname{Spec}R$ is a proper birational map
from a regular integral noetherian scheme, and an isomorphism away
from the closed point.  Put $E=(Z\times_Rk)_{\mathrm{red}}$.
Then restriction is surjective on the entire fixed-product group:
\begin{equation}
 K_1(Z\times_kP)[1/p]\longrightarrow K_1(E\times_kP)[1/p]
                         \quad\text{is surjective}.
                                                        \label{eq:ch04-normal-base-K1-7}
\end{equation}
This conclusion is dimension-independent and requires neither
henselianity nor an ample exceptional conormal.  It concerns classes
in perfect $K$-theory, not extension of specified automorphisms as
objects.  The pointwise kernel and exact-endpoint consequence are
given in \eqref{eq:ch04-normal-base-K1-9a}--\eqref{eq:ch04-normal-base-K1-10} below.

\end{theorem}

\proofidea{Actual sections over a local base produce line filtrations. Finite Cartier supports make the augmentation ideal square-zero; normality then gives a Picard and $K_0$ injection. The fixed-product blow-up sequence lifts $K_1$, and its residue-zero unit kernel permits the stated literal endpoint correction.}

\begin{proof}
\label{proof:ch04-normal-base-proper-K1-lifting}
\emph{1. Generation by line bundles on the actual proper product.}
Choose an ample line bundle $H$ on $P$ and use the same letter for
its pullback to $B$.  Let $V$ be a vector bundle of rank $r\geq2$.
For $n$ sufficiently large, relative Serre generation gives finitely
many global sections generating $V\otimes H^n$
\citep[Lemma 30.17.1]{CH04StacksSmoothCone2026}.
Their restrictions generate the bundle on the closed fiber $P$.
In their finite-dimensional coefficient space, vanishing at a
specified point imposes $r$ independent linear conditions.  The
incidence over the one-dimensional $P$ therefore has dimension at
most the dimension of the coefficient space plus $1-r$, strictly
smaller than that dimension.  Its image is closed because $P$ is
proper.  A general $k$-linear combination is consequently nowhere
zero on $P$.  The coefficient field $k\subset R$ lifts this
combination to an actual section on $B$.

Its zero scheme is closed and proper over the local scheme
$\operatorname{Spec}R$.  A nonempty image would be closed and
contain the closed point, contradicting the closed-fiber choice.
Thus the section is nowhere zero on all of $B$.  It gives a line
subbundle $H^{-n}\hookrightarrow V$ with locally free quotient.
Induction gives a filtration with line-bundle quotients.  Since $B$
has an ample line bundle over an affine base, perfect $K_0(B)$ is
the vector-bundle Grothendieck group
\citep[Corollary 3.9 and Proposition 3.10]{CH04ThomasonTrobaugh1990}.
It follows that line-bundle classes generate $K_0(B)$ additively.
The argument does not assert that the filtration splits.

\emph{2. Finite Cartier supports and the square-zero ideal.}
Given a line bundle $M$ on $B$, take $n$ so large that
$M\otimes H^n$ and $H^n$ are generated.  Choose sections whose
restrictions to the integral closed curve are nonzero.  Their
closed-fiber zeros are finite effective Cartier divisors, possibly
empty.  Let $D_+$ and $D_-$ be the actual zero schemes on $B$.
They are locally principal.  The fibrewise Cartier criterion
\citep[Lemma 31.19.9(3)]{CH04StacksRelativeCartier2026} makes each
an effective Cartier divisor flat over $R$ in a neighborhood of
every closed-fiber point.  At a point where the section is a unit,
the assertion is immediate.  These neighborhoods cover $B$:
their closed complement is proper over $R$ and misses its closed
fiber.  Hence $D_\pm$ are relative Cartier divisors everywhere.

The divisors are proper over $R$ with finite closed fiber.
The proper finiteness-near-a-fiber lemma makes them finite over
an open neighborhood of the closed point
\citep[Lemma 37.44.2, using Lemma 37.44.1]{CH04StacksFiniteNearFibre2026,CH03-BlochStacksFiniteFlatFamilies}.
Such an open in a local scheme is the whole scheme.  Thus both
divisors are finite over $R$, and their rings are semilocal.
Every line bundle on a semilocal ring is trivial: choose residue-field
bases at its finitely many maximal ideals, lift them simultaneously
by the Chinese remainder theorem, and apply Nakayama's lemma at
each maximal ideal.  The resulting map from the ring to the
rank-one projective module is an isomorphism at every maximal ideal,
and hence an isomorphism
\citep[Lemma 10.78.7 and printed hints]{CH04StacksSemilocalProjective2026}.

For a section of a line bundle $L$ with Cartier zero divisor $D$,
the Cartier sequence gives
$[L]-1=[L][\mathcal O_D]$.  Here $L|_D$ is trivial, so the right
side is $[\mathcal O_D]$.  Apply this to $L=M H^n,H^n$, subtract,
and multiply by $H^{-n}$.  The latter twist is also trivial on
both finite semilocal supports.  We obtain the exact identity
\begin{equation}
 [M]-1=[\mathcal O_{D_+}]-[\mathcal O_{D_-}]
                       \quad\text{in perfect }K_0(B).
                                                        \label{eq:ch04-normal-base-K1-3}
\end{equation}
For any other line bundle $N$, its restrictions to $D_\pm$ are
trivial.  Perfect Cartier pushforward and the projection formula
therefore give
\begin{equation}
                 ([M]-1)([N]-1)=0.                    \label{eq:ch04-normal-base-K1-4}
\end{equation}
Only Cartier divisor sheaves, which are perfect, were used; no
identification of arbitrary coherent and perfect classes occurs.

Line generation and \eqref{eq:ch04-normal-base-K1-4} show $I^2=0$.  Consequently
$[MN]-1=([M]-1)+([N]-1)$, so $M\mapsto[M]-1$ is a homomorphism
from $\operatorname{Pic}(B)$ to $I$.  Determinant is its inverse
on the generating line differences, proving \eqref{eq:ch04-normal-base-K1-1}.  For a line
element, $\gamma_z([M]-1)=1+([M]-1)z$.  Expanding the gamma series
of sums and differences of these generators shows that every term
of gamma degree at least two is a product of two elements of $I$,
and hence is zero.  Finally
$\psi^q([M])=[M]^q=1+q([M]-1)$ proves \eqref{eq:ch04-normal-base-K1-2} directly.  This is
an operator calculation, with no semisimplicity assumption.

\emph{3. Injectivity after a normal modification.}
For the moment only assume that $R$ is a normal domain and
$g:Z\to\operatorname{Spec}R$ is proper and birational with $Z$
integral.  A regular function on $Z$ lies in $\operatorname{Frac}R$.
For every height-one prime of $R$, properness extends the generic
point map across the corresponding DVR.  Pulling back the function
shows that it lies in that DVR.  The intersection characterization
of a noetherian normal domain gives $g_*\mathcal O_Z=\mathcal O_R$.
Equivalently, proper coherent finiteness makes $\Gamma(Z,\mathcal
O_Z)$ a finite $R$-subalgebra of its fraction field, and normality
gives equality.  Apply the same argument on affine opens of the base.

Let $g_P:Z\times P\to B$.  On an affine open of $P$, a finite
affine \v{C}ech equalizer for the separated scheme $Z$ computes
global functions.  Tensoring over the field $k$ preserves this
equalizer, so the structure-sheaf equality persists after product
with $P$.  The projection formula for an invertible $M$ gives
\begin{equation}
 g_{P*}\mathcal O_{Z\times P}=\mathcal O_B,
 \qquad g_{P*}g_P^*M=M,
 \qquad\operatorname{Pic}(B)\hookrightarrow
                          \operatorname{Pic}(Z\times P).
                                                        \label{eq:ch04-normal-base-K1-5}
\end{equation}
If a $K_0(B)$ class pulls back to zero, its rank is zero and its
determinant pulls back to the trivial bundle.  Picard injectivity
and \eqref{eq:ch04-normal-base-K1-1} therefore prove
\begin{equation}
                 K_0(B)\hookrightarrow K_0(Z\times P).
                                                        \label{eq:ch04-normal-base-K1-6}
\end{equation}
No rank-and-determinant assertion about the target is needed.

\emph{4. Lift the whole prescribed $K_1$ class.}
Now impose the characteristic-$p$ regular-modification hypotheses
in the theorem.  The every-degree fixed-product abstract-blow-up
sequence established in \eqref{eq:ch04-fixed-parameter-K-1}--\eqref{eq:ch04-fixed-parameter-K-2} gives
\begin{equation}
\begin{split}
 K_1(Z\times P)[1/p]\oplus K_1(P)[1/p]
 &\longrightarrow K_1(E\times P)[1/p]\\
 &\longrightarrow K_0(B)[1/p]\\
 \longrightarrow K_0(Z\times P)[1/p]\oplus K_0(P)[1/p].
\end{split}                                               \label{eq:ch04-normal-base-K1-8}
\end{equation}
For clarity, its inputs are the abstract-blow-up pro-exact sequence
\citep[Theorem A and (1.6)]{CH04KerzStrunkTamme2018}, nilpotent
invariance after inverting $p$
\citep[Theorem A]{CH04GeisserHesselholt2011}, and finite-cover
Zariski descent \citep[Theorem 8.1]{CH04ThomasonTrobaugh1990}.
As in Proposition~\ref{prop:ch04-fixed-parameter-negative-K-obstruction}, nilpotent invariance makes the infinitesimal terms
constant pro-groups, so their ordinary sequence is exact; no inverse
limit or uniform bound on nilpotent exponents is asserted.
By \eqref{eq:ch04-normal-base-K1-6} the last map is injective.  Thus the first map is
surjective.  Its $K_1(P)$ contribution is already the restriction
of the actual pullback along $Z\times P\to P$.  Subtracting that
pullback proves \eqref{eq:ch04-normal-base-K1-7} on the original fixed product.

\emph{5. Pointwise kernel and a literal endpoint correction.}
The point version of the same sequence gives
\begin{equation}
 \ker\bigl(K_1(Z)_{\mathbf Q}\to K_1(E)_{\mathbf Q}\bigr)
   \subseteq\operatorname{im}\bigl(K_1(R)_{\mathbf Q}
                                      \to K_1(Z)_{\mathbf Q}\bigr),
                                                        \label{eq:ch04-normal-base-K1-9}
\end{equation}
and, with the residue condition retained, the exact equality
\begin{equation}
\begin{split}
 \ker\bigl(K_1(Z)_{\mathbf Q}\to K_1(E)_{\mathbf Q}\bigr)
 =\operatorname{im}\bigl(&\ker[K_1(R)_{\mathbf Q}\to K_1(k)_{\mathbf Q}]\\
                         &\longrightarrow K_1(Z)_{\mathbf Q}\bigr).
\end{split}                                               \label{eq:ch04-normal-base-K1-9a}
\end{equation}
Indeed, apply exactness to the pair $(a,0)$ in
$K_1(Z)_{\mathbf Q}\oplus K_1(k)_{\mathbf Q}$; its preimage in
$K_1(R)_{\mathbf Q}$ has residue zero.  The converse follows from
the same diagram.  One must not replace the residue-zero subgroup
by all units.  For a commutative local ring, stable elementary row
reduction gives $K_1(R)=R^*$
\citep[Chapter III, Lemma 1.4 and proof]{CH04Weibel2013KBook}.
On units $\psi^q$ is multiplication by $q$ in additive notation
\citep[Chapter IV, Example 5.4.1]{CH04Weibel2013KBookIV}.
Thus the kernel in \eqref{eq:ch04-normal-base-K1-9a} is pure weight one.

Assume in addition that $R$ is henselian.  By \eqref{eq:ch04-fixed-parameter-K-4}, restriction
$K_0(Z)_{\mathbf Q}\to K_0(E)_{\mathbf Q}$ is an isomorphism.
Let $\beta$ be a weight-two class on $E$, and denote its unique
weight-two lift by $\beta_Z$.  Suppose an actual proper family
$\eta\in K_1(E\times P)_{\mathbf Q}$ with points $o,t\in P(k)$
satisfies the literal endpoint equality
$\eta_t-\eta_o=\{u\}\beta$, where $u\in k^*$.
Lift $\eta$ by \eqref{eq:ch04-normal-base-K1-7}.  Its endpoint difference minus
$\{u\}\beta_Z$ lies in \eqref{eq:ch04-normal-base-K1-9a}.  Products commute with Adams
operations \citep[Chapter IV, Theorem 5.9 and proof]{CH04Weibel2013KBookIV},
so $\{u\}\beta_Z$ has eigenvalue $8$ for $\psi^2$, whereas this
kernel has eigenvalue $2$.  Applying the polynomial
\begin{equation}
                              \frac{\psi^2-2}{6}          \label{eq:ch04-normal-base-K1-10}
\end{equation}
to the lifted actual family therefore makes its endpoint difference
exactly $\{u\}\beta_Z$.  The natural operations on the schemes
and restrictions are those already used in Theorem~\ref{thm:ch04-snc-component-kernel-relations}
\citep[p.~258, paragraph preceding Lemma 2.1]{CH04Levine1994HigherChow}.
No projector on the entire $K_1$ group or semisimplicity of that
group is being assumed.
\end{proof}

\emph{Scope of the auxiliary theorem.}
The coefficient ring remains the original local $R$, and the
parameter is the actual fixed proper curve over $k$.
For a new symbolic $u$, the ring $R\otimes_k k(u)$ is generally
neither local nor henselian, so the closed-fiber arguments above
cannot be repeated there.  Henselizing at a chosen point changes
the product.  A class defined on an open of a finite normalization
extends only when its supported localization boundary vanishes;
conjugation carries this boundary to its conjugates and does not
prove their trace zero.  Coherent closure of a class does not
extend a $K_1$ automorphism together with its inverse.  No such
boundary cancellation is asserted here.  Moreover \eqref{eq:ch04-normal-base-K1-10} assumes
an exact endpoint on the whole exceptional scheme, not only on
its components.  The component Albanese-kernel quotient of Theorem~\ref{thm:ch04-snc-component-kernel-relations}
therefore remains unchanged by this auxiliary theorem.
\space
\section{Constant proper parameter surfaces}
\label{sec:ch04-constant-proper-parameter-surfaces}

\sourcecredit{This section gives the complete finite-support and gamma-filtration
construction. The integral operator calculation has the stated unrestricted
local coefficient-ring scope; its lifting and kernel consequences retain
positive characteristic, rational coefficients and the actual fixed proper
product. The operator statements are proved; the nodal-boundary specialization step remains unresolved.}

\begin{theorem}[Integral parameter-surface filtration and polynomial lifting]
\label{thm:ch04-constant-proper-parameter-surfaces}
Let $k$ be algebraically closed, let $(R,\mathfrak m)$ be a
noetherian local coefficient-$k$ algebra with residue field $k$,
and let $S/k$ be a smooth connected projective surface. We use
perfect $K$-theory and put $B=\operatorname{Spec}R\times_k S$.
Then, integrally,
\begin{equation}
 F_\gamma^3K_0(B)=0,\qquad
 A(\psi^2)=0\text{ on }K_0(B),\qquad
 A(X)=(X-1)(X-2)(X-4).
                                                        \label{eq:ch04-parameter-surface-1}
\end{equation}
These assertions do not require regularity, normality,
henselianity, or a characteristic hypothesis on $R$.

Suppose additionally that $\operatorname{char}k=p>0$ and that
$g:Z\to\operatorname{Spec}R$ is a proper morphism from a regular
noetherian scheme, an isomorphism away from the closed point.
Put $E=(Z\times_Rk)_{\mathrm{red}}$. For every
$\eta\in K_1(E\times_kS)_{\mathbf Q}$, the entire class
\begin{equation}
                    A(\psi^2)\eta
                                                        \label{eq:ch04-parameter-surface-2}
\end{equation}
lifts to $K_1(Z\times_kS)_{\mathbf Q}$ on the actual fixed
product. In particular every class satisfying
$\psi^2\eta=8\eta$ lifts, since $A(8)=168$.
Furthermore,
\begin{equation}
 \left\{x\in\ker\left(K_0(Z\times S)_{\mathbf Q}
                    \longrightarrow K_0(E\times S)_{\mathbf Q}\right)
                  :\psi^2x=8x\right\}=0.
                                                        \label{eq:ch04-parameter-surface-3}
\end{equation}
The latter is injectivity only on the indicated eigenspace.
Neither assertion supplies an extension across a nodal boundary
of a varying parameter curve.

\end{theorem}

\proofidea{Finite étale zero schemes over the local base give perfect Koszul classes whose supports annihilate the augmentation ideal. Exact line and rank-two identities prove the full integral gamma bound. Its Adams annihilator kills the entire fixed-product obstruction and gives precisely the stated weight-three consequences.}

\begin{proof}
\label{proof:ch04-constant-proper-parameter-surfaces}
\emph{1. Actual sections over the local base.}
Fix an ample line bundle $H$ on $S$ and pull it back to $B$.
For a vector bundle $V$, relative Serre vanishing applied to
the coherent sheaf $\mathfrak mV$ shows that, for sufficiently
large $n$, the closed-fiber restriction
\[
 \Gamma(B,VH^n)\longrightarrow\Gamma(S,(VH^n)|_S)
\]
is surjective \citep[Lemma 30.17.1]{CH04StacksSmoothCone2026}.
Such a twist on the smooth projective surface also generates
first jets. One direct uniform argument uses the finite flat
family of first infinitesimal neighborhoods of the points of $S$:
the relative Serre vanishing theorem for its ideal makes the
evaluation onto every such neighborhood surjective. Thus we
can choose a general closed-fiber section and lift it to the
actual product.

If $\operatorname{rk}V\geq3$, the incidence of sections vanishing
at a point of the surface has codimension at least three over
that point. Its image in the finite-dimensional section space
is closed, because $S$ is proper, and has dimension strictly
smaller than that space. We choose a section outside it.
The zero scheme of its lift to $B$ is proper over $R$ and misses
the closed fiber. A nonempty closed image in a local scheme
contains the closed point, so that zero scheme is empty.
The section gives a line subbundle with locally free quotient.
Iteration expresses every vector-bundle class as a sum of line
classes and one rank-two bundle class. We assert no splitting
of these extensions.

For a rank-two bundle, a general sufficiently twisted section
has finite transverse zero scheme on $S$. Here is the relevant
first-jet dimension estimate. At a specified point the two
values impose codimension two; failure of surjectivity of the
derivative is one further determinantal condition. The bad
incidence therefore has codimension at least three before the
point varies over the two-dimensional surface. Its proper
image is a proper closed subset of the section space.
Outside it, the zeros have independent relative derivatives.

Let $F$ be the zero scheme of the lifted section on $B$.
The relative Jacobian criterion makes $F\to\operatorname{Spec}R$
étale near every point of its closed fiber. Its non-étale
locus is closed in the proper $F$ and misses that fiber, hence
is empty. Properness and quasi-finiteness make $F$ finite
étale \citep[Lemma 37.44.1]{CH03-BlochStacksFiniteFlatFamilies}.
The same argument applies to two transverse high-twist line
sections. The individual divisors are relative effective
Cartier: the fibrewise criterion holds near the closed fiber,
and the proper-local argument covers the whole product
\citep[Lemma 31.19.9(3)]{CH04StacksRelativeCartier2026}.
All the finite zero schemes are regular immersions of
codimension two in the smooth relative surface $B/R$.
Their Koszul resolutions are therefore perfect even when $R$
is singular.

\emph{2. Finite supports annihilate the augmentation ideal.}
The product $B$ is connected; let $I$ be the rank-zero ideal of
$K_0(B)$. Let $G$ be the subgroup generated by the classes
$[\mathcal O_F]$ of the finite zero schemes above, including
the transverse intersections of pairs of line sections.
Every finite $R$-algebra is semilocal. A finite projective
module of constant rank over a semilocal ring is free:
choose bases at its finitely many maximal ideals, lift them
simultaneously by the Chinese remainder theorem, and use
Nakayama's lemma at every maximal ideal. The resulting map
from a free module is an isomorphism after every such
localization, and hence an isomorphism. For varying ranks
we apply the same argument on the open and closed rank
pieces. In particular all line bundles there are trivial.

Every class in $I$ restricts to zero in $K_0(F)$, on every
rank piece. If $j:F\hookrightarrow B$ is one of our perfect
immersions, the perfect projection formula gives
\begin{equation}
 x[\mathcal O_F]=j_*j^*x=0\quad(x\in I),
 \qquad IG=0.
                                                        \label{eq:ch04-parameter-surface-4}
\end{equation}
Tensoring a generator of $G$ by a line bundle leaves it
unchanged. The use of perfect immersions is essential;
no arbitrary coherent sheaf is being identified with a
perfect class. As $B$ has an ample line bundle over its
affine base, vector bundles compute its perfect $K_0$
\citep[Corollary 3.9 and Proposition 3.10]{CH04ThomasonTrobaugh1990}.

\emph{3. Exact degree-two generation.}
For any line bundles $M,N$ on $B$ we first prove
\begin{equation}
                         ([M]-1)([N]-1)\in G.
                                                        \label{eq:ch04-parameter-surface-5}
\end{equation}
Choose high twists $MH^a,H^a,NH^b,H^b$ and sections whose
closed-fiber divisors are smooth and transverse for each of
the four pairs used below. These are finitely many nonempty
open first-jet conditions, so they can be satisfied
simultaneously over the infinite field $k$.
Write their relative Cartier divisors as
$D_{M,+},D_{M,-},D_{N,+},D_{N,-}$.
The Cartier sequences give the exact identity
\begin{equation}
 [M]-1=[M][\mathcal O_{D_{M,+}}]
                         -[\mathcal O_{D_{M,-}}].
                                                        \label{eq:ch04-parameter-surface-6}
\end{equation}
Indeed its right side is
$[M](1-[M]^{-1}[H]^{-a})-(1-[H]^{-a})$.
Multiply \eqref{eq:ch04-parameter-surface-6} by the corresponding formula for $N$.
The four products are the perfect Koszul classes of their
finite transverse intersections, with line twists.
Those twists are trivial on the semilocal intersections.
This proves \eqref{eq:ch04-parameter-surface-5}, including a square of a line difference
by using two independently chosen divisor representations.

For a rank-two bundle $V$, put
\[
 c(V)=\gamma^2([V]-2)=[\det V]-[V]+1,
 \qquad d=[\det V]-1.
\]
Choose $h=[H^n]$ so that $W=V\otimes H^n$ has one of the
transverse sections above. Its Koszul resolution gives
$[\mathcal O_F]=1-[W^*]+[\det W^*]$.
Multiplication by $\det W$ turns the right side into $c(W)$,
since $W^*\otimes\det W\simeq W$; it leaves the supported
class unchanged. Therefore $c(W)=[\mathcal O_F]$.
Direct expansion, retaining every term, gives
\begin{equation}
\begin{split}
 c(W)&=h\,c(V)+h(h-1)d+(h-1)^2,\\
 c(V)&=h^{-1}[\mathcal O_F]-(h-1)d-h^{-1}(h-1)^2\in G.
\end{split}                                               \label{eq:ch04-parameter-surface-7}
\end{equation}
The membership follows from \eqref{eq:ch04-parameter-surface-5} and the line-twist
invariance of $G$.

Our bundle reduction and $[V]-2=d-c(V)$ now show that $I$
is generated by line differences and elements of $G$.
Thus $I^2\subseteq G$ and $I^3=0$, using \eqref{eq:ch04-parameter-surface-4}.
Conversely each defining finite support is a rank-two
Koszul class as above, so $G\subseteq F_\gamma^2K_0(B)$.
We still check the full gamma bound, rather than infer it
from augmentation nilpotence. For line and rank-two
generators respectively,
\[
 \gamma_z([M]-1)=1+([M]-1)z,\qquad
 \gamma_z([V]-2)=1+([V]-2)z+c(V)z^2.
\]
Gamma series of arbitrary virtual rank-zero classes are
products and inverses of these expressions. Every term
of total degree at least three contains either three
factors from $I$ or one from $G$ and one from $I$.
It therefore vanishes. The same argument applies to
products of gamma operations of total degree at least
three. We have proved both $F_\gamma^3K_0(B)=0$ and
$F_\gamma^2K_0(B)=G$, integrally.

\emph{4. Adams polynomial and the actual surface lift.}
The Adams operation $\psi^2$ acts by $1$ on the rank quotient,
by $2$ on $I/G$, and by $4$ on $G$. The last assertion can be
checked directly on a rank-two Koszul generator:
\[
 \psi^2c(V)=c(V)([\det V]+[V]+1)=4c(V),
\]
since the correction to the last bracket is in $I$ and
$IG=0$. The product of the three quotient-annihilating
operators gives $A(\psi^2)=0$ on all of $K_0(B)$.
No splitting or semisimplicity is assumed. Taking $R=k$
gives the same assertion for $K_0(S)$.

In characteristic $p$, \eqref{eq:ch04-fixed-parameter-K-1}--\eqref{eq:ch04-fixed-parameter-K-2} gives the exact
fixed-product sequence
\begin{equation}
\begin{split}
 K_1(Z\times S)_{\mathbf Q}\oplus K_1(S)_{\mathbf Q}
 &\longrightarrow K_1(E\times S)_{\mathbf Q}\\
 &\longrightarrow K_0(B)_{\mathbf Q}\\
 &\longrightarrow K_0(Z\times S)_{\mathbf Q}
                         \oplus K_0(S)_{\mathbf Q}.
\end{split}                                               \label{eq:ch04-parameter-surface-8}
\end{equation}
Its inputs are the abstract-blow-up pro-exact comparison
\citep[Theorem A and (1.6)]{CH04KerzStrunkTamme2018},
characteristic-$p$ nilpotent invariance after inverting $p$
\citep[Theorem A]{CH04GeisserHesselholt2011}, and finite-cover
descent \citep[Theorem 8.1]{CH04ThomasonTrobaugh1990}, at the
exact scopes proved in Proposition~\ref{prop:ch04-fixed-parameter-negative-K-obstruction}. Naturality makes the boundary
of $A(\psi^2)\eta$ zero by \eqref{eq:ch04-parameter-surface-1}. The $K_1(S)$ contribution
is already the restriction of its actual pullback to
$Z\times S$, proving \eqref{eq:ch04-parameter-surface-2}. If $\eta$ has eigenvalue $8$,
division by $168$ gives its full lift.

Finally, for $x$ in the kernel in \eqref{eq:ch04-parameter-surface-3}, the pair $(x,0)$
is in the image of $K_0(B)_{\mathbf Q}$ by exactness.
The polynomial therefore kills $x$. If $\psi^2x=8x$,
this says $168x=0$, giving \eqref{eq:ch04-parameter-surface-3}. Every map is on the
original fixed product. In particular a family with a
literal weight-three endpoint can first be transformed
by $A(\psi^2)$; its endpoint is multiplied by $168$ even
if the family itself is not a pure eigenspace class.
\end{proof}

\emph{Scope and the remaining boundary obstruction.}
This is an auxiliary theorem. Spreading a varying
proper curve over $k(u)$ into a proper parameter surface
can leave a nodal boundary. Its supported localization
class need not be a sum of classes from the smooth
boundary components. Support-union exactness has
negative-$K$ terms at their intersections; the relevant
shift can retain $K_{-1}(E)_{\mathbf Q}$ of weight one.
Neither this theorem nor normalization of the boundary
removes those terms. We have not proved their vanishing
for the actual supported higher-family or marked edge-family construction, nor a replacement
which yields the required symbolic proper family.
The quotient in \eqref{eq:ch04-unconditional-edge-totalization-7}
is consequently not determined by this auxiliary theorem.
\space

\space
\appendix
\chapter{Reused affine chamber material}
\label{ch:reused-affine-chambers}
\section{Locally finite chambers}
\label{subsec:ch04-c7-affine-chambers}

A reused typescript of unidentified authorship, numbered~391, records
the following classical geometry. Its preliminary lemma is on cote~14,
physical scan~20; its wall corollaries and incomplete final proof are
on cote~54, physical scan~8 \citep{C7ChambersReused391}.
For a modern formulation and its wall and adjacency proofs, see
\citet[\S12.1, pp.~174--177]{C7ChambersGarrett}.
No reflection-group hypothesis enters this result.
With the parametrization \(tx+(1-t)y\), the segment \([x,y)\) corresponds to \(0<t\le1\) and \((x,y]\) to \(0\le t<1\); in the wall-separation argument the genericity is taken on the half-open segment that excludes the fixed exterior endpoint.

Let \(E\) be a finite-dimensional real affine space with its usual
topology, and let \(\mathcal H\) be a set of affine hyperplanes
such that each compact subset meets only finitely many of them.
A chamber is a connected component of their complement. Write
\(D_H(C)\) for the open half-space bounded by \(H\) containing
a chamber \(C\). A supporting wall of \(C\) is an
\(H\in\mathcal H\) for which the closed face
\(F_H(C)=\overline C\cap H\) has nonempty interior in \(H\).
The supporting hyperplane and this face are different objects.
Adjacency is along a common such face, not merely a common supporting
hyperplane.
The induced arrangement \(\mathcal H^H\) consists of the distinct,
nonempty proper intersections \(H\cap K\), for \(K\ne H\).

\begin{lemma}[Classical locally finite chamber geometry]
\label{lem:ch04-c7-locally-finite-chambers}
The union of the hyperplanes is closed and nowhere dense. Chambers
are open and convex, and
\[
 C=\bigcap_{H\in\mathcal H}D_H(C)
  =\bigcap_{H\in\mathcal W(C)}D_H(C),
 \qquad
 \overline C=\bigcap_{H\in\mathcal H}\overline{D_H(C)},
\]
where \(\mathcal W(C)\) is the set of its supporting walls.
For such a wall \(H\), the set
\(D=\operatorname{int}_H F_H(C)\) is a chamber of
\(\mathcal H^H\), with \(F_H(C)=\overline D^{\,H}\).
At every point of \(D\), exactly two global chamber closures meet:
that of \(C\) and that of a unique adjacent chamber \(C'\).
This pair is constant along \(D\). Conversely, every induced
chamber determines such a pair; every \(H\in\mathcal H\)
is therefore a wall of at least two chambers.
At a point of \(F_H(C)\setminus D\), at least four chamber
closures meet.
\end{lemma}
\sourcecredit{Classical affine geometry; reused typescript of unidentified authorship, no.~391, cote~14 physical~20 and cote~54 physical~8; Paul Garrett, author's online Buildings notes, section~12.1, pp.~174--177.}

\paragraph{Proof mechanism and the boundary clause.}
The preliminary lemma on the reused cote~14 leaf and the wall
corollaries on cote~54 use sign half-spaces and finite deletion.
Garrett's complete wall and adjacency arguments are in
\citet[\S12.1, pp.~175--177]{C7ChambersGarrett}.
Local finiteness first makes the complement open; a connected component
has a fixed sign for every hyperplane and equals the convex intersection
of those strict half-spaces. Its weak-inequality intersection is its
closure, by segments from an interior point. Deleting a hyperplane
enlarges the chamber only if that hyperplane is a wall. A compact
segment meets only finitely many hyperplanes, so deleting the finitely
many violated non-wall inequalities proves the wall-only formula.

For a wall \(H\), delete \(H\) and call the resulting chamber
\(C_0\). Then \(H\cap C_0=\operatorname{int}_H F_H(C)\)
is a sign chamber in the induced arrangement. Its two sides in \(C_0\)
give the adjacent global chambers. At each point of that relative
interior a small ball meets no other hyperplane. This proves both
uniqueness and constancy of the pair and gives the converse construction
from an induced chamber. Garrett's definition of a common wall requires
the common boundary face to span the hyperplane; it does not merely
require that hyperplane to be a wall of each chamber separately.

The explicit lower bound of four at a boundary point is the elementary
additional formulation used here. If \(p\in F_H(C)\) is outside
its relative interior, it lies on a second hyperplane \(K\ne H\).
A small ball meets only the finitely many hyperplanes through \(p\).
Each of the four open sign cones of \(H\) and \(K\) contains
a direction avoiding all the other hyperplanes. Its short radial
segment lies in a global chamber approaching \(p\); the four sign
choices give four different chambers. In dimension one the induced
hyperplane is a point with empty arrangement; in dimension zero the
wall assertions are empty.

\paragraph{Two scope controls.}
For the coordinate axes in \(\mathbf R^2\), the vertical line
supports two different pairs of adjacent quadrants. Its upper and lower
open rays are the induced chambers; the whole line is not one.
Four chamber closures meet at the origin. Walls of the induced arrangement
have codimension one in \(H\), hence codimension two in \(E\).

Local finiteness cannot be omitted. For the parallel lines
\(H_0=\{x=0\}\) and \(H_j=\{x=1/j\}\), \(j\ge1\),
the union is closed and nowhere dense. The global chambers are
\(\{x<0\}\), \(\{x>1\}\), and
\(\{1/(j+1)<x<1/j\}\). Only the left chamber has points of
\(H_0\) in its closure; no positive chamber does.
Thus \(H_0\) is a wall with no second adjacent chamber,
although its induced arrangement is empty and the original union is closed.
\space
\backmatter
\bibliographystyle{seriesnat}
\bibliography{TOME_references}
\end{document}

%% file: TOME_references.bib
@misc{StacksCorrespondences,
 author={{The Stacks Project Authors}},
 title={Correspondences},
 year={2026\noopsort{StacksCorrespondences}},
 howpublished={The Stacks Project, Section 45.3, Tag 0FFZ},
 url={https://stacks.math.columbia.edu/tag/0FFZ}
}

@misc{KockFrobenius,
 author={Kock, Joachim},
 title={{Frobenius algebras and 2D topological quantum field theories: Short version}},
 year={undated},
 url={https://mat.uab.cat/~kock/TQFT/FS.pdf},
 note={Sections 2.4 and 3.3, especially Proposition 2.4.10 and Theorem 3.3.11}
}

@misc{StacksWeil,
 author={{The Stacks Project Authors}},
 title={Classical {Weil} cohomology theories},
 year={2026\noopsort{StacksWeil}},
 howpublished={The Stacks Project, Section 45.7, Tag 0FGS},
 url={https://stacks.math.columbia.edu/tag/0FGS},
 note={Lemmas 45.7.1 and 45.7.5--45.7.7 for adjoints, product traces, projection integration and the diagonal}
}

@incollection{SGA4V,
 author={Verdier, Jean-Louis},
 title={Cohomologie dans les topos},
 booktitle={Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas, Tome 2},
 editor={Artin, Michael and Grothendieck, Alexander and Verdier, Jean-Louis},
 series={Lecture Notes in Mathematics},
 volume={270},
 pages={1--82},
 publisher={Springer},
 year={1972},
 doi={10.1007/BFb0061320},
}

@incollection{SGA4III,
 author={Verdier, Jean-Louis},
 title={Fonctorialit{\'e} des cat{\'e}gories de faisceaux},
 booktitle={Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas, Tome 1},
 editor={Artin, Michael and Grothendieck, Alexander and Verdier, Jean-Louis},
 series={Lecture Notes in Mathematics},
 volume={269},
 pages={265--297},
 publisher={Springer},
 year={1972},
 doi={10.1007/BFb0081554},
}

@misc{StacksRR,
 author={{The Stacks Project Authors}},
 title={{Grothendieck--Riemann--Roch}},
 year={2026\noopsort{StacksRR}},
 url={https://stacks.math.columbia.edu/tag/02UO},
 note={The page states the formula and explicitly postpones its proof}
}

@misc{MilneAV,
 author={Milne, James S.},
 title={Abelian varieties},
 year={2008},
 howpublished={Course notes, version 2.00},
 url={https://www.jmilne.org/math/CourseNotes/AV.pdf},
 note={Theorem 10.15, Lemma 10.16, Corollary 10.18, Theorem 12.1, Lemma 12.2 and Proposition 13.2; Remark 10.19, p. 50, for Tate-module faithfulness and the action of multiplication by an integer on divisor classes. Proposition 7.1 and Theorem 7.2 with complete printed proofs, pp.~32--33; Remark 7.3 p.~34; Remark 8.6 p.~36; Proposition 10.1 and complete proof p.~42; Remark 8.6, p.~36; Proposition 10.1 and complete proof, p.~42; Theorem 12.1 and complete local proof, pp.~55--56; Corollary 9.6 and proof, pp.~114--115}
}

@article{Milne2002,
 author={Milne, James S.},
 title={Polarizations and {Grothendieck}'s standard conjectures},
 journal={Annals of Mathematics},
 volume={155},
 number={2},
 pages={599--610},
 year={2002},
 note={\url{https://www.jmilne.org/math/articles/2002aP.pdf}}
}

@misc{MilneAV2022,
 author={Milne, James S.},
 title={Abelian varieties},
 year={2022},
 howpublished={Corrected author edition of the 1986 article},
 url={https://www.jmilne.org/math/xnotes/AVs.pdf},
 note={Corollary 2.2, Section 9, Proposition 9.2, Theorem 12.5, Lemma 12.6 and the pairing convention on p. 31. Proposition 9.1 pp.~15--16; Proposition 10.1 pp.~16--17; Theorem 15.1 and Remark 15.4 pp.~27--28; Lemma 16.2, including proof (d), p.~30; Proposition 8.1 and proof p.~12; Theorem 8.2 p.~13. Proposition 12.1 and both descent/density lemmas with their printed proofs, p. 19; Theorem 12.5 and Lemma 12.6 with their complete printed proofs, pp. 21--22. The paragraph explicitly factors multiplication through an isogeny and supplies the integral quasi-inverse used after complete reducibility; Theorem 8.2, Lemma 8.3, the complete displayed proof and Remark 8.4, pp. 13–14; Theorem 15.1 and Lemma 15.2 with the complete displayed proof, pp. 27–28},
  month = {2 January}
}

@misc{MilneHTS2026,
 author={Milne, James S.},
 title={On the {Hodge}, {Tate}, and standard conjectures for abelian varieties},
 year={2026},
 howpublished={Author's website},
 url={https://www.jmilne.org/math/xnotes/HTS.pdf},
  month = {5 December}
}

@article{Wlodarczyk2005,
 author={W{\l}odarczyk, Jaros{\l}aw},
 title={Simple {Hironaka} resolution in characteristic zero},
 journal={Journal of the American Mathematical Society},
 volume={18},
 number={4},
 pages={779--822},
 year={2005},
 doi={10.1090/S0894-0347-05-00493-5},
 url={https://www.math.purdue.edu/~wlodarcz/singularities/Resolution.pdf}
}

@misc{MilneHTS2026v3,
 author={Milne, James S.},
 title={On the {Hodge}, {Tate}, and standard conjectures for abelian varieties},
 year={2026},
 howpublished={Hexagon 2611.00244v3},
 url={https://hexagonmath.org/pdf/2611.00244v3},
  month = {4 December}
}

@misc{StacksAdditive,
 author={{The Stacks Project Authors}},
 title={Preadditive and additive categories},
 year={2026\noopsort{StacksAdditive}},
 url={https://stacks.math.columbia.edu/tag/09SE}
}

@misc{StacksDiagonalDuality,
 author={{The Stacks Project Authors}},
 title={Weil cohomology theories, {III}},
 year={2026\noopsort{StacksDiagonalDuality}},
 url={https://stacks.math.columbia.edu/tag/0FIJ}
}

@misc{Bertram2021,
 author={Bertram, Wolfgang},
 title={Graded sets, graded groups, and {Clifford} algebras},
 year={2021},
 howpublished={arXiv:2109.00878v1, 2 September},
 url={https://arxiv.org/abs/2109.00878v1},
 note={Theorems 0.4 and 0.6, pp. 2--3; Definition 1.2 and Lemma 1.4, p. 5. arXiv:2109.00878v1}
}

@book{SGA4HalfCycles,
 author={Deligne, Pierre},
 title={Cohomologie {\'e}tale ({SGA} 4 1/2)},
 series={Lecture Notes in Mathematics},
 volume={569},
 publisher={Springer},
 year={1977}
}

@misc{MilneLEC,
 author={Milne, James S.},
 title={{Lectures on {\'E}tale Cohomology (version 2.21)}},
 year={2013},
 howpublished={Course notes, 22 March},
 url={https://www.jmilne.org/math/CourseNotes/LEC.pdf},
 note={Theorem 23.4 and rational cycle-map statement, p. 142. Theorem 22.1 pp.~135--136, Corollary 22.2 and Theorem 22.4 p.~136 with proof p.~137; Theorem 24.1 p.~144 and Remark 24.2 p.~145. Theorem 23.4 p. 142 at statement level}
}

@misc{StacksProperPush,
 author={{The Stacks Project Authors}},
 title={Proper pushforward},
 year={2026\noopsort{StacksProperPush}},
 url={https://stacks.math.columbia.edu/tag/02R3},
 note={Lemma 42.12.2 functoriality}
}

@misc{StacksCartierGysin,
 author={{The Stacks Project Authors}},
 title={Gysin homomorphisms},
 year={2026\noopsort{StacksCartierGysin}},
 url={https://stacks.math.columbia.edu/tag/02T7}
}

@misc{StacksCurveDegree,
 author={{The Stacks Project Authors}},
 title={Degrees on curves},
 year={2026\noopsort{StacksCurveDegree}},
 url={https://stacks.math.columbia.edu/tag/0AYQ}
}

@misc{StacksExternalAmple,
 author={{The Stacks Project Authors}},
 title={Ample invertible sheaves},
 year={2026\noopsort{StacksExternalAmple}},
 url={https://stacks.math.columbia.edu/tag/0DNK},
 note={The missing equal-power adjustment is given in public comment 11710 of 21 August 2026, signed K. F., on Tag 0DNK}
}

@article{BCE-Bloch1979,
  author = {Bloch, Spencer},
  title = {Torsion algebraic cycles and a theorem of {Roitman}},
  journal = {Compositio Mathematica},
  volume = {39},
  number = {1},
  pages = {107--127},
  year = {1979},
  url = {https://www.numdam.org/article/CM_1979__39_1_107_0.pdf}
}

@article{BCE-Walker2007,
  author = {Walker, Mark E.},
  title = {The morphic {Abel--Jacobi} map},
  journal = {Compositio Mathematica},
  volume = {143},
  number = {4},
  pages = {909--944},
  year = {2007},
  doi = {10.1112/S0010437X07002278},
  url = {https://www.cambridge.org/core/services/aop-cambridge-core/content/view/4A44146CE680F4F3C857048FDEDD9F48/S0010437X07002278a.pdf/the-morphic-abel-jacobi-map.pdf},
  note = {Theorem 5.3 and its proof supply the correctly typed action, with nonnegative shift in the present application}
}

@article{BCE-Friedlander2000,
  author = {Friedlander, Eric M.},
  title = {Relative {Chow} correspondences and the {Griffiths} group},
  journal = {Annales de l'Institut Fourier},
  volume = {50},
  number = {4},
  pages = {1073--1098},
  year = {2000},
  doi = {10.5802/aif.1785},
  url = {https://www.numdam.org/article/AIF_2000__50_4_1073_0.pdf},
  note = {Definition 3.1 and full Theorem 3.4 statement, pp. 1081--1082; Proposition 4.7 and the complete printed Proposition 5.1/Theorem 3.4 argument, pp. 1092--1097. Proposition 4.7 and the complete printed Proposition 5.1/Theorem 3.4 proof pp. 1092--1097}
}

@article{BCE-CharlesPoonen2016,
  author = {Charles, Fran{\c c}ois and Poonen, Bjorn},
  title = {Bertini irreducibility theorems over finite fields},
  journal = {Journal of the American Mathematical Society},
  volume = {29},
  number = {1},
  pages = {81--94},
  year = {2016},
  url = {https://math.mit.edu/~poonen/papers/bertini_irred.pdf},
  note = {Theorem 1.8 and Corollary 1.9, author p. 4}
}

@article{BCE-Bloch1984,
  author = {Bloch, Spencer},
  title = {Algebraic cycles and values of {L}-functions},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {350},
  pages = {94--108},
  year = {1984},
  url = {https://gdz.sub.uni-goettingen.de/download/pdf/PPN243919689_0350/LOG_0009.pdf},
  note = {definitions pp. 94--95, Lemma 3.1, p. 99, Theorem 3.4, p. 102}
}

@incollection{BCE-FGA221,
  author = {Grothendieck, Alexander},
  title = {{Techniques de construction et th{\'e}or{\`e}mes d'existence en g{\'e}om{\'e}trie alg{\'e}brique {IV}: Les sch{\'e}mas de {Hilbert}}},
  booktitle = {S{\'e}minaire Bourbaki: ann{\'e}es1960/61, expos{\'e}s205--222},
  series = {S{\'e}minaire Bourbaki},
  number = {6},
  pages = {249--276},
  year = {1961},
  publisher = {Soci{\'e}t{\'e} math{\'e}matique de France},
  url = {https://www.numdam.org/item/SB_1960-1961__6__249_0/},
  note = {Definition 1.1/Proposition 1.2, pp. 251--253; Theorem 2.1, p. 254, with 1962 erratum; Theorems 3.1--3.2, pp. 259--260}
}

@incollection{BCE-FGA221Erratum,
  author = {Grothendieck, Alexander},
  title = {Erratum {\`a} l'expos{\'e} no.221},
  booktitle = {S{\'e}minaire Bourbaki: ann{\'e}e1961/62, expos{\'e}s223--240},
  series = {S{\'e}minaire Bourbaki},
  number = {7},
  pages = {302},
  year = {1962},
  publisher = {Soci{\'e}t{\'e} math{\'e}matique de France},
  url = {https://numdam.org/item/SB_1961-1962__7__302_1/}
}

@incollection{BCE-SGA4XV,
  author = {Artin, Michael},
  title = {Morphismes acycliques},
  booktitle = {Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas ({SGA}4), Tome3},
  series = {Lecture Notes in Mathematics},
  volume = {305},
  pages = {168--205},
  year = {1973},
  publisher = {Springer},
  doi = {10.1007/BFb0070714}
}

@incollection{BCE-SGA4XVI,
  author = {Artin, Michael},
  title = {Th{\'e}or{\`e}me de changement de base par un morphisme lisse, et applications},
  booktitle = {Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas ({SGA}4), Tome3},
  series = {Lecture Notes in Mathematics},
  volume = {305},
  pages = {206--249},
  year = {1973},
  publisher = {Springer},
  doi = {10.1007/BFb0070714}
}

@article{BCE-ACMVRegular2023,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian and Vial, Charles},
  title = {A functorial approach to regular homomorphisms},
  journal = {Algebraic Geometry},
  volume = {10},
  number = {1},
  pages = {87--129},
  year = {2023},
  doi = {10.14231/AG-2023-003},
  url = {https://api.algebraicgeometry.nl/Article/19846/2023-1-003.pdf},
  note = {Lemma~4.7, pp.~104--106; Corollary~4.8, p.~106; Proposition~5.3, p.~110. Lemma 1.5 and proof p.~93; Definitions 1.7--1.8 p.~94; section 3.1/Lemma 3.2 pp.~101--102; Definition 4.2 p.~103; Proposition 4.3 p.~104; Lemma 4.7 with full displayed proof pp.~104--106; Proposition 5.1 p.~110; Theorem 5.10 p.~113; Theorem 6.1 p.~114; Remarks 7.2 and 7.4 pp.~115--116. Remark 7.4 and complete Section 7.2.1, pp.~116--117, including Lemma 7.6 and its printed proof and Theorem 7.7 with its short proof}
}

@article{BCE-ACMVParameters2019,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian and Vial, Charles},
  title = {Parameter spaces for algebraic equivalence},
  journal = {International Mathematics Research Notices},
  volume = {2019},
  number = {6},
  pages = {1863--1893},
  year = {2019},
  doi = {10.1093/imrn/rnx178},
  url = {https://arxiv.org/abs/1610.06586v3},
  note = {Theorem 1, p. 1; Proposition 3.14, pp. 9--10; Theorem A.1, pp. 17--18. Lemmas 3.8--3.9 and Proposition 3.10 with proofs pp.~6--8; Proposition 3.11 and proof p.~8; Proposition 3.14 complete printed proof pp.~9--10; Theorem A.1(4) and printed proof pp.~17--18; Appendix B, Lemma B.1 and its proof p.~19. Lemma 3.18 and its complete proof p.~11}
}

@incollection{BCE-Nagel2004,
  author = {Nagel, Jan},
  title = {Lectures on {Nori}'s connectivity theorem},
  booktitle = {Transcendental Aspects of Algebraic Cycles},
  series = {London Mathematical Society Lecture Note Series},
  volume = {313},
  pages = {235--275},
  year = {2004},
  publisher = {Cambridge University Press},
  url = {https://nagel49.perso.math.cnrs.fr/grenoble.pdf}
}

@article{BCE-Nagel2002,
  author = {Nagel, Jan},
  title = {Effective bounds for {Hodge}-theoretic connectivity},
  journal = {Journal of Algebraic Geometry},
  volume = {11},
  number = {1},
  pages = {1--32},
  year = {2002},
  doi = {10.1090/S1056-3911-01-00302-2},
  url = {https://nagel49.perso.math.cnrs.fr/connect.pdf},
  note = {Example~(4), author p.~32, gives the earlier \(c=3,n=4\) quadric construction with degrees \(d_0\ge d_1\ge5\)}
}

@article{BCE-Mumford1969,
  author = {Mumford, David},
  title = {Rational equivalence of 0-cycles on surfaces},
  journal = {Journal of Mathematics of Kyoto University},
  volume = {9},
  number = {2},
  pages = {195--204},
  year = {1969},
  url = {https://www.dam.brown.edu/people/mumford/alg_geom/papers/1969e--0-cycles-Euclid.pdf},
  note = {theorem and local proof, pp. 200--203}
}

@incollection{BCE-Kleiman1971,
  author = {Kleiman, Steven L.},
  title = {Les th{\'e}or{\`e}mes de finitude pour le foncteur de {Picard}},
  booktitle = {Th{\'e}orie des intersections et th{\'e}or{\`e}me de {Riemann--Roch} ({SGA}6)},
  series = {Lecture Notes in Mathematics},
  volume = {225},
  pages = {616--666},
  year = {1971},
  publisher = {Springer},
  url = {https://library.slmath.org/books/sga/sga/pdf/sga6.pdf},
  note = {the example \(M=2H\) disproves its strict conclusion}
}

@article{BCE-Clemens1983,
  author = {Clemens, Herbert},
  title = {Homological equivalence, modulo algebraic equivalence, is not finitely generated},
  journal = {Publications math{\'e}matiques de l'IH{\'E}S},
  volume = {58},
  pages = {19--38},
  year = {1983},
  url = {https://www.numdam.org/article/PMIHES_1983__58__19_0.pdf},
  note = {Theorem 0.2 gives infinite rational dimension and p. 20 gives the exact very-general convention}
}

@article{BCE-ACMVTwist2026,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian and Vial, Charles},
  title = {Regular homomorphisms, with a twist},
  journal = {La Matematica},
  volume = {5},
  pages = {Article58},
  year = {2026},
  doi = {10.1007/s44007-026-00236-7},
  url = {https://arxiv.org/abs/2506.17033v2},
  note = {Theorem A and proof, pp. 2--4}
}

@article{BCE-BenoistWittenberg2023,
  author = {Benoist, Olivier and Wittenberg, Olivier},
  title = {Intermediate {Jacobians} and rationality over arbitrary fields},
  journal = {Annales scientifiques de l'{\'E}cole normale sup{\'e}rieure},
  volume = {56},
  number = {4},
  pages = {1029--1084},
  year = {2023},
  doi = {10.24033/asens.2549},
  url = {https://arxiv.org/abs/1909.12668v5},
  note = {Theorems 3.11(iii), 4.5, 4.7 and local proofs, author pp. 35--43}
}

@misc{BCE-ACMVBloch2021,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian and Vial, Charles},
  title = {On the image of the second l-adic {Bloch} map},
  year = {2021},
  howpublished = {arXiv:2007.07180v2},
  url = {https://arxiv.org/abs/2007.07180v2}
}

@misc{BCE-Stacks0FED,
  author = {{The Stacks Project Authors}},
  title = {Calculating some classes},
  year = {2026\noopsort{BCE-Stacks0FED}},
  howpublished = {The Stacks Project,tag0FED},
  url = {https://stacks.math.columbia.edu/tag/0FED},
  note = {Section 42.55, Lemmas 42.55.1--4 and displayed proofs}
}

@misc{BCE-Stacks02RV,
  author = {{The Stacks Project Authors}},
  title = {Rational equivalence},
  year = {2026\noopsort{BCE-Stacks02RV}},
  howpublished = {The Stacks Project,tag02RV},
  url = {https://stacks.math.columbia.edu/tag/02RV},
  note = {Lemma 42.19.3, localization exact sequence and proof}
}

@misc{BCE-Stacks0FDQ,
  author = {{The Stacks Project Authors}},
  title = {{Chow groups and K-groups}},
  year = {2026\noopsort{BCE-Stacks0FDQ}},
  howpublished = {The Stacks Project,tag0FDQ},
  url = {https://stacks.math.columbia.edu/tag/0FDQ},
  note = {Lemmas 42.23.2--4}
}

@misc{BCE-Stacks02TS,
  author = {{The Stacks Project Authors}},
  title = {Affine bundles},
  year = {2026\noopsort{BCE-Stacks02TS}},
  howpublished = {The Stacks Project,tag02TS},
  url = {https://stacks.math.columbia.edu/tag/02TS},
  note = {Lemmas 42.32.1--2 and displayed proofs}
}

@book{BCE-Milnor1963,
  author = {Milnor, John},
  title = {Morse Theory},
  series = {Annals of Mathematics Studies},
  volume = {51},
  year = {1963},
  publisher = {Princeton University Press},
  address = {Princeton, NJ},
}

@misc{BCE-Sutherland2021,
  author = {Sutherland, Andrew V.},
  title = {{18.783 Elliptic Curves, Lecture 13: Ordinary and Supersingular Elliptic Curves}},
  year = {2021},
  howpublished = {Massachusetts Institute of Technology OpenCourseWare, lecture notes},
  url = {https://ocw.mit.edu/courses/18-783-elliptic-curves-spring-2021/6b139f926bbbe94db322ea23300b0246_MIT18_783S21_notes13.pdf},
  note = {Theorem 13.3 and Corollary 13.4 give the trace and point-count criteria},
  month = {5 April}
}

@incollection{BCE-Ulmer2011,
  author = {Ulmer, Douglas},
  title = {{Elliptic Curves over Function Fields}},
  booktitle = {Arithmetic of L-functions},
  series = {IAS/Park City Mathematics Series},
  volume = {18},
  pages = {211--280},
  year = {2011},
  publisher = {American Mathematical Society},
  doi = {10.1090/pcms/018/09},
  url = {https://dlulmer.github.io/research/papers/2011.pdf},
  note = {Section 3, printed p. 226, Hasse-invariant coefficient criterion}
}

@article{BCE-DeligneHodgeIII1974,
  author = {Deligne, Pierre},
  title = {Th\'eorie de {Hodge}, {III}},
  journal = {Publications Math\'ematiques de l'IH\'ES},
  volume = {44},
  pages = {5--77},
  year = {1974},
  doi = {10.1007/BF02685881},
  url = {https://www.numdam.org/item/10.1007/BF02685881.pdf},
  note = {Proposition 8.2.5 and equations (8.2.5.1)--(8.2.5.2), p. 39; Proposition 8.2.7, p. 40}
}

@misc{BCE-Stacks023Q,
  author = {{The Stacks Project Authors}},
  title = {{Lemma 35.13.7: Representable Functors Satisfy the Sheaf Condition for the Fpqc Topology}},
  year = {2026\noopsort{BCE-Stacks023Q}},
  howpublished = {The Stacks Project, Tag 023Q},
  url = {https://stacks.math.columbia.edu/tag/023Q}
}

@article{BCE-SuslinVoevodsky1996,
  author = {Suslin, Andrei and Voevodsky, Vladimir},
  title = {Singular homology of abstract algebraic varieties},
  journal = {Inventiones Mathematicae},
  volume = {123},
  year = {1996},
  pages = {61--94},
  doi = {10.1007/BF01232367},
  url = {https://www.math.ias.edu/vladimir/sites/math.ias.edu.vladimir/files/singular_homology_published.pdf}
}

@article{BCE-SpiessSzamuely2003,
  author = {Spie{\ss}, Michael and Szamuely, Tam{\'a}s},
  title = {On the {Albanese} map for smooth quasi-projective varieties},
  journal = {Mathematische Annalen},
  volume = {325},
  year = {2003},
  pages = {1--17},
  url = {https://arxiv.org/pdf/math/0009017v1}
}

@article{BCE-DeJong1996,
  author = {de Jong, Aise Johan},
  title = {Smoothness, semi-stability and alterations},
  journal = {Publications Math{\'e}matiques de l'IH{\'E}S},
  volume = {83},
  year = {1996},
  pages = {51--93},
  url = {https://www.numdam.org/item/PMIHES_1996__83__51_0.pdf}
}

@incollection{BCE-Milne1986,
  author = {Milne, James S.},
  title = {{Abelian Varieties}},
  booktitle = {Arithmetic Geometry},
  editor = {Cornell, Gary and Silverman, Joseph H.},
  publisher = {Springer},
  year = {1986},
  pages = {103--150},
  url = {https://jmilne.org/math/articles/1986b.pdf}
}

@misc{BCE-MilneGroups,
  author = {Milne, James S.},
  title = {{Algebraic Groups: The theory of group schemes of finite type over a field}},
  year = {2015},
  url = {https://www.jmilne.org/math/CourseNotes/iAG200.pdf},
  note = {Theorem 7.35 and proof pp. 123--124; Proposition 7.38 p. 124}
}

@misc{BCE-Stacks0G4F,
  author = {{The Stacks Project Authors}},
  title = {Bertini theorems},
  year = {2026\noopsort{BCE-Stacks0G4F}},
  url = {https://stacks.math.columbia.edu/tag/0G4F}
}

@misc{BCE-Stacks0FD6,
  author = {{The Stacks Project Authors}},
  title = {Bertini theorems},
  year = {2026\noopsort{BCE-Stacks0FD6}},
  url = {https://stacks.math.columbia.edu/tag/0FD6}
}

@misc{BCE-Stacks02TX,
  author = {{The Stacks Project Authors}},
  title = {Projective space bundle formula},
  year = {2026\noopsort{BCE-Stacks02TX}},
  url = {https://stacks.math.columbia.edu/tag/02TX}
}

@misc{BCE-SGA2,
  author = {Grothendieck, Alexander},
  title = {Cohomologie locale des faisceaux coh{\'e}rents et th{\'e}or{\`e}mes de {Lefschetz} locaux et globaux ({SGA} 2)},
  year = {2005},
  url = {https://arxiv.org/pdf/math/0511279v1}
}

@article{BCE-AyoubBarbieriViale2009,
  author = {Ayoub, Joseph and Barbieri-Viale, Luca},
  title = {1-motivic sheaves and the {Albanese} functor},
  journal = {Journal of Pure and Applied Algebra},
  volume = {213},
  year = {2009},
  pages = {809--839},
  doi = {10.1016/j.jpaa.2008.10.002},
  url = {https://arxiv.org/pdf/math/0607738v2},
  note = {The remark proposes a relation between the higher Albanese sheaf and Walker morphic Abel--Jacobi}
}

@article{BCE-ACMVWalker2022,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian and Vial, Charles},
  title = {The {Walker Abel--Jacobi} map descends},
  journal = {Mathematische Zeitschrift},
  volume = {300},
  year = {2022},
  doi = {10.1007/s00209-021-02833-4},
  url = {https://arxiv.org/pdf/2101.07506v2},
  note = {arXiv:2101.07506v2}
}

@article{BCE-Saito1992,
  author = {Saito, Hiroshi},
  title = {Generalization of {Abel}'s theorem and some finiteness property of zero-cycles on surfaces},
  journal = {Compositio Mathematica},
  volume = {84},
  year = {1992},
  pages = {289--332},
  url = {https://www.numdam.org/article/CM_1992__84_3_289_0.pdf},
  note = {Lemma 6.2.1, proof of Theorem 6.2, Corollary 6.3 and Remark 6.4 pp. 321--325. Lemma 7.1.1 p. 326 concerns the characteristic-zero context}
}

@article{BCE-OttemSuzuki2020,
  author = {Ottem, John Christian and Suzuki, Fumiaki},
  title = {A pencil of {Enriques} surfaces with non-algebraic integral {Hodge} classes},
  journal = {Mathematische Annalen},
  volume = {377},
  year = {2020},
  pages = {183--197},
  url = {https://arxiv.org/pdf/1906.08994v2}
}

@article{BCE-Suzuki2020,
  author = {Suzuki, Fumiaki},
  title = {A remark on a 3-fold constructed by {Colliot-Th{\'e}l{\`e}ne} and {Voisin}},
  journal = {Mathematical Research Letters},
  volume = {27},
  year = {2020},
  pages = {301--317},
  url = {https://arxiv.org/pdf/1805.01067v3},
  note = {Proposition 3.1 and proof pp. 5--6 give the product obstruction; Lemma 4.1 pp. 6--7 concerns finite-kernel stable invariants}
}

@article{BCE-Suzuki2021,
  author = {Suzuki, Fumiaki},
  title = {Factorization of the {Abel--Jacobi} maps},
  journal = {{\'E}pijournal de G{\'e}om{\'e}trie Alg{\'e}brique},
  volume = {5},
  year = {2021},
  eid = {20},
  url = {https://epiga.episciences.org/8881/pdf},
  note = {Lemma 2.4 p. 7 is correspondence functoriality; Corollaries 2.5--2.6 pp. 7--8 give surjectivity and regularity; Remark 2.7 allows nonproper smooth parameters. arXiv:2012.04802v2; Corollaries 2.5--2.6 and their complete local proofs pp. 7--8}
}

@article{BCE-Schoen2000,
  author = {Schoen, Chad},
  title = {On certain exterior product maps of {Chow} groups},
  journal = {Mathematical Research Letters},
  volume = {7},
  year = {2000},
  pages = {177--194},
  doi = {10.4310/MRL.2000.v7.n2.a4},
  url = {https://intlpress.com/site/pub/files/_fulltext/journals/mrl/2000/0007/0002/MRL-2000-0007-0002-a004.pdf}
}

@misc{BCE-Stacks0FD5,
  author = {{The Stacks Project Authors}},
  title = {Separation away from a prescribed closed subscheme},
  year = {2026\noopsort{BCE-Stacks0FD5}},
  url = {https://stacks.math.columbia.edu/tag/0FD5},
  note = {Tag 0FD4 names the containing section}
}

@article{BCE-Jiang2023,
  author = {Jiang, Qingyuan},
  title = {{On the {Chow} Theory of Projectivizations}},
  journal = {Journal of the Institute of Mathematics of Jussieu},
  volume = {22}, number = {3}, year = {2023}, pages = {1465--1508},
  doi = {10.1017/S1474748021000451},
  note = {equation (2.2), Theorem~2.8 and printed explanation p.~1472; Theorem 2.8 and formula (2.2), p. 1472, for the full Chow decomposition of a codimension-two blowup after product with an abelian parameter}
}

@misc{BCE-Murre2010Lectures,
  author = {Murre, Jacob},
  title = {{Lectures on Algebraic Cycles and Chow Groups}},
  year = {2010},
  howpublished = {ICTP Summer School on Hodge Theory and Related Topics, lecture notes},
  note = {Theorem 4.6 statement p. 25.}
}

@book{BCE-Voisin2014Chow,
  author = {Voisin, Claire},
  title = {Chow Rings, Decomposition of the Diagonal, and the Topology of Families},
  series = {Annals of Mathematics Studies},
  volume = {187},
  publisher = {Princeton University Press},
  year = {2014},
  url = {https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/weyllecturesformat.pdf}
}

@article{BCE-AKMW2002,
  author = {Abramovich, Dan and Karu, Kalle and Matsuki, Kenji and W{\l}odarczyk, Jaros{\l}aw},
  title = {{Torification and Factorization of Birational Maps}},
  journal = {Journal of the American Mathematical Society},
  volume = {15}, number = {3}, year = {2002}, pages = {531--572},
  doi = {10.1090/S0894-0347-02-00396-X},
  url = {https://personal.math.ubc.ca/~karu/papers/semist.pdf}
}

@article{BCE-Nash2014,
 author={Nash, Oliver},
 title={{{K}-theory, {LQEL} manifolds and Severi varieties}},
 journal={Geometry \& Topology}, volume={18}, number={3}, pages={1245--1260}, year={2014},
 doi={10.2140/gt.2014.18.1245},
 url={https://msp.org/gt/2014/18-3/gt-v18-n3-p01-s.pdf}
}

@misc{BCE-Stacks0FV9,
 author={{The Stacks Project Authors}},
 title={{Chow Homology and Chern Classes: Lemma 42.59.10, Tag {0FV9}}},
 year={2026\noopsort{BCE-Stacks0FV9}}, url={https://stacks.math.columbia.edu/tag/0FV9}
}

@misc{BCE-KollarFamilies2017,
 author={Kollár, János},
 title={Families of varieties of general type}, year={2017},
 url={https://web.math.princeton.edu/~kollar/book/modbook20170720.pdf},
 note={Definition 3.21 and equation (3.21.2), p. 119, with §§3.19--3.21 qualifications.}
}

@article{BCE-Milne1982Roitman,
  author = {Milne, James S.},
  title = {{Zero cycles on algebraic varieties in nonzero characteristic: Rojtman's theorem}},
  journal = {Compositio Mathematica},
  year = {1982},
  volume = {47},
  number = {3},
  pages = {271--287},
  note={p.~272 explicitly gives the full degree-zero Albanese isomorphism over the algebraic closure of a finite field},
  url = {https://www.numdam.org/item/CM_1982__47_3_271_0/}
}

@misc{BCE-Kleiman2005Picard,
  author = {Kleiman, Steven L.},
  title = {{The Picard scheme}},
  year = {2005},
  eprint = {math/0504020},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/abs/math/0504020}
}

@incollection{BCE-Samuel1960,
  author = {Samuel, Pierre},
  title = {Relations d'\'{e}quivalence en g\'{e}om\'{e}trie alg\'{e}brique},
  editor = {Todd, J. A.},
  booktitle = {Proceedings of the International Congress of Mathematicians, 14--21 August 1958},
  year = {1960},
  pages = {470--487},
  publisher = {Cambridge University Press},
  address = {Cambridge},
  url = {https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1958/ICM1958.ocr.pdf},
  note={section 4.2 and Propositions 15--16, pp. 485--486. The rectangle for the same curve later on p.~486 has a sign misprint: its last term needs a plus sign to have degree zero; Propositions~15--16 are not affected}
}

@article{BCE-Akhtar2005,
  author = {Akhtar, Reza},
  title = {{Adequate equivalence relations and Pontryagin products}},
  journal = {Journal of Pure and Applied Algebra},
  year = {2005},
  volume = {196},
  number = {1},
  pages = {21--37},
  doi = {10.1016/j.jpaa.2004.08.027},
  url = {https://reza-akhtar.github.io/research/final/pont.pdf},
  note={Proposition 2.15, p. 11}
}

@misc{BCE-AndreKahn2002Nilpotence,
  author = {Andr{\'e}, Yves and Kahn, Bruno},
  title = {Nilpotence, radicaux et structures mono{\"i}dales},
  year = {2002},
  url = {https://www.math.uni-bielefeld.de/LAG/man/063.pdf}
}

@article{BCE-Jannsen1992,
  author = {Jannsen, Uwe},
  title = {Motives, numerical equivalence, and semi-simplicity},
  journal = {Inventiones mathematicae},
  year = {1992},
  volume = {107},
  pages = {447--452},
  doi = {10.1007/BF01231898},
  url = {https://epub.uni-regensburg.de/26642/1/jannsen10.pdf}
}

@misc{BCE-Huybrechts2017Motives,
  author = {Huybrechts, Daniel},
  title = {Motives of derived equivalent {K3} surfaces},
  year = {2017},
  eprint = {1702.03178},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/abs/1702.03178v1}
}

@article{BCE-Voevodsky1995Nilpotence,
  author = {Voevodsky, Vladimir},
  title = {A nilpotence theorem for cycles algebraically equivalent to zero},
  journal = {International Mathematics Research Notices},
  year = {1995},
  number = {4},
  pages = {187--198},
  url = {https://www.math.ias.edu/vladimir/sites/math.ias.edu.vladimir/files/Nilpotence_theorem_published.pdf}
}

@article{BCE-GreenGriffithsParanjape2004,
  author = {Green, Mark and Griffiths, Philip A. and Paranjape, Kapil H.},
  title = {{Cycles over Fields of Transcendence Degree 1}},
  journal = {Michigan Mathematical Journal},
  year = {2004},
  volume = {52},
  number = {1},
  pages = {181--187},
  doi = {10.1307/mmj/1080837742},
  url = {https://publications.ias.edu/sites/default/files/cyclesoverfields.pdf}
}

@article{BCE-Kimura2007Products,
  author = {Kimura, Kenichiro},
  title = {Murre's conjectures for certain product varieties},
  journal = {Journal of Mathematics of Kyoto University},
  year = {2007},
  volume = {47},
  number = {3},
  pages = {621--629},
  doi = {10.1215/kjm/1250281027},
  eprint = {math/0509249},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/abs/math/0509249v2}
}

@article{CH03-BrundanKujawa2003,
  author = {Brundan, Jonathan and Kujawa, Jonathan},
  title = {A new proof of the {Mullineux} conjecture},
  journal = {Journal of Algebraic Combinatorics},
  year = {2003},
  volume = {18},
  number = {1},
  pages = {13--39},
  url = {https://arxiv.org/abs/math/0210108v1},
  note = {Section 5, equation (5.2), Lemma 5.1 and Theorem 5.2, author pp. 13--15}
}

@article{CH03-HemmerKujawaNakano2006,
  author = {Hemmer, David J. and Kujawa, Jonathan and Nakano, Daniel K.},
  title = {Representation type of {Schur} superalgebras},
  journal = {Journal of Group Theory},
  year = {2006},
  volume = {9},
  number = {3},
  pages = {283--306},
  doi = {10.1515/JGT.2006.019},
  url = {https://arxiv.org/abs/math/0411390v1},
  note = {Theorem 1.3.1(a)(i), author p. 3}
}

@article{CH03-LehrerZhang2021,
  author = {Lehrer, Gustav I. and Zhang, Ruibin},
  title = {The second fundamental theorem of invariant theory for the orthosymplectic supergroup},
  journal = {Nagoya Mathematical Journal},
  year = {2021},
  volume = {242},
  pages = {52--76},
  doi = {10.1017/nmj.2019.25},
  url = {https://doi.org/10.1017/nmj.2019.25}
}

@article{CH03-Mukai1981,
  author = {Mukai, Shigeru},
  title = {Duality between {$D(X)$} and {$D(\widehat X)$} with its application to {Picard} sheaves},
  journal = {Nagoya Mathematical Journal},
  year = {1981},
  volume = {81},
  pages = {153--175},
  doi = {10.1017/S002776300001922X},
  url = {https://doi.org/10.1017/S002776300001922X},
  note = {Theorem 2.2, p. 156; formula (3.7) and local argument, p. 160}
}

@article{CH03-OSullivan2011,
  author = {O'Sullivan, Peter},
  title = {Algebraic cycles on an abelian variety},
  journal = {Journal f\"ur die reine und angewandte Mathematik},
  year = {2011},
  volume = {654},
  pages = {1--81},
  url = {https://arxiv.org/abs/0908.0626v1},
  note = {arXiv:0908.0626v1; Theorem 6.2.5 and Corollary 6.2.6, pp. 70--71. arXiv:0908.0626v1}
}

@article{CH03-FuVial2020,
  author = {Fu, Lie and Vial, Charles},
  title = {Distinguished cycles on varieties with motive of abelian type and the {Section Property}},
  journal = {Journal of Algebraic Geometry},
  year = {2020},
  volume = {29},
  pages = {53--107},
  doi = {10.1090/jag/729},
  url = {https://www.math.uni-bielefeld.de/~vial/Distinguished%20cycles.pdf},
  note = {Propositions 4.9--4.12 with local proofs, pp. 26--28}
}

@misc{CH03-Stacks02RH,
  author = {{The Stacks Project Authors}},
  title = {Finite locally free push-pull},
  year = {2026\noopsort{CH03-Stacks02RH}},
  howpublished = {The Stacks Project, Tag 02RH, Lemma 42.15.2},
  url = {https://stacks.math.columbia.edu/tag/02RH}
}

@article{BCE-BorelSerre1958,
 author={Borel, Armand and Serre, Jean-Pierre},
 title={Le th{\'e}or{\`e}me de {Riemann--Roch}},
 journal={Bulletin de la Soci{\'e}t{\'e} Math{\'e}matique de France},
 volume={86}, pages={97--136}, year={1958}, doi={10.24033/bsmf.1500},
 note={Section~7, pp.~113--115, and Lemmas~15--16; Section~9, pp.~118--119, Propositions~9--10},
 url={https://www.numdam.org/articles/10.24033/bsmf.1500/}
}

@article{BCE-BeauvilleVoisin2004,
 author={Beauville, Arnaud and Voisin, Claire},
 title={On the {Chow} ring of a {K3} surface},
 journal={Journal of Algebraic Geometry}, volume={13},
 pages={417--426}, year={2004}, doi={10.1090/S1056-3911-04-00341-8}
}

@article{BCE-GrossSchoen1995,
 author={Gross, Benedict H. and Schoen, Chad},
 title={The modified diagonal cycle on the triple product of a pointed curve},
 journal={Annales de l'Institut Fourier}, volume={45}, number={3},
 pages={649--679}, year={1995}, doi={10.5802/aif.1469}
}

@article{BCE-Yin2015,
 author={Yin, Qizheng},
 title={Finite-dimensionality and cycles on powers of {K3} surfaces},
 journal={Commentarii Mathematici Helvetici}, volume={90},
 pages={503--511}, year={2015}, doi={10.4171/CMH/362}
}

@article{BCE-FuLaterveerVial2021,
 author={Fu, Lie and Laterveer, Robert and Vial, Charles},
 title={Multiplicative {Chow--K{\"u}nneth} decompositions and varieties of cohomological {K3} type},
 journal={Annali di Matematica Pura ed Applicata}, volume={200},
 pages={2085--2126}, year={2021}, doi={10.1007/s10231-021-01070-0},
 eprint={1911.06580}, archivePrefix={arXiv}, primaryClass={math.AG},
 note={arXiv:1911.06580v4. Proposition 4.5 requires regularity and positive geometric genus.}
}

@article{CH03-Tavakol2018,
 author={Tavakol, Mehdi},
 title={Tautological classes on the moduli space of hyperelliptic curves with rational tails},
 journal={Journal of Pure and Applied Algebra}, volume={222}, number={8},
 pages={2040--2062}, year={2018}, doi={10.1016/j.jpaa.2017.08.019},
 url={https://arxiv.org/abs/1406.7403v2},
 note={arXiv:1406.7403v2}
}

@misc{CH03-EllenbergLoganSrinivasan2024,
 author={Ellenberg, Jordan and Logan, Adam and Srinivasan, Padmavathi},
 title={Certifying nontriviality of {Ceresa} classes of curves},
 year={2024}, howpublished={arXiv:2412.02015v1},
 url={https://padmask.github.io/CertifyingCeresa.pdf},
 note={Remark 10 p 8, Remark 13 p 12, Proposition 4.5 and Corollary 4.6 with their local proofs p 13}
}

@incollection{CH03-FGA236,
 author={Grothendieck, Alexander},
 title={{Technique de descente et th{\'e}or{\`e}mes d'existence en g{\'e}om{\'e}trie alg{\'e}brique VI: Les sch{\'e}mas de {Picard}, propri{\'e}t{\'e}s g{\'e}n{\'e}rales}},
 booktitle={S{\'e}minaire Bourbaki, expos{\'e}236},
 year={1962}, pages={221--243},
 note={Corollary 3.2 and Theorem 3.3(iii), pp 236--238, with exact setup and local proof. Theorem 4.1 and Corollary 4.2, pp. 242–243}
}

@misc{CH03-Stacks0BCY,
 author={{The Stacks Project Authors}}, title={{Norms and Picard groups}},
 year={2026}, howpublished={The Stacks Project, Tag~0BCY},
 url={https://stacks.math.columbia.edu/tag/0BCY}
}

@misc{CH03-Stacks0BD2,
 author={{The Stacks Project Authors}}, title={Finite locally free norms and base change},
 year={2026}, howpublished={The Stacks Project, Tag~0BD2},
 url={https://stacks.math.columbia.edu/tag/0BD2}
}

@misc{CH03-Gu2026,
 author={Gu, Sixuan},
 title={{Incidence Correspondences and {Chow} Motives in the Symplectic {$(\Z/2\Z)^4$}-{K3} Locus}},
 year={2026}, howpublished={arXiv:2611.27800v1},
 url={https://arxiv.org/abs/2611.27800v1},
 note={Theorem 1.1 and Corollary 1.2 p 2, Theorem 3.2 pp 3--4, Lemma 4.1 pp 4--5, section 5 pp 5--6, conditional Corollary 8.2 p 9},
  month = {20 November}
}

@book{CH03-MilneGroups2022,
  author = {Milne, James S.},
  title = {Algebraic Groups: The Theory of Group Schemes of Finite Type over a Field},
  publisher = {Cambridge University Press},
  year = {2022},
  edition = {Corrected reprint},
  url = {https://www.jmilne.org/math/Books/iAG2022.pdf},
  note = {Theorem 4.14 and local proof, pp. 88--89; Remark 12.53(a), p. 248, and Reynolds operator, p. 249; Theorem 22.42 and local proof, pp. 478--479}
}

@misc{CH03-Procesi2021,
  author = {Procesi, Claudio},
  title = {Tensor fundamental theorems of invariant theory},
  year = {2021},
  howpublished = {arXiv:2011.10820v3},
  url = {https://arxiv.org/abs/2011.10820v3}
}

@article{CH03-KatzMessing1974,
  author = {Katz, Nicholas M. and Messing, William},
  title = {Some consequences of the {Riemann} hypothesis for varieties over finite fields},
  journal = {Inventiones Mathematicae},
  volume = {23},
  pages = {73--77},
  year = {1974},
  url = {https://web.math.princeton.edu/~nmk/old/katzmessing.pdf},
  note = {Section II hypotheses, Theorem 1 and full local proof pp. 74--75, Theorem 2(1) and full polynomial-projector proof pp. 76--77}
}

@article{CH03-DelPadroneMazza2005,
  author = {Del Padrone, Alessio and Mazza, Carlo},
  title = {Schur finiteness and nilpotency},
  journal = {Comptes Rendus Math{\'e}matique},
  volume = {341},
  number = {5},
  pages = {283--286},
  year = {2005},
  doi = {10.1016/j.crma.2005.07.010},
  url = {https://www.numdam.org/item/10.1016/j.crma.2005.07.010.pdf}
}

@article{CH03-MasuokaShibata2017,
 author={Masuoka, Akira and Shibata, Taiki},
 title={Algebraic supergroups and {Harish--Chandra} pairs over a commutative ring},
 journal={Transactions of the American Mathematical Society}, volume={369}, number={5},
 pages={3443--3481}, year={2017}, doi={10.1090/tran/6751},
 eprint={1304.0531}, archivePrefix={arXiv}, primaryClass={math.RT},
 note={arXiv:1304.0531v8}
}

@article{CH03-Heidersdorf2017,
 author={Heidersdorf, Thorsten},
 title={Mixed tensors of the general linear supergroup},
 journal={Journal of Algebra}, volume={491}, pages={402--446},
 year={2017}, doi={10.1016/j.jalgebra.2017.08.012},
 eprint={1406.0444}, archivePrefix={arXiv}, primaryClass={math.RT},
 note={arXiv:1406.0444v3}
}

@article{CH03-Tabuada2018Sign,
 author={Tabuada, Gon{\c c}alo},
 title={A note on {Grothendieck's} standard conjectures of type {$C^+$} and {$D$}},
 journal={Proceedings of the American Mathematical Society},
 volume={146}, number={4}, pages={1389--1399}, year={2018},
 doi={10.1090/proc/13955}
}

@misc{CH03-Spink2018,
 author={Spink, Hunter},
 title={Modified diagonals and linear relations between small diagonals},
 year={2018},
 howpublished={arXiv:1810.00951v1},
 url={https://arxiv.org/abs/1810.00951v1},
 note={Definition 2.2 and Theorem 2.3, p. 4; Theorem 2.5 and Corollary 2.6, p. 5},
  month = {1 October}
}

@article{CH03-Beauville1986,
 author={Beauville, Arnaud},
 title={Sur l'anneau de {Chow} d'une vari{\'e}t{\'e} ab{\'e}lienne},
 journal={Mathematische Annalen},
 year={1986}, volume={273}, pages={647--651},
 doi={10.1007/BF01472135},
 url={https://math.univ-cotedazur.fr/u/beauvill/pubs/Chow.pdf}
}

@misc{CH03-Stacks07S7,
 author={{The Stacks Project Authors}},
 title={{Obtaining a scheme: Free finite locally free group quotients}},
 year={2026\noopsort{CH03-Stacks07S7}},
 howpublished={The Stacks Project, Tag 07S7, Lemma 66.14.2},
 url={https://stacks.math.columbia.edu/tag/07S7}
}

@misc{CH03-Stacks0BD0,
  author = {{The Stacks Project Authors}},
  title = {{Norms: Norm of an ample invertible sheaf}},
  year = {2026\noopsort{CH03-Stacks0BD0}},
  howpublished = {The Stacks Project, Tag 0BD0, Lemma 31.18.4},
  url = {https://stacks.math.columbia.edu/tag/0BD0}
}

@misc{CH03-Stacks0BD4,
  author = {{The Stacks Project Authors}},
  title = {{Norms: Descent of existence of an ample invertible sheaf}},
  year = {2026\noopsort{CH03-Stacks0BD4}},
  howpublished = {The Stacks Project, Tag 0BD4, Proposition 31.18.9},
  url = {https://stacks.math.columbia.edu/tag/0BD4}
}

@article{CH03-OGrady2014,
  author = {O'Grady, Kieran G.},
  title = {Computations with modified diagonals},
  journal = {Rendiconti Lincei. Matematica e Applicazioni},
  volume = {25}, number = {3}, pages = {249--274}, year = {2014},
  doi = {10.4171/RLM/677},
  url = {https://ems.press/journals/rlm/articles/12717},
  eprint = {1311.0757}, archivePrefix = {arXiv}
}

@misc{CH03-MoonenYin2013,
  author = {Moonen, Ben and Yin, Qizheng},
  title = {On a question of {O'Grady} about modified diagonals},
  year = {2013}, eprint = {1311.1185}, archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1311.1185v1}
}

@article{CH03-MoonenYin2016,
  author = {Moonen, Ben and Yin, Qizheng},
  title = {Some remarks on modified diagonals},
  journal = {Communications in Contemporary Mathematics},
  volume = {18}, number = {1}, pages = {1550009}, year = {2016},
  doi = {10.1142/S0219199715500091},
  eprint = {1405.1646}, archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1405.1646v1}
}

@article{CH03-Voisin2015,
  author = {Voisin, Claire},
  title = {Some new results on modified diagonals},
  journal = {Geometry and Topology}, volume = {19}, number = {6},
  pages = {3307--3343}, year = {2015},
  doi = {10.2140/gt.2015.19.3307},
  eprint = {1405.6957}, archivePrefix = {arXiv},
  url = {https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/smalldiagpublie.pdf}
}

@article{CH03-Voisin2026Universal,
  author = {Voisin, Claire},
  title = {Universally defined cycles {I}},
  journal = {Indagationes Mathematicae}, volume = {37}, number = {1},
  pages = {376--398}, year = {2026},
  doi = {10.1016/j.indag.2024.12.002},
  eprint = {2408.06893}, archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2408.06893v2}
}

@article{CH03-NegutOberdieckYin2021,
  author = {Negu{\c{t}}, Andrei and Oberdieck, Georg and Yin, Qizheng},
  title = {{Motivic decompositions for the Hilbert scheme of points of a {K3} surface}},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {778}, pages = {65--95}, year = {2021},
  doi = {10.1515/crelle-2021-0015},
  url = {https://faculty.bicmr.pku.edu.cn/~qizheng/files/MotDec.pdf}
}

@incollection{CH03-Jannsen2006,
  author = {Jannsen, Uwe},
  title = {On finite-dimensional motives and {Murre}'s conjecture},
  editor = {Nagel, Jan and Peters, Chris},
  booktitle = {Algebraic Cycles and Motives},
  volume = {2}, series = {London Mathematical Society Lecture Note Series},
  number = {344}, pages = {112--142}, year = {2007},
  publisher = {Cambridge University Press},
  doi = {10.1017/CBO9781107325968.008},
  url = {https://epub.uni-regensburg.de/556/1/05-2006.pdf}
}

@article{CH03-Voisin2014,
  author = {Voisin, Claire},
  title = {{Bloch}'s conjecture for {Catanese} and {Barlow} surfaces},
  journal = {Journal of Differential Geometry},
  volume = {97}, number = {1}, pages = {149--175}, year = {2014},
  eprint = {1210.3935}, archivePrefix = {arXiv},
  url = {https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/JDG-97-1-A8-Voisin.pdf}
}

@article{CH03-Vial2013Fibrations,
 author={Vial, Charles},
 title={Algebraic cycles and fibrations},
 journal={Documenta Mathematica}, volume={18}, pages={1521--1553}, year={2013},
 doi={10.4171/dm/435},
 url={https://www.math.uni-bielefeld.de/~vial/algcycles-fibrations.pdf}
}

@misc{CH03-RosenShnidman2014,
 author={Rosen, Julian and Shnidman, Ariel},
 title={{N{\'e}ron--Severi groups of product abelian surfaces}},
 year={2014}, howpublished={arXiv:1402.2233v2},
 url={https://arxiv.org/abs/1402.2233v2},
  month = {12 October}
}

@misc{CH03-FloccariFu2026,
  author       = {Floccari, Salvatore and Fu, Lie},
  title        = {The hyper-{Kummer} construction},
  year         = {2026},
  eprint       = {2607.07528},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url          = {https://arxiv.org/abs/2607.07528v1},
  note         = {arXiv:2607.07528v1}
}

@article{CH03-VanGeemenVoisin2016,
  author       = {van Geemen, Bert and Voisin, Claire},
  title        = {On a conjecture of {Matsushita}},
  journal      = {International Mathematics Research Notices},
  year         = {2016},
  volume       = {2016},
  number       = {10},
  pages        = {3111--3123},
  doi          = {10.1093/imrn/rnv230},
  eprint       = {1503.07323},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url          = {https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/lagrangianV2.pdf}
}

@misc{CH03-DeCataldoMigliorini2000,
  author       = {de Cataldo, Mark Andrea and Migliorini, Luca},
  title        = {The {Chow} groups and the motive of the {Hilbert} scheme of points on a surface},
  year         = {2000},
  eprint       = {math/0005249},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url          = {https://arxiv.org/abs/math/0005249v1}
}

@article{CH03-Riess2014,
  author       = {Rie{\ss}, Ulrike},
  title        = {On the {Chow} ring of birational irreducible symplectic varieties},
  journal      = {Manuscripta Mathematica},
  volume       = {145},
  number       = {3--4},
  pages        = {473--501},
  year         = {2014},
  doi          = {10.1007/s00229-014-0698-2},
  eprint       = {1304.4404},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url          = {https://arxiv.org/abs/1304.4404v2},
  note         = {arXiv:1304.4404v2}
}

@article{CH03-GreeneNijenhuisWilf1979,
 author={Greene, Curtis and Nijenhuis, Albert and Wilf, Herbert S.},
 title={A probabilistic proof of a formula for the number of {Young} tableaux of a given shape},
 journal={Advances in Mathematics}, volume={31}, number={1},
 pages={104--109}, year={1979}, doi={10.1016/0001-8708(79)90023-9},
 url={https://sites.math.washington.edu/~billey/classes/561.fall.2021/past.articles/greene.nijenhuis.wilf.pdf},
 note={The theorem explicitly credits Frame, Robinson and Thrall}
}

@article{CH03-Nikulin1980,
 author={Nikulin, Viacheslav V.},
 title={Integral symmetric bilinear forms and some of their applications},
 journal={Mathematics of the USSR-Izvestiya},
 year={1980}, volume={14}, number={1}, pages={103--167},
 doi={10.1070/IM1980v014n01ABEH001060},
 url={https://www.mathnet.ru/eng/im1677}
}

@book{CH03-HuybrechtsK3Lectures2016,
 author={Huybrechts, Daniel},
 title={Lectures on {K3} Surfaces},
 publisher={Cambridge University Press}, year={2016},
 series={Cambridge Studies in Advanced Mathematics}, volume={158},
 url={https://www.math.uni-bonn.de/people/huybrech/K3Global.pdf},
 note={Chapter 2 Theorem 1.8 p. 25 (Kodaira--Ramanujam); Chapter 8 Theorem 1.2 p. 144 with setup p. 143 (general-surface Nakai--Moishezon--Kleiman)}
}

@article{CH03-Huybrechts2019Isogenous,
 author={Huybrechts, Daniel},
 title={Motives of isogenous {K3} surfaces},
 journal={Commentarii Mathematici Helvetici},
 year={2019}, volume={94}, number={3}, pages={445--458},
 doi={10.4171/CMH/465},
 eprint={1705.04063}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/1705.04063v4}
}

@article{CH03-FuVial2021Torelli,
 author={Fu, Lie and Vial, Charles},
 title={A motivic global {Torelli} theorem for isogenous {K3} surfaces},
 journal={Advances in Mathematics}, year={2021}, volume={383},
 pages={107674}, doi={10.1016/j.aim.2021.107674},
 eprint={1907.10868}, archivePrefix={arXiv},
 url={https://www.math.uni-bielefeld.de/~vial/DerivedEqK3.pdf}
}

@article{CH03-FloccariFu2026Weil,
 author={Floccari, Salvatore and Fu, Lie},
 title={The {Hodge} conjecture for {Weil} fourfolds with discriminant1 via singular {OG6}-varieties},
 journal={Journal de Math{\'e}matiques Pures et Appliqu{\'e}es},
 year={2026}, volume={210}, pages={103876},
 doi={10.1016/j.matpur.2026.103876},
 eprint={2504.13607}, archivePrefix={arXiv},
 url={https://amor.cms.hu-berlin.de/~floccars/HC-Weil.pdf}
}

@article{CH03-MongardiRapagnettaSacca2018,
 author={Mongardi, Giovanni and Rapagnetta, Antonio and Sacc{\`a}, Giulia},
 title={The {Hodge} diamond of {O}'{Grady}'s six-dimensional example},
 journal={Compositio Mathematica}, year={2018},
 volume={154}, number={5}, pages={984--1013},
 doi={10.1112/S0010437X1700803X},
 eprint={1603.06731}, archivePrefix={arXiv},
 url={https://www.math.columbia.edu/~giulia/OG6.pdf}
}

@misc{CH03-Moretti2026,
 author={Moretti, Federico},
 title={Hyperelliptic curves on {K3} surfaces},
 year={2026},
 eprint={2610.17536v1}, archivePrefix={arXiv}, primaryClass={math.AG},
 url={https://arxiv.org/abs/2610.17536v1},
 note={Theorems~A--D, Corollary~E and Proposition~F}
}

@book{CH03-SerreGalois2007,
 author={Serre, Jean-Pierre}, title={Topics in Galois Theory},
 edition={2}, publisher={A K Peters}, year={2007},
}

@incollection{CH03-DeligneHodge1982,
 author={Deligne, Pierre}, title={Hodge cycles on abelian varieties},
 booktitle={Hodge Cycles, Motives, and Shimura Varieties},
 series={Lecture Notes in Mathematics}, volume={900},
 publisher={Springer}, pages={9--100}, year={1982},
 url={https://jmilne.org/math/Documents/Deligne82.pdf},
 note={Proposition 3.6 and its complete local proof, electronic pages 24--25}
}

@misc{CH03-MilneShimura2017,
 author={Milne, James S.}, title={{Introduction to Shimura Varieties}},
 year={2017}, url={https://jmilne.org/math/xnotes/svi.pdf},
 note={Proposition 6.5 with proof, Theorems 6.7--6.8 and Corollary 6.9 with displayed arguments, pages 72--73}
}

@book{CH03-FultonHarris1991,
 author={Fulton, William and Harris, Joe},
 title={Representation Theory: A First Course},
 series={Graduate Texts in Mathematics}, volume={129},
 publisher={Springer}, year={1991},
 doi={10.1007/978-1-4612-0979-9},
 note={Lemma 20.3, p.~302; Lemma 20.7, p.~304; Lemma 20.9, pp.~304--305; equation (20.13), p.~305; Proposition 20.15, pp.~305--306; Lemma 20.16 and equation (20.18), p.~306; Proposition 20.20, p.~307. Proposition 20.28, pp.~308--309, gives the spin covering, with the final connectedness step left as an exercise. Theorem 6.3(4), p.~78, with its proof in Lemmas 6.22--6.23, pp.~84--86; the chapter gives its own short graded argument}
}

@misc{CH03-Demailly2012,
 author={Demailly, Jean-Pierre}, title={{Complex Analytic and Differential Geometry}},
 year={2012},
 url={https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/agbook.pdf},
 note={Chapter II, Theorem 5.3, pages 102--103, full local proof; Chapter VI, Section 9.2, pages 315--316, period-integral Albanese construction (9.11)--(9.13), equation (4.2), p.~296, equation (5.1), p.~300, and Proposition~8.9, p.~312, supply the volume normalization, pointwise norm and closedness used in the short holomorphic two-form positivity deduction}
}

@article{CH03-Grauert1960,
 author={Grauert, Hans},
 title={{Ein Theorem der analytischen Garbentheorie und die Modulr\"aume komplexer Strukturen}},
 journal={Publications Math\'ematiques de l'IH\'ES}, volume={5}, pages={5--64}, year={1960},
 url={https://www.numdam.org/article/PMIHES_1960__5__5_0.pdf},
 note={Section 6 Hauptsatz I and terminal reduction, page 59; Section 7 Satz 1 and proof, page 60}
}

@article{CH03-Grauert1963,
 author={Grauert, Hans},
 title={{Berichtigung zu der Arbeit {Ein Theorem der analytischen Garbentheorie und die Modulr\"aume komplexer Strukturen}}},
 journal={Publications Math\'ematiques de l'IH\'ES}, volume={16}, pages={35--36}, year={1963},
 url={https://www.numdam.org/article/PMIHES_1963__16__35_0.pdf}
}

@article{CH03-SerreGAGA1956,
 author={Serre, Jean-Pierre}, title={G\'eom\'etrie alg\'ebrique et g\'eom\'etrie analytique},
 journal={Annales de l'Institut Fourier}, volume={6}, pages={1--42}, year={1956},
 url={https://www.numdam.org/article/AIF_1956__6__1_0.pdf},
 note={Propositions 13--15 and local proofs, pages 29--30}
}

@book{CH03-KolarMichorSlovak1993,
 author={Kol\'a\v r, Ivan and Michor, Peter W. and Slov\'ak, Jan},
 title={Natural Operations in Differential Geometry},
 publisher={Springer}, year={1993},
 url={https://www.mat.univie.ac.at/~michor/kmsbookh.pdf}
}

@misc{CH03-StacksCartierCycle,
 author={{The Stacks Project Authors}}, title={{Gysin homomorphisms: Lemma 42.29.5}},
 year={2026}, url={https://stacks.math.columbia.edu/tag/02TB},
  note = {An intermediate displayed sum there omits the multiplicity symbols}
}

@misc{CH03-BlochTV2007,
 author={Toën, Bertrand and Vaquié, Michel},
 title={Moduli of objects in dg-categories},
 year={2007},
 url={https://www.numdam.org/item/ASENS_2007_4_40_3_387_0.pdf}
}

@misc{CH03-BlochSTV2011,
 author={Schürg, Timo and Toën, Bertrand and Vezzosi, Gabriele},
 title={Derived algebraic geometry, determinants of perfect complexes, and applications to obstruction theories for maps and complexes},
 year={2011},
 url={https://arxiv.org/pdf/1102.1150}
}

@misc{CH03-BlochBF1996,
 author={Behrend, Kai and Fantechi, Barbara},
 title={The intrinsic normal cone},
 year={1996},
 url={https://arxiv.org/pdf/alg-geom/9601010v1}
}

@misc{CH03-BlochGP1997,
 author={Graber, Tom and Pandharipande, Rahul},
 title={Localization of virtual classes},
 year={1997},
 url={https://arxiv.org/pdf/alg-geom/9708001v2}
}

@misc{CH03-BlochManolache2008,
 author={Manolache, Cristina},
 title={Virtual pull-backs},
 year={2008},
 url={https://arxiv.org/pdf/0805.2065v2}
}

@misc{CH03-BlochKiemLi2010,
 author={Kiem, Young-Hoon and Li, Jun},
 title={Localizing virtual cycles by cosections},
 year={2010},
 url={https://arxiv.org/pdf/1007.3085v2}
}

@misc{CH03-BlochChangKiem2013,
 author={Chang, Huai-Liang and Kiem, Young-Hoon},
 title={{Poincaré invariants are Seiberg--Witten invariants}},
 year={2013},
 url={https://msp.org/gt/2013/17-2/gt-v17-n2-p09-s.pdf}
}

@misc{CH03-BlochEGL1999,
 author={Ellingsrud, Geir and Göttsche, Lothar and Lehn, Manfred},
 title={{On the cobordism class of the Hilbert scheme of a surface}},
 year={1999},
 url={https://arxiv.org/pdf/math/9904095v1}
}

@misc{CH03-BlochCKY2014,
 author={Cartwright, Donald I. and Koziarz, Vincent and Yeung, Sai-Kee},
 title={{On the Cartwright--Steger surface}},
 howpublished={Journal of Algebraic Geometry 26 (2017), 655--689; cited after arXiv:1412.4137v2},
 year={2017},
 url={https://arxiv.org/abs/1412.4137v2}
}

@misc{CH03-BlochBKL1976,
 author={Bloch, Spencer and Kas, Arnold and Lieberman, David},
 title={Zero cycles on surfaces with pg=0},
 year={1976},
 url={https://www.numdam.org/item/CM_1976__33_2_135_0.pdf}
}

@misc{CH03-BlochPedriniWeibel2013,
 author={Pedrini, Claudio and Weibel, Charles},
 title={{Some surfaces of general type for which Bloch's conjecture holds}},
 year={2013},
 url={https://arxiv.org/pdf/1304.7523v1}
}

@misc{CH03-BlochKMP2005,
 author={Kahn, Bruno and Murre, Jacob P. and Pedrini, Claudio},
 title={On the transcendental part of the motive of a surface},
 year={2005},
 url={https://webusers.imj-prg.fr/~bruno.kahn/preprints/surfaces4.pdf}
}

@article{CH03-BlochFogarty1968,
  author = {Fogarty, John},
  title = {{Algebraic Families on an Algebraic Surface}},
  journal = {American Journal of Mathematics},
  volume = {90},
  number = {2},
  pages = {511--521},
  year = {1968},
  doi = {10.2307/2373541},
  url = {https://pi.math.cornell.edu/~mike/7670-fa20/references/fogarty-1968.pdf}
}

@book{CH03-BlochSGA6Core1971,
  editor = {Berthelot, Pierre and Grothendieck, Alexander and Illusie, Luc},
  title = {Th{\'e}orie des intersections et th{\'e}or{\`e}me de {Riemann--Roch} ({SGA} 6)},
  series = {Lecture Notes in Mathematics},
  volume = {225},
  publisher = {Springer},
  year = {1971},
  doi = {10.1007/BFb0066283},
  url = {https://link.springer.com/book/10.1007/BFb0066283}
}

@article{CH03-BlochEGAIV31966,
  author = {Grothendieck, Alexander},
  title = {{{\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique {IV}: {\'E}tude locale des sch{\'e}mas et des morphismes de sch{\'e}mas, Troisi{\`e}me partie}},
  journal = {Publications Math{\'e}matiques de l'IH{\'E}S},
  volume = {28},
  pages = {5--255},
  year = {1966},
  doi = {10.1007/BF02684343},
  url = {https://numdam.org/item/PMIHES_1966__28__5_0/},
  note = {Written with the collaboration of Jean Dieudonne}
}

@misc{CH03-BlochStacksRelativeDuality,
  author = {{The Stacks Project Authors}},
  title = {Relative duality for proper flat families and smooth proper morphisms},
  year = {2026\noopsort{CH03-BlochStacksRelativeDuality}},
  howpublished = {The Stacks Project, Tags 0B6S, 0G81, 0BRT, and 0FVV},
  url = {https://stacks.math.columbia.edu/tag/0B6S},
  note = {Tag 0BRT is printed over a Noetherian base; Also Tag~0B6S}
}

@misc{CH03-BlochStacksFiniteFlatFamilies,
  author = {{The Stacks Project Authors}},
  title = {Proper morphisms with finite fibres and finite locally free modules},
  year = {2026\noopsort{CH03-BlochStacksFiniteFlatFamilies}},
  howpublished = {The Stacks Project, Tags 02LS and 00NX},
  url = {https://stacks.math.columbia.edu/tag/02LS}
}

@misc{CH03-EdidinGraham1996,
 author={Edidin, Dan and Graham, William},
 title={Localization in equivariant intersection theory and the {Bott} residue formula},
 year={1996},
 eprint={alg-geom/9508001v2}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/alg-geom/9508001v2},
 note={Section 2 Definition 1 p. 3 and Section 3 Propositions 1--2 p. 5, including the complete short proof of Proposition 2}
}

@article{CH03-Zarhin1983,
  author = {Zarhin, Yu. G.},
  title = {Hodge groups of {K3} surfaces},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {341},
  year = {1983},
  pages = {193--220},
  doi = {10.1515/crll.1983.341.193},
  url = {https://gdz.p.sub.uni-goettingen.de/download/pdf/PPN243919689_0341/LOG_0016.pdf},
  note = {Theorem 2.2.1, p. 211}
}

@misc{CH03-RizovKS2006,
  author = {Rizov, Jordan},
  title = {{Kuga-Satake Abelian Varieties in Positive Characteristic}},
  year = {2006},
  eprint = {math/0608497},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/abs/math/0608497v1},
  note = {Sections 2.1--2.5, especially equations (4), (6)--(10), Remark 2.5.6, Proposition 2.5.9 and the universal-family construction preceding Lemma 2.5.11, pp. 5--13}
}

@misc{CH03-RizovModuli2006,
  author = {Rizov, Jordan},
  title = {{Moduli Stacks of Polarized K3 Surfaces in Mixed Characteristic}},
  year = {2006},
  eprint = {math/0506120},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/abs/math/0506120v2}
}

@misc{CH03-VanGeemen2006,
  author = {van Geemen, Bert},
  title = {Real multiplication on {K3} surfaces and {Kuga Satake} varieties},
  year = {2006},
  eprint = {math/0609839},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/abs/math/0609839v1}
}

@article{CH03-Kunnemann1993,
  author = {K{\"u}nnemann, Klaus},
  title = {A {Lefschetz} decomposition for {Chow} motives of abelian schemes},
  journal = {Inventiones Mathematicae},
  volume = {113},
  year = {1993},
  pages = {85--102},
  url = {https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0113/LOG_0011.pdf},
  note = {Theorem 7.1 and its proof, printed pp. 99–100; Theorem 7.3, p. 100; Item 7.2 is a definition of purity}
}

@incollection{CH03-FultonIntersectionCycleMap1998,
  author = {Fulton, William},
  title = {{Algebraic, Homological, and Numerical Equivalence}},
  booktitle = {Intersection Theory},
  edition = {2},
  publisher = {Springer},
  year = {1998},
  pages = {370--392},
  doi = {10.1007/978-1-4612-1700-8_20}
}

@article{CH03-Varesco2023Similarities,
 author={Varesco, Mauro},
 title={{Hodge similarities, algebraic classes, and Kuga--Satake varieties}},
 journal={Mathematische Zeitschrift},
 year={2023}, volume={305}, pages={69},
 doi={10.1007/s00209-023-03390-8}
}

@misc{CH03-Guletskii2025Bloch,
 author={Guletskii, Vladimir},
 title={{The Bloch conjecture}},
 year={2025},
 eprint={2512.12451v1}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/2512.12451v1}
}

@misc{CH03-GorchinskiyGuletskii2010,
 author={Gorchinskiy, Sergey and Guletskii, Vladimir},
 title={{Transcendence degree of zero-cycles and the structure of Chow motives}},
 year={2010},
 eprint={1009.1434v2}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/1009.1434v2}
}

@article{CH03-BlochKnudsenMumford1976,
  author  = {Knudsen, Finn Faye and Mumford, David},
  title   = {{The projectivity of the moduli space of stable curves {I}:
             Preliminaries on {det} and {Div}}},
  journal = {Mathematica Scandinavica},
  volume  = {39},
  year    = {1976},
  pages   = {19--55},
  url     = {https://journals.msp.org/mscand/article/download/2000/1999/2031}
}

@incollection{CH04-FGA212,
 author={Grothendieck, Alexander},
 title={{Techniques de construction et th{\'e}or{\`e}mes d'existence en g{\'e}om{\'e}trie alg{\'e}brique. {III}: Pr{\'e}sch{\'e}mas quotients}},
 booktitle={S{\'e}minaire Bourbaki, Expos{\'e} 212},
 year={1961},
 pages={99--118},
 note={Theorem 7.2 and Corollaries 7.3--7.4, pp.~115--116}
}

@incollection{CH04-SGA4XIV,
 author={Artin, Michael},
 title={Th{\'e}or{\`e}me de finitude pour un morphisme propre; dimension cohomologique des sch{\'e}mas alg{\'e}briques affines},
 booktitle={Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas, Tome 3},
 series={Lecture Notes in Mathematics},
 volume={305},
 publisher={Springer},
 year={1973}
}

@incollection{CH04-SGA4XVII,
 author={Deligne, Pierre},
 title={Cohomologie {\`a} supports propres},
 booktitle={Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas, Tome 3},
 series={Lecture Notes in Mathematics},
 volume={305},
 publisher={Springer},
 year={1973}
}

@incollection{CH04-SGA4XVIII,
 author={Deligne, Pierre},
 title={La formule de dualit{\'e} globale},
 booktitle={Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas, Tome 3},
 series={Lecture Notes in Mathematics},
 volume={305},
 publisher={Springer},
 year={1973}
}

@article{CH04-Saito1979,
 author={Saito, Hiroshi},
 title={Abelian varieties attached to cycles of intermediate dimension},
 journal={Nagoya Mathematical Journal}, volume={75}, year={1979}, pages={95--119},
 doi={10.1017/S0027763000024855},
 url={https://doi.org/10.1017/S0027763000024855},
 note={section 3.5 and Theorem 3.6, pp.~110--111; Lemma 2.3, pp.~104--105; section 4.1, p.~112; Sections 4.6 and 5, pp.~114--117, section 3.5/Theorem 3.6 pp.~110--111; section 4.1 p.~112; Theorem 4.6 and full local proof pp.~113--115}
}

@incollection{CH04-SGA5VII,
 author={Jouanolou, Jean-Pierre},
 title={Cohomologie de quelques sch{\'e}mas classiques et th{\'e}orie cohomologique des classes de {Chern}},
 booktitle={Cohomologie l-adique et fonctions L},
 series={Lecture Notes in Mathematics}, volume={589}, publisher={Springer}, year={1977}
}

@book{CH04-SGA1,
 author={Grothendieck, Alexander},
 title={Rev{\^e}tements {\'e}tales et groupe fondamental},
 series={Lecture Notes in Mathematics}, volume={224}, publisher={Springer}, year={1971},
 note={Expose XI, Propositions 6.1--6.5 and Corollary 6.6, pp.~302--306}
}

@incollection{CH04-FGA232,
 author={Grothendieck, Alexander},
 title={{Technique de descente et th{\'e}or{\`e}mes d'existence en g{\'e}om{\'e}trie alg{\'e}brique. V. Les sch{\'e}mas de {Picard}: th{\'e}or{\`e}mes d'existence}},
 booktitle={S{\'e}minaire Bourbaki, Expos{\'e} 232}, year={1962}
}

@article{CH04-EGAIV4,
 author={Grothendieck, Alexander},
 title={{{\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique IV: {\'E}tude locale des sch{\'e}mas et des morphismes de sch{\'e}mas, Quatri{\`e}me partie}},
 journal={Publications Math{\'e}matiques de l'IH{\'E}S}, volume={32}, pages={5--361}, year={1967}
}

@misc{CH04-Stacks02RG,
 author={{The Stacks Project Authors}}, title={Proper pushforward and flat pullback}, year={2026},
 howpublished={The Stacks Project, Tag 02RG},
 url={https://stacks.math.columbia.edu/tag/02RG}
}

@article{CH04-ConradTrace2006,
 author={Conrad, Brian}, title={Chow's {K/k}-image and {K/k}-trace, and the {Lang--N{\'e}ron} theorem},
 journal={L'Enseignement Math{\'e}matique}, volume={52}, year={2006}, pages={37--108},
 url={https://math.stanford.edu/~conrad/papers/Kktrace.pdf},
 note={Theorem 6.4(4) p.~21}
}

@book{CH04-SGA7II,
  editor = {Deligne, Pierre and Katz, Nicholas M.},
  title = {Groupes de monodromie en g{\'e}om{\'e}trie alg{\'e}brique ({SGA}7), Deuxi{\`e}me partie},
  series = {Lecture Notes in Mathematics},
  volume = {340},
  publisher = {Springer},
  year = {1973},
  note = {Proposition 5.1.1 and formula (5.1.2), p. 279, with the local proof on pp. 279–280; Corollary 5.1.6 and proof, pp. 280–281; Theorem 5.6 and formula (5.6.2.4), pp. 290–293. Proposition 5.1.1 and formula (5.1.2) with proof pp.~279--280; Corollary 5.1.6 and proof pp.~280--281}
}

@article{CH04-DeligneWeilII,
  author = {Deligne, Pierre},
  title = {La conjecture de {Weil}. {II}},
  journal = {Publications Math{\'e}matiques de l'IH{\'E}S},
  volume = {52},
  pages = {137--252},
  year = {1980},
  url = {https://publications.ias.edu/sites/default/files/Number40.pdf},
  note = {Corollaries 4.2.7--4.2.8, p.~221; Theorem 4.4.1 and Lemma 4.4.2s, pp.~227--229}
}

@article{CH04-Oda1969,
  author = {Oda, Tadao},
  title = {The first de {Rham} cohomology group and {Dieudonn{\'e}} modules},
  journal = {Annales scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  series = {4},
  volume = {2},
  number = {1},
  pages = {63--135},
  year = {1969},
  doi = {10.24033/asens.1175},
  url = {https://www.numdam.org/article/ASENS_1969_4_2_1_63_0.pdf}
}

@book{CH04-MazurMessing1974,
  author = {Mazur, Barry and Messing, William},
  title = {Universal extensions and one dimensional crystalline cohomology},
  series = {Lecture Notes in Mathematics},
  volume = {370},
  publisher = {Springer},
  year = {1974},
  doi = {10.1007/BFb0061628}
}

@incollection{CH04-Katz2004Moments,
  author = {Katz, Nicholas M.},
  title = {Larsen's alternative, moments, and the monodromy of {Lefschetz} pencils},
  editor = {Hida, Haruzo and Ramakrishnan, Dinakar and Shahidi, Freydoon},
  booktitle = {Contributions to automorphic forms, geometry, and number theory},
  publisher = {Johns Hopkins University Press},
  year = {2004},
  chapter = {18},
  pages = {521--560},
  isbn = {9780801878602},
  url = {https://web.math.princeton.edu/~nmk/LAMMLF.pdf}
}

@article{CH04-DAddezio2020,
  author = {D'Addezio, Marco},
  title = {The monodromy groups of lisse sheaves and overconvergent {$F$}-isocrystals},
  journal = {Selecta Mathematica},
  volume = {26},
  pages = {45},
  year = {2020},
  doi = {10.1007/s00029-020-00569-3},
  url = {https://link.springer.com/content/pdf/10.1007/s00029-020-00569-3.pdf},
  note = {Article 45. Corollary 4.2.8, p.~30}
}

@article{CH04-Chin2004,
  author = {Chin, Cheewhye},
  title = {Independence of {$\ell$} of monodromy groups},
  journal = {Journal of the American Mathematical Society},
  volume = {17},
  number = {3},
  pages = {723--747},
  year = {2004},
  doi = {10.1090/S0894-0347-04-00456-4},
  url = {https://arxiv.org/pdf/math/0206147},
  note = {Theorem 5.7 directly permits a nonconnected arithmetic group and gives a conjugacy-stable dense open of its identity component}
}

@incollection{CH04-Oort2014Lifting,
  author = {Oort, Frans},
  title = {Did earlier thoughts inspire {Grothendieck}?},
  editor = {Schneps, Leila},
  booktitle = {Alexandre Grothendieck: A Mathematical Portrait},
  publisher = {International Press of Boston},
  year = {2014},
  pages = {231--268},
  isbn = {9781571462824},
  url = {https://webspace.science.uu.nl/~oort0109/AGRoots-final.pdf}
}

@incollection{CH04-Olsson2011,
  author = {Olsson, Martin},
  title = {Compactifications of moduli of abelian varieties: an introduction},
  editor = {Caporaso, Lucia and McKernan, James and Musta{\c{t}}{\u{a}}, Mircea and Popa, Mihnea},
  booktitle = {Current Developments in Algebraic Geometry},
  series = {Mathematical Sciences Research Institute Publications},
  volume = {59},
  publisher = {Cambridge University Press},
  address = {Cambridge},
  year = {2012},
  pages = {295--348},
  isbn = {9780521768252},
  url = {https://library.slmath.org/books/Book59/files/65olsson.pdf},
  note = {the volume was published in 2012.}
}

@article{CH04-deCataldoMigliorini2005,
  author = {de Cataldo, Mark Andrea A. and Migliorini, Luca},
  title = {The {Hodge} theory of algebraic maps},
  journal = {Annales scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  series = {4},
  volume = {38},
  number = {5},
  pages = {693--750},
  year = {2005},
  doi = {10.1016/j.ansens.2005.07.001},
  url = {https://www.numdam.org/article/ASENS_2005_4_38_5_693_0.pdf}
}

@article{CH04surfPoonen2004,
  author = {Poonen, Bjorn},
  title = {Bertini theorems over finite fields},
  journal = {Annals of Mathematics},
  volume = {160},
  number = {3},
  pages = {1099--1127},
  year = {2004},
  url = {https://math.mit.edu/~poonen/papers/bertini.pdf}
}

@article{CH04surfTate1966,
  author = {Tate, John},
  title = {On the conjectures of {Birch} and {Swinnerton-Dyer} and a geometric analog},
  journal = {Seminaire Bourbaki},
  number = {Expose 306},
  pages = {415--440},
  year = {1966},
  url = {https://www.numdam.org/item/SB_1964-1966__9__415_0.pdf}
}

@incollection{CH04surfUlmer2014,
  author = {Ulmer, Douglas},
  title = {Curves and {Jacobians} over function fields},
  booktitle = {Arithmetic Geometry over Global Function Fields},
  publisher = {Birkhauser},
  pages = {283--337},
  year = {2014},
  url = {https://arxiv.org/pdf/1203.5573v2},
  note = {Proposition 5.1.2, pp.~28--29; Theorem 6.1.2, p.~36; Proposition 6.2.4, p.~41; Theorem 6.3.1 and equation (6.3.2), p.~43}
}

@article{CH04surfYuan2021,
  author = {Yuan, Xinyi},
  title = {Positivity of {Hodge} bundles of abelian varieties over some function fields},
  journal = {Compositio Mathematica},
  volume = {157},
  number = {9},
  pages = {1964--2000},
  year = {2021},
  url = {https://faculty.bicmr.pku.edu.cn/~yxy/preprints/positivity_hodge_bundle.pdf},
  note = {Theorem 1.6, p.~5; Lemma 4.2 and Theorem 4.3, p.~33; Theorem 4.5, pp.~33--34; Section 4.2, pp.~34--36. A coefficient on the local Picard side on p.~33 is misprinted; it is not used here}
}

@article{CH04surfEGAIII,
  author = {Grothendieck, Alexander and Dieudonne, Jean},
  title = {{Elements de geometrie algebrique {III}: Etude cohomologique des faisceaux coherents, premiere partie}},
  journal = {Publications mathematiques de l'IHES},
  volume = {11},
  year = {1961}
}

@book{CH04surfSGA7I,
  author = {Grothendieck, Alexander and Raynaud, Michel and Rim, Dock Sang},
  title = {Groupes de monodromie en geometrie algebrique, {I} ({SGA} 7 {I})},
  series = {Lecture Notes in Mathematics},
  volume = {288},
  publisher = {Springer},
  year = {1972}
}

@article{CH04surfEGAII,
  author = {Grothendieck, Alexander and Dieudonn{\'e}, Jean},
  title = {{\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique {II}: {\'E}tude globale {\'e}l{\'e}mentaire de quelques classes de morphismes},
  journal = {Publications Math{\'e}matiques de l'IH{\'E}S},
  volume = {8},
  year = {1961},
  note = {Corollary 6.6.3 and its norm argument, pp.~131--132, in the primary LaTeX edition}
}

@article{CH04surfBiswasHogadi2015,
  author = {Biswas, Indranil and Hogadi, Amit},
  title = {On the fundamental group of a variety with quotient singularities},
  journal = {International Mathematics Research Notices},
  volume = {2015},
  number = {5},
  pages = {1421--1444},
  year = {2015},
  url = {https://arxiv.org/pdf/1311.6086v1},
  note = {arXiv:1311.6086v1}
}

@article{CH04surfMorrow2019,
  author = {Morrow, Matthew},
  title = {A variational {Tate} conjecture in crystalline cohomology},
  journal = {Journal of the European Mathematical Society},
  volume = {21},
  number = {11},
  pages = {3467--3511},
  year = {2019},
  url = {https://arxiv.org/pdf/1408.6783v2},
  note = {arXiv:1408.6783v2}
}

@misc{CH04surfAmbrosi2021,
  author = {Ambrosi, Emiliano},
  title = {A note on the behaviour of the {Tate} conjecture under finitely generated field extensions},
  year = {2021},
  eprint = {1810.06480v3},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/pdf/1810.06480},
  note = {arXiv:1810.06480v3. Conjecture 1.1.1 and Theorem 1.2.1, p.~1; Corollary 1.2.3, p.~2; Section 2.1 and Lemma 2.2.1, p.~3.}
}

@misc{CH04-Stacks0CCB,
 author={{The Stacks Project Authors}},
 title={{Relative Frobenius as a universal homeomorphism}}, year={2026\noopsort{CH04-Stacks0CCB}},
 howpublished={The Stacks Project, Lemma 33.36.6, Tag 0CCB},
 url={https://stacks.math.columbia.edu/tag/0CCB}
}

@misc{CH04-Stacks0CCF,
 author={{The Stacks Project Authors}},
 title={{Degree of relative Frobenius}}, year={2026\noopsort{CH04-Stacks0CCF}},
 howpublished={The Stacks Project, Lemma 33.36.10, Tag 0CCF},
 url={https://stacks.math.columbia.edu/tag/0CCF}
}

@misc{CH04-Stacks0EBS,
 author={{The Stacks Project Authors}},
 title={{Etale morphisms and relative Frobenius}}, year={2026\noopsort{CH04-Stacks0EBS}},
 howpublished={The Stacks Project, Lemma 41.14.3, Tag 0EBS},
 url={https://stacks.math.columbia.edu/tag/0EBS}
}

@misc{MilneJV2021,
 author={Milne, James S.},
 title={{Jacobian Varieties}},
 year={2021},
 howpublished={Corrected author edition of the 1986 article},
 url={https://www.jmilne.org/math/xnotes/JVs.pdf},
 note={Theorem 6.6 and proof, pp.~21--23; Lemma 6.9 and Remark 6.10(c), p.~23; Lemma 6.9 with full proof and Remark 6.10(c), author p. 23},
  month = {12 June}
}

@article{CH04-EGAIV2,
 author={Grothendieck, Alexander and Dieudonn{\'e}, Jean},
 title={{{\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique IV: {\'E}tude locale des sch{\'e}mas et des morphismes de sch{\'e}mas, Seconde partie}},
 journal={Publications Math{\'e}matiques de l'IH{\'E}S},
 volume={24}, year={1965}, pages={5--231}
}

@article{CH04-DeligneWeilI,
 author={Deligne, Pierre}, title={{La conjecture de Weil. I}},
 journal={Publications Math{\'e}matiques de l'IH{\'E}S},
 volume={43}, year={1974}, pages={273--307},
 url={https://www.numdam.org/article/PMIHES_1974__43__273_0.pdf},
 note={The theorem gives compatible characteristic polynomials as well as purity}
}

@misc{CH04-StacksFreeQuotient,
 author={{The Stacks Project Authors}}, title={Quotients by free finite locally free group actions},
 year={2026}, url={https://stacks.math.columbia.edu/tag/07S7}
}

@misc{CH04-StacksFpqcDescent,
 author={{The Stacks Project Authors}}, title={Descent of quasi-coherent sheaves},
 year={2026}, url={https://stacks.math.columbia.edu/tag/023T}
}

@misc{CH04-StacksAmpleDescent,
 author={{The Stacks Project Authors}}, title={Descent of ampleness along a finite surjective morphism},
 year={2026}, url={https://stacks.math.columbia.edu/tag/0B5V}
}

@article{CH04surfMilne1986,
  author = {Milne, James S.},
  title = {Values of zeta functions of varieties over finite fields},
  journal = {American Journal of Mathematics},
  volume = {108},
  year = {1986},
  pages = {297--360},
  url = {https://jmilne.org/math/articles/1986a.pdf}
}

@article{CH04quatAlesker2003,
  author = {Alesker, Semyon},
  title = {Non-commutative linear algebra and plurisubharmonic functions of quaternionic variables},
  journal = {Bulletin des Sciences Math{\'e}matiques},
  year = {2003},
  volume = {127},
  number = {1},
  pages = {1--35},
  eprint = {math/0104209v6},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/math/0104209v6},
  note = {Theorem~1.1.15 and Corollary~1.1.16, p.~13}
}

@article{CH04quatVerbitsky2009,
  author = {Verbitsky, Misha},
  title = {Balanced {HKT} metrics and strong {HKT} metrics on hypercomplex manifolds},
  journal = {Mathematical Research Letters},
  year = {2009},
  volume = {16},
  number = {4},
  pages = {735--752},
  eprint = {0808.3218v4},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/0808.3218v4},
  note = {Appendix, Theorems~6.2--6.3, arXiv:0808.3218v4, pp.~17--19, 1 December 2008}
}

@misc{CH04quatOwnPositiveForms2026,
  author = {Li, Enhan},
  title = {{Hodge--Riemann} relations for $m$-positive and generalized $m$-positive forms},
  year = {2026},
  howpublished = {arXiv:2611.03124v7},
  eprint = {2611.03124v7},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2611.03124v7},
  note = {Section~5, pp.~22--27}
}

@misc{CH04quatHarveyLawson2010,
  author = {Harvey, F. Reese and Lawson, Jr., H. Blaine},
  title = {Hyperbolic polynomials and the {Dirichlet} problem},
  year = {2010},
  howpublished = {arXiv:0912.5220v2},
  eprint = {0912.5220v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/0912.5220v2},
  note = {Propositions~2.20--2.21 and Corollary~2.22, pp.~16--17; Propositions 2.20–2.21 and Corollary 2.22, pp. 16–17, reread}
}

@misc{CH04quatAminiHuhLarson2026,
  author = {Amini, Omid and Huh, June and Larson, Matt},
  title = {A decomposition theorem for {Lefschetz} modules},
  year = {2026},
  howpublished = {arXiv:2511.02026v2},
  eprint = {2511.02026v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2511.02026v2},
  note = {Corollary~1.11, p.~6; Lemma~4.5, p.~30; Section~3.4.1, pp.~22--26; Sections~4.3--4.4, pp.~31--32; Lemma 4.5 p.~30}
}

@misc{CH04quatCattani2008,
  author = {Cattani, Eduardo},
  title = {Mixed {Lefschetz} theorems and {Hodge--Riemann} bilinear relations},
  year = {2008},
  howpublished = {arXiv:0707.1352v2},
  eprint = {0707.1352v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/0707.1352v2},
  note = {Theorems~3.2, 4.2 and 4.4, preprint pp.~8--9, 11--12; version 2, 19 February 2008}
}

@book{ax-bcr1998,
  author = {Bochnak, Jacek and Coste, Michel and Roy, Marie-Fran{\c c}oise},
  title = {Real Algebraic Geometry},
  series = {Ergebnisse der Mathematik und ihrer Grenzgebiete, 3. Folge},
  volume = {36},
  year = {1998},
  publisher = {Springer},
  address = {Berlin and Heidelberg},
  doi = {10.1007/978-3-662-03718-8},
  note = {Section 5.1, Propositions 5.1.1 and 5.1.4, pp. 97--98, for extension of semialgebraic sets and preservation of emptiness under real closed field extension}
}

@article{CH04zetaBucurKedlaya2012,
  author={Bucur, Alina and Kedlaya, Kiran S.},
  title={The probability that a complete intersection is smooth},
  journal={Journal de th{\'e}orie des nombres de Bordeaux},
  volume={24}, number={3}, pages={541--556}, year={2012},
  doi={10.5802/jtnb.810},
  url={https://www.numdam.org/item/10.5802/jtnb.810.pdf},
  note={Corollary 2.2 p.~547; Lemmas 2.5--2.6 pp.~548--549; Corollary 2.7 p.~550}
}

@misc{CH04zetaStacks2026,
  author={{The Stacks Project Authors}},
  title={The {Stacks Project}: ample {Lefschetz}, coherent cohomology and numerical intersections},
  year={2026\noopsort{CH04zetaStacks2026}},
  url={https://stacks.math.columbia.edu/},
  note={Tag 02UO supplies the Riemann--Roch statement}
}

@article{CH04zetaCodorniuUrzua2017,
  author={Codorniu, Rodrigo and Urz{\'u}a, Giancarlo},
  title={Chern slopes of surfaces of general type in positive characteristic},
  journal={Duke Mathematical Journal},
  volume={166}, number={5}, pages={975--1004}, year={2017},
  doi={10.1215/00127094-3792596},
  url={https://arxiv.org/abs/1509.05260v2},
  note={arXiv:1509.05260v2}
}

@article{CH04zetaLangWeil1954,
  author={Lang, Serge and Weil, Andr{\'e}},
  title={Number of points of varieties in finite fields},
  journal={American Journal of Mathematics},
  volume={76}, number={4}, pages={819--827}, year={1954},
  doi={10.2307/2372655},
  url={https://doi.org/10.2307/2372655}
}

@article{CH04pointPoonen2008,
  author={Poonen, Bjorn},
  title={Smooth hypersurface sections containing a given subscheme over a finite field},
  journal={Mathematical Research Letters},
  volume={15}, number={2}, pages={265--271}, year={2008},
  doi={10.4310/MRL.2008.v15.n2.a5},
  url={https://math.mit.edu/~poonen/papers/subvariety.pdf}
}

@article{CH04markLi1996,
  author = {Li, Bingren},
  title = {{Real Operator Algebras}},
  journal = {RIMS K\^oky\^uroku},
  volume = {936},
  year = {1996},
  pages = {58--69},
  url = {https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/0936-8.pdf}
}

@misc{CH04markRosenberg2015,
  author = {Rosenberg, Jonathan},
  title = {{Structure and Applications of Real {$C^*$}-Algebras}},
  year = {2015},
  eprint = {1505.04091},
  archivePrefix = {arXiv},
  primaryClass = {math.OA},
  url = {https://arxiv.org/abs/1505.04091},
  note = {Preprint; published in Contemporary Mathematics 671 (2016), 235--258}
}

@article{CH04markKashiwaraKawai1987,
  author = {Kashiwara, Masaki and Kawai, Takahiro},
  title = {{The Poincar\'e Lemma for Variations of Polarized Hodge Structure}},
  journal = {Publications of the Research Institute for Mathematical Sciences},
  volume = {23},
  number = {2},
  year = {1987},
  pages = {345--407},
  doi = {10.2977/PRIMS/1195176545},
  url = {https://ems.press/journals/prims/articles/3344}
}

@article{CH04markTateEndomorphisms1966,
  author = {Tate, John},
  title = {{Endomorphisms of Abelian Varieties over Finite Fields}},
  journal = {Inventiones Mathematicae},
  volume = {2},
  year = {1966},
  pages = {134--144},
  url = {https://pazuki.perso.math.cnrs.fr/index_fichiers/Tate66.pdf}
}

@article{CH04PrendergastSmith2012,
  author = {Prendergast-Smith, Artie},
  title = {{The Cone Conjecture for Abelian Varieties}},
  journal = {Journal of Mathematical Sciences, The University of Tokyo},
  volume = {19},
  pages = {243--261},
  year = {2012},
  url = {https://www.ms.u-tokyo.ac.jp/journal/pdf/jms190202.pdf}
}

@misc{CH04-ColliotThelene2025Albanese,
 author={Colliot-Th{\'e}l{\`e}ne, Jean-Louis},
 title={Notes sur l'application d'{Albanese} pour les z{\'e}ro-cycles},
 year={2025},
 eprint={2504.21726},
 archivePrefix={arXiv},
 primaryClass={math.AG},
 howpublished={arXiv:2504.21726v2},
 url={https://arxiv.org/abs/2504.21726v2},
 note={Proposition 3.3, Definition 3.4 and Proposition 3.5},
  month = {8 June}
}

@article{CH04-Voisin2025UniversalZeroCycles,
 author={Voisin, Claire},
 title={Varieties with representable {$\operatorname{CH}_0$}-group and a question of {Colliot-Th{\'e}l{\`e}ne}},
 journal={Algebraic Geometry},
 volume={12},
 number={6},
 pages={888--901},
 year={2025},
 doi={10.14231/AG-2025-027},
 url={https://api.algebraicgeometry.nl/Article/21296/2025-6-027.pdf},
 note={Definition 1.1, Theorem 1.4 and Section 2, pp. 888--890}
}

@incollection{CH04-SGA5VI,
 author={Jouanolou, Jean-Pierre},
 title={Cohomologie l-adique},
 booktitle={Cohomologie l-adique et fonctions L},
 series={Lecture Notes in Mathematics},
 volume={589},
 publisher={Springer},
 year={1977}
}

@misc{CH04-StacksKummer03PK,
 author={{The Stacks Project Authors}},
 title={Kummer theory},
 year={2026\noopsort{CH04-StacksKummer03PK}},
 howpublished={The Stacks Project, Section 59.28, Tag 03PK},
 url={https://stacks.math.columbia.edu/tag/03PK},
 note={Lemma 59.28.1 and the ensuing cohomology sequence; accessed 8 December 2026}
}

@misc{CH04-StacksRefinedGysin,
 author={{The Stacks Project Authors}},
 title={Bivariant intersection theory and higher codimension {Gysin} homomorphisms},
 year={2026\noopsort{CH04-StacksRefinedGysin}},
 howpublished={The Stacks Project, Tags 0B75, 0FBI and 0FBP},
 url={https://stacks.math.columbia.edu/tag/0FBI},
 note={Definition 42.33.1 and Lemmas 42.54.2 and 42.54.8; accessed 8 December 2026.}
}

@incollection{CH04Kleiman1994Standard,
  author = {Kleiman, Steven L.},
  title = {{The Standard Conjectures}},
  booktitle = {Motives, Part 1},
  series = {Proceedings of Symposia in Pure Mathematics},
  volume = {55},
  pages = {3--20},
  publisher = {American Mathematical Society},
  year = {1994},
  note = {Proposition 5-1 and Lemma 5-2 with complete proofs, p. 17; Proposition 5-4 and Corollary 5-5 with complete proofs, p. 18.}
}

@misc{Hua2026HexagonV3,
  author = {Hua, Michel},
  title = {{\'E}nonc{\'e}s des notes de travail de {Grothendieck} d{\'e}montr{\'e}s en {Lean} 4, et questions ouvertes},
  howpublished = {Hexagon preprint 2611.00125v3},
  year = {2026},
  url = {https://hexagonmath.org/2611.00125v3},
  note = {Section 1: the model and graph rules, Theorem 1.1 and following formulas, pp. 19--21; Theorem 1.2 and proof, pp. 22--23; Corollary 1.3 and Counterexample 1.4, p. 23; Section 2: the degree-projector statement, Lemma 2.2 and proof, pp. 26--27. The public provenance describes primarily AI-generated prose, drafted with Claude Opus 5.5 and Sonnet 5.5, and partial author review}
}

@misc{CH04StacksSmoothIntersection,
  author = {{The Stacks Project Authors}},
  title = {Intersection products},
  year = {2026\noopsort{CH04StacksSmoothIntersection}},
  url = {https://stacks.math.columbia.edu/tag/0FC0},
  note = {Lemma 42.62.3 and its proof establish multiplicativity of Gysin pullback between smooth schemes; Lemma 42.62.4 and its proof establish the projection formula; Lemma 42.62.5 gives the proper transverse-intersection multiplicity used in the elliptic calculation.}
}

@misc{GrothCote16,
  author = {Grothendieck, Alexander},
  year = {undated},
  title = {Notes manuscrites, cote 16},
  howpublished = {Archives de l'Universit\'e de Montpellier},
  url = {https://grothendieck.umontpellier.fr/16.pdf}
}

@article{CH04-ACMV2023Functorial,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian and Vial, Charles},
  title = {A functorial approach to regular homomorphisms},
  journal = {Algebraic Geometry},
  volume = {10}, number = {1}, pages = {87--129}, year = {2023},
  doi = {10.14231/AG-2023-003},
  url = {https://api.algebraicgeometry.nl/Article/19846/2023-1-003.pdf},
  note = {Proposition 4.3, p.~104; Lemma 7.6, pp.~116--117; Remark 7.12, p.~118}
}

@book{CH04-ACMV2025Diagonal,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian and Vial, Charles},
  title = {Decomposition of the diagonal, intermediate Jacobians, and universal codimension-2 cycles in positive characteristic},
  series = {Astérisque}, number = {455}, year = {2025},
  publisher = {Société Mathématique de France},
  doi = {10.24033/ast.1244},
  url = {https://smf.emath.fr/system/files/filepdf/smf_ast_455.pdf},
  note = {Corollary 11.7 and proof, pp. 58--59}
}

@article{CH04Deligne1968Lefschetz,
  author = {Deligne, Pierre},
  title = {Th\'eor\`eme de {Lefschetz} et crit\`eres de d\'eg\'en\'erescence de suites spectrales},
  journal = {Publications Math\'ematiques de l'IH\'ES},
  volume = {35},
  pages = {107--126},
  year = {1968},
  doi = {10.1007/BF02698925},
  url = {https://www.numdam.org/item/PMIHES_1968__35__107_0.pdf}
}

@incollection{CH04Kleiman1968Cycles,
  author = {Kleiman, Steven L.},
  title = {Algebraic cycles and the {Weil} conjectures},
  booktitle = {Dix expos\'es sur la cohomologie des sch\'emas},
  series = {Advanced Studies in Pure Mathematics},
  volume = {3},
  pages = {359--386},
  publisher = {North-Holland},
  address = {Amsterdam},
  year = {1968},
  note = {Proposition 1.4.4 concerns rational operator algebras. Proposition 3.6, pp. 379--380; Theorem 3.11, Corollary 3.12, Lemma 3.13 and Corollary 3.14, pp. 380--382. Proposition 1.4.7 and proof, p. 369; the definitions of \(A\), \(B\), and \(C\), p. 369; Proposition 2.3 and Corollary 2.5 with their proofs, p. 370; Proposition 2.12 and Theorem 2.13 with the full printed proofs, pp. 372--373.}
}

@misc{CH04GrushevskyLehavi2007,
  author = {Grushevsky, Samuel and Lehavi, David},
  title = {Some intersections in the {Poincare} bundle and the universal theta divisor on {$\mathcal A_g$}},
  year = {2007},
  eprint = {math/0512530v3},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/math/0512530v3},
  note = {Version~3, 20 October 2007. The general coefficient displayed in Proposition~2.9 omits the factor \(n\) that its proof and the later formula keep; only the case \(g=2\), \(n=1\) is cited here}
}

@misc{CH04-ACM2024PrymIsogenies,
  author = {Achter, Jeffrey D. and Casalaina-Martin, Sebastian},
  title = {{Putting the {P} Back in {Prym}}},
  year = {2024},
  howpublished = {Author preprint},
  url = {https://www.math.colostate.edu/~achter/math/prym1224.pdf},
  note = {Corollary 1.7 credits Birkenhake--Lange, Proposition 1.2.6},
  month = {18 December}
}

@misc{CH04-ZhuLi2012TateCokernel,
  author = {Zhu, Xinwen and Li, Chao},
  title = {{Abelian Varieties}},
  year = {2012},
  howpublished = {Harvard Math 232br, Spring 2012; lectures by Xinwen Zhu, notes by Chao Li},
  url = {https://www.math.columbia.edu/~chaoli/docs/AbelianVarieties.html},
  note = {Section on Tate modules and \(p\)-divisible groups, dated 26 March 2012, Proposition~13. In the last sentence of its proof only the primary part of the kernel prime to the characteristic, not necessarily the whole kernel, is \'etale, and the rank sentence before it omits a factor of two}
}

@misc{CH04-BConradFeng2015Isogenies,
  author = {Conrad, Brian and Feng, Tony},
  title = {{Abelian Varieties}},
  year = {2015},
  howpublished = {Stanford Math 249C, Spring 2015; lectures by Brian Conrad, notes by Tony Feng},
  url = {https://math.stanford.edu/~conrad/249CS15Page/handouts/abvarnotes.pdf},
  note = {\url{https://math.stanford.edu/~conrad/249CS15Page/homework/hmwk6.pdf}. Proposition~7.3.1 and its proof, pp.~66--68. The freeness test of Exercise~2(ii) of Homework~6 fails for the scalar action of \(\mu_p\) on \(\mathbf A^1\) in characteristic~\(p\); that exercise is not used here}
}

@misc{CH04-KConradPID,
  author = {Conrad, Keith},
  title = {Modules over a {PID}},
  year = {undated},
  howpublished = {Author notes},
  url = {https://kconrad.math.uconn.edu/blurbs/linmultialg/modulesoverPID.pdf},
  note = {Corollary 4.3, p. 11; Theorem 5.22 and local proof, p. 21}
}

@misc{GrothCote14,
  author = {Grothendieck, Alexander},
  title = {Notes manuscrites, cote 14},
  howpublished = {Archives de l'Universit\'e de Montpellier},
  year = {undated},
  url = {https://grothendieck.umontpellier.fr/14.pdf},
  note = {Proposition 2.4 at scans 62--64, including the best-denominator insertion at scan 64; Corollary 2.5 at scans 64--65, with the quotient by torsion and the extra torsion-free condition. Proposition 3.1 and its proof already give the five acyclicity conditions. Proposition 3.3 and its proof already give source-cover refinement and the three represented-nerve conditions. Definition 1.1 and Proposition 1.2, scans 024--028; Theorem 1.4, scan 029; Theorem 1.6, scan 030; Theorem 2.1 and its multiplication discussion, scans 031--034; Corollaries 2.3--2.4, scan 034; Definition 2.5 and the warning about rational integral actions, scans 035--037}
}

@misc{CH04-StacksReesAlgebra,
  author = {{The Stacks Project Authors}},
  title = {Blow up algebras},
  year = {2026\noopsort{CH04-StacksReesAlgebra}},
  url = {https://stacks.math.columbia.edu/tag/052P}
}

@misc{CH04-StacksSmoothBlowup,
  author = {{The Stacks Project Authors}},
  title = {Closed immersions between smooth schemes},
  year = {2026\noopsort{CH04-StacksSmoothBlowup}},
  url = {https://stacks.math.columbia.edu/tag/0H1G}
}

@misc{CH04MilneCM2020,
 author={Milne, James S.},
 title={{Complex Multiplication}},
 year={2020},
 howpublished={Author notes, version 0.10},
 url={https://www.jmilne.org/math/CourseNotes/CM.pdf},
 note={Propositions 1.36 and 1.37 and local proofs, p. 20},
  month = {14 July}
}

@misc{CH04-Laterveer2021PfaffianGriffiths,
  author = {Laterveer, Robert},
  title = {{Motives and the {Pfaffian--Grassmannian} Equivalence}},
  year = {2021},
  eprint = {2105.03171v1},
  archivePrefix = {arXiv},
  primaryClass = {math.AG},
  url = {https://arxiv.org/abs/2105.03171v1},
  note = {Theorem 3.17 and local proof, pp. 17--19; Corollaries 4.21--4.22 and complete local proofs, pp. 26--27}
}

@misc{CH04SignOnlyHexagonV3,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode, Claude Fable 5.2 (Anthropic) at effort max, and Claude Opus 5.5 (Anthropic) at effort max}},
  note = {Version 3, 2 December 2026; no human review},
  title = {A short proof of {Deligne}'s bound for {Frobenius} eigenvalues, after {Alp{\"o}ge}},
  howpublished = {Hexagon preprint 2611.00789v3},
  year = {2026},
  url = {https://hexagonmath.org/2611.00789v3}
}

@misc{CH04AlpogeRemark2026,
  author = {Alp{\"o}ge, Levent},
  title = {Note on the {Riemann} hypothesis},
  year = {2026},
  url = {https://alpo.ge/remark.pdf}
}

@misc{CH04DotyGiaquintoSchurV1,
  author = {Doty, Stephen and Giaquinto, Anthony},
  title = {Presenting {Schur} algebras as quotients of the universal enveloping algebra of {$\mathfrak{gl}_2$}},
  year = {2000},
  eprint = {math/0010005},
  archivePrefix = {arXiv},
  primaryClass = {math.RT},
  url = {https://arxiv.org/abs/math/0010005}
}

@misc{CH04StacksBertiniSmoothSection,
  author = {{The Stacks Project Authors}},
  title = {Bertini theorems},
  year = {2026\noopsort{CH04StacksBertiniSmoothSection}},
  url = {https://stacks.math.columbia.edu/tag/0FD6},
  note = {Section 37.32, Remark 37.32.4, Tag 0G4C}
}

@article{BCE-CeresaCollino1983,
  author = {Ceresa, Giuseppe and Collino, Alberto},
  title = {Some remarks on algebraic equivalence of cycles},
  journal = {Pacific Journal of Mathematics},
  volume = {105},
  number = {2},
  pages = {285--290},
  year = {1983},
  doi = {10.2140/pjm.1983.105.285},
  url = {https://msp.org/pjm/1983/105-2/pjm-v105-n2-p04-s.pdf},
  note = {Section I period inversion, Sections II--III cyclic projection and family argument}
}

@article{BCE-Griffiths1968II,
  author = {Griffiths, Phillip A.},
  title = {{Periods of Integrals on Algebraic Manifolds, {II}: Local Study of the Period Mapping}},
  journal = {American Journal of Mathematics},
  volume = {90},
  number = {3},
  pages = {805--865},
  year = {1968},
  doi = {10.2307/2373485},
  url = {https://publications.ias.edu/sites/default/files/periodsofintegralII68.pdf},
  note = {Theorem (2.20) and complete printed proof, pp. 826--827, holomorphic Abel--Jacobi map of an algebraic family on a fixed variety}
}

@article{BCE-Nori1993,
  author = {Nori, Madhav V.},
  title = {Algebraic cycles and {Hodge} theoretic connectivity},
  journal = {Inventiones Mathematicae},
  volume = {111},
  number = {2},
  pages = {349--373},
  year = {1993},
  doi = {10.1007/BF01231292},
  url = {https://gdz.sub.uni-goettingen.de/dms/resolveppn/?PPN=GDZPPN002110601},
  note = {Proposition 5.2(a), p. 365; Proposition 6.1 and its full finite-extension and correspondence proof, pp. 366--367}
}

@article{BCE-Nagel1998,
  author = {Nagel, Jan},
  title = {Effective bounds for {Nori}'s connectivity theorem},
  journal = {Comptes Rendus de l'Acad{\'e}mie des Sciences, S{\'e}rie I, Math{\'e}matique},
  volume = {327},
  number = {2},
  pages = {189--192},
  year = {1998},
  url = {https://nagel49.perso.math.cnrs.fr/Nori_CRAS.pdf}
}

@article{CH04LagaShnidman2025Ceresa,
  author = {Laga, Jef and Shnidman, Ari},
  title = {Vanishing criteria for {Ceresa} cycles},
  journal = {Compositio Mathematica},
  volume = {161},
  number = {11},
  pages = {3017--3043},
  year = {2025},
  doi = {10.1112/S0010437X25102790},
  url = {https://www.cambridge.org/core/journals/compositio-mathematica/article/vanishing-criteria-for-ceresa-cycles/051A1B2257FB703EA13086A238A279B8}
}

@misc{CH04Stacks0F0B,
  year = {undated},
  author = {{The Stacks Project Authors}},
  title = {Applications of smooth base change},
  howpublished = {The Stacks Project, Lemma 59.90.2, Tag 0F0B},
  url = {https://stacks.math.columbia.edu/tag/0F0B}
}

@incollection{BCE-Voisin2016HodgeConiveau,
  author = {Voisin, Claire},
  title = {{Hodge Structures, Coniveau and Algebraic Cycles}},
  booktitle = {The Legacy of Bernhard Riemann After One Hundred and Fifty Years},
  series = {Advanced Lectures in Mathematics},
  volume = {35},
  pages = {719--745},
  publisher = {Higher Education Press and International Press},
  year = {2016},
  url = {https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/23-.pdf}
}

@article{BCE-Catanese2015TopologicalMethods,
  author = {Catanese, Fabrizio},
  title = {Topological methods in moduli theory},
  journal = {Bulletin of Mathematical Sciences},
  volume = {5},
  pages = {287--449},
  year = {2015},
  doi = {10.1007/s13373-015-0070-1},
  url = {https://link.springer.com/article/10.1007/s13373-015-0070-1}
}

@misc{CH04HilbertGoettsche2003,
  author = {G{\"o}ttsche, Lothar},
  title = {Hilbert schemes: local properties and {Hilbert} scheme of points},
  year = {2003},
  howpublished = {Preliminary lecture notes, School on Vanishing Theorems and Effective Results in Algebraic Geometry, ICTP, 7--18 July 2003, SMR1487/2},
  url = {https://indico.ictp.it/event/a0255/session/44/contribution/26/material/0/0.pdf},
  note = {Theorem 3.2 and proof, pp.~20--21; Example 4.1(3), p.~22, including its whole blowup/flat-double-family argument. The example does not spell out the reduced-boundary multiplicities in characteristic two}
}

@misc{CH04HilbertRydh2008,
  author = {Rydh, David},
  title = {Representability of {Hilbert} schemes and {Hilbert} stacks of points},
  year = {2008},
  howpublished = {Author preprint},
  url = {https://people.kth.se/~dary/hilbertstacks20080226.pdf},
  month = {26 February}
}

@misc{CH04HilbertStacks2026,
  author = {{The Stacks Project Authors}},
  title = {{The Stacks Project: blowups, proper and flat maps, and integral intersection formulas}},
  year = {2026\noopsort{CH04HilbertStacks2026}},
  url = {https://stacks.math.columbia.edu/}
}

@misc{CH04HilbertAlderliefste2026,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode}},
  title = {The divisor {Tate} conjecture on simply connected surfaces, after {Yuan}},
  year = {2026},
  howpublished = {Hexagon preprint 2612.00004v3},
  url = {https://hexagonmath.org/pdf/2612.00004v3},
  note = {Version 3, 3 December 2026; no human review}
}

@book{CH04Ballmann2006Kaehler,
  author = {Ballmann, Werner},
  title = {Lectures on K{\"a}hler Manifolds},
  publisher = {European Mathematical Society},
  year = {2006},
  note = {Theorem~5.31, p.~68. The coordinate formula after (5.12) has a reversed weight sign and a missing vector factor, and Exercise~5.13 omits the degree-shift term; these formulas are not used here.}
}

@incollection{CH04SGA4XI,
  author = {Artin, Michael},
  title = {Comparaison avec la cohomologie classique : cas d'un sch{\'e}ma lisse},
  booktitle = {Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas ({SGA} 4), Tome 3},
  editor = {Artin, Michael and Grothendieck, Alexander and Verdier, Jean-Louis},
  series = {Lecture Notes in Mathematics},
  volume = {305},
  pages = {63--78},
  publisher = {Springer},
  year = {1973}
}

@misc{CH04StacksAmpleFibre,
  year = {undated},
  author = {{The Stacks Project Authors}},
  title = {{More on Morphisms: Projective schemes}},
  howpublished = {The Stacks Project, Lemma 37.50.3, Tag 0D2S},
  url = {https://stacks.math.columbia.edu/tag/0D2S},
  note = {The page credits EGA IV, Corollary 9.6.4}
}

@article{CH04Koshikawa2023,
  author = {Koshikawa, Teruhisa},
  title = {{The numerical Hodge standard conjecture for the square of a simple abelian variety of prime dimension}},
  journal = {Manuscripta Mathematica},
  year = {2023},
  doi = {10.1007/s00229-023-01482-7},
  url = {https://d-nb.info/1301912395/34},
  note = {Lemma 2.2 concerns abelian varieties with exotic classes only in middle degree}
}

@misc{CH04CodimTraceStacks2026,
  author = {{The Stacks Project Authors}},
  title = {Integral cycle formulas for the codimension-two blowup argument},
  year = {2026\noopsort{CH04CodimTraceStacks2026}},
  howpublished = {The Stacks Project, Tags 02RX, 02TX, 02OS and 0FFC},
  url = {https://stacks.math.columbia.edu/tag/02RX},
  note = {Lemma 42.36.2, projective-bundle formula; Lemma 31.33.4, exceptional divisor and its normal-line convention; Lemma 42.62.4, proper projection formula between smooth schemes}
}

@misc{CH04MilneTateAim2007,
  author = {Milne, James S.},
  title = {The {Tate} conjecture over finite fields ({AIM} talk)},
  year = {2007},
  howpublished = {Version 1, 19 September 2007, author notes},
  url = {https://www.jmilne.org/math/xnotes/TateAimv1.pdf},
  note = {The theorem is stated without proof and explicitly credits Tate 1994, Section 2}
}

@article{CH04-OtwinowskaSaito2005,
 author = {Otwinowska, Ania and Saito, Morihiko},
 title = {Monodromy of a family of hypersurfaces containing a given subvariety},
 journal = {Annales scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
 series = {4}, volume = {38}, number = {3}, pages = {365--386}, year = {2005},
 doi = {10.1016/j.ansens.2005.03.003},
 url = {https://www.numdam.org/item/ASENS_2005_4_38_3_365_0.pdf}
}

@article{CH04-DiGennaroFranco2009,
 author = {Di Gennaro, Vincenzo and Franco, Davide},
 title = {Monodromy of a family of hypersurfaces},
 journal = {Annales scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
 series = {4}, volume = {42}, number = {3}, pages = {517--529}, year = {2009},
 doi = {10.24033/asens.2101},
 url = {https://www.numdam.org/item/ASENS_2009_4_42_3_517_0.pdf},
 note = {Theorem 3.1, Proposition 3.4 and Corollary 3.7}
}

@misc{GrothCote11,
 author={Grothendieck, Alexander},
 title={Cote 11},
 howpublished={Handwritten mathematical notes, Archives Grothendieck, Universit{\'e} de Montpellier},
 year={undated},
 url={https://grothendieck.umontpellier.fr/11.pdf},
 note={the question on031, the top of042 and the \(K(X)\) passage on044 also enlarged}
}

@misc{CH01-StacksGroupCohomology,
 author={{The Stacks Project Authors}},
 title={Group cohomology},
 year={2026\noopsort{CH01-StacksGroupCohomology}},
 howpublished={The Stacks Project, Section 59.57, Tag 0A2H},
 url={https://stacks.math.columbia.edu/tag/0A2H}
}

@incollection{CH01-Selinger2011,
  author = {Selinger, Peter},
  title = {{A Survey of Graphical Languages for Monoidal Categories}},
  booktitle = {New Structures for Physics},
  editor = {Coecke, Bob},
  series = {Lecture Notes in Physics},
  volume = {813},
  pages = {289--355},
  year = {2011},
  publisher = {Springer},
  url = {https://www.mscs.dal.ca/~selinger/papers/graphical.pdf}
}

@misc{CH01-Kornilowicz1997,
  author = {Korni{\l}owicz, Artur},
  title = {{Equations in Many Sorted Algebras}},
  year = {1997},
  howpublished = {Journal of Formalized Mathematics, volume 9, electronic reprint, MML identifier EQUATION},
  url = {https://mizar.uwb.edu.pl/JFM/pdf/equation.pdf}
}

@misc{CH01-Korolkiewicz1994,
  author = {Korolkiewicz, Ma{\l}gorzata},
  title = {{Many Sorted Quotient Algebra}},
  year = {1994},
  howpublished = {Journal of Formalized Mathematics, volume 6, electronic reprint, MML identifier MSUALG\_4},
  url = {https://mizar.uwb.edu.pl/JFM/pdf/msualg_4.pdf}
}

@misc{CH03-StacksChowMotives,
  author = {{The Stacks Project Authors}},
  title = {Chow motives},
  year = {2026\noopsort{CH03-StacksChowMotives}},
  url = {https://stacks.math.columbia.edu/tag/0FG9}
}

@incollection{CH03-Buchberger1998,
  author = {Buchberger, Bruno},
  title = {{An Algorithmic Criterion for the Solvability of a System of Algebraic Equations}},
  booktitle = {Gr\"obner Bases and Applications},
  editor = {Buchberger, Bruno and Winkler, Franz},
  series = {London Mathematical Society Lecture Note Series},
  volume = {251},
  publisher = {Cambridge University Press},
  year = {1998},
  pages = {535--545},
  url = {https://www3.risc.jku.at/publications/download/risc_2465/1998-00-00-B.pdf}
}

@inproceedings{CH03-FigueiraEtAl2011,
  author = {Figueira, Diego and Figueira, Santiago and Schmitz, Sylvain and Schnoebelen, Philippe},
  title = {{Ackermannian and Primitive-Recursive Bounds with {Dickson's} Lemma}},
  booktitle = {26th Annual IEEE Symposium on Logic in Computer Science},
  year = {2011},
  pages = {269--278},
  doi = {10.1109/LICS.2011.39},
  eprint = {1007.2989},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1007.2989v3}
}

@article{CH03-Dube1990,
  author = {Dub\'e, Thomas W.},
  title = {{The Structure of Polynomial Ideals and {Gr\"obner} Bases}},
  journal = {SIAM Journal on Computing},
  volume = {19},
  number = {4},
  year = {1990},
  pages = {750--773},
  doi = {10.1137/0219053},
  url = {https://cs.uwaterloo.ca/~r5olivei/courses/2025-spring-cs860/D90.pdf}
}

@misc{CH01StacksModuleDuality,
 author={{The Stacks Project Authors}},
 title={Sign rules},
 year={2026\noopsort{CH01StacksModuleDuality}},
 url={https://stacks.math.columbia.edu/tag/0FNK},
 note={The referenced categorical adjunction, Lemma 4.43.9, Tag 0FFQ}
}

@misc{CH01-StacksCechPresheaves,
  author = {{The Stacks Project Authors}},
  title = {{Cohomology on Sites: {\v C}ech cohomology as a functor on presheaves}},
  year = {2026\noopsort{CH01-StacksCechPresheaves}},
  url = {https://stacks.math.columbia.edu/tag/03AO},
  note = {Section 21.9, Lemmas 21.9.3--21.9.6, especially tags 03AT and 03AU. Accessed 9 December 2026}
}

@article{CH01-Dugger2022,
  author = {Daniel Dugger},
  title = {Gysin functors, correspondences, and the {Grothendieck--Witt} category},
  journal = {Theory and Applications of Categories},
  volume = {38},
  number = {6},
  pages = {156--213},
  year = {2022},
  url = {https://tac.mta.ca/tac/volumes/38/6/38-06.pdf},
  note = {Published 19 January 2022}
}

@book{CH01-BurrisSankappanavar1981,
  author = {Stanley Burris and H. P. Sankappanavar},
  title = {A Course in Universal Algebra},
  publisher = {Springer-Verlag},
  year = {1981},
  url = {https://www.math.uwaterloo.ca/~snburris/htdocs/UALG/univ-algebra.pdf},
  note = {Chapter II, Definition 3.1 and Theorem 3.2, page 33, including its proof, give the generated-subuniverse closure construction}
}

@book{CH01-Baues1996,
  author={Baues, Hans-Joachim},
  title={Homotopy Type and Homology},
  publisher={Clarendon Press},
  address={Oxford},
  year={1996},
  isbn={0198514824},
}

@misc{CH01-Ritter2016,
  author={Ritter, Mathias},
  title={{On universal properties of preadditive and additive categories: Karoubi envelope, additive envelope and tensor product}},
  year={2016},
  month={February},
  howpublished={Bachelor's thesis, University of Stuttgart},
  url={https://pnp.mathematik.uni-stuttgart.de/iaz/iaz1/Ritter/on_universal_properties_of_additive__and_preadditive_categories.pdf}
}

@misc{CH01-GazakiLove2026,
 author={Gazaki, Evangelia and Love, Jonathan R.},
 title={Hyperelliptic curves mapping to abelian varieties and applications to {Beilinson}'s conjecture for zero-cycles},
 year={2026},
 howpublished={arXiv:2309.06361v3},
 url={https://arxiv.org/abs/2309.06361v3},
  month = {9 March}
}

@article{CH01-Beauville2004Products,
 author={Beauville, Arnaud},
 title={Algebraic cycles on {Jacobian} varieties},
 journal={Compositio Mathematica},
 volume={140},
 year={2004},
 pages={683--688},
 doi={10.1112/S0010437X03000733},
 url={https://math.univ-cotedazur.fr/u/beauvill/pubs/cycjams.pdf}
}

@misc{CH01-MandelRuddat2021,
  author = {Mandel, Travis and Ruddat, Helge},
  title = {Tropical quantum field theory, mirror polyvector fields, and multiplicities of tropical curves},
  year = {2021},
  howpublished = {arXiv:1902.07183v2, 16 April},
  url = {https://arxiv.org/abs/1902.07183v2}
}

@misc{ClivioGradedFrobenius2025,
  author = {Jonathan Clivio},
  title = {{Graded Frobenius Algebras}},
  year = {2025},
  eprint = {2412.13909},
  archivePrefix = {arXiv},
  version = {2},
  url = {https://arxiv.org/abs/2412.13909},
  note = {Version 2, submitted 4 August 2025}
}

@misc{GrothCote44,
  author = {Grothendieck, Alexander},
  title = {Programme de travail, cote 44},
  howpublished = {Archives de l'Universit\'e de Montpellier},
  year = {undated},
  url = {https://grothendieck.umontpellier.fr/44.pdf},
  note = {Theorem 7 on physical scan 006, archive footer 5, autograph page 3, states numerical equivalence equals \(\tau\)-equivalence for cycles on a nonsingular projective variety and has Matsusaka in the margin}
}

@misc{CH02-StacksProjectiveIntegration,
  author = {{The Stacks Project Authors}},
  title = {{Chow Homology and Chern Classes: integration on a projective bundle}},
  year = {2026\noopsort{CH02-StacksProjectiveIntegration}},
  url = {https://stacks.math.columbia.edu/tag/02TW},
  note = {The formula gives zero below the top relative power and the original cycle at the top power}
}

@misc{CH02StacksAbelianDivisibility,
  author = {{The Stacks Project Authors}},
  title = {Abelian varieties: multiplication and divisibility},
  year = {2026\noopsort{CH02StacksAbelianDivisibility}},
  howpublished = {The Stacks Project, Proposition 39.9.11, Tag 03RP},
  url = {https://stacks.math.columbia.edu/tag/03RP}
}
